%% file: main.tex
\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7.4in,paperheight=10.4in,margin=.75in,headheight=20pt]{geometry}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,german,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{graphicx}
\makeatletter\@ifpackageloaded{microtype}{\microtypesetup{expansion=false}}{}\makeatother
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\makeatletter\newcommand{\DepositEntry}[3]{\par\begingroup\parindent=0pt\rightskip=2.6em plus 1fil\parfillskip=-\rightskip\hangindent=1.6em\hangafter=1\ifnum#1<0 \medskip\leftskip=0pt\textbf{\hyperlink{#3}{#2}}\else\leftskip=1.6em\hyperlink{#3}{#2}\fi\nobreak\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak\hb@xt@2.6em{\hss\zref[abspage]{#3}}\par\endgroup}\makeatother
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume X, Part 1 (1917): Supplements to Pure Mathematics, original German, Latin and French text with English and modern German AI translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\@ifpackageloaded{environ}{}{\usepackage{environ}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or heirs. It is in our edition on GitHub.}]}
\newif\ifOmitOtherRights\OmitOtherRightstrue
\NewEnviron{OtherRights}[1]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\RequirePackage[normalem]{ulem}
\newsavebox{\GaussFitBox}
\newif\ifGaussFitTables
\NewCommandCopy{\GaussOrigTabular}{\tabular}
\NewCommandCopy{\GaussOrigEndtabular}{\endtabular}
\renewenvironment{tabular}
  {\ifGaussFitTables\begin{lrbox}{\GaussFitBox}\fi\GaussOrigTabular}
  {\GaussOrigEndtabular\ifGaussFitTables\end{lrbox}\GaussPutFit{\linewidth}\fi}
\newcommand{\GaussPutFit}[1]{\ifdim\wd\GaussFitBox>#1\relax\resizebox{#1}{!}{\usebox{\GaussFitBox}}\else\usebox{\GaussFitBox}\fi}
\AtBeginDocument{\NewCommandCopy{\GaussOrigLBr}{\[}\NewCommandCopy{\GaussOrigRBr}{\]}}
\def\GaussFitDisplay#1\]{\GaussOrigLBr\sbox{\GaussFitBox}{$\displaystyle #1$}\GaussPutFit{\displaywidth}\GaussOrigRBr}
\NewCommandCopy{\GaussOrigUnderline}{\underline}
\newcommand{\GaussBreakUnderline}[1]{\ifmmode\GaussOrigUnderline{#1}\else\uline{#1}\fi}
\makeatletter
\newcommand{\GaussContentsRow}[5]{\par\begingroup\leftskip=#1\relax\rightskip=5em plus 1fil\relax\parfillskip=-\rightskip
  \parindent=0pt\hangindent=1.5em\hangafter=1\relax #2\nobreak\hskip.4em\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill
  \nobreak\hb@xt@5em{\hss\mbox{#4\quad #5}}\par\endgroup}
\makeatother
\DeclareUnicodeCharacter{2212}{\ifmmode-\else\textminus\fi}
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\input{gauss_werke_10_1_about}
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\input{gauss_werke_10_1_original}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\input{gauss_werke_10_1_english}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\input{gauss_werke_10_1_german}

\clearpage
\endgroup
\end{document}

%% file: gauss_werke_10_1_about.tex
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume X, Part 1\par}
\vspace{0.6em}
{\large G\"ottingen, 1917\par}
\vspace{2em}
{\large Supplements to pure mathematics: shorter publications;\\ arithmetic, algebra and analysis from the Nachlass and the correspondence;\\ geometry; the mathematical diary\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (German, Latin and French)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription, editable drawings and typesetting: OpenAI GPT-6 Astra, reasoning effort max; five leaves added on 9~December 2026: Claude Opus~5.5 (Anthropic), effort xhigh (transcription) and effort max (comparison with the scan, typesetting). Translations: OpenAI GPT-6.2 Sol and GPT-6.1 Sol, reasoning effort max, 8~December 2026; the remaining part files: Claude Opus~5.5 (Anthropic), effort xhigh (English) and effort high (German), 15~December 2026. This one-document form: Claude Opus~5.5 (Anthropic), effort max, 15~December 2026.\par\medskip
The texts of Gauss and of the volume's historical editors and authors are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{Kleinere Veröffentlichungen}{orig-kleinere}
\DepositEntry{0}{Arithmetik}{orig-arithmetik}
\DepositEntry{0}{Zur Theorie der Potenzreste}{orig-potenzreste}
\DepositEntry{0}{Algebra}{orig-algebra}
\DepositEntry{0}{Analysis}{orig-analysis}
\DepositEntry{0}{Zur Theorie der transscendenten Functionen gehörig}{orig-x1-transscendenten}
\DepositEntry{0}{Zur Theorie der unendlichen Reihe F}{orig-x1-reihe-F}
\DepositEntry{0}{Geometrie}{orig-geometrie}
\DepositEntry{0}{About this edition}{orig-edition-notice}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{Shorter Publications}{en-kleinere}
\DepositEntry{0}{Arithmetic}{en-arithmetik}
\DepositEntry{0}{On the Theory of Power Residues}{en-potenzreste}
\DepositEntry{0}{Algebra}{en-algebra}
\DepositEntry{0}{Analysis}{en-analysis}
\DepositEntry{0}{Pertaining to the theory of transcendental functions}{en-x1-transscendenten}
\DepositEntry{0}{On the theory of the infinite series F}{en-x1-reihe-F}
\DepositEntry{0}{Geometry}{en-geometrie}
\DepositEntry{0}{About this translation}{en-translation-notice}
\DepositEntry{0}{About this edition}{en-edition-notice}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{Kleinere Veröffentlichungen}{de-kleinere}
\DepositEntry{0}{Arithmetik}{de-arithmetik}
\DepositEntry{0}{Zur Theorie der Potenzreste}{de-potenzreste}
\DepositEntry{0}{Algebra}{de-algebra}
\DepositEntry{0}{Analysis}{de-analysis}
\DepositEntry{0}{Zur Theorie der transzendenten Funktionen gehörig}{de-x1-transscendenten}
\DepositEntry{0}{Zur Theorie der unendlichen Reihe F}{de-x1-reihe-F}
\DepositEntry{0}{Geometrie}{de-geometrie}
\DepositEntry{0}{Zu dieser Übersetzung}{de-translation-notice}
\DepositEntry{0}{About this edition}{de-edition-notice}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
The first part of Volume~X of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Zehnten Bandes erste Abteilung}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, in Kommission bei B.\,G. Teubner in Leipzig, 1917), headed \emph{Nachtr\"age zur reinen Mathematik} in its contents, holds supplements to Gauss's work in pure mathematics: four shorter publications; in arithmetic, his notes and letters on asymptotic laws of number theory, on quadratic, cubic and biquadratic residues and on the theory of forms; in algebra, on the fundamental theorem of algebra, the cyclotomic equation and the theory of equations; in analysis, the \emph{Exercitationes mathematicae}, the earliest investigations of the lemniscatic functions, the arithmetic-geometric mean, transcendental functions, the series $F(\alpha,\beta,\gamma,x)$ and the theory of series; in geometry, supplements to Volumes~IV and~VIII, among them the notes on manifolds of $n$~dimensions; and Gauss's mathematical diary, with a facsimile of its manuscript and the printed text of its 146 entries. The editors' remarks and commentary stand with each piece. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, German, Latin and French, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1917 volume at the G\"ottinger Digitalisierungszentrum, PPN236018647 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236018647}): leaves 2, 4--6, 8--492, 494, 506--507, 511--615 and 617 in full, and of the facsimile of the diary manuscript (leaves 493 and 495--510) the entries that the original-language edition's notice lists; the rest of that facsimile is not transcribed. A second scan of the volume, held by the Hong Kong University of Science and Technology Library (\url{https://lbezone.hkust.edu.hk/rse/?p=13258}), was compared for printed pages 65--482 and 485--577, the correction leaf and the printed contents; it supplies the legible margins of some letters.

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription, its editable drawings and its typesetting: OpenAI GPT-6 Astra at reasoning effort max, as the repository's credits for the original-language editions give it (October--November 2026); the edition's own notice says that the text is AI-transcribed and AI-typeset;
\item leaves 2, 6, 493, 494 and 617, which the edition lacked until then: transcribed on 8~December 2026 by Claude Opus~5.5 (Anthropic) at effort xhigh over the Message Batches API, compared line by line with the scan, corrected and typeset on 9~December 2026 by Claude Opus~5.5 at effort max;
\item the English translation: OpenAI GPT-6.2 Sol at reasoning effort max, 248 of its 289 part files, and OpenAI GPT-6.1 Sol at reasoning effort max, 32 part files, over the OpenAI Batch API on 8~December 2026 (3 further part files have passages by both); Claude Opus~5.5 (Anthropic) at effort xhigh, the other 6 part files, over the Anthropic Message Batches API on 15~December 2026;
\item the modern German translation: OpenAI GPT-6.2 Sol at reasoning effort max, 248 of its 289 part files, over the OpenAI Batch API on 8~December 2026; Claude Opus~5.5 (Anthropic) at effort high, the other 41, over the Anthropic Message Batches API on 15~December 2026;
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 15~December 2026. The three editions were typeset as separate books with XeLaTeX; here they are set with pdfLaTeX in Latin Modern, on the editions' own page size, with the editions' words unchanged. The Greek words, which the editions take from a system font, come from the Greek fonts of the TeX distribution.
\end{itemize}
\nolinkurl{TRANSLATED_BY.tsv} in each translated edition names the model and its setting for every part file.

\section*{How the editions were made}
\emph{Transcription.} The original-language edition is editable LaTeX throughout: prose, formulas, tables, historical notes and the mathematical drawings, which are TikZ code; the engraved portrait and the publisher's device on the title leaf are the images. Original spellings, punctuation and mathematical irregularities are kept, and the readings that stay doubtful are described in the edition's notice.

\emph{Translations.} They follow the original-language edition of 9~December 2026 line for line: every line of every part file has its line, and every formula, table, figure and page mark stands as it stands there. Gauss's original-language text remains the mathematical source. The German translation renders the historical German in modern German and translates the Latin and French, with the historical originals in Part~I.

\section*{Check state}
The original-language edition's notice records the comparison with the second scan and the readings that remain doubtful; the five leaves added on 9~December 2026 were compared line by line with the scan, and the two diary pages among them also with the editors' printed transcription of the same entries. This deposit follows the edition as it stood on 9~December 2026. The translations were checked by script: every translated line keeps the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line, no line with words in the source is empty, and no text is replaced by a bracketed note; in 14 lines of the English and 6 of the German translation of 8~December, a line-end command, a row of dots or a paragraph opening that the translation had lost was restored from the source line on 15~December. No second model has read the translations against the source for meaning. The translations are drafts, as their notices say, because the transcription they follow has not yet been read a second time against the scans. Corrections are welcome.

\section*{Human work used}
The volume's editors and the authors of its remarks and commentary, Felix Klein, Ludwig Schlesinger, Bachmann, Alfred Loewy, J.~Horn, St\"ackel, Dedekind and Galle, keep their attributions, as do the correspondents whose letters it prints, among them Johann Friedrich Pfaff, E.\,A.\,W. Zimmermann and H.\,C. Schumacher, and the Italian and German texts associated with Piazzi and Westphal. Our translations are not attributed to them.

\section*{Rights}
The texts of Gauss and of the historical editors and authors, who died in 1955 or earlier and whose texts were first published in 1930 or earlier, are in the public domain in the European Union and the United States. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

%% file: gauss_werke_10_1_original.tex
\selectlanguage{german}
\providecommand{\SourceUncertain}[2]{#1}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\SourceHead}[1]{\fancyhead[L]{\small #1}\fancyhead[C]{\small KLEINERE VERÖFFENTLICHUNGEN.}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}}
\GaussNewcommand{\ArithmeticHead}[3]{\fancyhead{}\fancyhead[#2]{\small #1}\fancyhead[C]{\small #3}}
\GaussNewcommand{\NumberedItem}[1]{\par\medskip\Needspace{4\baselineskip}\begin{center}[#1.]\end{center}}
\GaussNewcommand{\SourceGroup}[1]{\par\bigskip\begin{center}\large [#1.]\end{center}}
\GaussNewcommand{\HistoricTitle}[1]{\begin{center}\large\bfseries #1\end{center}}
\GaussNewcommand{\HistoricCitation}[1]{\par\smallskip\hrule\smallskip\begin{center}\small #1\end{center}\smallskip\hrule\medskip}
\GaussNewcommand{\ClosingRule}{\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\GaussXOneEditionScope}{2, 4--6, 8--492, 493 teilweise, 494, 495--505 teilweise, 506--507, 508--510 teilweise, 511--615 und 617}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\SourceLeaf{2}\NoSourceHead
\begingroup
\setlength{\fboxsep}{8pt}%
\setlength{\fboxrule}{1.2pt}%
\noindent\fbox{\setlength{\fboxrule}{.4pt}\fbox{\begin{minipage}[t][.86\textheight][t]{\dimexpr\textwidth-36pt\relax}
\begin{center}
\vspace*{.08\textheight}
{\huge\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{1.1cm}
{\Huge\bfseries WERKE\par}
\vspace{1.9cm}
{\large ZEHNTEN BANDES ERSTE ABTEILUNG\par}
\vspace{1.9cm}
{\footnotesize HERAUSGEGEBEN\par}
\vspace{.8cm}
{\scriptsize VON DER\par}
\vspace{.8cm}
{\large KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\vspace{.8cm}
{\scriptsize ZU\par}
\vspace{.8cm}
{\Large\textls[400]{GÖTTINGEN}\par}
\vfill
{\large IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG\par}
\vspace{.6cm}
{\large 1917.\par}
\vspace{.6cm}
\end{center}
\end{minipage}}}
\endgroup
\clearpage

\SourceLeaf{4}\NoSourceHead
\vspace*{.28\textheight}
\begin{center}
{\Large CARL FRIEDRICH GAUSS WERKE\par}
\vspace{1.3cm}
{\large BAND X\,\normalsize 1.\par}
\end{center}
\clearpage
\SourceLeaf{5}

\SourceLeaf{6}\NoSourceHead
\begin{center}
{\huge\bfseries CARL FRIEDRICH GAUSS}\par
\vspace{2.2\baselineskip}
{\fontsize{40}{44}\selectfont\bfseries WERKE}\par
\vspace{3.5\baselineskip}
{\large\bfseries ZEHNTEN BANDES ERSTE ABTEILUNG.}\par
\vspace{2.5\baselineskip}
\includegraphics[width=.34\linewidth]{orig_X1_s006_portrait.png}\par
\vspace{2.5\baselineskip}
{\small HERAUSGEGEBEN}\par
\smallskip
{\scriptsize\bfseries VON DER}\par
\smallskip
{\large KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par
\smallskip
{\scriptsize\bfseries ZU}\par
\smallskip
{\large\textls[400]{GÖTTINGEN.}}\par
\smallskip
{\bfseries IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par
\smallskip
{\large\bfseries 1917.}\par
\vspace{3\baselineskip}
\includegraphics[width=.16\linewidth]{orig_X1_s006_teubner_emblem.png}
\end{center}
\clearpage

\SourceLeaf{8}\NoSourceHead
\pdfbookmark[0]{Kleinere Veröffentlichungen}{orig-kleinere}\hypertarget{orig-kleinere}{}\zlabel{orig-kleinere}
\vspace*{.28\textheight}
\begin{center}\Large\bfseries KLEINERE VERÖFFENTLICHUNGEN.\end{center}
\clearpage
\SourceLeaf{9}

\SourceLeaf{10}\NoSourceHead
\pdfbookmark[1]{Zur Kreistheilung}{orig-kreistheilung}
\HistoricTitle{[ZUR KREISTHEILUNG.]}
\HistoricCitation{Intelligenzblatt der allgemeinen Litteraturzeitung Nr. 66, 1. Juni 1796, S. 554.}
\begin{center}\textbf{III. NEUE ENTDECKUNGEN.}\end{center}

Es ist jedem Anfänger der Geometrie bekannt, dass verschiedene ordentliche Vielecke, namentlich das Dreyeck, Fünfeck, Fünfzehneck, und die, welche durch wiederholte Verdopplung der Seitenzahl eines derselben entstehen, sich geometrisch construiren lassen. So weit war man schon zu \textsc{Euklids} Zeit, und es scheint, man habe sich seitdem allgemein überredet, dass das Gebiet der Elementargeometrie sich nicht weiter erstrecke: wenigstens kenne ich keinen geglückten Versuch, ihre Grenzen auf dieser Seite zu erweitern.

Desto mehr, dünkt mich, verdient die Entdeckung Aufmerksamkeit, dass \textit{ausser jenen ordentlichen Vielecken noch eine Menge anderer, z. B. das Siebzehneck, einer geometrischen Construction fähig ist.} Diese Entdeckung ist eigentlich nur ein Corollarium einer noch nicht ganz vollendeten Theorie von grösserm Umfange, und sie soll, sobald diese ihre Vollendung erhalten hat, dem Publikum vorgelegt werden.

\begin{center}
C. F. \textsc{Gauss}, a. Braunschweig.\\
Stud. der Mathematik zu Göttingen.
\end{center}
\ClosingRule

Es verdient angemerkt zu werden, dass Hr. \textsc{Gauss} jetzt in seinem 18ten Jahre steht, und sich hier in Braunschweig mit eben so glücklichem Erfolge der Philosophie und der classischen Litteratur als der höhern Mathematik gewidmet hat.

\noindent Den 18. April 96
\begin{flushright}E. A. W. \textsc{Zimmermann}, Prof.\end{flushright}
\vfill\begin{flushright}\small 1\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{11}\SourceHead{4}
\begin{center}\small\textbf{BEMERKUNG ZU DER VORSTEHENDEN NOTIZ.}\end{center}
\begingroup\small\par\indent
Diese Ankündigung der Entdeckung der geometrischen Konstruierbarkeit des regelmäßigen Siebzehnecks ist die erste Veröffentlichung von \textsc{Gauss}. \textsc{Sartorius v. Waltershausen} bemerkt\footnote{\textsc{Gauss} zum Gedächtnis, Leipzig 1856, S. 16.}: »Diese Entdeckung, welche er bis zum Ende seines Lebens sehr hoch schätzte, ist es vornehmlich gewesen, welche seinem Leben eine bestimmte Richtung gegebe nhat, denn von jenem Tage an war er fest entschlossen nur der Mathematik sein Leben zu widmen«. Vergl. die erste Eintragung des Tagebuchs vom 30. März 1796. Im ersten Satze des Textes heißt es in der ursprünglichen Veröffentlichung »Viereck« statt »Fünfeck«; vergl. jedoch Werke II, S. 186, Zeile 15 v. u. Im Vorwort zu den \textit{Disqu. Arithm.} (Werke I, S. 6) gedenkt \textsc{Gauss} dieser Anzeige mit den Worten: »Propositum huius operis, ad quod edendum iam annos abhinc quinque publice fidem dederam, . . .«
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{12}\NoSourceHead
\pdfbookmark[1]{Vorrede zu Piazzis Lehrbuch der Astronomie}{orig-piazzi}
\HistoricTitle{VORREDE.}
\HistoricCitation{Lehrbuch der Astronomie von \textsc{Joseph Piazzi}.\\
Aus dem Italienischen übersetzt von \textsc{Johann Heinrich Westphal}.\\
Berlin bei G. Reimer 1822.}

Das Original dieses Werks ist im Jahr 1817 unter dem Titel \textls[100]{Lezioni elementari di astronomia ad usu del real osservatorio di Palermo} in zwei Bänden zu Palermo erschienen, und war zunächst für die astronomischen Vorlesungen bestimmt, welche der Verf. zu halten hatte. Obgleich wir an elementarischen Schriften über Astronomie keinen Mangel haben, und einige darunter in ihrer Art vortrefflich sind, so wird man doch, bei der Verschiedenheit der Vorkenntnisse und Absichten der Leser, das Hinzukommen einer neuen nicht für überflüssig halten, zumal von einem Verfasser, der sich um mehrere Theile der Wissenschaft so hohe Verdienste erworben hat. Ich zweifle daher nicht, dass die Übertragung dieses Werks in unsere Sprache, durch einen Gelehrten, der seine gründlichen Einsichten bereits durch eigne Arbeiten erprobt hat, allen Freunden der Astronomie willkommen sein werde, die entweder durch die Sprache, oder durch die Schwierigkeit, sich italienische Werke zu verschaffen, abgehalten werden das Original zu lesen. Hin und wieder hat der Herr Übersetzer in kleinen Einschaltungen einiges hinzugesetzt, was dem Verfasser bei der Herausgabe des Originals noch nicht bekannt sein konnte, und der letzte Abschnitt, die Berechnung der Cometenbahnen betreffend, rührt von jenem allein her, welcher den Lesern einen Dienst zu erzeigen glaubte, wenn er die \textsc{Olbers}sche Methode an die Stelle der von dem Verfasser gewählten unvollkommenen indirecten setzte.

Möge diese Arbeit dazu beitragen, die mehr als oberflächliche Befreundung mit einer Wissenschaft zu befördern, die so vielfachen Stoff zu einer edeln und kräftigen Geistesnahrung darbietet.

\bigskip\noindent Göttingen, den 20. October 1821.\hfill C. F. \textsc{Gauss}.
\clearpage

\SourceLeaf{13}\NoSourceHead
\pdfbookmark[1]{Eine in Deutschland erfundene Rechenmaschine}{orig-rechenmaschine}
\HistoricTitle{EINE IN DEUTSCHLAND ERFUNDENE RECHEN-\\MASCHINE.}
\HistoricCitation{\textsc{Dinglers} \textit{Polytechnisches Journal} Bd. 52 (1834), S. 237,\\
entnommen der Zeitschrift \textit{Le National}, 27. März 1834.}

Herr \textsc{Schiereck}, Professor der Mathematik zu Frankfurt a. M., hat der französischen Akademie der Wissenschaften eine Dissertation über die Theorie der Zahlen eingeschickt. Dieser Abhandlung ist ein Zeugnis des Herrn \textsc{Gauss}, des berühmten Geometers zu Göttingen, beigelegt, folgenden Inhalts:

Herr \textsc{Schiereck} hat mir ein Modell einer Rechenmaschine gezeigt, welche er zur Ausführung der arithmetischen Operationen erfunden hat. Ich bezeuge mit Vergnügen, dass diese Maschine den beabsichtigten Zweck sehr leicht erreicht, und dass dieses nach den Verbesserungen, welche der Erfinder an ihr zu machen beabsichtigt, noch mehr der Fall sein wird. Diese sinnreiche Erfindung ist umso schätzbarer, weil diese Maschine mit geringen Kosten hergestellt werden kann.

\bigskip\begin{center}\small\textbf{BEMERKUNG.}\end{center}
\begingroup\small\par\indent
Die vorstehende Mitteilung hat R. \textsc{Mehmke} im 48. Bande der Zeitschrift für Mathematik und Physik S. 318 wieder abdrucken lassen. Joseph Friedrich \textsc{Schiereck} aus Posen gebürtig, hatte in Göttingen studiert. Über seine Rechenmaschine hat sich nichts näheres feststellen lassen. Er starb im November 1842. Vergl. H. E. \textsc{Scriba}, Biographisch-literarisches Lexikon der Schriftsteller des Großherzogtums Hessen im 19. Jahrhundert; 2. Abteilung, S. 638 ff.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{14}\NoSourceHead
\pdfbookmark[1]{Vorwort zu Eisensteins Gesammelten Abhandlungen}{orig-eisenstein}
\HistoricTitle{VORWORT.}
\HistoricCitation{Gesammelte Abhandlungen von G. \textsc{Eisenstein}, Berlin 1848. S. 1, 2.}

Die zuerst in den verschiedenen Bänden von \textsc{Crelle}'s Journal für Mathematik erschienenen und hier gesammelten Aufsätze bewegen sich, theils in der Höheren Arithmetik, theils in der Theorie der über Logarithmen und Kreisgrössen hinaus liegenden transcendenten Functionen, theils in der Verknüpfung dieser beiden grossen Gebiete, die zu den schönsten und fruchtbarsten im ganzen Umfange der Mathematik gehören. Die Höhere Arithmetik bietet einen unerschöpflichen Reichthum an interessanten Wahrheiten dar, und zwar an solchen, die nicht vereinzelt, sondern in innigem Zusammenhange stehen und immer neue, ja unerwartete Verknüpfungen erkennen lassen, je weiter die Wissenschaft sich ausbildet. Ein grosser Theil ihrer Lehren gewinnt auch einen neuen Reiz durch die Eigenthümlichkeit, dass gewichtige Lehrsätze in einfach ausgeprägtem Inhalt uns leicht durch Induction zugeführt werden, deren Begründung doch so tief liegt, dass man erst nach vielen vergeblichen Versuchen dazu gelangt, und dann meistens erst auf beschwerlichen künstlichen Wegen, während die einfacheren Methoden lange verborgen bleiben. Auch auf dem Felde der transcendenten Functionen fehlt es nicht an ähnlichen Reizen und ähnlichen Erscheinungen.

Von den eigenthümlichen Schönheiten dieser Gebiete haben Alle sich angezogen gefühlt, die darin beschäftigt gewesen sind: keiner hat es wohl so oft ausgesprochen wie \textsc{Euler}, der namentlich in fast allen seinen zahlreichen, zur Höheren Arithmetik gehörenden Aufsätzen die Erklärung wiederholt, wie viele Freude ihm diese Forschungen machen, und wie sehr er darin eine Erholung und eine Stärkung zu andern der unmittelbaren practischen Anwendung näher liegenden Arbeiten finde. Mit eben so grosser Lebhaftigkeit spricht er seine Überraschung aus, als zu seiner Kenntnis gekommen war,
\par\clearpage\SourceLeaf{15}\SourceHead{8}\noindent
dass seine eigene Auflösung eines die transcendenten Functionen betreffenden Fundamen\-tal-Problems, mit welchem er sich viele Jahre beschäftigt hatte, an Einfachheit weit überboten sei durch eine neue Auflösung desselben Problems von \textsc{Lagrange}. »Penitus obstupui«, (sagt er Acta Acad. Petrop. T. 3.) »quum hoc mihi nunciaretur.«

Die vorliegenden Aufsätze enthalten so viel treffliches und gediegenes, dass durch dieselben dem Verfasser ein ehrenvoller Platz neben seinen Vorgängern gesichert wird, an deren Arbeiten jene sich würdig anschliessen. Ihre Zusammenstellung verpflichtet alle die zum Danke, denen sie dadurch zugänglicher werden.

\bigskip\noindent Göttingen im September 1847.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\ClosingRule
\clearpage

\SourceLeaf{16}\NoSourceHead
\pdfbookmark[0]{Arithmetik}{orig-arithmetik}\hypertarget{orig-arithmetik}{}\zlabel{orig-arithmetik}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries ARITHMETIK.\end{center}
\bigskip
\begin{center}\large NACHTRÄGE ZU DEN BÄNDEN I, II UND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 2
\clearpage
\SourceLeaf{17}

\SourceLeaf{18}\NoSourceHead
\pdfbookmark[1]{Einige asymptotische Gesetze der Zahlentheorie}{orig-asymptotische}
\begin{center}\large NACHLASS.\end{center}
\HistoricTitle{EINIGE ASYMPTOTISCHE GESETZE DER ZAHLENTHEORIE.}
\SourceGroup{I}
\HistoricCitation{[Handschriftliche Eintragung in dem Buche:] \textsc{Johann Carl Schulze}, Neue und erweiterte Sammlung logarithmischer . . . . Tafeln. I, Berlin 1778; [von \textsc{Gauss}' Hand] \textbf{Gauß. 1791.}}

\noindent\small [Auf der Rückseite des letzten Blattes.]\normalsize
\NumberedItem{1}
\par\indent Primzahlen unter \(a\ (=\infty)\)
\[
\frac{a}{la}.
\]
\ClosingRule
\NumberedItem{2}
\par\indent Zahlen aus zwei Factoren
\[
\frac{lla.a}{la},
\]
\noindent (wahrsch.) aus 3 Factoren
\[
\frac{\frac12(lla)^2a}{la},\ .\,.\,.
\]
\noindent et sic in inf.
\ClosingRule
\vfill\begin{flushright}\small 2\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{19}\ArithmeticHead{12}{L}{ARITHMETIK.\quad NACHLASS.}
\NumberedItem{3}
\[
1+\frac12+\frac13+\frac15+\frac17+\frac1{11}+.\,.\,.+\frac1x
=\text{(pro }x\text{ inf.) }llx+V.
\]
\noindent \(V\) esse Const. suspicor ac prope \(1,266\ .\,.\,.\)
\begin{flushright}1796 Mai.\end{flushright}
\ClosingRule
\NumberedItem{4}
\par\indent Zahlen die keine gleichen F[actoren] haben
\[
\frac{a}{1+\frac14+\frac19+.\,.\,.},
\]
\noindent die höchstens 2 gl. F. h.
\[
\frac{a}{1+\frac18+\frac1{27}+.\,.}
\]
\noindent die höchstens 3 gl. F. h.
\[
\frac{a}{1+\frac1{16}+\frac1{81}+.\,.\,.},
\]
\noindent et sic in inf.
\ClosingRule
\NumberedItem{5}
\[
\frac21.\frac32.\frac54.\frac76.\,.\,.\frac{x}{x-1}
=(x\text{ inf})\,a.lx
\]
\noindent \(a\) Constans ac prope \(1,874\).
\ClosingRule
\bigskip\noindent\small [Auf der Rückseite des hinteren Schutzblattes]\normalsize
\NumberedItem{6}
\par\indent Numerus factorum usque ad \(n\)
\[
(lln+1)n.
\]
\clearpage

\SourceLeaf{20}\ArithmeticHead{13}{R}{ASYMPTOTISCHE GESETZE.}
\SourceGroup{II}
\HistoricCitation{[Handschriftliche Eintragungen bei S. 209 des Buches:]\\
J. H. \textsc{Lambert}, Zusätze zu den Logarithmischen und Trigonometrischen Tabellen . . .,\\
Berlin bei Haude \& Spener, 1770; [von \textsc{Gauss}' Hand] \textbf{K. Gauß. 1793.}}
\NumberedItem{1}
\par\indent Numerus omnium ex solis factoribus 2, 3, 5, 7 compositorum numerorum infra \(n\) est
\[
\frac{\frac18(ln)^4}{(l2)(l3)(l4)(l5)}\ \text{praeter propter.}
\]
\ClosingRule
\NumberedItem{2}
\par\indent E \(2\,.\,.\,.\,n\) Infra \(m\)
\[
\frac{ln}{lm}m.
\]

\SourceGroup{III}
\HistoricCitation{[Aus dem Tagebuch.]}
\NumberedItem{1}
\par\indent Factorum Summae in Infinito \(=\frac{\pi\pi}{6}\). Sum[ma] Num[erorum]
\begin{flushright}[1796] 20. Jun. G[ottingae].\end{flushright}
\ClosingRule
\NumberedItem{2}
\par\indent Numerus fractionum inaequalium, quarum denominatores certum limitem non superant, ad numerum fractionum omnium, quarum num[eratores] aut denom[inatores] sint diversi infra eundem limitem, in infinito ut \(6:\pi\pi\)
\begin{flushright}[1796] Sept. 6.\end{flushright}
\ClosingRule
\clearpage
\SourceLeaf{21}\ArithmeticHead{14}{L}{ARITHMETIK.\quad NACHLASS.}
\HistoricCitation{[Aus den »Exercitationes Mathematicae«.]}
\NumberedItem{3}
\[
\text{Lim.}\ \frac{\sum\text{ pr. ad }n\text{ infra }n}{nn}
\]
\noindent (Pr. usque ad \(P+30n\)) sunt
\[
(4-1)(3^2-1)(5^2-1)n=576n
\]
\noindent ideo a
\[
P\ .\,.\,.\ Pn\quad\text{generaliter}\quad
\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.\,.\,.\,nn.
\]
\noindent Si \(P:n=\infty:1\)
\par\noindent adeoque
\[
\text{Limes quaesitus}=\frac12.\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.\,.\,.
=\frac3{\pi\pi}=\frac3{9,8696}=0,3039+
\]

\SourceGroup{IV}
\HistoricCitation{[Aus Scheda Ac, Varia, Nov. 1799, S. 19.]}
\NumberedItem{1}
\par\indent Accipiendo \(\varphi\) ita ut in Disqu. Ar. art. [38], summa seriei
\[
1+\frac{\varphi2}{4}+\frac{\varphi3}{9}+\frac{\varphi4}{16}+.\,.\,.+\frac{\varphi n}{nn}
\]
\noindent exhiberi potest quam proxime per
\[
\frac6{\pi\pi}\log n+\text{Const.}
\]
\[
\text{Const.}=0,71\pm
\]
\noindent Erit autem
\clearpage
\SourceLeaf{22}\ArithmeticHead{15}{R}{ASYMPTOTISCHE GESETZE.}
\[
\begin{aligned}
\frac{\pi\pi}{6}\text{Const.}&=0,5772156\\
&\quad+\tfrac13\log2+\tfrac18\log3+\tfrac1{24}\log5
\end{aligned}
\]
\[
\begin{array}{r@{\;}r@{\;}l}
\text{pr[aeter] pr[opter]}={}&0,5772156&\\
&{}+0,569974&=\frac6{\pi\pi}(\tfrac14\log2+\tfrac19\log3+\tfrac1{16}\log4)\\
\cline{2-2}
&1,1471896&
\end{array}
\]
\noindent unde Const. \(=0,697413\).
\ClosingRule
\NumberedItem{2}
\par\indent Ponendo valorem medium mult[itudinis] gen[erum]
\[
=a\log N+\beta=M,
\]
\noindent erit valor medius pro
\[
\GaussNewcommand{\arraystretch}{1.35}
\begin{array}{r|l}
\multicolumn{1}{c}{N}&\\
8n+0&2M-5a\log2\\
1&M+\tfrac32a\log2\\
2&M+\tfrac12a\log2\\
3&\tfrac12M+\tfrac34a\log2\\
4&M-\tfrac12a\log2\\
5&M+\tfrac32a\log2\\
6&M+\tfrac12a\log2\\
7&\tfrac12M+\tfrac34a\log2\\
3n+0&\tfrac32M-\tfrac98a\log3\\
3n+1&\tfrac34M+\tfrac9{16}a\log3\\
3n+2&\tfrac34M+\tfrac9{16}a\log3\\
5n+0&\tfrac53M-\tfrac{25}{18}a\log5\\
\text{per 5 non div.}&\tfrac56M+\tfrac{25}{72}a\log5
\end{array}
\]
\ClosingRule
\clearpage
\SourceLeaf{23}\ArithmeticHead{16}{L}{ARITHMETIK.\quad NACHLASS.}
\NumberedItem{3}
\[
\GaussNewcommand{\arraystretch}{1.05}
\begin{array}{l|ll|l}
&&\text{med.}&\\
a&&&\\
&a''&\text{arithm.}&a,a'\\
a'&&&\\
&a'''&\text{harm.}&a',a''\\
a''&&&\\
&a^{\mathrm{IV}}&\text{arithm.}&a'',a'''\\
a'''&&&\\
&&\text{etc.}&\\
\text{etc.}&&&
\end{array}
\]
\[
\begin{aligned}
a^\infty&=a+\frac23\frac{a'-a}{a'}+\frac23.\frac{14}{15}\left(\frac{a'-a}{a'}\right)^2.\,.\,.\\
&=a\frac{a'+a}{2a}.\frac{7a'+a}{6a'+2a}.\frac{31a'+a}{30a'+2a}.
\end{aligned}
\]
\ClosingRule
\HistoricCitation{[Aus Scheda Ae, Varia, Julius 1800, S. 39.]}
\NumberedItem{4}
\par\indent Sit pro numero
\[
\begin{aligned}
a^\alpha b^\beta c^\gamma d^\delta\ .\,.\,.&=M,\\
(\alpha+1)(\beta+1)(\gamma+1)\ .\,.\,.&=\varphi M,
\end{aligned}
\]
\noindent erit
\[
\sum\varphi M\ \text{quam proxime}\ M(\log M+0,15443)+?
\]
\clearpage

\SourceLeaf{23b}\ArithmeticHead{16}{L}{ARITHMETIK.\quad NACHLASS.}
\pdfbookmark[2]{Bemerkungen zu den asymptotischen Gesetzen}{orig-asymptotic-remarks}
\begin{center}\small\bfseries BEMERKUNGEN ZU DEN ASYMPTOTISCHEN GESETZEN DER ZAHLENTHEORIE.\end{center}
\begingroup\small\par\indent
Im Vorstehenden sind diejenigen Aufzeichnungen aus dem Nachlaß zusammengestellt, die sich auf »asymptotische Gesetze« und auf sogenannte »mittlere Werte« der Zahlentheorie beziehen. Die unter [III] [1] und [2] wiedergegebenen Aufzeichnungen gehören dem an anderer Stelle dieses Bandes vollständig abgedruckten »\textit{Tagebuch}« an, die unter [III] [3] wiedergegebene Notiz den gleichfalls weiter unten abgedruckten »\textit{Exercitationes mathematicae}« (1796). Sie sollen aber wegen des sachlichen Zusammenhangs hier zusammen mit den übrigen erläutert werden\footnote{Die folgenden Bemerkungen sind mit Benutzung der im IX. Bericht über den Stand der Herausgabe von \textsc{Gauss}' Werken (Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen 1911, S. 26 ff.) enthaltenen Ausführungen von P. \textsc{Bachmann} und E. \textsc{Landau}, sowie einiger schriftlichen Mitteilungen von P. \textsc{Bachmann} abgefaßt worden. Die zu benutzenden Zeichen \(O\) und \(o\) haben die folgende Bedeutung (vergl. etwa \textsc{Landau}, Handbuch der Lehre von der Verteilung der Primzahlen I, Leipzig und Berlin 1909, S. 31 und 61): Es seien \(f(x)\) und \(g(x)\) zwei für alle reellen Werte von \(x\), von einem gewissen an, erklärte reelle Funktionen, \(g(x)\) positiv; dann bedeutet \(f(x)=O(g(x))\), daß es zwei Zahlen \(\xi\) und \(A\) gibt, so daß für \(x\geqq\xi\)
\[
|f(x)|<Ag(x)
\]
ist, und \(f(x)=o(g(x))\), daß
\[
\lim_{x\to\infty}\frac{f(x)}{g(x)}=0.
\]
}.
\clearpage
\SourceLeaf{24}\ArithmeticHead{17}{R}{BEMERKUNGEN.}
Den Beweis des Satzes [I] [1], wonach die Anzahl der unter \(a\) liegenden Primzahlen asymptotisch durch \(\frac{a}{\log a}\) dargestellt wird, haben J. \textsc{Hadamard} (Bulletin de la Soc. Mathém. \textbf{24}, 1896, S. 199) und Ch. J. \textsc{de la Vallée Poussin} (Annales de la Société scientif. de Bruxelles \textbf{20}, 2\textsuperscript{e} partie, 1896, S. 360--361) erbracht. Vergl. auch den Werke II, S. 444 ff. abgedruckten Brief von \textsc{Gauss} an \textsc{Encke}.

Der Beweis von [I] [2] ist in einer Arbeit von E. \textsc{Landau} (Bulletin de la Soc. Mathém. \textbf{28}, 1900, S. 25) enthalten, wo gezeigt wird, daß die Menge aller Zahlen \(\leqq a\), die aus \(k\) Primfaktoren zusammengesetzt sind, asymptotisch gleich
\[
\frac1{(k-1)!}\frac{a(\log\log a)^{k-1}}{\log a}
\]
ist.

Die in [I] [3] enthaltene Behauptung hat F. \textsc{Mertens} (\textsc{Crelles} Journal \textbf{78}, 1874, S. 52) unter der Form
\[
\sum_{p\text{ Primzahl}\leqq x}\frac1p
=\log\log x+C-\sum_{m=2}^{\infty}\sum_p\frac1{mp^m}+O\left(\frac1{lx}\right)
\]
bewiesen, wo \(C\) die \textsc{Euler-Mascheroni}sche Konstante bedeutet. Für die von \textsc{Gauss} mit \(V\) bezeichnete Konstante ergäbe sich hiernach der Wert 1,26149, der von dem von \textsc{Gauss} vermuteten etwas abweicht.

Die Behauptung [I] [4] hat L. \textsc{Gegenbauer} (Denkschriften der K. Akademie d. Wiss. Wien \textbf{49}, 1885, Abt. 1, S. 47) bewiesen.

Der Beweis von [I] [5] ergibt sich aus der bei [3] genannten Abhandlung von \textsc{Mertens} (a. a. O. S. 53).

Der Satz [I] [6] ist wohl ein nicht völlig zutreffender Ausspruch der Formel
\[
\sum_{p\leqq x}\left[\frac{x}{p}\right]=x.\log\log x+(V-1)x+o(x),
\]
die aus den Sätzen [I] [1] und [3] hervorgeht.

In [II] [1] ist \(l4\) und \(l5\) im Nenner wohl ein Schreibfehler für \(l5\) und \(l7\), aber selbst dann wäre die Formel nicht ganz zutreffend, da wie \textsc{Gram} (K. Danske Vid. Selsk. Skr. Ser. 6, Bd. 7, 1890--1894, S. 1) gezeigt hat, der richtige Wert der gemeinten Anzahl asymptotisch gleich
\[
\frac1{24}.\frac{(\log n)^4}{\log2.\log3.\log5.\log7}
\]
ist.

Die Bedeutung von [II] [2] haben wir nicht ermitteln können.

Die Aussage [III] [1] hat \textsc{Dirichlet} (Abhandl. der K. preuß. Akad. d. Wissenschaften 1849, Werke \textbf{2}, 1897, S. 59) bewiesen. Bezeichnet man nämlich mit \textsc{Dirichlet} die Summe der Faktoren von \(n\) mit \(f(n)\), so hat nach \textsc{Gauss}
\par\vfill\noindent X\textsubscript{1}.\hfill 3
\clearpage
\SourceLeaf{25}\ArithmeticHead{18}{L}{ARITHMETIK.\quad NACHLASS.}
\[
\frac{f(1)+f(2)+.\,.\,.+f(n)}{\frac12n(n+1)}
\]
\noindent den asymptotischen Wert \(\frac{\pi^2}{6}\), was offenbar auf die von \textsc{Dirichlet} a. a. O. bewiesene Gleichung
\[
f(1)+f(2)+.\,.\,.+f(n)=\frac{\pi^2}{12}n^2+O(n.\log n)
\]
hinauskommt.

Die Aussagen [III] [2] und [3] finden in der von \textsc{Dirichlet} (a. a. O., S. 60--64) bewiesenen Formel
\[
\varphi(1)+\varphi(2)+.\,.\,.+\varphi(n)=\frac3{\pi^2}n^2+O(n^\delta)
\]
ihren Ausdruck, wo \(\varphi(n)\) die Anzahl der zu \(n\) teilerfremden Zahlen nicht größer als \(n\) und \(\delta\) eine zwischen 1 und 2 gelegene Größe bedeutet. In [III] [3] wird der Fall \(n=30\) betrachtet. Es ist für \(n=30\)
\[
\sum_{m=1}^{30}\varphi(m)=278.
\]
\noindent Nun ist aber
\[
(4-1)(3^2-1)(5^2-1)=576=2.288,
\]
\noindent also \textit{angenähert}
\[
\begin{aligned}
\frac{\displaystyle\sum_{m=1}^{30}\varphi(m)}{30.30}
&=\frac12\frac{(2^2-1)(3^2-1)(5^2-1)}{2^2.3^2.5^2}
=\frac12\left(1-\frac1{2^2}\right)\left(1-\frac1{3^2}\right)\left(1-\frac1{5^2}\right)\\
&=\frac12.\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.
\end{aligned}
\]
\noindent Analog ist dann allgemein \textit{angenähert}
\[
\frac{\displaystyle\sum_{m=1}^n\varphi(m)}{nn}
=\frac12\prod_p\left(1-\frac1{p^2}\right)
=\frac12\prod\frac{p-1.p+1}{pp}.
\]

Aus derselben \textsc{Dirichlet}schen Formel läßt sich auch der in [IV] [1] gegebene asymptotische Ausdruck erschließen.

In [IV] [2] finden wir eine Formel für den Mittelwert der Anzahl der Geschlechter binärer quadratischer Formen der Determinante \(N\), die in den artt. 301--302 der \textit{Disqu. Arithm.} in viel schärferer Fassung auftritt.

Der Beweis von [IV] [4] ergibt sich aus der genannten Abhandlung von \textsc{Dirichlet} (a. a. O. S. 52--57); die von \textsc{Gauss} angegebene Konstante stimmt in allen fünf Dezimalen mit dem richtigen Werte \(2C-1\) überein, wo \(C\) die \textsc{Euler-Mascheroni}sche Konstante bedeutet.

Man vergleiche auch die Artikel 26 und 27 des in der zweiten Abteilung dieses Bandes abgedruckten Aufsatzes von P. \textsc{Bachmann} »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule
\clearpage
\endgroup

\SourceLeaf{26}\NoSourceHead
\pdfbookmark[1]{Zur Entstehungsgeschichte der Disquisitiones Arithmeticae}{orig-entstehung}
\HistoricTitle{[ZUR ENTSTEHUNGSGESCHICHTE DER DISQUI-\\SITIONES ARITHMETICAE.]}
\begin{center}\large \textsc{Gauss} an v. \textsc{Zimmermann}.\end{center}
\begin{flushleft}\hspace*{.18\linewidth}Hochwohlgeborner Herr\\
\hspace*{.18\linewidth}Verehrenswürdigster Herr Hofrath.\end{flushleft}

Jeder neue Beweis wie sehr Ew. Hochwohlgeb. jede Gelegenheit ergreifen mir nützlich zu sein vermehrt meine Bewunderung und Verehrung Ihrer Güte und bestärkt mich in dem Bestreben mich ihrer würdig zu machen welches ich so viele Ursache habe meine heiligste Pflicht sein zu lassen.

Ich fühle es ganz wie schmeichelhaft mir die Ehre ist wozu Ew. Hochwohlg. mir Hoffnung machen. Gott gebe dem edeln Fürsten ein langes Leben und was können sich nicht die Wissenschaften von ihm versprechen, da er schon eine nur wenige interessirende Arbeit seiner Begünstigung nicht unwerth hält; wie sehr wünschte ich eine gemeinnützigere oder glänzendere geben zu können.

Ich lege hier, Ew. Hochwohlg. Verlangen gemäss einen etwas ausführlichen Plan derselben bei; Sie werden daraus sehen dass der Hauptzweck bloss sein kann den Verstand zu üben und neues Licht über Gegenstände zu verbreiten, die die grössten Geometer unsrer Zeit ihrer eifrigsten Untersuchungen gewürdigt haben. Mir scheint \textsc{Eulers} Ausspruch nicht Unrecht zu haben »Semper cuiusquam problematis, quod a summis ingeniis frustra est tentatum, solutio maximi est momenti«. Und eben dieser grosse Mann hat an mehrern Orten geurtheilt dass Untersuchungen dieser Art zur Übung des Scharfsinns noch dienlicher sind als selbst die Geometrie.
\vfill\begin{flushright}\small 3\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{27}\ArithmeticHead{20}{L}{ARITHMETIK.\quad NACHLASS.}\par\indent Nach meinem Überschlage wird die ganze Schrift gegen 400 Artikel ausmachen wovon im Durchschnitt ungefähr zwei eine gedruckte Quartseite füllen mögte. Daher ich das Ganze etwa auf ein Alphabet schätze; im Octav vielleicht etwas weniger. Dass ich diesen Entwurf nicht zu gross gemacht habe, sondern vielmehr manches dem Leser zu entwickeln zu überlassen genöthigt bin, werden Sie daraus schliessen können, dass ich nothwendig das Wesentliche der Untersuchungen meiner Vorgänger habe mitnehmen müssen, und die von \textsc{Euler} zusammen ungefehr 50, die von \textsc{La Grange} etwa 30 und eine einzige Abhandlung von \textsc{Le Gendre} 12 Bogen beträgt. Ich würde eine Unmöglichkeit unternehmen wenn hierunter nicht manche Wiederholungen wären und durch meine Methoden die weitläuftigsten Rechnungen sehr zusammengezogen würden. Eigentliche Kupfer kann ich entbehren; nur habe ich einen grossen Vorrath von mancherlei Tabellen die ich in müssigen Stunden noch weiter ausdehne und die vielleicht zum Theil sehr nützlich sein können in diesem Felde noch neue Erfindungen zu machen. Von verschiedenen derselben muss ich wenigstens Proben geben. So ist eine Tafel gewiss das bequemste Mittel die Factoren der Zahlen zu bestimmen. Ich füge davon eine kleine Probe bei. Die Punkte bedeuten nichts anders als dass die oben stehende Zahl ein quadratischer Rest der auf der linken Seite stehenden Zahl sei; die Abwesenheit der Punkte das Gegentheil. Ihr Gebrauch würde am bequemsten sein wenn man die einzelnen Streifen A, B, C, D etc. ausschnitte und auf dünne Pappe oder Blech zöge. Es werden dann nach den Umständen gewisse Stäbe zusammengelegt und man sieht gewöhnlich mit der grössten Schnelligkeit welche Zahlen \textls[120]{nicht} Factoren sind. Bei der Schrift selbst wird indessen nur eine kleine Probe der Tafel hinreichen; diess ist nemlich nur Eine einzelne Anwendung der Tafel. Statt der Punkte kann auch jedes andre Zeichen dienen. — — Ich muss noch hinzusetzen dass wenn ich in Absicht des Titels gar nicht genirt bin, ich die Schrift schlechthin Disquisitiones Arithmeticae nennen würde, da ihr Inhalt schwerlich sich genauer würde characterisiren lassen.

Der Hr. Hofrath \textsc{Kästner} hat mir versprochen mir die Bekanntschaft des Hn. P. \textsc{Hindenburg} zu verschaffen; ich habe ihm einen Aufsatz zur Ansicht vorgelegt, und ich denke denselben wenn er mir sein Urtheil darüber wird gesagt haben an \textsc{Hindenburg} zu schicken.
\clearpage
\SourceLeaf{28}\ArithmeticHead{21}{R}{GAUSS AN V. ZIMMERMANN.}\par\indent Es ist mir ein sehr angenehmes Geschäft Ew. Hochwohlgeb. von meinem jungen Schweizer Nachricht zu geben. Er ist aus Thun im Canton Bern und hat sich schon in Bern unter \textsc{Tralles} Anleitung gute Mathematische Kenntnisse erworben, die er hier seit einem halben Jahre mit dem besten Erfolg erweitert. Er wird hier bis Michaelis bleiben und dann nach Paris gehen, ehe er Deutschland verlässt denkt er noch mehrere Örter davon zu besuchen, und er wird es nicht versäumen auch Braunschweig zu sehen. Sein Name ist \textsc{Beckh}.

Ich bin glücklich mich mit der innigsten Verehrung und Dankbarkeit nennen zu können
\begin{flushright}
Hochwohlgeborner Herr Hofrath\\[.4em]
Ew. Hochwohlgeborn\\[.4em]
ergebensten Diener
\end{flushright}
\noindent Göttingen den 12\textsuperscript{ten} Merz 1797.\hfill\textsc{Gauss}.

\bigskip\begin{center}\small\bfseries BEMERKUNG.\end{center}
\begingroup\small\par\indent
Der hier mit der ursprünglichen Rechtschreibung abgedruckte Brief befindet sich gegenwärtig im Besitz der Königlichen Bibliothek zu Berlin. Die Aufschrift lautet
\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{Se. Hochwohlgeborn}\\
&dem Herrn Hofrath\\
&\quad v. \textsc{Zimmermann}\\
durch Einschluss.&\qquad Braunschweig
\end{tabular}
\end{center}
\noindent Zwei spätere Briefe von \textsc{Gauss} an v. \textsc{Zimmermann} vom 22. November und vom 24. Dezember 1797, die sich ebenfalls auf die \textit{Disqu. Arithm.} beziehen, sind im Auszug veröffentlicht in der Schrift von L. \textsc{Hänselmann}, \textit{Karl Friedrich Gauss. Zwölf Kapitel aus seinem Leben}, Leipzig 1878, S. 34--37. Vergl. den Artikel 2 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.

Den S. 19, Zeile 4, 3 v. u. angeführten Ausspruch \textsc{Eulers} hat \textsc{Gauss} auf das vordere Schutzblatt seines Exemplars von \textsc{Lamberts} \textit{Zusätzen} eingetragen, mit der Quellenangabe: \textsc{Euler}, Comm. N. Petr. XI, p. 153; er findet sich in der Tat in der Abhandlung: \textit{De motu corporis ad duo centra virium fixa attracti}, Novi comm. Acad. Petrop. \textbf{11} (1765) 1767, S. 152--184, auf S. 153. Das S. 19, Z. 2 v. u. erwähnte Urteil \textsc{Eulers} lautet: »Quare cum vulgo ad ratiocinii facultatem comparandam demonstrationes geometricae commendari soleant, quippe quae regularum ratiocinandi usum maxime contineant, nescio an non ad hunc scopum demonstrationes arithmeticae multo magis sint accommodatae: in his enim multo maiori cura est cavendum, ne a praescriptis Logicorum regulis aberremus, quoniam plerumque nimis est difficile, in errorem non prolabi« und steht in der Abhandlung: \textit{Specimen de usu observationum in mathesi pura}, Novi comment. Acad. Petrop. \textbf{6} (1756/7), 1761, S. 185--230, auf S. 187. Die S. 20, Zeile 18 erwähnte »kleine Probe« der zur Bestimmung der Faktoren von Zahlen dienenden Tafel findet sich in den \textit{Disqu. Arithm.}, Werke I, S. 469, die Anleitung zu ihrem Gebrauch ebenda, S. 404, 405.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{029}\NoSourceHead
\pdfbookmark[0]{Zur Theorie der Potenzreste}{orig-potenzreste}\hypertarget{orig-potenzreste}{}\zlabel{orig-potenzreste}
\HistoricTitle{[ZUR THEORIE DER POTENZRESTE.]}
\bigskip
\HistoricTitle{[QUADRATISCHE RESTE.]}
\SourceGroup{I}
\HistoricTitle{[ÜBER EINIGE SUMMEN.]}
\NumberedItem{1}
\HistoricCitation{[Aus Scheda Ae, Julius 1800, S. 28.]}
\begin{center}\textit{Theorema demonstrandum.}\end{center}
\[
\begin{array}{rl}
n&\text{numerus impar}\\
r&\text{radix aequationis }x^n-1=0
\end{array}
\]
\[
\left.\begin{array}{c}R\\N\end{array}\right\}
\text{indefinite }
\left\{\begin{array}{l}\text{residuum}\\\text{non residuum}\end{array}\right\}
\begin{array}{l}\text{ipsius }n,\ <n,\\\text{ad }n\text{ primum.}\end{array}
\]
\noindent Productum ex
\[
(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\ldots(r^{n-2}-r^{n-2})
\]
\noindent evolvi in
\[
\Sigma r^R-\Sigma r^N.
\]
\noindent Demonstratum iam est illud productum evolvi vel in $\Sigma r^R-\Sigma r^N$ vel in $\Sigma r^N-\Sigma r^R$.
\ClosingRule
\clearpage

\SourceLeaf{030}\ArithmeticHead{23}{R}{ÜBER EINIGE SUMMEN.}
\NumberedItem{2}
\HistoricCitation{[Aus Scheda Ae, Julius 1800, S. 31.]}
\begin{center}\textit{Theorema novissimum pulcherrimum.}\end{center}
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{Summae}&\begin{gathered}
\sin\frac0nP+\sin\frac1nP+\sin\frac4nP+\sin\frac9nP+\ldots+\sin\frac{(n-1)^2}{n}P\\[1ex]
\cos\frac0nP+\cos\frac1nP+\cos\frac4nP+\cos\frac9nP+\ldots+\cos\frac{(n-1)^2}{n}P
\end{gathered}
\end{array}
\]
\begingroup
\GaussNewcommand{\SumCell}[1]{\makebox[1.5em]{$#1$}}
\ifdefined\SumBraceBox\else\newsavebox{\SumBraceBox}\fi
\sbox{\SumBraceBox}{$\left\{\vphantom{\begin{array}{c}\surd n\\\surd n\end{array}}\right.$}
\[
\begin{array}{r@{}l}
\text{fit}={}&\usebox{\SumBraceBox}\begin{array}{c|c|c|c|}
\SumCell{\surd n}&\SumCell{0}&\SumCell{0}&\SumCell{\surd n}\\
\SumCell{\surd n}&\SumCell{\surd n}&\SumCell{0}&\SumCell{0}
\end{array}\\[-.5ex]
\text{pro }n\equiv{}&\hspace{\wd\SumBraceBox}\underbrace{\begin{array}{|c|c|c|c|}\hline
\SumCell{0}&\SumCell{1}&\SumCell{2}&\SumCell{3}
\end{array}}_{\text{mod. }4}
\end{array}
\]
\endgroup
\ClosingRule
\NumberedItem{3}
\HistoricCitation{[Aus Scheda Ae, Julius 1800, S. 32.]}
\noindent Erstens $n\equiv1\ (\mathrm{mod.}\ 8)$
\[
\Sigma\cos\frac{RP}{n}-\Sigma\cos\frac{NP}{n}=+\surd n.
\]
\noindent Zweitens $n\equiv5\ (\mathrm{mod.}\ 8)$
\[
\Sigma\cos\frac{RP}{n}-\Sigma\cos\frac{NP}{n}=+\surd n.
\]
\noindent Drittens $n\equiv3\ (\mathrm{mod.}\ 8)$
\[
\Sigma\sin\frac{RP}{n}-\Sigma\sin\frac{NP}{n}=+\surd n.
\]
\noindent Viertens $n\equiv7\ (\mathrm{mod.}\ 8)$
\[
\Sigma\sin\frac{RP}{n}-\Sigma\sin\frac{NP}{n}=+\surd n.
\]
\ClosingRule
\clearpage

\SourceLeaf{031}\ArithmeticHead{24}{L}{ARITHMETIK.\quad NACHLASS.}
\NumberedItem{4}
\begin{center}\textsc{Gauss an Olbers.}\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 267 ff.]}
\begin{flushright}Braunschweig, 1805 September 3.\end{flushright}
\par\indent Ich hoffe, dass nur Ihre überhäuften Arbeiten, nicht aber Krankheit, oder sonst etwas Unangenehmes, Schuld sind, dass ich so lange mit keinem Briefe von Ihnen erfreut worden bin. Meine Beschäftigungen waren auch seit einiger Zeit nicht von der Art, dass sie für den Geometer, noch weniger die Ergebnisse, dass sie für den theilnehmenden Freund sonderlich Stoff zu Mittheilungen dargeboten hätten. Ich bin durch verschiedene Umstände — theils durch einige Briefe von \textsc{Le Blanc} in Paris, der meine \textit{Disqu. Arith.} mit wahrer Leidenschaft studirt, sich ganz mit ihnen vertraut gemacht und mir manche recht artige Kommunikationen darüber gemacht hat, theils durch die Anwesenheit eines Freundes, der jenes Werk jetzt gleichfalls studirt und sich öfters bei mir Raths erholt — theils auch durch eine Art von Überdruss oder wenigstens Ermüdung an dem todten mechanischen Kalkül verleitet worden, in diesem einmal eine Pause zu machen und meine geliebten arithmetischen Untersuchungen wieder vorzunehmen. Sie erinnern sich vielleicht noch von unsern Gesprächen in Bremen her, namentlich an dem schönen Nachmittage, den wir auf der Vahr zubrachten, dass ich schon seit längerer Zeit eine sehr beträchtliche Sammlung von Untersuchungen nicht sowohl im Pult, als in petto habe, die hinreichenden Stoff zu einem zweiten Bande der \textit{Disqu. Arith.} geben, und die, wenigstens meinem Urtheile nach, ebenso merkwürdig sind, als die im ersten enthaltenen. Sie erinnern sich aber auch vielleicht zu gleicher Zeit meiner Klagen über einen Satz, der theils schon an sich sehr interessant ist, theils einem sehr beträchtlichen Theile jener Untersuchungen als Grundlage oder als Schlussstein dient, den ich damals schon über 2 Jahr kannte, und der alle meine Bemühungen, einen genügenden Beweis zu finden, vereitelt hatte. Dieser Satz ist schon in meinen \textit{Disq.} pg. 636\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{Werke I, S. 442, 443.]}\textsuperscript{]}\endgroup\ oder vielmehr
\clearpage
\SourceLeaf{032}\ArithmeticHead{25}{R}{GAUSS AN OLBERS.}
\noindent nur ein specieller Fall davon, nämlich der, wo $n$ eine Primzahl ist, auf den sich übrigens hier die übrigen würden zurückführen lassen. Was da von »Quaecunque igitur radix etc.« bis »valde sunt memorabilia« steht, ist streng dort bewiesen, aber was folgt, nämlich die Bestimmung des Wurzelzeichens, ist es gerade, was mich immer gequält hat. Dieser Mangel hat mir alles Übrige, was ich fand, verleidet; und seit 4 Jahren wird selten eine Woche hingegangen sein, wo ich nicht einen oder den andern vergeblichen Versuch, diesen Knoten zu lösen, gemacht hätte — besonders lebhaft nun auch wieder in der letzten Zeit. Aber alles Brüten, alles Suchen ist umsonst gewesen, traurig habe ich jedesmal die Feder wieder niederlegen müssen. Endlich vor ein paar Tagen ist's gelungen — aber nicht meinem mühsamen Suchen, sondern bloss durch die Gnade Gottes möchte ich sagen. Wie der Blitz einschlägt, hat sich das Räthsel gelöst; ich selbst wäre nicht im Stande, den leitenden Faden zwischen dem, was ich vorher wusste, dem, womit ich die letzten Versuche gemacht hatte, — und dem, wodurch es gelang, nachzuweisen. Sonderbar genug erscheint die Lösung des Räthsels jetzt leichter als manches andere, was mich wohl nicht so viele Tage aufgehalten hat als dieses Jahre, und gewiss wird niemand, wenn ich diese Materie einst vortrage, von der langen Klemme, worin es mich gesetzt hat, eine Ahnung bekommen.
\par\medskip\noindent\makebox[\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\bigskip
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Die vorstehenden Aufzeichnungen [1]—[3] gehören insofern in die Lehre von den quadratischen Resten als sie die ersten Vorstudien zu den Untersuchungen darstellen, die \textsc{Gauss} 1808 in der Abhandlung \textit{Summatio quarundam serierum singularium} (Werke II, S. 9 ff.) veröffentlicht hat. Für das Geschichtliche vergleiche man neben dem Briefe [4] noch die Tagebuchaufzeichnungen Nr. 118 vom Mai 1801 und Nr. 123 vom 30. August 1805 sowie den Artikel 18 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage
\endgroup

\SourceLeaf{033}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[BESTIMMUNG DES DEZIDENTEN IN DER LEHRE VON DEN QUADRATISCHEN RESTEN.]}
\HistoricCitation{[Aus Handbuch 18, Bd. Mathematische Brouillons, October 1805, S. 164.]}
\begingroup
\GaussNewcommand{\Decident}[2]{\left(\frac{\underline{#1}}{#2}\right)}
\par\indent Designemus per $\Decident{k}{p}$ multitudinem productorum ex his
\[
k,\ 2k,\ 3k,\ \ldots,\ \tfrac12(p-1)k,
\]
\noindent quorum residua minima positiva secundum modulum $p$ cadunt infra $\tfrac12p$; porro per $[x]$ numerum integrum quantitate $x$ proxime minorem. Habebis
\begin{align*}
1)\qquad \Decident{k}{p}&=\left[\frac{2k}{p}\right]+\left[\frac{4k}{p}\right]+\left[\frac{6k}{p}\right]+\ldots+\left[\frac{(p-1)k}{p}\right]\\
&\quad-2\left[\frac{k}{p}\right]-2\left[\frac{2k}{p}\right]-2\left[\frac{3k}{p}\right]-\ldots-2\left[\frac{\tfrac12(p-1)k}{p}\right],\\[1ex]
2)\qquad [x]+[-x]&=-1,\\[1ex]
3)\qquad \Decident{k}{p}+\Decident{-k}{p}&=\tfrac12(p-1),\\[1ex]
4)\qquad \Decident{k}{p}&=\tfrac14(p\mp1)(k-1)-3\left[\frac{k}{p}\right]-\left[\frac{2k}{p}\right]-3\left[\frac{3k}{p}\right]-\ldots\\
&=\tfrac14(p\mp1)(k-1)\\
&\quad-2\left\{\left[\frac{k}{p}\right]+\left[\frac{3k}{p}\right]+\left[\frac{5k}{p}\right]+\ldots+\left[\frac{\tfrac12(p-3)k}{p}\right]\right\}\\
&\quad-\left\{\left[\frac{k}{p}\right]+\left[\frac{2k}{p}\right]+\left[\frac{3k}{p}\right]+\ldots+\left[\frac{\tfrac12(p-1)k}{p}\right]\right\}.
\end{align*}
\clearpage
\SourceLeaf{034}\ArithmeticHead{27}{R}{BESTIMMUNG DES DEZIDENTEN.}
\[
\begin{aligned}
\relax[x]+[2x]+[3x]+\ldots+[nx]&=0\left[\frac1x\right]\\
&\quad+1\left\{\left[\frac2x\right]-\left[\frac1x\right]\right\}\\
&\quad+2\left\{\left[\frac3x\right]-\left[\frac2x\right]\right\}\\
&\qquad\vdots\\
[nx]=h\qquad&\quad+h\left\{n-\left[\frac hx\right]\right\}
\end{aligned}
\]
\[
\left.\begin{aligned}
\relax[x]+[2x]+[3x]+\ldots+\overset{h}{[nx]}&\\
{}+\left[\frac1x\right]+\left[\frac2x\right]+\left[\frac3x\right]+\ldots+\left[\frac hx\right]&
\end{aligned}\right\}=nh.
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\small
\par\indent Die vorstehende Aufzeichnung bildet eine Vorarbeit zu dem dritten Beweise des Reziprozitätsgesetzes (Comm. Gott. 16, 1808, Werke II, S. 1 ff.). Die hier bewiesene Formel bildet dort das \textit{Theorema} des art. 5 (Werke II, S. 7). Da sich auf folgenden Seiten des Handbuchs die Vorausberechnung der Örter von Juno und Ceres auf das Jahr 1808 findet, so wird diese Aufzeichnung wohl auf 1806—1807 anzusetzen sein. Vergl. den Artikel 20 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule
\vfill\hfill 4*\par
\clearpage\endgroup

\SourceLeaf{035}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{FÜNFTER BEWEIS DES FUNDAMENTALSATZES BEI DEN QUADRATISCHEN RESTEN.}
\HistoricCitation{[Aus Handbuch 21, Bg. Aufsätze, Notizen und Rechnungen zur Mathematik und Astronomie gehörig. Angefangen September 1813, S. 4—5.]}
\par\indent I) Es sei $p$ eine (ungerade) Primzahl, $a$ eine Radix primitiva für den Modulus $p$, $x$ eine unbestimmt bleibende Grösse. Wir bezeichnen durch $fx$ die Function
\[
[1+]x+x^a+x^{aa}+x^{a^3}+x^{a^4}+x^{a^5}+\text{etc.}+x^{a^{p-2}}.
\]
\noindent Man sieht leicht, dass
\[
fx-([1+]x+xx+x^3+\text{etc.}+x^{p-1})
\]
\noindent durch $1-x^p$ theilbar seyn müsse, da die Zahlen $1,a,aa,a^3\ldots,a^{p-2}$ den Zahlen $1,\allowbreak2,\allowbreak3,\allowbreak4,\allowbreak\ldots,\allowbreak p-1$ nach dem Modulus $p$ congruent sind (ohne Rücksicht auf die Ordnung). Es ist also $fx$ durch
\[
1+x+xx+\text{etc.}+x^{p-1}=\tfrac{1-x^p}{1-x}
\]
\noindent theilbar. Es wird also auch allgemein, wenn $n$ irgend eine ganze Zahl bedeutet, $f(x^n)$ durch $\frac{1-x^{np}}{1-x^n}$ theilbar seyn. Nun ist aber leicht zu beweisen, dass
\[
\tfrac{1-x^{np}}{1-x^n}\text{ durch }\tfrac{1-x^p}{1-x}
\]
\noindent theilbar sei, wenn $n$ durch $p$ nicht theilbar ist, in diesem Fall wird also $f(x^n)$ auch durch $\frac{1-x^p}{1-x}$ theilbar seyn. Hingegen sieht man leicht, dass wenn $n$
\clearpage
\SourceLeaf{036}\ArithmeticHead{29}{R}{FÜNFTER BEWEIS DES FUNDAMENTALSATZES.}
\noindent durch $p$ theilbar ist, $f(x^n)-p$ durch $1-x^p$ also auch durch $\frac{1-x^p}{1-x}$ theilbar seyn w[ird].

II) Man bezeichne ferner
\[
x-x^a+x^{aa}-x^{a^3}+\text{etc.}-x^{a^{p-2}}
\]
\noindent durch $\xi$. Alsdann ist
\[
+x\xi-(x^2-x^{a+1}+x^{aa+1}-x^{a^3+1}+\text{etc.}-x^{a^{p-2}+1})=0
\]
\noindent und die Grössen
\begingroup\small
\[
\begin{aligned}
-x^a\xi&-(x^{2a}-x^{aa+a}+x^{a^3+a}-x^{a^4+a}+\text{etc.}-x^{a^{p-1}+a}),\\
+x^{aa}\xi&-(x^{2aa}-x^{a^3+aa}+x^{a^4+aa}-x^{a^5+aa}+\text{etc.}-x^{a^p+aa}),\\
-x^{a^3}\xi&-(x^{2a^3}-x^{a^4+a^3}+x^{a^5+a^3}-x^{a^6+a^3}+\text{etc.}-x^{a^{p+1}+a^3}),\\
+x^{a^4}\xi&-(x^{2a^4}-x^{a^5+a^4}+x^{a^6+a^4}-x^{a^7+a^4}+\text{etc.}-x^{a^{p+2}+a^4})
\end{aligned}
\]
\begin{center}u. s. w. bis zu\end{center}
\[
-x^{a^{p-2}}\xi-(x^{2a^{p-2}}-x^{a^{p-1}+a^{p-2}}+x^{a^p+a^{p-2}}-x^{a^{p+1}+a^{p-2}}+\text{etc.}-x^{a^{2p-4}+a^{p-2}})
\]
\endgroup
\noindent jede einzeln durch $1-x^p$ theilbar. Addirt man alles, so ist folglich klar, dass
\[
\xi\xi-f(x^2)+f(x^{a+1})-f(x^{aa+1})+f(x^{a^3+1})-\text{etc.}+f(x^{a^{p-2}+1})
\]
\noindent durch $1-x^p$ theilbar seyn werde, also auch durch $\frac{1-x^p}{1-x}$. Nun ist aber bekanntlich unter den Zahlen
\[
2,\ a+1,\ aa+1,\ a^3+1\text{ etc. bis }a^{p-2}+1
\]
\noindent nur eine einzige nemlich $a^{\frac12(p-1)}+1$ durch $p$ theilbar: dem vorhergehenden Theorem zufolge wird also
\[
\xi\xi\mp f(x^{a^{\frac12(p-1)}+1})
\]
\noindent und folglich $\xi\xi\mp p$ durch $\frac{1-x^p}{1-x}$ theilbar seyn, wo das obere oder untere Zeichen gilt, je nachdem $\tfrac12(p-1)$ gerade oder ungerade, d. i. je nachdem $p$ von der Form $4m+1$ oder $4m-1$ ist.
\clearpage

\SourceLeaf{037}\ArithmeticHead{30}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent III) Es sei nun $q$ irgend eine ungerade (positive) Zahl also $\tfrac12(q-1)$ eine ganze Zahl. Es wird folglich
\[
(\xi\xi)^{\frac12(q-1)}-(\pm p)^{\frac12(q-1)}
\]
\noindent durch $\xi\xi-(\pm p)$, also auch durch $\frac{1-x^p}{1-x}$ theilbar seyn; jene erstere Grösse kann man auch so schreiben:
\[
\xi^{q-1}\mp p^{\frac12(q-1)},
\]
\noindent wo das obere Zeichen gelten wird, wenn von dem Zahlen $p,q$ wenigstens eine von der Form $4m+1$ ist, das untere hingegen, wenn beide von der Form $4m+3$ sind.

IV) Nehmen wir jetzt noch an, dass auch $q$ eine von $p$ verschiedene Primzahl ist, so folgt aus dem Theorem, welches in den \textit{Disqu. Ar.} p. 46\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{Werke I, S. 42.]}\textsuperscript{]}\endgroup\ steht, dass
\[
\xi^q-(x^q-x^{aq}+x^{aaq}-x^{a^3q}+x^{a^4q}-\text{etc.}-x^{a^{p-2}q})
\]
\noindent durch $q$ theilbar sein werde, oder von der Form $q\mathbf X$, so dass $\mathbf X$ eine Function mit lauter ganzen Coefficienten bedeutet. Nun ist $q$ nach dem Modulus $p$ einer Potenz von $a$ congruent, es sei $q\equiv a^\mu$. Es ist also
\begingroup\small
\[
\begin{aligned}
&x^q-x^{aq}+x^{aaq}-\text{etc.}-x^{a^{p-2}q}\\
&\qquad-(x^{a^u}-x^{a^{u+1}}+x^{a^{\mu+2}}-x^{a^{\mu+3}}+\text{etc.}-x^{a^{p+\mu-2}})
\end{aligned}
\]
\endgroup
\noindent durch $1-x^p$ theilbar; durch dieselbe Grösse wird aber auch
\[
x^{a^u}-x^{a^{\mu+1}}+x^{a^{\mu+2}}-x^{a^{\mu+3}}+\text{etc.}-x^{a^{p+\mu-2}}\mp\xi
\]
\noindent theilbar seyn, wo das obere oder untere Zeichen gilt, je nachdem $\mu$ gerade oder ungerade, d. i. je nachdem $q$ ein quadratischer Rest oder Nichtrest von $p$ ist. Um durch die doppelten Zeichen keine Verwirrung zu veranlassen, wollen wir annehmen, dass der Buchstab $\varepsilon$ im erstern Falle die Grösse $+1$, im zweiten die Grösse $-1$ bedeutet; es wird folglich
\[
x^q-x^{aq}+x^{aaq}-x^{a^3q}+\text{etc.}-x^{a^{p-2}q}-\varepsilon\xi
\]
\clearpage

\SourceLeaf{038}\ArithmeticHead{31}{R}{FÜNFTER BEWEIS DES FUNDAMENTALSATZES.}
\noindent oder
\[
\xi^q-q\mathbf X-\varepsilon\xi
\]
\noindent durch $1-x^p$, folglich da nach III) $\xi^q\mp\xi p^{\frac12(q-1)}$ durch $\frac{1-x^p}{1-x}$ theilbar ist, auch
\[
\mp\xi p^{\frac12(q-1)}+q\mathbf X+\varepsilon\xi
\]
\noindent oder
\[
q\mathbf X+(\varepsilon\mp p^{\frac12(q-1)})\xi
\]
\noindent durch $\frac{1-x^p}{1-x}$ theilbar seyn. Durch dieselbe Function ist also auch
\[
q\xi\mathbf X+(\varepsilon-(\pm p)^{\frac12q-1})\xi\xi
\]
\noindent und folglich auch
\[
q\xi\mathbf X\pm p[\varepsilon-(\pm p)^{\frac12q-1}]
\]
\noindent theilbar, wo die obern Zeichen sich auf die Form $4m+1$, die untern auf die Form $4m-1$ von $p$ beziehen. Nehmen wir nun an, dass $\xi\mathbf X$ mit $\frac{1-x^p}{1-x}$ auf gewöhnliche Art dividirt den Rest
\[
ax^{p-2}+bx^{p-3}+cx^{p-4}+\text{etc.}+l=R
\]
\noindent gebe, so wird offenbar auch
\[
qR\pm p(\varepsilon-(\pm p)^{\frac12q-1})
\]
\noindent durch $\frac{x^p-1}{x-1}$ theilbar seyn, welches nicht anders möglich ist, als wenn jene Grösse identisch $=0$ wird. Wir haben also
\[
lq\pm p\,(\varepsilon-(\pm p)^{\frac12(q-1)})=0,
\]
\noindent folglich ist
\[
p(\varepsilon-(\pm p)^{\frac12q-1})
\]
\noindent durch $q$ theilbar, mithin auch $\varepsilon-(\pm p)^{\frac12q-1}$, welche Grösse auch durch $\varepsilon\mp p^{\frac12(q-1)}$ dargestellt werden kann, wenn das obere Zeichen genommen wird in den Falle, da wenigstens eine der Grössen $p,q$ von der Form $4m+1$ ist, das untere hingegen, wenn beide die Form $4m+3$ haben. Hieraus leiten wir also die Schlussfolge ab:
\clearpage

\SourceLeaf{039}\ArithmeticHead{32}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent Ist $q$ ein quadratischer Rest von $p$, so wird, nach der eben ausgesprochenen Bestimmung der Zeichen,
\[
p^{\frac12(q-1)}\equiv\pm1\ (\mathrm{mod.}\ q),
\]
\noindent also auch $p$ quadratischer Rest von $q$, dafern wenigstens eine der Primzahlen $p,q$ von der Form $4m+1$ ist, und Nichtrest von $q$, wenn beide die Form $4m+3$ haben.

Ist hingegen $q$ ein quadratischer Nichtrest von $p$, also $\varepsilon=-1$, so wird
\[
p^{\frac12(q-1)}\equiv\mp1\ (\mathrm{mod.}\ q),
\]
\noindent folglich auch $p$ Nichtrest von $q$ im erstern Falle und Rest im andern.

Dieses ist eben das Fundamentaltheorem selbst.
\ClosingRule
\bigskip
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Die vorstehende Abhandlung, die aus dem September des Jahres 1813 stammt, ist eine von dem lateinischen Texte der \textit{Demonstratio sexta} (1818, Werke II, S. 55 ff.) nur wenig abweichende deutsche Darstellung dieses Beweises des Reziprozitätssatzes; die Zählung der Beweise ist hier umgekehrt, wie in der veröffentlichten Abhandlung. Vergl. den Artikel 20 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage
\endgroup

\SourceLeaf{040}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{DRITTER BEWEIS DES FUNDAMENTALSATZES BEI DEN QUADRATISCHEN RESTEN IN EINER NEUEN EINKLEIDUNG.}
\HistoricCitation{[Aus Handbuch 21, Bg, S. 6—8.]}
\par\indent 1. Es seyn $m,M$ zwei positive ungerade [theilerfremde] Zahlen und $mM=\mu$. Wir bezeichnen
\begingroup\small
\[
\begin{array}{r@{\ }l@{\ }r@{\ }l@{\quad}l}
\text{durch }f&\text{den Inbegriff der}&\tfrac12(m-1)&\text{Zahlen}&1,2,3,\ldots,\tfrac12(m-1),\\
f'&&\tfrac12(m-1)&&\tfrac12(m+1),\tfrac12(m+3),\ldots,m-1,\\
F&&\tfrac12(M-1)&&1,2,3,\ldots,\tfrac12(M-1),\\
F'&&\tfrac12(M-1)&&\tfrac12(M+1),\tfrac12(M+3),\ldots,M-1,\\
\varphi&&\tfrac12(\mu-1)&&1,2,3,\ldots,\tfrac12(\mu-1),\\
\varphi'&&\tfrac12(\mu-1)&&\tfrac12(\mu+1),\tfrac12(\mu+3),\ldots,\mu-1.
\end{array}
\]
\endgroup
\noindent Die Zahlen $f',F',\varphi'$ sind folglich identisch mit $m-f,\ M-F,\ \mu-\varphi$.

2. Wir bezeichnen ferner durch $A,B,C,D$ die Inbegriffe der kleinsten positiven Reste, welche nach dem Modulus $\mu$ resp. alle Zahlen
\[
fM+Fm,\ fM+F'm,\ f'M+Fm,\ f'M+F'm
\]
\noindent geben. Die Anzahl der Zahlen in einem jedem wird offenbar $\tfrac14(m-1)(M-1)$, also die Anzahl aller $(m-1)(M-1)$. Ferner sieht man leicht, dass alle unter sich ungleich und keiner durch $m$ noch durch $M$ theilbar seyn werden; woraus man den Schluss zieht, dass alle zusammen mit dem Inbegriffe aller weder durch $m$ noch durch $M$ theilbaren Zahlen zwischen den Grenzen $0$ und $\mu$, d. i. in den beiden Reihen $\varphi$ und $\varphi'$ identisch sind.
\vfill\noindent\small X$_1$.\hfill5\par\normalsize
\clearpage

\SourceLeaf{041}\ArithmeticHead{34}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent Noch bemerken wir, dass alle Zahlen $f'M+F'm$ identisch sind mit
\[
(m-f)M+(M-F)m
\]
\noindent d. i. mit
\[
2\mu-(fM+Fm);
\]
\noindent die Zahlen $D$ werden also die Ergänzungen der Zahlen $A$ zu $\mu$, und aus ähnlichem Grunde die Zahlen $C$ die Ergänzungen der Zahlen $B$ zu $\mu$ seyn.

3. Wir scheiden die Zahlen $A,B,C,D$ resp. in zwei Classen $\alpha$ und $\alpha'$, $\beta$ und $\beta'$, $\gamma$ und $\gamma'$, $\delta$ und $\delta'$, so dass in $\alpha,\beta,\gamma,\delta$ diejenigen fallen, welche kleiner als $\tfrac12\mu$, in $\alpha',\beta',\gamma',\delta'$ hingegen diejenigen, welche grösser als $\tfrac12\mu$ sind. Zusammengenommen werden also $\alpha,\beta,\gamma,\delta$ alle weder durch $m$ noch durch $M$ theilbaren Zahlen in $\varphi$, so wie $\alpha',\beta',\gamma',\delta'$ zusammen die ähnlichen Zahlen in $\varphi'$ darstellen. Da nun offenbar $Fm$ alle durch $m$ theilbaren Zahlen in $\varphi$ und $fM$ alle durch $M$ theilbaren in $\varphi$ gibt, und alle diese Zahlen ungleich seyn müssen (keine zugleich durch $m$ und $M$ theilbar seyn kann); so besteht $\varphi$ offenbar aus $\alpha,\beta,\gamma,\delta,Fm$ und $fM$; und auf ähnliche Weise $\varphi'$ aus $\alpha',\beta',\gamma',\delta'$, $F'm$ und $f'M$.

4. Die Anzahl der Zahlen, welche von $A,B,C,D$ in die Classen $\alpha,\beta,\gamma,\delta$ kommen, bleibt zwar noch unbestimmt; allein so viel ist klar, da $\delta$ und $\delta'$ zusammen die Ergänzungen von $\alpha$ und $\alpha'$ zusammen zu $\mu$ sind, dass nothwendig $\delta$ die Ergänzungen von $\alpha'$ und $\delta'$ die Ergänzungen von $\alpha$ seyn werden. Eben so müssen $\gamma,\gamma'$ resp. die Ergänzungen von $\beta'$ und $\beta$ zu $\mu$ seyn. Bedeutet also $p$ die Anzahl der Zahlen in $\alpha$, $q$ die Anzahl in $\beta$, so sind
\[
\begin{array}{ll}
\text{in }\delta'\text{ gleichfalls}&p\\
\text{in }\gamma'\text{ gleichfalls}&q\\
\text{in }\alpha'\text{ oder in }\delta\text{ hingegen}&\tfrac14(m-1)(M-1)-p\\
\text{in }\beta'\text{ oder in }\gamma\quad\text{aber}&\tfrac14(m-1)(M-1)-q.
\end{array}
\]
\par\indent 5. Die kleinsten Reste der $\tfrac12(m-1)$ Zahlen $fM$ nach dem Modulus $m$ liegen zum Theil in $f$, zum Theil in $f'$; die Anzahl der letztern sey $n$, also die Anzahl der erstern $\tfrac12(m-1)-n$. Eben so liegen die kleinsten Reste der $\tfrac12(M-1)$ Zahlen $Fm$ nach dem Modulus $M$ zum Theil in $F$, zum Theil in $F'$; die Anzahl der letztern $=N$ gesetzt, wird die der erstern $=\tfrac12(M-1)-N$ seyn.
\clearpage

\SourceLeaf{042}\ArithmeticHead{35}{R}{DRITTER BEWEIS DES FUNDAMENTALSATZES.}
\par\indent 6. Zählen wir jetzt alle Zahlen in $\varphi'$ zusammen, die nach dem Modulus $m$ einer der Zahlen $fM$ congruent sind. In so fern $\varphi'$ aus $\alpha',\beta',\gamma',\delta',f'M$, $F'm$ zusammengesetzt ist, und alle Zahlen $\alpha',\beta'$ offenbar die gedachte Eigenschaft haben und keine der übrigen sie hat, wird offenbar die verlangte Anzahl $=\tfrac12(m-1)(M-1)-p-q$ seyn. Offenbar besteht aber $\varphi'$ auch andererseits aus den Zahlen
\[
\begin{array}{lll}
\tfrac12(\mu+1),&\tfrac12(\mu+3)&,\ldots,\tfrac12(M+1)m-1\\
\tfrac12(M+1)m,&\tfrac12(M+1)m+1,&\ldots,\tfrac12(M+3)m-1\\
\tfrac12(M+3)m,&\tfrac12(M+3)m+1,&\ldots,\tfrac12(M+5)m-1\\
\tfrac12(M+5)m,&\tfrac12(M+5)m+1,&\ldots,\tfrac12(M+7)m-1\\
\multicolumn{3}{c}{\text{etc. bis}}\\
(M-1)m,&(M-1)m+1,&\ldots,\mu-1
\end{array}
\]
\noindent oder
\begingroup\small
\[
\begin{array}{l@{\quad}c}
&\begin{gathered}\text{unter welchen sich Zahlen}\\\text{von gedachter Eigenschaft}\\\text{befinden}\end{gathered}\\
\tfrac12(M-1)m+f'&n\\
\tfrac12(M+1)m,\ \tfrac12(M+1)m+f,\ \tfrac12(M+1)m+f'&\tfrac12(m-1)\\
\tfrac12(M+3)m,\ \tfrac12(M+3)m+f,\ \tfrac12(M+3)m+f'&\tfrac12(m-1)\\
\tfrac12(M+5)m,\ \tfrac12(M+5)m+f,\ \tfrac12(M+5)m+f'&\tfrac12(m-1)\\
\multicolumn{1}{c}{\text{etc.}}&\\
(M-1)m,\quad(M-1)m+f,\quad(M-1)m+f',&\tfrac12(m-1).
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Auf diese Weise beträgt also die Anzahl aller $n+\tfrac14(M-1)(m-1)$ und man hat also die Gleichung
\[
n=\tfrac14(m-1)(M-1)-p-q.
\]
\par\indent 7. Scheiden wir auf ähnliche Weise aus $\varphi'$ alle Zahlen aus, welche nach dem Modulus $M$ einer der Zahlen $Fm$ congruent sind, so sind dies die Zahlen $\alpha'$ und $\gamma'$, also ihre Anzahl $\tfrac14(m-1)(M-1)-p+q$. Dieselbe Anzahl findet sich aber durch eine zweite Zerlegung von $\varphi'$ in
\[
\tfrac12M(m-1)+F',\ f'M,\ f'M+F,\ f'M+F'
\]
\noindent $=N+\tfrac14(M-1)(m-1)$. Wir haben also\par
\[
N=-p+q.
\]
\par\vfill\noindent\hfill5*\par
\clearpage

\SourceLeaf{043}\ArithmeticHead{36}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent 8. Es wird demnach
\[
N-n=2q-\tfrac14(m-1)(M-1);
\]
\noindent also sind $N$ und $n$ beide gerade oder beide ungerade, so oft $\tfrac14(m-1)(M-1)$ gerade, d. i. so oft unter den Zahlen $m,M$ wenigstens eine von der Form $4k+1$ ist; hingegen werden $N,n$ nothwendig die eine gerade, die andere ungerade seyn müssen, wenn $\tfrac14(m-1)(M-1)$ ungerade ist, d. i. wenn beide Zahlen $m,M$ zugleich von der Form $4k+3$ sind.

\textit{Hieraus folgt das Fundamentaltheorem von selbst.}

Bei dieser Einkleidung des Beweises ist der wahre Nerf desselben mehr in die Augen fallend als bei derjenigen, in welcher er in den Göttingischen Commentationen Bd. XVI\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{1808, Werke II, S. 1 ff.]}\textsuperscript{]}\endgroup\ erscheint.
\begin{flushright}Novbr. 12. [1813]\end{flushright}
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Die vorstehende »neue Einkleidung« des dritten Beweises (Werke II, S. 1) ist (vergl. den Artikel 20 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«) nur in der Entwicklung von dem fünften Beweise (1818, Werke II, S. 51 ff.) verschieden.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{044}\NoSourceHead
\HistoricTitle{[KUBISCHE UND BIQUADRATISCHE RESTE.]}
\SourceGroup{V}
\HistoricTitle{[ZWEI SÄTZE ÜBER KUBISCHE UND BIQUADRATISCHE RESTE.]}
\HistoricCitation{[Aus Handbuch 18, Bd. Mathematische Brouillons, October 1805, Einbanddecke.]}
\par\indent Wenn eine Primzahl $p$ sich unter die Form
\[
aa+27bb
\]
\noindent setzen lässt, so ist $2$ Res. Cub. ipsius $p$.

Wenn sich dieselbe unter die Form
\[
aa+64bb
\]
\noindent setzen lässt, so ist $\pm2$ ein Biquadr. Rest von $p$.
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Vergl. hierzu die Werke VIII, S. 6 abgedruckte Aufzeichnung sowie die \textit{Theoria Residuorum Biquadraticorum, Commentatio secunda} (1832) art. 24, Werke II, S. 95, 96.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{045}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{[ZUR LEHRE VON DEN GANZEN KOMPLEXEN ZAHLEN.]}
\HistoricCitation{[Ein Zettel in Ec2, Kapsel 43.]}
\NumberedItem{1}
\par\indent\textit{Sind $a,b$ Primzahlen unter sich, so werden entweder beide $ax+by$, $ay-bx$ oder keine durch $aa+bb$ theilbar sein.}

\textit{Bew[eis.]}

Multiplicirt man die beiden identischen Gleichungen
\[
\begin{aligned}
(a-bi)(x+iy)&=ax+by+(ay-bx)i\\
(a+bi)(\alpha-\beta i)&=a\alpha+b\beta+(b\alpha-a\beta)i
\end{aligned}
\]
\noindent in einander, so wird, identisch,
\[
\begin{gathered}
(aa+bb)\{\alpha x+\beta y+(\alpha y-\beta x)i\}=(a\alpha+b\beta)(ax+by)+\\
+(a\beta-b\alpha)(ay-bx)+\{(a\alpha+b\beta)(ay-bx)+(ax+by)(b\alpha-a\beta)\}i.
\end{gathered}
\]
\par\indent Bestimmt man also $\alpha,\beta$ so, dass
\[
a\alpha+b\beta=1,
\]
\noindent so wird
\[
\begin{aligned}
(aa+bb)(\alpha x+\beta y)+(b\alpha-a\beta)(ay-bx)&=ax+by\\
(aa+bb)(\alpha y-\beta x)-(b\alpha-a\beta)(ax+by)&=ay-bx.
\end{aligned}
\]
\par\indent Die $\begin{pmatrix}\text{erste}\\\text{zweite}\end{pmatrix}$ Gleichung beweiset, dass, wenn $\begin{pmatrix}ay-bx\\ax+by\end{pmatrix}$ durch $aa+bb$ theilbar ist, auch $\begin{pmatrix}ax+by\\ay-bx\end{pmatrix}$ es sein werde.
\clearpage

\SourceLeaf{046}\ArithmeticHead{39}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\NumberedItem{2}
\par\indent Ist eine Primzahl
\[
p=3n+1=x^2+3y^2,
\]
\noindent so ist
\[
2x\equiv\frac{\tfrac32n(\tfrac32n-1)\ldots(n+1)}{1\ldots\tfrac12n}\qquad(\mathrm{m[od.]}\ p)
\]
\par\indent Unter derselben Voraussetzung ist
\[
4p=l^2+27m^2
\]
\noindent und
\[
l\equiv\frac{-(n+1)(n+2)\ldots2n}{1.2\ldots n}.
\]
\par\indent Ist eine Primzahl
\[
p=8n+1=a^2+2b^2,
\]
\noindent so ist
\[
2a\equiv\frac{4n\ldots(3n+1)}{1\ldots n};
\]
\noindent ist
\[
p=8n+3=a^2+2b^2,
\]
\noindent so ist
\[
2a\equiv\frac{(4n+1)\,4n\ldots(3n+2)}{1\ldots n}.
\]
\ClosingRule
\NumberedItem{3}
\HistoricCitation{[Zettel in Ec3, Kapsel 43]}
\par\indent Der Modulus $a+ib$ und $aa+bb=D$.

Kleinster Rest von $x+iy\ (\mathrm{mod.}\ a+bi)$
\[
x+iy-(a+ib)\left\{\left[\frac{ax+by}{D}\right]+i\left[\frac{ay-bx}{D}\right]\right\}.
\]
\clearpage

\ifcsname ResidueTable\endcsname\expandafter\renewenvironment\else\expandafter\newenvironment\fi{ResidueTable}[1]{\begingroup\small\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}\[\begin{array}{#1}}{\end{array}\]\endgroup}
\GaussNewcommand{\PowerTitle}{\begin{center}\textit{Potenzen der Primitiv-Wurzel.}\end{center}}
\GaussNewcommand{\IndexTitle}{\begin{center}\textit{Indices der Elementargrössen.}\end{center}}
\SourceLeaf{047}\ArithmeticHead{40}{L}{ARITHMETIK.\quad NACHLASS.}
\begin{center}Modulus $-7+10i,\quad D=149.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&10&-6-2i&20&+2+3i&30&-3-5i\\
1&-1-i&11&-6+i&21&+1-5i&31&+5-2i\\
2&+2i&12&-3-2i&22&+1-6i&32&+3+4i\\
3&+2-2i&13&+1+5i&23&-5i&33&-6+3i\\
4&-4&14&-3+4i&24&+2-5i&34&-1-4i\\
5&+4+4i&15&+7-i&25&-7i&35&-3+5i\\
6&-7+2i&16&+2+i&26&-3i&36&+1+8i\\
7&-1-2i&17&-1-3i&27&-3+3i&37&+i\\
8&-1+3i&18&-2+4i&28&+6&&\text{etc.}\\
9&+4-2i&19&+6-2i&29&+4+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&37&+5+2i&61&+5-6i&18&-3-10i&99\\
+1+i&75&+5-2i&31&-3+8i&9&-7+8i&76\\
+1-i&38&+1+6i&122&-3-8i&15&-7-8i&54\\
+1+2i&81&+1-6i&22&+5+8i&50&-11&107\\
+1-2i&127&+5+4i&72&+5-8i&77&-11+4i&59\\
-3&137&+5-4i&121&+9+4i&17&-11-4i&8\\
-3+2i&57&-7&136&+9-4i&56&-7-10i&101\\
-3-2i&12&-7+2i&6&+1+10i&43&&\\
+1+4i&108&-7-2i&104&+1-10i&102&&\\
+1-4i&140&+5+6i&132&-3+10i&76&&
\end{ResidueTable}
\clearpage

\SourceLeaf{048}\ArithmeticHead{41}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modulus $-11+4i,\quad D=137.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&9&-2+5i&18&-2-2i&27&+3-2i\\
1&+1+2i&10&-1-3i&19&+2-6i&28&+3-7i\\
2&-3+4i&11&-6-i&20&+3+2i&29&+6+3i\\
3&-6i&12&-2i&21&-5-3i&30&-4+4i\\
4&+1-2i&13&+4-2i&22&+5-2i&31&+3+3i\\
5&+5&14&+4-5i&23&+5-3i&32&+4-6i\\
6&+1-i&15&-1-4i&24&-4&33&+1-5i\\
7&+3+i&16&-4-2i&25&+3i&34&+i\\
8&-3-4i&17&+4+i&26&+5-i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&34&+1-4i&119&-7-2i&32&+1+10i&\\
+1+i&40&+5+2i&111&+5+6i&&+1-10i&\\
+1-i&6&+5-2i&22&+5-6i&&-3+10i&\\
+1+2i&1&+1+6i&125&-3+8i&&-3-10i&\\
+1-2i&4&+1-6i&45&-3-8i&&-7+8i&\\
-3&127&+5+4i&51&+5+8i&&-7-8i&\\
-3+2i&95&+5-4i&105&+5-8i&&-11&58\\
-3-2i&88&-7&98&+9+4i&97&-11-4i&104\\
+1+4i&83&-7+2i&13&+9-4i&114&&
\end{ResidueTable}
\begin{center}Modulus $11,\quad D=121.$\end{center}
\begin{center}[\textit{Potenzen der Primitiv-Wurzel.}]\end{center}
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&8&+3+4i&16&+4+2i&24&+4\\
1&+3-2i&9&-5-5i&17&+5-2i&25&+1+3i\\
2&+5-i&10&-3-5i&18&-5i&26&-2-4i\\
3&+2-2i&11&+3+2i&19&+1-4i&27&-3+3i\\
4&+2+i&12&+2&20&-5-3i&28&-3+4i\\
5&-3-i&13&-5-4i&21&+1+i&29&-1-4i\\
6&+3i&14&-1-2i&22&+5+i&30&+i\\
7&-5-2i&15&+4-4i&23&-5+4i&&
\end{ResidueTable}
\vfill\noindent\small X$_1$.\hfill6\par\normalsize
\clearpage

\SourceLeaf{049}\ArithmeticHead{42}{L}{ARITHMETIK.\quad NACHLASS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
i&30&+1-4i&19&-7-2i&56&+1+10i&111\\
+1+i&21&+5+2i&67&+5+6i&39&+1-10i&21\\
+1-i&111&+5-2i&17&+5-6i&69&-3+10i&5\\
+1+2i&74&+1+6i&112&-3+8i&57&-3-10i&55\\
+1-2i&94&+1-6i&32&-3-8i&27&-7+8i&98\\
-3&36&+5+4i&73&+5+8i&40&-7-8i&118\\
-3+2i&61&+5-4i&83&+5-8i&80&&\\
-3-2i&71&-7&24&+9+4i&46&&\\
+1+4i&89&-7+2i&16&+9-4i&26&&
\end{ResidueTable}
\bigskip
\begin{center}Modulus $-7+8i,\quad D=113$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&8&+7&16&+4+3i&24&+4\\
1&+1-4i&9&+1-5i&17&+2+3i&25&+5-i\\
2&+1+6i&10&+4-3i&18&-1-4i&26&-5+2i\\
3&+2-4i&11&+1+3i&19&-2-i&27&-6\\
4&+2+2i&12&-2&20&+1-i&28&+i\\
5&+3+2i&13&+5&21&+5+2i&&\\
6&+4-2i&14&-1+3i&22&-1-2i&&\\
7&-3-3i&15&+3&23&+6+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&28&+1+4i&74&-7&64&+5-8i&12\\
+1+i&48&+1-4i&1&-7+2i&55&+9+4i&70\\
+1-i&20&+5+2i&21&-7-2i&53&+9-4i&3\\
+1+2i&78&+5-2i&82&+5+6i&42&+1+10i&97\\
+1-2i&47&+1+6i&2&+5-6i&32&+1-10i&110\\
-3&71&+1-6i&107&-3+8i&24&-3+10i&31\\
-3+2i&45&+5+4i&7&-3-8i&25&-3-10i&49\\
-3-2i&61&+5-4i&59&+5+8i&39&-7-8i&20
\end{ResidueTable}
\clearpage

\SourceLeaf{050}\ArithmeticHead{43}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modulus $-3+10i,\quad D=109$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&-4+2i&14&-4+i&21&+1-5i\\
1&-1-2i&8&-2+3i&15&-4+4i&22&+2-4i\\
2&-3+4i&9&-2-2i&16&+2+i&23&+3i\\
3&+1-i&10&+1-4i&17&-5i&24&+6-3i\\
4&-3-i&11&+1+5i&18&+3-2i&25&-5+4i\\
5&+4-3i&12&-4&19&+3-i&26&+3+3i\\
6&-2i&13&-3-5i&20&+5-2i&27&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&27&+1+4i&95&-7&26&+5-8i&63\\
+1+i&30&+1-4i&10&-7+2i&67&+9+4i&57\\
+1-i&3&+5+2i&102&-7-2i&58&+9-4i&59\\
+1+2i&55&+5-2i&20&+5+6i&94&+1+10i&66\\
+1-2i&97&+1+6i&69&+5-6i&88&+1-10i&87\\
-3&50&+1-6i&76&-3+8i&6&-3-10i&83\\
-3+2i&72&+5+4i&38&-3-8i&106&&\\
-3-2i&35&+5-4i&79&+5-8i&86&&
\end{ResidueTable}
\bigskip
\begin{center}Modulus $+1+10i,\quad D=101$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&-1+3i&14&+3+3i&21&-2+5i\\
1&+1+i&8&-4+2i&15&-1-4i&22&+3+2i\\
2&+2i&9&+4-3i&16&+3-5i&23&+0-5i\\
3&-2+2i&10&-3+2i&17&-2-i&24&-5-4i\\
4&-4&11&-5-i&18&-1-3i&25&+i\\
5&-4-4i&12&-3+4i&19&+2-4i&&\\
6&+1+2i&13&+3&20&-4-i&&
\end{ResidueTable}
\vfill\hfill6*\par
\clearpage

\SourceLeaf{051}\ArithmeticHead{44}{L}{ARITHMETIK.\quad NACHLASS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&25&-3-2i&72&+5+4i&74&-3+8i&94\\
+1+i&1&+1+4i&65&+5-4i&91&-3-8i&3\\
+1-i&76&+1-4i&45&-7&43&+5+8i&58\\
+1+2i&6&+5+2i&96&-7+2i&82&+5-8i&59\\
+1-2i&42&+5-2i&11&-7-2i&89&+9+4i&86\\
-3&63&+1+6i&29&+5+6i&30&+9-4i&18\\
-3+2i&10&+1-6i&83&+5-6i&99&+1-10i&77
\end{ResidueTable}
\bigskip
\begin{center}Modulus $+9+4i,\quad D=97.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&+4+i&14&-3&21&-3+i\\
1&+1+i&8&+3+5i&15&-3-3i&22&-4-2i\\
2&+2i&9&+2-i&16&-4+3i&23&-2-6i\\
3&-2+2i&10&+3+i&17&+2+3i&24&+i\\
4&-4&11&+2+4i&18&+3-4i&&\\
5&+5&12&+2-3i&19&-2-5i&&\\
6&-4+i&13&+5-i&20&-1+2i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r}
+i&24&-3-2i&84\\
+1+i&1&+1+4i&78\\
+1-i&73&+1-4i&79\\
+1+2i&33&+5+2i&22\\
+1-2i&68&+5-2i&43\\
-3&14&+1+6i&80\\
-3+2i&41&+1-6i&87
\end{ResidueTable}
\clearpage

\SourceLeaf{052}\ArithmeticHead{45}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modulus $+5+8i,\quad D=89.$\end{center}
\begin{center}[\textit{Potenzen der Primitiv-Wurzel.}]\end{center}
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&6&-5&12&+4+2i&18&-2+i\\
1&+1-i&7&+3&13&-2+3i&19&-1+3i\\
2&-2i&8&+3-3i&14&-4-3i&20&+2+4i\\
3&-2-2i&9&+5+2i&15&+1-4i&21&+1-6i\\
4&-4&10&-1+2i&16&+2+3i&22&+i\\
5&+4-i&11&+1+3i&17&+5+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&22&-3+2i&38&+1+6i&56&-7-2i&\\
+1+i&23&-3-2i&35&+1-6i&21&+5+6i&\\
+1-i&1&+1+4i&27&+5+4i&26&+5-6i&\\
+1+2i&84&+1-4i&15&+5-4i&33&-3+8i&\\
+1-2i&54&+5+2i&9&-7&83&-3-8i&\\
-3&51&+5-2i&52&-7+2i&63&+5-8i&
\end{ResidueTable}
\bigskip
\begin{center}Modulus $-3+8i,\quad D=73.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&5&+4-i&10&+4-3i&15&-1-3i\\
1&+1+i&6&-3&11&-1-2i&16&-1+4i\\
2&+2i&7&-3-3i&12&+1-3i&17&-2-5i\\
3&-2+2i&8&-3+2i&13&+4-2i&18&+i\\
4&-4&9&+3+2i&14&-2-i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&18&-3+2i&8&+1+6i&13&-7-2i&1\\
+1+i&1&-3-2i&45&+1-6i&3&+5+6i&61\\
+1-i&55&+1+4i&23&+5+4i&69&+5-6i&57\\
+1+2i&47&+1-4i&52&+5-4i&31&-3-8i&62\\
+1-2i&32&+5+2i&66&-7&51&&\\
-3&6&+5-2i&35&-7+2i&10&&
\end{ResidueTable}
\clearpage

\SourceLeaf{053}\ArithmeticHead{46}{L}{ARITHMETIK.\quad NACHLASS.}
\begin{center}Modulus $+5+6i,\quad D=61.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&-4&8&-1+4i&12&-3\\
1&-1-i&5&-1-2i&9&+1+2i&13&-2-3i\\
2&+2i&6&-1+3i&10&+3-i&14&+5\\
3&+2-2i&7&-2+3i&11&+1+4i&15&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&15&-3&12&+5+2i&19&+5-4i&46\\
+1+i&31&-3+2i&58&+5-2i&6&-7&53\\
+1-i&16&-3-2i&22&+1+6i&4&-7+2i&55\\
+1+2i&35&+1+4i&11&+1-6i&29&-7-2i&56\\
+1-2i&39&+1-4i&38&+5+4i&32&+5-6i&1
\end{ResidueTable}
\bigskip
\begin{center}Modulus $-7+2i,\quad D=53.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&-4&8&-3i&12&-4-2i\\
1&+1+i&5&-2+3i&9&-4-i&13&+i\\
2&+2i&6&+2-i&10&+1+2i&&\\
3&-2+2i&7&+3+i&11&-3+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&13&-3&47&+5+2i&51&+5-4i&16\\
+1+i&1&-3+2i&30&+5-2i&15&-7&28\\
+1-i&40&-3-2i&18&+1+6i&27&-7+2i&17\\
+1+2i&19&+1+4i&24&+1-6i&7&&\\
+1-2i&36&+1-4i&25&+5+4i&9&&
\end{ResidueTable}
\clearpage

\SourceLeaf{054}\ArithmeticHead{47}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modulus $7,\quad D=49.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&+3i&8&-2&12&+i\\
1&+1-2i&5&-1+3i&9&-2-3i&&\\
2&-3+3i&6&-2-2i&10&-1+i&&\\
3&+3+2i&7&+1+2i&11&+1+3i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&12&+1-2i&1&+1+4i&29&+1+6i&34\\
+1+i&46&-3&16&+1-4i&11&+1-6i&46\\
+1-i&34&-3+2i&45&+5+2i&42&+5+4i&9\\
+1+2i&7&-3-2i&27&+5-2i&6&+5-4i&15
\end{ResidueTable}
\bigskip
\begin{center}Modulus $+5+4i,\quad D=41.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&3&+1-3i&6&+2+2i&9&-1-3i\\
1&-2+i&4&-2i&7&-1+2i&10&+i\\
2&-1+i&5&-3&8&-4&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&10&+1-2i&27&+1+4i&8&+1+6i&15\\
+1+i&32&-3&5&+1-4i&39&+1-6i&33\\
+1-i&22&-3+2i&3&+5+2i&4&+5-4i&32\\
+1+2i&31&-3-2i&6&+5-2i&29&&
\end{ResidueTable}
\bigskip
\begin{center}Modulus $+1+6i,\quad D=37.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&3&+2+2i&6&-1+2i&9&+i\\
1&-1+i&4&+2-i&7&-3i&&\\
2&-2i&5&-1+3i&8&-2+3i&&
\end{ResidueTable}
\clearpage

\SourceLeaf{055}\ArithmeticHead{48}{L}{ARITHMETIK.\quad NACHLASS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&9&+1-2i&24&+1+4i&2&+1-6i&11\\
+1+i&28&-3&34&+1-4i&3&&\\
+1-i&19&-3+2i&32&+5+2i&5&&\\
+1+2i&13&-3-2i&17&+5-2i&10&&
\end{ResidueTable}
\begin{center}Modulus $+5+2i,\quad D=29.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&2&-2i&4&+1+2i&6&-3+i\\
1&-1+i&3&+2+2i&5&+2+i&7&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&7&+1+2i&4&-3+2i&13&+1-4i&1\\
+1+i&22&+1-2i&26&-3-2i&9&+5-2i&11\\
+1-i&15&-3&3&+1+4i&20&&
\end{ResidueTable}
\begin{center}Modulus $+1+4i,\quad D=17.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r||r|r}
0&1&1&+1-2i&2&-2&3&+1-i&4&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r||r|r}
+i&4&+1-i&3&+1-2i&1&-3+2i&7&+1-4i&10\\
+1+i&7&+1+2i&6&-3&3&-3-2i&5&&
\end{ResidueTable}
\begin{center}Modulus $-3+2i,\quad D=13.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&1&+1-i&2&-2i&3&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&3&+1-i&1&+1-2i&11&-3-2i&7\\
+1+i&4&+1+2i&10&-3&2&&
\end{ResidueTable}
\clearpage

\SourceLeaf{056}\ArithmeticHead{49}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modulus $3,\quad D=9.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r}
0&+1&1&+1-i&2&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&2&1+i&3&1+2i&1&1-2i&3
\end{ResidueTable}
\begin{center}Modulus $1+2i,\quad D=5.$\end{center}
\begin{center}\textit{Primitiv-Wurzel.}\end{center}
\[+i\]
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&1&1+i&3&1-i&2&1-2i&1
\end{ResidueTable}
\begin{center}
\begin{tikzpicture}[x=.23cm,y=.23cm,line width=.45pt,font=\scriptsize]
\foreach \x in {0,...,24}{\foreach \y in {0,...,24}{\fill (\x,\y) circle[radius=.075];}}
\foreach \x in {0,6,12,18,24}{\draw (\x,0)--(\x,24);}
\foreach \y in {0,6,12,18,24}{\draw (0,\y)--(24,\y);}
\draw[line width=.65pt] (2,8)--(10,21)--(23,13)--(15,0)--cycle;
\draw[line width=.6pt] (8.5,4)--(12.5,10.5)--(19,6.5)--(15,0)--cycle;
\draw[line width=.6pt] (12.5,10.5)--(15,0) (8.5,4)--(19,6.5);
\foreach \x/\y in {2/8,10/21,23/13,12.5/10.5}{\draw[fill=white] (\x,\y) circle[radius=.16];}
\node[fill=white,inner sep=.1pt] at (12.6,3.0) {$0$};
\node[fill=white,inner sep=.1pt] at (15.6,4.0) {$1$};
\node[fill=white,inner sep=.1pt] at (14.6,7.4) {$2$};
\node[fill=white,inner sep=.1pt] at (11.6,6.5) {$3$};
\node[below] at (12,-.7) {$13+8i$};
\end{tikzpicture}
\end{center}
\vfill\noindent\small X$_1$.\hfill7\par\normalsize
\clearpage

\SourceLeaf{057}\ArithmeticHead{50}{L}{ARITHMETIK.\quad NACHLASS.}
\begin{center}$481\quad\text{Div. per }9+20i$\end{center}
\begin{ResidueTable}{r|r}
52+169i&208+195i\\
65+91i&221+117i\\
78+13i&234+39i\\
130+182i&74+111i\\
143+104i&148+222i\\
156+26i&185+37i
\end{ResidueTable}
\bigskip
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Zu der Notiz [2] vergleiche man die bezüglichen Bemerkungen im Artikel 21 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.

Die Notiz [3] entspricht (nach einer Mitteilung von P. \textsc{Bachmann}) vollständig den bezüglichen Bestimmungen in der \textit{Commentatio secunda} (Werke II, S. 113 ff.) über biquadratische Reste. Die Tabellen geben für jeden der betrachteten Moduln zuerst die Reste\footnote{Es sind aber nicht überall die nach der im Text (S. 39) gegebenen Formel \textls[120]{kleinsten} Reste.} der ersten $\tfrac14(D-1)$ \textit{Potenzen einer primitiven Wurzel} bis zum Reste $i$, woraus die Reste der folgenden Potenzen leicht zu entnehmen sind. Dann folgen die \textit{Indizes} für die Einheit $i$ und die Primfaktoren $1+i$ und $\alpha+\beta i$, für die $\alpha\equiv1\ (\mathrm{mod.}\ 4)$ und die Norm $\alpha^2+\beta^2$ kleiner als $D$ ist, ausgenommen die Primzahl $a+bi$ selbst.

Für die Moduln $-3+2i$, $3$ und $1+2i$ steht in der Handschrift \textls[120]{Elementar-Wurzel} statt \textls[120]{Primitiv-Wurzel}.

Die Figur enthält in dem inneren, schief stehenden (in der Handschrift rot gezeichneten) großen Quadrat ein vollständiges Restsystem modulo $13+8i$, von dem durch das kleinere Quadrat ein Viertel abgetrennt ist.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{058}\NoSourceHead
\SourceGroup{VII}
\HistoricTitle{BEWEIS EINES SATZES AUS DER HÖHERN ARITHMETIK ZUR THEORIE DER BIQUADRATISCHEN RESTE GEHÖRIG.}
\HistoricCitation{[Aus Handbuch 21, Bg, S. 5, 6.]}
\par\indent Es sei $a$ eine ganze positive oder negative Zahl von der Form $4m+1$, $n$ eine ganze positive Zahl, die mit $a$ keinen Theiler gemein habe. $f$ bedeute den Complexus der Zahlen $1,2,3,\ldots,n$, $f'$ die ungeraden darunter, $f''$ die geraden; ferner bedeute $g$ die Zahlen $\tfrac12f''$, oder alle Zahlen $1,2,3,\ldots,\tfrac12n$ oder $1,2,3,\ldots,\tfrac12(n-1)$, jenachdem $n$ gerade oder ungerade, $h$ die übrigen $\tfrac12n+1$, $\tfrac12n+2,\ldots,n$ oder $\tfrac12(n+1)$, $\tfrac12(n+3),\ldots,n$. Man hat sodann
\[
\tfrac14n(a-1)=\sum\left[\frac{fa}{4n}+\frac14\right]+\sum\left[\frac{fa}{4n}+\frac12\right]
\]
\[
\begin{aligned}
\tfrac14n(a-1)&=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{ha}{2n}\right]
=\sum\left[\frac{ga}{2n}+\frac12\right]-\sum\left[\frac{ga}{2n}\right]+\sum\left[\frac{fa}{2n}\right]\\
&=\sum\left[\frac{ga}{2n}+\frac12\right]-\sum\left[\frac{ga}{2n}\right]+\sum\left[\frac{fa}{4n}\right]+\sum\left[\frac{fa}{4n}+\frac12\right]\\
&=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{f'a}{4n}\right]+\sum\left[\frac{fa}{4n}+\frac12\right],
\end{aligned}
\]
\noindent folglich
\[
\sum\left[\frac{fa}{4n}+\frac14\right]=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{f'a}{4n}\right]
\]
\noindent und
\[
\sum\left[\frac{fa}{4n}+\frac12\right]-\sum\left[\frac{fa}{4n}+\frac14\right]=\sum\left[\frac{f'a}{4n}+\frac12\right]-\sum\left[\frac{f'a}{4n}\right].
\]
\noindent Nun aber ist
\[
\left[\frac{ha}{4n}+\frac12\right]-\left[\frac{ha}{4n}+\frac14\right]=\left[\frac{(n-h)a}{4n}+\frac12\right]-\left[\frac{(n-h)a}{4n}+\frac14\right],
\]
\par\vfill\noindent\hfill7*\par
\clearpage

\SourceLeaf{059}\ArithmeticHead{52}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent also
\[
\sum\left[\frac{fa}{4n}+\frac12\right]-\sum\left[\frac{fa}{4n}+\frac14\right]=2\sum\left[\frac{ga}{4n}+\frac12\right]-2\sum\left[\frac{ga}{4n}+\frac14\right],
\]
\noindent wenn $n$ ungerade,
\[
=2\sum\left[\frac{ga}{4n}+\frac12\right]-2\sum\left[\frac{ga}{4n}+\frac14\right]-\left[\frac a8+\frac12\right]+\left[\frac a8+\frac14\right],
\]
\noindent wenn $n$ gerade.

Das Theorem kann also auch so ausgedrückt werden:\newline
»Die Summe aller
\[
\left[\frac{f'a}{4n}+\frac12\right]-\left[\frac{f'a}{4n}\right],
\]
\noindent wo $f'$ alle ungeraden Zahlen bis $n$ inclusive bedeutet, ist gleich der doppelten Summe aller
\[
\left[\frac{ga}{4n}+\frac12\right]-\left[\frac{ga}{4n}+\frac14\right],
\]
\noindent wenn $g$ alle Zahlen bis $\tfrac12n$ bedeutet, nur dass für $g=\tfrac12n$ nur der halbe Werth gezählt werden muss«.
\ClosingRule
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent\textsc{Gauss} hat die Gelegenheiten, wo der hier mitgeteilte Satz in der Theorie der biquadratischen Reste verwendbar ist, nicht näher angedeutet; vermutlich hat er ihm bei Umformungen gedient ähnlich denjenigen, wie sie in der \textit{Commentatio secunda}, art. 73—75, Werke II, S. 143 ff. und verwandten Aufzeichnungen auftreten.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{060}\NoSourceHead
\SourceGroup{VIII}
\HistoricTitle{[ZUM REZIPROZITÄTSGESETZ DER QUADRATISCHEN UND DER BIQUADRATISCHEN RESTE.]}
\HistoricCitation{[Auf einem Deckelblatt in Ec2, Kapsel 43.]}
\NumberedItem{1}
\begin{center}\textit{Das Fundamentaltheorem für die quadratischen Reste.}\end{center}
\par\indent Es sei
\[
\begin{aligned}
\left(\frac ba\right)&=1&&\text{wenn }b\mathrm{R}a\\
\left(\frac ba\right)&=-1&&\text{wenn }b\mathrm{N}a.
\end{aligned}
\]
\noindent Dann ist ($a,b$ ungerade positiv)
\[
2\left(\frac ba\right)\left(\frac ab\right)=1+\left(\frac{-1}a\right)+\left(\frac{-1}b\right)-\left(\frac{-1}a\right)\left(\frac{-1}b\right).
\]
\NumberedItem{2}
\par\indent Die verschiedenen Zahlen, die für den Modulus $a+ib$ allen Zahlen congruent sind, lassen sich am besten in \textit{zwei} Complexen vorstellen; nemlich
\[
\begin{array}{rl}
1)&\alpha+i\alpha',\ \text{wo }\alpha,\alpha'\text{ alle geraden Zahlen zwischen }-a\text{ und }+a,\\
2)&\beta+i\beta',\ \text{wo }\beta,\beta'\text{ alle ungeraden Zahlen zwischen }-b\text{ und }+b
\end{array}
\]
\noindent vorstellen.
\clearpage

\SourceLeaf{061}\ArithmeticHead{54}{L}{ARITHMETIK.\quad NACHLASS.}
\NumberedItem{3}
\par\indent Sind $a+bi$, $a'+b'i$ Primzahlen; $a,a'$ ungerade, $b,b'$ gerade und
\[
\begin{aligned}
(a'+b'i)^{\tfrac14(aa+bb-1)}&\equiv i^\mu\ (\mathrm{mod.}\ a+bi)\\
(a+bi)^{\tfrac14(a'a'+b'b'-1)}&\equiv i^{\mu'}\ (\mathrm{mod.}\ a'+b'i),
\end{aligned}
\]
\noindent so ist
\[
\mu-\mu'-\tfrac12\{(a'-1)b+(a-1)b'+bb'\}
\]
\noindent durch $4$ theilbar.

Elegant in reellen Zahlen so:
\[
\begin{gathered}p=aa+bb\\\pi=\alpha\alpha+\beta\beta\end{gathered}
\qquad a\equiv\alpha\equiv1\ (\mathrm{mod.}\ 4)
\]
\[
\begin{aligned}
\text{Character }\frac{a\alpha+b\beta}{p}&=\text{Character }\frac{a\alpha+b\beta}{\pi}+\tfrac14(a\alpha+b\beta-1)\\
\text{Character }\frac{a\alpha-b\beta}{p}+\text{Character }\frac{a\alpha-b\beta}{\pi}&=\tfrac14(a\alpha-b\beta-1).
\end{aligned}
\]
\par\indent Noch schöner lässt sich das F[undamental] T[heorem] so generalisiren.

Es seien $m,m'$ ungerade komplexe Zahlen,\newline
\hspace*{6em}$p,p'$ ihre Normen,
\[
\begin{aligned}
m&\equiv i^\lambda\ (\mathrm{mod.}\ 2+2i)\\
m'&\equiv i^{\lambda'}\ (\mathrm{mod.}\ 2+2i);
\end{aligned}
\]
\noindent Dann ist
\[
\mathrm{Ch}\frac m{m'}-\mathrm{Ch}\frac{m'}m=\tfrac14(p'-1)\lambda-\tfrac14(p-1)\lambda'+\tfrac18(p-1)(p'-1).
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Unter $\mathrm{Ch}\frac m{m'}$, $\mathrm{Ch}\frac{m'}m$ ist hier der Exponent $\rho$ bezw. $\rho'$ in den Kongruenzen
\[
m^{\frac{p-1}{4}}\equiv i^\rho\ (\mathrm{mod.}\ m'),\quad m'^{\frac{p'-1}{4}}\equiv i^\rho\ (\mathrm{mod.}\ m)
\]
\noindent zu verstehen.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\clearpage\endgroup

\SourceLeaf{062}\ArithmeticHead{55}{R}{ZUM REZIPROZITÄTSGESETZ.}
\NumberedItem{4}
\HistoricCitation{[Aus Handbuch 21, Bg, S. 24.]}
\par\indent Das Fundamentaltheorem für die biquadratischen Reste ist
\[
\mathrm{Dec.}\frac{A+Bi}{a+bi}-\mathrm{Dec.}\frac{a+bi}{A+Bi}=\tfrac12(A-1)b+\tfrac12(a-1)B+\tfrac12Bb.
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Eine Datierung der Aufzeichnungen [1]—[3.] ist nicht gelungen. Für [4.] ergibt sich als untere Zeitgrenze das Ende des Jahres 1813.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{063}\NoSourceHead
\SourceGroup{IX}
\HistoricTitle{HAUPTMOMENTE DES BEWEISES FÜR DIE BIQUADRATISCHEN RESTE.}
\HistoricCitation{[Ein Zettel in Ec3, Kapsel 43.]}
\par\indent Rest $a+bi=m$, Modulus $A+Bi=M$, beide $\equiv1\ (\mathrm{mod.}\ 2+2i)$.

1. Man bildet den ersten Quadranten von $M$ und macht durch Division mit $m$ dessen Variegation.

2. Man verbinde den Punkt $0$ auf irgend eine Weise, doch ohne aus den Ligamenten der Variegation herauszugehen, mit $\dfrac{m-1}{1+i}$ durch die Linie $l$ und zieht gleichfalls die Linien $(l',l'',l''')$
\[
il+m,\ -l+(1+i)m,\ -il+im.
\]
\noindent Dadurch wird das ganze Quadrat, das mittelste Quadrat abgerechnet, welches ohnehin den Intensor $0$ hat, in $4$ Theile symmetrisch getheilt; zwischen $l$ und $l'$ liegt $Q$, zwischen $l'$ und $l''$ liegt $Q'$ u. s. w.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=.012cm,line width=.8pt,font=\small]
\draw (0,327)--(340,447)--(455,121)--(110,0)--cycle;
\draw (0,327)--(200,323)--(200,206);
\draw (110,0)--(116,206)--(250,203)--(248,123)--(455,121);
\draw (340,447)--(337,245)--(200,245);
\draw (250,245)--(248,123);
\node at (-14,335) {$m$};\node at (110,-20) {$0$};
\node at (115,113) {$l$};\node at (120,325) {$l'$};
\node at (337,320) {$l''$};\node at (340,125) {$l'''$};
\node at (85,245) {$Q$};\node at (255,336) {$Q'$};
\node at (370,205) {$Q''$};\node at (185,98) {$Q'''$};
\end{tikzpicture}
\end{center}
\clearpage

\SourceLeaf{064}\ArithmeticHead{57}{R}{BIQUADRATISCHE RESTE.}
\par\indent 3. Es sei $-iQ'''=Q^{\mathrm{IV}}$. Wir setzen an die Stelle von $Q'''$ dessen Variegation $Q^{\mathrm{IV}}$; allein, da dessen Quadrate durchgehends Intensoren haben, die um $1$ kleiner sind als die Intensoren von $Q'''$, so wird noch der ganze Inhalt von $Q^{\mathrm{IV}}$ hinzuzusetzen seyn. Der Apparat sieht also so aus:
\begin{center}
\begin{tikzpicture}[x=.012cm,y=.012cm,line width=.8pt,font=\small]
\draw (0,324)--(335,457)--(465,128);
\draw (0,324)--(130,0);
\draw (0,324)--(0,125)--(-85,125)--(-85,0)--(130,0)--(130,216)--(255,216)--(255,128)--(465,128);
\draw (0,324)--(209,324)--(209,216);
\draw (335,457)--(335,257)--(209,257);
\draw (255,257)--(255,216);
\fill (118,327)--(128,324)--(118,321)--cycle;
\node at (100,260) {$Q$};\node at (260,350) {$Q'$};
\node at (360,210) {$Q''$};\node at (15,74) {$Q^{\mathrm{IV}}$};
\end{tikzpicture}
\end{center}
\par\indent 4. Ebenso sei
\[
Q''-im=Q^{\mathrm{V}},\ im-iQ'=Q^{\mathrm{VI}};
\]
\noindent die Intensoren von $Q^{\mathrm{VI}}$ sind die von $Q$ negativ, genau so wie die von $Q^{\mathrm{V}}$ . . . .
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Vgl. zu diesem Bruchstücke die »\textit{Vorbereitungen zur allgemeinen Theorie der biquadratischen Reste}« Werke II, S. 326—331. Unter »Variegation des ersten Quadranten von $M$ durch Division mit $m$« dürfte das Quadrat mit dem Ecken $0$, $\dfrac M m$, $(1+i)\dfrac M m$, $i\dfrac M m$ zu verstehen sein. Der Begriff des Intensors wird a. a. O. in art. 4, Werke II, S. 328 festgesetzt. Statt »Ligamenten« braucht \textsc{Gauss} daselbst den Ausdruck »Ligaturen«; man geht wohl nicht fehl, wenn man dem Bruchstücke ein früheres Datum beilegt als den »Vorbereitungen«. Dasselbe dürfte gelten für Notizen des Nachlasses im Handbuch 18, Bd (begonnen Oktober 1805) S. 248—256 und andere in der Scheda An, S. 74—88 befindliche Studien, von denen \textsc{Schering} in seiner Fußnote Werke II, S. 334 Gebrauch gemacht zu haben scheint, die sich aber ihrer allzu skizzenhaften Form wegen zur Veröffentlichung nicht eignen.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule
\vfill\noindent X$_1$.\hfill8\par
\clearpage\endgroup

\SourceLeaf{065}\NoSourceHead
\SourceGroup{X}
\HistoricTitle{ZUR THEORIE DES BIQUADRATISCHEN RESTES $1+i$.}
\HistoricCitation{[Zwei Zettel in Ec3, Kapsel 43.]}
\NumberedItem{1}
\par\indent Modulus $a+bi=p$, $b$ gerade und positiv, $aa+bb=D$.

1. Es sei $\Omega$ der Inbegriff der Zahlen $x+iy$, wo
\[
\frac{x+iy}{a+bi}=\xi+i\eta,
\]
\noindent und $\xi,\eta$ zwischen $0$ und $\tfrac12$.

2. Man theile $\Omega$ in zwei Classen $M$ und $N$, wo für $M$ $\xi-\eta$ positiv, für $N$ negativ ist, und nenne die Anzahl der in $M$ und $N$ enthaltenen Zahlen $m,n$. Man hat dann
\[
m+n=\tfrac14(D-1).
\]
\par\noindent\hspace*{\parindent}3. Der Decident von
\[
\begin{array}{rccl}
1+i&\text{ist dann}&\equiv&3m+2n\\
1-i&&\equiv&2m+n\\
-1+i&&\equiv&3n\\
-1-i&&\equiv&m
\end{array}
\]
\par\noindent\hspace*{\parindent}4. Durch Induction haben wir gefunden, dass wenn unter den Zahlen
\[
\left[\frac ab\right],\left[\frac{3a}b\right],\left[\frac{5a}b\right],\left[\frac{7a}b\right],\ldots,\left[\frac{(b-1)a}b\right]
\]
\clearpage

\SourceLeaf{066}\ArithmeticHead{59}{R}{ZUR THEORIE DES BIQUADRATISCHEN RESTES $1+i$.}
\noindent zusammen $\mu$ gerade und $\nu$ ungerade sind, man
\[
m-\mu=n-\nu
\]
\noindent haben werde, wodurch $m$ und $n$ bestimmt sind.

5. Beispiel $p=9+14i$
\[
\left[\frac9{14}\right],\left[\frac{27}{14}\right],\left[\frac{45}{14}\right],\left[\frac{63}{14}\right],\left[\frac{81}{14}\right],\left[\frac{99}{14}\right],\left[\frac{117}{14}\right]=0,\ 1,\ 3,\ 4,\ 5,\ 7,\ 8;
\]
\[
\mu=3,\ \nu=4
\]
\noindent\hspace*{\parindent}[Beispiel] $p=5+12i$
\[
\left[\frac5{12}\right],\left[\frac{15}{12}\right],\left[\frac{25}{12}\right],\left[\frac{35}{12}\right],\left[\frac{45}{12}\right],\left[\frac{55}{12}\right]=0,\ 1,\ 2,\ 2,\ 3,\ 4;
\]
\[
\mu=4,\ \nu=2.
\]
\par\noindent\hspace*{\parindent}6. Man hat $\mu+\nu=\tfrac12b$,
\[
\nu=\left[\frac ab\right]+\left[\frac{3a}b\right]+\left[\frac{5a}b\right]+\ldots-2\left[\frac a{2b}\right]-2\left[\frac{3a}{2b}\right]-2\left[\frac{5a}{2b}\right]\ldots
\]
\noindent Der erste Theil wird $=\tfrac14(a-1)b$, insofern $a$ positiv,
\[
\begin{aligned}
\nu={}&\tfrac14(a-1)b+2\left[\frac ab\right]+2\left[\frac{2a}b\right]+2\left[\frac{3a}b\right]+\ldots+2\left[\frac{\tfrac12b\mathpunct{.}a}b\right]\\
&-2\left[\frac a{2b}\right]-2\left[\frac{2a}{2b}\right]-2\left[\frac{3a}{2b}\right]-\ldots-2\left[\frac{ba}{2b}\right]\\
={}&\tfrac14(a-1)b+2\varphi(b,a)-2\varphi(2b,a)\\
={}&-\tfrac14(a-1)b-2\varphi(a,b)+2\varphi(a,2b).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Nun ist
\[
\begin{aligned}
2\varphi(a,2b)-2\varphi(a,b)&=\tfrac12(a-1)(b-1)\\
&\quad-4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-3)b}a\right]\right\}
\end{aligned}
\]
\centerline{wenn $a\equiv1\ (\mathrm{mod.}\ 4)$,}
\[
\begin{aligned}
{}={}&\tfrac12(a+1)(b-1)\\
&-4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\right\}
\end{aligned}
\]
\centerline{wenn $a\equiv3\ (\mathrm{mod.}\ 4)$,}
\noindent also
\[
\begin{array}{cll}
\equiv0\ \mathrm{mod.}\ 4,&\text{wenn $a$ von der Form}&8n+1,8n+7\\
\equiv2\ \mathrm{mod.}\ 4,&\text{wenn $a$ von der Form}&8n+3,8n+5.
\end{array}
\]
\par\vfill\noindent\hfill8*\par\clearpage

\SourceLeaf{067}\ArithmeticHead{60}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent[7.] Ferner wird
\[
\begin{aligned}
m&=\tfrac18(D-1)+\tfrac14b-\nu\\
n&=\tfrac18(D-1)-\tfrac14b+\nu.
\end{aligned}
\]
\noindent Also der Decident von $1+i$
\[
\begin{aligned}
{}&=\tfrac58(D-1)+\tfrac14b-\nu\\
&=\tfrac58(D-1)+\tfrac14ab+h,
\end{aligned}
\]
\noindent wo
\[
\begin{array}{rclllll}
h={}&0&\text{für}&a&\text{[von der]}&\text{Form}&8n+1,8n+7,\\
&2&\text{„}&\text{„}&\text{„\quad „}&\text{„}&8n+3,8n+5;
\end{array}
\]
\noindent man kann dafür auch $\dfrac{aa-1}{4}$ setzen.
\[
\begin{aligned}
\tfrac18\{5aa+5bb-5+2ab+2aa-2\}&=\tfrac18(7aa+2ab+5bb-7)\\
&\equiv\tfrac18(-aa+2ab-3bb+1),
\end{aligned}
\]
\noindent da die Differenz
\[
{}=aa+bb-1.
\]
\noindent So ist das Theorem, die obige Induction als richtig angenommen, bewiesen.
\begin{center}\textit{Grösseres Tableau der $m,n$,}\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{center}
\begin{tabular}{r|r||r|r||r|r||}
$1+2i$&1.0&$3+2i$&1.2&$5+2i$&4.3\\
$1+4i$&3.1&$3+4i$&4.2&$5+4i$&4.6\\
$1+6i$&6.3&$3+6i$&6.5&$5+6i$&9.6\\
$1+8i$&10.6&$3+8i$&9.9&$5+8i$&11.11\\
$1+10i$&13.10&$3+10i$&15.12&$5+10i$&16.15\\
$1+12i$&21.15&$3+12i$&19.17&$5+12i$&22.20\\
$1+14i$&28.21&$3+14i$&26.25&$5+14i$&27.28\\
$1+16i$&36.28&$3+16i$&35.31&$5+16i$&37.33\\
$1+18i$&45.36&$3+18i$&43.40&$5+18i$&44.43\\
$1+20i$&55.45&$3+20i$&52.50&$5+20i$&54.52\\
$1+22i$&66.55&$3+22i$&64.59&$5+22i$&65.62
\end{tabular}
\par\medskip
\begin{tabular}{r|r||r|r||r|r}
$7+2i$&6.7&$9+2i$&11.10&$11+2i$&15.16\\
$7+4i$&7.9&$9+4i$&13.11&$11+4i$&18.16\\
$7+6i$&9.12&$9+6i$&14.15&$11+6i$&18.21\\
$7+8i$&16.12&$9+8i$&16.20&$11+8i$&23.23\\
$7+10i$&20.17&$9+10i$&25.20&$11+10i$&25.30\\
$7+12i$&25.23&$9+12i$&29.27&$11+12i$&36.30\\
$7+14i$&31.30&$9+14i$&34.35&$11+14i$&40.39\\
$7+16i$&38.38&$9+16i$&42.42&$11+16i$&49.45\\
$7+18i$&46.47&$9+18i$&51.50&$11+18i$&55.56\\
$7+20i$&55.57&$9+20i$&61.59&$11+20i$&66.64\\
$7+22i$&69.64&$9+22i$&72.69&$11+22i$&76.75
\end{tabular}
\end{center}\endgroup
\par\indent Eine besondere Untersuchung verdient die Anzahl der geraden und ungeraden [Zahlen] im ersten Quadranten. Sie ist respective der Zahl aller in $A$ und $B$ gleich.
\clearpage

\SourceLeaf{068}\ArithmeticHead{61}{R}{ZUR THEORIE DES BIQUADRATISCHEN RESTES $1+i$.}
\begin{center}
\begin{tikzpicture}[x=.75cm,y=.75cm,line width=.4pt]
\draw (0,0)--(0,2)--(2,2)--(2,0)--cycle;
\draw (0,0)--(2,2);
\node at (.57,1.46) {$B$};\node at (1.46,.55) {$A$};
\node[anchor=east,inner sep=1pt] at (0,0) {$\tfrac12m$};
\node[anchor=west,inner sep=1pt] at (2,0) {$0$};
\node[anchor=west,inner sep=1pt] at (2,2) {$\tfrac12mi$};
\end{tikzpicture}
\par\smallskip Das Zeichen von $i$ ändert nichts.
\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{center}
\begin{tabular}{r|r@{\qquad}r|r@{\qquad}r|r}
$1+2i$&0.1&$5+6i$&6.9&$1+10i$&12.13\\
$3+2i$&2.1&$1+8i$&8.8&$3+10i$&14.13\\
$1+4i$&2.2&$7+4i$&8.8&$7+8i$&12.16\\
$3+4i$&2.4&$3+8i$&8.10&$11+2i$&16.15\\
$5+2i$&4.3&$9+2i$&10.11&$11+4i$&18.16\\
$1+6i$&4.5&$7+6i$&12.9&$1+12i$&18.18\\
$5+4i$&6.4&$5+8i$&10.12&$9+8i$&20.16\\
$7+2i$&6.7&$9+4i$&12.12&$7+10i$&18.19
\end{tabular}
\par\medskip
\begin{tabular}{r|r@{\qquad}r|r}
$11+6i$&20.19&$3+14i$&26.25\\
$5+12i$&20.22&$13+6i$&25.25\\
$13+2i$&22.21&\multicolumn{1}{r}{}&\\
$9+10i$&20.25&\multicolumn{1}{r}{}&\\
$11+8i$&24.22&\multicolumn{1}{r}{}&\\
$13+4i$&22.24&\multicolumn{1}{r}{}&\\
$7+12i$&24.24&\multicolumn{1}{r}{}&\\
$1+14i$&24.25&\multicolumn{1}{r}{}&
\end{tabular}
\end{center}\endgroup
\noindent Dass die Zahlen der ersten Colonne immer gerade sind, beweiset man daher, dass, wenn die Summe aller Zahlen im ersten Quadr. $=t+iu$ ist, und
\[
(a-bi)(t+iu)=T+iU
\]
\noindent gesetzt wird, man
\[
T+U=\tfrac18(pp-1)
\]
\noindent hat etc.
\NumberedItem{2}
\par\indent Das obige nur auf Induction gegründete Lemma wird durch folgendes ersetzt.

Man hat für $a,b-a$ positiv
\[
M=-P+Q-R
\]
\noindent wo
\[
\begin{aligned}
P&=\left[\frac ba\right]+\left[\frac{2b}a\right]+\left[\frac{3b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\\
&=\varphi(a,b)=\tfrac14(a-1)b-\varphi(b,a)
\end{aligned}
\]
\[
\begin{aligned}
Q&=\left[\tfrac12b+\frac a{2b}\right]+\left[\tfrac12b+\frac{3a}{2b}\right]+\left[\tfrac12b+\frac{5a}{2b}\right]+\ldots+\left[\tfrac12b+\frac{(b-1)a}{2b}\right]\\
&=\tfrac14bb+\varphi(2b,a)-\varphi(b,a)
\end{aligned}
\]
\[
\begin{aligned}
R&=\left[\frac{b+a}{b-a}\right]+\left[\frac{2(b+a)}{b-a}\right]+\left[\frac{3(b+a)}{b-a}\right]+\ldots+\left[\frac{\tfrac12(b-a-1)(b+a)}{b-a}\right]\\
&=\varphi(b-a,b+a).
\end{aligned}
\]
\clearpage

\GaussNewcommand{\GaussCrossFour}{\tikz[baseline=-.5ex,x=1em,y=1em,line width=.4pt]{\draw(.10,.10)--(.90,.60) (.10,.60)--(.90,.10);\draw(.05,.07)circle(.065) (.95,.63)circle(.065) (.05,.63)circle(.065) (.95,.07)circle(.065);}}
\SourceLeaf{069}\ArithmeticHead{62}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent Also
\[
M=\tfrac14bb-\tfrac14(a-1)b+\varphi(2b,a)-\varphi(b-a,b+a).
\]
\noindent Nun ist
\[
\begin{aligned}
\varphi(b-a,b+a)&=\varphi(b-a,2b)-\tfrac18(b-a)^2+\tfrac18\\
&=\tfrac12(b-a-1)b-\tfrac18(b-a)^2+\tfrac18-\varphi(2b,b-a)\\
&=\tfrac38bb-\tfrac14ab-\tfrac18aa-\tfrac12b+\tfrac18-\varphi(2b,b-a).
\end{aligned}
\]
\noindent Also
\[
M=\tfrac18aa-\tfrac18bb+\tfrac34b-\tfrac18+\varphi(2b,a)+\varphi(2b,b-a).
\]
\par\noindent\hspace*{\parindent}\GaussCrossFour\ Da nun $a$ ungerade und $b$ gerade ist, so wird
\[
\begin{aligned}
\varphi(2b,b-a)={}&\left[\frac{b-a}{2b}\right]+\left[\frac{3(b-a)}{2b}\right]+\left[\frac{5(b-a)}{2b}\right]+\left[\frac{7(b-a)}{2b}\right]\\
&+\ldots+\left[\frac{(b-1)(b-a)}{2b}\right]\\
&+\left[\frac{b-a}b\right]+\left[\frac{2(b-a)}b\right]+\left[\frac{3(b-a)}b\right]+\ldots+\left[\frac{\tfrac12b(b-a)}b\right],
\end{aligned}
\]
\noindent oder wenn die ersten Theile rückwärts genommen werden,
\[
\begin{aligned}
{}={}&\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\\
&+\frac{b-a-1}2+\frac{b-a-3}2+\frac{b-a-5}2+\ldots-\frac{a-1}2\\
&-\left[\frac ab\right]-\left[\frac{2a}b\right]-\left[\frac{3a}b\right]-\ldots-\left[\frac{\tfrac12ba}b\right]+1+2+3+\ldots+\tfrac12b-1.
\end{aligned}
\]
\noindent Also
\[
\begin{aligned}
\varphi(2b,a)+\varphi(2b,b-a)={}&2\left\{\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\right\}\\
&+\frac{b(b-a-1)}4
\end{aligned}
\]
\noindent und
\[
\begin{aligned}
M={}&2\left\{\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\right\}\\
&+\tfrac18(D-1)+\tfrac12b-\tfrac14ab,
\end{aligned}
\]
\[
\begin{array}{cl}
(\#)&\begin{aligned}
M&=2\varphi(2b,a)-2\varphi(b,a)+\tfrac18(D-1)+\tfrac12b-\tfrac14ab\\
&=-2\varphi(a,2b)+2\varphi(a,b)+\tfrac18(D-1)+\tfrac14ab
\end{aligned}
\end{array}
\]
\begingroup\footnotesize
\[
\begin{array}{cll}
&&\text{je nachdem}\\
(\ast)&\left\{\begin{aligned}
M&=-\tfrac12(a-1)(b-1)+4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-3)b}a\right]\right\}\quad a\equiv1\\[1.5ex]
M&=-\tfrac12(a+1)\underbrace{(b-1)+4\Bigl\{\left[\frac ba\right]}_{\displaystyle+\tfrac18(D-1)+\tfrac14ab}+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\Bigr\}\quad a\equiv3
\end{aligned}\right.&\begin{array}{l}\vphantom{\dfrac11}\\[-1ex](\mathrm{mod.}\ 4)\end{array}
\end{array}
\]
\endgroup
\clearpage

\SourceLeaf{070}\ArithmeticHead{63}{R}{ZUR THEORIE DES BIQUADRATISCHEN RESTES $1+i$.}
\par\indent Man hat auch
\[
\begin{aligned}
\varphi(a,b)+\varphi(a,2b)={}&\tfrac14(a+1)(b-1)\\
&+2\left\{\left[\frac{2b}a\right]+\left[\frac{4b}a\right]+\left[\frac{6b}a\right]+\ldots+\left[\frac{[\tfrac14a]\mathpunct{.}2b}a\right]\right\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Es sei
\[
\varepsilon=\pm1\quad\text{für}\quad a\equiv\pm1\ (\mathrm{mod.}\ 4),
\]
\noindent so ist
\[
\begin{array}{rlr}
(a-\varepsilon)b&\text{durch}&8\\
(a-\varepsilon)(a+2+\varepsilon)&\text{durch}&16\\
(a-\varepsilon)(a+3\varepsilon)[b]&\text{durch}&32
\end{array}
\]
\noindent theilbar.
\[
\begin{aligned}
M&\equiv\tfrac12(a-\varepsilon)+\tfrac18(D-1)+\tfrac14ab\\
&\equiv\tfrac12(a-\varepsilon)+\tfrac18((a+b)^2-1).
\end{aligned}
\]
\NumberedItem{3}
\par\indent Obige Formel $(\ast)$ kann auch so dargestellt werden:
\[
\begin{aligned}
M={}&\tfrac18(D-1)+\tfrac14ab+\tfrac12(a\mp1)\\
&-4\left\{\left[\frac{b+a}{2b}\right]+\left[\frac{b+2a}{2b}\right]+\left[\frac{b+3a}{2b}\right]+\ldots+\left[\frac{b+\tfrac12ba}{2b}\right]\right\}.
\end{aligned}
\]
\noindent Nemlich sogleich aus $(\#)$
\[
\begin{aligned}
M={}&\tfrac18(D-1)-\tfrac14ab+\tfrac12b\\
&+2\left[\frac a{2b}\right]+2\left[\frac{2a}{2b}\right]+2\left[\frac{3a}{2b}\right]+\ldots+2\left[\frac{\tfrac12ba}{2b}\right]\\
&+2\left[\frac{(\tfrac12b+1)a}{2b}\right]+\ldots+2\left[\frac{ba}{2b}\right]\\
&-2\left[\frac ab\right]-2\left[\frac{2a}b\right]-2\left[\frac{3a}b\right]-\ldots-2\left[\frac{\tfrac12ba}b\right]
\end{aligned}
\]
\[
\begin{aligned}
{}={}&\tfrac18(D-1)-\tfrac14ab+\tfrac12b\\
&-2\left[\frac{a+b}{2b}\right]-2\left[\frac{2a+b}{2b}\right]-2\left[\frac{3a+b}{2b}\right]-\ldots-2\left[\frac{\tfrac12(b-1)a+b}{2b}\right]\\
&-2\left[\frac{\tfrac12ba+b}{2b}\right]+2\left[\frac{(b-1)a}{2b}\right]+2\left[\frac{(b-2)a}{2b}\right]\\
&+\ldots+2\left[\frac{(\tfrac12b+1)a}{2b}\right]+2\left[\frac{ba}{2b}\right]
\end{aligned}
\]
\[
\begin{aligned}
{}={}&\tfrac18(D-1)+\tfrac14ab+2\left[\frac{a+2}4\right]\\
&-4\left\{\left[\frac{b+a}{2b}\right]+\ldots+\left[\frac{b+\tfrac12ba}{2b}\right]\right\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Die Form der Verwandlung wird wol schon von dem Zeichen \GaussCrossFour\ an mit Vortheil abgekürzt werden können. Vielleicht noch früher.
\clearpage

\SourceLeaf{071}\ArithmeticHead{64}{L}{ARITHMETIK.\quad NACHLASS.}
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Zu [1.] art. 1, 2, 3 vgl. \textit{Commentatio secunda} art. 72 (Werke II, S. 143), wo die Zeichen $m,n$ durch $g,g'$ und $D=a^2+b^2$ durch $p$ ersetzt sind. Der zu beweisende Satz steht am Ende des art. 76.

In [2.] bedeutet $M$ dasselbe, wie $m$ in [1.]. Die Ausgangsformel $M=-P+Q-R$ ist nichts anderes als der Ausdruck für $g$ als Summe größter Ganzen, von der in art. 74 ausgegangen und woraus die Formel für $M$ vor dem Zeichen \GaussCrossFour\ in völlig gleicher Weise hergeleitet wird. Die Formel für $M$ beim Zeichen $\#$ ist die Schlußformel für das $g$ des art. 74. Die weiteren Umformungen, welche für $M$ denselben Ausdruck liefern, der für $g$ in art. 75 (S. 148, Z. 2) gegeben wird, weichen von denjenigen der \textit{Commentatio secunda} ab, wo »die Form der Verwandlung schon von dem Zeichen \GaussCrossFour\ an mit Vortheil abgekürzt« wird. Da der Satz in [1.] aus einem auf Induktion gegründeten Lemma gewonnen und dieses in [2.] durch ein anderes »ersetzt« wird, ist zu vermuten, daß der Ausdruck, den \textsc{Gauss} für $g$ in art. 74 der \textit{Commentatio secunda} \textls[120]{hergeleitet} hat, ihm zur Zeit der Niederschrift dieser Betrachtungen ebenfalls nur induktorisch gewiß war; die Übereinstimmung der weiteren Entwicklungen mit denen der \textit{Commentatio secunda} aber läßt vermuten, daß sie nicht viel früheren Datums sind, als der in der letzteren gegebene \textls[120]{Beweis} des Ergänzungssatzes für $1+i$.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{072}\NoSourceHead
\SourceGroup{XI}
\HistoricTitle{[BEWEIS DES REZIPROZITÄTSSATZES FÜR DIE BIQUADRATISCHEN RESTE, DER AUF DIE KREISTEILUNG GEGRÜNDET IST.]}
\HistoricCitation{[Zettel in Ec3, Kapsel 43.]}
\NumberedItem{1}
\par\indent Im Gebiete der complexen ganzen Zahlen, $m$ complexe ungerade Primzahl, $m'$ Adjuncte, $\left[\dfrac km\right]$ diejenige der vier Einheiten $1,\ i,\ -1,\ -i$, welcher
\[
k^{\frac14(mm'-1)}
\]
\noindent nach dem Modulus $m$ congruent ist.
\[
\left(\frac kM\right)=\text{Product aller }\left[\frac km\right],
\]
\noindent indem man für $m$ sämmtliche einzelne Primfactoren [von $M$] substituirt.
\NumberedItem{2}
\noindent $p$ reelle positive Primzahl $\equiv1\ (\mathrm{mod.}\ 4)=mm'$\par
\noindent $q$ reelle positive Primzahl $\equiv1$\hspace{2em}, von $p$ verschieden und $=nn'$\par
\noindent Die reellen Theile von $m,n\equiv1\ (\mathrm{mod.}\ 4)$\par
\noindent $x$ eine unbestimmt bleibende Grösse\par
\noindent $\mathrm X=\dfrac{x^p-1}{x-1}$\par
\noindent $e$ Primitivwurzel für den Modulus $m$, und zwar eine solche dass
\[
e^{\frac14(p-1)}\equiv i\ (\mathrm{mod.}\ m)
\]
\vfill\noindent X$_1$.\hfill9\par\clearpage

\SourceLeaf{073}\ArithmeticHead{66}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent oder
\[
\left(\frac em\right)=i.
\]
\[
\begin{aligned}
x+ix^e-x^{ee}-ix^{e^3}+x^{e^4}+\text{u.\,s.\,w.}-ix^{e^{p-2}}&=T\\
x^q+ix^{qe}-x^{qee}-ix^{qe^3}+x^{qe^4}+\text{u.\,s.\,w.}-ix^{qe^{p-2}}&=U.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Dies vorausgesetzt hat man
\[
\begin{aligned}
TT&\equiv-m\bigl(x-x^e+x^{ee}-x^{e^3}+\text{u.\,s.\,w.}-x^{e^{p-2}}\bigr)\ (\mathrm{mod.}\ \mathrm X)\\
&\equiv-mV\ (\mathrm{mod.}\ \mathrm X).
\end{aligned}
\]
\noindent Folgt unmittelbar aus Anwendung der Principien (\textit{Disqu. Ar.} art. 345) unter Benützung der in der \textit{Theoria Res. Biquadr.} artt. 18—20 gegebenen Sätze[*)].

Und da bekanntlich
\[
VV\equiv p\ (\mathrm{mod.}\ \mathrm X),
\]
\noindent so wird
\[
T^4\equiv mmp\equiv m^3m'\ (\mathrm{mod.}\ \mathrm X).
\]
\par\noindent\hspace*{\parindent}Ferner ist (\textit{Disqu. Arithm.} art. 53[**)])
\[
T^q\equiv U\ (\mathrm{mod.}\ q).
\]
\par\noindent\hspace*{\parindent}Auch ist leicht zu übersehen, dass
\[
\left(\frac qm\right)U\equiv T\ (\mathrm{mod.}\ \mathrm X).
\]
\par\noindent\hspace*{\parindent}Aus der Verbindung dieser drei Sätze folgt leicht auf ähnliche Art wie \textit{Theorematis fundamentalis demonstrationes et ampliat. novae}, art. 6[***)]
\[
\left(\frac qm\right)(m^3m')^{\frac14(q-1)}\equiv1\ (\mathrm{mod.}\ q),
\]
\noindent folglich auch nach mod. $n$ und mod. $n'$.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Werke I, S. 422; II, S. 82ff.]\par
\noindent[**) Werke I, S. 43.]\par
\noindent[***) Werke II, S. 58.]\par
\endgroup\clearpage

\SourceLeaf{074}\ArithmeticHead{67}{R}{BEWEIS DES BIQUADRATISCHEN REZIPROZITÄTSGESETZES.}
\par\indent Diese beiden Congruenzen aequivaliren den Gleichungen
\[
\begin{aligned}
\left(\frac qm\right)\left(\frac mn\right)^3\left(\frac{m'}n\right)&=1\\
\left(\frac qm\right)\left(\frac m{n'}\right)^3\left(\frac{m'}{n'}\right)&=1
\end{aligned}
\]
\noindent oder was dasselbe ist
\[
\begin{aligned}
\left(\frac qm\right)\left(\frac{m'}n\right)&=\left(\frac mn\right)\\
\left(\frac qm\right)\left(\frac{m'}{n'}\right)&=\left(\frac m{n'}\right).
\end{aligned}
\]
\noindent Da nun allgemein
\[
\left(\frac{m'}n\right)\left(\frac m{n'}\right)=1,\quad\left(\frac{m'}{n'}\right)\left(\frac mn\right)=1,
\]
\noindent so wird, wenn man obige Gleichungen resp. mit $\left(\dfrac m{n'}\right)$, $\left(\dfrac mn\right)$ multiplicirt
\[
\left(\frac qm\right)=\left(\frac mn\right)\left(\frac m{n'}\right)=\left(\frac mq\right).
\]
\NumberedItem{3}
\par\indent Der zweite Fall ist, wo $q\equiv3\ (\mathrm{mod.}\ 4)$.
\[
\begin{aligned}
T&=x+ix^e-x^{ee}-ix^{e^3}+\ldots\\
T_1&=x-ix^e-x^{ee}+ix^{e^3}+\ldots\\
U&=x^q+ix^{qe}-x^{qee}-ix^{qe^3}+\ldots\\
U_1&=x^q-ix^{qe}-x^{qee}+ix^{qe^3}+\ldots
\end{aligned}
\]
\[
\left(\frac qm\right)U\equiv T\ (\mathrm{mod.}\ \mathrm X)
\]
\[
U_1\equiv T_1\left(\frac qm\right)\ (\mathrm{mod.}\ \mathrm X)
\]
\[
T^q\equiv U_1\ (\mathrm{mod.}\ q)
\]
\[
TT_1\equiv(-1)^{\frac14(p-1)}p\ (\mathrm{mod.}\ \mathrm X)
\]
\[
T^{q+1}\equiv\left(\frac qm\right)\mathpunct{.}(-1)^{\frac14(p-1)}\mathpunct{.}p\ (\mathrm{mod.}\ \mathrm X;\ q)
\]
\[
T^{q+1}\equiv\left(\frac{-q}m\right)p
\]
\par\vfill\noindent\hfill9*\par\clearpage

\SourceLeaf{075}\ArithmeticHead{68}{L}{ARITHMETIK.\quad NACHLASS.}
\[
T^4\equiv mmp
\]
\[
T^{q+1}\equiv m^{\frac12(q+1)}p^{\frac14(q+1)}\equiv\left(\frac{-q}m\right)p.
\]
\begingroup\small
\begin{center}
\begin{tabular}{@{}c@{\quad}c@{\quad}c@{}}
\multicolumn{1}{l}{Also}&\multicolumn{2}{c}{Also}\\[.7ex]
\begin{tabular}{@{}c@{}}
$m^{\frac12(q+1)}p^{\frac14(q-3)}\equiv\left(\dfrac{-q}m\right)$\\[1ex]
Erhoben zur Potenz $\tfrac12(q-1)$\\[1ex]
$m^{\frac14(qq-1)}p^{\frac18(q-3)(q-1)}\equiv\left(\dfrac{-q}m\right)^{\frac12(q-1)}$
\end{tabular}
&\multicolumn{1}{|c|}{\begin{tabular}{c}$q\equiv3\ (\mathrm{mod.}\ 8)$\\[1ex]$\left(\dfrac mq\right)\equiv\left(\dfrac{-q}m\right)$\\[1ex]\strut\end{tabular}}
&\begin{tabular}{c}$q\equiv7\ (\mathrm{mod.}\ 8)$\\[1ex]$\ast$ unten\\[1ex]?\end{tabular}
\end{tabular}
\end{center}\endgroup
\par\indent In diesem Falle wird obige Gleichung
\[
\left(\frac mq\right)\mathpunct{.}p^{\frac12(q-1)}\equiv\left(\frac{-q}m\right)^3\ (\mathrm{mod.}\ q).
\]
\noindent Zugleich aber ist allgemein (für $q\equiv3\ (\mathrm{mod.}\ 4)$)
\[
\left(\frac mq\right)^2\equiv p^{\frac12(q-1)}\ (\mathrm{mod.}\ q),
\]
\noindent woraus
\[
\left(\frac mq\right)^3\equiv\left(\frac{-q}m\right)^3
\]
\noindent also
\[
\left(\frac mq\right)=\left(\frac{-q}m\right).
\]
\noindent(Man wird $-q=k$ setzen, also
\[
\left(\frac mk\right)=\left(\frac km\right)
\]
\noindent allgemein, wenn $k$ Primzahl $\equiv1\ (\mathrm{mod.}\ 4)$, positiv oder negativ.)
\NumberedItem{4}
\par\indent Zur Anwendung auf zweigliedrige complexe Zahlen sind zuvörderst zwei Sätze zu bemerken.

1) $\left(\dfrac kl\right)=1$, wenn $k,l$ zwei reelle Zahlen ohne gemeinsamen Divisor und $l$ ungerade.
\clearpage

\SourceLeaf{076}\ArithmeticHead{69}{R}{BEWEIS DES BIQUADRATISCHEN REZIPROZITÄTSGESETZES.}
\par\indent 2) $\left(\dfrac il\right)=i^{\frac12(l-1)}$, wenn $l\equiv1\ (\mathrm{mod.}\ 4)$, also
\[
{}=(-1)^{\frac14(l-1)}.
\]
\noindent Es seien
\[
a+bi=m,\quad A+Bi=M
\]
\noindent ohne gemeinsamen Theiler; $a,A$ beide $\equiv1$.
\[
\begin{aligned}
\left(\frac{a+bi}{A+Bi}\right)\left(\frac A{A+Bi}\right)&=\left(\frac{aA+bAi+(A+Bi)(a-bi)}{A+Bi}\right)\\
&=\left(\frac{aA+bB}{A+Bi}\right)=\left(\frac{A+Bi}{aA+bB}\right)
\end{aligned}
\]
\noindent oder da
\[
\left(\frac A{A+Bi}\right)=\left(\frac{Bi}A\right)=\left(\frac iA\right)=i^{\frac12(A-1)},
\]
\noindent so wird
\[
\left(\frac mM\right)i^{\frac12(A-1)}=\left(\frac M{aA+bB}\right)
\]
\noindent und ebenso
\[
\left(\frac{M_1}{m_1}\right)i^{\frac12(a-1)}=\left(\frac{m_1}{aA+bB}\right),
\]
\noindent also multiplicirend
\[
\begin{aligned}
\left(\frac mM\right)\left(\frac{M_1}{m_1}\right)i^{\frac12(a+A-2}&=\left(\frac{Mm_1}{aA+Bb}\right)\\
&=\left(\frac{aA+bB+(aB-bA)i}{aA+bB}\right)\\
&=\left(\frac i{aA+Bb}\right)=i^{\frac12(aA+bB-1)}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Folglich
\[
\begin{aligned}
\left(\frac mM\right)\left(\frac{M_1}{m_1}\right)&=i^{\frac12(aA+bB-1-A-a+2)}=i^{\frac12((a-1)(A-1)+bB)}\\
&=i^{\frac12bB}=\varepsilon,
\end{aligned}
\]
\noindent also $\pm1$ je nachdem $\tfrac12b,\tfrac12B$ nicht beide ungerade [oder] beide ungerade. Also
\[
\left(\frac mM\right)=\varepsilon\left(\frac Mm\right)\qquad\text{W. Z. B. W.}
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Vergl. die auf diesen Beweis bezüglichen Ausführungen in dem Artikel 23 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«. \textsc{Schering} bemerkt (Göttinger Nachrichten 1879, S. 384), daß \textsc{Gauss} in einem Briefe an \textsc{Eisenstein} (wie dieser an \textsc{Riemann} und \textsc{Riemann} wieder mündlich an \textsc{Schering} mitgeteilt habe) die Grundzüge seines Beweises des biquadratischen Reziprozitätssatzes mit Hilfe der Kreisteilung angegeben haben soll; leider sind die Briefe von \textsc{Gauss} an \textsc{Eisenstein} nicht wieder aufgefunden worden.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{077}\NoSourceHead
\SourceGroup{XII}
\HistoricTitle{[ZUR GESCHICHTE DER THEORIE DER KUBISCHEN UND BIQUADRATISCHEN RESTE.]}
\begin{center}\large\textsc{Gauss} an \textsc{Sophie Germain}.\end{center}
\par\indent Votre lettre du 20 Fevrier, mais qui ne m’est parvenue que le 12 Mars,
a été pour moi la source d’autant de plaisir que de surprise. Combien l’acquisition
d’une amitié aussi flateuse et précieuse est-elle douce à mon coeur.
L’interêt vif, que Vous avez pris à mon sort pendant cette guerre funeste merite
la plus sincere reconnoissance. Assurément, Votre lettre au Général
\textsc{Pernety} m’eût été fort utile, si j’avois été dans le cas d’avoir recours à une
protection specielle de la part du gouvernement françois. Heureusement les
evenemens et les suites de la guerre ne m’ont pas touché de trop près jusqu’ici,
bienque je sois persuadé, qu’elles auront une grande influence sur le plan futur
de ma vie. Mais comment Vous décrire mon admiration et mon étonnement,
en voïant se métamorphoser mon correspondant estimé Mr. \textsc{Leblanc} en cet
illustre personnage, qui donne un exemple aussi brillant de ce que j’aurois
peine de croire. Le goût pour les sciences abstraites en general et surtout
pour les mysteres des nombres est fort rare: on ne s’en étonne pas; les charmes
enchanteurs de cette sublime science ne se decelent dans toute leur beauté
qu’à ceux qui ont le courage de l’approfondir. Mais lorsqu’une personne de
ce sexe, qui, par nos moeurs et par nos prejugés, doit rencontrer infiniment
plus d’obstacles et de difficultés, que les hommes, à se familiariser avec ces
recherches epineuses, sait neanmoins franchir ces entraves et penetrer ce
qu’elles ont de plus caché, il faut sans doute, qu’elle ait le plus noble courage,
des talens tout à fait extraordinaires, le génie superieur. En effet rien
ne pourroit me prouver d’une maniere plus flateuse et moins equivoque, que
\clearpage
\SourceLeaf{078}\ArithmeticHead{71}{R}{GAUSS AN SOPHIE GERMAIN.}
\noindent les attraits de cette science, qui a embelli ma vie de tant de jouissances, ne
sont pas chimeriques, que la predilection, dont Vous l’avez honorée.

Les notes savantes, dont toutes Vos lettres sont si richement remplies,
m’ont donné mille plaisirs. Je les ai étudiées avec attention, et j’admire la
facilité, avec laquelle Vous avez penetré toutes les branches de l’Arithmetique,
et la sagacité avec laquelle Vous les avez su generaliser et perfectionner. Je
Vous prie d’envisager comme une preuve de cette attention, si j’ose ajouter
une remarque à un endroit de Votre derniere lettre. Il me semble, que la
proposition inverse, savoir »\textls[100]{si la somme des puissances }$n^{\mathrm{emes}}$\textls[100]{ de deux
nombres quelconques est de la forme }$hh+nff$\textls[100]{, la somme de ces nombres
eux-mêmes sera de la meme forme}« est enoncée un peu trop generalement.
Voici un exemple où cette règle est en défaut:
\[
\begin{gathered}
15^{11}+8^{11}=8649755859375+8589934592={}\\
8658345793967=1595826^2+11\mathpunct{.}745391^2
\end{gathered}
\]
\noindent Neanmoins $15+8=23$ ne peut se reduire sous la forme $xx+11yy$.

Il en est de même de la proposition: \textls[100]{si l’un des facteurs de la formule }
$yy+nzz$ \textls[100]{(}$n$\textls[100]{ étant un nombre premier) est de la forme }$(1,0,n)$\textls[100]{,
l’autre appartient necessairement à la meme forme.} Votre demonstration
ne prouve que ce, qu’aucune autre forme \textls[100]{indéfinie}, que telle qui
est equivalente à $(1,0,n)$, multipliée par la forme $(1,0,n)$, ne peut donner le
produit $(1,0,n)$, mais cette demonstration ne s’étend pas sur les nombres
\textls[100]{définis}. Soit, pour le déterminant $-n$, $C$ une classe de formes, quelconque
mais ni equivalente à la principale, ni à une autre classe \textls[100]{anceps}, soit $D$
la classe resultante de la duplication de $C$ (qui sera differente de la principale),
enfin soit $D'$ la classe opposée à $D$. Il s’ensuit, que de la composition
de $C+C+D'$ résulte la classe principale. Ainsi si les deux nombres $f,g$
peuvent être representés par une forme de la classe $C$, et le nombre $h$ par
une forme de la classe $D'$, le produit $fg\times h$ peut se reduire à $(1,0,n)$; mais
il est facile [de voir] que $fg$ ne se reduit pas seulement à $D$ ou $D'$ mais aussi à
$(1,0,n)$. Nous avons donc ici le cas, qu’un facteur $fg$, et le produit $fg\mathpunct{.}h$ sont
de la forme $(1,0,n)$, sans que pourtant l’autre facteur y appartienne nécessairement.
Au reste on voit facilement que le premier facteur doit être composé,
\clearpage
\SourceLeaf{079}\ArithmeticHead{72}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent sans cela la proposition serait juste. Dans l’exemple ci dessus le facteur
$\dfrac{15^{11}+8^{11}}{23}$ enveloppe le diviseur $67$.

Depuis cinq ans des travaux astronomiques — auxquels pour le dire en
passant je dois surtout l’heureuse situation, dont j’ai joui pendant la vie de
notre duc, le victime malheureux de son attachement fidel à la maison de
Prusse — m’ont empeché de me delivrer autant qu’auparavant à ma predilection
pour l’Arithmetique et les autres branches de l’analyse. Je n’ai pas
pourtant negligé celle ci tout à fait. Tout au contraire j’ai rassemblé peu à
peu un grand nombre de recherches, qui un jour fourniront un autre volume
— sinon deux — certainement pas moins interessant que le premier. Même
dans le dernier hiver j’ai reussi à y ajouter une branche entierement nouvelle.
C’est la theorie des residus cubiques et des residus biquarrés, portée à un
degré de perfection égal à celui, qu’a atteint la theorie des residus quarrés.
Je mets cette theorie, qui repand un nouveau jour sur les residus quarrés
parmi les recherches les plus curieuses donc je me sois jamais occupé. Je
ne saurais Vous en donner une idée sans écrire un Memoire expres. Voici
pourtant quelque theoreme special, qui pourra servir d’un petit echantillon.

I. Soit $p$ un nombre premier de la forme $3n+1$. Je dis, que $2$ (c. à. d.
$+2$ et $-2$) est residu cubique de $p$, si $p$ se reduit à la forme $xx+27yy$;
que $2$ est Non-residu cubique de $p$, si $4p$ se reduit à cette forme. P. E. 7.
13. 19. 31. 37. 43. 61. 67. 73. 79. 94. Vous ne trouveres que $31=4+27$,
$43=16+27$, et $2\equiv4^3\ (\mathrm{mod.}\ 31)$, $2\equiv(-9)^3\ (\mathrm{mod.}\ 43)$.

II. Soit $p$ un nombre premier de la forme $8n+1$. Je dis que $+2$ et
$-2$ seront residus ou non-residus biquarrés de $p$, suivant ce que $p$ est ou
n’est pas de la forme $xx+64yy$. Par ex. parmi les nombres 17. 41. 73. 89.
97. 113. 137 Vous ne trouves que $73=9+64$, $89=25+64$, $113=49+64$,
et $25^4\equiv2\ (\mathrm{mod.}\ 73)$, $5^4\equiv2\ (\mathrm{mod.}\ 89)$, $20^4\equiv2\ (\mathrm{mod.}\ 113)$.

Les demonstrations de ces theoremes et de ceux qui sont plus generaux
sont intimement liées à des recherches delicates. — Voici une autre proposition
relative aux residus quarrés, dont la demonstration est moins cachée: je ne
l’ajoute pas, pour ne pas Vous derober le plaisir de la developper Vous-même,
si Vous la trouveres digne d’occuper quelques momens de Votre loisir.
\clearpage
\SourceLeaf{080}\ArithmeticHead{73}{R}{GAUSS AN SOPHIE GERMAIN.}
\par\indent Soit $p$ un nombre premier. Soient les $p-1$ nombres inferieurs à $p$ partagés
en deux classes
\[
\begin{aligned}
A\;&.\ .\ .\ .\ .\ .\ .\ .\ .\;1,2,3,4,\ldots,\tfrac12(p-1)\\
B\;&.\ .\ .\ .\ .\ .\ .\ .\ .\;\tfrac12(p+1),\ \tfrac12(p+3),\ \tfrac12(p+5),\ldots,p-1.
\end{aligned}
\]
\noindent Soit $a$ un nombre quelconque non-divisible par $p$. Multipliés tous les nombres
$A$ par $a$; prenés en les moindres residus selon le module $p$, soient,
entre ces residus, $\alpha$ appartenants à $A$ et $\beta$ appartenants à $B$ de sorte que
$\alpha+\beta=\tfrac12(p-1)$. Je dis, que $a$ est residu quarré de $p$ lorsque $\beta$ est pair,
non-residu lorsque $\beta$ est impair.

On peut tirer de cette proposition plusieurs consequences très remarquables;
entre-autres, elle donne le moïen d’etendre l’induction, par laquelle
on rassemble des cas speciels du theoreme fondamental \textls[100]{aussi loin qu’on
veut}, ce qui ne pourroit se faire par les methodes exposés art. 116—124[*)].

J’ai donné dans mon ouvrage deux demonstrations rigoureuses de ce fameux
theoreme et j’en possede encore \textls[100]{trois autres} toutes entierement differentes
entre elles; deux d’entre elles même peuvent être conduites de deux differentes
manieres chacune: ainsi je pourrois soutenir que je peus le demontrer de
\textls[100]{sept} manieres differentes. Les autres demonstrations que je prefererois pour
l’elegance aux deux données dans mon ouvrage seront publiées aussitot que
j’y trouverai l’occasion. A Propos, dans la premiere demonstration qui se
trouve dans la IV. section il s’est glissé une faute legere que je n’ai aperçue,
qu’apres que je ne pouvois plus l’indiquer. Il faut donc faire la correction
suivante.

p. 146 (cas (4)) l. 21 lisés comme il suit: »Facile vero perspicitur, ex
ista aequatione deduci posse haec $a'pRh\ldots(\alpha)$, $\pm ahRa'\ldots(\beta)$, $\pm ahRp\ldots(\gamma)$.
Ex $(\alpha)$ sequitur, perinde ut in (2), $h$ vel utriusque $a'$, $p$ vel neutrius residuum
esse. Sed casus prior ideo est impossibilis, quod ex $hRa'$ et $(\beta)$ sequeretur
$aRa'$ contra hypoth. Quamobrem necessario est $hNp$ adeoque, per $(\gamma)$, $aNp$.
Q. E. D.«[**)]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Werke I, S. 87—94.]\par
\noindent[**) Werke I, S. 108 ist die Stelle nach der Anmerkung berichtigt, die \textsc{Gauss} dem art. 2 der Abhandlung \textit{Theorematis arithmetici demonstratio nova}, Comm. Soc. Reg. scient. Gotting. 16, 1808; Comm. classis mathem. ad annos 1801—1805, S. 70 beigefügt hat; vergl. Werke I, S. 477.]\par
\endgroup
\noindent X$_1$.\hfill10\par\clearpage
\SourceLeaf{081}\ArithmeticHead{74}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent Au reste à la page 144 il se trouve une faute d’impression non-indiquée,
savoir art. 139 ligne 3 au lieu de $\pm aNp$ il faut lire $\pm aRp$[*)].

J’aurois repondu plus tot à Votre lettre, mais la decouverte d’une nouvelle
planete par M. \textsc{Olbers} m’a un peu distrait. Par le premier essai que
j’ai fait sur son orbite, je trouve son mouvement considerablement plus vite
que celui de Cérès, Pallas et Junon, savoir $978''$ par jour. L’inclinaison de
l’orbite de $7^0\,6'$. L’excentricite 0,1. Cette planete a beaucoup plus de clarté
que Cérès, Pallas et Junon, et j’espere la trouver parmi les observations de
l’histoire celeste, peut être même parmi celles de \textsc{Flamsteed}. Je viens
d’achever un ouvrage etendu sur les methodes, qui me sont propres, à determiner
les orbites des planetes. Mais quoique je l’aie ecrit en allemand, je
trouve beaucoup de difficulté d’y engager un libraire.

La guerre a suspendu tout commerce, plusieurs de nos plus grands libraires
l’ont refusé. Je suis à present à traiter avec un autre qui se montre un peu
plus courageux. S’il trouvera son conte à cette entreprise, peut être il sera
encouragé par-là à risquer la publication d’un second volume de mes \textit{disquisitiones}.

Continuez, Mademoiselle, de me favoriser de Votre amitié et de Votre
correspondance, qui font mon orgueil, et soïes persuadée, que je suis et serai
toujours avec la plus haute estime
\begin{flushright}
Votre plus sincère admirateur\\
\textsc{Ch. Fr. Gauss.}
\end{flushright}
\noindent\begin{tabular}{c}Bronsvic ce 30 April 1807\\jour de ma naissance.\end{tabular}
\ClosingRule

\begin{center}\large\textsc{Gauss} an \textsc{Olbers}.\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 376, 377.]}
\begin{flushright}Braunschweig, 1807 Juli 21.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent Bei meiner Rückkunft habe ich hier einige Briefe aus Paris vorgefunden
von \textsc{Bouvard}, \textsc{Lagrange} und \textsc{Sophie Germain} .\ .\ .\ .\quad Meinen Brief hat \textsc{Lagrange}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent[*) Werke I, S. 107 ist dieser Druckfehler berichtigt.]\par\endgroup
\clearpage
\SourceLeaf{082}\ArithmeticHead{75}{R}{GAUSS AN OLBERS.}
\noindent wirklich, wie er selbst schreibt[*)], sogleich im \textls[100]{Institut} und \textls[100]{Bureau
des Longitudes} vorgelesen .\ .\ .\ .\ .

\textsc{Lagrange} interessirt sich noch mit vieler Wärme für die Astronomie
und höhere Arithmetik; die beiden Probe-Theoreme (in welchen Primzahlen
2 ein kubischer oder ein biquadratischer Rest ist), die ich auch Ihnen vor
einiger Zeit mittheilte, hält er für »ce qu’il peut y avoir de plus beau et de
plus difficile à demontrer«. Aber die \textsc{Sophie Germain} hat mir die Beweise
derselben geschickt; noch habe ich sie zwar nicht durchgehen können, ich
glaube aber, dass sie gut sind; wenigstens hat sie die Sache von der rechten
Seite angegriffen, nur etwas weitläufiger sind sie als nöthig sein wird. .\ .\ .\ .
\ClosingRule
\begin{center}\large\textsc{Gauss} an \textsc{Olbers}.\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 629.]}
\begin{flushright}Göttingen, 1816 März 21.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent Für Ihre Nachrichten, die Pariser Preise betreffend, bin ich Ihnen sehr
verbunden. Ich gestehe zwar, dass das \textsc{Fermat}sche Theorem als isolirter
Satz für mich wenig Interesse hat, denn es lassen sich eine Menge solcher
Sätze leicht aufstellen, die man weder beweisen, noch widerlegen kann. Allein
ich bin doch dadurch veranlasst, einige alte Ideen zu einer \textls[100]{grossen} Erweiterung
der höheren Arithmetik wieder vorzunehmen. Freilich gehört diese
Theorie zu den Dingen, wo man nicht voraussehen kann, inwiefern es gelingen
wird, dunkel vorschwebende entfernte Ziele zu erreichen. Ein glückliches
Gestirn muss mit obwalten, und meine Lage und so vielfache abziehende
Geschäfte erlauben mir freilich nicht, solchen Meditationen so nachzuhängen,
wie in den glücklichen Jahren 1796—1798, wo ich die Hauptsachen meiner
\textit{Disquisitiones Arithmeticae} bildete. Allein ich bin überzeugt, wenn das \textls[100]{Glück}
mehr thun sollte, als ich erwarten darf, und mir einige Hauptschritte in jener
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Der Brief von \textsc{Lagrange} vom 31. Mai 1807 ist abgedruckt \textit{Oeuvres de Lagrange} t. XIV, 1892, S. 298.]\par
\endgroup
\noindent\hfill10*\par\clearpage
\SourceLeaf{083}\ArithmeticHead{76}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent Theorie glücken, auch der \textsc{Fermat}sche Satz nur als eines der am wenigsten
interessanten Corollarien dabei erscheinen wird.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .
\ClosingRule
\begin{center}\large\textsc{Gauss} an \textsc{Bessel}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 246.]}
\begin{flushright}Göttingen 23. December 1816.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent Seit mehreren Monaten sind es gewisse Untersuchungen aus der höheren
Arithmetik, auf die ich wiederum zurückgekommen bin, und die mich schon
seit beinahe 12 Jahren geplagt haben. Sie gehören zu der Gattung derjenigen,
wo man nicht im voraus sagen kann: dies will ich thun, sondern wo, vielleicht
nach 999 misslungenen Versuchen, eine glückliche 1000-te Combination
zum Ziele führt. Jetzt habe ich zwar das Ziel erreicht, doch immer noch
auf einem nicht genug kurzen Wege. Der Gegenstand ist die Theorie der
biquadratischen Reste, deren ich vielleicht schon mehrere Male gegen Sie
erwähnt habe. Auch diess Brüten über einer Sache, ohne dass mittheilbare
Resultate daraus hervorgehen, hat mich in anderen Dingen und besonders in
meiner Correspondenz zurückgesetzt. Ich werde jetzt nur soviel davon aufschreiben,
dass die neuen noch in der Luft schwebenden Ideen wenigstens
meinem Gedächtniss erhalten werden.
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Der hier in der ursprünglichen Schreibung wiedergegebene Brief an \textsc{Sophie Germain} ist zuerst 1879
von dem Fürsten B. \textsc{Boncompagni} als Autographie veröffentlicht worden. Die Urschrift befindet sich jetzt
im \textsc{Gauss}archiv, während zwei frühere und ein späterer Brief von \textsc{Gauss} an dieselbe Empfängerin in der
\textls[100]{Bibliothèque nationale} zu Paris aufbewahrt werden. Die Briefe der \textsc{Sophie Germain} an \textsc{Gauss} sind
veröffentlicht unter dem Titel: \textit{Cinq lettres de Sophie Germain à Charles Frédéric Gauss publiées par
B. Boncompagni d’après les originaux possédés par la Société Royale des sciences à Göttingen. Berlin 1880.}
Über die Bedeutung des hier abgedruckten Briefes vom 30. April 1807 vgl. E. \textsc{Schering}, Göttinger Nachrichten
1879, S. 381ff.

Die Nachricht, auf die sich \textsc{Gauss} in dem Schreiben an \textsc{Olbers} vom 21. März 1816 bezieht, ist
in einem Briefe vom 7. März 1816 enthalten, den \textsc{Olbers} aus Bremen an \textsc{Gauss} gerichtet hat*). Sie betrifft
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent*) W. \textsc{Olbers}, Sein Leben und seine Werke II, 1, S. 626.\par
\clearpage
\SourceLeaf{084}\ArithmeticHead{77}{R}{BEMERKUNG.}
\noindent eine von der Pariser Akademie für 1818 gestellte Preisaufgabe, von der \textsc{Olbers} schreibt: [sie] »scheint mir
recht für Sie geschaffen, lieber \textsc{Gauss}.« Die Aufgabe lautet, soweit sie hier in Betracht kommt, in der
\textsc{Olbers}schen Übersetzung wie folgt:

».\ .\ . Nun ist also nur noch das andere Theorem zu beweisen: \textls[100]{Daß es nämlich keine Potenz
außer dem Quadrat gibt, die in zwei andere Potenzen von demselben Grade zerlegt
werden könne.}«
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{085}\NoSourceHead
\HistoricTitle{[ZUR THEORIE DER FORMEN.]}
\SourceGroup{I}
\HistoricTitle{[ÜBER POLYGONALZAHLEN.]}
\HistoricCitation{[Eintragung im \textsc{Leiste}*), S. 68.]}
\NumberedItem{1}
\par\indent Die Reihen der Polygonalzahlen lassen sich auch rückwerts fortsetzen,
und dadurch kommt man bei allen, die Trigonalzahlen und Quadratzahlen
ausgenommen, auf Zahlen, welche von den übrigen ganz verschieden sind.
\begin{center}Pentagonalzahlen\end{center}
\[
100,\ 77,\ 57,\ 40,\ 26,\ 15,\ 7,\ 2,\ 0,\ 1,\ 5,\ 12,\ 22,\ 35,\ 51,\ 70,\ 92,\ 117\ldots
\]
\begin{center}Hexagonalzahlen\end{center}
\[
105,\ 78,\ 55,\ 36,\ 21,\ 10,\ 3,\ 0,\ 1,\ 6,\ 15,\ 28,\ 45,\ 66\ldots
\]
\NumberedItem{2}
\par\indent Jede Zahl besteht aus drei Trigonalzahlen.
\par\noindent\hspace*{\parindent}\begin{tabular}{@{}lclcl@{}}
Jede Zahl der Form&$8n+1$&drei&$\square$&$i,pp,pp;\ i,pi,pi$ —\\
&$8n+3$&drei&$\square$&$i,i,i$ —\\
&$8n+5$&drei&$\square$&$i,pp,pi$ —\\
&$8n+7$&vier&$\square$&$i,i,i,pi$ —
\end{tabular}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Gemeint ist das durchschossene Exemplar von \textsc{Chr. Leiste}, \textit{Die Arithmetik und Algebra}, Wolfenbüttel 1790, das \textsc{Gauss} besessen und dessen Durchschußblätter er von 1796 an bis über 1797 hinaus zu wissenschaftlichen Aufzeichnungen benutzt hat. Die Seitenzahl bezieht sich auf die Seite des Leistetextes, der gegenüber sich die \textsc{Gauss}sche Aufzeichnung befindet.]\par
\endgroup\clearpage
\SourceLeaf{086}\ArithmeticHead{79}{R}{ÜBER POLYGONALZAHLEN.}
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Die vorstehende Aufzeichnung bezieht sich auf den S. 68 stehenden Text des \textsc{Leiste}schen Werkes,
der von den Polygonalzahlen handelt. Solche zum Text gehörige Bemerkungen finden sich auf den Durchschußblättern nur sehr spärlich; wir haben außer der hier abgedruckten noch zu den Seiten 9, 36, 37, 44,
105, 108 welche bemerkt.

Vergl. zu der vorstehenden Aufzeichnung die Tagebuchaufzeichnungen Nr. 17 und 18 vom 3. und
10. Juli 1796 und die darauf bezüglichen Bemerkungen in dem Artikel 12 des \textsc{Bachmann}schen Aufsatzes
»Über \textsc{Gauss}' zahlentheoretische Arbeiten«. Es bedeutet:
\begin{center}\begin{tabular}{rl}
$i$&impar,\\
$pp$&pariter par,\\
$pi$&pariter impar.
\end{tabular}\end{center}
\par\indent Die »series numerorum pentagonalium retro continuata« findet sich schon bei \textsc{Euler} in der Abhandlung \textit{Observatio de summis divisorum}, Novi Comment. Acad. Petrop. 5 (1754/5) 1760, S. 64, Opera omnia,
ser. I, vol. 2, S. 380; er gibt die Zahlen 2, 7, 15, 26, 40, 57, 77, 100, 126.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{087}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[ÜBER DIE ANZAHL DER ZERLEGUNGEN EINER PRIMZAHL IN DREI QUADRATE.]}
\HistoricCitation{[Ein Zettel in Ea 5, Kapsel 40.]}
\par\indent Wenn $A$ eine Primzahl ist, so gibt es so viele Formen der Divisoren
$4n+1$ von $\square+A\square$ als es verschiedene Arten gibt $A$ in drei Quadrate zu
zerlegen.
\par\medskip\noindent\hspace*{\parindent}\textls[100]{Bew[eis.]}
\par\noindent\hspace*{\parindent}1.\quad\textit{Eine jede Zerlegung von $A$ in drei Quadrate gibt eine Form oder einen Multiplicator.}

Ist nemlich
\[
A=aa+bb+cc,
\]
\noindent so erhält man dadurch den Multiplicator $aa+bb$ bei $\dfrac{ca}{b}$ oder $\dfrac{cb}{a}$. —
\[
aa+bb;\ aa+cc;\ bb+cc
\]
\noindent sind verbunden und geben folglich nur eine Form.
\par\noindent\hspace*{\parindent}2.\quad\textit{Jeder Multiplicator gibt eine Zerlegung von $A$.}

Man darf voraussetzen, dass das von allen Zahlen kleiner als $A$ gilt
(vermöge der Depressionsmethode), dass also der Multiplicator $(=\triangle)=mm+nn+pp$, so dass $mm+nn$ ein Multiplicator von $A$ oder
\[
(mm+nn)A=xx+(mm+nn+pp)yy
\]
\noindent also
\[
A=yy+\frac{ppyy+xx}{mm+nn}=yy+zz+ww.
\]
\clearpage
\SourceLeaf{088}\ArithmeticHead{81}{R}{ZERLEGUNGEN EINER PRIMZAHL IN DREI QUADRATE.}
\noindent Beide Sätze gelten nicht bloss von Primzahlen, sondern auch von zusammengesetzten. (Zus. $(zz+ww)(mm+nn+pp)=xx+App.$)

3.\quad Es bleibt uns also zu beweisen übrig, dass wenn $A$ eine Primzahl
ist, kein Multiplicator (im eingeschränkten Sinne) zu mehr als einer Zerlegung
gehören könne. Bei zusammengesetzten Zahlen ist dies nicht immer der Fall,
z. B. die Zerlegungen von 185 in
\[
4+81+100\ \text{und}\ 36+49+100
\]
\noindent geben einen Multiplicator 85 bei $\dfrac{10\mathpunct{.}9}{2}$ und $\dfrac{10\mathpunct{.}7}{6}$, beide gleich 45. Der kleinste
Multiplicator ist 9, so dass
\[
1\mathpunct{.}2+2\mathpunct{.}9-2\mathpunct{.}10=0\ \text{und}\ 1\mathpunct{.}6+2\mathpunct{.}7-2\mathpunct{.}10=0.
\]
\par\noindent\hspace*{\parindent}4.\quad Es sei also
\[
A=aa+bb+cc=a'a'+b'b'+c'c'
\]
\noindent und beide Zerlegungen sollen zusammenhangende Multiplicatoren geben, also
\[
(aa+bb)(a'a'+b'b')=\square+A\square
\]
\noindent oder wenn
\[
\begin{gathered}
a'a'+b'b'=mm+nn+pp=\triangle,\\
am+bn+cp=0
\end{gathered}
\]
\noindent (weil
\[
a'a'+b'b'=(aa+bb)xx+2qxy+ryy=\square+\square+\square).
\]
\par\noindent\hspace*{\parindent}Daher müsste sein
\[
(mm+nn)A=\square+\triangle\square,
\]
\noindent und
\[
mm+nn=\square+\triangle\square
\]
\noindent (weil $A=\square+\triangle\square$ eine Primzahl), welches nur möglich ist, wenn
\[
mm+nn=\square;
\]
\noindent wir müssen also gegenwärtig setzen
\[
a'a'+b'b'=ff+gg,
\]
\par\vfill\noindent X$_1$.\hfill11\par\clearpage
\SourceLeaf{089}\ArithmeticHead{82}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent so dass
\[
af+bg=0,
\]
\noindent also wenn
\[
\begin{gathered}
\frac ab=\frac{\mu t}{\mu u},\\
f=\nu u;\ g=\nu t,
\end{gathered}
\]
\noindent und so hätten wir endlich für $A$ die beiden Zerlegungen
\[
\mu\mu tt+\mu\mu uu+cc
\]
\noindent und
\[
\nu\nu tt+\nu\nu uu+c'c',
\]
\noindent welches nicht sein kann, wenn $A$ eine Primzahl ist; daher
\[
\mu=\nu
\]
\noindent und beide Zerlegungen dieselben sind.
\begin{center}\textls[100]{Erläuterungen.}\end{center}
\par\indent 1) Wenn $aa+bb$ und $a'a'+b'b'\ (=\triangle)$ zusammenhangen, so ist
\[
(aa+bb)\triangle=xx+(aa+bb+cc)yy,
\]
\noindent woraus sogleich eine Zerlegung von $\triangle$ in drei Quadrate folgt, wovon das
eine $=yy$. Man wird leicht finden, dass diese Quadrate
\[
mm+nn+pp
\]
\noindent von der Art sind, dass
\[
am+bn+cp=0.
\]
\par\noindent\hspace*{\parindent}2) Wenn
\[
aa'+bb'+cc'=0,
\]
\noindent so kann man allemal setzen
\[
(aa+bb+cc)(a'a'+b'b')=AA+(a'a'+b'b'+c'c')BB
\]
\noindent und
\[
(a'a'+b'b'+c'c')(aa+bb)=A'A'+(aa+bb+cc)B'B';
\]
\noindent man setze
\[
B=c;\ B'=c'\ \text{und}\ A=ab'-a'b=A'.
\]
\ClosingRule\clearpage

\SourceLeaf{090}\ArithmeticHead{83}{R}{ZERLEGUNGEN EINER PRIMZAHL IN DREI QUADRATE.}
\begin{center}\textit{Additamentum:}\par\medskip
Numerorum non primorum in terna quadrata distributio.\end{center}
\begin{center}\begin{tabular}{@{}rl@{}}
\textbf{10}&9, 1 $\vert$\\
\textbf{18}&9, 9 — 16, 1, 1 $\vert$\\
\textbf{21}&16, 4, 1 $\vert$\\
\textbf{22}&9, 9, 4 $\vert$\\
\textbf{25}&16, 9 $\vert$\\
\textbf{26}&25, 1 — 16, 9, 1 $\vert$\\
\textbf{27}&9, 9, 9 — 25, 1, 1 $\vert$\\
\textbf{30}&25, 4, 1 $\vert$\\
\textbf{33}&25, 4, 4 — 16, 16, 1 $\vert$\\
\textbf{34}&25, 9 — 16, 9, 9 $\vert$\\
\textbf{35}&25, 9, 1 $\vert$\\
\textbf{38}&36, 1, 1 — 25, 9, 4 $\vert$\\
\textbf{42}&25, 16, 1 $\vert$\\
\textbf{45}&36, 9 — 25, 16, 4 $\vert$\\
\textbf{46}&36, 9, 1 $\vert$\\
\textbf{49}&36, 9, 4 $\vert$\\
\textbf{50}&49, 1 — 25, 25 — 25, 16, 9 $\vert$\\
\textbf{51}&49, 1, 1 — 25, 25, 1 $\vert$\\
\textbf{54}&49, 4, 1 — 36, 9, 9 $\vert$\\
\textbf{57}&49, 4, 4 — 25, 16, 16 $\vert$\\
\textbf{58}&49, 9 $\vert$\\
\textbf{62}&49, 9, 4 — 36, 25, 1 $\vert$\\
\textbf{65}&64, 1 — 49, 16 — 36, 25, 4 $\vert$\\
\textbf{66}&64, 1, 1 — 49, 16, 1 — 25, 25, 16 $\vert$
\end{tabular}\end{center}
\begin{center}\textit{Selecta}\end{center}
\begin{center}\begin{tabular}{@{}rl@{}}
\textbf{205}&196, 9 — 169, 36 — 144, 36, 25 $\vert$\\
\textbf{221}&196, 25 — 196, 16, 9 — 169, 36, 16 — 121, 100 — 121, 64, 36 $\vert$
\end{tabular}\end{center}
\par\bigskip\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\indent Diese Aufzeichnung von \textsc{Gauss} ist wohl als ein früher Anlauf zu dem Ziele zu betrachten, welches
er mit seinem berühmten Satze im art. 291 der \textit{Disquisitiones Arithmeticae} erreicht hat. Nach der Ausdrucksweise jener Zeit heißt Teiler von $x^2+Ay^2$ jede Primzahl $\Delta$, von der ein Vielfaches durch die Form
darstellbar, für welche also $M\Delta=x^2+Ay^2$ ist, allgemeiner eine quadratische Form $\Delta x^2+2qxy+ry^2$
mit der Determinante $-A$, deren erster Koeffizient gleich $\Delta$ und durch welche dann auch der Multiplikator $M$ darstellbar ist. Ist $\Delta=4n+1$, so folgt wegen $\left(\dfrac{-A}{\Delta}\right)=1$ auch $\left(\dfrac\Delta A\right)=1$ und
\[
(-1)^{\frac{\Delta-1}{2}}=1,
\]
\noindent die Form gehört also zum Hauptgeschlecht. Bei solcher Deutung würde der \textsc{Gauss}sche Satz also lauten:
\textls[100]{Wenn }$A$\textls[100]{ Primzahl ist, so gibt es soviel Formen} (Klassen) \textls[100]{des Hauptgeschlechts, als es verschiedene Arten gibt, }$A$\textls[100]{ in drei Quadrate zu zerlegen}, eine Aussage, die nicht ganz zutreffend wäre.

Bei dem Versuche, den Beweisgang aufzuklären, werde auch $A=4n+1$ vorausgesetzt.

\textls[100]{Zu 1.} Ist $A=a^2+b^2+c^2$ und $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$, so wird
\[
x^2+Ay^2=x^2+(a^2+b^2+c^2)y^2
\]
\noindent für $x=ac$, $y=b$ resp. $x=bc$, $y=a$ gleich
\[
(a^2+b^2)(b^2+c^2)\ \text{resp.}\ (a^2+b^2)(a^2+c^2),
\]
\par\vfill\noindent\hfill11*\par\clearpage
\SourceLeaf{091}\ArithmeticHead{84}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent zu jeder Zerlegung von $A$ gehört also ein Teiler $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$ und eine Form
\[
(a^2+b^2)x^2+2qxy+ry^2
\]
\noindent mit der Determinante $-A$, durch welche auch die andern Teiler $b^2+c^2$, $a^2+c^2$, darstellbar sind; diese
drei \textls[100]{verbundenen} oder \textls[100]{zusammenhängenden} Teiler oder Multiplikatoren geben also nur eine Form.
\par\noindent\hspace*{\parindent}\textls[100]{Zu 2.} Ist $\Delta$ Primteiler von der Form $4n+1$ von $x^2+Ay^2$ d. h.
\[
M\mathpunct{.}\Delta=x^2+Ay^2,
\]
\noindent so ist wegen $\left(\dfrac{-A}{\Delta}\right)=1$ auch $\left(\dfrac{-\Delta}{A}\right)=1$ also auch
\[
N\mathpunct{.}A=x^2+\Delta y^2.
\]
\noindent Gilt nun die Behauptung in 2. für die Primzahl $\Delta$, so entspricht dem Theiler $A=4n+1$ eine Zerlegung
\begin{equation*}\Delta=m^2+n^2+p^2\tag*{(1)}\end{equation*}
\noindent und der Multiplikator $N=m^2+n^2$. Demnach findet sich
\begin{equation*}(m^2+n^2)A=x^2+(m^2+n^2+p^2)y^2\tag*{(2)}\end{equation*}
\noindent oder
\[
A=\frac{x^2+p^2y^2}{m^2+n^2}+y^2,
\]
\noindent also eine Zerlegung von $A$ in drei Quadrate
\begin{equation*}A=a^2+b^2+c^2,\tag*{(3)}\end{equation*}
\noindent wenn man schreibt $y=c$ und
\[
x^2+p^2c^2=(m^2+n^2)(a^2+b^2)=(an-bm)^2+(am+bn)^2
\]
\noindent d. i.
\[
x^2=(an-bm)^2,\quad p^2c^2=(am+bn)^2,
\]
\noindent woraus
\[
(am+bn+cp)(am+bn-cp)=0
\]
\noindent also bei passender Bezeichnung der Basen der Quadrate und Wahl ihrer Vorzeichen
\begin{equation*}am+bn+cp=0\tag*{(4)}\end{equation*}
\noindent hervorgeht. Ferner nimmt die Gleichung (2) die Gestalt an
\begin{equation*}(m^2+n^2)(a^2+b^2+c^2)=(an-bm)^2+(m^2+n^2+p^2)c^2.\quad\text{—}\tag*{(5)}\end{equation*}
\noindent Wie jedoch aus dieser Betrachtung eine zum Beweise der Behauptung in 2. führende »Depressionsmethode«
zu entnehmen ist, bleibt unklar.
\par\noindent\hspace*{\parindent}\textls[100]{Zu 4.} Wären $A=a^2+b^2+c^2$ mit $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$ und $A=a'^2+b'^2+c'^2$ zwei Zerlegungen
von $A$, denen ein- und derselbe Primteiler $\Delta=4n+1$ zukäme, so bestände einerseits eine Gleichung
\[
(a^2+b^2)\Delta=x^2+Ay^2=x^2+(a'^2+b'^2+c'^2)y^2,
\]
\noindent andererseits müßte deshalb $\Delta$ nach dem Satze in 2. die Summe zweier der drei Quadrate $a'^2,b'^2,c'^2$, etwa
\[
\Delta=a'^2+c'^2
\]
\noindent sein. Aus
\[
(a^2+b^2)\Delta=x^2+Ay^2=x^2+(a^2+b^2+c^2)y^2
\]
\clearpage
\SourceLeaf{092}\ArithmeticHead{85}{R}{ZERLEGUNGEN EINER PRIMZAHL IN DREI QUADRATE.}
\noindent folgt aber (siehe 2.)
\[
\Delta=m^2+n^2+p^2,\quad am+bn+cp=0
\]
\noindent und die Gleichung (5) oder
\[
(m^2+n^2)A=x^2+\Delta y^2.
\]
\noindent Da
\[
A=b'^2+(a'^2+c'^2)=b'^2+\Delta\,1^2
\]
\noindent und $A$ Primzahl ist, so erschließt man hieraus
\[
m^2+n^2=r^2+\Delta s^2=r^2+(m^2+n^2+p^2)s^2
\]
\noindent was $s=0$ erfordert. Die Zerlegung von $\Delta$ würde also
\[
\Delta=a'^2+c'^2=r^2+p^2,
\]
\noindent dem entsprechend die Gleichung (4) die einfachere Gestalt
\[
ar+cp=0\ \text{d. i.}\ aa'+cc'=0
\]
\noindent annähme. Dies gibt die Beziehungen $a=\mu t$, $c=\mu u$, $a'=\nu t$, $c'=\nu u$, also wenn $t^2+u^2=S$ gesetzt wird, für $A$ die zwei Zerlegungen
\[
A=b^2+S\mu^2,\quad A=b'^2+S\nu^2,
\]
\noindent die mit einander identisch sein müssen, da $A$ Primzahl ist. So erhielte man $b=b'$, $\mu=\nu$ und die beiden
als verschieden vorausgesetzten Zerlegungen von $A$ würden einander gleich.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{093}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[ÜBER TERNÄRE QUADRATISCHE FORMEN.]}
\HistoricCitation{[Eintragung im \textsc{Leiste}, S. 111.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Zur Möglichkeit des Ausdrucks
\[
a\square+b=c\square
\]
\noindent wird erfordert:
\[
\begin{array}{rl}
1)&\text{dass }+bc\text{ ein Rest v. }a\text{ sei,}\\
2)&\text{dass }-ab\text{ ein Rest v. }c\text{ sei,}\\
3)&\text{dass }+ac\text{ ein Rest v. }b\text{ sei.}
\end{array}
\]
\noindent Allgemeiner, zur Möglichkeit der Gleichung
\[
a\square+b\square=c\square
\]
\noindent ist nöthig, dass
\[
\left.\begin{array}{rl}
1)&+ac\text{ Rest von }b\\
2)&-ab\text{ Rest von }c\\
3)&+bc\text{ Rest von }a
\end{array}\right\}\text{ sei.}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}Generalissime ad possibilitatem aequationis
\[
axx+byy+czz=0
\]
\noindent requiritur,
\clearpage
\SourceLeaf{094}\ArithmeticHead{87}{R}{ÜBER TERNÄRE QUADRATISCHE FORMEN.}
\noindent\hspace*{\parindent}I) ut non omnes $a,b,c$ idem signum habeant,\par
\noindent\hspace*{\parindent}II) ut
\[
\begin{array}{cccc}
&&&\shortstack{\scriptsize div. c.\\\scriptsize max.}\\
\multicolumn{1}{c|}{-bc}&\multicolumn{1}{c|}{\text{residua}}&\multicolumn{1}{c|}{a\times}&b,c\\
\multicolumn{1}{c|}{-ac}&\multicolumn{1}{c|}{\text{sint}}&\multicolumn{1}{c|}{b\times}&c,a\\
\multicolumn{1}{c|}{-ab}&\multicolumn{1}{c|}{\text{ipsorum}}&\multicolumn{1}{c|}{c\times}&a,b\\
\multicolumn{1}{c|}{\shortstack{\scriptsize a factt. suis\\\scriptsize quadratis\\\scriptsize liberati}}&\multicolumn{1}{c|}{}&\multicolumn{1}{c|}{}&
\end{array}
\]
\ClosingRule
\HistoricCitation{[Aus Scheda Ae, Varia, Julius 1800, S. 3—5.]}
\NumberedItem{3}
\begin{center}PROBLEMA.\\[6pt]
\textbf{Formam ternariam determinantis 0 in binariam transmutare.}\\[6pt]
\textit{Sol[utio] Casus I.}\end{center}
\noindent\hspace*{\parindent}Si omnes coefficientes formae adiunctae sunt 0.\par
\noindent\hspace*{\parindent}Sit proposita
\[
=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\]
\noindent habebuntque $a,a',a''$ idem signum. Sit $m$ ipsorum div. comm. max. eodem
signo acceptus, metieturque etiam ipsos $b,b',b''$. Tunc erit
\[
\begin{gathered}
axx+a'yy+a''zz+2byz+2b'xz+2b''xy\\
=m(\mathfrak{A}x+\mathfrak{B}y+\mathfrak{C}z)^2
\end{gathered}
\]
\noindent ipsique $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ divisorem communem non habebunt.
Accipiantur
\[
\alpha,\beta,\gamma,\quad\alpha',\beta',\gamma',\quad\alpha'',\beta'',\gamma''
\]
\noindent ita ut sit
\[
\begin{aligned}
\alpha\mathfrak{A}+\beta\mathfrak{B}+\gamma\mathfrak{C}&=1,\\
\beta'\gamma''-\beta''\gamma'&=\mathfrak{A},\\
\gamma'\alpha''-\gamma''\alpha'&=\mathfrak{B},\\
\alpha'\beta''-\alpha''\beta'&=\mathfrak{C}
\end{aligned}
\]
\clearpage
\SourceLeaf{095}\ArithmeticHead{88}{L}{ARITHMETIK. NACHLASS.}
\noindent transibitque $f$ per substitutionem
\[
\begin{array}{ccc}\alpha,&\alpha',&\alpha''\\\beta,&\beta',&\beta''\\\gamma,&\gamma',&\gamma''\end{array}
\]
\noindent in formam
\[
\left(\begin{array}{ccc}m,&0,&0\\0,&0,&0\end{array}\right)
\]
\begin{center}\textit{Casus II.}\end{center}
\noindent\hspace*{\parindent}Si conditio in I apud formam propositam non habet locum, certo in forma
ipsi adiuncta locum habebit. Determinentur itaque $\alpha,\alpha',\alpha''$ etc. ita ut haec
adiuncta per substitutionem
\[
\begin{array}{ccc}\alpha,&\alpha',&\alpha''\\\beta,&\beta',&\beta''\\\gamma,&\gamma',&\gamma''\end{array}
\]
\noindent transeat in
\[
\left(\begin{array}{ccc}M,&0,&0\\0,&0,&0\end{array}\right)
\]
\noindent transibitque proposita per substitutionem illi adiunctam in formam talem
\[
\left(\begin{array}{ccc}0,&a',&a''\\b,&0,&0\end{array}\right)
\]
\noindent atque formae binariae $(a',b,a'')$ determinans erit $M$.
\NumberedItem{4}
\begin{center}PROBLEMA.\par\medskip\textbf{Solvere aequationem}
\[
axx+a'x'x'+a''x''x''+2(bx'x''+b'xx''+b''xx')=0,
\]
\textbf{determinans huius formae ternariae $f$ supponitur $=D$.}\end{center}
\noindent\hspace*{\parindent}Indoles solutionis consistit in inventione formae ternariae determinantis
$D^3$ cuius coefficientes omnes sint divisibiles per $D$ et quae sub $f$ contenta sit.
\clearpage
\SourceLeaf{096}\ArithmeticHead{89}{R}{ÜBER TERNÄRE QUADRATISCHE FORMEN.}
\noindent\hspace*{\parindent}1) Si aequatio est solubilis, talis forma dabitur.\par
\noindent Tunc formae propositae aequivalens inveniri potest forma talis
\[
\left(\begin{array}{ccc}0,&a',&a''\\b,&b',&0\end{array}\right)
\]
\noindent quae per substitutionem
\[
\begin{array}{ccc}1,&0,&0\\0,&b',&0\\0,&0,&a'b'\end{array}
\]
\noindent transit in
\[
D\left(\begin{array}{ccc}0,&1,&a'a''\\b,&1,&0\end{array}\right)
\]
\noindent proprietate requisita praeditam.
\NumberedItem{5}
\begin{center}\textbf{Algorithmus per quem si fieri potest ad talem formam pervenitur.}\end{center}
\noindent\hspace*{\parindent}I.\quad Proposita propria
\[
f=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\quad\text{det. }D=Mmm,
\]
\noindent adiuncta
\[
F=\left(\begin{array}{ccc}Am,&A'm,&A''m\\Bm,&B'm,&B''m\end{array}\right)
\quad\text{det. }=MMm^4.
\]
\noindent Tunc erit
\[
f\equiv(h,h',h'')^2\quad(\mathrm{mod.}\ m);
\]
\noindent fiat
\[
\begin{gathered}
\beta'\gamma''-\beta''\gamma'=h\text{ etc.}\\
ah+a'h'+a''h''=1,
\end{gathered}
\]
\noindent $f$ transit per substitutionem
\[
\begin{array}{ccc}m\alpha,&\beta,&\gamma\\m\alpha',&\beta',&\gamma'\\m\alpha'',&\beta'',&\gamma''\end{array}
\]
\noindent in formam talem
\par\smallskip\noindent{\scriptsize X1.}\hfill{\small 12}\par
\clearpage
\SourceLeaf{097}\ArithmeticHead{90}{L}{ARITHMETIK. NACHLASS.}
\[
\left(\begin{array}{ccc}mma,&a'm,&a''m\\bm,&b'm^2,&b''m^2\end{array}\right)
\]
\noindent eritque determinans formae
\[
\left(\begin{array}{ccc}ma,&a',&a''\\b,&mb',&mb''\end{array}\right)
\]
\noindent $Mm$. Conditio possibilitatis aequationis
\[
\begin{aligned}
f&=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\mathinner{.\,.\,.}\,Mmm\,\mathinner{.\,.\,.}
\left(\begin{array}{ccc}Am,&A'm,&A''m\\Bm,&B'm,&B''m\end{array}\right)\\[6pt]
F&=\left(\begin{array}{ccc}A,&A',&A''\\B,&B',&B''\end{array}\right)
\mathinner{.\,.\,.}\,MMm\,\mathinner{.\,.\,.}
\left(\begin{array}{ccc}aM,&a'M,&a''M\\bM,&b'M,&b''M\end{array}\right)
\end{aligned}
\]
\[
\boxed{\begin{aligned}
\frac{Mf}{\square}\;&R\;\frac{m}{\square}\\[4pt]
\frac{mF}{\square}\;&R\;\frac{M}{\square}\\[4pt]
-\frac{MmfF}{\square}\;&R\;\text{div. comm. max. ipsorum }\frac{m}{\square},\frac{M}{\square}
\end{aligned}}
\]
\begin{center}\small BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die Aufzeichnung [1.] stammt aus sehr früher Zeit, etwa 1796, die Aufzeichnung [2.] ist in anderer
Schrift, offenbar später, hinzugeschrieben. Zu [3.] vergleiche man die artt. 281 (Schluß) und 299 der
\textit{Disquisitiones Arithmeticae} [Werke I, S. 323 und 358]. In [4.] werden die Bedingungen für die Auflösbarkeit
einer ternären quadratischen Gleichung gegeben. Diese sind von H. St. \textsc{Smith} (Proc. of the Royal
Society London \textbf{13}, 1864, S. 110, Papers I, S. 410) aufgestellt und von \textsc{Arnold Meyer} (\textsc{Crelles} Journal
f. Mathematik \textbf{98}, 1885, S. 177) bewiesen worden, und stimmen mit den in der vorstehenden Aufzeichnung
von \textsc{Gauss} enthaltenen vollkommen überein. Vergl. den Artikel \textbf{12} des \textsc{Bachmann}schen Aufsatzes »Über
\textsc{Gauss}’ zahlentheoretische Arbeiten«. Im vorstehenden bedeuten $\frac{m}{\square}$ u.\,s.\,w. die von ihrem größten quadratischen
Teiler befreiten Zahlen.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{098}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[ZUR BESTIMMUNG DER KLASSENANZAHL.]}
\HistoricCitation{[Aus Scheda Ae, Varia, Julius 1800, S. 36.]}
\noindent\hspace*{\parindent}Es sei $2E$ die Zahl nach der die Form der Th[eiler] recurrirt,
\[
\cos\frac{P}{4E}+i\sin\frac{P}{4E}=\cos A+i\sin A=\rho,
\]
\noindent so ist
\[
\begin{aligned}
&\frac{\surd D}{E}\{\operatorname{cotg}A\pm\operatorname{cotg}3A\pm.\,.\,.\pm\operatorname{cotg}nA\}\quad n<E\\[4pt]
={}&\frac{\surd D}{2E}\{\operatorname{cotg}A\pm\operatorname{cotg}3A\pm.\,.\,.\pm\operatorname{cotg}nA\}\quad n<2E.
\end{aligned}
\]
\ClosingRule
\HistoricCitation{[Aus Scheda Af, Mémoires de Mathematiques, Bronsuic 1801, S. 78.]}
\noindent\hspace*{\parindent}Es sei $2E$ die Zahl, nach der die Formen der Theiler recurriren
\[
\rho^{2E}=1,
\]
\noindent so ist die Zahl der quadratischen Formen
\[
\begin{aligned}
={}&\frac{\surd D}{E}\left\{\tfrac{1+\rho}{1-\rho}\pm\tfrac{1+\rho^3}{1-\rho^3}\pm.\,.\,.\pm\tfrac{1+\rho^n}{1-\rho^n}\right\}&\quad n<E\\
&&\text{(proxime)}\\[4pt]
={}&\frac{\surd D}{2E}\left\{\tfrac{1+\rho}{1-\rho}\pm\tfrac{1+\rho^3}{1-\rho^3}\pm.\,.\,.\pm\tfrac{1+\rho^n}{1-\rho^n}\right\}&\quad n<2E.
\end{aligned}
\]
\begin{center}\small BEMERKUNG.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Vergleiche hierzu die Tagebuchnotizen Nr. 114 vom 30. Oktober und Nr. 115 vom 3. Dezember 1800.
Ferner Werke II, S. 285, 286 und die zugehörigen Anmerkungen von R. \textsc{Dedekind} ebenda, S. 297,
sowie den Artikel \textbf{27} des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\par\smallskip\noindent\hfill{\small 12\textsuperscript{*}}\par
\clearpage

\SourceLeaf{099}\NoSourceHead
\SourceGroup{V}
\HistoricTitle{[ZUR THEORIE DER FORMEN.]}
\HistoricCitation{[Ein Zettel in Ed3, Kapsel 44.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Wir bezeichnen mit $p$ eine als Modulus anzusehende Primzahl; mit
$x,y,z\,.\,.\,.$ unbestimmte Zahlen ohne Einschränkung (oder lieber $0,1,2,.\,.\,.,
p-1$); mit $t,u,v\,.\,.\,.$ unbestimmte Zahlen durch $p$ nicht theilbar (oder lieber
$1,2,3,.\,.\,.,p-1$); durch $R$ einen bestimmten quadratischen Rest, durch $N$
einen bestimmten Nichtrest. Von den doppelten Ansätzen bezieht sich der
erste auf den Fall $p\equiv1$, der andere auf den Fall $p\equiv3$ (mod. 4).
\begin{center}Anzahl der Auflösungen der Congruenzen.\end{center}
\[
\begin{array}{lr|l}
xx&\equiv0&1\\
xx+yy&\equiv0&2p-1,\ 1\\
xx-yy&\equiv0&2p-1\\
xx+yy-zz&\equiv0&pp\\
xx+yy+zz&\equiv0&pp\\
tt+uu+R&\equiv0&p-5,\ p+1\\
tt+uu+N&\equiv0&p-1,\ p-3\\
tt+uu&\equiv0&2p-2,\ 0\\
\llap{\smash{\raisebox{-.5\normalbaselineskip}{$\left\{\vphantom{\begin{array}{c}x\\x\end{array}}\right.$}}}xx+yy+R&\equiv0&p-1,\ p+1\\
xx+yy+N&\equiv0&p-1,\ p+1\\
tt-uu+R&\equiv0&p-5,\ p-3\\
tt-uu+N&\equiv0&p-1,\ p-3\\
tt-uu&\equiv0&2p-2
\end{array}
\]
\clearpage
\SourceLeaf{100}\ArithmeticHead{93}{R}{ZUR THEORIE DER FORMEN.}
\[
\begin{array}{lr|l}
xx-yy+R&\equiv0&p-1\\
xx-yy+N&\equiv0&p-1\\
xx+x'x'+x''x''+x'''x'''&\equiv0&p^3+pp-p\\
xx+yy+zz+R&\equiv0&pp+p\\
xx+yy+zz+N&\equiv0&pp-p\\
xx+x'x'+x''x''-x'''x'''&\equiv0&p^3+pp-p,\ p^3-pp+p\\
xx+yy-zz+R&\equiv0&pp+p,\ pp-p\\
xx+yy-zz+N&\equiv0&pp-p,\ pp+p.
\end{array}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}Die Schlüsse von \textsc{Lagrange}, \textit{Mem. de l’Ac. de Berlin} 1770, p. 126 werden
durch Heranziehung der complexen Grössen ungemein vereinfacht.

Bezeichnen wir durch $p',q'$ die Adjuncten der complexen Zahlen $p,q$,
so haben wir die ursprüngliche Gleichung
\[
Aa=pp'+qq',
\]
\noindent die wir Kürze halber auch so schreiben
\[
Aa=(p,q).
\]
\noindent Es ist Voraussetzung, dass $p$ und $a$ inter se primi sind; man mache also
\[
m\equiv\frac{q}{p}\quad(\mathrm{mod.}\ a)
\]
\noindent und setze
\[
1+mm'=ab.
\]
\noindent Dann ist in ganzen Zahlen
\[
Ab=\left(\frac{p+mq}{a},\ \frac{q-pm}{a}\right)=(r,s).
\]
\noindent Macht man dann weiter
\[
m+n\equiv0\quad(\mathrm{mod.}\ b)\quad\text{und}\quad1+nn'=bc,
\]
\noindent so ist in ganzen Zahlen
\[
Ac=\left(\tfrac{r+n's}{b},\ \tfrac{s-nr}{b}\right)
\]
\noindent u.\,s.\,f.
\clearpage
\SourceLeaf{101}\ArithmeticHead{94}{L}{ARITHMETIK. NACHLASS.}
\noindent\hspace*{\parindent}Allgemein ist nemlich
\[
\begin{aligned}
(p,q)\mathbin{.}(1,m)&=(p+mq,\ q-m'p)\\
&=(p+m'q,\ q-mp)\\
(p,q)\mathbin{.}(P,Q)&=(pP+qQ,\ qP'-pQ')\\
&=(pP-qQ,\ qP'+pQ')\\
&=(pP-qQ,\ q'P+p'Q)\\
&=(pP-q'Q',\ pQ+q'P').
\end{aligned}
\]
\NumberedItem{3}
\noindent\hspace*{\parindent}Steigen wir höher hinauf, so ist alles dieses nur ein sehr spezieller Fall
aus einer viel allgemeineren Untersuchung, die so ausgesprochen werden kann:

\textit{Es sind zu untersuchen die allgemeinen Eigenschaften der unbestimmten Form}
\[
\tfrac12(a+a')xx'+bx'y+b'xy'+\tfrac12(c+c')yy'.
\]
\par\noindent\hspace*{\parindent}Was ist hier der Determinans?\par
\noindent\hspace*{\parindent}Nichts anderes als
\[
bb'-\tfrac14(a+a')(c+c')=\Delta.
\]
\noindent Bezeichnen wir eine solche Form durch
\[
(a,b,c),
\]
\noindent wo $a,c$ reell sind, so geht solche in
\[
\begin{aligned}
&\left(c,mc-b',\ \tfrac{(mc-b)(m'c'-b')-\Delta}{c}\right)\\
={}&(c,mc-b',\ a-mb'-m'b+mm'c)\\
={}&ctt'+(mc-b')t'u+(m'c-b)tu'\\
&\quad +(a-mb'-m'b+mm'c)uu'
\end{aligned}
\]
\noindent über durch die Substitution
\[
\begin{aligned}x&=-u\\y&=t+mu\end{aligned}
\]
\noindent oder umgekehrt
\[
\begin{aligned}t&=mx+y\\u&=-x.\end{aligned}
\]
\clearpage
\SourceLeaf{102}\ArithmeticHead{95}{R}{ZUR THEORIE DER FORMEN.}
\noindent\hspace*{\parindent}Es sind aequivalent
\[
\begin{array}{c|c}
\text{proprie}&\text{improprie}\\
a,b,c&a,-b,c\\
a,ma+b,a-mb'-m'b+mm'c&c,b',a\\
c,-b',a&
\end{array}
\]
\begin{center}\small BEMERKUNG.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die vorstehenden Aufzeichnungen stammen aus später Zeit; das geht daraus hervor, daß auf der
Rückseite des Zettels, auf dem sie aufgezeichnet sind, die Bemerkung steht:
\begin{center}\normalsize
\textsc{Jacobi}, Zerlegung der Zahlen in 4 Quadrate,\\
\textsc{Crelle} \textbf{3}, 2; auch \textbf{12}, 2\footnote{Die von \textsc{Gauss} erwähnten Abhandlungen \textsc{Jacobi}s sind: \textit{Note sur la décomposition d’un nombre
donné en quatre carrés}, \textsc{Crelles} Journal f. Mathem. \textbf{3} (1828), S. 191, \textsc{Jacobis} Werke I, S. 245 und \textit{De
compositione numerorum e quattuor quadratis}, \textsc{Crelles} Journal f. Mathem. \textbf{12} (1834), S. 167, \textsc{Jacobis}
Werke VI, S. 245.}.
\end{center}
\noindent\hspace*{\parindent}Die in [2.] erwähnten »Schlüsse von \textsc{Lagrange}« beziehen sich auf das »\textls[120]{Théorème}: Si la somme de
quatre carrés est divisible par un nombre premier plus grand que la racine carrée de la même somme, ce
nombre sera nécessairement égal à la somme de quatre carrés.« (Oeuvres de \textsc{Lagrange} III (1869), S. 193;
der Titel der Abhandlung lautet: \textit{Démonstration d’un théorème d’Arithmétique}).

Bemerkenswert ist in [3.] das Auftreten der heute sogenannten \textsc{Hermite}schen Formen. Vergl. die
bezüglichen Ausführungen in dem Artikel \textbf{12} des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische
Arbeiten«.

Die Hilfsformel der Nr. [2.]
\[
(p,q)\mathbin{.}(P,Q)=(pP+qQ,\ qP'-pQ')
\]
\noindent findet sich auch in einer Aufzeichnung des Handbuchs \textbf{19}, Be, S. 147, die Werke III, S. 384 abgedruckt
ist und die sicher aus der Zeit nach 1825 stammt.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{103}
\SourceLeaf{104}\NoSourceHead
\pdfbookmark[0]{Algebra}{orig-algebra}\hypertarget{orig-algebra}{}\zlabel{orig-algebra}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries ALGEBRA.\end{center}
\bigskip
\begin{center}\large NACHTRÄGE ZU DEN BÄNDEN I, III UND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 13
\clearpage
\SourceLeaf{105}

\SourceLeaf{106}\NoSourceHead
\pdfbookmark[1]{Briefwechsel zum Fundamentalsatz der Algebra}{orig-algebra-briefwechsel}
\HistoricTitle{BRIEFWECHSEL\\[6pt][ZUM FUNDAMENTALSATZ DER ALGEBRA.]}
\NumberedItem{1}
\begin{center}\large\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt 30. May 1799\end{flushright}
\begin{center}Ew. Wohlgeb.\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}Verschiedene Kleinigkeiten in Ihrer Schrift, die verschrieben oder in der
Eile versehen sind, habe ich mir bereits angemerkt, um sie Ihnen beym Zurücksenden mitzutheilen,
damit sie nicht etwa beym Abdruck zufällig, wenn die Gedanken auf das wichtigere geheftet sind,
wieder übersehen werden. Z. B. § 18 steht: simili modo $T$ ubique \underline{inter 7 et 9},
inter \underline{15 et 17} etc. et generaliter inter $\underline{8k+7}$ et $\underline{8k+9}$
valorem negativum habebit; wo die unterstrichenen Worte heissen müssen: inter 5 et 7,
13 et 15, $8k+5$ et $8k+7$. Auch vorher: $T$ .\,.\,. positivum valorem habebit
.\,.\,.\,.\,.\,. a $8k+3$ usque ad $8k+5$, anstatt $8k+1$ ad $8k+3$.
Einige weitere Anmerkungen über die Sache und Ihre Darstellung wollte ich Ihnen auch schreiben:
es ist mir aber, besonders durch eine noch diesen Nachmittag dazwischen gekommene nicht wohl
zu vermeidende Abhaltung, die Zeit für heute zu kurz geworden, und doch wollte ich Sie nicht
noch einen Posttag länger auf Antwort warten lassen, da Sie ausdrücklich Beschleunigung der
ganzen Angelegenheit gewünscht haben. Eines an sich unbedeutenden Umstandes muss ich jedoch
noch erwähnen. Sie werden selbst zugeben, dass die Betrachtung der krummen Linien und ihrer
Schenkel, auf deren nothwendigem Durchschnitt Ihr Beweis beruht,
\par\vfill\noindent\hfill 13\textsuperscript{*}\par
\clearpage
\SourceLeaf{107}\ArithmeticHead{100}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\noindent etwas verwickelt und abstract ist. Sollte es daher nicht nützlich und zur Erläuterung
dienlich seyn, wenn Sie etwa für einen Fall in concreto, für welchen der zu beweisende Satz schon
aus anderen Gründen ausgemacht ist, wie $m=4$, die Natur dieser krummen Linien genauer
entwickelten, und durch Zeichnung darstellten, wobey Sie auch noch allenfalls die Coëfficienten
$A,B,C,\,.\,.\,.$ zweckmässig auswählen könnten? Es würde dieses wohl kein Auswuchs seyn,
durch den etwa die Concinnitaet des Ganzen leiden könnte. In den Figuren sind Sie auch fast zu
sparsam gewesen, da Sie die Fig. 2 in verschiedenen Bedeutungen und Absichten gebrauchen,
indem die mit Zahlen bezeichneten Puncte § 18 etwas ganz anders vorstellen, als § 20.
Ich bin der Meynung, dass man beym Schreiben sich selbst die Pflicht aufzulegen hat, auch für
die Bequemlichkeit der Leser zu sorgen, selbst wenn es gewissermassen mit eigener Unbequemlichkeit
verknüpft wäre. Nächst dem materiellen Gehalt sind doch immer Ordnung und Deutlichkeit die
ersten formellen Eigenschaften jedes Vortrags. Gegen die Ordnung, worin Sie Ihre Ideen
entwickeln, habe ich nichts einzuwenden, aber der Deutlichkeit möchte für die Mehrheit der Leser
noch etwas nachzuhelfen seyn. In beyden ist \textsc{Euler} mehr zum Muster zu empfehlen, als die
neuen französischen Mathematiker. Sie werden diese Anmerkungen für keinen Tadel halten:
ich wünsche aber auch, dass Sie solche nicht für einen blossen Rath, um zu rathen, ansehen,
sondern dadurch für die Zukunft auf einen Punct aufmerksamer werden mögen, der wirklich
zum Vortheil der Wissenschaft wichtiger ist, als man leicht zu glauben geneigt ist.

Ich empfehle mich Ihrem ferneren freundschaftl. Andenken, und verharre mit vollkommenster
\begin{flushright}
\begin{tabular}{c}Hochachtung\\Ihr ergebenster Freund\\J. F. \textsc{Pfaff}.\end{tabular}
\end{flushright}
\noindent\hspace*{\parindent}N.S. An H. H[of]r[ath] v. Z[\textsc{immermann}] viele Empfehlungen.
Sie sprachen bey Ihrem Hierseyn von \textsc{Bachet}’s \textit{Problemes plaisans.}
Ich besann mich damals nicht gleich, dass ich das Buch selbst habe, das Ihnen also auf
Verlangen zu Dienst steht.\}
\ClosingRule
\clearpage

\SourceLeaf{108}\ArithmeticHead{101}{R}{PFAFF AN GAUSS.}
\NumberedItem{2}
\begin{center}\large\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}\{Es war mir erfreulich, dass Sie meine wenigen unbedeutenden Anmerkungen
gut aufgenommen haben, und selbst noch mehrere wünschen. Es gehört zu den Vorzügen der
Mathematik, dass darin nicht viel zu disputiren ist, und dass man von dem unangenehmen Eindruck,
welchen die Rechthaberey erweckt, selten etwas erfährt. — Ihr Verlangen nach mehreren Bemerkungen,
und nach Angabe der Stellen, die etwa deutlicher seyn könnten, kann ich übrigens jetzt nicht so
wie ich wünschte erfüllen, da ich dazu Ihre Abhandlung, die mir inzwischen aus dem Gesicht
gekommen war, wieder genauer durchgehen müsste, als es meine Zeit zulässt, indem ich 3 Collegia
zu lesen, u. ausserdem noch eigne Beschäftigungen habe, welche ich um so weniger jetzt aussezen
kan, da ich auf Michaelis eine Reise in mein Vaterland zu machen gedenke. —

Einige Kleinigkeiten, die mir aufgestossen waren, wovon ich das vorigemal etwas erwähnte
(meistens Schreib- und Sprachfehler) halte ich jetzt nicht einmal für nöthig anzuzeigen, theils
weil Ihre Bemerkung wegen der sin. u. cos., dass die Leser sich selbst daraus finden werden,
auch hier gälte, theils weil Sie ohnehin das Ganze vor dem Abdruck noch einmal selbst genau
durchsehen werden. — Wenn ich äusserte, dass Ihre Abhandlung noch hie u. da an Deutlichkeit
gewinnen könnte, so folgte ich dabey dem Total-Eindruck, den sie bey dem ersten Lesen auf mich
gemacht hatte, u. vermuthlich auch auf andere Leser machen wird: allerdings liegt aber viel
davon an der Kürze, die Sie, wie Sie sagen, absichtlich gewählt haben. Dass Sie für die letzte
Figur die Gleichung und damit ein concretes Beyspiel geben wollen, wird, wie ich auch glaube,
zur Erläuterung dienen: ich dachte erst, dass es noch dienlicher wäre, wenn Sie, nicht am Ende
in einer Anmerkung, sondern schon vor der allgemeinen Untersuchung ein solches Beyspiel
entwickelten, zur Vorbereitung auf das folgende; doch mag Ihnen diess für Ihren Zweck zu
weitläufig scheinen. Ich hatte mir jenes etwa zwischen § 16 u. § 18 gedacht, an der Stelle
von § 17. Sie sagen in Ihrem Brief, dass Sie den ganzen \underline{§ 18} bloss zur leichteren
Verständlichkeit vorläufig beygefügt haben, u. anfangs
\par\clearpage
\SourceLeaf{109}\ArithmeticHead{102}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\noindent willens gewesen seyen, ihn ganz wegzulassen. Ohne Zweifel meynen Sie damit den
\underline{§ 17}, u. ich muss gestehen, dass mir dieser § nicht recht hat einleuchten wollen,
besonders, da man fragen könnte, warum die niedrigen Potenzen von $r=\infty$ gegen die ersten
weggelassen werden, da dieser ihr Coëfficient $=0$ wird (welcher Zweifel übrigens durch
Betrachtungen der Gleichungen zwischen $y$ u. $x$ gehoben werden möchte). Was den § 18 betrifft,
so habe ich bey wiederholter Ansicht leicht bemerken können, dass die Puncte (1) (3) (5)
.\,.\,. nicht in der Figur 2 abgebildet sind (welches schon die Menge der Puncte in der Figur,
nur bis 15, hätten zeigen können). Indessen war doch diese Auslegung, welche sonst dem übrigen
Sinn gar keinen Eintrag thut, ziemlich natürlich, da die Worte § 18 »Designato puncto
circumferentiae .\,.\,. per (1)« auf die Figur hinleiten, u. man eher geneigt ist, unter geraden
Linien sich Schenkel von Winkeln, als ohne Erinnerung krummlichte Schenkel dadurch angedeutet
zu denken. Wenn Sie, wie Sie schreiben, zur Verhütung alles Missverständnisses noch etwas
beyfügen, so wird es desto besser seyn. — Auch die Anmerkg. zu § 20 ist in dieser Hinsicht
etwas dunkel, und wohl auf eine oder die andere Art verschrieben. Bey eben diesem § 18 steht
als Note »Suppono summam $S$ \underline{majorem} esse quam $\surd\frac12$; alioquin radium $R$
\underline{majorem quam} 1 accipere oportet«. Es wird hier etwas verschrieben seyn, u. ohne
Zweifel heissen müssen: $S$ \underline{minorem} quam $\surd\frac12$. Dabey würde aber die
Bedenklichkeit entstehen, ob u. warum diese einschränkende Bedeutung zulässig sey. Dass die
Linie, welche $=1$ gesetzt wird, willkührlich ist, hat natürlich hierauf keinen Einfluss.
Ferner sagen Sie: summa
\[
A\sin(m-1)\varphi+\frac BR\sin(m-2)\varphi+\frac C{R^2}\sin(m-3)\varphi
+\frac D{R^3}\sin(m-4)\varphi+\mathrm{ec.}
\]
\noindent certo non potest esse major quam $S\,(=A+B+C+D+\mathrm{ec.})$.
Dabey kann man wieder nach dem Grund fragen, da Sie $R<1$ nehmen, also
$\frac1R,\ \frac1{R^2},\ \frac1{R^3}$ ec. grösser als 1 sind.
Übrigens weiss ich nicht, warum $R$ nicht auch grösser als 1 sollte genommen werden dürfen
(der sin. tot. ist zwar $=1$, kommt aber natürlich hier nicht in Betrachtung).
Für $R>1$ würden dann beyde Bedenklichkeiten wegfallen. Aus diesen Gründen, so weit ich die
Sache für jetzt übersehe, scheint mir daher eine kleine Änderung nöthig zu seyn, die sich leicht
anbringen liesse. —
\par\clearpage
\SourceLeaf{110}\ArithmeticHead{103}{R}{PFAFF AN GAUSS.}
\noindent\hspace*{\parindent}Ihre Darstellung des wirklich sinnreichen u. einfachen Beweises von
\textsc{d’Alembert} ist fast etwas zu gedrängt ausgefallen, so dass es dem Leser, der die
Abhandlung nicht selbst hat, schwer seyn möchte, sich sogleich darein zu finden. Vielleicht
liessen sich die Hauptpuncte, worauf es dabey ankommt (nehmlich der Ausdruck von $x$ durch
eine convergirende Reihe nach $X$, für kleine Werthe von $X$, u. der Schluss von kleinen
Werthen auf grössere) etwas fasslicher herausheben. Inzwischen ist mir noch eine Bedenklichkeit
bey \textsc{d’Alemberts} Beweis aufgestossen. Wenn nehmlich nach \textsc{Bougainville} eine
allgemeine algebraische Gleichung zwischen $x$ u. $X$ angenommen wird, so lässt sich zwar
(mit Hülfe des \textsc{Newton}schen \#ogramms) $x$ durch eine Reihe nach Potenzen von $X$
darstellen, aber für die Coëfficienten dieser Reihe ergeben sich öfters selbst
\textls[120]{höhere Gleichungen}, daher jene auch \textls[120]{unmöglich} ausfallen können,
wo dann nicht ohne Beweis vorausgesetzt werden dürfte, dass sie von der Form $a+b\surd-1$
sind. So möchte der Beweis in seiner \textls[120]{Allgemeinheit sogleich} vorgetragen eine Art
von logischem Zirkel enthalten. Doch liesse sich auf diese Einwendung vielleicht noch antworten.
— Eben indem ich diesen Brief schreibe, bin ich, da ich mir \textsc{d’Alemberts} Beweis auf eine
andre Art entwickeln wollte, noch auf eine Schwierigkeit gestossen, ich habe aber jetzt nicht Zeit,
der Sache weiter nachzudenken. Doch lässt sich vielleicht schon aus folgendem einfachem Beyspiel
übersehen, worauf es ankommt, u. was ich damit meyne. Es sey nehmlich die quadratische Gleichung:
$y=Ax-Bx^2$, so wird $x$ durch eine \textls[120]{convergirende} Reihe nach $y$ dargestellt
(u. zugleich möglich) wenn $\frac yB<\frac{A^2}{4B^2}$. Nun könnte man neue Werthe von $y$ u. $x$
annehmen, nehmlich $y'=y+\eta$, $x'=x+\chi$, u. zwey Gleichungen formiren, die eine zwischen $y$
u. $x$, die andre zwischen $\eta$ u. $\chi$. Da nun für die erste, $y$ die vorerwähnte Grenze
hat, u. für die andre $\eta$ auch eine gewisse Grenze, so könnte man schliessen, $y+\eta=y'$
werde eine \textls[120]{grössere} Grenze haben, als die vorige, u. so immer weiter.
Dieser Schluss wäre aber natürlich unrichtig, wie sich auch ergibt, wenn man die Gleichung
für $\eta$ entwickelt.

Sie ist:
\[
\eta=(A-2Bx)\chi-B\chi^2
\]
\noindent also ist die Grenze für sie:
\[
\frac\eta B<\frac{(A-2Bx)^2}{4B^2}.
\]
\clearpage
\SourceLeaf{111}\ArithmeticHead{104}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\noindent Aber aus der ersten Gleichung ist
\[
x=\frac A{2B}\pm\surd\left(\frac{A^2}{4B^2}-\frac yB\right)
\]
\noindent also
\[
\frac{(A-2Bx)^2}{4B^2}=\frac{A^2}{4B^2}-\frac yB,
\]
\noindent mithin
\[
\frac\eta B<\frac{A^2}{4B^2}-\frac yB,
\]
\noindent woraus weiter nichts folgt als
\[
\frac\eta B+\frac yB\ \text{d. i.}\ \frac{y'}B<\frac{A^2}{4B^2},
\]
\noindent die vorige Grenze. Überhaupt ist die Kleinheit der Werthe von $x$, für welche
die Reihe convergirt, nicht \textls[120]{absolut}, sondern hängt von den Coëfficienten ab,
und diese \textls[120]{ändern sich mit der Gleichung}. Die allgemeinere Entwicklung dieser
Bemerkungen u. ihres näheren Zusammenhangs mit \textsc{d’Alemberts} Schlüssen, worauf sie sich
beziehen, kann ich jetzt nicht übernehmen: inzwischen würde es mich freuen, wenn Sie solche
(so wie die vorige Einwendung gegen \textsc{D’Al.} Beweis) einer weiteren Überlegung werth hielten. —

Ich hatte den Band der Berliner Memoires von 1772 gerade im Haus, aber die Abhandlung von
\textsc{La Grange} über die \textls[120]{unmögl. Wurzeln} noch nicht gelesen, an dem Post-Tag,
da mir gemeldet wurde, dass Sie solche zu sehen wünschten. Wegen des für Sie wichtigen
arithmetischen Inhalts wollte ich Sie nicht warten lassen, u. las also gleich den Aufsatz von
\textsc{La Grange} so weit durch, als nöthig war, um die Haupt-Momente deutlich zu übersehen,
besonders da die Sache mit vieler Klarheit vorgetragen ist. Sie werden aus dieser Abhandlung
sehen, dass \textsc{La Grange} die Lücken in \textsc{Eulers} Beweis auszufüllen sucht, besonders
was theils den von \textsc{Foncenex} als nicht evident bemerkten Saz, theils die Bestimmung
möglicher Werthe von $\alpha,\ \beta$ ec. durch $u$ (§ 7 Ihrer Dissert.) betrifft.
In Rücksicht des 2\textsuperscript{ten} Punctes möchte es noch darauf ankommen, ob die Säze
von der Elimination in der früheren Abhandlung von \textsc{La Grange} (die bekanntlich auch
von \textsc{Michelsen} deutsch übersezt ist) völlig streng erwiesen sind. Besonders ist mir
dabey folgende Bedenklichkeit eingefallen: Wenn $r$ Gleichungen für $r$ unbekannte Grössen
$u,\ \alpha,\ \beta,\,.\,.\,.\ \lambda,\ \mu\,.\,.\,.$ gegeben sind, so lassen sich
\textls[120]{im allgemeinen} immer $\alpha,\ \beta,\,.\,.\,.\ \lambda,\ \mu,\,.\,.\,.$
\par\clearpage
\SourceLeaf{112}\ArithmeticHead{105}{R}{PFAFF AN GAUSS.}
\noindent rationell durch $u$ ausdrücken (wie unmittelbar aus dem Verfahren der Elimination
folgt), aber es können die Werthe dieser Grössen unbestimmt $\alpha=\frac00$ werden, nicht
nur für \textls[120]{gleiche} Werthe aus der Gleichung für $u$, sondern für \textls[120]{jedes}
$u$ (wo man dann eigentlich keine Gleichung des ersten Grads für $\alpha$ erhält).
Doch möchte eine nähere Betrachtung der Elimination für den Fall, der hier zunächst in
Betracht kommt, diese Bedenklichkeit heben.

Ich habe Sie schon zu lang mit diesem Brief aufgehalten. Ich will also nichts weiter beyfügen,
als dass mir fernere Nachrichten und Mittheilungen von Ihnen jederzeit sehr willkommen seyn
werden, u. dass ich mit der aufrichtigsten Hochachtung verharre
\par\medskip
\noindent\begin{minipage}[b]{.35\linewidth}
\begin{center}Helmstedt,\\8. Jul. 1799\end{center}
\end{minipage}\hfill
\begin{minipage}[b]{.5\linewidth}
\begin{center}Ihr\\ergebenster Freund\\J. F. \textsc{Pfaff}.\end{center}
\end{minipage}\par\medskip
\noindent\hspace*{\parindent}N.S. Sollte in Braunschweig oder Wolfenbüttel \textsc{Cheyne}’s
\textit{Methodus fluxionum}[*)] zu haben seyn, so würden Sie mich durch dessen Mittheilung
auf kurze Zeit verbinden. H. H[of]r[ath] \textsc{Zimmermann} bitte ich mich geh[orsam]st zu
empfehlen, wie auch H. Bergrath \textsc{Volckmar}, dessen nähere hier kürzlich gemachte
Bekanntschaft mir sehr angenehm gewesen ist. Noch fällt mir eben jetzt folgendes bey,
das vielleicht doch auch eine Erwägung verdiente. Die Gleichungen $T=0$ u. $U=0$ nach $x$ u. $y$
entwickelt gäben eliminiert Gleichungen für $x$ u. für $y$, deren jede eine mögliche Wurzel haben
müsste. Sollte diess nicht aus bekannten Säzen von den möglichen Wurzeln bey Gleichungen vom
$2r^{\mathrm{ten}}$ u. $2r-1^{\mathrm{ten}}$ Grad herzuleiten seyn? Indessen möchte doch der
Beweis vielleicht nicht leichter seyn, als bey \textsc{Foncenex}’s Verfahren.
Übrigens wäre eine nähere Betrachtg. der Gleichungen für $x$ u. $y$ immer gut.
Bey \textsc{Foncenex} muss $u$ nicht möglich seyn, aber hier \textls[120]{müssen} $x$ u. $y$
möglich seyn. Doch ich will Sie nicht länger mit flüchtigen Gedanken aufhalten.\}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) \textsc{George Cheyne}, \textit{Fluxionum methodus inversa sive
quantitatum fluentium leges generaliores,} Lond. 1704.]
\par\endgroup
\vfill\noindent X\textsubscript{1}.\hfill 14
\clearpage

\SourceLeaf{113}\ArithmeticHead{106}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\NumberedItem{3}
\begin{center}\large\textsc{Gauss} an \textsc{Drobisch}.\end{center}
\begin{center}Wohlgeborner Herr\\Hochzuehrender Herr Professor.\end{center}
\noindent\hspace*{\parindent}Vor einigen Tagen ist mir das, durch Euer Wohlgeboren gütiges Schreiben
schon einige Wochen früher angemeldete Werk aus der \textsc{Dietrich}schen Buchhandlung zugekommen,
und ich eile nunmehro, Ihnen für beides meinen verbindlichsten Dank abzustatten.
Dieses schätzbare Werk wird gewiss dazu beitragen, in Deutschland die Liebe zu feineren
mathematischen Forschungen mehr zu verbreiten.

Es ist mir umso angenehmer gewesen, zu bemerken, dass Sie in die von mir vor einigen Jahren
zuerst in nuce bekannt gemachten[*)], obwohl schon seit fast 40 Jahren gehegten Grundansichten
über die imaginären Grössen eingegangen sind, da im Allgemeinen wenige für die Aufklärung der
Metaphysik der Mathematik Sinn zu haben scheinen, und namentlich die meisten sogenannten
Philosophen von Fach, wenn sie sich auf Mathematik einlassen, uns nur aegri somnia für Philosophie
verkaufen. Nur ist die Darstellung der imaginären Grössen in den Relationen der Puncte in plano
nicht sowohl ihr Wesen selbst, welches höher und allgemeiner aufgefasst werden muss, als vielmehr
das uns Menschen reinste oder vielleicht einzig ganz reine Beispiel ihrer Anwendung. Ich habe
öfters meine Theorie mündlich vorgetragen, und dann gefunden, dass sie sehr leicht aufgefasst
wird, und gar nichts abstruses behält.

Von \textsc{Fouriers} Werk habe ich in den hiesigen g[elehrten] A[nzeigen] 1833 Februar p. 321[**)]
eine Anzeige gegeben, indem ich darin dem was darin eigentlich verdienstlich ist Gerechtigkeit
widerfahren lassen, habe ich zugleich eine wenngleich nur leise Andeutung dessen was ich davon
tadle gegeben. Ich habe dort absichtlich mich über die captiöse Phrase, dass die fehlenden
Wurzeln imaginär werden, welche Phrase im Grunde ist, was die Engländer
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) Anzeige der \textit{Theoria residuorum biquadraticorum,
Comm. secunda,} 1831, Werke II, S. 174 ff.]\par
\noindent\hspace*{\parindent}[**) Werke III, S. 110 ff.]\par
\endgroup
\clearpage
\SourceLeaf{114}\ArithmeticHead{107}{R}{GAUSS AN DROBISCH.}
\noindent unfair nennen, nicht weiter ausgelassen; aber ich kann auf das klarste beweisen,
dass ein Zusammenhang zwischen den \textls[120]{einzelnen} imaginären \textls[120]{Wurzelpaaren}\linebreak
mit \textls[120]{bestimmten} Stellen, wo Wurzeln ausfallen, \textls[120]{nicht} Statt findet,
und behalte mir vor, diess bei einer andern Gelegenheit zu entwickeln.

Es ist mir angenehm gewesen, dass Sie die Einfachheit und gleichsam Directheit meines ersten
Beweises die Wurzeln betreffend von 1799, anerkennen. Auch bin ich weit davon entfernt zu läugnen,
dass mein zweiter Beweis weitläufig ist. Mein Zweck dabei war hauptsächlich mit, nachzuweisen
was eigentlich den durchaus illusorischen Versuchen, mit denen selbst Geometer ersten Ranges
früher sich selbst getäuscht hatten, fehle, und wie es ergänzt werden müsse, und diess konnte
nicht ohne Ausführlichkeit geschehen. Hingegen kann ich den Vorwurf der Weitläufigkeit nicht
zugeben, wenn Sie ihn auch auf den Dritten erstrecken. Diesen halte ich für den kürzesten und
einfachsten von allen dreien. Auch ist derselbe im höchsten Grade sinnlich zu machen was ich
aber dort für ein hors d’oeuvre hätte halten müssen, wo ich alles in rein algebraischer Form
darstellen wollte. Übrigens aber finde ich den \textsc{Cauchy}schen Beweis in seiner Grundidee
eben so elegant, und möchte, wenn ich mich auf Einen beschränken sollte, selbst diesem den
Vorzug geben. Aber am lehrreichsten ist es wohl beide Grundideen zu entwickeln, wo in der That
die Betrachtung der gleichsam geometrischen Bedeutung beider für den Verstand etwas recht
ergötzliches hat. Eine concentrirte aber durchaus alles wesentliche enthaltende Darstellung
meines dritten Beweises hatte ich in den G. G. A. 1816 p. 338 f.[*)] gegeben.

Unter Bezeugung meiner ausgezeichneten Hochachtung und Ergebenheit habe ich die Ehre zu beharren
\par\medskip
\noindent\begin{minipage}[c]{.52\linewidth}Göttingen den 14. August 1834.\end{minipage}\hfill
\begin{minipage}[c]{.45\linewidth}
\begin{center}Ew. Wohlgeboren\\gehorsamer Diener\\C. F. \textsc{Gauss}.\end{center}
\end{minipage}\par\medskip
\noindent\hspace*{\parindent}H. Prof. \textsc{Möbius} bitte ich unter meiner besten Empfehlung um
die baldige Mittheilung der magnetischen Beobachtung am 6., 7. d. zu erinnern, die wir hier umso
begieriger erwarten, da hier am 7. ungemein auffallende Anomalien beobachtet sind.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke III, S. 107.]\par}
\vfill\noindent\hfill 14\textsuperscript{*}\par
\clearpage

\SourceLeaf{115}\ArithmeticHead{108}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\NumberedItem{4}
\begin{center}\large\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 1840 Juni 20.\end{flushright}
\noindent\hspace*{\parindent}Beigehend, mein theuerster Freund, schicke ich Ihnen den
\textsc{Clausen}schen Aufsatz zurück. Ich habe ihn mit Vergnügen gelesen, wenn gleich derselbe,
seinem wesentlichen Inhalt nach nur eine analytische Einkleidung desjenigen Princips ist,
welches ich im letzten (24.) Artikel meiner Schrift von 1799[*)] in geometrischer Form
angedeutet habe, sowie ich auch dort (Ende des 23. Art.) bemerkt habe, dass der Nerv davon
eigentlich mit dem \textsc{d’Alembert}ischen Princip coincidirt. Indessen macht die Tournure,
die Hr. \textsc{Clausen} ihm gegeben hat, ihn der Aufnahme in die A. N. zweifelsohne vollkommen
würdig[**)]. Ganz befriedigend und dem Rigor antiquus genügend ist übrigens die Ausführung
nicht, indem daraus allein, dass eine Grösse [sich] unaufhörlich in einerlei Sinn ändert,
z. B. wie bei \textsc{Clausen} eine reale negative, die immer noch weiter (absolut) abnehmen
kann, noch nicht evident ist, dass sie jeden auf dem Wege liegenden Werth wirklich erreichen
kann, also im \textsc{Clausen}schen Falle den 0 Werth erreichen. Ich habe diesen Umstand in
den letzten Zeilen jener Schrift selbst angemerkt, so wie zugleich, dass er sich allerdings
heben lässt, aber gerade weil diess, \textls[120]{im Geiste des Rigor antiquus}, nicht ohne
einige Umständlichkeit geschehen kann, habe ich später dieses Verfahren nicht selbst
ausgeführt.\quad . . . . . . . . . . . . . . . . . . .
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) Werke III, S. 29.]\par
\noindent\hspace*{\parindent}[**) Der vom 16. Juni 1840 datierte Aufsatz von \textsc{Thomas Clausen},
\textit{Beweis, dass die algebraischen Gleichungen Wurzeln von der Form $a+bi$ haben,} ist
abgedruckt in den Astronomischen Nachrichten \textbf{17} (1840), Spalte 325 ff.]\par
\endgroup
\clearpage

\SourceLeaf{116}\ArithmeticHead{109}{R}{GAUSS AN MÖBIUS.}
\NumberedItem{5}
\begin{center}\large\textsc{Gauss} an \textsc{Möbius}.\end{center}
\begin{center}Hochgeschätzter Freund!\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}Für die jetzt übersandte Abhandlung sage ich meinen verbindlichsten
Dank. Ich habe freilich die genauere Lectüre auf freiere Zeit zurücklegen müssen.
Der Gegenstand gehört einem Felde an, dem Sie schon manche schöne Früchte abgewonnen haben.
Ich möchte Ihrem Nachdenken noch einen analogen Gegenstand empfehlen, zu dessen eigner
Bearbeitung mir schwerlich in langer Zeit Musse gegeben sein wird. Ich meine die verschiedene
Gestaltung und Kreuzung der Linien $T=0$ oder $U=0$ in meiner Schrift von 1799[*)] nach Massgabe
der Ordnung der betreffenden Function. Ich meine die Enumeratio aller verschiedener Fälle
für die Configuration der unendlichen Äste. Anderes damit \textls[120]{verwandtes} hat mich
vielfach beschäftigt, und ich wollte erst zu meiner neulich in der Societ. gehaltenen Vorlesung[**)]
die Darstellung der Hauptmomente jener Untersuchung als 3ten Theil bestimmen; aber ich würde
zur Ausarbeitung dieser Darstellung einer viel grösseren Musse bedurft haben, als mir zu
Gebote gestanden hat.

Ihrem freundlichen Andenken empfehle ich mich angelegentlich und ergebenst
\par\medskip\noindent\hfill C. F. \textsc{Gauss}.\par
\noindent\hspace*{\parindent}Göttingen den 13. August 1849.
\par\bigskip
\begin{center}\small BEMERKUNGEN ZUM VORSTEHENDEN BRIEFWECHSEL.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Das \textsc{Gauss}archiv besitzt im ganzen zwanzig Briefe von
\textsc{Johann Friedrich Pfaff} an \textsc{Gauss}. Die Briefe von \textsc{Gauss} an
\textsc{Pfaff} sind bis auf einen, vom 21. März 1825, nicht aufzufinden gewesen.
Dieser eine ist abgedruckt in der \textit{Sammlung von Briefen gewechselt zwischen
Joh. Friedr. Pfaff und .\,.\,. andern,} herausgegeben von Dr. \textsc{Carl Pfaff}, Leipzig 1853,
S. 277 ff. Die vorstehenden beiden Briefe von \textsc{Pfaff} werfen ein interessantes Streiflicht
auf die Entstehungszeit von \textsc{Gauss}’ Inauguraldissertation.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}[*) \textit{Demonstratio nova etc.,} Werke III, S. 1; siehe besonders
art. 17, S. 10.]\par
\noindent\hspace*{\parindent}[**) \textit{Beiträge zur Theorie der algebraischen Gleichungen,}
vorgelesen in der Sitzung der Königl. Gesellsch. d. Wissenschaften am 16. Juli 1849,
Werke III, S. 71.]\par
\endgroup
\clearpage
\SourceLeaf{117}\ArithmeticHead{110}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\begingroup\small
\noindent\hspace*{\parindent}Der Brief von \textsc{Gauss} an \textsc{Drobisch}, der hier nach einer
im \textsc{Gauss}archiv befindlichen Abschrift abgedruckt ist (die Urschrift ist in Privatbesitz),
ist durch die Wertung von Interesse, die \textsc{Gauss} darin den verschiedenen Beweismethoden
für den Fundamentalsatz zu Teil werden läßt. Das Werk von \textsc{Moritz Wilhelm Drobisch},
von dem darin die Rede ist, führt den Titel: \textit{Grundzüge der Lehre von den höheren
numerischen Gleichungen nach ihren analytischen und geometrischen Eigenschaften,}
Leipzig 1834, XXX $+$ 341 S. mit 2 Kupfertafeln; es gibt S. 94 ff. den Beweis der Wurzelexistenz
nach der Inauguraldissertation von \textsc{Gauss}. Die Bemerkung, die \textsc{Gauss} in dem Briefe
in bezug auf seinen zweiten und dritten Beweis macht, ist durch eine auf S. 94 des Buches von
\textsc{Drobisch} befindliche Fußnote veranlaßt, in der es heißt: »Desselben berühmten Geometers
\textit{dem. nova altera etc.,} Gottingae 1816 [Werke III, S. 31] und \textit{demonstratio tertia,}
ibid. eod. ao. [Werke III, S. 57] würden sich theils wegen der Weitläufigkeit des Beweises,
theils wegen der dabei gebrauchten Hülfsmittel hier nicht benutzen lassen«.
Den von \textsc{Cauchy} in der \textit{Analyse algébrique,} 1821, S. 329
(Oeuvres, 2. série, t. III, 1897, S. 274) gegebenen Existenzbeweis *) entwickelt
\textsc{Drobisch} a. a. O. S. 88 ff.; bekanntlich muß aber dieser \textsc{Cauchy}sche Beweis
im Sinne des 4. Einwands, den \textsc{Gauss} 1799 gegen den Beweis von \textsc{d’Alembert}
erhoben hat (Werke III, S. 10), vervollständigt werden, vergl. was \textsc{Gauss} in dem Briefe
[4.] über den Beweis von \textsc{Clausen} bemerkt. \textsc{Gauss} selbst hat in einer Vorlesung,
die er von Neujahr bis Ostern 1840 über die \textit{Theorie der imaginären Größen} gehalten hat,
neben seinem ersten und dritten Beweise, den gedachten Beweis von \textsc{Cauchy} vorgetragen.
Eine Ausarbeitung dieser Vorlesung von \textsc{E. Heine} (vergl. Werke VIII, S. 330, 345)
befindet sich im \textsc{Gauss}archiv. In bezug auf die Bemerkungen, die \textsc{Gauss} über das
Werk von \textsc{Fourier} und seine Anzeige macht, vergl. die weiter unten abgedruckten Stellen
aus Briefen von \textsc{Gauss} an \textsc{Schumacher}. Der von \textsc{Gauss} gebrauchte Ausdruck
\textls[120]{aegri somnia} (S. 106, Zeile 17) stammt aus \textsc{Horaz}, \textit{Ars poëtica} 7,
wo es von einem Buche heißt: »cuius velut aegri somnia vanae fingentur species«.

Der Brief an \textsc{Schumacher} vom 20. Juni 1840 fehlt in der von C. A. F. \textsc{Peters}
veranstalteten Ausgabe des Briefwechsels \textsc{Gauss-Schumacher}. Er ist die Antwort auf den
im dritten Bande, S. 379 abgedruckten Brief Nr. 697 \textsc{Schumachers}.
Die Urschrift befindet sich im \textsc{Gauss}archiv.

Der Brief an A. F. \textsc{Möbius} befindet sich mit noch mehreren andern von \textsc{Gauss}
an denselben Empfänger gerichteten im \textsc{Möbius}archiv der K. S. Gesellsch. der Wissensch.
zu Leipzig **); die Abhandlung, für deren Zusendung \textsc{Gauss} dankt, ist wohl die
\textit{Über die Grundformen der Linien dritter Ordnung} (Abhandlungen der mathem.-phys.
Classe der K. S. Gesellschaft der Wissensch. \textbf{1}, Leipzig 1852***), S. 1,
\textsc{Möbius}’ Werke \textbf{II}, S. 89).
\par\hfill\textsc{Schlesinger.}\par
\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) Man führt diesen Beweis neuerdings auf J. R. \textsc{Argand}
zurück, siehe die anonym erschienene Schrift \textit{Essai sur une manière de représenter
les quantités imaginaires,} Paris 1806, § 31 und Annales de mathématiques pures et appliquées
\textbf{5}, 1815, S. 201, beides neu herausgegeben von J. \textsc{Hoüel}, Paris 1874.\par
\noindent\hspace*{\parindent}**) Vergl. H. \textsc{Liebmann}, \textit{Aus dem Möbiusarchiv,}
Berichte der math.-phys. Klasse der K. S. Gesellsch. d. Wissensch. zu Leipzig \textbf{32}, 1910,
S. 198; der hier im Auszug abgedruckte Brief ist erst nach dem Erscheinen dieses Aufsatzes
aufgefunden worden, auch ist zu bemerken, daß der Brief von \textsc{Gauss} an \textsc{Möbius}
vom 17. Oktober 1843 sich gegenwärtig im \textsc{Gauss}archiv befindet.\par
\noindent\hspace*{\parindent}***) 1852 ist das Jahr der Fertigstellung des ersten Bandes der
Abhandlungen, die \textsc{Möbius}sche Abhandlung selbst ist bereits 1849 ausgegeben worden.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{118}\NoSourceHead
\begin{center}\large\textls[120]{NACHLASS UND BRIEFWECHSEL.}\end{center}
\HistoricTitle{[ÜBER DIE KREISTHEILUNGSGLEICHUNG.]}
\SourceGroup{I}
\begin{center}[ÜBER DIE PERIODEN VON $\dfrac{p-1}{3}$ UND $\dfrac{p-1}{4}$ GLIEDERN.]\end{center}
\NumberedItem{1}
\HistoricCitation{[Eintragung im \textsc{Hellwig}*), letzte Einbandseite.]}
\noindent\hspace*{\parindent}Aequationes pro summis periodorum subtriplarum ${}^{6n+1}\!\surd1$.
\[
3x=z-1
\]
\[
\begin{array}{r@{\qquad}l@{\quad}l}
7.&x^3+x^2-2x-1=z^3-21z-7&\displaystyle\sum{}^3\!\surd\frac{21\pm21\surd-3}{2}\\[8pt]
13.&x^3+x^2-4x+1=z^3-39z+65&\displaystyle\sum{}^3\!\surd\frac{39\pm39\surd-3}{2}.
\end{array}
\]
\NumberedItem{2}
\HistoricCitation{[Eintragung im \textsc{Leiste}, S. 8.]}
\noindent\hspace*{\parindent}Ad solutionem aequ: $x^p=1$ aeq: conditionales:
\begin{center}\textit{secundi gradus}\end{center}
\[
\begin{array}{r|l}
xx+x-n=0&\text{pro }p=4n+1\\
xx+x+n=0&\text{pro }p=4n-1
\end{array}
\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Gemeint ist das Exemplar von J. Chr. L. \textsc{Hellwig},
\textit{Anfangsgründe der allgemeinen Mathematik u. s. w.,} Braunschweig 1777, in das \textsc{Gauss}
mehrere wissenschaftliche Bemerkungen eingetragen hat.]\par}
\clearpage
\SourceLeaf{119}\ArithmeticHead{112}{L}{ALGEBRA.\quad NACHLASS.}
\begin{center}\textit{tertii gradus}\end{center}
\begin{center}
\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.6}
\resizebox{\linewidth}{!}{$\begin{array}{r|l|l|l}
\hline\hline
p&\multicolumn{1}{c|}{\text{aequ. 1.}}&\text{aeq. 2. e prima }z=3x+1&\text{Radicum binae partes}\\
\hline\hline
7&x^3+x^2-2x-1=0&z^3-21z-7=0&{}^3\!\surd(7\pm21\surd-3):2\\
13&x^3+x^2-4x+1=0&z^3-39z+65=0&{}^3\!\surd(-65\pm39\surd-3):2\\
19&x^3+x^2-6x-7=0&z^3-57z-133=0&{}^3\!\surd(133\pm57\surd-3):2\\
31&x^3+x^2-10x-8=0&z^3-93z-4\mathpunct{.}\,31=0&\\
37&x^3+x^2-12x+7=0&z^3-111z+11\mathpunct{.}\,37=0&
\end{array}$}
\end{center}
\noindent\hspace*{\parindent}Aequationis secundae forma generalis
\par\medskip
\noindent\begin{minipage}[t]{.49\linewidth}
\[z^3-3pz-kp\]
\noindent $k$ determinatur hoc modo:\par
\noindent sit
\[p=tt+3uu\]
\noindent et erit
\[k=\pm t\pm3u.\]
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\[\begin{aligned}
\text{Rad.}&={}^3\!\surd(kp\pm l\surd-3):2\\
l&=p(t\pm u)
\end{aligned}\]
\end{minipage}
\NumberedItem{3}
\HistoricCitation{[Aus Handbuch 18, Bd, Oktober 1805, S. 147.]}
\begin{center}\textbf{Cubus.}\end{center}
\noindent\hspace*{\parindent}Es sei
\[4p=aa+27bb.\]
\noindent Man mache
\[\frac a{\surd4p}=\cos\varphi,\qquad\frac{b\surd27}{\surd4p}=\sin\varphi.\]
\noindent Dann ist der Period von $\frac13(p-1)$ Gliedern
\[=-\tfrac13+\tfrac23\cos\tfrac13\varphi\surd p.\]
\begin{center}\textbf{Biquadrat.}\end{center}
\noindent\hspace*{\parindent}Es sei
\[p=aa+4bb,\]
\[\frac a{\surd p}=\cos\varphi,\qquad\frac{2b}{\surd p}=\sin\varphi\]
\clearpage
\SourceLeaf{120}\ArithmeticHead{113}{R}{ÜBER DIE PERIODEN DER KREISTHEILUNGSGLEICHUNG.}
\noindent Der Period von $\frac14(p-1)$ Gliedern
\[\begin{aligned}
&=-\tfrac14+\tfrac14\surd p+\tfrac12\surd p\cos\tfrac12\varphi\\
&=\Pi
\end{aligned}\]
\[\Pi^0+i\Pi'-\Pi''-i\Pi'''=\surd p\mathpunct{.}\,{}^4\!\surd\frac{a+b\surd-4}{a-b\surd-4}.\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zu den Aufzeichnungen [1.] und [2.] vergleiche man die Tagebuchnotizen Nr. 39
vom 1. Okt. 1796 und Nr. 67 vom 20. Juli 1797, zu [3.] die Tagebuchnotiz Nr. 128 aus dem Jahre 1806.
Wir können hiernach die vorstehenden Aufzeichnungen als die ersten nach der Entdeckung ansehen.
Vergl. \textit{Disquisitiones Arithmeticae} art. 358 (Werke I, S. 445) und die bezüglichen Bemerkungen
im Artikel 15 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{121}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{DER GOLDENE LEHRSATZ.}
\NumberedItem{1}
\HistoricCitation{[Ein Zettel in Ea5, Kapsel 40.]}
\noindent\hspace*{\parindent}1. Es sei $p$ eine Primzahl und $p-1$ habe die Factoren $e$, $f$.
Z. B. 67; $66=6\mathpunct{.}\,11$.

2. Bekanntlich lassen sich die irrationalen Werthe von ${}^p\!\surd1$ in $e$ (6) Klassen
theilen, deren jede $f$ (11) Glieder enthält und so dass, wenn man in jeder eine Elementarwurzel
nimmt, die Exponenten der übrigen eine geometrische Reihe bilden, deren Exponenten
$={}^f\!\surd1$ Mod. $p$.

3. Die Summen dieser $e$ Klassen sind Wurzeln einer Gleichung vom Grade $e$, welche sich
leicht in jedem Falle angeben lässt.

4. \textit{Diese Gleichung ist möglich für jeden Primmodulus} $={}^f\!\surd1$ Mod $p$.
\par\noindent\hspace*{\parindent}\textls[120]{Beispiel}
\[7=\text{pr.}=1+2\mathpunct{.}\,3\]
\noindent Elementarwurzel ${}^7\!\surd1=\rho$.
\par\noindent\hspace*{\parindent}Datur aequatio pro
\[
\begin{array}{ll}
\rho+\rho^6=a&\\
\rho^2+\rho^5=b&x^3+x^2-2x-1=0\\
\rho^4+\rho^3=c&
\end{array}
\]
\noindent Diese Gleichung hat reelle Wurzeln für jeden Primmodulus $14n\pm1$.
Ex. gr. für 13 sind die Wurzeln 7, 9, 10.
\ClosingRule
\clearpage
\SourceLeaf{122}\ArithmeticHead{115}{R}{DER GOLDENE LEHRSATZ.}
\NumberedItem{2}
\HistoricCitation{[Eintragung im \textsc{Leiste}, S. 108.]}
\begin{center}\textit{Theorema generale Demonstrandum.}\end{center}
\noindent\hspace*{\parindent}1. Sit $p$ primus et si fieri potest discerpatur $p-1$ in factores $e$, $f$.
Ex. gr. $43=p$; $42=3\mathpunct{.}\,14$.

2. His positis semper datur aequatio gradus $e$, cuius radices sunt $\Sigma({}^p\!\surd1)^z$,
term. $f$, mod. $p$. Nostro casu datur aequatio
\[x^3+Axx+Bx+C=0,\]
\noindent cuius radices sunt
\[
\begin{array}{r@{\qquad}l}
1)&\varepsilon+\varepsilon^{(\rho^3)}+\varepsilon^{(\rho^6)}+\varepsilon^{(\rho^9)}+\cdots+\varepsilon^{(\rho^{39})}\\[4pt]
2)&\varepsilon^\rho+\varepsilon^{(\rho^4)}+\varepsilon^{(\rho^7)}+\cdots\\[4pt]
3)&\varepsilon^{\rho\rho}+\varepsilon^{(\rho^5)}+\cdots
\end{array}
\]
\noindent ubi $\varepsilon={}^p\!\surd1$, $\rho$ radix elem. modulo existente $p$.

Dico, hanc aequationem habere omnes radices (resid: $\int$) reales posito modulo quocunque
$m$, quando
\[m^e\equiv1\text{ modulo }p.\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Vergl. die bezüglichen Bemerkungen im Artikel 17 des \textsc{Bachmann}schen
Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«; ferner die ebenda (in einer Fußnote
zum Artikel 15) abgedruckte Aufzeichnung, die \textsc{Gauss} in \textsc{Lamberts} \textit{Tabellen},
S. 223 eingetragen hat. In [2.] bedeutet die Abkürzung (resid: $\int$)
\textls[120]{residua summarum}, d. h. Reste der Perioden.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{123}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[DIE UNZERLEGBARKEIT DER\\KREISTHEILUNGSGLEICHUNG.]}
\HistoricCitation{[Aus Handbuch 18, Bd, October 1805, S. 198–199.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Die radices propriae der Gleichung
\[x^{a^\alpha b^\beta c^\gamma d^\delta\cdots}-1=0\]
\noindent oder
\[x^n-1=0,\]
\noindent wo $a,b,c,d$ etc. ungleiche Primzahlen bedeuten, sind enthalten in der Gleichung
\begin{center}
\resizebox{\linewidth}{!}{$\displaystyle
\frac{x^n-1\mathpunct{.}\,x^{\frac n{ab}}-1\mathpunct{.}\,x^{\frac n{ac}}-1\mathpunct{.}\,x^{\frac n{bc}}-1\text{ etc. }x^{\frac n{abcd}}-1\text{ etc. etc.}}
{x^{\frac na}-1\mathpunct{.}\,x^{\frac nb}-1\mathpunct{.}\,x^{\frac nc}-1\mathpunct{.}\,x^{\frac nd}-1\text{ etc. }x^{\frac n{abc}}-1\mathpunct{.}\,x^{\frac n{abd}}-1\mathpunct{.}\,x^{\frac n{bcd}}-1\text{ etc. etc.}}=0$}
\end{center}
\noindent oder
\[X=0.\]
\noindent Der Werth von $X$ für $x=1$ wird gleich 1, wenn mehr als ein Factor im Exponenten
$n$, oder $=a$, wenn $n=a^\alpha$. Setzt man die Anzahl der Factoren $a,b,c,d$ etc. $=\nu$,
so sind
\[
\left.\begin{array}{r}\text{im Zähler}\\[14pt]\text{im Nenner}\end{array}\right\}
\text{von }X
\left\{\begin{array}{l}
1+\dfrac{\nu\mathpunct{.}\nu-1}{1\mathpunct{.}2}+\dfrac{\nu\mathpunct{.}\nu-1\mathpunct{.}\nu-2\mathpunct{.}\nu-3}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}+\text{etc.}\\[14pt]
\nu+\dfrac{\nu\mathpunct{.}\nu-1\mathpunct{.}\nu-2}{1\mathpunct{.}2\mathpunct{.}3}+\ldots
\end{array}\right.
\]
\noindent Factoren, oder in jedem $2^{\nu-1}$.
\clearpage
\SourceLeaf{124}\ArithmeticHead{117}{R}{DIE UNZERLEGBARKEIT DER KREISTHEILUNGSGLEICHUNG.}
\noindent\hspace*{\parindent}Wenn $X$ einen Factor vom Grade $\lambda$ hätte, dessen Coefficienten
alle rational wären, so lässt sich zeigen

1) dass $\lambda$ durch $a^{\alpha-1}(a-1)$, $b^{\beta-1}(b-1)$, $c^{\gamma-1}(c-1)$
u. s. w. theilbar seyn müsste,

2) dass sodann auch die Function, deren Wurzeln alle eigentlichen Wurzeln der Gleichung
\[x^{b^\beta c^\gamma d^\delta\cdots}-1=0\]
\noindent sind, einen Factor der Dimension $\dfrac\lambda{a^{\alpha-1}(a-1)}$ haben müsste,
dessen Coefficienten alle durch Wurzeln der Gleichung
\[x^{a^\alpha}-1=0\]
\noindent rational dargestellt werden könnten.

Von dem Beweise würde folgendes Hauptmomente ausmachen.

I. Wenn $a,b,c,d$ etc. ganze Zahlen sind, $R$ Wurzel der Gleichung $x^\beta-1=0$
und $p$ Primzahl $=k\beta+1$, so wird
\[(a+bR+cR^2+dR^3+\ldots)^\beta\]
\noindent entwickelt nicht
\[\equiv0\ (\text{mod. }p,\ x^{\beta-1},\ x^{\beta-2},\ldots)\]
\noindent seyn können.

\textls[120]{Bew}[eis]: Wäre
\[(a+bR+cR^2+\ldots)^\beta\equiv0\]
\noindent so wäre auch
\[(a+bR+cR^2+\ldots)^{\beta k+1}\equiv0;\]
\noindent aber jene Potenz ist
\[\equiv a+bR+cR^2+\text{etc.}\equiv(b-a)R+(c-a)R^2+\text{etc.},\]
\noindent folglich müsste sein
\[a\equiv b\equiv c\text{ etc.},\]
\noindent daraus würde aber folgen
\[a^2+b^2+c^2+\ldots-ab-ac-\text{etc.}\equiv0\ (\text{mod. }pp).\]
\clearpage
\SourceLeaf{125}\ArithmeticHead{118}{L}{ALGEBRA.\quad NACHLASS.}
\NumberedItem{2}
\noindent\hspace*{\parindent}Gleichung
\[x^{a^\alpha{a'}^{\alpha'}{a''}^{\alpha''}{a'''}^{\alpha'''}}-1=0\]
\noindent oder
\[x^n-1=0.\]
\noindent [Die] Gleichung der primitiven Wurzeln $X=0$ hat
\[n\frac{a-1\mathpunct{.}a'-1\mathpunct{.}a''-1\ldots}{a\mathpunct{.}a'\mathpunct{.}a''\ldots}\]
\noindent Dimensionen. $X$ habe den rationalen Divisor $Y$, und es sei [$\rho$] eine Wurzel
der Gleichung $Y=0$, [für] diese $\rho$ kann man voraussetzen
\[\rho=rr'r''\ldots,\]
\noindent so dass $r,r',r''$ u. s. w. primitive Wurzeln der Gleichungen
\[x^{a^\alpha}-1=0,\quad x^{{a'}^{\alpha'}}-1=0\text{ etc.}\]
\noindent sind. Es sei ferner $\sigma$ eine Wurzel der Gleichung
\[\frac XY=0,\]
\noindent so kann man voraussetzen
\[\sigma=r^\beta{r'}^{\beta'}{r''}^{\beta''}\ldots,\]
\noindent so dass $\beta,\beta',\beta''$ etc. Divisoren von
\[a^{\alpha-1}(a-1),\quad{a'}^{\alpha'-1}(a'-1),\quad{a''}^{\alpha''-1}(a''-1)\text{ etc.}\]
\noindent sind.

Alle Wurzeln, die ein vollständiges System bilden, werden sich so darstellen lassen:
\[g,g',g'',\ldots\text{ radices primit. congr. }x^{a^{\alpha-1}(a-1)}\equiv1\ (\text{mod. }a^\alpha)\text{ etc.}\]
\[r^{g^{\lambda x}}{r'}^{{g'}^{\mu x+\mu'x'}}{r''}^{{g''}^{\nu x+\nu'x'+\nu''x''}}\ldots,\]
\clearpage
\SourceLeaf{126}\ArithmeticHead{119}{R}{DIE UNZERLEGBARKEIT DER KREISTHEILUNGSGLEICHUNG.}
\noindent wo $\lambda,\mu',\nu'$ etc. Divisoren von $a^{\alpha-1}(a-1),\ldots$
\[\begin{aligned}
&\frac{\mu a^{\alpha-1}(a-1)}\lambda\text{ div. per }\mu'\\[5pt]
&\frac{\nu a^{\alpha-1}(a-1)}\lambda,\quad\frac{\nu\nu'{a'}^{\alpha'-1}(a'-1)}{\mu'}\text{ div. per }\nu''\text{ etc.}
\end{aligned}\]
\noindent [und] wo für
\[\begin{array}{rl}
x&\text{alle ganze Zahlen }0,1,2,\ldots,(a^{\alpha-1}(a-1):\lambda)-1\\[5pt]
x'&\text{alle ganze Zahlen }0,1,2,\ldots,({a'}^{\alpha'-1}(a'-1):\mu')-1\\[5pt]
x''&\text{alle ganze Zahlen }0,1,2,\ldots,({a''}^{\alpha''-1}(a''-1):\nu'')-1
\end{array}\]
\noindent zu substituiren sind. Hier besteht das ganze System aus
\[\frac{n(a-1)(a'-1)(a''-1)\ldots}{a\mathpunct{.}a'\mathpunct{.}a''\ldots\lambda\mathpunct{.}\mu'\mathpunct{.}\nu''\ldots}\]
\noindent Wurzeln und alle Wurzeln der Gleichung $X=0$ zerfallen in $\lambda\mu'\nu''$ etc.
Systeme, $\mu<\mu',\ \nu,\nu'<\nu''$ etc.
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Nach der Tagebuchnotiz Nr. 136 hat \textsc{Gauss} die Unzerlegbarkeit
der Gleichung, der die primitiven Lösungen von $x^n=1$ genügen, für ein zusammengesetztes $n$
am 12. Juni 1808 bewiesen. Die vorstehende Aufzeichnung stammt wahrscheinlich aus dieser Zeit,
da in demselben Handbuche astronomische Rechnungen vorangehen, die die Örter der kleinen Planeten
Juno und Ceres für 1808 bestimmen. Vergl. auch die bezüglichen Bemerkungen in dem Artikel 14
des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{127}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[ÜBER DAS REGELMÄSSIGE SIEBZEHNECK.]}
\NumberedItem{1}
\begin{center}\large\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt, 22. März 1802.\end{flushright}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}\textsc{Langsdorfs} Compendium [*)] habe ich kürzlich bekommen,
aber noch nicht durchgesehen, es ist jezt beym Buchbinder. Prof. \textsc{Pfleiderer}, den man
wohl als den Repräsentanten der ächt geometrischen Methode in Deutschland ansehen kann,
ist, wie er in einem Brief an mich geäussert hat, nicht damit zufrieden. In eben diesem Brief
hat er mir auch eine geometrische Construction des 17-Ecks mitgetheilt, nach Ihren Formeln
oder nach denjenigen, die ich ihm als Auszug aus Ihrem ersten Msct. überschickt hatte.
Soviel ich mich erinnere, habe ich Ihnen das vorigemal diese Construction nicht communicirt,
sie ist mit seinen Worten folgende:

»Diametro $CH$ circuli dati ad extremum eius $C$ normalis ducatur $PN$ recta: a qua
abscindantur primum $CF=\tfrac14CH$; tum $FM,FN$ utraque $=FH$. Bifariam in punctis
$L,O$ secentur rectae $CM,CN$: et ad centrum $D$ circuli propositi ductis $LD,OD$ rectis,
ab perpendiculo $PN$ abscindantur $LP=LD,\ OQ=OD$. Ad rectam $CQ$ applicetur
rectangulum $(CSQ)$ aequale rectangulo sub $DC$ et $CP$, et excedens quadrato
(quod fit, si recta $PN$ ad $Q$ punctum normalis ducitur $QR=CP$, et super diametro
$DR$ circulus describitur secans rectam $CP$ in $S$). Denique centro $C$, intervallo $CS$,
descri-
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) K. Chr. v. \textsc{Langsdorf},
\textit{Anfangsgründe der reinen elementaren und höheren Mathematik u. s. w.,}
Erlangen 1802.]\par}
\clearpage
\SourceLeaf{128}\ArithmeticHead{121}{R}{ÜBER DAS REGELMÄSSIGE SIEBZEHNECK.}
\noindent batur circulus, secans propositum circulum in $B$. Erit $HB$ latus polygoni
regularis XVII laterum, circulo dato inscribendi«.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt,font=\small,
  aux/.style={dash pattern=on 1.3pt off 1.4pt,line width=.35pt}]
\draw (934,819) circle[radius=135];
\draw (798,375)--(798,1090);
\draw (798,819)--(1069,819);
\draw[aux] (360,752)--(798,752);
\draw[aux] (798,654)--(934,819);
\draw[aux] (798,922)--(934,819)--(983,763);
\draw[aux] (798,752)..controls(848,748)and(896,779)..(934,819);
\draw[aux] (934,819)..controls(938,797)and(934,768)..(932,747);
\draw[aux] (1045,719)..controls(1055,749)and(1063,780)..(1069,819);
\draw[aux] (414,752)..controls(418,730)and(427,701)..(435,683);
\draw[aux] (414,752)--(476,761);
\draw[aux] (649,784)--(701,792);
\draw (670,784)--(669,793);
\draw[aux] (873,811)--(934,819);
\draw[aux] (798,435)..controls(821,434)and(841,438)..(860,444);
\draw[aux] (757,541)..controls(789,551)and(816,564)..(838,583);
\draw[aux] (798,558)--(856,563);
\draw (798,482)--(802,482);
\draw (798,1020)--(803,1020);
\draw (798,558) circle[radius=3];
\fill (798,819) circle[radius=1.8];
\fill (1063,773) circle[radius=1.8];
\node[anchor=east,inner sep=1pt] at(798,432){$P$};
\node[anchor=east,inner sep=1pt] at(798,478){$M$};
\node[anchor=east,inner sep=1pt] at(798,554){$S$};
\node[anchor=east,inner sep=1pt] at(798,649){$L$};
\node[anchor=south east,inner sep=1pt] at(798,752){$F$};
\node[anchor=north east,inner sep=1pt] at(798,752){$Q$};
\node[anchor=east,inner sep=1pt] at(798,827){$C$};
\node[anchor=east,inner sep=1pt] at(798,925){$O$};
\node[anchor=east,inner sep=1pt] at(798,1020){$N$};
\node[anchor=north,inner sep=1pt] at(414,752){$R$};
\node[anchor=south west,inner sep=1pt] at(1063,773){$B$};
\node[anchor=west,inner sep=1pt] at(1069,815){$H$};
\node[anchor=north,inner sep=0pt] at(934,819){$D$};
\end{tikzpicture}
\end{center}
\noindent\hspace*{\parindent}Ich habe schon vor einiger Zeit eine Construction gefunden,
die ich Ihnen gelegentlich ein andermal mittheilen will.
.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.

Behalten Sie ferner in freundschaftlichem Andenken
\begin{flushright}\begin{tabular}{c}Ihren ergebensten Freund\\J. Fr. \textsc{Pfaff}.\}\end{tabular}\end{flushright}

\NumberedItem{2}
\begin{center}\large\textsc{Gauss} an \textsc{Gerling}.\end{center}
\noindent\hspace*{\parindent}Sie haben wol gezürnt, liebster \textsc{Gerling}, dass ich Ihr Verlangen,
Ihre Abhandlung Ihnen noch im vorigen Jahre zurückzusenden, nicht erfüllt habe.
Theils wünschte ich Ihnen über die Polygone die nöthige Auskunft zu geben; allein immer
konnte ich dazu keine Musse gewinnen, indem besonders die practischen Arbeiten fast alle
Zeit absorbiren. Theils hoffte ich, Ihnen ein
\par\vfill\noindent X1.\hfill16\par
\clearpage
\SourceLeaf{129}\ArithmeticHead{122}{L}{ALGEBRA.\quad NACHLASS.}
\noindent Exemplar meiner Vorlesung über die Attraction elliptischer Ringe [*)] beifügen
zu können, welches auch manches andre Ihnen wol Interessante enthält z. B. die ersten Linien
meiner arithmetisch-geometrischen Mittel; allein obgleich ich diese Vorlesung bereits vor
einigen Wochen zur Correctur gehabt, habe ich doch noch immer keine Abdrücke erhalten.
Länger darf ich aber mit meiner Antwort nicht zögern.

Zuvörderst danke ich verbindlichst für die Mittheilung Ihres Aufsatzes, den ich mit vielem
Vergnügen gelesen habe. Ihre Resultate sind merkwürdig und ich wünsche sehr, dass Sie diese
Versuche weiter fortsetzen mögen.

Ich glaube, dass Sie mit Unrecht die Theorie der Polygone in meinen D. A. scheuen,
und dass es nur auf den Versuch ankommt, wo Sie gewiss alles sehr leicht finden werden.
Wenn ich jezt ein Paar Stunden dazu anwende, über diesen Gegenstand zu schreiben,
so geschieht es in der Hoffnung, dass eben das Lückenhafte, welches in einer abgerissenen
Darstellung der 17-Theilung, die ich hier gebe, nothwendig bleiben muss, Sie anreizen wird,
das Allgemeine an der Quelle zu schöpfen. Für mich wenigstens sind und bleiben die
Unters[uchungen] der höhern Arithmetik, bei weitem das Allerschönste der Mathematik,
und der Genuss, den ich, auch an der schönsten astronomischen Untersuchung finde,
ist gar Nichts, verglichen mit dem, welchen die höhere Arithmetik gewährt.

Bloss synthetisch beweisen lässt sich die Constructibilität des 17-Ecks sehr leicht und kurz.

Es sei
\[360^0=17\varphi.\]
\noindent Ich setze
\[\begin{array}{l|l}
\cos\varphi+\cos4\varphi=a&a+b=e\\
\cos2\varphi+\cos8\varphi=b&c+d=f\\
\cos3\varphi+\cos5\varphi=c&\text{Also nach einem bekannten Satze}\\
\cos6\varphi+\cos7\varphi=d&1)\ e+f=-\tfrac12.
\end{array}\]
\noindent Durch leichte Entwickelung, mit der Überlegung, dass
\[\cos n\varphi=\cos(17-n)\varphi,\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) \textit{Determinatio attractionis etc.,} 1818,
Werke III, S. 331.]\par}
\clearpage
\SourceLeaf{130}\ArithmeticHead{123}{R}{ÜBER DAS REGELMÄSSIGE SIEBZEHNECK.}
\noindent findet man
\[\begin{array}{l|l}
2ab=e+f=-\tfrac12&2bc=a+2c+d\\
2ac=2a+b+d&2bd=a+2b+c\\
2ad=b+c+2d&2cd=e+f=-\tfrac12.
\end{array}\]
\noindent Hieraus also
\[2ac+2ad+2bc+2bd=4a+4b+4c+4d\]
\noindent d. i.
\[2ef=-2\]
\noindent oder
\[\makebox[0pt][r]{\hspace*{-10em}2)\hspace{8em}}ef=-1.\]
\noindent\hspace*{\parindent}Man sieht also aus 1) und 2), dass $e$ und $f$ Wurzeln der Gleichung
\[xx+\tfrac12x-1=0\]
\noindent sind also die eine gleich
\[=-\tfrac14+\surd\tfrac{17}{16},\ \text{die andre }=-\tfrac14-\surd\tfrac{17}{16}.\]
\noindent Dass die erste $=e$, die andre $=f$ ist, gibt eine oberflächliche Kenntniss der
numerischen Werthe; will man diese nicht benutzen, so ist die Untersuchung altioris indaginis
(besonders bei den Polygonen im \textls[120]{Allgemeinen}) und kann hier nicht entwickelt werden.
S. m. Abhandlung \textit{Summatio quarundam serierum singularium} 1808 [*)].

Ferner sind $a$ und $b$ Wurzeln der Gleichung
\[xx-ex-\tfrac14=0\]
\noindent also die Werthe
\[\begin{aligned}
&\tfrac12e\pm\surd(\tfrac14+\tfrac14ee)\\
&=-\tfrac18+\tfrac18\surd17\pm\tfrac18\surd(34-2\surd17).
\end{aligned}\]
\noindent Dass das obere Zeichen für $a$, das untere für $b$ gelten muss, ist in
\textls[120]{diesem} Falle leicht einzusehen, da
\[a-b=(\cos\varphi-\cos2\varphi)+(\cos4\varphi-\cos8\varphi)\]
\noindent offenbar positiv seyn muss. Auf ähnliche Weise wird
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke II, S. 9.]\par}
\par\vfill\noindent\hfill16\textsuperscript{*}\par
\clearpage
\SourceLeaf{131}\ArithmeticHead{124}{L}{ALGEBRA.\quad NACHLASS.}
\[\begin{aligned}
c&=-\tfrac18-\tfrac18\surd17+\tfrac18\surd(34+2\surd17)\\
d&=-\tfrac18-\tfrac18\surd17-\tfrac18\surd(34+2\surd17).
\end{aligned}\]
\noindent Endlich sind nun offenbar $\cos\varphi$ und $\cos4\varphi$ die Wurzeln der quadratischen
Gleichung (weil das Product $\cos\varphi\ \cos4\varphi=\tfrac12c$)
\[xx-ax+\tfrac12c\ [=0],\]
\noindent also
\[\begin{aligned}
\cos\varphi&=+\tfrac12a+\surd(\tfrac14aa-\tfrac12c)\\
\cos4\varphi&=+\tfrac12a-\surd(\tfrac14aa-\tfrac12c).
\end{aligned}\]
\noindent Da nun
\[2aa=2+b+2c\]
\noindent wird, so ist
\[\begin{aligned}
\cos\varphi&=\tfrac12a+\surd(\tfrac14+\tfrac18b-\tfrac14c)\\
&=-\tfrac1{16}+\tfrac1{16}\surd17+\tfrac1{16}\surd(34-2\surd17)
\overset{*}{+}\tfrac18\surd\{17+3\surd17\\
&\qquad\qquad{}-\surd(34-2\surd17)-2\surd(34+2\surd17)\}.
\end{aligned}\]
\noindent Diess ist dieselbe Formel, die in meinen D. A. p. 662 steht [*)], nur ist dort
durch einen Druckfehler statt des $+$, welches hier mit $*$ bezeichnet ist, ein $-$ gesetzt,
oder, was dasselbe ist, die dortige Formel stellt nicht $\cos\varphi$ sondern $\cos4\varphi$
d. i. $\sin\dfrac{90^0}{17}$ vor, also die halbe Seite des 34-Ecks. — Die übrigen Cosinus
bekommen ganz ähnliche Ausdrücke.

In den D. A. habe ich vorgezogen, statt des $\cos n\varphi$, die Grösse
\[\cos n\varphi+\surd-1\sin n\varphi\]
\noindent d. i. die Wurzel der Gleichung $x^{17}-1=0$ zu brauchen, wodurch alles viel
zierlicher wird.

Die obige Darstellung ist an sich zureichend. Im Allgemeinen, wenn es die Theilung des
Kreises in $p$ Theile gilt, wo $p$ eine Primzahl, kommt es darauf an, die
$\dfrac{p-1}{2}$ Cosinus der Bögen
\[\frac{360}p,\ 2\mathpunct{.}\frac{360}p,\ 3\mathpunct{.}\frac{360}p,\ldots,
\frac12(p-1)\mathpunct{.}\frac{360}p\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke I, S. 462, wo der Druckfehler verbessert ist.]\par}
\clearpage
\SourceLeaf{132}\ArithmeticHead{125}{R}{ÜBER DAS REGELMÄSSIGE SIEBZEHNECK.}
\noindent auf eine solche Weise in Gruppen zu theilen, dass ähnliche Erfolge hervorgehn wie hier,
und diess beruht lediglich [auf] arithmetischen Principien, die der 3. Abschnitt meiner
\textit{Disq} enthält. Alles hängt dabei von den Factoren der Zahl $\tfrac12(p-1)$ ab;
ist diese Zahl eine Potenz von 2, z. B.
\[p=3,\ 5,\ 17,\ 257,\ 65\,537,\]
\noindent so kommen bloss quadratische Gleichungen vor; hingegen z. B. für $p=31$, wo
$\tfrac12(p-1)=3\mathpunct{.}5$, ist eine cubische und eine Gleichung vom 5. Grade unausweichlich.

Das Geschichtliche jener Entdeckung ist bisher nirgends von mir öffentl. erwähnt;
ich kann es aber sehr genau angeben. Der Tag war der 29. März 1796, und der Zufall hatte
gar keinen Antheil daran. Schon früher war alles was auf die Zertheilung der Wurzeln der Gleichung
\[\frac{x^p-1}{x-1}=0\]
\noindent in zwei Gruppen sich bezieht, von mir gefunden, wovon der schöne Lehrsatz D. A. p. 637 [*)]
unten abhängt u. zwar im Winter 1796 (meinem ersten Semester in Göttingen), ohne dass ich den Tag
aufgezeichnet hätte. Durch angestrengtes Nachdenken über den Zusammenhang aller Wurzeln unter
einander nach arithmetischen Gründen, glückte es mir bei einem Ferienaufenthalt in Braunschweig,
am Morgen des gedachten Tages (ehe ich aus dem Bette aufgestanden war) diesen Zusammenhang auf
das klarste anzuschauen, so dass ich die specielle Anwendung auf das 17-Eck und die numerische
Bestätigung auf der Stelle machen konnte. Freilich sind später noch andere Untersuchungen des
7. Abschnitts der D. A. hinzu gekommen. Ich kündigte diese Entdeckung in der Jenaischen
Literaturzeitung an, wo mein Inserat ungefähr im May oder Junius 1796 [**)] abgedruckt seyn wird.
Der Druck meiner \textit{Disq. Arith.} fing im April 1798 an, ging langsam fort, wurde mehrere male
ganz unterbrochen (weil der Drucker von Braunschweig wegzog, daher vom Bogen R an, andere Schrift
gebraucht ist) und wurde im Sommer 1801 vollendet.

Im Jahr 1798 oder 1799 kam ein gewisser \textsc{Huguené} oder \textsc{Huguenot} (ein
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke I, S. 443.]\par
\noindent\hspace*{\parindent}[**) Siehe S. 3 dieses Bandes; die Anzeige ist in der That im Juni 1796 erschienen.]\par}
\clearpage
\SourceLeaf{133}\ArithmeticHead{126}{L}{ALGEBRA.\quad NACHLASS.}
\noindent preussischer Officier) durch Braunschweig, dem v. \textsc{Zimmermann} von meinen
Untersuchungen erzählte. Auf seine Bitte theilte ich ihm einen kleinen Aufsatz, der die Theorie
des 17-Ecks vollständig enthielt (ungefähr wie oben, aber viel ausführlicher) mit, den er behielt.
Dieser Mensch soll sich nachher nicht entblödet haben, in einem Werke, das er hat drucken lassen
[*)], welches ich aber selbst nicht gesehen habe, diese Sache auf eine solche Art vorzutragen,
dass der Leser glauben könnte, es sei des \textsc{Huguenot} eigne Arbeit! Unglücklicherweise aber,
soll dieses Buch sogar mehrere Jahre nach der Erscheinung meiner D. A. erst gedruckt seyn,
wodurch seine Unverschämtheit umso lächerlicher wird [**)]. — Übrigens darf ich Ihrer Discretion
und Ihrer Beurtheilung vertrauen, falls Sie von dem Geschichtlichen irgend etwas zu erwähnen
passend finden. .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.

Leben Sie wohl, liebster \textsc{Gerling} und erfreuen bald mit einigen Zeilen
\begin{flushright}Ihren ergebensten\end{flushright}
\noindent\hspace*{\parindent}Göttingen d. 6. Januar 1819.\hfill C. F. G.\par
\medskip
Soeben, indem ich das Paket absenden will, werden mir einige Abdrücke meiner Vorlesung
überbracht; ich ergreife also diese Gelegenheit, noch einen für Sie beizulegen.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) \textit{Mathematische Beyträge zur weiteren Ausbildung
angehender Geometer,} von dem K. Preuss. Hauptmann im Feld-Artillerie Corps v. \textsc{Huguenin},
Königsberg, bey Goebbels \& Unzer, 1803.]\par
\noindent\hspace*{\parindent}[**) \textsc{Gauss} war über das Buch v. \textsc{Huguenins} ungenau
unterrichtet. Auf S. 283 dieses Buches findet sich nämlich die folgende Fußnote:
»Dass das 17-Eck durch quadratische Gleichungen in einen Kreis beschrieben werden könne,
entdeckte zuerst ein junger Geometer aus Braunschweig, dessen Name wie ich mich erinnere
\textsc{Gaus} ist: er machte solches einigen Gelehrten bekannt und da dieses Verwundrung und
vielleicht einigen Unglauben erregte, so gab er etwas über sein Verfahren an. Zu dieser Zeit
(im J. 1796) befand ich mich in Braunschweig, wo ich solches nebst allem was man von dieser
unerwarteten Auflösung wusste, erfuhr und hatte das Vergnügen, diese Spur verfolgend,
seine \textls[120]{eigene Auflösung} in kurzer Zeit heraus zu bringen; die hier gegebene Auflösung
aber ist meine eigene und gänzlich von jener verschieden; daher es mir frey stehen wird,
diese als mein Eigenthum hier bekannt zu machen, indem ich die Herausgabe der ersten Auflösung,
welche gänzlich trigonometrisch war, ihrem Erfinder selbst überlasse«.]\par}
\ClosingRule
\clearpage

\clearpage
\SourceLeaf{134}\NoSourceHead
\pdfbookmark[1]{Allgemeines zur Lehre von den Gleichungen}{orig-gleichungen-allgemeines}
\HistoricTitle{[ALLGEMEINES\\ZUR LEHRE VON DEN GLEICHUNGEN].}
\SourceGroup{V}
\HistoricTitle{[DIE BEZIEHUNGEN ZWISCHEN DEN KOEFFIZIENTEN\\
EINER GLEICHUNG UND DEN POTENZSUMMEN IHRER WURZELN.]}
\HistoricCitation{[Eintragung im \textsc{Leiste}, S. 6, 7.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Sit data aequatio
\[x^n-Ax^{n-1}+Bx^{n-2}-Cx^{n-3}+\ldots=0\]
\noindent cuius radices
\[x',\ x'',\ x''',\ldots\ x^N.\]
\noindent\hspace*{\parindent}Sit
\[\begin{aligned}
\Sigma x&=(1)\\
\Sigma xx&=(2)\\
\Sigma x^3&=(3)
\end{aligned}\]
\noindent\& sic deinceps: tum
\[\begin{aligned}
A&=(1)\\
B&=\tfrac12(1)^2-\tfrac12(2)\\
C&=\tfrac16(1)^3-\tfrac12(1)(2)+\tfrac13(3)\\
D&=\tfrac1{24}(1)^4-\tfrac14(1)^2(2)+\tfrac18(2)^2+\tfrac13(1)(3)-\tfrac14(4).
\end{aligned}\]
\noindent\hspace*{\parindent}Sit E. g.
\[(1)=-1;\quad(2)=-3;\quad(3)=+17;\quad(4)=-27.\]
\clearpage
\SourceLeaf{135}\ArithmeticHead{128}{L}{ALGEBRA.\quad NACHLASS.}
\noindent Erit aequatio fundam.
\[x^4+x^3+2xx-4x+3=0\]
\[(\text{Obiter }=(xx+\tfrac12x+\tfrac52)^2-13(\tfrac12x+\tfrac12)^2)\]
\NumberedItem{2}
\[\begin{aligned}
(1)&=A\\
(2)&=AA-2B\\
(3)&=A^3-3AB+3C\\
(4)&=A^4-4AAB+6B^2+4AC-4D\\
(5)&=A^5-5A^3B+5AB^2+5AAC-5BC-5AD+5E\\
(6)&=A^6-6A^4B+9A^2B^2-2B^3+6A^3C+3CC-12ABC\\
&\quad{}-6AAD+6AE-6F+6BD
\end{aligned}\]
\[\begin{aligned}
(n)&=A^n-nA^{n-2}B+\frac{n\mathpunct{.}n-3}{1\mathpunct{.}2}A^{n-4}B^2
-\frac{n\mathpunct{.}n-4\mathpunct{.}n-5}{1\mathpunct{.}2\mathpunct{.}3}A^{n-6}B^3\ldots\\[6pt]
&\ldots-nA^{n-3}C+\frac{n\mathpunct{.}n-5}{1\mathpunct{.}2}A^{n-6}CC
-\frac{n\mathpunct{.}n-7\mathpunct{.}n-8}{1\mathpunct{.}2\mathpunct{.}3}A^{n-9}C^3\ldots
\end{aligned}\]
\noindent legem generalem vide pagina sequenti.

Coefficiens termini $a^mb^nc^pd^q\ldots$ (si $A$ significet numerum permutationum
huius expressionis)
\[=\frac A{m+n+p+\ldots}(m+2n+3p+\ldots).\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zu der vorstehenden Aufzeichnung vergl. man die Tagebuchnotizen
Nr. 6 vom 23. Mai 1796 und Nr. 28 vom 21. August 1796 sowie die bezüglichen Bemerkungen
im Artikel 15 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\clearpage
\SourceLeaf{136}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{[ALGEBRAISCHER LEHRSATZ.]}
\NumberedItem{1}
\HistoricCitation{[Aus Handbuch 21, Bg, S. 76.]}
\noindent\hspace*{\parindent}Eine ganz neue Ansicht der Gleichungen beruhet auf Folgendem. Das
unendliche Planum, welches alle complexen Grössen darstellt, theilt sich scharf
in $n$ Flächenräume, deren jeder Einer der Wurzeln der Gleichung
\[
fx=0
\]
angehört; jeder Scheidungslinie gehört eine Wurzel der Gleichung
\[
f'x=0
\]
an, und in allen Puncten Einer Scheidungslinie ist der imaginäre Theil von
$fx$ constant.

Instructiv wird die Entwicklung der Gleichung
\[
fx=2x^5+5x^4+20x^3+40xx+80x+g
\]
sein, für verschiedene schicklich gewählte Werthe des letzten Gliedes.

Man hat
\[
f'x=10(x^4+2x^3+6xx+8x+8)=10(xx+4)(xx+2x+2)
\]
deren Wurzeln also
\[
\begin{array}{rcl@{\qquad}l}
\alpha&=&+2i&\raisebox{-1.2ex}{$f\alpha=-80-64i+g$}\\
\alpha'&=&-2i&\\[.6ex]
\beta&=&-1+i&\raisebox{-1.2ex}{$f\beta=+42+10i+g$}\\
\beta'&=&-1-i&
\end{array}
\]
\par\vfill\noindent X 1.\hfill17\par
\clearpage
\SourceLeaf{137}\ArithmeticHead{130}{L}{ALGEBRA.\quad NACHLASS.}
\noindent Es ist also
\[
\begin{array}{r@{\quad}l@{\quad}l}
\mathrm{I.}&\text{für }g=+35\tfrac{23}{61}&\operatorname{Mod.}f\alpha=\operatorname{Mod.}f\beta=\tfrac{10}{61}\surd226505\\[.7ex]
\mathrm{II.}&\text{für }g=-49\tfrac79&\operatorname{Ang.}f\alpha=\operatorname{Ang.}f\beta'=180^0+\operatorname{Arc.\ tg.}\tfrac97\\[.7ex]
&&\operatorname{Ang.}f\alpha'=\operatorname{Ang.}f\beta=180^0-\operatorname{Arc.\ tg.}\tfrac97\\[.7ex]
\mathrm{III.}&\text{für }g=-36\tfrac{12}{17}&\operatorname{Ang.}f\alpha+180^0=\operatorname{Ang.}f\beta=\operatorname{Arc.\ tg.}\tfrac{37}{21}\\[.7ex]
&&\operatorname{Ang.}f\alpha'+180^0=\operatorname{Ang.}f\beta'=-\operatorname{Arc.\ tg.}\tfrac{37}{21}.
\end{array}
\]
\noindent\hspace*{\parindent}Einer Entwickelung werth ist die Gleichung
\[
fx=x^5-4x^4+8x^3-8xx+4x+g=0=x(xx-2x+2)^2+g,
\]
wo
\[
\begin{aligned}
f'x&=(5xx-6x+2)(xx-2x+2)\\
&=5\left(x-\frac{3+i}{5}\right)\left(x-\frac{3-i}{5}\right)(x-(1+i))(x-(1-i)).
\end{aligned}
\]
Namentlich in Beziehung auf die Linie, wo
\[
f(a+bi)=f(a-bi).
\]
\ClosingRule

\NumberedItem{2}
\begin{center}\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 2. April 1833.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. II. Altona 1860, S. 328.}
\noindent\hspace*{\parindent}Recht sehr danke ich Ihnen, theuerster Freund, für die gütige Mittheilung
des lineirten Papiers. Ich finde es sehr brauchbar besonders für Zeichnungen
jeder Art, denen rechtwinklige Coordinaten zum Grunde liegen, insofern
nicht die grösste Genauigkeit gefordert wird, und das ist bei meinen
Zeichnungen ohnehin nie der Fall, da ich sie nie mache, um etwas durch
Abmessung definitiv daraus abzuleiten; also für Zeichnung terrestrischer Puncte,
allenfalls auch selbst kleiner Sternkarten, Versinnlichung des Ganges des Barometers,
Variationen der Magnetnadel etc. etc., nicht weniger auch zu Zeichnungen,
die sich auf rein mathematische Sachen beziehen, wie z. B. in Rücksicht
auf die imaginären Wurzeln der Gleichungen, und gerade mit Gegenständen
der letztern Art habe ich mich in der letzten Zeit viel beschäftigt.
\clearpage
\SourceLeaf{138}\ArithmeticHead{131}{R}{GAUSS AN SCHUMACHER.}
\noindent Da Sie jetzt wohl meine Anzeige von \textsc{Fourier}[*)] gelesen haben, so interessirt
Sie vielleicht die Bemerkung, dass ich absichtlich S. 324[**)] »sondern
so lange als .\,.\,.\,.\,.\,. zweifelhaft bleiben muss« hier in gemessenen Worten
mich ausgedrückt habe, aber nicht weil ich \textls[120]{selbst} über Dasein oder Nichtdasein
eines solchen Zusammenhangs ungewiss geblieben, sondern weil in den
G. G. A. nicht der Ort war mich darüber auf bestimmtere Weise zu erklären.
Ich glaube auf das klarste nachweisen zu können, dass ein solcher Zusammenhang
\textls[120]{nicht} existirt, allein dies wird erst geschehen können, wenn ich einmal
Gelegenheit nehme meine Untersuchungen über die Wurzeln der Gleichungen
ausgearbeitet bekannt zu machen. Sie wissen, dass ich langsam schreibe,
allein das kommt hauptsächlich daher, weil ich mir nie anders gefallen kann,
als wenn in kleinem Raum möglichst viel ist, und kurz zu schreiben viel mehr
Zeit kostet als lang. Wollte ich jene Untersuchungen, die, wenn ich sie
einmal entwickele, nur eine mässige Zahl Bogen betragen dürfen, mit der
Breite, wie \textsc{Fouriers} Buch geschrieben ist, vortragen, so würde ich vielleicht
nur $\tfrac14$ so viel Zeit und mehrere grosse Quartbände gebrauchen.
.\,.\,.\,.\,.\,.
\NumberedItem{3}
\begin{center}\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 1836. Junius 20.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. III. Altona 1861, S. 68--69.}
\noindent .\,.\,.\,.\,.\,.\,.\,.\quad Bei Gelegenheit der Vorlesung, die ich halte, bin ich veranlasst
in diesen Tagen auf die Theorie der Gleichungen zurückzukommen, der ich
jetzt einen ganz neuen Gesichtspunkt abgewonnen habe, in Folge von welchem
es mir nicht unwahrscheinlich ist, dass sich \textls[120]{dennoch} eine Brücke zwischen
\textsc{Fouriers} critischen Punkten und bestimmten Paaren von imaginären Wurzeln
schlagen lässt. Vor etwa 3 Jahren habe ich in einem Briefe an Sie die entgegengesetzte
Meinung ausgesprochen, aber freilich hatte ich damals nicht
alle auf den Gegenstand bezüglichen Details entwickelt, was, wenn man einen
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke III, S. 119.]\par
\noindent\hspace*{\parindent}[**) Werke III, S. 121, Zeile 10--12.]\par}
\par\vfill\hfill17*\par
\clearpage
\SourceLeaf{139}\ArithmeticHead{132}{L}{ALGEBRA.\quad NACHLASS.}
\noindent negativen Satz zu beweisen hat, nothwendig ist um ganz gewiss zu sein. Die
allgemeinen Apperçus, die in 999 Fällen gut gehen, können das 1000te mal am
Ende in einen cul de sac führen. Berichtigen Sie diesmal meine damaligen
vielleicht zu positiven Behauptungen, aber bemerken Sie zugleich, dass ich
nicht ohne Ursach pauca sed matura zu meinem Wahlspruch für alles zu
\textls[120]{veröffentlichende} gemacht habe. Die allgemeinen Apperçus sind die Geburten
Einer Stunde, aber um daraus etwas gereiftes zu machen, ist oft lange,
oft jahrelange grosse Detailarbeit nöthig, von der man voraussieht, dass man
sie gewiss durchführen kann, wenn man sich dazu gibt, obwohl auch dann
immer noch manche ähnliche Geburten zweiten und dritten Ranges, die schon
auf Ordre kommen müssen, nöthig sind. Procreare iucundum, at parturire
molestum. Was übrigens meinen gegenwärtigen Gesichtspunkt betrifft, so
würden auch erst sehr zeitraubende Details, um alle Verzweigungen zu verfolgen,
nöthig sein, und ich glaube, nicht, dass ich, indem so vielerlei unter
\par\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\begin{center}\small[Der Schluß des Briefes fehlt.]\end{center}
\NumberedItem{4}
\begin{center}\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 24. Juni 1836.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. III. Altona 1861. S. 72.}
\noindent .\,.\,.\,.\,.\,.\quad Ich habe in den letzten Tagen meine Ideen über die Gleichungen
weiterverfolgt, aber das Resultat ist eher das entgegengesetzte, und führt vielmehr
zur Bestärkung in meiner früheren Ansicht, dass es einen in der Natur
der Sache liegenden allgemeinen willkürfreien Zusammenhang zwischen den
einzelnen critischen Punkten und den einzelnen Paaren von imaginären Wurzeln
gar nicht gibt. Es scheint mir selbst, dass ich in meinem letzten Briefe dem
Ausdruck meiner früheren Ansicht in einem älteren Briefe Unrecht gethan
habe, indem mir jetzt (nach langer Unterbrechung) jene frühere Ansicht \textls[120]{nicht}
\textls[120]{gleich} in derselben Frische gegenwärtig war, in der ich sie damals aufgefasst
hatte. Soviel bleibt aber immer gewiss, dass bei solchen negativen Sätzen [für]
die Verwandlung der subjectiven Überzeugung in eine objective (für andere)
\clearpage
\SourceLeaf{140}\ArithmeticHead{133}{R}{GAUSS AN SCHUMACHER.}
\noindent eine höchst abschreckende Detailarbeit erforderlich wäre. Man würde, um
die Verschiedenheit der Fälle wirklich anschaulich zu machen, eine grosse
Menge von Gleichungen in concreto durch Curven versinnlichen müssen; jede
Curve müsste durch Punkte gezeichnet werden, und die Bestimmung eines
einzigen Punkts erfordert schon langwierige Rechnungen. Sie sehen es wohl
der Fig. 4 bei meiner ersten Schrift von 1799 nicht an, wie viel Arbeit die
richtige Zeichnung dieser Curve erfordert hat, und doch ist diess vergleichungsweise
nur ein sehr einfacher Fall gegen viele, die hier betrachtet werden
müssten. .\,.\,.\,.\,.\,.
\par\bigskip\begin{center}\textbf{BEMERKUNGEN.}\end{center}
{\small
\noindent\hspace*{\parindent}\textbf{I.} Von der Richtigkeit des von \textsc{Gauss} in der Aufzeichnung [1.] ausgesprochenen Satzes kann man sich
nach einer mündlichen Mitteilung von F. \textsc{Klein} wie folgt überzeugen. Setzt man $f(x)=w$ und bezeichnet
die Wurzeln der Gleichung $f'(x)=0$ — die der Einfachheit wegen alle von einander verschieden sein mögen —
durch $\alpha_1,\alpha_2,\ldots,\alpha_{n-1}$, so sind die Punkte $w=f(\alpha_1),f(\alpha_2),\ldots,f(\alpha_{n-1})$ die im Endlichen gelegenen einfachen
Verzweigungspunkte der algebraischen Funktion $x$ von $w$. Denkt man sich die zu dieser Funktion gehörige
$n$-blättrige \textsc{Riemann}sche Fläche in der Weise konstruiert, daß man durch die Verzweigungspunkte $f(\alpha_1)$,
$f(\alpha_2),\ldots,f(\alpha_{n-1})$ zur reellen $w$-Achse parallel laufende Verzweigungsschnitte legt und etwa längs des von
$f(\alpha_\varkappa)$ ausgehenden Schnittes die Blätter $1$ und $\varkappa+1$ aneinander heftet, so liefert die Abbildung der Blätter
dieser Fläche auf die $x$-Ebene die durch die Bilder der Verzweigungsschnitte begrenzten $n$ Flächenräume,
von denen in dem \textsc{Gauss}schen Satze die Rede ist. In der Handschrift geht diesem Satze unmittelbar voran
der Werke III, S. 112 und Werke VIII, S. 32 abgedruckte Lehrsatz mit einem Beispiel. Beide Sätze gehören
zusammen und fallen, wie auch die Eingangsworte der Aufzeichnung [1.] zeigen, unter den »ganz
neuen Gesichtspunkt«, den \textsc{Gauss} in der Briefstelle [3.] erwähnt.
\par\hfill\textsc{Schlesinger}.\par\medskip
\noindent\hspace*{\parindent}\textbf{II.} Die in den Briefstellen [2.]—[4.] an \textsc{Schumacher} und auch schon früher in dem Briefe an \textsc{Drobisch}
(S. 106, 107) gemachten Bemerkungen, die an \textsc{Fouriers} \textit{Analyse des équations déterminées} (Paris,
1831, deutsch in \textsc{Ostwalds} Klassikern Nr. 127) anknüpfen, verlangen ein Eingehen auf \textsc{Gauss'} Anzeige dieses
Werkes (Werke III, S. 119), da einige Angaben dieser Anzeige einer Richtigstellung bedürfen. Die Aussage
Werke III, S. 121, Zeile 4: »In der That ist es zwar wahr, dass die Gleichung $X=0$ \textls[120]{zusammengezählt}
genau soviele Paare imaginärer Wurzeln enthält, als solche Ausfälle oder kritische Stellen vorkommen«,
trifft bei der a. a. O. S. 120, Zeile 5 bis 1 v. u. gegebenen Definition der kritischen Stellen nicht
zu, wie schon das Beispiel der Gleichung $(x-b)^n-c=0$ zeigt, wo $n$ eine gerade Zahl $\geqq4$, $b$ beliebig
reell, $c$ positiv sein soll. Trotz ihrer $n-2$ verschiedenen imaginären Wurzeln hätte die Gleichung keine
kritische Stelle im Sinne von \textsc{Gauss}. Wir definieren (vergl. Archiv der Mathem. und Physik (3) \textbf{16}, 1910,
S. 157) eine kritische Stelle auf folgende Weise: Es bedeuten $f(x)=0$ eine Gleichung $n^{\mathrm{ten}}$ Grades mit
reellen Koeffizienten, $f'(x),f''(x),\ldots$ die Derivierten von $f(x)$ und $\alpha$ eine reelle Größe; in der Reihe $f(\alpha)$,
$f'(\alpha),\ldots,f^{(n)}(\alpha)$ sei $e$ die Anzahl der verschwindenden intermediären Funktionen *), $c$ und $d$ die Anzahl
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) Sollte also etwa $f(\alpha)=f'(\alpha)=\cdots=f^{(l-1)}(\alpha)=0$ sein, so sind diese ersten $l$ verschwindenden
Größen bei der Bestimmung von $e$ nicht mitzuzählen.
\par}
\clearpage
\SourceLeaf{141}\ArithmeticHead{134}{L}{ALGEBRA.\quad NACHLASS.}
{\small\noindent der durch eine ungerade Zahl fehlender Glieder unterbrochenen Zeichenwechsel bezw. Zeichenfolgen und
$\sigma=e-c+d$. Wenn $\sigma\geqq2$ ist, so heiße $\alpha$ eine kritische Stelle von $f(x)=0$ *). Bei dieser Definition
gilt der folgende \textls[120]{präzisierte} \textsc{Fourier}sche Satz: Es seien $a$ und $a'$ zwei beliebige reelle Zahlen $(a<a')$;
bedeutet $Z_a$ bezw. $Z_{a'}$ die Anzahl der Vorzeichenwechsel in den Reihen
\[
\begin{array}{r@{\qquad}l}
(1)&f(a),\ f'(a),\ f''(a),\ \ldots,\ f^{(n)}(a),\\[.5ex]
(2)&f(a'),\ f'(a'),\ f''(a'),\ \ldots,\ f^{(n)}(a')
\end{array}
\]
und ist $2\lambda$ die Summe der sämtlichen ihrer Definition nach niemals ungeraden Zahlen $\sigma$, die allen zwischen
$a$ und $a'$ gelegenen kritischen Stellen von $f(x)=0$ entsprechen, so ist stets
\[
\begin{array}{r@{\qquad}l}(3)&Z_a-Z_{a'}-2\lambda\geqq0\end{array}
\]
und die durch die linke Seite von (3) definierte Zahl gibt die \textls[120]{genaue} Anzahl der zwischen den Grenzen
$a$ und $a'$ gelegenen Wurzeln von $f(x)=0$, jede Wurzel nach ihrer Vielfachheit gezählt. Für den Fall,
daß die Grenzen $a$ und $a'$ kritische Stellen oder Wurzeln von $f(x)=0$ sind, ist für die Bildung von
$2\lambda$ und die Zählung der Gleichungswurzeln $a$ auszuschließen, $a'$ einzuschließen **). Für $a=-\infty$,
$a'=+\infty$ erhält man den folgenden Satz, der an die Stelle der \textsc{Gauss}schen Angabe zu treten hat: Die
Anzahl aller imaginären Wurzeln von $f(x)=0$ ist gleich der Summe aller Zahlen $\sigma$, die den sämtlichen
zwischen $-\infty$ und $+\infty$ gelegenen kritischen Stellen von $f(x)=0$ entsprechen. — Aus der Ungleichung
(3) folgt, daß, wenn zwischen $a$ und $a'$ eine kritische Stelle liegt, für die $\sigma>2$ ist, $Z_a-Z_{a'}>2$ sein muß.
Hiernach trifft die Aussage von \textsc{Gauss} (Werke III, S. 120, Zeile 11 v. u.), wonach »sämtliche einzelne
Differenzen $g'-g,\ g''-g',\ g'''-g''$ u. s. w. nur entweder $=1$ oder $=2$ werden«, wenn man die Grenzen
eng genug wählt, nicht zu. Daß man $g'-g$ nichts stets $\leqq2$ machen kann, war \textsc{Fourier} bekannt, wie
aus seiner »Regel des doppelten Vorzeichens« (a. a. O. S. 103) hervorgeht, wo er auch das Beispiel einer
Gleichung mit 14 imaginären Wurzeln erwähnt. Die oben gegebene Definition der kritischen Stellen ist
ihrem Wesen nach auch nur eine Präzisierung der genannten \textsc{Fourier}schen Regel.

Daß sich nicht »eine Brücke zwischen \textsc{Fouriers} critischen Punkten und bestimmten Paaren von imaginären
Wurzeln schlagen lässt« (vergl. die Briefstelle [3.]), folgt aus dem Beispiel $(x-b)^n+c=0$ ($n$ gerade,
$b$ reell, $c>0$), mit der einzigen kritischen Stelle $b$ und $n$ verschiedenen imaginären Wurzeln. Offen bleibt
aber noch die folgende Frage: Es sei für $f(x)=0$ die Anzahl $m$ der kritischen Stellen nicht größer als $\dfrac n2$
und für jede $\sigma=2$ ***); gibt es dann »einen willkürfreien Zusammenhang« (vergl. die Briefstelle [4.]) zwischen
den einzelnen dieser $m$ kritischen Stellen und $m$ Paaren von imaginären Wurzeln der Gleichung $f(x)=0$?
\par\hfill\textsc{Alfred Loewy}.\par
\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) Für das Beispiel ist $b$ eine kritische Stelle mit $e=n-1$, $c=1$, $d=0$, also $\sigma=n-2$.
\par\noindent\hspace*{\parindent}**) Der von \textsc{Gauss}, Werke III, S. 120, Zeile 8, bei Seite gesetzte »ausnahmliche Fall« schließt aus,
daß eine der Größen aus den Reihen (1), (2) gleich Null wird. Es handelt sich also um eine etwas stärkere
Beschränkung, als wenn man fordert, daß $a$ und $a'$ weder Gleichungswurzeln noch kritische Stellen sein sollen.
\par\noindent\hspace*{\parindent}***) Schon der Fall $\sigma=2$ kommt nicht nur entsprechend der \textsc{Gauss}schen Anzeige, die nur $d=1$
zuläßt, zustande, sondern in allgemeinster Weise für ein beliebiges ganzzahliges $e$, wenn $c=e-1$, $d=1$
oder $c=e-2$, $d=0$ ist. Es folgt dies aus $\sigma=2$ und aus der gemäß Definition der Zahlen $c,d,e$
stets giltigen Relation $e\geqq c+d$.
\par}
\ClosingRule

\clearpage
\clearpage
\SourceLeaf{142}\NoSourceHead
\pdfbookmark[0]{Analysis}{orig-analysis}\hypertarget{orig-analysis}{}\zlabel{orig-analysis}
\vspace*{2in}
\HistoricTitle{ANALYSIS.}
\begin{center}NACHTRÄGE ZU DEN BÄNDEN III UND VIII.\end{center}
\clearpage
\SourceLeaf{143}
\SourceLeaf{144}\ArithmeticHead{137}{R}{}
\begin{center}\bfseries
NACHTRÄGLICHE BEMERKUNG ZU DER S. 36--64 DES VIII. BANDES ABGEDRUCKTEN
ABHANDLUNG: DE INTEGRATIONE FORMULAE DIFFERENTIALIS $(1+n\cos\varphi)^\nu d\varphi$.
\end{center}
\noindent\hspace*{\parindent}Es ist hier ein bedauernswerter Irrtum zu berichtigen, der sich bei der früheren Herausgabe von
Stücken des \textsc{Gauss}schen Nachlasses, die sich auf Analysis beziehen, eingeschlichen hat (wie ich dies
übrigens bereits 1902 in meinem damaligen \textit{Bericht über den Stand der Herausgabe von Gauss’ Werken},
Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen S. 12,
ausgeführt habe).

Im Jahre 1893 wurde von \textsc{Wilhelm Meyer} (Göttingen) in den Akten der Königlichen Gesellschaft
der Wissenschaften ein Manuskript mit dem Titel \textit{De integratione formulae differentialis} $(1+n\cos\varphi)^\nu d\varphi$
gefunden, das weder einen Verfassernamen noch eine Angabe über Ort und Zeit der Abfassung enthielt,
dessen Handschrift aber derjenigen des jugendlichen \textsc{Gauss} so ähnlich war, daß über den Verfasser kein
Zweifel zu bestehen schien. So wurde es von E. \textsc{Schering} in den Nachrichten von der K. Gesellschaft der
Wissenschaften vom Jahre 1893, S. 617--646, als von \textsc{Gauss} herrührend veröffentlicht und auch im Bd. VIII
der Werke, 1900, S. 35--64 wieder abgedruckt, trotzdem R. \textsc{Fricke} (der im Bd. VIII die Beiträge zur Analysis bearbeitete)
auf eine Reihe von Unstimmigkeiten aufmerksam wurde, denen er in der Anmerkung auf
S. 64 des genannten Bandes Ausdruck gegeben hat.

Ganz unabhängig davon hat mir bald darauf \textsc{Conrad Müller}, der sich damals auf meine Veranlassung
mit Studien über die an der Göttinger Universität um die Wende des 18. Jahrhunderts wirkenden
Mathematiker beschäftigte, eines Tages (1902) berichtet, daß er in den Göttingischen Anzeigen von 1800,
Stück 31, eine Besprechung von \textsc{Kästner} über eine von \textsc{Thibaut} eingereichte Schrift gefunden habe, die
im wesentlichen eine vom Verfasser selbst herrührende Inhaltsangabe enthalte. Die Vergleichung ergab
dann sofort, daß es sich dabei genau um die vorgenannte, also fälschlich \textsc{Gauss} zugeschriebene Arbeit
handelte. Nun ist wirklich jeder Zweifel ausgeschlossen: nicht \textsc{Gauss}, sondern \textsc{Thibaut} ist der Verfasser.
\par\noindent\hfill\textsc{Klein}.\par
\ClosingRule
\vfill\noindent\small X1.\hfill18\hspace*{.15\linewidth}\normalsize
\clearpage

\SourceLeaf{145}\NoSourceHead
\HistoricTitle{NACHLASS.}
\pdfbookmark[1]{Exercitationes mathematicae}{orig-exercitationes}
\HistoricTitle{EXERCITATIONES MATHEMATICAE.}
\HistoricCitation{[Zettel in Fh, Kapsel 50.]}
\NumberedItem{1}
\begin{center}\itshape Demonstratio elementaris propositionis de productis e Cosinibus.\end{center}
\[\begin{aligned}
\sin\tfrac1{13}\pi\mathpunct{.}\cos\tfrac1{13}\pi&=\tfrac12\sin\tfrac2{13}\pi\\
\tfrac12\sin\tfrac2{13}\pi\mathpunct{.}\cos\tfrac2{13}\pi&=\tfrac14\sin\tfrac4{13}\pi
\end{aligned}\]
\noindent\& sic porro et si tandem
\[\sin\frac{2^n\pi}{13}=\pm\sin\frac1{13}\pi\]
\noindent erit
\[\frac1{2^n}=\pm\cos\frac1{13}\pi\mathpunct{.}\cos\frac2{13}\pi\mathpunct{.}\cos\frac4{13}\pi\ldots\cos\frac{2^{n-1}}{13}\pi.\]
\noindent Eodem modo demonstratur productum
\[\cos\frac m{13}\pi\mathpunct{.}\cos\frac{2m}{13}\pi\ldots\cos\frac{2^{n-1}m}{13}\pi\]
\noindent dare idem productum. Hae veritates etiam aeque facile absque omni calculo
per solam polygoni inspectionem demonstrantur.
\par\noindent\hfill\textit{Aug. 21. 96.}\par
\ClosingRule
\clearpage
\SourceLeaf{146}\ArithmeticHead{139}{R}{EXERCITATIONES MATHEMATICAE.}
\NumberedItem{2}
\noindent\hspace*{\parindent}Perfacilis est demonstratio geometrica propositionis
\[\cos0+\cos\tfrac{2\pi}n+\cos\tfrac{4\pi}n+\cos3\tfrac{2\pi}n+\ldots+\cos(n-1)\tfrac{2\pi}n\ \text{esse}=0,\]
\noindent si polygonum in hoc situ consideretur:
\begin{center}
\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.55pt]
\draw[dash pattern=on 2.3pt off 3.2pt] (25,452)--(1228,452);
\draw[dash pattern=on 2.3pt off 3.2pt] (270,38)--(270,457);
\draw[dash pattern=on 2.3pt off 3.2pt] (318,296)--(318,457);
\draw[dash pattern=on 2.3pt off 3.2pt] (971,294)--(971,454);
\draw[dash pattern=on 2.3pt off 3.2pt] (1015,33)--(1015,454);
\draw (275,36)--(318,296)--(519,457)--(777,457)--(971,294)--(1014,33);
\end{tikzpicture}
\end{center}
\noindent\hfill\textit{Eodem.}\par
\ClosingRule
\NumberedItem{3}
\noindent\hspace*{\parindent}Summa Serierum periodos quarum summa $=0$ tenentium commode invenitur,
si singula membra per successivas variabilis cuiusdam $x$ potestates
multiplicentur, unde huius seriei, quae est recurrens, summa sic exhibetur:
\[\frac{a+bx+cxx+\ldots}{1-x^n},\]
\noindent quae pro nostro casu $x=1$ abit in hanc formam $\frac00$. Si valor huius expressionis
per regulas notas investigetur, ad eadem pervenietur, quae B[eatus]
D[\textsc{aniel}] \textsc{Bern[oulli]} ex principio metaphysico, sc. rationis sufficientis eruerat.
\par\noindent\hfill\textit{Aug. 28. 96.}\par
\ClosingRule
\vfill\noindent\hfill18\textsuperscript{*}\hspace*{.12\linewidth}\par
\clearpage
\SourceLeaf{147}\ArithmeticHead{140}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{4}
\[\text{Lim. }\frac{\Sigma\,\text{pr. ad }n\text{ infra }n}{nn}\]
\noindent (Pr. usque ad $P+30n$) sunt
\[(4-1)(3^2-1)(5^2-1)n=576n\]
\noindent ideo a
\[P\ldots Pn\quad\text{generaliter}\quad
\frac{1\mathpunct{.}3}{2\mathpunct{.}2}\mathpunct{.}\frac{2\mathpunct{.}4}{3\mathpunct{.}3}\mathpunct{.}\frac{4\mathpunct{.}6}{5\mathpunct{.}5}\ldots nn.\]
\noindent Si $P:n=\infty:1$
\par\noindent adeoque
\[\begin{aligned}
\text{Limes quaesitus}&=\tfrac12\mathpunct{.}\frac{1\mathpunct{.}3}{2\mathpunct{.}2}\mathpunct{.}\frac{2\mathpunct{.}4}{3\mathpunct{.}3}\mathpunct{.}\frac{4\mathpunct{.}6}{5\mathpunct{.}5}\ldots\\
&=\frac3{\pi\pi}=\frac3{9{,}8696}=0{,}3039+
\end{aligned}\]
\ClosingRule
\NumberedItem{5}
\noindent\hspace*{\parindent}Si $\Phi$ significet eiusmodi functionem ut sit
\[\Phi:\int\frac{dx}{\surd(1-x^3)}=x,\]
\noindent erit
\[\begin{aligned}
\Phi x={}&x-\tfrac12\mathpunct{.}\tfrac14Ax^3+\tfrac36\mathpunct{.}\tfrac17Bx^3-\tfrac58\mathpunct{.}\tfrac1{10}Cx^3\\
&+\tfrac1{13}\mathpunct{.}\tfrac9{12}Dx^3-\tfrac1{16}\mathpunct{.}\tfrac{11}{14}Ex^3
(+\tfrac1{19}\mathpunct{.}\tfrac{15}{18}Fx^3-\tfrac1{22}\mathpunct{.}\tfrac{17}{21}Gx^3+\ldots)
\end{aligned}\]
\noindent Seu concinnius
\[\begin{aligned}
={}&x-\frac{1\mathpunct{.}3}{2\mathpunct{.}3\mathpunct{.}4}Ax^3
+\frac{3\mathpunct{.}5}{5\mathpunct{.}6\mathpunct{.}7}Bx^3
-\frac{5\mathpunct{.}9}{8\mathpunct{.}9\mathpunct{.}10}Cx^3\\
&+\frac{9\mathpunct{.}11}{11\mathpunct{.}12\mathpunct{.}13}Dx^3
-\frac{11\mathpunct{.}15}{14\mathpunct{.}15\mathpunct{.}16}Ex^3+\ldots
\end{aligned}\]
\ClosingRule
\clearpage
\SourceLeaf{148}\ArithmeticHead{141}{R}{EXERCITATIONES MATHEMATICAE.}
\NumberedItem{6}
\noindent\hspace*{\parindent}Si
\[\Phi:\int\frac{dx}{\surd(1-x^4)}=x,\]
\noindent erit
\[\Phi x=x-\frac1{10}x^5+\frac1{120}x^9-\frac{11}{15600}x^{13}+\frac{211}{13000\mathpunct{.}272}x^{17}-\ldots\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\ClosingRule
\NumberedItem{7}
\noindent\hspace*{\parindent}Incumbant corpora $A,B,C$ \&c plano hor[izontali] (quod sine frictione
concipimus) filis utcunque connexa; applicetur filo in $E$ potentia secundum
$EF$, ita ut punctum $E$ semper super hac linea protrahatur; quaeritur motus
corporum $A,B,C,\ldots$
\begin{center}
\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.55pt]
\draw (163,89) circle[radius=24];
\draw (464,85) circle[radius=34];
\draw (111,495) circle[radius=70];
\draw (357,414) circle[radius=50];
\draw (185,84)--(430,85);
\draw (157,113)--(122,426);
\draw (456,119)--(378,367);
\draw (178,479)--(310,435);
\draw (407,423)--(670,470);
\draw (670,470)--(636,287) .. controls (623,235) and (690,224) .. (702,280)--(678,457);
\draw (430,747)--(978,88);
\draw (438,762)--(993,99);
\end{tikzpicture}
\end{center}
\ClosingRule
\NumberedItem{8}
\noindent\hspace*{\parindent}Investigare polyhedra regularia, quae originem ducunt a polygonis huius
figurae
\clearpage
\SourceLeaf{149}\ArithmeticHead{142}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line width=.55pt]
\draw (301,28)--(470,542)--(36,220)--(570,222)--(132,530)--cycle;
\end{tikzpicture}
\end{center}
\noindent Quot formas diversas polyg[onum] hab[ere] potest?
\[\text{Resp[onsio]: }\frac{\text{Num: primorum infra }N\text{ ad }N}{2}\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\ClosingRule
\NumberedItem{9}
\noindent\hspace*{\parindent}Evolvere prod[ucta]
\[\begin{gathered}
1-x\mathpunct{.}1-x^2\mathpunct{.}1-x^3\mathpunct{.}1-x^4\ldots\\
1-x\mathpunct{.}1-x^2\mathpunct{.}1-x^4\ldots
\end{gathered}\]
\ClosingRule
\NumberedItem{10}
\noindent\hspace*{\parindent}Invenire
\[\text{Lim: }\frac{\Sigma\,\text{pr. ad }n\text{ infra }n}{nn}\]
\[\pm\quad0{,}307.\]
\ClosingRule
\NumberedItem{11}
\noindent\hspace*{\parindent}Ex aeq[uationibus]
\[\begin{array}{r|r|r|r}
0=Aa'&=Aa''&=Aa'''&=Aa^{\mathrm{IV}}\\
+Ba''&+Ba'''&+Ba^{\mathrm{IV}}&+Ba'\\
+Ca'''&+Ca^{\mathrm{IV}}&+Ca'&+Ca''\\
+Da^{\mathrm{IV}}&+Da'&+Da''&+Da'''
\end{array}\]
\clearpage

\SourceLeaf{150}\ArithmeticHead{143}{R}{EXERCITATIONES MATHEMATICAE.}
\noindent sequi: \textls[120]{sive}
\[A=B=C=D=0\]
\noindent\textls[120]{sive}
\[a'=a''=a'''=a^{\mathrm{IV}}=0.\]
\begin{center}\bfseries BEMERKUNGEN ZU DEN EXERCITATIONES MATHEMATICAE.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zu [1.] und [2.] ist zu bemerken, daß von demselben Tage, 21. August 1796, die beiden Tagebuchaufzeichnungen
Nr. 28. und Nr. 29. herrühren; in der Nr. 28. wird auf die \textit{Exercitationes mathematicae} ausdrücklich Bezug genommen.

Die Notiz [3.] ist (nach einer schriftlichen Mitteilung von P. \textsc{Stäckel}) im Anschluß an die Beschäftigung
mit drei Abhandlungen von \textsc{Daniel Bernoulli} entstanden, die in den Novi Comment. Acad. Petrop.
\textbf{16} (1771), S. 71, \textbf{17} (1772), S. 5, \textbf{18} (1773), S. 3 enthalten sind und sich auf Reihen von der Form
\[a_1+a_2+\ldots+a_n+a_1+a_2+\ldots+a_n+a_1+a_2+\ldots\text{ in inf.}\]
\noindent beziehen, wo
\[a_1+a_2+\ldots+a_n=0\]
\noindent ist. Die ersten $n$ Glieder $a_1,a_2,\ldots,a_n$ nennt D. \textsc{Bernoulli} die \textls[120]{Periode}.\linebreak
Summiert man gliedweise und bezeichnet mit $s_\varkappa$ die Summe der $\varkappa$ ersten Reihenglieder, so ist
\[s_n=0,\ s_{n+1}=s_1,\ s_{n+2}=s_2,\ldots,s_{2n}=0,\ldots\]
\noindent und da die $n$ Summen $s_1,s_2,\ldots,s_n$ auf diese Weise gleichberechtigt sind, so schließt D. \textsc{Bernoulli}
ähnlich wie \textsc{Leibniz} bei
\[1-1+1-1+\ldots,\]
\noindent daß der wahre Wert der Summe das arithmetische Mittel aus den $n$ ersten Teilsummen ist; darin besteht
(siehe a. a. O. \textbf{18}, S. 5) das »ratiocinium metaphysicum«. —

\textsc{Gauss} setzt die Potenzreihe an
\[a_1+a_2x+a_3x^2+\ldots+a_nx^{n-1}+a_1x^n+\ldots,\]
\noindent die für $x=1$ in die betrachtete Reihe übergeht und formal aus der Entwickelung des Bruches
\[\frac{a_1+a_2x+a_3x^2+\ldots+a_nx^{n-1}}{1-x^n}\]
\noindent entsteht. Für $x=1$ ergibt sich »per regulas notas« als Grenzwert
\[-\frac{a_2+2a_3+3a_4+\ldots+(n-1)a_n}{n},\]
\noindent was wegen $s_n=0$ mit dem arithmetischen Mittel der $n$ ersten Teilsummen übereinstimmt.

Wir bemerken noch, daß D. \textsc{Bernoulli} Reihen von der hier betrachteten Art erhält, indem er in
\[\begin{gathered}
\sin x+\sin2x+\sin3x+\ldots,\\
\cos x+\cos2x+\cos3x+\ldots
\end{gathered}\]
\clearpage
\SourceLeaf{151}\ArithmeticHead{144}{L}{ANALYSIS.\quad NACHLASS.}
\noindent für $x$ einen aliquoten Teil von $\pi$ setzt. Man vergl. hierzu die Tagebuchnotiz Nr. 29. Ferner werde auf
die einschlägige neuere Literatur verwiesen\footnote{Vergl. G. \textsc{Frobenius}, \textsc{Crelles} Journal f. Mathematik \textbf{89} (1880), S. 262;
O. \textsc{Hölder}, Mathem. Annalen \textbf{20} (1882), S. 535 und zahlreiche daran anschließende Arbeiten.}.

Zu [4.] und [10.] vergl. man die Erläuterungen auf S. 18 dieses Bandes.

Die in [5.] betrachtete Umkehrung eines elliptischen Integrals kommt auch in der Notiz Nr. 32 des
\textit{Tagebuchs} vom 9. September 1796 vor und wird in der Tagebuchnotiz Nr. 33 vom 14. September verallgemeinert.
Hier sowohl wie in der Tagebuchnotiz Nr. 33 bedient sich \textsc{Gauss} einer eigentümlichen rekurrierenden
Bezeichnungsweise für die Glieder einer Reihe; es bedeutet nämlich $A$ das erste, $B$ das zweite, $C$ das dritte
Glied der betreffenden Reihe, u. s. w. Diese Bezeichnung wird von J. \textsc{Stirling}\GaussNewcommand{\thefootnote}{**)}\footnote{J. \textsc{Stirling},
\textit{Methodus Differentialis sive Tractatus de summatione et interpolatione serierum infinitarum}, Londini 1730, S. 3.}
benutzt, der sie auf \textsc{Newton} zurückführt\GaussNewcommand{\thefootnote}{***)}\footnote{A. a. O. S. 31.}.
Daß sich \textsc{Gauss} zu der hier in Betracht kommenden Zeit mit \textsc{Stirling} beschäftigt hat, geht auch aus anderen Zeugnissen hervor, vergl. weiter unten.

Die in [6.] mit $\Phi$ bezeichnete Funktion nannte \textsc{Gauss} später den \textls[120]{sinus lemniscaticus}; die hier
gegebene Reihenentwickelung findet sich mehrfach auch im »\textsc{Leiste}« (bei S. 20 nur bis $x^9$, bei S. 86 und
auf der Einbanddecke genau so wie hier, vergl. weiter unten) und auf dem Werke III, S. 404--406 abgedruckten
Zettel \textit{Elegantiores integralis $\displaystyle\int\frac{dx}{\surd(1-x^4)}$ proprietates}\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{Siehe Werke III, S. 405, [4.]},
wo auch der Konvergenzbereich angegeben wird.

Die »Responsio« in [8.] läßt vermuten, daß \textsc{Gauss} durch geometrische Erwägungen veranlaßt worden
ist, die in [4.] und [10.] betrachteten zahlentheoretischen Grenzwerte zu untersuchen.

Die in [9.] betrachteten Produkte weisen auf das Studium \textsc{Euler}scher Schriften. Das erste gehört
der Theorie der elliptischen Funktionen an, vgl. den in der zweiten Abteilung dieses Bandes abgedruckten
Aufsatz des Unterzeichneten »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie« und Werke III, S. 434, 440, 464.
Das zweite
\[1-x)(1-x^2)(1-x^{2^2})(1-x^{2^3})\ldots\]
\noindent findet sich bei \textsc{Euler} in der Abhandlung \textit{De partitione numerorum} Novi Comment. Acad. Petrop. \textbf{3} (1750/51)
1753, S. 125, abgedruckt Comment. arithmeticae I, 1849, S. 73 und L. \textsc{Euleri} Opera omnia, Ser. I, vol. 2,
S. 285.

Zu [11.] vergl. man die Werke VIII, S. 30, 31 abgedruckte Notiz.
\par\noindent\hfill\textsc{Schlesinger}.\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{152}\NoSourceHead
\HistoricTitle{[ÄLTESTE UNTERSUCHUNGEN\\ ÜBER LEMNISKATISCHE FUNKTIONEN.]}
\SourceGroup{I}
\begin{center}\bfseries [REIHENENTWICKELUNGEN UND ADDITIONSTHEOREME.]\end{center}
\GaussNewcommand{\thefootnote}{*)}
\HistoricCitation{[Eintragungen im \textsc{Leiste}\footnotemark.]}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. die Fußnote auf S. 78.]}
\NumberedItem{1}
\noindent{\small [Einbanddecke]}
\[
\int\frac{dp}{\surd(1-p^4)}=\left[\frac{\pi}{4}\right]\frac{2}{\int\surd\sin x\,dx}=1{,}311031
\]
\noindent nach \textsc{Stirling}: \textit{De summatione et interpolatione serierum}
\GaussNewcommand{\thefootnote}{[**)]}\footnotemark
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Methodus differentialis sive Tractatus de summatione et interpolatione serierum infinitarum}, auctore \textsc{Jacobo Stirling}, Londini 1730, S. 58.]}
\[\begin{gathered}1{,}31102877714605987\\[6pt]1{,}2453.\end{gathered}\]
\ClosingRule
\vfill\noindent X1.\hfill19\par
\clearpage
\SourceLeaf{153}\ArithmeticHead{146}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\noindent{\small [Einbanddecke]}
\[\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.65}
\begin{array}{rrrrrl}
1[\varphi]&-\dfrac1{10}[\varphi^5]&-\dfrac1{24}[\varphi^9]&-\dfrac5{208}[\varphi^{13}]&-\dfrac{35}{17.128}[\varphi^{17}]&\ldots\\
&&+\dfrac1{20}&+\dfrac7{120}&+\dfrac9{208}&\ldots\\
&&&-\dfrac7{200}&+\dfrac1{64}&\ldots\\
&&&&-\dfrac{57}{800}&\ldots\\
&&&&+\dfrac{57}{2000}&\ldots\\\hline
1[\varphi]&-\dfrac1{10}[\varphi^5]&+\dfrac1{120}[\varphi^9]&-\dfrac{11}{15600}[\varphi^{13}]&+\dfrac{211}{3536000}[\varphi^{17}]&\ldots
\end{array}\]
\[\begin{gathered}
\left[\frac1{10}=\right]\frac12\mathpunct{.}\frac15,\qquad
\left[\frac1{120}=\right]\frac38\mathpunct{.}\frac15\mathpunct{.}\frac19,\\[5pt]
\left[\frac{11}{15600}=\right]\frac{33}{80}\frac{1.1.1}{5.9.13},\qquad
\left[\frac{211}{3536000}=\right]\frac{211.9}{3200}\mathpunct{.}\frac{1.1.1.1}{5.9.13.17}.
\end{gathered}\]
\ClosingRule
\NumberedItem{3}
\noindent{\small [Schutzblatt]}
\[\begin{aligned}
\int\surd\sin x\,dx&=\tfrac23x^{\frac23}-\int dx(\surd x-\surd\sin x)\\
&=2\int\frac{pp\,dp}{\surd(1-p^4)}
\end{aligned}\]
\begin{flushright}
$\begin{array}{r}
0{,}7849171\\1363706\\1{,}6337417\\1794738\\1{,}5163437\\2928571\\\hline
4{,}543704
\end{array}\quad\begin{array}{l}\vphantom{0{,}7849171}\\\vphantom{1363706}\\\vphantom{1{,}6337417}\\\vphantom{1794738}\\\vphantom{1{,}5163437}\\\vphantom{2928571}\\\times\dfrac{\pi}{12}=1{,}189539\end{array}$
\end{flushright}
\[\text{\textsc{Fuss}}\quad1{,}198\pm=\frac{\pi}{\varpi}\]
\begin{center}\textsc{Euler} applicata mea reductione $1{,}198122.$\end{center}
\ClosingRule
\clearpage
\SourceLeaf{154}\ArithmeticHead{147}{R}{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\LEMNISKATISCHE FUNKTIONEN.}}
\NumberedItem{4}
\noindent{\small [S. 16]}
\par\noindent\hspace*{\parindent}In der Curva (Elastica) Lemniscata ist
\[\begin{array}{ll}s&\text{Sehne eines Bogens}\\c&\text{Sehne des Compl[ements] des B[ogens]}\end{array}\]
\[ss+cc+ccss=1\]
\noindent Sehne des dopp[elten Bogens]
\[\frac{2(s+s^3c}{1+s^4}=\frac{2sc}{1-sscc}=\frac{2sc}{ss+cc}\]
\noindent Cosehne des dopp[elten Bogens]
\[\frac{1-2ss-s^4}{1+2ss-s^4}=\frac{cc-ss}{1+ccss}=\frac{cc-ss}{2-ss-cc}\]
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{llll}
\text{Sehne der Summe}&\dfrac{s'c+sc'}{1-s'sc'c}&\text{d[er] Diff[erenz]}&\dfrac{s'c-sc'}{1+s'sc'c}\\
\text{Cosehne der Summe}&\dfrac{c'c-s's}{1+s'sc'c}&\text{d[er] Diff[erenz]}&\dfrac{c'c+s's}{1-s'sc'c}
\end{array}\]
\noindent{\small [S. 17--18 nach längerer Rechnung]}
\par\medskip\noindent[Sehne des doppelten Bogens]
\[sc\frac{2+2ss}{1+s^4}=sc\frac{2+2cc}{1+c^4}\]
\noindent[Cosehne des doppelten Bogens]
\[\frac{1-2ss-s^4}{1+2ss-s^4}=\frac{1-2cc-c^4}{1+2cc-c^4}\]
\noindent[Sehne des dreifachen Bogens]
\[s\frac{3-6s^4-s^8}{1+6s^4-3s^8}\]
\noindent[Cosehne des dreifachen Bogens]
\[c\frac{3-6c^4-c^8}{1+4cc-6c^4+4c^6+c^8}=c\frac{1+6s^4-3s^8}{1+4ss-6s^4+4s^6+s^8}.\]
\ClosingRule
\clearpage
\NumberedItem{5}
\noindent{\small [S. 20]}
\par\noindent\hspace*{\parindent}Theilt man also auch hier die ganze Peripherie in $360^0$, so ist
\[\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.65}\begin{array}{crl}
\text{chorda}&&\\\text{arcus}&&\\
0&0&\\
30^0&&=\mathop{\surd}\nolimits\dfrac{1-\surd(\surd12-3)}{1+\surd(\surd12-3)}=\dfrac{1-\surd(\surd12-3)}{\surd(4-\surd12)}\\
45^0&0{,}6435943&=\surd(\surd2-1)\\
60^0&0{,}8253788&={}^4\!\surd(\surd12-3)=\surd(\surd\tfrac32-\surd\tfrac12){}^8\!\surd3\\
90^0&1&
\end{array}\]
\ClosingRule
\vfill\noindent\hfill19\textsuperscript{*}\par
\clearpage
\SourceLeaf{155}\ArithmeticHead{148}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{6}
\noindent{\small [S. 20--21]}
\[\begin{aligned}
d\sin&=\frac{2}{c+\frac1c}d\varphi=\frac{1+ss}{cs}d\varphi\\[5pt]
d\cos&=\frac{-2}{s+\frac1s}d\varphi\\[5pt]
\sin&=\varphi-\frac1{10}\varphi^5+\frac1{120}\varphi^9+\ldots\\
\cos&=1-\varphi\varphi+\tfrac12\varphi^4-\ldots
\end{aligned}\]
\[\begin{aligned}
\frac1{\sin}&=\frac1\varphi+\frac1{10}\varphi^3+\ldots\\
\frac1{\cos}&=1+\varphi\varphi+\frac12\varphi^4+\ldots
\end{aligned}\]
\[\varphi=s+\frac12\mathpunct{.}\frac15s^5+\frac12\mathpunct{.}\frac34\mathpunct{.}\frac19s^9+\frac{1.3.5}{2.4.6}\mathpunct{.}\frac1{13}s^{13}+\ldots\]
\noindent Man nenne nach der Analogie des Kreises
\[\frac sc\ldots t,\]
\noindent so ist
\[dt=\left(\frac12\left(1+\frac1{cc}\right)+\frac12\left(\frac1{cc}+\frac{ss}{cc}\right)\right)d\varphi.\]
\[s\,4=sc\frac{1+ss}{1+s^4}\frac{[4(1-5s^4-5s^8+s^{12})(1+s^4)]}{1+20s^4-26s^8-20s^{12}+s^{16}}.\]
\ClosingRule
\NumberedItem{7}
\noindent{\small S. 24]}
\par\noindent\hspace*{\parindent}Ad p. 16
\[\begin{aligned}
\varphi1&=\varphi\surd\tfrac12+\varphi\surd\tfrac13\\[4pt]
\varphi\surd\tfrac12-\varphi\surd\tfrac13&=\varphi\tfrac17\\[4pt]
\varphi\surd\tfrac12-\varphi\surd\tfrac13&=\varphi1-\varphi\surd\tfrac22\tfrac45\\[4pt]
\varphi1&=\varphi\surd\frac1m+\varphi\surd\frac{m-1}{m+1}\\[4pt]
\varphi\surd\frac1m-\varphi\surd\frac{m-1}{m+1}&=\varphi\frac{mm-2m-1}{mm+2m-1}.
\end{aligned}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{156}\ArithmeticHead{149}{R}{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\LEMNISKATISCHE FUNKTIONEN.}}
\NumberedItem{8}
\noindent{\small [S. 54]}
\par\noindent\hspace*{\parindent}Bestimmung der zwei ersten Coefficienten des Ausdrucks
\[\frac1{\surd(1+\sin\varphi^2)}=a+b\cos2\varphi-c\cos4\varphi-d\cos6\varphi\ldots\]
\[\begin{aligned}
a={}&1-\frac12\mathpunct{.}\frac14\mathpunct{.}\frac21
+\frac12\mathpunct{.}\frac34\mathpunct{.}\frac1{16}\mathpunct{.}\frac{4.3}{1.2}\\
&\quad-\frac12\mathpunct{.}\frac34\mathpunct{.}\frac56\mathpunct{.}\frac1{64}\mathpunct{.}\frac{6.5.4}{1.2.3}+\ldots\\
={}&1-\frac{1.1}{2.2}+\frac{1.1.3.3}{2.2.4.4}-\ldots\\
={}&\int\frac{dx}{\surd(1-x^4)}(0\ldots1)\times\frac2\pi=\frac{2A}\pi=0{,}83462
\end{aligned}\]
\[\begin{aligned}
b&=\frac14-\frac14\mathpunct{.}\frac{3.3}{2.6}\mathpunct{.}\frac{5.5}{4.8}+\text{etc.}\\
&=2a-\frac2A.
\end{aligned}\]
\begin{center}\bfseries BEMERKUNGEN.\end{center}
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}Die Aufzeichnungen [I.] sind mit den Tagebuchnotizen Nr. 50 vom 7. und Nr. 51 vom 8. Januar 1797
in Beziehung zu setzen. Die Artikel [1.], [3.], [4.], [8.] weisen darauf hin, daß \textsc{Gauss} bei seinen Untersuchungen
von dem Studium der \textsc{Euler}schen Abhandlung \textit{De miris proprietatibus curvae elasticae}\footnote{Acta Acad. Petrop. 1782, II (1786), S. 34, Opera omnia, Ser. I, vol. 21, S. 91; die folgenden Zitate beziehen sich auf die Opera.}
ausgegangen ist. Die »curva elastica rectangula« wird durch die Gleichung
\begin{equation}y=\int_0^x\frac{x^2dx}{\sqrt{1-x^4}}\tag{1}\end{equation}
\noindent in rechtwinkligen Koordinaten gegeben; das Integral
\begin{equation}z=\int_0^x\frac{dx}{\sqrt{1-x^4}}\tag{2}\end{equation}
\noindent mißt ihre Bogenlänge. \textsc{Jacob} und \textsc{Johann Bernoulli} hatten gezeigt\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Jac. Bernoulli}, Acta erudit. 1694, S. 276 und 336, Opera, Genevae 1744, S. 601 und 608; \textsc{Joh. Bernoulli}, Acta erudit. 1694, S. 394, Opera omnia, Lausannae 1742, I, S. 119.},
daß das Integral (2) auch die Bogenlänge der Lemniskate ausdrückt. \textsc{Gauss} hat in [4.] und ebenso in der Nr. 51 des \textit{Tagebuchs}
das Integral (2) erst nach der curva elastica benannt, dann aber das Wort \textit{elastica} durchgestrichen und \textit{lemniscata} darüber geschrieben.

Die Integrale in den artt. [1.] und [3.] sind zwischen den Grenzen 0 und 1 in bezug auf $p$, zwischen
0 und $\frac\pi2$ in bezug auf $x$ zu nehmen. Setzen wir (vergl. art. [8.] und Werke III, S. 150)
\clearpage
\SourceLeaf{157}\ArithmeticHead{150}{L}{ANALYSIS.\quad NACHLASS.}
\[\int_0^1\frac{dp}{\sqrt{1-p^4}}=A,\qquad\int_0^1\frac{p^2dp}{\sqrt{1-p^4}}=B,\]
\noindent so ist nach \textsc{Euler} (a. a. O. S. 106)
\begin{equation}AB=\frac\pi2.\tag{3}\end{equation}

Der in [1.] angegebene Wert $1{,}311031$ für $A$ steht bei \textsc{Euler}\GaussNewcommand{\thefootnote}{*)}\footnote{Vergl. die Angabe bei \textsc{Gauss}, Werke III, S. 412 (aus Scheda Aa, S. 3).}
a. a. O. S. 104, der in [3.] bei der Berechnung von $2B$ benutzte Wert $B=0{,}599061$ ebenda S. 99.
Wie der von \textsc{Gauss} in [1.] angegebene \textsc{Stirling}sche Wert zeigt, ist der \textsc{Euler}sche Wert von $A$ zu klein,
entsprechend ist der \textsc{Euler}sche Wert von $B$ zu groß\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Stirling} gibt a. a. O. S. 57, $B=0{,}59907011\ 736779611$, vergl. \textsc{Gauss}, Werke III, S. 150.}.
Das in [3.] bei dem \textsc{Fuss}schen Werte $1{,}198\pm$ stehende »$=\frac\pi\varpi$« hat \textsc{Gauss} ersichtlich
erst später (mit anderer Schrift und Tinte) hinzugeschrieben; er hat die Bezeichnung
\[\varpi=2\int_0^1\frac{dp}{\sqrt{1-p^4}}\]
\noindent erst später (siehe Werke III, S. 404\GaussNewcommand{\thefootnote}{***)}\footnote{Abdruck eines Zettels (Fh, Kapsel 50), den \textsc{Schering} (Werke III, S. 493) für die älteste Aufzeichnung zur Lehre von den lemniskatischen Funktionen gehalten hat. \textsc{Schering} scheint also weder die \textit{Exercitat. mathem.} noch den \textsc{Leiste} gekannt zu haben. Das letztere geht auch aus der Bemerkung \textsc{Scherings} (Werke III, S. 496, Zeile 19--21) hervor, vergl. die weiter unten im Abschnitt [III.] abgedruckten Aufzeichnungen aus \textsc{Leiste}.}) eingeführt.
Wir machen schon hier auf die große Bedeutung aufmerksam, die dieser Zahl $\frac\pi\varpi$ in der Entwickelung von \textsc{Gauss}’ hierhergehörigen Arbeiten zukommt.
Die Zahl $1{,}2453$ hat \textsc{Gauss} bei [1.] auch ersichtlich später hingeschrieben; wir werden ihre Bedeutung im Abschnitt [II.] kennen lernen.

Die im art. [2.] auftretende Reihe haben wir auch im art. [6] der \textit{Exercitat. mathem.} (S. 141 dieses Bandes)
für die Umkehrung des Integrals (2) gefunden; sie wird hier direkt aus der Reihe
\[x+\frac1{10}x^5+\frac1{24}x^9+\frac5{208}x^{13}+\ldots\]
\noindent für das Integral (2), die z. B. auch in [6.] auftritt, hergeleitet. Zu den Additions- und Multiplikationsformeln
in [4.], der Formel für $s\,4$, d. h. für den sinus lemniscaticus des vierfachen Bogens am Ende von [6.]
so wie für die Reihenentwicklungen in [6.] vergl. man die Werke III, S. 404, 405, 406 abgedruckten Aufzeichnungen\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{Werke III, S. 405, art. [3.] muß in der Formel für $\cos\operatorname{lemn}2\varphi$ der Nenner lauten $1+2ss-s^4$ statt $1+2ss+s^4$, vergl. oben die Formel für die »Cosehne des doppelten Bogens«.}.

In bezug auf die Bezeichnungen werde folgendes bemerkt. »Sehne eines Bogens« bedeutet die Umkehrung
des Integrals (2), in dem $z$ die Bogenlänge, $x$ den vom Doppelpunkte auslaufenden Fahrstrahl — also eben die Sehne —
für die Lemniskate darstellt. Die Bezeichnung $s$ hat \textsc{Gauss} dann im art. [6.] in sin geändert, später schreibt er dafür
sl oder sin lemn. Die »Sehne des Komplements« ist (vergl. Werke III, S. 404) die zu
\clearpage
\SourceLeaf{158}\ArithmeticHead{151}{R}{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\LEMNISKATISCHE FUNKTIONEN.}}
\[\int_0^1\frac{dx}{\sqrt{1-x^4}}-\int_0^x\frac{dx}{\sqrt{1-x^4}}\]
\noindent gehörige Sehne; sie wird mit $c$, cos, später mit cl oder cos lemn. bezeichnet.

Die Formeln für »Sehne der Summe und Differenz« in [4.] stehen bei \textsc{Euler} a. a. O. S. 111. In [7.] ist
$\varphi$ das Integral (2); in der letzten Gleichung dieses Artikels muß die rechte Seite lauten
\[\varphi\frac{-mm+2m+1}{mm+2m-1}.\]

Entwickelungen nach den Kosinus der Vielfachen des Winkels $\varphi$ für Ausdrücke von der Form
$(1-2z\cos\varphi+z^2)^\nu$ oder $(1-\alpha\cos\varphi)^\nu$ sind zuerst von \textsc{Euler}\GaussNewcommand{\thefootnote}{*)}\footnote{\textit{Pièce qui a remporté le prix de l’Académie des Sciences en 1748 sur les inégalités du mouvement de Saturne et de Jupiter} (Paris, 1749).}
in der Störungstheorie angewandt worden. \textsc{Gauss} hat sie aus dem art. 279 des I. Bandes der
\textit{Institutiones calculi integralis}\GaussNewcommand{\thefootnote}{**)}\footnote{L. \textsc{Euleri} Opera omnia, Series I, vol. 11, S. 165 ff.} sicher gekannt.
Die Reihenentwicklungen für die Koeffizienten $a$ und $b$ in [8.] ergeben sich unmittelbar nach dem an der genannten Stelle auseinandergesetzten Verfahren von \textsc{Euler};
die Integraldarstellung von $a$ und $b$ dürfte \textsc{Gauss} erhalten haben, indem er die gefundenen Reihen mit denjenigen verglich, die \textsc{Euler} in der Abhandlung
über die curva elastica für die Integrale $A$ und $B$ gegeben hat\GaussNewcommand{\thefootnote}{***)}\footnote{L. \textsc{Euleri} Opera omnia, Series I, vol. 21, S. 98; bei \textsc{Euler} ist: $A=c$, $B=a$.};
auch der numerische Wert, den \textsc{Gauss} für $\frac{2A}\pi$ gibt, findet sich in dieser Abhandlung \textsc{Eulers} (a. a. O. S. 104).
Daß \textsc{Gauss} schon zu jener Zeit das \textsc{d’Alembert}sche Verfahren der gliedweisen Integration zwischen den Grenzen 0 und $2\pi$ angewandt haben sollte,
um die Integraldarstellung der Koeffizienten zu finden, scheint wenig wahrscheinlich. Vergl. auch die Auszüge aus der Scheda Ac weiter unten
\textit{Zur Theorie des arithmetisch-geometr. Mittels}, Abschnitt [IV.], art. [2.] und Werke III, S. 128.

Als Abfassungszeit der artt. [1.]—[7.] können die ersten Januartage 1797 angesetzt werden; [8.] dürfte wohl etwas später,
aber jedenfalls vor dem 19. März desselben Jahres (vergl. die Bemerkungen zu [II.]) zu datieren sein.
\par\noindent\hfill\textsc{Schlesinger}.\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{159}\NoSourceHead
\SourceGroup{II}
\begin{center}\bfseries [DOPPELTE PERIODIZITÄT, PRODUKTDARSTELLUNG UND REIHEN-\\ENTWICKELUNGEN VON ZÄHLER UND NENNER.]\end{center}
\HistoricCitation{[Eintragungen im \textsc{Leiste}.]}
\NumberedItem{1}
\noindent{\small [S. 39]}
\[\int\frac{dx}{\surd(1-x^3)}\]
{\small\[
\frac{x\left(1-\frac{x^6}{729u^6}\right)\left(1-\frac{x^6}{729.2^6.u^6}\right)\left(1-\frac{x^6}{729.3^6.u^6}\right)\ldots}
{\left(1-\frac{x^3}{2^3.u^3}\right)\left(1-\frac{x^3}{5^3.u^3}\right)\left(1-\frac{x^3}{8^3.u^3}\right)\ldots\left(1+\frac{x^3}{u^3}\right)\left(1+\frac{x^3}{4^3.u^3}\right)\ldots}
\]}
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{rl}
1+\dfrac1{4^3}+\dfrac1{7^3}+\dfrac1{10^3}+\ldots={}&1{,}01\\
\dfrac1{2^3}+\dfrac1{5^3}+\dfrac1{8^3}+\dfrac1{11^3}+\ldots={}&0{,}13\\\cline{2-2}
&0{,}8
\end{array}\]
\[\frac{1{,}766^3}{6}=0{,}9\]
\[{}^3\!\surd(1-x^3)=
\frac{\left(1-\frac{x^3}{u^3}\right)\left(1-\frac1{4^3}\frac{x^3}{u^3}\right)\ldots\left(1+\frac1{2^3}\frac{x^3}{u^3}\right)\ldots}
{\left(1-\frac1{2^3}\frac{x^3}{u^3}\right)\ldots\left(1+\frac{x^3}{u^3}\right)\ldots}.
\]
\clearpage
\SourceLeaf{160}\fancyhead{}\fancyhead[R]{\small153}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad II.}}
\NumberedItem{2}
\noindent{\small [S. 62]}
\par\indent Sehne v[on] \(x=\)
\[x\left(1+\frac{x^4}{\Pi^4}\right)\left(1+\frac{x^4}{16\Pi^4}\right)\left(1+\frac{x^4}{81\Pi^4}\right)\ldots\]
\[\left(1-\frac{x^4}{\Pi^4}\right)\left(1-\frac{x^4}{16\Pi^4}\right)\ldots\]
{\small\[\times\text{Prod. ex}\left(1-\frac{2(m^4-6m^2n^2+n^4)}{(mm+nn)^4}\left(\frac{x}{\Pi}\right)^4+\frac1{(mm+nn)^4}\frac{x^8}{\Pi^8}\right)\]}
\begin{center}sumtis pro \(m,n\) omnibus numeris integris inaequalibus\end{center}
\[{}:\left(1+\frac{4x^4}{\Pi^4}\right)\left(1+\frac{4x^4}{81\Pi^4}\right)\left(1+\frac{4x^4}{625\Pi^4}\right)\ldots\]
{\small\[\times\text{Pr. ex}\left(1-\frac{2(m^4-6m^2n^2+n^4)}{(mm+nn)^4}\left(\frac{2x}{\Pi}\right)^4+\frac1{(mm+nn)^4}\left(\frac{2x}{\Pi}\right)^8\right)\]}
\begin{center}sumtis pro \(m,n\) omnibus numeris imparibus inaequalibus\end{center}
\NumberedItem{3}
\noindent{\small [S. 63--64]}
\GaussNewcommand{\thefootnote}{*)}
\[\sin x=x\frac{1-\frac1{60}x^4-\frac1{10080}x^8+\frac1{10080.11700}x^{12}\ldots}
{1+\frac1{12}x^4-\frac1{10080}x^8+\frac1{1296000}x^{12}\ldots}\left[=\frac{Mx}{Nx}\text{\footnotemark}\right]\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Koeffizienten von \(x^{12}\) sind unrichtig, sie müßten lauten \(\dfrac{23}{259459200}\) im Zähler und \(\dfrac{17}{19958400}\) im Nenner.]}
\noindent Posito numeratore \(=y\) erit
\[x=y+\frac1{60}y^5-\frac{13}{10080}y^9+\ldots\]
\noindent Rechnung nach dieser Formel für \(22^0\frac12\)
\[1{,}311028777=\Pi\left[=\int_0^1\frac{dp}{\surd(1-p^4)}\right]\]
\vfill\noindent X1.\hfill20\par
\clearpage
\SourceLeaf{161}\ArithmeticHead{154}{L}{ANALYSIS.\quad NACHLASS.}
\noindent\begin{minipage}[t]{.30\linewidth}
\[\GaussNewcommand{\arraystretch}{1.9}\begin{array}{lr}
\Pi^4&2{,}954160\\\Pi^5&3{,}873119\\\Pi^8&8{,}72\\\Pi^9&11{,}43
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.65\linewidth}
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}311028&[=\Pi]\\
-&64552&\left[=\frac1{60}\Pi^5\right]\\
-&1134&\left[=\frac1{10080}\Pi^9\right]\\\cline{1-2}
&1{,}245342&[=M\Pi]
\end{array}\]
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rl}
1{,}2461884376&\left[=1+\frac{\Pi^4}{12}\right]\\
8658392&\left[=\frac1{10080}\Pi^8\right]\\\cline{1-1}
1{,}2453225984&\\
21961&{}^{[*)]}\\\cline{1-1}
1{,}24534456&[=N\Pi]
\end{array}\]
\end{minipage}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Zahl ist unrichtig, weil der Koeffizient von \(x^{12}\) in der Formel für \(\sin x\) fehlerhaft ist.]}
\NumberedItem{4}
\noindent{\small [S. 86]}
\[1[\varphi]-\frac1{10}[\varphi^5]+\frac1{120}[\varphi^9]-\frac{11}{15600}[\varphi^{13}]+\frac{211}{3536000}[\varphi^{17}]-\text{etc.}\]
\[\begin{aligned}
\sin(t+u\surd-1)&=\frac{\sin t\cos u\surd-1+\sin u\surd-1.\cos t}{1-\sin u\surd-1.\cos u\surd-1.\cos t\sin t}\\[6pt]
&=\frac{\sin t+\cos t\sin u\cos u.\surd-1}{\cos u-\cos t\sin u\sin t.\surd-1}.
\end{aligned}\]
\NumberedItem{5}
\noindent{\small [S. 88]}
\[\begin{gathered}
0;\qquad\pm\Pi;\qquad2\Pi;\qquad3\Pi;\qquad4\Pi\quad\text{etc.}\\
0\pm\Pi\surd-1;\qquad\pm\Pi\pm\Pi\surd-1\quad\text{etc.}\\
0\pm2\Pi\surd-1;\qquad\pm\Pi\pm2\Pi\surd-1\quad\text{etc. etc.}
\end{gathered}\]
\[\left(1-\frac{x^4}{\Pi^4}\right)\left(1-\frac{x^4}{16\Pi^4}\right)\left(1-\frac{x^4}{81\Pi^4}\right)\ldots\]
\clearpage
\SourceLeaf{162}\fancyhead{}\fancyhead[R]{\small155}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad II.}}
\[\begin{array}{r|rcr|l}
&0&&0&\\\Pi\pm&1&\pm&1&\surd-1\\&2&&2&\\&3&&3&\\&4&&4&\\&5&&5&
\end{array}\]
\[\Sigma\frac1{\rho^4}=2\left(\frac11+\frac1{16}+\frac1{81}+\text{etc.}\right)\]
\[\Sigma\frac{m^4-6m^2n^2+n^4}{(mm+nn)^4}.\]
\NumberedItem{6}
\noindent{\small [S. 89]}
\[\begin{aligned}
\cos(t+u\surd-1)&=\frac{\frac{\cos t}{\cos u}-\sin t\sin u\surd-1}{1+\frac{\cos t}{\cos u}\sin t\sin u\surd-1}\\[6pt]
&=\frac{\cos t-\sin t\cos u\sin u\surd-1}{\cos u-\sin u\cos t\sin t\surd-1}.
\end{aligned}\]
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{c|c@{\quad}l}
\text{Also der }\cos=0\text{ für}&=\infty\text{ für}&\\
t=(2k+1)R&u=(2k+1)R&\\u=2kR&t=2kR&,[R=90^0=\Pi].
\end{array}\]
\[\begin{aligned}
\cos u={}&\frac{\left(1-\frac{4xx}{\Pi\Pi}\right)\left(1-\frac{4xx}{9\Pi\Pi}\right)\left(1-\frac{4xx}{25\Pi\Pi}\right)\ldots}
{\left(1+\frac{4xx}{\Pi\Pi}\right)\left(1+\frac{4xx}{9\Pi\Pi}\right)\left(1+\frac{4xx}{25\Pi\Pi}\right)\ldots}\\[9pt]
&\times\left(\frac{1-\frac{2(mm-nn)}{(mm+nn)^2}\frac{xx}{\Pi\Pi}+\frac{x^4}{(mm+nn)^2\Pi^4}}
{1+\frac{2(mm+nn)}{(mm+nn)^2}\frac{xx}{\Pi\Pi}+\frac{x^4}{(mm+nn)^2\Pi^4}}\right)
\end{aligned}\]
\begin{center}Positis pro\end{center}
\[\left\{\begin{array}{c}m\\n\end{array}\right\}\text{ omnibus valoribus }
\left\{\begin{array}{l}\text{impari}\\\text{pari}\end{array}\text{bus}\right\}\]
\[1-xx+\tfrac12x^4-\tfrac3{10}x^6\ldots\quad[=\cos\text{ lemn }x]\]
\vfill\hfill\(20^*\)\par
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{163}\ArithmeticHead{156}{L}{ANALYSIS.\quad NACHLASS.}
\[\frac{16}{\Pi^4}(1{,}014678)+\Sigma\frac{m^4-6m^2n^2+n^4}{(mm+nn)^4}\]
\[\frac{1-\frac12xx-\frac1{24}x^4-\frac1{240}x^6\ldots}{1+\frac12xx-\frac1{24}x^4+\frac1{240}x^6\ldots}
\left[=\cos\text{ lemn }x=\frac{\mu x}{\nu x}\right].\]
\NumberedItem{7}
\noindent{\small [S. 66]}
\par\indent\textls[120]{Zähler} bei \(\sin90^0\)\quad
\(\left[90^0\text{ heisst }\dfrac{360^0}{4},\text{ also }=\int_0^1\dfrac{dp}{\surd(1-p^4)}=\Pi\right]\)
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}31102878&[=\Pi]\\
-&6455202&\left[=\frac1{60}\Pi^5\right]\\
-&113514&\left[=\frac1{10080}\Pi^9\right]\\\cline{1-2}
&1{,}24534162&\\
+&300&\\\cline{1-2}
&1{,}24534462&[=M\Pi]
\end{array}\]
\noindent\textls[120]{Nenner}
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}2461884&\left[=1+\frac{\Pi^4}{12}\right]\\
-&86583&\left[=\frac1{10080}\Pi^8\right]\\\cline{1-2}
&1{,}24532257&\\
+&2196&\\\cline{1-2}
&1{,}24534453&[=N\Pi]
\end{array}\]
\[\begin{array}{cccl}
\left(N\dfrac{1[\varphi]}{1+\surd-1}\right)^2&-&\left(M\dfrac{1[\varphi]}{1+\surd-1}\right)^2&=\mu[\varphi]\\
&+&&=\nu[\varphi]{}^{[*)]}
\end{array}\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift werden hier die Buchstaben \(m,n\) benutzt; wir haben in Übereinstimmung mit art. [9.] die Zeichen \(\mu,\nu\) gesetzt.]}
\[\left(N\frac{1[\varphi]}{1+\surd-1}\right)^4-\left(M\frac{1[\varphi]}{1+\surd-1}\right)^4=N(1+\surd-1)[\varphi].\]
\clearpage
\SourceLeaf{164}\fancyhead{}\fancyhead[R]{\small157}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad II.}}
\noindent Hinc
\[N^4+M^4=N2[\varphi].\]
\NumberedItem{8}
\noindent{\small S. 67]}
\par\indent Sit \(1{,}24\ldots=a[=M\Pi=N\Pi]\)
\[\GaussNewcommand{\arraystretch}{1.3}\begin{gathered}
N\varpi=2a^4{}^{[*)]}\\
N2\varpi=(2a^4)^4\\
N4\varpi=(2a^4)^{16}\\
N8\varpi=(2a^4)^{64}\\
\text{etc.}\\
N\lambda\varpi=(2a^4)^{\lambda\lambda}\\[6pt]
M2[\varphi]=2MN\surd(N^4-M^4)
\end{gathered}\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht in den folgenden Formeln statt \(\varpi\) das gewöhnliche \(\Pi\), so daß also dieser Buchstabe hier das Doppelte der Größe bedeuten würde, die er oben art. [3.], S. 64 des \textsc{Leiste}, bezeichnet; es wurde darum hier die später von \textsc{Gauss} ständig benutzte Bezeichnung
\[\varpi=2\int_0^1\frac{dp}{\sqrt{1-p^4}}\]
angewendet.]}
\noindent{\small [S. 70]}
\[\GaussNewcommand{\arraystretch}{1.7}\begin{array}{rl}
[\nu^2=]MM+NN={}&1+1[\varphi^2]+\frac16[\varphi^4]-\frac1{30}[\varphi^6]+\frac{17}{2520}[\varphi^8]\ldots\\\hline
\nu={}&1+\frac12[\varphi^2]-\frac1{24}[\varphi^4]+\frac1{240}[\varphi^6]+\frac{17}{40320}[\varphi^8]\ldots
\end{array}\]
\[\begin{gathered}
N2[\varphi]=M^4+N^4\\
M2[\varphi]=2MN\mu\nu\\[5pt]
\mu\nu=N(1+\surd-1)[\varphi]\\[5pt]
\mu\mu=\frac{NN-MM}{NN+MM}\nu\nu
\end{gathered}\]
\[\begin{aligned}
\mu2[\varphi].\nu2[\varphi]&=M(1+\surd-1)[\varphi]^4+N(1+\surd-1)[\varphi]^4\\
&[=N2(1+\surd-1)\varphi].
\end{aligned}\]
\clearpage
\SourceLeaf{165}\ArithmeticHead{158}{L}{ANALYSIS.\quad NACHLASS.}
\noindent{\small [S. 71]}
\[\begin{aligned}
N4[\varphi]={}&M^{16}+4M^{12}N^4+6M^8N^8+4M^4N^{12}+N^{16}\\
&+16(N^8\nu^8-N^8\nu^6\mu^2-\nu^8N^6M^2).
\end{aligned}\]
\NumberedItem{9}
\noindent{\small [S. 71]}
\par\indent Bei \(45^0\left[=\frac{\varpi}{4}\right]\)\par
\noindent\begin{minipage}[t]{.52\linewidth}
\begin{center}Zähler des Sinus\end{center}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rrl}
&0{,}65551439&\left[=\frac{\varpi}{4}\right]\\
-&201725&\\-&221&\\\cline{1-2}
&0{,}65349493&\left[=M\frac{\varpi}{4}\right]
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.43\linewidth}
\begin{center}Nenner des Sinus\end{center}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rrl}
&1{,}01538678&\\-&338&\\\cline{1-2}
&1{,}01538340&\left[=N\frac{\varpi}{4}\right]
\end{array}\]
\end{minipage}
{\small\[\begin{array}{rl@{\qquad}rl}
\left[\log_{10}M\frac{\varpi}{4}=\right]&9{,}8152422&0{,}0066301&\left[=\log_{10}N\frac{\varpi}{4}\right]\\[10pt]
\left[4\log_{10}M\frac{\varpi}{4}=\right]&2609688&0{,}0265204&\left[=4\log_{10}N\frac{\varpi}{4}\right]
\end{array}\]}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rl}
\left[\left(M\frac{\varpi}{4}\right)^4=0{,}\right]&18237647\\
\left[\left(N\frac{\varpi}{4}\right)^4=\right]&1{,}06291846\\\cline{2-2}
\left[M\frac{\varpi}{2}=\right]&1{,}24534493,
\end{array}\]
\noindent welches mithin die \textls[120]{erste} Rechnung oben [siehe art. 3] bestätigt.
\[\Pi=1{,}245344\left[=M\frac{\varpi}{2}=N\frac{\varpi}{2}=a,\text{ siehe art. 8}\right]\]
\[\begin{array}{rl@{\qquad}rl}
l\Pi&0{,}0952896&&\\[8pt]
[4\log_{10}\Pi=]&0{,}3811584&2{,}40524&[=\Pi^4]\\[8pt]
&&4{,}81048&=N\varpi\ [=2\Pi^4]
\end{array}\]
\[\log\text{ hyp. dieser Zahl }=1{,}5708=\tfrac12\pi\text{ Circuli?}\]
\clearpage
\SourceLeaf{166}\fancyhead{}\fancyhead[R]{\small159}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad II.}}
\NumberedItem{10}
\noindent{\small [S. 72--73]}
{\small\[\GaussNewcommand{\arraystretch}{1.75}\begin{array}{rrrrl}
\log\text{ Denom[inatoris]}={}&\frac1{12}x^4&-\frac1{10080}x^8&+\frac{17}{19958400}x^{12}&\ldots\\
&&-\frac1{288}x^8&+\frac1{120960}[x^{12}]&\ldots\\
&&&+\frac1{5184}[x^{12}]&\ldots\\\cline{2-5}
[\log N=]&\frac1{12}x^4&-\frac1{280}x^8&+\frac1{4950}x^{12}&-\frac1{78000}x^{16}\ldots
\end{array}\]}
\[\log\text{ Numeratoris}=\log x-\frac1{60}x^4-\frac1{4200}x^8-\frac1{321750}x^{12}-\frac1{19890000}x^{16}\ldots\]
\[d\log\sin=\frac{\surd(1-\sin^4)}{\sin}\,d\text{ arc}\]
\[s=\frac{\varphi}{1+\frac1{10}s^4\ldots}\]
\[s=\varphi-\left(\frac1{10}s^5+\frac1{24}s^9\ldots\right)\]
\[ls=l\varphi-\frac1{10}[\varphi^4]+\frac1{300}[\varphi^8]-\frac1{4875}[\varphi^{12}]\ldots\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{167}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[TEILUNG DER LEMNISKATE.]}
\HistoricCitation{[Eintragungen im \textsc{Leiste}.]}
\NumberedItem{1}
\noindent{\small [S. 69]}
\par\indent Die Theilung der Lemniscata in sieben Theile gibt die Gleichung:
\[16(1-x^4)\left(\begin{array}{rrrrr}1&-5&-5&+1&\\\hline1&+20&-26&+20&+1\end{array}\right)^2
=\left(\begin{array}{rrrrr}3&\ast&-6&\ast&-1\\\hline1&\ast&+6&\ast&-3\end{array}\right)^2.\]
\NumberedItem{2}
\noindent{\small [S. 87]}
\par\indent Sit \(\sin\tfrac15kR=(k)\), tum habebuntur aequationis radices \((0),\ \pm(4),\ \pm(2),\)
\par\medskip
\noindent\begin{minipage}{.55\linewidth}
\[\begin{gathered}
\frac{(0)+(5)(4)(1)\surd-1}{(1)-(0)(5)\ldots}\\[9pt]
\frac{(4)+(1)(4)(1)\surd-1}{(1)-(4)(4)(1)\surd-1}\\[9pt]
\frac{(2)-(3)(4)(1)\surd-1}{(1)+(2)(3)(4)\surd-1}
\end{gathered}\]
\end{minipage}\hfill\begin{minipage}{.4\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.65pt]
\draw (0,0) .. controls (-.7,.6) and (-1.45,.9) .. (-1.8,.35)
 .. controls (-2.3,-.45) and (-.9,-.8) .. (0,0)
 .. controls (.75,.6) and (1.6,.85) .. (1.85,.25)
 .. controls (2.15,-.5) and (.9,-.9) .. (0,0);
\draw (-1.03,.40)--(-.92,.69);
\draw (-1.56,-.62)--(-1.40,-.33);
\draw (1.39,.34)--(1.50,.63);
\draw (.88,-.66)--(1.02,-.37);
\end{tikzpicture}
\end{minipage}
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{lc|}
\pm1,\ \surd-1\left[\begin{array}{c}\frac{(0)}{(2)}\\(4)\end{array}\right|&
\dfrac{(4)}{(1)}.\dfrac{1+(1)(1)\surd-1}{1-(4)(4)\surd-1}\\[6pt]
&\dfrac{(2)}{(3)}\ \dfrac{1+(3)(3)\surd-1}{1-(2)(2)\surd-1}
\end{array}\]
\clearpage
\SourceLeaf{168}\fancyhead{}\fancyhead[R]{\small161}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad III.}}
\NumberedItem{3}
\noindent{\small [S. 90--91]}
\par\medskip
\begingroup\small\setlength{\arraycolsep}{3pt}
\noindent\begin{minipage}[b]{.38\linewidth}
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{rrl}
1&1{,}31102877&\left[=\frac{\varpi}{2}\right]\\
2&1{,}71879545&\\4&2{,}95416&\\5&3{,}87311&\\6&5{,}07777&\\8&8{,}72765&\\9&11{,}44320&\\10&15{,}00&
\end{array}\]
\end{minipage}\hfill\begin{minipage}[b]{.58\linewidth}
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{rrl}
\multicolumn{3}{l}{[\cos18^0]}\\
&0{,}965425785&[=\mu18^0]\\
&1{,}034180311&[=\nu18^0]\\[5pt]
\multicolumn{3}{l}{\sin36^0}\\
&0{,}524411511&\left[=\frac{\varpi}{5}\right]\\
-&661011&\\-&292&\\\cline{1-2}
&0{,}523750208&[=M36^0]\\
&1{,}006302208&\left[=1+\frac1{12}\left(\frac{\varpi}{5}\right)^4\right]\\
-&567&\\\cline{1-2}
&[1{,}006301641&=N36^0]
\end{array}\]
\end{minipage}
\endgroup
\[\begin{aligned}
[\sin]\,36^0&=\\[-2pt]
&\frac{0{,}523750208}{1{,}006301641}=0{,}5204703904.\\[12pt]
[\sin]\,72^0&=\cos18^0\\[-2pt]
&\frac{0{,}965425785}{1{,}034180311}=0{,}9335177577.
\end{aligned}\]
\NumberedItem{4}
\noindent{\small [S. 102]}
\par\indent Die Theilung der Lemniscata in 5 Theile führt auf diese Gleichung
\[\frac{9-36x^4+30x^8+12x^{12}+x^{16}}{1+12x^4+30x^8-36x^{12}+9x^{16}}=\frac{4(1-x^4)}{1+2x^4+x^8}\]
\[\left.\GaussNewcommand{\arraystretch}{1.35}\begin{array}{rrrrrrr}
9&-36&+30&+12&+1&&\\
&+18&-72&+60&+24&+2&\\
&&+9&-36&+30&+12&+1\\
-4&-48&-120&+144&-36&&\\
&+4&+48&+120&-144&+36&\\\hline
5&-62&-105&+300&-125&+50&+1
\end{array}\right\}=0.\]
\par\noindent{\small X1.}\hfill{\small21}
\clearpage
\SourceLeaf{169}\ArithmeticHead{162}{L}{ANALYSIS.\quad NACHLASS.}
\noindent[Wurzeln dieser Gleichung vom 24. Grade sind \(\sin\text{ lemn }\frac{k\varpi}{5}\) für \(k=1,2,3,4\), die übrigen sind imaginär, also:]
\begin{center}\textit{Determ. rad. imag.}\end{center}
\[\frac{\square}{\square}=\frac{4(1-x^4)}{\square},\]
\noindent[setze \(x^4=y\), so ist]
\[(3-6y-yy)(1+y)=2(1+6y-3yy)\surd(1-y)\]
\[\begin{gathered}
S=\surd720-26\ [=12\surd5-26]\\[5pt]
\left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4+\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4\right]
\end{gathered}\]
{\small\[\begin{array}{rl}
349-156\surd5&\\
-9+\phantom{15}4\surd5&\\\cline{1-1}
340-152\surd5&\left[=\frac12\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4-\frac12\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]^2.
\end{array}\]}
\noindent Zwei Wurzeln obiger Gleichung sind
\[\begin{aligned}
&+0{,}0733810047\ \left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]\\
&+0{,}7594355\ \left[=\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4\right].
\end{aligned}\]
\NumberedItem{5}
\noindent{\small [S. 100--101]}
\par\indent Auflösung der Gleichung
\[5-62x-105xx+300x^3-125x^4+50x^5+x^6\ [=0^{*)}]\]
\noindent[Es folgt eine Zahlenrechnung, anscheinend nach der Regula falsi].
\par\indent Also eine Wurzel
\[=0{,}07338100477\ \left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]\]
\noindent und folglich
\[\sin36^0=0{,}52047024\ [={}^4\!\surd0{,}073381].\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Das \(x\) in dieser Gleichung ist die vierte Potenz der im art. [4.] ebenso bezeichneten Unbekannten; die Gleichung hat also die Wurzeln \(\left(\sin\text{ lemn }\frac{k\varpi}{5}\right)^4\) für \(k=1,2,3,4\).]}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{170}\fancyhead{}\fancyhead[R]{\small163}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad III.}}
Hieraus aber folgt eine zweite Wurzel
\[=16\frac{(1-t)^2t}{(1+t)^2}\]
{\small\[\GaussNewcommand{\arraystretch}{1.4}\begin{array}{rrl}
l16={}&1{,}2041200&\\
lt={}&0{,}8655836-2&\begin{aligned}&[=\log_{10}0{,}073381\ldots\\&=\log_{10}(\sin\text{ lemn }36^0)^4]\end{aligned}\\
l(1-t)^2={}&0{,}9338025-1&\\
-l(1+t)^2={}&0{,}8769844-1&\\\cline{2-2}
&0{,}8804905-1&\begin{aligned}&[=\log_{10}]\ 0{,}7594348\\&[=\log_{10}(\sin\text{ lemn }72^0)^4].\end{aligned}
\end{array}\]}
\noindent Also
\[l\sin72^0=0{,}9701226\]
\noindent und
\[\sin72^0=0{,}9335179.\]
\NumberedItem{6}
\HistoricCitation{[Ein Zettel Fh Nr. 1, Kapsel 50.]}
\HistoricTitle{Rechnungen zur Lemniscata gehörig.}
{\small\[\begin{gathered}
(\sin0{,}4)^4+(\sin0{,}8)^4=12\surd5-26\ [^{*)}]\\
=2(0{,}4164078649\quad9873817845\quad5042012387\quad65741)
\end{gathered}\]}
{\small\[\begin{gathered}
\bigl(\tfrac12(\sin0{,}8)^4-\tfrac12(\sin0{,}4)^4\bigr)^2=340-152\surd5\\
=0{,}1176674200\quad3196614580\quad5602352846\quad01228.
\end{gathered}\]}
\noindent Daraus Radix
\[\begin{array}{rrrr}
0{,}3430268503&0761971797&7310507555&85731\\
&&-0463415326&98758\\\cline{3-4}
&&6847092228&86973
\end{array}\]
\noindent Also
\[(\sin0{,}4)^4=0{,}0733810146\quad9111846047\quad7731504831\quad80010\]
\noindent Daraus Radix
\[(\sin0{,}4)^2=0{,}2708893033\quad8999814497\quad30710\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\(\sin0{,}4\) und \(\sin0{,}8\) bedeuten \(\sin\frac{4\varpi}{10}\) und \(\sin\frac{8\varpi}{10}\), d. h. also \(\sin\text{ lemn }\frac{2\varpi}{5}\) und \(\sin\text{ lemn }\frac{4\varpi}{5}\).]\par\medskip\noindent\hfill{\normalsize21\textsuperscript{*}}}
\clearpage
\SourceLeaf{171}\ArithmeticHead{164}{L}{ANALYSIS.\quad NACHLASS.}
\[(\sin0{,}8)^4=0{,}7594347153\quad0635789643\quad2352519994\quad51472\]
\noindent Daraus Radix
\[(\sin0{,}8)^2=0{,}8714555153\quad9155336074\quad646029.\]
\NumberedItem{7}
\HistoricCitation{[In \textit{Sammlung von Rechnungen usw.} Fh Nr. 2, Kapsel 50.]}
\HistoricTitle{Berechnungen die Lemniscata betreffend.}
\noindent\((\sin0{,}4)^4\) u. \((\sin0{,}8)^4\) sind Wurzeln der Gleichung[en]
\[\begin{aligned}
p^4+q^4&=\surd720-26\\
(pp+qq)^2&=14\surd5-30\\
(pp-qq)^2&=10\surd5-22\\
pp+qq&=5^{\frac14}(3-5^{\frac12})
\end{aligned}\]
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\ArithmeticHead{164}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\small BEMERKUNGEN ZU DEN ABSCHNITTEN [II.] UND [III.].\end{center}
\par\indent Das in [II.] [1.] auftretende Integral und seine Umkehrung hatte \textsc{Gauss}, wie die Tagebuchnotiz Nr. 32 vom 9. September 1796 und art. [5.] der \textit{Exercitat. mathem.} zeigen (siehe oben S. 140 dieses Bandes), anfangs neben dem lemniskatischen Integrale betrachtet. Auffallend ist dort wie auch hier die Benutzung des Buchstaben \(x\) in zweierlei Bedeutung, besonders in der letzten Formel des Artikels, wo überdies \({}^3\!\surd(1-x^3)\) ein Schreibfehler für \(\surd(1-x^3)\) ist. Die Reihen, die zwischen den beiden Quotienten von unendlichen Produkten stehen, deuten auf eine Untersuchung der Konvergenz der Produkte; vergl. auch [II.] [5.].

In [II.] [2.] und [3.] erscheint die Funktion \(\sin\text{ lemn }x\) als Quotient, das einemal von doppelt unendlichen Produkten, das anderemal von beständig konvergenten Potenzreihen. Das hier sowie in [II.] [5.] und [6.] auftretende \(\Pi\) hat die Bedeutung
\[\Pi=\frac{\varpi}{2}=\int_0^1\frac{dp}{\sqrt{1-p^4}}.\]

In [II.] [5.] werden die Nullstellen der Funktion sinus lemniscaticus schematisch dargestellt; die Reihen \(\sum\frac1{\rho^4}\) und
\[\sum\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}=\tfrac12\sum\left\{\frac1{(m+n\surd-1)^4}+\frac1{(m-n\surd-1)^4}\right\}\]
deuten auch hier (vergl. [II.] [1.]) auf Konvergenzuntersuchungen\footnote{Ein Ausdruck, der an die letztere Reihe erinnert, wird in der Notiz Nr. 61 des \textit{Tagebuchs} (19.--21. März 1797) mit \(\Pi\) in Verbindung gebracht.}.
\clearpage
\SourceLeaf{172}\fancyhead{}\fancyhead[R]{\small165}\fancyhead[C]{\scriptsize BEMERKUNGEN ZU DEN ABSCHNITTEN II. UND III.}
Auch [II.] [4.] gehört noch in diesen Zusammenhang; wir finden hier die schon wiederholt betrachtete Potenzreihe für \(\sin\text{ lemn }x\); dann aber wird die Zerfällung des Wertes dieser Funktion für ein \textls[120]{komplexes Argument} mit Hilfe des Additionstheorems und der Formeln
\[\begin{aligned}
\sin\text{ lemn }u\surd-1&=\surd-1\sin\text{ lemn }u,\\
\cos\text{ lemn }u\surd-1&=\frac1{\cos\text{ lemn }u}
\end{aligned}\]
(vergl. Werke III, S. 411) gegeben. Übersichtlicher angeordnet als für die Funktion sinus lemniscaticus folgen in [II.] [6.] die analogen Untersuchungen für cosinus lemniscaticus.

Die in [II.] [3.] ausgeführten Zahlenrechnungen werden in [II.] [7.] mit größerer Schärfe wiederholt. Die in [II.] [7.] und [8.] von \textsc{Gauss} benutzten Zeichen \(M,N,\mu,\nu\) bedeuten die Zähler und Nenner von \(\sin\text{ lemn}\) und von \(\cos\text{ lemn}\), also
\[\begin{aligned}
M&=x-\frac1{16}x^5-\frac1{10080}x^9+\frac{23}{259459200}x^{13}+\ldots,\\
N&=1+\frac1{12}x^4-\frac1{10080}x^8+\frac{17}{19958400}x^{12}+\ldots,\\
\mu&=1-\frac12x^2-\frac1{24}x^4-\frac1{240}x^6-\ldots,\\
\nu&=1+\frac12x^2-\frac1{24}x^4+\frac1{240}x^6-\ldots;
\end{aligned}\]
dieselben Funktionen hat \textsc{Gauss} später (vergl. Werke III, S. 405, 406) mit \(P,Q,p,q\) bezeichnet; diese Bezeichnungen werden uns bei irregulären (vergl. S. 170, Fußnote) Leisteaufzeichnungen weiter unten im Abschnitt [IV.], art. [1.], [2.] noch begegnen.

Die Reihen für \(\mu\) und \(\nu\) hat \textsc{Gauss} mit der Bezeichnung \(p,q\) auch auf das vordere Schutzblatt des I. Bandes seines Exemplars von \textsc{Schulzes} \textit{Tafeln} eingetragen.

In [II.] [3.] und [7.] wird zunächst der Wert
\[a=M\frac{\varpi}{2}=N\frac{\varpi}{2}\]
mit Hülfe der Potenzreihen für \(M\) und \(N\) berechnet. Auf vier Dezimalstellen hatte \textsc{Gauss} diese Zahl (1,2453) auch auf die Einbanddecke des \textsc{Leiste} hingeschrieben (siehe oben [I.] [1.], S. 145). Es werden dann in [II.] [7.] und [8.] die Ausdrücke von \(N2\varphi\) und \(M2\varphi\) durch \(M\varphi\) und \(N\varphi\), ferner die Darstellung von \(N\lambda\varpi\) für ein beliebiges positives ganzzahliges \(\lambda\) als Potenz von \(a\) gegeben. Diese Resultate finden in der Notiz Nr. 63 des \textit{Tagebuchs} vom 29. März besondere Erwähnung. In [II.] [8.] werden dann die Werte \(M\frac{\varpi}{4}\) und \(N\frac{\varpi}{4}\) berechnet, und mit Hilfe der Formel für \(M2\varphi\) der in [II.] [3.] unmittelbar berechnete Wert \(M\frac{\varpi}{2}\) bestätigt. Die Formel für \(N2\varphi\) ergibt dann
\[N\varpi=2\left(M\frac{\varpi}{2}\right)^4,\]
und \textsc{Gauss} findet nun durch \textls[120]{numerische Induktion} die Gleichung
\[N\varpi=e^{\frac{\pi}{2}}.\]
Dieses Ergebnis wird in derselben Notiz Nr. 63 des \textit{Tagebuchs} als \textls[120]{maxime memorabile} bezeichnet.
\clearpage
\SourceLeaf{173}\ArithmeticHead{166}{L}{ANALYSIS.\quad NACHLASS.}
Die in [II.] [7.] und [8.] gegebenen Beziehungen zwischen den vier Funktionen \(M,N,\mu,\nu\) findet man auch vervollständigt auf S. 63 des Handbuchs 16, Bb (begonnen November 1801), abgedruckt Werke III, S. 410, 411; die Formeln von [II.] [10.] sind in dem Mai 1809 angefangenen Handbuch 19, Be, S. 80, 81 weiter ausgeführt, abgedruckt Werke III, S. 408.

In [III.] sind die auf die Lemniskatenteilung bezüglichen Leisteaufzeichnungen mit zwei andern Notizen\footnote{Diese sind zwar schon Werke III, S. 421, art. [13.] abgedruckt, der Abdruck ist jedoch unvollständig und durch unrichtige Deutung der von \textsc{Gauss} benutzten Zeichen entstellt.\ClosingRule} zusammengestellt, die aber der Handschrift nach zu urteilen alle aus derselben Zeit herrühren. Übrigens ist diese Zeit durch die Tagebuchnotizen Nr. 60 vom 19. März und Nr. 62 vom 21. März 1797 auf das genaueste festgelegt.

In [III.] [1.] sind in der Gleichung 48. Grades, die die Siebenteilung liefert, nur die Koeffizienten angedeutet. Die Gleichung lautet nach einer brieflichen Mitteilung von \textsc{K. Schwering}:
{\small\[16(1-x^4)\left(\frac{1-5x^4-5x^8+x^{12}}{1+20x^4-26x^8+20x^{12}+x^{16}}\right)^2=\left(\frac{3-6x^4-x^8}{1+6x^4-3x^8}\right)^2;\]}
\noindent sie ergibt sich, indem man in
\[\begin{array}{l@{\qquad\qquad}c}(\ast)&(\sin\text{ lemn }4\varphi)^2=(\sin\text{ lemn }3\varphi)^2\end{array}\]
beiderseits aus Abschnitt [I.], artt. [4.] und [6.] die Ausdrücke durch \(x=\sin\text{ lemn }\varphi\) einsetzt und nachher den Faktor \(x^2\) unterdrückt. Man erkennt dann, daß der Gleichung (\(\ast\)) die Bestimmung
\[7\varphi=2(m+m'\surd-1)\varpi\]
für ganzzahlige \(m,m'\) entspricht.

In [III.] [2.] bedeutet \(\sin\) wieder \(\sin\text{ lemn}\) und \(R\) steht (wie auch schon in [II.] [6.]) für \(90^0\), bedeutet also \(\frac{\varpi}{2}\). Daß es sich um die Fünfteilung der Lemniskate handelt, lehrt auch die kleine Figur.

In [III.] [3.] wird dann die \textls[120]{transzendente Bestimmung} der reellen Wurzeln der Teilungsgleichung vorgenommen. Die kleine Tabelle links gibt die Potenzen von \(\frac{\varpi}{2}\); eine kleinere solche Tabelle war schon oben [II.] [3.] vorgekommen, eine ähnliche, die aber mit viel größerer Schärfe gerechnet --- also jedenfalls später zusammengestellt ist ---, findet sich auf S. 3 der Scheda Aa (begonnen Juli 1798), abgedruckt Werke III, S. 413.

Die artt. [4.] und [5.] des Abschnitts [III.] sind durch die vom Herausgeber hinzugefügten Einschaltungen verständlich gemacht. Das »Determ. rad. imag.« (S. 162) findet seine Erledigung in der Tagebuchnotiz Nr. 60 vom 19. März 1797; vergl. auch Abschnitt [III.], art. [2.]. Der Schluß von [4.], von »\(S=\surd720-26\)« an, könnte etwas später eingetragen sein, vielleicht nach der in Nr. 63 des Tagebuchs aufgezeichneten Entdeckung, daß die Fünfteilung \textls[120]{geometrisch}, d. h. mit Lineal und Zirkel, ausführbar sei. Die \textls[120]{algebraische Darstellung} der Wurzeln findet sich nämlich im \textsc{Leiste} nicht, sondern erst auf den in [6.] und [7.] abgedruckten Zetteln.

Der Zusammenhang mit den Tagebuchnotizen Nr. 60---Nr. 63 zeigt, daß in den Abschnitten [II.] und [III.] zusammengestellten Aufzeichnungen Entdeckungen wiedergeben, die zwischen dem 19. und dem 29. März 1797 gemacht worden sind.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{174}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[VERMISCHTE FORMELN\\ ZUR THEORIE DER LEMNISKATISCHEN FUNKTIONEN.]}
\HistoricCitation{[Eintragungen im \textsc{Leiste}.]}
\NumberedItem{1}
\noindent [S. 26]
{\small\[\begin{aligned}
P.nx={}&nQ^{nn-1}P-\frac{n.nn-1.nn+6}{60}Q^{nn-5}P^5\\
&-\frac{n^6-13n^4+36nn+420n.nn-1}{10080}Q^{nn-9}P^9\ldots
\end{aligned}\]}
\[lP.nx=ln+lP+(nn-1)lQ-\frac{nn-1.nn+6}{60}\frac{P^4}{Q^4}\]
\[\left.\begin{aligned}
&-\frac{1-14+49+384-420}{10080}\\[5pt]
&-\frac{1+10+13-60+36}{7200}
\end{aligned}\right\}\frac{P^8}{Q^8}\ldots\]
\NumberedItem{2}
\noindent [S. 78]
\[\begin{gathered}
\frac{QdP-PdQ}{QQ}=\surd\left(1-\frac{P^4}{Q^4}\right)[dx]\\
Q\frac{dP}{dx}-P\frac{dQ}{dx}=pq\\
q\frac{dp}{dx}-p\frac{dq}{dx}=PQ
\end{gathered}\]
{\small\[(QP''-PQ'')(QP'-PQ')=2Q^3Q'-P^3P'=4Q^3Q'-4P^3P'\]}
\[\begin{array}{l@{\qquad\qquad}l}
(1)&\left\{\begin{aligned}
Q^2P''-PQQ''&=-2P^3\\
PPQ''-PQP''&=2Q^3
\end{aligned}\right.
\end{array}\]
\clearpage
\SourceLeaf{175}\ArithmeticHead{168}{L}{ANALYSIS.\quad NACHLASS.}
\[\begin{aligned}
P(P+Q)Q''-Q(P+Q)P''&=2(Q^3+P^3)\\
\mathrm{I}\ldots\ PQ''-QP''&=2QQ-2QP+2PP\\
\mathrm{II}\ldots\ QP''-PQ''&=2QQ+2QP+2PP
\end{aligned}\]
\NumberedItem{3}
\noindent [S. 90]
\[\frac{x-\frac1{60}x^5-\frac1{10080}x^9\ldots}{e^{\frac12\frac{xx}{\varpi\varpi}\pi}}\]
\NumberedItem{4}
\noindent [S. 92---93]
\[\begin{aligned}
\sin\text{ lemn }a={}&0{,}9550060\sin a\\
&-0{,}0430
\end{aligned}\]
\[\begin{aligned}
\sin\text{ lemn }a={}&0{,}95500599\sin a\\
&-0{,}04304950\sin3a\\
&+0{,}00186048\sin5a\\
&-0{,}00008040\sin7a\\
&+0{,}00000347\sin9a\\
&-0{,}00000015\sin11a\\
&+0{,}00000001\sin13a
\end{aligned}\]
\noindent Posito \(\sin\varphi^0=s\), atque \(\varphi\) express. in gradibus arcus cuius sinus lemnisc. \(=s\) erit in gradibus
\[\begin{array}{r@{\;}l@{\qquad}l}
={}&\varphi^0&\\
+{}&4^0{,}933559\sin2\varphi&\left(\frac{90}{\pi}-\frac{90}{\varpi\varpi}\qquad0{,}0861\right.\\
+{}&0{,}317820\sin4\varphi&\\
&0{,}030313\sin6\varphi&\\
&0{,}003414\sin8\varphi&\\
&0{,}000422\sin10\varphi&\\
&0{,}000055\sin12\varphi&\\
&0{,}000007\sin14\varphi&\\
&0{,}000001\sin16\varphi&
\end{array}\]
\clearpage
\SourceLeaf{176}\fancyhead{}\fancyhead[R]{\small169}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad IV.}}
\[\int\frac{d\varphi}{\surd(\frac32-\frac12\cos2\varphi)}.\]
\NumberedItem{5}
\noindent [Rückseite des Titels]
\[\Pi=\frac{\pi\surd2}{4}\left\{1+\left(\frac12\right)^2\frac12+\left(\frac38\right)^2\frac14+\left(\frac5{16}\right)^2\frac18+\ldots\right\}\]
\[\frac{d\varphi}{\surd(\frac32-\frac12c)}\left[=\surd\frac23\right]\frac{d\varphi}{\surd(1-\frac13c)}\]
\[\left[\frac1{\surd(1-\frac13c)}=\right]1+\frac12.\frac13c+\frac12.\frac34.\frac19cc+\ldots\]
{\small\[\left[\surd\frac32.\frac{\varpi}{\pi}=\right]1+\frac12.\frac12.\frac34.\frac19+\frac12.\frac12.\frac34.\frac34.\frac56.\frac78.\frac1{81}+\ldots\]}
\[\GaussNewcommand{\arraystretch}{1.15}\begin{array}{r@{}r@{\quad}l}
&[0{,}]816496580927726&[=\surd\frac23]\\
&17010345435994&\\
&1033614740034&\\
&78956681530&\\\cline{1-2}
&834619497785284&\\
&6682531640&\\
&599571589&\\
&55862862&\\
&5344024&\\
&521297&\\
&51583&\\
&5169&\\
&523&\\
&53&\\
&6&\\\cline{1-2}
\left[\frac{\varpi}{\pi}=\right]\quad&0{,}834626841674030&
\end{array}\]
\par\vfill\noindent X1.\hfill22
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{177}\ArithmeticHead{170}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{6}
\HistoricCitation{[Zettel in Fh Nr. 2, Kapsel 50.]}
\par\indent Ponendo \(\sin\text{ lemn }\varphi=\sin\text{ circ. }\chi\) erit
\[\begin{array}{r@{\;}r@{\;}l}
\chi=\frac{\pi}{\varpi}\varphi-{}&0{,}086266&\sin2\varphi\\
+{}&1866&\sin4\varphi\\
-{}&53&\sin6\varphi\\
+{}&2&\sin8\varphi
\end{array}\]
\noindent [Auf der Rückseite]
\[Px=\frac{x-\frac1{60}x^5-\frac1{10080}x^9\ldots}{e^{\frac12\frac{xx}{\varpi\varpi}\pi}}\]
\[Q(1+\surd-1)\pi=4e^{\frac12\varpi}.\]
\begin{center}\small BEMERKUNGEN.\end{center}
\GaussNewcommand{\thefootnote}{*)}
\par\indent Die in den artt. [1.] bis [5.] wiedergegebenen Leisteaufzeichnungen gehören zu den \textls[120]{irregulären}\footnote{Während die in den Abschnitten [I.], [II.], [III.] wiedergegebenen Leisteaufzeichnungen in fortlaufender Reihenfolge gemacht sind und den Tagebuchnotizen des Jahres 1797 entsprechen, sind die in diesem Abschnitt [IV.] zusammengestellten Notizen auf leer gebliebenen Stellen von Durchschußblättern, die \textsc{Gauss} früher mit Aufzeichnungen andern Inhalts beschrieben hatte, eingetragen. Wir bezeichnen solche Leistenotizen im Text und weiterhin als \textls[120]{irreguläre}. Vergl. den Artikel 2 des Aufsatzes »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.}.
In [1.], [2.] sind \(P,Q\) die früher mit \(M,N\) bezeichneten Zähler und Nenner des sinus lemniscaticus; diese Bezeichnungen hat \textsc{Gauss} auch auf dem Werke III, S. 404---406, art. [1.]---[4.] abgedruckten Zettel und in sehr viel späterer Zeit in den Handbüchern 16, Bb und 19, Be (siehe Werke III, S. 408---412) benutzt. Zu den Formeln in [1.] vergleiche man Werke III, S. 411, 412; in den Koeffizienten von \(\frac{P^8}{Q^8}\) sind in den Zählern die Potenzen von \(n\) zu ergänzen. Die Aufzeichnung [3.] erscheint schon äußerlich durch das Zeichen \(\varpi\) für die halbe lemniskatische Periode als irregulär; der hingeschriebene Quotient ist die von Juli 1798 ab in der Scheda Aa\GaussNewcommand{\thefootnote}{**)}\footnote{Die Scheda Aa ist begonnen Juli 1798; ihr Inhalt hängt mit den Tagebuchnotizen Nr. 92, 94, 95 (Juli---Oktober 1798) zusammen. Sie dürfte Oktober 1798 abgeschlossen worden sein, denn im November 1798 beginnt die Scheda Ab.} (siehe Werke III, S. 416 ff.) ständig mit \(P\) bezeichnete Funktion, die die Eigenschaft
\[P(\varpi+x)=-P(x)\]
\clearpage
\SourceLeaf{178}\fancyhead{}\fancyhead[R]{\small171}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad IV.}}
\noindent besitzt und sich als die \textsc{Jacobi}sche Thetafunktion \(H(x)\)\GaussNewcommand{\thefootnote}{*)}\footnote{Vergl. etwa \textsc{Jacobis} Werke I, S. 224.} für den lemniskatischen Fall charakterisieren läßt, während die Funktionen \(M,N\) den \textsc{Weierstrass}schen Al-Funktionen\GaussNewcommand{\thefootnote}{**)}\footnote{Vergl. \textsc{Weierstrass}' Werke I, S. 6.\ClosingRule} entsprechen. Derselbe Quotient findet sich auch auf dem in [6.] abgedruckten Zettel. Die daselbst und in [4.] auftretenden Reihenentwickelungen nach den Sinus der Vielfachen eines Winkels weisen auf die Tagebuchnotiz Nr. 91 b vom Juli 1798 hin. Die in [4.] in dem ersten Ansatz für \(\sin\text{ lemn }a\) als Koeffizient von \(\sin a\) auftretende Zahl stand ursprünglich auch ebenso (mit 60 in der 6. und 7. Dezimale) im \textit{Tagebuch}; die dann folgende Entwickelung in [4.] ist viel vollständiger und in den 7. und 8. Dezimalen genauer als die des \textit{Tagebuchs}, sie ist also jedenfalls später, \textls[120]{und damit ist dieser ganze Komplex von Aufzeichnungen auf Juli 1798, kurz vor Beginn der Scheda, Aa datiert.}

Das am Schluß von [4.] hingeschriebene Integral stellt den Zusammenhang mit der Aufzeichnung [5.] her, die eine geschicktere und schärfere Ausführung der in [I.] [8.] (oben S. 149 dieses Bandes) begonnenen Rechnung enthält. In [5.] bedeutet \(\Pi\) wieder die Viertelperiode
\[\Pi=\int_0^1\frac{dp}{\sqrt{1-p^4}}=\frac{\varpi}{2};\]
setzt man in diesem Integral \(p=\sqrt{1-\xi^2}\), so erhält man die Form
\[\Pi=\frac1{\sqrt2}\int_0^1\frac{d\xi}{\sqrt{(1-\xi^2)(1-\frac12\xi^2)}},\]
aus der die erste in [5.] angegebene Reihe für \(\Pi\) hervorgeht. Die Reihe für
\[\sqrt{\frac32}.\frac{\varpi}{\pi}=\sqrt6\frac{1{,}3110\ldots}{3{,}1415\ldots}\]
findet sich auch in der Tagebuchnotiz Nr. 91 a (Juli 1798). Die mit Hilfe dieser Reihe ausgeführte numerische Rechnung liefert einen Wert für \(\frac{\varpi}{\pi}\), der zwar viel genauer ist als der in [I.] [8.] angegebene, jedoch wird auf S. 24 der Scheda Aa ein noch genauerer Wert berechnet (es folgen nämlich auf die vierzehnte Dezimalstelle 3 noch die Stellen 164), so daß also die hier gegebene Rechnung die frühere ist. Damit ist auch [5.] auf Juli 1798 datiert, wobei allerdings noch die Möglichkeit offen bleibt, daß die erste Reihe für \(\Pi\) schon vor den übrigen Notizen hingeschrieben worden ist, zu einer Zeit, als \textsc{Gauss} noch \(\Pi\) und nicht \(\frac{\varpi}{2}\) als Zeichen für die Viertelperiode benutzte.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{179}\NoSourceHead
\HistoricTitle{ZUR THEORIE\\ DES ARITHMETISCH-GEOMETRISCHEN MITTELS.}
\SourceGroup{I}
\HistoricTitle{[SPECIME]N TERMINI MEDII SI NOMINE UTI LICET\\ ARITHMETICO-GEOMETRICI.}
\HistoricCitation{[Zettel in Ff, Kapsel 46a.]}
\NumberedItem{1}
\begin{center}Modulus v. \(2=0{,}82781\)\end{center}
\[ly=\int u dz\]
\[u=1+z-\frac12zz+\frac14z^3-\frac1{16}z^4\ldots\]
{\small\begin{equation}\tag*{[1]}
\left\{\begin{aligned}
\mathrm{Tm.}(1+x)&=1+z\\
&=1+\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\frac{31}{2048}x^5\\
&\phantom{=1}{}-\frac{195}{16384}x^6+\frac{305}{32768}x^7\ldots
\end{aligned}\right.
\end{equation}}
\begin{equation}\tag*{[2]}\begin{aligned}
1+x={}&1+2z+\frac12zz-\frac14z^3+\frac3{16}z^4-\frac5{32}z^5\\
&+\frac{23}{256}z^6-\frac5{128}z^7\ldots
\end{aligned}\end{equation}
\begin{equation}\tag*{[3]}\begin{gathered}
\text{Basis cuius Modulus }u,\ =1+u+\frac{uu}{4}\;\ast+\frac{u^4}{448}-\frac{u^5}{2240}\ldots
\end{gathered}\end{equation}
\begin{equation}\tag*{[4]}
\left\{\begin{gathered}
\text{Quadratum cuius latus est aequal.}\\
\text{parti alteri huius seriei post 1}\\
=uu+\frac{u^3}{1.2}+\frac{u^4}{1.2.8}+\frac{u^5}{1.2.8.14}+\frac{u^6}{2.8.14.20}\ldots
\end{gathered}\right.
\end{equation}
\clearpage
\SourceLeaf{180}\fancyhead{}\fancyhead[R]{\small173}\fancyhead[C]{\scriptsize SPECIMEN TERMINI MEDII ARITHMETICO-GEOMETRICI.}
\noindent Quodsi supponamus legem, quae elucet, hu[ius seriei] veram esse, prior sive radix \(=\)
\[u+\frac{uu}{4}\;\ast+\frac{u^4}{448}-\frac{u^5}{2240}+\frac{24}{23296}u^6\ldots\]
\NumberedItem{2}
\noindent Sit e. g. \(u=0{,}1\) atque ad calculum illa serie uta[mur]
\[\text{Quant. (cuius mod. }=u)=1+\surd\left(uu+\tfrac12u^3+\tfrac1{16}u^4+\ldots\right)\]
\[\GaussNewcommand{\arraystretch}{1.1}\begin{array}{r@{\;}l}
\multicolumn{1}{l}{0{,}01}&\\
\multicolumn{1}{l}{0{,}0005}&\\
\multicolumn{1}{l}{0{,}00000625}&\\
.\quad.\quad.\quad.\quad44642857142857&\\
223214285714&\\
858516484&\\
2682864&\\
7060&\\
16&\\\cline{1-1}
0{,}010506294866932634995&\text{[*)]}
\end{array}\]
\[\varepsilon^{\ast0{,}1\ast}=1{,}1024994\;\text{[**)]}\]
\[\surd(\varepsilon^{\ast t\ast})=1+\frac12t\;\ast\;\ast+\frac1{896}t^4-\frac1{1280}t^5-\frac9{17920}t^6-\ldots\]
\[\begin{gathered}
\lambda(1+z)\text{ plus minus }\surd(1+z)-2\\
=z-\frac14zz+\frac18z^3-\frac9{112}z^4+\frac{131}{2240}z^5\ldots
\end{gathered}\]
\[\varepsilon=2{,}251877,\quad\varepsilon^{-1}=0{,}2528383,\quad1:\varepsilon^{-1}=3{,}955096\]
\[\lambda(1+z)=z-\frac14zz+\frac18z^3\;\ast.\]
\ClosingRule
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift lautet die vorletzte Ziffer 8 statt 9.]}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In der Handschrift lautet diese Zahl, 1,01024994.]}
\clearpage
\SourceLeaf{181}\ArithmeticHead{174}{L}{ANALYSIS.\quad NACHLASS.}
\HistoricCitation{[Aus Scheda Ab, Exercitationes atque Schedae analyticae, 1798 Nov., S. 20ff.]}
\NumberedItem{3}
\noindent [S. 20]
\[\begin{aligned}
1{,}1892071150027&\quad[=\sqrt{1.\sqrt2}]\\
1{,}4142135623730&\quad[=\sqrt2].
\end{aligned}\]
\ClosingRule
\noindent [S. 21]
\[l(1+x)=x-\frac14xx+\frac18x^3-\frac9{112}x^4\ldots\]
{\footnotesize\begin{equation}\tag*{[5]}
\left\{\begin{aligned}
&\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}\quad x^4+\ldots[=\mathrm{Tm.}(1+x)-1]\\[5pt]
&-\frac1{16}x^2+\frac1{64}[x^3]-\frac9{1024}\quad[x^4+\ldots=-\tfrac14(\mathrm{Tm.}(1+x)-1)^2]\\[5pt]
&\hspace{4em}+\frac1{64}[x^3]-\frac3{512}\quad[x^4+\ldots=\tfrac18(\mathrm{Tm.}(1+x)-1)^3]\\[5pt]
&\hspace{8em}-\frac1{16}\quad[.\tfrac9{112}x^4+\ldots=-\tfrac9{112}(\mathrm{Tm.}(1+x)-1)^4]
\end{aligned}\right.
\end{equation}}
\begin{equation}\tag*{[6]}l(1+x)=x-\frac14xx+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots\end{equation}
{\small\begin{equation}\tag*{[7]}
\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\frac{31}{2048}x^5+\ldots[=\mathrm{Tm.}(1+x)-1]
\end{equation}}
\ClosingRule
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{r@{\quad}l}
0{,}19814&[=\mathrm{Tm.}\sqrt2-1]\\
-\quad981&\\\cline{1-1}
18833&\\
+\quad97&\\\cline{1-1}
18931&\\
12&\\
18921&
\end{array}\]
\clearpage
\SourceLeaf{182}\fancyhead{}\fancyhead[R]{\small175}\fancyhead[C]{\scriptsize SPECIMEN TERMINI MEDII ARITHMETICO-GEOMETRICI.}
\NumberedItem{4}
{\footnotesize\begin{equation}\tag*{[8]}
\left\{\begin{aligned}
&1+x-\frac14xx+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5[+\ldots=1+l(1+x)]\\[5pt]
&\quad+\frac14x^2-\frac18x^3+\frac5{64}[x^4]-\frac{25}{448}\quad[x^5+\ldots=\tfrac14l(1+x)^2]\\[5pt]
&\hspace{8em}+\frac1{448}x^4-\frac1{448}\quad[x^5+\ldots=\tfrac1{448}l(1+x)^4]\\[5pt]
&\hspace{12em}-\frac1{2240}\quad[x^5+\ldots=\tfrac{-1}{2240}l(1+x)^5]
\end{aligned}\right.
\end{equation}}
\ClosingRule
{\footnotesize\begin{equation}\tag*{[9]}
\left\{\begin{aligned}
&x-\frac12xx+\frac13x^3-\frac14x^4+\frac15\quad[x^5-\ldots=\log(1+x)]\\[5pt]
&\quad+\frac14xx-\frac13x^3+\frac{11}{48}x^4-\frac5{24}\quad[x^5+\ldots=\tfrac14\log(1+x)^2]\\[5pt]
&\hspace{5em}+\frac1{24}x^3-\frac1{16}x^4+\frac7{96}\quad[x^5-\ldots=\tfrac1{24}\log(1+x)^3]\\[5pt]
&\hspace{9em}+\frac1{336}x^4-\frac1{168}\quad[x^5+\ldots=\tfrac1{336}\log(1+x)^4]\\[5pt]
&\hspace{13em}-\frac1{6720}\quad[x^5+\ldots=\tfrac{-1}{6720}\log(1+x)^5]
\end{aligned}\right.
\end{equation}}
\ClosingRule
\noindent [S. 23]
\[\begin{aligned}
u&=\tfrac14z^3-\tfrac12z^u\\
&+\tfrac12z^3
\end{aligned}\]
\begin{equation}\tag*{[10]}\begin{aligned}
\relax[\mathrm{Tm.}(1+2y)-1=]z={}&y-\tfrac14y^2+\tfrac14y^3-\tfrac{21}{64}y^4\\
&+\tfrac{31}{64}y^5-\tfrac{195}{256}y^6+\tfrac{305}{256}y^7\text{ etc.}
\end{aligned}\end{equation}
\begin{equation}\tag*{[11]}y=z+\tfrac14z^2-\tfrac18z^3+\tfrac3{32}z^4-\tfrac5{64}[z^5+\ldots].\end{equation}
\NumberedItem{5}
\noindent [S. 25]
\begin{equation}\tag*{[12]}y=2z+\tfrac12zz-\tfrac14z^3+\tfrac3{16}z^4-\tfrac5{32}z^5+\tfrac{23}{256}z^6+\ldots\end{equation}
\begin{equation}\tag*{[13]}2\varphi z=\varphi(2z+\tfrac12zz-\tfrac14z^3\text{ etc.}).\end{equation}
\ClosingRule
\clearpage
\SourceLeaf{183}\ArithmeticHead{176}{L}{ANALYSIS.\quad NACHLASS.}
\noindent [S. 26]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{r@{\quad}l@{\qquad}l}
&2&1\\
&1{,}5&1{,}41421356\ [=\surd2]\\
{}[\tfrac12(1{,}5+\surd2)=]&1{,}45710678&
\end{array}\]
\[\partial\frac1M=\frac{\partial M}{M^2},\quad M\frac{1+x}{2\surd x},\quad M'\frac{1+x}{2\surd x}.\]
\ClosingRule
\noindent [S. 38]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{r@{\;}r@{\quad}l}
M\frac12\quad&[0{,}]7283955&\\
&[0{,}]86419775&[=\tfrac12(1+0{,}7283955)]\\
&[0{,}]85346079&[=\surd0{,}7283955]\\
&85882927&[=\tfrac12(0{,}86419775+0{,}85346079)]\\
&1260&\\[5pt]
M^2\frac12={}&0{,}85882094&[=M(M\tfrac12)]\\
&0{,}92941047&[=\tfrac12(1+0{,}85882094)]\\
&672597&\\\cline{2-2}
&92806822&\\
&6718&\\[10pt]
M^4\frac12={}&0{,}9280677&
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{184}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[REIHENENTWICKELUNGEN UND BEZIEHUNGEN\\ ZUM ELLIPSENUMFANG.]}
\HistoricCitation{[Eintragungen im \textsc{Leiste}.]}
\NumberedItem{1}
\noindent [S. 25]
\begin{equation}\tag*{[1]}1-\frac{1.1}{2.2}BB-\frac{1.1.1.3}{2.2.4.4}B^4-\text{ etc.}\end{equation}
\begin{equation}\tag*{[2]}B+\frac14B^3+\frac9{64}B^5\ldots=4z+8z^5\end{equation}
\begin{equation}\tag*{[3]}B=4z-16z^3-376z^5\end{equation}
\begin{equation}\tag*{[4]}\text{Periph.}=1-4z^2+20z^4+800z^6\end{equation}
\ClosingRule
\noindent [S. 26]
\begin{equation}\tag*{[5]}\begin{gathered}
\text{Peripheria Ellipseos}\\
=1-\frac{1.1}{2.2}BB-\frac{1.1.1.3}{2.2.4.4}B^4\text{ etc.}
\end{gathered}\end{equation}
\begin{equation}\tag*{[6]}B+\frac14B^3+\frac14.\frac9{16}B^5\ldots=(2z^{\frac12}+2z^{\frac92}+\text{etc.})^2=rr\end{equation}
\begin{equation}\tag*{[7]}=\frac{2bbrdr}{BBdB}-\frac{rr}{B^3}\end{equation}
\begin{equation}\tag*{[8]}\frac{2Bbbrdr-rrdB}{B^3dB}=C\frac{r^4bbxdp}{B^4pdx}\end{equation}
\[\frac{2bbrdr}{BBdB}-\frac{bb}{BB}\qquad\frac{bb}{BdB}\left(\frac{2dr}{r}-\frac{dB}{B}\right)\]
\begin{equation}\tag*{[9]}\frac{2BBbbdr-rBdB}{r^3bb[dB]}=C\frac{xdp}{pdx}.\end{equation}
\par\vfill\noindent X1.\hfill23
\clearpage
\SourceLeaf{185}\ArithmeticHead{178}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\noindent [S. 37]
\begin{equation}\tag*{[10]}\int\frac{\frac{bb}{a}+\left(\frac{aa-bb}{a}\right)ss}{\surd\left(1-\frac{aa-bb}{aa}ss\right)}[ds].\end{equation}
\ClosingRule
\begin{equation}\tag*{[11]}\mathbf{M}\nu=\frac12+\frac12\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}\mathbf{M}\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}\end{equation}
\begin{equation}\tag*{[12]}\mathbf{M}\frac{2\surd x}{1+x}=\frac12+\frac12x\mathbf{M}x\end{equation}
\begin{equation}\tag*{[13]}\mathbf{M}x=\frac12+\frac1{16}xx+\frac1{32}x^4+\frac{41}{2048}x^6+\ldots\end{equation}
\ClosingRule
\begin{center}Peripheria Ellipsis cuius axes \(a,b\) est\end{center}
\begin{equation}\tag*{[14]}\pi\frac{bb}{a}\left|K\surd\frac{aa-bb}{aa}\right|\left(1+\frac{aa-bb}{bb}\mathbf{M}\surd\frac{aa-bb}{aa}\right)\end{equation}
\begin{equation}\tag*{[15]}=\pi\frac{bb}{a}\frac{1+N\surd\frac{aa-bb}{bb}}{\text{Med. inter 1 et }\frac ba}\end{equation}
\begin{equation}\tag*{[16]}N\nu=\nu\nu\mathbf{M}\nu=\frac12\nu\nu+\nu.N\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}.\end{equation}
\NumberedItem{3}
\noindent S. 48]
\begin{equation}\tag*{[17]}q=\frac\pi2a\left(1-\frac{1.1}{2.2}\left(\frac{aa-bb}{aa}\right)-\frac{1.1.1.3}{2.2.4.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\right)\end{equation}
\begin{equation}\tag*{[18]}\frac{aa}{M(a,b)}=a\left(1+\frac{1.1}{2.2}\left(\frac{aa-bb}{aa}\right)+\frac{1.1.3.3}{2.2.4.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\right)\end{equation}
\begin{equation}\tag*{[19]}\frac{a}{M(a,b)}-\frac{2q}{\pi a}=\frac12\left(\frac{aa-bb}{aa}\right)+\frac{1.1.3}{2.2.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\end{equation}
\ClosingRule
\clearpage
\SourceLeaf{186}\fancyhead{}\fancyhead[R]{\small179}\fancyhead[C]{\scriptsize REIHEN.\quad BEZIEHUNGEN ZUM ELLIPSENUMFANG.}
\NumberedItem{4}
\noindent [S. 49]
\begin{equation}\tag*{[20]}K\frac{2x^{\frac12}}{1+x}=(1+x)Kx\end{equation}
\begin{equation}\tag*{[21]}K\surd(1-xx)=Hx\qquad\frac{1-x}{1+x}=y\end{equation}
\begin{equation}\tag*{[22]}K\frac{1-x}{1+x}=H\frac{2x^{\frac12}}{1+x}\end{equation}
\begin{equation}\tag*{[23]}\frac{2y^{\frac12}}{1+y}=\surd(1-xx)\end{equation}
\begin{equation}\tag*{[24]}H\frac{2x^{\frac12}}{1+x}=\frac{1+x}{2}Hx\end{equation}
\begin{equation}\tag*{[25]}Hx=\frac2{1+x}H\frac{2x^{\frac12}}{1+x}\end{equation}
\begin{equation}\tag*{[26]}\frac{2x^{\frac12}}{1+x}={}'x\end{equation}
\begin{equation}\tag*{[27]}\frac{1-\surd(1-xx)}{1+\surd(1-xx)}=x'\end{equation}
\begin{equation}\tag*{[28]}\frac12+\frac14x'+\frac18x'x''+\text{etc.}=\mathbf{M}x.\end{equation}
\ClosingRule
\NumberedItem{5}
\noindent S. 83]
\begin{equation}\tag*{[29]}L\frac{2\nu^{\frac12}}{1+\nu}=\frac{1+\nu}{2}\nu L\nu+\frac{\nu+1}{2}K\nu\qquad\frac LK=\mathbf M\end{equation}
\begin{equation}\tag*{[30]}\mathbf M\frac{2\nu^{\frac12}}{1+\nu}=\frac12+\frac12\nu\mathbf M\nu\end{equation}
\begin{equation}\tag*{[31]}1)\quad\frac2{1+\nu}\left(K\frac{2\nu^{\frac12}}{1+\nu}-L\frac{2\nu^{\frac12}}{1+\nu}\right)=K\nu-\nu L\nu\end{equation}
\begin{flushright}(Verif.)\end{flushright}
\begin{equation}\tag*{[32]}2)\qquad K\frac{2\nu^{\frac12}}{1+\nu}=(1+\nu)K\nu.\end{equation}
\ClosingRule
\par\vfill\hfill23\textsuperscript{*}
\clearpage
\SourceLeaf{187}\ArithmeticHead{180}{L}{ANALYSIS.\quad NACHLASS.}
\noindent [S. 88]
\begin{equation}\tag*{[33]}1+\frac12.\frac12\nu\nu+\frac12.\frac12.\frac34.\frac34\nu^4+\text{etc.}=K\end{equation}
\begin{equation}\tag*{[34]}\frac12\nu+\frac12.\frac12.\frac34\nu^3+\frac{1.1.3.3.5}{2.2.4.4.6}\nu^5+\text{etc.}=\mathbf L\end{equation}
\begin{equation}\tag*{[35]}K\nu=\frac1{M\surd(1-\nu\nu)}=\frac1{\overline{1+\nu}M\frac{1-\nu}{1+\nu}}\end{equation}
\begin{equation}\tag*{[36]}\frac{\partial K}{\partial\nu}=\nu\frac{\partial\mathbf L}{\partial\nu},\quad\frac{\nu\partial\nu K}{\partial\nu}=\frac{\partial\nu\mathbf L}{\partial\nu}\end{equation}
\begin{equation}\tag*{[37]}K'=\nu\mathbf L',\quad\nu K+\nu\nu K'=\mathbf L+\nu\mathbf L'\end{equation}
\begin{equation}\tag*{[38]}K+\left(\nu-\frac1\nu\right)K'=L\end{equation}
\begin{equation}\tag*{[39]}(1+\nu)K\nu=K\frac{2\sqrt\nu}{1+\nu}\end{equation}
\begin{equation}\tag*{[40]}(1+\nu)K'\nu+K\nu=K'\frac{2\sqrt\nu}{1+\nu}\Big\}\times\frac{1-\nu}{(1+\nu)^2\nu^{\frac12}}.\end{equation}
\NumberedItem{6}
\noindent S. 56]
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{r@{\quad}l@{\quad}l@{\quad}l}
\ldots{}'a&a&a'&a''\\
{}'b&b&b'&b''\\
{}'A&A&A'&A''\\
{}'B&B&B'&B''
\end{array}\qquad\begin{array}{l@{\;}l}
A=a+b&\\
B=a-b&\\\cline{1-1}
A'=a&=\tfrac12({}'a+{}'b)\\
B'=\surd(aa-bb)&=\tfrac12({}'a-{}'b)\\\hline
A''=\tfrac14({}''a+{}''b)&\\
B''=\tfrac14({}''a-{}''b)&
\end{array}\]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{l@{\qquad}l}
3{,}38889961&0{,}025313952\\
1{,}70710678&0{,}29289322\\
1&0{,}70710675\ [=\surd\tfrac12]\\
0{,}8535533912&0{,}8408964152
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{188}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[DIFFERENTIAL- UND FUNKTIONALGLEICHUNGEN.]}
\HistoricCitation{[Zwei Zettel in Ff, Kapsel 46a.]}
\NumberedItem{1}
\noindent [Erster Zettel]
\par\indent Ponendo
\[\begin{aligned}
y&=x^{-1}+\frac14x^{-3}+\frac14.\frac9{16}x^{-5}+\frac14.\frac9{16}.\frac{25}{36}x^{-7}\text{ etc.}\\
&\hspace{17em}(=\varphi x
\end{aligned}\]
\noindent eruitur
\[xy+(3xx-1)\frac{dy}{dx}+x(xx-1)\frac{d^2y}{dx^2}=0.\]
\noindent Iam ponendo \(x=\frac12(t+t^{-1})\) erit
\[\begin{aligned}
\frac{dt}{dx}&=\frac2{1-t^{-2}}\\
\frac{dy}{dx}&=\frac{dy}{dt}.\frac2{1-t^{-2}}\\
\frac{d^2y}{dx^2}&=\left(\frac2{1-t^{-2}}\right)^2\frac{d^2y}{dt^2}
-\frac1{t^3}\left(\frac2{1-t^{-2}}\right)^3\frac{dy}{dt}.
\end{aligned}\]
\noindent Hinc
{\small
\[\begin{aligned}
&\frac{tt+1}{2t}y+\frac{3t^4+2tt+3}{2tt-2}.\frac{dy}{dt}\\
&\quad+\frac{tt+1}{2t}\left(\frac{tt-1}{2t}\right)^2
\left\{\left(\frac{2tt}{tt-1}\right)^2\frac{d^2y}{dt^2}
-\left(\frac{2t}{tt-1}\right)^3\frac{dy}{dt}\right\}
\end{aligned}\]}
\noindent sive
\[\frac{tt+1}{2t}y+\frac{3t^4+1}{2tt-2}.\frac{dy}{dt}+\frac{t(tt+1)}2\frac{d^2y}{dt^2}=0\]
\noindent sive
\[(t^4-1)y+t(3t^4+1)\frac{dy}{dt}+tt(t^4-1)\frac{d^2y}{dt^2}=0.\]
\noindent Hinc facile deducitur
\clearpage
\SourceLeaf{189}\ArithmeticHead{182}{L}{ANALYSIS.\quad NACHLASS.}
\[y=2\left(t^{-1}+\frac14t^{-5}+\frac14.\frac9{16}t^{-9}+\frac14.\frac9{16}.\frac{25}{36}t^{-13}+\text{etc.}\right)\]
\noindent sive
\[\varphi\frac12\left(t+\frac1t\right)=2t\varphi tt.\]
\noindent Ponendo \(x=\frac1p\) erit
\[y-p(1+pp)\frac{dy}{dp}+pp(1-pp)\frac{d^2y}{dp^2}=0.\]
\ClosingRule
\NumberedItem{2}
\noindent [Zweiter Zettel]
\par\indent Wenn
\[\varphi x=x^{-1}+\frac14x^{-3}+\frac{1.9}{4.16}x^{-5}+\text{etc.},\]
\noindent so ist bewiesen, dass
\[2x\varphi xx=\varphi\frac{xx+1}{2x}\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\ (1).\]
\par\indent Es sei
\[\frac{\sqrt{xx-1}}{\varphi\surd\frac{xx}{xx-1}}=\Psi x,\]
\noindent woraus, \(\surd\frac{xx}{xx-1}=u\) gesetzt, folgt
\[\varphi u=\frac1{\sqrt{uu-1}.\Psi\surd\frac{uu}{uu-1}}.\]
\noindent Dann gibt die Functionalgleichung (1)
\[\frac{2x}{\sqrt{x^4-1}.\Psi\surd\frac{x^4}{x^4-1}}
=\frac1{\frac{xx-1}{2x}\Psi\frac{xx+1}{xx-1}},\]
\noindent mithin
\[\Psi\surd\frac{x^4}{x^4-1}=\surd\frac{xx-1}{xx+1}.\Psi\frac{xx+1}{xx-1}.\]
\noindent Man setze \(\frac{xx-1}{xx+1}=tt\), so wird \(xx=\frac{1+tt}{1-tt}\) und
\[\Psi\frac{1+tt}{2t}=\frac1t\Psi tt.\]
\par\indent Nun ist aber auch
\[M\frac{1+tt}{2t}=\frac1t Mtt.\]
\clearpage
\SourceLeaf{190}\ArithmeticHead{183}{R}{\scriptsize DIFFERENTIAL- UND FUNKTIONALGLEICHUNGEN.}
\noindent Macht man daher allgemein
\[\frac{\Psi z}{Mz}=Fz,\]
\noindent so wird
\[F\frac{1+tt}{2t}=Ftt,\]
\noindent woraus man leicht schliesst, dass \(Fz\) eine Konstante sein müsse.
\par\indent Nun ist für \(u=\infty\), \(\varphi u=\frac1u\); also \(\Psi\surd\frac{uu}{uu-1}\) oder \(\Psi1=1\).
Es ist aber auch \(M1=1\), folglich die Konstante \(=1\) und daher
\[Mx=\frac{\sqrt{xx-1}}{\varphi\surd\frac{xx}{xx-1}}.\]
\noindent Also [ist] \(\frac1{Mx}\) der von \(V\) freie Theil des Ausdrucks
\[\frac1{\surd xx-1.\surd\left(\frac{xx}{xx-1}-\cos V^2\right)}\]
\noindent oder auch der von \(V\) freie Theil bei
{\small\[\frac1{\surd(xx-\cos V^2(xx-1))}
=\frac1{\surd(xx\sin V^2+\cos V^2)}
=\frac1{\surd(1+(xx-1)\sin V^2)},\]}
\noindent und folglich
\[\frac1{M\surd(1+y)}=\frac1{\surd(1+y\sin V^2)}
\quad\begin{gathered}\text{(abiectis partibus angulum }V\\\text{implicantibus)}\end{gathered}\]
\noindent Übrigens ist es gleichgültig, ob man \(\sin V^2\) oder \(\cos V^2\) schreibt.
\[\varphi x=1+\frac14x^2+\frac{1.9}{4.16}x^4\text{ etc.}\]
\[\varphi s=\frac1{Mc}=\frac{\operatorname{tang}}{sM\frac1c}\]
\[\begin{array}{rr}
0&0\\
30^0&0{,}728395\\
45^0&0{,}847213\\
60^0&0{,}931808\\
90^0&1.
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{191}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[INVESTIGATIO FUNCTIONUM QUAE EX EVOLUTIONE MEDIORUM\\ ARITHMETICO-GEOMETRICORUM ORIUNTUR.]}
\HistoricCitation{[Auszüge aus der Scheda Ac. Varia, Novbr. 1799.\\
Imprimis de Integrali \(\displaystyle\int\frac{\partial\varphi}{\surd(1+\mu\mu\sin\varphi^2)}\). 22. XI. S. 7 ff.]}
\NumberedItem{1}
\noindent [S. 7]
\begin{equation}\tag*{[1]}\frac{\varpi}{\pi}
=\left(1+\left(\frac12\right)^2\frac12
+\left(\frac12.\frac34\right)^2\frac14
+\left(\frac12.\frac34.\frac56\right)^2\frac18\ldots\right)\surd\frac12\end{equation}
{\small
\begin{equation}\tag*{[2]}\begin{aligned}
=\biggl(1&+\frac{1.2.3}{2.4.4}.\frac19
+\frac{1.2.3.5.6.7}{2.4.4.6.8.8}.\frac1{81}\\
&+\frac{1.2.3.5.6.7.9.10.11}{2.4.4.6.8.8.10.12.12}.\frac1{729}\ldots\biggr)\surd\frac23
\end{aligned}\end{equation}
\begin{equation}\tag*{[3]}\begin{aligned}
=\biggl(1&+\frac14.\frac34.\frac19+\frac14.\frac34.\frac58.\frac78.\frac1{81}\\
&+\frac{1.3.5.7.9.11}{4.4.8.8.12.12}.\frac1{729}\ldots\biggr)\surd\frac23.
\end{aligned}\end{equation}}
\noindent [S. 9]
{\small
\begin{equation}\tag*{[4]}\begin{aligned}
\frac{\varpi}{\pi}-\frac2{\varpi}
=\biggl(&\frac12.\frac13+\frac12.\frac34.\frac34.\frac56.\frac1{27}\\
&+\frac12.\frac34.\frac34.\frac56.\frac56.\frac78.\frac9{10}.\frac1{243}+\text{etc.}\biggr)\surd\frac16
\end{aligned}\end{equation}
\begin{equation}\tag*{[5]}\begin{aligned}
\frac{\varpi}{\pi}-\frac2{\varpi}
=\biggl(&\frac14.\frac13+\frac14.\frac34.\frac58.\frac1{27}
+\frac14.\frac34.\frac58.\frac78.\frac9{12}.\frac1{243}\\
&+\frac14.\frac34.\frac58.\frac78.\frac9{12}.\frac{11}{12}.\frac{13}{16}.\frac1{2187}\ .\,.\biggr)\sqrt{\frac23}.
\end{aligned}\end{equation}}
\ClosingRule
\clearpage
\SourceLeaf{192}\ArithmeticHead{185}{R}{\scriptsize EVOLUTIO MEDIORUM ARITHMETICO-GEOMETRICORUM.}
\NumberedItem{2}
\noindent [S. 9]
\begin{equation}\tag*{[6]}\frac1{\surd(1-cz)}=A+A'c+A''c2+A'''c3+\text{etc.}\end{equation}
{\small
\[\begin{aligned}
A&=1+\frac{1.3}{4.4}zz+\frac{1.3.5.7}{4.4.8.8}z^4+\frac{1.3.5.7.9.11}{4.4.8.8.12.12}z^6+\text{etc.}\\
A'&=2z\left(\frac14+\frac{1.3.5}{4.4.8}zz+\frac{1.3.5.7.9}{4.4.8.8.12}z^4+\frac{1.3.5.7.9.11.13}{4.4.8.8.12.12.16}z^6+\text{etc.}\right)\\
A''&=2z^2\left(\frac{1.3}{4.8}+\frac{1.3.5.7}{4.4.8.12}zz+\frac{1.3.5.7.9.11}{4.4.8.8.12.16}z^4+\text{etc.}\right)\\
A'''&=2z^3\left(\frac{1.3.5}{4.8.12}+\frac{1.3.5.7.9}{4.4.8.12.16}zz+\frac{1.3.5.7.9.11.13}{4.4.8.8.12.16\ 20}z^4+\text{etc.}\right)\\
&\text{etc.}
\end{aligned}\]}
\[\begin{aligned}
2zA-4A'+3zA&=0\\
3zA'-8A''+5zA'''&=0\\
5zA''-12A'''+7zA^{\mathrm{IV}}&=0\\
\text{etc.}
\end{aligned}\]
\[\frac{A'}A=\cfrac{2z}{4-\cfrac{9zz}{8-\cfrac{25zz}{12-\cfrac{49zz}{16-\text{etc.}}}}}\]
\noindent Terminus constans duarum expressionum
\[\begin{gathered}
(4+4z+zz\cos\varphi^2)^{-\frac12}\\
(4+(8z+4zz)\cos\varphi^2)^{-\frac12}
\end{gathered}\]
\noindent idem est et quidem
\[\frac1{2\ \text{Term. med. Ar. G. inter 1 et }1+z}.\]
\par\vfill\noindent X1.\hfill24
\clearpage
\SourceLeaf{193}\ArithmeticHead{186}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{3}
\noindent [S. 10]
\par\indent Medium arithmetico-geometricum inter \(1\) et \(x\) per huius modi formulam exhiberi potest, apprime utilem quoties \(x\) est numerus satis magnus
\begin{equation}\tag*{[7]}Mx=\frac{C(x-\alpha x^{-1}-\beta x^{-3}-\gamma x^{-5}-\text{etc.})}
{\log.(4x-ax^{-1}-bx^{-3}-cx^{-5}-\text{etc.})}.\end{equation}
\noindent Hic factor constans
\[C=\frac12\pi=1{,}57079632\ldots;\]
\[\alpha=\frac14;\ \beta=\frac5{64};\ \gamma=\frac{11}{256};\
\delta=\frac{469}{36384};\ \varepsilon=\frac{1379}{2^{16}}\ldots;\]
\[a=1;\ b=\frac9{32};\ c=\frac{19}{128};\ d=\frac{4769}{49152};\]
{\small\begin{equation}\tag*{[8]}\text{Denominator}=\log.4x-\frac14x^{-2}-\frac{13}{128}x^{-4}-\frac{23}{384}x^{-6}-\frac{2701}{2^{16}}x^{-8}\end{equation}}
\ClosingRule
\begin{equation}\tag*{[9]}\begin{gathered}
\text{Obs[ervatio]: Numerator, omisso factore }C,\text{ pro }x=2,\text{ fit}\\
=M3=1{,}863617.
\end{gathered}\end{equation}
\par\indent Posito denominatore \(=\log.z\) erit
{\small\begin{equation}\tag*{[10]}\left\{\begin{aligned}
x={}&\frac14z+z^{-1}+\frac12z^{-3}-2z^{-5}-\frac14z^{-7}-3z^{-9}-\frac12z^{-11}+6z^{-13}\\
&+\frac34z^{-15}-22z^{-17}-3\frac12z^{-19}+64z^{-21}\\
={}&\frac1{\frac4z-\frac{16}{z^3}+\frac{56}{z^5}-\frac{160}{z^7}}.
\end{aligned}\right.\end{equation}}
\par\indent Posito numeratore \(=Cy\) erit
\begin{equation}\tag*{[11]}x=y+\frac14y^{-1}+\frac1{64}y^{-3}-\frac1{256}y^{-5}-\frac{23}{16384}y^{-7}\end{equation}
\noindent Denominator fit pro \(x=1+t\)
\clearpage
\SourceLeaf{194}\ArithmeticHead{187}{R}{\scriptsize EVOLUTIO MEDIORUM ARITHMETICO-GEOMETRICORUM.}
\begin{equation}\tag*{[12]}=-\frac{A}{\log.\frac18t-\frac1{16}tt+\frac5{128}t^3-\frac7{256}t^4+\frac{337}{16384}t^5},\end{equation}
\[A\text{ proxime}=4{,}9348=\frac12\pi\pi.\]
\NumberedItem{4}
\noindent [S. 11]
\begin{equation}\tag*{[13]}\text{Posito numeratore}=\frac CQ\end{equation}
\noindent erit
\begin{equation}\tag*{[14]}Q=\frac1x+\left(\frac12\right)^2x^{-3}
+\left(\frac{1.3}{2.4}\right)^2x^{-5}
+\left(\frac{1.3.5}{2.4.6}\right)^2x^{-7}+\text{etc.}\end{equation}
\begin{equation}\tag*{[15]}Q=\text{Pars ipsius }(xx-\cos\varphi^2)^{-\frac12},\text{ quae a }\varphi\text{ est libera}\end{equation}
\begin{equation}\tag*{[16]}\begin{gathered}
=\frac1{\frac12\pi}\times\text{valor integralis}\\
\int\surd\frac{1-rr}{xx-rr}dr\qquad\int\frac{dr}{\surd(1-rr)(xx-rr)}\\
\text{ab }r=0\text{ usque ad }r=1\\
\text{spectando }x\text{ tamquam constans}
\end{gathered}\end{equation}
\begin{equation}\tag*{[17]}\text{Ponendo }\frac12\frac{\surd x-1}{\surd x+1}=q\end{equation}
\noindent erit numerator
\begin{equation}\tag*{[18]}=-A:\log.(q+2q^5+15q^9+150q^{13}\end{equation}
\begin{equation}\tag*{[19]}=-A:\log.\varphi q.\end{equation}
\noindent Coefficientes seriei deducuntur ex aequatione
\[\left(\varphi\surd\frac{q}{1+4qq}\right)^2=\varphi q\]
{\small\[\left(\text{Forsan }\varphi q=q+\frac{1.2}{1.1}q^5+\frac{1.2.5.6}{1.1.2.2}q^9+\frac{1.2.5.6.9.10}{1.1.2.2.3.3}q^{13}\right)\]}
\begin{equation}\tag*{[20]}M\surd(1-kk)=\frac{k\text{ Numerator pro }\frac1k}{C}\quad\text{demonstr. GALEN}\end{equation}
\par\vfill\hfill24*
\clearpage
\SourceLeaf{195}\ArithmeticHead{188}{L}{ANALYSIS.\quad NACHLASS.}
\begin{equation}\tag*{[21]}\text{Obser[vatio:]}\qquad\frac{M\sin75^0}{M\sin15^0}=\surd3\end{equation}
{\small\begin{equation}\tag*{[22]}\left\{\begin{array}{rrrrl}
1&-4&+32&-176&\\
&&-12&+192&1-4zz+20z^4-64z^6\ldots=\text{Periph. Ellips.}\\
&&&-80&
\end{array}\right.\end{equation}}
\NumberedItem{5}
\noindent [S. 12]
\begin{equation}\tag*{[24]}\left\{\begin{gathered}
\text{Posito termino constante expressionis}\\
(1+\mu\cos\varphi^2)^{-\frac12}\\
=A,\text{ erit}\\
M\surd(1+\mu)=\frac1A
\end{gathered}\right.\end{equation}
\begin{equation}\tag*{[24]}\left\{\begin{gathered}
\text{Terminus constans expressionis }\left(hh-2\cos\varphi+\frac1{hh}\right)^{-\frac12}\\
\text{est}=\frac1{\text{Terminus medius inter }h-\frac1h\text{ et }h+\frac1h}
\end{gathered}\right.\end{equation}
\begin{equation}\tag*{[25]}\begin{gathered}
\text{Si }(\mu\mu-\cos\varphi^2)^{-\frac12}\text{ in seriem}\\
A+2B\cos2\varphi+\text{etc.}\\
\text{evolvi concipitur atque ponitur}\\
A=F\mu,\ B=G\mu
\end{gathered}\end{equation}
\noindent erit
\begin{equation}\tag*{[26]}\left\{\begin{aligned}
F\frac12\left(\mu+\frac1\mu\right)&=2\mu F\mu\mu\\
G\frac12\left(\mu+\frac1\mu\right)&=\frac1\mu G\mu\mu+\frac1\mu F\mu\mu
\end{aligned}\right.\end{equation}
\par\indent Ponendo
\begin{equation}\tag*{[27]}\frac{Gx}{Fx}=Hx\qquad x,\ x',\ x''\text{ etc.}\end{equation}
\noindent erit
\begin{equation}\tag*{[28]}\begin{aligned}
Hx&=\frac1{2x'}+\frac1{4x'x''}+\frac1{8x'x''x'''}\text{ etc.}\\
&=\frac18x^{-2}+\frac1{16}x^{-4}+\frac{41}{8024}x^{-6}\text{ etc.}
\end{aligned}\end{equation}
\[Hxx=2xxH\frac12\left(x+\frac1x\right)-1\]
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{196}\ArithmeticHead{189}{R}{\scriptsize EVOLUTIO MEDIORUM ARITHMETICO-GEOMETRICORUM.}
{\small\begin{equation}\tag*{[29]}\left\{\begin{aligned}
&\frac{\partial\log.\left(\frac14s+\frac1{16}s^3+\left[\frac{17}{512}s^5+.\,.\right]\right)}{\partial s}\\
&\quad=\frac{1+\frac34[s^2]+\frac{85}{128}[s^4]+\frac{315}{512}[s^6]\ldots}
{s+\frac14[s^3]+\frac{17}{128}[s^5]+\frac{45}{512}[s^7]\ldots}\\
&\quad=\left[\frac1s\right]\left(1+\frac12[s^2]+\frac{13}{32}[s^4]+\frac{23}{64}[s^6]\ldots\right)
\end{aligned}\right.\end{equation}}
\NumberedItem{6}
\noindent [S. 13]
\[\begin{aligned}
x&=x\\
x'&=(x+\surd(xx-1))^2
\end{aligned}\]
{\small\[\begin{array}{rr|rr|rr}
\varphi&M\sin\varphi&\varphi&M\sin\varphi&\varphi&[M\sin\varphi]\\
0&0&&&&\\
5&0{,}4099431&35&0{,}7719980&65&0{,}9525779\\
10&0{,}5009995&40&0{,}8115373&70&0{,}9696118\\
15&0{,}5674713&45&0{,}8472130.8&75&0{,}9828890\\
20&0{,}6271771&50&0{,}8791266&80&0{,}9923894\\
25&0{,}6803557&55&0{,}9073216&85&0{,}9980965\\
30&0{,}7283955&60&0{,}93180839162&90&1{,}0000000
\end{array}\]}
\ClosingRule
\begin{equation}\tag*{[30]}\left\{\begin{aligned}
Me^x&=1+\frac12x+\frac3{16}xx+\frac5{96}x^3+\frac{11}{1024}x^4+\ldots\\
e^{-\frac12x}Me^x&=1+\frac1{16}xx+\frac1{3072}x^4+\frac{23}{737280}x^6+\ldots\\
&=M\frac12\left(e^{\frac12x}+e^{-\frac12x}\right)
\end{aligned}\right.\end{equation}
\begin{equation}\tag*{[31]}\text{Si statuitur }M\sin\varphi=A-\alpha\cos2\varphi-\beta\cos4\varphi-\text{etc.}\end{equation}
\clearpage
\SourceLeaf{197}\ArithmeticHead{190}{L}{ANALYSIS.\quad NACHLASS.}
\[\begin{array}{r|r}
\text{pro }\varphi=&\text{Erit }A-\gamma\cos2\varphi-\zeta\cos4\varphi\\
0^0&0{,}6212056\\
15&0{,}7566142\\
30&0{,}7832460\\
45&0{,}7991911\\
60&0{,}8103679\\
75&0{,}8168167\\
90&0{,}8189303
\end{array}\]
\[\frac1{M\sin60^0}=1{,}0731820072.\]
\ClosingRule
\NumberedItem{7}
\noindent [S. 13]
\begin{equation}\tag*{[32]}\frac14s+\frac1{16}s^3+\frac{17}{512}s^5+\ldots=z\end{equation}
\begin{equation}\tag*{[33]}\text{1)}\quad Ps=1+4zz+4z^4\quad *\quad+4z^8\end{equation}
\begin{equation}\tag*{[34]}=(2z+2z^9+2z^{25}+\ldots)^2+(1+2z^4+2z^{16}+\ldots)^2\end{equation}
\begin{equation}\tag*{[35]}\text{2)}\quad sPs=2(2z+2z^9+\ldots)\times(1+2z^4+2z^{16}+\ldots)\end{equation}
\begin{equation}\tag*{[36]}Px=1+\frac14xx+\frac{1.9}{4.16}x^4+\text{etc.}\end{equation}
\begin{equation}\tag*{[37]}Mc=\frac1{Ps}\end{equation}
{\small\begin{equation}\tag*{[38]}Ms=\frac{\pi}{-2Ps\times\log.\left(\frac14s+\frac1{16}s^3+\frac{17}{512}s^5+\frac{45}{2048}s^7+\frac{18893}{196608}s^9\right)}\end{equation}}
\begin{equation}\tag*{[39]}\begin{aligned}
\frac{Pc}{Ps}&=-\frac2\pi\log.\left(\frac14s+\frac1{16}s^3+\text{etc.}\right)\\
&=-\frac2\pi\log.\left(\frac14t-\frac1{16}t^3+\frac{17}{512}t^5-\frac{45}{2048}t^7+\text{etc.}\right).
\end{aligned}\end{equation}
\clearpage
\SourceLeaf{198}\ArithmeticHead{191}{R}{\scriptsize EVOLUTIO MEDIORUM ARITHMETICO-GEOMETRICORUM.}
\NumberedItem{8}
\noindent [S. 14]
\begin{equation}\tag*{[40]}\text{Ponendo }P\cos\varphi=N+a\cos2\varphi+b\cos4\varphi+\text{etc.}\end{equation}
\noindent erit
\[\begin{aligned}
N&=1{,}393203\\
a&=0{,}581803\\
b&=0{,}309601\\
c&=0{,}209449\\
d&=0{,}157960\\
e&=0{,}126704
\end{aligned}\]
\[\begin{aligned}
-\frac1\pi\log.(1-\cos2\varphi)&=+0{,}220635\\
&\phantom{=}+0{,}636620\cos2\varphi\\
&\phantom{=}+0{,}318310\cos4\varphi\\
&\phantom{=}+0{,}212207\cos6\varphi\\
&\phantom{=}+0{,}159155\cos8\varphi\\
&\phantom{=}+0{,}127324\cos10\varphi
\end{aligned}\]
\[\begin{aligned}
a&=\frac12\left(\frac{5.5}{4.6}.\frac{9.9}{8.10}.\frac{13.13}{12.14}\text{ etc. in inf.}\right)^2\\
b&=\frac29N\\
N&=\left(\frac{3.3.7.7.11.11.15}{2.4.6.8.10.12.14}\text{ etc. in inf.}\right)^2
=2\frac{\varpi\varpi}{\pi\pi}
\end{aligned}\]
\[2aN=\frac{16}{\pi\pi}\qquad a=\frac4{\varpi\varpi}\]
\[\frac{\varpi}{\surd8}=\frac{4.6.8.10.12.14}{5.5.9.9.13.13}\text{ etc.}\]
\[\frac{\varpi}2=\frac32.\frac45.\frac76.\frac89.\frac{11}{10}.\frac{12}{13}\ldots\]
\NumberedItem{9}
{\small\begin{equation}\tag*{[41]}\begin{aligned}
&1+\left(\frac12\right)^3x^2+\left(\frac12.\frac34\right)^3x^4
+\left(\frac12.\frac34.\frac56\right)^3x^6+\text{etc.}\\
&=\left(1+\left(\frac14\right)^2x^2+\left(\frac14.\frac58\right)^2x^4
+\left(\frac14.\frac58.\frac9{12}\right)^2x^6+\text{etc.}\right)^2.
\end{aligned}\end{equation}}
\clearpage
\SourceLeaf{199}\ArithmeticHead{192}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\textit{Demonstratio.}\end{center}
\par\indent Ponatur
\[1+\left(\frac14\right)^2x^4+\left(\frac14.\frac58\right)^2x^8+\text{etc.}=t\]
\noindent eritque, posito
\[x(x^4-1)\frac{d^2t}{dx^2}+(3x^4-1)\frac{dt}{dx}+x^3t=R,\]
\[R=0.\]
\noindent Hinc etiam
\[0=x\frac{dR}{dx}+R;\]
\noindent nec non
\[0=2xt\frac{dR}{dx}+2\left(t+3x\frac{dt}{dx}\right)R,\]
\noindent unde fit (evolutione facta)
{\small\[\begin{aligned}
0={}&xx(x^4-1)\left(2t\frac{d^3t}{dx^3}+6\frac{dt}{dx}.\frac{d^2t}{dx^2}\right)\\
&+3x(3x^4-1)\left(2t\frac{d^2t}{dx^2}+2\frac{dt}{dx}.\frac{dt}{dx}\right)\\
&+(19x^4-1)2t\frac{dt}{dx}+8x^3tt
\end{aligned}\]}
\noindent sive ponendo \(tt=u\)
{\small\[0=xx(x^4-1)\frac{d^3u}{dx^3}+3x(3x^4-1)\frac{d^2u}{dx^2}
+(19x^4-1)\frac{du}{dx}+8x^3u,\]}
\noindent cui aequationi invenitur respondere
\[u=1+\left(\frac12\right)^3x^4+\left(\frac{1.3}{2.4}\right)^3x^8+\text{etc.}\]
\noindent [S. 15]
\par\indent Iam quum
\[t=\frac{\surd8}{\pi}\int\frac{dz}{{}^{4}\!\surd(1-z^4)(1-x^4z^4)}\]
\noindent a \(z=0\) usque ad \(z=1\), fit, pro \(x=1\),
\[t=\frac{\surd8}{\pi}.\frac{\varpi}2=\frac{\varpi}{\pi}\surd2\]
\noindent adeoque
\[1+\left(\frac12\right)^2+\left(\frac{1.3}{2.4}\right)^3+\left(\frac{1.3.5}{2.4.6}\right)^3+\ldots
=2\frac{\varpi\varpi}{\pi\pi}.\]
\clearpage
\SourceLeaf{200}\ArithmeticHead{193}{R}{\scriptsize EVOLUTIO MEDIORUM ARITHMETICO-GEOMETRICORUM.}
\begin{center}\textit{Idem alio modo.}\end{center}
\par\indent Valor seriei
\[1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+\left(\frac{1.3.5}{2.4.6}\right)^3+\text{etc.}\]
\noindent fit
\[=\frac4{\pi\pi}\int\int\frac{d\varphi\,d\psi}{\surd(1-\cos\varphi^2\cos\psi^2)}\]
\noindent a \(\varphi=0\) usque ad \(\varphi=90^0\) et a \(\psi=0\) usque ad \(\psi=90^0\).
\par\indent Faciendo itaque
\[\cos\varphi\cos\psi=\cos v,\]
\noindent idem valor fit
\[=\frac4{\pi\pi}\int\int\frac{d\varphi\,dv}{\surd(\cos\varphi^2-\cos v^2)}\]
\noindent et quidem ab \(v=0\) usque ad \(v=90^0\) et a \(\varphi=0\) usque ad \(\varphi=v\). Denique statuendo
\[\varphi+v=f,\ v-\varphi=g\]
\noindent erit expressio nostra
\[=\frac2{\pi\pi}\int\int\frac{df\,dg}{\surd\sin f.\sin g}\]
\noindent a \(g=0\) usque ad \(g=90^0\) et ab \(f=g\) usque ad \(f=180^0-g\).
Sed haud difficulter probatur integrale eundem valorem nancisci, si sumatur ab \(f=0\) usque ad \(f=90^0\) et a \(g=0\) usque ad \(g=90^0\), unde ipsius valor deducitur
\[=2\frac{\varpi\varpi}{\pi\pi},\]
\noindent uti supra.
\begin{flushright}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.65pt]
\draw (38,41)--(167,160)--(167,283)--(38,283)--cycle;
\draw (38,283)--(167,160);
\draw (38,51)--(49,51);
\draw (38,62)--(61,62);
\draw (38,71)--(71,71);
\draw (38,79)--(79,79);
\draw (38,89)--(90,89);
\draw (38,99)--(101,99);
\draw (38,106)--(109,106);
\draw (38,115)--(118,115);
\draw (38,124)--(128,124);
\draw (38,132)--(137,132);
\draw (38,142)--(148,142);
\draw (38,150)--(157,150);
\draw (38,159)--(166,159);
\draw (38,167)--(160,167);
\draw (38,177)--(149,177);
\draw (38,185)--(141,185);
\draw (38,195)--(130,195);
\draw (38,203)--(122,203);
\draw (38,214)--(110,214);
\draw (38,222)--(102,222);
\draw (38,232)--(91,232);
\draw (38,242)--(81,242);
\draw (38,251)--(72,251);
\draw (38,259)--(63,259);
\draw (38,268)--(54,268);
\draw (38,276)--(45,276);
\node[anchor=east,font=\small] at (37,40) {180};
\node[anchor=east,font=\small] at (36,167) {90};
\node[anchor=east,font=\small] at (36,219) {\(f\)};
\node[anchor=north,font=\small] at (103,284) {\(g\)};
\node[anchor=north west,font=\small] at (165,284) {90};
\end{tikzpicture}
\end{flushright}
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{201}\NoSourceHead
\SourceGroup{V}
\HistoricTitle{[THEORIA SINUS LEMNISCATICI\\UNIVERSALISSIME ACCEPTI.]}
\HistoricCitation{[Aus der Scheda Ac, Varia Novbr. 1799, S.\ 26ff.}
\NumberedItem{1}
\noindent [S.\ 26]
\begin{center}\textit{Problema.}\end{center}
\par\indent Ponendo
\[\frac{du}{\surd(1+\mu.\cos u)}=d\varphi,\]
\noindent ita ut sit
\[\varphi=u+A'\sin u+A''\sin2u+A'''\sin3u\text{ etc.,}\]
\noindent invenire \(u\) per seriem talem
\[u=\varphi+a'\sin\varphi+a''\sin2\varphi+a'''\sin3\varphi\text{ etc.}\]
\ClosingRule
\begin{equation*}\tag*{[1]}
\frac{\pi}{M\surd(1+\mu\mu)}=\varpi,\qquad
\frac{\pi}{\mu M\surd\left(1+\frac1{\mu\mu}\right)}=\varpi'
\end{equation*}
\begin{equation*}\tag*{[2]}
Sn\varpi=\frac{\pi}{\mu\varpi}\left(
\frac{4\sin n\pi}{e^{\frac12\frac{\varpi'}\varpi\pi}+e^{-\frac12\frac{\varpi'}\varpi\pi}}
-\frac{4\sin3n\pi}{e^{\frac32\frac{\varpi'}\varpi\pi}+e^{-\frac32\frac{\varpi'}\varpi\pi}}+\text{etc.}\right).
\end{equation*}
\NumberedItem{2}
\noindent [S.\ 26]
\begin{equation*}\tag*{[3]}
S\varphi=\frac{T\varphi}{W\varphi},\qquad T90^0=\surd\cos v,\qquad(\operatorname{tg}v=\mu)
\end{equation*}
\clearpage
\SourceLeaf{202}\ArithmeticHead{195}{R}{}
\fancyhead[C]{\scriptsize THEORIA SINUS LEMNISCATICI UNIVERSALISSIME ACCEPTI.}
\begin{equation*}\tag*{[4]}
W\varphi=\surd\frac\pi\varpi\,{}^4\!\surd\frac1{1+\mu\mu}
\left\{1+\frac{2\cos2n\pi}{e^{\frac{\varpi'}\varpi\pi}}+\frac{2\cos4n\pi}{e^{4\frac{\varpi'}\varpi\pi}}+\text{etc.}\right\},
\end{equation*}
\begin{equation*}\tag*{[5]}
\left[{}^4\!\surd\frac1{1+\mu^2}\surd\frac\pi\varpi\right]=\surd M\cos v
\end{equation*}
\begin{equation*}\tag*{[6]}
T\varphi=\surd\frac\pi\varpi\,{}^4\!\surd\frac1{\mu\mu(1+\mu\mu)}
\left\{\frac{2\sin n\pi}{e^{\frac14\frac{\varpi'}\varpi\pi}}-\frac{2\sin3n\pi}{e^{\frac94\frac{\varpi'}\varpi\pi}}+\text{etc.}\right\}
\end{equation*}
\noindent Terminus Constans \((Sn\varpi)^2\)
\begin{equation*}\tag*{[7]}
=\frac{8\pi\pi}{\mu\mu\varpi\varpi}
\left\{\frac{e^{-\frac{\varpi'}\varpi\pi}+4e^{-4\frac{\varpi'}\varpi\pi}+9e^{-9\frac{\varpi'}\varpi\pi}+\ldots}
{1+2e^{-\frac{\varpi'}\varpi\pi}+2e^{-4\frac{\varpi'}\varpi\pi}+\ldots}\right\}.
\end{equation*}
\ClosingRule
\noindent [S.\ 29]
{\small
\begin{equation*}\tag*{[8]}
\frac1{\operatorname{sin\,lemn}\varphi}=\frac\pi\varpi\left(\frac1{\sin\varphi}
-\frac4{e^\pi+1}\sin\varphi-\frac4{e^{3\pi}+1}\sin3\varphi-\frac4{e^{5\pi}+1}\sin5\varphi-\text{etc.}\right)
\end{equation*}}
\begin{equation*}\tag*{[9]}
\begin{aligned}
\frac1{P\varphi}=\frac\pi\varpi\Bigl(&\frac1{\sin\varphi}-4(e^{-2\pi}-e^{-6\pi}+e^{-12\pi}-\text{etc.})\sin\varphi\\
&-4(e^{-4\pi}-e^{-10\pi}+e^{-18\pi}-\text{etc.})\sin3\varphi\\
&-4(e^{-6\pi}-e^{-14\pi}+e^{-24\pi}-\text{etc.})\sin5\varphi\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\Bigr)
\end{aligned}
\end{equation*}
\ClosingRule
\NumberedItem{3}
\noindent S.\ 31]
\begin{equation*}\tag*{[10]}
\begin{aligned}
(T\varphi)^2={}&A(1+2e^{-2\frac{\varpi'}\varpi\pi}\cos4\varphi+2e^{-8\frac{\varpi'}\varpi\pi}\cos8\varphi+\text{etc.})\\
&-2B(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+e^{-\frac92\frac{\varpi'}\varpi\pi}\cos6\varphi+\text{etc.}),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[11]}
A=\frac{\cos v\surd M\cos v}{2\cos\frac12v},\quad B=\frac{\cos v\surd M\cos v}{2\sin\frac12v},
\end{equation*}
{\small
\begin{equation*}\tag*{[12]}
(W\varphi)^2=C(1+2e^{-2\frac{\varpi'}\varpi\pi}\cos4\varphi+\text{etc.})
+2D(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+\text{etc.})
\end{equation*}}
\par\hfill25\textsuperscript{*}
\clearpage
\SourceLeaf{203}\ArithmeticHead{196}{L}{ANALYSIS.\quad NACHLASS.}
\begin{equation*}\tag*{[13]}
\left\{\begin{aligned}
C&=\frac{(1+\cos v)\surd M\cos v}{2\cos\frac12v}=\cos\tfrac12v\surd M\cos v,\\
D&=\frac{(1-\cos v)\surd M\cos v}{2\sin\frac12v}=\sin\tfrac12v\surd M\cos v,
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[14]}
\begin{aligned}
&(1-\cos v)(T\varphi)^2+\cos v(W\varphi)^2\\
&\qquad=\frac{\cos v}{\cos\frac12v}\surd M\cos v
\left(1+2e^{-\frac{2\varpi'}\varpi\pi}[\cos4\varphi]+\ldots\right),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[15]}
\begin{aligned}
&-(1+\cos v)(T\varphi)^2+\cos v(W\varphi)^2\\
&\qquad=\frac{2\cos v}{\sin\frac12v}\surd M\cos v
\left(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+\ldots\right),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[16]}
\left\{\begin{aligned}
\bigl(T([\tfrac12]\varpi-\varphi)\bigr)^2&=\cos v\bigl((W\varphi)^2-(T\varphi)^2\bigr).\\
\bigl(W([\tfrac12]\varpi-\varphi)\bigr)^2&=\frac{\sin v^2(T\varphi)^2+\cos v^2(W\varphi)^2}{\cos v},
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[17]}
\begin{aligned}
&T\varphi W([\tfrac12\varpi-]\varphi)\\
&=\left[\frac{\sqrt{2\cos v.M\cos v}}{{}^4\!\surd\sin v}\right]
\Bigl\{2e^{-\frac18\frac{\varpi'}\varpi\pi}\sin\varphi
-2e^{-\frac98\frac{\varpi'}\varpi\pi}\sin3\varphi\\
&\hspace{13em}+2e^{-\frac{25}8\frac{\varpi'}\varpi\pi}\sin\varphi-\text{etc.}\Bigr\}.
\end{aligned}
\end{equation*}
\ClosingRule
\noindent [S.\ 32]
{\small
\[\begin{aligned}
(S\varphi)^2=P+2Q\Biggl\{&\frac{\cos2\varphi}{e^{\frac{\pi\varpi'}\varpi}-e^{-\frac{\pi\varpi'}\varpi}}
-\frac{2\cos4\varphi}{e^{2\frac{\varpi'\pi}\varpi}-e^{-2\frac{\varpi'\pi}\varpi}}\\
&+\frac{3\cos6\varphi}{[e^{3\frac{\varpi'\pi}\varpi}-e^{-3\frac{\varpi'\pi}\varpi}]}-\ldots\Biggr\}.
\end{aligned}\]}
\NumberedItem{4}
\noindent [S.\ 33]
\par\indent Aequationis
\[\frac{dx}{\surd(1+\mu\mu xx)(1-xx)}+\frac{dy}{\surd(1+\mu\mu yy)(1-yy)}=0\]
\noindent integrale completum est
\[\frac{y\surd(1+\mu\mu xx)(1-xx)+x\surd(1+\mu\mu yy)(1-yy)}{1+\mu\mu xxyy}=\text{Const.}\]
\clearpage
\SourceLeaf{204}\ArithmeticHead{197}{R}{}
\fancyhead[C]{\scriptsize THEORIA SINUS LEMNISCATICI UNIVERSALISSIME ACCEPTI.}
\noindent Statuendo itaque
\[\int\frac{dx}{\surd(1+\mu\mu xx)(1-xx)}=u\]
\noindent atque
\[\begin{aligned}
x&=Fu\\1&=F\tfrac12\mathrm{II}\\y&=Fw\\
x'&=F(\tfrac12\mathrm{II}-u)\\y'&=F(\tfrac12\mathrm{II}-w)
\end{aligned}\]
\noindent fit
\begin{equation*}\tag*{1)}
\frac{y\sqrt{1+\mu\mu xx.1-xx}+x\sqrt{1+\mu\mu yy.1-yy}}{1+\mu\mu xxyy}=F\overline{u+w}.
\end{equation*}
\noindent Quare faciendo \(y=1\) fit
\[\surd\frac{1-xx}{1+\mu\mu xx}=F(\tfrac12\mathrm{II}+u)=F(\tfrac12\mathrm{II}-u)=Gu=x'\]
\noindent atque
\[1=xx+x'x'+\mu\mu xx x'x'\quad.\quad.\quad.\quad\mathrm I\]
\[\frac{yx'+xy'+\mu\mu xx'(xy+x'y')}{1+\mu\mu xxyy}=F\overline{u+w}.\]
\NumberedItem{5}
\noindent [S.\ 34]
\par\indent Sit
\begin{equation*}\tag*{[18]}
\frac1{e^{\frac\pi2.\frac{M\cos\varphi}{M\sin\varphi}}}=z
\end{equation*}
\begin{align*}
1+2z^4+2z^{16}+2z^{36}+\ldots&=p\tag*{[19]}\\
2z+2z^9+2z^{25}+\ldots&=q\tag*{[20]}
\end{align*}
\noindent eritque
\begin{equation*}\tag*{[21]}
\left\{\begin{aligned}
\frac1{M\cos\varphi}&=pp+qq\\
\frac{\sin\varphi}{M\cos\varphi}&=2pq\\
\frac{\cos\varphi}{M\cos\varphi}&=pp-qq
\end{aligned}\right.
\end{equation*}
\clearpage
\SourceLeaf{205}\ArithmeticHead{198}{L}{ANALYSIS.\quad NACHLASS.}
\[\mu=\operatorname{tg}\varphi\]
\begin{equation*}\tag*{[22]}
\left\{\begin{aligned}
\varpi&=\frac{\pi\cos\varphi}{M\cos\varphi},\\
\varpi'&=\frac{\pi\cos\varphi}{M\sin\varphi},
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[23]}
\frac\pi2.\frac{M\dfrac{pp-qq}{pp+qq}}{M\dfrac{2pq}{pp+qq}}=\log.\frac1z
\end{equation*}
\begin{equation*}\tag*{[24]}
\frac{\cos\frac12\varphi}{\surd M\cos\varphi}=p,\quad
\frac{\sin\frac12\varphi}{\surd M\cos\varphi}=q.
\end{equation*}
\par\indent Si \(\psi\) ita accipitur, ut sit
\[\sin\psi=\operatorname{tg}\tfrac12\varphi^2,\]
\noindent erit
\begin{equation*}\tag*{[25]}
\frac1{e^{\frac\pi2.\frac{M\cos\psi}{M\sin\psi}}}=z^2
\end{equation*}
\begin{equation*}\tag*{[26]}
\left\{\begin{aligned}
p'&=\tfrac12\surd(pp+qq)+\tfrac12\surd(pp-qq)\\
q'&=\tfrac12\surd(pp+qq)-\tfrac12\surd(pp-qq)\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.
\end{aligned}\right.
\end{equation*}
\ClosingRule
\NumberedItem{6}
\noindent [S.\ 35]
\[\frac1{\surd(1-\mu\mu\sin\varphi^2)}=A-2A'\cos2\varphi+2A''\cos4\varphi-\text{etc.}\]
\[A=1+\frac12.\frac12\mu\mu+\frac{1.1.3.3}{2.2.4.4}\mu^4+\frac{1.1.3.3.5.5}{2.2.4.4.6.6}\mu^6+\text{etc.}\]
\[A'=\frac18\mu^2+\frac3{32}\mu^4+\frac{75}{1024}\mu^6\ldots\]
\[\frac{\partial A'\mu\mu}{\partial\mu}=\frac12\mu^3+\frac{1.1.3.3}{2.2.4.4}\mu^5\times4+\ldots=\mu\mu\frac{\partial A}{\partial\mu}.\]
\ClosingRule
\clearpage\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{206}\ArithmeticHead{199}{R}{}
\fancyhead[C]{\scriptsize THEORIA SINUS LEMNISCATICI UNIVERSALISSIME ACCEPTI.}
\NumberedItem{7}
\noindent [S.\ 37]
\[\operatorname{sl}n\varpi=\operatorname{t[ang]}u\pi\]
\[\frac\pi\varpi du=\operatorname{cl}n\varpi dn\]
\[\operatorname{cl}n\varpi=\frac\pi\varpi\left(\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\operatorname{c[o]s}n\pi+\ldots\right)\]
\[\pi u=\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\sin n\pi
+\frac13.\frac4{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3n\pi+\text{etc.}\]
\par\hfill Dem[onstratum.]
\[1+2p\cos\varphi+2pp\cos2\varphi+\text{etc.}=\frac{\frac1p-p}{\frac1p+p-2\cos\varphi}\]
\[1-2p\cos\varphi+2pp\cos2\varphi-\text{etc.}=\frac{\frac1p-p}{\frac1p+p+2\cos\varphi}\]
\[p\cos\varphi+p^3\cos3\varphi+\text{etc.}=\frac{\left(\frac1p-p\right)\cos\varphi}{\left(\frac1p+p\right)^2-4\cos\varphi^2}\]
\[2p\sin\varphi+\frac23p^3\sin3\varphi+\text{etc.}=\operatorname{Arctg}\frac{2\sin\varphi}{\frac1p-p}\]
\[\frac12\pi u=\operatorname{Arctg}\frac{2\sin\varphi}{e^{\frac12\pi}-e^{-\frac12\pi}}
-\operatorname{Arctg}\frac{2\sin\varphi}{e^{\frac32\pi}-e^{-\frac32\pi}}+\text{etc.}\]
\ClosingRule
\clearpage
\SourceLeaf{207}\ArithmeticHead{200}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{8}
\noindent [S.\ 37]
\begin{center}\textbf{Problema.}\end{center}
\par\indent Summare seriem
\[\begin{aligned}
&\left(\frac1{x+\frac1x}\right)^2+\left(\frac1{x^3+\frac1{x^3}}\right)^2
+\left(\frac1{x^5+\frac1{x^5}}\right)^2\ldots\\
&\qquad=\frac{\dfrac1{xx}+\dfrac4{x^8}+\dfrac9{x^{18}}+\dfrac{16}{x^{32}}\ldots}
{1+\dfrac2{xx}+\dfrac2{x^8}+\dfrac2{x^{18}}\ldots}
\end{aligned}\]
\ClosingRule
\noindent [S.\ 38]
\[{}'S\varphi=\frac1{GS\varphi+H\frac1{S\varphi}}\qquad\sin v=\operatorname{tg}\frac12{}'v^2\]
\begin{equation*}\tag*{1)}G+H=1\end{equation*}
\begin{equation*}\tag*{2)}
\begin{aligned}
&\surd\left(\frac1{\sin{}'v\operatorname{tang}{}'v}-\frac1{\operatorname{tang}{}'v}\right)
\times\surd\left(\frac1{\sin v\operatorname{tg}v}-\frac1{\operatorname{tg}v}\right)\times\\
&\qquad\left(G+H\frac1{\dfrac1{\sin v\operatorname{tg}v}-\dfrac1{\operatorname{tg}v}}\right)=1
\end{aligned}
\end{equation*}
\[\frac{1+\cos{}'v}2=H\]
\[\frac{1-\cos{}'v}2=G.\]
\ClosingRule
\noindent [S.\ 39]
\[\begin{aligned}
\operatorname{sl}\left(\tfrac12\varpi+(\tfrac12+k)\varpi'\varepsilon\right)
&=-\operatorname{cl}(\tfrac12+k)\varpi'\varepsilon\\
&=-\frac1{c'(\frac12+k)\varpi'}=\frac1{s'k\varpi'}
\end{aligned}\]
\[\frac1{\operatorname{sl}\left(\frac12\varpi+(\frac12+k)\varpi'\varepsilon\right)+u}=s'(k\varpi'-u\varepsilon)\]
\[\frac{\partial s}{\partial\varphi}=\surd(1-xx)\surd\left(1+\frac{xx}{\mu\mu}\right)\]
\clearpage
\SourceLeaf{208}\ArithmeticHead{201}{R}{}
\fancyhead[C]{\scriptsize THEORIA SINUS LEMNISCATICI UNIVERSALISSIME ACCEPTI.}
{\small
\[\begin{array}{c|c|c}
\frac12\varpi+(\frac12+k)\varpi'\varepsilon&0&
\frac12\left(e^{(\frac12+k)\frac{\varpi'}\varpi\pi}+e^{-(\frac12+k)\frac{\varpi'}\varpi\pi}\right)\\[1.2em]
\frac12\varpi+(\frac12+k)\varpi'\varepsilon+u&\mp u\varepsilon&
.\quad.\quad.\quad.\quad.\quad.\qquad\qquad+\nu
\end{array}\]}
\ClosingRule
\[\begin{aligned}
(P\varphi)^2={}&\frac{\surd\frac\pi\varpi}{2^{\frac74}\cos\frac18\pi}
\left(1+2e^{-2\pi}\cos4\varphi+2e^{-8\pi}\cos8\varphi+\text{etc.}\right)\\
&-\frac{\surd\frac\pi\varpi}{2^{\frac74}\sin\frac18\pi}
\left(2e^{-\frac12\pi}\cos2\varphi+2e^{-\frac92\pi}\cos6\varphi
+2e^{-\frac{25}2\pi}\cos10\varphi+\text{etc.}\right)
\end{aligned}\]
\[\begin{aligned}
(Q\varphi)^2={}&2^{\frac34}\cos\frac18\pi\surd\frac\pi\varpi
\left(1+2e^{-2\pi}\cos4\varphi+\ldots\right)\\
&+2^{\frac34}\sin\frac18\pi\surd\frac\pi\varpi
\left(2e^{-\frac12\pi}\cos2\varphi+\text{etc.}\right)
\end{aligned}\]
\NumberedItem{9}
\noindent [S.\ 40]
\par\indent Series
\[1-x-x^3+x^6+x^{10}-\text{etc.}\]
\noindent produci videtur ex evolutione producti infiniti
{\small
\[(1-x)(1-x^3)(1-x^5)(1-x^7)(1-x^9)\ldots(1-x^4)(1-x^8)(1-x^{12})\ldots\]}
\par\indent Ponendo
\[(1-z)(1-zz)(1-z^3)\ldots=\Pi z\]
\noindent erit
\begin{equation*}\tag*{1)}\frac{\Pi z\Pi z^4}{\Pi z^2}=1-z-z^3+z^6+z^{10}\ldots\end{equation*}
\begin{equation*}\tag*{2)}\frac{\Pi z\Pi z}{\Pi z^2}=1-2z+2z^4-2z^9+2z^{16}-\text{etc.}\end{equation*}
\begin{equation*}\tag*{3)}\frac{(\Pi zz)^2}{\Pi z}=1+z+z^3+[z^6+z^{10}+\ldots]\end{equation*}
{\small
\[\begin{aligned}
(\Pi z)^3={}&(1-z-z^3+z^6+z^{10}\ldots)(1-2z+2z^4-2z^9+2z^{16}\ldots)\\
&\qquad(1-2z^2+2z^8-2z^{18}\ldots)\\
={}&(1+z+z^3+z^6\ldots)(1-2z+2z^4\ldots)^2
\end{aligned}\]}
\par\noindent X1.\hfill26
\clearpage
\SourceLeaf{209}\ArithmeticHead{202}{L}{ANALYSIS.\quad NACHLASS.}
\[p=\frac{(\Pi(-z^4))^2}{\Pi z^8};\quad
q=\frac{2z\Pi(-z^8)\Pi z^{32}}{\Pi z^{16}}=\frac{2z(\Pi z^{16})^2}{\Pi z^8}\]
\[\begin{array}{c|c}
\begin{aligned}
p-q&=\frac{\Pi z.\Pi z}{\Pi z^2}\\[.8em]
p+q&=\frac{\Pi(-z)\Pi(-z)}{\Pi zz}\\[.8em]
\frac{\Pi z\Pi(-z)}{\Pi zz}&=\frac{\Pi zz\Pi zz}{\Pi z^4}
\end{aligned}
&\begin{aligned}
q&=\frac{2z\Pi z^{16}\Pi z^{16}}{\Pi z^8}\\[.8em]
p&=\frac{(\Pi z^8)^5}{(\Pi z^4)^2(\Pi z^{16})^2}\\[.8em]
p-q&=\frac{\Pi z\Pi z}{\Pi zz}\\[.8em]
p+q&=\frac{(\Pi zz)^5}{(\Pi z)^2(\Pi z^4)^2}
\end{aligned}
\end{array}\]
\[\frac1{M\cos\varphi}=\frac{(\Pi z^4)^6}{(\Pi zz)^4}\quad\text{\textit{Demonstr.}}\]
\NumberedItem{10}
\noindent [S.\ 41]
\par\indent Si
\[\begin{aligned}
&(1-a^2z^2)(1-a^2z^4)(1-a^2z^6)\ldots\left(1-\frac1{a^2}z^2\right)\left(1-\frac1{a^2}z^4\right)\ldots\\
&\hspace{15em}\times\left(a-\frac1a\right)
\end{aligned}\]
\noindent producere supponitur
\[P\left(a-\frac1a\right)+Q\left(a^3-\frac1{a^3}\right)+R\left(a^5-\frac1{a^5}\right)\ldots,\]
\noindent producet
{\small
\[\begin{gathered}
(1-a^2z^4)(1-a^2z^6)\ldots\times\left(1-\frac1{aa}\right)\left(1-\frac1{a^2}zz\right)\ldots\times\left(az-\frac1{az}\right)\\
P\left(az-\frac1{az}\right)+Q\left(a^3z^3-\frac1{a^3z^3}\right)+\text{etc.}
\end{gathered}\]}
\noindent Quare
\[\begin{aligned}
&\frac{1-aazz}{1-\frac1{aa}}\left(P\left(az-\frac1{az}\right)+Q\left(a^3z^3-\frac1{a^3z^3}\right)+\text{etc.}\right)
\times\frac{a-\frac1a}{az-\frac1{az}}\\
&\qquad=P\left(a-\frac1a\right)+Q\left(a^3-\frac1{a^3}\right)\ldots
\end{aligned}\]
\noindent Hinc sequitur
\[Q=zzP,\quad R=z^4Q,\quad S=z^6R\text{ etc.}\]
\ClosingRule
\clearpage\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{[*)}
\SourceLeaf{210}\ArithmeticHead{203}{R}{}
\fancyhead[C]{\scriptsize THEORIA SINUS LEMNISCATICI UNIVERSALISSIME ACCEPTI.}
\[\frac{(\Pi z^4)^6}{(\Pi zz)^4}=\frac1{M\cos\zeta};\quad
\frac{(\Pi y^4)^6}{(\Pi yy)^4}=\frac1{M\cos\eta}\quad\text{[*)]}\]
\footnotetext{In der Handschrift steht links vom Gleichheitszeichen beidemal \(M\) statt \(\Pi\).]}
\[\boxed{\begin{gathered}
\frac{(\Pi y^2)^6(\Pi z)^4}{(\Pi z^2)^6(\Pi y)^4}=-\frac{\log z}\pi=-\frac\pi{\log y}\\[.7em]
\log y\log z=\pi\pi
\end{gathered}}\]
\NumberedItem{11}
\noindent [S.\ 42]
{\small
\[\begin{aligned}
(P\varphi)^2&=0{,}3522376226\;6118372314&&=A\\
&-0{,}3535519576\;3585935635\cos2\varphi&&=2B[e^{-\frac12\pi}]\\
&+0{,}0013155679\;2352259042\cos4\varphi&&=2Ae^{-2\pi}\\
&-0{,}0000012329\;5741446398\cos6\varphi&&=2B[e^{-\frac12\pi}]e^{-4\pi}\\
&+0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,.\;0856752170\cos8\varphi&&=2Ae^{-8\pi}\\
&-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,.\; .\,.\,.\,.\,.\,.\;1494\cos10\varphi&&=2B[e^{-\frac12\pi}]e^{-12\pi}
\end{aligned}\]}
\[\begin{aligned}
(P\varphi)^2={}&A(1+2e^{-2\pi}\cos4\varphi+2e^{-8\pi}\cos8\varphi+2e^{-18\pi}\cos12\varphi\text{ etc.})\\
&-2B(e^{-\frac12\pi}\cos2\varphi+e^{-\frac92\pi}\cos6\varphi+e^{-\frac{25}2\pi}\cos10\varphi\text{ etc.})
\end{aligned}\]
\[B=(1+\surd2)A,\quad
A=\frac{\surd\frac\pi\varpi}{\cos22\frac12{}^0\surd8[{}^4\!\surd2]}.\]
\noindent [S.\ 43]
\[0=\frac{2^{\frac14}\cos0{,}25}{\surd\frac\pi\varpi}A-\frac{2^{\frac14}\sin0{,}25}{\surd\frac\pi\varpi}B\]
\[\surd\frac12=\frac{2^{\frac14}\cos0{,}25}{\surd\frac\pi\varpi}A+\frac{2^{\frac14}\sin0{,}25}{\surd\frac\pi\varpi}B\]
\[A=2^{-\frac74}\frac{\surd\frac\pi\varpi}{\cos0{,}25},\quad
B=2^{-\frac74}\frac{\surd\frac\pi\varpi}{\sin0{,}25}.\]
\par\hfill26\textsuperscript{*}
\clearpage
\SourceLeaf{211}\ArithmeticHead{204}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{12}
\par\indent Si
\[\begin{aligned}
&(1+ax)(1+ax^3)(1+ax^5)\ldots\left(1+\frac xa\right)\left(1+\frac{x^3}a\right)\left(1+\frac{x^5}a\right)\ldots=K
\end{aligned}\]
\noindent supponitur producere
\[+\frac R{aa}+\frac Qa+P+Qa+Raa+\ldots,\]
\noindent producet
{\small
\[\begin{gathered}
(1+ax^3)(1+ax^5)\ldots\left(1+\frac1{ax}\right)\left(1+\frac xa\right)\ldots
=K\times\frac{1+\frac1{ax}}{1+ax}\;\text{[*)]}\\
\ldots+\frac R{x^4}\frac1{aa}+\frac Q{xx}\frac1a+P+Qxxa+Rx^4aa+\ldots
\end{gathered}\]}
\footnotetext{In der Handschrift stehen links vom Gleichheitszeichen statt der positiven Vorzeichen negative.]}
\noindent Quare]
\[\begin{aligned}
[K]&=\ldots\frac R{x^3}.\frac1a+\frac Qx+Pxa+Qx^3aa+\text{etc.}\\
&=\ldots Q\left[\frac1a+\right]P[+]Q[a+]R[aa+\ldots]\\
&=P\left(1+x\left(a+\frac1a\right)+x^4\left(aa+\frac1{aa}\right)+x^9\left(a^3+\frac1{a^3}\right)\ldots\right).
\end{aligned}\]
\ClosingRule
\par\indent Si ex quadrato [ipsius \(K\)] prodit
\[+\frac Qa+P+Qa\text{ etc.,}\]
\noindent erit
{\small
\[\begin{gathered}
[\ldots+]\frac P{xxaa}[+]\frac Q{xxa}[+]\frac R{xx}[+]\frac S{xx}a[+]\frac T{xx}[aa+\ldots]\\
{}[=\ldots+]\frac R{x^4aa}[+]\frac Q{xxa}[+]P[+]Qxxa[+]Rx^4[aa+\ldots]
\end{gathered}\]}
\noindent [Quare]
{\small
\[\begin{aligned}
[K^2={}]P[+]&Q\left[\left(a+\frac1a\right)+\right]Pxx\left[\left(aa+\frac1{aa}\right)+\right]
Qx^4\left[\left(a^3+\frac1{a^3}\right)+\right]\\
&Px^8\left[\left(a^4+\frac1{a^4}\right)+\right]Qx^{12}\left[\left(a^5+\frac1{a^5}\right)+\right]
Px^{18}\left[\left(a^6+\frac1{a^6}\right)+\text{etc.}\right]
\end{aligned}\]}
\clearpage
\SourceLeaf{212}\ArithmeticHead{205}{R}{}
\fancyhead[C]{\scriptsize THEORIA SINUS LEMNISCATICI UNIVERSALISSIME ACCEPTI.}
\NumberedItem{13}
\noindent [S.\ 45]
\[\begin{aligned}
T&=0&\varphi&=k\varpi+\tfrac12l\varpi'\surd-1\\
W&=0&\varphi&=(k+\tfrac12)\varpi+(l+\tfrac12)\varpi\surd-1
\end{aligned}\]
{\small
\[\begin{aligned}
Tn\varpi={}&\frac\varpi\pi\sin n\pi
\left(1+\frac{4\sin n\pi^2}{\left(e^{\frac{\varpi'}\varpi\pi}-e^{-\frac{\varpi'}\varpi\pi}\right)^2}\right)\\
&\quad\left(1+\frac{4\sin n\pi^2}{\left(e^{2\frac{\varpi'}\varpi\pi}-e^{-2\frac{\varpi'}\varpi\pi}\right)^2}\right)\ldots
\end{aligned}\]}
\[Qn\varpi=\left(1-\frac{4\sin n\pi}{\left(e^{\frac12\frac{\varpi'}\varpi\pi}+e^{\frac12\frac{\varpi'}\varpi\pi}\right)^2}\right)\ldots\]
\ClosingRule
\[\begin{aligned}
&\sin\varphi\left(1-\frac{2\cos\varphi}{x+x^{-1}}\right)\left(1+\frac{2\cos\varphi}{x+x^{-1}}\right)
\left(1-\frac{2\cos\varphi}{xx+x^{-2}}\right)(1+\ldots)\text{ etc.}\\
&\qquad=\frac{\dfrac{\sin\varphi}{x^{\frac14}}-\dfrac{\sin3\varphi}{x^{\frac94}}+\dfrac{\sin5\varphi}{x^{\frac{25}4}}\ldots}
{\dfrac1{x^{\frac14}}+\dfrac1{x^{\frac94}}+\dfrac1{x^{\frac{25}4}}\ldots}
\end{aligned}\]
\noindent [S.\ 46]
\[\begin{aligned}
&\left(1-\frac{2\cos2\varphi}{xx+\frac1{xx}}\right)
\left(1-\frac{2\cos2\varphi}{x^6+\frac1{x^6}}\right)
\left(1-\frac{2\cos2\varphi}{x^{10}+\frac1{x^{10}}}\right)\text{ etc.}\\
&\qquad=\frac{1-\dfrac{2\cos2\varphi}{xx}+\dfrac{2\cos4\varphi}{x^8}-\dfrac{2\cos6\varphi}{x^{18}}+\text{etc.}}
{1+\dfrac2{x^8}+\dfrac2{x^{32}}+\text{etc.}}
\end{aligned}\]
\[\frac{x^4+1}{x^4+2xx+1}.\frac{x^{12}+1}{x^{12}+2x^6+1}\ldots
=\frac{1-\dfrac2{x^8}+\dfrac2{x^{32}}-\text{etc.}}{1+\dfrac2{x^2}+\dfrac2{x^8}+\text{etc.}}\]
\ClosingRule
{\small
\[\begin{aligned}
&1+2y+2y^4+2y^9+\ldots\\
&\qquad=\frac{(1+y)^2(1+y^3)^2(1+y^4)^2(1+y^5)^2(1+y^7)^2\ldots}
{(1+yy)(1+y^6)(1+y^8)(1+y^{10})(1+y^{14})\ldots}.
\end{aligned}\]}
\clearpage
\SourceLeaf{213}\ArithmeticHead{206}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{14}
\noindent [S.\ 51]
\[x=e^{\frac12\frac{\varpi\pi}{\varpi'}};\quad a=\cos\varphi+\varepsilon\sin\varphi\]
{\small
\[T\varphi=\frac\varpi\pi\sin\varphi\,
\frac{\begin{gathered}(1-x^4a^2)(1-x^8a^2)(1-x^{12}a^2)\ldots\\
\left(1-\frac{x^4}{a^2}\right)\left(1-\frac{x^8}{a^2}\right)\left(1-\frac{x^{12}}{a^2}\right)\text{ etc.}\end{gathered}}
{(1-x^4)^2(1-x^8)^2(1-x^{12})^2\text{ etc.}}\]
\[W\varphi=\frac{\begin{gathered}(1+xxaa)(1+x^6aa)(1+x^{10}aa)\ldots\\
\left(1+\frac{x^2}{aa}\right)\left(1+\frac{x^6}{a^3}\right)\left(1+\frac{x^8}{a^3}\right)\text{ etc.}\end{gathered}}
{(1+x^2)^2(1+x^6)^2(1+x^{10})^2\text{ etc.}}.\]
}
\ClosingRule
\begin{center}
Functiones Lemniscaticas considerare\\
cöperamus 1797. Januar. 8.
\end{center}
\par\bigskip\centerline{\rule{.35\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{214}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{DIFFERENTIATIO MEDIORUM\\ARITH[METICO]-GEOM[ETRICORUM].}
\HistoricCitation{[Aus Scheda Ae, Varia, Julius 1800, S.\ 6.]}
\begin{center}1.\end{center}
\par\indent Quum pro valore quocunque ipsius \(n\) sit
\[M(x+nx,\;y+ny)=M(xy)+nM(x,y)\]
\noindent erit differentiando secundum \(n\)
\[\begin{aligned}
\frac{dM(x+nx,y+ny)}{dn}
&=\frac{dM(x+nx,y+ny)}{d(x+nx)}.\frac{d(x+nx)}{dn}\\
&\quad+\frac{dM(x+nx,y+ny)}{d(y+ny)}.\frac{d(y+ny)}{dn}=M(x,y)
\end{aligned}\]
\noindent sive
\[\frac{x\,dM(x,y)}{dx}+\frac{y\,dM(x,y)}{dy}=M(x,y).\]
\begin{center}2.\end{center}
\par\indent Porro fit
\begin{equation*}\tag*{(1)}
\frac{dM(x,y)}{dx}=\frac12\frac{dM(x,y)}{dx'}+\frac12\frac{y'}x\frac{dM(x,y)}{dy'}
\end{equation*}
\begin{equation*}\tag*{(2)}
\frac{dM(x,y)}{dy}=\frac12\frac{dM(x,y)}{dx'}+\frac12\frac{y'}y\frac{dM(x,y)}{dy'}.
\end{equation*}
\noindent Hinc ex (1)
{\small
\[\begin{aligned}
\frac{dM(x,y)}{dx}&=\frac12\frac Mx+\frac12\left(1-\frac{x'}x\right)\frac{dM(x',y')}{dx'}\\
&=M\left(\frac1{2x}+\frac14\frac1{xx'}(x-x')+\frac18\frac1{xx'x''}(x-x')(x'-x'')\ldots\right)
\end{aligned}\]}
\clearpage\SourceLeaf{215}\ArithmeticHead{208}{L}{ANALYSIS.\quad NACHLASS.}
{\small
\[\begin{aligned}
\frac{dM(x,y)}{dx}&=\frac12.\frac Mx+\frac{2x'(x'x'-y'y')}{x(xx-yy)}.\frac{dM(x',y')}{dx'}\\
&=\frac M{2x}\left(1+\frac{2(x'x'-y'y')}{xx-yy}+\frac{4(x''x''-y''y'')}{xx-yy}\ldots\right)
\end{aligned}\]
\[\begin{aligned}
\frac{dM(x,y)}{dy}&=\frac12.\frac M{x'}+\frac12\left(\frac{y'}y-\frac{y'}{x'}\right)\frac{dM(x',y')}{dy'}\\
&=\frac12.\frac M{x'}+\frac{2y'}y.\frac{x'x'-y'y'}{xx-yy}.\frac{dM(x',y')}{dy'}\\
&=\frac12.\frac M{x'}\left(1+2\frac{y'(x'x'-y'y')}{y(xx-yy)}+4\frac{y''(x''x''-y''y'')}{y(xx-yy)}\ldots\right)
\end{aligned}\]
\[dM(x,y)=M\times
\begin{array}{@{}l@{}}
dx\times\dfrac1{2x(xx-yy)}\{xx-yy+2(x'x'-y'y')+4(\ldots\quad\}\\[1.2em]
dy\times\dfrac1{2y(xx-yy)}\{xx-yy-2(x'x'-y'y')-4(\ldots\quad\}
\end{array}\]
}
\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{216}\NoSourceHead
\SourceGroup{VII}
\HistoricTitle{ALGORITHMI AD MEDIA AR[ITHMETICO]-GE[OMETRICA]\\PERTINENTES.}
\HistoricCitation{[Aus Scheda Af, Mémoires de Mathematique, Bronsuic 1801.]}
\NumberedItem{1}
\noindent [S.\ 11]
\[\boxed{\begin{gathered}
\begin{array}{ll}
a&b\\[.3em]
a'=\frac12(a+b)&b'=\surd ab\\[.3em]
a''=\frac12(a'+b')&b''=\surd a'b'\\[.3em]
a'''=\frac12(a''+b'')&b'''=\surd a''b''
\end{array}\\
\text{etc.}\\[.3em]
a^\infty=b^\infty=M(a,b)
\end{gathered}}\]
\[\boxed{\begin{gathered}
\begin{array}{ll}
A=a&B=\surd(aa-bb)\\[.3em]
A'=\frac12(A+B)&B'=\surd AB\\[.3em]
A''=\frac12(A'+B')&B''=\surd A'B'\\[.3em]
A'''=\frac12(A''+B'')&B'''=\surd A''B''
\end{array}\\
\text{etc.}\\[.3em]
A^\infty=B^\infty=M(A,B)
\end{gathered}}\]
\[\boxed{4(a'-b')(a'+b')=8(a'-b')a''=(a-b)^2}\]
\par\noindent X1.\hfill27
\clearpage\SourceLeaf{217}\ArithmeticHead{210}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
{\small
\begin{equation*}\tag*{[1]}
\begin{aligned}
z&=\frac14\frac BA\frac a{a'}\surd\frac{a'}{a''}\;{}^4\!\surd\frac{a''}{a'''}\ldots\\
&=\frac{\frac14B}{\surd(a'\surd(a''\surd(a'''\surd(a^{\mathrm{IV}}\ldots\surd(a^n\ldots a^\infty)))))}
\end{aligned}
\end{equation*}
\[\begin{aligned}
\log z={}&\log B-\log4-\tfrac12(\log a'+\tfrac12(\log a''+\tfrac12(\log a'''+\tfrac12(\log a^{\mathrm{IV}}+\ldots\\
&\qquad\ldots+\tfrac12(\log a^n+\ldots+\log a^\infty)))))
\end{aligned}\]}
\begin{equation*}\tag*{[2]}z=e^{-\frac\pi2.\frac{M(a,b)}{M(A,B)}}\end{equation*}
\begin{equation*}\tag*{[3]}
\log\operatorname{brigg}\left(\log\frac1z\right)+0{,}1660958116=\log M(a,b)-\log M(A,B)
\end{equation*}
{\small
\begin{equation*}\tag*{[4]}
\frac{\partial z}z=\frac{\partial B(M(a,b))^2}{Bbb}
=\frac\pi2\frac{M(a,b)\partial M(A,B)-M(A,B)\partial M(a,b)}{M(A,B)^2}
\end{equation*}}
\begin{equation*}\tag*{[5]}ff=\frac{z\partial B}{Bbb\partial z}\end{equation*}
\[2ff'=\frac1{Bbb}-\frac{z\partial B}{BBbb\partial z}+\frac{2z\partial B}{b^4\partial z}-\]
\NumberedItem{3}
\[1+2zz+2z^8+2z^{18}\ldots=p=\surd\frac a{M(a,b)},\]
\[1-2zz+2z^8-2z^{18}\ldots=q=\surd\frac b{M(a,b)},\]
\[2z^{\frac12}+zz^{\frac92}+2z^{\frac{25}2}+\text{etc.}=r=\surd\frac B{M(a,b)}.\]
\[p^4=q^4+r^4\]
{\small
\[\begin{aligned}
p^4-2r^4=q^4-r^4=2q^4-p^4
&=1-24\left(\frac{zz}{1+zz}+\frac{3z^6}{1+z^6}+\frac{5z^{10}}{1+z^{10}}+\text{etc.}\right)\\
&=1-12z\frac{\partial(1+zz)(1+z^6)(1+z^{10})\ldots}{(1+zz)(1+z^6)(1+z^{10})\ldots}.
\end{aligned}\]}
\[\text{illud productum}={}^6\!\surd\frac{2z^{\frac12}pp}{qr}
={}^6\!\surd\frac{2z^{\frac12}a}{\surd bB}={} ^{12}\!\surd\frac{4zaa}{bB}.\]
\clearpage\SourceLeaf{218}\ArithmeticHead{211}{R}{MEDIA ARITHMETICO-GEOMETRICA.}
\NumberedItem{4}
\noindent [S.\ 12]
\begin{equation*}\tag*{[6]}\frac{\partial z}z=\frac{\partial B}{Bbbff}=\frac{2\partial\varphi}{\sin2\varphi.ff}\end{equation*}
\begin{equation*}\tag*{[7]}\log z=-\frac\pi2.\frac Ff\end{equation*}
\[F=-\frac2\pi f\log z\]
\[\frac{\partial^2z}{z\partial B^2}-\frac{\partial z^2}{zz\partial B^2}=\frac1{Bbbff}\]
\[-\frac{\partial z^2}{zz\partial B^2}-\frac{\partial z\partial^2B}{z\partial B^3}=\frac1{Bbbff}\]
\[\frac{B''}{zB'^3}+\frac1{zzB'^2}+\frac1{Bbbff}=0\]
\begin{equation*}\tag*{[8]}zB''+B'+\frac{zzB'^3}{Bbbff}\;[=0]\end{equation*}
\ClosingRule
\[\partial\frac{rr}{pp}=\frac{2r}{p^3}(p\partial r-r\partial p)\]
\[q^4=\frac{2z}{pr\partial z}(p\partial r-r\partial p)\]
\[B'=\frac{q^4rr}{pp}=bbffB\]
\ClosingRule
\begin{equation*}\tag*{[9]}
\left\{\begin{aligned}
f={}&\mathrm{A}(1+\tfrac14xx+\tfrac14.\tfrac9{16}x^4\ldots)\\
&+\mathrm{B}(x^{-1}+\tfrac14x^{-3}+\tfrac14.\tfrac9{16}x^{-5}\ldots)
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[10]}-\frac\pi2(fF'-Ff')=\frac1{Bbb}\end{equation*}
\[\frac{\partial z}z=\frac{2\partial\varphi}{\sin2\varphi.ff},\]
\begin{equation*}\tag*{[11]}z=\tfrac12\sin2\varphi.ff\frac{\partial z}{\partial\varphi}\end{equation*}
\[\log z=\frac1{ff}\log\operatorname{tang}\varphi+\int\log\operatorname{tang}\varphi\frac{f'}{f^3}[2d\varphi]\]
\begin{equation*}\tag*{[12]}(x^3-x)f''+(3xx-1)f'+xf=0.\end{equation*}
\par\hfill27\textsuperscript{*}
\clearpage\SourceLeaf{219}\ArithmeticHead{212}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{5}
\noindent [S.\ 13]
\begin{center}\textit{Observatio}\end{center}
\[\frac{\text{Med. inter }1\text{ et }\surd2-1}{\text{Med. inter }1\text{ et }\surd(2\surd2-2)}=\surd\frac12\]
\ClosingRule
\begin{center}\textbf{Theorema.}\end{center}
\[\frac{\partial^2m}{\partial z^2}.zz+\frac{\partial m}{\partial z}.z+\frac{ss}{m^3}=0\]
\[\left[\frac{ss}{m^3}\right]=r^4m\]
\[m=\frac1{pp},\quad m'=-\frac{2p'}{p^3},\quad m''=\frac{6p'p'}{p^4}-\frac{2p''}{p^3}\]
\[-2p''\frac{zz}{p^3}+6p'p'\frac{zz}{p^4}-2p'\frac z{p^3}+\frac{r^4}{pp}\;[=0]\]
\[2p''zz-\frac{6p'p'}pzz+2p'z-r^4p=0\]
\[2q''zz-\frac{6q'q'}qzz+2q'z+r^4q=0\]
\[r^4=2z\left(\frac{p'}p-\frac{q'}q\right).\]
\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{220}\NoSourceHead
\SourceGroup{VIII}
\HistoricTitle{[DER BILINEARE ALGORITHMUS.]}
\HistoricCitation{[Aus Scheda An, Cereri, Palladi, Iunoni sacrum, Febr.\ 1805.]}
\NumberedItem{1}
\noindent [S.\ 37]
\par\indent Es sind gegeben vier Grössen \(a,b,A,B\); man bildet daraus nach folgender Ordnung
{\small\setlength{\arraycolsep}{3pt}
\[\begin{array}{lllll}
2a'=a+b,&b'b'=ab,&cc=aa-bb,&c=\frac12({}'a-{}'b),&cc=4a'c',\\[.5em]
2a''=a'+b',&b''b''=a'b',&c'^{2}=a'^{2}-b'^{2},&c'=\frac12(a-b),&c'^{2}=4a''c'',\\[.5em]
2a'''=a''+b'',&b'''^{2}=a''b'',&c''^{2}=a''^{2}-b''^{2},&c''=\frac12(a'-b'),&c''^{2}=4a'''c'''
\end{array}\]
\begin{center}etc.\end{center}}
\[\text{Grenze}=h.\]
\par\indent Man mache
\begin{equation*}\tag*{[1]}
\left\{\begin{aligned}
x^2&=\frac{c}{4a'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}
=\frac{ca'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}{4a'a''^{\frac12}a'''^{\frac14}\ldots}\\[.8em]
&=\frac{c}{4a'}\left(\frac{a'}{a''}\right)^{\frac12}\left(\frac{a''}{a'''}\right)^{\frac14}\left(\frac{a'''}{a^{\mathrm{IV}}}\right)^{\frac18}\ldots\\[.8em]
&=\frac{cb'^{\frac12}b''^{\frac14}\ldots}{4b''b'''^{\frac12}\ldots}
\end{aligned}\right.
\end{equation*}
\[x^4=\frac{a-b}{8a''}\left(\frac{a''}{a'''}\right)^{\frac12}\left(\frac{a'''}{a^{\mathrm{IV}}}\right)^{\frac14}\text{etc.,}\]
\noindent so ist
\begin{equation*}\tag*{[2]}
\left\{\begin{aligned}
a&=h(1+2x^4+2x^{16}+2x^{36}+\ldots)^2\\
b&=h(1-2x^4+2x^{16}-2x^{36}+\ldots)^2\\
c&=h(2x+2x^9+2x^{25}+\ldots)^2.
\end{aligned}\right.
\end{equation*}
\clearpage\SourceLeaf{221}\ArithmeticHead{214}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Ferner
\begin{equation*}\tag*{[3]}
\left\{\begin{gathered}
\begin{array}{ll}
A'=\frac12(A+B),& B'=\dfrac{2ABa'}{b'(A+B)}\\[.7em]
A''=\frac12(A'+B'),& B''=\dfrac{2A'B'a''}{b''(A'+B')}\\[.7em]
A'''=\frac12(A''+B''),& B'''=\dfrac{2A''B''a'''}{b'''(A''+B'')}
\end{array}\\
\text{etc.}
\end{gathered}\right.
\end{equation*}
\noindent Man bestimme \(H\) durch die Gleichung
\begin{equation*}\tag*{[4]}
H=\frac{hA'^{\frac12}A''^{\frac14}A'''^{\frac18}\ldots}{a'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}
=\frac{chA'^{\frac12}A''^{\frac14}A'''^{\frac18}\ldots}{4x}
\end{equation*}
\noindent und \(y\) durch [die weiter unten folgende Gleichung [7]], so ist
\begin{equation*}\tag*{[5]}
\left\{\begin{aligned}
A&=H\left(1+\left(y+\frac1y\right)x^4+\left(yy+\frac1{yy}\right)x^{16}+\text{etc.}\right)^2\\[.5em]
B&=H\left(1-\left(y+\frac1y\right)x^4+\left(yy+\frac1{yy}\right)x^{16}-\text{etc.}\right)^2
\end{aligned}\right.
\end{equation*}
\NumberedItem{2}
\noindent [S.\ 38]
\[\begin{gathered}
\frac ba=\cos2M,\quad\frac{a'}a=\cos M^2\\[.4em]
\frac{b'}{a'}=\cos2M'\\
\text{etc.}
\end{gathered}\]
\[\operatorname{tg}M^2=\sin2M'\]
\[a^\infty=a\cos M^2\cos M'^{2}\cos M''^{2}\text{ etc.}\]
\begin{equation*}\tag*{[6]}
\left\{\begin{gathered}
\sin\varphi\;\surd\sin2M=\operatorname{tg}\psi\\
\sin\varphi'\;\surd\sin2M'=\operatorname{tg}\psi'\\
\sin\varphi''\;\surd\sin2M''=\operatorname{tg}\psi''\\
\text{etc.}\\
\sin2\psi'=\operatorname{tg}\psi\;\surd\sin2M
\end{gathered}\right.
\end{equation*}
\[\frac{\sin\varphi'}{\sin\varphi}=\frac{\cos M^2}{\cos\psi'^{2}}\]
\clearpage\SourceLeaf{222}\ArithmeticHead{215}{R}{DER BILINEARE ALGORITHMUS.}
{\small
\[\begin{aligned}
\sin\varphi^\infty&=\sin\varphi\frac{\cos M^2.\cos M'^{2}.\cos M''^{2}\ldots}{\cos\psi'^{2}.\cos\psi''^{2}.\cos\psi'''^{2}\ldots}\\
&=\frac{a^\infty\sin\varphi}{a\cos\psi'^{2}.\cos\psi''^{2}.\cos\psi'''^{2}\ldots}
\end{aligned}\]}
\noindent [Es folgt ein Beispiel \(2M=75^0\)]
\ClosingRule
\par\medskip\noindent [S.\ 39]
\[\begin{aligned}
xx&=\frac{\sin2M}{4\cos M^2.\cos M'.\cos M''^{\frac12}.\cos M'''^{\frac14}\ldots}\\[.6em]
&=\frac{\operatorname{tang}M}{2\cos M'.\cos M''^{\frac12}.\cos M'''^{\frac14}\ldots}
\end{aligned}\]
\[\frac{2x+2x^9+\ldots}{1+2x^4+\mathord{.}\;\mathord{.}}=\surd\sin2M\]
\[\frac{1-2x^4+2x^{16}+\ldots}{1+2x^4+2x^{16}+\ldots}=\surd\cos2M\]
\[\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{1+\left(yy+\frac1{yy}\right)x^4+\left(y^4+\frac1{y^4}\right)x^{16}+\ldots}=\operatorname{tg}\psi\]
\begin{equation*}\tag*{[7]}y+\frac1y=2\sin\varphi^{(\infty)}\end{equation*}
\noindent [Es folgen Zahlenrechnungen].
\NumberedItem{3}
\noindent [S.\ 40]
\par\indent Eine andere Manier:
\[\begin{aligned}
\operatorname{tg}\omega&=\operatorname{tg}\varphi\;\surd(1-\sin2M^2.\sin\varphi^2)\\[.6em]
\operatorname{tg}\omega'&=\operatorname{tg}2\omega.\surd\cos2M=\operatorname{tg}2\omega.\surd\frac ba\\[.6em]
\operatorname{tg}\omega''&=\operatorname{tg}2\omega'.\surd\cos2M'=\operatorname{tg}2\omega'.\surd\frac{b'}{a'}\\[.6em]
\operatorname{tg}\omega'''&=\operatorname{tg}2\omega''.\surd\cos2M''=\operatorname{tg}2\omega''.\surd\frac{b''}{a''}
\end{aligned}\]
\begin{center}etc.\end{center}
\noindent Dann ist \(\varphi^\infty\) das letzte Glied der Reihe \(\omega,\;\frac12\omega',\;\frac14\omega'',\;\frac18\omega'''\) etc.
\clearpage\SourceLeaf{223}\ArithmeticHead{216}{L}{ANALYSIS.\quad NACHLASS.}
{\small
\begin{equation*}\tag*{[8]}
\sin\varphi=\frac{1+2x^4+\ldots}{2x+2x^9+\ldots}.
\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{1+\left(yy+\frac1{yy}\right)x^4+\ldots}
\end{equation*}
\[\begin{gathered}
\surd(1-\sin2M^2.\sin\varphi^2)=\\[-.5em]
\frac{\surd\,1-2xx+2x^8+\ldots)\;\surd\left(1-xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right)+\ldots\right)}{1+\left(yy+\frac1{yy}\right)x^4+\ldots}
\end{gathered}\]}
\noindent [Es folgen Umformungen der hier auftretenden Reihen in Produkte, die in der Abhandlung Werke III, S.\ 446 ff.\ viel ausführlicher und übersichtlicher dargestellt sind, und die darum nicht abgedruckt werden; auf derselben Seite steht noch unten die Formel:]
{\small
\begin{equation*}\tag*{[9]}
\begin{aligned}
\operatorname{tang}\varphi={}&\left[\frac1i.\right]
\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\ldots}\\[.6em]
&.\frac{1+2x^4+2x^{16}+\ldots}{1-2x^4+2x^{16}-\ldots}\;\text{[*)]}
\end{aligned}
\end{equation*}}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}
\par\smallskip\noindent [*) In der Handschrift lautet der zweite Faktor
\[\frac{1-2x^4+2x^{16}\ldots}{1+2x^4-2x^{16}\ldots}\mathpunct{\raisebox{.5ex}{.}}\Bigr]\]
\ClosingRule
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{224}\NoSourceHead
\SourceGroup{IX}
\HistoricTitle{[DIE BEZIEHUNG ZWISCHEN DEN UNENDLICH VIELEN WERTEN DES ARITHMETISCH-GEOMETRISCHEN MITTELS. UNMITTELBARE ANWENDUNG DER THEORIE AUF DIE ELLIPTISCHEN TRANSZENDENTEN UND AUF DIE REKTIFIKATION DER ELLIPSE.]}
\NumberedItem{1}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, Angefangen im May 1809, S.\ 6.]}
\par\indent Medium arithm[etico-geometricum] inter \(A\) et \(B=M\)
\[\begin{array}{ll}
a=A,&b=\surd(AA-BB)=C\\
a'=\frac12(a+b),&b'=\surd ab\\
a''=\frac12(a'+b'),&b''=\surd a'b'
\end{array}\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\begin{center}Medium [inter \(a\) et \(b\)] \(=m\).\end{center}
{\small
\begin{equation*}\tag*{[1]}
M=\frac{k\pi m}{\log16+2\log\frac{a'}B-\log\frac{a'}{a''}-\frac12\log\frac{a''}{a'''}-\frac14\log\frac{a'''}{a^{\mathrm{IV}}}-\ldots}
\end{equation*}}
\begin{equation*}\tag*{[2]}
=\frac{\frac12k\pi m}{\log4+\log\frac{a'}B-\frac12\log\frac{a'}{a''}-\text{etc.}}
\end{equation*}
\begin{equation*}\tag*{[3]}\log\tfrac12k\pi=9{,}8339042\end{equation*}
\begin{equation*}\tag*{[4]}
\left.\begin{aligned}
c'c'+2c''c''+4c'''c'''+\text{etc.}\\
+C'C'+2C''C''+4C'''C'''+\text{etc.}
\end{aligned}\right\}=\frac12aa-\frac{2mM}{\pi}.
\end{equation*}
\ClosingRule
\par\bigskip\noindent\small X1.\hfill28\normalsize
\clearpage\SourceLeaf{225}\ArithmeticHead{218}{L}{ANALYSIS.\quad NACHLASS.}
\HistoricCitation{[Ein Blatt in Fg, Kapsel 46a, Wasserzeichen FHF 1810.]}
\HistoricTitle{Arithmetisch-geometrische Mittel.}
\NumberedItem{2}
\[\begin{aligned}
m&=\mu(1+2x+2x^4+2x^9+\text{etc.})^2\\
n&=\mu(1-2x+2x^4-2x^9+\text{etc.})^2\\
\surd(mm-nn)&=\mu(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\text{etc.})^2
\end{aligned}\]
\par\indent Das AGMittel zwischen \(m\) und \(\surd(mm-nn)\) sei \(=\lambda\). Man hat dann
\[\lambda=\frac{\pi\mu}{\log\frac1x}\quad\text{oder}\quad x=e^{-\frac{\pi\mu}{\lambda}}.\]
\noindent Für \textsc{Brigg}ische Logarithmen wird \(\lambda=\dfrac{a\mu}{\log\frac1x}\), wo \(\log a=0{,}1349342\).
\par\indent Auch kann man sich folgender Formel bedienen:
\[\begin{aligned}
x&=\frac{mm-nn}{16m'.\surd m''.{}^4\!\surd m'''.{}^8\!\surd m^{\mathrm{IV}}.\mathbin{\&}\mathrm c}\\[.5em]
&=\frac{m-n}{8\surd m''.{}^4\!\surd m'''.{}^8\!\surd m^{\mathrm{IV}}\ldots}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\par\smallskip\hrule\vspace{2pt}\hrule
\begin{center}\textls[120]{Beispiel}\end{center}
{\small\setlength{\tabcolsep}{10pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}\begin{tabular}{rrrr}
3,0000000&0,4771213&3,0000000&0,4771213\\
1,0000000&0,0000000&2,8284270&0,4515450\\\hline
2,0000000&0,3010300&2,9142135&0,4645214\\
1,7320508&0,2385606&2,9129510&0,4643332\\\hline
1,8660254&0,2709175&2,9135822&0,4644273\\
1,8612098&0,2697953&&\\\hline
1,8636176&0,2703568&0,2703567&9,6989700\\
1,8636159&0,2703564&0,2709175&0,5716671\\[-.6em]
\multicolumn{2}{c}{\rule{12.5em}{.4pt}}&\rule{5.5em}{.4pt}&\rule{5.5em}{.4pt}\\[-.5em]
1,8636167&0,2703566&0,2706371&9,1273029\\\cline{1-2}\noalign{\vskip2pt}\cline{1-2}
&&0,3010300&
\end{tabular}\end{center}}
\clearpage\SourceLeaf{226}\ArithmeticHead{219}{R}{\scriptsize DIE UNENDLICH VIELEN WERTE DES ARITHM.-GEOM.\ MITTELS.}
\noindent\begin{minipage}[t]{.48\linewidth}
\[\begin{array}{lr}
a\ .\ .\ .\ .&0{,}1349342\\
\mu\ .\ .\ .\ .&0{,}2703566\\
\mathrm C.\lambda\ .\ .\ .&9{,}5355727\\\hline
&9{,}9408635\\
&0{,}8726970\\
x\ .\ .\ .\ .&9{,}1273030
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.48\linewidth}
\[0{,}6396307=\text{Canon }\left[=\frac\mu\lambda\right]\]
\end{minipage}
\par\medskip\hrule
\NumberedItem{3}
\par\indent Die AGMittel gestalten sich anders, wenn man für ein \(n'\;n''\;n'''\;\&\mathrm c\) den negativen Werth wählt: doch sind alle Resultate in folgender Form begriffen:
\begin{equation*}\tag*{[1]}
\frac1{(\mu)}=\frac1\mu+\frac{4ik}\lambda\mathpunct{\raisebox{.5ex}{.}}
\end{equation*}
\begin{center}\textls[120]{Beispiel für einen imaginären Werth des AGMittels.}\end{center}
{\small\setlength{\arraycolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\[\begin{array}{rrr rrr}
3{,}0000000&&0{,}4771213&0^0&&\\
1{,}0000000&&0{,}0000000&360^0&&\\\hline
2{,}0000000&&0{,}3010300&0^0&&\\
-1{,}7320508&&0{,}2385606&180^0&&\\\hline
0{,}1339746&&9{,}1270225&0^0&&\\
&+1{,}8612098i&0{,}2697953&90^0&&\\\hline
0{,}0669873&+0{,}9306049i&9{,}9698876&85^0&52'&58''{,}10\\
0{,}3530969&+0{,}3530969i&9{,}6984089&45&0&0\\\hline
\overline0{,}2100421&+0{,}6418509i&9{,}8295254&71&52&46{,}58\\
0{,}2836930&+0{,}6208239i&9{,}8341482&65&26&29{,}05\\\hline
0{,}2468676&+0{,}6313374i&9{,}8311572&68&38&36{,}05\\
0{,}2470649&+0{,}6324002i&9{,}8318368&68&39&37{,}82\\\hline
0{,}2469962\frac12&+0{,}6318688i&9{,}8314971&68&39&6{,}95\\
0{,}2469962\frac12&+0{,}6318685i&9{,}8314970&68&39&6{,}93\\\hline
0{,}2469962\frac12&+0{,}6318686\frac12i&9{,}8314970\frac12&68&39&6{,}94
\end{array}\]}
\[\frac1{(\mu)}=+0{,}5365910-1{,}3728774i=\frac1\mu+\frac{4i}\lambda.\]
\par\bigskip\hfill\small28\textsuperscript{*}\normalsize
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{227}\ArithmeticHead{220}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{4}
\HistoricTitle{Schöner Lehrsatz.}
\begin{equation*}\tag*{[2]}
\frac{\dfrac{2\partial m}m-\dfrac{2\partial n}n}{mm-nn}
=\frac{\dfrac{\pi\partial\lambda}\lambda-\dfrac{\pi\partial\mu}\mu}{\lambda\mu}.
\end{equation*}
\par\indent Integrationsfähig durch eine Reihe wird die vorstehende Gleichung, wenn man sie in folgende Form setzt:
\[\frac{2\mu\mu}{mm-nn}\left(\frac{dm}m-\frac{dn}n\right)=-\pi d\frac\mu\lambda.\]
\par\indent Das Hauptmoment des Beweises des umstehenden Lehrsatzes ist folgendes. Setzt man
\[\frac nm=a,\quad\frac{\surd(mm-nn)}m=b,\quad\frac m\lambda=A,\quad\frac m\mu=B,\]
\noindent so wird
\[\begin{aligned}
A&=1+\frac14aa+\frac14.\frac9{16}a^4+\frac{1.9.25}{4.16.64}a^6+\text{etc.}\\[.5em]
B&=1+\frac14bb+\frac14.\frac9{16}b^4+\frac{1.9.25}{4.16.64}b^6+\text{etc.}
\end{aligned}\]
\begin{equation*}\tag*{(1)}
aA+(3aa-1)\frac{dA}{da}+(a^3-a)\frac{ddA}{da^2}=0,
\end{equation*}
\[bB+(3bb-1)\frac{dB}{db}+(b^3-b)\frac{ddB}{db^2}=0,\;\text{[*)]}\]
\noindent woraus
\begin{equation*}\tag*{(2)}
aB+(3aa-1)\frac{dB}{da}+(a^3-a)\frac{ddB}{da^2}=0.
\end{equation*}
\noindent Aus (1) und (2) folgt, wenn wir
\[\frac{BdA}{da}-\frac{AdB}{da}=u\]
\noindent setzen,
\[(3aa-1)u+(a^3-a)\frac{du}{da}=0\]
\noindent oder
\[(a^3-a)u=\text{Const.}\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}
\par\smallskip\noindent [*) In der Handschrift steht \(b^3-a\) statt \(b^3-b\).]
\clearpage\SourceLeaf{228}\ArithmeticHead{221}{R}{\scriptsize DIE UNENDLICH VIELEN WERTE DES ARITHM.-GEOM.\ MITTELS.}
\par\indent Nun wird für \(a=1,\;b=0\)
\[\begin{gathered}
A=\infty,\quad(a^3-a)A=0;\\[.4em]
B=1;\quad\frac{dA}{da}=\infty,\\[.5em]
(a^3-a)\frac{dA}{da}=-\frac2\pi,\quad\frac{dB}{da}=-\frac12,\\[.5em]
(a^3-a)u=-\frac2\pi.
\end{gathered}\]
\NumberedItem{5}
\begin{center}\textls[120]{Summation einer Reihe, wo die Logarithmen der Glieder eine arithmetische Progression der zweiten Ordnung bilden.}\end{center}
\par\indent Es seyn die Logarithmen dreier auf einander folgender Glieder:
\[a-b-c,\quad a,\quad a+b-c\]
\noindent und von einer andern Reihe
\[\alpha-\beta-\gamma,\quad\alpha,\quad\alpha+\beta-\gamma.\]
\noindent Ist nun
\[\begin{aligned}
\alpha&=a+\frac{bb}{4c}+\frac12\log k\pi-\frac12\log c\\[.5em]
\beta&=i.180^0.\frac bc\\[.5em]
\gamma&=\frac{kk\pi\pi}c,
\end{aligned}\]
\[\begin{aligned}
\tfrac12\log k\pi&=0{,}0674670.920.5\\
k\pi&=1{,}3643763538.418\\
kk\pi\pi&=1{,}86152283563\\
4kk\pi\pi&=7{,}4460913425,
\end{aligned}\]
\noindent so sind die Summen beider Reihen gleich.
\clearpage\SourceLeaf{229}\ArithmeticHead{222}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\textls[120]{Beispiel.}\end{center}
\[\begin{array}{|r|r|r||}
4{,}2&&\\
&+4{,}7&\\
8{,}9&&-3{,}6\\
&+1{,}1&\\
{}[1]0{,}0&&-3{,}6\\
&-2{,}5&\\
7{,}5&&-3{,}6\\
&-6{,}1&\\
1{,}4&&
\end{array}\]
\noindent [Es folgt eine logarithmische Rechnung für \(a=10,\;b=-0{,}7,\;c=1{,}8\), die ergibt:
\[\alpha=1{,}01832497,\quad\beta=-i.70^0,\quad\gamma=1{,}0341793.]\]
\NumberedItem{6}
\par\indent Ist
\begin{equation*}\tag*{[3]}
\frac nm=\frac{\mu(1-2e^{-M\pi}+2e^{-4M\pi}-2e^{-9M\pi}+\ldots)^2}{\mu(1+2e^{-M\pi}+2e^{-4M\pi}+2e^{-9M\pi}+\ldots)^2}
\end{equation*}
\noindent so kann man statt \(M\) setzen
\begin{equation*}\tag*{[4]}
M^*=\frac1{2ai}
\raisebox{-.8ex}{$\displaystyle+\frac1{2bi}$}
\raisebox{-1.6ex}{$\displaystyle+\frac1{2ci}$}
\raisebox{-2.4ex}{$\displaystyle+\frac1{2di}$}
\raisebox{-3.2ex}{$\displaystyle+\frac1{2ei}$}
\raisebox{-4ex}{$\displaystyle+\text{etc.}+\frac1M$}
\end{equation*}
\noindent wo \(a,b,c,d,e\) u.s.w.\ eine beliebige ungerade Menge ganzer reeller Zahlen bedeuten; oder auch
\begin{equation*}\tag*{[5]}
\frac{pM+2qi}{r+2sMi}=\frac{M+2(qr-psMM)i}{rr+4ssMM},
\end{equation*}
\noindent wo \(p,q,r,s\) beliebige der Bedingung
\[pr+4qs=1\]
\noindent genüge leistende ganze reelle Zahlen sind.
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{230}\ArithmeticHead{223}{R}{\scriptsize DIE UNENDLICH VIELEN WERTE DES ARITHM.-GEOM.\ MITTELS.}
\par\indent Setzt man\par
\noindent\begin{minipage}[t]{.44\linewidth}
\[Pe^{-\pi t}=pt\]
\noindent so ist
\[\begin{aligned}
1)\quad&p(t+2ik)=pt\\[.7em]
2)\quad&pt=\frac1{\surd t}.p\frac1t
\end{aligned}\]
\end{minipage}\hfill\begin{minipage}[t]{.53\linewidth}
\[P(e^{-\pi t},\;e^{2\pi u})=p(t,u)\]
\noindent so ist
\[e^{-\frac{uu}{4\pi t}}\sqrt t.p(t,u)=p\left(\frac1t,\;\frac{iu}t\right)\]
\end{minipage}
\[\begin{gathered}
pt^4=p(t+i)^4+\left(\tfrac12p\tfrac14t-\tfrac12p(\tfrac14t+i)\right)^4\\[.6em]
pt=\tfrac12p\tfrac14t+\tfrac12p(\tfrac14t+i)\\[.6em]
pt+p(t+i)=2p4t\\[.6em]
p(t+i)=2p4t-pt=\frac1{\surd t}\left(p\frac1{4t}-p\frac1t\right).
\end{gathered}\]
\ClosingRule
\par\indent \(e^{-\pi}=h\) gesetzt, ist
\[\sum h^{\alpha nn+2\beta n+\gamma}=\frac{h^{\gamma-\frac{\beta\beta}\alpha}}{\surd\alpha}\sum h^{\frac1\alpha nn+\frac{2\beta i}\alpha.n}\]
\ClosingRule
\[\begin{array}{ll}
2ei+\frac1M=M'&pM'=\surd M.pM\\[.7em]
2di+\frac1{M'}=M''&pM''=\surd M'.pM'\\[.7em]
2ci+\frac1{M''}=M'''&pM'''=\surd M''.pM''\\[.7em]
2bi+\frac1{M'''}=M^{\mathrm{IV}}&\text{etc.}\\[.7em]
2ai+\frac1{M^{\mathrm{IV}}}=M^{\mathrm V}&\\[.4em]
\text{etc.}&
\end{array}\]
\noindent oder
\[\begin{aligned}
pM^{\mathrm V}&=\sqrt{MM'M''M'''M^{\mathrm{IV}}}.pM\\
pM^{\mathrm V}&=\surd[2bi,2ci,2di,2ei,M].pM.
\end{aligned}\]
\ClosingRule
\clearpage\SourceLeaf{231}\ArithmeticHead{224}{L}{ANALYSIS.\quad NACHLASS.}
\HistoricCitation{[Ein Blatt in Fg, Kapsel 46a.]}
\NumberedItem{7}
\par\indent Es sei
\[\alpha\delta-\beta\gamma=1\]
\noindent und
\[\frac{\alpha M-\beta i}{\delta+\gamma Mi}=N,\]
\[ac=bb+1,\quad AC=BB+1;\]
\noindent ist hier
\[M=\frac{1+bi}a,\quad N=\frac{1+Bi}A,\]
\noindent so geht die Form \((a,b,c)\) in \((A,B,C)\) über durch die Transf[ormation]
\[\begin{array}{rr}\delta&-\beta\\-\gamma&\alpha\end{array}\]
\par\indent Wir unterscheiden 6 Fälle jenachdem nach dem Modulus 2
\[\begin{array}{c|c|c|c|c|c|c}
\alpha&1&1&1&0&1&0\\
\beta&0&1&0&1&1&1\\
\gamma&0&0&1&1&1&1\\
\delta&1&1&1&1&0&0\\\hline
\multicolumn{1}{c}{}&\multicolumn{1}{c}{1}&\multicolumn{1}{c}{2}&\multicolumn{1}{c}{3}&\multicolumn{1}{c}{4}&\multicolumn{1}{c}{5}&\multicolumn{1}{c}{6}
\end{array}\]
\noindent Es ist dann
\begin{equation*}\tag*{[6]}
\begin{array}{@{}c@{}c|c|c|c|c|c|c}
&\multicolumn{1}{c}{}&\multicolumn{1}{c}{1}&\multicolumn{1}{c}{2}&\multicolumn{1}{c}{3}&\multicolumn{1}{c}{4}&\multicolumn{1}{c}{5}&\multicolumn{1}{c}{6}\\
\smash{\raisebox{-1\normalbaselineskip}{$\displaystyle\left\{\vphantom{\begin{array}{c}a\\a\\a\end{array}}\right.$}}&hpN=&pM&qM&rM&qM&rM&pM\\
&hqN=&qM&pM&pM&rM&pM&rM\\
&hrN=&rM&rM&qM&pM&qM&qM
\end{array}
\end{equation*}
\[h^{[-1]}=i^\alpha\surd(\delta+\gamma M).\]
\clearpage\SourceLeaf{232}\ArithmeticHead{225}{R}{\scriptsize DIE UNENDLICH VIELEN WERTE DES ARITHM.-GEOM.\ MITTELS.}
\NumberedItem{8}
\HistoricTitle{Die Reduction von \(pM,\;qM,\;rM\) auf die einfachste Form.}
\par\indent Es sei \(M=\dfrac{\alpha+\beta i}{\delta-\gamma i}\), wo \(\alpha,\beta,\gamma,\delta\) ganze reelle Zahlen und Zähler und Nenner ohne gemeinschaftlichen Factor; man setze
\[\begin{aligned}
\alpha\alpha+\beta\beta&=A\\
\alpha\gamma+\beta\delta&=B\\
\gamma\gamma+\delta\delta&=C\\
\alpha\delta-\beta\gamma&=\surd(AC-BB)=D.
\end{aligned}\]
\par\indent Man suche die einfachste Form des Det[erminanten] \(-DD\), welche der Form \((A,B,C)\) aequivalent ist; sie sei \((a,b,c)\).
\par\indent Dann lassen sich die Functionen von \(M\) auf Functionen von
\[\frac{D+bi}a\]
\noindent zurückführen. Der Algorithmus ist dieser
{\small\setlength{\arraycolsep}{8pt}
\[\begin{array}{lll}
\dfrac{D+Bi}A=M&DD+BB=AA'&B+B'=hA'\\[.9em]
\dfrac{D+B'i}{A'}=M'&DD+B'B'=A'A''&B'+B''=h'A''\\[.9em]
\dfrac{D+B''i}{A''}=M''&DD+B''B''=A''A''&B''+B'''=h''A'''
\end{array}\]}
\[\begin{array}{l}
\surd\dfrac{D+Bi}A.pM=pM'\text{ für gerades }h\\[.4em]
\hphantom{\surd\dfrac{D+Bi}A.pM}{}=qM'\text{ für ungerades }h\\[.5em]\hline\noalign{\vskip.5em}
\varepsilon^h\surd\dfrac{D+Bi}A.qM=rM'\qquad\varepsilon=\surd i\\[.5em]\hline\noalign{\vskip.5em}
\surd\dfrac{D+Bi}A.rM=qM'\text{ für gerades }h\\[.4em]
\hphantom{\surd\dfrac{D+Bi}A.rM}{}=pM'\text{ für ungerades }h
\end{array}\]
\par\indent Wenn man aus \(h,h',h''\), u.s.w.\ die Transformation von \((A,B,A')\) in \((a,b,c)\) ableitet, so werden deren Elemente (ob sie gerade oder ungerade) entscheiden, welche Funktion von \(\dfrac{D+bi}a\) mit der gegebenen von \(M\) so zusammenhängt, dass letztere in
\par\bigskip\noindent\small X1.\hfill29\normalsize
\clearpage\SourceLeaf{233}\ArithmeticHead{226}{L}{ANALYSIS.\quad NACHLASS.}
\[\varepsilon^H\surd\frac{D+Bi}A.\frac{D+B'i}{A'}.\frac{D+B''i}{A''}\ldots\]
\noindent multiplicirt werden muss. Wo \(M\) nicht rational ist, mag man \(D=-1\) setzen und den Algorithmus ebenso bilden. Nämlich wenn \(M=g+hi\), so geht man von der Form \(\dfrac1g,\;\dfrac hg,\;\dfrac{gg+hh}g\) (Det.\ \(-1\)) aus und sucht ihre Aequivalente etc.
\NumberedItem{9}
\par\indent Es ist
{\footnotesize\setlength{\arraycolsep}{4pt}\GaussNewcommand{\arraystretch}{1.65}
\[\begin{array}{r|r|r|l}
\text{M. Ar.-G. zwischen }1\quad\ldots\;0{,}2&0{,}5208016&\log\ldots\;9{,}7166723&=\dfrac1{pM^2}\\
1{,}2\ldots\;0{,}8&0{,}9898721&\log\ldots\;9{,}9955791&=\dfrac1{\left(p\dfrac1M\right)^2}\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{0{,}5261302}&9{,}7210932&M
\end{array}\]}
\noindent Man sucht
{\small
\[\begin{aligned}
p(\tfrac17M+\tfrac67i)&=-0{,}4201578+0{,}3006159i\\[.4em]
&=q(\tfrac17M-\tfrac17i)\\[.4em]
&=r\left(\frac{7M}{1+MM}+\frac{7i}{1+MM}\right).\surd\frac{7(M+i)}{1+MM}
\end{aligned}\]
\[\begin{aligned}M&=\operatorname{cotg}\psi\\\psi&=62^0\,14'\,59''\\a&=\tfrac72\sin2\psi\\b&=7\sin\psi^2\end{aligned}\]
\[\begin{aligned}
r(a+bi)&=2A(\cos\tfrac14b\pi-i\sin\tfrac14b\pi)\\
&\quad+2A^9(\cos\tfrac94b\pi-i\sin\tfrac94b\pi)\\
&\qquad\text{etc.}
\end{aligned}\]}
\noindent\begin{minipage}[t]{.34\linewidth}
{\small\setlength{\arraycolsep}{2pt}
\[\begin{array}{r@{}r}
\multicolumn{2}{c}{\log A=-\frac14k\pi.a}\\[.4em]
\log\frac14k\pi={}&9{,}5328742\\
a\ldots{}&0{,}4600640\\\cline{2-2}
&9{,}9929382\\[.4em]
&0{,}9838711\\\cline{2-2}
A\ldots{}&9{,}0161289\\
2A\ldots{}&9{,}3171589\\
&0{,}39602\\\cline{2-2}
&9{,}71318\\
\multicolumn{2}{r}{\text{Richtig.}}
\end{array}\]}
\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.61\linewidth}
\noindent Man hat
{\small
\[\int_0^\pi\frac{d\varphi}{\surd(1-\sin\varphi^2.\sin\lambda^2)}=\pi(pt)^2\]
\[\begin{aligned}
\int_0^\pi\frac{d\varphi}{\surd(1-\sin\varphi^2.\cos\lambda^2)}&=\pi\left(p\frac1t\right)^2\\
&=\pi t(pt)^2
\end{aligned}\]
\[\begin{aligned}qt&=pt.\surd\cos\lambda\\rt&=pt.\surd\sin\lambda.\end{aligned}\]}
\end{minipage}
\clearpage\endgroup

\begingroup
\clearpage\SourceLeaf{234}\ArithmeticHead{227}{R}{\scriptsize DARSTELLUNG DER ELLIPTISCHEN TRANSZENDENTEN.}
\NumberedItem{10}
\HistoricCitation{[Ein Zettel in Fi Nr. 6, Kapsel 50.]}
\par\indent Setzt man
\[\begin{aligned}
\operatorname{tg}T\surd\frac ab&=\operatorname{tg}T'\\[.5em]
\operatorname{tg}2T'\surd\frac{a'}{b'}&=\operatorname{tg}2T''\\[.5em]
\operatorname{tg}4T''\surd\frac{a''}{b''}&=\operatorname{tg}4T'''\\[.4em]
&\text{u.s.w.}
\end{aligned}\]
\noindent so wird
\[\begin{aligned}
\int\frac{dT}{\surd(aa\sin T^2+bb\cos T^2)}
&=\int\frac{dT'}{\surd(a'a'\sin2{T'}^2+b'b'\cos2{T'}^2)}\\[.7em]
&=\int\frac{dT''}{\surd(a''a''\sin2{T''}^2+b''b''\cos2{T''}^2)}\mathpunct{\raisebox{.5ex}{,}}
\end{aligned}\]
\noindent auch ist
\[\frac{\sin2T}{\surd(aa\sin T^2+bb\cos T^2)}
=\frac{\sin2T'}{\surd(a'a'\sin2{T'}^2+b'b'\cos2{T'}^2)}\mathpunct{\raisebox{.5ex}{.}}\]
\HistoricCitation{[Zwei Zettel in Fi Nr. 6, Kapsel 50.]}
\noindent [Erster Zettel]
\NumberedItem{11}
\[\begin{aligned}
a&=\mu(1+2xx+2x^8+2x^{18}+\text{etc.})^2=\mu fx\\[.5em]
b&=\mu(1-2xx+2x^8-2x^{18}+\text{etc.})^2=\mu fix\\[.5em]
c&=\mu(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+\text{etc.})^2=\mu\ldots
\end{aligned}\]
\[aa-bb=16cc\]
\[a+b=2a',\quad ab=b'b',\quad cc=a'c',\quad a-b=8c'\text{ etc.}\]
\noindent \(x\) ist die Grenze von
\[\frac ca,\quad\surd\frac{c'}{a'},\quad{}^4\!\surd\frac{c''}{a''},\quad{}^8\!\surd\frac{c'''}{a'''}\ldots\]
\noindent Ferner ist das ar.-geom.\ Mittel zwischen \(a\) und \(4c\)
\[=-\frac{\mu\pi}{2\log x}=\nu.\]
\par\bigskip\hfill\(29^*\)
\clearpage\SourceLeaf{235}\ArithmeticHead{228}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Es ist also
\[\log x=-\tfrac12\frac{\mu\pi}{\nu}\mathpunct{\raisebox{.5ex}{.}}\qquad\operatorname{Log}\frac{k\pi}2=9{,}8339041884.\]
\NumberedItem{12}
\par\indent Setzt man
\[\surd(aa\sin T^2+bb\cos T^2)=\Delta,\]
\[\int\frac{dT}{\Delta}=\frac\theta\mu\mathpunct{\raisebox{.5ex}{,}}\]
\noindent so erhält man \(\theta\) durch folgenden Algorithmus
\[\begin{aligned}
\operatorname{tg}T\surd\frac ab&=\operatorname{tg}T'\\[.5em]
\operatorname{tg}2T'\surd\frac{a'}{b'}&=\operatorname{tg}2T''\\[.5em]
\operatorname{tg}4T''\surd\frac{a''}{b''}&=[\operatorname{tg}]4T'''\\[.5em]
\operatorname{tg}8T'''\surd\frac{a'''}{b'''}&=[\operatorname{tg}]8T^{\mathrm{IV}}\\[.4em]
&\text{etc.}
\end{aligned}\]
\noindent Dann ist \(\theta=T^\infty.\)
\par\indent Man hat ferner:
{\small
\[\operatorname{tg}\tfrac12T=
\frac{x^{\frac14}\sin\frac12\theta-x^{\frac94}\sin\frac32\theta+x^{\frac{25}4}\sin\frac52\theta-\text{etc.}}
{x^{\frac14}\cos\frac12\theta+x^{\frac94}\cos\frac32\theta+x^{\frac{25}4}\cos\frac52\theta+\text{etc.}}\]
\[\operatorname{tg}T'=
\frac{x^{\frac12}\sin\theta-x^{\frac92}\sin3\theta+x^{\frac{25}2}\sin5\theta-\text{etc.}}
{x^{\frac12}\cos\theta+x^{\frac92}\cos3\theta+x^{\frac{25}2}\cos5\theta+\text{etc.}}\]
\[\operatorname{tg}2T''=
\frac{x\sin2\theta-x^9\sin6\theta+x^{25}\sin10\theta-\text{etc.}}
{x\cos2\theta+x^9\cos6\theta+x^{25}\cos10\theta+\text{etc.}}\mathpunct{\raisebox{.5ex}{.}}\]}
\ClosingRule
\clearpage\SourceLeaf{236}\ArithmeticHead{229}{R}{ZUR RECTIFICATION DER ELLIPSE.}
\par\indent Eine independente Rechnung ist folgende
\[\frac ab\operatorname{tg}T=\operatorname{tg}U\]
{\small
\[\begin{array}{ll}
\operatorname{tg}T'=\surd\operatorname{tg}T.\operatorname{tg}U,&U'=\tfrac12(T+U)\\[.5em]
\operatorname{tg}2T''=\surd\operatorname{tg}2T'.\operatorname{tg}2U',&U''=\tfrac12(T'+U')\\[.5em]
\operatorname{tg}4T'''=\surd\operatorname{tg}4T''.\operatorname{tg}4U'',&U'''=\tfrac12(T''+U'')
\end{array}\]}
\begin{center}u.s.w.\end{center}
\noindent Dann ist
\[T^\infty=U^\infty=\theta\]
{\small
\[\begin{aligned}
&\int\surd(aa\sin T^2+bb\cos T^2)dT\\
&\quad=\frac\theta\mu\bigl(a'a'-2(a''a''-b''b'')-(4a'''a'''-b'''b''')\ldots\bigr)\\[.5em]
&\qquad+\tfrac12(a-b)\sin2U'-\tfrac12(a'-b')\sin4U''\\[.4em]
&\qquad-\tfrac12(a''-b'')\sin8U'''-\tfrac12(a'''-b''')\sin16U^{\mathrm{IV}}\ldots
\end{aligned}\]}
\noindent [Zweiter Zettel]
\HistoricTitle{Zur Rectification der Ellipse.}
\NumberedItem{13}
\par\indent Es sei
\[\int\surd(aa\cos T^2+bb\sin T^2)dT=W.\]
\par\indent Man bilde die Reihe der arithm.-geom.\ Mittel
\[\begin{array}{r|ll}
a,b&aa-bb=16cc&cc=a'c'\\[.4em]
a',b'&a'a'-b'b'=16c'c'&c'c'=a''c''\\[.4em]
a'',b''&a''a''-b''b''=16c''c''&c''c''=a'''c'''\\[.4em]
\text{etc.}&\text{etc.}&\text{etc.}\\[-.4em]
\begin{array}{c}.\\[-.8em].\\[-.8em].\end{array}&&\\
{}[M(a,b)=]\quad\alpha&&
\end{array}\]
\noindent Man hat dann ferner zu setzen
\[\begin{array}{lll}
\dfrac{4\sin T}a=p&cp=\sin2u&p'=\dfrac p{\cos u^2}\\[.8em]
\dfrac{4\sin T'}{a'}=p'&c'p'=\sin2u'&p''=\dfrac{p'}{\cos{u'}^2}\\[.8em]
\dfrac{4\sin T''}{a''}=p''&c''p''=\sin2u''&\text{etc.}\\
\begin{array}{c}.\\[-.8em].\\[-.8em].\\[-.8em].\end{array}&\begin{array}{c}.\\[-.8em].\\[-.8em].\\[-.8em].\end{array}&
\end{array}\]
\clearpage\endgroup

\begingroup
\clearpage\SourceLeaf{237}\ArithmeticHead{230}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Dann ist, den letzten Wert von \(T=\theta\) gesetzt,
{\small
\[\begin{aligned}
W&=\frac\theta\alpha(a'a'-32c''c''-64c'''c'''-128c^{\mathrm{IV}}c^{\mathrm{IV}}\ldots)\\
&\quad+8c'\cos T\sin T'+16c''\cos T'\sin T''+32c'''\cos T''\sin T'''+\ldots\\[.8em]
&=\frac\theta\alpha(a'a'-32c''c''-64c'''c'''-128c^{\mathrm{IV}}c^{\mathrm{IV}}\ldots)\\
&\quad+2a'p'\cos T+4a''p''\cos T'+8a'''p'''\cos T''\ldots
\end{aligned}\]}
\par\indent Salv.\ factore const.
{\small\setlength{\arraycolsep}{6pt}
\[\begin{array}{r@{\;=\;}r@{}c@{}r|l}
a&302{,}78000&\quad&2{,}4811272&c\;\ldots\;0{,}7886597\\[.4em]
b&301{,}78000&\quad&2{,}4796904&c'\;\ldots\;9{,}0969100-10\\[.2em]\cline{1-2}\cline{4-4}\noalign{\vskip.2em}
a'&302{,}28000&\quad&2{,}4804094&c''\;\ldots\;5{,}7134110-10\\[.4em]
b'&302{,}27944&\quad&2{,}4804086&c'''\;\ldots\;8{,}9464130-20\\[.2em]\cline{1-2}\cline{4-4}\noalign{\vskip.2em}
\alpha&302{,}27977&\quad&2{,}4804090&
\end{array}\]}
\[\begin{array}{r@{\quad}r}
\text{Factor von }\theta\ldots&2{,}4804098\\[.4em]
\frac12\pi&0{,}1961199\\\cline{2-2}
\text{Erdquadrant}&2{,}6765297\\[.4em]
&7{,}0000000\\\cline{2-2}
\text{Factor Const.}&4{,}3234703\\[.4em]
&2{,}4811272\\\cline{2-2}
a&6{,}8045975
\end{array}\]
\noindent Also die Länge des Bogens
{\small
\[=\frac\theta{90^0}.10000000^{\mathrm m}+21060{,}580\cos T\sin T'+17{,}418\cos T'\sin T''.\]}
\NumberedItem{14}
\par\indent Die Winkel finden sich
\[\begin{array}{l|ll}
\sin2u=g\sin T&g\;\ldots\;8{,}9095925&h\;\ldots\;9{,}9992822\\[.4em]
&g'\;\ldots\;7{,}2185606&h'\;\ldots\;9{,}9999996\\[-.3em]
\sin T'=\dfrac{h\sin T}{\cos u^2}&g''\;\ldots\;3{,}8350620&h''\quad0
\end{array}\]
\clearpage\SourceLeaf{238}\ArithmeticHead{231}{R}{ZUR RECTIFICATION DER ELLIPSE.}
\noindent\begin{minipage}[t]{.33\linewidth}
\noindent Z.\ B.\ \(51.31.48=\varphi\)
\[\begin{array}{r}
0{,}09986\\[.4em]
00144\\\hline
\end{array}\]
\noindent \(38.33.46=T\)
\[\begin{array}{r@{\;}r}
\sin T&9{,}79475\\[.4em]
&8{,}90959\\[.4em]
&9{,}99928\\\cline{2-2}
&9{,}79403\\[.4em]
&28\\\cline{2-2}
\sin T'&9{,}79431\\[.4em]
T'=&38.31.0
\end{array}\]
\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.62\linewidth}
\noindent Man führe noch ein
\[\begin{aligned}
a\operatorname{tg}U&=b\operatorname{tg}T\\[.4em]
a'\operatorname{tg}U'&=b'\operatorname{tg}T'\\[.4em]
a''\operatorname{tg}U''&=b''\operatorname{tg}T''.
\end{aligned}\]
\noindent Dann ist:
\[\sin T'=\frac{\sin\frac12(T+U)}{\cos\frac12(T-U)}\]
{\small
\[\begin{aligned}
\cos U'&=\frac{a\sin T'}{a'\operatorname{tg}T}=\frac{b\sin T'}{a'\operatorname{tg}U}\\[.6em]
&=\frac{b'\sin T'}{a'\surd\operatorname{tg}T.\operatorname{tg}U}\\[.6em]
\cos T'&=\frac{\sin U'}{\surd\operatorname{tg}T.\operatorname{tg}U}\\[.6em]
b'\cos T'&=\frac{a\sin U'}{\operatorname{tg}T}\\[.6em]
b'\cos T'&=\frac{b\sin U'}{\operatorname{tg}U}
\end{aligned}\]}
\end{minipage}
\[\begin{aligned}
\frac{\cos(T+U)}{\cos T\cos U}&=\frac{\cos(T'+U')\cos(T'-U')}{\cos{T'}^2}\\[.9em]
\frac{\cos(T+U)}{\sin T\sin U}&=\frac{\cos(T'+U')\cos(T'-U')}{\sin{U'}^2}\\[.9em]
\frac{2\cos(T+U)}{\surd\sin2T.\sin2U}&=\frac{\cos(T'+U').\cos(T'-U')}{\cos T'.\sin U'}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\clearpage\endgroup

\begingroup
\NoSourceHead
\SourceLeaf{239}
\pdfbookmark[1]{Briefwechsel: Pfaff an Gauss, 24. November 1799}{orig-x1-correspondence-1}
\begin{center}\Large\bfseries\textls[120]{BRIEFWECHSEL.}\end{center}
\NumberedItem{1}
\begin{center}\large\bfseries\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt, 24. November 1799.\end{flushright}
\begin{center}Theuerster Freund\end{center}
\noindent\hspace*{1.2em}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\par
\noindent Nun noch ein paar Worte, soweit es die Kürze der Zeit gestattet, von den mathematicis, welche Ihr Brief enthält.\quad .\quad .\quad .\quad .\quad .

\par\indent Sehr interessant war mir die besondere Bemerkung, welche Sie über das arithm. geom. Mittel zwischen $1$ und $\surd2$ gemacht haben, wobey die Übereinstimmung gewiss nicht zufällig und isolirt ist, sondern noch mehr in sich schliessen wird. — So leicht das arithm. harm. Mittel zu finden und zu beweisen ist, so wenig scheint bey der ersten Ansicht klar zu seyn, wie das a. g. M. zu bestimmen sey. Ich hätte gewünscht, Musse zu haben, mich auf diese curiose Speculation einzulassen. Ich bin aber in diesem Winter zu sehr mit meinen Vorlesungen beschäftigt, so dass ich kaum Zeit genug haben werde, meine Abhandlung über die meth. tang. invers. vollends zum Druck ins reine zu bringen, welche ich auch inzwischen wieder ganz liegen lassen musste. Indessen habe ich doch der Versuchung nicht widerstehen können, eben jezt, da mich Ihr Brief wieder daran erinnerte, wenigstens einen Versuch zu machen, wovon ich doch ein paar Worte sagen will. Ich sezte (wodurch die Untersuchung nicht beschränkt wird) $a=1$, $b=1+x$; so wird
\[
a'=\surd(1+x),\quad b'=1+\tfrac12x.
\]
\clearpage
\ArithmeticHead{233}{R}{PFAFF AN GAUSS.}
\SourceLeaf{240}
\noindent Nun suchte ich überhaupt die $a$ und $b$ durch Reihen nach $x$ auszudrücken, und das Gesez der Coefficienten zu bestimmen.

\par\indent Es sei
\[
\begin{aligned}
a^n&=1+\alpha^n x+\beta^n x^2+\gamma^n x^3+\delta^n x^4\ldots\phantom{,}\\
b^n&=1+A^n x+B^n x^2+C^n x^3+D^n x^4\ldots,
\end{aligned}
\]
\noindent so ergeben sich 2 Reihen von Gleichungen für die Coëfficienten: die eine ist leicht:
\[
A^{n+1}=\frac{A^n+\alpha^n}{2};\quad
B^{n+1}=\frac{B^n+\beta^n}{2};\quad
C^{n+1}=\frac{C^n+\gamma^n}{2};\quad\text{etc.}
\]
\noindent bey der anderen ist wegen des Infinitinomii die Rechnung verwickelter, ich habe sie nicht weiter fortführen können, als bis $\delta$ und $D$, bin aber zweifelhaft, ob, was ich bis dahin fand, richtig ist, da ich zu eilig und unordentlich rechnete. Ich erhielt nehmlich für \textls[120]{jedes} $n$ (exc[eptis] exc[ipiendis])
\[
\alpha^n=A^n=\tfrac12;\quad
\beta^n=B^n=-\tfrac1{16};\quad
\gamma^n=C^n=\tfrac1{32};\quad
\delta^n=D^n=-\frac5{2.128}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Es wäre doch auffallend, dass von $a''$ und $b''$ an die Reihen wenigstens in den 5 ersten Gliedern übereinstimmen. Ich wäre neugierig zu wissen, wie es weiter geht, was sich für ein Gesez ergibt, ob etwa für $n=\infty$ die Reihe sich summiren lässt, wenigstens für gewisse Werthe von $x$. Aber die Zeit hat kaum zugereicht, so weit zu rechnen, und fast wäre mir die Zeit zu kurz geworden, um noch an Sie zu schreiben.

\par\indent Ich werde übrigens diese Aufgabe bey mehrerer Musse nicht aus dem Sinn verliehren, ob gleich diese Untersuchung, die weiter führen kann, bey Ihnen in guten Händen ist. — Erhalten Sie ferner Ihre freundschaftlichen, mir sehr schätzbaren Gesinnungen
\begin{flushright}
Ihrem ergebensten Fr[eunde]\\
\textsc{J. F. Pfaff.}\}
\end{flushright}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{234}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{241}
\pdfbookmark[1]{Pfaff an Gauss, 8. Dec. 1800}{orig-x1-correspondence-2}
\NumberedItem{2}
\begin{center}\large\bfseries\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\begin{center}\{Theuerster Freund!\end{center}
\par\indent Ich sage Ihnen meinen herzlichen Dank für Ihren freundschaftlichen Brief, dessen Inhalt mir sehr interessant gewesen ist\quad .\quad .\quad .\quad .

\par\indent Ihr Problem vom dem lezten Gliede der Reihe
\[
a,\ b,\ \left[\frac{a+b}{2},\ \surd\frac{b(a+b)}{2},\ \frac{a+b+\surd2b(a+b)}{4}\right],\ldots
\]
\noindent hat mir recht wohl gefallen. Als ich gestern Mittag Ihr Paket erhielt, nahm ich mir vor, die Auflösung bis nach Beendigung eines Geschäfts zu verschieben, das mir jezt zur Last fällt\quad .\quad .\quad .\quad .\quad .\quad Indessen gestern Abend, als ich zu Haus kam, konnte ich mich nicht enthalten, das Problem näher anzusehen\quad .\quad .\quad .\quad .\quad .,\quad und fand auch sehr bald die Auflösung,\quad .\quad .\quad .\quad .\quad Es ist nehmlich
\[
f(a,b)=\frac{\surd(b^2-a^2)}{\operatorname{Arc}\cos\dfrac ab}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent oder (für $b<a$),
\[
=\frac{\surd(a^2-b^2)}{\log\left(\dfrac{a+\surd(a^2-b^2)}b\right)}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Ist $a=1$, $b=\sec\omega$, so wird
\[
f(1,\sec\omega)=\frac{\operatorname{tang}\omega}{\omega}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent welches im Kreis durch eine einfache Construction dargestellt werden kann. Ferner ist
\[
\log\left(\frac{1+u}{1-u}\right)=\frac{2u}{f(1,\surd(1-u^2))}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Für $a=1$, $b=\sin\omega$ ist
\[
f(1,\sin\omega)=\frac{\cos\omega}{\log\operatorname{tg}\tfrac12\omega}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent .\quad .\quad .\quad .\quad .\quad Für das versiegelte Billet und für das mir dadurch verschaffte
\clearpage
\ArithmeticHead{235}{R}{PFAFF AN GAUSS.}
\SourceLeaf{242}
\noindent Vergnügen bin ich Ihnen sehr verbunden. Ich schicke Ihnen das Billet hierbey zurück: ob ich gleich, wie natürlich, nicht zweifeln kann, dass unsere Auflösungen übereinstimmen, so würde es mich doch freuen, wenn Sie mir gelegentlich das Billet wieder zum Andenken zurückschickten.\quad .\quad .\quad .\quad .

\par\indent Fast hätte ich vergessen, Ihnen im voraus zu Ihrer Entdeckung Glück zu wünschen. Mir ist es besonders lieb, dass die h[öhere] Arithmetik mehr mit der Analysis in Verbindung gebracht ist, da ich durch frühe Verwöhnung immer mehr und lieber mit Buchstaben als mit Zahlen zu thun gehabt habe.

\par\indent Schenken Sie ferner Ihr freundschaftliches Andenken
\begin{flushright}Ihrem ergebensten Freund\end{flushright}
\noindent\begin{tabular*}{\linewidth}{@{\hspace{1.2em}}l@{\extracolsep{\fill}}r@{}}
Helmstedt&\textsc{J. F. Pfaff.}\\
8. Dec. 1800.&
\end{tabular*}
\begin{center}\textls[120]{Nachschrift.}\end{center}
\par\indent Zu meinem vorigen Brief an Sie, th[eurer] Fr[eund], folgt hiebey noch ein kleines Supplement, aus Veranlassung einer Bemerkung, die Ihnen gewiss auch nicht wird entgangen seyn.\quad .\quad .\quad .\quad .

\par\indent Wird bey der Reihe $a,b\ldots$ in Ihrem Gesez bloss das geändert, dass zuerst das geometrische, und dann das arithm. Mittel genommen wird, so ist
\[
f'(a,b)=\frac{\surd(ab-b^2)}{\operatorname{Arc}\cos\surd\dfrac ba}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent wie schon daraus folgt, dass $f'(a,b)=f(b,\surd ab)$. Wenn bey Ihrem \textls[120]{arithm.-}\linebreak\textls[120]{geometrischen Mittel} eine ähnliche Verwechslung gemacht wird, so ist $M'(a,b)=M(b,a)$: wie unmittelbar erhellt, weil dort auch das $3^{\mathrm{te}}$ und $4^{\mathrm{te}}$ Glied bloss verwechselt sind. Ich gestehe indessen, dass ich diese beyden leichten Bemerkungen nicht zuerst auf dem einfachsten Weg gemacht habe\textsuperscript{*)}.
\begin{center}C[etera] ut in literis.\end{center}
\begin{flushright}\textsc{J. Fr. Pf.}\}\end{flushright}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent\textsuperscript{*)}sonderbar, dass mir nicht gleich einfiel, dass bei dem arithm.-geom. M. die erwähnte Verwechslung gar keinen Unterschied macht, wo dann auch natürlich $M(b,a)=M(a,b)$.
\par\endgroup
\smallskip\noindent\small $30^{*}$
\clearpage
\endgroup

\begingroup
\ArithmeticHead{236}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{243}
\pdfbookmark[1]{Anhang zu [2.]: Schumachers Gaussiana}{orig-x1-correspondence-2-appendix}
\HistoricTitle{Anhang zu [2.]}
\HistoricCitation{[Aus H. C. \textsc{Schumachers} Tagebuch \textit{Gaussiana}, Göttingen, November 1808.]}
\par\indent \{$A$ und $B$ sein zwei beliebige Grössen; man bilde eine Reihe, in der alle folgenden Glieder wechselweise aus dem arithmetischen und geometrischen Mittel der zwei vorher gehenden bestehen, also so:
\[
a,\ b,\ \frac{a+b}{2},\ \surd\frac{ab+b^2}{2},\ \frac{a+b+\surd2b(a+b)}4,\ldots\}
\]
\ClosingRule
\begin{flushright}\small
\{Erhalten von \textsc{Gauss} den $2^{\mathrm{ten}}$\\
December 1808 Göttingen\\
H. C. S.\}
\end{flushright}
\par\indent Man bestimme $t$ und $u$ so, dass die erste Grösse $A$ (die grössere) $=\dfrac{tt+1}{tt-1}u$, die andre Grösse $B$ (die kleinere) $=\dfrac{2t}{tt-1}u$ wird. Es wird also
\[
\begin{aligned}
A'&=\tfrac12(A+B)=\frac{tt+2t+1}{tt-1}.\frac u2\\[.6em]
B'&=\frac{t+1}{tt-1}.u\surd t
\end{aligned}
\]
\noindent werden, oder
\[
A'=\frac{t+1}{t-1}.\frac u2\qquad B'=\frac{2\surd t}{t-1}.\frac u2\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Hieraus ist klar, dass wenn man $t=t't'$, $u=2u'$ setzt,
\[
A'=\frac{t't'+1}{t't'-1}u'\qquad B'=\frac{2t'}{t't'-1}u'
\]
\noindent wird, welche Ausdrücke denen für $A$ und $B$ ganz analog sind.

\par\indent Es ist aber klar, dass wenn man ferner
\[
\begin{array}{ll}
t'=t''t''&u'=2u''\\
t''=t'''t'''&u''=2u'''\\
\multicolumn{2}{c}{\text{etc.}}
\end{array}
\]
\noindent macht, $A''$, $B''$ eben so durch $t''$, $u''$ und $A'''$, $B'''$ eben so durch $t'''$, $u'''$ bestimmt werden, wie $A$, $B$ durch $t$, $u$, also allgemein
\clearpage
\ArithmeticHead{237}{R}{\scriptsize AUS SCHUMACHERS GAUSSIANA.}
\SourceLeaf{244}
\GaussNewcommand{\IndexStrokeRoot}[1]{{}^{\underline{#1}}\!\surd}
\[
A^n=\frac{\IndexStrokeRoot{2^{n-1}}t+1}{\IndexStrokeRoot{2^{n-1}}t-1}.\frac u{2^n}
\qquad
B^n=\frac{\IndexStrokeRoot{2^n}t}{\IndexStrokeRoot{2^{n-1}}t-1}.\frac u{2^{n-1}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Nun ist für $i=\infty$
\[
i({}^i\!\surd t-1)=\log\operatorname{hyp}t
\]
\noindent und also für $n=\infty$
\[
B^\infty=\frac u{\log t}=A^\infty.
\]
\noindent Zur Bestimmung von $t$ und $u$ hat man übrigens $B(tt+1)=2At$ oder
\[
t=\frac AB+\surd\left(\frac{AA}{BB}-1\right)
\]
\noindent wenn für $t$ die grössere Wurzel genommen wird, also
\[
u=\surd(AA-BB)
\]
\[
A^\infty=B^\infty=\frac{\surd(AA-BB)}{\log\left\{\dfrac AB+\surd\left(\dfrac{AA}{BB}-1\right)\right\}}\mathpunct{\raisebox{.5ex}{.}}
\]
\clearpage
\endgroup

\begingroup
\ArithmeticHead{237}{R}{\scriptsize AUS SCHUMACHERS GAUSSIANA.}
\SourceLeaf{244b}
\pdfbookmark[1]{[3.] Gauss an Bessel, 3. September 1805}{orig-x1-correspondence-3}
\NumberedItem{3}
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Braunschweig, den 3. September 1805.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 10—14.]}
\noindent .\quad .\quad .\quad .\quad .\quad .\quad Sie haben mir gütigst erlaubt, zuweilen bei meinen astronomischen Arbeiten Ihre bereitwillige Gefälligkeit in Anspruch zu nehmen: schon einmal haben Sie die Freundschaft gehabt, eine beschwerliche Rechnung für mich zu übernehmen, und schon wieder bin ich so frei, Ihnen eine neue zuzumuthen. Ich habe mich schon seit einiger Zeit mit Perturbationsrechnungen beschäftigt, wo ich hauptsächlich zum Behuf von Planeten wie Pallas und Juno, die eine starke Excentricität oder Neigung haben, mir eine eigne Methode ausgedacht habe, bei der allerdings viel, sehr viel Arbeit ist, der aber dies nicht zum Vorwurf gereichen kann, da, meinem Urtheile nach, alle bisherigen Methoden in einem solchen Falle ganz unzulänglich sind. Etwas Charakteristisches bei dieser Methode ist es, dass die Entwickelung
\clearpage
\ArithmeticHead{238}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{245}
\noindent der Coefficienten eines solchen Ausdruckes
\[
\begin{aligned}
(aa+a'a'-2aa'\cos\varphi)^{-\frac12}
&=\tfrac12 A^0+A'\cos\varphi+A''\cos2\varphi\\
&\qquad{}+A'''\cos3\varphi\ \text{etc.}
\end{aligned}
\]
\noindent nicht wie bei den bisher üblichen Methoden bloss für Einen bestimmten Werth von $a,a'$ sondern für eine grosse Menge verschiedener Werthe erforderlich werden. Z. B. Bei einer Rechnung, die ich für die Ceres\textsuperscript{[*)]} unternommen habe, habe ich 50 gebraucht; bei Pallas und Juno werden noch mehrere erforderlich sein.

\par\indent Nun bin ich im Besitz von besonderen, zum Theil auf ganz heterogen scheinende Untersuchungen gegründeten Kunstgriffen, jene Coefficienten mit sehr grosser Geschwindigkeit zu bestimmen. Indess macht die grosse Menge doch immer die Arbeit beschwerlich und ich habe es daher [vor], zumal da für jeden Planeten die Arbeit mehrere Male (mit den successive verbesserten Elementen) wird gemacht werden müssen, ein für allemal eine Tabelle zu berechnen, mit deren Hülfe man dann \textls[120]{mit sehr geringer Arbeit} die gesuchten Coefficienten angeben könne, und bei dieser Gelegenheit bin ich so unbescheiden, mir in Etwas Ihre Unterstützung auszubitten.

\par\indent Begreiflich darf die Tafel nicht $A^0,A'$ etc. selbst angeben, weil sie sonst doppelte Eingänge haben müsste. Hingegen zu $aA^0,aA',aA''$ etc. oder $a'A^0,a'A',a'A''$ etc. braucht man nur Einen Eingang, da diese Grössen bloss Functionen von $\dfrac a{a'}$ sind. Es ist nicht schwer, $\dfrac a{a'}=f$ gesetzt (in der Vorauss[etzung] $a<a'$), folgende Reihen zu entwickeln:
\[
\begin{aligned}
\tfrac12 a'A^0&=1+\frac14ff+\frac14.\frac9{16}f^4+\frac14.\frac9{16}.\frac{25}{36}f^6+\text{etc.}\\[.7em]
&=1+\frac12.\frac12ff+\frac{1.3}{2.4}.\frac{1.3}{2.4}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{1.3.5}{2.4.6}f^6+\text{etc.}\\[.7em]
\tfrac12 a'A'&=\frac12 f\Bigl(1+\frac12.\frac34ff+\frac{1.3}{2.4}.\frac{3.5}{4.6}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{3.5.7}{4.6.8}f^6+\text{etc.}\Bigr)\\[.7em]
\tfrac12 a'A''&=\frac12.\frac34ff\Bigl(1+\frac12.\frac56ff+\frac{1.3}{2.4}.\frac{5.7}{6.8}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{5.7.9}{6.8.10}f^6+\text{etc.}\Bigr)
\end{aligned}
\]
\centerline{etc.}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) In der Handschrift steht hier und im folgenden auch für Pallas und Juno das entsprechende Zeichen.]\par\endgroup
\clearpage
\ArithmeticHead{239}{R}{GAUSS AN BESSEL.}
\SourceLeaf{246}
\noindent Ferner ist bekannt, dass folgende Gleichungen Statt finden:
\[
\begin{aligned}
A^0-2\left(f+\frac1f\right)A'+3A''&=0\\[.6em]
3A'-4\left(f+\frac1f\right)A''+5A'''&=0\\[.6em]
5A''-6\left(f+\frac1f\right)A'''+7A^{\mathrm{IV}}&=0\ \text{etc.}
\end{aligned}
\]
\noindent Gewöhnlich berechnet man $A^0$ und $A'$ aus obigen Reihen und dann daraus vermittelst eben gedachter Formeln $A''$, $A'''$, $A^{\mathrm{IV}}$ etc. Allein diess Verfahren ist zu meinem Zwecke unbrauchbar, »denn wenn $A^0$ oder $A'$ nur etwas weniges\newline
»fehlerhaft sind z. B. nur um 1 in der $7^{\mathrm{ten}}$ Decimale, so werden die daraus\newline
»bei $A''$, $A'''$ etc. entspringenden Fehler immer grösser, beinahe in Geometrischer\newline
»Progression, diess ist desto beträchtlicher, je kleiner $f$ ist, und man kann für\newline
»die entfernteren Coefficienten, z. B. für $A^{\mathrm X}$, welcher bei Pallas wol nöthig\newline
»sein kann, \textls[120]{ganz und gar falsche} Werthe erhalten.« Diese Bemerkung ist meines Wissens noch nicht gemacht, aber von Wichtigkeit. Ich habe daher auf eine ganz andere Methode gedacht, wo ich die Logarithmen selbst von $A^{\mathrm X}$ bis auf die $6^{\mathrm{te}}$ Ziffer mit den gewöhnlichen Logarithmen Tafeln genau erhalte. Ehe ich diese erkläre, bemerke ich noch, dass ich nicht $a'A^0,a'A',a'A'',a'A'''$ etc. in meiner Tafel ansetze. 1) sind mir zu meinen Zwecken die Logarithmen angemessener, 2) würden die Logarithmen von diesen Grössen zu stark sich ändern und das Interpoliren zu beschwerlich machen. Ich habe es vielmehr am dienlichsten gefunden, die Logarithmen von
\[
\begin{aligned}
A^0\surd(a'a'-aa)&=B^0\\[.5em]
\frac{A'}f\surd(a'a'-aa)&=B'\\[.5em]
\frac{A''}{ff}\surd(a'a'-aa)&=B''\\[.5em]
\frac{A'''}{f^3}\surd(a'a'-aa)&=B'''\ \text{etc.}
\end{aligned}
\]
\noindent anzusetzen, und zum Argumente der Tafel den Winkel zu nehmen $(=W)$, dessen Tangente $\dfrac a{a'}=f$ ist. Die Tafel selbst soll von Minute zu Minute gehen und zwar fürs erste so weit als für die drei neuen Planeten zureicht, nemlich von $17^0$ bis $35^0$. Natürlich aber berechne ich die Tafel nicht un-
\clearpage
\ArithmeticHead{240}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{247}
\noindent mittelbar von Minute zu Minute, sondern Anfangs nur von $32'$ zu $32'$ und weiterhin von $16'$ zu $16'$ (nämlich von $33^0$ an), das übrige findet sich dann eben so genau durch eigne Interpolations Methoden.

\par\indent Ich habe demnach nach meinem Zuschnitte nöthig\newline
die Logarithmen von $B^0,B',B''\ldots B^{\mathrm X}$ für die Werte von $W$
\[
\begin{gathered}
16^0\,20',\quad16^0\,52',\quad17^0\,24'\ .\ .\ .\ .\ .\ 32^0\,20',\\
32^0\,36',\quad32^0\,52'\ .\ .\ .\ .\ .\ 36^0\,4'
\end{gathered}
\]
\noindent zusammen für 45 Werthe. Nun nehme ich über mich selbst
\begin{list}{}{\leftmargin=3em\itemsep=0pt\parsep=0pt\topsep=.5em}
\item[1)] das ganze Interpolationsgeschäft
\item[2)] die ganze Rechnung für die 17 letzten Werthe
\item[3)] die Berechnung von $B^0$ und $B'$ für die 28 ersten
\end{list}
\noindent und ersuche Sie zu übernehmen die Berechnung der übrigen Coefficienten für die 28 ersten Werthe, von $16^0\,20'$ bis $30^0\,44'$ inclus[ive].

\par\indent Meine Berechnungsmethode ist nun folgende.

\par\indent Ich setze
\GaussNewcommand{\BesselMoon}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1cm,y=1cm]\draw[line width=.35pt] (.12,.16) .. controls (-.16,.16) and (-.16,-.16) .. (.12,-.16) .. controls (-.05,-.12) and (-.05,.12) .. cycle;\end{tikzpicture}}}}}
\[
\left.\begin{aligned}
B^0&=2N^0B'(1+ff)\\
3B'&=4N'B''(1+ff)\\
5B''&=6N''B'''(1+ff)\\
7B'''&=8N'''B^{\mathrm{IV}}(1+ff)\\
&\qquad\text{etc.}
\end{aligned}\right\}\ (\odot)
\]
\noindent dadurch wird
\[
\left.\begin{aligned}
N^0&=1-\frac98\left(\frac f{1+ff}\right)^2\frac1{N'}\\[.6em]
N'&=1-\frac{25}{24}\left(\frac f{1+ff}\right)^2\frac1{N''}\\[.6em]
N''&=1-\frac{49}{48}\left(\frac f{1+ff}\right)^2\frac1{N'''}\\
&\qquad\text{etc.}
\end{aligned}\right\}\ (\BesselMoon)
\]
\par\indent Man kann vermittelst dieser Formel $N^0,N',N''$ etc. durch continuirliche Brüche leicht darstellen; allein folgender Ausdruck, auf den ich gekommen bin, ist noch viel brauchbarer:
\clearpage
\ArithmeticHead{241}{R}{GAUSS AN BESSEL.}
\SourceLeaf{248}
\[
\frac1{N^n}=\cfrac{1+ff}{1-\cfrac{\frac1{(2n+3)^2-1}ff}{1-\cfrac{\frac{(2n+3)^2}{(2n+5)^2-1}ff}{1-\cfrac{\frac9{(2n+7)^2-1}ff}{1-\cfrac{\frac{(2n+5)^2}{(2n+9)^2-1}ff}{1-\cfrac{\frac{25}{(2n+11)^2-1}ff}{1-\cfrac{\frac{(2n+7)^2}{(2n+13)^2-1}ff}{1-\text{etc.}}}}}}}}
\]
\noindent wo das alternirende Gesetz offenbar genug ist. Folglich wird
\[
(1+ff)N^{\mathrm X}=1-\cfrac{\frac1{528}ff}{1-\cfrac{\frac{529}{624}ff}{1-\cfrac{\frac9{728}ff}{1-\cfrac{\frac{625}{840}ff}{1-\cfrac{\frac{\mathbf{25}}{\mathbf{960}}\mathbf{ff}}{1-\cfrac{\frac{\mathbf{729}}{\mathbf{1088}}\mathbf{ff}}{1-\cfrac{\frac{\mathbf{49}}{\mathbf{1224}}\mathbf{ff}}{1-\text{etc.}}}}}}}}
\]
\noindent Sie können hier ohne Bedenken die rothen\textsuperscript{[*)]} Grössen ganz vernachlässigen, da sie kaum eine Einheit in der $7^{\mathrm{ten}}$ Decimale machen können. Ich habe bei den letzten Werthen von $W$ noch ein Paar mehr genommen.

\par\indent Nun, vermittelst dieser Formel berechne ich $\log N^{\mathrm X}$, daraus nach der Formel $(\BesselMoon)$ rückwerts $N^{\mathrm{IX}},N^{\mathrm{VIII}}\ldots N^0$, welche alle bis auf die $7^{\mathrm{te}}$ Decimale zuverlässig werden. Ferner berechne ich nach einer eigenthümlichen äusserst bequemen Methode, die ich Ihnen in der Folge gern auch mittheile, $\log B^0$ und $\log B'$ (letztern bloss der Controle wegen), und Endlich aus $\log B^0$ und den Log[arithmen] von $N^0,N'\ldots N^{\mathrm{IX}}$ vermittelst der Formeln $(\odot)$ die Log[a-
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) Die in der Handschrift mit roter Tinte geschriebenen Zahlen und Buchstaben sind hier fett gedruckt.]\par\endgroup
\smallskip\noindent\small X 1.\hfill31\normalsize
\clearpage
\ArithmeticHead{242}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{249}
\noindent rithmen] von $B',B''\ldots B^{\mathrm X}$; der Logarithmus von $B'$ darf von dem auf dem andern Wege gefundenen nur höchstens um 2 in der $7^{\mathrm{ten}}$ Stelle differiren, in welchem Falle ich, um $B''$ daraus abzuleiten, gewöhnlich das Mittel nehme; ist der Unterschied 1, so ziehe ich den letztgenannten vor, ist er grösser, so liegt gewiss entweder in der einen oder der anderen Rechnung ein Fehler.
\par\noindent .\quad .\quad .\quad .\quad .
\clearpage
\endgroup

\begingroup
\ArithmeticHead{242}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{249b}
\pdfbookmark[1]{[4.] Schumacher an Gauss, 2. April 1808}{orig-x1-correspondence-4}
\NumberedItem{4}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 1.]}
\par\indent \{Sie werden sich, verehrter Herr Professor! über die Zuschrift eines Unbekannten wundern, vielleicht sie etwas zu dreist finden. Ehe Sie aber mich verurtheilen, bitte ich den Brief auszulesen; ich hoffe Sie werden dann selbst gestehen, dass ich in der Sache mich nur an Sie wenden konnte.

\par\indent Vor ungefähr 10 Jahren gab ein Spanier \textsc{Pedrayes} allen Mathematikern eine Differentialgleichung zu integriren auf, die in den Gött. Anz. und \textsc{Hindenburg}’s Archiv\textsuperscript{[*)]} abgedruckt ist. \textsc{Pfaff} hat sie nur für \textls[120]{einen besonderen} Fall integrirt (so viel ich noch erinnere setzt er die beyden Veränderlichen gleich), sonst ist meines Wissens gar nichts geschehen, so ungeheuer es auch scheinen mag, dass, da Sie, \textsc{Laplace}, \textsc{Lagrange} leben, ein Fremder solche Männer vergeblich ausfordern darf. Freilich sagt er, dass neue Methoden, Methoden die er erfunden, dazu erforderlich wären, aber kann er nicht durch Umwege erreicht haben, wozu man auf kürzerem Wege hätte kommen können? Und was er erfunden hat, kann es nicht nacherfunden werden? Ich gestehe Ihnen, wie ich voriges Jahr zufällig das Stück von \textsc{Hindenburg} in die Hand bekam, und daraus diese Umstände erfuhr, überlief mich ein Schauder, das Blut kochte mir, und in demselben Augenblick fasste ich den Entschluss (lächeln Sie immer) mich ganz der Mathematik zu widmen, zu der ich schon als Knabe mich hingerissen fühlte, und die ich seit der Zeit ohne Lehrer
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) Göttingische gelehrte Anzeigen 1798, 37. Stück, S. 361, \textsc{Hindenburgs} Archiv der r. u. a. Mathematik, Heft 9, 1799, S. 85.]\par\endgroup
\clearpage
\ArithmeticHead{243}{R}{SCHUMACHER AN GAUSS.}
\SourceLeaf{250}
\noindent durch Selbststudium verfolgt habe. — Ich hatte hier Gelegenheit mit dem Generale der spanischen Truppen, dem Marquis von \textsc{Romaña} bekannt zu werden, und habe von ihm das Versprechen erhalten, er werde mir \textsc{Pedrayes} eigne Auflösung schaffen.

\par\indent Kaum hatte ich das Versprechen erhalten, so dachte ich an Sie. Gewiss, Herr Professor, Sie können die Aufgabe lösen, wenn Sie wollen! Wie ehrenvoll wäre es für Deutschland, wenn Sie \textls[120]{unser Stolz}, ehe die Auflösung vielleicht aus Spanien kömmt, sie hier gäben!

\par\indent Wollten Sie mich durch ein paar Zeilen benachrichtigen, ob Sie von Ihrer kostbaren Zeit, hiezu einige Stunden abbrechen wollen, so würden Sie mich unendlich verbinden.
\par\indent Mit der unbegränztesten Hochachtung
\begin{flushright}
Ihr ergebenster\par\medskip
\textsc{Schumacher},
\end{flushright}
\noindent\begin{minipage}[t]{.40\linewidth}Altona, den 2. April 1808.\end{minipage}\hfill\begin{minipage}[t]{.58\linewidth}\raggedleft
(Dr. der Rechte, Palmaillenstrasse\\
im Hause der Conferenzräthin \textsc{Schumacher}.)\}
\end{minipage}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{243}{R}{SCHUMACHER AN GAUSS.}
\SourceLeaf{250b}
\pdfbookmark[1]{[5.] Gauss an Schumacher, 17. September 1808}{orig-x1-correspondence-5}
\NumberedItem{5}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 2.]}
\par\indent Vor allen Dingen muss ich Sie, mein theuerster Herr Doctor, um Vergebung bitten, dass ich Ihre verehrte Zuschrift vom $2^{\mathrm{ten}}$ May\textsuperscript{[*)]} so lange unbeantwortet gelassen habe. Die Sünde des Aufschiebens wird so leicht zur Gewohnheit, wenn man öfters mit Arbeiten beschäftigt ist, die den grössten Theil unsrer Zeit in Anspruch nehmen.

\par\indent Was die von Ihnen erwähnte Aufgabe betrifft, so muss ich Ihnen aufrichtig gestehen, dass ich bisher es noch nicht habe über mich gewinnen können, sie zum Gegenstande einer besondern ernstlichen Untersuchung zu machen. Ich habe die Unart, \textls[120]{ein lebhaftes} Interesse bei mathematischen Gegenständen nur da zu nehmen, wo ich sinnreiche Ideenverbindungen und durch Eleganz oder Allgemeinheit sich empfehlende Resultate ahnen darf,
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) So in der Handschrift; richtig wäre \textls[120]{April}.]\par\endgroup
\smallskip\noindent\hfill\small $31^{*}$\normalsize
\clearpage
\ArithmeticHead{244}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{251}
\noindent und wenn ich offenherzig sprechen soll, muss ich erklären, dass mich so etwas aus jenem Problem nicht angesprochen hat. Es kann wol seyn, dass ich irre, und dass wirklich an \textsc{Pedrayes} Problem mehr ist, als man aus seiner Exposition schliessen kann, aber aller Wahrscheinlichkeit nach lässt sich wol nicht viel von jemand erwarten, der sein Problem so verworren vorträgt, dass man den Sinn nur errathen muss. Übrigens weiss ich kaum, ob sie der Aufl[ösung] des H. Prof. \textsc{Pfaff} nicht Unrecht thun, wenn Sie sagen, dass er die Gleichung nur für einen besonderen Fall integrirt habe: wenn \textsc{Pfaff} den Sinn der Aufgabe errathen hat, so ist die wahre Pointe der Aufgabe nicht das Integriren, sondern das Angeben einer Gleichung zwischen $x$ und $u$, bei der jene Diff[erential]-Gleichung sich algebr[aisch] integriren lässt, und wenn es eine andere Aufl[ösung] gibt, als die des Hrn. \textsc{Pfaff}, so scheint es wird dieselbe bloss in der Aufstellung \textls[120]{einer andern} Relation zwischen $x$ und $u$ bestehen als der einfachsten $x=u$, z. B. vielleicht in einer ähnlichen wie $xx+uu=1$\textsuperscript{[*)]}.

\par\indent Vielleicht wäre ich im Besitz von Wahrheiten, die zur Entscheidung dieser Sache dienen könnten. Mir ist bei der Integralrechnung immer das weit weniger interessant gewesen, wo es nur auf Substituiren, Transformiren etc. kurz auf einen gewissen geschickt zu handhabenden Mechanismus ankommt, um Integrale auf algebraische oder Logarithmische oder Kreisfunctionen zu reduciren, als die genauere tiefere Betrachtung solcher Transcendenten Functionen, die sich auf jene nicht zurückführen lassen. Mit Kreisfunctionen und Logarithmischen wissen wir jetzt umzugehen, wie mit dem 1 mal 1, aber die herrliche Goldgrube, die das Innere der höheren Functionen enthält, ist noch fast ganz Terra Incognita. Ich habe darüber ehemals sehr viel gearbeitet und werde dereinst ein eignes grosses Werk darüber geben, wovon ich bereits in meinen \textit{Disquiss. arithm.} p. 593\textsuperscript{[**)]} einen Wink gegeben habe. Man geräth in Erstaunen über den überschwenglichen Reichthum an neuen höchst interessanten Wahrheiten und Relationen, die dergleichen Functionen darbieten (wohin u. a. auch diejenigen gehören, mit denen die Rectification der Ellipse und Hyperbel zusammenhängt). Es könnte wol sein, dass gerade aus diesen
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Die Handschrift hat $xx+yy=1$; in der Aufgabe des \textsc{Pedrayes} heissen die beiden Veränderlichen $x$ und $u$.]\par
\noindent [**) Art. 335, Werke I, S. 412—413.]\par\endgroup
\clearpage
\ArithmeticHead{245}{R}{GAUSS AN SCHUMACHER.}
\SourceLeaf{252}
\noindent Untersuchungen die Beantwortung der \textsc{Pedrayes}-Aufgabe sich entnehmen liesse, vorausgesetzt, dass sie eine Auflösung zulässt, die wirklich einen Werth hat: allein wenn ich auch klarer sähe, dass die ganze Aufgabe zu etwas führen könnte, als dies bis jetzt der Fall ist, würde ich doch jetzt von dieser Untersuchung abstrahiren müssen, da ich mich erst dann in diese weitaussehende Materie wieder hinein werfen werde, wenn ich an die Ausarbeitung jenes grossen Werks werde denken können. Dazu bin ich aber jetzt noch mit zu vielen andern mir nicht minder interessanten Untersuchungen überhäuft.

\par\indent Sollten Sie des Hrn. \textsc{Pedrayes} Auflösung erhalten haben, so würden Sie mich immer sehr durch die Mittheilung verbinden, und es würde mich gewiss innigst freuen, wenn ich finden würde, dass ich mir eine falsche Vorstellung von seiner Aufgabe gemacht habe. Haben Sie sie freilich bis jetzt noch nicht, so werden Sie sie schwerlich jetzt durch den Marquis \textsc{de Romana} erhalten.

\par\indent Von meinem Werke über die Bewegung der Himmelskörper\textsuperscript{[*)]} sind leider erst 17 Bogen, also etwa ${}^3\! /\! {}_5$ des Ganzen fertig. Ich hoffe, dass auf den Novbr. der Druck vollendet seyn wird.

\par\indent Wird die von Ihnen angekündigte Bearbeitung von \textsc{Carnot}, \textit{Géométrie de Position} [Paris, An XI-1803\textsuperscript{**)}] bald erscheinen?

\par\indent Mit ausgezeichneter Hochachtung habe ich die Ehre zu beharren
\begin{flushright}Ew. Wohlgeboren\par\medskip ergebenster Diener\end{flushright}
\noindent Göttingen, d. 17. September 1808.\hfill\textsc{C. F. Gauss.}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) \textit{Theoria motus corporum coelestium}, Hamburgi 1809, Werke VII, 1906, S. 1 ff.; vergl. in Bezug auf den Druck dieses Werkes die Briefe von \textsc{Gauss} an \textsc{Olbers}, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 396, 409, 414, 419, 422, 431.]\par
\noindent [**) Siehe: L. N. M. \textsc{Carnot}, \textit{Geometrie der Stellung}, aus dem Französischen übersetzt mit Anmerkungen von H. C. S. \textsc{Schumacher}, I, II, Altona 1808—1810.]\par\endgroup
\clearpage
\endgroup

\begingroup
\ArithmeticHead{245}{R}{GAUSS AN SCHUMACHER.}
\SourceLeaf{252b}
\pdfbookmark[1]{[6.] Schumacher an Gauss, 5. April 1816}{orig-x1-correspondence-6}
\NumberedItem{6}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}. Kopenhagen, d. $5^{\mathrm{ten}}$ April 1816.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 123—124.]}
\noindent .\enspace .\enspace .\enspace .\quad \{Ein Landsmann von Ihnen ist hier Professor der Mathematik. Er heisst \textsc{Degen}. Vor einiger Zeit sagte er mir, er beschäftige sich schon seit-
\clearpage
\ArithmeticHead{246}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{253}
\noindent dem er \textsc{Tetens} Schüler sei, mit gewissen Mediis arithmetico-geometricis, die von den Ihrigen verschieden sind. Er nimmt nemlich zwei Grössen, von denen $a$ die grössere, $b$ die kleinere seyn soll (die Stelle ist gleichgültig)
\[
\begin{array}{llll}
a,&\tfrac12(a+b)=a',&\tfrac12(a'+b')=a'',&\text{u. s. w.}\\[4pt]
b,&\surd ab=b',&\surd a'b'=b'',&\text{u. s. w.}
\end{array}
\]
\par\indent Er selbst weiss nur, dass diese Reihe einen Limes hat, den man bald findet. Ich habe mich sehr mit diesem Limes beschäftigt und bin jetzt so glücklich gewesen, einen Zusammenhang mit der Ellipse zu finden, den ich mir die Freiheit nehme Ihnen vorzulegen. Da der Limes dieser Reihe so wie ich ihn dargestellt habe, von $\dfrac{a}{b}$ abhängt, so bezeichne ich ihn mit $M\left(\dfrac{b}{a}\right)$. Ich nenne ferner die sehr schnell convergirende Reihe (aus den Differenzen der successiven $a,a',a''\ldots$ gebildet)
\[
\frac{a-a'}{2a'}+\frac{a-a'}{2a'}\, .\,\frac{a'-a''}{2a''}
+\frac{a-a'}{2a'}\, .\,\frac{a'-a''}{2a''}\, .\,\frac{a''-a'''}{2a'''}+\ldots
\]
\noindent $\mathfrak{M}\left(\dfrac{b}{a}\right)$, dann ist
\[
\frac12\pi\left(\frac{a'}{M\left(\dfrac{b}{a}\right)}-\frac{(a-a')\mathfrak{M}\left(\dfrac{b}{a}\right)}{M\left(\dfrac{b}{a}\right)}\right)
=\text{Quadrans Ellipseos}\left(\frac{b'}{a'}\right),
\]
\noindent wo das Zeichen $\left(\dfrac{b'}{a'}\right)$ eine Ellipse bedeutet, deren grosse Axe $=1$, kleine Axe $=\dfrac{b'}{a'}$ ist. Ich habe nun \textsc{Degen} angezeigt, ich habe seinen Limes gefunden und halte es für billig zu warten, ob er dasselbe finde. Wie ich vor 14 Tagen an \textsc{Lindenau} schrieb, hatte ich den Limes noch nicht.

\par\indent Gewiss haben Sie bei Ihren Mediis auch dieses angesehen, und Sie würden mich sehr durch ein paar Worte darüber verbinden.

\par\indent Leben Sie wohl, werthester Freund und vergessen Sie nicht
\begin{flushright}Ihnen ganz eignen\par\medskip\textsc{Schumacher.}\}\end{flushright}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{247}{R}{GAUSS AN SCHUMACHER.}
\SourceLeaf{254}
\pdfbookmark[1]{[7.] Gauss an Schumacher, April 1816}{orig-x1-correspondence-7}
\NumberedItem{7}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, den\quad\quad April 1816.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 125—126.]}
\noindent .\enspace .\enspace .\enspace .\quad Haben Sie denn wirklich vergessen, dass das Arithmetisch Geometrische Mittel, mit welchem Hr. \textsc{Degen} sich beschäftigt, \textls[120]{ganz dasselbe} ist, womit ich mich seit 1791 beschäftigt habe, und jetzt einen ziemlichen Quartband darüber schreiben könnte? Ich habe zwar ausser jenem auch noch andere ar[ithmetisch-]geo[metrische] Mittel betrachtet, die aber ganz elementarisch sind\textsuperscript{[*)]}. Jenes ist das wahre, worüber Sie hier auch eine im Jahre 1800 von mir angefangene kleine Abhandlung gelesen haben (in einem blauen Octavbande, \textit{Varia} betitelt\textsuperscript{[**)]}, worin noch von Ihrer Hand eine Restitutio in Integrum einiger durch einen Dintenfleck unkenntlich gewordenen Stellen zu sehen ist).

\par\indent In jener Abhandlung steht theils ein Beweis, dass wenn ein Ausdruck
\[
\frac{1}{\surd(g+h\cos\varphi)}
\]
\noindent in die Reihe
\[
A+B\cos\varphi+C\cos2\varphi+D\cos3\varphi\ldots
\]
\noindent verwandelt wird, $\dfrac1A$ das Medium Arithm. Geom. zwischen dem grössten und kleinsten Werthe von $\surd(g+h\cos\varphi)$, d. i. zwischen $\surd(g+h)$ und $\surd(g-h)$ ist, theils der Beweis, dass
\[
\begin{aligned}
d\operatorname{Med}(x,y)&=\operatorname{Med}(x,y)\times\\
&\quad\left\{\begin{aligned}
&\frac{dx}{x}\, .\,\left(\frac12+\frac14\, .\,\frac{x-x'}{x'}+\frac18\, .\,\frac{x-x'}{x'}\, .\,\frac{x'-x''}{x''}+\text{etc.}\right)\\[6pt]
{}+&\frac{dy}{y}\, .\,\left(\frac12-\frac14\, .\,\frac{x-x'}{x'}-\frac18\, .\,\frac{x-x'}{x'}\, .\,\frac{x'-x''}{x''}-\text{etc.}\right)
\end{aligned}\right\}
\end{aligned}
\]
\noindent Gerade diese Formel unter andern ist von Ihnen selbst restituirt.

\par\indent Durch die Media und ihre Differentiale kann man dann leicht die übrigen Coefficienten $B,C,D$ etc. bestimmen, so wie überhaupt die Coefficienten von
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Vergl. den Brief [2.] und den zugehörigen \textls[120]{Anhang}, oben S. 234—237.]\par
\noindent [**) Dieser Band befindet sich unter der Bezeichnung »Handbuch 15, Ba« im Gaussarchiv; die betreffende Abhandlung steht S. 3—18, sie ist Werke III, S. 361—374 abgedruckt.]\par\endgroup
\clearpage
\ArithmeticHead{248}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{255}
\noindent $(g+h\cos\varphi)^{\frac12-k}$, wo $k$ irgend eine ganze Zahl ist (welche Reduction bekannt genug ist).

\par\indent In dem zweiten Theile der Abhandlung \textit{Disquisitiones Generales circa Seriem infinitam} $1+\dfrac{\alpha\, .\,\beta}{1\, .\,\gamma}x$ etc. (welche ich vielleicht bald gebe) werde ich einen Theil meiner Untersuchungen über die Ar. Geom. Mittel bekannt zu machen anfangen.

\par\indent Leben Sie wohl, werthester Freund, und vergessen sie nicht
\begin{flushright}Ihren ergebensten\par\medskip C. F. G[\textsc{auss.}]\end{flushright}
\ClosingRule
\clearpage
\endgroup

\begingroup
\ArithmeticHead{248}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{255b}
\pdfbookmark[1]{[8.] Gauss an Bessel, 30. März 1828, mit Anhang}{orig-x1-correspondence-8}
\NumberedItem{8}
\begin{center}\textsc{Gauss} an \textsc{Bessel}. Göttingen den 30. März 1828.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 477.]}
\noindent .\enspace .\enspace .\enspace .\enspace .\enspace .\quad Zur Ausarbeitung der seit vielen Jahren (1798) angestellten Untersuchungen über die transcendenten Functionen werde ich vorerst wol noch nicht kommen können, da erst noch mit manchen andern Dingen aufgeräumt werden muss. Hr. \textsc{Abel} ist mir, wie ich sehe, jetzt zuvorgekommen\textsuperscript{[*)]} und überhebt mich in Beziehung auf etwa ${}^1\! /\! {}_3$ dieser Sachen der Mühe, zumahl da er alle Entwickelungen mit Eleganz und Concision gemacht hat. Er hat gerade denselben Weg genommen, welchen ich 1798 einschlug, daher die grosse Übereinstimmung der Resultate nicht zu verwundern ist. Zu meiner Bewunderung erstreckt sich dies sogar auf die Form und zum Theil auf die Wahl der Zeichen, so dass manche seiner Formeln wie eine \textls[120]{reine Abschrift} der meinigen erscheinen. Jeder Misdeutung zuvorzukommen bemerke ich jedoch, dass ich mich nicht erinnere, von diesen Sachen irgend jemanden etwas mitgetheilt zu haben.

\par\indent Nicht dasselbe kann ich aber von einer Kleinigkeit sagen, die Sie im 1. Heft des 3. Bds von \textsc{Crelle}’s Journal\textsuperscript{[**)]} von mir finden werden.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Siehe N. H. \textsc{Abel}, \textit{Recherches sur les fonctions elliptiques}, \textsc{Crelles} Journal für Mathematik \textbf{2} (1828), S. 101, Oeuvres, nouvelle édition, I, 1881, S. 263—351; dieser erste Teil der \textit{Recherches} ist am 20. September 1827 erschienen.]\par
\noindent [**) \textit{Beweis eines algebraischen Lehrsatzes}, \textsc{Crelles} Journal für Mathematik \textbf{3}, 1828, S. 1, Werke III, S. 65.]\par\endgroup
\clearpage
\ArithmeticHead{249}{R}{GAUSS AN BESSEL.}
\SourceLeaf{256}
\noindent Diesen Beweis des \textsc{Harriot}’schen Lehrsatz[es] habe ich, seitdem ich in Göttingen bin, sehr häufig mündlich vorgetragen\textsuperscript{[*)]}; der verstorbene \textsc{Pfaff} schrieb mir u. a. mehrere Jahre vor seinem Tode\textsuperscript{[**)]}, dass er ihm in Halle von jemand (als von mir herrührend) mitgetheilt sei, der ihn wieder durch die zweite oder dritte Hand aus Jena erhalten habe, wie ich vermuthe von dem verst[orbenen] \textsc{Posselt}; \textsc{Pfaff}, dessen Beifall dieser Beweis erhalten hatte, ersuchte mich um meine Zustimmung, um ihn in einer Sammlung von Abhandlungen, die er herauszugeben beabsichtigte, bekannt zu machen. Ich gab ihm diese natürlich gern; allein das projectirte Buch ist meines Wissens nicht erschienen. Ob dies in einem Zusammenhange mit dem Erscheinen eines Beweises von derselben Grundidee in dem letzten Hefte des $2^{\mathrm{n}}$ Bandes von \textsc{Crelles} Zeitschrift\textsuperscript{[***)]} (welches mir erst fast zugleich mit dem $1^{\mathrm{ten}}$ des 3. Bdes zu gesichte gekommen ist, etwa 3 oder 4 Monate später als ich \textsc{Crelle} den Aufsatz geschickt hatte) steht, muss ich auf sich beruhen lassen.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .

\begin{center}\large Anhang zu [8.]\end{center}
\begin{center}[a.]\par\medskip \textsc{Pfaff} an \textsc{Gauss}. Halle, 20. Oktober 1824.\end{center}
\noindent \{.\enspace .\enspace .\enspace .\enspace .\quad Ehe ich meinen alten Vorsatz, ein Lehrbuch der algebraischen und höheren Analysis (über welche ich öfter lese) herauszugeben, ausführe, gedenke ich einige Abhandlungen und weitere Ausführungen einzelner Lehren (wie auch \textsc{Kaestner} gerathen und gethan hat) herauszugeben, und vielleicht schon in der nächsten Ostermesse einen Anfang damit zu machen. Darunter gehört auch die Entwickelung des \textsc{Harriot}schen Satzes. Zufällig erhielt ich vor einigen Jahren von einem Zuhörer, der früher in Jena Analysis bey Prof. v. \textsc{Münchow} gehört hatte, ein Vorlesungs-Heft von letzterem, worin auch ein Beweis des \textsc{Harriot}schen Satzes, als von Ihnen herrührend und mitgetheilt, vorkommt. In ein schon seit geraumer Zeit ins reine gearbeitetes Manuscript
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Vergl. M. A. \textsc{Stern}, \textit{Über einen Satz von Gauss}, Göttinger Nachrichten 1869, S. 330, abgedruckt Werke X2, S. 70.]\par
\noindent [**) Siehe die als \textls[120]{Anhang} zu diesem Briefe abgedruckten beiden Briefstellen.]\par
\noindent [***) Gemeint ist jedenfalls: \textit{Beweis des Harriotschen Satzes} von J. A. \textsc{Grunert}, \textsc{Crelles} Journal für Mathematik \textbf{2} (1828), S. 335—344.]\par\endgroup
\smallskip\noindent\small X1.\hfill 32\normalsize
\clearpage
\ArithmeticHead{250}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{257}
\noindent nahm ich (mit denjenigen Änderungen, welche die Verbindung mit dem übrigen erforderte) Ihren einfachen und sinnreichen Beweis auf, weil durch dessen Weglassung eine wesentliche Lücke in der Abhandlung entstanden wäre, und weil ich dachte, dass Sie bei Ihren übrigen wichtigen und schweren Untersuchungen schwerlich so bald dazu kommen würden, diesen Beweis selbst bekannt zu machen. Jetzt benuze ich gegenwärtige Gelegenheit, Sie um die Genehmigung dieser Bekanntmachung zu bitten.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\}

\begin{center}[b.]\par\medskip \textsc{Gauss} an \textsc{Pfaff}. Göttingen, 21. März 1825.\end{center}
\HistoricCitation{[Sammlung von Briefen gewechselt zwischen \textsc{Joh. Friedrich Pfaff} und .\enspace .\enspace .\enspace .\ Anderen; herausg. von Dr. \textsc{Carl Pfaff}, Leipzig 1853, S. 277—278.]}
\noindent .\enspace .\enspace .\enspace .\enspace .\enspace .\quad Im nächsten Sommer werden mich meine Dreiecksmessungen wieder von Göttingen entfernen; ich habe noch ein Dreiecksnetz von Barmen bis Ostfriesland, der Nordsee und Helgoland zu führen. Ich wünsche sehr alle Arbeiten dieser Art, die noch rückständig sind, in einem Stück zu vollenden, um dann die Lebensjahre, die der Himmel mir noch schenken wird, ungestört auf Arbeiten im Studirzimmer wenden zu können. Jene Messungen erhalten einen ihrer vornehmsten Reize für mich durch den Umstand, dass sie mir Gelegenheit zur Anwendung der mir eigenthümlichen theoretischen Methode, solche Messungen zu behandeln, geben. Nach Beendigung der Messungen werde ich darüber ein eigenes Werk, vermuthlich von bedeutender Ausdehnung ausarbeiten\textsuperscript{[*)]}. Meine Preisschrift über die Transformation der Flächen ist, wie ich höre, jetzt unter der Presse\textsuperscript{[**)]}. Gegenwärtig bin ich mit einer Untersuchung aus der höheren Arithmetik beschäftigt als Anfang der Theorie der biquadratischen Reste; wenn es möglich ist, werde ich die Abhandlung der
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Erschienen sind die Abhandlungen\par
\noindent\hspace{1.5em}\textit{Disquisitiones generales circa superficies curvas}, 1827, Werke IV, S. 217;\par
\noindent\hspace{1.5em}\textit{Untersuchungen über Gegenstände der höheren Geodaesie} I, 1843, ebenda, S. 259; II, 1846, ebenda, S. 301.]\par
\noindent [**) \textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem abgebildeten in den kleinsten Theilen ähnlich wird}, erschienen Altona 1825, Werke IV, S. 189; vergl. in bezug auf den Druck dieser Abhandlung \textit{Briefwechsel zwischen C. F. Gauss und H. Schumacher} II, 1860. S. 5—7.]\par\endgroup
\clearpage
\ArithmeticHead{251}{R}{GAUSS AN PFAFF.}
\SourceLeaf{258}
\noindent k. Societät noch vor meiner diesjährigen Abreise vorlegen\textsuperscript{[*)]}. Mit Verlangen sehe ich Ihrem neuen Werk entgegen\textsuperscript{[**)]}. Ich rechne mir’s zur Ehre, dass Sie meinen Beweis des \textsc{Harriot}schen Lehrsatzes darin aufnehmen wollen: ich habe ihn öfters mündlich vorgetragen, ohne doch zu wissen, wie er in die Hände des Professor \textsc{Münchow} gekommen ist. Die Besorgniss, dass er, durch mehrere Hände gegangen, vielleicht verunstaltet sein könnte, beunruhigt mich nicht, da Sie in diesem Fall dies sogleich erkannt haben und mir ihn dann erst zur Anerkennung communicirt haben würden. So wie ich mir ihn aufgezeichnet habe, füllt er nicht viel über eine Octavseite.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Die Abhandlung \textit{Theoria residuorum biquadraticorum, Comment. prima}, Werke II, S. 65, ist der Königl. Societät am 5. April 1825 vorgelegt worden. Dem Briefwechsel nach hat \textsc{Gauss} seine Reise um den 20. April angetreten.]\par
\noindent [**) Dieses Werk von \textsc{Pfaff} ist, vergl. \textsc{Gauss} an \textsc{Bessel}, oben S. 247, nicht erschienen; \textsc{Pfaff} ist am 20. April 1825 gestorben.]\par\endgroup
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\AgmNotEqual}{\mathrel{\ooalign{\hfil$=$\hfil\cr\hfil$|$\hfil\cr}}}
\ArithmeticHead{251}{R}{GAUSS AN BESSEL.}
\SourceLeaf{258b}
\pdfbookmark[1]{Bemerkungen: Abriß der Theorie des arithmetisch-geometrischen Mittels}{orig-x1-agm-abriss}
\HistoricTitle{BEMERKUNGEN.}
\par\indent Die im Vorstehenden (beginnend auf S. 172) zum ersten Male im Zusammenhange abgedruckten Aufzeichnungen geben im Verein mit den bereits in den Bänden III und VIII der Werke aus dem Nachlaß veröffentlichten Stücken und mit den artt. 16.—19. der von \textsc{Gauss} selbst veröffentlichten \textit{Determinatio attractionis} (1818, Werke III, S. 352) so ziemlich alles, was von \textsc{Gauss}’ Arbeiten zur Lehre von dem \textls[120]{arithmetisch-geometrischen Mittel}\textsuperscript{***)} auf uns gekommen ist. Zum Teil sind die vorstehenden Aufzeichnungen so lückenhaft, daß sie ausführliche Erläuterungen erfordern. Wir werden uns dabei einer festen und einheitlichen Bezeichnung bedienen, die wir im engen Anschluß an \textsc{Gauss} wählen und hier mit einem Abriß der Lehre von dem agM. vorab zusammen stellen wollen. Die Anordnung dieses Abrisses soll zugleich den Gang der Entwicklung von \textsc{Gauss}’ Untersuchungen auf dem Gebiete veranschaulichen. Es folgen dann die eigentlichen Erläuterungen nach Abschnitten geordnet.
\begin{center}\textls[120]{Abriß der Theorie des arithmetisch-geometrischen Mittels.}\end{center}
\begin{center}1.\end{center}
\par\indent Es seien $a,b$ zwei beliebige Zahlen, $a\AgmNotEqual0$, $b\AgmNotEqual0$, $a^2\AgmNotEqual b^2$. Wir bilden den Algorithmus\textsuperscript{$\dagger$)}
\begin{equation*}\tag*{(1)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
a_1&=\dfrac{a+b}{2},& b_1&=\sqrt{ab},\\[5pt]
a_2&=\dfrac{a_1+b_1}{2},& b_2&=\sqrt{a_1b_1},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[4pt]
a_{n+1}&=\dfrac{a_n+b_n}{2},& b_{n+1}&=\sqrt{a_nb_n},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}
\end{array}\right.
\end{equation*}
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent ***) Wir schreiben im folgenden allemal kurz agM.
\par\indent $\dagger$) Er findet sich schon bei \textsc{Lagrange}, \textit{Sur une nouvelle Méthode de calcul intégral}, Mémoires de l’Acad. de Turin, \textbf{2}, 1784—85, Oeuvres II, S. 251, siehe besonders S. 272 ff., 304 ff.
\par}
\begin{flushright}32\textsuperscript{*}\end{flushright}
\clearpage
\ArithmeticHead{252}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{259}
\noindent Dann existiert\textsuperscript{*)}
\begin{equation*}\tag*{(2)}
\lim_{n\to\infty}a_n=\lim_{n\to\infty}b_n=M(a,b)=M(a_n,b_n)
\end{equation*}
\noindent und wird das agM. zwischen $a$ und $b$ genannt. Es ist für ein beliebiges $\rho$
\begin{equation*}\tag*{(3)}M(\rho a,\rho b)=\rho M(a,b).\end{equation*}
\par\indent Setzt man
\begin{equation*}\tag*{(4)}c^2=\sqrt{a^2-b^2}\end{equation*}
\noindent und bildet den Algorithmus
\begin{equation*}\tag*{(5)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
\bar a_1&=\dfrac{a+c}{2},& \bar c_1&=\sqrt{ac},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[4pt]
\bar a_{n+1}&=\dfrac{\bar a_n+\bar c_n}{2},&\bar c_{n+1}&=\sqrt{\bar a_n\bar c_n},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}
\end{array}\right.
\end{equation*}
\noindent der zu dem Grenzwerte
\begin{equation*}\tag*{(6)}\lim_{n\to\infty}\bar a_n=\lim_{n\to\infty}\bar c_n=M(a,c)\end{equation*}
\noindent führt, so kann zwischen den beiden Algorithmen (1) und (5) durch \textls[120]{Rückwärtsverlängerung} ein Zusammenhang hergestellt werden. Man bildet zu dem Ende:
\begin{equation*}\tag*{(4a)}c_n=\sqrt{a_n^2-b_n^2}\qquad(n=1,2,3,\ldots).\end{equation*}
\noindent Dann ist
\begin{equation*}\tag*{(7)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
a&=a_1+c_1,&b&=a_1-c_1,\\[3pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[3pt]
a_{n-1}&=a_n+c_n,&b_{n-1}&=a_n-c_n.
\end{array}\right.
\end{equation*}
\noindent Man bildet nun analog
\begin{equation*}\tag*{$(1')$}
\left\{\begin{aligned}
&a_{-1}=a+c,\qquad b_{-1}=a-c,\\
&c_{-1}=\sqrt{a_{-1}^2-b_{-1}^2},\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[3pt]
&a_{-n-1}=a_{-n}+c_{-n},\qquad b_{-n-1}=a_{-n}-c_{-n},\\
&c_{-n-1}=\sqrt{a_{-n-1}^2-b_{-n-1}^2},
\end{aligned}\right.
\end{equation*}
\noindent dann gelten in den beiden Folgen
\[
\begin{gathered}
\ldots a_{-2},\ a_{-1},\ a,\ a_1,\ a_2,\ldots\\
\ldots b_{-2},\ b_{-1},\ b,\ b_1,\ b_2,\ldots
\end{gathered}
\]
\noindent die für positive Indizes aufgestellten Beziehungen auch für negative Indizes und es ist ferner
\begin{equation*}\tag*{(8)}\frac{1}{2^n}a_{-n}=\bar a_n,\qquad\frac{1}{2^n}c_{-n}=\bar c_n.\end{equation*}
\noindent Die Rückwärtsverlängerung des Algorithmus (5) ergibt sich, indem man setzt
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) \textsc{Gauss} liefert den Existenzbeweis (Werke III, S. 361) nur für reale positive $a,b$ und unter der Annahme, daß in dem Algorithmus (1) alle Quadratwurzeln mit dem positiven Vorzeichen gewählt werden. Den direkten und vollständigen Existenzbeweis für den allgemeinsten Fall hat zuerst L. v. \textsc{Dávid} erbracht, \textsc{Crelles} Journal für Mathematik \textbf{135} (1907), S. 62.\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small253}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABRISS DER THEORIE.}
\SourceLeaf{260}
\begin{equation*}\tag*{(8)}\bar b_n^2=\bar a_n^2-\bar c_n^2\qquad(n=1,2,3,\ldots)\end{equation*}
\noindent und
\begin{equation*}\tag*{$(5)'$}
\left\{\begin{aligned}
&\bar a_{-1}=a+b,\qquad\bar c_{-1}=a-b,\\
&\bar b_{-1}=\sqrt{\bar a_{-1}^2-\bar c_{-1}^2},\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[3pt]
&\bar a_{-n-1}=\bar a_{-n}+\bar b_{-n},\qquad\bar c_{-n-1}=\bar a_{-n}-\bar b_{-n},\\
&\bar b_{-n-1}=\sqrt{\bar a_{-n-1}^2-\bar c_{-n-1}^2}\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,\raisebox{.4ex}{.}\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.
\end{aligned}\right.
\end{equation*}
\noindent Es ist dann für $n=1,2,3,\ldots$
\begin{equation*}\tag*{(8a)}2^na_n=\bar a_{-n},\qquad2^nb_n=\bar b_{-n},\qquad2^nc_n=\bar c_{-n}\end{equation*}
\noindent und ferner
\begin{equation*}\tag*{(9)}
\left\{\begin{aligned}
\lim_{n\to\infty}a_n&=\lim_{n\to\infty}b_n=\lim_{n\to\infty}\frac{\bar a_{-n}}{2^n}=\lim_{n\to\infty}\frac{\bar b_{-n}}{2^n}\\
&=M(a,b)=M(a_n,b_n)=M(a_{-n},b_{-n})\\
&=2^{-n}M(\bar a_{-n},\bar b_{-n})=2^nM(\bar a_n,\bar b_n),\\[6pt]
\lim_{n\to\infty}\bar a_n&=\lim_{n\to\infty}\bar c_n=\lim_{n\to\infty}\frac{a_{-n}}{2^n}=\lim_{n\to\infty}\frac{b_{-n}}{2^n}\\
&=M(a,c)=M(\bar a_n,\bar c_n)=M(\bar a_{-n},\bar c_{-n})\\
&=2^nM(a_n,c_n)=2^{-n}M(a_{-n},c_{-n}).
\end{aligned}\right.
\end{equation*}
\noindent Endlich bestehen die Gleichungen
\begin{equation*}\tag*{(10)}
\left\{\begin{aligned}
\sqrt{a_n}+\sqrt{b_n}&=2\sqrt{a_{n+2}},\\
\sqrt{a_n}-\sqrt{b_n}&=2\sqrt{c_{n+2}}.
\end{aligned}\right.
\end{equation*}
\noindent wo $a_0=a$, $b_0=b$, $c_0=c$ zu nehmen ist.
\begin{center}2.\end{center}
\par\indent Aus den Definitionsgleichungen des Algorithmus folgen (siehe Werke III, S. 373, vergl. auch die Ausführungen von \textsc{Schering}, ebenda S. 380) die Gleichungen
\begin{equation*}\tag*{(11)}
\begin{aligned}
\frac{1}{c^2}d\log\frac ab&=\frac1{2^n}\frac1{c_n^2}d\log\frac{a_n}{b_n}\\
&=\frac1{2^n}\frac1{b_n^2}d\log\frac{c_n}{a_n}=\frac1{2^n}\frac1{a_n^2}d\log\frac{c_n}{b_n}.
\end{aligned}
\end{equation*}
\noindent Lassen wir also $n$ als positive ganze Zahl ins Unendliche wachsen, so ist
\[\frac1{c^2}d\log\frac ab=-\lim_{n\to\infty}\frac1{2^n}\frac1{b_n^2}d\log\frac{a_n}{c_n}\]
\noindent oder, da nach (9)
\begin{equation*}\tag*{(12)}\frac1{2^n}\log\frac{4a_n}{c_n}=\frac{M(a,b)}{M(a,c)}\, .\,\frac{M(a_n,c_n)}{M(a_n,b_n)}\log\frac{4a_n}{c_n}\end{equation*}
\noindent ist,
\begin{equation*}\tag*{(13)}\frac1{c^2}d\log\frac ab=-C\frac1{M(a,b)^2}d\frac{M(a,b)}{M(a,c)},\end{equation*}
\noindent wo für einen Augenblick
\begin{equation*}\tag*{(14)}C=\lim_{n\to\infty}\frac{M(a_n,c_n)}{M(a_n,b_n)}\log\frac{4a_n}{c_n}=\lim_{\varepsilon\to0}M(1,\varepsilon)\log\frac4\varepsilon\end{equation*}
\noindent gesetzt wurde. Zur Bestimmung dieses Grenzwertes schlägt \textsc{Gauss} in der Aufzeichnung [IX.] art. [4.], S. 220 das folgende Verfahren ein.
\clearpage
\ArithmeticHead{254}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{261}
\par\indent Wir setzen
\begin{equation*}\tag*{(15)}k=\sqrt{\frac{a^2-b^2}{a^2}}=\frac ca,\quad k'=\frac ba,\quad k^2+k'^2=1,\end{equation*}
\begin{equation*}\tag*{(16)}
\left\{\begin{aligned}
A&=\frac a{M(a,c)}=\frac1{M(1,k)},\\[4pt]
B&=\frac a{M(a,b)}=\frac1{M(1,k')}.
\end{aligned}\right.
\end{equation*}
\noindent Dann lautet die Gleichung (13)
\[-\frac1{c^2}d\log k'=-\frac C{a^2}(AdB-BdA)\]
\noindent oder (vergl. Werke III, S. 222, Gl. [96] und oben [IX.] art. [4.], S. 220)
\begin{equation*}\tag*{(17)}\frac1C=k'(k'^2-1)\left(A\frac{dB}{dk'}-B\frac{dA}{dk'}\right).\end{equation*}
\noindent Für $A,B$ gelten die Reihenentwicklungen
\begin{equation*}\tag*{(18)}
\begin{aligned}
A&=1+\frac14k'^2+\left(\frac{1\, .\,3}{2\, .\,4}\right)^2k'^4+\ldots\\
&=F\left(\frac12,\frac12,1,k'^2\right),\qquad |k'|<1,
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{(19)}
\begin{aligned}
B&=1+\frac14k^2+\left(\frac{1\, .\,3}{2\, .\,4}\right)^2k^2+\ldots\\
&=F\left(\frac12,\frac12,1,k^2\right),\qquad |k|<1,
\end{aligned}
\end{equation*}
\noindent die am einfachsten nach der von \textsc{Gauss} in der Abhandlung vom Jahre 1800 (Werke III, S. 366) angegebenen Methode\textsuperscript{*)} abgeleitet werden können.
\par\indent Aus ihnen ergibt sich (vergl. den art. 8. der Abhandlung von 1800, Werke III, S. 370) zunächst, daß $A,B$ ein System linearunabhängiger Lösungen der Differentialgleichung
\begin{equation*}\tag*{(20)}k'(k'^2-1)\frac{d^2u}{dk'^2}+(3k'^2-1)\frac{du}{dk'}+k'u=0\end{equation*}
\noindent bilden. Daraus folgt durch einfache Integration, daß die rechte Seite von (17), also auch $C$, von $k'$ unabhängig ist (siehe oben [IX.] art. [4.], S. 220\textsuperscript{**)}).
\par\indent Ferner läßt sich mit Hilfe der Reihenentwicklungen (18), (19) leicht die Beziehung angeben, die das agM. mit dem Ellipsenquadranten verknüpft.
\par\indent Für eine Ellipse mit den Halbachsen $a$ und $b$, $a>b$ hat man die bekannten Darstellungen des Quadranten $q$ durch Integral und Reihe\textsuperscript{***)}
\begin{equation*}\tag*{(21)}
\left\{\begin{aligned}
q&=a\int_0^1\frac{(1-k^2x^2)dx}{\sqrt{(1-x^2)(1-k^2x^2)}}\\[4pt]
&=\frac\pi2a\left(1-\left(\frac12\right)^2\frac{k^2}1-\left(\frac{1\, .\,3}{2\, .\,4}\right)^2\frac{k^4}3-\ldots\right).
\end{aligned}\right.
\end{equation*}
\noindent Die Vergleichung mit (19) ergibt (siehe oben [II.] art. [2.], Gl. [14], S. 178)
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Vergl. H. v. \textsc{Mangoldt}, \textit{Über eine Stelle aus den von Gauss nachgelassenen Schriften über das arithm.-geom. Mittel}, Zeitschrift für Mathem. und Physik \textbf{20}, 1875, S. 362.
\par\indent **) Vergl. auch den art. [4.] des Abschnitts [VII.] S. 211.
\par\indent ***) Siehe z. B. \textsc{Euler}, \textit{Animadversiones in Rectificationem Ellipsis}, Opuscula varii argumenti II (1750), S. 128; Opera omnia, ser. I, vol. 20, S. 21. Vergl. oben [II.], art. [1.], S. 177.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small255}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABRISS DER THEORIE.}
\SourceLeaf{262}
\begin{equation*}\tag*{(22)}q=\frac\pi2a\left(k(1-k^2)\frac{dB}{dk}+(1-k^2)B\right).\end{equation*}
\par\indent Nun folgt aus der Differentialgleichung (20) auf elementare Weise, daß
\begin{equation*}\tag*{(23)}\lim_{k\to1}(1-k)B=0,\end{equation*}
\noindent ferner ist \textls[120]{geometrisch} evident, daß für ein festes $a$ und gegen Null abnehmendes $b$ der Ellipsenquadrant dem Grenzwert $a$ zustrebt, also daß
\begin{equation*}\tag*{(24)}\lim_{k\to1}q=a\end{equation*}
\noindent ist. Danach ergibt sich aus (22)
\begin{equation*}\tag*{(25)}\lim_{k\to1}k(1-k^2)\frac{dB}{dk}=\frac2\pi.\end{equation*}
\par\indent Da $A$ ebenso von $k'$ abhängt, wie $B$ von $k$, so folgt aus (23) und (25)
\begin{equation*}\tag*{(26)}\lim_{k'\to1}(1-k')A=0,\quad\lim_{k'\to1}k'(1-k'^2)\frac{dA}{dk'}=\frac2\pi,\end{equation*}
\noindent und da nach (19) offenbar
\[\lim_{k'\to1}B=1,\qquad\lim_{k'\to1}\frac{dB}{dk'}=-\frac12\]
\noindent ist, so finden wir, indem wir in der Gleichung (17) $k'$ gegen $1$ konvergieren lassen,
\begin{equation*}\tag*{(27)}\frac1C=\frac2\pi\end{equation*}
\noindent wodurch der Grenzwert (14) gleich $\dfrac\pi2$, also die Gleichung
\begin{equation*}\tag*{(14a)}\lim_{\varepsilon\to0}M(1,\varepsilon)\log\frac4\varepsilon=\frac\pi2\end{equation*}
\noindent gefunden ist. Die Gleichung (13) erscheint hiernach in der Form
\begin{equation*}\tag*{(13a)}\frac1{c^2}d\log\frac ab=-\frac\pi2\frac1{M(a,b)^2}d\frac{M(a,b)}{M(a,c)},\end{equation*}
\noindent und aus (12) ergibt sich, indem man $n$ ins Unendliche wachsen läßt,
\begin{equation*}\tag*{(12a)}\lim_{n\to\infty}\frac1{2^n}\log\frac{4a_n}{c_n}=\frac\pi2\, .\,\frac{M(a,b)}{M(a,c)}.\end{equation*}
\par\indent Die Gleichung (13a) hat \textsc{Gauss} für außerordentlich wichtig gehalten, er hat sie wiederholt aufgezeichnet, oben [IX.] art. [4.] als \textls[120]{Schönen Lehrsatz}, in der Werke VIII, S. 98 abgedruckten Aufzeichnung als \textls[120]{Theorema elegantissimum}.
\Needspace{10\baselineskip}
\begin{center}3.\end{center}
\par\indent Die für $|x|<1$ konvergenten Reihen, deren Exponenten die Quadratzahlen sind,
\begin{equation*}\tag*{(28)}\left\{\begin{aligned}p(x)&=1+2x+2x^4+2x^9+\ldots\\q(x)&=1-2x+2x^4-2x^9+\ldots\end{aligned}\right.\end{equation*}
\noindent erfüllen (vergl. Werke III, S. 466) die Gleichungen
\begin{equation*}\tag*{(29)}\left\{\begin{aligned}\tfrac12[p(x)^2+q(x)^2]&=p(x^2)^2,\\p(x)\, .\,q(x)&=q(x^2)^2.\end{aligned}\right.\end{equation*}
\clearpage
\ArithmeticHead{256}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{263}
\noindent Setzt man also
\begin{equation*}\tag*{(30)}a=\mu p(x)^2,\qquad b=\mu q(x)^2,\end{equation*}
\noindent so ist
\begin{equation*}\tag*{(31)}a_n=\mu p(x^{2^n})^2,\quad b_n=\mu q(x^{2^n})^2.\quad(n=\pm1,\pm2,\ldots)\end{equation*}
\noindent Es entsteht nun die Frage, ob sich bei gegebenen $a,b$ die Größen $\mu$ und $x$ stets so bestimmen lassen, daß die Gleichungen (30) bestehen.
\par\indent Da
\[\lim_{n\to\infty}p(x^{2^n})=\lim_{n\to\infty}q(x^{2^n})=1\]
\noindent ist, so wird das agM. zwischen $p(x)^2$ und $q(x)^2$ gleich Eins (vergl. Werke III, S. 467, Theorem (23)), wir haben also
\begin{equation*}\tag*{(32)}\mu=M(a,b).\end{equation*}
\noindent Bildet man nun $r(x)$ so, daß
\[r(x)^4=p(x)^4-q(x)^4,\]
\noindent so ist also
\begin{equation*}\tag*{(33)}c=M(a,b)r(x)^2\end{equation*}
\noindent und allgemein
\begin{equation*}\tag*{(33a)}c_n=M(a,b)r(x^{2^n})^2,\qquad(n=\pm1,\pm2,\ldots)\end{equation*}
\noindent und es ergibt sich aus der zweiten der Gleichungen (10) für $n=0$
\begin{equation*}\tag*{(34)}2r(x^4)=p(x)-q(x),\end{equation*}
\begin{equation*}\tag*{(35)}r(x)=2x^{\frac14}(1+x^2+x^6+x^{10}+\ldots)\end{equation*}
\noindent Hiernach haben wir
\begin{equation*}\tag*{(36)}\lim_{n\to\infty}\left\{\frac{r(x^{2^n})}{2}\right\}^{\frac1{2^{n-2}}}=x,\end{equation*}
\noindent also nach (33)
\begin{equation*}\tag*{(37)}x=\lim_{n\to\infty}\left\{\frac{c_n}{4M(a,b)}\right\}^{\frac1{2^{n-1}}}=\lim_{n\to\infty}\left(\frac{c_n}{4a_n}\right)^{\frac1{2^{n-1}}}\end{equation*}
\noindent (vergl. oben [IX.] art. [11.], S. 227)), so daß die Vergleichung mit (12a) die Bestimmung
\begin{equation*}\tag*{(38)}x=e^{-\pi\frac{M(a,b)}{M(a,c)}}\end{equation*}
\noindent ergibt.
\Needspace{10\baselineskip}
\begin{center}4.\end{center}
\par\indent Die Beziehung des agM. zum vollständigen elliptischen Integral erster Gattung wird durch die Formeln (vergl. (15), (16))
\begin{equation*}\tag*{(39)}
\left\{\begin{aligned}
A&=\frac a{M(a,c)}=\frac1{M(1,k)}=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-k'^2x^2)}}\\[6pt]
B&=\frac a{M(a,b)}=\frac1{M(1,k')}=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}}
\end{aligned}\right.
\end{equation*}
\clearpage
\fancyhead{}\fancyhead[R]{\small257}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT I.}
\SourceLeaf{264a}
\noindent dargestellt. Für ihre Herleitung hat \textsc{Gauss} zwei verschiedene Methoden angegeben. Bei der ältern\textsuperscript{*)} wird zuerst mit Hilfe der Reihenentwicklung (18) von $A$ gezeigt, daß in der Entwicklung nach Kosinus der Vielfachen von $\varphi$ der Funktion
\[\frac1{\sqrt{1-k'^2\cos^2\varphi}}=P+2Q\cos2\varphi+2R\cos4\varphi+\ldots\]
\noindent der von $\varphi$ freie Teil
\[P=\frac1{M(1,\sqrt{1-k'^2})}=A\]
\noindent ist, woraus dann durch Integration in Bezug auf $\varphi$ zwischen den Grenzen $0$ und $\dfrac\pi2$ die Integraldarstellung (39) von $A$ folgt. Bei der späteren\textsuperscript{**)} wird durch Anwendung der \textsc{Landen}schen Transformation\textsuperscript{***)} direkt die Invarianz des Integrals
\[\int_0^{\frac\pi2}\frac{d\varphi}{\sqrt{a^2\cos^2\varphi+b^2\sin^2\varphi}}\]
\noindent beim Übergange von $a,b$ zu $a_1,b_1$ gezeigt und daraus die Darstellung (39) durch Grenzübergang gewonnen.
\ClosingRule
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Siehe die Aufzeichnungen [III.] art. [2.], oben S. 182 und [IV.] artt. [1.], [2.], S. 184, 185, ferner die Abhandlung von 1800, art. 8, Werke III, S. 370 und Werke VIII, S. 84.
\par\indent **) Siehe die Aufzeichnung [IX.] art. [10.] oben S. 227 und die \textit{Determinatio attractionis} (1818), art. 16, Werke III, S. 352.
\par\indent ***) Diese findet sich schon bei \textsc{Lagrange} a. a. O. Oeuvres II, S. 273.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small257}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT I.}
\SourceLeaf{264b}
\pdfbookmark[1]{Erläuterungen zu [I.]}{orig-x1-agm-erlaeuterung-i}
\begin{center}\textls[120]{Erläuterungen zu [I.], S. 172—176.}\end{center}
\par\indent In der Formel [1] des art. [1.] bedeutet $\mathrm{Tm.}\,(1+x)$, was »Terminus medius ipsius $1+x$« zu lesen wäre, das agM. zwischen $1+x$ und $1$ also
\begin{equation*}\tag*{$[1]'$}\mathrm{Tm.}\,(1+x)=M(1+x,1),\end{equation*}
\noindent die für $|x|<1$ konvergente Potenzreihe findet sich (mit einer Methode für ihre Herleitung) im art. 5. der Abhandlung von 1800, Werke III, S. 365 Eine andere Methode, um zu dieser Reihenentwicklung zu gelangen, gibt \textsc{Pfaff} in seinem Briefe vom 24. November 1799 (siehe Briefwechsel [1.], S. 232, vergl. auch die unten folgenden Erläuterungen dazu). In [2] stellt \textsc{Gauss} die Umkehrung der Reihe [1] auf.
\par\indent In [3] wird eine neue Funktion eingeführt, die \textsc{Gauss} als »Basis cuius modulus $u$« also als Umkehrung einer Funktion »Modulus« bezeichnet\textsuperscript{$\dagger$)}. Diese erscheint am Ende des art. [2.] als $\lambda(1+z)$, in dem der Scheda Ab entnommenen art. [3.] wird sie mit $l(1+x)$ bezeichnet. Die im art. [4.], Formel [8], oben S. 175 angedeutete Rechnung zeigt, daß, soweit die ersten Glieder in Betracht kommen,
\begin{equation*}\tag*{$[3]'$}1+x=1+u+\frac{u^2}{4}+\frac{u^4}{448}-\frac{u^5}{2240}+\ldots\end{equation*}
\noindent in der Tat die Umkehrung der Reihe
\begin{equation*}\tag*{$[6]'$}u=l(1+x)=x-\frac{x^2}{4}+\frac{x^3}{8}-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots\end{equation*}
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent $\dagger$) Vergl. die Angabe zu Beginn des art. [1.]; die Reihe [3] liefert für $u=0{,}82781$ in der Tat angenähert den Wert $2$.\par}
\noindent X1.\hfill33\par
\clearpage
\ArithmeticHead{258}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{265}
\noindent ist; die Addition der in [8] untereinander stehenden Reihen gibt nämlich $1+x$. Zu einer analytischen Definition der Funktion Basis cuius modulus $u$ oder $1+x$ führt die Darstellung [4], oben S. 172, von $x^2$. Danach ist nämlich
\begin{equation*}\tag*{$[4]'$}x^2=u^2+\frac{u^3}{1\, .\,2}+\frac{u^4}{1\, .\,2\, .\,8}+\frac{u^5}{1\, .\,2\, .\,8\, .\,14}+\frac{u^6}{1\, .\,2\, .\,8\, .\,14\, .\,20}+\ldots,\end{equation*}
\noindent also, wenn wir in bekannter Weise\textsuperscript{*)}
\[
P_u(k)=\int_0^u e^{-t}t^{k-1}dt=e^{-u}u^k\left\{\frac1k+\frac{u}{k(k+1)}+\frac{u^2}{k(k+1)(k+2)}+\ldots\right\}
\]
\noindent setzen,
\begin{equation*}\tag*{$[4]''$}x^2=u^2+\frac{u^3}{1\, .\,2}\left\{1+e^{\frac u6}\left(\frac u6\right)^{-\frac13}P_{\frac u6}\left(\frac86\right)\right\}.\end{equation*}
\noindent Hieraus folgt
\[1+x=1+\sqrt{u^2+\frac{u^3}{2}\left(1+e^{\frac u6}\left(\frac u6\right)^{-\frac13}\int_0^{\frac u6}e^{-t}t^{\frac13}dt\right)}\]
\noindent oder
\begin{equation*}\tag*{$[3]''$}x=u\sqrt{1+\frac u2\left(1+e^{\frac u6}u^{-\frac13}\frac16\int_0^u e^{-\frac u6}u^{\frac13}du\right)}.\end{equation*}
\noindent Hiernach besteht zwischen $x$ und $u$ die Differentialgleichung
\begin{equation*}\tag*{$(\alpha)$}du(16x^2-4u^2+ux^2)=12uxdx.\end{equation*}
\par\indent Die neuere Theorie der Differentialgleichungen erster Ordnung ermöglicht es, mit Hilfe dieser Differentialgleichung die \textsc{Gauss}schen Angaben zu bewahrheiten. Ich verdanke der Güte von J. \textsc{Horn} die folgende Analyse der Differentialgleichung $(\alpha)$.
\par\indent »Setzt man $u=x(1+w)$, so verwandelt sich unsere Differentialgleichung in
\begin{equation*}\tag*{$(\beta)$}x\frac{dw}{dx}=\frac{8w-x+12w^2-2xw+4w^3-xw^2}{12-8w+x-4w^2+xw},\end{equation*}
\noindent die für kleine Werte von $x$ und $w$ die Form
\[x\frac{dw}{dx}=\frac23w-\frac1{12}x+\ldots\]
\noindent hat. Setzt man also $\xi=cx^{\frac23}$ ($c$ eine Konstante), so wird die Differentialgleichung $(\beta)$ durch eine Potenzreihe
\[w=C_{10}x+C_{01}\xi+\ldots\]
\noindent von $x$ und $\xi$ befriedigt, die für kleine $|x|$ und $|\xi|$ konvergiert. Für $c=0$ hat man die in der Umgebung von $x=0$ holomorphe Lösung
\[w=C_1x+C_2x^2+C_3x^3+\ldots\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Vergl. z. B. \textsc{Niels Nielsen}, \textit{Handbuch der Theorie der Gammafunktion}, Leipzig 1906, S. 25, l. (1), S. 28, Gl. (4), S. 210, Gl. (1).\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small259}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT I.}
\SourceLeaf{266}
\noindent Bestimmt man in dieser die Koeffizienten $C_1,C_2,C_3,\ldots$ durch Einsetzen in die Differentialgleichung und geht dann zu $u=x(1+w)$ zurück, so findet man für $u$ in der Tat die Reihe $[6]'$. — Andererseits lautet für $x^2=X$ die Differentialgleichung $(\alpha)$:
\[6u\frac{dX}{du}=(16+u)X-4u^2;\]
\noindent sie hat die Lösung
\[X=Cu^{\frac83}e^{\frac u6}+\sum_{n=2}^{\infty}c_nu^n,\]
\noindent wo $C$ willkürlich, $c_2=1$, $(6n-16)c_n=c_{n-1}$. Für $C=0$ ergibt sich für $X$ die \textls[120]{beständig konvergente} Potenzreihe $[4]'$.«
\par\indent Soweit die Mitteilung von \textsc{Horn}.
\par\indent Die Beziehung, in der die Funktion $l(1+x)$ zum agM. steht, kann aus dem art. [3.] entnommen werden. Die in [5], oben S. 174, untereinander geschriebenen Reihen geben addiert
\[\frac12x-\frac18x^2+\frac1{16}x^3-\frac9{224}x^4+\ldots,\]
\noindent d. h. $\frac12l(1+x)$. Setzt man also die Reihe [7]
\[z=\mathrm{Tm.}\,(1+x)-1=\frac12x+\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\ldots\]
\noindent in $l(1+x)$ an die Stelle von $x$ ein, so ist
\begin{equation*}\tag*{$[5]'$}l(1+z)=\frac12l(1+x).\end{equation*}
\noindent Im art. [5.] wird diese Gleichung in etwas anderer Form ausdrücklich angegeben. Das $y$ der dortigen Gleichung [12], oben S. 175, ist nämlich mit dem $x$ der Gleichung [2] des art. [1.] identisch, d. h. $y$ ist mit $z$ durch die Gleichung
\[1+z=\mathrm{Tm.}\,(1+y)=M(1+y,1)\]
\noindent verknüpft; läßt man also $\varphi z$ dasselbe bedeuten wie $l(1+z)$, so stimmt die Gleichung [13] vollständig mit $[5]'$ überein.
\par\indent Wir wollen nun in diese Funktionalgleichung $[5]'$ noch die inverse Funktion von $u=l(1+x)$ einführen, die Funktion also, die \textsc{Gauss} in den artt. [1.] und [2.] \textls[120]{Basis cuius modulus} $=u$ nennt, und im art. [2.], S. 173 mit
\[\varepsilon^{*u*}=1+x=1+\sqrt{u^2+\frac12u^3+\frac1{16}u^4+\ldots}=1+u+\frac{u^2}{4}+\frac{u^4}{448}-\ldots\]
\noindent bezeichnet\textsuperscript{*)}; es ist also hier $x^2$ eine \textls[120]{ganze transzendente Funktion} von $u$, vergl. oben die Gleichungen $[4]'$ und $[4]''$. Die Gleichung $[5]'$ ergibt dann die Darstellung
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Daß $\varepsilon^{*u*}$ tatsächlich diese Bedeutung hat, ergibt sich daraus, daß die Reihe für $\surd(\varepsilon^{*t*})$ ins Quadrat erhoben die Reihe $1+t+\frac{t^2}{4}+\frac{t^4}{448}+\ldots$ liefert, und daß auch die numerischen Werte von $\varepsilon^{*0{,}1*}$, ferner von $\varepsilon=\varepsilon^{*1*}$ und von $\varepsilon^{-1}=\varepsilon^{*-1*}$ stimmen. Wie $l(1+x)$ an den Logarithmus, so soll also die inverse Funktion an die Exponentialfunktion erinnern. Im art. [4.], S. 175, wird in [9] der Versuch gemacht, einen unmittelbaren Zusammenhang zwischen den Funktionen $l(1+x)$ und $\log(1+x)$ herzustellen; die Addition der untereinander geschriebenen Reihen gibt nämlich\par}
\begin{flushright}33\textsuperscript{*}\end{flushright}
\clearpage
\ArithmeticHead{260}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{267}
\begin{equation*}\tag*{$[5]''$}1+x=\varepsilon^{*u*},\qquad\mathrm{Tm.}\,(1+x)=1+z=\varepsilon^{*\frac u2*}\end{equation*}
\noindent die \textsc{Gauss} vermutlich vor Augen hatte, als er die hier angewandten Bezeichnungen einführte. Man kann die Bedeutung der in dem Abschnitt [I.] enthaltenen Aufzeichnungen wohl darin sehen, daß \textsc{Gauss} \textls[120]{die durch die Darstellung} $[5]''$ \textls[120]{bewirkte Uniformisierung des agM.} $M(1+x,1)$ \textls[120]{angestrebt hat.} Daß er diesen Weg später verlassen hat, zeigt, daß ihm dessen Mängel bewußt geworden sind. Die Uniformisierung $[5]''$ gilt nämlich nur für den in der Umgebung von $x=0$ durch die Reihe [1] dargestellten Zweig von $M(1+x,1)$, wie auch die Funktionalbeziehung $[5]'$ auf die Konvergenzbereiche der Reihen für $z$ und für $l(1+x)$ beschränkt ist. Wie \textsc{Gauss} zu der Erkenntnis gelangt sein mag, daß der hier befolgte Gedankengang unzulänglich ist, ließ sich aus dem uns überkommenen Nachlaß ebenso wenig feststellen, wie der Ursprung der Funktion $l(1+x)$. Charakteristisch ist, daß \textsc{Gauss} sich hier der bloßen Induktion bedient, indem er Reiheninversionen, Einsetzen einer Reihe in eine andere u.s.w. durch die Berechnung der 4 bis 5 ersten Glieder erledigt; es weist dies auf eine sehr frühe Abfassungszeit hin.
\par\indent Der Zettel, dem die artt. [1.] und [2.] entstammen und der die Überschrift trägt, die hier dem ganzen Abschnitt [I.] vorangestellt wurde, ist die älteste Aufzeichnung über das agM., die wir besitzen, und jedenfalls die erste, in der die Bezeichnung »agM.« gebraucht wird\textsuperscript{*)}; er dürfte älter sein als die Aufzeichnungen artt. [3.]—[5.] der Scheda Ab, die aus den ersten Monaten des Jahres 1799 stammen\textsuperscript{**)}. In der Scheda Ab werden auch andere Bezeichnungen gebraucht als auf dem Zettel, so heißt die Funktion »Modulus von $1+x$« auf dem Zettel (siehe art. [2.]) $\lambda(1+x)$, in der Scheda Ab (siehe art. [3.]) dagegen $l(1+x)$ und für das agM. wird statt des Tm. des Zettels (art. [1.]) in der Scheda Ab (art. [5.]) die auch später beibehaltene Bezeichnung $M$ benutzt.
\par\indent Besonders bemerkenswert ist, daß auf S. 26 der Scheda Ab (siehe den art. [5.], S. 176) zum ersten Male der \textls[120]{reziproke Wert} des agM. erscheint. In seiner Abhandlung aus dem Jahre 1800 (aus dem Nachlaß abgedruckt Werke III, S. 361) vollzieht \textsc{Gauss} den Übergang vom agM. selbst zu seinem reziproken Werte im art. 6 (a. a. O., S. 366, 367) und kündigt ihn am Schluß des art. 5 (a. a. O., S. 366) mit folgenden Worten an: »Quum hi coefficientes\textsuperscript{***)} legem obviam non exhibeant, has series praetergredimur aliamque viam tentamus, quae successum feliciorem praestabit«. In diesen Worten spricht sich ein Erlebnis aus, und dieses kann nichts anderes sein, als die in der Tagebuchnotiz Nr. 98 vom 30. Mai 1799 niedergelegte Bemerkung:
\begin{quote}»Terminum medium arithmetico-geometricum inter $1$ et $\surd2$ esse $=\dfrac\pi\varpi$ usque ad figuram undecimam comprobavimus, qua re demonstrata prorsus novus campus in analysi certo aperietur«\end{quote}
\noindent die ja in dem besonderen Falle von $M(\surd2,1)$ die Bedeutung gerade des reziproken Wertes dieser Größe hervortreten läßt. Beachtet man, daß in der Scheda Ab, nämlich im art. [3.], oben S. 174, das agM. zwischen
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\[x-\frac14x^2+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots=l(1+x).\]
\noindent Übrigens reduziert sich die oben von uns für die Darstellung von $x^2$ herangezogene Funktion $P_u(k)$ für $k=1$ auf $1-e^{-u}$.
\par\indent *) Die linke obere Ecke dieses Zettels ist abgerissen, dadurch sind die in eckigen Klammern befindlichen Ergänzungen in der Überschrift S. 172, ferner in der ersten und dritten Textzeile auf S. 173 nötig geworden.
\par\indent **) Die Scheda Ab enthält nämlich auf S. 3 das Datum 1798, Nov. 28, auf S. 4, Dec. 10 und auf S. 5, 1799, Febr. 5. Unsere Aufzeichnungen beginnen auf S. 20.
\par\indent ***) Gemeint sind die Koeffizienten der Reihe [1] (oben S. 172) für $M(1+x,1)$.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small261}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT II.}
\SourceLeaf{268a}
\noindent $1$ und $\surd2$ vorkommt\textsuperscript{*)}, so wird es zur Gewißheit, daß diese Bemerkung über $M(\surd2,1)$\textsuperscript{**)} den Schritt ausgelöst hat, der auf jene verheißungsvolle »alia via« hinüberführte, und daß unsere Aufzeichnungen der Scheda Ab gerade in jenen letzten Maitagen des Jahres 1799 entstanden sind. Was die Entwicklungen des Zettels, d. h. die artt. [1.] und [2.], anlangt, so bietet sich für ihre Datierung kein sicherer Anhaltspunkt; sollte das $l(1+x)$ der Tagebuchnotiz Nr. 83 mit der durch die Reihe [6] definierten Funktion übereinstimmen, so müßte der Zettel vor dem April 1798 geschrieben sein, andernfalls könnte er mit der Tagebuchnotiz Nr. 95 vom Oktober 1798 in Verbindung gebracht werden, in der ja wie auch in der Nr. 98 der »novus in analysi campus« erwähnt wird.
\par\indent Die in den Abschnitten [II.], [III.], [IV.] zusammengestellten Aufzeichnungen zeigen das zielbewußte Fortschreiten auf dem nach dem 30. Mai 1799 eingeschlagenen Wege und die Eröffnung des neuen Feldes der Analysis: der Theorie der Modulfunktion und der elliptischen Funktionen. — Vergl. den Abschnitt III. des Aufsatzes »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X2.
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Die Zahl $0{,}19814$ ist $M(\surd2,1)-1$ auf fünf Dezimalstellen, vergl. Werke III, S. 364, Exemplum 4.
\par\indent **) Wie aus dem bereits erwähnten Briefe [1.], S. 232 von \textsc{Pfaff} hervorgeht, hat \textsc{Gauss} diese Bemerkung an \textsc{Pfaff} brieflich mitgeteilt.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small261}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT II.}
\SourceLeaf{268b}
\pdfbookmark[1]{Erläuterungen zu [II.]}{orig-x1-agm-erlaeuterung-ii}
\begin{center}\textls[120]{Erläuterungen zu [II.], S. 177—180.}\end{center}
\par\indent Die Formeln [1], [5], [17] geben die bekannte\textsuperscript{***)} Reihenentwicklung des Ellipsenquadranten $q$ mit den Halbachsen $a,b$ $(a>b)$ nach Potenzen der Größe
\[B=\sqrt{\frac{a^2-b^2}{a^2}}\]
\noindent (siehe \textit{Abriß}, Gl. (21), S. 254, wo $k=B$ zu nehmen ist).
\par\indent In den Formeln [1], [5] ist der Faktor $\frac\pi2a$ unterdrückt. Die Gleichung [18] stellt, wenn man beiderseits den Faktor $a$ wegläßt, die Entwicklung von $\frac{a}{M(a,b)}$ nach Potenzen von $B$ dar (vergl. \textit{Abriß}, Gl. (19), S. 254). \textsc{Gauss} dürfte diese Entwicklung in derselben Weise gefunden haben, wie er sie im art. 7 der Abhandlung von 1800 (Werke III, S. 361, siehe dort S. 367) abgeleitet hat. Wir geben diese Ableitung hier wieder und verweisen auf eine zweite Art der Herleitung, die in der Aufzeichnung [III.] enthalten ist, und auf die wir weiter unten zurückkommen.
\par\indent Es ist
\[\frac{a}{M(a,b)}=\frac{a}{M(a+c,a-c)}=\frac1{M(1+B,1-B)}=\frac1{M(1,\sqrt{1-B^2})};\]
\noindent setzt man nun
\[B=\frac{2t}{1+t^2},\]
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent ***) Man vergl. die oben S. 254 Fußnote angeführte Abhandlung \textsc{Eulers}, wo S. 128 die Reihenentwicklung für den Ellipsenquadranten genau in der von \textsc{Gauss} benutzten Form gegeben wird. Die Übereinstimmung auch in den Bezeichnungen bestätigt, daß \textsc{Gauss} jene Abhandlung \textsc{Eulers} gekannt hat; \textsc{Euler} sowohl wie \textsc{Gauss} haben $q$, statt des \textsc{Euler}schen $n$ hat \textsc{Gauss} in den Formeln des art. [1.] $B$, in späteren Formeln der artt. [2.] und [5.] aber $\nu$; den Buchstaben $n$ dürfte \textsc{Gauss} vermieden haben, weil er mit $n$ eine ganze Zahl zu bezeichnen pflegte. Auf den ersten Durchschußblättern des \textsc{Leiste} hat sich \textsc{Gauss} (wie es scheint nach der \textsc{Fuss}schen Liste vom Jahre 1783) ein Verzeichnis der Werke \textsc{Eulers} angelegt, er hat sich also schon sehr früh lebhaft für \textsc{Euler} interessiert.\par}
\clearpage
\ArithmeticHead{262}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{269}
\noindent so wird
\[M(1+B,1-B)=M(1,\sqrt{1-B^2})=M\left(1,\frac{1-t^2}{1+t^2}\right)=\frac1{1+t^2}M(1+t^2,1-t^2).\]
\noindent Setzt man ferner in der Funktionalgleichung
\[M\left(1+\frac{2t}{1+t^2},\,1-\frac{2t}{1+t^2}\right)=\frac1{1+t^2}M(1+t^2,1-t^2)\]
\noindent die Entwicklung
\[\frac1{M(1+B,1-B)}=1+\alpha B^2+\beta B^4+\gamma B^6+\ldots\]
\noindent mit unbestimmten Koeffizienten ein, so findet man
\[\alpha=\frac14,\ \beta=\frac14\,.\,\frac9{16},\ \gamma=\frac14\,.\,\frac9{16}\,.\,\frac{25}{36},\ldots\]
\par\indent Den allgemeinen Zusammenhang zwischen dem agM. und dem vollständigen elliptischen Integral erster Gattung hat \textsc{Gauss} zu der Zeit, wo er jene Formeln in den \textsc{Leiste} einschrieb, jedenfalls noch nicht gekannt (siehe weiter unten).
\par\indent Die linke Seite der Formel [2] und das erste Glied von [6] geben also die Entwicklung von
\[\frac{Ba}{M(a,b)}=\frac{\sqrt{a^2-b^2}}{M(a,b)}=\frac{c}{M(a,b)}.\]
\par\indent Die Gleichung [6] entspricht somit der Formel (33) des \textit{Abrisses}, wenn man dort $x=z^2$ setzt. Sie enthält also den Zusammenhang zwischen dem agM. und den Reihen, deren Exponenten eine arithmetische Reihe zweiter Ordnung bilden, bezw. die Quadratzahlen sind\textsuperscript{*)}.
\par\indent Die Gleichung [2] enthält auf der rechten Seite nur die zwei ersten Glieder der Reihe $r^2$, die Gleichung [3] entsteht aus [2] bezw. [6], indem man $B$ ausrechnet; in solchen Operationen mit Reihen, deren Inversion und dergl. war \textsc{Gauss} schon in sehr früher Zeit wohlgeübt\textsuperscript{**)}.
\par\indent Übrigens ist der Koeffizient von $z^5$ in [3] unrichtig, die Reihe lautet
\begin{equation*}\tag*{$[3]'$}B=4z-16z^3+56z^5-160z^7-\ldots\end{equation*}
\par\indent Gleichung [4] ergibt sich, indem man [3] in [1] einsetzt; demgemäß ist auch in [4] der Koeffizient von $z^6$ unrichtig; die richtige Formel lautet
\begin{equation*}\tag*{$[4]'$}1-4z^2+20z^4+663z^6+\ldots\end{equation*}
\par\indent Wenn wir die Bedeutung der Formeln [3], [4] in moderner Ausdrucksweise hervorheben wollen, so werden wir sagen: \textls[120]{diese Formeln stellen die Uniformisierung des vollständigen elliptischen Integrals zweiter Gattung als Funktion des Moduls} $B$ \textls[120]{mit Hilfe der Modulfunktion dar.} Freilich ist hier alles noch rein formal, da eine analytische Bestimmung der Veränderlichen
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Solche Reihen betrachtet \textsc{Gauss} auch in der Tagebuchnotiz Nr. 58 vom 16. Febr. 1797; vergl. auch die Bemerkung \textsc{Scherings}, Werke III, S. 493, Zeile 4—6, wonach \textsc{Gauss} den Zusammenhang zwischen agM. und den Reihen, deren Exponenten die Quadratzahlen sind, 1794 gekannt haben soll. Mit dem agM. hat sich \textsc{Gauss}, wie er April 1816 an \textsc{Schumacher} schreibt (siehe oben Briefwechsel [7.], S. 247), seit 1791 beschäftigt. Wie \textsc{Gauss} in der Anzeige seiner Abhandlung \textit{Determinatio attractionis etc.} (Werke III, S. 360) angibt, hat er die Untersuchungen über das agM. unabhängig von den ähnlichen Untersuchungen von \textsc{Lagrange} (vergl. oben S. 251, Fußnote) und \textsc{Legendre} angestellt.
\par\indent **) Man vergl. z. B. die Tagebuchnotiz Nr. 49 vom 27. Dezember 1796 und die Methoden des Abschnittes [I.].
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small263}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT II.}
\SourceLeaf{270}
\noindent $z$ noch nicht gegeben wird. Diese ergibt sich erst später, siehe den Abschnitt [IV.]. Der Ausdruck [7] hat den Wert
\begin{equation*}\tag*{$[7]'$}\frac1{B^2}\left(\frac2\pi\frac qa-\frac{a}{M(a,b)}\right);\end{equation*}
\noindent aus der Gleichung (siehe \textit{Abriß}, Gleichung (33))
\[r^2=\frac{c}{M(a,b)}\]
\noindent folgt nämlich
\[\frac{a}{M(a,b)}=\frac{r^2}{B}.\]
\par\indent Abgesehen von dem Faktor $-\frac1{B^2}$ kommt der Ausdruck $[7]'$ auch in [19], oben S. 178, vor, ferner steht er mit der in [34], oben S. 180, auftretenden Größe $\mathbf L$ in der Beziehung
\begin{equation*}\tag*{$[7]''$}\frac{a}{M(a,b)}-\frac{2q}{\pi a}=\nu\mathbf L\qquad\left(\nu=B=\frac ca\right).\end{equation*}
\noindent Auf diese Beziehung kommen wir weiter unten (S. 265) zurück.
\par\indent Die Bedeutung der in den Formeln [11]—[16], [28], [29], [30], oben S. 178, 179, auftretenden Größe $\mathbf M$ ergibt sich am einfachsten wie folgt.
\par\indent In [35], oben S. 180, bedeutet $M$ das agM., und zwar ist
\[M\sqrt{1-\nu^2}=M(1,\sqrt{1-\nu^2})\,\text{\textsuperscript{*)}},\]
\noindent es ist also
\begin{equation*}\tag*{$[35]'$}K(\nu)=\frac1{M(1,\sqrt{1-\nu^2})}\,\text{\textsuperscript{**)}}.\end{equation*}
\par\indent Damit stimmt die Reihenentwicklung [33] (vergl. [2] und [6]), ferner die Funktionalgleichung [20], die in [32] und [39] wiederholt ist. Die Gleichung [38], worin $K'$ die Derivierte von $K$ nach $\nu$ bedeutet, kann zur Definition der Größe $L$ dienen. Aus der für $K'$ geltenden Funktionalgleichung [40] folgt dann in Verbindung mit [20] die in [29] angegebene Funktionalgleichung für $L$; unter derselben Nummer findet man die Definition von $\mathbf M$ als Quotienten von $L$ und $K$. Es ist also
\begin{equation*}\tag*{$[29]'$}\mathbf M(\nu)=1+\left(\nu-\frac1\nu\right)\frac{K'(\nu)}{K(\nu)}.\end{equation*}
\par\indent Mit der durch [38] definierten Größe $L$ steht die durch die Reihenentwicklung [34] erklärte Größe $\mathbf L$ in naher Beziehung\textsuperscript{***)}.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Die Unterscheidung zwischen den Buchstaben $M$ und $\mathbf M$ ist in der \textsc{Gauss}schen Handschrift nicht gemacht.
\par\indent **) $K(\nu)$ unterscheidet sich also von dem \textsc{Jacobi}schen
\[K=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}}\]
\noindent nur durch den Faktor $\frac2\pi$.
\par\indent ***) Die Unterscheidung zwischen den Buchstaben $\mathbf L$ und $L$ ist auch vom Herausgeber interpoliert (vergl. Fußnote *)). Wahrscheinlich hat \textsc{Gauss} die Bezeichnung gegen eine »Uraufzeichnung« geändert. So hat z. B. die Gleichung [38] ursprünglich gelautet $\nu K+(\nu^2-1)K'=L$ und ist dann durch Korrekturen in die oben wiedergegebene Form gebracht worden.
\par}
\clearpage
\ArithmeticHead{264}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{271}
\par\indent Für $\mathbf L$ zeigt zunächst die Vergleichung von [34] mit der Reihenentwicklung (21) des \textit{Abrisses} für den Ellipsenquadranten $q$, daß
\begin{equation*}\tag*{$[34]'$}-\frac\pi2a\mathbf L=\frac{dq}{d\nu}\end{equation*}
\noindent ist (in (21) ist $k=\nu$ zu nehmen)\textsuperscript{*)}. Ferner führt die Vergleichung der Reihenentwicklungen [33], [34] und ihrer Derivierten nach $\nu$ zu den Differentialrelationen [36] oder [37]. Die Vergleichung der aus [37] folgenden Gleichung
\begin{equation*}\tag*{$[38]'$}\mathbf L=\nu K+(\nu^2-1)K'\end{equation*}
\noindent mit [38] gibt die Beziehung zwischen $\mathbf L$ und $L$:
\begin{equation*}\tag*{$[34]''$}L=\frac1\nu\mathbf L=\frac12+\frac12\,.\,\frac12\,.\,\frac34\nu^2+\frac{1\,.\,1\,.\,3\,.\,3\,.\,5}{2\,.\,2\,.\,4\,.\,4\,.\,6}\nu^4+\ldots,\end{equation*}
\noindent sodaß also (vergl. $[34]'$
\begin{equation*}\tag*{$[34]'''$}-\nu a\frac\pi2L=\frac{dq}{d\nu}\end{equation*}
\noindent ist\textsuperscript{**)}. — Für das durch $[29]'$ definierte $\mathbf M$ verifiziert man sofort die Funktionalgleichung [30] oder [12] ([11] ist einfach die Umkehrung von [12]); aus dieser läßt sich die Entwicklung [28] unmittelbar herleiten. Die Potenzreihenentwicklung [13]\textsuperscript{***)} ergibt sich entweder direkt durch Anwendung der Funktionalgleichung [12] oder durch Division von $[34]''$ mit [33]. Diese doppelte Herleitung von [13] bildet eine erwünschte Bestätigung unserer Deutung der \textsc{Gauss}schen Formeln.
\par\indent Wir bemerken noch, daß sich aus den Differentialrelationen [37] sofort die homogenen linearen Differentialgleichungen zweiter Ordnung herleiten ließen, denen $K$ und $\mathbf L$ als Funktionen von $\nu$ genügen. Diese Differentialgleichungen gehören (nach $[38]'$) zu derselben \textls[120]{Klasse} (im Sinne von \textsc{Riemann}); $K$ und $\mathbf L$ sind in der späteren Terminologie von \textsc{Gauss} (\textit{Disquisitiones circa seriem}, 1812, Werke III, S. 130) \textls[120]{functiones contiguae}.
\par\indent Nun kann die Darstellung [14] bezw. [15] des Ellipsenumfangs durch Vergleichung mit den Reihenentwicklungen [5] oder [17] verifiziert werden. Wir setzen eine Ableitung durch Integralformeln hierher.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Dieselbe Entwicklung für $\frac{dq}{d\nu}$ findet sich auf Seite 129 der oben erwähnten \textsc{Euler}schen Abhandlung. \textsc{Euler} hat $a=1$. Die Bedeutung der Beziehung $[34]'$ wird weiter unten hervortreten.
\par\indent **) Wenn man die Integraldarstellung von $K$ beachtet, so erkennt man erst die wahre Bedeutung der von \textsc{Gauss} eingeführten Größe $L$. Aus $[34]'''$ folgt nämlich sofort
\[L=\frac2\pi\int_0^1\frac{x^2dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}},\]
\noindent so daß $L$ gewissermaßen als ein Gegenstück zu
\[K=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}},\]
\noindent erscheint. Es ist dies um so bemerkenswerter, als wie bereits erwähnt, \textsc{Gauss} zur Zeit, als er diese Aufzeichnungen machte, die Integraldarstellung von $K$ nicht gekannt hat.
\par\indent ***) In [13] ist, wahrscheinlich infolge eines Schreibfehlers, der Koeffizient von $x^6$ unrichtig; er lautet $\frac{41}{16048}$ (vergl. oben S. 188, art. [5.], Gleichung [28]).
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small265}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT II.}
\SourceLeaf{272}
\par\indent Aus den Integraldarstellungen von $q$ und $K$ folgen in bekannter Weise\textsuperscript{*)} die zuerst von \textsc{Legendre} (\textit{Exercices de calcul intégral} I, 1811, S. 61 u. ff.) aufgestellten Relationen (die sogenannten Klassenbeziehungen) zwischen den vollständigen Integralen erster und zweiter Gattung:
\begin{equation*}\tag*{$(\alpha)$}\frac\pi2\frac{dK}{d\nu}=\frac qa\frac1{\nu(1-\nu^2)}-\frac\pi2\frac K\nu,\end{equation*}
\begin{equation*}\tag*{$(\beta)$}\frac1a\frac{dq}{d\nu}=\frac1a\frac q\nu-\frac\pi2\frac K\nu,\end{equation*}
\noindent von denen die zweite $(\beta)$ vollständig mit der Gleichung $[7]''$ S. 263 übereinstimmt. Aus $(\alpha)$ ergibt sich
\[q=a\nu(1-\nu^2)\frac\pi2\frac{dK}{d\nu}+(1-\nu^2)\frac\pi2K,\]
\noindent und mit Rücksicht auf die Definition von $\mathbf M$ in $[29]'$:
\[q=\frac\pi2aK(1-\nu^2\mathbf M).\]
\noindent Diese Formel ist nichts anderes als die von \textsc{Gauss} aufgezeichnete Formel [14]. Wir haben sie noch einmal verifiziert, weil sich in den \textsc{Gauss}schen Formeln [14] und [15] eine Anzahl von Schreibfehlern befindet, die vielleicht daher rühren, daß \textsc{Gauss} in einer »Uraufzeichnung« $a$ statt $b$ geschrieben hatte (vergl. die Integralformel [10]). Die richtigen Gleichungen lauten für den Quadranten:
\begin{equation*}\tag*{$[14]'$}q=\frac\pi2aK\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)\left\{1-\frac{a^2-b^2}{a^2}\mathbf M\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)\right\},\end{equation*}
\begin{equation*}\tag*{$[15]'$}q=\frac\pi2a\frac{1-N\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)}{\text{Med. inter }1\text{ et }\dfrac ba},\end{equation*}
\noindent wo $N$ durch die Gleichung [16] definiert wird\textsuperscript{**)}.
\par\indent Setzt man in $[14]'$ für $\mathbf M$ seinen Wert $\mathbf M=\frac LK$ oder, mit Rücksicht auf $[34]''$,
\[\mathbf M=-\frac2\pi\frac1{\nu a}\frac1K\frac{dq}{d\nu},\quad\nu=\sqrt{\frac{a^2-b^2}{a^2}},\]
\noindent ein, so erhält man für $q$ den Ausdruck
\begin{equation*}\tag*{$[14]''$}q=\frac\pi2aK(\nu)+\nu\frac{dq}{d\nu},\end{equation*}
\noindent was mit der zweiten der \textsc{Legendre}schen Gleichungen $(\beta)$, also mit $[7]''$ übereinstimmt.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Vergl. z. B. H. \textsc{Durège}, \textit{Theorie der elliptischen Funktionen} (Leipzig 1878), S. 290.
\par\indent **) Während uns heute die Beziehung des agM. zum vollständigen Integral erster Gattung als die am nächsten liegende erscheint, tritt bei den älteren Analysten (\textsc{Landen}, \textsc{Lagrange}) die Beziehung zum vollständigen Integral zweiter Gattung immer zuerst hervor. Auch \textsc{Schumacher} hat, als er sich gelegentlich (Brief vom 5. April 1816, siehe oben Briefwechsel [6.], S. 246) mit dem agM. beschäftigte, als erstes Ergebnis die Formel $[15]'$ gefunden. Den Zusammenhang des agM. mit dem Ellipsenquadranten hat \textsc{Gauss} in der »\textit{Determinatio attractionis}« (1818) (Werke III, S. 354 oben) und in der Anzeige dieser Abhandlung (ebenda, S. 360) nach andern Methoden abgeleitet. Vergl. auch die aus 1800 stammende nachgelassene Abhandlung über das agM. (Werke III, S. 261 ff., besonders S. 373 die Formel für $dM(x,y)$, die auch in der Aufzeichnung [VI.], oben S. 208 vorkommt).
\par}
\noindent X1.\hfill34\par
\clearpage
\ArithmeticHead{266}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{273a}
\par\indent Die Aufzeichnung [6.] S. 180 steht mit den in den artt. [1.]—[5.] enthaltenen in keinem unmittelbaren Zusammenhang; sie ist darum bemerkenswert, weil sie zeigt, daß \textsc{Gauss} schon damals neben dem einfachen Algorithmus aus $a,b$ auch den aus $a$ und $\sqrt{a^2-b^2}$ sowie die aus beiden durch Rückwärtsverlängerung hervorgehenden Ketten (vergl. \textit{Abriß}, Artikel 1. S. 252) betrachtet hat. Das Zahlenbeispiel hängt mit $M(\surd2,1)$ (vergl. die Tagebuchnotiz Nr. 98, oben S. 260) zusammen.
\par\bigskip
\par\indent Die in dem Abschnitt [II.] zusammengestellten Leisteaufzeichnungen beginnen bei Seite 25. Da die den Tagebuchnotizen von 1796 entsprechenden Leistenotizen nur etwa bis zu der Seite 16 reichen, so ergibt sich also als untere Zeitgrenze für alle hier wiedergegebenen Aufzeichnungen das Jahr 1797; eine genaue Zeitbestimmung werden wir erst nach Besprechung der Abschnitte [III.] und [IV.] geben können. Die Notizen [II.] gehören zu den »irregulären« Eintragungen (vergl. oben S. 170, Fußnote *)), da sie mit ersichtlich späterer Schrift und Tinte auf zerstreuten Stellen, die bei den regulären Aufzeichnungen unbeschrieben geblieben waren, eingetragen sind. Ihre Form ist durchaus fragmentarisch, sie zeigen zahlreiche Schreib- und Rechenfehler (vergleiche z. B. [13], [14], [3], [4]) und Folgewidrigkeit in der angewandten Bezeichnung ($M,L$ in verschiedenen Bedeutungen, vergl. oben S. 263). Wir haben also in diesen Notizen nicht eine redigierte Darstellung fertiger Ergebnisse vor uns, sondern Rechnungen, die während der Arbeit, vielleicht zum Teil im Anschluß an ältere, für uns wohl verlorene Notizen gemacht worden sind. Daß solche ältere Notizen vorhanden waren, ist unzweifelhaft, da ja (vergl. oben S. 262 Fußnote *)) \textsc{Gauss} sich seit 1791 mit dem agM. beschäftigt hatte; auch hat die Angabe \textsc{Scherings}, daß \textsc{Gauss} schon 1794 den Zusammenhang des agM. mit den Reihen, deren Exponenten die Quadratzahlen sind, gekannt habe, sehr große innere Wahrscheinlichkeit (vergl. die Tagebuchaufzeichnungen Nr. 58 vom 16. Februar 1797 und Nr. 7 vom 24. Mai 1796). Ihrem Inhalte nach enthalten die Aufzeichnungen [II.] wesentlich drei Elemente:
\par\indent 1) Die Beziehung des agM. zum Ellipsenquadranten,
\par\indent 2) die Beziehung des agM. zu den Reihen, deren Exponenten die Quadratzahlen sind und die dadurch bedingte Einführung der Größe $z$,
\par\indent 3) die grundsätzliche Einführung des reziproken Wertes $K$ des agM. (vergl. oben S. 260) und seine Reihenentwicklung nach positiven ganzen Potenzen von $\nu$ (siehe [2], [6], [18], [33]), die den ganzen Notizen gleichsam als Unterbau zu Grunde liegt.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{266}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{273b}
\pdfbookmark[1]{Erläuterungen zu [III.]}{orig-x1-agm-erlaeuterung-iii}
\begin{center}\textls[120]{Erläuterungen zu [III.], S. 181—183.}\end{center}
\par\indent Die Reihe $\varphi x$ des ersten Zettels art. [1.] geht aus der Reihe (18) des \textit{Abrisses} (S. 254) hervor, indem man darin $k'=\frac1x$ setzt und dann noch mit $\frac1x$ multipliziert; sie genügt derselben Differentialgleichung (20) S. 254, der die Reihen (18), (19) Genüge leisten. Mit Hilfe der Differentialgleichung wird die Funktionalgleichung (1) des art. [2.], S. 182 hergeleitet, aus der dann im zweiten Zettel art. [2.] erschlossen werden soll, daß $\varphi$ den reziproken Wert eines agM. darstellt, so daß es sich also um eine neue Ableitung der Reihenentwicklung für $\frac1{M(1,k)}$ handelt. Es kommt dabei auf den Schluß an, daß eine Funktion $F(z)$, die der Funktionalgleichung
\begin{equation*}\tag*{$(\alpha)$}F\left(\frac{1+t^2}{2t}\right)=F(t^2)\end{equation*}
\noindent Genüge leistet, eine Konstante sein müsse (S. 183). Setzt man
\[\xi=\frac1t,\quad G\left(\frac1{t^2}\right)=F(t^2),\]
\noindent so lautet die Gleichung $(\alpha)$:
\clearpage
\fancyhead{}\fancyhead[R]{\small267}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT III.}
\SourceLeaf{274}
\begin{equation*}\tag*{$(\beta)$}G\left(\frac{2\xi}{1+\xi^2}\right)=G(\xi^2).\end{equation*}
\noindent Bildet man den Algorithmus (5) des \textit{Abrisses} (S. 252) und setzt
\[k_n=\frac{\bar c_n}{a_n}=\frac{2\sqrt{k_{n-1}}}{1+k_{n-1}},\qquad(n=1,2,\ldots)\]
\noindent so folgt aus $(\beta)$
\[G(k_0)=G(k_1)=\ldots=G(k_n).\]
\noindent Nun ist aber nach (6) des \textit{Abrisses} (S. 252)
\[\lim_{n\to\infty}k_n=1.\]
\noindent Wenn also die Funktion $G(x)$ so beschaffen ist, daß $\displaystyle\lim_{x\to1}G(x)$ als endlicher oder unendlich großer Wert existiert, der unabhängig ist von dem Wege, auf dem die Veränderliche $x$ in den Punkt $x=1$ einrückt, so ist für ein jedes $k_0$, für das $G(k_0)$ endlich und stetig ist,
\[G(k_0)=\lim_{n\to\infty}G(k_n)=\lim_{x\to1}G(x),\]
\noindent also in der Tat konstant. Dies ist aber nicht notwendig der Fall, wenn die Funktion $G(x)$ die angegebene Bedingung für $x=1$ nicht erfüllt; so befriedigt z. B. die Funktion
\[G(x)=\left\{\frac{iM(1,\sqrt{1-x^2})}{M(1,x)}\right\}^{\frac{2\pi i}{\log2}},\]
\noindent für die jene Bedingung nicht erfüllt ist, die Funktionalgleichung $(\beta)$, ohne sich auf eine Konstante zu reduzieren.
\par\indent Wir bemerken noch, daß die Funktionalgleichung für $M(t)=M(t,1)$, von der im art. [2.] Gebrauch gemacht wird, vollständig mit der übereinstimmt, die im art. 5. der Abhandlung von 1800 (Werke III, S. 365) benutzt wird.
\par\indent Aus der Feststellung, daß der reziproke Wert von $M(\surd1+y,1)$ mit dem von $V$ freien Gliede der Entwicklung von
\[\frac1{\sqrt{1+y\sin^2 V}}\]
\noindent übereinstimmt (siehe S. 183), folgt für $y=1$, daß der reziproke Wert von $M(\surd2,1)$ gleich dem absoluten Gliede der Entwicklung von $(1+\sin^2 V)^{-\frac12}$ sei. Von diesem absoluten Gliede hatte \textsc{Gauss} aber schon zu Anfang des Jahres 1797 bei S. 54 des \textsc{Leiste} eingeschrieben (siehe oben S. 149, art. [8.], daß es gleich
\[\frac2\pi\int_0^1\frac{dx}{\sqrt{1-x^4}}=\frac\varpi\pi\]
\noindent sei; vergl. auch die Aufzeichnung auf der Rückseite des Leistetitelblatts, oben S. 169, art. [5.]. Wir haben damit alles, was für einen Beweis der Bemerkung in der Nr. 98 des \textit{Tagebuchs} (siehe oben S. 260) erforderlich ist, hier nachgewiesen.
\par\indent Am Schluß des art. [2.], S. 183 bedeuten $s$ und $c$ den Sinus und Kosinus eines Winkels, die kleine Tabelle gibt für die in der ersten Spalte stehenden Grade die Werte von $M(1,\sin\alpha^\circ)$; eine ausführlichere und genauere solche Tabelle ist im Abschnitt [IV.] art. [6.], S. 189 aus der Scheda Ac abgedruckt, vergl. die Bemerkungen zu diesem Abschnitte weiter unten.
\begin{flushright}34\textsuperscript{*}\end{flushright}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{268}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{275}
\pdfbookmark[1]{Erläuterungen zu [IV.]}{orig-x1-agm-erlaeuterung-iv}
\begin{center}\textls[120]{Erläuterungen zu [IV.], S. 184—193.}\end{center}
\par\indent Die ersten 8 Seiten der Scheda Ac (begonnen November 1799) enthalten Aufzeichnungen über die analytische Geometrie des Raumes und die sphärische Trigonometrie. Nur auf S. 7 finden sich zwischen diesen geometrischen Notizen, aber in sorgfältiger Schrift und von Linien eingerahmt, drei Zeilen, mit den Reihenentwicklungen [1], [2], [3] (oben S. 184) für $\frac\varpi\pi$, von denen die erste und dritte schon Werke III, S. 423, art. [15.] abgedruckt sind. Die erste Entwicklung [1] stimmt mit der auf der Titelrückseite des \textsc{Leiste} stehenden und oben S. 169 wiedergegebenen Reihe überein. Ebenda ist auch die Reihe [2] angedeutet und mit ihrer Hilfe der Wert von $\frac\varpi\pi$ auf 15 Dezimalstellen berechnet. Dieselbe Reihe [2] ist auch im \textit{Tagebuch}, Nr. 91a mit der Datierung Juli 1798 aufgezeichnet. Mit der S. 8 schließen die geometrischen Betrachtungen ab und es folgen auf S. 9 zunächst die beiden Reihen [4], [5] für $\frac\varpi\pi-\frac\pi\varpi$, von denen die zweite Werke III, S. 423, art. [15] abgedruckt ist. Dann folgt die Aufzeichnung art. [2.], zu der man den Schluß des art. [2.] des vorigen Abschnitts [III.], S. 183, ferner den Brief an \textsc{Bessel} vom 3. September 1805 (siehe oben Briefwechsel, [3.], S. 238) vergleichen kann. Zu diesen Entwicklungen dürfte \textsc{Gauss} durch Untersuchungen, die der theoretischen Astronomie angehören, veranlaßt worden sein. In [6] bedeutet $c$ den Kosinus eines Winkels, $c2,c3,\ldots$ sind die Kosinus seiner Vielfachen. Bemerkenswert ist die elegante Kettenbruchentwicklung für den Quotienten der beiden ersten Koeffizienten $\frac{A'}A$. Dieser Quotient, der auch in der Aufzeichnung [25]—[28], S. 188, betrachtet wird, steht wie z. B. die Entwicklungen [28] zeigen, in engem Zusammenhang mit der im \textsc{Leiste} vorkommenden Funktion $\mathbf M$ (vergl. insbesondere Abschnitt [II.] Gl. [13] und [28])\textsuperscript{*)}. Der Zusammenhang dieser Entwicklungskoeffizienten mit dem agM. wird in wenig abweichender Form in den Gln. [23], [24] S. 188 hervorgehoben.
\par\indent Während die bisher betrachteten Notizen über das agM. vorwiegend formaler Natur waren, führen die Aufzeichnungen der artt. [3.] und [4.] in die Tiefen dieser Theorie ein. Auf den Weg, der \textsc{Gauss} zu der wichtigen Quotientendarstellung [7] geführt haben mag, wirft die Gleichung [10], S. 186, ein helles Licht, wenn man sie mit den Leisteformeln des art. [1.] von Abschnitt [II.] S. 177 vergleicht.
\par\indent Das Verhalten der Funktion $M(1,x)$, die \textsc{Gauss} mit $Mx$ bezeichnet, für große Werte von $x$ wird in erster Annäherung durch die Gleichung
\begin{equation*}\tag*{$(\alpha)$}\lim_{x\to\infty}\frac1xM(1,x)\log4x=\frac\pi2\end{equation*}
\noindent gegeben, die mit der Gleichung (14a) unseres \textit{Abrisses} (S. 255) übereinstimmt. Diese Gleichung kommt zwar in den hier zu besprechenden Aufzeichnungen nicht ausdrücklich vor, sie liegt aber, wie wir sehen werden, der Quotientendarstellung [7] zugrunde und spielt auch in späteren Entwicklungen von \textsc{Gauss} zum agM. namentlich bei der Ableitung des »Schönen Lehrsatzes«\textsuperscript{**)} eine wichtige Rolle, wo auch ein Weg für ihre Ableitung angedeutet ist; wir haben im Artikel 2. des \textit{Abrisses} diese Andeutungen ausgeführt. Es kommt dabei die Beziehung des agM. zum Ellipsenquadranten zur Geltung, indem nämlich durch diese Beziehung die Anwendung der Methoden ermöglicht wird, die \textsc{Euler} in der oben (S. 254, Fußnote) genannten Abhandlung \textit{Animadversiones etc.} der Opuscula varii argumenti II angegeben hat. In dieser Abhandlung untersucht \textsc{Euler} das Verhalten des Ellipsenquadranten $q$, wenn die große Achse den festen Wert 1
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Man vergl. auch Werke III, S. 371, und \textsc{Gauss}' Brief an \textsc{Schumacher} vom April 1816, siehe oben Briefwechsel [7.], S. 247, ferner die allgemeinen Formeln, Werke III, S. 128, 129, (\textit{Disquisitiones circa seriem etc.} 1812).
\par\indent **) Siehe Abschnitt [IX.] art. [4.], S. 220.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small269}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT IV.}
\SourceLeaf{276}
\noindent behält, während die kleine Achse $p$ sich der Null annähert. Zunächst folgt das auch geometrisch evidente Resultat, daß
\[\lim_{p\to0}q=1\]
\noindent sein muß. Die Betrachtung der linearen Differentialgleichung zweiter Ordnung, der $q$ als Funktion von $p$ genügt (a. a. O. S. 147):
\[p(1-p^2)\frac{d^2q}{dp^2}-(1+p^2)\frac{dq}{dp}+pq=0,\]
\noindent leitet \textsc{Euler} zu dem Ansatz (a. a. O. S. 155)
\[q=1+Ap^2+Bp^4+\,.\,.-\left(\frac12p^2+\beta p^4+\,.\,.\right)\log p.\]
\noindent Für $A$ findet \textsc{Euler} zunächst induktiv durch numerische Rechnung den Wert
\[A=\log2-\frac14,\]
\noindent den er dann durch Vergleichung des Ellipsenbogens mit einem Parabelbogen bestätigt. In der von \textsc{Borchardt} ausgearbeiteten und im Bande I der Werke \textsc{Jacobis} auszugsweise abgedruckten Vorlesung von \textsc{Jacobi}, wird (S. 522—525) die \textsc{Euler}sche Methode auf das Integral erster Gattung angewandt. In der ursprünglichen \textsc{Borchardt}schen Ausarbeitung, die von dem abgedruckten Texte nicht unbeträchtlich abweicht, lautet die betreffende Stelle, wie folgt:
\par\indent »Man erhält als Endwert für $\varkappa=0$
\[K'=\log\frac4{\varkappa}\ \text{\textsuperscript{*})]}.\]
\noindent Dieses Resultat hat zuerst \textsc{Euler} gefunden und veröffentlicht in dem Werke Opuscula varii argumenti, welches man häufig auf Auktionen bekommt; es findet sich auch im \textsc{Legendre} [\textit{Exercices de calcul intégral} I, 1811, § 72ff.]. Die Schwierigkeit seiner Herleitung bestand nicht in der Form des Resultats, da man schon lange wußte, daß man bei solchen Entwicklungen, welche Potenzen enthalten, auch einen logarithmischen Term beifügen muß; ja man konnte in unserem Falle sogar leicht finden, daß der Endwert $=\log\frac n{\varkappa}$ war, aber der numerische Wert von $n$ war sehr schwer zu ermitteln, was man bei \textsc{Legendre} nachsehen kann, der zwar den Wert $n=4$ findet, aber keinen stringenten Beweis dafür gibt.«
\par\indent Wie man sofort erkennt, ist die Gleichung \textsc{Jacobis} mit der oben angegebenen Gleichung $(\alpha)$ gleichwertig. Da \textsc{Gauss} die Beziehung zwischen dem agM. und dem Ellipsenquadranten gekannt hat (siehe Abschnitt [II.] Gln. [14], [15], S. 178), so könnte er die Gleichung $(\alpha)$ bezw. die Gleichung
\begin{equation*}\tag*{$(\beta)$}\lim_{p\to0}M(1,p)\log\frac4p=\frac\pi2\end{equation*}
\noindent in folgender Weise unmittelbar aus dem \textsc{Euler}schen Resultat abgeleitet haben. Nehmen wir $a=1$, so folgt aus den Formeln [14] (siehe die berichtigte Formel $[14]'$ S. 265) und [35] des Abschnitts [II.] S. 180, wenn man $\nu^2=1-p^2$ setzt, die Gleichung
\[\frac1{M(1,p)}=K(\nu)=\frac2\pi\left(\frac{1-p^2}{p}\frac{dq}{dp}+q\right).\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Hier ist $K'=\displaystyle\int_0^{\frac\pi2}\frac{d\varphi}{\sqrt{1-(1-\varkappa^2)\sin^2\varphi}}$.\par}
\clearpage
\ArithmeticHead{270}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{277}
\par\indent Nun ist nach \textsc{Euler}
\[q=1+\left(\log2-\frac14\right)p^2-\frac12p^2\log p+p^4[\ldots],\]
\noindent also
\[\frac{dq}{dp}=(2\log2-1)p-p\log p+p^3[\ldots]\]
\noindent und
\[\frac{1-p^2}{p}\frac{dq}{dp}+q=2\log2-\log p+p^2[\ldots],\]
\noindent woraus die Gleichung $(\beta)$ ohne weiteres hervorgeht. Daß \textsc{Gauss} ursprünglich diese Herleitung angewandt hat, ist darum sehr wahrscheinlich, weil sie sich an die im \textsc{Leiste} aufgezeichneten Formeln des Abschnitts [II.] ganz \textls[120]{unmittelbar} anknüpfen läßt.
\par\indent Dagegen kann der von \textsc{Gauss} in der späteren Aufzeichnung des Abschnittes [IX.] art. [4.] angedeutete Weg mehr als eine \textls[120]{Übertragung} des von \textsc{Euler} für den Ellipsenquadranten vorgezeichneten Verfahrens auf das agM. bezw. auf die Funktion $K(\nu)$ bezeichnet werden; auch dafür standen \textsc{Gauss} schon hier alle erforderlichen Mittel zur Verfügung, indem er aus den Differentialrelationen [37] des Abschnitts [II.] nur die lineare Differentialgleichung zweiter Ordnung für $K(\nu)$ herzuleiten brauchte, um Schritt für Schritt dem Vorgange \textsc{Eulers} folgen zu können.
\par\indent Jedenfalls können wir sagen, \textls[120]{daß} \textsc{Gauss} \textls[120]{das Verhalten von} $M(1,x)$ \textls[120]{für große Werte von} $x$ \textls[120]{mit Hilfe des Ellipsenquadranten erforscht hat und zwar auf einem Wege, der ihm durch die} \textsc{Euler}\textls[120]{sche Abhandlung »}\textit{Animadversiones etc.}\textls[120]{« vorgezeichnet war.}
\begin{center}*\hspace{2cm}*\\[-.7ex]*\end{center}
\par\indent Der weitere Fortgang von \textsc{Gauss}' Untersuchungen liegt jetzt klar zu Tage.
\par\indent Es ist nach der Formel [3] im \textsc{Leiste} (Abschnitt [II.], S. 177)
\begin{equation*}\tag*{$[3]'$}B=4z-16z^3+56z^5-\ldots;\end{equation*}
\noindent setzt man hierin
\[B=\frac1x,\quad z=\frac1{\mathfrak z},\]
\noindent so kommt die Formel
\begin{equation*}\tag*{$[10]'$}x=\frac1{\dfrac4{\mathfrak z}-\dfrac{16}{\mathfrak z^3}+\dfrac{56}{\mathfrak z^5}-\dfrac{160}{\mathfrak z^7}-\ldots}\end{equation*}
\noindent zum Vorschein, die mit [10], S. 186 übereinstimmt; wir haben nur der Deutlichkeit wegen $\mathfrak z$ an Stelle des von \textsc{Gauss} benutzten $z$ geschrieben, weil später in [22], S. 188 und von [32], S. 190 an) $z$ in derselben Bedeutung wie im \textsc{Leiste} benutzt wird.
\par\indent Aus $[10]'$ ergibt sich
\[\log\mathfrak z=\log\left(4x-\frac1x-\frac9{32}\frac1{x^3}-\ldots\right),\]
\noindent so daß die Gleichung $(\alpha)$ auch in der Form
\[\lim_{x\to\infty}\frac1xM(1,x)\log\mathfrak z=C\]
\noindent geschrieben werden kann. Dies veranlaßt nun zu setzen
\[M(1,x)=\frac{C(x-\alpha x^{-1}-\beta x^{-3}-\ldots)}{\log\mathfrak z};\]
\noindent die Koeffizienten $\alpha,\beta,\ldots$ lassen sich numerisch bestimmen, ihre Werte stehen im art. [3.], S. 186.
\clearpage
\fancyhead{}\fancyhead[R]{\small271}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT IV.}
\SourceLeaf{278}
\par\indent Jetzt macht \textsc{Gauss} die »Observatio« [9]. Diese leitet ihn zu der Vermutung, daß der Zähler »omisso factore $C$« auch allgemein ein agM. sein könnte, und da der reziproke Wert des agM. einfacher zu behandeln ist, als das agM. selbst, so setzt er in [13] den Zähler $=\frac CQ$ und findet für $Q$ die Entwicklung [14], aus der er gemäß Abschnitt [III.] art. [2.], S. 182 die Aussage [15] erschließt. Nun macht er ähnlich wie schon für $x=\sqrt2$ im \textsc{Leiste} (siehe oben S. 149, art. [8.]) den Übergang zur Integraldarstellung, schreibt aber zunächst, wohl infolge eines Rechenfehlers, das unrichtige
\[\int_0^1\sqrt{\frac{1-r^2}{x^2-r^2}}\,dr,\]
\noindent neben das er erst später (mit ersichtlich anderen Schriftzügen und anderer Tinte) berichtigend das Integral erster Gattung setzt\textsuperscript{*)}. Die Reihenentwicklung [14], die genau mit der Funktion $\varphi x$ der Aufzeichnung [III.] art. [1.] übereinstimmt, läßt jetzt $Q$ als agM. erkennen, was in der Gleichung [20] ausgesprochen ist. »Numerator pro $\frac1k$« bedeutet dort soviel, wie der Zähler des Ausdrucks in [7] für $x=\frac1k$. Das »demonstr[atum]« deutet darauf hin, daß es sich um den Beweis einer früher gehegten Vermutung handelte (vergl. oben), die unerklärliche Buchstabenverbindung GALEN (verschnörkelte Großbuchstaben) erinnert an das »vicimus GEGAN« der Tagebuchnotiz Nr. 43 vom 21. Oktober 1796.
\par\indent Die jetzt gewonnene \textls[120]{allgemeine} Einsicht, daß der reziproke Wert des agM. das vollständige Integral erster Gattung ist, liefert nicht nur aufs neue den Beweis der in der Tagebuchnotiz vom 30. Mai 1799 gemachten Bemerkung (siehe oben S. 260), sondern muß als ausschlaggebend dafür angesehen werden, daß \textsc{Gauss} von nun ab seine Aufmerksamkeit dem allgemeinen elliptischen Integral \textls[120]{erster} Gattung als der wahren Verallgemeinerung des lemniskatischen Integrals zuwendet. Die »Peripheria Ellipseos« tritt in der Gleichung [22] noch einmal auf. Die kleine Zahlenrechnung zeigt, daß \textsc{Gauss} hier die Formel [4] des \textsc{Leiste} (Abschnitt [II.], S. 177) nachgerechnet hat, indem er in die Entwicklung [1] (S. 177) den Wert [3] einsetzt. Er begeht aber wieder einen Rechenfehler, denn statt $-176$ muß richtig $+551$ stehen, wodurch statt $-64z^3$ der richtige Wert $+663z^3$ zum Vorschein kommt.
\par\indent Mit der Formel [22] ändert sich die Bedeutung des Buchstaben $z$; von nun ab ist $z$ der reziproke Wert der in [10] mit demselben Buchstaben bezeichneten Größe (unseres $\mathfrak z$), hat also dieselbe Bedeutung wie in den Formeln des \textsc{Leiste}, Abschnitt [II.]. Nach einigen Zwischenrechnungen drückt \textsc{Gauss} in [32] die Größe $z$ durch $s=\frac1x$ aus, die logarithmische Derivierte dieses Ausdrucks wird schon in [29] betrachtet. Dabei hat $s$ dieselbe Bedeutung wie das $B$ in der Leisteformel [3] Abschnitt [II.], S. 177, so daß also [32] durch Inversion der berichtigten Reihe [3] bezw. der in $[10]'$, S. 270 auftretenden Reihe, für $x=\frac1s$, $\mathfrak z=\frac1z$ hervorgeht. Nun bildet er die Funktion $P(s)$, die nach der Reihenentwicklung [36] (vergl. [33] im \textsc{Leiste}, Abschnitt [II.], S. 180) und nach [37] (vergl. [35] im \textsc{Leiste}, Abschnitt [II.], S. 180) durch die Gleichung
\begin{equation*}\tag*{$[37]'$}M(1,\sqrt{1-s^2})=\frac1{P(s)}\end{equation*}
\noindent definiert werden kann. Der in [37] benutzte Buchstabe $c$ hat nämlich die Bedeutung $\sqrt{1-s^2}$, wobei man etwa an cosinus oder an die \textsc{Gauss} geläufige Bezeichnung $c=\sqrt{a^2-b^2}$ für $a=1$, $b=s$ zu denken hat. Setzt man in die Reihe [36] für $s$ seinen Ausdruck aus $[10]'$
\begin{equation*}\tag*{$[10]''$}s=4z-16z^3+56z^5-160z^7-\ldots\end{equation*}
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Der Abdruck gibt an dieser Stelle (S. 187) die Anordnung der Handschrift genau wieder.\par}
\clearpage
\ArithmeticHead{272}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{279}
\noindent ein, so ergibt sich für $P(s)$ die Darstellung [33], deren Umformung in die Summe von zwei Quadraten [34] sehr nahe liegt. Die Gleichung [35] dürfte \textsc{Gauss} dann mit Hilfe der ihm bekannten Formel (\textsc{Leiste}, [6] Abschnitt [II.], S. 177)
\begin{equation*}\tag*{$[6]'$}sP(s)=s+\frac14s^3+\frac14\,.\,\frac9{16}s^5+\ldots=(2z^{\frac12}+2z^{\frac92}+\ldots)^2\end{equation*}
\noindent abgeleitet haben. Die Formel [38] und die ihr äquivalente [39] (in dieser hat $c$ wieder die Bedeutung $\sqrt{1-s^2}$) ist nun nichts anderes als die Quotientendarstellung aus [7] in den neuen Bezeichnungen; wir können sie in der Form
\begin{equation*}\tag*{$[38]'$}\log z=-\frac\pi2\frac{M(1,\sqrt{1-s^2})}{M(1,s)}\end{equation*}
\noindent schreiben, in der sie dann unmittelbar mit der Hauptformel (38) unseres \textit{Abrisses} (S. 256) übereinstimmt. Wir werden ihr auf S. 34 der Scheda Ac (Abschnitt [V.] art. [5.], S. 197) wieder begegnen.
\par\indent Wir sehen, daß sich \textsc{Gauss} durch diese Untersuchungen in den vollen Besitz der Theorie des agM. gesetzt hat. Während er im \textsc{Leiste} die Größe $z$ nur in formaler Weise, nämlich durch den Reihenansatz [6], S. 177 definierte, erzielt er hier die genuine analytische Definition $[38]'$ von $z$ durch das agM., d. h. er hat jetzt das geleistet, was im Artikel 3. unseres \textit{Abrisses} dargestellt ist. Endlich eröffnet ihm der Zusammenhang zwischen dem agM. und dem vollständigen elliptischen Integral erster Gattung den Zugang zu der allgemeinen Theorie der elliptischen Funktionen, indem die Formel $[38]'$ die Größe $-\frac2\pi\log z$ direkt durch den Periodenquotienten darstellt\textsuperscript{*)}.
\par\indent Die auf diese Theorie bezüglichen Aufzeichnungen der Scheda Ac sind in dem Abschnitt [V.] enthalten. Ehe wir auf diesen eingehen, bemerken wir noch wiederholt, daß die im art. [6.] S. 189 enthaltene Tabelle eine Erweiterung der am Schlusse des Abschnitts [III.], S. 183 befindlichen darstellt. Ferner möge noch mit wenigen Worten auf die Bedeutung der in den artt. [8.] und [9.] enthaltenen Aufzeichnungen hingewiesen werden, die auch schon im Bande III der Werke S. 423—425 abgedruckt sind\textsuperscript{**)}.
\par\indent In [31], S. 189 setzt \textsc{Gauss} für $M(1,\sin\varphi)$ eine trigonometrische Reihe an. Er scheint sich aber überzeugt zu haben, daß es auch hier zweckmäßiger ist, den reziproken Wert zu entwickeln, und findet, daß die Koeffizienten dieser Entwicklung in einfacher Weise von der lemniskatischen Periode abhängen. Insbesondere erweist sich das absolute Glied $N$ gleich $2\frac{\varpi^2}{\pi^2}$, ein Resultat, das mit dem im art. [13.] des Abschnitts [I.] der weiter unten abgedruckten Abhandlung »\textit{Zur Theorie der transcendenten Functionen gehörig}«\textsuperscript{***)} ausgesprochenen Theorem (das \textsc{Gauss} dort als »zu den Hauptsätzen dieser Theorie« gehörig bezeichnet) im Zusammenhang steht. In der Formel für den Maximalwert der dort betrachteten Funktion $\varphi a$ bedeutet nämlich $\varpi$ die lemniskatische Periode. Die im art. [9.] bewiesene Reihenidentität [41], S. 191
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Das \textsc{Gauss}sche $z$ ist nichts anderes als das \textsc{Jacobi}sche $\sqrt q$.
\par\indent **) Der Abdruck ist im ganzen dem Original entsprechend, obgleich nicht philologisch genau. In der ersten Formel findet sich jedoch ein störendes Versehen, indem nämlich \textsc{Schering} statt des auf der rechten Seite von [40] stehenden Ausdrucks $P\cos\varphi$, gesetzt hat $\frac1{M(1,\cos\varphi)}$, während es nach [37] heißen müßte $\frac1{M(1,\sin\varphi)}$.
\par\indent ***) Aus dem Handbuch \textbf{16}, Bb; die Abhandlung ist auszugsweise bereits Werke III, S. 436 abgedruckt. Die hier in Rede stehende Stelle findet sich (mit Änderungen gegen die Handschrift) auf S. 441.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small273}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT IV.}
\SourceLeaf{280}
\noindent hat \textsc{Gauss} im Jahre 1830 der Philosophischen Fakultät zu Göttingen als Preisaufgabe vorgeschlagen, die Aufgabe ist jedoch nicht gestellt worden\textsuperscript{*)}.
\par\indent Die Vergleichung der Abschnitte [II.], [III.], [IV.] zeigt vor allem, daß die Leisteaufzeichnungen [II.] früher entstanden sind als [III.] und [IV.]. Erstens sind die in [II.] angewandten Methoden sehr viel primitiver als die der Abschnitte [III.] und [IV.], nämlich rein formal, andererseits bilden die in [II.] gegebenen Reihenentwicklungen für den reziproken Wert des agM. und die daselbst zusammengestellten Formeln für den Ellipsenquadranten die Grundlage für die Betrachtungen von [III.] und [IV.]. Aber auch die Aufzeichnungen [II.] dürften nach dem 30. Mai 1799 entstanden sein; denn sie enthalten alle Hilfsmittel, um die in der Tagebuchnotiz Nr. 98 von diesem Tage (siehe S. 260) angegebene Gleichung
\[\frac\pi\varpi=M(\surd2,1)\]
\noindent zu beweisen, und es unterliegt auch keinem Zweifel, daß \textsc{Gauss} das auf dem Leisteschutzblatt bei dem Werte $1{,}198\pm$ später hinzugesetzte »$=\frac\pi\varpi$« (siehe oben S. 146, art. [3.] und die zugehörige Bemerkung S. 150) gerade um den 30. Mai 1799 geschrieben hat. Wahrscheinlich werden wir die Aufzeichnungen [II.] auf die Sommermonate 1799 anzusetzen haben.
\par\indent Für die Datierung der Aufzeichnungen [III.] und [IV.] bietet das \textit{Tagebuch} die nötigen Anhaltspunkte. Die Nr. 100 vom November 1799 »circa terminos medios arithmetico-geometricos multa nova deteximus« fällt zeitlich mit dem Beginn der Scheda Ac (November 1799, siehe S. 184 die Überschrift) zusammen; der erste Satz der am 14. Dezember 1798 zu Helmstedt niedergeschriebenen Nr. 101: »Medium arithmetico-geometricum tamquam quotientem duarum functionum transcendentium repraesentabile esse iam pridem inveneramus« bezieht sich offenbar auf die Gleichung [7], S. 186, und damit sind die artt. [1.]—[3.], oben S. 184—187, auf November 1799 datiert; sie sind noch in Braunschweig geschrieben. Der zweite Satz von Nr. 101 »nunc alteram harum functionum ad quantitates integrales reducibilem esse deteximus« bezieht sich auf die Gleichungen [13]—[16] des art. [4.], S. 187; diese Gleichungen und damit der ganze art. [4.] sind also schon im Dezember in Helmstedt geschrieben\textsuperscript{**)}. Die Funktion $\varphi(x)$ des Abschnitts [III.], S. 181, stimmt, wie schon bemerkt, mit $Q$ in Gl. [15], S. 187 überein; man liest ferner in der Nr. 102 des \textit{Tagebuchs} vom 23. Dezember: »Medium arithmetico-geometricum ipsum est quantitas integralis«, was mit der Bemerkung der Abhandlung von 1800, art. 8, Werke III, S. 370: »Hoc itaque modo media nostra arithmetico-geometrica ad quantitates integrales revocata sunt« fast wörtlich übereinstimmt. An dieser letzteren Stelle ist von der linearen Differentialgleichung zweiter Ordnung die Rede, der der reziproke Wert des agM. Genüge leistet; diese Differentialgleichung wird im Abschnitt [III.] aufgestellt, man wird also den in [III.] abgedruckten Zettel mit der Tagebuchnotiz Nr. 102 in Verbindung zu setzen haben.
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Nach den Fakultätsakten lautet die von \textsc{Gauss} vorgeschlagene Aufgabe wie folgt:
\par\noindent »Demonstretur per methodos rigorosas atque concinnas aequalitas, quae intercedit inter seriem infinitam
\[1+\left(\frac12\right)^3x+\left(\frac{1\,.\,3}{2\,.\,4}\right)^3xx+\left(\frac{1\,.\,3\quad5}{2\,.\,4\,.\,6}\right)^3x^3+\left(\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,6\,.\,8}\right)^3x^4+\text{etc.}\]
\noindent atque quadratum seriei infinitae
\[1+\left(\frac14\right)^2x+\left(\frac{1\,.\,5}{4\,.\,8}\right)^2xx+\left(\frac{1\,.\,5\,.\,9}{4\,.\,8\,.\,12}\right)^2x^3+\left(\frac{1\,.\,5\,.\,9\,.\,13}{4\,.\,8\,.\,12\,.\,16}\right)^2x^4+\text{etc.«}\]
\noindent Wie man sieht, hat \textsc{Gauss} an die Stelle des in der Scheda Ac auftretenden $x^2$ hier $x$ gesetzt. Mit derselben Änderung ist die Gleichung [41] auch Werke III, S. 424 abgedruckt.
\par\indent **) Bei Gl. [13] beginnt ersichtlich andere Tinte.
\par}
\par\smallskip\noindent X1.\hfill35
\clearpage
\ArithmeticHead{274}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{281a}
\par\indent An den Schluß von [III.], S. 183, knüpft art. [5.] von [IV.], S. 188 unmittelbar an, ferner ist die Tabelle der Werte von $M\sin\varphi$ auf S. 189 eine wesentliche Erweiterung der am Ende von [III.], S. 183 befindlichen; \textsc{Gauss} wird also nach dem 23. Dezember 1799 wieder die Eintragungen in die Scheda Ac fortgesetzt und die artt. [5.]ff.\textsuperscript{*)} vor dem 13. Februar 1800 geschrieben haben. Die Tagebuchnotiz Nr. 103 von diesem Tage bezieht sich nämlich auf die Theorie der ternären quadratischen Formen, und eine von diesen Formen handelnde Eintragung findet sich auf S. 22 der Scheda (gedruckt Werke II, S. 311). Die vom 6. Mai 1800 an gemachten Tagebuchaufzeichnungen Nr. 105ff. stehen wieder mit den späteren Aufzeichnungen der Scheda Ac, zu deren Besprechung wir jetzt übergehen, in Übereinstimmung.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Danach gehört also der Zettel [III.] sowohl der Zeit der Abfassung als auch dem Inhalte nach zwischen die artt. [4.] und [5.] des der Scheda Ac entnommenen Abschnitts [IV.]; daß er beim Abdruck vorangestellt worden ist, geschah nur, um die fortlaufende Wiedergabe des Inhalts der Scheda Ac nicht zu unterbrechen.\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{274}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{281b}
\pdfbookmark[1]{Erläuterungen zu [V.]}{orig-x1-agm-erlaeuterung-v}
\begin{center}\textls[120]{Erläuterungen zu [V.], S. 194—206.}\end{center}
\par\indent Die Funktion [2] ist der in der Tagebuchnotiz Nr. 108 von Ende Mai 1800 erwähnte »sinus lemniscaticus universalissime acceptus«\textsuperscript{**)}. Sie ist mit den in [1] durch das agM. definierten Größen $\varpi,\varpi'$ nach der Analogie des sinus lemniscaticus gebildet. In der Tat haben wir z. B. in der Scheda Aa, S. 8 die Darstellung
\begin{equation*}\tag*{$[2]'$}\operatorname{sl}\varphi=\frac\pi\varpi\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\operatorname{sc}\varphi-\frac\pi\varpi\frac4{e^{\frac32\pi}-e^{-\frac32\pi}}\operatorname{sc}3\varphi\ \text{etc},\end{equation*}
\noindent wo sl den sinus lemniscaticus, sc den sinus circuli, d. h. den gewöhnlichen Sinus bedeutet und $\varphi$ beiderseits im \textls[120]{Gradmaß} zu denken ist\textsuperscript{***)}; will man also, wie es \textsc{Schering} beim Abdruck dieser und ähnlicher Formeln im Bande III der Werke (S. 417 ff.) getan hat, auf \textls[120]{Bogenmaß} reduzieren, so hat man für $\varphi=180^0$ linker Hand den halben Lemniskatenumfang $\varpi$ und rechter Hand den halben Kreisumfang, also $\pi$ zu nehmen, dabei ist das lemniskatische $\varpi$ aus dem in [1] definierten $\varpi$ zu bilden, indem man $\mu=1$ setzt. Es ist nämlich (siehe die Tagebuchnotiz Nr. 98, oben S. 260) in diesem Fall
\begin{equation*}\tag*{$[1]'$}\varpi=\varpi'=\frac\pi{M(\surd2,1)}.\end{equation*}
\noindent Für diesen Wert $\mu=1$ ergibt die Formel [2] unmittelbar die Darstellung $[2]'$ des sinus lemniscaticus in der Form, wie sie Werke III, S. 417, art. [6.] angegeben ist\textsuperscript{\(\dagger\))}, d. h. beiderseits auf Bogenmaß reduziert.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent **) An einer späteren Stelle der Scheda Ac, nämlich S. 39, siehe den art. [8] oben S. 200, bezeichnet \textsc{Gauss} die Umkehrungsfunktion des Integrals
\[\varphi=\int\frac{dx}{\sqrt{(1-x^2)\left(1+\frac{x^2}{\mu^2}\right)}}\]
\noindent geradezu mit $x=\operatorname{sl}\varphi$, also mit demselben Zeichen, das er auch häufig (siehe z. B. die gleich folgende Gleichung $[2]'$ in unserem Text) für den sinus lemniscaticus im engern Sinne verwendet.
\par\indent ***) Vergl. die Aufzeichnung oben S. 170, art. [8.], wo aber $\varphi$ und $\chi$ im Bogenmaß zu denken sind, was durch den Faktor $\frac\pi\varpi$ bei $\varphi$ angezeigt wird.
\par\indent $\dagger$) \textsc{Schering} hat in dieser Formel $\psi$ an Stelle des \textsc{Gauss}schen $n$ gesetzt; mit derselben Änderung hat er auch die Formel [2] und einen Teil der übrigen in unserem [V.] Abschnitt zusammengestellten Formeln Werke III, S. 433—435 wiedergegeben.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small275}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT V.}
\SourceLeaf{282}
\par\indent Im art. [2.] werden die Funktionen $T$ und $W$ eingeführt; sie sind ganz nach der Analogie der lemniskatischen $P,Q$ gebildet, die \textsc{Gauss} in der Scheda Aa eingeführt hatte (siehe Werke III, S. 415 art. [4.] ff., insbesondere art. [8.], S. 418) und die auch in der Scheda Ac (siehe in den artt. [8.], S. 201 und [11.], S. 203 die Formeln für $P^2$ und $Q^2$) vorkommen. Hier bei den Funktionen $T$ und $W$ tritt auch wieder $\varphi$ im Gradmaß auf, was die Gleichung $T\,90^0=\surd\cos\nu$ besonders deutlich zeigt. Es ist jedoch zu bemerken, daß \textsc{Gauss} bei dieser Bezeichnungsweise links, d. h. bei $T\varphi,W\varphi$, geradezu $\varphi=n\varpi$, und rechts, d. h. unter dem trigonometrischen Funktionszeichen ebenso $\varphi=n\pi$ nimmt, also nicht, wie wir erwarten würden, $\varphi^0=n\,.\,180^0$.
\par\indent Um die Beziehung zwischen den Funktionen $T,W$ und den \textsc{Jacobi}schen Thetafunktionen möglichst deutlich hervortreten zu lassen, sollen die in den artt. [2.], [3.] und [5.] enthaltenen \textsc{Gauss}schen Formeln hier in der neueren Bezeichnungsweise wiedergegeben werden, wobei wir uns an H. \textsc{Webers} \textit{Elliptische Funktionen und algebraische Zahlen}, Braunschweig 1891, anschließen wollen.
\par\indent Setzt man
\[q=e^{-\frac{\varpi'}\varpi\pi}\]
\noindent und
\[\begin{aligned}
\vartheta_{00}\,n|q&=1+2q\cos2n\pi+2q^4\cos4n\pi+2q^9\cos6n\pi+\ldots\\[4pt]
\vartheta_{11}\,n\,q)&=2q^{\frac14}\sin n\pi-2q^{\frac94}\sin3n\pi+2q^{\frac{25}4}\sin5n\pi-\ldots\\[4pt]
\vartheta_{10}(n|q)&=2q^{\frac14}\cos n\pi+2q^{\frac94}\cos3n\pi+2q^{\frac{25}4}\cos5n\pi+\ldots\\[4pt]
\vartheta_{01}(n|q)&=1\quad2q\cos2n\pi+2q^4\cos4n\pi-2q^9\cos6n\pi+\ldots
\end{aligned}\]
\noindent so ist, wenn wir in Übereinstimmung mit \textsc{Gauss} $\varphi=n\varpi$ nehmen,
\[\begin{aligned}
W\varphi&=\sqrt{M(1,\cos\nu)}\,\vartheta_{00}(n|q)\\[4pt]
T\varphi&=\frac1{\sqrt\mu}\sqrt{M(1,\cos\nu)}\,\vartheta_{11}(n|q)\\[4pt]
T(\tfrac12\varpi-\varphi)&=\frac1{\sqrt\mu}\sqrt{M(1,\cos\nu)}\,\vartheta_{10}(n|q)\\[4pt]
W(\tfrac12\varpi-\varphi)&=\sqrt{M(1,\cos\nu)}\,\vartheta_{01}(n|q\,.
\end{aligned}\]
\noindent Die Formeln [10], [12] geben also $\vartheta_{11}^2(n|q),\vartheta_{00}^2(n|q)$ dargestellt durch $\vartheta_{00}(2nq^2)$ und $\vartheta_{10}(2n|q^2)$, die Formeln [14], [15] sind den folgenden (siehe \textsc{Weber} a. a. O., S. 79, 80) äquivalent:
\begin{equation*}\tag*{$[14]'$}\left\{\begin{aligned}
2\vartheta_{00}(0|q^2)\vartheta_{00}(2n|q^2)&=\vartheta_{00}^2(n|q)+\vartheta_{01}^2(n|q),\\[-1pt]
&\hspace{1em}\text{(\textsc{Weber} (16), S. 80)}\\[3pt]
2\vartheta_{00}(0|q^2)\vartheta_{10}(2n|q^2)&=\vartheta_{10}^2(n|q)-\vartheta_{11}^2(n|q),\\[-1pt]
&\hspace{1em}\text{(\textsc{Weber} (14), S. 80)}
\end{aligned}\right.\end{equation*}
\noindent wobei die Gleichungen [16], die die Quadrate der Funktionen $\vartheta_{10}(n|q),\vartheta_{01}(n|q)$ durch die der Funktionen $\vartheta_{00}(n|q),\vartheta_{11}(n|q)$ darstellen (vergl. \textsc{Weber} a. a. O., S. 54), heranzuziehen sind. Die Gleichungen $[14]'$ stellen also für die Thetafunktionen die sogenannte \textsc{Landen}sche Transformation dar. Demgegenüber gibt die Gleichung [17] die Darstellung von $\vartheta_{11}(n|q^{\frac12})$ durch das Produkt $\vartheta_{11}(n|q)\,\vartheta_{01}(n|q)$, nämlich:
\begin{equation*}\tag*{$[17]'$}\begin{gathered}
\vartheta_{10}(0|\sqrt q)\,\vartheta_{11}(n|\sqrt q)=2\vartheta_{01}(n|q)\,\vartheta_{11}(n|q),\\
\text{(\textsc{Weber} (10), S. 79)}
\end{gathered}\end{equation*}
\noindent also die sogenannte \textsc{Gauss}sche Transformation (vergl. die Gleichung $[6]'$ unten S. 286.).
\par\smallskip\hfill35\textsuperscript{*}\par
\clearpage
\ArithmeticHead{276}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{283}
\par\indent In Bezug auf die Konstanten haben wir
\begin{equation*}\tag*{$(\alpha)$}\begin{gathered}
\frac1{M(1,\cos\nu)}=\vartheta_{00}^2(0|q),\qquad\frac{\cos\nu}{M(1,\cos\nu)}=\vartheta_{01}^2(0|q),\\
\frac{\sin\nu}{M(1,\cos\nu)}=\vartheta_{10}^2(0|q);
\end{gathered}\end{equation*}
\noindent die dritte dieser Gleichungen ist nichts anderes als die zweite Gleichung von [3]
\[T\,90^0=T\frac\varpi2=\sqrt{\cos\nu},\]
\noindent die im wesentlichen auf die im \textsc{Leiste} aufgezeichnete Gleichung [6] des Abschnitts [II.], oben S. 177, hinauskommt, wenn man beachtet, daß unser $q$ gleich dem dortigen $z^2$ ist. —
\par\indent Ferner gelten die Relationen
\begin{equation*}\tag*{$(\beta)$}\left\{\begin{aligned}
\vartheta_{00}^2(0|q^2)+\vartheta_{10}^2(0|q^2)&=\vartheta_{00}^2(0|q)\\
\vartheta_{00}^2(0|q^2)-\vartheta_{10}^2(0|q^2)&=\vartheta_{01}^2(0|q)\\
2\vartheta_{00}(0|q^2)\,\vartheta_{10}(0|q^2)&=\vartheta_{10}^2(0|q),
\end{aligned}\right.\end{equation*}
\noindent die für
\[\begin{array}{l|l}
a_0=M(a_0,b_0)\,\vartheta_{00}^2(0|q)&a_1=M(a_0,b_0)\,\vartheta_{00}^2(0|q^2)\\
b_0=M(a_0,b_0)\,\vartheta_{01}^2(0|q)&b_1=M(a_0,b_0)\,\vartheta_{01}^2(0|q^2)\\
c_0=M(a_0,b_0)\,\vartheta_{10}^2(0|q)&c_1=M(a_0,b_0)\,\vartheta_{10}^2(0|q^2)
\end{array}\]
\noindent den Relationen des agM.:
\[a_0=a_1+c_1,\quad b_0=a_1-c_1,\quad c_0=2\sqrt{a_1c_1}\]
\noindent entsprechen. Mit den in unserem \textit{Abriß}, Artikel 3., S. 255 benutzten \textsc{Gauss}schen Bezeichnungen ist
\[\vartheta_{00}(0|x)=p(x),\quad\vartheta_{01}(0|x)=q(x),\quad\vartheta_{10}(0|x)=r(x).\]
\noindent Die Bezeichnung der Gln. [19], [20] des art. [5.] weicht von dieser etwas ab.
\par\indent Charakteristisch für die hier umrissene Theorie der allgemeinen elliptischen Funktionen ist, daß \textsc{Gauss} nicht den in dem \textit{Problema} zu Beginn des art. [1.], S. 194 formulierten Gedankengang weiter verfolgt, sondern, von dem elliptischen Integral völlig losgelöst, nach der Analogie des sinus lemniscaticus die Funktion $S\varphi$, den sinus lemniscaticus universalissime acceptus, mit den beiden Perioden $2\varpi$ und $2\varpi'i$ bildet, die er wiederum durch die Gleichungen [1] mit Hilfe des agM. definiert hat. In der oben S. 248 abgedruckten Briefstelle an \textsc{Bessel} (vom 30. März 1828) sagt \textsc{Gauss}, \textsc{Abel} habe denselben Weg genommen, den er (\textsc{Gauss}) 1798 eingeschlagen hatte; gemeint sind hier offenbar die auf lemniskatische Funktionen bezüglichen Arbeiten aus der zweiten Hälfte des Jahres 1798 (Juli-Oktober), wie sie in der Scheda Aa aufgezeichnet (gedruckt Werke III, S. 413—419, artt. [1.]—[4.], [6.]—[8.]) und in den Tagebuchnotizen Nr. 92 und Nr. 95 angezeigt sind. Zugleich geht aber aus diesem Ausspruche von \textsc{Gauss} hervor, daß er bei der Entwicklung der allgemeinen Theorie der elliptischen Funktionen (denn um diese handelt es sich ja bei \textsc{Abel}) ganz nach der Analogie der lemniskatischen Funktionen vorgegangen ist. In der Tat sehen wir auch in den in diesem Abschnitte wiedergegebenen Aufzeichnungen zwischen den auf die allgemeinen elliptischen Funktionen bezüglichen Formeln immer wieder lemniskatische Formeln auftreten, so im art. [2.] und weiterhin in den artt. [7.], [8.], [11.]. Auch die Schlußbemerkung dieses Abschnitts — mit der auch die Scheda Ac abschließt — zeigt, daß \textsc{Gauss} die ganze hier behandelte Funktionsklasse als in der Betrachtung der Lemniskate wurzelnd nach dieser Kurve benannt hat.
\par\indent Zur Herleitung der im art. [3.] zusammengestellten Formeln für die Transformation zweiter Ordnung der Thetafunktionen, d. h. um die Quadrate der vier Funktionen
\[T\varphi,\ W\varphi,\ W\left(\frac\varpi2-\varphi\right)\ T\left(\frac\varpi2-\varphi\right)\]
\clearpage
\fancyhead{}\fancyhead[R]{\small277}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT V.}
\SourceLeaf{284}
\noindent und das Produkt $T\varphi\,W\left(\frac\varpi2-\varphi\right)$ darzustellen, scheint \textsc{Gauss} sich schon hier eines Prinzips bedient zu haben, das man jetzt als das Transformationsprinzip von \textsc{Hermite} bezeichnet\textsuperscript{*)}. Mit voller Deutlichkeit tritt dieses Prinzip freilich erst im art. [12.] des weiter unten aus dem Handbuch 16, Bb abgedruckten Abschnitts [I.] der Abhandlung »\textit{Zur Theorie der transscendenten Functionen gehörig}« hervor, vergl. auch den art. [5.] dieses Abschnitts, wo \textsc{Gauss} die Transformationsformeln zusammenstellt und darüber schreibt »aus einem allgemeinen Theorem abzuleiten, s. u.«, womit eben jener Satz des art. [12.] gemeint ist. Aus diesen Transformationsformeln ergeben sich für die Nullwerte
\[W0,\ W\tfrac12\varpi,\ T\tfrac12\varpi\]
\noindent Beziehungen, die ohne weiteres den Algorithmus des agM. liefern, also zu einer Bestätigung der Formeln dienen, die \textsc{Gauss} im art. [5.], oben S. 197, zusammengestellt hat\textsuperscript{**)}. Dieser Artikel enthält dem art. [7.] des Abschnitts [IV.] gegenüber nichts wesentlich Neues; bemerkenswert ist nur die explizite Darstellung der Größe $z$ in den Gln. [18] und [23] und die auch weiterhin im art. [8.], S. 200, noch einmal auftretende Gleichung $\sin\psi=\operatorname{tg}^2\frac\varphi2$, die den Modul der \textsc{Landen}schen Transformation liefert.
\par\indent Der art. [4.], S. 196, gibt das Additionstheorem für das Integral
\[\varphi=\int\frac{dS}{\sqrt{(1-S^2)(1+\mu^2S^2)}};\]
\noindent durch die Transformation $S=\sin u$ verwandelt sich dieses Integral in
\[\int\frac{du}{\sqrt{1+\mu^2\sin^2u}},\]
\noindent das \textsc{Gauss} auf das Titelblatt der Scheda Ac gesetzt hat, siehe S. 184 in der Überschrift.
\par\indent Die lemniskatischen Formeln im art. [7.] (die übrigens ebenso wie die der artt. [2.], [8.] und [11.] zum Teil bereits Werke III, S. 419, 420 abgedruckt sind) bedürfen keiner Erläuterung. Im art. [8.] bedeutet sl — wie bereits oben bemerkt — den sinus lemniscaticus universalissime acceptus. Die am Schluß von art. [8.] stehenden Formeln für die lemniskatischen $(P\varphi)^2,(Q\varphi)^2$ werden im art. [11.] zum Teil wiederholt und numerisch ausgeführt.
\par\indent Bei der im art. [9.] behandelten Umformung von Potenzreihen, deren Exponenten eine arithmetische Progression zweiter Ordnung bilden, in Produkte konnte \textsc{Gauss} an \textsc{Euler} und an seine eigenen älteren Untersuchungen anknüpfen. Unter diesen letzteren erwähnen wir hier nur den art. [9.] der \textit{Exercitationes mathematicae}, oben S. 142, und die S. 26 der Scheda Aa (also im Spätsommer 1798) formulierte Aufgabe:
\par\indent{\large Investigatio factorum progressionis infinitae}\par
\[1+x+x^3+x^6+x^{10}+x^{15}+x^{21}+\text{etc.}=S.\]
\noindent Die Lösung dieser Aufgabe gibt die Gl. 3) des art. [9.]; sie findet sich auch in der 1808 veröffentlichten \textit{Summa io quarundam serierum singularium}, Werke II, S. 20. Das hier mit $\Pi z$ bezeichnete Produkt hat \textsc{Gauss} später (siehe den art. [4.] des Abschnitts [I.] der weiter unten folgenden Abhandlung \textit{Zur Theorie der}
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Siehe \textsc{Hermites} zweiten Brief an \textsc{Jacobi} vom August 1844, \textsc{Crelles} Journal für Mathematik \textbf{32}, 1845, S. 176, Oeuvres de \textsc{Ch. Hermite}, I (1905), S. 18 ff., besonders S. 24, 25.
\par\indent **) Vergl. die Tagebuchaufzeichnung Nr. 106 vom 22. Mai 1800, wo es heißt: »per quod simul omnia praecedentia [d. h. die Theorie der lemniskatischen Funktionen] nec non theoria mediorum arithmetico-geometricorum pulcherrime nectuntur infinitiesque augentur.«
\par}
\clearpage
\ArithmeticHead{278}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{285a}
\noindent\textit{transscendenten Functionen gehörig} aus Handbuch 16, Bb und die Werke III, S. 446 ff. aus Handbuch 18, Bd, S. 221—233 abgedruckte Abhandlung) mit $[z]$ und (siehe art. 5 der \textit{Hundert Theoreme über die neuen Transscendenten}, Werke III, S. 465) mit $Fz$ bezeichnet. Die Buchstaben $p,q$ bedeuten hier dasselbe wie im art. [5.], für ihre hier gegebenen Ausdrücke vergl. Werke III, S. 446 ff. aus Handbuch 18, Bd.
\par\indent Im art. [10.] treten als durchaus neues Element die von zwei Veränderlichen $a,z$ abhängigen Produkte auf, ihre Umwandlung in eine Reihe erfolgt nach einer Methode, die später auch \textsc{Jacobi} (1829, \textsc{Jacobis} Werke I, S. 232) ersonnen hat. Im art. [12.] wird so das Produkt $K$, das die allgemeine Thetafunktion darstellt, und sein Quadrat in eine Reihe verwandelt, wobei aber die konstanten Faktoren $P$ bezw. $P$ und $Q$ unbestimmt bleiben. Nimmt man bei der Umformung von $K$ noch die Bestimmung von $P=\frac1{\Pi x^2}$ hinzu, so erhält man die \textls[120]{berühmte Identität} zwischen der Reihen- und Produktdarstellung der Thetafunktionen in der Form, wie sie \textsc{Gauss} später (siehe Abschnitt [I.], art. [4] der unten folgenden Abhandlung \textit{Zur Theorie der transscendenten Functionen gehörig}, ferner \textit{Hundert Theoreme}, Werke III, S. 464, das vierte Theorem) wiederholt angegeben hat. Bekanntlich hat \textsc{Jacobi} in einem Briefe an P. H. \textsc{Fuss}\textsuperscript{*)} erklärt, es sei diese Identität »wohl das wichtigste und fruchtbarste«, was er »in reiner Mathematik erfunden habe«. Die artt. [13.], [14.] geben die Anwendungen auf die Funktionen $T$ und $W$. Im art. [14.] bedeutet $\varepsilon$ ebenso wie im art. [8.] die $\sqrt{-1}$. Wir bemerken noch, daß sich zwischen dem art. [13.] und dem die Scheda Ac abschließenden art. [14.] auf S. 47 beginnend eine Anwendung der Theorie der elliptischen Funktionen findet: \textit{Motus solidi a nullis viribus sollicitati}, über die \textsc{Schering} Werke III, S. 495 kurz berichtet.
\par\indent Die hier besprochenen Aufzeichnungen entsprechen den Tagebuchnotizen Nr. 105—Nr. 108, sie sind demnach im Mai 1800 in Braunschweig verfaßt worden. Man vergl. hierzu den Abschnitt V. des Aufsatzes »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) \textit{Briefwechsel zwischen Jacobi und Fuss}, herausg. von \textsc{Stäckel} und \textsc{Ahrens}, 1908, S. 60, siehe auch Bibliotheca Mathematica, (3) \textbf{8}, S. 291.
\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{278}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{285b}
\pdfbookmark[1]{Erläuterungen zu [VI.] und [VII.]}{orig-x1-agm-erlaeuterung-vi-vii}
\begin{center}\textls[120]{Erläuterungen zu [VI.] und [VII.], S. 207—212..}\end{center}
\par\indent Die Aufzeichnung der Scheda Ae im Abschnitt [VI.] kann als Vorarbeit zu der Pars altera der Abhandlung von 1800 (Werke III, S. 372) angesehen werden und bildet zugleich durch die Ausführung einiger in jener Abhandlung nur angedeuteten Rechnungen eine Ergänzung zu ihr. In den Gleichungen (1), (2) des art. 2. ist
\[x'=\tfrac12(x+y),\quad y'=\sqrt{xy},\]
\noindent ebenso bedeuten weiterhin $x'',y''$ u.s.w. die folgenden Elemente im Algorithmus des agM. In der Formel S. 208, Z. 5 fehlen in der Handschrift gewisse Faktoren; die Formel muß lauten
\[\begin{aligned}
\frac{dM(x,y)}{dy}=\frac12\frac M{x'}\Bigl(&1+2\frac{y'(x'x'-y'y')}{y(xx-yy)}\,.\,\frac{x'}{x''}\\
&+4\frac{y''(x''x''-y''y'')}{y(xx-yy)}\,.\,\frac{x'}{x'''}+\ldots\Bigr).
\end{aligned}\]
\par\indent Die Aufzeichnung der Scheda Af, Abschnitt [VII.], geht sehr erheblich über den Standpunkt der Abhandlung von 1800 (Werke III, S. 361) hinaus, indem sie bereits alle wesentlichen Bestandteile für eine selbständige Theorie der \textls[120]{Modulfunktion} enthält. Sie gewinnt besondere historische Bedeutung dadurch, daß sie Ergebnisse, die sonst nur aus erheblich später zu datierenden Aufzeichnungen bekannt waren, für das Jahr 1801 sicherstellt. So die Formel [1], die übersichtliche Zusammenstellung der Ausdrücke von $a,b,\sqrt{a^2-b^2}$ durch die Reihen $p,q,r$ am Anfang des art. [3.], und die wichtige Relation [10], die hier anscheinend unabhängig von der Differentialgleichung [12] aus der Darstellung [2] hergeleitet worden ist.
\clearpage
\fancyhead{}\fancyhead[R]{\small279}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT VIII.}
\SourceLeaf{286a}
\noindent Man vergleiche art. [1.] des Abschnitts [VIII.], S. 213, die artt. [2.] und [4.] des Abschnitts [IX.], S. 218 und 220, ferner Werke III, S. 468, 469, die alle aus sehr viel späterer Zeit stammen. In Gleichung [3], S. 210, ist
\[0{,}1660958116=\log_{10}\frac2{m\pi},\]
\noindent wo $m$ der Modul der \textsc{Brigg}schen Logarithmen ist; in [5] beziehungsweise [7] ist
\[f=\frac1{M(a,b)},\quad F=\frac1{M(A,B)}.\]
\par\indent Besonders hervorzuheben ist noch das \textit{Theorema} im art. [5.]; dieses spielt nämlich eine wichtige Rolle bei der im Handbuch 16, Bb, S. 111—112 gegebenen Lösung des Umkehrproblems des elliptischen Integrals erster Gattung (abgedruckt im Auszug Werke III, S. 401, 402, vollständig hier als Abschnitt [II.] des folgenden Hauptstücks). \textsc{Gauss} führt es daselbst (siehe Werke III, S. 401) an mit der Bemerkung »wovon jedoch der Beweis tiefer liegt«.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small279}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT VIII.}
\SourceLeaf{286b}
\pdfbookmark[1]{Erläuterungen zu [VIII.]}{orig-x1-agm-erlaeuterung-viii}
\begin{center}\textls[120]{Erläuterungen zu [VIII.], S. 213—216.}\end{center}
\par\indent Die durch [1] eingeführte Größe $x$ ist mit der in der Scheda Ac (siehe Abschnitt [V.], Gleichung [18], S. 197) durch $z$ bezeichneten Größe identisch; es ist
\[x^4=e^{-\pi\frac{M(a,b)}{M(a,c)}}.\]
\noindent Die Darstellung [1] ergibt sich durch Grenzübergang bei wiederholter Anwendung der \textsc{Landen}schen Transformation
\[\sin\psi=\operatorname{tg}^2\frac\varphi2\]
\noindent vergl. oben S. 198), sie findet sich auch in der Abhandlung aus Handbuch 18, Bd, Werke III, S. 448, wo aber die hier mit $x$ bezeichnete Größe mit $\sqrt[4]x$ bezeichnet ist. Die Formeln [2], wo $h=M(a,b)$ ist, sind uns schon von den Schedae Ac und Af her bekannt. Das wesentlich Neue, was uns hier entgegentritt, ist der Algorithmus [3]. \textsc{Gauss} erhält ihn anscheinend durch folgenden Gedankengang.
\par\indent Die Gleichungen [5] lauten in neuerer Bezeichnungsweise (vergl. oben S. 275)
\begin{equation*}\tag*{$[5]'$}\begin{gathered}
A=H\,.\,\vartheta_{00}^2(v|q,\quad B=H\,.\,\vartheta_{01}^2\,v|q);\quad v=e^{2\pi iy},\ q=x^4.
\end{gathered}\end{equation*}
\noindent Es ist also
\begin{equation*}\tag*{$[5]''$}\frac BA=\frac{\vartheta_{01}^2(v|q)}{\vartheta_{01}^2(v|q)}.\end{equation*}
\noindent Ähnlich, wie aus
\[\frac ba=\frac{\vartheta_{01}^2(0|q)}{\vartheta_{00}^2(0|q)}\]
\noindent gebildet ist
\[\frac{b'}{a'}=\frac{\vartheta_{01}^2(0|q^2)}{\vartheta_{00}^2(0|q^2)},\]
\noindent bildet nun \textsc{Gauss} aus $[5]''$
\[\frac{B'}{A'}=\frac{\vartheta_{01}^2(2v|q^2)}{\vartheta_{00}^2(2v|q^2)}.\]
\noindent Nach den in der Scheda Ac enthaltenen Formeln für die Transformation zweiter Ordnung (siehe oben die Gleichungen $[14]'$, $[17]'$, S. 275)
\clearpage
\ArithmeticHead{280}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{287a}
\[\begin{aligned}
2\vartheta_{00}(0|q^2)\,\vartheta_{00}(2v|q^2)&=\vartheta_{00}^2(v\,q)+\vartheta_{01}^2(v|q),\\
\vartheta_{01}(0|q^2)\,\vartheta_{01}(2v|q^2)&=\vartheta_{00}(v|q)\,\vartheta_{01}(v|q)
\end{aligned}\]
\noindent ergibt sich aus den obigen Formeln
\begin{equation*}\tag*{$[5]'''$}\frac{B'}{A'}=\frac{AB}{\left(\frac{A+B}2\right)^2}\frac{a'}{b'}.\end{equation*}
\noindent \textsc{Gauss} setzt nun fest, daß wie beim agM.
\[A'=\frac{A+B}2\]
\noindent sein soll: dann folgt aber aus $[5]'''$
\[B'=\frac{2AB}{A+B}\frac{a'}{b'}.\]
\par\indent Auf eine weitere Erläuterung der \textsc{Gauss}schen Formeln können wir verzichten, da sie mit Hilfe der Theorie der Thetafunktionen leicht bestätigt werden können, wir bemerken nur noch, daß die in [6] festgesetzte Beziehung zwischen den aufeinanderfolgenden Werten $\varphi,\varphi',\ldots$ sich in der Form
\begin{equation*}\tag*{$[6]'$}
\sin\varphi=\frac ac\frac{2\sin\varphi'\sqrt{\frac{c'}{a'}}}{1+\sin^2\varphi'\,.\,\frac{c'}{a'}}=\frac{2a\sin\varphi'}{(a+b)+(a-b)\sin^2\varphi'}
\end{equation*}
\noindent darstellen läßt\textsuperscript{*)}. Es ist dies die sogenannte \textsc{Gauss}sche Transformation der \textit{Determinatio attractionis} (1818), Werke III, S. 352. Die Darstellung von $\sin\varphi$ und $\operatorname{tang}\varphi$ durch Thetafunktionen in den Gleichungen [8] und [9] stimmt — von geringfügigen Schreibfehlern abgesehen, die beim Abdruck oben S. 216 beseitigt sind — mit der aus dem Jahre 1827 stammenden im Handbuch 16, Bb (abgedruckt Werke III, S. 473, art. [5.]) überein, wenn man das dortige $\vartheta=\varphi-\frac\pi2$ setzt. Bemerkenswert ist, daß oben S. 216, Gleichung [9] (im Nenner von $\operatorname{tang}\varphi$) auch die ungerade Thetafunktion in derselben Form wie a. a. O. S. 472 auftritt\textsuperscript{**)}.
\par\indent Die Aufzeichnung [VIII.] beginnt auf S. 37 der Scheda An; auf S. 35 dieser Scheda findet sich am Schluß einer astronomischen Rechnung die Bemerkung: »geendigt d. 2. May 1809«. Unser Abschnitt [VIII.] ist danach mit der Tagebuchnotiz Nr. 139 vom 20. Juni 1809 »Series ad Media arithmetico-geometrica pertinentia fusius evolutae« in Verbindung zu bringen. Vergl. auch die aus dem Handbuch 18, Bd, S. 221—233 stammende Abhandlung, die Werke III, S. 446 abgedruckt ist, und (vergl. die Bemerkung \textsc{Scherings} ebenda S. 494) aus derselben Zeit stammt.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Es ist nämlich $\sin2M=\frac ca$; vergl. auch die aus Scheda Ac herrührende Formel $[14]'$, S. 275.
\par\indent **) \textsc{Schering} bemerkt Werke III, S. 390 (wohl in Bezug auf die vorstehende Aufzeichnung), daß die Bestimmung eines reellen $y$ »durch eine Lücke unvollendet gelassen« sei. In der Tat befindet sich (siehe oben S. 214, nach Gl. [4]) an der Stelle, wo die Erklärung von $y$ folgen sollte, eine Lücke, die jedoch durch einen Hinweis auf die im art. [2.] folgende Gleichung [7] ausgefüllt werden konnte. Vergl. auch die im Abschnitt [IX.] artt. [10.—12.], S. 227 ff. wiedergegebenen Aufzeichnungen.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{280}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{287b}
\pdfbookmark[1]{Erläuterungen zu [IX.]}{orig-x1-agm-erlaeuterung-ix}
\begin{center}\textls[120]{Erläuterungen zu [IX.], S. 217—231.}\end{center}
\par\indent In \textsc{Scherings} Untersuchungen über das agM., die Werke III, S. 374 abgedruckt sind, finden sich zwei Gleichungen, die eine S. 377 Zeile 3, die andere S. 380 Zeile 13, 14, von denen \textsc{Schering} S. 380 sagt, daß \textsc{Gauss} sie nebeneinander aufgezeichnet habe. In der Tat sind diese Gleichungen im art. [1.] des
\clearpage
\fancyhead{}\fancyhead[R]{\small281}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT IX.}
\SourceLeaf{288}
\noindent Abschnitts [IX.] enthalten, und zwar stimmt die erste mit der Gl. [1], die zweite mit der Gl. [4] überein. Die Bedeutung namentlich der ersten Gleichung erhellt aus ihrem Zusammenhang mit dem »Schönen Lehrsatz« des art. [4.], S. 220, vergl. den Artikel 2. unseres \textit{Abrisses} oben S. 255 und die Erörterungen von \textsc{Schering} im Artikel 13. seines Aufsatzes, Werke III, S. 379, 380; die Gleichung der ersten Zeile von S. 380 ist nichts anderes als jener »Schöne Lehrsatz«, der also auch mit dem Werke VIII, S. 98 abgedruckten \textit{Theorema elegantissimum} übereinstimmt (vergl. die Bemerkung von R. \textsc{Fricke}, a. a. O.). Übrigens ist die Gleichung [1] vollkommen identisch mit der historisch so bedeutungsvollen Gleichung [7] des Abschnitts [IV.] (oben S. 186), die in der Scheda Ac, S. 10 aufgezeichnet ist. In [1], [2], [3] bedeutet $k$ den Modul der \textsc{Brigg}schen Logarithmen, vergl. auch art. [2.], S. 218, wo die mit $a$ bezeichnete Größe gleich $k\pi$ ist. Die Handschrift enthält noch eine Formel für die Peripheria Ellipsis, die mit der in der Anzeige der \textit{Determinatio attractionis} (Werke III, S. 360) gegebenen übereinstimmt und darum hier nicht abgedruckt worden ist.
\par\indent Die im art. [1.] enthaltene Aufzeichnung stammt aus dem Mai 1809.
\par\indent Die in den artt. [2.]—[9.] wiedergegebenen Aufzeichnungen geben eine vollständige Skizze für die Theorie der Modulfunktion. Der Inhalt der artt. [2.] und [4.] ist im wesentlichen in der Scheda Af (siehe die artt. [2.], [3.], [4.] des Abschnitts [VII.], S. 210, 211) enthalten. Der Satz [1] des art. [3.], S. 219 gibt den \textit{nexum mutuum}, der die \textit{infinite multos terminos medii arithmetico-geometrici} mit einander verbindet, und den \textsc{Gauss} nach der Notiz Nr. 109 des \textit{Tagebuchs} am 3. Juni 1800 in Braunschweig gefunden hat. Zu diesem Fundamentalsatz der Lehre von der Modulfunktion ist folgendes zu bemerken.
\par\indent Bedeutet $\mathfrak M(a,b)$ einen \textls[120]{beliebigen} von Null verschiedenen Wert des agM. zwischen $a$ und $b$, bei dessen Erzeugung durch den Algorithmus des agM. die Vorzeichen der Quadratwurzeln also irgendwie gewählt worden sind, so ist stets
\begin{equation*}\tag*{$(\ast)$}\frac1{\mathfrak M(a,b)}=\frac\delta{M(a,b)}+\frac{i\gamma}{M(a,c)}\mathpunct{\raisebox{.5ex}{.}}\end{equation*}
\noindent Wenn in dieser Formel $M(a,b),\ M(a,c)$ \textls[120]{irgend} zwei bestimmte Werte des agM. zwischen $a$ und $b$, beziehungsweise zwischen $a$ und $c=\sqrt{a^2-b^2}$ bedeuten, so sind $\delta,\gamma$ ganze Zahlen, die den Bedingungen
\[\delta\equiv1,\quad\gamma\equiv0\ (\text{mod. }4)\]
\noindent genügen. Nennt man zwei Werte $M(a,b),\ M(a,c)$ \textls[120]{zusammengehörig}, wenn der reale Teil des Quotienten $\frac{M(a,b)}{M(a,c)}$ wesentlich positiv ist, so gilt\textsuperscript{*)} das folgende. Bedeuten $M(a,b),\ M(a,c)$ zwei zusammengehörige Werte, so ist in der Formel $(\ast)$ dann und nur dann $\delta=1$, wenn auch $\mathfrak M(a,b)$ und $M(a,c)$ zusammengehörige Werte sind. Das ist also die Bedeutung der \textsc{Gauss}schen Formel [1] oder\textsuperscript{**)}
\begin{equation*}\tag*{$[1]'$}\frac1{\mathfrak M(a,b)}=\frac1{M(a,b)}+\frac{4ik}{M(a,c)}\mathpunct{\raisebox{.5ex}{.}}\end{equation*}
\par\indent Wahrscheinlich hat \textsc{Gauss} diese Formel aus der Theorie der Reihen $p,q,r$, die er als die \textls[120]{Summatorischen Funktionen} bezeichnet\textsuperscript{***)}, abgeleitet; diese Vermutung stützt sich auf den art. [6.], S. 222, wo in [5] der allgemeinste Wert der dort mit $M$ bezeichneten Größe angegeben und in den Kettenbruch [4] entwickelt wird, bei dem der Quotient
\[\frac nm=\frac{q^2}{p^2}\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Nach einer Mitteilung von L. v. \textsc{Dávid}.
\par\indent **) Vergl. Werke III, S. 378.
\par\indent ***) Werke III, S. 386 unten; diese Stelle, d. h. die fünf letzten Zeilen dieser Seite, hat \textsc{Gauss} auf der letzten Einbandseite seines Handexemplars der \textit{Disquisitiones arithmeticae} aufgezeichnet.
\par}
\par\smallskip\noindent X1.\hfill36\par
\clearpage
\ArithmeticHead{282}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{289}
\noindent seinen Wert nicht verändert. Hier ist also
\[M=\frac{M(m,n)}{M(m,\sqrt{m^2-n^2})};\]
\noindent auch wendet \textsc{Gauss} in den artt. [6.], [7.], [8.], [9.] die Funktionszeichen $p,q,r$ etwas abweichend von der sonst gebrauchten Weise an, indem er nämlich
\[\begin{aligned}
p(t)&=1+2e^{-\pi t}+2e^{-4\pi t}+2e^{-9\pi t}+\ldots,\\
q(t)&=1-2e^{-\pi t}+2e^{-4\pi t}-2e^{-9\pi t}+\ldots,\\
r(t)&=2e^{-\frac14\pi t}+2e^{-\frac94\pi t}+2e^{-\frac{25}4\pi t}+\ldots
\end{aligned}\]
\noindent setzt; vergl. die Werke VIII, S. 101 in art. [3.] abgedruckte Aufzeichnung, die aus dem Handbuch 25, Bh, S. 25 stammt und etwa 1825 geschrieben sein dürfte. Daß auf S. 223 mit den Formeln für die lineare Transformation von $pt$ auch die entsprechenden Formeln für die von den \textls[120]{beiden} Veränderlichen abhängige Thetafunktion aufgezeichnet sind (vergl. die ausführliche Darstellung dieser Theorie im Abschnitt [I.] artt. [1.] und [13.] der unten folgenden Abhandlung \textit{Zur Theorie der transscendenten Functionen gehörig}, besonders die letzte Gleichung des art. [13.]), erscheint durch die Form bemerkenswert, in der \textsc{Gauss} hier die allgemeine Thetafunktion schreibt, nämlich
\[\sum_n h^{\alpha n^2+2\beta n+\gamma},\]
\noindent wo die quadratische binäre Form im Exponenten den Zusammenhang mit der Zahlentheorie unmittelbar hervortreten läßt.
\par\indent In den artt. [7.] und [8.] wird das Verhalten der drei Summatorischen Funktionen $p,q,r$ bei ganzzahliger linearer Transformation von $M$ in den sechs verschiedenen Fällen modulo 2 aufgestellt und mit Zuhilfenahme der Reduktionstheorie der binären quadratischen Formen negativer Determinante, die »einfachste Form« von $M$ gefunden. Daß in der Tabelle [6], S. 224, für $h$ der reziproke Wert des in der Handschrift und Werke III, S. 386 angegebenen Wertes $i^\alpha\surd\delta+\gamma t)$ genommen werden muß, hat schon P. \textsc{Pepin}\textsuperscript{*)} bemerkt. Vergl. im übrigen den Abschnitt V. des Aufsatzes »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.
\par\indent Die beiden Zettel, auf denen die art. [1.]—[9.] aufgezeichnet sind, stammen aus verhältnismäßig später Zeit; das geht u. a. daraus hervor, daß auf dem zweiten Zettel (siehe oben S. 226) die von \textsc{Fourier} 1822 eingeführte Bezeichnung der Grenzen eines bestimmten Integrals benutzt wird. Sie dürften etwa 1825 geschrieben sein, aber, wie bereits bemerkt, stammt ihr wesentlicher Inhalt aus dem Jahre 1801. Auszüge aus diesen beiden Zetteln sind Werke III, S. 378, 379, 385—386 und VIII, S. 99, 100—101 abgedruckt.
\par\indent In den artt. [10.] und [12.] wird die Darstellung des elliptischen Integrals erster und zweiter Gattung mit veränderlicher oberer Grenze ähnlich wie in der \textit{Determinatio attractionis} gegeben; die Rektifikation der Ellipse wird im art. [13.] noch nach einer zweiten Methode behandelt. Die Entstehungszeit dieser Untersuchungen ist durch die Tagebuchnotizen Nr. 110 und Nr. 111 auf 5. bis 10. Juni 1800 festgelegt. Die \textit{Transcendentes ellipticae}, auf die nach Nr. 110 \textsc{Gauss} seine Theorie nun auch \textls[120]{unmittelbar} angewendet hat, sind die Integrale erster Gattung, und mit der unmittelbaren Anwendung ist der \textit{Algorithmus} gemeint, der $\theta=T^\infty$ liefert (siehe oben S. 228). Von den drei verschiedenen Methoden, nach denen \textsc{Gauss} gemäß der Notiz Nr. 111 die Rektifikation erledigt hat, sind hier zwei entwickelt. Die in den artt. [10.]—[14.] abgedruckten drei Zettel selbst sind ersichtlich kurz hintereinander, aber auch sehr viel später als 1800
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) \textit{Introduction à la théorie des fonctions elliptiques d'après les Oeuvres posthumes de Gauss}, Memorie dell’ Accad. Pontif. de’ Nuovi Lincei \textbf{9}, 2, 1893, S. 103.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small283}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. BRIEFWECHSEL.}
\SourceLeaf{290a}
\noindent geschrieben\textsuperscript{*)}. Der im art. [13.], S. 230 enthaltenen Rechnung liegt nämlich der \textsc{Walbeck}sche Wert der Abplattung der Erde $\frac1{302{,}78}$ zu Grunde, der aus dem Jahre 1819 stammt\textsuperscript{**)} und mit dem \textsc{Gauss} in den zwanziger Jahren des XIX. Jahrhunderts gearbeitet hat\textsuperscript{***)}. Bezeichnet man mit $\mathrm a$ die halbe große, mit $\mathrm b$ die halbe kleine Achse der Meridianellipse, so ist
\[a=302{,}78=\frac{\mathrm a}{\mathrm a-\mathrm b},\quad b=1-a=\frac{\mathrm b}{\mathrm a-\mathrm b},\]
\noindent also in der Tat
\[\frac1a=\frac{\mathrm a-\mathrm b}{\mathrm a}=\frac1{302{,}78}\]
\noindent die Abplattung. Der \textit{factor constans} ist also $(\mathrm a-\mathrm b)^{-1}$, und der sich ergebende Wert $\log_{10}\mathrm a=6{,}8045975$ stimmt mit dem Werke IX, S. 69 berechneten (dort ist die halbe große Achse mit $a$ bezeichnet) überein; zur Berechnung des Ellipsenumfangs dient dort die gewöhnliche Reihe, siehe im \textsc{Leiste}, oben S. 177, Gl. [5].
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Der erste, der den art. [10.] enthält, ist anscheinend von einem Buchdeckel abgelöst; die beiden andern und noch ein dritter, mit Zahlenrechnungen und der Wiederholung von Formeln, die auch auf den andern stehen, sind von demselben Bogen abgetrennt. In der Formel des art. [10.], S. 227 Zeile 9, enthält die Handschrift ein Versehen, das Integral im dritten Gliede der Gleichung muß nämlich lauten
\[\int\frac{dT''}{\surd(a''a''\sin4T''^2+b''b''\cos4T''^2)};\]
\noindent dabei ist natürlich
\[a'=\frac{a+b}2,\quad b'=\sqrt{ab},\quad a''=\frac{a'+b'}2,\quad a''=\sqrt{a'b'}.\]
\par\indent **) \textsc{Henric. Joh. Walbeck}, \textit{Dissertatio de forma et magnitudine telluris etc.} Aboae 1819.
\par\indent ***) Vergl. die \textit{Zahlen, das Erdsphäroid betreffend}, abgedruckt Werke IX, S. 69 und die zugehörige Bemerkung ebenda S. 71, ferner die Briefe von \textsc{Gauss} an \textsc{Olbers} vom 18. April 1822, 6. Juli 1824, 1. März 1827, abgedruckt ebenda S. 369, 320, 377.
\par}
\clearpage
\endgroup

\begingroup
\fancyhead{}\fancyhead[R]{\small283}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. BRIEFWECHSEL.}
\SourceLeaf{290b}
\pdfbookmark[1]{Erläuterungen zum Briefwechsel}{orig-x1-agm-erlaeuterung-briefwechsel}
\begin{center}\textls[120]{Erläuterungen zum Briefwechsel.} S. 232—251.\end{center}
\par\indent Dem Briefe [1.] zufolge hat \textsc{Gauss} die in der Tagebuchnotiz Nr. 98 vom 30. Mai 1799 niedergelegte Bemerkung (siehe oben S 260) an \textsc{Pfaff} brieflich mitgeteilt\textsuperscript{$\dagger$)}. Die Auseinandersetzungen zur Lehre vom agM., die \textsc{Pfaff} daraufhin in seinem Briefe gibt, sind sehr bemerkenswert. Er beobachtet nämlich, daß für $a=1,\ b=1+x$ in den Entwicklungen der aufeinanderfolgenden arithmetischen und geometrischen Mittel nach Potenzen von $x$ jeweils gewisse erste Koeffizienten übereinstimmen, und daß diese übereinstimmenden Koeffizienten in allen folgenden Reihenentwicklungen (also auch in der Grenzreihe) erhalten bleiben\textsuperscript{$\dagger\dagger$)}. Diese Beobachtung wird durch den folgenden Satz erklärt und bestätigt, der zugleich die Antwort auf die von \textsc{Pfaff} aufgeworfenen Fragen gibt.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent $\dagger$) Zum Briefwechsel \textsc{Gauss-Pfaff} vergl. die Bemerkung S. 109 dieses Bandes.
\par\indent $\dagger\dagger$) \textsc{Pfaff} hat in der Tat, wie er befürchtet, einen Rechenfehler begangen; es ist nämlich $\delta''=-\frac{11}{4.128}$, also von $D''=-\frac5{2.128}$ verschieden. Erst von $n=3$ an ist
\[\delta^n=D^n=\frac12(\delta''+D'')=-\frac{21}{8.128}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent Daß die von \textsc{Pfaff} »für jedes $n$« gefundenen Werte der Koeffizienten von $x,x^2,x^3,x^4$ in der Grenzreihe auftreten, bestätigt man an der z. B. oben S. 172 in Gl. [1] angegebenen Reihe für $\operatorname{Tm}(1+x)=M(1+x,1)$.
\par}
\par\smallskip\hfill36\textsuperscript{*}\par
\clearpage
\ArithmeticHead{284}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{291}
\par\indent Bildet man aus den für $|x|<\rho$ konvergenten Reihen
\[\begin{aligned}
a&=1+\alpha_1x+\alpha_2x^2+\ldots,\\
b&=1+\beta_1x+\beta_2x^2+\ldots
\end{aligned}\]
\noindent den Algorithmus des agM. in der Weise, daß alle $a_n,b_n$ sich für $x=0$ auf 1 reduzieren, so erscheinen auch die $a_n,b_n$ und $M(a,b)$ in der Form von Potenzreihen, die in einer gewissen Umgebung\textsuperscript{*)} von $x=0$ konvergent sind; in den Reihen für $a_n,b_n$ stimmen die Koeffizienten der gleichhohen Potenzen von $x$ bis einschließlich zur $(2^n-1)$ten Potenz überein und diese übereinstimmenden Koeffizienten bleiben bei allen folgenden $a_{n+k},b_{n+k}$ und demgemäß auch in der Grenzpotenzreihe für $M(a,b)$ erhalten\textsuperscript{**)}.
\par\indent Für $a_1,b_1$ ist der Satz unmittelbar einleuchtend. Nimmt man ihn für $a_k,b_k$ als bewiesen an, setzt also
\[\begin{aligned}
a_k&=1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\alpha^{(k)}_{\lambda+1}x^{\lambda+1}+\ldots,\\
b_k&=1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\beta^{(k)}_{\lambda+1}x^{\lambda+1}+\ldots,
\end{aligned}\]
\noindent wo $\lambda=2^k-1$ ist, so ist zunächst klar, daß in den Entwicklungen von
\[a_{k+1}=\tfrac12(a_k+b_k),\quad b_{k+1}=\sqrt{a_kb_k}\]
\noindent die Koeffizienten der Potenzen von $x$ bis zur $(2\lambda+1)$ten einschließlich durch
\[\varphi_1,\ldots,\varphi_\lambda,\ \alpha^{(k)}_{\lambda+1},\ldots,\alpha^{(k)}_{2\lambda+1},\ \beta^{(k)}_{\lambda+1},\ldots,\beta^{(k)}_{2\lambda+1}\]
\noindent bestimmt werden. Für das arithmetische Mittel hat man, wie auch \textsc{Pfaff} bemerkt, unmittelbar\textsuperscript{***)}
\[a_{k+1}=s_{2\lambda+1}+\tfrac12(\alpha^{(k)}_{2\lambda+2}+\beta^{(k)}_{2\lambda+2})x^{2\lambda+2}+\ldots,\]
\noindent wo
\[\begin{aligned}
s_{2\lambda+1}={}&1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\tfrac12(\alpha^{(k)}_{\lambda+1}+\beta^{(k)}_{\lambda+1})x^{\lambda+1}\\
&+\ldots+\tfrac12(\alpha^{(k)}_{2\lambda+1}+\beta^{(k)}_{2\lambda+1})x^{2\lambda+1}
\end{aligned}\]
\noindent ist. Da aber in $s^2_{2\lambda+1}$ die Glieder bis zu $x^{2\lambda+1}$ einschließlich mit den entsprechenden Gliedern in dem Produkt $a_kb_k$ übereinstimmen, so folgt, daß auch in $b_{k+1}$ die Glieder bis zu $x^{2\lambda+1}$ einschließlich durch $s_{2\lambda+1}$ gegeben werden, womit unser Satz allgemein bewiesen ist.
\par\indent Zu der Bemerkung \textsc{Pfaffs} über die \textls[120]{Methodus tangentium inversa} vergl. man die Schrift \textit{Viro illustri A. G. Kaestner de problemate e geometria curvarum respondet Jo. Frid. Pfaff}, 1799, die als Gratulationsschrift zum 80. Geburtstage \textsc{Kaestners} (27. September 1799) gedruckt worden ist, aber die eigentliche Behandlung des geometrischen Problems nicht enthält. Diese sollte vielmehr (nach Blatt 3a, Zeile 15, 16 der Gratulationsschrift, vergl. auch die von \textsc{Kaestner} selbst verfaßte Anzeige, Göttingische gelehrte Anzeigen, 1799, III, S. 1761) in einem besonderen \textit{Tractatus geometrico-analyticus de methodo angentium inversa} gegeben werden, der aber niemals erschienen ist.
\par\indent Zu dem in [2.] von \textsc{Pfaff} erörterten Mittel vergl. die in dem »Anhang« zu diesem Briefe zusammengestellten Auszüge aus den »\textit{Gaussiana}« \textsc{Schumachers}\textsuperscript{$\dagger$)}. Die ersten in $\bigl\{\ \bigr\}$ eingeschlossenen Zeilen
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Diese bestimmt sich einerseits durch $\rho$, andererseits dadurch, daß sie keine Wurzel der Gleichungen $a=0,\ b=0,\ a^2-b^2=0$ ($x=0$ ausgenommen) enthalten darf, vergl. L. v. \textsc{Dávid}, \textsc{Crelles} Journal für Mathematik \textbf{140}, 1911, S. 292.
\par\indent **) Siehe H. \textsc{Schapira}, \textit{Über ein allgemeines Princip algebraischer Iterationen}, Verhandlungen des Naturhistorisch-med. Vereins zu Heidelberg, N. F. \textbf{4}, 1887, S. 25 ff., wo auf S. 40—42 ein allgemeiner Satz ausgesprochen ist, der den oben angegebenen als besonderen Fall einschließt.
\par\indent ***) Man beachte, daß bei \textsc{Pfaff} $a^n$ das geometrische und $b^n$ das arithmetische Mittel bezeichnet.
\par\indent $\dagger$) Ausführlich behandelt dieses Mittel C. W. \textsc{Borchardt}, In memoriam \textsc{Dominici Chelini},
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small285}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. BRIEFWECHSEL.}
\SourceLeaf{292}
\noindent dieses »Anhangs« sind einer von \textsc{Schumacher} geschriebenen Aufzeichnung entnommen, während das folgende eine eigenhändige Aufzeichnung von \textsc{Gauss} wiedergibt. Die Entdeckung, zu der \textsc{Pfaff} am Schluß seines Schreibens [2.] \textsc{Gauss} »im voraus« Glück wünscht, ist wahrscheinlich die in den Tagebuchnotizen Nr. 114 vom 30. November und Nr. 115 vom 3. Dezember 1800 angezeigte Darstellung der Klassenanzahl binärer quadratischer Formen durch unendliche Produkte und unendliche Reihen, vergl. Werke II, S. 285, 286 und die Bemerkungen ebenda S. 297.
\par\indent Zu dem Briefe an \textsc{Bessel} [3.] sind die auf die Koeffizientenbestimmung der dort behandelten Reihenentwicklung bezüglichen Stellen oben S. 183, 185, ferner Werke VIII, S. 84 zu vergleichen. Diesen Brief an \textsc{Bessel} hatte \textsc{Gauss} einem Briefe an \textsc{Olbers} vom 3. September 1805 (\textit{Wilhelm Olbers, sein Leben und seine Werke} II, \textit{Briefwechsel zwischen Olbers und Gauss} 1. Abt. 1900, S. 269) beigelegt mit der Bitte, ihn an den Empfänger zu befördern. In dem Briefe an \textsc{Olbers} heißt es:
{\large
\par\indent »Ich werde beiher meine angefangenen Arbeiten über die Störung der Planeten fortsetzen, sowohl was zur allgemeinen Theorie als zur Anwendung auf die Asteroiden gehört. In jener ist es von besonderer Wichtigkeit, die Koefficienten, die aus
\[\begin{aligned}
(a^2+a'^2-2aa'\cos\varphi)^{-\frac12}={}&A^0+2A'\cos\varphi+2A''\cos2\varphi\\
&+2A'''\cos3\varphi\ \text{etc.}
\end{aligned}\]
\noindent entspringen, leicht angeben zu können, weil man sie für sehr viele Werthe von $a,a'$ braucht.«\par}
\noindent Man vergl. auch die wahrscheinlich aus dem Oktober 1802 stammende Aufzeichnung in dem Handbuch 17, Bc (betitelt »Astronomische Untersuchungen und Rechnungen vornehmlich über die Ceres-Ferdinandea, 1802«) S. 24, die Werke VII, S. 384 abgedruckt ist, ferner den Brief [7.] von \textsc{Gauss} an \textsc{Schumacher}, besonders aber in der aus dem Handbuch 19, Be, S. 36 ff. stammenden, weiter unten abgedruckten Abhandlung »\textit{Einiges über die unendliche Reihe} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$« die artt. [5.] und [6.], S. 42 ff. des Handbuchs, wo die Beweise für die in dem Briefe an \textsc{Bessel} mitgeteilten Formeln gegeben sind.
\par\indent Über die in dem Briefe [4.] von \textsc{Schumacher} und dem Antwortschreiben [5.] von \textsc{Gauss} genannte Aufgabe von \textsc{Pedrayes} vergl. die ausführlichen Angaben im Abschnitt VI. des Aufsatzes »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«. \textsc{Don Pedro Caro y Sureda Marquis de la Romaña} (1761—1811) war Befehlshaber der spanischen Truppen, die auf Befehl \textsc{Napoleons} während der Monate März, April und Mai des Jahres 1808 auf den dänischen Inseln landeten, um die Vorhut der gegen Schweden bestimmten Armee des Generals \textsc{Bernadotte} zu bilden\textsuperscript{*)}.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\noindent Collectanea mathematica etc. 1881, S. 206—212, \textsc{Borchardts} Werke (1888), S. 455. Das im Gaussarchiv befindliche Tagebuch \textsc{Schumachers} \textit{Gaussiana} stammt aus der Zeit, wo \textsc{Schumacher} sich in Göttingen aufhielt, um unter der Anleitung von \textsc{Gauss} astronomische Studien zu machen, also aus dem Winter 1808/09 (vergl. \textsc{Gauss} an \textsc{Olbers}, \textit{Wilhelm Olbers, sein Leben und seine Werke} II, 1, 1900, S. 430); es enthält teils Aufzeichnungen \textsc{Schumachers} über Mitteilungen von \textsc{Gauss}, teils von \textsc{Gauss} selbst geschriebene Notizen. In bezug auf die in dem Anhang zu [2.] wiedergegebene Notiz vergl. auch noch die Bemerkung \textsc{Schumachers} in dem Briefe an \textsc{Gauss} vom 8. Juni 1816, \textit{Briefwechsel zwischen Gauss und Schumacher} I, 1860, S. 127: »wie Ihre elementaren Media, über die ich ein paar Zettel von Ihrer Hand inter {κειμηλια} bewahre«.
\par\indent *) Vergl. \textit{Biographie universelle}, \textbf{38} (1824), S. 497—504.
\par}
\clearpage
\ArithmeticHead{286}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{293}
\par\indent In geschichtlicher Beziehung besonders wichtig sind die beiden Briefe [6.] und [7.], vergl. den Abschnitt VIII. des oben genannten Aufsatzes. \textsc{Carl Ferdinand Degen} war in der Tat ein Landsmann von \textsc{Gauss}, er ist nämlich zu Braunschweig am 1. November 1766 geboren; biographische Angaben über ihn findet man in der \textit{Festskrift ved hundredaarsjubilaeet for N. H. Abels födsel}, Kristiania 1902, Artikel von \textsc{Holst}, S. 13, französische Übersetzung: \textit{N. H. Abel, Mémorial publié à l’occasion du centenaire de sa naissance}, S. 14, 15. \textsc{Joh. Nik. Tetens} (1736—1807) war 1776—1799 Professor in Kiel, dann Etatsrat in Kopenhagen. Die Äußerung von \textsc{Gauss} (siehe oben S. 248), daß er im zweiten Teil seiner Abhandlung \textit{circa seriem} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$ einiges aus seinen Untersuchungen über das agM. bekanntmachen wolle, stimmt mit dem ursprünglichen Entwurfe dieser Abhandlung, den wir weiter unten abdrucken (siehe die bereits erwähnte Abhandlung \textit{Einiges über die unendliche Reihe} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$ aus Handbuch 19, Be, besonders den art. [5.]) überein. In der späteren (Werke III, S. 207 abgedruckten) Bearbeitung der Fortsetzung der von \textsc{Gauss} selbst veröffentlichten Abhandlung von 1812 wird das agM. nicht ausdrücklich erwähnt, aber im art. 46, Werke III, S. 217, Gleichung [90] ist
\[F\Bigl(\frac12,\frac12,1,1-x\Bigr)=\frac1{M(1,\sqrt{x})}\mathpunct{\raisebox{.5ex}{.}}\]
\par\indent Die Äußerung von \textsc{Gauss} über \textsc{Abel} in dem Briefe [8.] ist darum bemerkenswert, weil sie auf den Weg, den \textsc{Gauss} 1798 bei den lemniskatischen und weiterhin 1800 bei den allgemeinen elliptischen Funktionen eingeschlagen hat, ein helles Licht wirft. Ganz ähnlich äußert \textsc{Gauss} sich auch in einem Briefe an \textsc{Crelle} (siehe Werke III, S. 495, letzter Absatz) und in einem Briefe an \textsc{Schumacher} vom 30. Mai 1828 (\textit{Briefwechsel zwischen Gauss und Schumacher} II, 1860, S. 177, 178). Vergl. den Abschnitt IX. des mehrfach erwähnten Aufsatzes.
\par\indent In bezug auf den zweiten Teil des Briefes [8.] und die darauf bezüglichen Briefstellen [a.] und [b.] ist folgendes zu bemerken. \textsc{Joh. Friedrich Posselt} (1794—1823) war seit 1819 Professor der Mathematik in Jena als Nachfolger von \textsc{Karl Dietrich v. Münchow} (1778—1836), der 1810—1818 Professor in Jena, dann in Bonn war. Während \textsc{Gauss}' Gedächtnis in bezug auf Ereignisse aus seiner Jugendzeit fast untrüglich genannt werden kann, zeigt es sich hier im Jahre 1828 bei dem nur wenige Jahre zurückliegenden Anlaß nicht in gleichem Maße zuverlässig; der Brief von \textsc{Pfaff} war nicht mehrere Jahre, sondern genau ein halbes Jahr vor dessen Tode geschrieben.
\par\indent Mit Ausnahme der Briefstelle [b] sind alle hier wiedergegebenen Briefstellen, auch die bereits anderweitig veröffentlichten, nach den im Gaussarchiv befindlichen Urschriften ohne jede Änderung abgedruckt worden.
\par\smallskip\hfill\textsc{Schlesinger.}\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\NoSourceHead
\SourceLeaf{294}
\pdfbookmark[0]{Zur Theorie der transscendenten Functionen gehörig}{orig-x1-transscendenten}\hypertarget{orig-x1-transscendenten}{}\zlabel{orig-x1-transscendenten}
\begin{center}\large\bfseries ZUR THEORIE\\[.6em]DER TRANSSCENDENTEN FUNCTIONEN GEHÖRIG.\end{center}
\SourceGroup{I}
\begin{center}\large [ENTWICKELUNGEN UND UMFORMUNGEN DER UNENDLICHEN\\ REIHEN UND PRODUKTE.]\end{center}
\HistoricCitation{[Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801.]}
\NumberedItem{1}
\noindent {\small[S. 40]}\par
\par\indent Es sei
\[\sum e^{-\alpha(k+\omega)^2}=T,\]
\noindent indem für $k$ alle ganze positive und negative Zahlen gesetzt werden, und
\[T=A+2B\cos\omega P+2C\cos2\omega P+2D\cos3\omega P+\text{etc.},\]
\noindent so ist
\[\begin{gathered}
A=\int T d\omega,\quad B=\int T\cos\omega P.d\omega,\\
C=\int T\cos2\omega P.d\omega,\quad D=\int T\cos3\omega P.d\omega\ \text{u. s. w.},
\end{gathered}\]
\noindent alle Integrale von $\omega=0$ bis $\omega=1$ ausgedehnt. Es ist aber klar, dass jene Integrale zwischen diesen Grenzen mit den Integralen
\[\begin{gathered}
\int e^{-\alpha\omega\omega}d\omega,\quad\int e^{-\alpha\omega\omega}\cos\omega P.d\omega,\\
\int e^{-\alpha\omega\omega}\cos2\omega P.d\omega,\quad\int e^{-\alpha\omega\omega}\cos3\omega P.d\omega\ \text{etc.}
\end{gathered}\]
\noindent übereinkommen, wenn diese von $\omega=-\infty$ bis $\omega=+\infty$ ausgedehnt werden. Da nun allgemein
\clearpage
\ArithmeticHead{288}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{295}
\[\begin{aligned}
&e^{-\alpha\omega\omega}\cos n\omega P\\
&=\tfrac12e^{-\alpha\omega\omega+in\omega P}+\tfrac12e^{-\alpha\omega\omega-in\omega P}\\
&=\tfrac12e^{-\frac{nnPP}{4\alpha}}\left(e^{-\alpha\left(\omega-\frac{inP}{2\alpha}\right)^2}+e^{-\alpha\left(\omega+\frac{inP}{2\alpha}\right)^2}\right),
\end{aligned}\]
\noindent so folgt leicht, dass
\[\int e^{-\alpha\omega\omega}\cos n\omega P.d\omega=e^{-\frac{nn\pi\pi}{\alpha}}\surd\frac\pi\alpha,\]
\noindent folglich
\[\begin{aligned}
T=\surd\frac\pi\alpha\Bigl(&1+2e^{-\frac{\pi\pi}{\alpha}}\cos\omega P+2e^{-4\frac{\pi\pi}{\alpha}}\cos2\omega P\\
&+2e^{-9\frac{\pi\pi}{\alpha}}\cos3\omega P+\text{etc.}\Bigr).
\end{aligned}\]
\par\indent In einer andern Form so
\begin{equation*}\tag*{[1]}
\sum e^{-\alpha\,k+\omega)^2}=\surd\frac\pi\alpha.e^{-\alpha\omega\omega}.\sum e^{-\frac{\pi\pi}{\alpha}\left(k+\frac{\alpha\omega i}{\pi}\right)^2}.
\end{equation*}
\noindent Allgemeiner
\[\begin{aligned}
&\sum e^{-\alpha(k+\omega)^2}\bigl(\cos2(k+\omega)\alpha\psi+i\sin2(k+\omega)\alpha\psi\bigr)\\
&=\surd\frac\pi\alpha.\sum e^{-\frac{\pi\pi}{\alpha}\left(k-\frac{\alpha\psi}{\pi}\right)^2}\bigl(\cos2k\omega\pi-i\sin2k\omega\pi\bigr)[\text{*)}].
\end{aligned}\]
\noindent Oder, $\alpha\alpha'=\pi\pi$ und $-\alpha\psi=\omega'\pi$ gesetzt,
\[\begin{aligned}
&\sum e^{-\alpha(k+\omega)^2}\bigl(\cos(2k+2\omega)\omega'\pi-i\sin(2k+2\omega)\omega'\pi\bigr)\\
&=\surd\frac\pi\alpha.\sum e^{-\alpha'(k+\omega')^2}\bigl(\cos2k\omega\pi-i\sin2k\omega\pi\bigr),\\[1em]
&\sum e^{-\alpha\left(k+\omega-\frac14\right)^2}-\sum e^{-\alpha\left(k+\omega+\frac14\right)^2}\\
&=4\surd\frac\pi\alpha.\left(e^{-\frac{\pi\pi}{\alpha}}\sin\omega P-e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P+\text{etc.}\right)[\text{**)}].
\end{aligned}\]
\ClosingRule
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) Links vom Gleichheitszeichen hat die Handschrift $-i\sin2(k+\omega)\alpha\psi$.]
\par\indent [** Rechts vom Gleichheitszeichen hat die Handschrift $-3e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P$.]
\par}
\clearpage
\ArithmeticHead{289}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\SourceLeaf{296}
\par\indent Man kann den Lehrsatz [1, S. 288] auch so ausdrücken:
\[\sum t e^{-\pi t^4kk-2\pi tt k\surd u-\frac12\pi u}\]
\noindent ändert den Werth nicht, wenn $t$ in $\dfrac1t$ und $u$ in $-u$ verwandelt wird.
\ClosingRule
\par\indent Das Arithmetisch-Geometrische Mittel zwischen
\[(1+2x+\ldots)^2\quad\text{und}\quad\left(2x^{\frac14}+2x^{\frac94}+\text{u. s. w.}\right)^2\]
\noindent ist $\dfrac\pi{\log\dfrac1x}\mathpunct{\raisebox{.5ex}{.}}$
\ClosingRule
\noindent {\small[S. 41]}\par
\par\indent Das Integral
\[\int\frac{d\varphi}{\surd(aa\cos\varphi^2+bb\sin\varphi^2)}\]
\noindent wird gleich dem Integrale
\[\int\frac{d\varphi'}{\surd(a'a'\cos\varphi'^2+b'b'\sin\varphi'^2)},\]
\noindent beide von $\varphi$ und $\varphi'=0$ gerechnet, wenn man
\[a'=\tfrac12(a+b),\quad b'=\surd ab\]
\noindent und
\[\frac1{\sin\varphi}=\frac{a+b}{2a}.\frac1{\sin\varphi'}+\frac{a-b}{2a}.\sin\varphi'\]
\[\begin{aligned}
\sin\varphi'&=\frac{a-\surd(aa\cos\varphi^2+bb\sin\varphi^2)}{(a-b)\sin\varphi}\\
&=\frac{(a+b)\sin\varphi}{a+\surd(aa\cos\varphi^2+bb\sin\varphi^2)}\text{\textsuperscript{*)}}
\end{aligned}\]
\noindent [setzt.]
\Needspace{7\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) [mit anderer Schrift und Tinte an der Seite]
\[\frac{a-b}{a+b}=\mu,\quad\frac{2\surd\mu'}{1+\xi'}=\mu,\quad\surd\left(1-\frac{bb}{aa}\right)=\mu,\]
\[\frac2{\mu\sin\varphi}=\sin\varphi'.\surd\mu'+\frac1{\sin\varphi'.\surd\mu'}.\]
\par}
\par\smallskip\noindent{\small X 1.}\hfill 37\par

\clearpage
\endgroup

\begingroup
\ArithmeticHead{290}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{297}
\NumberedItem{2}
\par\indent Man setze
\[\begin{aligned}
P={}&1+\frac{x^n.1-x^{2n+1}}{1+x^n.1+x^{n+1}}
+\frac{x^{2n}.1-x^{2n+2}.1-x^{n+1}}{1+x^n.1+x^{n+1}.1+x^{n+2}}\\
&+\frac{x^{2n}.1-x^{2n+3}.1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}+\text{etc.}
\end{aligned}\]
\[\begin{aligned}
Q={}&\frac{x^n}{1+x^n}+\frac{x^{2n}.1-x^{n+1}}{1+x^n.1+x^{n+1}}
+\frac{x^{3n}.1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n+2}}\\
&+\frac{x^{4n}.1-x^{n+1}.1-x^{n+2}.1-x^{n+3}}{1+x^n.1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}+\text{etc.}
\end{aligned}\]
\[R=P-Q.\]
\noindent Man suche zuerst diese Differenz, indem man das erste, zweite, dritte Glied u.s.w. der Reihe $Q$ von dem ersten, zweiten, dritten Gliede der Reihe $P$ abzieht, so kommt
\[\begin{aligned}
R={}&\frac1{1+x^n}+\frac{x^n.1-x^n}{1+x^n.1+x^{n+1}}
+\frac{x^{2n}.1-x^n\,1-x^{n+1}}{1+x^n.1+x^{n+1}\,1+x^{n+2}}\\
&+\frac{x^{3n}.1-x^n\,1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n-2}.1+x^{n+3}}\ \text{etc.}
\end{aligned}\]
\noindent Wir bezeichnen diese Reihe durch $\varphi(x,n)$.
\par\indent Man suche ferner jene Differenz $R$, indem man das erste, zweite, dritte Glied u.s.w. der Reihe $Q$ von dem zweiten, dritten, vierten u.s.w. der Reihe $P$ abzieht, so wird
\[\begin{aligned}
R={}&1-\frac{x^{2n+1}}{1+x^{n+1}}-\frac{x^{3n+2}.1-x^{n+1}}{1+x^{n+1}.1+x^{n+2}}\\
&-\frac{x^{4n+3}\,1-x^{n+1}.1-x^{n+2}}{1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}-\text{u.s.w.}
\end{aligned}\]
\noindent oder offenbar
\[R=1-x^{2n+1}\varphi(x,n+1)\]
\noindent folglich
\[\varphi(x,n)=1-x^{2n+1}\varphi(x,n+1).\]
\noindent Dieser Schluss ist allgemein, so lange $n>1$, man hat demnach unter dieser Einschränkung
\[\varphi(x,n)=1-x^{2n+1}+x^{4n+4}-x^{6n+9}+x^{8n+16}-\text{etc.}\]
\noindent Hingegen ist für den Fall $n=0$ das letzte Glied von $Q$ nicht als verschwindend zu betrachten. Setzt man es $=T$, so wird der erste Werth von $R$ um $T$ kleiner seyn als der zweite, also
\clearpage
\ArithmeticHead{291}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\SourceLeaf{298}
\[T=1-x\varphi(x,1)-\varphi(x,0)\]
\noindent oder
\[\varphi(x,0)=1-x\varphi(x,1)-T=1-x+x^4-x^9+x^{16}-{.}{.}{.}-T,\]
\noindent also da
\par\noindent{\small[S. 42]}\par
\[\varphi(x,0)=\tfrac12\]
\noindent und
\[2T=\frac{1-x}{1+x}.\frac{1-xx}{1+xx}.\frac{1-x^3}{1+x^3}.\frac{1-x^4}{1+x^4}\ \text{etc.},\]
\noindent so wird
\[\begin{gathered}
\frac{1-x}{1+x}.\frac{1-xx}{1+xx}.\frac{1-x^3}{1+x^3}.\frac{1-x^4}{1+x^4}\ \text{etc.}\\
=1-2x+2x^4-2x^9+2x^{16}-\text{etc.}
\end{gathered}\]
\noindent Der erste Theil ist hier
\[\begin{aligned}
&1-x.1-x^3.1-x^5.1-x^7{.}{.}{.}\frac{1-xx}{1+x}.\frac{1-x^4}{1+xx}.\frac{1-x^6}{1+x^3}\ \text{etc.}\\
&=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)(1-x^5)^2(1-x^6)\ \text{etc.}
\end{aligned}\]
\noindent Bezeichnen wir noch
\[1-2x+2x^4-2x^9+2x^{16}\ \text{etc.}\ \text{mit}\ Fx,\]
\noindent so wird offenbar
\[Fx.F(-x)=(Fxx)^2.\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{291}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\par\medskip\Needspace{4\baselineskip}\begin{center}[3]\end{center}
\par\indent Zieht man auf ähnliche Weise von der Reihe
\[\begin{aligned}
&\frac{1-x^{2n+2}}{1-x^{n+1}}+\frac{x^n.1-x^{2n+4}.1-x^{n+2}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{2n}.1-x^{2n+6}.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}
\end{aligned}\]
\noindent die Reihe
\[\begin{aligned}
&\frac{x^n.1-x^{n+2}}{1-x^{n+1}}+\frac{x^{2n}.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{3n}.1-x^{n+2}.1-x^{n+4}.1-x^{n+6}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}
\end{aligned}\]
\noindent ab, so erhält man einmal
\[\begin{aligned}
&\frac{1-x^n}{1-x^{n+1}}+\frac{x^n.1-x^n.1-x^{n+2}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{2n}.1-x^n.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}=\psi(x,n)
\end{aligned}\]
\noindent und zweitens
\par\smallskip\hfill 37\textsuperscript{*}\par
\clearpage
\ArithmeticHead{292}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{299}
\[\begin{aligned}
&1+x^{n+1}+\frac{x^{2n+3}.1-x^{n+2}}{1-x^{n+3}}
+\frac{x^{2n+3}.x^{n+2}.1-x^{n+2}.1-x^{n+4}}{1\quad x^{n+3}.1-x^{n+5}}+\text{etc.}\\
&\hspace{2em}=1+x^{n+1}+x^{2n+3}\psi(x,n+2).
\end{aligned}\]
\noindent Man hat also, den Fall $n=0$ ausgenommen,
\[\psi(x,n)=1+x^{n+1}+x^{2n+3}\psi(x,n+2)\]
\noindent folglich
\[\psi(x,n)=1+x^{n+1}+x^{2n+3}+x^{3n+6}+x^{4n+10}+\text{etc.},\]
\noindent dagegen hat man für den Fall $n=0$
\[\psi(x,0)=1+x+x^3\psi(x,2)-\frac{1-x^2.1-x^4.1-x^6}{1-x.1-x^3.1-x^5}\ \text{etc.},\]
\noindent folglich
\begin{equation*}\tag*{[2]}
\frac{1-x^2.1-x^4.1-x^6{.}{.}{.}}{1-x.1-x^3.1-x^5{.}{.}{.}}=1+x+x^3+x^6+x^{10}+\text{etc.}
\end{equation*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\GaussNewcommand{\TransCrescent}{\tikz[baseline=-.1em,x=.09em,y=.09em]{\draw[line width=.4pt] (5,0) .. controls (-1,0) and (-1,8) .. (5,8) .. controls (0,7.5) and (0,.5) .. (5,0);}}
\ArithmeticHead{292}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{4}
\noindent{\small[S. 43]}\par
\par\indent Wir bezeichnen
\[(1-x)(1-xx)(1-x^3)\ \text{etc.}\ \text{mit}\ \TransBracket{x}[\text{*)}],\]
\noindent so ist
\[x\TransBracket{x^{24}}=x-x^{25}-x^{49}+x^{121}+x^{169}-x^{289}-x^{361}-\text{etc.}[\text{**)}],\]
\begin{equation*}\tag*{$[2]'$}
\left\{\begin{aligned}
&1+x+x^3+x^6+\text{etc.}\\
&=\frac{(1-xx)(1-x^4)(1-x^6){.}{.}{.}}{(1-x)(1-x^3)(1-x^5){.}{.}{.}}=\frac{\TransBracket{xx}^2}{\TransBracket{x}}\\
&=(1+x)(1+xx)(1+x^3)(1+x^4)(1+x^5){.}{.}{.}\\
&\qquad.(1-x^2)(1-x^4)(1-x^{16}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[3]}
\begin{aligned}
&1-2x+2x^4-2x^9+\text{etc.}\\
&=\frac{(1-x)(1-xx)(1-x^3){.}{.}{.}}{(1+x)(1+xx)(1+x^3){.}{.}{.}}=\frac{\TransBracket{x}^2}{\TransBracket{xx}}
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[4]}
\left\{\begin{aligned}
&1+2x+2x^4+2x^9+\text{etc.}\\
&=\frac{(1+x)(1-xx)(1+x^3){.}{.}{.}}{(1-x)(1+xx)(1-x^3){.}{.}{.}}=\frac{\TransBracket{xx}^5}{\TransBracket{x}^2\TransBracket{x^4}^2}\\
&=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)(1+x^5)^2{.}{.}{.}[\text{***)}]
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[5]}
\TransBracket{-x}=\frac{\TransBracket{xx}}{\TransBracket{x}\TransBracket{x^4}}.
\end{equation*}
\ClosingRule
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) Zum Unterschied von den die Zusätze des Herausgebers einschließenden Klammern sind die hier von \textsc{Gauss} benutzten Klammern verstärkt.]
\par\indent [**)] Folgt aus \# [S. 293], wenn man statt $x,y$ schreibt $x^3,-x$ [und dann an die Stelle von $x$ setzt $x^{12}$].
\par\indent [***)] Entwickelt die Potenzen der Reihe.
\par}
\clearpage
\ArithmeticHead{293}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I}}
\SourceLeaf{300}
\[\begin{aligned}
&{.}{.}{.}\left[\left(1+\frac{x^{16}}{yy}\right)\left(1+\frac{x^8}{yy}\right)\right]\left(y+\frac1y\right)\\
&\qquad(1+x^8yy)(1+x^{16}yy)(1+x^{24}yy){.}{.}{.}\\
&=\frac1{\TransBracket{x^8}x}\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+{.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&(1+xy)(1+x^2y)(1+x^3y)(1+x^4y){.}{.}{.}\\
&\qquad\left(1+\frac xy\right)\left(1+\frac{x^2}y\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^4}y\right){.}{.}{.}\\
&=\frac1{\TransBracket{x}}\Biggl\{1+x\left(y-1+\frac1y\right)+x^3\left(yy-y+1-\frac1y+\frac1{yy}\right)\\
&\qquad+x^6\left(y^3-yy+y-1+\frac1y-\frac1{yy}+\frac1{y^3}\right){.}{.}{.}\Biggr\}
\end{aligned}\]
\ClosingRule
\[\TransBracket{x^3}=1-3x+5x^3-7x^6+9x^{10}-\text{etc.}\]
\noindent folgt leicht aus \TransCrescent\ [S. 294], wenn man $y=1+\omega$ setzt und daraus die Bedingungsgl[eichung] bildet.
\ClosingRule
\begin{equation*}\tag*{\#}
\left\{\begin{aligned}
&(1+xy)(1+x^3y)(1+x^5y){.}{.}{.}\left(1+\frac xy\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^5}y\right){.}{.}{.}\\
&=\frac1{\TransBracket{xx}}\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right)+x^9\left(y^3+\frac1{y^3}\right)+{.}{.}{.}\right\},
\end{aligned}\right.
\end{equation*}
\[\begin{aligned}
&\text{etc.}+x^{(\omega-1)^2}+x^{\omega\omega}+x^{(\omega+1)^2}+\text{etc.}\\
&=\frac{\TransBracket{xx}{.}{.}{.}1+x^{2\omega+3}.1+x^{2\omega+1}.1+x^{2\omega-1}.1+x^{2\omega-3}{.}{.}{.}}{x^{-\omega\omega}.x^{2\omega-1}.x^{2\omega-3}{.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransCrescent}{\tikz[baseline=-.1em,x=.09em,y=.09em]{\draw[line width=.4pt] (5,0) .. controls (-1,0) and (-1,8) .. (5,8) .. controls (0,7.5) and (0,.5) .. (5,0);}}
\ArithmeticHead{293}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I}}
\NumberedItem{5}
\par\indent Aus einem allgemeinern Theorem abzuleiten, s. u. [art. 12]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}.
\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}\\
&=(1-2xx+2x^8-2x^{18}{.}{.}{.})\left\{1-xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&\qquad\left\{1+x^4\left(yy+\frac1{yy}\right)+x^{16}\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}\\
&=(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+x^{\frac{49}2}{.}{.}{.})\left\{\left(y+\frac1y\right)x^{\frac12}+\left(y^3+\frac1{y^3}\right)x^{\frac92}+\text{etc.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^2\\
&\quad+\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^2\\
&=2(1+2xx+2x^8+2x^{18}{.}{.}{.})\left\{1+xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\clearpage
\ArithmeticHead{294}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{301}
\[\begin{aligned}
&\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{1+x^4\left(yy+\frac1{yy}\right)+x^{16}\left(y^4+\frac1{y^4}\right)+{.}{.}{.}\right\}^2\\
&=(1+2xx+2x^8+2x^{18}{.}{.}{.})\left\{1+xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^4\\
&\quad-\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^4\\
&=8(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}{.}{.}{.})^3\left\{\left(y+\frac1y\right)x^{\frac14}+\left(y^3+\frac1{y^3}\right)x^{\frac94}+\text{etc.}\right\}[\text{*)}]
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(yy+\frac1{yy}\right)+x^4\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}^4\\
&\quad-\left\{\left(y+\frac1y\right)x^{\frac14}+\left(y^3+\frac1{y^3}\right)x^{\frac94}+{.}{.}{.}\right\}^4\\
&=(1-2x+2x^4-2x^9{.}{.}{.})^3\left\{1-x\left(y^4+\frac1{y^4}\right)+x^4\left(y^{16}+\frac1{y^{16}}\right)-\text{etc.}\right\}
\end{aligned}\]
\begin{equation*}\tag*{\TransCrescent}
\left\{\begin{aligned}
&\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&\quad.\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&=(1-2x^8+2x^{32}{.}{.}{.})\left\{\left(yy-\frac1{yy}\right)xx-\left(y^6-\frac1{y^6}\right)x^{18}+\text{etc.}\right\}
\end{aligned}\right.
\end{equation*}
\[\begin{aligned}
&\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&=2(1+2x^8+2x^{32}{.}{.}{.})\left\{\left(yy+\frac1{yy}\right)xx+\left(y^6+\frac1{y^6}\right)x^{18}+\text{etc.}\right\}
\end{aligned}\]
\[\begin{aligned}
&-\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)y^9+\left(y^5+\frac1{y^5}\right)x^{25}+{.}{.}{.}\right\}^2\\
&=4(x^2+x^{18}+x^{50}{.}{.}{.})\left\{1+\left(y^4+\frac1{y^4}\right)x^8+\left(y^8+\frac1{y^8}\right)x^{32}{.}{.}{.}\right\}
\end{aligned}\]
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) In der Handschrift steht rechts vom Gleichheitszeichen im zweiten Faktor $x^{\frac92}$ statt $x^{\frac94}$].\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{295}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I}}
\SourceLeaf{302}
\NumberedItem{6}
\noindent{\small[S. 44]}\par
\par\indent Durch Induction haben wir gefunden:
\[\begin{aligned}
&1+x+x^5+x^8+x^{16}+x^{21}+x^{33}{.}{.}{.}\\
&=(1+x)(1+x^5)(1-x^6)(1+x^7)(1+x^{11})\\
&\qquad(1-x^{12})(1+x^{13})(1+x^{17})(1-x^{18})(1+x^{19})\\
&=\frac{\TransBracket{xx}^2\TransBracket{x^3}\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^6}}
=\frac{\TransBracket{x^6}^2\TransBracket{-x}}{\TransBracket{-x^3}\TransBracket{xx}}\\
&=(1-x^3-x^9+x^{18}+x^{30}{.}{.}{.})(1+x)(1+x^3)(1+x^5){.}\quad{.},
\end{aligned}\]
\[\begin{aligned}
&\left(1+\left(y^3+\frac1{y^3}\right)x^9+\left(y^6+\frac1{y^6}\right)x^{36}+\text{etc.}\right)\\
&\qquad\left(\frac1y x+yyx^4+\frac1{y^4}x^{16}+y^5x^{25}+{.}{.}{.}\right)\\
&\qquad.\left(yx+\frac1{yy}x^4+y^4x^{16}+\frac1{y^5}x^{25}+{.}{.}{.}\right)\\
&=\left(1+\left(y^3+\frac1{y^3}\right)x^3+\left(y^6+\frac1{y^6}\right)x^{12}+{.}{.}{.}\right)
\frac{xx\TransBracket{x^{18}}^3}{\TransBracket{x^6}},
\end{aligned}\]
\noindent Factor
\[\frac{\TransBracket{x^{18}}^3}{\TransBracket{x^6}}
=\frac{(1-x^{18})(1-x^{18}\ (1-x^{36})(1-x^{36}){.}{.}{.}}
{(1-x^6\ (1-x^{12})(1-x^{24})(1-x^{30}){.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent Also
\[\begin{aligned}
&(1-2x^{36}+2x^{144}-{.}{.}{.})\\
&\quad.\bigl\{(x-x^{25}-x^{49}+x^{121}+\text{etc.})^2\\
&\qquad\quad+(x^4-x^{16}-x^{64}+x^{100}+x^{196}-\text{etc.})^2\bigr\}\\
&=(1-2x^{12}+2x^{48}-2x^{108}+\text{etc.})\frac{xx\TransBracket{x^{18}}^3}{\TransBracket{x^6}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\[\frac{\TransBracket{x^{36}}^2}{\TransBracket{x^{72}}}
\left\{\TransBracket{x^{24}}^2+x^6\frac{\TransBracket{x^{12}}^2\TransBracket{x^{72}}^4}{\TransBracket{x^{36}}^2\TransBracket{x^{24}}^2}\right\}
=\frac{\TransBracket{x^{12}}^2\TransBracket{x^{18}}^3}{\TransBracket{x^{24}}\TransBracket{x^6}}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent Also
\[\frac{\TransBracket{x}\TransBracket{x^4}^3\TransBracket{x^6}^2}{\TransBracket{xx}^2\TransBracket{x^3}^3\TransBracket{x^{12}}}
+x\frac{\TransBracket{x}\TransBracket{x^{12}}^3}{\TransBracket{x^3}^3\TransBracket{x^4}}=1;\]
\[\TransBracket{x^2}^{24}=16x\TransBracket{x}^8\TransBracket{x^4}^{16}+\TransBracket{x}^{16}\TransBracket{x^4}^8.\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{295}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I}}
\NumberedItem{7}
\par\indent Durch Induction ferner gefunden:
\begin{equation*}\tag*{[6]}
\left\{\begin{aligned}
&1+x+x^2+x^5+x^7+x^{12}+x^{15}+{.}{.}{.}\\
&=(1+x)(1+x^2)(1-x^3)(1+x^4)(1+x^5)\\
&\qquad(1-x^6)(1+x^7)(1+x^8)(1-x^9){.}{.}{.}\\
&=\frac{(1-x^3)(1-x^6)(1-x^9)(1-x^{12})(1-x^{15})(1-x^{18}){.}{.}{.}}
{(1-x)(1-x^5)(1-x^7)(1-x^{11})\ 1-x^{13})(1-x^{17}){.}{.}{.}}\\
&=\frac{\TransBracket{xx}\TransBracket{x^3}^2}{\TransBracket{x}\TransBracket{x^6}}
\end{aligned}\right.
\end{equation*}
\clearpage
\ArithmeticHead{296}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{303}
\[\frac{4x(2)^3(6)(12)^2}{(1)(3)(4)^2}
=\frac{(2)^{10}}{(1)^4(4)^4}-\frac{(6)^{16}}{(3)^4(12)^4}[\text{*)}]\]
\[-4x\bigl[(1)\bigr]\frac{(3)(12)^3}{(4)(6)^2}
=\frac{(1)^4}{(2)^2}-\frac{(3)^4}{(6)^2}[\text{**)}].\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) Hier ist $(n)=\TransBracket{x^n}$ gesetzt.]
\par\indent [**) In der Handschrift fehlt links vom Gleichheitszeichen der Faktor $(1)$.]
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{296}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{8}
\noindent{\small[S. 45]}\par
\par\indent Durch Induction gefunden:
\begin{equation*}\tag*{[7]}
\left\{\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(1+2x^3+2x^{12}+2x^{27}+{.}{.}{.})\\
&=2(1+x)(1+x^3)(1+x^5)(1+x^7){.}{.}{.}\\
&\qquad\times(1-x^5)(1-x^7)(1-x^{17})(1-x^{19}){.}{.}{.}\\
&\qquad\times(1-x^{12})(1-x^{24})(1-x^{36}){.}{.}{.}\\
&=\frac{2\TransBracket{xx}^2\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}}
\times(1-x^5)(1-x^7)(1-x^{17})(1-x^{19}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[8]}
\left\{\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})-(1+2x^3+2x^{12}+2x^{27}+{.}{.}{.})\\
&=2x(1+x)(1+x^3)(1+x^5)(1+x^7){.}{.}{.}\\
&\qquad\times(1-x)(1-x^{11})(1-x^{13})(1-x^{23}){.}{.}{.}\\
&\qquad\times(1-x^{12})(1-x^{24}){.}{.}{.}\\
&=\frac{2x\TransBracket{xx}^2\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}}
(1-x)(1-x^{11})(1-x^{13})(1-x^{23}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{296}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{9}
\par\indent Durch Induction gefunden:
\[\varepsilon-\varepsilon\varepsilon=\surd3\]
\[\begin{aligned}
&\{1+2x+2x^4+2x^9+{.}{.}{.}\}+(\varepsilon-\varepsilon\varepsilon)\{1+2x^3+2x^{12}+2x^{27}+{.}{.}{.}\}\\
&=-2\varepsilon\varepsilon(1-\varepsilon x)(1-\varepsilon\varepsilon x^3)(1-\varepsilon x^5)(1-\varepsilon\varepsilon x^7){.}{.}{.}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15})(1+x^{21}){.}{.}{.}\\
&\qquad\times(1-x^4)(1-x^8)(1-x^{12}){.}{.}{.}
\end{aligned}\]
\noindent Dieselbe Summe wäre demnach
\[\begin{aligned}
&=-2\varepsilon\varepsilon\{1-\varepsilon x-\varepsilon\varepsilon x^3+\varepsilon\varepsilon x^6+\varepsilon x^{10}-x^{15}-x^{21}+\varepsilon x^{28}+\varepsilon\varepsilon x^{36}-\text{etc.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}\\
&=\frac2{x^{\frac18}}\{-\varepsilon\varepsilon x^{\frac18}+x^{\frac98}+\varepsilon x^{\frac{25}8}-\varepsilon x^{\frac{49}8}-x^{\frac{81}8}+\varepsilon\varepsilon x^{\frac{121}8}-\text{etc.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15})\ \text{etc.}
\end{aligned}\]
\clearpage
\ArithmeticHead{297}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I}}
\SourceLeaf{304}
\noindent Woraus folgt
\begin{equation*}\tag*{1.}
\begin{aligned}
&1+2x+2x^4+2x^9+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}+2x^{\frac98}-x^{\frac{25}8}+x^{\frac{49}8}-2x^{\frac{81}8}-{.}{.}{.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{2.}
\begin{aligned}
&1+2x^3+2x^{12}+2x^{27}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}+x^{\frac{25}8}-x^{\frac{49}8}-x^{\frac{121}8}+x^{\frac{169}8}+{.}{.}{.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}[\text{*)}]
\end{aligned}
\end{equation*}
\[\text{Factor communis}=\frac{\TransBracket{x^6}^2}{\TransBracket{x^3}\TransBracket{x^{12}}}\mathpunct{\raisebox{.5ex}{.}}\]
\par\indent Auch scheint zu seyn
\begin{equation*}\tag*{[9]}
\left\{\begin{aligned}
&1+2x^9+2x^{36}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}-x^{\frac{25}8}+x^{\frac{49}8}-x^{\frac{121}8}-x^{\frac{169}8}{.}{.}{.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[10]}
\left\{\begin{aligned}
&x+x^4+x^{16}+x^{25}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac98}-x^{\frac{81}8}-x^{\frac{225}8}+x^{\frac{441}8}+x^{\frac{729}8}-{.}{.}{.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}\\
&=x\frac{\TransBracket{x^6}^2\TransBracket{x^9}\TransBracket{x^{36}}}{\TransBracket{x^3}\TransBracket{x^{12}}\TransBracket{x^{18}}},
\end{aligned}\right.
\end{equation*}
\noindent folglich
\[1-x-x^3+x^6+\text{etc.}=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}},\]
\noindent wie gehörig.
\begin{center}\textit{Ist alles bewiesen.}\end{center}
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) In der Handschrift steht $-x^{\frac{169}8}-{.}{.}{.}$]\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{297}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\NumberedItem{10}
\par\indent Durch Induction gefunden:
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})-(1+2x^5+2x^{20}+{.}{.}{.})\\
&=2x\ 1+x^3)(1+x^{12})\ 1+x^{23}){.}{.}{.}(1+x^7)(1+x^{17}){.}{.}{.}\\
&\qquad(1-x^4)(1+x^8)(1+x^{12}){.}{.}{.}\\
&\qquad.(1-x^{10})(1-x^{20}){.}{.}{.}\ \text{**)}
\end{aligned}\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent **) $(1-x^4)(1+x^8)(1+x^{12}){.}{.}{.}$ ist
\[\begin{aligned}
&(1-x^4)(1-x^{36})(1-x^{44})(1-x^{76}){.}{.}{.}\\
&\qquad(1+x^8)(1+x^{12})(1+x^{28})(1+x^{32}){.}{.}{.}.
\end{aligned}\]
\par}
\par\bigskip\noindent{\small X1.}\hfill38\par
\clearpage
\ArithmeticHead{298}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{305}
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(1+2x^5+2x^{20}+{.}{.}{.})\\
&=2(1+x)(1+x^9)(1+x^{11})(1+x^{19})(1+x^{21}){.}{.}{.}\\
&\qquad.(1+x^4)(1-x^{12})(1+x^{16})(1+x^{24})(1-x^{10})(1-x^{20}){.}{.}{.}\ \text{*)}
\end{aligned}\]
\[\begin{aligned}
&(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}+x^{\frac{49}4}+{.}{.}{.})+(x^{\frac54}+x^{\frac{45}4}+{.}{.}{.})\\
&=x^{\frac14}(1+x)(1-x^3)(1-x^7)(1+x^9)(1+x^{11}){.}{.}{.}\\
&\qquad.(1+xx)(1+x^4)(1+x^6)(1+x^8)(1-x^{10})(1+x^{12}){.}{.}{.}
\end{aligned}\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) besser: $\begin{array}[t]{@{}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}l@{}}
1+x&1+x^3&1+x^4&1+x^6&1+x^7&1+x^9&1-x^{10}&1+x^{11}&1+x^{13}&1+x^{14}&\text{etc.}\\
&1-x^3&&&1-x^7&&&&1-x^{13}&&
\end{array}$\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{298}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{11}
\noindent[S. 46]\par
\par\indent Zum Beweise der letztern Gleichung scheint folgendes brauchbar:
\[\begin{aligned}
&(1+xy)(1-x^3y)\left(1-\frac{x^7}{y}\right)\left(1+\frac{x^9}{y}\right)\\
&\qquad(1+x^{11}y)(1-x^{13}y)\left(1-\frac{x^{17}}{y}\right)\left(1-\frac{x^{19}}{y}\right){.}{.}{.}
\end{aligned}\]
\noindent wird entwickelt in
\[\begin{aligned}
&P\left\{\begin{aligned}
&1-x^4yy+x^{28}y^4-x^{72}y^6+{.}{.}{.}\\
&\phantom{1}{-}\frac{x^{16}}{yy}+\frac{x^{52}}{y^4}-\frac{x^{108}}{y^6}+{.}{.}{.}
\end{aligned}\right\}\\[1ex]
&{}+Q\left\{y-\frac{x^6}{y}\quad\begin{aligned}
&-x^{14}y^3+x^{48}y^5-{.}{.}{.}\\
&+\frac{x^{32}}{y^3}-\frac{x^{78}}{y^5}+{.}{.}{.}
\end{aligned}\right\}
\end{aligned}\]
\noindent wo $P$ und $Q$ blosse Functionen von $x$.

\par\indent Setzt man $y=x^3$, so verschwindet der in $Q$ multiplicirte Theil, und man hat
\[\begin{aligned}
&(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.}\\
&\qquad=P(1-2x^{10}+2x^{40}-2x^{90}\ \text{etc.}).
\end{aligned}\]
\noindent Also
\[
P=\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.}
\]
\noindent Setzt man hingegen
\[
y=-\frac1x,
\]
\noindent so verschwindet das erste Product, und man hat
\clearpage
\ArithmeticHead{299}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\SourceLeaf{306}
\[\begin{aligned}
&P(1-xx-x^{18}+x^{24}+x^{56}-x^{66}{.}{.}{.})\\
&\qquad=\frac Qx(1-x^8-x^{12}+x^{36}+x^{44}-{.}{.}{.}).
\end{aligned}\]
\noindent Nun ist hier
\[\begin{aligned}
&\text{der Factor von }P\ { .}\,{.}\,{.}\,{.}\,{.}\ \TransBracket{x^{20}}\\
&\qquad(1-x^2)(1-x^{18})(1-x^{22})(1-x^{38}){.}{.}{.}\\[.6ex]
&\text{der Factor von }\frac Qx\ { .}\,{.}\,{.}\,{.}\,{.}\ \TransBracket{x^{20}}\\
&\qquad(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.},
\end{aligned}\]
\noindent folglich
\[
Q=\frac{x\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}(1-x^2)(1-x^{18})(1-x^{22})(1-x^{38}){.}{.}{.}
\]
\noindent Setzt man also
\[\begin{aligned}
(1+x)(1-x^3)(1-x^7)(1+x^9){.}{.}{.}&=t,\\
(1-x)(1+x^3)(1+x^7)(1-x^9){.}{.}{.}&=u,
\end{aligned}\]
\noindent so hat man
\[\begin{aligned}
t&=P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&\qquad+Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.})
\end{aligned}\]
\noindent und
\[\begin{aligned}
u&=P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&\qquad-Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.}),
\end{aligned}\]
\noindent also
\[\begin{aligned}
t+u&=2P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&=2P\TransBracket{x^{20}}(1-x^4)(1-x^{16})(1-x^{24})(1-x^{36}){.}{.}{.}\\
&=\frac{2\TransBracket{x^{20}}\TransBracket{x^4}}{\TransBracket{x^{10}}^2}\\
&=\frac2{x^{\frac14}}\frac{\TransBracket{x^{20}}\TransBracket{xx}}{\TransBracket{x^{10}}^2\TransBracket{x^4}}\times\{x^{\frac14}+x^{\frac94}+\text{etc.}\},
\end{aligned}\]
\[\begin{aligned}
t-u&=2Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.})\\
&=2Q\TransBracket{x^{20}}(1-x^6)(1-x^{14})(1-x^{26})(1-x^{34}){.}{.}{.}\\
&=\frac{2x\TransBracket{x^{20}}^3}{\TransBracket{x^{10}}^3}\frac{\TransBracket{xx}}{\TransBracket{x^4}}\\
&=\frac2{x^{\frac14}}\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}\frac{\TransBracket{xx}}{\TransBracket{x^4}}\times\{x^{\frac54}+x^{\frac{45}4}+{.}{.}{.}\}.
\end{aligned}\]
\noindent Woraus dann das gedachte Theorem [siehe die letzte Gleichung des art. 10.] von selbst folgt.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{300}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{307}
\NumberedItem{12}
\noindent[S. 47]\par
\par\indent Zum Beweise der ersten Sätze hingegen wird man sich auf folgende Art verhalten.
\[\begin{aligned}
&(1-xy)(1+xxy)\left(1+\frac{x^8}{y}\right)\left(1-\frac{x^9}{y}\right)\\
&\qquad(1-x^{11}y)(1+x^{12}y)\ \text{etc.}
\end{aligned}\]
\noindent wird entwickelt in
\[\begin{aligned}
&P\left\{\begin{aligned}
&1-x^3yy+x^{26}y^4-x^{69}y^6+{.}{.}{.}\\
&\phantom{1}{-}\frac{x^{17}}{yy}+\frac{x^{54}}{y^4}-\frac{x^{111}}{y^6}+{.}{.}{.}
\end{aligned}\right\}\\[1ex]
&{}+Q\left\{\begin{aligned}
&\phantom{{}-{}}y-x^{13}y^3+x^{46}y^5-{.}{.}{.}\\
&-\frac{x^7}{y}+\frac{x^{34}}{y^3}-\frac{x^{81}}{y^5}+{.}{.}{.}
\end{aligned}\right\}
\end{aligned}\]
\noindent wo $P$ und $Q$ bloss Functionen von $x$ sind. Um diese zu bestimmen, setzen wir erst $y=x^{\frac72}$, wodurch
\[\begin{aligned}
&(1-x^9)(1-x^{11})(1-x^{29})(1-x^{31}){.}{.}{.}\\
&\qquad=P(1-2x^{10}+2x^{40}-{.}{.}{.})
=P\frac{\TransBracket{x^{10}}^2}{\TransBracket{x^{20}}}.
\end{aligned}\]
\noindent Zweitens setzen wir
\[
y=\frac1x,
\]
\noindent so wird
\[\begin{aligned}
&P\{1-x-x^{19}+x^{22}+x^{58}{.}{.}{.}\}\\
&\qquad+\frac Qx\{1-x^9-x^{11}+x^{38}+x^{42}-x^{87}{.}{.}{.}\}=0,\ \text{[*)]}
\end{aligned}\]
\noindent also
\[\begin{aligned}
Q&=-xP\frac{(1-x)(1-x^{19})(1-x^{21}){.}{.}{.}}{(1-x^9)(1-x^{11})(1-x^{29}){.}{.}{.}}\\
&=-x\left[\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}\right](1-x)(1-x^{19})(1-x^{21}){.}{.}{.}
\end{aligned}\]
\noindent Setzen wir also
\[\begin{aligned}
(1-x)(1+xx)(1+x^8)(1-x^9){.}{.}{.}&=t\\
(1-x^3)(1+x^4)(1+x^6)(1-x^7){.}{.}{.}&=u,
\end{aligned}\]
\noindent so hat man (aus $y=1$ und $y=xx$)
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) In der Handschrift steht $x^{67}$ statt $x^{87}$.]\par}
\clearpage
\ArithmeticHead{301}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\SourceLeaf{308}
\[\begin{aligned}
t&=P(1-x^3-x^{17}+x^{26}+x^{54}-{.}{.}{.})\\
&\qquad+Q(1-x^7-x^{13}+{.}{.}{.})\\[.8ex]
u&=P(1-x^7-x^{13}+x^{34}+x^{46}-{.}{.}{.})\\
&\qquad+Qxx(1-x^3-x^{17}+x^{26}+x^{54}{.}{.}{.}).
\end{aligned}\]
\ClosingRule
\par\indent Man findet aber auch durch ein ganz ähnliches Verfahren
\[\begin{aligned}
&(1-x^3y)(1+x^4y)\left(1+\frac{x^6}{y}\right)\left(1-\frac{x^7}{y}\right){.}{.}{.}\\
&=P\left(1-x^7yy-\frac{x^{13}}{yy}\quad\begin{aligned}
&+x^{34}y^4{.}{.}{.}\\
&+\frac{x^{46}}{y^4}{.}{.}{.}
\end{aligned}\right)\\[1ex]
&\qquad+Qxx\left(\begin{aligned}
&\phantom{{}-{}}y-x^{17}y^3+{.}{.}{.}\\
&-\frac{x^3}{y}+\frac{x^{26}}{y^3}-{.}{.}{.}
\end{aligned}\right).
\end{aligned}\]
\ClosingRule
\par\indent Hieraus folgt
\[\begin{aligned}
tx+u&=(P+Qx)\{1+x-x^4-x^7-x^{13}-x^{18}+x^{27}+x^{34}{.}{.}{.}\}\\
-tx+u&=(P-Qx)\{1-x+x^4-x^7-x^{13}+x^{18}-x^{27}+x^{34}{.}{.}{.}\}
\end{aligned}\]
\noindent oder
\[\begin{aligned}
tx+u&=(P+Qx)\TransBracket{-x^5}(1+x)(1-x^4)(1-x^6)(1+x^9){.}{.}{.}\\
u-tx&=(P-Qx)\TransBracket{-x^5}(1-x)(1+x^4)(1+x^6)(1-x^9){.}{.}{.}
\end{aligned}\]
\noindent Nun ist ferner
\[\begin{aligned}
&(P+Qx)(1-x-x^{19}+x^{22}+{.}{.}{.})\\
&\qquad=-\frac Qx(1-xx+x^3-x^9-x^{11}+x^{21}+x^{24}{.}{.}{.})\\
&\qquad=-\frac Qx\TransBracket{-x^5}(1-xx)(1+x^3)(1+x^7)(1-x^8){.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
&(P-Qx)(1-x-x^{19}+x^{22}+{.}{.}{.})\\
&\qquad=-\frac Qx(1+xx-x^3-x^9-x^{11}-x^{21}+x^{24}\quad{.}{.})\\
&\qquad=-\frac Qx\TransBracket{-x^5}(1+xx)(1-x^3)(1-x^7)(1+x^8){.}{.}{.},
\end{aligned}\]
\noindent also
\[\begin{aligned}
P+Qx&=\frac{\TransBracket{-x^5}}{\TransBracket{x^{10}}^2}(1-xx)(1+x^3)(1+x^7)(1-x^8){.}{.}{.}\\
P-Qx&=\frac{\TransBracket{-x^5}}{\TransBracket{x^{10}}^2}(1+xx)(1-x^3)(1-x^7)(1+x^8){.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
tx+u&=(1+x^5)^2(1+x^{15})^2{.}{.}{.}\\
&\qquad.(1+x)(1-xx)(1+x^3)(1-x^4)\\
&\qquad\phantom{.}(1-x^6)(1+x^7)(1-x^8)(1+x^9){.}{.}{.}
\end{aligned}\]
\clearpage
\ArithmeticHead{302}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{309}
\[\begin{aligned}
u-tx&=(1+x^5)^2(1+x^{15})^2{.}{.}{.}\\
&\qquad.(1-x)(1+xx)(1-x^3)(1+x^4)\\
&\qquad\phantom{.}(1+x^6)(1-x^7)(1+x^8)(1-x^9){.}{.}{.}
\end{aligned}\]
\noindent[S. 48]\par
\par\indent Hieraus folgt
\[\begin{aligned}
tx+u&=\frac{\TransBracket{xx}^3}{\TransBracket{x}\TransBracket{x^4}}\cdot\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}\\
&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}(1+2x+2x^4+2x^9{.}{.}{.})\\[1ex]
u-tx&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\cdot\frac{\TransBracket{x^{10}}^6}{\TransBracket{x^5}^3\TransBracket{x^{20}}^3}\\
&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}(1+2x^5+2x^{20}+2x^{45}{.}{.}{.}).
\end{aligned}\]
\noindent Woraus das Theorem [die beiden ersten Gleichungen von art. 10., S. 297, 298] von selbst folgt.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\ArithmeticHead{302}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{13}
\par\indent Zu den Hauptsätzen in dieser Theorie gehört folgendes Theorem.
\par\indent Bezeichnet man
\[\begin{aligned}
&\Bigl(e^{-\frac{P\alpha}{24}}-e^{-\frac{25P\alpha}{24}}-e^{-\frac{49P\alpha}{24}}\\
&\qquad+e^{-\frac{121P\alpha}{24}}+e^{-\frac{169P\alpha}{24}}-{.}{.}{.}\Bigr)\IndexSurd{4}\alpha\ \text{durch }\varphi\alpha,
\end{aligned}\]
\noindent so ist
\[
\varphi\alpha=\varphi\frac1\alpha\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Diese Function ist ein Maximum für $\alpha=1$, wo ihr Werth
\[
=0{,}7682255,\quad\log\,{.}{.}{.}\ 9{,}8854887;
\]
\noindent das Quadrat [ist $=$] $0{,}5901704$, $\surd\frac12$ dadurch dividirt
\[
=1{,}19814=\frac\pi\varpi\ \text{[*)]}.
\]
\Needspace{8\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*)] Das obige Maximum [ist] also
\[
=\frac1{\IndexSurd{4}2\surd1{,}19814{.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Hier das numerische:
\begin{center}
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l r|r|r|}
$\log P\ { .}\,{.}\,{.}\,{.}\,{.}$&$0{,}798179868358$&$1$&$9{,}8863019705$\\
$\log M\ { .}\,{.}\,{.}\,{.}\,{.}$&$9{,}6377843114$&$25$&$7{,}1575492622$\\
$\mathrm{C}.\log24\ { .}\,{.}\,{.}$&$8{,}619788758288$&$49$&$4{,}4287965540$\\\cline{2-2}
&$9{,}055752938046$&$121$&$6{,}2425384293$\\
\multicolumn{1}{r}{Zahl}&$0{,}11369802951$&\multicolumn{2}{c}{}\\
\end{tabular}
\par\medskip
\begin{tabular}{@{}r|r|r r@{}}
\multicolumn{1}{r}{}&\multicolumn{1}{c}{doppelt}&\multicolumn{2}{c}{halb}\\
$0{,}7696654$&$0{,}5923848$&&$0{,}8773058$\\
$14373\;1$&$21$&$-$&$379118$\\
$26\;8$&&$-$&$16383$\\\cline{1-1}
$0{,}7682254$&&$+$&$1$\\\cline{3-4}
\multicolumn{1}{r}{}&\multicolumn{1}{r}{$9{,}7726024$}&&$0{,}8377558$\\
\multicolumn{1}{r}{$9{,}8854887$}&\multicolumn{1}{r}{$0{,}0752575$}&&$0{,}0752575$\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{$9{,}8478599$}&&$9{,}9231174$\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{}&&$9{,}8478599$\\
\end{tabular}
\end{center}
\par}
\clearpage
\ArithmeticHead{303}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\SourceLeaf{310}
\noindent Ferner ist
\[
(\varphi2\lambda)^{24}=4(\varphi\lambda)^8(\varphi4\lambda)^8\{(\varphi\lambda)^8+(\varphi4\lambda)^8\}
\]
\[
\varphi\alpha=e^{-\frac\alpha{24}P}\IndexSurd{4}\alpha(1-e^{-\alpha P})(1-e^{-2\alpha P})(1-e^{-3\alpha P}){.}{.}{.}
\]
\noindent oder
\[
\TransBracket{x}=\frac{\displaystyle\varphi\frac{-\log x}{P}\cdot\IndexSurd{24}\frac1x}{\displaystyle\IndexSurd{4}\frac{-\log x}{P}}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\par\indent Es sei
\[\begin{aligned}
&(1+xy)(1+x^3y)(1+x^5y){.}{.}{.}\\
&\qquad\left(1+\frac xy\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^5}y\right){.}{.}{.}=F(x,y),
\end{aligned}\]
\noindent so ist
\[\begin{aligned}
&F\left(e^{-\frac12\alpha P},e^{P\omega\surd\alpha}\right)e^{-\frac{P}{24\alpha}}\\
&\qquad=F\left(e^{-\frac12\frac P\alpha},e^{iP\omega\surd\frac1\alpha}\right)e^{-\frac{P\alpha}{24}}.\,e^{\frac12P\omega\omega}\ \text{[*)]}.
\end{aligned}\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*)] So ist, $\log x\log x'=\pi\pi$ gesetzt,
\[
x^{\frac1{12}+\omega\omega}F(x,x^{2\omega})=F(x',e^{-iP\omega})x'^{\frac1{12}}.
\]
\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{303}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\NumberedItem{14}
\noindent [S. 49]
\par\indent Ist $\varepsilon$ eine Wurzel der Gleichung $x^5-1=0$, also
\[
\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4=\surd5,
\]
\noindent so wird, weil
\[
\frac2{1+\surd5}=\varepsilon+\varepsilon^4,\qquad
\frac{2\surd5}{1+\surd5}=2-\varepsilon-\varepsilon^4,
\]
\[\begin{aligned}
&(1+2x+2x^4+{.}{.}{.})+\surd5(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=2(1+\surd5)\frac{\TransBracket{xx}^2\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}}.\ \{u-tx(1-\varepsilon-\varepsilon^4)\}.
\end{aligned}\]
\par\indent Das Product
\[\begin{aligned}
&(1+\varepsilon y)(1-x\varepsilon\varepsilon y)\left(1-\frac{x\varepsilon^3}y\right)\\
&\quad(1+xx\varepsilon y)\left(1+\frac{xx\varepsilon^4}y\right)(1-x^3\varepsilon\varepsilon y)\left(1-\frac{x^3\varepsilon^3}y\right)\\
&\quad.(1+x^4\varepsilon y)\left(1+\frac{x^4\varepsilon^4}{y^6}\right)\ \text{etc.}
\end{aligned}\]
\clearpage
\ArithmeticHead{304}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{311}
\noindent hat die Form
\[\begin{aligned}
&M\Bigl(1-x\varepsilon^3yy-\frac{x^3\varepsilon\varepsilon}{yy}+x^6\varepsilon^6y^4\\
&\qquad+\frac{x^{10}\varepsilon^4}{y^4}-x^{15}\varepsilon^9y^6-\frac{x^{21}\varepsilon^6}{y^6}+\text{etc.}\Bigr)\\
&+N\Bigl(y-\frac{x\varepsilon\varepsilon}y-x^3\varepsilon^3y^3+\frac{x^6\varepsilon^4}{y^3}+x^{10}\varepsilon^6y^5-\frac{x^{15}\varepsilon^6}{y^5}{.}{.}{.}\Bigr).
\end{aligned}\]
\noindent Man setze
\[y=\varepsilon\surd x,\]
\noindent so wird der Factor von $N$ gleich $0$, also
\[\begin{aligned}
&(1-\varepsilon^4x)(1-\varepsilon x^3)(1-\varepsilon^4x^5)(1-\varepsilon x^7){.}{.}{.}\\
&\quad=M(1-2xx+2x^8-2x^{18}{.}{.}{.})=M\frac{\TransBracket{xx}^2}{\TransBracket{x^4}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\noindent Man setze ferner
\[y=-\varepsilon^4,\]
\noindent so wird
\[\begin{aligned}
0={}&M(1-\varepsilon x-\varepsilon^4x^3+\varepsilon\varepsilon x^6+\varepsilon^3x^{10}-\text{etc.})\\
&-N\varepsilon^4(1-\varepsilon^4x-\varepsilon x^3+\varepsilon^3x^6+\varepsilon^2x^{10}-\text{etc.}).
\end{aligned}\]
\noindent Daraus
\[\begin{aligned}
&(1-\varepsilon x)(1-\varepsilon^4x^3)(1-\varepsilon x^5)(1-\varepsilon^4x^7){.}{.}{.}\\
&\quad=N\varepsilon^4\frac{\TransBracket{xx}^2}{\TransBracket{x^4}},
\end{aligned}\]
\noindent also
\[\begin{aligned}
M&=\frac1{\TransBracket{xx}^2}(1-\varepsilon^4x-\varepsilon x^3+\varepsilon^3x^6{.}{.}{.}),\\[4pt]
N&=\frac\varepsilon{\TransBracket{xx}^2}(1-\varepsilon x-\varepsilon^4x^3+\varepsilon\varepsilon x^6{.}{.}{.}),\\[4pt]
M+N\varepsilon&=\frac1{\TransBracket{xx}^2}\{1+\varepsilon\varepsilon-(\varepsilon^4+\varepsilon^3)x{.}{.}{.}\}.
\end{aligned}\]
\noindent Setzt man also
\[\begin{aligned}
&(1-x\varepsilon\varepsilon)(1-x\varepsilon^3)(1+xx\varepsilon)\\
&\qquad(1+xx\varepsilon^4)(1-x^3\varepsilon\varepsilon)(1-x^3\varepsilon^3){.}{.}{.}=m,\\
&(1-x\varepsilon)(1-x\varepsilon^4)(1+xx\varepsilon\varepsilon)\\
&\qquad(1+xx\varepsilon^3)(1-x^3\varepsilon)(1-x^3\varepsilon^4){.}{.}{.}=n,
\end{aligned}\]
\noindent so ist aus
\[y=1,\quad y=\varepsilon\varepsilon\]
\[\begin{aligned}
(1+\varepsilon)m={}&M(1-x\varepsilon^3-x^3\varepsilon\varepsilon+x^6\varepsilon^6+x^{10}\varepsilon^4-{.}{.}{.})\\
&+N(1-x\varepsilon\varepsilon-x^3\varepsilon^3+x^6\varepsilon^4+x^{10}\varepsilon^6-{.}{.}{.}),\\[5pt]
(1+\varepsilon^3)n={}&M(1-x\varepsilon\varepsilon-x^3\varepsilon^3+x^6\varepsilon^4+x^{10}\varepsilon^6-{.}{.}{.})\\
&+N\varepsilon\varepsilon(1-x\varepsilon^3-x^3\varepsilon\varepsilon+x^6\varepsilon^6+x^{10}\varepsilon^4-{.}{.}{.}),
\end{aligned}\]
\clearpage
\ArithmeticHead{305}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\SourceLeaf{312}
\[\begin{aligned}
&(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(M+N\varepsilon)\{1+\varepsilon-x(\varepsilon\varepsilon+\varepsilon^4)-2x^3\varepsilon^3\\
&\hspace{9em}+x^6(\varepsilon^4+\varepsilon\varepsilon)+x^{10}(\varepsilon^6+1){.}{.}{.}\}\\[5pt]
&-(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(M-N\varepsilon)\{1-\varepsilon-x(\varepsilon\varepsilon-\varepsilon^4)+{.}{.}{.}\}.
\end{aligned}\]
\par\indent Die in $M+N\varepsilon$ multiplicirte Reihe ist
\[\begin{aligned}
&=1+ix^{\frac12}\left\{ix^{\frac12}\varepsilon^4+\frac1{ix^{\frac12}\varepsilon^4}\right\}+x^2\left\{-x\varepsilon^3+\frac1{-x\varepsilon^3}\right\}+{.}{.}{.}\\
&=\TransBracket{-x}(1+\varepsilon)(1-\varepsilon x)(1-\varepsilon^4x)(1+\varepsilon xx)\\
&\qquad(1+\varepsilon^4xx)(1-\varepsilon x^3)(1-\varepsilon^4x^3){.}{.}{.}
\end{aligned}\]
\par\indent Ferner hat man
\[\begin{aligned}
&(1-\varepsilon x-\varepsilon^4x^3{.}{.}{.})(M+N\varepsilon)\\
&\quad=N\left(\begin{aligned}&\phantom{+}\varepsilon^4-\varepsilon^3x-x^3+\varepsilon^2x^6{.}{.}{.}\\&+\varepsilon-\varepsilon\varepsilon x-x^3+\varepsilon^3x^6{.}{.}{.}\end{aligned}\right)\\
&\quad=\varepsilon N\left(1+ix^{\frac12}\left(i\varepsilon\varepsilon x^{\frac12}+\frac1{i\varepsilon\varepsilon x^{\frac12}}\right)+{.}{.}{.}\right)\\
&\quad=\varepsilon N\TransBracket{-x}(1+x^3)(1-\varepsilon^3x)(1-\varepsilon^2x)(1+\varepsilon^3xx){.}{.}{.}\ \text{[*)]},
\end{aligned}\]
\noindent also
\[\begin{aligned}
&(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(1+\varepsilon+\varepsilon\varepsilon+\varepsilon^3)\frac{\TransBracket{xx}^4}{\TransBracket{x}^2\TransBracket{x^4}^2}.\ \frac{1-x^5}{1-x}.\ \frac{1+x^{10}}{1+xx}.\ \frac{1-x^{15}}{1-x^3}\ \frac{1+x^{20}}{1+x^4}{.}{.}{.}
\end{aligned}\]
\noindent oder
\[\begin{aligned}
&(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n=(\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4)\\
&\qquad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\]
\noindent [S. 50]
\par\indent Ebenso ist die Reihe, in welche $M-N\varepsilon$ multiplicirt ist, die folgende
\[\begin{aligned}
&\TransBracket{-x}(1-\varepsilon)(1+\varepsilon x)(1+\varepsilon^4x)\\
&\qquad(1-\varepsilon xx)(1-\varepsilon^4xx){.}{.}{.};
\end{aligned}\]
\noindent ferner hat man
\[\begin{aligned}
&(1-\varepsilon x-\varepsilon^4x^3{.}{.}{.})(M-N\varepsilon)\\
&\quad=(\varepsilon^4-\varepsilon)N\TransBracket{-x}(1+\varepsilon^3x)(1+\varepsilon^2x)\\
&\qquad(1-\varepsilon^3xx)(1-\varepsilon^2xx){.}{.}{.},
\end{aligned}\]
\noindent also
\[\begin{aligned}
&-(\varepsilon^2+\varepsilon^3)m+\varepsilon+\varepsilon^4)n\\
&\quad=\frac{\TransBracket{xx}^4}{\TransBracket{x}^2\TransBracket{x^4}^2}(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)\frac{1+x^5}{1+x}.\ \frac{1-x^{10}}{1-x^2}.\ \frac{1+x^{15}}{1+x^3}{.}{.}{.}\ \text{[**)]}
\end{aligned}\]
\Needspace{6\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) In der Handschrift steht vor dem Ausdruck auf der rechten Seite der Gleichung das Vorzeichen $-$.]
\par\indent [**) In der Handschrift steht rechter Hand $\varepsilon-\varepsilon\varepsilon-\varepsilon\varepsilon+\varepsilon^4$.]
\par}
\par\medskip\noindent {\small X1.}\hfill39
\clearpage
\ArithmeticHead{306}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{313}
\par\indent Wir haben folglich
\[\begin{aligned}
&(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n\\
&\quad=(\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4)\frac{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}(1+2x+2x^4+2x^9+{.}{.}{.}),\\[5pt]
&-(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n\\
&\quad=(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)\frac{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}(1+2x^5+2x^{20}+2x^{45}+{.}{.}{.}),
\end{aligned}\]
\noindent also
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=-2(\varepsilon\varepsilon+\varepsilon^3)m\frac{\TransBracket{x^4}\TransBracket{x}\TransBracket{x^{10}}^2}{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}},\\[5pt]
&(1+2x+2x^4+2x^9+{.}{.}{.})-(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=-2(\varepsilon+\varepsilon^4)n\frac{\TransBracket{x^4}\TransBracket{x}\TransBracket{x^{10}}^2}{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\noindent Also Product
\[\begin{aligned}
&(1+2x+{.}{.}{.})^2-5(1+2x^5+{.}{.}{.})^2\\
&\quad=-4\frac{1-x^5}{1-x}.\ \frac{1+x^{10}}{1+xx}.\ \frac{1-x^{15}}{1-x^3}{.}{.}{.}\ \frac{\TransBracket{x}^2\TransBracket{x^{10}}^4}{\TransBracket{x^5}^2\TransBracket{x^{20}}^2}\ \left[\frac{\TransBracket{x^4}^2}{\TransBracket{xx}^2}\right]\\
&\quad=-4\frac{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}{\TransBracket{x^5}\TransBracket{x^{20}}}\ \text{[*)]}.
\end{aligned}\]
\Needspace{12\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*)] Bedeutet salvo calc[uli] err[ore]
\[\begin{aligned}
5PP-pp&=4\sqrt[6]{ppq^5\left(\frac r2\right)^5\frac{PP}{Q\frac R2}}\\[6pt]
5QQ-qq&=\left[4\sqrt[6]{qqp^5\left(\frac r2\right)^5\frac{QQ}{P\frac R2}}\right]\\[6pt]
\frac{5PP-pp}{5QQ-qq}&=\sqrt{\frac qp\frac PQ}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{306}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{15}
\par\indent Die Siebentheilung führt auf folgende Gleichung
\[\begin{aligned}
b&=\left(\frac{1-2x+2x^4-{.}{.}{.}}{1+2x+2x^4+{.}{.}{.}}\right)^2\\[6pt]
A&=\left(\frac{1+2x^7+2x^{28}+{.}{.}{.}}{1+2x+2x^4+{.}{.}{.}}\right)^2\\[6pt]
B&=\left(\frac{1-2x^7+2x^{28}-{.}\quad}{1+2x+2x^4+{.}\,{.}\;}\right)^2
\end{aligned}\]
\clearpage
\ArithmeticHead{307}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\SourceLeaf{314}
\[\begin{aligned}
&A^8-\frac47A^6+\frac{16-32bb}{49}A^5-\frac{30}{343}A^4+\frac{32-64bb}{2401}A^3\\
&\quad-\frac{20+768bb-768b^4}{16807}A^2+\frac{48-2144bb+6144b^4-4096b^6}{823\,543}A\\
&\quad-\frac1{823543}=0
\end{aligned}\]
\[\begin{aligned}
&B^8-\frac47bbB^6+\frac{16b^3-32b}{49}B^5-\frac{30b^4}{343}B^4+\frac{32b^5-64b^3}{2401}B^3\\
&\quad-\frac{20b^6+768b^4-768b^2}{16807}B^2+\frac{48b^4-2144b^5+6144b^3-4096b}{823\,543}[B]\\
&\quad-\frac1{823543}=0.
\end{aligned}\]
\noindent Wenn man in der ersten Gleichung statt $bb$, $1-bb$ und statt $A$, $-A$ setzt,
so wird sie nicht geändert.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\ArithmeticHead{307}{R}{{\scriptsize ZUR THEORIE DER TRANSSCENDENTEN FUNCTIONEN. I.}}
\NumberedItem{16}
\noindent [S. 51]
\par\indent Für die Dreitheilung hat man
\[
\begin{array}{ccc}
a&b&\dfrac ba=t\\[7pt]
A&B&\dfrac BA=T
\end{array}
\]
\begin{equation}
T^4+(12t-16t^3)T^3+6ttT^3-(16t-12t^3)T+t^4=0\tag*{1)}
\end{equation}
\noindent oder
\[(T-t)^4=16(t-t^3)(T-T^3)\]
\[
\frac Aa=\frac{3t-t^3+T(1-3tt)}{3\{T(1-tt)+t(1-TT)\}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Setzt man
\[T=\operatorname{tang}H^2,\quad t=\operatorname{tang}h^2,\]
\noindent so ist
\[\begin{aligned}
\cos(h+H)&=\IndexSurd4\cos2h.\,\cos2H\\
\sin(h+H)&=\IndexSurd4\sin2h.\,\sin2H.
\end{aligned}\]
\noindent Setzt man
\[T=\operatorname{tang}N,\quad t=\operatorname{tang}n,\]
\noindent so ist
\[\begin{aligned}
3\sin(2N-2n)^2&=4\sin(N+3n).\,\sin(3N+n)\\
\sin(N-n)^4&=\sin4n.\,\sin4N
\end{aligned}\]
\[
\frac{A\cos n}{a\cos N}=\frac{B\sin n}{b\sin N}=\frac{2\sin(N+3n)}{3\sin(2N-2n)}=\frac{\sin(2N-2n)}{2\sin(3N+n)}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\par\medskip\noindent\hfill39\textsuperscript{*}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\clearpage\SourceLeaf{315}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[LÖSUNG DES UMKEHRPROBLEMS FÜR DAS ELLIPTISCHE\\ INTEGRAL ERSTER GATTUNG.]}
\HistoricCitation{[Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet,\\ November 1801, S. 111—112]}
\par\indent Setzt man
\[\begin{gathered}
1+2x\cos\varphi+2x^4\cos2\varphi+2x^9\cos3\varphi+2x^{16}\cos4\varphi+\text{etc.}=P,\\[5pt]
\frac{dP}{d\varphi}=P',\qquad\frac{dP'}{d\varphi}=P'',
\end{gathered}\]
\noindent so wird
\[\begin{aligned}
&P'P'-PP''\\
&=(4xx+16x^8+36x^{18}+64x^{32}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^4\cos4\varphi+\text{etc.})\\
&\quad+(2x^{\frac12}+18x^{\frac92}+50x^{\frac{25}2}+98x^{\frac{49}2}+\quad{.}{.})\\
&\qquad(x^{\frac12}\cos\varphi+x^{\frac92}\cos3\varphi+x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\noindent Ferner
\[\begin{aligned}
PP&=(1+2xx+2x^8+2x^{18}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.})\\
&\quad+(4x^{\frac12}+4x^{\frac92}+4x^{\frac{25}2}+4x^{\frac{49}2}+\text{etc.})\\
&\qquad(x^{\frac12}\cos\varphi+x^{\frac92}\cos3\varphi+x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\noindent Noch
\[
2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+2x^{\frac{25}2}\cos5\varphi+2x^{\frac{49}2}\cos7\varphi+\text{etc.}=B
\]
\noindent gesetzt,
\[\begin{aligned}
BB={}&(2x+2x^9+2x^{25}+2x^{49}+\text{etc.})\\
&\qquad(1+2x^4\cos4\varphi+2x^{16}\cos8\varphi+2x^{36}\cos12\varphi+\text{etc.})\\
&+(1+2x^4+2x^{16}+2x^{36}+\text{etc.})\\
&\qquad(2x\cos2\varphi+2x^9\cos6\varphi+2x^{25}\cos10\varphi+\text{etc.})
\end{aligned}\]
\clearpage\SourceLeaf{316}\ArithmeticHead{309}{R}{LÖSUNG DES UMKEHRPROBLEMS.}
\noindent oder besser
\[\begin{aligned}
R={}&2x^{\frac14}\sin\tfrac12\varphi-2x^{\frac92}\sin\tfrac32\varphi\\
&+2x^{\frac{25}4}\sin\tfrac52\varphi-2x^{\frac{49}4}\sin\tfrac72\varphi+\text{etc.}
\end{aligned}\]
\noindent gesetzt, wird
\[\begin{aligned}
RR={}&(2x^{\frac12}+2x^{\frac92}+2x^{\frac{25}2}+2x^{\frac{49}2}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.})\\
&-(1+2xx+2x^8+2x^{18}+\text{etc.})\\
&\qquad(2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi\\
&\qquad\quad+2x^{\frac{25}2}\cos5\varphi+2x^{\frac{49}2}\cos7\varphi+\text{etc.})
\end{aligned}\]
\noindent und
\[\begin{aligned}
&R'R'-RR''\\
&=\tfrac12(2x^{\frac12}+18x^{\frac92}+50x^{\frac{25}2}+98x^{\frac{49}2}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+2x^{18}\cos6\varphi+\text{etc.})\\
&\quad-(4xx+16x^8+36x^{18}+64x^{32}+\text{etc.})\\
&\qquad(2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+2x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\par\indent Setzt man also
\[\begin{gathered}
1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.}=p,\qquad
1+2xx+2x^8+\text{etc.}=a,\\[5pt]
\frac{x\partial a}{\partial x}=a',\\[5pt]
2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+\text{etc.}=r,\qquad
2x^{\frac12}+2x^{\frac92}+\text{etc.}=b,\\[5pt]
\frac{x\partial b}{\partial x}=b',
\end{gathered}\]
\noindent so wird
\[\begin{aligned}
P'P'-PP''&=a'p+b'r,\qquad &PP&=ap+br,\\
R'R'-RR''&=b'p-a'r, &RR&=bp-ar,
\end{aligned}\]
\[\begin{aligned}
P^4+R^4&=(aa+bb)(pp+rr)\\
&=(aa+bb)^{\frac32}(1+2x\cos2\varphi+2x^4\cos4\varphi+2x^9\cos6\varphi+\text{etc.}),
\end{aligned}\]
\[
P'P'-PP''=\frac{aa'+bb'}{aa+bb}PP-\frac{ab'+ba'}{aa+bb}RR,
\]
\[
R'R'-RR''=\frac{ab'-ba'}{aa+bb}PP+\frac{aa'+bb'}{aa+bb}RR,
\]
\[\begin{aligned}
aa+bb&=(1+2x+2x^4+\text{etc.})^2,\\
aa'+bb'&=(1+2x+2x^4+\text{etc.})(2x+8x^4+\text{etc.}).
\end{aligned}\]
\clearpage\SourceLeaf{317}\ArithmeticHead{310}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Hier ist noch zu bemerken (wovon jedoch der Beweis tiefer liegt)
\[ab'-ba'=\tfrac12ab(a^4-b^4),\]
\noindent also
\[
\frac{P'P'-PP''}{PP}-\frac{R'R'-RR''}{RR}=-\frac12\left(\frac{PP}{RR}+\frac{RR}{PP}\right)ab(aa-bb).
\]
\noindent Noch findet man
\[\begin{aligned}
PR'-RP'={}&(x^{\frac18}+3x^{\frac98}-5x^{\frac{25}8}-7x^{\frac{49}8}+9x^{\frac{81}8}+{.}{.}{.})\\
&.\,(x^{\frac18}\cos\tfrac12\varphi-x^{\frac98}\cos\tfrac32\varphi\\
&\qquad-x^{\frac{25}8}\cos\tfrac52\varphi+x^{\frac{49}8}\cos\tfrac72\varphi+\text{etc.}).
\end{aligned}\]
\par\indent Das Quadrat des zweiten Factors im andern Theile der vorstehenden Gleichung wird
\[\begin{aligned}
&=\tfrac12(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}+x^{\frac{49}4}+\text{etc.})\\
&\qquad(1-2x\cos2\varphi+2x^4\cos4\varphi-2x^9\cos6\varphi+\text{etc.})\\
&\quad+\tfrac12(1-2x+2x^4-2x^9+\text{etc.})\\
&\qquad(x^{\frac14}\cos\varphi+x^{\frac94}\cos3\varphi\\
&\qquad\quad+x^{\frac{25}4}\cos5\varphi+x^{\frac{49}4}\cos7\varphi[+\text{etc.}]).
\end{aligned}\]
\noindent Der erste Factor wird
\[=(aa+bb)\IndexSurd4\frac{(aa-bb)ab}{2}\quad?\]
\noindent Zusammen wird reductis reducendis
\[\begin{aligned}
(PR'-RP')^2&=\tfrac14(aa+bb)(ap-br)(bp+ar)\\
&=\tfrac14((aa-bb)PP+2abRR)(2abPP-(aa-bb)RR).
\end{aligned}\]
\par\indent Setzt man also
\[\frac RP\surd\frac{aa-bb}{2ab}=\sin\theta,\]
\noindent so wird
\[
\partial\varphi=\frac{2\partial\theta}{\surd\{(aa-bb)^2\cos\theta^2+(aa+bb)^2\sin\theta^2\}},
\]
\[
\cos\theta=\frac{2x^{\frac14}\cos\tfrac12\varphi+2x^{\frac94}\cos\tfrac32\varphi+2x^{\frac{25}4}\cos\tfrac52\varphi+\text{etc.}}{P}\surd\frac{aa+bb}{2ab}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{318}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[IN DEN KLEINSTEN THEILEN ÄHNLICHE ABBILDUNG DER FLÄCHE\\ EINER ELLIPSE AUF DIE FLÄCHE EINES KREISES.]}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen\\ der Mathematik, Angefangen im May 1809.]}
\noindent {\small[S 172]}
\begin{center}\bfseries Anziehung in der Ebne, umgekehrt dem Abstande proport[ional].\end{center}
\par\indent Es sei eine in sich selbst zurückkehrende Linie $=L$ aufgegeben. Man wünscht allgemein, jede andere $L'$ zu bestimmen, so dass der Flächenring zwischen beiden gar keine Anziehung auf den innern Raum bewirke.
\par\indent\textsubscript{*} Die allgemeine Auflösung kommt darauf an, dass, die Coordinaten jedes Punctes in $L$ durch $x,y$ ferner $x+yi$ durch $t$ und eine unbestimmte Grösse durch $\varphi$ und $\cos\varphi+i\sin\varphi$ durch $\varepsilon$ bezeichnet, $t$ in der Gestalt einer Function von $\varepsilon$ dargestellt werde, $t=f\varepsilon$. Es ist dann allgemein, $t'$ die $x'+iy'$ in $L'$ bezeichnend, $t'=af\varepsilon$.\textsuperscript{*}
\par\medskip\noindent
\begin{minipage}[c]{.25\linewidth}\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,line width=.6pt]
\draw (0,0) ellipse[x radius=1,y radius=.99];
\draw (.64,.94) circle[radius=.60];
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.70\linewidth}
\setlength{\parindent}{1.2em}
\par\indent\textsubscript{**} Schönes Theorem. Wenn eine in sich zurückk[ehrende] Linie $L$ in jedem Puncte des unendlichen Raumes dieselbe Anziehung ausübt, wie eine andere Linie $L'$, und beide einander schneiden, so gilt jene Gleichheit auch innerhalb des gemeinschaftlichen Raumes.
\end{minipage}
\par\medskip\noindent
\begin{minipage}[c]{.70\linewidth}
\setlength{\parindent}{1.2em}
\par\indent Vielleicht etwas ähnliches auch wenn sie sich nicht schneiden sondern nur einschliessen?\textsuperscript{**}[*)]
\end{minipage}\hfill
\begin{minipage}[c]{.25\linewidth}\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,line width=.6pt]
\draw (0,0) circle[radius=1];
\draw (.04,-.19) circle[radius=.49];
\end{tikzpicture}
\end{minipage}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In der Handschrift ist der oben zwischen \textsubscript{*}\ \textsuperscript{*} gesetzte Absatz mit Bleistift, der zwischen \textsubscript{**}\ \textsuperscript{**} gesetzte mit Tinte durchstrichen.]\par}
\clearpage\SourceLeaf{319}\ArithmeticHead{312}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\noindent {\small[S. 173]}
\par\indent Die Puncte einer Ellipse werden durch
\[2t=(a+b)\varepsilon+(a-b)\varepsilon^{-1}\]
\noindent dargestellt.
\par\indent Hier wird $t$ durch die Gleichung bestimmt
\[\begin{gathered}
(t+\surd(tt-(aa-bb)))^n\pm(t-\surd(tt-(aa-bb)))^n\\
=(a+b)^n\pm(a-b)^n.
\end{gathered}\]
\NumberedItem{3}
\noindent {\small[S. 176]}
\par\indent Es sein $x,y$ indef[inite] die Coordinaten der Puncte einer Ellipse, deren Halbaxen $=a,b$ und $x+yi=T$, ferner
\[\frac{aa-bb}{2(aa+bb)}=k.\]
\noindent Es sei ferner $t$ Function eines unbestimmten Winkels $=\cos\varphi+i\sin\varphi$. Man soll $T$ in die Form
\begin{equation}
t+At^3+Bt^5+Ct^7\,{.}{.}{.}\tag*{[1]}
\end{equation}
\noindent bringen.
\par\indent Setzt man $x-yi=T'$, so wird
\begin{equation}
T'=t^{-1}+At^{-3}+Bt^{-5}+Ct^{-7}\,{.}{.}{.}\tag*{[2]}
\end{equation}
\noindent und die Coefficienten werden bestimmt durch die Gl[eichung]
\begin{equation}
k(TT+T'T')=TT'-\frac{2aabb}{aa+bb}\mathpunct{\raisebox{.5ex}{.}}\tag*{[3]}
\end{equation}
\noindent Es findet sich
\clearpage\SourceLeaf{320}\ArithmeticHead{313}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\[\begin{aligned}
T={}&t\\
&+t^3(k-2k^3+3k^5-k^7\\
&+t^5(2kk-9k^4+24k^6-35k^8\\
&+t^7(5k^3-36k^5+142k^7-348k^9\\
&+t^9(14k^4-140k^6+740k^8\\
&+t^{11}(42k^5-540k^7+3600k^9\\
&+t^{13}(132k^6-2079k^8+16786k^{10}.\\
&+t^{15}(429k^7-8008k^9
\end{aligned}\]
\[\begin{aligned}
t={}&T-T^3(k-2k^3+3k^5-k^7\\
&+T^5(k^2-3k^4+6k^6-7k^8\\
&-T^7(k^3-4k^5+10k^7-24k^9
\end{aligned}\]
\[\begin{aligned}
TT={}&tt\\
&+t^4(2k-4k^3+6k^5-2k^7\\
&+t^6(5kk-22k^4+58k^6-84k^8\\
&+t^8(14k^3-98k^5+380k^7-920k^9\\
&+t^{10}(42k^4-408k^6+2115k^8\\
&+t^{12}(132k^5-1650k^7+10780k^9\\
&+t^{14}(429k^6-6578k^8\\
&+t^{16}(1430k^7-26026k^9\\
&+t^{18}(4862k^8\\
&+t^{20}(16796k^9
\end{aligned}\]
\noindent {\small[S. 177]}
\par\indent Die erste senkrechte Reihe in $T$ ist
\[=\frac{1-(1-4ktt)^{\frac12}}{2kt},\]
\noindent die zweite
\[=\frac{1-(1-2ktt-2kkt^4)(1-4ktt)^{-\frac12}}{2t^3},\]
\noindent die dritte
\[=\frac{k}{t^5}\left\{1-ktt-(1-7ktt+12kkt^4-2k^3t^6-k^4t^8).\,(1-4ktt)^{-\frac32}\right\}.\]
\noindent Es wird hier der constante Theil von $TT'$
\par\medskip\noindent X1.\hfill40
\clearpage\SourceLeaf{321}\ArithmeticHead{314}{L}{ANALYSIS.\quad NACHLASS.}
\[\begin{aligned}
&=1+kk\quad\ast\quad-k^6-k^8+k^{10}\,{.}{.}{.}\\
&=1:(1-kk+k^4\quad\ast\quad\ast\quad-k^{10}\,{.}{.}{.}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{314}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{4}
\par\indent Es wird gut sein, anstatt $k$ einzuführen
\begin{equation}
\lambda=\frac{a-b}{a+b},\tag*{[4]}
\end{equation}
\[k=\frac{\lambda}{1+\lambda\lambda},\]
\[
\lambda=k+k^3+2k^5+5k^7+14k^9+42k^{11}\,{.}{.}{.}=\frac{1-\surd(1-4kk)}{2k}\mathpunct{\raisebox{.5ex}{.}}
\]
\begin{equation}
\left\{\begin{aligned}
T={}&t+t^3(\lambda-3\lambda^3+10\lambda^5-29\lambda^7+73\lambda^9-{}\\
&+t^5(2\lambda\lambda-13\lambda^4+66\lambda^6-277\lambda^8+1007\lambda^{10}+{}\\
&+t^7(5\lambda^3-51\lambda^5+352\lambda^7-1932\lambda^9+{}\\
&+t^9(14\lambda^4-196\lambda^6+1720\lambda^8-11665\lambda^{10}-{}\\
&+t^{11}(42\lambda^5-750\lambda^7+8010\lambda^9-{}\\
&+t^{13}(132\lambda^6-2871\lambda^8+36190\lambda^{10}-{}\\
&+t^{15}(429\lambda^7-11011\lambda^9+{}
\end{aligned}\right.\tag*{[5]}
\end{equation}
\[\begin{aligned}
t={}&T-T^3(\lambda-3\lambda^3+10\lambda^5-29\lambda^7\\
&+T^5(\lambda^2-5\lambda^4+21\lambda^6-77\lambda^8
\end{aligned}\]
\begin{equation}
[T]=(1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+\overset{\ast}{{.}{.}{.}})(u+\lambda u^{-1}),\tag*{[5a]}
\end{equation}
\noindent wenn
\begin{equation}
u=\cos E+i\sin E,\tag*{[6]}
\end{equation}
\noindent $E$ excentrische Anomalie.
\par\indent Hieraus
\[\begin{aligned}
t={}&u+\lambda(u^{-1}-u^3)+\lambda\lambda(-u+u^5)+\lambda^3(-u^{-1}+2u^3-u^7)\\
&+\lambda^4(-u^{-3}+2u-2u^5+u^9)\,{.}{.}{.}
\end{aligned}\]
\noindent wie auch
{\small\begin{equation}
\left\{\begin{aligned}
\log t={}&\log u+\lambda(u^{-2}-u^2)+\lambda\lambda(-\tfrac12u^{-4}+\tfrac12u^4)+{}\\
&+\lambda^3(\tfrac13u^{-6}-u^{-2}+u^2-\tfrac13u^6)+\lambda^4(-\tfrac14u^{-8}+\tfrac14u^8)\quad{.}{.}
\end{aligned}\right.\tag*{[7]}
\end{equation}}
\clearpage\SourceLeaf{322}\ArithmeticHead{315}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\[\begin{aligned}
u={}&t+\lambda(t^3-t^{-1})+\lambda\lambda(2t^5-t-t^{-3})+\lambda^3(5t^7-4t^3+t^{-1}-2t^{-5})\\
&+\lambda^4(14t^9-15t^5+2t+4t^{-3}-5t^{-7})\,{.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
\log u={}&\log t+\lambda(t^2-t^{-2})+\lambda\lambda(\tfrac32t^4-\tfrac32t^{-4})\\
&+\lambda^3(\tfrac{10}3t^6-2t^2+2t^{-2}-\tfrac{10}3t^{-6})\\
&+\lambda^4(\tfrac{35}4t^8-8t^4+8t^{-4}-\tfrac{35}4t^{-8}).
\end{aligned}\]
\begin{center}
\textit{Gesetz gefunden 1839 Oct. 9. S}[\textit{iehe}] \textit{u}[\textit{nten}] \textit{S. 222}[*)].
\end{center}
\ClosingRule
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) Es folgen noch die Entwickelungen von $T$, $TT$ und $TT'$ nach Potenzen von $\lambda$, in denen die Koeffizienten bis zu $\lambda^{10}$ einschließlich berechnet sind.]\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{322b}\ArithmeticHead{315}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\noindent {\small[S. 222]}
\begin{center}\bfseries Gründe auf denen die Reihen S. 176, 177 beruhen.\end{center}
\NumberedItem{5}
\par\indent Für die Ellipse, deren halbe grosse und kleine Axe $1+\lambda,\ 1-\lambda$ ist, sei der complexe Ausdruck eines unbestimmten Punkts
\begin{equation}
(1+\lambda)\cos e+(1-\lambda)\sin e.\,i=u+\lambda u^{-1}.\tag*{[8]}
\end{equation}
\noindent Für einen zweiten Punkt seien $E,U$ dasselbe, was $e,u$ für jenen. Der Logarithme der Entfernung ist also der reelle Theil von
\[
\log(U-u)+\log\left(1-\frac{\lambda u^{-1}}{U}\right)
\]
\noindent oder von
\[\begin{aligned}
&\frac uU-\frac12\frac{uu}{UU}-\frac13\frac{u^3}{U^3}\,{.}{.}{.}\\
&-\frac\lambda{uU}-\frac12\frac{\lambda\lambda}{uuUU}-\frac13\frac{\lambda^3}{u^3U^3}\,{.}{.}{.}\text{[**)]},
\end{aligned}\]
\noindent folglich
\begin{equation}
\left\{\begin{aligned}
&=-\cos(E-e)-\tfrac12\cos2(E-e)-\tfrac13\cos3(E-e)-\text{etc.}\\
&\quad-\lambda\cos(E+e)-\tfrac12\lambda\lambda\cos2(E+e)-\tfrac13\lambda^3\cos3(E+e)-\text{etc.}
\end{aligned}\right.\tag*{[9]}
\end{equation}
\par\indent Ist auf der Peripherie der Ellipse die Masse $2\pi A$ so vertheilt, dass auf jedes Element die Masse
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [**)] Der Kunstgriff bleibt anwendbar, wenn die zwei Punkte in verschiedenen Ellipsen mit gleichen Brennpunkten liegen.\par}
\par\medskip\noindent\hfill$40^{\ast}$
\clearpage\SourceLeaf{323}\ArithmeticHead{316}{L}{ANALYSIS.\quad NACHLASS.}
\begin{equation}
de\left\{\begin{aligned}
&A+A'\cos e+A''\cos2e+A'''\cos3e+\text{etc.}\\
&\quad+B'\sin e+B''\sin2e+B'''\sin3e+
\end{aligned}\right\}\tag*{[10]}
\end{equation}
\noindent kommt, so ist das Potential einer Masse, in dem Punkte der Ellipse, auf den sich $E$ bezieht,
{\small\begin{equation}
-\pi\left\{\begin{aligned}
&(1+\lambda)A'\cos E+\tfrac12(1+\lambda\lambda)A''\cos2E+\tfrac13(1+\lambda^3)A'''\cos3E+{.}{.}{.}\\
&+(1-\lambda)B'\sin E+\tfrac12(1-\lambda\lambda)B''\sin2E+\tfrac13(1-\lambda^3)B'''\cos3E
\end{aligned}\right\}\tag*{[11]}
\end{equation}}
\noindent Ist hingegen dieselbe Masse im Centrum concentrirt, so ist das Potential der reelle Theil von
\[2\pi A\log(U+\lambda U^{-1}),\]
\noindent [also]
\begin{equation}
=2\pi A(\lambda\cos2E-\tfrac12\lambda\lambda\cos4E+\tfrac13\lambda^3\cos6E-{.}{.}{.}).\tag*{[12]}
\end{equation}
\noindent {\small[S. 223]}
\par\indent Damit beide Potentiale gleich gross sein, muss bei der Vertheilung auf jedes Element der Peripherie der Ellipse kommen die Masse
\begin{equation}
A\,de.\left(1-\frac{4\lambda}{1+\lambda\lambda}\cos2e+\frac{4\lambda\lambda}{1+\lambda^4}\cos4e-\frac{4\lambda^3}{1+\lambda^6}\cos6e\,{.}{.}{.}\right);\tag*{[13]}
\end{equation}
\noindent wird diese Masse $=A\,dp$ gesetzt und $p$ von $e=0$ an gezählt, so ist
\[
p=e-\frac{2\lambda}{1+\lambda\lambda}\sin2e+\frac22.\frac{\lambda\lambda}{1+\lambda^4}\sin4e-\frac23.\frac{\lambda^3}{1+\lambda^6}\sin6e\,{.}{.}{.}
\]
\noindent welches mit der Formel S. 177 [der Handschrift, siehe Gleichung [7], oben S. 314] übereinstimmt, wenn $ip$ den imaginären Theil von $\log t$ bedeutet.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{323b}\ArithmeticHead{316}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{6}
\par\indent Ist [log] $t$ die Differenz, wenn man von dem vollständigen Potential (d. i. imaginären Theil mit gerechnet) der im Centrum concentrirten Masse das vollständige Potential der auf die Ellipse vertheilten Masse subtrahirt, beide in dem Punkte geltend, dessen complexe Zahl $u+\frac\lambda u$ ist, so wird
\clearpage\SourceLeaf{324}\ArithmeticHead{317}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\begin{equation}
\begin{aligned}
\log t={}&\log u-\frac\lambda{1+\lambda\lambda}(uu-u^{-2})+\frac12\frac{\lambda\lambda}{1+\lambda^4}(u^4-u^{-4})\\
&-\frac13\frac{\lambda^3}{1+\lambda^6}(u^6-u^{-6})\quad\text{u.s.w.,}
\end{aligned}\tag*{[14]}
\end{equation}
\noindent welches die obige Reihe selbst ist.\quad[Siehe die Gl. [7], oben S. 314].
\par\indent Hieraus ferner
\begin{equation}
t=u.\frac{1+\lambda u^{-2}}{1+\lambda uu}.\frac{1+\lambda^3uu}{1+\lambda^3u^{-2}}.\frac{1+\lambda^5u^{-2}}{1+\lambda^5uu}.\text{etc.}\tag*{[15]}
\end{equation}
\par\indent Man kann $t$ auch folgende Form geben, wobei
\[\mu\mu=\lambda\]
\noindent gesetzt ist,
{\small\begin{equation}
\begin{aligned}
t&=\frac{1+\mu^4\left(\dfrac1{\mu\mu uu}+\mu\mu uu\right)+\mu^{16}\left(\dfrac1{\mu^4u^4}+\mu^4u^4\right)+{.}{.}{.}}{\mu\left(\dfrac1{\mu u}+\mu u\right)+\mu^9\left(\dfrac1{\mu^3u^3}+\mu^3u^3\right)+\mu^{25}\left(\dfrac1{\mu^5u^5}+\mu^5u^5\right)+{.}{.}{.}}\\[7pt]
&=u\frac{1+\mu\mu u^{-2}+\mu^6u^2+\mu^{12}u^{-4}+\mu^{20}u^4+{.}{.}{.}}{1+\mu\mu u^2+\mu^6u^{-2}+\mu^{12}u^4+\mu^{20}u^{-4}+{.}{.}{.}}.
\end{aligned}\tag*{[16]}
\end{equation}}
\noindent {\small[S. 224]}
\par\indent Noch zierlicher setze man
\[u=\lambda^\alpha.\]
\noindent Es ist dann
\begin{equation}
t=\frac{\sum\lambda^{\frac18(4n+1+2\alpha)^2}}{\sum\lambda^{\frac18(4n-1+2\alpha)^2}},\tag*{[17]}
\end{equation}
\noindent wo für $n$ alle ganzen Zahlen positiv, negativ und $0$ eingeschlossen zu setzen sind.
\par\indent Daraus folgt,
\[t=f(\lambda,u)\]
\noindent gesetzt,
\[f(\lambda,\lambda u)f(\lambda,u)=1.\]
\noindent Die allgemeine Gleichung ist
\begin{equation}
\frac{dt}{\surd(aa+bbtt\,\surd(bb-aatt)}=\frac{i\,du}{u}=\frac{dT}{\surd(4\lambda-TT)},\tag*{[18]}
\end{equation}
\noindent wo $h$ mit $\lambda$ oder $\mu$ durch die Gleichung zusammenhängt
\clearpage\SourceLeaf{325}\ArithmeticHead{318}{L}{ANALYSIS.\quad NACHLASS.}
{\small\begin{equation}
h=\left(\frac{2\mu+2\mu^9+2\mu^{25}+{.}{.}{.}}{1+2\mu^4+2\mu^{16}+{.}{.}{.}}\right)^2=\frac{bb}{aa},\quad\text{\textit{bedarf Berichtigung}[*)]}\tag*{[19]}
\end{equation}}
\noindent [und] wo
\begin{equation}
ab=2(\mu^{\frac12}+\mu^{\frac92}+\mu^{\frac{25}2}+{.}{.}{.})^2.\tag*{[20]}
\end{equation}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) Siehe art. [8.], unten S. 319.]\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{325b}\ArithmeticHead{318}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{7}
\par\indent Der Zusammenhang zwischen $t$ und $T$, wenn anstatt $T$ S. 176 [der Handschrift, oben S. 312, vergl. die Gl. [5a], S. 314] $T'$ geschrieben
\begin{equation}
T'=T(1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+{.}{.}{.}),\tag*{[21]}
\end{equation}
\noindent ist enthalten in
\begin{equation}
\begin{aligned}
\log\frac Tt={}&\frac1{2\pi}\int_0^{2\pi}\left(1-\frac{4\lambda}{1+\lambda\lambda}\cos2e+\frac{4\lambda\lambda}{1+\lambda^4}\cos4e-\frac{4\lambda^3}{1+\lambda^6}\cos6e\,{.}{.}{.}\right)\\
&\qquad.\log(u+\lambda u^{-1}-T).\,de.
\end{aligned}\tag*{[22]}
\end{equation}
\par\indent Der von $T$ unabhängige Theil des Integrals ist
{\small\begin{equation}
\left\{\begin{aligned}
&-\frac{2\lambda\lambda}{1+\lambda\lambda}+\frac12.\frac{2\lambda^4}{1+\lambda^4}-\frac13.\frac{2\lambda^6}{1+\lambda^6}+\text{etc.}\\
&=2\log\left\{\frac{1-\lambda\lambda}{1-\lambda^4}.\frac{1-\lambda^6}{1-\lambda^8}.\frac{1-\lambda^{10}}{1-\lambda^{12}}\,{.}{.}{.}\right\}=2\log\left\{\frac1{1+\lambda\lambda+\lambda^6+\lambda^{12}+\lambda^{20}+\lambda^{30}\,{.}{.}{.}}\right\}.
\end{aligned}\right.\tag*{[23]}
\end{equation}}
\noindent {\small[S. 225]}
\par\indent Setzt man
\begin{equation}
t=AT+BT^3+CT^5+{.}{.}{.},\tag*{[24]}
\end{equation}
\noindent wo nicht zu vergessen ist, dass $A,B,C\,{.}{.}{.}$ und $T$ hier andere Bedeutung haben als oben S. 176 [der Handschrift, oben S. 312], so ist
{\small\begin{equation}
\left\{\begin{aligned}
A&=(1+\lambda\lambda+\lambda^6+\lambda^{12}+\lambda^{20}+\lambda^{30}\,{.}{.}{.})^2\\
&=1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+{.}{.}{.},
\end{aligned}\right\}\quad
\begin{gathered}
\text{\textit{Ist die Reihe }}\ast\ \text{\textit{S. 177}}\\
\text{[Gl. [5a], oben S. 314]}
\end{gathered}\tag*{[25]}
\end{equation}}
\noindent wo der Coefficient von $\lambda^{2n}$ einfach mit der Anzahl der Zerlegungen von $4n+1$ in zwei Quadrate zusammenhängt[**)],
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [**) Die Handschrift hat »abhängt«.]\par}
\clearpage\SourceLeaf{326}\ArithmeticHead{319}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\[\begin{aligned}
B&=-A\left(\frac\lambda{1+\lambda\lambda}+\frac{2\lambda^3}{1+\lambda^4}+\frac{3\lambda^5}{1+\lambda^6}+{.}{.}{.}\right)\\[4pt]
&=-A\left(\frac\lambda{(1-\lambda\lambda)^2}-\frac{\lambda^3}{(1-\lambda^4)^2}+\frac{\lambda^5}{(1-\lambda^6)^2}-{.}{.}{.}\right)\\[4pt]
&=-A\frac{d\log((1+\lambda\lambda)(1+\lambda^4)(1+\lambda^6)\,{.}{.}{.})}{2\,d\lambda}\\[4pt]
&=-A\frac{d\log A}{12\,d\lambda}+\frac{A\,d\log(1-2\lambda\lambda+2\lambda^8-2\lambda^{18}\,{.}{.}{.})}{6\,d\lambda}\\[4pt]
&=-A\{\lambda+\lambda^3+4\lambda^5+\lambda^7+6\lambda^9+4\lambda^{11}+8\lambda^{13}+\lambda^{15}+{.}{.}{.}\},
\end{aligned}\]
\noindent die Coefficienten von $\lambda^{2n+1}$ sind hier aequal dem Aggregat aller ungeraden Divisoren von $2n+2$.
\par\indent Es ist auch
\[\begin{aligned}
B&=-A\left(\frac\lambda{1-\lambda\lambda}+\frac{3\lambda^5}{1-\lambda^6}+\frac{5\lambda^9}{1-\lambda^{10}}+\frac{7\lambda^{13}}{1-\lambda^{14}}\,{.}{.}{.}\right)\\[4pt]
&=+A\frac{d\log(1-\lambda\lambda)(1-\lambda^6)(1-\lambda^{10})\,{.}{.}{.}}{2\,d\lambda},
\end{aligned}\]
\[\frac B{A^3}=\lambda-3\lambda^3+10\lambda^5-29\lambda^7\,{.}{.}{.}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{326b}\ArithmeticHead{319}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\NumberedItem{8}
\noindent {\small[S. 226]}
\par\indent Das berichtigte Resultat[*)] in einfachster Form ist, $\mu\mu=\lambda$ [gesetzt,]
\begin{equation}
\left\{\begin{aligned}
1+2\mu^4+2\mu^{16}+2\mu^{36}+{.}{.}{.}&=a\\
2\mu+2\mu^9+2\mu^{25}+{.}{.}{.}&=b
\end{aligned}\right.\tag*{[19a]}
\end{equation}
\begin{equation}
\int\frac{dt}{\surd(aa-bbtt)(bb-aatt)}=\int\frac{dT}{\surd(4\mu\mu-TT)}\ \text{[**)]},\tag*{[18a]}
\end{equation}
\noindent also
\begin{equation}
\left\{\begin{aligned}
&t+\frac16\left(\frac{bb}{aa}+\frac{aa}{bb}\right)t^3+\left(\frac3{40}\frac{b^4}{a^4}+\frac1{20}+\frac3{40}\frac{a^4}{b^4}\right)t^5+{.}{.}{.}\\[4pt]
&\qquad=\frac{ab}{2\mu}\left\{T+\frac1{24\mu\mu}T^3+\frac3{640\mu^4}T^5+{.}{.}{.}\right\},
\end{aligned}\right.\tag*{[26]}
\end{equation}
\noindent also erste Glieder
\begin{equation}
T=\frac{2\mu}{ab}\left\{t+\frac{a^4+b^4-1}{6aabb}t^3+{.}{.}{.}\right\}.\tag*{[27]}
\end{equation}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) Siehe die Gleichungen [18], [19], [20], oben S. 317, 318.]\par
\indent [**) In der Handschrift fehlt rechts vom Gleichheitszeichen das Integralzeichen.]\par}
\clearpage\SourceLeaf{327}\ArithmeticHead{320}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Auch wird aus dem S. 223 [der Handschrift] gegebenen Product-Ausdruck [Gleichung [15], oben S. 317], wenn man zuerst
\[u=\mu x\]
\noindent schreibt, woraus
\[x+\frac1x=\frac T\mu\]
\noindent wird, leicht abgeleitet
\[t=T\frac{(1-\mu^4)^2+\mu^6TT}{(1-\mu\mu)^2+\mu\mu TT}.\frac{(1-\mu^8)^2+\mu^{14}TT}{(1-\mu^6)^2+\mu^{10}TT}.\text{etc.}\]
\noindent oder
{\small\[\begin{aligned}
t={}&\frac{(1-\mu^4)(1-\mu^8)(1-\mu^{12})\,{.}{.}{.}}{(1-\mu\mu)(1-\mu^6)(1-\mu^{10})\,{.}{.}{.}}.T.\\[6pt]
&\quad\frac{1+\dfrac{\mu^6}{(1-\mu^4)^2}TT}{1+\dfrac{\mu\mu}{(1-\mu\mu)^2}TT}.\frac{1+\dfrac{\mu^{14}}{(1-\mu^8)^2}TT}{1+\dfrac{\mu^{10}}{(1-\mu^6)^2}TT}\,{.}{.}{.},
\end{aligned}\]}
\noindent und hieraus der allgemeine Ausdruck für $\log\frac tT$ vermittelst einer nach geraden Potenzen von $T$ steigenden Reihe.
\par\bigskip\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{327b}\ArithmeticHead{320}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\small\bfseries BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.\end{center}
\par\indent Die hier als Hauptüberschrift gewählten Worte gehören in der Handschrift zu der den Abschnitt [I.] bildenden Abhandlung; wir haben diese mit den Aufzeichnungen zusammengefaßt, die in den Abschnitten [II.] und [III.] wiedergegeben sind, weil alle drei Stücke sich auf die Lehre von den elliptischen Funktionen beziehen.
\begin{center}\bfseries\textls[120]{Erläuterungen zu [I] und [II.], S. 287---311.}\end{center}
\par\indent Der art. [1.] enthält in seinem ersten Teile die Formel für die lineare Transformation der Thetafunktionen; es ist nämlich in neuerer Bezeichnungsweise (vergl. oben S. 275)
\[T=\sum_{k=-\infty}^{+\infty}e^{-a(k+\omega)^2}=e^{-a\omega^2}\vartheta_{00}\left(\frac{a\omega}{\pi i}\middle|e^{-a}\right)\]
\noindent und die Formel [1] lautet
\begin{equation}
e^{-a\omega^2}\vartheta_{00}\left(\frac{a\omega}{\pi i}\middle|e^{-a}\right)=\sqrt{\frac\pi a}\,\vartheta_{00}\left(\omega\middle|e^{-\frac{\pi^2}a}\right),\tag*{[1]$'$}
\end{equation}
\noindent also, wenn man $e^{-\frac{\pi^2}a}=q=e^{\tau\pi i}$ setzt (vergl. etwa \textsc{Weber}, \textit{Elliptische Funktionen und algebraische Zahlen}, Braunschweig 1891, S. 78, Gl. (11)),
\clearpage\SourceLeaf{328}\ArithmeticHead{321}{R}{{\scriptsize BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.}}
\begin{equation}
e^{-\frac{\pi i\omega^2}\tau}\vartheta_{00}\left(\frac\omega\tau\middle|e^{-\frac{\pi i}\tau}\right)=\sqrt{-i\tau}\,\vartheta_{00}(\omega\mid e^{\tau\pi i}).\tag*{[1]$''$}
\end{equation}
\noindent $P$ bedeutet in den Gleichungen des art. [1.], wie auch sonst oft bei \textsc{Gauss} (siehe z. B. \textit{Disquisitiones arithmeticae}, Werke I, S. 413), den Umfang des Kreises vom Halbmesser Eins. Zu den Formeln selbst vergl. oben S. 223 die Formeln für $p\left(\frac1t,\frac{iu}t\right)$ und für $\sum h^{\alpha n^2+2\beta n+\gamma}$.
\par\indent Die den art. [1.] abschließende Bemerkung über das agM. enthält die auch im art. 16. der \textit{Determinatio attractionis} (1818), Werke III, S. 352 unten, zu findende \textsc{Landen}sche Transformation. Ihr Auftreten an dieser Stelle zeigt, daß \textsc{Gauss} die Bedeutung der Gleichung [1] als Transformationsformel wohl erkannt hat.
\par\indent Die artt. [2.], [3] geben die Umformung der Potenzreihen, deren Exponenten eine arithmetische Reihe zweiter Ordnung bilden (Thetanullreihen), in Produkte, vergl. schon in der Scheda Ac, oben S. 201, art. [9.]. Im art. [4.] wendet sich \textsc{Gauss} nach einer Zusammenfassung dieser Umformungsgleichungen zu den von den \textls[120]{beiden} Veränderlichen $x$ und $y$ abhängenden Reihen und Produkten (Thetafunktionen). Die Gleichung $\#$ ist jene schon in der Scheda Ac (siehe oben S. 204) auftretende berühmte Identität zwischen der Reihen- und der Produktdarstellung der Thetafunktion, vergl. auch die Abhandlung \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 446, Gl. 6. in Verbindung mit Gl. 9. auf S. 447 (diese Abhandlung stammt aus dem Handbuch 18, Bd, S. 221---223 und ist, da sie der Tagebuchaufzeichnung Nr. 139 entspricht, im Juni 1809 verfaßt). In den artt. [5.]---[10.] werden Transformationsformeln für die allgemeine Thetafunktion durch Induktion aufgestellt und dann in den artt. [11.], [12.] mit Hilfe des jetzt sogenannten \textsc{Hermite}schen Transformationsprinzips bewiesen, vergl. oben S. 277. Man vergl. zu diesen Formeln auch die bereits erwähnte Abhandlung \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 446 und die \textit{Hundert Theoreme}, ebenda S. 461ff. In der letzteren Abhandlung (die wohl aus der Zeit um 1825 stammt) werden für die drei geraden Thetafunktionen »besondere Functionalzeichen eingeführt« (Werke III, S. 465); es ist für $x=q$, $y=e^{2\pi vi}$
\[P(x,y)=\vartheta_{00}(v\mathord{\raisebox{.75ex}{\rule{.3pt}{.65ex}}}q),\quad Q(x,y)=\vartheta_{01}(v\mid q),\quad R(x,y)=\vartheta_{10}(v\mid q);\]
\noindent zu diesen tritt später (1827, Werke III, S. 472) das Zeichen $S(x,y)$ für die ungerade Thetafunktion. Wir fügen noch für einige der wichtigsten Formeln Verweisungen auf die entsprechenden Stellen der oben genannten späteren Abhandlungen hinzu.
\par\medskip
{\small\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.0}
\noindent\begin{tabular}{@{}lclcccp{6.4cm}@{}}
Im art. [3.],&zu&[2]&vergl.&Werke&III,&S. 447, Gl. 14. (auch Werke II, S. 20),\\
art. [4.],&»&[3]&»&»&»,&S. 447, Gl. 10.,\\
&»&[4]&»&»&»,&S. 447, Gl. 11.,\\
&»&[5]&»&»&»,&S. 446, Gl. 5.,\\
art. [7.],&»&[6]&»&»&»,&S. 449, Gl. 24.,\\
art. [8.],&»&[7]&»&»&»,&S. 450, Gl. 36.,\\
&»&[8]&»&»&»,&S. 451, Gl. 41.,\\
art. [9.],&»&1.&»&»&»,&S. 450, Gl. 29., für $-x$ statt $x$,\\
&»&2.&»&»&»,&S. 450, Gl. 30.,\quad »\qquad »\\
&»&[9]&»&»&»,&S. 449, Gl. 28.,\quad »\qquad »\\
&»&[10]&»&»&»,&S. 449, Gl. 25. und 27.
\end{tabular}\par}
\par\indent Im art. [13.] bedeutet $\varpi$ die lemniskatische Periode; zu dem daselbst gefundenen Maximalwert $\frac1{\sqrt[4]{2}}\sqrt{\frac\varpi\pi}$ wird man die aus der Scheda Aa stammenden numerischen Werte Werke III, S. 418 art. [8.] vergleichen können. In der Fußnote oben S. 302 ist $M=\log_{10}e$.
\par\medskip\noindent{\small X~1.\hfill41}\par
\clearpage\SourceLeaf{329}\ArithmeticHead{322}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Im art. [14.] kommt für die Transformationsformeln mit fünften Einheitswurzeln wieder das sog. \textsc{Hermite}sche Prinzip zur Anwendung; man wird diese Rechnungen als Vorbereitungen für die Fünfteilung anzusehen haben, die erst in der Abhandlung \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 456---459 vollständig ausgeführt wird. Die in der Fußnote am Schluß von art. [14.] befindliche Formel hat \textsc{Gauss} mit Bleistift an den Rand geschrieben, sie stimmt mit der Werke III, S. 475 (vom 29. August 1827, aus demselben Handbuch 16, Bb, S. 140 stammenden) für $5PP-pp$ überein.
\par\indent Siebenteilung und Dreiteilung werden in den artt. [15.], [16.] ausgeführt.
\par\indent Im Handbuch 16, Bb, folgen auf S. 51---53 jetzt noch Betrachtungen, die bereits Werke III, S. 442ff., art. [8.], [9.] ohne wesentliche Auslassungen abgedruckt sind und darum hier nicht noch einmal wiedergegeben werden; dagegen mußten des Zusammenhangs wegen, die art. [1.]---[7.] der Werke III, S. 436 beginnenden Abhandlung, die nur einen Auszug aus dem Text des Handbuchs 16, Bb darstellen, hier mit dem unverkürzten Texte aufs neue abgedruckt werden*).
\par\indent Die Abfassungszeit dieses Abschnitts [I.] ist, wie \textsc{Schering} (Werke III, S. 494, Absatz 3) andeutet, durch eine Mitteilung von \textsc{Gauss} an \textsc{Schumacher} auf das Jahr 1808 festgelegt. Mit dieser Mitteilung hat es folgende Bewandtnis. Zu der Zeit, wo \textsc{Jacobis} erster Brief an \textsc{Schumacher} (vom 13. Juni 1827, siehe \textsc{Jacobis} Werke I, S. 31) in Altona ankam, war \textsc{Gauss} gerade bei \textsc{Schumacher} zu Besuch (vergl. \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 2, Berlin 1909, S. 484, Fußnote). Während der Dauer von \textsc{Gauss}’ Anwesenheit und mit seiner »Approbation« schrieb \textsc{Schumacher} in seinem Antwortschreiben an \textsc{Jacobi}: »\textsc{Gauss} hat schon im Jahre 1808 die 3\,theilung, 5\,theilung und 7\,theilung entwickelt, und dabei die neuen darauf sich beziehenden Modulscalen gefunden« (siehe den \textit{Briefwechsel zwischen Gauss und Schumacher} II, S. 175, vergl. auch den ersten Brief \textsc{Jacobis} an \textsc{Legendre} vom 5. August 1827, \textsc{Jacobis} Werke I, S. 394, ferner \textsc{Legendre} ebenda S. 398, \textsc{Jacobi} ebenda S. 416, \textsc{Legendre} ebenda S. 418, 428). Nun finden wir in den art. [14.], [15.], [16.] unserer Abhandlung Untersuchungen über Fünfteilung, Siebenteilung und Dreiteilung, ferner hat \textsc{Gauss} am 6. August 1827, also bald nach seiner um den 18 Juli erfolgten Heimkehr von der Reise, auf S. 132 desselben Handbuchs 16, Bb, Aufzeichnungen begonnen, die an die hier in Rede stehenden Untersuchungen anknüpfen, dann allerdings sehr wesentlich darüber hinausgehn. Diese Aufzeichnungen, die sich bis zur S. 145 des Handbuchs erstrecken, sind Werke III, S. 470---480 abgedruckt. Die Angaben von \textsc{Gauss}, die \textsc{Schumacher} an \textsc{Jacobi} mitgeteilt hat, beziehen sich also sicher auf unsere Abhandlung [I.]. Weiter wird man annehmen können, daß der äußere Anstoß, der \textsc{Gauss} im Jahre 1808 zur Wiederaufnahme der Arbeiten an der Lehre von den elliptischen Funktionen geführt hat, durch den Brief \textsc{Schumachers} vom 2. April 1808 (siehe oben S. 242, [4.]) gegeben war. Vergl. den Abschnitt VI. des Aufsatzes »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«.
\par\indent Auf den Seiten 63, 72, 73 des Handbuchs 16, Bb sind Formeln über lemniskatische Funktionen aufgezeichnet, die Werke III, S. 405, 406 untermischt mit älteren, und S. 409 Zeile 5 v. u. bis S. 412 untermischt mit späteren Aufzeichnungen wiedergegeben sind. Sie stehen, wie die Stelle Werke III, S. 412 zeigt, mit zahlentheoretischen Untersuchungen in Verbindung.
\par\indent Den Seiten 111---112 eben dieses Handbuchs ist der Abschnitt [II.] entnommen, auf den wir schon
\par\Needspace{12\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Eine von \textsc{Hattendorff} angefertigte \textls[120]{vollständige} Abschrift der Abhandlung [I.] \linebreak mit vielen dazu gehörigen Rechnungen und noch einigen andern auf den \textsc{Gauss}schen Nachlaß bezüglichen Aufzeichnungen ist nach \textsc{Hattendorffs} 1882 erfolgtem Ableben für das \textsc{Gauss}archiv erworben worden. Wir haben diese Abschrift beim Abdruck verglichen und konnten ihr einige Verbesserungen der Handschrift entnehmen. Vergl. K. \textsc{Hattendorff}, \textit{Die elliptischen Functionen in dem Nachlasse von Gauss}, Hannover, 1869. Eine Ableitung für die Werke III, S. 436---415 abgedruckten Formeln der hier in Rede stehenden \textsc{Gauss}schen Abhandlung gibt P. \textsc{Pepin} auf S. 94ff. seiner oben S. 282 genannten Schrift.\par}
\clearpage\SourceLeaf{330a}\ArithmeticHead{323}{R}{{\scriptsize BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.}}
\noindent oben S. 279 hingewiesen haben*). Dieselbe Rechnung findet sich in etwas gedrängter Darstellung in den erwähnten am 6. August 1827 begonnenen Aufzeichnungen desselben Handbuchs, abgedruckt Werke III, S. 473, art. [5.]. Unser Abschnitt [II.] steht in dem Handbuche nach flächentheoretischen Betrachtungen, die Werke VIII, S. 405---407 abgedruckt sind und die, wie P. \textsc{Stäckel} a. a. O., S. 407 bemerkt, 1825 geschrieben sein dürften; in dieses Jahr wäre also auch der Abschnitt [II.] zu setzen. Daß \textsc{Gauss} aber diese Verifikationsrechnung schon 1800---1801 ausgeführt hat, zeigt nicht nur die Tagebuchnotiz Nr. 108 (vergl. die Erläuterungen zu dieser Notiz in dem unten folgenden Abdruck des \textit{Tagebuchs}), sondern auch der Umstand, daß der hier zur Anwendung gelangende Satz
\[ab'-ba'=\tfrac12ab(a^4-b^4),\]
\noindent von dem \textsc{Gauss} (oben S. 310) sagt, daß der Beweis davon tiefer liegt, mit dem \textit{Theorema} der Scheda Af (1801), oben S. 212, identisch ist**).
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Ein Auszug ist Werke III, S. 401, 402 abgedruckt.
\par\indent **) Auf S. 53 des Handbuchs 16, Bb bei der Werke III, S. 445 abgedruckten, auf die Differentialgleichungen für die Reihen $p,q$ bezüglichen Rechnung, steht dieser Satz in der Form
\[p^4-q^4=-4\frac{x\,dq}{q\,dx}+\frac{4x\,dp}{p\,dx}\]
\noindent mit einem Fragezeichen. Diese Formel fehlt in dem Abdruck Werke III, S. 445.\par}
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{330b}\ArithmeticHead{323}{R}{{\scriptsize BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.}}
\begin{center}\bfseries\textls[120]{Erläuterungen zu [III.], S. 311---320.}\end{center}
\par\indent Diese Abhandlung besteht aus zwei zu verschiedenen Zeiten entstandenen Teilen. \textls[120]{Der erste}, die artt. [1.]---[4.] und noch einige beim Abdruck weggelassene Formeln enthaltende, steht auf den S. 172---177 des Handbuchs 19, Be; er stammt wohl aus dem Jahre 1834, da auf S. 184 des Handbuchs (gedruckt Werke V, S. 609, art. [7.]) das Datum »1835, Januar 23« steht. Im art. [1.] ist die Aufgabe berührt, für eine geschlossene Linie $L$, deren Punkte die Koordinaten $x,y$ haben, $x+yi$ als Funktion von $\cos\varphi+i\sin\varphi$ darzustellen, d. h. diese Linie auf den Kreis mit dem Halbmesser Eins abzubilden. In den artt. [3.], [4.] sucht \textsc{Gauss} für den Fall, wo $L$ eine Ellipse ist, diese Aufgabe in der Weise zu lösen, daß er für $T=x+yi$ die Reihe [1] mit reellen Koefficienten ansetzt und die Koefficienten so bestimmt, daß die Reihe [1] und ihr konjugierter Wert [2] in die Gleichung [3], die nichts anderes ist als
\[\frac{x^2}{a^2}+\frac{y^2}{b^2}=1,\]
\noindent eingesetzt, diese für $t=\cos\varphi+i\sin\varphi$ befriedigen. Nach Einführung von $\lambda$ statt $k$ durch die Gleichung [4] ergibt sich die Entwicklung [5], von der ausgehend dann durch Vermittlung der Gleichung [5a] der Zusammenhang zwischen $t$ und der durch [6] definierten Größe $u$ hergestellt wird. Wie \textsc{Gauss} dazu gelangt ist, den Faktor***) von $u+\lambda u^{-1}$ auf der rechten Seite der Gleichung [5a] gerade so zu wählen, geht aus der Aufzeichnung nicht hervor; wahrscheinlich hat ihn eine numerische Induktion dabei geleitet. Den Zusammenhang dieser Reihe, sowie der Reihe [7] mit der Theorie der elliptischen Funktionen findet \textsc{Gauss} erst nach etwa fünf Jahren (siehe die Bemerkung am Schluß des art. [4.]). Zu der durch die Gleichung [5a] gegebenen Darstellung von $x+yi$, wenn $x,y$ die Koordinaten eines Ellipsenpunktes sind, vergleiche man den art. [2.] und die, Werke VIII, S. 341 abgedruckte --- wohl aus späterer Zeit stammende --- Aufzeichnung. Mit dieser Form der Darstellung einer Ellipse beginnt auch der \textls[120]{zweite Teil} unserer Abhandlung im art. [5.].
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent ***) \textsc{Gauss} hat später ein $\ast$ hingesetzt, um diese Reihe anführen zu können, siehe den art. [7.] S. 318.\par}
\par\medskip\hfill41\textsuperscript{*}\par
\clearpage\SourceLeaf{331}\ArithmeticHead{324}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Dieser zweite Teil ist auf S. 222---226 desselben Handbuchs 19, Be aufgezeichnet, seine Abfassungszeit ist in dem Hinweis am Schluß des art. [4] genau angegeben. Für eine Ellipse, deren Halbachsen zu $1+\lambda$ und $1-\lambda$ angenommen werden, wird gefragt, mit welcher Dichte die Masse $2\pi A$ auf der Peripherie ausgebreitet werden muß, damit ihr \textls[120]{Potential}*) in den Punkten der Ellipse übereinstimmt mit dem Potential der im Ellipsenmittelpunkt aufgespeicherten Masse. Die Differenz dieser beiden Potentiale ist also nach heutiger Ausdrucksweise nichts anderes, als die zu dem Mittelpunkt als Pol gehörige \textsc{Green}sche Funktion der Ellipsenfläche, multipliziert mit $2\pi A$. Im art. [6.] bildet \textsc{Gauss} die Differenz der \textls[120]{vollständigen Potentiale}, d. h. er denkt sich jedes der beiden Potentiale \linebreak durch Hinzufügen der sogenannten konjugierten Funktion zu einer monogenen Funktion der komplexen Veränderlichen $x+yi$ ergänzt und diese beiden Funktionen von einander subtrahiert; setzt man diese Differenz gleich $\log t$, so liefert $t$ offenbar die in den kleinsten Teilen ähnliche Abbildung der Ellipse auf den Einheitskreis, d. h. das so definierte $t$ stimmt mit der ebenso bezeichneten Größe der artt. [3.] und [4.] überein. Insbesondere ist die Reihe [14] mit [7] identisch, womit für die letztere Reihe das »Gesetz gefunden« ist. Der Übergang von den Logarithmen zu den Zahlen führt zu der Produktdarstellung [15] von $t$, die unmittelbar in die üblichen Bezeichnungen der Theorie der elliptischen Funktionen übertragen werden kann. Setzt man nämlich wie oben S. 321
\[\lambda^2=\mu^4=x=q,\quad\lambda u^2=\mu^2u^2=y=e^{2\pi iv},\]
\noindent so ist
\[t=\frac{P(x,y)}{Q(x,y)}=\frac{\vartheta_{00}(v\mid q)}{\vartheta_{10}(v\mid q)}\]
\noindent und der Übergang von [15] zu [16] vollzieht sich durch Anwendung der oft genannten Identität zwischen den Produkt- und Reihenformen der Thetafunktionen, siehe z. B. die Gleichung $\#$ S. 293.
\par\indent In der Gleichung [18], bezw. der berichtigten Form [18a], S. 319, und ebenso in [21] hat $T$ die Bedeutung
\[T=u+\lambda u^{-1},\]
\noindent während die in den artt. [3.] und [4.] mit $T$ bezeichnete Größe in [21] mit $T'$ bezeichnet ist. In [22] ist $T$ wieder in der Bedeutung $U+\lambda U^{-1}$ zu nehmen, wo also, vergl. art. [5.], S. 315,
\[U=\cos E+i\sin E\]
\noindent sich auf einen andern Ellipsenpunkt bezieht als $u$. Aus [22] ergibt sich für den reziproken Wert des in Gl. [24] mit $A$ bezeichneten Faktors zunächst die in [23] unter dem Logarithmuszeichen auftretende Produktdarstellung, die vermöge der schon in der Scheda Ac (siehe oben S. 201, art. [9.], Gl. 3), wo $z=\lambda^2$ zu nehmen ist) angegebenen Umformung in den reziproken Wert von
\[(1+\lambda^2+\lambda^6+\lambda^{12}+{.}{.}{.})^2\]
\noindent verwandelt werden kann. Damit ist nun auch für die in der Gl. [5a], oben S. 314 auftretende Reihe $\ast$ das »Gesetz gefunden«. Im art. [8.] ist in den sonst üblichen Bezeichnungen
\[\begin{aligned}
a&=p(\mu^4)=p(\lambda^2)=\vartheta_{00}(0\mid\lambda^2),\\
b&=r(\mu^4)=r(\lambda^2)=\vartheta_{10}(0\mid\lambda^2),
\end{aligned}\]
\noindent und nun folgt aus der bekannten Formel
\[2\vartheta_{00}(0\mid q^2)\vartheta_{10}(0\mid q^2)=\vartheta_{10}^2(0\mid q)\]
\noindent die im art. [6.], Gl. [20] angegebene Formel
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent **) Wir machen besonders darauf aufmerksam, daß \textsc{Gauss} im Texte die Bezeichnung \textls[120]{Potential} benutzt und zwar in einer Weise, die darauf schließen läßt, daß ihm dieser Kunstausdruck damals (1839) völlig geläufig war. In dem älteren Teile der Abhandlung artt. [1.]---[4.] findet er sich nicht.\par}
\clearpage\SourceLeaf{332}\ArithmeticHead{325}{R}{{\scriptsize BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.}}
\[ab=\tfrac12(r(\lambda))^2=\tfrac12\vartheta_{10}^2(0\mathord{\raisebox{-.3ex}{\rule{.3pt}{.6ex}}}\lambda).\]
\noindent Ferner folgt aus [18a], wenn man
\[\tau^2=\frac{a^2}{b^2}t^2,\quad k=\frac{b^2}{a^2}=\frac{\vartheta_{10}^2(0\ \lambda^2)}{\vartheta_{00}^2(0\mid\lambda^2)}\]
\noindent setzt,
\[\frac1{a^2}\int_0^\tau\frac{d\tau}{\sqrt{(1-\tau^2)(1-k^2\tau^2)}}=\int_0^T\frac{dT}{\sqrt{4\mu^2-T^2}}=\arcsin\frac T{2\mu}=i\log u,\]
\noindent also in den Bezeichnungen von \textsc{Jacobi}
\[t=\sqrt{k}\,\sin\operatorname{am}\left(\frac{2K}\pi\arcsin\frac T{2\mu}\right)=\sqrt{k}\,\sin\operatorname{am}\left(\frac{2K}\pi i\log u\right),\]
\noindent wo
\[a^2=\vartheta_{00}^2(0\mid\lambda^2)=\frac{2K}\pi=\frac2\pi\int_0^1\frac{d\tau}{\sqrt{1-\tau^2)(1-k^2\tau^2)}},\quad\lambda=\mu^2\]
\noindent ist. Diese Formel befindet sich in Übereinstimmung mit derjenigen Lösung der hier in Rede stehenden Aufgabe, die H. A. \textsc{Schwarz} in der Abhandlung \textit{Notizia sulla rappresentazione conforme di un’ area ellittica sopra un’ area circolare}, Annali di Matematica pura ed applicata, 2. serie, \textbf{3} (1870), S. 166, Gesammelte math. Abhandlungen II. 1890, S. 102, gegeben hat.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\bigskip\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\clearpage\NoSourceHead\SourceLeaf{333}
\pdfbookmark[0]{Zur Theorie der unendlichen Reihe F}{orig-x1-reihe-F}\hypertarget{orig-x1-reihe-F}{}\zlabel{orig-x1-reihe-F}
\begin{center}\large\bfseries [ZUR THEORIE DER UNENDLICHEN REIHE $F(\alpha,\beta,\gamma,x)$.]\end{center}
\SourceGroup{I}
\begin{center}\large\bfseries [ENTWICKELUNGEN IN KETTENBRÜCHE.]\end{center}
\HistoricCitation{[Aus Handbuch 18, Bd, Mathematische Brouillons, October 1805.]}
\NumberedItem{1}
\noindent{\small[S. 52]}\par
\par\indent Es sei $\sin\tfrac14\varphi=x$, so ist
\[\begin{aligned}
\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}
&=1+\frac65xx+\frac{6{.}8}{5{.}7}x^4+\frac{6{.}8{.}10}{5{.}7{.}9}x^6+\textit{etc.}\\[1em]
&=\cfrac{1}{1-\cfrac{\frac{3{.}6}{3{.}5}xx}{1+\cfrac{\frac2{5{.}7}xx}{1-\cfrac{\frac{5{.}8}{7{.}9}xx}{1-\cfrac{\frac{4{.}1}{9{.}11}xx}{1-\cfrac{\frac{7{.}10}{11{.}13}xx}{1-\frac{6{.}3}{13{.}15}xx\quad\text{etc.}}}}}}}
\end{aligned}\]
\noindent{\small[S. 54]}\par
\[\begin{aligned}
P&=1+\frac65xx+\frac65{.}\frac87x^4+\frac65{.}\frac87{.}\frac{10}9x^6+{.}{.}{.}\left[=\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}\right]\\[1em]
\alpha&=\frac65xx\\[1em]
Q&=1+\frac87xx+\frac87{.}\frac{10}9x^4+\frac87{.}\frac{10}9{.}\frac{12}{11}x^6+{.}{.}{.}\\[1em]
\beta&=-\frac2{35}xx
\end{aligned}\]
\clearpage\SourceLeaf{334}\ArithmeticHead{327}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad I.}}
\[\begin{aligned}
R&=1+\frac{2{.}8}9xx+\frac{3{.}8{.}10}{9{.}11}x^4+\frac{4{.}8{.}10{.}12}{9{.}11{.}13}x^6+{.}{.}{.}\\[1em]
\gamma&=\frac{5{.}8}{7{.}9}xx\\[1em]
S&=1+\frac{2{.}10}{11}xx+\frac{3{.}10{.}12}{11{.}13}x^4+\frac{4{.}10{.}12{.}14}{11{.}13{.}15}x^6+{.}{.}{.}\\[1em]
\delta&=\frac4{99}xx\\[1em]
T&=1+\frac{3{.}10}{13}xx+\frac{5{.}10{.}12}{13{.}15}x^4+\frac{10{.}10{.}12{.}14}{13{.}15{.}17}x^6+{.}{.}{.}\\[1em]
\varepsilon&=\frac{7{.}10}{11{.}13}xx\\[1em]
U&=1+\frac{3{.}12}{15}xx+\frac{6{.}12{.}14}{15{.}17}x^4+\frac{10{.}12{.}14{.}16}{15{.}17{.}19}x^6+{.}{.}{.}
\end{aligned}\]
\[\begin{gathered}
1=P-\alpha Q\\
P=Q-\beta R\\
Q=R-\gamma S\\
R=S-\delta T\\
S=T-\varepsilon U\\
\text{etc.}
\end{gathered}\]
\[P=\cfrac1{1-\alpha\frac QP}
=\cfrac1{1-\cfrac\alpha{1-\frac{\beta R}Q}}
=\cfrac1{1-\cfrac\alpha{1-\cfrac\beta{1-\frac{\gamma S}R}}}\quad\text{etc.}\]
\par\medskip\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\noindent{\small[S. 55---57]}\par
\par\indent Wenn man $\sin\tfrac12\varphi=s$ setzt, so wird
\[\begin{aligned}
\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}
&=\cos\frac12\varphi\times\left\{1+\frac45ss+\frac{4{.}6}{5{.}7}s^4+\frac{4{.}6{.}8}{5{.}7{.}9}s^6{.}{.}{.}\right\}\\[.6em]
&=1+\frac{1{.}3}{2{.}5}ss+\frac{1{.}3}{2{.}4}\frac37s^4+\frac{1{.}3{.}5}{2{.}4{.}6}\frac39s^6{.}{.}{.}\text{[*)].}
\end{aligned}\]
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In der Handschrift lautet das letzte Glied $\dfrac{1{.}3{.}5}{2{.}4{.}6}{.}\dfrac59s^4$.]\par}
\clearpage\SourceLeaf{335a}\ArithmeticHead{328}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\[\begin{aligned}
&\frac{1+\frac31{.}\frac{12}{15}xx+\frac{3{.}4}{1{.}2}{.}\frac{12{.}14}{15{.}17}x^4{.}{.}{.}}{1+2\frac{12}{13}xx+3\frac{12{.}14}{13{.}15}x^4{.}{.}{.}}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{13{.}15}xx}{1-\cfrac{\frac{3{.}6}{15{.}17}xx}{1-\cfrac{\frac{11{.}14}{17{.}19}xx}{1-\frac{4{.}10}{19{.}21}xx\quad\text{etc.}}}}}
\end{aligned}\]
\[\begin{aligned}
&\frac{1+2\frac{12}{13}xx+3\frac{12{.}14}{13\ 15}x^4+{.}\quad{.}}{1+\frac{12}{11}xx+\frac{12{.}14}{11{.}13}x^4+{.}{.}{.}}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{11{.}13}xx}{1-\cfrac{\frac{2{.}2}{13{.}15}xx}{1-\text{etc.}}}}
\end{aligned}\]
\[\begin{aligned}
&1+\frac{12}{11}xx+\frac{12{.}14}{11{.}13}x^4{.}\quad{.}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{9{.}11}xx}{1+\cfrac{\frac2{11{.}13}xx}{1-{.}{.}{.}}}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{335b}\ArithmeticHead{328}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{3}
\noindent{\small[S. 59]}\par
\[\begin{aligned}
{}[P=]&1-\frac12[s^2]-\frac12{.}\frac14[s^4]-\frac{1{.}1{.}3}{2{.}4\ 6}[s^6]\\[.6em]
&\quad-\frac{1{.}1{.}3{.}5}{2\ 4{.}6{.}8}\bigl[s^8+{.}{.}{.}=\surd(1-s^2)\bigr]
\end{aligned}\]
\[{}[\alpha=]\frac{1{.}2}{1{.}3}[s^2]\]
\[\begin{aligned}
{}[Q=]&1+\frac12{.}\frac13[s^2]+\frac{1{.}3}{2{.}4}{.}\frac15[s^4]+\frac{1{.}2\ 5}{2{.}4{.}6}{.}\frac17[s^6]\\[.6em]
&\quad+\frac{1{.}3\ 5{.}7}{2{.}4{.}6{.}8}\frac19\left[s^8+{.}{.}{.}=\frac{\arcsin s}{s}\right]
\end{aligned}\]
\[{}[\beta=]\frac{1{.}2}{3{.}5}[s^2]\]
\[\begin{aligned}
{}[R=]&1+\frac12{.}\frac35[s^2]+\frac{1{.}3}{2{.}4}{.}\frac37[s^4]+\frac{1{.}3{.}5}{2{.}4{.}6}{.}\frac39[s^6]\\[.6em]
&\quad+\frac{1{.}3{.}5{.}7}{2{.}4{.}6{.}8}{.}\frac3{11}\left[s^8+{.}{.}{.}=\frac32\frac{\arcsin s-s\surd(1-s^2)}{s^3}\right]
\end{aligned}\]
\[{}[\gamma=]\frac{3{.}4}{5{.}7}[s^2]\]
\[\begin{aligned}
{}[S=]&1+\frac32{.}\frac37[s^2]+\frac{3{.}5}{2{.}4}{.}\frac{3{.}5}{7{.}9}[s^4]+\frac{3\ 5{.}7}{2{.}4\ 6}{.}\frac{3{.}5}{9{.}11}[s^6]\\[.6em]
&\quad+\frac{3{.}5{.}7{.}9}{2{.}4{.}6\ 8}{.}\frac{3{.}5}{11{.}13}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\[{}[\delta=]\frac{3{.}4}{7{.}9}[s^2]\]
\clearpage\SourceLeaf{336}\ArithmeticHead{329}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad I.}}
\[\begin{aligned}
{}[T=]&1+\frac32{.}\frac59[s^2]+\frac{3{.}5}{2{.}4}{.}\frac{5{.}7}{9{.}11}[s^4]+\frac{3{.}5{.}7}{2\ 4{.}6}{.}\frac{5{.}7}{11{.}13}[s^6]\\[.6em]
&\quad+\frac{3{.}5{.}7{.}9}{2{.}4{.}6{.}8}{.}\frac{5{.}7}{13{.}15}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\[{}[\varepsilon=]\frac{5{.}6}{9{.}11}[s^2]\]
\[\begin{aligned}
{}[U=]&1+\frac52{.}\frac5{11}[s^2]+\frac{5{.}7}{2{.}4}\frac{5{.}7}{11{.}13}[s^4]+\frac{5{.}7\ 9}{2{.}4{.}6}{.}\frac{5{.}7{.}9}{11{.}13{.}15}[s^6]\\[.6em]
&\quad+\frac{5{.}7{.}9{.}11}{2{.}4{.}6{.}8}{.}\frac{5{.}7{.}9}{13{.}15{.}17}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\begin{center}u.s.w.\end{center}
\noindent Also
\[\frac\varphi{\cos\varphi}=\cfrac{s}{1-\cfrac{\frac23ss}{1-\cfrac{\frac2{15}ss}{1-\cfrac{\frac{12}{35}ss}{1-\cfrac{\frac{12}{63}ss}{1-\cfrac{\frac{30}{99}ss}{1-\text{etc.}}}}}}}\]
\clearpage\NumberedItem{4}
\noindent{\small[S. 60]}\par
\begin{center}\textls[120]{Theorem.}\end{center}
{\small
\[\begin{aligned}
&\frac{1+\frac{a{.}b}{1\ c}x+\frac{a\ a+1}{1{.}2}{.}\frac{b{.}b+1}{c{.}c+1}xx\ \text{etc.}}{1+\frac{c-a{.}c-b}{1{.}c}x+\frac{c-a\ c+1-a}{1\ 2}{.}\frac{c-b\ c+1-b}{c\ c+1}xx\ \text{etc}}\\[.6em]
&\quad=(1-x)^{-a-b+c}.
\end{aligned}\]
}
\par\medskip\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\noindent{\small[S. 122]}\par
\begin{center}\textls[120]{Verwandlung.}\end{center}
\[\begin{aligned}
&\cfrac1{1-\cfrac{\frac{\alpha{.}\beta}{\gamma{.}\gamma+1}x}{1-\cfrac{\frac{\gamma+1-\alpha{.}\gamma+1-\beta}{\gamma+1{.}\gamma+2}x}{1-\cfrac{\frac{\alpha+1{.}\beta+1}{\gamma+2{.}\gamma+3}x}{1-{.}\quad{.}}}}}\\[1em]
&\quad=\frac{\gamma(\gamma-\alpha-\beta)}{\gamma-\alpha{.}\gamma-\beta}
+\cfrac{\frac{\alpha\beta}{\gamma-\alpha{.}\gamma-\beta}}{1-\cfrac{\frac{\gamma-\alpha\ \gamma-\beta}{\gamma{.}\gamma+1}x}{1-\cfrac{\frac{\alpha+1\ \beta+1}{\gamma+1{.}\gamma+2}x}{1-{.}{.}}}}
\end{aligned}\]
\par\medskip\noindent{\small X1.}\hfill42\par
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{337}\ArithmeticHead{330}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\bfseries BEMERKUNGEN.\end{center}
\par\indent Die hier zusammengestellten Aufzeichnungen stehen zerstreut zwischen astronomischen Rechnungen und Entwicklungen, mit denen aber nicht immer ein unmittelbarer Zusammenhang erkennbar ist. --- Die Funktion, von der der art. [1.] handelt, stimmt, von dem Faktor $\frac43$ abgesehen, mit der im art. 90 der \textit{Theoria motus} (1809) mit $X$ bezeichneten Funktion überein, siehe Werke VII (1906), S. 116, wo die hier angegebenen Reihen- und Kettenbruchentwicklungen auftreten, vergl. auch in der Abhandlung \textit{circa seriem} (1812), Werke III, S. 137. Das Verfahren, durch das hier der Kettenbruch aus der Reihe abgeleitet wird, ist das auf \textsc{Lambert}*) zurückgehende Divisionsverfahren, im wesentlichen also dasselbe, wie das im art. 12 der Abhandlung von 1812, Werke III, S. 134 im allgemeinen Falle angewandte. Die am Schluß des art. [1.] gegebene Entwicklung nach Potenzen von $\sin\frac12\varphi$ stimmt mit der Reihe $R$ des art. [3.] überein; wir sehen hier wieder durch das Divisionsverfahren:
\[Q-P=\alpha R,\quad R-Q=\beta S,\quad S-R=\gamma T,\quad T-S=\delta U,{.}{.}{.}\]
\noindent den Kettenbruch für $\frac\varphi{\cos\varphi}$ entstehen, wo man jetzt $s=\sin\varphi$ zu setzen hat. Dieser Kettenbruch steht auch in der Abhandlung von 1812, Werke III, S. 137, Gleich. [35]. Natürlich sind alle hier auftretenden Reihen besondere Fälle von $F(\alpha,\beta,\gamma,x)$. Das gleiche gilt von den Reihen des art. [2.]; in der Bezeichnung der Abhandlung von 1812, Werke III, S. 134, ist der erste Kettenbruch des art. [2.]:
\[\begin{aligned}
&G\left(\frac{12}2,2\ \frac{13}2,x^2\right),\\[.6em]
&\text{der zweite: }G\left(\frac{12}2,1,\frac{11}2,x^2\right),\\[.6em]
&\text{der dritte: }F\left(\frac{12}2,1,\frac{11}2,x^2\right);
\end{aligned}\]
\noindent vergl. die im Astronom. Jahrbuch für 1811, Werke VII (1906), S. 301 gegebenen Entwicklungen für $A$, ferner Werke III, S. 209. An der Hand von \textsc{Eulers} Abhandlung \textit{Specimen transformationis singularis serierum}, Nova Acta Acad. Petropol. \textbf{12} (1794) 1801, S. 58---70, fand \textsc{Gauss} auch den \textls[120]{allgemeinen Gesichtspunkt}\linebreak für die speziellen Entwicklungen der artt. [1.]---[3.]; aus dieser Abhandlung \textsc{Eulers} (\S\ 10, a. a. O. S. 61, 62) stammt das »Theorem« des art. [4.]. Die darauf folgende »Verwandlung«, die in den Bezeichnungen der Abhandlung \textit{circa seriem}
\[\begin{aligned}
G(\alpha,\gamma-\beta,\gamma,x)&=\frac{\gamma(\gamma-\alpha-\beta)}{(\gamma-\alpha)(\gamma-\beta)}\\[.6em]
&\quad+\frac{\alpha\beta}{(\gamma-\alpha)(\gamma-\beta)}G(\gamma-\alpha,\beta,\gamma,x)
\end{aligned}\]
\noindent autet, ergibt sich aus diesem \textsc{Euler}schen Theorem mit Hinzunahme der Relation (siehe Werke III, S. 133, Gl. [19])
\begin{equation}
\begin{aligned}
F(\alpha,\beta+1,\gamma+1,x)&=F(\alpha,\beta,\gamma,x)\\[.6em]
&\quad+\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,{.}\,F(\alpha+1,\beta+1,\gamma+2,x),
\end{aligned}\tag*{($\ast$)}
\end{equation}
\noindent aus der die Kettenbruchentwicklung für den Quotienten
\[G(\alpha,\beta,\gamma,x)=\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}\]
\par\Needspace{10\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Siehe J. H. \textsc{Lambert}, \textit{Mémoire sur quelques propriétés remarquables des quantités transcendantes circulaires et logarithmiques}, Histoire de l’Académie, Berlin (1761) 1768, Mémoires, S. 265; siehe besonders S. 268. Während \textsc{Lambert} für die von ihm betrachteten besonderen Fälle eine Untersuchung der Konvergenz der Kettenbrüche vornimmt, fehlt eine solche Untersuchung bei \textsc{Gauss}, vergl. dazu die Bemerkung zu der weiter unten folgenden Abhandlung [III.]. Es verdient noch hervorgehoben zu werden, daß \textsc{Gauss} in späterer Zeit auf diese \textsc{Lambert}sche Abhandlung ausdrücklich Bezug genommen hat, siehe die Fußnote Werke X~2, S. 62.\par}
\clearpage\SourceLeaf{338}\ArithmeticHead{331}{R}{{\scriptsize BEMERKUNGEN ZU $F(\alpha,\beta,\gamma,x)$, ABSCHNITT I.}}
\noindent folgt. \textsc{Gauss} hat also zu der Zeit, wo er jene »Verwandlung« ausführte, die Relation ($\ast$) und damit den Schlüssel für die ganze Theorie der Reihe $F(\alpha,\beta,\gamma,x)$ gekannt. Diese Zeit läßt sich mit ziemlicher Genauigkeit bestimmen. Auf S. 43---45 des Handbuchs 18, Bd, beginnt nämlich die Untersuchung über die Identität des Kometen von 1772 mit dem von 1805, indem dort die Beobachtungen des Kometen von 1772 neu reduziert und berechnet werden. Über diese Rechnung berichtet \textsc{Gauss} an \textsc{Olbers} am 3. Januar 1806, siehe \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 279. Andererseits finden sich auf S. 64ff. des Handbuchs Reduktionen von Beobachtungen der Pallas und Juno aus dem Februar 1806. Damit sind die Aufzeichnungen der artt. [1.]---[3.] und das »Theorem« von [4.] auf den Anfang des Jahres 1806 festgelegt. Aber auch die »Verwandlung« stammt aus dem ersten Drittel dieses Jahres, da die auf S. 147 des Handbuchs stehende algebraische Aufzeichnung (abgedruckt oben S. 112, art. [3.]) nach der Aufzeichnung Nr. 128 des \textit{Tagebuchs} aus den Monaten April---Mai 1806 herrührt.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\bigskip\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\NoSourceHead\SourceLeaf{339}
\SourceGroup{II}
\begin{center}\large\bfseries [ALLGEMEINES ÜBER DIE REIHE $F(\alpha,\beta,\gamma,x)$.]\end{center}
\HistoricCitation{[Aus Handbuch 18, Bd, Mathematische Brouillons, October 1805.]}
\NumberedItem{1}
\noindent{\small[S. 234]}\par
\par\indent Es sei
\[1+\frac{\alpha{.}\beta}{1{.}n}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}2{.}n{.}n+1}xx+{.}{.}{.}=\{\alpha,\beta,n\}=P\]
\begin{equation}
\{\alpha,\beta,n+1\}=\{\alpha,\beta,n\}-\frac{\alpha\beta x}{n{.}n+1}\{\alpha+1,\beta+1,n+2\},\tag*{1)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n\}=\{\alpha,\beta,n\}+\frac{\alpha x}{n}\{\alpha+1,\beta+1,n+1\},\tag*{2)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n+1\}=\{\alpha,\beta,n\}+\frac{\alpha(n-\beta)x}{n{.}n+1}\{\alpha+1,\beta+1,n+2\}.\tag*{3)}
\end{equation}
\noindent Also
\begin{equation}
(n-\beta)\{\alpha,\beta,n+1\}+\beta\{\alpha,\beta+1,n+1\}=n\{\alpha,\beta,n\},\tag*{4)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n\}=\{\alpha+1,\beta,n\}+\frac{(\alpha-\beta)x}{n}\{\alpha+1,\beta+1,n+1\},\tag*{5)}
\end{equation}
\begin{equation}
\beta\{\alpha,\beta+1,n\}=\alpha\{\alpha+1,\beta,n\}-(\alpha-\beta)\{\alpha,\beta,n\}.\quad\text{gut.}\tag*{6)}
\end{equation}
\NumberedItem{2}
\par\indent Wenn in der D[ifferential] G[leichung]
\[\begin{aligned}
&(x-xx)d^2P-(x-xx)\frac{dP\,d^2x}{dx}\\[.6em]
&\quad+\{\gamma-(\alpha+\beta+1)x\}\,dPdx-\alpha\beta Pdx^2\ [=0]
\end{aligned}\]
\noindent statt $[x]$
\clearpage\SourceLeaf{340}\ArithmeticHead{333}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\[x=\frac{t}{t-1}\]
\noindent subst[ituirt] wird, so erhält man[*)
\[\begin{aligned}
&(1-t)(t-t^2)ddP+(1-t)(\gamma+(\alpha+\beta-1-\gamma)t)\,dPdt\\[.4em]
&\quad+\alpha\beta Pdt^2=0.
\end{aligned}\]
\noindent Ferner ergibt sich für]
\[\begin{aligned}
x&=\frac{4t}{(1+t)^2},& dx&=\frac{4(1-t)dt}{(1+t)^3},\\[.7em]
ddx&=[-]\frac{8(2-t)dt^2}{(1+t)^4},& x-xx&=\frac{(1-t)^2[4t]}{(1+t)^4},
\end{aligned}\]
\[\begin{aligned}
&\frac{[4t](1-t)}{(1+t)^4}P''+\frac{[4t](4-2t)}{(1+t)^5}P'\\[.6em]
&\quad+\left\{\gamma-(\alpha+\beta+1)\frac{4t}{(1+t)^2}\right\}P'\frac4{(1+t)^3}
-\alpha\beta P\frac{16(1-t)}{(1+t)^6}\ [=0.]
\end{aligned}\]
\clearpage\NumberedItem{3}
\noindent{\small[S. 235]}\par
\[\frac{1+\frac{A{.}B+\beta}{1{.}C+\gamma}x+\frac{A{.}A+\alpha{.}B+\beta{.}B+2\beta}{1{.}2{.}C+\gamma{.}C+2\gamma}xx{.}{.}{.}}{1+\frac{A{.}B}{1{.}C}x+\frac{A{.}A+\alpha{.}B{.}B+\beta}{1{.}2{.}C{.}C+\gamma}xx{.}{.}{.}}\]
\[\begin{aligned}
&=\left\{\frac A\alpha,\ \frac B\beta,\ \frac C\gamma,\ \frac{\alpha\beta x}\gamma\right\}\ [=]\\[.8em]
&\quad\cfrac1{1-\cfrac{\frac{A{.}\beta C-\gamma B}{C{.}C+\gamma}x}{1-\cfrac{\frac{B+\beta{.}\alpha C+\alpha\gamma-A\gamma}{C+\gamma{.}C+2\gamma}x}{1-\cfrac{\frac{A+\alpha{.}\beta C+\beta\gamma-\gamma B}{C{.}C+\gamma}x}{\text{etc.}}}}}
\end{aligned}\]
\[C=1,\quad\gamma=0\]
\[\begin{aligned}
&\cfrac1{1-\cfrac{A\beta x}{1-\cfrac{(B+\beta)\alpha x}{1-\cfrac{(A+\alpha)\beta x}{1-\cfrac{(B+2\beta)\alpha x}{\begin{array}{@{}l@{}}{.}\\[-.5em]\kern.3em{.}\\[-.5em]\kern.6em{.}\\[-.5em]\kern.9em{.}\end{array}}}}}}\\[.8em]
&\quad=\frac{1+A(B+\beta)x+{.}{.}{.}}{1+ABx+{.}\quad{.}}
\end{aligned}\]
\[\operatorname{tang}[\varphi]=\cfrac\varphi{1-\cfrac{\frac{\varphi\varphi}3}{1-\cfrac{\frac{\varphi\varphi}{15}}{\text{etc.}}}}\]
\par\Needspace{5\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In der Handschrift ist diese Transformation nicht ganz durchgeführt; das Ergebnis ist deshalb nach Werke III, S. 218 ergänzt.]\par}
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{341}\ArithmeticHead{334}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{4}
\noindent{\small[S. 244]}\par
\[\begin{aligned}
\Pi\,0{,}2&=x\\
\Pi\,0{,}4&=y\\
\Pi\,0{,}6&=0{,}24\pi:y\sin72^0\\
\Pi\,0{,}8&=0{,}16\pi:x\sin36^0\\
\Pi\,9&=10{.}189{.}192\\
\Pi\,9{,}2&=x{.}1066{.}1023{.}966{.}768:10^9\\
\Pi\,9{,}4&=y{.}192^3{.}329{.}561{.}777\\
\Pi\,9{,}6&=\pi{.}96^4{.}462{.}988{.}989:y\sin72^0\\
\Pi\,9{,}8&=\pi{.}672^3{.}528{.}493{.}494:x\sin36^0\\
\Pi\,10{,}0&=100{.}189{.}192.
\end{aligned}\]
\par\indent [Die Logarithmen werden auf 12 Dezimalstellen gerechnet mit Benutzung der Werte:]
\[\begin{aligned}
[\log_{10}]\,x\;&{.}\;{.}\;{.}\;9{,}962922504818,\\
{}[\log_{10}]\,y\;&{.}\;{.}\;{.}\;9{,}948052773504,
\end{aligned}\]
\noindent [die aber (vergl. Werke III, S. 161) von der 9. Ziffer an unrichtig sind.]
\par\indent Invenimus autem
\[\begin{aligned}
F(-\tfrac15,-\tfrac15,10,1)&=1{,}0041288636
=\frac{\Pi9{.}\Pi9{,}4}{\Pi9{,}2{.}\Pi9{,}2}\\[.8em]
F(-\tfrac15,-\tfrac15,10\tfrac15,1)&=1{,}0040454154
=\frac{\Pi9{,}2{.}\Pi9{,}6}{\Pi9{,}4{.}\Pi9{,}4}\\[.8em]
F(\tfrac15,\tfrac15,11,1)&=1{,}0038882487
=\left[\frac{\Pi10{.}\Pi9{,}6}{\Pi9{,}8{.}\Pi9{,}8}\right].
\end{aligned}\]
\begin{center}\rule{.22\linewidth}{.4pt}\end{center}
\[\begin{aligned}
\Lambda z&=\log1+\log2+\log3+{.}{.}{.}+\log k+z\log k\\
&\quad-\log(z+1)-\log(z+2)-{.}{.}{.}-\log(z+k)\\[.8em]
\Lambda'z&=-\frac1{z+1}-\frac1{z+2}-\frac1{z+3}-{.}{.}{.}-\frac1{z+k}+\log k\\[.8em]
\Lambda''z&=\frac1{(z+1)^2}+\frac1{(z+2)^2}+\frac1{(z+3)^2}+\text{etc.}\\[.8em]
\Lambda'''z&=-\frac2{(z+1)^3}-\frac2{(z+2)^3}-\frac2{(z+3)^3}-{.}{.}{.}
\end{aligned}\]
\begin{center}etc.\end{center}
\clearpage\SourceLeaf{342}\ArithmeticHead{335}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\[\begin{aligned}
\Lambda(z+\omega)&=\Lambda z+\omega\left(1+\frac12+\frac13+\text{etc.}+\frac1z-0{,}[57721\;{.}\;{.}\;{.}]\right)\\[.8em]
&\quad+\frac12\omega\omega\left(\frac1{(z+1)^2}+\frac1{(z+2)^2}+\frac1{(z+3)^2}+\text{etc.}\right)\\[.8em]
&\quad-\frac13\omega^3\left(\frac1{(z+1)^3}+\frac1{(z+2)^3}+\frac1{(z+3)^3}+\text{etc.}\right)\\[.8em]
&\quad+\frac14\omega^4\left(\frac1{z+1)^4}+\frac1{(z+2)^4}+\frac1{(z+3)^4}+\text{etc.}\right)
\end{aligned}\]
\[ {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.} \]
\noindent [Auf S. 245 folgt eine Tafel der Werte von $\log_{10}\Pi z$ für die Werte von $z$ von $9{,}20$ bis zu $10{,}20$, fortschreitend um je $0{,}02$; die Tafel ist auf 10 Dezimalstellen gerechnet, aber mit Benutzung der ungenauen Werte von $\log x$ und $\log y$.]
\clearpage
\endgroup

\begingroup
\clearpage\ArithmeticHead{335}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\NumberedItem{5}
\noindent{\small[S. 246]}\par
\begin{center}\textls[120]{Berechnung von} $\displaystyle\log\varpi\left[=\log_{10}\int_0^1\frac{dx}{\surd(1-x^4)}\right]$\end{center}
\[\begin{aligned}
[\varpi=]\;&1{,}31102877714605987\\
{}[3\varpi=]\;&3{,}93308633143817961
\end{aligned}\]
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{r}
983\,271\,582\,859\,544\,902\\
15\,732\,345\,325\,752\,718\\
983\,271\,582\,859\,545\\ \hline
999\,987\,199\,768\,157\,165\\
9\,999\,871\,997\,682\\
2\,999\,961\,599\,305\\ \hline
1{,}000\,000\,199\,601\,754\,152
\end{array}\]
\clearpage
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{@{}r@{\;}r@{\qquad}r@{}}
[2\log_{10}e=0{,}]&86\,858\,896\,380\,650\,365&\\
&173\,717\,792\,761\,301&\\ \cline{2-2}
&86\,685\,178\,587\,889\,064&\\
&760\,015\,343\,33\phantom{0}&\\
&1\,737\,177\,927&\\
&65\,144\phantom{000}&\\
&869\phantom{000}&866\,859\,404\,064\\ \cline{2-2}
&86\,685\,940\,406\,423\phantom{000}&1\,733\,718\,808\\ \cline{3-3}
&8\,651\,333\phantom{000}&865\,125\,685\,256\\ \cline{2-2}
&[86\,685\,931\,755\,090]\phantom{000}&758\phantom{000}\\ \cline{3-3}
&&[865\,133\,26]\phantom{000}
\end{array}\]
\clearpage\SourceLeaf{343}\ArithmeticHead{336}{L}{ANALYSIS.\quad NACHLASS.}
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{@{}r@{\;}rrrr@{}}
339\;{.}\;{.}\;{.}&2{,}53019&96982&03082&16009\\
{}[225]\;{.}\;{.}\;{.}&2{,}35218&25181&11362&48416\\ \cline{2-5}
&4{,}88238&22163&14444&64425\\
&0&56457&91567&17660\\ \cline{2-5}
&88238&78621&06011&82085\\
&&866&85931&75509\\ \cline{2-5}
\log\varpi=&0{,}11761&22245&79919&93424\\
\multicolumn{4}{@{}l}{\text{eine scharfe Rechnung gab}}&94762
\end{array}\]
\begin{center}\rule{.22\linewidth}{.4pt}\end{center}
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{@{}r@{\quad}rrrrrr@{}}
\varpi\;{.}\;{.}\;{.}&0{,}11761&22245&79919&94586&18858&564\\
\surd\pi\;{.}\;{.}\;{.}&0{,}24857&49363&47066&92717&56368&\\[1em]
\pi^{\frac14}\varpi^{\frac12}&0{,}18309&35804&63493&43651&87610&\\
\overset{\scriptscriptstyle4}{\surd}8&0{,}22577&24967&47985&89641&03042&\\ \cline{2-6}
\Pi\,0{,}25&9{,}95732&10837&15507&54010&84568&\\[.5em]
\left[\frac{\surd\pi}{\varpi}\right]&0{,}13096&27117&67146&98131&37517&\\[.5em] \cline{2-6}
\Pi-0{,}25&0{,}08828&37954&82654&52142&22085&\\
0{,}75&9{,}87506&12633&91700&04686&75501&\\ \cline{2-6}
\Pi\,0{,}75&9{,}96334&50588&74354&56828&97586&
\end{array}\]
\[ {.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.} \]
\noindent [Es folgt durch wiederholte Anwendung desselben Verfahrens die Berechnung der Logarithmen von $\Pi\,1{,}75$, $\Pi\,2{,}75$, $ {.}\;{.}\;{.}\;\Pi\,11{,}75$ auf je 20 Dezimalstellen. Dann von $\Pi\frac14$ ausgehend die Berechnung der Logarithmen von $\Pi\,1{,}25$, $\Pi\,2{,}25$, $ {.}\;{.}\;{.}\;\Pi\,12{,}25$.]
\par\bigskip\noindent{\small[S. 247]}\par
\[\Pi\,7{,}5=\frac{1001{.}8100}{1024}\,\surd\pi\]
\[\GaussNewcommand{\arraystretch}{1.25}\begin{array}{@{}r@{\quad}rrrr@{}}
\frac{1001}{1024}&9{,}99013&41208&39506&68853\\[.5em]
{}[8100]&3{,}90848&50188&78649&74918\\ \cline{2-5}
&3{,}89861&91397&18156&43771\\
{}[\surd\pi]&0{,}24857&49363&47066&92718\\ \cline{2-5}
\Pi\,7{,}5&4{,}14719&40760&65223&36489
\end{array}\]
\clearpage\SourceLeaf{344}\ArithmeticHead{337}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\noindent [Es folgt die Berechnung der Logarithmen von $\Pi\,8{,}5$, $\Pi\,9{,}5$, $\Pi\,10{,}5$, $\Pi\,11{,}5$ dann von $\Pi\,8{,}25$ bis zu $\Pi\,13{,}00$, fortschreitend je um $0{,}25$, alles auf 20 Dezimalstellen.]
\endgroup

\begingroup
\ArithmeticHead{337}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\begin{center}\bfseries BEMERKUNGEN.\end{center}
\par\indent Die in den artt. [1.]---[3] wiedergegebenen Aufzeichnungen folgen in dem Handbuch 18, Bd, unmittelbar auf die Werke III, S. 446---460 abgedruckte Abhandlung, die die Seiten 221---233 des Handbuchs füllt.
Nach der Nr. 140 des \textit{Tagebuchs} ist diese Abhandlung auf Juni 1809 zu datieren; damit befindet sich auch in Übereinstimmung, daß am Ende der S. 220 des Handbuchs (vergl. die Bemerkung von \textsc{Schering}, Werke III, S. 494) die Bemerkung steht: »Geendigt den 28. April 1809.«
\par\indent Unsere artt. [1.]---[3.] sind also um die Mitte des Jahres 1809 niedergeschrieben. --- Die Gleichungen 1), 2), 3) des art. [1.] sind Beziehungen zwischen \textls[120]{verwandten Reihen}*), die den Gleichungen [16], [17], [19] der Abhandlung \textit{circa seriem} Werke III, S. 133 entsprechen.
Die im art. [2.] angegebene Differentialgleichung steht schon auf S. 46, 47 der 1803 begonnenen Scheda Am, wo auch die allgemeine Reihe mit $\alpha,\beta,\gamma$ auftritt; die beiden im art. [2.] vorgenommenen Transformationen finden sich auch Werke III, S. 217 bezw. 224 aus dem Nachlaß abgedruckt.
Der Zweck der im art. [4.] eingeführten Verallgemeinerung erhellt aus dem Beispiel $C=1$, $\gamma=0$.
Zu den numerischen Angaben der artt. [4.] und [5.], die auch aus dem Jahre 1809 stammen dürften, ist folgendes zu bemerken. Den ersten Gleichungen des art. [4.] für $\Pi\,0{,}6$ und $\Pi\,0{,}8$ liegt die Formel
\[\Pi z\,{.}\,\Pi(1-z)=\frac{z(1-z)\pi}{\sin z\pi},\]
\noindent Werke III, S. 148, zu Grunde.
Die mit $\Lambda z$ bezeichnete Größe ist der Logarithmus der im art. 18. der Abhandlung \textit{circa seriem}, Werke III, S. 144 Gleichung [38] erklärten Funktion $\Pi(k,z)$.
Zur der Formel für $\Lambda(z+\omega)$ vergleiche man die Gleichung [60] derselben Abhandlung, a. a. O. S. 153; der Koeffizient von $\omega$ auf der rechten Seite unserer Formel ist nach Gleichung [67], Werke III, S. 154, nichts anderes als $\Psi z$, die Zahl, deren Mantisse in der Handschrift nicht angegeben ist, soll die \textsc{Euler-Mascheroni}sche Konstante sein.
Im art. [5.] bedeutet $\varpi$ die Hälfte der in den Arbeiten über lemniskatische Funktionen ebenso bezeichneten Größe, der dafür angegebene numerische Wert ist der \textsc{Stirling}sche, vergl oben S. 145; von dem hier berechneten Wert von $\log_{10}\varpi$ weicht der Werke III, S. 414 (aus Scheda Aa, S. 3 stammend) angegebene von der 9. Dezimalstelle an ab.
Bei der Berechnung von $\log_{10}\Pi\frac14$ wird die Formel
\[\Pi\frac14=\sqrt[4]{\frac18\pi\varpi^2},\]
\noindent bei der von $\log_{10}\Pi(-\frac14)$ die Formel
\[\Pi(-\frac14)=\Pi\frac14\mathbin{\cdot}\frac{\surd\pi}{\varpi}\]
\noindent benutzt, vergl. Werke III, S. 150. Die Werte von $\log_{10}\Pi\frac14$ und $\log_{10}\Pi\frac34$ sind auf 20 Dezimalstellen auch in der Tafel Werke III, S. 161 enthalten.
Weiterhin kommt allemal die Formel
\[\Pi(z+n)=\Pi z\,{.}\,(z+1)(z+2){.}{.}{.}(z+n)\]
\noindent Werke III, S. 146, Gl. 45 zur Anwendung.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\Needspace{6\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Diese Verdeutschung für \textls[120]{series contiguae} schlägt \textsc{Gauss} selbst in der Anzeige der Abhandlung \textit{circa seriem} vor, siehe Werke III, S. 199.\par}
\ClosingRule
\par\bigskip\noindent{\small\tikz[baseline=0pt,x=1em,y=1em]{\draw[line width=.45pt] (0,.75)--(.5,0); \draw[line width=.45pt] (.25,.375)--(0,0);}\,1.}\hfill 43
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\NoSourceHead\SourceLeaf{345}
\SourceGroup{III}
\begin{center}\large\bfseries EINIGES ÜBER DIE UNENDLICHE REIHE\end{center}
\[\begin{aligned}
&1+\frac{\alpha{.}\beta}{1{.}\gamma}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}2{.}\gamma{.}\gamma+1}xx\\[.5em]
&\quad+\frac{\alpha{.}\alpha+1{.}\alpha+2{.}\beta{.}\beta+1{.}\beta+2}{1{.}2{.}3{.}\gamma{.}\gamma+1{.}\gamma+2}x^3{.}{.}{.}{.}
\end{aligned}\]
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik,\\Angefangen im May 1809.]}
\NumberedItem{1}
\noindent{\small[S. 36]}\par
\par\indent Wir bezeichnen den Werth dieser Reihe, welche stets convergirt, wenn $x$ kleiner ist als 1, durch das Zeichen $F(\alpha,\beta,\gamma)$, so wie die davon derivirte Function oder $\frac{dF(\alpha,\beta,\gamma)}{dx}$ durch $F'(\alpha,\beta,\gamma)$. Wir haben also sofort
\begin{equation}
F'(\alpha,\beta,\gamma)=\frac{\alpha\beta}{\gamma}F(\alpha+1,\beta+1,\gamma+1).\tag*{(1)}
\end{equation}
\par\indent Die Coefficienten von $x^r$ verhalten sich bei den drei Functionen
\[F(\alpha,\beta,\gamma),\quad xF'(\alpha,\beta,\gamma),\quad F(\alpha+1,\beta,\gamma)\]
\noindent offenbar wie
\[1,\qquad r,\qquad \frac{\alpha+r}{\alpha}\mathpunct{\raisebox{.45ex}{.}}\]
\noindent Wir schliessen hieraus
\begin{equation}
F(\alpha+1,\beta,\gamma)=F(\alpha,\beta,\gamma)+\frac{x}{\alpha}F'(\alpha,\beta,\gamma)\tag*{(2)}
\end{equation}
\noindent und auf ähnliche Art
\begin{equation}
F(\alpha,\beta+1,\gamma)=F(\alpha,\beta,\gamma)+\frac{x}{\beta}F'(\alpha,\beta,\gamma).\tag*{(3)}
\end{equation}
\clearpage\SourceLeaf{346}\ArithmeticHead{339}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\noindent Hingegen werden sich die Coefficienten derselben Potenz von $x$ in $F'(\alpha,\beta,\gamma)$ und $F'(\alpha+1,\beta,\gamma)$ noch wie
\[\frac{\alpha+r{.}\beta+r}{\gamma+r}\quad\text{und}\quad\frac{(\alpha+r+1)(\alpha+r)(\beta+r)}{\alpha(\gamma+r)}\]
\noindent und der von $xF'(\alpha+1,\beta,\gamma)$ wie $\frac{(\alpha+r)r}{\alpha}$ verhalten. Der Coefficient in
\[(1-x)F'(\alpha+1,\beta,\gamma)\]
\noindent verhält sich also wie
\[\frac{(\alpha+r)(\alpha\beta+\beta+(\alpha+\beta-\gamma+1)r)}{\alpha(\gamma+r)},\]
\noindent folglich der in
\[(\alpha+1-\gamma)F'(\alpha,\beta,\gamma)-\alpha(1-x)F'(\alpha+1,\beta,\gamma)\]
\noindent wie $-\beta(\alpha+r)$. Wir haben also
\par\smallskip\noindent{\small[S. 37]}\par
\begin{equation}
F'(\alpha+1,\beta,\gamma)=\frac{\beta}{1-x}F(\alpha,\beta,\gamma)+\frac{\alpha-\gamma+1+\beta x}{\alpha(1-x)}F'(\alpha,\beta,\gamma)\tag*{(4)}
\end{equation}
\noindent und eben so ist offenbar
\begin{equation}
F'(\alpha,\beta+1,\gamma)=\frac{\alpha}{1-x}F(\alpha,\beta,\gamma)+\frac{\beta-\gamma+1+\alpha x}{\beta(1-x)}F'(\alpha,\beta,\gamma).\tag*{(5)}
\end{equation}
\noindent Aus der Verbindung von (2) und (4) schliessen wir ferner
\begin{equation}
F(\alpha-1,\beta,\gamma)=\frac{\alpha-\gamma+\beta x}{\alpha-\gamma}F(\alpha,\beta,\gamma)-\frac{x-xx}{\alpha-\gamma}F'(\alpha,\beta,\gamma)\tag*{(6)}
\end{equation}
\noindent und eben so
\begin{equation}
F(\alpha,\beta-1,\gamma)=\frac{\beta-\gamma+\alpha x}{\beta-\gamma}F(\alpha,\beta,\gamma)-\frac{x-xx}{\beta-\gamma}F'(\alpha,\beta,\gamma),\tag*{(7)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta,\gamma)=-\frac{(\alpha-1)\beta}{\alpha-\gamma}F(\alpha,\beta,\gamma)+\frac{(\alpha-1)(1-x)}{\alpha-\gamma}F'(\alpha,\beta,\gamma),\tag*{(8)}
\end{equation}
\begin{equation}
F'(\alpha,\beta-1,\gamma)=-\frac{(\beta-1)\alpha}{\beta-\gamma}F(\alpha,\beta,\gamma)+\frac{(\beta-1)(1-x)}{\beta-\gamma}F'(\alpha,\beta,\gamma).\tag*{(9)}
\end{equation}
\par\indent Hieraus ist klar, dass man aus $F(\alpha,\beta,\gamma)$ und $F'(\alpha,\beta,\gamma)$ allgemein
\[F(\alpha+k,\beta+l,\gamma)\quad\text{und}\quad F'(\alpha+k,\beta+l,\gamma)\]
\noindent für jede ganze Werthe von $k$ und $l$, sie mögen positiv oder negativ seyn, rational ableiten kann.
\par\bigskip\noindent\hfill 43\textsuperscript{*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{347}\ArithmeticHead{340}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\par\indent Der Coefficient von $x^r$ in $F(\alpha,\beta,\gamma-1)$ verhält sich wie $\frac{\gamma-1+r}{\gamma-1}$, daher wird
\begin{equation}
F(\alpha,\beta,\gamma-1)=F(\alpha,\beta,\gamma)+\frac{x}{\gamma-1}F'(\alpha,\beta,\gamma).\tag*{(10)}
\end{equation}
\noindent Endlich sind die Coefficienten in $xF'(\alpha,\beta,\gamma-1)$ und $F'(\alpha,\beta,\gamma-1)$ proportional den Zahlen
\[\frac{r(\gamma-1+r)}{\gamma-1}\quad\text{und}\quad\frac{(\alpha+r)(\beta+r)}{\gamma-1},\]
\noindent folglich der Coefficient in $(1-x)F'(\alpha,\beta,\gamma-1)$ proportional
\[\frac{\alpha\beta+(\alpha+\beta+1-\gamma)r}{\gamma-1},\]
\noindent also
\begin{equation}
F'(\alpha,\beta,\gamma-1)=\frac{\alpha\beta}{(\gamma-1)(1-x)}F(\alpha,\beta,\gamma)+\frac{(\alpha+\beta+1-\gamma)x}{(\gamma-1)(1-x)}F'(\alpha,\beta,\gamma).\tag*{(11)}
\end{equation}
\noindent Aus der Verbindung der Gleichungen (10) und (11) folgt endlich
\begin{equation}
F(\alpha,\beta,\gamma+1)=-\frac{(\alpha+\beta-\gamma)\gamma}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(12)}
\end{equation}
\begin{equation}
F'(\alpha,\beta,\gamma+1)=\frac{\alpha\beta\gamma}{(\alpha-\gamma)(\beta-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma\gamma(1-x)}{(\alpha-\gamma)(\beta-\gamma)x}F'(\alpha,\beta,\gamma).\tag*{(13)}
\end{equation}
\par\smallskip\noindent{\small[S. 38]}\par
\par\indent Man sieht also, dass nun aus $F(\alpha,\beta,\gamma)$ und $F'(\alpha,\beta,\gamma)$ allgemein $F(\alpha',\beta',\gamma')$ und $F'(\alpha',\beta',\gamma')$ rational abgeleitet werden kann, wenn
\[\alpha'-\alpha,\quad\beta'-\beta,\quad\gamma'-\gamma\]
\noindent ganze Zahlen sind.
\par\indent Die bei der Ableitung dieser Lehrsätze gebrauchten Relationen zwischen den Coefficienten stellt folgendes Tableau dar:
\clearpage\SourceLeaf{348}\ArithmeticHead{341}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begingroup\GaussNewcommand{\arraystretch}{1.45}
\[\begin{array}{@{}l|c|c@{}}
\hline\hline
&\multicolumn{2}{c}{\text{Coefficient von}}\\\cline{2-3}
\text{In}&x^{r-1}&x^r\\\hline\hline
F(\alpha,\beta,\gamma)&&C\\[.7em]
F'(\alpha,\beta,\gamma)&Cr&\dfrac{C(r+\alpha)(r+\beta)}{r+\gamma}\\[.9em]
F(\alpha+1,\beta,\gamma)&&\dfrac{C(r+\alpha)}{\alpha}\\[.9em]
F'(\alpha+1,\beta,\gamma)&\dfrac{Cr(r+\alpha)}{\alpha}&\dfrac{Cr+\alpha)(r+\alpha+1)(r+\beta)}{\alpha(r+\gamma)}\\[.9em]
F(\alpha,\beta,\gamma-1)&&\dfrac{C(r+\gamma-1)}{\gamma-1}\\[.9em]
F'(\alpha,\beta,\gamma-1)&\dfrac{Cr(r+\gamma-1)}{\gamma-1}&\dfrac{C(r+\alpha)(r+\beta)}{\gamma-1}
\end{array}\]
\endgroup
\par\indent Aus der Verbindung der vorhergehenden Formeln, oder wenn man lieber will, auf ähnliche Art wie diese gefunden sind, ergeben sich noch folgende:
\begin{equation}
F(\alpha+1,\beta,\gamma+1)=-\frac{\gamma}{\beta-\gamma}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{\alpha(\beta-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(14)}
\end{equation}
\begin{equation}
F(\alpha,\beta+1,\gamma+1)=-\frac{\gamma}{\alpha-\gamma}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{\beta(\alpha-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(15)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta,\gamma+1)=\frac{\beta\gamma}{(\beta-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-\beta x)}{\alpha(\beta-\gamma)x}F'(\alpha,\beta,\gamma),\tag*{(16)}
\end{equation}
\par\smallskip\noindent{\small[S. 39]}\par
\begin{equation}
F'(\alpha,\beta+1,\gamma+1)=\frac{\alpha\gamma}{(\alpha-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-\alpha x)}{\beta(\alpha-\gamma)x}F'(\alpha,\beta,\gamma),\tag*{(17)}
\end{equation}
\begin{equation}
F(\alpha-1,\beta,\gamma-1)=\frac{\gamma-1-\beta x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x-xx}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(18)}
\end{equation}
\begin{equation}
F(\alpha,\beta-1,\gamma-1)=\frac{\gamma-1-\alpha x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x-xx}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(19)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta,\gamma-1)=\frac{(\alpha-1)\beta}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{(\alpha-1)x}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(20)}
\end{equation}
\begin{equation}
F'(\alpha,\beta-1,\gamma-1)=\frac{\alpha(\beta-1)}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{(\beta-1)x}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(21)}
\end{equation}
\begin{equation}
F(\alpha+1,\beta+1,\gamma)=\left[\frac{1}{1-x}F(\alpha,\beta,\gamma)+\frac{x(\alpha+\beta-\gamma+1)}{\alpha\beta(1-x)}F'(\alpha,\beta,\gamma)\right],\tag*{(22)}
\end{equation}
\begin{equation}
\begin{aligned}
&F'(\alpha+1,\beta+1,\gamma)=\Biggl[\frac{\beta+\alpha-\gamma+2}{(1-x)^2}F(\alpha,\beta,\gamma)\\[.7em]
&\quad+\frac{\alpha\beta(1-x)+(\alpha+\beta-\gamma+1)(\gamma+1-(\alpha+\beta+1)x)}{\alpha\beta(1-x)^2}F'(\alpha,\beta,\gamma)\Biggr].
\end{aligned}\tag*{(23)}
\end{equation}
\clearpage\SourceLeaf{349}\ArithmeticHead{342}{L}{ANALYSIS.\quad NACHLASS.}
\begin{equation}
\begin{aligned}
&F(\alpha-1,\beta-1,\gamma)=\Biggl[\\[.5em]
&\quad\frac{(\alpha-\gamma)(\beta-\gamma)+(\alpha(\alpha-\gamma)+(\beta+\alpha-\gamma)(\beta-1))x}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)\\[.7em]
&\quad-\frac{x(1-x)(\alpha+\beta-\gamma-1)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma)\Biggr],
\end{aligned}\tag*{(24)}
\end{equation}
\begin{equation}
\begin{aligned}
&F'(\alpha-1,\beta-1,\gamma)=\Biggl[\frac{(\gamma-\alpha-\beta)(\alpha-1)(\beta-1)}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)\\[.7em]
&\quad+\frac{(\alpha-1)(\beta-1)(1-x)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma)\Biggr],
\end{aligned}\tag*{(25)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta+1,\gamma+1)=\frac{\gamma}{\alpha\beta}F'(\alpha,\beta,\gamma),\tag*{(26)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta+1,\gamma+1)=\frac{\gamma}{x-xx}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-(\alpha+\beta+1)x)}{\alpha\beta(x-xx)}F'(\alpha,\beta,\gamma),\tag*{(27)}
\end{equation}
\begin{equation}
F(\alpha-1,\beta-1,\gamma-1)=\left[\frac{\gamma-1-(\alpha+\beta-1)x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x(1-x)}{\gamma-1}F'(\alpha,\beta,\gamma)\right],\tag*{(28)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta-1,\gamma-1)=\frac{(\alpha-1)(\beta-1)}{\gamma-1}F(\alpha,\beta,\gamma).{}^{\text{*)}}\tag*{(29)}
\end{equation}
\par\Needspace{4\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) \textit{Das bisherige bekannt gemacht Comment. Recent. Soc. Gott. T. II} [, Werke III, S. 123].\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{342}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{3}
\par\indent Aus der Verbindung der Gleichungen (1) und (27) folgt nun leicht, wenn man die zweite derivirte Function durch $F''(\alpha,\beta,\gamma)$ bezeichnet
\begin{equation}
\alpha\beta F(\alpha,\beta,\gamma)-(\gamma-(\alpha+\beta+1)x)F'(\alpha,\beta,\gamma)-(x-xx)F''(\alpha,\beta,\gamma)=0.\tag*{(30)}
\end{equation}
\par\indent Es sei $P$ der Werth von $F(\alpha,\beta,\gamma)$ und $Q$ der Werth derselben Function, wenn man für $x$, $1-x$ setzt. Man hat dann:
\[\begin{aligned}
\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.7em]
\alpha\beta Q-(\alpha+\beta+1-\gamma-(\alpha+\beta+1)x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0,
\end{aligned}\]
\noindent also, für den Fall, wo $2\gamma=\alpha+\beta+1$ ist, welcher eine besondere Aufmerksamkeit verdient,
\par\smallskip\noindent{\small[S. 40]}\par
\[\begin{aligned}
\alpha\beta P-\gamma(1-2x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.7em]
\alpha\beta Q-\gamma(1-2x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0.
\end{aligned}\]
\noindent Hieraus folgt
\clearpage\SourceLeaf{350}\ArithmeticHead{343}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[-\frac{\gamma(1-2x)dx}{x-xx}=\frac{Qd^2P-Pd^2Q}{QdP-PdQ},\]
\noindent also
\begin{equation}
Q\frac{dP}{dx}-P\frac{dQ}{dx}=A(x-xx)^{-\gamma},\tag*{(31)}
\end{equation}
\noindent wo $A$ eine Constante ist, deren Werth weiterhin zu
\[\frac{\alpha{.}\beta{.}\alpha+1{.}\beta+1{.}\alpha+2{.}\beta+2}{\gamma{.}\gamma{.}\gamma+1{.}\gamma+1{.}\gamma+2}\mathpunct{\raisebox{.4ex}{.\,.\,.}}\]
\noindent bestimmt wird. Also z.\,B. für $\alpha=\frac12$, $\beta=\frac12$, $\gamma=1$
\[A=\frac14\cdot\frac98\cdot\frac{25}{24}\cdot\frac{49}{48}\mathpunct{\raisebox{.4ex}{.\,.\,.}}=\frac1\pi\mathpunct{\raisebox{.35ex}{.}}\]
\noindent Dieselbe kann auch allgemein durch
\[\begin{aligned}
&\frac{\alpha\beta}{\gamma}\Biggl(1+\frac{\gamma-\alpha{.}\gamma-\beta}{1{.}\gamma+1}\\[.7em]
&\qquad+\frac{\gamma-\alpha{.}\gamma+1-\alpha{.}\gamma-\beta{.}\gamma+1-\beta}{1{.}2{.}\gamma+1{.}\gamma+2}+\text{etc.}\Biggr)
\end{aligned}\]
\noindent vorgestellt werden.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{343}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{4}
Eine der merkwürdigsten Relationen finden wir auf folgende Art: Man setze
\[P=P'(1-x)^\mu,\]
\noindent so wird die Differentialgleichung
\[
\begin{aligned}
&\left(\alpha\beta+\frac{\mu(\gamma-(\alpha+\beta+\mu)x)}{1-x}\right)P'\\
&\quad -(\gamma-(\alpha+\beta+2\mu+1)x)\frac{dP'}{dx}-(x-xx)\frac{d^2P'}{dx^2}=0.
\end{aligned}
\]
\noindent Man setze $\mu=\gamma-\alpha-\beta$, so wird diese Gleichung
\[
\begin{aligned}
&(\gamma-\alpha)(\gamma-\beta)P'-(\gamma-(2\gamma-\alpha-\beta+1)x)\frac{dP'}{dx}\\
&\quad -(x-xx)\frac{d^2P'}{dx^2}=0,
\end{aligned}
\]
\noindent woraus leicht folgt
\[P'=F(\gamma-\alpha,\gamma-\beta,\gamma),\]
\noindent also
\begin{equation}
F(\alpha,\beta,\gamma)=(1-x)^{-\alpha-\beta+\gamma}F(\gamma-\alpha,\gamma-\beta,\gamma).
\tag*{(32)}
\end{equation}
\clearpage\SourceLeaf{351}\ArithmeticHead{344}{L}{ANALYSIS.\quad NACHLASS.}
Zur Verwandlung unserer Functionen oder ihrer Verhältnisse in continuirliche Brüche sind folgende Relationen brauchbar:
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=-\frac{\alpha\beta x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(33)}
\end{equation}
\begin{equation}
F(\alpha,\beta+1,\gamma)-F(\alpha,\beta,\gamma)=\frac{\alpha x}{\gamma}F(\alpha+1,\beta+1,\gamma+1),
\tag*{(34)}
\end{equation}
\begin{equation}
F(\alpha+1,\beta,\gamma)-F(\alpha,\beta,\gamma)=\frac{\beta x}{\gamma}F(\alpha+1,\beta+1,\gamma+1),\text{[*)]}
\tag*{(35)}
\end{equation}
\noindent {\small [S. 41]}
\begin{equation}
\begin{aligned}
&F(\alpha,\beta+1,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{\alpha(\gamma-\beta)x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(36)}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha+1,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{\beta(\gamma-\alpha)x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(37)}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha-1,\beta+1,\gamma)-F(\alpha+1,\beta-1,\gamma)\\
&\quad=\frac{(\alpha-\beta)x}{\gamma}F(\alpha+1,\beta+1,\gamma+1).
\end{aligned}\tag*{(38)}
\end{equation}

Aus der Verbindung von (36) und (37) folgt
\begin{equation}
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}
=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\alpha(\gamma-\beta)x}{\gamma{.}\gamma+1}}
 {1-\cfrac[l]{\dfrac{(\beta+1)(\gamma+1-\alpha)x}{\gamma+1{.}\gamma+2}}
 {1-\cfrac[l]{\dfrac{(\alpha+1)(\gamma+1-\beta)x}{\gamma+2{.}\gamma+3}}
 {1-\cfrac[l]{\dfrac{(\beta+2)(\gamma+2-\alpha)x}{\gamma+3{.}\gamma+4}}
 {1-\mathrm{etc.}}}}}}
\tag*{(39)}
\end{equation}
\begin{equation}
\frac{F(\alpha+1,\beta,\gamma)}{F(\alpha,\beta,\gamma)}
=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\beta x}{\gamma}}
 {1-\cfrac[l]{\dfrac{(\alpha+1)(\gamma-\beta)x}{\gamma{.}\gamma+1}}
 {1-\cfrac[l]{\dfrac{(\beta+1)(\gamma-\alpha)x}{\gamma+1{.}\gamma+2}}
 {1-\underset{\mathrm{etc.}}{\dfrac{(\alpha+2)(\gamma+1-\beta)x}{\gamma+2{.}\gamma+3}}}}}}
\tag*{(40)}
\end{equation}
\noindent Also für $\alpha=0$
\par\medskip\hrule\smallskip
{\small\noindent [*) Zwischen die Gleichungen (35) und (36) hat \textsc{Gauss} später die Gleichung hingeschrieben:]
\[
\begin{aligned}
&F(\alpha-1,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{(\alpha-\beta-1)x}{\gamma}F(\alpha,\beta+1,\gamma+1).
\end{aligned}
\]
}
\clearpage\SourceLeaf{352}\ArithmeticHead{345}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begin{equation}
\begin{aligned}
&1+\frac{\beta}{\gamma}x+\frac{\beta{.}\beta+1}{\gamma{.}\gamma+1}xx
 +\frac{\beta{.}\beta+1{.}\beta+2}{\gamma{.}\gamma+1{.}\gamma+2}x^3+\mathrm{etc.}\\[1.2ex]
&\quad=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\beta}{\gamma}x}
 {1-\cfrac[l]{\dfrac{2(\gamma-\beta)}{\gamma{.}\gamma+1}x}
 {1-\cfrac[l]{\dfrac{(\beta+1)\gamma}{\gamma+1{.}\gamma+2}x}
 {1-\dfrac{3(\gamma+1-\beta)}{\gamma+2{.}\gamma+3}x\ \mathrm{etc.}}}}}
\end{aligned}\tag*{(41)}
\end{equation}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{345}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{5}
\noindent {\small [S. 42]}\par
Mit Hülfe des vorhergehenden hat man nun auch sofort das Nöthige zur Bestimmung der Coefficienten der Reihe, in welche
\[\frac{1}{\surd(aa+a'a'-2aa'\cos\varphi)}\]
\noindent entwickelt wird. Setzt man dieselbe
\[T=A^0+2A'\cos\varphi+2A''\cos2\varphi+2A'''\cos3\varphi\ \text{u.s.w.},\]
\noindent so wird, $f$ statt $\frac{a}{a'}$ geschrieben und $r$[*)] statt $\cos\varphi+i\sin\varphi$,
\[\frac{1}{a'}(1-fr)^{-\frac12}(1-fr^{-1})^{-\frac12}=T,\]
\noindent also
\[
\begin{aligned}
a'A^0={}&1+\frac{1{.}1}{2{.}2}ff+\frac{1{.}1{.}3{.}3}{2{.}2{.}4{.}4}f^4
 +\frac{1{.}1{.}3{.}3{.}5{.}5}{2{.}2{.}4{.}4{.}6{.}6}f^6\,{.}\,{.}\,{.}\\
={}&F\left(\frac12,\frac12,1,f^2\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A'={}&\frac12 f\Bigl(1+\frac{1{.}3}{2{.}4}ff+\frac{1{.}3{.}3{.}5}{2{.}4{.}4{.}6}f^4\\
&\qquad+\frac{1{.}3{.}3{.}5{.}5{.}7}{2{.}4{.}4{.}6{.}6{.}8}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac12 f{.}F\left(\frac12,\frac32,2,f^2\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A''={}&\frac12{.}\frac34 ff\Bigl(1+\frac{1{.}5}{2{.}6}ff+\frac{1{.}5{.}3{.}7}{2{.}6{.}4{.}8}f^4\\
&\qquad+\frac{1{.}5{.}3{.}7{.}5{.}9}{2{.}6{.}4{.}8{.}6{.}10}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac{1{.}3}{2{.}4}ff{.}F\left(\frac12,\frac52,3,ff\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A'''={}&\frac{1{.}3{.}5}{2{.}4{.}6}f^3\Bigl(1+\frac{1{.}7}{2{.}8}ff+\frac{1{.}7{.}3{.}9}{2{.}8{.}4{.}10}f^4\\
&\qquad+\frac{1{.}7{.}3{.}9{.}5{.}11}{2{.}8{.}4{.}10{.}6{.}12}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac{1{.}3{.}5}{2{.}4{.}6}f^3{.}F\left(\frac12,\frac72,4,ff\right)
\end{aligned}
\]
\centerline{u.s.w.}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) Statt $r$ steht in der Handschrift $\rho$.]}
\par\medskip\noindent X 1.\hfill 44
\clearpage\SourceLeaf{353}\ArithmeticHead{346}{L}{ANALYSIS.\quad NACHLASS.}
Aus der Verbindung der Gleichungen (15) und (19) folgt
\[
\begin{aligned}
&\beta(\alpha-\gamma)xF(\alpha,\beta+1,\gamma+1)\\
&\quad-\gamma(\gamma-1)F(\alpha,\beta-1,\gamma-1)\\
&\quad+\gamma(\gamma-1+(\beta-\alpha)x)F(\alpha,\beta,\gamma)=0.
\end{aligned}
\]
\noindent Also für unsern Fall, wo $\alpha=\frac12$, $\beta=\gamma-\frac12$,
\[
\begin{aligned}
&-\left(\gamma-\frac12\right)^2xF\left(\frac12,\gamma+\frac12,\gamma+1\right)\\
&\quad-\gamma(\gamma-1)F\left(\frac12,\gamma-\frac32,\gamma-1\right)\\
&\quad+\gamma(\gamma-1+(\gamma-1)x)F\left(\frac12,\gamma-\frac12,\gamma\right)=0.
\end{aligned}
\]
\noindent Es ist folglich, weil
\[ffA^{(\gamma-2)},\qquad fA^{(\gamma-1)};\qquad A^{(\gamma)}\]
\noindent proportional sind
\[
\begin{gathered}
\gamma(\gamma-1)F\left(\frac12,\gamma-\frac32,\gamma-1\right),\\
\left(\gamma-\frac32\right)\gamma F\left(\frac12,\gamma-\frac12,\gamma\right),\\
\left(\gamma-\frac32\right)\left(\gamma-\frac12\right)F\left(\frac12,\gamma+\frac12,\gamma+1\right),
\end{gathered}
\]
\noindent allgemein[*)]
\begin{equation}
\begin{aligned}
&\left(\gamma-\frac32\right)A^{(\gamma-2)}-(\gamma-1)\left(f+\frac1f\right)A^{(\gamma-1)}\\
&\quad+\left(\gamma-\frac12\right)A^{(\gamma)}=0,
\end{aligned}\tag*{(43)}
\end{equation}
\noindent also
\[
\begin{aligned}
A^{(0)}-2\left(f+\frac1f\right)A'+3A''&=0,\\
3A'-4\left(f+\frac1f\right)A''+5A'''&=0,\\
5A''-6\left(f+\frac1f\right)A'''+7A^{\mathrm{IV}}&=0\ \mathrm{etc.}
\end{aligned}
\]
\noindent Man setze
\begin{equation}
\begin{gathered}
\frac21\cdot\frac{1+ff}{f}\cdot\frac{A'}{A^0}=B^0,\qquad
\frac43\cdot\frac{1+ff}{f}\cdot\frac{A''}{A'}=B',\\
\frac65\cdot\frac{1+ff}{f}\cdot\frac{A'''}{A''}=B''\ \mathrm{etc.},
\end{gathered}\tag*{(44)}
\end{equation}
\noindent so wird
\begin{equation}
\begin{gathered}
B^0=\frac{1}{1-\frac98\left(\frac{f}{1+ff}\right)^2B'},\qquad
B'=\frac{1}{1-\frac{25}{24}\left(\frac{f}{1+ff}\right)^2B''},\\[1.2ex]
B''=\frac{1}{1-\frac{49}{48}\left(\frac{f}{1+ff}\right)^2B'''}\\
\mathrm{etc.}
\end{gathered}\tag*{(45)}
\end{equation}
\noindent {\small [S. 43]}\par
Nun ist aber auch
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) In der Handschrift steht hier »und«.]}\par
\clearpage\SourceLeaf{354}\ArithmeticHead{347}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[
\begin{gathered}
B^0=\frac{(1+ff)F\left(\frac12,\frac32,2,ff\right)}{F\left(\frac12,\frac12,1,ff\right)},\\[1ex]
B'=\frac{(1+ff)F\left(\frac12,\frac52,3,ff\right)}{F\left(\frac12,\frac32,2,ff\right)}\ \mathrm{etc.}
\end{gathered}
\]
\noindent Man hat also auch
\begin{equation}
B^{(n-2)}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1{.}1}{(2n-2)2n}ff}
 {1-\cfrac[l]{\dfrac{(2n-1)^2}{2n(2n+2)}ff}
 {1-\cfrac[l]{\dfrac{9}{(2n+2)(2n+4)}ff}
 {1-\cfrac[l]{\dfrac{(2n+1)^2}{(2n+4)(2n+6)}ff}
 {1+\mathrm{etc.}}}}}}
\tag*{(46)}
\end{equation}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{347}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{6}
Will man nun die Coefficienten $A^0,A',A''$ etc. bis incl. $A^{(n)}$ berechnen, so bestimmt man zuerst $B^{(n-1)}$ vermittelst der eben gegebenen Formel; sodann die vorhergehenden $B^{(n-2)}$, $B^{(n-3)}$, u.s.w. bis $B^0$ durch die Formeln (45) und endlich aus $A^0$, welches aus (42) oder durch specielle Methoden bestimmt seyn kann, vermittelst der Formeln (43) die übrigen $A',A''$ etc. Es ist hiebei bequem einen Hülfswinkel $\theta$ einzuführen, dessen Tangente $=f$. Man hat sodann
\[\frac{f}{1+ff}=\tfrac12\sin2\theta\]
\noindent und
\[
A^0=\frac{1}{a'\text{ Medium inter 1 et }\surd(1-ff)}
=\frac{\cos\theta}{a'M(\cos\theta,\surd\cos2\theta)}.
\]
\noindent Will man ein für allemal eine Tafel berechnen, so ist es am zweckmässigsten, dieselbe nach den Winkeln $\theta$ zu ordnen, und des bequemern Interpolirens wegen nicht die Coefficienten $A^0,A',A''$ etc. selbst, sondern die Logarithmen von
\[
\begin{gathered}
a'A^0\surd(1-ff),\qquad\frac{a'A'\surd(1-ff)}{f},\\[1ex]
\frac{a'A''\surd(1-ff)}{ff},\qquad\frac{a'A'''\surd(1-ff)}{f^3}\ \text{u.s.w.}
\end{gathered}
\]
\noindent oder etwa von den doppelten Grössen einzutragen.

Setzt man also etwa
\[
\begin{aligned}
2a'A^0\surd(1-ff)&=\varpi^0,&2a'A'\surd(1-ff)&=\varpi'f,\\
2a'A''\surd(1-ff)&=\varpi''ff,&2a'A'''\surd(1-ff)&=\varpi'''f^3\ \text{u.s.w.},
\end{aligned}
\]
\noindent so ist die bequemste Art, die Rechnung zu führen, folgende:
\par\medskip\hfill $44^{*}$\par
\clearpage\SourceLeaf{355}\ArithmeticHead{348}{L}{ANALYSIS.\quad NACHLASS.}
Man suche das arithmetisch-geometrische Mittel zwischen
\[\frac{\cos\theta}{2\surd\cos2\theta}=\xi\ \text{und}\ \tfrac12=\eta.\]
\noindent Dieses Mittel sei $=M$ und die successiven Werthe des arithmetischen Mittels $\xi',\xi'',\xi'''$ u.s.w. Man setze
\[
\zeta=\tfrac1{16}\xi\xi\operatorname{tang}\theta^2,\quad
\zeta'=\frac{\zeta\zeta}{\xi'\xi'},\quad
\zeta''=\frac{\zeta'\zeta'}{\xi''\xi''}\ \text{u.s.w.},
\]
\noindent so ist
\begin{equation}
\varpi^0=\frac1M\tag*{I}
\end{equation}
\begin{equation}
\varpi'=\varpi^0\left(\frac12+\frac{\zeta'}{\zeta}+\frac{2\zeta''}{\zeta}+\frac{4\zeta'''}{\zeta}+\text{u.s.w.}\right).
\tag*{II}
\end{equation}
\noindent {\small [S. 44]}\par
Diese zweite Formel soll eigentlich nur zur Controlle dienen, indem aus $\varpi^0$ die folgenden vermittelst der Gleichungen
\[
\begin{aligned}
\varpi'&=\tfrac12\varpi^0B^0\cos\theta^2,\\
\varpi''&=\tfrac34\varpi'B'\cos\theta^2,\\
\varpi'''&=\tfrac56\varpi''B''\cos\theta^2\ \text{u.s.w.}
\end{aligned}
\]
\noindent abgeleitet werden.

Geht man hiebei bis $\varpi^{\mathrm{X}}$, so hat man
\[
B^{\mathrm{IX}}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1}{440}ff}
 {1-\cfrac[l]{\dfrac{441}{528}ff}
 {1-\cfrac[l]{\dfrac{9}{624}ff}
 {1-\cfrac[l]{\dfrac{529}{728}ff}
 {1-\cfrac[l]{\dfrac{25}{840}ff}
 {1-\dfrac{625}{960}ff\ \mathrm{etc.}}}}}}}
\]
\clearpage\SourceLeaf{356}\ArithmeticHead{349}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[
B^{\mathrm{X}}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1}{528}ff}
 {1-\cfrac[l]{\dfrac{529}{624}ff}
 {1-\cfrac[l]{\dfrac{9}{728}ff}
 {1-\cfrac[l]{\dfrac{625}{840}ff}
 {1-\dfrac{25}{960}ff\ \mathrm{etc.}\text{[*)]}}}}}}
\]
\ClosingRule
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) In der Handschrift folgt hier die durchgeführte Rechnung für das Beispiel $\theta=36^0\,20'$.]}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{349}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{7}
\noindent{\small[S. 45]}\par
\indent Wir kommen auf die Gleichung (30) zurück, und bemerken, dass wenn allgemein
\[F(\alpha,\beta,\gamma,x)=P\ \text{und}\ F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)=Q\]
\noindent gesetzt wird, die beiden Gleichungen Statt haben
\[\begin{aligned}
\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.6em]
\alpha\beta Q-(\gamma-(\alpha+\beta+1)x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0.
\end{aligned}\]
\noindent Hieraus folgt \textls[120]{erstlich}, dass das vollständige Integral der Gleichung
\[\alpha\beta y-(\gamma-(\alpha+\beta+1)x)\frac{dy}{dx}-(x-xx)\frac{d^2y}{dx^2}=0\]
\noindent sey
\[y=\mathfrak{A}F(\alpha,\beta,\gamma,x)+\mathfrak{B}F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x),\]
\noindent wo $\mathfrak{A}$ und $\mathfrak{B}$ Constanten sind.
\par\smallskip\noindent{\small[S. 46]}\par
\indent\textls[120]{Zweitens}, dass
\[-\frac{\gamma-(\alpha+\beta+1)x}{x-xx}dx=d\log(QdP-PdQ),\]
\noindent also
\begin{equation}
\frac{QdP-PdQ}{dx}=\frac{A}{x^\gamma(1-x)^{\alpha+\beta+1-\gamma}}\mathpunct{\raisebox{.35ex}{.}}\tag*{[31a]}
\end{equation}
\clearpage\SourceLeaf{357}\ArithmeticHead{350}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Noch eine wichtige Verwandlung vollführt man auf folgende Art:
\par\indent Man setze
\[x=\frac{t}{t-1},\]
\noindent also
\[\frac{dx}{dt}=-\frac{1}{(t-1)^2},\qquad\frac{d^2x}{dt^2}=\frac{2}{(t-1)^3}\mathpunct{\raisebox{.35ex}{.}}\]
\noindent Hiedurch verwandelt sich die Gleichung für $F(\alpha,\beta,\gamma,x)=P$ in
\[\frac{\alpha\beta}{t-1}P-(\gamma+(\alpha+\beta-1-\gamma)t)\frac{dP}{dt}-(t-tt)\frac{d^2P}{dt^2}=0.\]
\noindent Macht man also
\[P=(t-1)^\mu P',\]
\noindent so wird
\[\begin{aligned}
&\frac{\alpha\beta-\gamma\mu+\mu t(\gamma-\alpha-\beta+\mu)}{t-1}P'\\
&\qquad-(\gamma+(\alpha+\beta-1-\gamma-2\mu)t)\frac{dP'}{dt}-(t-tt)\frac{d^2P'}{dt^2}=0.
\end{aligned}\]
\noindent Um den Bruch wegzuschaffen, setzt man
\[\alpha\beta-\alpha\mu-\beta\mu+\mu\mu=0,\]
\noindent also entweder $\mu=\alpha$ oder $\mu=\beta$. Im ersten Falle wird
\[(-\alpha\beta+\alpha\gamma)P'-(\gamma-(\gamma+1+\alpha-\beta)t)\frac{dP'}{dt}-(t-tt)\frac{d^2P'}{dt^2}=0,\]
\noindent woraus
\[P'=\mathfrak{A}'F(\alpha,\gamma-\beta,\gamma,t)+\mathfrak{B}'F(\alpha,\gamma-\beta,\alpha+1-\beta,1-t).\]
\noindent Hieraus folgert man leicht
\[\begin{aligned}
F(\alpha,\beta,\gamma,x)&=(1-x)^{-\alpha}F\left(\alpha,\gamma-\beta,\gamma,-\frac{x}{1-x}\right),\\[.7em]
&=(1-x)^{-\beta}F\left(\beta,\gamma-\alpha,\gamma,-\frac{x}{1-x}\right).
\end{aligned}\]
\noindent Mit Hülfe dieser Verwandlung kann man die Werthe unserer Functionen für negative $x$ auf die Werthe für positive reduciren.[*)]
\[\begin{aligned}
F\left(\alpha,\beta,\gamma,\frac1x\right)&=Ax^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,x)\\[.7em]
&\qquad+Bx^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,x),
\end{aligned}\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) Die folgenden Formeln ohne Text sind ersichtlich später hinzugefügt.]}
\clearpage\SourceLeaf{358}\ArithmeticHead{351}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[\begin{aligned}
A&=(\cos\alpha\pi+i\sin\alpha\pi)\frac{\Pi(\gamma-1)\Pi(\beta-1-\alpha)}{\Pi(\beta-1)\Pi(\gamma-1-\alpha)}\\[1em]
B&=(\cos\beta\pi+i\sin\beta\pi)\frac{\Pi(\gamma-1)\Pi(\alpha-1-\beta)}{\Pi(\alpha-1)\Pi(\gamma-1-\beta)}\mathpunct{\raisebox{.35ex}{.}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{351}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{8}
\noindent{\small[S. 67]}\par
\indent Zu den oben gelieferten Untersuchungen können wir noch folgende wichtige Nachträge liefern.
\begin{equation}
(1+x)^\alpha F(\alpha,\alpha+1-\gamma,\gamma,x)=F\left(\tfrac12\alpha,\tfrac12\alpha+\tfrac12,\gamma,\frac{4x}{(1+x)^2}\right),\tag*{I.}
\end{equation}
\begin{equation}
(1+x)^{2\alpha}F(\alpha,\alpha+1-\gamma,\gamma,xx)=F\left(\alpha,\gamma-\tfrac12,2\gamma-1,\frac{4x}{(1+x)^2}\right),\tag*{II.}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma,1)=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma(\gamma-\alpha-\beta)}\cdot\frac{(\gamma+1-\alpha)(\gamma+1-\beta)}{(\gamma+1)(\gamma+1-\alpha-\beta)}\\[.7em]
&\qquad\cdot\frac{(\gamma+2-\alpha)(\gamma+2-\beta)}{(\gamma+2)(\gamma+2-\alpha-\beta)}\ \mathrm{etc.}\\[.7em]
&\qquad=\frac{\Pi(\gamma-1)\Pi(\gamma-1-\alpha-\beta)}{\Pi(\gamma-1-\alpha)\Pi(\gamma-1-\beta)},
\end{aligned}\tag*{III.}
\end{equation}
\noindent wenn man durch $\Pi z$ den Werth des Integrals
\[\int e^{-x}x^z dx\]
\noindent von $x=0$ bis $x=\infty$ bezeichnet, welcher, falls $z$ eine ganze Zahl ist, durch das Product $1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,z$ ausgedrückt wird.
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma,1)=\frac{i^{\gamma-1}F(-i,\gamma-1,\gamma,1)}{i^{\gamma-1-\alpha}F(-i,\gamma-1-\alpha,\gamma-\alpha,1)}\mathpunct{\raisebox{.35ex}{.}}\\[.7em]
&\qquad\mathpunct{\raisebox{.35ex}{.}}\frac{i^{\gamma-1-\alpha-\beta}F(-i,\gamma-1-\alpha-\beta,\gamma-\alpha-\beta,1)}{i^{\gamma-\beta-1}F(-i,\gamma-1-\beta,\gamma-\beta,1)}F(\alpha,\beta,i+\gamma,1),
\end{aligned}\tag*{IV.}
\end{equation}
\begin{equation}
\begin{aligned}
F\left(\alpha,\beta,\tfrac12,x\right)&=\mathfrak{A}F\left(2\alpha,2\beta,\alpha+\beta+\tfrac12,\frac{1+\surd x}{2}\right)\\[.7em]
&\qquad+\mathfrak{A}F\left(2\alpha,2\beta,\alpha+\beta+\tfrac12,\frac{1-\surd x}{2}\right),
\end{aligned}\tag*{V.}
\end{equation}
\noindent wo
\[\mathfrak{A}=\frac{\Pi(-\tfrac12){.}\,\Pi(-\tfrac12-\alpha+\beta){.}\,\Pi(-\tfrac12+\alpha-\beta)}{\Pi(-\tfrac12-\alpha){.}\,\Pi(-\tfrac12-\beta){.}\,\Pi(-\tfrac12-\alpha-\beta)};\]
\begin{equation}
\begin{aligned}
F\left(\alpha,\beta,\tfrac32,x\right)&=\frac{\mathfrak{B}}{\surd x}F\left(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\frac{1+\surd x}{2}\right)\\[.7em]
&\qquad-\frac{\mathfrak{B}}{\surd x}F\left(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\frac{1-\surd x}{2}\right),
\end{aligned}\tag*{VI.}
\end{equation}
\clearpage\SourceLeaf{359}\ArithmeticHead{352}{L}{ANALYSIS.\quad NACHLASS.}
\noindent wo
\[\mathfrak{B}=\frac{2\alpha+2\beta-1}{(2\alpha-1)(2\beta-1)}\mathfrak{A}.\]
\clearpage
\endgroup

\ArithmeticHead{352}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{9}
\noindent\hspace*{\parindent}Es sei ferner wie oben [art. 7.]
\[
P=F(\alpha,\beta,\gamma,x),\qquad Q=F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x),
\]
\noindent so dass
\[
Q\frac{dP}{dx}-P\frac{dQ}{dx}=\frac{A}{x^\gamma(1-x)^{\alpha+\beta+1-\gamma}},
\]
\noindent wo
\[
A=\frac{\Pi(\gamma-1)\Pi(\alpha+\beta-\gamma)}{\Pi(\alpha-1)\Pi(\beta-1)}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent Ferner
\[
Q=B{.}\,P-\frac{A}{1-\gamma}{.}\,x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x),
\]
\noindent wo
\[
B=\frac{\Pi(-\gamma)\Pi(\alpha+\beta-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent{\small[S. 68]}\par
\indent Hiedurch kann also die bei $x>0{,}5$ langsamere Convergenz auf eine schnellere gebracht werden. Diess Verfahren ist jedoch nicht anwendbar, wenn $\gamma=1$. Setzt man in diesem Fall
\[
Q=R-AP\log x,
\]
\noindent wo
\[
A=\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)},
\]
\noindent so wird
\[
\begin{aligned}
&R=A\left(-2\Pi'0-\frac{\Pi'(\alpha-1)}{\Pi(\alpha-1)}-\frac{\Pi'(\beta-1)}{\Pi(\beta-1)}\right)+(1)\alpha\beta x\\[.7em]
&\qquad+((1)+(2))\frac{\alpha{.}\,\alpha+1{.}\,\beta{.}\,\beta+1}{1{.}\,2{.}\,1{.}\,2}xx\\[.7em]
&\qquad+((1)+(2)+(3))\frac{\alpha{.}\,\alpha+1{.}\,\alpha+2{.}\,\beta{.}\,\beta+1{.}\,\beta+2}{1{.}\,2{.}\,3{.}\,1{.}\,2{.}\,3}x^3+\mathrm{etc.},
\end{aligned}
\]
\noindent wo
\[
\begin{aligned}
(1)&=\frac{1-(2\alpha-1)(2\beta-1)}{2\alpha\beta}=\frac1\alpha+\frac1\beta-2,\\[.8em]
(2)&=\frac{4-2\alpha{.}\,2\beta}{4{.}\,\alpha+1{.}\,\beta+1}=\frac1{\alpha+1}+\frac1{\beta+1}-\frac22,\\[.8em]
(3)&=\frac{9-(2\alpha+1)(2\beta+1)}{6{.}\,\alpha+2{.}\,\beta+2}=\frac1{\alpha+2}+\frac1{\beta+2}-\frac23
\end{aligned}
\]
\begin{center}etc.\end{center}
\clearpage

\SourceLeaf{360}\ArithmeticHead{353}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{10}
\[
\Pi(a-1)\Pi(-a)=\frac\pi{\sin a\pi},\qquad \Pi a{.}\,\Pi(-a)=\frac{a\pi}{\sin a\pi},
\]
\[
\Pi a=\frac{1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,f{.}\,f^a}{1+a{.}\,2+a{.}\,3+a\,{.}\,{.}\,{.}\,f+a}\qquad\text{pro }f=\infty,
\]
\[
\begin{aligned}
&\frac{\Pi'a}{\Pi a}=-\frac1{1+a}-\frac1{2+a}-\frac1{3+a}-\frac1{4+a}\\[.7em]
&\qquad-\,{.}\,{.}\,{.}\,-\frac1{f+a}+\log f\quad[\text{pro }f=\infty]
\end{aligned}
\]
\[
\frac{\Pi'(a-1)}{\Pi(a-1)}-\frac{\Pi'(-a)}{\Pi(-a)}=\pi\operatorname{cotang}a\pi.
\]
\begin{center}\rule{.2\textwidth}{.4pt}\end{center}
\clearpage

\ArithmeticHead{353}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{\parindent}Neben der lateinischen Bearbeitung der \emph{Disquisitiones circa seriem}, über die \textsc{Schering} in den \textls[120]{Bemerkungen} zu dem aus dem Nachlaß herausgegebenen zweiten Teile dieser Abhandlung berichtet (Werke III, S. 230), verdient die vorstehende deutsche Bearbeitung derselben Abhandlung besondere Beachtung.
Sie besteht aus zwei Teilen, die aber kurz hintereinander niedergeschrieben sein dürften, der erste umfaßt die artt. [1.]—[7.], der zweite die artt. [8.] und [9.], beide werden wohl auf das Jahr 1809 anzusetzen sein.
Gegenüber den \emph{Disquisitiones} (Werke III, S. 132) fällt zunächst auf, daß die Beziehungen zwischen verwandten Reihen (siehe die Gleichungen (2) bis (29), oben S. 339—342) hier immer in der besonderen Form gegeben werden, daß wenn $u=F(\alpha,\beta,\gamma,x)$, $v$ eine verwandte Reihe, $u',v'$ die Derivierten bedeuten,
\[
v=Au+Bu',\quad v'=Cu+Du'
\]
\noindent gesetzt wird, wo $A,B,C,D$ gewisse rationale Funktionen von $x$ sind. Es ist also diejenige Form der Transformation, durch welche die Differentialgleichung (30), der $u$ genügt, in die (nach \textsc{Riemann}\textsuperscript{*})) \textls[120]{zu derselben Klasse} gehörige Differentialgleichung, der $v$ Genüge leistet, übergeht.

\indent Bei der Bestimmung der in der Gleichung (31) des art. [3.] auftretenden Konstanten $A$ wird auf eine spätere Stelle verwiesen.
Nun erscheint zwar im art. [7.] die analoge Gleichung [31a] für beliebige Werte der $\alpha,\beta,\gamma$ und im art. [9.] wird die Darstellung dieser allgemeinen Konstanten mit Hilfe der $\Pi$-Funktion gegeben, aber ohne Beweis.
Ein Beweis findet sich in dem nachgelassenen art. 50. der \emph{Disquisitiones}, Werke III, S. 221\quad Bemerkenswert ist im art. [3.] das Beispiel $\alpha=\tfrac12$, $\beta=\tfrac12$, $\gamma=1$, das dem arithmetisch-geometrischen Mittel entspricht; in diesem Falle ergibt sich $A=\tfrac1\pi$ und die Gleichung (31) ist nichts anderes als der \textls[120]{Schöne Lehrsatz}, oben S. 218, oder das \textls[120]{Theorema elegantissimum}, Werke VIII, S. 98.
Im art. [4.] wird die \textsc{Euler}sche Gleichung (32), vergl. oben S. 329, ähnlich wie auch in dem nachgelassenen art. 40 der \emph{Disquisitiones}, Werke III, S. 209, abgeleitet; »eine der merkwürdigsten Relationen« nennt sie \textsc{Gauss}, ohne übrigens \textsc{Euler} zu erwähnen.
Es folgen dann die Umwandlungen der Quotienten
\[
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}\quad\text{und}\quad\frac{F(\alpha+1,\beta,\gamma)}{F(\alpha,\beta,\gamma)}
\]
\noindent in Kettenbrüche, ganz ähnlich wie im art. 12. der \emph{Disquisitiones}, Werke III, S. 134. Die Frage der
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) B. \textsc{Riemann}, Gesammelte Werke, 2. Aufl., 1892, S. 380.\par}
\par\bigskip\noindent\small X1.\hfill45\normalsize
\clearpage\SourceLeaf{361}\ArithmeticHead{354}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Konvergenz dieser Kettenbrüche hat \textsc{Gauss} nicht erörtert, während er die Konvergenz der Reihe $F(\alpha,\beta,\gamma,x)$ namentlich auch für den Punkt $x=1$ in der Abhandlung von 1812 genau untersucht.
Daß er aber über die formale Umformung hinaus auch die quantitative Bedeutung der Kettenbruchentwicklung erkannt hat, ergibt sich schon aus dem oben S. 237 abgedruckten Briefe an \textsc{Bessel}, in dem die Brauchbarkeit der dort betrachteten besonderen Kettenbrüche für die numerische Berechnung maßgebend ist. — Wie L. W. \textsc{Thomé}\textsuperscript{*}) gezeigt hat, konvergiert der Kettenbruch, der dem Quotienten
\[
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}
\]
\noindent entspricht, in der ganzen komplexen $x$-Ebene mit Ausnahme der reellen Werte, die nicht kleiner sind als 1, und stellt dort den Quotienten jener Reihen bezw. den ihrer analytischen Fortsetzungen innerhalb der durch den Querschnitt $(1,+\infty)$ zerschnittenen Ebene dar.

\indent Die artt. [5.], [6.] geben die Begründung der in dem Briefe an \textsc{Bessel}, oben S. 237, auseinandergesetzten Entwicklungen, wobei wieder das agM. eine Rolle spielt, das diesmal auch ausdrücklich genannt wird.
Die am Schluß von art. [7.] später hinzugeschriebenen Formeln enthalten schon die erst im art. [8.] eingeführte $\Pi$-Funktion.
In den Gleichungen I., II. des art. [8.], die mit den Gln. [100], [101] Werke III, S. 225 gleichbedeutend sind, entspricht die angewandte Transformation von $x^2$ in $\frac{4x}{(1+x)^2}$ dem Übergang von $x=\frac ba$ zu $x_1=\frac{b_1}{a_1}$, wo
\[
a_1=\frac{a+b}{2},\quad b_1=\sqrt{ab};
\]
\noindent vergl. auch in der Abhandlung von 1812, Werke III, S. 129 die \textls[120]{dritte} Form (»tertio fit«) der dort auftretenden Koeffizienten.
In der Gleichung IV. kann $i$ einen ganz beliebigen Wert haben.
Zu V. vergleiche man Werke III, S. 227, Gleich. [106] und S. 228, Gleich. [107].
Für den am Schluß von art. [9.] behandelten Ausnahmefall $\gamma=1$, der auch beim agM. auftritt, vergl. den nachgelassenen art. 45 der \emph{Disquisitiones}, Werke III, S. 214, für art. [10.] die artt. [18.] und ff. der \emph{Disquisitiones}, ebenda S. 144.
\par\hfill\textsc{Schlesinger.}\par
\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) \emph{Über die Kettenbruchentwicklung der Gaussschen Function} $F(\alpha,1,\gamma,x)$, \textsc{Crelles} Journal für Mathematik \textbf{66}, 1866, S. 322 und \emph{Über die Kettenbruchentwicklung des Gaussschen Quotienten} $F(\alpha,\beta+1,\gamma+1,x):F(\alpha,\beta,\gamma,x)$, ebenda \textbf{67}, 1867, S. 299; siehe auch \textsc{Riemanns} aus dem Jahre 1863 stammendes Fragment \emph{Sullo svolgimento del quoziente di due serie ipergeometriche in frazione continua infinita}, in der Bearbeitung von H. A. \textsc{Schwarz} zuerst veröffentlicht 1876 in der 1. Auflage von \textsc{Riemanns} Gesammelten Werken, 2. Auflage, 1892, S. 424.\par}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage

\clearpage\NoSourceHead\SourceLeaf{362}
\SourceGroup{IV}
\HistoricTitle{[NACHTRÄGE ZUM ART. 6. DER ABHANDLUNG VON 1812\textsuperscript{*}).]}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze u s w, May 1809]}
\noindent{\small[S. 289]}\par
\NumberedItem{1}
\noindent\hspace*{\parindent}Zu den die Reihe
\[
1+\frac{\alpha\beta}{1{.}\,\gamma}x+\frac{\alpha\ \alpha+1{.}\,\beta{.}\,\beta+1}{1{.}\,2{.}\,\gamma{.}\,\gamma+1}xx\ \text{u.s.w.}
\]
\noindent betreffenden Relationen kann man noch beifügen:
\[
\begin{aligned}
0&=\gamma(\alpha-\beta)F(\alpha,\beta,\gamma)+\beta(\gamma-\alpha)F(\alpha,\beta+1,\gamma+1)\\[.5em]
&\qquad+\alpha(\beta-\gamma)F(\alpha+1\mathpunct{.}\,\beta,\gamma),\\[.9em]
0&=\gamma(\gamma-1)F(\alpha,\beta-1,\gamma-1)+\gamma((\alpha-\beta)x-(\gamma-1))F(\alpha,\beta,\gamma)\\[.5em]
&\qquad+\beta(\gamma-\alpha)xF(\alpha,\beta+1,\gamma+1).
\end{aligned}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}Bei Entwickelung von $(1+ff-2f\cos\varphi)^{-\theta}$ in die Reihe
\[
A_0+2A_1\cos\varphi+2A_2\cos2\varphi+2A_3\cos3\varphi+\text{u.s.w.}
\]
\noindent wird
\[
\begin{array}{rcl}
A_0&=&F(\theta,\theta,1,ff),\\[.8em]
A_1&=&\theta f F(\theta,1+\theta,2,ff),\\[.8em]
A_2&=&\displaystyle\frac{\theta{.}\,1+\theta}{1{.}\,2}ff F(\theta,2+\theta,3,ff),\\[.8em]
\multicolumn{3}{c}{{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}}\\[.8em]
A_n&=&\displaystyle\frac{\theta{.}\,1+\theta{.}\,2+\theta{.}\,3+\theta\,{.}\,{.}\,{.}\,n-1+\theta}{1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,n}f^nF(\theta,n+\theta,n+1,ff).
\end{array}
\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) Siehe Werke III, S. 128.]\par}
\par\bigskip\hfill45\textsuperscript{*}\par
\clearpage\SourceLeaf{363}\ArithmeticHead{356}{L}{ANALYSIS.\quad NACHLASS.}
\noindent\hspace*{\parindent}Setzt man den Factor
\[
F(\theta,n+\theta,n+1,ff)=F_n,
\]
\noindent so gibt die [zweite] obige Relation
\[
0=n(n+1)\{F_{n-1}-(1+ff)F_n\}+(n+\theta)(n+1-\theta)ffF_{n+1}.
\]
\clearpage

\NumberedItem{3}
\noindent\hspace*{\parindent}[Es ist]
\[
F_n=(1-ff)^{-\theta}+\frac{\theta(\theta-1)}{n[+1]}(1-ff)^{-\theta-1}ff-\,{.}\,{.}\,{.}.
\]

\indent Schon in der Formel S. 46 [des Handbuchs\textsuperscript{*)}] ist enthalten
\[
F_n=(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)
\]
\noindent und [es] bleibt also nur übrig nachzuweisen, wie viel Bedeutung dieser Formel übrig bleibt, wenn sie divergirt.
\par\smallskip\noindent{\small[S. 290]}\par
\noindent\hspace*{\parindent}Die Ableitung der Gleichung
\[
F(\theta,n+\theta,n+1,ff)=(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)
\]
\noindent geschieht für diesen Zweck am passendsten, indem man die einzelnen Glieder des zweiten Theils nach Potenzen von $ff$ entwickelt und alles, was einerlei Potenz von $ff$ enthält, zusammenfasst, wo dann die Gleichheit mit dem betreffenden Gliede des ersten Theils leicht erkannt wird. Es ist z. B. das Glied des ersten Theils, welches $f^6$ enthält
\[
\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,
\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2}{n+1{.}\,n+2{.}\,n+3}f^6,
\]
\noindent während aus dem zweiten Theil hervorgeht
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) [Gemeint ist die Formel, oben S. 350, $F(\alpha,\beta,\gamma,x)=(1-x)^{-\alpha}F\left(\alpha,\gamma-\beta,\gamma,-\frac{x}{1-x}\right)\mathpunct{\raisebox{.35ex}{.}}$]\par}
\clearpage\SourceLeaf{364}\ArithmeticHead{357}{R}{ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad IV.}
\[
\begin{aligned}
&\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,f^6\\[.8em]
&-\frac{\theta+1{.}\,\theta+2}{1{.}\,2}{.}\,\frac{\theta{.}\,1-\theta}{1{.}\,n+1}{.}\,f^6\\[.8em]
&+\frac{\theta+2}{1}{.}\,\frac{\theta{.}\,\theta+1}{1{.}\,2}{.}\,\frac{1-\theta{.}\,2-\theta}{n+1{.}\,n+2}{.}\,f^6\\[.8em]
&-\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,\frac{1-\theta{.}\,2-\theta{.}\,3-\theta}{n+1{.}\,n+2{.}\,n+3}{.}\,f^6\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,f^6{.}\,F(-3,1-\theta,n+1,1)\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}f^6{.}\,\frac{\Pi n{.}\,\Pi(n+2+\theta)}{\Pi(n+3)\Pi(n+\theta-1)}\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}\,
\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2}{n+1{.}\,n+2{.}\,n+3}[{.}\,f^6]
\end{aligned}
\]
\clearpage

\NumberedItem{4}
\noindent{\small[S. 291]}\par
\noindent\hspace*{\parindent}Setzt man
\[
\begin{aligned}
&1+\frac{\alpha\beta}{\gamma\delta}x+\frac{\alpha{.}\,\alpha+1{.}\,\beta{.}\,\beta+1}{\gamma{.}\,\gamma+1{.}\,\delta{.}\,\delta+1}xx+\text{u.s.w.}\\[.4em]
&\qquad=\psi(\alpha,\beta,\gamma,\delta,x)=P,
\end{aligned}
\]
\noindent so ist
\[
\begin{aligned}
&(\alpha\beta-(\gamma-1)(\delta-1))P+((\alpha+\beta+1)x-(\gamma+\delta-1))\frac{dP}{dx}\\[.5em]
&\qquad+(xx-x)\frac{ddP}{dx^2}\\[.8em]
&=\frac{(\alpha\beta-\gamma\delta)(\gamma-1)(\delta-1)}{\gamma\delta}\\[.5em]
&\qquad+\frac{\alpha\beta(\gamma-1)(\delta-1)((\alpha+1)(\beta+1)-(\gamma+1)\delta+1))}{\gamma{.}\,\gamma+1{.}\,\delta{.}\,\delta+1}x\\[.8em]
&=A+Bx.
\end{aligned}
\]
\noindent Schreibt man
\[
x=\frac{t}{t-1},
\]
\noindent so wird die Gleichung
\[
\begin{aligned}
&\frac{\alpha\beta-(\gamma-1)(\delta-1)}{t-1}P-((\alpha+\beta-\gamma-\delta+2)t+\gamma+\delta-1)\frac{dP}{dt}\\[.5em]
&\qquad+(tt-t)\frac{ddP}{dt^2}\\[.8em]
&=\frac{-A+(A+B)t}{(t-1)^2}\mathpunct{\raisebox{.35ex}{.}}
\end{aligned}
\]
\noindent Diese Art führt nicht bequem zum Ziel. Wohl aber die auf S. 290 [des Handbuchs, siehe art. 3] angedeutete.
\clearpage

\clearpage\SourceLeaf{365}\ArithmeticHead{358}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{5}
\noindent\hspace*{\parindent}Es kommt nur darauf an zu zeigen, dass für die Reihe[\textsuperscript{*)}]
\[
\begin{aligned}
&1-\frac{k(1-\theta)}{n+1}+\frac{k{.}\,k-1}{1{.}\,2}\,\frac{1-\theta{.}\,2-\theta}{n+1{.}\,n+2}\\[.7em]
&\qquad-\frac{k{.}\,k-1{.}\,k-2}{1{.}\,2{.}\,3}\,\frac{1-\theta{.}\,2-\theta{.}\,3-\theta}{n+1{.}\,n+2{.}\,n+3}+\text{u.s.w.},
\end{aligned}
\]
\noindent{\small[S. 292]}\par
\noindent wo $k$ eine ganze positive Zahl ist, eben so wie $n$, und deren Summe
\[
=\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2\,{.}\,{.}\,{.}\,n+\theta+k-1}{n+1{.}\,n+2{.}\,n+3\,{.}\,{.}\,{.}\,n+k}=S
\]
\noindent ist, bei unvollständiger Summirung bis zum $m$ten Gliede aber $=S_m$ gesetzt wird, allemahl $S-S_m$ dasselbe Zeichen hat, wie das erste weggelassene Glied. Für den Fall, wo $1-\theta$ positiv ist, wird dieser Beweis sehr leicht. Es alterniren nehmlich die Zeichen der Glieder der Reihe
\[
1\quad-a\quad+b\quad-c\quad+d\,{.}\,{.}\,{.}\,{.}\,{.}\,g\,{.}\,{.}\,{.}\,{.}\,{.}\,p
\]
\noindent und absolut genommen nehmen sie zu bis zu einem gewissen Gliede z. B. $g$ und von da an nehmen sie ab. Es ist dann klar, dass
\[
\begin{array}{l}
1-S\ \text{positiv und kleiner als }1,\\[.3em]
1-a-S\ \text{negativ und absolut kleiner als }a,\\[.3em]
1-a+b-S\ \text{positiv und kleiner als }b,\\[.3em]
1-a+b-c-S\ \text{negativ u.s.w.}
\end{array}
\]
\noindent sein wird. Die Schlussweise gilt, bis man bei der Summation zu $g$ gelangt ist. Für die übrigen braucht man nur von hinten anzufangen, wo
\begin{center}
\begin{tabular}{l}
das letzte Glied,\\
die algebraische Summe der beiden letzten,\\
die algebraische Summe der drei letzten, u.s.w.
\end{tabular}
\end{center}
\noindent eine Reihe mit alternirenden Zeichen bildet.
\par\smallskip\noindent{\small[S. 293]}\par
\noindent\hspace*{\parindent}Es scheint, dass der Beweis sich viel leichter dadurch führen lässt, dass man nachweiset, aus der Gültigkeit des Satzes bis zu einem gewissen Werth von $k$ folge auch die Richtigkeit für den nächstfolgenden.
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) In der Handschrift steht »dass wenn die Reihe«.]\par}
\clearpage

\clearpage\SourceLeaf{366}\ArithmeticHead{359}{R}{ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad IV.}
\NumberedItem{6}
\noindent\hspace*{\parindent}Nachdem dieser Satz fest steht, beachte man zunächst, dass die Entwickelung von
\[
(1-ff)^{-\theta-\mu}
\]
\noindent lauter Glieder von einerlei Zeichen hat, sobald $\mu+\theta$ positiv geworden ist. Dann ergibt sich aus dem Hülfssatz leicht, dass
\[
F(\theta,n+\theta,n+1,ff)=A
\]
\noindent gesetzt, [ferner]
\[
(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)=B_\mu,
\]
\noindent insofern von $F\left(\theta,1+\theta,n+1,-\frac{ff}{1-ff}\right)$ die ersten $\mu$ Glieder summirt werden, während das nächstfolgende Glied $b_{\mu+1}$ heisst, $A-B_\mu$ dasselbe Zeichen haben wird, wie $b_{\mu+1}$.

\indent Jener Hülfssatz ist übrigens ein spezieller Fall von dem Allgemeinern:

\indent Wenn $a,b,c,d$ u.s.w. positive Grössen sind, jede folgende grösser als die vorhergehende, so ist die Summe
\[
a-kb+\frac{k\ k-1}{1{.}\,2}c-\frac{k{.}\,k-1{.}\,k-2}{1{.}\,2{.}\,3}d+\text{u.s.w.}
\]
\noindent wo man auch abbricht, immer mit demselben Zeichen behaftet, wie das letzte zugezogene Glied.

\indent Man wendet diess an, indem man von hinten anfängt. Der Satz bleibt auch wahr, wenn von irgend einer Stelle an die Grössen $a,b,c,d$ u.s.w. alternirende Zeichen haben.
\par\bigskip\begin{center}\bfseries BEMERKUNG.\end{center}
{\small
\noindent\hspace*{\parindent}Dieser Aufzeichnung (der letzten des Handbuchs 19, Be) geht unmittelbar vorher (auf S. 288 des Handbuchs) die von \textsc{Schering} in den \textls[120]{Bemerkungen} Werke III, S. 230 erwähnte Berechnung von $\log\Pi i$ und $\Pi i$. Daß diese, wie \textsc{Schering} angibt, »\textls[120]{nach dem Jahre 1847}« anzusetzen ist, folgt daraus, daß sich auf S. 276 des Handbuchs die Zeitangabe »1847, Mai 13« findet. Natürlich gilt dieselbe Zeitbestimmung für die vorstehend abgedruckte Aufzeichnung. Zu dem Gegenstande vergleiche man den art. 6. der \textit{Disquisitiones circa seriem}, Werke III, S. 128.
\par\smallskip\hfill\textsc{Schlesinger.}\par
}
\ClosingRule
\clearpage

\clearpage\SourceLeaf{367}\NoSourceHead
\HistoricTitle{BRIEFWECHSEL.}
\NumberedItem{1}
\HistoricTitle{\textsc{Gauss} an \textsc{Bessel}. Göttingen 21. October 1810.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 128--129.]}
\noindent {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad Durch Ihre Untersuchung über das Integral
\[
\int\frac{dx}{\log x}
\]
\noindent haben Sie mir eine grosse Freude gemacht. Ich hatte im Grunde denselben Weg eingeschlagen, bin aber bei weitem nicht so weit darauf vorwärts gegangen, wie Sie\quad Ich setzte nämlich $x=e^y$, wodurch das Integral
\[
\int\frac{e^y\,dy}{y}
\]
\noindent wird. Um diess von $y=a$ bis $y=a+t$ zu integriren, verwandle ich
\[
\frac{e^{a+t}\,dt}{a+t}
\]
\noindent in
\[
\begin{array}{@{}r@{}r@{}r@{}r@{}l@{}}
e^a\,dt\Bigl\{\dfrac{1}{a}&+\dfrac{t}{a}&+\dfrac{tt}{2a}&+\dfrac{t^3}{6a}&+\\[6pt]
&-\dfrac{t}{aa}&-\dfrac{tt}{aa}&-\dfrac{t^3}{2aa}&-\\[6pt]
&&+\dfrac{tt}{a^3}&+\dfrac{t^3}{a^3}&+\text{etc.}\Bigr\}
\end{array}
\]
\noindent also das Integral
\clearpage\SourceLeaf{368}\ArithmeticHead{361}{R}{GAUSS AN OLBERS.}
\[
\begin{aligned}
=e^a\Bigl\{&\frac{1}{a}\left(t+\frac{1}{2}tt+\frac{1}{6}t^3+\text{etc.}\right)\\[6pt]
&-\frac{1}{aa}\left(\frac{1}{2}tt+\frac{1}{3}t^3+\frac{1}{6}t^4+\text{etc.}\right)\\[6pt]
&+\frac{1}{a^3}\left(\frac{1}{3}t^3+\frac{1}{4}t^4+\frac{1}{10}t^5+\text{etc.}\right)\\[4pt]
&\qquad\text{etc.}\qquad\qquad\qquad\Bigr\}
\end{aligned}
\]
\noindent wo man die Coefficienten von $\dfrac{1}{a},\ \dfrac{1}{aa},\ \dfrac{1}{a^3}$ etc. für bestimmte Werthe von $t$ ein für allemal berechnen kann. Offenbar kann man auch $t$ negativ setzen, und dann kommt die Operation mit der Ihrigen überein. Nur hatte ich mich beschränkt, für $t$ rationale Werthe $\frac{1}{2}$ und $1$ zu substituiren, und so die Integrale für $y=5,\ 6,\ 7,\ 8,\ 9,\ 10,\ 11$ bestimmt\quad {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par

\NumberedItem{2}
\HistoricTitle{\textsc{Gauss} an \textsc{Olbers}. Göttingen, 17. Oktober 1811.}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1, (1900), S. 482.]}
\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\noindent\hspace*{\parindent}Meine Pallasrechnungen haben nun seit 6 Wochen ganz ruhen müssen. Ich habe mich viel diese Zeit her mit den transcendenten Functionen, worauf die Integration der Gleichung
\[
(\alpha+\beta x+\gamma xx)\frac{ddy}{dx^2}+(\delta+\varepsilon x)\frac{dy}{dx}+\zeta y=0
\]
\noindent führt, beschäftigt und sehr artige Sachen gefunden. Die meisten transcendenten Functionen, mit denen man sich bisher beschäftigt hat, sind darunter als specielle Fälle begriffen. — Auch mit den unexplicabeln Functionen
\[
1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x\ \text{und}\ 1+\frac{1}{2}+\frac{1}{3}+{.}\,{.}\,{.}+\frac{1}{x}
\]
\noindent hängt diese Untersuchung zusammen.
\par

\clearpage\SourceLeaf{369}\ArithmeticHead{362}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\NumberedItem{3}
\HistoricTitle{\textsc{Gauss} an \textsc{Bessel}. Göttingen, 21. November 1811.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 151--154.]}
\noindent {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad Mit Vergnügen sehe ich aus Ihrem Briefe, dass Sie auch über die Facultäten gearbeitet haben. Wahrscheinlich werden sich unsre Ansichten öfters begegnen. Ich arbeite nemlich jetzt an einer Abhandlung für unsere Soc[ietät], die in etwa 6 Wochen vollendet seyn wird, und die Reihe
{\small
\[
1+\frac{\alpha{.}\beta}{1{.}\gamma}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}\,2{.}\gamma{.}\gamma+1}xx+\frac{\alpha{.}\alpha+1{.}\alpha+2{.}\beta{.}\beta+1{.}\beta+2}{1{.}\,2{.}\,3{.}\gamma{.}\gamma+1{.}\gamma+2}x^3+\text{etc.}
\]
}
\noindent betrifft, und auch die Functionen, die mit \textsc{Kramps} Facultäten[\textsuperscript{*})] zusammenhangen, berührt. Eine solche Function ist allerdings in der Analyse einzuführen; ich finde es aber nicht zweckmässig, eine solche, wie \textsc{Kramp} gethan hat, $a^{bIc}$, die von drei veränderlichen Grössen abhängt aufzunehmen, da man mit einer Function Einer veränderlichen Grösse $1^{xI1}$ vollkommen eben so weit reicht. Also das Product
\[
1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x=\Pi x
\]
\noindent ist die Function, die meiner Meinung nach in der Analyse eingeführt werden muss, und auf die so wie auf die davon derivirten Functionen
\[
\frac{d\Pi x}{\Pi x{.}\,dx}\ \text{etc.}
\]
\noindent unzählige Aufgaben sich zurückführen lassen. Will man sich aber nicht wie \textsc{Kramp} zahllosen Paralogismen und Paradoxen und Widersprüchen[\textsuperscript{**})] blossstellen, so muss $1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x$ nicht als \textls[120]{Definition} von $\Pi x$ gebraucht werden, da eine solche nur, wenn $x$ eine ganze Zahl ist, einen bestimmten Sinn hat, sondern man muss von einer höheren \textls[120]{allgemein}, selbst auf imaginäre Werthe von $x$ anwendbaren, Definition ausgehen, wovon, wie Sie mit Recht bemerken,
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe: \textit{Analyse des réfractions astronomiques et terrestres}, par le citoyen \textsc{Kramp}, Leipzig 1799, Chapitre III, Analyse des facultés numériques, S. 46 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe z. B. die von \textsc{Bessel}, \textit{Briefwechsel}, S. 200, erwähnten Stellen in \textsc{Kramps} Abhandlung: § 40, S. 56 und § 200, S. 108.]
\par}
\clearpage\SourceLeaf{370}\ArithmeticHead{363}{R}{GAUSS AN BESSEL.}
\noindent jene als specieller Fall erscheint. Ich habe folgende gewählt[\textsuperscript{*})]:
\[
\Pi x=\frac{1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,k{.}\,k^x}{x+1{.}\,x+2{.}\,x+3\,{.}\,{.}\,{.}\,x+k},
\]
\noindent wenn $k$ unendlich wird. Ich freue mich, dass unsre Ansichten hier wie in andern Puncten zusammentreffen.

\indent Das \textls[120]{Wesen} einer Function ist das \textls[120]{Bestimmtseyn}, und darauf gründet sich das Haupterforderniss einer guten Definition. Höchst verwerflich ist daher eine Definition aus einer ihrer Natur nach divergierenden Reihe wie \textsc{Kramp}’s $\Gamma x$[\textsuperscript{**})], welches
\[
=\log\Pi\frac{1}{x}+\left(\frac{1}{x}+\frac{1}{2}\right)\log x+\frac{1}{x}-\frac{1}{2}\log2\pi.
\]
\noindent Eine Reihe die nicht immer convergirt, wie meine obige, kann auch nur innerhalb der Schranken, wo sie convergirt, als Definition gelten, und die Frage was aus der Function werden soll\textsuperscript{***}), wenn man ihr Argument jene Schranken überschreiten lässt, verträgt nur dann erst eine Antwort, wenn ein höheres
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) In Wirklichkeit geht diese Definition der Funktion $\Pi x$ auf \textsc{Euler} zurück, der sich in dem Briefe an \textsc{Goldbach} vom 13. Oktober 1729 (P. H. \textsc{Fuss}, \textit{Correspondance mathématique et physique} I, St Pétersbourg 1843, S. 3) und in den \textit{Institutiones calculi differentialis} II, 1755, cap. XVII, Opera omnia ser. I, vol. 10, S. 641 zur Definition von $x!$ des unendlichen Produkts
\[
\frac{1^{1-x}{.}\,2^x}{1+x}\cdot\frac{2^{1-x}{.}\,3^x}{2+x}\cdot\frac{3^{1-x}{.}\,4^x}{3+x}\ \mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}
\]
\noindent bedient. \textsc{Gauss} weist (\textit{Disquisitiones circa seriem}, art. 20, Werke III, S. 145, 146) selbst — allerdings ohne \textsc{Euler} zu nennen — auf die Identität seiner Definition von $\Pi x$ mit der von \textsc{Euler} gegebenen hin.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe a. a. O. § 179, S. 102, wo $\Gamma y$ durch die Reihe
\[
\beta y+\tfrac{1}{3}\delta y^3+\tfrac{1}{5}\zeta y^5+\tfrac{1}{7}\vartheta y^7+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}
\]
\noindent erklärt wird, in der nach § 129, 130, S. 85
\[
\beta=\tfrac{1}{1\,2},\quad\delta=-\tfrac{1}{1\,2\,0},\quad\zeta=\tfrac{1}{2\,5\,2},\quad\vartheta=-\tfrac{1}{2\,4\,0},\,{.}\,{.}\,{.}
\]
\noindent also
\[
\beta=\tfrac{1}{2}\mathfrak A,\quad\delta=-\tfrac{1}{4}\mathfrak B,\quad\zeta=\tfrac{1}{6}\mathfrak C,\quad\vartheta=-\tfrac{1}{8}\mathfrak D,\,{.}\,{.}\,{.},
\]
\noindent wo $\mathfrak A,\mathfrak B,\mathfrak C,\mathfrak D,\,{.}\,{.}\,{.}$ die \textsc{Bernoulli}schen Zahlen sind; vergl. den art. 20. der \textit{Disquisitiones circa seriem}, Werke III, S. 152.]
\par}
\noindent\hspace*{\parindent}\textsuperscript{***}) Man sollte überhaupt nie vergessen, dass die Functionen, wie alle mathematischen Begriffszusammensetzungen, nur unsere eignen Geschöpfe sind, und dass, wo die Definition, von der man ausging, aufhört einen Sinn zu haben, man eigentlich nicht fragen soll \textls[120]{was ist?} sondern was \textls[120]{convenirt anzunehmen?} damit ich immer consequent bleiben kann. So z. B. das Product aus $-\mathord{\cdot}-.$
\par\smallskip\hfill46\textsuperscript{*}\par
\clearpage\SourceLeaf{371}\ArithmeticHead{364}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent Princip zur Definition aufgefunden ist, wie bei meiner Reihe die Differentialgleichung
\[
0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{ddP}{dx^2}\ \text{*)}.
\]
\noindent Auf gleiche Art fallen alle Paradoxa, die einige Mathematiker bei den Logarithmen gefunden haben, von selbst weg, wenn man nicht von der gewöhnlichen Definition $\mathrm{basis}^{\mathrm{logar.}}=\text{Zahl}$ ausgeht, die eigentlich nur dann recht befriedigend ist, wenn der Exponent eine ganze Zahl ist, und ganz [und gar] keinen Sinn gibt, wenn der Exponent gar imaginär werden soll — sondern jede Grösse die in der Reihe
\[
1+x+\tfrac{1}{2}xx+\tfrac{1}{6}x^3+\text{etc.}\,{.}\,{.}\,{.}
\]
\noindent für $x$ subst[ituirt] ihr den Werth $A$ gibt, Logarithm von $A$[\textsuperscript{**})] \textls[120]{nennt}; wie ich mit Vergnügen sehe, hat der Portugiese \textsc{Acunha}[\textsuperscript{***})] diese Definition wirklich gewählt — in einer schlechten Rec[ension] in unseren Gel[ehrten] Anz[eigen $\dagger$)] ist er deswegen getadelt — aber freilich die nöthigen Beweise, dass allgemein
\[
(1+x+\tfrac{1}{2}xx\,{.}\,{.}\,{.})(1+y+\tfrac{1}{2}yy\,{.}\,{.}\,{.})=1+(x+y)+\tfrac{1}{2}(x+y)^2+{.}\,{.}\,{.}
\]
\noindent nur schlecht, nemlich bloss durch Induction ausgeführt, obgleich es \textls[120]{so sehr} leicht streng zu beweisen ist.

\indent So wie es mir immer Vergnügen macht, in Wesentlichen Dingen mit Ihnen, lieber \textsc{Bessel}, zusammen zu treffen, so kann ich nicht leugnen, dass ich auch mit Vergnügen bemerke, wenn wir in Kleinigkeiten, die mehr nur Sache des Geschmacks sind, uns begegnen. Noch heute las ich ihre Recension
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Nach welcher \textls[120]{jedem}, reellen oder imaginären Werthe von $x$ vermittelst eines \textls[120]{stetigen} Überganges von $x=0$, ohne $x=1$ zu berühren (was durch imaginäre Zwischenwerthe geschehen kann), ein, gewöhnlich mehrere, ja unendlich viele Werthe von $P$ entsprechen.
\par{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) In der Handschrift steht $x$ statt $A$.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{José Anastasio da Cunha}, \textit{Principios Mathematicos}, Lisboa 1790. \textsc{Gauss} kannte wahrscheinlich die Übersetzung \textit{Principes Mathématiques} de feu \textsc{J.-A. da Cunha}, traduits littéralement du Portugais par \textsc{J. M. d’Abreu}, Bordeaux 1811, siehe Livre IX, S. 117 ff., wo in dem von \textsc{Gauss} angegebenen Sinne von den Potenzen und Logarithmen gehandelt wird.]
\par\noindent\hspace*{\parindent}[$\dagger$) Göttingische Gelehrte Anzeigen 1811, 181. Stück, S. 1801, siehe besonders S. 1804--1805; diese Anzeige bezieht sich auf die französische Übersetzung des in Rede stehenden Werks.]
\par}
\clearpage\SourceLeaf{372}\ArithmeticHead{365}{R}{GAUSS AN BESSEL.}
\noindent von \textsc{Cagnoli} in der Jen[aischen] A[llgemeinen] L[iteraturzeitung\textsuperscript{*})], wo es mich freute, dass Sie sich gegen das widerwärtige $\sim$ erklären. Auch ist mir jedesmal fatal das garnicht analogische $\sin^2\varphi$, obgleich auch \textsc{Laplace} es gebraucht; fürchtet man, dass $\sin\varphi^2$ zweideutig werden könne (was doch vielleicht nie oder höchst selten eintritt, wenn man von $\sin(\varphi^2)$ spräche), ei nun, so schreibe man $(\sin\varphi)^2$ aber nicht $\sin^2\varphi$, was der Analogie nach nur $\sin(\sin\varphi)$ bedeuten sollte. Noch unausstehlicher ist mir das barbarische den Franzosen nachgeäffte »\textls[120]{Sey} $a=b$«. Es sind diess freilich alles nur nichtswürdige Kleinigkeiten, aber wenn mir bei einer analytischen Ausführung Eleganz immer ein wohlthuender Genuss ist, so mag ich auch gern, dass am äusseren Kleide nichts mein Auge beleidigt.\quad {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Jahrgang 1811, Nr. 206, 207, \textit{Recensionen von Fr. W. Bessel}, herausgegeben von \textsc{Engelmann}, Leipzig 1878, S. 138; die Rezension bezieht sich auf die \textit{Trigonométrie rectiligne et sphérique} par \textsc{Antoine Cagnoli}, traduite de l’Italien par \textsc{N. M. Chompré}, 2\textsuperscript{de} éd., Paris 1808.]
\par}

\NumberedItem{4}
\HistoricTitle{\textsc{Gauss} an \textsc{Bessel}. Göttingen, den 18. Dezember 1811.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}. Leipzig 1880, S. 155.]}
\noindent\hspace*{\parindent}Seit einigen Tagen habe ich endlich das \textls[120]{Königsberger Archiv}, das ich mir verschrieben hatte, empfangen. Mit grossem Interesse habe ich Ihren ersten Aufsatz[\textsuperscript{**})], theuerster \textsc{Bessel}, gelesen und den andern[\textsuperscript{***})] wenigstens vorerst durchblättert. Jener und die schönen Hülfsmittel, die er darbietet, das li für grosse Zahlen zu berechnen, sind mir jetzt um so angenehmer, da ich unlängst eine schöne in diesem Jahr zu Deventer erschienene Factorentafel von \textsc{Chernac}[$\dagger$)] bis $1\,020\,000$ erhalten habe, aus welcher ich nach und nach die Primzahlen von Myriade zu Myriade abzählen lassen will, um sie
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Untersuchung der durch das Integral $\displaystyle\int\frac{dx}{lx}$ ausgedrückten transcendenten Function}, Königsberger Archiv für Naturwissenschaften und Medicin \textbf{1}, 1812, S. 1, \textsc{Fr. W. Bessels} Abhandlungen II, Leipzig 1876, S. 330.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textit{Über die Theorie der Zahlenfacultäten}, Königsberger Archiv u.s.w. \textbf{1}, 1812, S. 241, \textsc{Fr. W. Bessels} Abhandlungen II, 1876, S. 342.]
\par\noindent\hspace*{\parindent}[$\dagger\dagger$) \textit{Cribrum Arithmeticum sive tabula continens numeros primos etc.}, confecit \textsc{Ladislaus Chernac}, Pannonius, Daventriae 1811, vergl. auch \textsc{Gauss}’ Anzeige dieses Werks, Gött. Gel. Anzeigen 1812, S. 477, Werke II, S. 181.]
\par}
\clearpage\SourceLeaf{373}\ArithmeticHead{366}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent mit dem Werthe des Integrals
\[
\int\frac{e^x-1}{x}dx
\]
\noindent von $x=0$ an gerechnet zu vergleichen[\textsuperscript{*})]. Sie haben mir den Wunsch zu erkennen gegeben, dass ich diese Aufsätze in unseren Gel[ehrten] Anz[eigen] anzeigen mögte: unsre Freundschaft, lieber \textsc{Bessel}, macht es mir zur Pflicht, ehe ich es thue, mich schriftlich mit Ihnen über einen oder den andern Punct zu unterhalten, wo meine Ansicht nicht ganz mit der Ihrigen übereinstimmt. Nehmen Sie also die folgenden Bemerkungen gütig auf und theilen mir Ihre Meinung darüber eben so freimüthig und offen mit, als ich die meinige. Ich meine aus einer Ihrer gelegentlichen Äusserungen schliessen zu können, dass Ein Grundsatz uns beiden gemein ist: »Es gibt in der Mathematik keine wahren Controversen« und so zweifle ich nicht, dass wir uns durch den wechselseitigen Austausch unserer Ideen schon verständigen werden.

\indent Zuvörderst würde ich jemand, der eine neue Function in die Analyse einführen will, um eine Erklärung bitten, ob er sie schlechterdings bloss auf reelle Grössen (reelle Werthe des Arguments der Function) angewandt wissen will, und die imaginären Werthe des Arguments gleichsam nur als ein Überbein ansieht, oder ob er meinem Grundsatze beitrete, dass man in dem Reiche der Grössen die imaginären $a+b\surd{-1}=a+bi$ als gleiche Rechte mit den reellen geniessend ansehen müsse. Es ist hier nicht von praktischem Nutzen die Rede, sondern die Analyse ist mir eine selbstständige Wissenschaft, die durch Zurücksetzung jener fingirten Grössen ausserordentlich an Schönheit und Ründung verlieren und alle Augenblick Wahrheiten, die sonst allgemein gelten, höchst lästige Beschränkungen beizufügen genöthigt seyn würde. Ich glaube voraussetzen zu müssen, dass Sie im Wesentlichen über diesen Punct mit mir einstimmen, da schon Ihre Erklärungen im Artikel 18.[\textsuperscript{**})] zeigen, dass Sie keineswegs sich den Weg zu Untersuchungen über $\operatorname{li}(a+bi)$ versperren wollen. Was soll man sich nun bei $\int\varphi x{.}\,dx$ für $x=a+bi$ denken? Offenbar, wenn man von klaren Begriffen ausgehen will, muss man annehmen, dass $x$ durch unendlich kleine Incremente (jedes von der Form $a+\beta i$) von
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Vergl. hierzu die Werke II, S. 435 abgedruckte \textit{Tafel der Frequenz der Primzahlen} und den Brief an \textsc{Encke} vom 24. Dezember 1849, ebenda S. 444 ]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe \textsc{Fr. W. Bessels} Abhandlungen II, Leipzig 1876, S. 341, 1. Spalte.]
\par}
\clearpage\SourceLeaf{374}\ArithmeticHead{367}{R}{GAUSS AN BESSEL.}
\noindent demjenigen Werthe, für welchen das Integral 0 seyn soll, bis zu $x=a+bi$ übergeht, und dann alle $\varphi x{.}\,dx$ summirt. So ist der Sinn vollkommen festgesetzt. Nun aber kann der Übergang auf unendlich viele Arten geschehen: so wie man sich das ganze Reich aller reellen Grössen durch eine unendliche gerade Linie [dargestellt] denken kann, so kann man das \textls[120]{ganze} Reich \textls[120]{aller} Grössen, reeller und imaginärer Grössen, sich durch eine unendliche Ebne sinnlich machen, worin jeder Punct, durch Abscisse $=a$, Ordinate $=b$ bestimmt, die Grösse $a+bi$ gleichsam repräsentirt. Der stetige Übergang von einem Werthe von $x$ zu einem andern $a+bi$ geschieht demnach durch eine Linie und ist mithin auf unendlich viele Arten möglich.

\indent Ich behaupte nun, dass das Integral $\int\varphi x{.}\,dx$ nach zweien verschiedenen Übergängen immer einerlei Werth erhalte, wenn innerhalb des zwischen beiden die Übergänge repräsentirenden Linien eingeschlossenen Flächenraumes nirgends $\varphi x=\infty$ wird. Diess ist ein schöner Lehrsatz\textsuperscript{*}), dessen eben nicht schweren Beweis ich bei einer schicklichen Gelegenheit geben werde. Er hängt mit schönen andern Wahrheiten die Entwicklungen in Reihen betreffend zusammen. Der Übergang nach jedem Puncte lässt sich immer ausführen, ohne jemals eine solche Stelle, wo $\varphi x=\infty$ wird, zu berühren. Ich verlange daher, dass man solchen Puncten ausweichen soll, wo offenbar der ursprüngliche Grundbegriff von $\int\varphi x{.}\,dx$ seine Klarheit verliert und leicht auf Widersprüche führt. Übrigens ist zugleich hieraus klar, wie eine durch $\int\varphi x{.}\,dx$ erzeugte Function für einerlei Werthe von $x$ mehrere Werthe haben kann, indem man nemlich beim Übergange dahin um einen solchen Punct, wo $\varphi x=\infty$[\textsuperscript{**})] entweder gar nicht, oder einmal, oder mehreremale herumgehen kann. Definirt man z. B. $\log x$ durch
\[
\int\frac{1}{x}\cdot dx,
\]
\noindent von $x=1$ anzufangen, so kommt man zu $\log x$ entweder ohne den Punct $x=0$ einzuschliessen oder durch ein- oder mehrmaliges Umgehen desselben; jedesmal kommt dann die Constante $+2\pi i$ oder $-2\pi i$ hinzu: so sind die
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Eigentlich ist hiebei noch angenommen, dass $\varphi x$ selbst eine einförmige Function von $x$ ist, oder wenigstens für deren Werth innerhalb jenes ganzen Flächenraumes nur Ein System von Werthen ohne Unterbrechung der Stetigkeit angenommen wird.
\par{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) In der Handschrift steht $x=\infty$.]
\par}
\clearpage\SourceLeaf{375}\ArithmeticHead{368}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent vielfachen Logarithmen von jeder Zahl ganz klar. Kann $\varphi x$ nie für einen endlichen Werth von $x$ unendlich werden, so ist das Integral immer nur eine einförmige Function. Diess ist z. B. der Fall für
\[
\varphi x=\frac{e^x-1}{x},
\]
\noindent so dass
\[
\int\frac{e^x-1}{x}dx
\]
\noindent gewiss eine einförmige Function von $x$ ist, deren Werth durch die \textls[120]{immer} convergirende, also immer einen und nur Einen Sinn habende Reihe dargestellt wird
\[
x+\frac{1}{4}xx+\frac{1}{18}x^3+\frac{1}{96}x^4+\text{etc.}
\]
\noindent Ich wollte, Herr \textsc{Soldner} hätte, da er doch einmal eine neue Function einführen wollte[\textsuperscript{*})], statt seines
\[
\operatorname{li}x=\int\frac{dx}{\log x}
\]
\noindent lieber jene gewählt, da eine einförmige Function immer ohne Vergleich als classischer und einfacher anzusehen ist als eine vielförmige, zumal da $\log x$ selbst schon eine vielförmige Function ist. Es wäre vielleicht gut, auch für
\[
\int\frac{e^x-1}{x}dx
\]
\noindent oder wenigstens für
\[
\int\frac{e^x dx}{x}
\]
\noindent ein eignes Zeichen und Namen einzuführen, um so mehr da bei den Aufgaben aus der Physik [, die] auf $\operatorname{li}x$ führen, gemeiniglich $x$ selbst eine Exponentialgrösse ist. Wenn man die Wahrheiten für \textsc{Soldners} li auf mein
\[
\int\frac{e^x dx}{x}\mathpunct{\raisebox{.35ex}{,}}
\]
\noindent das ich einmal Kürze halber mit $\operatorname{Ei}x$, Exponentiallogarithmen bezeichnen will,
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Johann Georg} v. \textsc{Soldner}, \textit{Théorie et tables d’une nouvelle fonction transcendante}, München 1809.]
\par}
\clearpage\SourceLeaf{376}\ArithmeticHead{369}{R}{GAUSS AN BESSEL.}
\noindent übertragen will, so ist die Integration so anzunehmen, dass Ei einer reellen negativen unendlichen Grösse verschwindet.

\indent Ich habe alles dieses vorausgeschickt, um meine Ansicht zu begründen, dass ich \textsc{Euler}n beitreten muss, wenn er sagt[\textsuperscript{*})], dass
\[
\int\frac{dx}{\log x}\mathpunct{\raisebox{.35ex}{,}}
\]
\noindent falls es für $x<1$ reell angenommen werde, für Werthe $>1$ nothwendig imaginäre Werthe erhalte. Ihre Differenz von den reellen, welche \textsc{Mascheroni}[\textsuperscript{**})], \textsc{Soldner} und Sie ihm beilegen, ist $=\pi i$ oder $3\pi i$ oder $5\pi i$ etc. Den Übergang durch $x=1$ statuire ich nicht; man würde auf ganz ähnliche Art beweisen können, dass $\log-x=\log+x$ (ein Satz, den man gelten lassen kann, wenn man sich auf reelle Grössen einschränkt, der aber sogleich wegfallen muss, wenn man dem Reiche aller Grössen meinem obigen Grundsatze zufolge zwei Dimensionen beilegt.) Machen Sie $\operatorname{li}x$ reell für irgend einen Werth von $x$ zwischen 0 und 1, gut! Aber welche Werthe wollen sie nun
\[
\begin{gathered}
\operatorname{li}(0{,}5+0{,}001i),\quad\operatorname{li}(0{,}6+0{,}001i),\\
\operatorname{li}(0{,}7+0{,}001i),\quad\operatorname{li}(0{,}8+0{,}001i),\\
\operatorname{li}(0{,}9+0{,}001i),\quad\operatorname{li}(1{,}0+0{,}001i),\\
\operatorname{li}(1{,}1+0{,}001i)\ \text{etc. bis}\ \operatorname{li}(1{,}5+0{,}001i)
\end{gathered}
\]
\noindent beilegen? Imaginäre ohne Zweifel, aber sie sollen doch dem Gesetze der Stetigkeit folgen, nirgends ein Sprung ex abrupto seyn? Gehen Sie dann von $\operatorname{li}(1{,}5+0{,}001i)$, indem Sie den imaginären Theil $0{,}001i$ auf 0 abnehmen lassen, [zu $\operatorname{li}1{,}5$] über, so kommen sie \textls[120]{gewiss nicht} auf einen reellen Werth von $\operatorname{li}1{,}5$, sondern auf einen, welchem $-\pi i$ anhängt\quad Bei dem, was Sie zum Beweise gegen \textsc{Euler} und mich beibringen, finde ich zu erinnern 1) dass Sie sagen, soll $\operatorname{li}x$ im ganzen Umfange reell werden, so muss man etc., allein das Sollen hängt ja nicht von uns ab, wenn die Stetigkeit nicht ohne Ursache aufgehoben werden darf, und es soll ja eben bewiesen werden, dass es im ganzen Umfange reell genommen werden darf. 2) Allerdings ist
\[
\int\frac{dy}{y}
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Institutiones calculi integralis} I, 1768, § 228, L. \textsc{Euleri} Opera omnia, ser. I, vol. 11, S. 128.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textsc{Lorenzo Mascheroni}, \textit{Adnotationes ad calculum integralem Euleri}, Ticini, 1790, Adnotatio I, wieder abgedruckt in L. \textsc{Euleri} Opera omnia, ser. I, vol. 11, siehe dort S. 432.]
\par}
\noindent X1.\hfill47\par
\clearpage\SourceLeaf{377}\ArithmeticHead{370}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent sowohl $\log y$ als $\log-y$, aber nie beides zugleich, sondern das erstere, wenn man das Integral von $y=1$ anfangen lässt, das zweite, wenn es von $y=-1$ anhebt; das zweite Integral ist eben so wie das erste in dem allgemeinen $\log y+C$ begriffen, wenn man das einemal $C=0$, das zweite mal $C=\pm\pi i$ oder $\pm3\pi i$ etc. setzt. Sehr wahr aber ists, dass \textsc{Eulers} Bemerkung insofern einer Berichtigung bedarf, als keineswegs $C$ unendlich wird, wenn das Integral von $z=0$ anheben soll[\textsuperscript{*})]. — Meiner Ansicht nach darf man also nicht setzen
\[
\int\frac{dx}{\log x}=C+l(\pm lx)+\text{etc.},
\]
\noindent sondern muss sich entweder zu $l(+lx)$ oder zu $l(-lx)$ erklären, aber nur zu einem bestimmt entschliessen. —

\indent Übrigens glaube ich, dass die Ausdehnung der Untersuchungen auf imaginäre Argumente zu höchst interessanten Resultaten Anlass geben wird. Doch mögte ich aus den oben angeführten Gründen lieber die Function
\[
\int\frac{e^x-1}{x}dx
\]
\noindent als
\[
\int\frac{dx}{\log x}
\]
\noindent wählen, weil ich vermuthe, dass erstere concinnere Resultate geben wird. So zum Beispiel, möchte ich sehr gern wissen, ob jene Function oder, was dasselbe ist, die Reihe
\[
x+\frac{1}{4}xx+\frac{1}{18}x^3+\text{etc.}
\]
\noindent für gewisse endliche Werthe von $x$ von der Form $a+bi$ wol 0 werden kann. Mit Gewissheit kann ich es noch nicht behaupten, ob wol es mir sehr wahrscheinlich ist. Gibt es solche Werthe (dann gewiss unendlich viele), so werden diess sehr merkwürdige Grössen seyn und die ganze Reihe wird sich in unendliche Factoren der Form $(1+2ax+\beta xx)$ zerlegen lassen[\textsuperscript{**})]. —

\indent Von ein Paar andern Kleinigkeiten kann ich diesmal nur einige Worte hinzusetzen. Ich hätte gewünscht, dass Sie etwas umständlicher (pag. 6[\textsuperscript{***})] am
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe \textit{Institutiones calculi integralis} I, a. a. O.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Vergl. den S. 374 folgenden Brief an \textsc{Bessel} vom 5. Mai 1812.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{Fr. W. Bessel}, Abhandlungen II, 1876, S. 331, 1. Spalte.]
\par}
\clearpage\SourceLeaf{378}\ArithmeticHead{371}{R}{GAUSS AN LAPLACE.}
\noindent Ende der Note) gezeigt hätten, wie die \textls[120]{allgemeine Gültigkeit} des Gesetzes des continuirlichen Bruches \textls[120]{nach Ihrem angedeuteten Verfahren} folge. Die Constante $0{,}577\,{.}\,{.}\,{.}$ hatte ich schon vor längerer Zeit auf 23 Stellen auf doppeltem Wege aus 10 und 20 Gliedern berechnet und von der 20\textsuperscript{sten} an von \textsc{Mascheroni} verschieden gefunden, nemlich $\overset{\scriptscriptstyle18}{0}60653$[\textsuperscript{*})]; ich glaube, dass meine Zahl die richtige ist, habe aber die Rechnungen selbst nicht aufgehoben. — Mit verschiedenen Ihrer Untersuchungen werden Sie in meiner nun bald vollendeten Abhandlung Berührungspuncte finden. — Die Ableitungen Artikel 17.[\textsuperscript{**})], die sich auf divergierende Reihen und divergierende unendliche Producte gründen, also auf einen immer etwas schlüpferigen Weg, möchten doch wol noch einigen Bedenklichkeiten Platz lassen. —\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe \textsc{Mascheroni}, a. a. O. S. 431; die zwanzigste, einundzwanzigste und zweiundzwanzigste Stelle sind bei \textsc{Mascheroni} in der Tat fehlerhaft, dagegen sind von der dreiundzwanzigsten Stelle an die Ziffern richtig, bis zur letzten (zweiunddreißigsten), die um eine Einheit erhöht werden muß. Man wird hiernach bei \textsc{Mascheroni} einen \textls[120]{Druck}fehler vermuten. Die von \textsc{Gauss} hier als 3 angegebene dreiundzwanzigste Stelle lautet richtig 1, vergl. auch \textit{Disquisitiones circa seriem} art. 31, Werke III, S. 154, Text und Fußnote. Die bei \textsc{Mascheroni} fehlerhaften Ziffern hat auch \textsc{Soldner} a. a. O. S. 13 richtig angegeben.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textsc{Fr. W. Bessel}, Abhandlungen II, 1876, S. 340, 1. Spalte.]
\par}

\NumberedItem{5}
\HistoricTitle{\textsc{Gauss} an \textsc{Laplace}.}
\begin{flushright}\bfseries Göttingen ce 30. Janvier 1812\end{flushright}
\noindent\hspace*{.22\linewidth}{\bfseries Monsieur}\par\smallskip
\noindent\hspace*{\parindent}Je vous dis mille remercimens pour les deux memoires que vous m’avés fait l’honneur de m’envoyer[\textsuperscript{***})] et que j’ai reçus dans ces jours. Les fonctions que vous y traités aussi bien que les questions de probabilités, sur lesquelles vous preparés un grand ouvrage ont un grand attrait pour moi, quoique j’aie peu travaillé moimeme sur les dernieres. Je me rappelle pourtant d’un probleme curieux, duquel je me suis occupé il y a 12 ans, mais lequel je n’ai pas reussi alors à resoudre à ma satisfaction[$\dagger$)]. Peut être daignerés vous
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{***}) Es handelt sich wohl um die beiden folgenden Abhandlungen von \textsc{Laplace}: \textit{Mémoire sur les approximations des formules qui sont fonctions de très grands nombres et sur leur application aux probabilités}, Mémoires de l’Académie des Sciences \textbf{10} (1809), Paris 1810, S. 353 und \textit{Mémoire sur les intégrales définies et sur leur application aux probabilités etc.}, ebenda \textbf{11} (1810), Paris 1811, S. 279.]
\par\noindent\hspace*{\parindent}[$\dagger$) Siehe die Tagebuchaufzeichnung Nr. 113 vom 25. Oktober 1800.]
\par}
\par\noindent\hfill 47\textsuperscript{*}\par
\clearpage\SourceLeaf{379}\ArithmeticHead{372}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent vous en occuper quelques momens: dans ce cas je suis sur que vous trouverés une solution plus complète. Le voici. Soit $M$ une quantité inconnue entre les limites 0 et 1, pour laquelle tou[te]s les valeurs sont ou egalement probables ou plus ou moins selon une loi donnée: qu’on la suppose convertie en une fraction continue
\[
M=\frac{1}{a'+\dfrac{1}{a''+\text{etc.}}}
\]

\indent Quelle est la probabilité, qu’en s’arretant dans le developpement à un terme fini, $a^{(n)}$, la fraction suivante
\[
\frac{1}{a^{(n+1)}+\dfrac{1}{a^{(n+2)}+\text{etc.}}}
\]
\noindent soit entre les limites 0 et $x$? Je la designe par $P(n,x)$ et j’ai en supposant pour $M$ toutes les valeurs également probables
\[
P(0,x)=x;
\]
\noindent $P(1,x)$ est une fonction transcendente dependante de la fonction
\[
1+\frac{1}{2}+\frac{1}{3}+{.}\,{.}\,{.}+\frac{1}{x}
\]
\noindent que \textsc{Euler} nome inexplicable et sur la quelle je viens de donner plusieurs recherches dans un memoire presenté à notre société des sc[iences] qui sera bientot imprimé[\textsuperscript{*})]. Mais pour les cas ou $n$ est plus grand, la valeur exacte de $P(n,x)$ semble intraitable. Cependant j’ai trouvé par des raisonnemens tres simples que pour $n$ infini on a
\[
P(n,x)=\frac{\log(1+x)}{\log 2}.
\]
\noindent Mais les efforts que j’ai fait lors de mes recherches pour assigner
\[
P(n,x)-\frac{\log(1+x)}{\log 2}
\]
\noindent pour une valeur tres grande de $n$, mais pas infinie, ont été infructueux.
\par\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Disquisitiones circa seriem etc.}, der Gesellschaft der Wissenschaften vorgelegt am 30. Januar 1812, Werke III, S. 123; siehe insbesondere S. 154 ff.]
\par}
\clearpage\SourceLeaf{380}\ArithmeticHead{373}{R}{GAUSS AN LAPLACE.}
\noindent\hspace*{\parindent}J’ai fait usage de la methode des moindre[s] carrés depuis l’an 1795 et je trouve dans mes papiers, que le mois de Juin 1798 est l’epoque où je l’ai rapprochée aux principes du calcul des probabilités: une note la dessus se trouve dans un journal que j’ai tenu sur mes occupations mathematiques depuis l’an 1796, et que j’ai montré dans ces jours à Mr. \textsc{de Lindenau}[\textsuperscript{*})].

Cependant mes applications \textls[120]{frequentes} de cette methode ne datent que des l’année 1802, depuis ce tems j’en fait usage pour ainsi dire tous les jours dans mes calculs astronomique[s] sur les nouvelles planetes. Comme je m’etois proposé depuis ce tems de reunir toutes les methodes dont je me suis servi dans un ouvrage etendu, (que j’ai commencé 1805 et dont le Manuscrit d’abord en allemand étoit achevé en 1806, mais lequel à la priere de Mr. \textsc{Perthes} j’ai traduit depuis en latin; l’impression a commencé en 1807 et n’est finie qu’en 1809[\textsuperscript{**})]), je ne me suis pas haté d’en publier un morceau detaché, ainsi Mr. \textsc{Legendre} m’est prevenu. Au reste j’avais deja communiqué cette meme methode, beaucoup avant la publication de l’ouvrage de M. \textsc{Legendre}[\textsuperscript{***})], à plusieurs personnes, entre autres à Mr. \textsc{Olbers} en 1803 qui certainement doit se le rappeler. Ainsi, pouvais je dans ma \textit{theorie des mouvement\textup{[s]} des planetes}, parler de la methode des moindre[s] quarrés, dont j’avais fait depuis 7 ans mille et mille applications, dont j’avais developpé la theorie, dans la section 3\textsuperscript{me} du II.\textsuperscript{livre} de cet ouvrage[$\dagger$)], du moins en allemand, beaucoup avant d’avoir vu l’ouvrage de Mr. \textsc{Legendre} — je dis, pouvais je parler de ce principe, que j’avais annoncé a plusieurs de mes amis deja en 1803 comme devant faire partie de l’ouvrage que je preparois, — comme d’une \textls[120]{methode empruntée} de Mr. \textsc{Legendre}? Je n’avait pas l’idée, que
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Es handelt sich hier um die Aufzeichnung des \textit{Tagebuchs} Nr. 88 vom 17. Juni 1798; siehe auch den Brief an \textsc{Olbers} vom 24. Januar 1812, Werke VIII, S. 140. Vergl. zum folgenden überhaupt die Werke VIII, S. 136—141 abgedruckten Veröffentlichungen und Briefstellen, wo übrigens S. 138 und S. 139 das Jahr 1794 — nicht wie im Text und in der \textit{Theoria motus}, art. 186, Werke VII, S. 253, 1795 — als dasjenige angegeben ist, seitdem \textsc{Gauss} die Methode der kleinsten Quadrate angewandt hatte.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Theoria motus corporum coelestium}, Hamburgi 1809, Werke VII (1906), S. 1.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{A. M. Legendre}, \textit{Nouvelles Méthodes pour la détermination des orbites des comètes}, Paris 1806, datiert vom 6. März 1805; \textsc{Abbe} hat 1871 noch auf eine zweite vor der \textit{Theoria motus} erschienene Arbeit verwiesen, nämlich auf die des Amerikaners \textsc{Adrain}: \textit{Research concerning the probabilities of the errors wich happen in making observations}, The Analyst or Mathem. Museum \textbf{1}, 1808, S. 93, der unabhängig von \textsc{Legendre} zur Methode der kleinsten Quadrate gelangt sein soll.]
\par\noindent\hspace*{\parindent}[$\dagger$) A. a. O. artt. 175—186, Werke VII (1906), S. 240—254.]
\par}
\clearpage\SourceLeaf{381}\ArithmeticHead{374}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent Mr. \textsc{Legendre} pouvait attacher tant de prix à une idée aussi \textls[120]{simple}, qu’on doit plutot s’etonner qu’on ne l’a pas eue depuis 100 ans, pour se facher que je raconte, que je m’en suis servi avant lui? En effet il serait tres facile de le prouver à tout le monde par des temoignages qu’on ne saurait refuser, si cela valait la peine. Mais j’ai cru que tous ceux qui me connaissent le croiroient meme sur ma parole, ainsi que je l’aurait cru de tout mon coeur si Mr. \textsc{Legendre} avait avancé, qu’il avait possedé la methode deja avant 1795. J’ai dans mes papiers beaucoup de choses, donc peut être je pourrai perdre la priorité de la publication: mais soit, j’aime mieux faire \textls[120]{mûrir} les choses.
\par\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\indent Continués, Monsieur, de m’honorer de votre bienveillance, que je range parmi les choses les plus essentielles à mon bonheur.
\par\noindent\hfill\textsc{Ch. Fr. Gauss.}\par

\NumberedItem{6}
\HistoricTitle{\textsc{Gauss} an \textsc{Bessel}. Göttingen, 5. Mai 1812.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}. Leipzig 1880, S. 169–174.]}
\noindent{.}\quad{.}\quad{.}\quad{.}\quad Meine Abhandlung über die transscendenten Functionen[\textsuperscript{*})] habe ich, weil ihr Umfang zu gross wurde, theilen müssen. Der erste Theil wurde schon im Januar der Societät übergeben und ist jetzt auch bereits abgedruckt. Er enthält, obgleich eigentlich nur als Nebenuntersuchungen, das Hauptsächlichste was ich bis jetzt über die transsc[endente] Function
\[
\Pi x=1\,{.}\,2\,{.}\,3\,{.}\,{.}\,{.}\,x
\]
\noindent und
\[
\Psi x=\frac{d\Pi x}{\Pi x\,{.}\,dx}
\]
\noindent zu sagen weiss. Auch eine Tafel für beide Functionen oder vielmehr log brigg. $\Pi x$, und $\Psi x$, von $x=0$ bis $x=1$ durch alle Hunderttheile. Ich würde dieser Tafel ersten Theil, da ich aus Ihrem vorletzten Briefe erfuhr, dass Sie eine Ähnliche für $\log\Pi x$ berechnet haben, beim Abdruck meiner Abhandlung weg-
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Disquisitiones circa seriem etc.} 1812, Werke III, S. 123.]
\par}
\clearpage\SourceLeaf{382}\ArithmeticHead{375}{R}{GAUSS AN BESSEL.}
\noindent geschnitten haben, wenn nicht die zweite für $\Psi x$ (welche Herr \textsc{Nicolai} sorgfältig unter meiner Aufsicht berechnet hatte auf 18 Decimalen) mit ihr in so genauer Verbindung stände. Ausserdem ist meine Tafel für $\log\Pi x$ auf 20 Decimalen berechnet, wovon die letzte hin und wieder auf 1 oder 2 Einheiten ungewiss seyn kann. Man kann daraus also auch die Logarithmen aller Sinus auf ebensoviele Decimalen ableiten, wenn man ihrer bedarf. Den zweiten Theil meiner Abhandlung hoffe ich auch bald vollenden zu können.[\textsuperscript{*})]
\par\noindent{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\indent Ungern schreibe ich Ihnen heute über die Realität oder Nicht-Realität der Integrallogarithmen, und zwar deswegen ungern, weil ich in einem Gedränge von andern Geschäften nicht Zeit gewinnen kann, Ihnen so ausführlich diessmal zu schreiben als ich wünschte und als nöthig wäre. Indess kann ich doch auch nicht ganz davon schweigen, und füge also noch einiges darüber bei, mit dem Wunsche, dass Sie solches nicht missverstehen mögen. Sie scheinen mir, theuerster \textsc{Bessel}, in Ihrem vorletzten Briefe nicht so wohl auf meine Ansichten entrirt zu seyn und darauf geantwortet zu haben, als vielmehr einige ganz neue Gründe für die Realität aufzustellen. Und doch scheint mir noch jetzt eine bestimmte Erklärung vorausgehen zu müssen, ob die Untersuchung, schlechthin und auf immer, nur auf reelle Argumente der Function
\[
\int\frac{e^x dx}{x}=Fx
\]
\noindent d. i. auf reelle Werthe von $x$ eingeschränkt oder auch auf imaginäre ausgedehnt werden soll. In jedem dieser beiden Fälle würde ich mich auf eine verschiedene Weise über die Sache erklären. Im letztern Fall sehe ich die imaginären Werthe von $x$ nicht als Hors d’Oeuvres, sondern als eben so gute Grössen an wie die reellen, und dann ist leicht zu zeigen, dass bei einem Übergange von einem negativen reellen Werthe von $x$ zu einem positiven reellen (und zwar bei einem Übergange nicht durch Zero, denn diesen statuire ich nicht, weil man sich da gar nichts klares denken kann, sondern durch die imaginären Werthe, welcher auf 1000 verschiedene Arten geschehen kann, z. B. indem Sie
\[
x=a(\cos\varphi+\surd{-1}\sin\varphi)
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Der hier folgende Teil des Briefes ist astronomischen Inhalts und bereits im VII. Band der Werke, S. 421 abgedruckt.]
\par}
\clearpage\SourceLeaf{383}\ArithmeticHead{376}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent setzen und $\varphi$ von $180^{0}$ bis $360^{0}$ wachsen lassen) keine Stetigkeit Statt findet, wenn Sie nicht \textls[120]{allgemein}
\[
Fx=A+\log x+x+\tfrac{1}{4}xx\ \text{etc.}
\]
\noindent setzen. — Im erstern Falle hingegen, wenn man $x$ bloss auf reelle Werthe einschränkt (was Sie aber doch nicht thun zu wollen scheinen) würde ich sagen, die Definition von $Fx$ sei nur halb bestimmt: Die Werthe derselben für positive $x$ sind von denen für negative durch eine unübersteigliche Kluft getrennt, sie bilden zwei Systeme für sich, zwischen denen \textls[120]{entweder} nur die Willkür oder irgend ein fremdes, ein neues Princip eine Verbindung stiften kann. Desswegen würde ich es in diesem Fall als zulässig betrachten, $Fx$ immer reell anzunehmen, und, weil diess das \textls[120]{einfachste ist}, für negative $x$
\[
Fx=A+\log(-x)+x+\tfrac{1}{4}xx+{.}\,{.}\,{.},
\]
\noindent für positive
\[
Fx=A+\log(+x)+\text{etc.}
\]
\noindent setzen (denn meiner Meinung nach hätte man übrigens eben so viel \textls[120]{Recht}, auch ein andres $A$ für positive, ein andres für negative anzunehmen, obwol diess unnatürlich seyn würde). Das fremde oder neue Princip, was hier zur Completirung der Definition dient, wäre, dass $F\omega$ und $F(-\omega)$ sich der Gleichheit desto mehr nähern sollen, je kleiner $\omega$ ist. Aber \textls[120]{zweckmässiger} scheint mir doch auch in diesem Falle folgendes Princip zu seyn: »\textls[120]{Wenn $\Phi(Fx)$ eine solche Function ist, die für ein sich dem 0 unendlich näherndes $x$ einen endlichen Werth behält, so soll die Stetigkeit in dem Puncte $x=0$ nicht unterbrochen werden.}« Nehme ich nun z. B. die Function
\[
e^{Fx}=y,
\]
\noindent so wird deren Stetigkeit offenbar unterbrochen, wenn Sie nicht \textls[120]{allgemein}
\[
Fx=A+\log x+\text{etc.}
\]
\noindent setzen, also $Fx$ imaginär für positive $x$, wenn Sie es für negative reell genommen haben. So liesse sich der Fall denken, dass bei Ihrer Art, die Integrallogarithmen zu fassen, man bei einer Aufgabe in die Nothwendigkeit käme zu sagen, die Auflösung sei:
\clearpage\SourceLeaf{384}\ArithmeticHead{377}{R}{GAUSS AN BESSEL.}
\[
y=e^{\operatorname{li}t}
\]
\noindent so lange $t<1$ und
\[
y=-e^{\operatorname{li}t}
\]
\noindent so bald $t>1$. —

\indent Das Wesentlichste, was ich auf Ihre \textls[120]{neuen} Gründe erwidern würde, besteht etwa in folgendem.

\indent 1\textsuperscript{0}. Ihre Bemerkung, dass die Entwicklung von $f(x+\lambda)$ in eine Reihe nach Potenzen von $\lambda$ nach \textsc{Taylors} Satze Ausnahmen leidet, scheint mir bei der Entwicklung von $Fx$ in
\[
A+\log x+x+\tfrac{1}{4}xx+\text{etc.}
\]
\noindent nicht ganz anwendbar zu seyn, da ja $\log x$ keine Potenz von $x$ ist und also eigentlich nicht $Fx$ sondern $Fx-\log x$ in eine \textls[120]{solche} Reihe entwickelt wird, und \textls[120]{hiebei} fällt Ihr Grund für die Ausnahme weg. — Ich weiss übrigens auch nicht, dass das \textsc{Taylor}sche Theorem jemals eine \textls[120]{unrichtige} Reihe geben kann, so lange sie \textls[120]{convergent} bleibt[\textsuperscript{*})], und so bald sie aufhört convergent zu seyn, hat ihre Summe als \textls[120]{Summe} keinen Sinn.

\indent 2\textsuperscript{0}. Sie schliessen aus
\[
\operatorname{li}x-\operatorname{li}\frac{1}{x}=C+2(\log x+\text{etc.})
\]
\noindent \textls[120]{indem Sie $x=1$ setzen}, $C=0$. Allein diess halte ich nicht für verstattet, weil ich mir bei $\operatorname{li}1$ gar keine eigentliche Grösse denken kann. Sie könnten \textls[120]{nach derselben Form des Beweises} auch ableiten $\tfrac{1}{0}=0$. Bezeichnet man die Function $\dfrac{1}{x}$ durch $fx$, so ist $fx+f(-x)=0$. Also $f0+f0=0$. Erlaubt man sich also $f0$ als eine bestimmte Grösse anzusehen, so folgt hieraus $2f0=0$ oder $f0=0$[\textsuperscript{**})].

\indent 3\textsuperscript{0}. Auf Ihre Bemerkung, dass Sie $\operatorname{li}x$ als die Summe aller $\dfrac{dx}{\log x}$[\textsuperscript{***})] von 0 an ansehen, ist im Vorigen schon implicite geantwortet. Sie können dann ohne ein neues Princip zu Hülfe zu nehmen über $x=1$ nicht hinaus.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Bekanntlich kann sich dieser Fall im Gebiete der realen Veränderlichen wohl ereignen, wie das von \textsc{Cauchy} angeführte Beispiel der Entwicklung von $e^{-\frac{1}{x^2}}$ nach Potenzen von $x$ zeigt ]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Die drei letzten Sätze dieses Absatzes lauten ursprünglich anders; in einer Nachschrift vom 10. Mai 1812 hat \textsc{Gauss} die ursprüngliche Fassung durch die im Text wiedergegebene ersetzt.]
\par\noindent\hspace*{\parindent}$\Biggl[$\textsuperscript{***}) In der Handschrift steht $\displaystyle\int\frac{dx}{\log x}\mathpunct{\raisebox{.35ex}{.}}\Biggr]$
\par}
\noindent X1.\hfill48\par
\clearpage\SourceLeaf{385}\ArithmeticHead{378}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent\hspace*{\parindent}Ich wünsche nichts mehr, liebster \textsc{Bessel}, als dass Sie diese Bemerkungen gütig aufnehmen und die Eile, womit sie niedergeschrieben sind, entschuldigen mögen. Vielleicht interessirt Sie noch folgender Zusatz zu meinem letzten Briefe[\textsuperscript{*})]. Ich habe den kleinsten imaginären Werth, der $Fx-\log x$ oder
\[
\int\frac{e^x-1}{x}dx=x+\frac{1}{4}xx+\text{etc.}
\]
\noindent $=0$ macht, sorgfältig berechnet und gefunden
\[
\begin{aligned}
x&=3{,}183\,297\pm6{,}896\,441\surd{-1}\\
&=7{,}598\,016\,(\cos65^{0}\,12'\,20^{\prime\prime}{,}8\pm i\sin65^{0}\,12'\,20^{\prime\prime}{,}8).
\end{aligned}
\]
\noindent Der nächste Werth ist beiläufig
\[
x=3{,}796\pm13{,}296i.
\]
\noindent Ich erkenne aber in diesen Zahlen bis jetzt nichts classisches.
\par\noindent{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe oben S. 370.]
\par}

\NumberedItem{7}
\HistoricTitle{\textsc{Gauss} an \textsc{Laplace}.}
\begin{flushright}Göttingen le 5 nov. 1812\end{flushright}
\noindent\hspace*{.27\linewidth}Monsieur

\indent Je vous dois encore mille remercimens pour le precieux cadeau, que vous m’avés fait l’honneur de me faire de votre \textit{Théorie des Probabilités}[\textsuperscript{**})]: M. \textsc{Olbers} m’a remis le second volume et Mr. \textsc{de Lindenau} le premier. Il est superflu de dire, combien la lecture de cet ouvrage m’a été et est encore intéressante et instructive. Vous aurés reçu une copie d’un mémoire sur une fonction transcendante très-générale, que j’ai eu l’honneur de vous envoïer. Ce mémoire ne contient que la première partie de mes recherches sur cette matière, je n’ai pas encore eu le loisir d’achever le second mémoire, qui en contiendra la suite. En effet outre les occupations habituelles de ma place, les calculs sur les perturbations m’ont couté depuis deux ans beaucoup de tems. Souvent je serais tenté de le regretter comme pouvant [être] peut être mieux
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) P. S. \textsc{Laplace}, \textit{Théorie analytique des Probabilités}, Paris 1812.]
\par}
\clearpage\SourceLeaf{386}\ArithmeticHead{379}{R}{GAUSS AN LAPLACE.}
\noindent emploïé qu’à des calculs machinals, si la considération de l’utilité d’un tel travail ne me consolait. Peut être il faudra encore une année entière pour achever les calculs de la perturbation produite par Jupiter seulement. Récemment pour prendre un peu de relâche après des calculs fastidieux, je me suis occupé du problème célèbre des attractions d’un spheroïde elliptique[\textsuperscript{*})]. C’est vous, Monsieur, qui il y a 30 ans en avés donné le premier la solution complète[\textsuperscript{**})], dont j’ai admiré tant de fois la subtilité. Je me flatte que la manière nouvelle, dont je traite cette question meritera l’attention des geometres. J’ai composé la dessus un mémoire qui sera lu bientôt à la Société Roïale et ensuite imprimé parmi ses »Commentationes«[\textsuperscript{***})]. J’ai l’honneur de vous offrir ici un Extrait de ce qui est essentiel au problème cité, et je vous prie de le presenter à l’Institut, duquel plusieurs membres ont bien merité du même problème. Vous verrés avec plaisir que deux pages m’ont suffi pour obtenir la solution complète.

\indent Continués Monsieur de m’honorer de votre bienveillance et agréés l’assurance de la plus profonde estime, avec laquelle j’ai l’honneur d’être votre très humble serviteur
\begin{flushright}\textsc{Charles-Frederic Gauss}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Vergl. die Tagebuchaufzeichnungen Nr. 142 vom 26. September und Nr. 143 vom 15. Oktober 1812.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Théorie des attractions des sphéroïdes et de la figure des planètes}, Histoire de l’Académie des Sciences, Année 1782, Paris 1785, Mémoires de Math. et Phys., S. 113.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum methodo novo tractata.} Soc. Reg. Scient. tradita XVIII. Mart. MDCCCXIII, Werke V, S. 1.]
\par}

\HistoricTitle{BEMERKUNGEN.}
{\small
\noindent\hspace*{\parindent}Die vorstehenden von \textsc{Gauss} zwischen dem 21. Oktober 1810 und dem 5. November 1812 geschriebenen Briefstellen gewähren einen Einblick in die verschiedenartigen Gedankenverbindungen, die \textsc{Gauss} um die Zeit der Abfassung der \textit{Disquisitiones circa seriem} an die Reihe \(F(\alpha,\beta,\gamma,x)\) angeknüpft hat. Das Interesse von \textsc{Gauss} am Integrallogarithmus geht, wie der Werke II, S. 444 abgedruckte Brief an \textsc{Encke} zeigt, bis in die Göttinger Studentenzeit zurück\textsuperscript{\(\dagger\)}), dem oben abgedruckten Briefe [5.] an \textsc{Laplace} entnehmen wir, daß \textsc{Gauss} sich auch schon 1800 mit der inexplikabeln Funktion \(\Psi(x)\) beschäftigt hat.

\indent Zu der Stelle des Briefes [3] an \textsc{Bessel}, wo von der \textls[100]{Fortsetzung} der Reihe \(F(\alpha,\beta,\gamma,x)\) auf Grund eines »höheren Prinzips« die Rede ist, vergleiche man die Schlußsätze des nachgelassenen art. 38. der Abhandlung \textit{circa seriem}, Werke III, S. 209–210. Die bei \textsc{Acunha} (1790) auftretende Erklärung des Logarithmus durch Umkehrung der Exponentialreihe, die \textsc{Gauss} in demselben Briefe lobend erwähnt, findet sich
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{\(\dagger\)}) Vergl. auch den Abschnitt [I.] des folgenden Hauptstücks \textit{Zur Lehre von den Reihen}.
\par\smallskip\noindent\hfill48\textsuperscript{*}
\clearpage\SourceLeaf{387}\ArithmeticHead{380}{L}{ANALYSIS BRIEFWECHSEL.}
\noindent auch in den beiden Preisschriften, die \textsc{Wolfgang} und \textsc{Johann Bolyai} 1837 der \textsc{Jablonowski}schen Gesellschaft der Wissenschaften eingereicht hatten; siehe P. \textsc{Stäckel}, \textit{Wolfgang und Johann Bolyai, Geometrische Untersuchungen}, Leipzig 1913, I, S. 129, 245 und II, S. 228. Über die Bezeichnung \(\sin^2\varphi,\cos^2\varphi\) hat sich \textsc{Gauss} in ähnlicher Weise wie hier S. 365 im Jahre 1814 auch öffentlich geäußert, siehe Werke IV, S. 361; vergl. dazu auch \textit{Briefwechsel zwischen Gauss und Schumacher} III, S. 292.

\indent Zu den auf die Integration im komplexen Gebiet bezüglichen Erörterungen des Briefes [4.] an \textsc{Bessel}\textsuperscript{*}) vergleiche man das im folgenden als Abschnitt [VI.] der \textit{Lehre von den Reihen} abgedruckte Bruchstück \textit{Bestimmung der Convergenz der Reihen u.s.w.}

\indent Über die von \textsc{Gauss} in dem Briefe [5.] berührte Aufgabe der Wahrscheinlichkeitsrechnung vergleiche man die Bemerkung zu der Aufzeichnung Nr. 113 in dem unten folgenden Abdruck des \textit{Tagebuchs}. Zu der in demselben Briefe erörterten Prioritätsfrage, oben S. 373–374, ist noch folgendes zu bemerken. In einem an \textsc{Gauss} gerichteten Briefe\textsuperscript{**}) vom 31. Mai 1809 schreibt \textsc{Legendre} in Bezug auf die Methode der kleinsten Quadrate:

\indent »Je ne vous dissimulerai-donc pas, Monsieur, que j’ai éprouvé quelque regret de voir qu’en citant mon mémoire pag. 221[\textsuperscript{***})], vous dites \textls[100]{principium nostrum quo jam inde ab anno 1795 usi sumus} etc. Il n’est aucune découverte qu’on ne puisse s’attribuer en disant qu’on avoit trouvé la même chose quelques années auparavant; mais si on n’en fournit pas la preuve en citant le lieu où on l’a publiée, cette assertion devient sans objet et n’est plus qu’une chose désobligeante pour le véritable auteur de la découverte. En Mathématiques il arrive très souvent qu’on trouve les mêmes choses qui ont été trouvées par d’autres et qui sont bien connues; c’est ce qui m’est arrivé nombre de fois, mais je n’en ai point fait mention et je n’ai jamais appelé \textls[100]{principium nostrum} un pr[incipe] qu’un autre avait publié avant moi. Vous êtes assez riche de [votre] fonds, Monsieur, pour n’avoir rien à envier à personne; et [je suis] bien persuadé au reste que j’ai à me plaindre de l’expression seulement et nullement de l’intention \({.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\)«

\indent Daß \textsc{Gauss} in seinem Briefe auf diese Prioritätsfrage einging, war durch einen an ihn gerichteten Brief von \textsc{Laplace} vom 15. November 1811 verursacht, in dem es in bezug auf die Methode der kleinsten Quadrate heißt:

\indent »Monsieur \textsc{gauss} dit dans son ouvrage sur le mouvement elliptique qu’il la possedait avant que M. \textsc{le gendre} l’ait publiée; je desirerois bien sçavoir si avant cette publication on avait imprimé quelque chose en allemagne sur cette méthode et je prie Monsieur \textsc{gauss} de vouloir bien m’en instruire.«

\indent In bezug auf den \textls[100]{Auszug} aus der Abhandlung über die Anziehung der elliptischen Sphäroide, den \textsc{Gauss} dem Briefe [7.] beigelegt hatte (siehe oben S. 379) vergleiche man die Briefe an \textsc{Schumacher} vom 31. Dezember 1812, \textit{Briefwechsel zwischen Gauss und Schumacher} I, 1860, S. 95, und an \textsc{Olbers} vom 8. April 1813, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 515. In seinem Antwortschreiben vom 20. November 1812 schreibt \textsc{Laplace} darüber das folgende:

\indent »A votre lettre était jointe une demonstration très simple du theorème sur les attractions des spheroïdes elliptiques. j’ai commencé par le lire et j’ai été ravi de sa simplicité. elle a produit le même effet sur ceux des membres de l’institut qui se sont occupés de cet objet et aux quels je l’ai communiquée suivant vos intentions. cette demonstration a quelque analogie avec une demonstration fort simple du même
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Dieser Teil des Briefes ist auch schon Werke VIII, S. 90–92 abgedruckt.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Der Brief befindet sich im \textsc{Gauss}archiv; die in der folgenden Wiedergabe eingeklammerten Worte sind aus der Handschrift beim Öffnen des Briefes weggeschnitten worden.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Werke VII, 1906, S. 253.
\clearpage\SourceLeaf{388}\ArithmeticHead{381}{R}{BEMERKUNGEN.}
\noindent theorème, donnée par M. \textsc{jvori}, geometre anglais, dans la seconde partie des transactions philosophiques de 1809[\textsuperscript{*})]. peut être, vous ne la connaissés pas; je vous engage à la voir. \({.}\;{.}\;{.}\;{.}\)«

\indent Diese Mitteilung von \textsc{Laplace} erwähnt \textsc{Gauss} in dem \textit{Additamentum} zu seiner Abhandlung, Werke V, S. 21 und in seiner \textit{Anzeige} vom 5. April 1813 in den Göttingischen Gelehrten Anzeigen, Werke V, S. 279, siehe insbesondere S. 285.

\indent Die vorstehend wiedergegebenen Auszüge aus Briefen von \textsc{Laplace} sind ebenso wie die Briefstellen [1.], [3.], [4.], [6.] an \textsc{Bessel} nach den im \textsc{Gauss}archiv befindlichen Handschriften, die an \textsc{Laplace} nach den ebenda befindlichen Abschriften abgedruckt. Es sind Abschriften von 8 Briefen von \textsc{Gauss} an \textsc{Laplace} vorhanden, deren Urschriften sich in Paris im Privatbesitz befinden, die Abschriften sind 1877 angefertigt und von J. \textsc{Bertrand}, dem damaligen vorsitzenden Sekretär der Pariser Akademie der Wissenschaften, beglaubigt.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) \textsc{James Ivory}, \textit{On the Attractions of homogeneous Ellipsoids} Philosophical Transactions of the Royal Society of London 1809, S. 345.
\par
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}
\clearpage}

\clearpage\NoSourceHead\SourceLeaf{389}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\HistoricTitle{[ZUR LEHRE VON DEN REIHEN.]}
\SourceGroup{I}
\HistoricTitle{NEUE METHODE DIE SUMME DER DIVERGIRENDEN REIHE\\
\(1-1+2-6+24-\text{etc.}\ [=]\ 0{,}5963\,{.}\,{.}\,{.}\)\\
ZU FINDEN.}
\HistoricCitation{[Ein Blatt in Fa, Kapsel 46a]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Es sei
\begin{equation}
x-x^2+2x^3-6x^4+\text{etc.}=\xi\tag*{[1]}
\end{equation}
\noindent und man wird finden
\begin{equation}
\xi+xx\xi'-x=0.\tag*{[2]}
\end{equation}
\noindent Diese Different[ial] Gl[eichung] muss so integrirt werden, dass für \(x=0,\ \xi=0\) werde; der Werth von \(\xi\), für \(x=1\), den wir \(c\) nennen[\textsuperscript{*})], ist die gesuchte Summe.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Wir bekommen durch fortgesetzte Differentiation folgende Gleich[ungen]:
\[
\begin{gathered}
\xi+xx\xi'-x=0\\
(1+2x)\xi'+xx\xi''-1=0\\
2\xi'+(1+4x)\xi''+xx\xi'''=0\\
6\xi''+(1+6x)\xi'''+xx\xi^{\mathrm{IV}}=0\\
12\xi'''+(1+8x)\xi^{\mathrm{IV}}+xx\xi^{\mathrm{V}}=0\\
\text{etc.}
\end{gathered}
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) In der Handschrift wird dieser Wert mit \(e\) bezeichnet.]\par}
\clearpage\endgroup

\clearpage\SourceLeaf{390}\ArithmeticHead{383}{R}{SUMMATION EINER DIVERGIRENDEN REIHE.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Hieraus folgt, dass für \(x=1\)
\[
\begin{aligned}
\xi&=c\\
\xi'&=-c+1\\
\xi''&=+3c-2\\
\xi'''&=-13c+8\\
\xi^{\mathrm{IV}}&=+73c-44\\
\xi^{\mathrm{V}}&=-501c+300\\
\xi^{\mathrm{VI}}&=+4051c-2420\\
\xi^{\mathrm{VII}}&=-37633c+22460.
\end{aligned}
\]
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Mithin der Werth von \(\xi\) für \(x=1-\omega\)
\begin{equation}
\left\{\begin{aligned}
&c\left(1+\omega+\frac32\omega^2+\frac{13}{6}\omega^3+\frac{73}{24}\omega^4+\frac{501}{120}\omega^5+\text{etc.}\right)\\[.5em]
&-\left(\omega+\omega^2+\frac86\omega^3+\frac{44}{24}\omega^4+\frac{300}{120}\omega^5+\frac{2420}{720}\omega^6+\text{etc.}\right)
\end{aligned}\right.\tag*{[3]}
\end{equation}
\noindent Diese Reihen convergiren, wenn \(\omega<1\).
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Endlich ist
\begin{equation}
c=\frac{\omega+\omega\omega+\frac86\omega^3+\text{etc.}}{1+\omega+\frac32\omega^2+\text{etc.}}\tag*{[4]}
\end{equation}
\begin{equation}
{}=1-\frac16\omega^2-\frac16\omega^3-\frac18\omega^4-\frac7{90}\omega^5-\frac{37}{1008}\omega^6-\frac{17}{3360}\omega^7\,{.}\,{.}\,{.}\tag*{[5]}
\end{equation}
\noindent für \(\omega=1\); also
\[
\setlength{\arraycolsep}{.4pt}
\begin{array}{r@{\quad}r@{}rrrr}
[1-]c={}&0{,}&1&6&6&7\\
&&1&6&6&6\\
&&1&2&5&{.}\\
&&&7&7&8\\
&&&3&6&7\\ \cline{2-6}
&&5&7&2&8\\
&&&&5&1
\end{array}
\]
\clearpage\SourceLeaf{391}\ArithmeticHead{384}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}[6]\end{center}
\begin{equation}
(A+ax)y+(B+bx)y'+(C+cx)y''\,{.}\,{.}\,{.}=0\tag*{[6]}
\end{equation}
\begin{equation}
Pe^{px}+Qe^{qx}+{.}\,{.}\,{.}\tag*{[7]}
\end{equation}
\[
\left.\begin{aligned}
&A{.}\,P+BPp\,{.}\,{.}\,{.}\\
&+A{.}\,Q+BQq\,{.}\,{.}\,{.}
\end{aligned}\right\}=0
\]
\begin{equation}
\frac1x y+xy'=1\tag*{[8]}
\end{equation}
\begin{equation}
-\frac1{xx}y+\left(1+\frac1x\right)y'+xy''=0\text{[\textsuperscript{*})]}\tag*{[9]}
\end{equation}
\begin{equation}
y=e^{\alpha x}+e^{\beta x}\tag*{[10]}
\end{equation}
\begin{equation}
\frac{\int e^{-1:x}dx:x}{e^{-1:x}}\mathpunct{\raisebox{.45ex}{.}}\tag*{[11]}
\end{equation}
\ClosingRule
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\(\Bigl[\)\textsuperscript{*}) In der Handschrift steht irrtümlich: \(\displaystyle\frac1x y+\left(1-\frac1{xx}\right)y'+xy''=0.\Bigl]\)\par}
\par\endgroup\ArithmeticHead{384}{L}{ANALYSIS.\quad NACHLASS.}

\ArithmeticHead{384}{L}{ANALYSIS.\quad NACHLASS.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}[7.]\par\medskip
\rule{.36\linewidth}{.4pt}\par\smallskip
{\small[Eintragungen im \textsc{Leiste}.]}\par\smallskip
\rule{.36\linewidth}{.4pt}
\end{center}
\noindent{\small[S. 58]}
\[
\begin{aligned}
1-x+\frac{xx}{4}-\frac{x^3}{36}+\text{etc.}&=\varphi\\[.5em]
x-\frac{x^2}{2}+\frac{x^3}{12}-\text{etc.}&=\psi\\[.5em]
\varphi'=-\psi:x,\qquad\psi'&=\varphi.
\end{aligned}
\]
\noindent{\small[S. 65]}
\[
z=1-x+\frac{x^2}{4}-\frac{x^3}{4{.}9}+{.}\,{.}\,{.}\ [=\varphi]
\]
\[
x\frac{dz}{dx}=-x+\frac{x^2}{2}-\frac{x^3}{4{.}3}+\frac{x^4}{4{.}9{.}4}\text{etc.}\ [=-\psi]
\]
\begin{equation}
x\frac{d^2z}{dx^2}+\frac{dz}{dx}+z=0.\tag*{[12]}
\end{equation}
\begin{equation}
\begin{aligned}[t]
z=yx^m,\qquad\frac{dz}{dx}&=mx^{m-1}y+x^m\frac{dy}{dx}\\[.7em]
\frac{d^2y}{dx^2}+\frac{2m+1}{x}\frac{dy}{dx}&+\left(\frac{mm}{xx}+\frac1x\right)y\ [=0]
\end{aligned}\tag*{[13]}
\end{equation}
\clearpage\SourceLeaf{392}\ArithmeticHead{385}{R}{SUMMATION EINER DIVERGIRENDEN REIHE.}
\begin{equation}
m=-\tfrac12\tag*{[14]}
\end{equation}
\begin{equation}
\frac{d^2y}{dx^2}+\left(\frac14\,\frac1{x^2}+\frac1x\right)y\ [=0].\tag*{[15]}
\end{equation}
\ClosingRule
\begin{center}[8.]\par\medskip
\rule{.36\linewidth}{.4pt}\par\smallskip
{\small[Aus dem \textit{Tagebuch}, Nr. 82.]}\par\smallskip
\rule{.36\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Seriei
\begin{equation}
x-\frac12x^2+\frac1{12}x^3-\frac1{144}x^4\,{.}\,{.}\,{.}\ [=\psi]\tag*{[16]}
\end{equation}
\noindent summam consideravimus invenimusque eam \(=0\), si
\begin{equation}
2\surd x+\frac3{16}\,\frac1{\surd x}-\frac{21}{1024}\,\frac1{\surd x^3}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi\text{[\textsuperscript{*})]}\tag*{[17]}
\end{equation}
\begin{flushright}Brunsv[igae,] Oct. 16. [1797]\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) In der Handschrift steht links vom Gleichheitszeichen im dritten Gliede \(\surd{.}\,3x\) statt \(\surd x^3\); vergl. in den \textls[120]{Bemerkungen} S. 389 die Bestätigung der obigen Formel]\par}
\par\endgroup\ArithmeticHead{385}{R}{SUMMATION EINER DIVERGIRENDEN REIHE.}

\ArithmeticHead{385}{R}{SUMMATION EINER DIVERGIRENDEN REIHE.}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}BEMERKUNGEN.\end{center}
\noindent\hspace*{\parindent}Mit der Aufgabe, die »Summe« der divergenten Reihe
\begin{equation}
1-1+2!-3!+4!-5!+{.}\,{.}\,{.}\tag*{(\(\alpha\))}
\end{equation}
\noindent zu finden, hat sich \textsc{Euler} in seiner Abhandlung \textit{De seriebus divergentibus}\textsuperscript{**}) beschäftigt. Die Reihe ist, wie \textsc{Euler} (a. a. O. S. 213, § 13) bemerkt, »a \textsc{Wallisio} hypergeometrica dicta, signis alternantibus instructa«\textsuperscript{***}). Im art. 1. des vorstehenden Bruchstücks schließt sich \textsc{Gauss} ganz an \textsc{Euler} an. \textsc{Euler} bildet (a. a. O. § 19, S. 220) die Reihe [1], zeigt, daß sie formal der Differentialgleichung [2] genügt, stellt dann die allgemeine Lösung von [1] in der Form [11] dar und erklärt die »Summe« von \((\alpha)\) durch die Gleichung
\begin{equation}
c=1-1+2-6+{.}\,{.}\,{.}=e\int_0^1e^{-\frac1x}\frac{dx}{x}\mathpunct{\raisebox{.45ex}{.}}\tag*{(\(\beta\))}
\end{equation}
\noindent Durch Verwandlung der Reihe [1] in einen Kettenbruch (a. a. O. § 21, S. 224) findet \textsc{Euler} dann für \(c\) den Wert \(0{,}5963473621237\)\textsuperscript{\(\dagger\)}). Im Sinne von H. \textsc{Poincaré} kann man die Beziehung der divergenten
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{**}) Novi Commentarii Acad. Petropol. \textbf{5} (1754/5) 1760, S. 205
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Hypergeometrisch heißt nach J. \textsc{Wallis} (\textit{Arithmetica infinitorum}, 1655, Propositio 190) eine Reihe, deren \(n\)-tes Glied das Produkt der \(n\) ersten Glieder einer arithmetischen Reihe ist. Auch \textsc{Gauss} bedient sich im art. 29 der Abhandlung \textit{circa seriem}, Werke III, S. 159 dieses Kunstausdrucks.
\par\noindent\hspace*{\parindent}\textsuperscript{\(\dagger\)}) In den \textit{Institutiones calculi differentialis}, 1755, Pars posterior, Cap. I, § 10, III (L. \textsc{Euleri} Opera
\par}
\par\smallskip\noindent X1.\hfill49
\clearpage\SourceLeaf{393}\ArithmeticHead{386}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Potenzreihe [1] zu der Differentialgleichung [2], der sie formal genügt, so aussprechen, daß der Ausdruck
\[
\frac1{x^n}\bigl(\xi_0-x+1!x^2-2!x^3+{.}\,{.}\,{.}+(-1)^n(n-1)!x^n\bigr),
\]
\noindent wo
\begin{equation}
\xi_0=e^{\frac1x}\int_0^x e^{-\frac1x}\frac{dx}{x}\tag*{(\(\gamma\))}
\end{equation}
\noindent ist, für jeden positiven ganzzahligen Wert von \(n\) sich dem Grenzwerte Null nähert, wenn \(x\) als reale positive Größe in den Punkt \(x=0\) einrückt\textsuperscript{*}); man sagt die Reihe [1] stelle die Lösung \((\gamma)\) der Differentialgleichung [2] für kleine positive Werte von \(x\) asymptotisch dar.

\indent\textsc{Gauss} schlägt zur Bestimmung der durch die Gleichung \((\beta)\) definierten Konstanten \(c\) in den artt. 2.—5. der vorstehenden Aufzeichnung den folgenden Weg ein. Er entwickelt die allgemeine Lösung der Differentialgleichung [2] nach Potenzen von \(\omega=1-x\); diese in der Umgebung der regulären Stelle \(x=1\), d. h. also für \(|\omega|<1\) konvergente Entwicklung [3] hängt linear von dem Werte \(c\) ab, den die Lösung für \(x=1\) annimmt, und zwar ist in [3] die mit \(c\) multiplizierte Reihe die Entwicklung von \(e^{\frac1x-1}\), die in der zweiten Zeile in der Klammer stehende Reihe die Entwicklung von
\[
-e^{\frac1x}\int_1^x e^{-\frac1x}\frac{dx}{x}
\]
\noindent nach Potenzen von \(\omega\). In [4] stellt also der Quotient rechts vom Gleichheitszeichen die Funktion
\begin{equation}
-e\int_1^x e^{-\frac1x}\frac{dx}{x}=e\int_0^\omega e^{-\frac1{1-\omega}}\frac{d\omega}{1-\omega}\tag*{(\(\delta\))}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent omnia, ser. I, vol. 10, S. 225) betrachtet \textsc{Euler} die divergente Reihe
\begin{equation}
1-2!+3!-4!+{.}\,{.}\,{.}\tag*{(\(\alpha'\))}
\end{equation}
\noindent und gibt ihre »Summe« mit \(0{,}4036524077\) an, was in den vier letzten Stellen von dem Werte \(1-c\) abweicht. Daß die letzten Stellen des von \textsc{Euler} im \textit{Calculus differentialis} angegebenen Wertes der »Summe« von \((\alpha')\) unrichtig sind, bemerkt \textsc{Mascheroni} in seinen oben S. 369, Fußnote, angeführten \textit{Adnotationes} siehe a. a. O. S. 426), wo er zwischen der »Summe« \(c\) der Reihe \((\alpha)\) und der \textsc{Euler-Mascheroni}schen Konstanten \(A=0{,}57721\,{.}\,{.}\,{.}\) die Beziehung
\[
c+e\left(A-1+\frac1{2{.}2!}-\frac1{3{.}3!}+\frac1{4{.}4!}-{.}\,{.}\right)=0
\]
\noindent herleitet. Die Lösung [11] der Differentialgleichung [2] verwandelt sich durch die Transformation \(x=-\dfrac1{\log z}\), wenn man noch \(0\) als untere Grenze des Integrals nimmt, in \(-\dfrac1z\operatorname{li}z\), die Reihe [1] geht durch dieselbe Transformation in die von \textsc{Mascheroni} a. a. O. S. 426 in der Gleichung (3) angegebene divergente Entwicklung des Integrallogarithmus über.
\par\noindent\hspace*{\parindent}\textsuperscript{*}) Vergl. J. \textsc{Horn}, \textit{Über das Verhalten der Integrale einer linearen Differentialgleichung erster Ordnung in der Umgebung einer Unbestimmtheitsstelle}, \textsc{Crelles} Journal für Mathematik \textbf{120}, 1899, S. 1, wo S. 17 gerade die Differentialgleichung [2] als Beispiel behandelt wird.
\par}
\clearpage\SourceLeaf{394}\ArithmeticHead{387}{R}{BEMERKUNGEN ZUR REIHENLEHRE.\quad ABSCHNITT I.}
\noindent dar und in [5] steht rechts vom Gleichheitszeichen die Entwicklung dieser Funktion in der Umgebung von \(x=1\) oder \(\omega=0\), nach Unterdrückung des Faktors \(\omega\).

\indent Die Funktion \((\delta)\) nähert sich dem Grenzwerte \(c\), wenn \(x\) mit einem zwischen \(-\dfrac\pi2\) und \(\dfrac\pi2\) gelegenen Argument in den Punkt \(0\) einrückt, also jedenfalls wenn die Annäherung zwischen zwei von \(x=0\) auslaufenden Sehnen des Konvergenzkreises der in [5] auftretenden Reihe erfolgt. Die Angabe von \textsc{Gauss}, daß diese Reihe für \(\omega=1\) oder \(x=0\) die durch die Gleichung \((\beta)\) definierte Konstante \(c\) darstellt, wird also\textsuperscript{*}) bestätigt sein, wenn es gelingt, die Konvergenz jener Reihe für \(\omega=1\) zu erweisen. \textsc{Gauss} hat in der hier vorliegenden Aufzeichnung diesen Konvergenzbeweis nicht geliefert, er läßt sich aber in folgender Weise erbringen.

\indent Wie L. \textsc{Fejér} gezeigt hat\textsuperscript{**}) gilt für die Koeffizienten der Entwicklung
\[
\frac{e{.}\,e^{-\frac1{1-\omega}}}{1-\omega}=\gamma_0+\gamma_1\omega+\gamma_2\omega^2+{.}\,{.}
\]
\noindent die asymptotische Darstellung
\[
\gamma_n=\sqrt{\frac e\pi}\,\frac{\sin\left(2\surd n+\frac\pi4\right)+\frac{\lambda(n)}{n^{\frac14}}}{n^{\frac14}},\qquad(n=1,2,3,{.}\,{.}\,{.}),
\]
\noindent wo \(\lambda(n)\) dem absoluten Betrage nach für jedes \(n\) kleiner ist als eine angebbare Konstante. Hieraus ergeben sich für die Entwicklung der Funktion \((\delta)\)
\[
e\int_0^\omega e^{-\frac1{1-\omega}}\frac{d\omega}{1-\omega}=g_1\omega+g_2\omega^2+g_3\omega^3+{.}\,{.}\,{.}
\]
\noindent zwei Folgerungen, die wir einer brieflichen Mitteilung von L. \textsc{Fejér} entnehmen. »Erstens ist
\[
|g_n|=\left|\frac{\gamma_{n-1}}n\right|<\frac{\text{const.}}{n^{\frac54}},
\]
\noindent was die unbedingte Konvergenz der Reihe
\[
g_1+g_2+g_3+{.}\,{.}\,{.},
\]
\noindent d. h. also der Reihe [5] für \(\omega=1\) erkennen läßt. Zweitens zeigt die asymptotische Darstellung von \(\gamma_n\), daß die \(g_n\) in unendlich viele Gruppen zerfallen, in denen abwechselnd das positive bezw. negative Vorzeichen herrscht«. —

\indent Der letztere Umstand erklärt es, weshalb \textsc{Gauss} bei der von ihm (am Ende des art. 5, S. 383) vorgenommenen Summation erster Glieder eine schlechte Annäherung an den wahren Wert der Konstanten \(c\) erhielt.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Nach einem bekannten Satze von \textsc{Abel}, siehe Oeuvres, nouv. édit. I, Christiania 1881, S. 223, Théorème IV, vergl. A. \textsc{Pringsheim}, Münchener Sitzungsberichte \textbf{27}, 1897, S. 347.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Siehe Comptes Rendus \textbf{147}, Paris 1908, S. 1040; der Beweis, der sich auf ein von \textsc{Riemann} in seiner Habilitationsschrift über trigonometrische Reihen (§ 13, \textsc{Riemanns} Werke, 2. Aufl., S. 260 ff.) gegebenes Verfahren gründet, ist ausgeführt im Mathem. und naturw. Anzeiger (Értesitö) der ungar. Akademie der Wissensch. \textbf{27}, 1909, S. 1, einen andern Beweis der \textsc{Fejér}schen Formel findet man bei O. \textsc{Perron}, Archiv der Mathem. und Physik, 3. Reihe, \textbf{22}, 1914, S. 329.
\par}
\begin{flushright}49\textsuperscript{*}\end{flushright}
\clearpage\SourceLeaf{395}\ArithmeticHead{388}{L}{ANALYSIS.\quad NACHLASS.}
\indent Im art. [6.] hat nun \textsc{Gauss} versucht, die Beziehung der divergenten Reihe [1] zu der Differentialgleichung [2] in der Weise klar zu stellen, daß er einen Zusammenhang mit den Untersuchungen von \textsc{Laplace} über die homogene lineare Differentialgleichung mit linearen Koeffizienten (siehe die Gleichung [6]) herstellte\textsuperscript{*}). Die Formel [7] weist deutlich auf die asymptotischen Reihenansätze von \textsc{Laplace} hin. \textsc{Gauss} geht durch Differentiation von der Differentialgleichung [2] oder [8] zu der homogenen linearen Differentialgleichung zweiter Ordnung [9] über, die, wenn man \(\dfrac1x\) als neue unabhängige Veränderliche einführt, die Form
\begin{equation}
x\frac{d^2y}{dx^2}+(1-x)\frac{dy}{dx}-y=0\tag*{\([9]'\)}
\end{equation}
\noindent annimmt. Diese Gleichung \([9]'\) ist in der Tat ein besonderer Fall der \textsc{Laplace}schen Differentialgleichung [6]; sie ist zwar in dem \textsc{Gauss}schen Texte nicht ausdrücklich angegeben, aber der Ansatz [10], der ebenso wie [7] zu der asymptotischen Darstellung in der Nähe von \(x=\infty\) gehört, bezieht sich nicht auf [9] sondern auf \([9]'\).

\indent Dem die artt. 1.—[6.] umfassenden Bruchstück haben wir in den artt. [7.] und [8.] zwei andere Aufzeichnungen hinzugefügt, die namentlich mit den Betrachtungen des art. [6.] eng zusammenhängen. Die in [7.] eingeführten Reihen \(\varphi\) und \(\psi\) sind sogenannte \textsc{Bessel}sche oder Zylinderfunktionen, und zwar haben wir in der jetzt üblichen Bezeichnungsweise
\[
\varphi=J_0(2\sqrt{x}),\quad\psi=-x\varphi'=-\sqrt{x}\,J'_0(2\sqrt{x})=\sqrt{x}\,J_1(2\sqrt{x}),
\]
\noindent wo
\[
\begin{aligned}
J_0(t)&=\sum_{n=0}^\infty\frac{(-1)^n}{(n!)^2}\left(\frac t2\right)^{2n},\\[.5em]
J_1(t)&=\sum_{n=0}^\infty\frac{(-1)^n}{n!(n+1)!}\left(\frac t2\right)^{2n+1}
\end{aligned}
\]
\noindent ist\textsuperscript{**}). Die Differentialgleichung [12], der \(\varphi\) genügt, ist ein besonderer Fall der \textsc{Laplace}schen Gleichung [6] des art. [6.]. Daß \textsc{Gauss} die für große Werte von \(x\) geltenden asymptotischen Darstellungen der ganzen transzendenten Funktionen \(\varphi\) und \(\psi\) betrachtet hat, zeigt die im art. [8.] wiedergegebene Aufzeichnung Nr. 82 des \textit{Tagebuchs}, wo in der Gleichung [17] eine asymptotische Bestimmung für die Nullstellen der Funktion \(\psi\) gegeben wird\textsuperscript{***}) J. \textsc{Horn} bestätigt die Gleichung [17] durch die folgende Rechnung.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Siehe \textsc{de la Place}, \textit{Mémoire sur les approximations des formules qui sont fonctions de très-grands nombres}, Histoire de l’Académie des Sciences, année 1782, Paris 1785, Mémoires, S. 1 ff.; siehe insbesondere S. 47 ff.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Die Funktion \(J_0(t)\) findet sich wohl zuerst bei \textsc{Daniel Bernoulli}, \textit{Theoremata de oscillationibus corporum etc.} Commentarii Acad. Petrop. \textbf{6} (1732/33) 1738, S. 116, 118, die Differentialgleichung, der sie Genüge leistet, ebenda \textbf{7} (1734/35) 1740, S. 171. Die allgemeine \textsc{Bessel}sche Funktion \(J_\nu(t)\) kommt in der Abhandlung von \textsc{Euler} \textit{De motu vibratorio tympanorum}, Novi Commentarii Acad. Petropol. \textbf{10}, (1764) 1766, S. 243, auf S. 256 vor; diese Abhandlung hat \textsc{Gauss} jedenfalls gekannt.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Die asymptotische Darstellung von \(J_0(t)\) findet sich zuerst veröffentlicht bei S. D. \textsc{Poisson}, \textit{Sur la distribution de la chaleur dans les corps solides}, Journal de l’École Polytechnique, cah. 19, 1823, S. 249, auf S. 350; die analoge Darstellung für \(J_1(t)\) gibt wohl zum ersten Male P. A. \textsc{Hansen}, \textit{Ermittelung der absoluten Störungen u.s.w.} I. Theil, Schriften der Sternwarte Seeberg, Gotha, 1843, S. 115, § 51, der auch in einer Fußnote auf S. 116 die asymptotische Formel
\par}
\clearpage\SourceLeaf{396}\ArithmeticHead{389}{R}{BEMERKUNGEN ZUR REIHENLEHRE.\quad ABSCHNITT I.}
\indent »Für die \textsc{Bessel}sche Funktion \(J_1(x)\) gilt\textsuperscript{*}) die asymptotische Darstellung
\[
J_1(x)=\sqrt{\frac2{\pi x}}\left\{P\cos\left(\frac{3\pi}4-x\right)+Q\sin\left(\frac{3\pi}4-x\right)\right\},
\]
\noindent wo
\[
P=1+\frac{15}{128x^2}-{.}\,{.}\,{.},\quad Q=\frac3{8x}-\frac{105}{1024x^3}+{.}\,{.}\,{.}
\]
\noindent ist. Die Gleichung \(J_1(x)=0\) schreibt sich also
\[
\operatorname{cotg}\left(\frac{3\pi}4-x\right)=\operatorname{tg}\left(x-\left(k+\frac14\right)\pi\right)=-\frac QP=-\frac3{8x}+\frac{75}{512x^3}\,{.}\,{.}\,{.},
\]
\noindent wo \(k\) eine ganze Zahl bedeutet; hieraus folgt
\[
\left(k+\frac14\right)\pi-x=\operatorname{arctg}\left(\frac3{8x}-\frac{75}{512x^3}\,{.}\,{.}\,{.}\right)=\frac3{8x}-\frac{21}{128x^3}\,{.}\,{.}\,{.},
\]
\noindent also
\[
x+\frac3{8x}-\frac{21}{128x^3}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi.
\]
\noindent Aus der Gleichung \(\psi=0\) oder \(J_1(2\sqrt{x})=0\) folgt demnach
\[
2\sqrt{x}+\frac3{16\sqrt{x}}-\frac{21}{1024x\sqrt{x}}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi,
\]
\noindent was mit der Formel [17] übereinstimmt«.

\indent Es steht hiernach fest, daß \textsc{Gauss} die asymptotische Darstellung der Funktion \(\psi\), mindestens so weit, als sie in der vorstehenden Rechnung benutzt wird, am 16 Oktober 1797, wo er die Tagebuchnotiz Nr. 82 schrieb, gekannt hat. Aus derselben Zeit dürften auch die Leisteaufzeichnung art. [7.] und der die artt. 1.—[6.] enthaltende Zettel stammen. Untersuchungen zum \textsc{Kepler}schen Problem, die \textsc{Gauss} einige Jahre später angestellt hat, und die mit den hier besprochenen Ansätzen zusammenhängen, sind weiter unten im Abschnitt [VII.] abgedruckt; vergl. die Bemerkungen zum Abschnitt [VII.] und zu dem auf diesen Abschnitt folgenden Briefwechsel.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\[
\lambda=\frac12\pi\left(k+\frac12\right)-\frac3{32\lambda}+\frac{21}{2048\lambda^3}-\frac{1899}{327680\lambda^5}\pm\text{etc.}
\]
\noindent für die Wurzeln der Gleichung \(J_1(t)=0\) aufstellt. Wie man sieht, stimmt diese Formel mit der \textsc{Gauss}schen Gleichung [17] überein.
\par\noindent\hspace*{\parindent}\textsuperscript{*}) Siehe \textsc{Hansen} a. a. O.
\par}
\ClosingRule
\clearpage\endgroup

\clearpage\NoSourceHead\SourceLeaf{397}
\SourceGroup{II}
\HistoricTitle{GRUNDBEGRIFFE DER LEHRE VON DEN REIHEN.}
\HistoricCitation{[Handschrift von 6 Seiten in Fa, Kapsel 46 a.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Der Inbegriff einer jeden Anzahl beliebiger Grössen kann im weitern Sinne des Worts \textls[120]{eine Reihe} genannt werden; indess würde diese Ausdehnung des Begriffs wenig Nutzen haben und man beschränkt daher in der höhern Mathematik den Ausdruck \textls[120]{Reihe} auf den Inbegriff solcher Grössen, die, insofern man jeder derselben ihre eigene \textls[120]{Stelle} anweiset, d. i. die erste, zweite, dritte Grösse u. s. f. unterscheidet. alle \textls[120]{nach einem Princip} bestimmt werden. Der wesentliche Charakter einer Reihe ist also, dass für jeden Ort in derselben die entsprechende Grösse (das \textls[120]{Glied} der Reihe) sofort völlig bestimmt ist, und es daher als möglich angesehen wird, sobald man das Princip nach welchem die Reihe gebildet wird (ihr \textls[120]{Gesetz}) kennt, sie soweit man will fortzusetzen. Den Ort eines jeden Gliedes bezeichnet man durch eine Zahl, die der \textls[120]{Index} desselben heisst, so dass 1 der Index des ersten Gliedes ist, 2 der des zweiten u. s. f.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Der hier gegebene Begriff einer Reihe ist von weiterem Umfange als der gewöhnliche, da man sie durch den Inbegriff der Werthe einer Function Einer veränderlichen Grösse erklärt, welche dieselbe erhält, indem man diese veränderliche Grösse nach und nach \(=1,\,2,\,3\) u s. f. setzt, wenn man anders nicht auch den Ausdruck Function in einer ausgedehnteren Bedeutung nehmen
\clearpage\SourceLeaf{398}\ArithmeticHead{391}{R}{GRUNDBEGRIFFE DER LEHRE VON DEN REIHEN.}
\noindent will, als bisher geschehen ist. Denn nach dieser Erklärung wäre z. B. die Reihe der Primzahlen \(1,\,2,\,3,\,5,\,7\) u. s. f. oder jede daraus abgeleitete wie
\[
1,\ \frac14,\ \frac19,\ \frac1{25},\ \frac1{49},\ \frac1{121}\ \text{u. s. f.}
\]
\noindent nicht unter den Reihen enthalten, welches dem Sprachgebrauche weniger gemäss ist. Zum Unterschiede kann man solche Reihen, wo jedes Glied durch eine analytische Function des Index dargestellt wird, \textls[120]{analytische} Reihen nennen, so wie man die Function selbst, allgemein vorgestellt. das \textls[120]{allgemeine Glied} der Reihe zu nennen pflegt.

\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Ist eine Reihe \(a',\,a'',\,a'''\) u. s. f. \({.}\,{.}\,{.}\ [R]\), in welcher für jeden endlichen Index das entsprechende Glied einen endlichen reellen Werth erhält, so beschaffen, dass in ihr, so weit man sie auch fortsetzt, kein Glied vorkommt, das grösser\textsuperscript{*}) als eine gegebene Grösse \(\lambda\) wäre, so kann man \(\lambda\) eine obere Grenze für die Reihe nennen (limes supra seriem, une limite en plus); ist hingegen keine Grösse gross genug, um nach diesem Begriffe eine obere Grenze genannt werden zu können, oder mit andern Worten, kann man in der Reihe zu so grossen Grössen als man will oder zu grössern gelangen, wenn man sie nur weit genug fortsetzt, so sagt man die Reihe habe keine obere Grenze. Es ist klar, dass wenn \(\lambda\) eine obere Grenze der Reihe \([R]\) ist, jede Grösse, welche grösser als \(\lambda\) ist, gleichfalls eine obere Grenze der Reihe sein werde, und im Fall nicht schon \(\lambda\) selbst die kleinste obere Grenze ist, wird es noch kleinere als \(\lambda\) geben; nun ist es aber von selbst klar, dass es kleinere Grössen als \(\lambda\) gebe, die nicht mehr obere Grenzen der Reihe genannt werden können; lässt man demnach \(\lambda\) durch alle Zwischengrössen stetig abnehmen, so muss man nothwendig auf eine kleinste obere Grenze \(L'\) kommen, die also die
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\textsuperscript{*}) Die Wörter grösser und kleiner werden hier allemal, wo nicht das Gegentheil erinnert wird, mit Rücksicht auf die Zeichen verstanden, so dass 0 und jede positive Grösse grösser als jede negative, und von zwei negativen Grössen diejenige die grössere genannt wird, die ohne Rücksicht auf das Zeichen die kleinere wäre. Eben so sind die Ausdrücke zunehmen und abnehmen zu verstehen.\par}
\clearpage\SourceLeaf{399}\ArithmeticHead{392}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Eigenschaft haben wird, dass kein Glied der Reihe \([R]\) grösser als \(L'\) ist, wohl aber in dieser Reihe, wenn sie nur weit genug fortgesetzt wird, Glieder vorkommen können, die grösser sind, als jede andere Grösse, die kleiner als \(L'\) ist.

\indent Ganz auf ähnliche Weise kann \(\mu\) eine untere Grenze (une limite en moins) der Reihe \([R]\) heissen, wenn in derselben kein Glied vorkommen kann, das kleiner als \(\mu\) wäre, woraus von selbst erhellet, was Reihen sind, die keine untere Grenze haben. Bei jeder Reihe, die untere Grenzen hat, wird es eine grösste untere Grenze \(M'\) geben, so dass jede grössere Grösse als \(M'\) nicht mehr untere Grenze der Reihe heissen kann. — Da wir diese kleinsten obern und grössten untern Grenzen allein brauchen, so wollen wir dieselben in der folge schlechthin die obere, und die untere Grenze nennen und also den vorigen allgemeinern Begriff einer obern oder untern Grenze, welchen wir bloss zur Ableitung des gegenwärtigen gebraucht haben, ganz bei Seite setzen.

\indent Übrigens sieht man leicht ein, dass es zwei verschiedene Arten gebe, wie eine Grösse \(L'\) die obere Grenze einer Reihe sein könne; entweder nemlich, wenn es in der Reihe wirklich ein Glied (oder mehrere) gibt, dass [es] der \(L'\) gleich ist, die übrigen aber alle kleiner sind, oder, wenn zwar kein der Grösse \(L'\) gleiches Glied in der Reihe vorkommen kann, aber doch, wenn \([R]\) weit genug fortgesetzt wird, Glieder, die so wenig als man will von \(L'\) abweichen. Ganz auf dieselbe Art verhält es sich mit den untern Grenzen.

\indent Auf diese Weise gibt es vier verschiedene Arten von Reihen:
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\labelwidth}{2.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.35em}\setlength{\parsep}{0pt}}
\item[I.] Reihen, die weder eine obere noch eine untere Grenze haben, z. B. \(1,\allowbreak\,-2,\allowbreak\,+3,\allowbreak\,-4,\allowbreak\,+5\) u. s. f.
\item[II.] Reihen, die keine obere aber eine untere Grenzen haben, wie \(1,\,2,\,3,\,4\) u. s. f., wovon die untere Grenze 1.
\item[III.] Reihen, die keine untere aber eine obere Grenze haben, wie \(-1,\,-2,\,-3\) u. s. f.
\item[IV.] Reihen, die so wohl eine obere als eine untere Grenze haben. Diese beiden Grenzen werden immer ungleich sein, wenn nicht alle Glieder der Reihe einander gleich sind. Z B \(\frac12,\,\frac23,\,\frac34,\,\frac45\) u. s. f , wo die obere Grenze 1, die untere \(\frac12\).
\end{list}
\indent Die letztere Art von Reihen ist hier für uns die wichtigste.

\clearpage\SourceLeaf{400}\ArithmeticHead{393}{R}{GRUNDBEGRIFFE DER LEHRE VON DEN REIHEN.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Wenn die Reihe \(a',\,a'',\,a'''\) u. s. f. die obere Grenze \(L'\) hat, so sieht man leicht, dass dieselbe auch mit Weglassung des ersten Gliedes, oder die Reihe \(a'',\,a'''\) u. s. f. eine obere Grenze \(L''\) haben müsse, und zwar wird \(L''\) kleiner als \(L'\) sein, wenn \(a'=L'\) und die folgenden Glieder alle wenigstens um eine bestimmte Grösse kleiner sind; sonst wird sein \(L''=L'\), in keinem Falle aber \(L''>L'\). Auf gleiche Art wird die Reihe \(a''',\,a^{\mathrm{IV}}\) u. s. f. die obere Grenze \(L'''\) haben, die Reihe \(a^{\mathrm{IV}},\,a^{\mathrm{V}}\) u. s. f. die obere Grenze \(L^{\mathrm{IV}}\) u. s. f., und so werden alle diese obern Grenzen eine neue Reihe bilden \(L',\,L'',\,L''',\,L^{\mathrm{IV}}\) u. s. f., in welcher kein Glied grösser[\textsuperscript{*})] als das vorhergehende sein kann. So leitet man aus der ursprünglichen Reihe \(-1,\,-2,\,-3\) u. s. f. die Reihe \(-1,\,-2,\,-3\) u. s. f. als obere Grenzen Reihe ab, die mit jener selbst überein kommt; aus der Reihe
\[
\frac12,\ \frac23,\ \frac34\ \text{u. s. f.}
\]
\noindent diese \(1,\,1,\,1\) u. s. f. wo alle Glieder 1 sind; aus der Reihe
\begin{equation}
1,\ \frac12,\ -\frac14,\ -\frac38,\ -\frac1{16},\ \frac5{32},\ \frac7{64},\ -\frac3{128}\ \text{u. s. f.,}\tag*{[1]}
\end{equation}
\noindent welche aus Entwickelung des Bruches
\begin{equation}
\frac1{1-\frac12x+\frac12xx}\tag*{[2]}
\end{equation}
\noindent entsteht\textsuperscript{**}), diese
\[
1,\ \frac12,\ \frac5{32},\ \frac5{32},\ \frac5{32},\ \frac5{32},\ \frac7{64},\ \frac{23}{1024}\ \text{u. s. f.}
\]
\noindent Auf gleiche Art werden, wenn die Reihe \(a',\,a'',\,a''',\,a^{\mathrm{IV}}\) u. s. f. eine untere Grenze \(M'\) hat, auch die Reihen \(a'',\,a'''\) u. s. f., \(a''',\,a^{\mathrm{IV}}\) u. s. f., \(a^{\mathrm{IV}},\,a^{\mathrm{V}}\) u. s. f. u. s. f. untere Grenzen \(M'',\,M''',\,M^{\mathrm{IV}}\) u. s. f. haben, und diese werden eine neue Reihe \(M',\,M'',\,M''',\,M^{\mathrm{IV}}\) u. s. f. bilden, in welcher kein Glied kleiner sein kann als das vorhergehende.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Die Handschrift hat: \textls[120]{kleiner}.]
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Die Gründe, worauf die Formation dieser Reihen beruhet, werden anders wo vorgetragen werden.
\par}
\par\smallskip\noindent X1.\hfill50
\clearpage\endgroup

\clearpage\SourceLeaf{401}\ArithmeticHead{394}{L}{ANALYSIS. NACHLASS.}
\noindent\hspace*{\parindent}Wenn beide Umstände sich vereinigen, dass die ursprüngliche Reihe sowohl eine obere als eine untere Grenze hat, oder zur IV\,ten Gattung gehört, so kann in [der] Reihe \(L',\,L'',\,L'''\) u. s. f. kein Glied vorkommen, das kleiner als irgend ein Glied der Reihe \(M',\,M'',\,M'''\) u. s. f. wäre. Denn gesetzt es wäre \(L'<M^m\), so würde wenn \(n\) irgend eine ganze Zahl bedeutet, die kleiner als 1 und \(m\) (oder auch der kleinsten von beiden gleich) ist, sein \(L^n\leqq L'\), \(M^n\geqq M^m\) und folglich \(L^n<M^n\), welches widersprechend ist, da \(L^n\) die obere, \(M^n\) die untere Grenze von Einer und derselben Reihe \(a^n,a^{n+1},a^{n+2}\) etc. bedeuten. — Hieraus folgt nun leicht, dass die Reihe \(L',\,L'',\,L'''\) u. s. f. eine untere, die Reihe \(M',\,M'',\,M'''\) u. s. f. aber eine obere Grenze haben werde; jene wollen wir durch \(L\), diese [durch] \(M\) bezeichnen\textsuperscript{*}), und man begreift leicht, dass \(L\) nicht kleiner als \(M\) sein könne, sondern entweder \(L>M\) oder \(L=M\) sein müsse. \(L\) nennen wir die letzte obere Grenze der ursprünglichen Reihe \([R]\), \(M\) die letzte untere derselben. Zugleich erhellet, dass \(L,\,M\) auch die letzten beiderseitigen Grenzen der Reihen \(a'',\,a''',\,a^{\mathrm{IV}}\) u. s. f.; \(a''',\,a^{\mathrm{IV}}\) u. s. f. u. s. f. sein werden, oder dass man bei Bestimmung der letzten Grenzen einer Reihe von ihren Anfangsgliedern so viele weglassen kann, als man will.
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}\textls[120]{Erklärung}. Wenn in einer Reihe der vierten Art die letzte obere Grenze und die letzte untere einander gleich sind, so nennt man sie die \textls[120]{absolute} Grenze der Reihe.
\begin{center}6.\end{center}
\noindent\hspace*{\parindent}\textls[120]{Lehrsatz}. Wenn \(a,\,a',\,a''\) etc. eine Reihe ist, die die absolute Grenze \(A\) hat; \(b,\,b',\,b'',\,b'''\) etc. eine Reihe, deren absolute Grenze \(B\), so hat die Reihe \(a+b,\,a'+b',\,a''+b''\) etc. die absolute Grenze \(A+B\).
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\textsuperscript{*}) Die erstere Reihe wird auch eine obere Grenze \(L'\), die zweite eine untere \(M'\) haben, auf die aber nicht weiter Rücksicht genommen zu werden braucht.\par}

\clearpage\SourceLeaf{402}\ArithmeticHead{395}{R}{BEMERKUNGEN ZUR REIHENLEHRE. ABSCHNITT II.}
\begin{center}BEMERKUNGEN.\end{center}
\noindent\hspace*{\parindent}Die Begriffe und Sätze, die \textsc{Gauss} in dem vorstehenden Bruchstück entwickelt, sind lange vor der ersten Veröffentlichung dieser Aufzeichnung (1912 im Heft III der \textit{Materialien zu einer wissenschaftlichen Biographie von Gauss}, S. 136) von andern Mathematikern aufgestellt und bekannt gemacht worden. Was \textsc{Gauss} kleinste obere bezw. größte untere Grenze nennt, wird gewöhnlich auf B. \textsc{Bolzano} zurückgeführt\textsuperscript{*}); nach M. \textsc{Pasch}\textsuperscript{**}) sagt man dafür obere bezw. untere \textls[120]{Schranke}. Was \textsc{Gauss} als letzte obere bezw. letzte untere Grenze bezeichnet, findet sich bei \textsc{Cauchy} als la plus grande bezw. la plus petite des limites\textsuperscript{***}); P. \textsc{du Bois Reymond}\textsuperscript{\dag}) sagt dafür obere und untere \textls[120]{Unbestimmtheitsgrenze}. Der Begriff der obern Schranke findet sich übrigens schon im art. 6. Absatz 4. von \textsc{Gauss}' \textit{Demonstratio nova} (1799), Werke III, S. 10. Während letzte obere und untere Grenzen stets vorhanden sind, bildet das Vorhandensein einer \textls[120]{absoluten} Grenze (art. 5.), d. h. des Grenzwertes oder Limes für eine Reihe einen besondern Fall.

Die \textls[120]{Reihen}, die \textsc{Gauss} hier betrachtet und auf die er sich \textls[120]{absichtlich} beschränkt, würden mit einem neuern Kunstausdruck als abzählbare Mengen zu bezeichnen sein, die überdies in einer bestimmten Anordnung vorgelegt sind. Von einer Ausdehnung der Untersuchung auf den »Inbegriff einer jeden Anzahl beliebiger Größen«, d. h. also auf allgemeine lineare Punktmengen, versprach \textsc{Gauss} sich »wenig Nutzen« (siehe die einleitenden Worte, S. 390).

Zum art. 4., S. 393 ist noch zu bemerken, daß die Glieder der Reihe [1] die Koeffizienten sind in der Entwicklung der rationalen Funktion [2] nach positiven ganzen Potenzen von \(x\). Mit den aus der Entwicklung rationaler Funktionen entspringenden sogenannten \textls[120]{rekurrierenden Reihen}, besonders mit den zugehörigen \textls[120]{Relationsskalen} und ihren Verallgemeinerungen hat sich \textsc{Gauss} in jungen Jahren vielfach beschäftigt, siehe die Tagebuchaufzeichnungen Nr. 8 vom 26. Mai, Nr. 10 vom 3. Juni und Nr. 20 vom 16. Juli 1796.

Die letzte Seite der Handschrift enthält Rechnungen zur Osterformel und zwar mit Beispielen für das achtzehnte Jahrhundert; mit Rücksicht auf die Tagebuchnotiz Nr. 107 vom 16. Mai 1800 wird man daher die Abfassungszeit dieses Bruchstücks auf die Wende des XVIII. zum XIX. Jahrhundert ansetzen können.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}\textsuperscript{*}) \textit{Rein analytischer Beweis des Lehrsatzes, dass zwischen je zwei Werthen, die ein entgegengesetztes Resultat gewähren, wenigstens eine reelle Wurzel der Gleichung liege}, Prag 1817, S. 41, vergl. O. \textsc{Stolz} Mathematische Annalen \textbf{18}, 1881, S. 257.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Mathematische Annalen \textbf{30}, 1887, S. 132.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) \textit{Analyse algébrique}, 1821, S. 132, 151 bezw. 390, 399; Oeuvres, 2. série, t. III, S. 121, 136 bezw. 322, 329.
\par\noindent\hspace*{\parindent}\textsuperscript{\dag}) Antritts-Programm der Universität Freiburg, 1871, S. 3, vergl. \textit{Allgemeine Functionentheorie} I, 1882, S. 266.
\par}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hfill50\textsuperscript{*}

\clearpage\NoSourceHead\SourceLeaf{403}
\SourceGroup{III}
\HistoricTitle{FRAGEN ZUR METAPHYSIK DER MATHEMATIK.}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, Angefangen im May 1809, S. 136, 137.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Welches ist die wesentliche Bedingung, dass eine Verknüpfung von Begriffen als sich auf eine \textls[120]{Grösse} beziehend gedacht werden könne?
\begin{center}2.\end{center}
\noindent\begin{minipage}[t]{.24\linewidth}\vspace{0pt}\centering
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.4pt]
\coordinate (A) at (209,1101);\coordinate (B) at (286,1103);\coordinate (C) at (365,1105);\coordinate (D) at (441,1104);
\coordinate (E) at (209,1180);\coordinate (F) at (283,1181);\coordinate (G) at (362,1184);\coordinate (H) at (440,1185);
\coordinate (I) at (208,1258);\coordinate (J) at (280,1259);\coordinate (K) at (360,1261);\coordinate (L) at (439,1266);
\coordinate (M) at (205,1338);\coordinate (N) at (279,1340);\coordinate (O) at (358,1342);\coordinate (P) at (435,1345);
\foreach \a/\b in {A/B,B/C,C/D,E/F,F/G,G/H,I/J,J/K,K/L,M/N,N/O,O/P,A/E,E/I,I/M,B/F,F/J,J/N,C/G,G/K,K/O,D/H,H/L,L/P}{\draw (\a)--(\b);}
\foreach \p in {A,B,C,D,E,F,G,H,I,J,K,L,M,N,O,P}{\draw[fill=white] (\p) circle[radius=.055cm];}
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[t]{.72\linewidth}\vspace{0pt}\setlength{\parindent}{1.2em}
\noindent\hspace*{\parindent}Alles wird viel einfacher, wenn man zuerst von der Unendlichkeit der Theilbarkeit abstrahirt und bloss Discrete Grössen betrachtet. Z. B. wie bei den biquadratischen Resten die Punkte als Gegenstände, die \textls[120]{Übergänge}, also Verhältnisse, als Grössen, wo die Bedeutung von \(a+bi-c-di\) sogleich klar ist.
\end{minipage}\par
\begin{center}[3.]\end{center}
\noindent\hspace*{\parindent}Die Mathematik ist so im allgemeinsten Sinn die Wissenschaft der Verhältnisse, indem man von allem Inhalt der Verhältnisse abstrahirt.

Verhältniss setzt zwei Dinge voraus und heisst dann einfaches Verhältniss etc.
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}Die allgemeine Vorstellung von Dingen, wo jedes nur zu zweien ein Verhältniss der Ungleichheit hat, sind Punkte in einer Linie.
\clearpage\SourceLeaf{404}\ArithmeticHead{397}{R}{FRAGEN ZUR METAPHYSIK DER MATHEMATIK.}
\noindent\hspace*{\parindent}Kann ein Punkt zu mehr als zweien ein Verhältniss haben, so ist das Bild davon die Lage von Punkten in einer Fläche, die durch Linien verbunden sind. Soll hier aber eine Untersuchung möglich seyn, so kann sie nur die Punkte betreffen, die zu dreien in einem Wechselverhältniss stehen, und wo es zwischen den Verhältnissen ein Verhältniss gibt.
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}Ganz vorzüglich wichtig wird seyn, die Theorie des Gegensatzes zur Klarheit zu bringen ohne \textls[120]{Grösse}. So kommen z. B. beim Nivelliren einer Ebne folgende Gegensätze vor. Die Stellung der Blase in der Glasröhre ist bei der Ruhe bestimmt durch [die] Geometrische Axe der Röhre [und eine] Linie durch die Ebne der Füsse.
\begin{center}BEMERKUNG.\end{center}
{\small\noindent\hspace*{\parindent}Die vorstehende Aufzeichnung folgt unmittelbar auf die in den Werken VIII, S. 444 abgedruckte Bemerkung, die »1825, Dec. 4« datiert ist. Man vergleiche zu dem Gegenstande die \textit{Anzeige} der zweiten Abhandlung über die biquadratischen Reste vom Jahre 1831, Werke II, S. 169, besonders S. 174 ff., ferner den weiter unten im \textit{Briefwechsel} abgedruckten Brief [6.] von \textsc{Gauss} an \textsc{Grassmann} vom 14. Dezember 1844. Zu dem im art. [5.] als Beispiel herangezogenen Nivellieren einer Ebene vergleiche man die Notiz Werke VIII, S. 197.\par}
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{405}
\SourceGroup{IV}
\HistoricTitle{[DARSTELLUNG VON DISKONTINUIERLICHEN FUNKTIONEN.]}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, Angefangen im May 1809, S. 277.]}
\noindent\hspace*{\parindent}Die discontinuirliche Function von \(t\), welche für \(t\) von 0 bis \(180^0\) mit \(\sin t\) übereinstimmt, von \(180^0\) bis \(360^0\) aber verschwindet, ist
\[
=\frac1\pi+\frac12\sin t-\frac2{1{.}3{.}\pi}\cos2t-\frac2{3{.}5{.}\pi}\cos4t-\frac2{5{.}7{.}\pi}\cos6t-\ \text{u.s.w.}
\]
\noindent oder, was dasselbe ist, wenn der Werth von \(90^0\) bis \(270^0\) verschwinden, von 0 bis \(90^0\) und von \(270^0\) bis \(360^0\) aber mit \(\cos t\) übereinstimmen soll, ist die Formel
\[
=\frac1\pi+\frac12\cos t+\frac2{1{.}3{.}\pi}\cos2t-\frac2{3{.}5{.}\pi}\cos4t+\frac2{5{.}7{.}\pi}\cos6t-\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}.
\]
\noindent Man kann dies auch so ausdrücken:
\[
\frac2\pi-\frac4{3\pi}\cos u-\frac4{15\pi}\cos2u-\frac4{35\pi}\cos3u-\ \text{u.s.w.}
\]
\noindent gibt immer den positiven Werth von \(\sin\frac12u\).
\ClosingRule
\par\bigskip\noindent\hspace*{\parindent}Die Function von \(u\), welche von \(u=-A\) bis \(u=+A\) constant \(=1\) sein, für alle übrigen Werthe aber verschwinden soll, ist
\[
\frac A\pi+\frac{2\sin A}\pi\cdot\cos u+\frac{2\sin2A}{2\pi}\cdot\cos2u+\frac{2\sin3A}{3\pi}\cdot\cos3u+\ \text{u.s.w.}
\]
\ClosingRule
\clearpage\SourceLeaf{406}\ArithmeticHead{399}{R}{DARSTELLUNG VON DISKONTINUIERLICHEN FUNKTIONEN.}
\noindent\hspace*{\parindent}Die Function soll von \(u=0\) bis \(u=A\) durch \(A-u\), von \(u=-A\) bis \(u=0\) durch \(A+u\) dargestellt werden, ausserhalb dieser Grenzen aber verschwinden:
\[
\begin{aligned}
\frac1\pi\Bigl(\frac12AA+2(1-\cos A)\cos u+\frac24(1-\cos2A)\cos2u\qquad\\
+\frac29(1-\cos3A)\cos3u+\text{u.s.w.}\Bigr)
\end{aligned}
\]
\ClosingRule
\par\bigskip\noindent\hspace*{\parindent}Die Function soll constant sein \(=B-A\) für \(u=-A\) bis \(u=+A\), ferner von \(u=A\) bis \(u=B\) gleichförmig abnehmen, bis sie für \(u=B\) verschwindet; eben so soll sie wie \(u\) von \(-A\) zu \(-B\) übergeht gleichförmig von \(B-A\) zu 0 übergehen und ausserhalb der Grenzen \(-B\) und \(+B\), d. i. von \(-180^0\) bis \(-B\) und von \(+B\) bis \(+180^0\) verschwinden:
\[
\begin{aligned}
\frac1\pi\Bigl\{\frac12(BB-AA)+2(\cos A-\cos B)\cos u\qquad\\
+\frac24(\cos2A-\cos2B)\cos2u+\frac29(\cos3A-\cos3B)\cos3u+\text{etc.}\Bigr\}.
\end{aligned}
\]
\begin{center}BEMERKUNG.\end{center}
{\small\noindent\hspace*{\parindent}Auf der vorhergehenden Seite 276 des Handbuchs endet die S. 273 beginnende Abhandlung über den Lehrsatz von \textsc{Lagrange}, die Werke VIII, S. 80—83 abgedruckt ist, mit der Datierung »1847, Mai 13.«\par}
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{407}
\SourceGroup{V}
\HistoricTitle{CONVERGENZ DER REIHEN, IN WELCHE DIE PERIODISCHEN FUNCTIONEN EINER VERÄNDERLICHEN GRÖSSE ENTWICKELT WERDEN.}
\HistoricCitation{[Handschrift von {\scriptsize 13} mit A{\scriptsize 1} bis A{\scriptsize 13} bezeichneten Blättern in Fa, Kapsel {\scriptsize 46}a.]}
\noindent\hspace*{\parindent}Ehe ich zu der Untersuchung selbst, welcher diese Denkschrift gewidmet ist, übergehe, verweile ich etwas bei einigen Begriffsbestimmungen, die anderwerts entweder noch gar nicht vorkommen, oder nicht überall auf die gleiche Weise angewandt werden.
\begin{center}1.\par\smallskip\bfseries Convergenz der unendlichen Reihen im Allgemeinen.\end{center}
\noindent\hspace*{\parindent}Ich werde unter \textls[120]{Convergenz}, einer unendlichen Reihe schlechthin beigelegt, nichts anderes verstehen, als die beim unendlichen Fortschreiten der Reihe eintretende unendliche Annäherung ihrer Glieder an die 0. Die Convergenz einer Reihe an sich ist also wohl zu unterscheiden von der Convergenz ihrer Summirung zu einem endlichen Grenzwerthe; letztere schliesst zwar die erstere ein, aber nicht umgekehrt.

Divergent heisst eine unendliche Reihe, in welcher bei hinlänglich weiter Fortsetzung Glieder erscheinen, die jede (vorher) gegebene Grösse überschreiten.

Reihen, die weder schlechthin convergent, noch divergent sind, werden entweder in ihrem unendlichen Fortschreiten eine unendliche Annäherung an einen von 0 verschiedenen Grenzwerth darbieten, in welchem Fall man sie convergent zu diesem Werthe nennen kann, oder so beschaffen sein, dass sie
\clearpage\SourceLeaf{408}\ArithmeticHead{401}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\noindent nie aufhören in einem endlichen Zwischenraum hin und her zu schwanken. Für unsern Zweck ist es jedoch nicht nothwendig, diese Unterscheidung noch weiter ins Einzelne zu verfolgen.

Wir haben demnach drei Arten oder Ordnungen von unendlichen Reihen, oder da zwei dieser Arten wieder in je zwei zerfallen, fünf Ordnungen, nemlich:

I. Divergente Reihen.

II. Zwischen gewissen Grenzen stets schwankend bleibende Reihen.

Endlich die zu einem bestimmten Grenzwerthe convergirende[n] Reihen, nemlich

III. Reihen, die zu einem von 0 verschiedenen Grenzwerthe convergiren.

IV. und V. Die zu 0 convergirenden Reihen, welche ich ohne weitern Zusatz convergirende Reihen nenne. In die V. Classe setze ich diejenigen, bei denen die successive Summation eine unendliche Annäherung an eine endliche bestimmte Grenze darbietet, in die IV. die, wo dies nicht Statt findet.

Durch Addition zweier Reihen zu einander (indem man das erste Glied der einen Reihe zum ersten der andern addirt, das zweite zum zweiten u.s.w.) entsteht eine neue Reihe, über deren Classe sich folgendes sagen lässt. Die Addition zweier Reihen der fünften Classe gibt eine der fünften; die Addition einer der fünften zu einer der vierten, gibt eine der vierten, und allgemein bleibt die Ordnung ungeändert dieselbe, wenn eine Reihe der fünften oder überhaupt eine von höherer Ordnung hinzuaddiert wird. Man schliesst daraus leicht allgemein, dass durch Addition beliebig vieler Reihen eine Reihe entsteht, deren Ordnung mit der niedrigsten Ordnung übereinstimmt, wenigstens allemahl, wenn von dieser niedrigsten Ordnung nur eine unter den addierten ist: die Addition zweier oder mehrerer von gleicher Ordnung kann allerdings in speciellen Fällen eine von höherer hervorbringen. Hiemit hängt auch die Classification derjenigen Reihen zusammen, deren Glieder complexe Grössen sind. Man betrachtet die Reihe der reellen Theile, und die der imaginären jede für sich: gehören sie zu gleicher Ordnung, so setzt man auch die ganze Reihe in eben dieselbe, im entgegengesetzten Falle richtet sich letztere nach der niedrigern Stufe.

Wenn man die Glieder einer unendlichen Reihe
\[
R=A,A',A'',A'''\ \text{u.s.w.}
\]
\par\vfill\noindent{\small X1.}\hfill{\small 51}\par
\clearpage\SourceLeaf{409}\ArithmeticHead{402}{L}{ANALYSIS. NACHLASS.}
\noindent mit den Gliedern einer geometrischen Reihe
\[
1,h,hh,h^3\ \text{u.s.w.}
\]
\noindent multiplicirt, so wird die neue Reihe
\[
S=A,hA',hhA'',h^3A'''\ \text{u.s.w.}
\]
\noindent in dem Falle, wo \(h\) kleiner ist als 1, nicht bloss convergent sein, sondern auch eine convergente Summation darbieten, also zur 5\,ten Ordnung gehören, allemahl wo \(R\) nicht divergent ist, also zur 2., 3., 4. oder 5. Ordnung gehört. In der That, da in jeder nicht divergierenden Reihe keines der Glieder eine gewisse Grösse \(g\)[\textsuperscript{*})] überschreiten kann, so wird in der Reihe \(S\) das Glied mit dem Index \(n\) jedenfalls nicht grösser sein als \(gh^n\), und jedes der folgenden noch kleiner, und eben so wird die Summation der auf dies Glied folgenden, wie weit man sie auch fortsetzt, nicht grösser sein als
\[
\frac{gh^n}{1-h},
\]
\noindent welche Grösse einen so kleinen nicht verschwindenden Werth \(c\) als man nur wünscht, erlangen kann, wenn man nur \(n\) gross genug annimmt.

Ist \(h\) grösser als 1, oder werden die Glieder der Reihe \(R\) mit den Gliedern einer steigenden geometrischen Progression multiplicirt, so sind drei Fälle denkbar:

I. Indem man \(h\) als veränderlich betrachtet und vom Werthe [Eins] an allmählig wachsen lässt, hört \(S\) sofort auf convergent zu sein, wie wenig auch \(h\) den Werth 1 überschreitet.

II. \(S\) bleibt convergent bis zu einem bestimmten Werte von \(h\), nemlich \(h=\frac1e\), wo \(e\) ein ächter Bruch ist. Dies bis kann einschliesslich oder ausschliesslich zu verstehn sein, nemlich entweder ist \(\frac1e\) der letzte Werth des wachsenden \(h\), für welchen \(S\) convergent ist, oder der erste für welchen \(S\) nicht convergent ist.

III. \(S\) bleibt stets convergent, wie gross man auch \(h\) annehmen möge, wie z. B. in dem Falle, wo \(R\) eine Exponentialgrösse oder den Sinus oder Cosinus eines Bogens ausdrückt.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) In der Handschrift steht an dieser Stelle noch das Wort »nicht«.]\par}
\clearpage\SourceLeaf{410}\ArithmeticHead{403}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\noindent\hspace*{\parindent}Im Falle I. convergirt also die Reihe \(R\) langsamer, im Falle III. schneller als jede fallende geometrische Progression; so wie im Falle II. jene Reihe langsamer convergirt als jede fallende geometrische Progression mit einem kleinern Exponenten als \(e\), aber schneller als jede mit irgend einem grössern Exponenten als \(e\). In so fern steht also unter allen fallenden geometrischen Progressionen, diejenige deren Exponent \(=e\) ist, in Beziehung auf Convergenz der Reihe \(R\) \textls[120]{am nächsten}, und es wird daher nicht unschicklich sein, \(e\) den Exponenten der Convergenz der Reihe \(R\) zu nennen. Bei alledem ist klar, dass je nachdem \(S\) selbst, für \(h=\frac1e\), noch convergent oder schon divergent wird, jene Progression noch weniger oder mehr convergent ist als \(R\), und wir werden weiter unten zeigen, wie eine noch nähere Anschmiegung erreicht werden kann[\textsuperscript{*})].
\begingroup\makeatletter
\long\def\@makefntext#1{\noindent\hspace*{\parindent}#1}
\footnotetext{[\textsuperscript{*}) Siehe den unten folgenden \textls[120]{Anhang}.]}
\endgroup

\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Die zur Analysis gehörigen Begriffsbestimmungen, ihre Unterscheidungen und gegliederten Classificirungen, die in den Lehrbüchern aufgestellt zu werden pflegen, lassen zum Theil noch erkennen, dass man bei ihrer Einführung sich auf einem niedern Standpunkte mit beschränkterm Gesichtspunkte befand. Man schuf eine Begriffsbildung, um diesem oder jenem praktischen Bedürfnisse entgegenzukommen, und dachte bei jener an keine weitern Grenzen als dieses Bedürfniss erforderte. Über diese Grenzen hinaus hatte die Begriffsbestimmung keinen klaren Sinn mehr. Kein Wunder also, dass wenn man sich auf Fragen einliess, wo die selben Begriffe ausserhalb des Gebiets, in welchem allein sie ihre Berechtigung hatten, in Anspruch genommen wurden, Widersprüche und Verwirrung die Folge waren. Es gehören dahin z. B. die lange streitigen Fragen über die Logarithmen der negativen Grössen, die immer nur ein Streit de lana caprina bleiben mussten, so lange nicht der Begriff von Logarithm aus Einem Guss auf eine für das ganze Gebiet der Grössen gültige, vollkommen klare Art festgestellt war. Zu den Ursachen, welchen man eine solche im 17. und 18. Jahrhundert so oft vorkommende und auch zum Theil noch in das gegenwärtige hineinreichende Unzulänglichkeit bei den mathematischen Begriffsbestimmungen vorzüglich zuzuschreiben hat, und auf deren
\par\vfill\hfill{\small 51\textsuperscript{*}}\par
\clearpage\SourceLeaf{411}\ArithmeticHead{404}{L}{ANALYSIS. NACHLASS.}
\noindent specielle Erörterung ich hier mich nicht einlassen will, gehört auch der verkehrte Gesichtspunkt, aus welchem man die jetzt sogenannten imaginären Grössen so lange betrachtet hat. Wir sehen dieselben zuerst unter dem Namen von unmöglichen Grössen auftreten bei denjenigen quadratischen Gleichungen, wo die Auflösung die Ausziehung der Quadratwurzel aus einer negativen Grösse erfordert. In so weit enthielt der Ausdruck, dass die Wurzeln der Gleichung unmöglich seien, eigentlich nichts weiter als eine Verneinung der Existenz von Wurzeln. Späterhin machte man die Bemerkung, dass auch bei algebraischen Gleichungen von höhern Graden in solchen Fällen, wo sie entweder gar nicht auflösbar waren oder wenigstens nicht eine ihrem Grade gemässe Anzahl von Wurzeln darboten, die Unauflösbarkeit oder Unvollzähligkeit der Auflösungen immer nur von der Unmöglichkeit, aus einer negativen Grösse eine Quadratwurzel zu erhalten, abhing, und \textsc{d’Alembert} und \textsc{Euler} generalisirten diese Bemerkung (dem Wesen nach, wenn auch nicht in dieser klaren Ausdrucksweise) dahin, dass es nur der Zulassung einer fingirten Grösse \(\surd{-1}\) bedürfe, um jeder entwickelten algebraischen Gleichung die ihrer Ordnungszahl gleiche Menge von Wurzeln zu verschaffen. Ein genügender strenger Beweis dies[es] wichtigsten Lehrsatzes in der Theorie der algebraischen Gleichungen ist zwar erst viel später gelungen; aber schon von jener Zeit an wurde es immer mehr üblich, die unschicklichen Benennungen von unmöglichen Grössen fahren zu lassen, und die jene fingirte \(\surd{-1}\) involvirenden Grössen imaginäre zu nennen, im Gegensatz der reellen, unter denen man die Totalität aller positiven und negativen begriff. Seit der Zeit sind die imaginären Grössen, wie eine besondere Gattung von Grössen, in den analytischen Calcul aufgenommen, und man hat sich wohl dabei gestanden, indem ihre Beihülfe sehr häufig auf eine überraschend leichte Art zu einem Ziele führt, welches ohne sie nur viel mühsamer sich erreichen lassen würde, oder indem ihre Zuziehung mancher mathematischen Lehre, die, wenn sie bloss auf das Gebiet der reellen Grössen beschränkt werden müsste, nur ungelenk und lückenhaft erscheinen würde, die schönste Abrundung gibt.

Bei allem dem sind die imaginären Grössen, so lange ihre Grundlage immer nur in einer Fiction bestand, in der Mathematik nicht sowohl wie eingebürgert, als viel mehr nur wie geduldet betrachtet, und weit davon entfernt geblieben, mit den reellen Grössen auf gleiche Linie gestellt zu werden.
\clearpage\SourceLeaf{412}\ArithmeticHead{405}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\noindent Zu einer solchen Zurücksetzung ist aber jetzt kein Grund mehr, nachdem die Metaphysik der imaginären Grössen in ihr wahres Licht gesetzt und nachgewiesen ist, dass diese, eben so gut wie die negativen, ihre reale gegenständliche Bedeutung haben\textsuperscript{*}). Die vollständige Erkenntniss der Natur einer analytischen Function muss auch die Einsicht in ihr Verhalten bei den imaginären Werthen des Arguments in sich schliessen, und oft ist sogar letztere unentbehrlich zu einer richtigen Beurtheilung der Gebarung der Function im Gebiete der reellen Argumente. Unerlässlich ist es daher auch, dass die ursprüngliche Festsetzung des Begriffs der Function sich mit gleicher Bündigkeit über das ganze Grössengebiet erstrecke, welches die reellen und die imaginären Grössen unter dem gemeinschaftlichen Namen der complexen Grössen in sich begreift[\textsuperscript{**})].
\ClosingRule
\begin{center}[Anhang.]\end{center}
\begin{center}\begin{minipage}{.45\linewidth}
\hrule\smallskip\centering\small [Ein Blatt in Fa, Kapsel {\scriptsize 46}a.]\par\smallskip\hrule
\end{minipage}\end{center}
\begin{center}\bfseries Maasstab für Convergenz der Reihen.\end{center}
\begin{center}Allgemeines Glied der Reihe \(R_n\), der Summenreihe \(S_n\).\end{center}
\noindent\hspace*{\parindent}Es sei \(\rho_nR_n\) das allgemeine Glied einer neuen Reihe, die weder convergent noch divergent ist. Man wird dann die Convergenzen der Reihen \((R)\) und \(\left(\frac1\rho\right)\) als gleich zu betrachten haben.

Es wird \(\rho_n\) in die Form zu bringen sein
\[
\rho_n=e^{\alpha n}n^\beta(\log n)^\gamma\,{.}\,(\log\log n)^\delta\,{.}\,(\log^3 n)^\varepsilon\ \text{u.s.w.},
\]
\noindent wo \(\alpha,\beta,\gamma,\delta,{.}\,{.}\,{.}\) positive, negative Zahlen oder 0 sein können, aber die erste, die nicht verschwindet, jedenfalls positiv.

Die Bedeutung lässt sich so aussprechen:
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Göttingische gelehrte Anzeigen, 1831, St. 64. [Werke II, S. 169.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) In der Handschrift folgen noch zwei Artikel, die hier nicht mit abgedruckt wurden.]\par}
\clearpage\SourceLeaf{413}\ArithmeticHead{406}{L}{ANALYSIS. NACHLASS.}
\noindent\hspace*{\parindent}Die Reihe
\begingroup\small\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.85}
\[
\begin{array}{@{}l|c|c|c|c@{}}
\begin{array}{@{}l@{}}
e^{\alpha'n}R_n\\\hline
e^{\alpha n}n^{\beta'}R_n\\\hline
e^{\alpha n}n^\beta(\log n)^{\gamma'}R_n\\\hline
e^{\alpha n}n^\beta(\log n)^\gamma(\log\log n)^{\delta'}[R_n]\\\hline
e^{\alpha n}n^\beta(\log n)^\gamma(\log^2 n)^\delta(\log^3 n)^{\varepsilon'}[R_n]
\end{array}
&\GaussNewcommand{\arraystretch}{1.32}\begin{array}{c}\text{conver-}\\\text{girt}\\\text{oder}\\\text{diver-}\\\text{girt}\\\text{je nach}\\\text{dem}\end{array}
&\begin{array}{c}\alpha'\\\hline\beta'\\\hline\gamma'\\\hline\delta'\\\hline\varepsilon'\end{array}
&\begin{array}{c}\text{kleiner}\\\text{oder}\\\text{grösser}\\\text{[ist]}\\\text{als}\end{array}
&\begin{array}{c}\alpha\\\hline\beta\\\hline\gamma\\\hline\delta\\\hline\varepsilon\end{array}
\end{array}
\]
\endgroup
\noindent Wenn eine der Reihen
\[
e^{\alpha n}R_n,\ e^{\alpha n}n^\beta R_n,\ e^{\alpha n}n^\beta(\log n)^\gamma[R_n]\ \text{u.s.w.}
\]
\noindent weder divergirt noch convergirt, so ist der Ausdruck damit zu Ende. Trifft d[ies] z. B. bei der dritten zu, so ist \(\delta=0\), \(\varepsilon=0\), etc.

Die Summenreihe \(S_n\), unter [der] Voraussetzung, dass alle Glieder von \((R)\) wenn nicht gleich, doch von irgend einer Stelle an gleiche Zeichen haben, wird unendlich, wenn die erste der Grössen
\[
\alpha-1,\ \beta-1,\ \gamma-1,\ \text{u.s.w.},
\]
\noindent die nicht \(=0\) wird, negativ ist oder wenn alle \(=0\) [sind].
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{414}
\SourceGroup{VI}
\HistoricTitle{BESTIMMUNG DER CONVERGENZ DER REIHEN, IN WELCHE DIE PERIODISCHEN FUNCTIONEN EINER VERÄNDERLICHEN GRÖSSE ENTWICKELT WERDEN.}
\HistoricCitation{[Handschrift von {\scriptsize 16} mit B{\scriptsize 1} bis B{\scriptsize 16} bezeichneten Seiten in Fa, Kapsel {\scriptsize 46}a.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Die Überschrift bezeichnet zwar den Hauptgegenstand dieser Denkschrift, der jedoch nur einen Theil ihres Inhalts ausmacht. Die Lösung der Aufgabe gehört recht eigentlich in das Gebiet der Lehre von den complexen (imaginären) Grössen, auf welche man in frühern Zeiten die Geschäfte der Analysis nur ausnahmsweise auszudehnen sich erlaubte. Die vollkommene Befugniss, der Analysis gleichmässig das ganze Gebiet der complexen Grössen zu unterwerfen, habe ich im Jahre 1831 nachgewiesen: allein die Wege in diesem Gebiete sind noch nicht überall gebahnt, und die in der Analysis bisher gangbaren Begriffsabgrenzungen sind ursprünglich fast immer nur unter der stillschweigenden Voraussetzung gemacht, dass man über das Gebiet der reellen Grössen nicht hinausgehe, und ermangeln selbst unter dieser Beschränkung nicht selten einer befriedigenden Schärfe. Es werden daher mit dem Hauptgegenstande einige Nebenuntersuchungen und Erörterungen verbunden werden müssen, ohne jedoch bei denselben eine grössere Ausführlichkeit zu beabsichtigen, als für unsere Zwecke nöthig ist.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Zuvörderst ist die bekannte Versinnlichung der complexen Grössen in Erinnerung zu bringen, wo jede complexe Grösse \(x+iy\) (die imaginäre Einheit
\clearpage\SourceLeaf{415}\ArithmeticHead{408}{L}{ANALYSIS. NACHLASS.}
\noindent \(\surd{-1}\) durch \(i\) bezeichnet) durch denjenigen Punkt einer unbegrenzten Ebene repräsentirt wird, dessen rechtwinkelige Coordinaten in Beziehung auf ein beliebig gewähltes System, \(x\) und \(y\) sind. Es wird damit, wie schon an einem anderen Orte[\textsuperscript{*})] bemerkt ist, nur bezweckt, die Bewegung in dem an sich vom Räumlichen unabhängigen Felde der abstracten complexen Grössen zu erleichtern und eine Sprache für dasselbe zu vermitteln.

Auf diese Weise versinnlicht sich durch eine Linie in der Ebene eine durch unendlich kleine Differenzen nach der Stetigkeit fortschreitende Reihe complexer Grössen, die ich einen \textls[120]{Zug} nennen werde, so wie jede der einem bestimmten Zuge angehörenden Grössen eine \textls[120]{Stelle} in diesem Zuge. Ist die letzte der einen Zug bildenden complexen Grössen der ersten gleich, während alle dazwischen liegenden unter sich ungleich sind, so wird dieser \textls[120]{geschlossene} Zug vertreten durch eine geschlossene Linie, und der von dieser Linie eingeschlossene Flächenraum vertritt wieder alle diejenigen nach der Stetigkeit mit einander zusammenhängenden complexen Grössen, die in jenem Zuge ihre Limite finden, und die ich eine \textls[120]{Schicht} complexer Grössen nennen werde. Dieser Begriff lässt sich noch allgemeiner auffassen als der Inbegriff aller nach der Stetigkeit unter sich zusammenhängender complexer Grössen, die von den übrigen nicht dazu zu rechnenden durch \textls[120]{einen oder mehrere} geschlossene Züge geschieden sind. In letzterem Falle bildet einer dieser Züge, der äusserste, die Scheidung von dem übrigen unendlichen Gebiete (welches dann auch als eine unendliche Schicht bezeichnet werden mag), die anderen dienen dazu, im Innern eine oder mehrere Schichten --- in der räumlichen Vorstellungsart: Inseln oder Enclaven --- abzusondern.
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Zu einem Zuge complexer Grössen steht eine dadurch begrenzte Schicht in einer gewissen Beziehung analog derjenigen, wonach von einem Flächenstück ausgesagt wird, dass es der Begrenzungslinie zur Rechten oder zur Linken liege\textsuperscript{**}). Bestimmt ist diese Unterscheidung nur, insofern man in der
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe den art. {\scriptsize 5}. der Jubiläumsschrift von {\scriptsize 1849} \textit{Beiträge zur Theorie der algebraischen Gleichungen}, Werke III, S. {\scriptsize 79}.]\par
\noindent\hspace*{\parindent}\textsuperscript{**}) Da hier nicht der Ort ist in die Metaphysik des Räumlichen weiter einzudringen, so übergehe ich den Umstand, dass die Wechselbeziehung zwischen vorwärts-\par}
\clearpage\SourceLeaf{416}\ArithmeticHead{409}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\noindent Linie eine bestimmte Richtung als eine vorwärts gehende annimmt: wählt man dafür die entgegengesetzte, so wird, was vorher rechts war, zu links und umgekehrt. Auf gleiche Weise muss in einem eine Schicht complexer Grössen \(S\) begrenzenden, oder, was dasselbe ist, zwei solcher Schichten \(S\) und \(S'\) scheidenden Grössenzuge eine bestimmte Folgeordnung angenommen werden und das Charakteristische im Verhältniss einer Schicht zu dem Grenzzuge kann dann am einfachsten auf folgende Art ausgesprochen werden: Es seien \(t,t+\alpha\) zwei unendlich wenig verschiedene complexe Grössen in dem Zuge, die erste vorangehend, die andere folgend; \(t+\beta\) eine andere gleichfalls unendlich wenig von \(t\) verschiede[ne] complexe Grösse und
\[
\frac\beta\alpha=k+il.
\]
\noindent Es wird dann, (wenn wir den singulären Fall ausschliessen, wo die Grösse \(t\) in räumlicher Darstellung des Zuges eine Spitze darbietet) \(l=0\) oder unendlich klein sein, wenn \(t+\beta\) dem Zuge selbst angehört; hingegen wird für einen positiven endlichen Werth von \(l\) die Grösse \(t+\beta\) einer der Schichten \(S\) und \(S'\), und für einen negativen der andern angehören; und dies Verhältniss wird für den ganzen Zug dasselbe bleiben, eben so wie der, welcher einen See hart am Ufer so zu umschreiten anfängt, dass jener ihm zur Rechten liegt, denselben fortwährend zur Rechten behält, wenn er nur sich selbst nicht umwendet.

Man kann dies dadurch ausdrücken, dass man sagt, diejenige Schicht, welcher die positiven Werthe von \(l\) entsprechen, habe ein positives Verhältniss zu dem Grenzzuge, die andere ein negatives. Offenbar vertauschen sich diese Benennungen, sobald man in dem Grenzzuge die entgegengesetzte Folgeordnung wählt. Man erkennt hieraus die Bedeutung eines Ausdrucks, dessen ich mich in der Folge zuweilen bedienen werde. Es seien \(F,F'\) die beiden denkbaren Folgeordnungen in einem Zuge \(Z\), der die Schicht \(S\) begrenzt; ebenso
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent rückwärts und rechts-links erst durch die Hinzufügung des dritten Gegensatzes oben-unten zwischen den Raumtheilen, welche die Fläche scheidet, Haltung bekommt, so wie den, dass dieses Verhältniss nicht durch eine Definition a priori gegeben, sondern nur durch Zusammenhalten mit einem \textls[120]{wirklich Vorhandenen}, drei Dimensionen darbietenden erkannt werden kann, insofern in diesem die Namen bereits feststehen. Man vergl. Göttingische gelehrte Anzeigen 1831, S. 637 [Werke II, S. 177]. Die abstracte allgemeine Lehre von den complexen Grössen hat mit beiden nichts zu schaffen.\par}
\smallskip\noindent{\small X1.}\hfill{\small 52}\par
\clearpage\SourceLeaf{417}\ArithmeticHead{410}{L}{ANALYSIS. NACHLASS.}
\noindent \(f,f'\) die beiden Folgeordnungen in einem Zuge \(z\), welcher die Schicht \(s\) begrenzt. Ist nun das Verhältniss von \(S\) zu \(Z\), unter Voraussetzung der Folgeordnung \(F\) dasselbe wie das Verhältniss von \(s\) zu \(z\) unter Voraussetzung der Folgeordnung \(f\), d. i. sind beide positiv oder beide negativ, so drücke ich dies dadurch aus, dass ich die Folgeordnungen \(F\) in Beziehung auf \(S\) und \(f\) in Beziehung auf \(s\) wie gleich betrachte, wo denn offenbar auch \(F'\) und \(f'\) gleich sein werden. Es ist hieraus von selbst klar, was in dem am Schluss des zweiten Artikels [S. {\small 408}] erwähnten Falle, wo eine Schicht complexer Grössen durch \textls[120]{mehrere} von einander verschiedene Züge begrenzt wird, unter gleicher Folgeordnung in diesen Zügen zu verstehen ist. Es verhält sich damit ebenso, als wenn die sämmtlichen Uferlinien eines[\textsuperscript{*})] eine oder mehrere Inseln einschliessenden Sees in einem solchen Sinn durchlaufen werden, dass man allemahl den See an derselben Seite, d. i. entweder allemahl rechts oder allemahl links hat.
\begingroup\makeatletter\long\def\@makefntext#1{\noindent\hspace*{1.2em}#1}\makeatother
\footnotetext{[\textsuperscript{*}) Hier stehen in der Handschrift noch die Worte: \textls[120]{Sees, welcher}]}\endgroup

\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Um dies durch ein einfaches Beispiel zu erläutern, seien \(A,a,a',A'\) reelle Grössen, jede folgende algebraisch grösser als die vorhergehende, d. i. \(a-A\), \(a'-a\), \(A'-a'\) alle positiv; und auf ähnliche Weise verhalten sich die reellen Grössen \(B,b,b',B'\). Ich bezeichne die acht complexen Grössen
\[
\begin{gathered}
A+Bi,\quad A'+Bi,\quad A+B'i,\quad A'+B'i,\\
a+bi,\quad a'+bi,\quad a+b'i,\quad a'+b'i
\end{gathered}
\]
\noindent der Reihe nach mit \(C^{0,0},\,C^{1,0},\,C^{0,1},\,C^{1,1},\,c^{0,0},\,c^{1,0},\,c^{0,1},\,c^{1,1}\). Ferner die Schicht complexer Grössen \(x+yi\), wo \(x\) zwischen \(A\) und \(A'\), hingegen \(y\) zwischen \(B\) und \(B'\) liegt, mit \(S\). Eben so diejenige Schicht, wo \(x\) zwischen \(a\) und \(a'\), hingegen \(y\) zwischen \(b\) und \(b'\) liegt, mit \(s\). Endlich bemerke man, dass \(S\) begrenzt wird durch den geschlossenen Zug \(Z\), zusammengesetzt aus vier partiellen Zügen von \(C^{00}\) nach \(C^{10}\), von \(C^{10}\) nach \(C^{11}\), von \(C^{11}\) nach \(C^{01}\) und von \(C^{01}\) nach \(C^{00}\), und zwar so, dass im ersten und dritten Stück der imaginäre Theil constant bleibt, im zweiten und vierten hingegen der reelle. Auf ähnliche Weise sei \(z\) der geschlossene Zug, welcher die Schicht \(s\) begrenzt, und dessen vier Bestandtheile man hat, wenn man in denen von \(Z\) nur überall \(C\) gegen \(c\) vertauscht. Man erkennt leicht, dass auf diese Weise sowohl die Schicht \(S\)
\clearpage\SourceLeaf{418}\ArithmeticHead{411}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\noindent zu dem Zuge \(Z\), als die Schicht \(s\) zu dem Zuge \(z\), wenn in den beiden Zügen die angegebene Folgeordnung vorausgesetzt wird, ein positives Verhältniss haben, oder dass diese Folgeordnungen für \(Z\) in Beziehung auf \(S\) und für \(z\) in Beziehung auf \(s\) gleiche sind.

Sondern wir nun aber aus den complexen Grössen \(S\) diejenigen aus, welche die Schicht \(s\) und zugleich diejenigen, welche den Zug \(z\) bilden, so bleibt Eine zusammenhängende Schicht übrig, die ich mit \(\Sigma\) bezeichne, und von welcher die zwei Züge \(Z,z\) die vollständige Begrenzung bilden. In Beziehung auf diese Schicht \(\Sigma\) sind nun die obigen Folgeordnungen in den Zügen nicht gleiche sondern entgegengesetzte: der Folgeordnung \(C^{00}\ C^{10}\ C^{11}\ C^{01}\ C^{00}\) gleich würde diese sein: \(c^{00}\ c^{01}\ c^{11}\ c^{10}\ c^{00}\). Man vergl. die räumliche Darstellung, wo durch die Pfeile die gleichen Folgeordnungen angedeutet sind.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.5pt]
\draw (0,0) rectangle (6,4.8);
\draw (1.33,1.8) rectangle (2.88,3.88);
\node[above left,inner sep=2pt] at (0,4.8) {\(C^{11}\)};
\node[above right,inner sep=2pt] at (6,4.8) {\(C^{01}\)};
\node[below left,inner sep=2pt] at (0,0) {\(C^{10}\)};
\node[below right,inner sep=2pt] at (6,0) {\(C^{00}\)};
\node[above left,inner sep=2pt] at (1.33,3.88) {\(c^{11}\)};
\node[above right,inner sep=2pt] at (2.88,3.88) {\(c^{01}\)};
\node[below left,inner sep=2pt] at (1.33,1.8) {\(c^{10}\)};
\node[below right,inner sep=2pt] at (2.88,1.8) {\(c^{00}\)};
\draw[->,>=stealth] (-.42,1.23)--(-.42,3.65);
\draw[->,>=stealth] (4.2,-.48)--(1.5,-.48);
\draw[->,>=stealth] (2.1,1.27) .. controls (3.2,1.02) and (3.72,1.83) .. (3.63,2.78);
\end{tikzpicture}
\end{center}
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Es muss hier noch hervorgehoben werden der Satz, dass eine Schicht \(\Sigma\), die durch zwei oder mehrere geschlossene Züge begrenzt ist, sich in eben so viele partielle Schichten zerlegen lässt, die jede nur von Einem Zuge begrenz\raisebox{.45ex}{t} werden. Es wird zum Beweise dieses Satzes nur nöthig sein, zu zeigen, dass allemahl \(\Sigma\) sich in zwei andere Schichten \(\Sigma'\) und \(\Sigma''\) zerlegen lasse, so dass \(\Sigma'\) nur durch Einen Zug begrenzt werde, und die Anzahl der Züge, durch welche \(\Sigma''\) begrenzt ist, um eine Einheit kleiner sei, als die Zahl der Grenzzüge von \(\Sigma\). Es seien \(Z\) und \(z\) zwei geschiedene Grenzzüge von \(\Sigma\), \(\zeta=Cc\), \(\zeta'=C'c'\) zwei andere Züge, so beschaffen, dass ihre Anfänge \(C\) und \(C'\) zu \(Z\), und die Enden \(c\) und \(c'\) zu \(z\) gehören, dass sie selbst keine Stelle gemein haben, und dass die Schicht, welche durch den geschlossenen Zug \(CC'c'cC\) begrenzt wird (wo \(CC',\,cc'\) beziehungsweise Theile von \(Z,z\) sind) ganz der Schicht \(\Sigma\) angehört, also einen Theil derselben ausmacht. Von der Möglich-
\par\vfill\hfill{\small 52\textsuperscript{*}}\par
\clearpage\SourceLeaf{419}\ArithmeticHead{412}{L}{ANALYSIS. NACHLASS.}
\noindent keit, diesen Bedingungen Genüge zu leisten, überzeugt man sich leicht, indem man erwägt, dass, in Folge des stetigen Zusammenhangs der Schicht \(\Sigma\), die zwei Züge \(Z,z\) sich durch einen ganz dieser Schicht angehörenden Zug \(Cc\) verbinden lassen, und dass man nöthigenfalls den zweiten Zug \(C'c'\) dem ersten so nahe wie man will nehmen darf. Wir haben also in der durch den Zug \(CC'c'cC\) begrenzten Schicht das geforderte \(\Sigma'\); nennt man das, was nach Absonderung derselben von \(\Sigma\) übrig bleibt, \(\Sigma''\), so werden dazu als Begrenzung gehören: erstlich diejenigen Züge, welche etwa noch ausser \(Z\) und \(z\) die Begrenzung von \(\Sigma\) bildeten, zweitens anstatt dieser beiden Züge \(Z,z\) der einfache gleichfalls geschlossene Zug \(Ccc''c'C'C''C\), wo \(c''\) eine beliebige Stelle in dem nicht geschlossenen Zuge bedeutet, welcher von \(z\) übrig bleibt, wenn man \(cc'\) davon absondert, und eben so \(C''\) eine beliebige Stelle von \(Z\) ausserhalb \(CC'\).

Es liesse sich übrigen[s] auch nachweisen, dass auf diese Weise \(\Sigma''\) wirklich Eine nach der Stetigkeit zusammenhängende Schicht bildet, was ich aber hier unterlasse, theils weil dazu noch einige anderweitige Erörterungen erforderlich sein würden, theils weil für gegenwärtigen Zweck zureicht, dass \(\Sigma''\), möge es Eine einzige zusammenhängende [Schicht] oder mehrere getrennte vorstellen, gewiss zusammen eine um eine Einheit geringere Anzahl von geschlossenen Grenzzügen darbietet als \(\Sigma\).

Man bemerke noch, dass in der Gesammtheit der Grenzzüge von \(\Sigma'\) und \(\Sigma''\) wieder erscheinen: erstlich die Grenzzüge von \(\Sigma\), und dann noch dazu die Züge \(\zeta\) und \(\zeta'\), und zwar jeder zweimal. Man sieht aber leicht, dass in \(\zeta\) als Grenzzug von \(\Sigma'\), und in \(\zeta\) als Grenzzug von \(\Sigma''\) entgegengesetzte Folgeordnungen gelten müssen, wenn diese Schichten gleiches Verhältniss dazu haben sollen, und dasselbe gilt von \(\zeta'\). In denjenigen Anwendungen also, in welchen zwei an sich gleiche aber in entgegengesetzten Folgeordnungen vorkommende Züge wie einander destruirend betrachtet werden können, kann man die Totalität der Grenzzüge von \(\Sigma\) der Totalität der Grenzzüge von \(\Sigma'\) und \(\Sigma''\) gleich setzen, und demnach auch der Totalität der einfachen Grenzzüge sämmtlicher aus weiterer Zerlegung hervorgehender Schichten.

\begin{center}6.\end{center}
\noindent\hspace*{\parindent}Die Begriffsbestimmung eines Integrals \(\int ft\,dt\) lässt sich auf zwei verschiedenen Arten feststellen.
\clearpage\SourceLeaf{420}\ArithmeticHead{413}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\noindent\hspace*{\parindent}Einmahl erklärt man das Integral als eine solche Function von \(t\), aus deren Differentiation \(ft\,{.}\,dt\) hervorgeht.

Die zweite Art geht zunächst von einer Integration zwischen bestimmten Grenzen \(t_0\) und \(T\) aus. Man theilt die Differenz \(T-t_0\) in eine beliebige Anzahl, z. B. \(n\) gleicher oder ungleicher Theile
\[
t_1-t_0,\ t_2-t_1,\ t_3-t_2,\ { .}\,{.}\,{.},\ T-t_{n-1},
\]
\noindent und bestimmt das Aggregat
\[
\begin{gathered}
(t_1-t_0)ft_0+(t_2-t_1)ft_1+(t_3-t_2)ft_2\\
+\mathinner{\cdotp\,\cdotp\,\cdotp}+(T-t_{n-1})ft_{n-1}.
\end{gathered}
\]
\noindent Dieses Aggregat wird je nach der Art und Menge der Abtheilungen verschieden sein, aber sich einer bestimmten Grenze \(S\) unendlich annähern, wenn man die Grösse der Theile unendlich abnehmen, mithin ihre Anzahl unendlich zunehmen lässt. Mit dem Ausdruck Integral \(\int ft\,{.}\,dt\) von \(t=t_0\) bis \(t=T\) genommen, oder symbolisch mit
\[
\int\limits_{t_0}^{T} ft\,{.}\,dt
\]
\noindent bezeichnet man nun eben diesen Grenzwerth \(S\), welcher in der abgekürzten Sprache als Summe unendlich vieler unendlich kleiner Elemente \(ft\,{.}\,dt\) zwischen den Werthen \(t=t_0\) und \(t=T\) auftritt, oder in geometrischer Einkleidung als Quadratur. Da dieses \(S\) abhängig ist von der Wahl der Grenzwerthe \(t_0\) und \(T\) und bei gleich bleibendem \(t_0\) sich mit \(T\) zugleich verändert, so kann man es wie eine Function von \(T\) betrachten, und indem man diese Function mit \(FT\) bezeichnet, wird, wie sich leicht nachweisen lässt,
\[
dFT=fT\,{.}\,dT
\]
\noindent werden, oder indem man \(t\) anstatt \(T\) schreibt,
\[
dFt=ft\,{.}\,dt.
\]
\noindent Es ist hieraus klar, dass beide Begriffsbestimmungen zusammenfallen.

\begin{center}7.\end{center}
\noindent\hspace*{\parindent}Bei der zweiten, der summatorischen, Begründungsart liegt stillschweigend die Voraussetzung in Beziehung auf die Function \(ft\) zum Grunde, dass ihr
\clearpage\SourceLeaf{421}\ArithmeticHead{414}{L}{ANALYSIS. NACHLASS.}
\noindent Werth zwischen den Grenzen \(t=t_0\) und \(t=T\) überall ein bestimmter und zwar ein endlicher sei. Ich füge darüber einige Erläuterungen bei.

Die Forderung, dass der Werth von \(ft\) ein bestimmter sei, ist schon von selbst erfüllt, wenn diese Function in die Classe derjenigen gehört, welche \textsc{Euler}, nicht eben glücklich, mit dem Namen einförmige\textsuperscript{*}) belegt hat, und die man treffender einwerthige nennen könnte, da eben ihr Charakter darin besteht, dass jedem Werthe der Veränderlichen nur Ein Werth der Function entspricht.

Ist hingegen \(ft\) eine vielwerthige Function, so ist erforderlich, dass nach einem Principe bestimmt sei, welcher aus den verschiedenen Werthen der Function für jeden Wert von \(t\) zwischen den Grenzen \(t_0\) und \(T\) gelten soll. Das Princip, dass die Werthe der Function nach der Stetigkeit zusammenhängen sollen, wird, sobald \(ft\) für einen der Werthe von \(t\) gegeben ist, zur Bestimmung des Zuges ausreichen, so lange man nicht auf einen Werth von \(t\) kommt, für welchen der betreffende Werth von \(ft\) mit einem andern zusammenfällt, (also zwei Züge einander kreuzen), in welchem Falle über das ferne Fortschreiten eine anderweitige Bestimmung getroffen werden muss. Übrigens verstehe ich das Fortschreiten nach der Stetigkeit nur so, dass unendlich kleinen Veränderungen von \(t\) unendlich kleine Änderungen von \(ft\) entsprechen, und sehe einen Übergang von reellen Werthen zu imaginären \textls[120]{nicht} als eine Unterbrechung der Stetigkeit an.

Die zweite Bedingung, dass der Werth von \(ft\), so lange \(t\) die Grenzen \(t_0\) und \(T\) nicht überschreitet, überall endlich sei, ist übrigens keine absolut nothwendige. Man nehme an, dass \(ft\) unendlich werde für \(t=t'\), aber für alle zwischen \(t_0\) und \(t'\) liegende Werthe endlich bleibe. Ist \(t'-\omega\) ein solcher Werth, so hat \(\displaystyle\int\limits_{t_0}^{t'-\omega} ft\,{.}\,dt\) einen bestimmten endlichen Werth, und wenn derselbe bei unendlich abnehmendem \(\omega\) nicht über alle Grenzen wächst, sondern sich nur einer endlichen Grenze \(G\) unendlich nähert, so wird es erlaubt
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Angemessener würde es sein, einförmige oder einformige Functionen diejenigen zu nennen, die für alle Werthe von \(x\) nach einem einzigen Gesetze gebildet werden; zweiförmige, vielförmige hingegen wären dann die, wo für die Werthe zwischen gewissen Grenzen ein Gesetz gilt, zwischen andern ein anderes gilt, kurz was man sonst functiones discontinuae nannte. In neuester Zeit hat [man] aber die Benennung continuirliche und discontinuirliche Function in einer andern Bedeutung zu nehmen angefangen.\par}
\clearpage\SourceLeaf{422}\ArithmeticHead{415}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\noindent sein, unter \(\displaystyle\int\limits_{t_0}^{t'}\) eben diese Grenze zu verstehen. Bleibt dann ferner \(ft\) endlich für alle Werthe von \(t\), welche zwischen \(t'\) und \(T\) fallen, letztern eingeschlossen, und ist \(t'+\omega\) ein solcher Werth, so wird \(\displaystyle\int\limits_{t'+\omega}^{T} ft\,{.}\,dt\) einen bestimmten endlichen Werth haben, und wenn dieser bei unendlich abnehmendem \(\omega\) sich nur einer endlichen Grenze unendlich nähert, so wird diese Grenze \(G'\) als Werth von \(\displaystyle\int\limits_{t'}^{T} ft\,{.}\,dt\) betrachtet werden dürfen, und mit gleichem Rechte die Summe \(G+G'\) als Werth von \(\displaystyle\int\limits_{t_0}^{T} ft\,{.}\,dt\)[\textsuperscript{*})].

Wenn hingegen diese Bedingungen nicht beide zutreffen, d. i. wenn indem \(ft'\) unendlich wird,
\[
\int\limits_{t_0}^{t'-\omega} ft\,{.}\,dt\ \text{und}\ \int\limits_{t'+\omega}^{T} ft\,{.}\,dt,
\]
\noindent bei unendlich abnehmendem \(\omega\), nicht beide endliche Grenzwerthe haben, so bildet in der zweiten Begründungsart der Wert \(t=t'\) eine unübersteigliche Scheidewand, so lange man (wie man bisher immer gethan hat) sich dabei ausschliesslich auf reelle Werthe von \(t\) beschränkt. Es findet sich also hier eine Lücke in der Integralrechnung: denn in allen den unzähligen Fällen, wo \(ft\,{.}\,dt\) nicht als das Differential einer analytischen[\textsuperscript{**})] Function \(Ft\) dargestellt werden kann, d. i. einer solchen, die eine allgemein gültige Werth-Bestimmung für jeden Werth von \(t\) durch algebraische oder ganz eingebürgerte transscendente Operationen darbietet, und wo man also die Bedeutung von \(\int ft\,{.}\,dt\) nur in unserer zweiten Art auffassen kann, bleiben, unter den vorhin bezeichneten Umständen die beiden Parthien der Functionalwerthe, diesseits und jenseits der Scheidewand, ohne Verknüpfung. Folgeweise hat man dann in solchen Fällen öfters unberechtigte Willkür eintreten lassen, während die strenge Wissenschaft für jede analytische Function, die sie in ihren Bereich zieht, eine allgemeingültige Genesis aus einem einheitlichen Princip verlangt. Allerdings ist gegen diese Forderung in der neuern Mathematik fort und fort vielfach gefehlt.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) In der Handschrift lautet die untere Grenze des Integrals \(t'\); im Vorhergehenden schrieb \textsc{Gauss} für die untere Grenze abwechselnd bald \(t_0\), bald \(t^0\).]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Früher hieß es »entwickelten«, was \textsc{Gauss} durchgestrichen hat.]\par}

\clearpage\SourceLeaf{423}\ArithmeticHead{416}{L}{ANALYSIS. NACHLASS.}
\begin{center}8.\end{center}
\noindent\hspace*{\parindent}Die gründliche Abhülfe dieses Mangels ist nur dadurch zu gewinnen, dass man den imaginären Grössen völlig gleiche Rechte einräumt, also die Analysis gleichmässig über das ganze Gebiet der complexen Grössen erstreckt. In diesem Gebiete kann man von einem Werthe der veränderlichen Grösse \(t\) zu einem andern auf unendlich vielen verschiedenen Wegen nach der Stetigkeit gelangen, und so bei der Integration \(\int ft\,{.}\,dt\) solche Werthe von \(t\), für welche \(ft\) unendlich gross wird, umgehen. Eine vollständige Abhandlung der aus diesem Gesichtspunkte aufgefassten Theorie des Integrirens würde einen viel grössern Raum erfordern als hier zulässig ist: Es werden jedoch einige für unsere Hauptuntersuchung nothwendige Sätze hier entwickelt werden müssen.

\raisebox{-.4ex}{*}I. Wenn sich eine analytische Function \(Ft\) angeben lässt, aus deren Differentiation \(ft\,{.}\,dt\) hervorgeht, und diese Function eine einwerthige ist, so wird auch \(ft\) eine einwerthige Function sein.\textsuperscript{*} [\textsuperscript{*})]
\begin{center}9.\end{center}
\noindent\makebox[\linewidth][s]{.\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}\par
\begin{center}\rule{.36\linewidth}{.4pt}\\[2pt]{\small [Ein Zettel in Fa, Kapsel {\scriptsize 46}a.]}\\[-2pt]\rule{.36\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Die Function \(ft\) habe für alle Werthe von \(t=x+iy\), deren imaginärer Theil \(iy\) unterhalb bestimmter Grenzen liegt, nemlich \(y\) nicht grösser als \(h\), bestimmte endliche Wahlwerthe, die nach der Stetigkeit zusammenhangen, und die mit dem Intervall \(2\pi\) nach \(x\) periodisch sind, so dass
\[f(t+2\pi)=ft.\]
\noindent Für jeden bestimmten Werth von \(y\), der nicht grösser ist als \(h\), wird sich \(ft\) durch die convergente Reihe[\textsuperscript{**})]
\[\begin{aligned}
ft={}&P+2P_1\cos x+2P_2\cos 2x+2P_3\cos 3x+\text{u.s.w.}\\
 &+2Q_1\sin x+2Q_2\sin 2x+2Q_3\sin 3x+\text{u.s.w.}
\end{aligned}\]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) Die zwischen \raisebox{-.4ex}{*} \textsuperscript{*} gesetzte Stelle ist in der Handschrift durchstrichen.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Man vergl. den auf der ungerechtfertigten Vertauschung zweier Grenzübergänge beruhenden Beweisversuch für die Konvergenz der \textsc{Fourier}reihe einer stetigen Funktion, Werke VII, {\scriptsize 1906}, S. {\scriptsize 470}.]\par}
\clearpage\SourceLeaf{424}\ArithmeticHead{417}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\noindent ausdrücken lassen, wo
\[\begin{aligned}
2\pi P_n&=\int\limits_0^{2\pi}\cos nx\,{.}\,f(x+iy)\,{.}\,dx\\
2\pi Q_n&=\int\limits_0^{2\pi}\sin nx\,{.}\,f(x+iy)\,{.}\,dx,
\end{aligned}\]
\noindent mithin bestimmte Functionen von \(y\) sein werden. Für \(y=0\) gehe
\[\begin{array}{cccc}P_n&\text{über}&\text{in}&A_n\\Q_n&\text{„}&\text{„}&B_n.\end{array}\]
\noindent Man hat, indem man \(dft=f't\,{.}\,dt\) setzt
\[\begin{aligned}
2\pi\frac{dP_n}{dy}&=i\int\limits_0^{2\pi}\cos nx f'(x+iy)dx\\
2\pi\frac{dQ_n}{dy}&=i\int\limits_0^{2\pi}\sin nx f'(x+iy)dx,
\end{aligned}\]
\noindent wobei nicht schwer ist sich zu überzeugen, dass diese Resultate auch dann gültig bleiben würden, wenn innerhalb der festgesetzten Grenzen \(f'(x+iy)\) auch ein oder einigemahl unendlich würde\textsuperscript{*}), obwohl jener Fall auch schon mit unserer Voraussetzung, dass die Wahlfunction nur Einen Werth hat, unvereinbar ist.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Die Hauptmomente des Beweises sind folgende. \(Fx,fx\) Functionen von \(x\), die von \(x=A\) bis \(x=A+D\) endliche, nach der Stetigkeit fortschreitende Wahlwerthe haben, \(D\) positiv. Man kann beweisen, dass \(\frac{dFx}{dx}=fx\), für jeden Wert von \(x\), der in jenem Zwischenraume liegt, so jedoch, dass der Beweis nicht anwendbar ist auf den Fall \(x=A\). Ich behaupte, dass auch für diesen Werth selbst jene Relation stattfinden wird.

Es sei \(a\) eine unendlich kleine Grösse,
\[FA=G,\quad fA=g,\quad F(A+ab)=G+ac,\]
\noindent wo erlaubt ist anzunehmen, dass auch \(b\) und \(c\) unendlich klein sind. Es sei ferner
\[\begin{gathered}
f(A+ab)=g+d\\
\int\limits_{A+ab}^{A+a}fx\,{.}\,dx=(a-ab)(g+d+e),
\end{gathered}\]
\noindent wo \(d,e\) unendlich klein sein werden. Also\par}
\par\noindent{\footnotesize X1.}\hfill{\footnotesize 53}\par
\clearpage\SourceLeaf{425}\ArithmeticHead{418}{L}{ANALYSIS. NACHLASS.}
\noindent\hspace*{\parindent}Es ist aber, \(y\) als constant betrachtet,
\[\begin{aligned}
\frac{d\cos nx f(x+iy)}{dx}&=-n\sin nx f(x+iy)+\cos nx f'(x+iy)\\
\frac{d\sin nx f(x+iy)}{dx}&=n\cos nx f(x+iy)+\sin nx f'(x+iy).
\end{aligned}\]
\noindent Also
\[\begin{aligned}
-n\int\limits_0^{2\pi}\sin nx f(x+iy)dx+\int\limits_0^{2\pi}\cos nx f'(x+iy)dx&=0\\
n\int\limits_0^{2\pi}\cos nx f(x+iy)dx+\int\limits_0^{2\pi}\sin nx f'(x+iy)dx&=0,
\end{aligned}\]
\noindent weil \(\cos nx f(x+iy)\) vermöge der Voraussetzung für die Grenzwerthe der Integration \(x=0\) und \(x=2\pi\) gleiche Werthe erhält, und \(\sin nx f(x+iy)\) für beide \(=0\) ist. Es ist folglich
\[\begin{aligned}
-2n\pi Q_n-2\pi i\frac{dP_n}{dy}&=0\\
2n\pi P_n-2\pi i\frac{dQ_n}{dy}&=0
\end{aligned}\]
\noindent d. i.
\[\frac{dP_n}{dy}=inQ_n,\quad\frac{dQ_n}{dy}=-inP_n\]
\noindent und folglich
\[\frac{ddP_n}{dy^2}=nnP_n,\]
\noindent von welcher Gleichung das vollständige Integral ist
\[P_n=\alpha_n e^{ny}+\beta_n e^{-ny}\]
\noindent in dem \(\alpha_n,\beta_n\) zwei willkürliche Constanten bezeichnen. Hiemit wird dann ferner
\[Q_n=-\alpha_n i e^{ny}+\beta_n i e^{-ny}.\]
\noindent Diese Constanten bestimmen sich dadurch, dass für \(y=0\)
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\[F(A+a)=G+ac+(a-ab)(g+d+e)\]
\noindent und
\[\frac{F(A+a)-FA}{a}=(g+d+e)(1-b)+c,\]
\noindent also von \(g\) um eine unendlich kleine Grösse verschieden.\par}
\clearpage\SourceLeaf{426}\ArithmeticHead{419}{R}{CONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNCTIONEN.}
\[P_n=A_n,\quad Q_n=B_n\]
\noindent werden muss, also
\[\alpha_n=\tfrac12(A_n+iB_n),\quad\beta_n=\tfrac12(A_n-iB_n).\]
\noindent Wir haben demnach
\[P_0=A_0,\quad P_1=\tfrac12 A_1(e^y+e^{-y})+\tfrac12 iB(e^y-e^{-y})\]
\noindent und allgemein
\[P_n=\tfrac12 A_n(e^{ny}+e^{-ny})+\tfrac12 iB_n(e^{ny}-e^{-ny}),\]
\noindent und ebenso
\[Q_n=\tfrac12 B_n(e^{ny}+e^{-ny})-\tfrac12 iA_n(e^{ny}-e^{-ny}).\]
\begin{center}\vspace{3em}\rule{.24\linewidth}{.4pt}\end{center}

\clearpage\SourceLeaf{427}\NoSourceHead
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}[VII.]\par\medskip\large [ÜBER DIE KONVERGENZ\\DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.]\end{center}
\begin{center}\rule{.36\linewidth}{.4pt}\\[2pt]{\small [Vier Zettel, Astr. d{\scriptsize 1}, Kapsel {\scriptsize 90}.]}\\[-2pt]\rule{.36\linewidth}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\noindent{\small [Erster Zettel]}\par
\noindent\hspace*{\parindent}[Es sei für]
\begin{equation}t=\cos u+i\sin u\tag*{[1]}\end{equation}
\begin{equation}\frac{1}{(1-\alpha t)(1-\alpha t^{-1})}=T,\tag*{[2]}\end{equation}
\noindent so haben [wir]
\begin{equation}(1-\alpha\alpha)T=1+2\alpha\cos u+2\alpha\alpha\cos 2u+2\alpha^3\cos 3u+\text{u.s.w.},\tag*{[3]}\end{equation}
\[\begin{aligned}
(1-\alpha\alpha)^3TT={}&1+\alpha\alpha+4\alpha\cos u+(6\alpha\alpha-2\alpha^4)\cos 2u\\
 &+(8\alpha^3-4\alpha^5)\cos 3u+(10\alpha^4-6\alpha^6)\cos 4u+\text{etc.}
\end{aligned}\]
\noindent [Für] \(\alpha=\operatorname{tang}\theta\) [ist]
\begin{equation}T=\frac{1}{1+\alpha\alpha-2\alpha\cos u}=\frac{\cos\theta^2}{1-\sin 2\theta\,{.}\,\cos u},\tag*{[4]}\end{equation}
\begin{equation}(1-\alpha\alpha)T=\frac{\cos 2\theta}{1-\sin 2\theta\,{.}\,\cos u}.\tag*{[5]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}[Es bedeute\textsuperscript{*}) \(v\) die wahre, \(E\) die exzentrische, \(M\) die mittlere Anomalie und \(\varepsilon=\sin\varphi\) die Exzentrizität, so ist]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Die Bezeichnungen entsprechen denen der \textit{Theoria motus}, {\scriptsize 1809}, siehe Werke VII ({\scriptsize 1906}), S. {\scriptsize 17, 19}.]\par}
\clearpage\SourceLeaf{428}\ArithmeticHead{421}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\begin{equation}\frac{dv}{dM}=\frac{\surd(1-\varepsilon\varepsilon)}{(1-\varepsilon\cos E)^2}=\frac{\cos\varphi}{(1-\sin\varphi\,{.}\,\cos E)^2}.\tag*{[6]}\end{equation}
\noindent\hspace*{\parindent}[Ferner ist]
\begin{equation}1-\varepsilon\cos E=0\tag*{[7]}\end{equation}
\noindent für
\begin{equation}\left\{\begin{aligned}
\cos E&=\frac1\varepsilon\\
\sin E&=i\frac{\surd(1-\varepsilon\varepsilon)}{\varepsilon}\\
E&=i\log\frac{1+\surd(1-\varepsilon\varepsilon)}{\varepsilon}
\end{aligned}\right.\tag*{[8]}\end{equation}
\begin{equation}M[=E-\varepsilon\sin E]=i\left\{\log\frac{1+\surd(1-\varepsilon\varepsilon)}{\varepsilon}-\surd(1-\varepsilon\varepsilon)\right\}\tag*{[9]}\end{equation}
\begin{equation}\left\{\begin{aligned}
\cos M+i\sin M&=\left\{\frac{1-\surd(1-\varepsilon\varepsilon)}{\varepsilon}\right\}e^{+\surd(1-\varepsilon\varepsilon)}\\
 &=\operatorname{tg}\tfrac12\varphi\,{.}\,e^{+\cos\varphi}.
\end{aligned}\right.\tag*{[10]}\end{equation}
\begin{center}\textls[120]{Beispiel:}\end{center}
\begingroup\small\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.35}
\[\begin{array}{lrr}
\hfill\varepsilon=0{,}254236&0{,}4685742&2{,}3666507\\
\hfill\varphi=14^0\,43'\,41''{,}950&\underline{5{,}0172181}&\underline{2{,}3428710}\\
\hfill\cos\varphi\;{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\;9{,}9854903&4{,}2115277&1{,}8118966\\
\hfill\kappa[=\log_{10}e]\;{.}\,{.}\,{.}\,{.}\;9{,}6377843&\underline{0{,}9371484}&\underline{2{,}8114452}\\
\hfill\operatorname{tg}\tfrac12\varphi\;{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\;9{,}1114013&3{,}5474520&1{,}2707953\\
\hfill+0{,}4200245&\underline{1{,}4057226}&\underline{3{,}2800194}\\
\raisebox{-.7\baselineskip}{\([\log_{10}\operatorname{tg}\tfrac12\varphi\,{.}\,e^{\cos\varphi}=]\;9{,}5314258\)}&2{,}9412684&0{,}7396514\\
&1{,}8742968&3{,}7485936
\end{array}\]\endgroup
\bigskip\noindent{\small [Zweiter Zettel]}\par
\begin{center}\bfseries Knotenpunkte bei Keplers Problem.\end{center}
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}Die Excentricität \(=f\); sonst die gewöhnlichen Bezeichnungen [wie im art. 1.].
\clearpage\SourceLeaf{429}\ArithmeticHead{422}{L}{ANALYSIS. NACHLASS.}
\begin{equation}\left\{\begin{aligned}
\cos E&=\frac1{\sin\varphi}\\
\sin E&=i\operatorname{cotang}\varphi\\
e^{iE}&=\operatorname{tang}\tfrac12\varphi\\
E&=i\log\operatorname{cotg}\tfrac12\varphi
\end{aligned}\right.\tag*{[11]}\end{equation}
\begin{equation}\left\{\begin{aligned}
M&=i(\log\operatorname{cotg}\tfrac12\varphi-\cos\varphi)\\
e^{iM}&=\operatorname{tang}\tfrac12\varphi\,{.}\,e^{\cos\varphi}=\operatorname{tang}\tfrac12\theta\\
\cos M&=\frac1{\sin\theta}=\frac1g\\
\sin M&=i\operatorname{cotg}\theta.
\end{aligned}\right.\tag*{[12]}\end{equation}
\noindent\hspace*{\parindent}Geht hier
\[E\ \text{in}\ E+\varepsilon\]
\noindent und damit
\[M\ \text{in}\ M+\mu\]
\noindent über, so ist
\begin{equation}\mu=\frac12 f\sin E\,{.}\,\varepsilon\varepsilon+\frac16 f\cos E\,{.}\,\varepsilon^3-\frac1{24}f\sin E\,{.}\,\varepsilon^4\ \text{u.s.w.}\tag*{[13]}\end{equation}
\noindent und es werden die Werthe von \(1-f\cos E\)
\begin{equation}=f\sin E\,{.}\,\varepsilon+\frac12 f\cos E\,{.}\,\varepsilon\varepsilon-\frac16 f\sin E\,{.}\,\varepsilon^3\ \text{u.s.w.}\tag*{[14]}\end{equation}
\noindent [und von] \(1-g\cos M\)
\begin{equation}=g\sin M\,{.}\,\mu+\frac12 g\cos M\,{.}\,\mu\mu-\frac16 g\sin M\,{.}\,\mu^3\ \text{u.s.w.}\tag*{[15]}\end{equation}
\noindent\hspace*{\parindent}Man hat also
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{g\sin M\,{.}\,\cos\varphi}{2f\sin E\,{.}\,(1-g\cos M)}\Omega,\tag*{[16]}\end{equation}
\noindent wo
\begin{equation}\Omega=\frac{1+\tfrac13\operatorname{cotg}E\,{.}\,\varepsilon}{1+\operatorname{cotg}E\,{.}\,\varepsilon}\tag*{[17]}\end{equation}
\begin{equation}=1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon,\tag*{[18]}\end{equation}
\noindent oder
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}\left(1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon\right).\tag*{[19]}\end{equation}
\noindent Oder, da
\clearpage\SourceLeaf{430}\ArithmeticHead{423}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\begin{equation}\varepsilon\varepsilon=\frac{2\mu}{f\sin E}=\frac{2(1-g\cos M)}{fg\sin E\,{.}\,\sin M}=\frac{2(1-g\cos M)}{-\cos\varphi\,{.}\,\cos\theta},\tag*{[20]}\end{equation}
\noindent also
\begin{equation}\varepsilon=-i\vsroot{\frac{2(1-g\cos M)}{\cos\varphi\,{.}\,\cos\theta}}\tag*{[21]}\end{equation}
\noindent [ist, so folgt]
\begin{equation}1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon=1+\frac{\surd8}{3\cos\varphi^{\frac32}}\vsroot{\frac{1-g\cos M}{\cos\theta}},\tag*{[22]}\end{equation}
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}+\frac{\surd2}{3\cos\varphi^{\frac32}}\vsroot{\frac{\cos\theta}{1-g\cos M}}.\tag*{[23]}\end{equation}
\begin{center}[3.]\end{center}
\noindent\hspace*{\parindent}Es ist, wenn man \(\operatorname{tang}\tfrac12\theta=\gamma\) setzt [vergl. die Gleichungen [1] bis [5] des art. 1.],
\begin{equation}\left\{\begin{aligned}
\frac{\cos\theta}{1-g\cos M}&=\frac{1-\gamma\gamma}{(1-\gamma e^{iM})(1-\gamma e^{-iM})}\\
 &=1+2\gamma\cos M+2\gamma\gamma\cos 2M+\text{etc.},
\end{aligned}\right.\tag*{[24]}\end{equation}
\begingroup\small
\begin{equation}\begin{gathered}
\vsroot{\frac{\cos\theta}{1-g\cos M}}=\surd(1-\gamma\gamma)\\
\left\{\begin{aligned}
&1+\tfrac12\,{.}\,\tfrac12\gamma\gamma+\tfrac{1\,{.}\,1\,{.}\,3\,{.}\,3}{2\,{.}\,2\,{.}\,4\,{.}\,4}\gamma^4+{.}\,{.}\,{.}\\
&+2\,{.}\,\tfrac12\gamma\left(1+\tfrac12\,{.}\,\tfrac34\gamma\gamma+\tfrac{1\,{.}\,3\,{.}\,3\,{.}\,5}{2\,{.}\,4\,{.}\,4\,{.}\,6}\gamma^4\,{.}\,{.}\,{.}\right)\cos M\\
&+2\,{.}\,\tfrac12\,{.}\,\tfrac34\gamma\gamma\left(1+\tfrac12\,{.}\,\tfrac56\gamma\gamma+{.}\,{.}\,{.}\right)\cos 2M\\
&{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\right.
\end{gathered}\tag*{[25]}\end{equation}
\endgroup
\noindent Also der Coeffic[ient] von \(\cos nM\)
\begin{equation}\begin{aligned}
={}&2\surd(1-\gamma\gamma)\,\frac12\,{.}\,\frac34\,{.}\,\frac56\,{.}\,{.}\,{.}\,\frac{2n-1}{2n}\gamma^n\\
 &\qquad\left(1+\frac12\,{.}\,\frac{2n+1}{2n+2}\gamma\gamma+\text{etc.}\right)
\end{aligned}\tag*{[26]}\end{equation}
\noindent oder proxime
\begin{equation}=2\gamma^n\frac{\Pi2n}{2^{2n}\Pi n^2}=\frac{2\gamma^n}{\surd n\pi}.\tag*{[27]}\end{equation}
\noindent Es ist also in der Entwickl[ung] von \(\frac{dv}{dM}\) [siehe die Gleichung [6] des art. 1.] der Coefficient von \(\cos nM\)
\begin{equation}=\gamma^n\!\left\{1+\frac{\surd8}{3\cos\varphi^{\frac32}\,{.}\,\surd n\pi}\right\}.\tag*{[28]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\SourceLeaf{431}\ArithmeticHead{424}{L}{ANALYSIS. NACHLASS.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}\textls[120]{Berechnung von}\end{center}
\[\frac{\cos\varphi}{rr}-\frac12\,{.}\,\frac{\cos\theta}{1-g\cos M}-\vsroot{\frac{2\cos\theta}{9\cos\varphi^3}}\,{.}\,\frac1{\surd(1-g\cos M)}.\]
\begingroup\small\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.12}
\[\begin{array}{|r|r|r|r|r|}\hline
\mathbf{0}&\mathbf{7{.}30}&\mathbf{15}&\mathbf{22{.}30}&\mathbf{30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
9{,}0755074&9{,}1775110&9{,}3721414&9{,}5531812&9{,}7012866\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
1{,}5860936&1{,}4650937&1{,}2282173&0{,}9996419&0{,}8056631\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}7930468&0{,}7325468{}^{1}\! /\! {}_{2}&0{,}6141086{}^{1}\! /\! {}_{2}&0{,}4998209{}^{1}\! /\! {}_{2}&0{,}4028315{}^{1}\! /\! {}_{2}\\[5pt]
6{,}3500223&5{,}0207860&3{,}2073126&2{,}1139830&1{,}5031284\\
4{,}3621180&3{,}3013954&1{,}9134674&1{,}1304353&0{,}7232142\\
2{,}1199858&1{,}8443079&1{,}4040911&1{,}0792140&0{,}8632133\\
-0{,}1320815&-0{,}1249173&-0{,}1102459&-0{,}0956663&-0{,}0832991\\\hline
\mathbf{37{.}30}&\mathbf{45}&\mathbf{52{.}30}&\mathbf{60}&\mathbf{67{.}30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
9{,}8210018&9{,}9189472&0{,}0003148&0{,}0688354&0{,}1271730\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}6435474&0{,}5069145&0{,}3903762&0{,}2899096&0{,}2025649\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}3217737&0{,}2534572{}^{1}\! /\! {}_{2}&0{,}1951881&0{,}1449548&0{,}1012824{}^{1}\! /\! {}_{2}\\[5pt]
1{,}1409876&0{,}9106165&0{,}7550363&0{,}6448331&0{,}5637800\\
0{,}4979105&0{,}3635116&0{,}2779585&0{,}2205532&0{,}1803718\\
0{,}7162428&0{,}6119894&0{,}5351490&0{,}4766959&0{,}4310911\\
0{,}0731657&0{,}0648845&0{,}0580712&0{,}0524160&0{,}0476829\\\hline
\end{array}\]
\clearpage
\[\begin{array}{|r|r|r|r|r|}
\mathbf{75}&\mathbf{82{.}30}&\mathbf{90}&\mathbf{97{.}30}&\mathbf{105}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}1772582&0{,}2205162&0{,}2580194&0{,}2905886&0{,}3188614\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}1261601&0{,}0590558&0&0{,}0519782&0{,}0976412\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}0630800{}^{1}\! /\! {}_{2}&0{,}0295279&0&0{,}0259891&0{,}0488206\\[5pt]
0{,}5023709&0{,}4547435&0{,}4171224&0{,}3869850&0{,}3625946\\
0{,}1512739&0{,}1296163&0{,}1131365&0{,}1003750&0{,}0903572\\
0{,}3947905&0{,}3654387&0{,}3414181&0{,}3215863&0{,}3051167\\
0{,}0436935&0{,}0403115&0{,}0374322&0{,}0349763&0{,}0328793\\\hline
\mathbf{112{.}30}&\mathbf{120}&\mathbf{127{.}30}&\mathbf{135}&\mathbf{142{.}30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}3433384&0{,}3644158&0{,}3824100&0{,}3975726&0{,}4101036\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}1375940&0{,}1723203&0{,}2022082&0{,}2275697&0{,}2486541\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}0687970&0{,}0861601{}^{1}\! /\! {}_{2}&0{,}1011041&0{,}1137848{}^{1}\! /\! {}_{2}&0{,}1243270{}^{1}\! /\! {}_{2}\\[5pt]
0{,}3427239&0{,}3264877&0{,}3132368&0{,}3024894&0{,}2938861\\
0{,}0824157&0{,}0760823&0{,}0710224&0{,}0669937&0{,}0638190\\
0{,}2914001&0{,}2799796&0{,}2705095&0{,}2627252&0{,}2564245\\
0{,}0310919&0{,}0295742&0{,}0282951&0{,}0272295&0{,}0263574\\\hline
\mathbf{150}&\mathbf{157{.}30}&\mathbf{165}&\mathbf{172{.}30}&\mathbf{180}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}4201606&0{,}4278648&0{,}4333064&0{,}4365470&0{,}4376232\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}2656582&0{,}2787348&0{,}2879972&0{,}2935240&0{,}2953612\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}1328291&0{,}1393674&0{,}1439986&0{,}1467620&0{,}1476806\\[5pt]
0{,}2871588&0{,}2821096&0{,}2785969&0{,}2765259&0{,}2758415\\
0{,}0613685&0{,}0595482&0{,}0582917&0{,}0575546&0{,}0573116\\
0{,}2514534&0{,}2476962&0{,}2450688&0{,}2435144&0{,}2429998\\
0{,}0256631&0{,}0251348&0{,}0247636&0{,}0245431&0{,}0244699\\\hline
\end{array}\]\endgroup
\clearpage\SourceLeaf{432}\ArithmeticHead{425}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\noindent\hspace*{\parindent}Der constante Theil von
\[\frac{\surd2}{3\cos\varphi^{\frac32}}\vsroot{\frac{\cos\theta}{1-g\cos M}}\]
\noindent ist gleich
\[\vsroot{\frac{\cos\theta}{9\cos\varphi^3}}\,{.}\,\frac1{\operatorname{Med}(\sin(45^0-\tfrac12\theta),\;\sin(45^0+\tfrac12\theta))},\]
\noindent in Zahlen \(0{,}5508570\), auch
\begin{equation}\frac{\surd2}{3\cos\varphi^{\frac32}}\,{.}\,\frac1{\operatorname{M[ed]}\left(1,\frac{\cos\tfrac12\theta}{\surd\cos\theta}\right)}.\tag*{[29]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\endgroup\ArithmeticHead{425}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}

\clearpage\ArithmeticHead{425}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}[4.]\end{center}
\noindent{\small [Dritter Zettel]}\par
\begin{center}\textbf{Nro. 2 als weiterer Zusatz.}\end{center}
\noindent\hspace*{\parindent}Indem man
\begin{equation}\begin{gathered}
\cos\varphi=p,\ \cos\theta=q,\\
{}[x=1-g\cos M,\ y=1-f\cos E]
\end{gathered}\tag*{[30]}\end{equation}
\noindent setzt, wird[\textsuperscript{*})]
\begin{equation}\left\{\begin{aligned}
\frac{px}{yy}={}&\frac12q\left(\begin{aligned}
 &1-\frac13\,{.}\,\frac1p\,{.}\,i\varepsilon-\frac1{12}\varepsilon\varepsilon+\frac1{60}\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac pq\varepsilon\varepsilon-\frac16\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\right)\\
 &\ \times\left(\begin{aligned}
 &1+\frac1p\,{.}\,i\varepsilon+\frac13\varepsilon\varepsilon+\frac5{12}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad-\frac34\,{.}\,\frac1{pp}\varepsilon\varepsilon-\frac12\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\right)
\end{aligned}\right.\tag*{[31]}\end{equation}
\[\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}=\right]1
 &+\frac23\,{.}\,\frac1p i\varepsilon+\frac14\varepsilon\varepsilon+\frac{13}{30}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &+\frac14\,{.}\,\frac pq\varepsilon\varepsilon-\frac16\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}\\
 &-\frac5{12}\,{.}\,\frac1{pp}\varepsilon\varepsilon-\frac12\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad-\frac7{36}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Die in der Handschrift an dieser Stelle folgende Gleichung ist unvollständig, die vollständige Gleichung findet sich auf der zweiten Seite des Blättchens; wir haben gleich diese hierher gesetzt und die unvollständige unterdrückt.]\par}
\noindent{\scriptsize X\,1.}\hfill{\small 54}\par
\clearpage\SourceLeaf{433}\ArithmeticHead{426}{L}{ANALYSIS. NACHLASS.}
\begin{equation}\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}\right]={}&1+\frac23\frac1p i\varepsilon+\frac1{12ppq}(3ppq+3p^3-5q)\varepsilon\varepsilon\\
 &+\frac1{180p^3q}(43ppq+15p^3-45q)i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\tag*{[32]}\end{equation}
\begin{equation}\begin{aligned}
\varepsilon={}&-i\vsroot{\frac{2x}{pq}}-\frac13 i\frac{x}{ppq}\\
 &-\frac1{36}i\vsroot{\frac{2x^3}{pq}}\left\{\frac5{p^3q}-\frac3{pq}+\frac9{qq}\right\}\,{.}\,{.}\,{.}
\end{aligned}\tag*{[33]}\end{equation}
\[\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}=\right]1
 &+\frac23\vsroot{\frac{2x}{p^3q}}+\frac29\,{.}\,\frac{x}{p^3q}\\
 &\qquad+\frac1{54}\vsroot{\frac{2x^3}{p^9q^5}}(5q-3ppq+9p^3)\\
 &-\frac16\,{.}\,\frac{x}{p^3qq}(3ppq+3p^3-5q)\\
 &\qquad-\frac1{18}\vsroot{\frac{2x^3}{p^9q^5}}(3ppq+3p^3-5q)\\
 &\qquad-\frac1{90}\vsroot{\frac{2x^3}{p^9q^5}}(43ppq+15p^3-45q)\\
 &\qquad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\]
\begin{equation}\begin{aligned}
={}&1+\frac23\vsroot{\frac{2x}{p^3q}}+\frac1{18}\,{.}\,\frac{x}{p^3qq}(19q-9ppq-9p^3)\\
 &+\frac1{270}\vsroot{\frac{2x^3}{p^9q^5}}(235q-189ppq-45p^3)\\
 &\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\tag*{[34]}\end{equation}
\noindent\hspace*{\parindent}Logarithm von
\begin{equation}\frac1{540}\vsroot{\frac2{p^9q^3}}(235q-189ppq-45p^3)\tag*{[35]}\end{equation}
\noindent ist \(9{,}9046115\). Die Multiplication mit \(\surd(1-g\cos M)\) auf der dritten Seite[\textsuperscript{*})].
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Näherungsweise wird \((n)\) dargestellt durch
\[\frac{G(\operatorname{tang}\frac12\theta)^n}{(n+2{,}6)^{\frac52}},\quad \log G=7{,}18800\]
\noindent oder auch
\[\frac{G(\operatorname{tang}\frac12\theta)^n}{(n+2{,}54)^{\frac52}},\quad [\log]G\ [=]\ 7{,}18234.\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Die dritte und vierte Seite unseres Blättchens enthalten fast nur Zahlenreihen, die nicht abgedruckt sind.]\par}
\clearpage\endgroup

\clearpage\SourceLeaf{434}\ArithmeticHead{427}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\noindent{\small [Vierter Zettel]}\par
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}Bestimmung des Zuges complexer Werthe von
\[E=p+qi;\]
\begin{equation}q=\log\operatorname{tg}(45^0+\tfrac12\theta),\tag*{[36]}\end{equation}
\noindent [für reelle Werte von \(M=E-f\sin E,\)]
\begin{equation}p-\frac{f\sin p}{\cos\theta}=M,\text{[\textsuperscript{*})]}\tag*{[37]}\end{equation}
\begin{equation}\frac{\log\operatorname{tg}(45^0+\tfrac12\theta)}{kf\,{.}\,\operatorname{tg}\theta}=\cos p,\tag*{[38]}\end{equation}
\noindent \(k\) [der] Modul[\textsuperscript{**})] d[er] \textsc{Brigg}[schen] Log[arithmen.]
\par\noindent\hspace*{\parindent}Für \(M=0;\quad p=0;\quad\theta=68.\ 27.\ 39{,}75\)
\[\begin{array}{r@{\;}l@{\qquad}l}
\log\operatorname{tg}\left(45^0+\dfrac\theta2\right)\;{.}\,{.}\,{.}&9{,}8577971\ 5&\text{Zahl}=0{,}7207708\\[4pt]
\operatorname{tg}\theta\;{.}\,{.}\,{.}&0{,}4037371\ 5&\\
kf\;{.}\,{.}\,{.}&9{,}4540600.&
\end{array}\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\begingroup\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.2}
\[\begin{array}{c|r|l}
\theta&p&M\\\hline
71^0&-20^0\ 0'\ 0''&+\ 19.\ 25.\ 42\\
76&-37.\ 2.\ 0&+\ 56.\ 24.\ 12\text{[\textsuperscript{***})]}\\
81&-52.\ 4.\ 22&+137.\ 10.\ 24
\end{array}\]
\endgroup
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Gauss} hat hier und im Folgenden die Exzentrizität mit \(e\) bezeichnet; wir haben in Übereinstimmung mit dem art. [2.] dafür \(f\) gesetzt.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Die Handschrift hat hier \textls[120]{Basis}.]\par
\noindent\hspace*{\parindent}[\textsuperscript{***}) In der Handschrift sind hier und in der Tabelle auf der folgenden Seite für \(\theta=76^0\) die unrichtigen Werte \(p=-35^0\,13'\,33''\), \(M-p=89^0\,29'\,3''\), \(M=54^0\,15'\,30''\) angegeben und errechnet. Nun ist der Logarithmus von \(\cos35^0\,13'\,33''\) gleich \(9{,}9\underline{1}216\), während der richtige Wert von \(\log_{10}\cos p\), wie er sich durch Subtraktion der Zahlen \(9{,}35622\) und \(9{,}45406\) (siehe auf der folgenden Seite) ergibt, \(9{,}9\underline{0}216\) lautet. \textsc{Gauss} hat also bei dieser Subtraktion ein Versehen begangen. Im Text sind überall die richtigen Zahlen eingesetzt.]\par}
\noindent\hfill{\small 54\textsuperscript{*}}\hspace*{.1\linewidth}\par
\clearpage\SourceLeaf{435}\ArithmeticHead{428}{L}{ANALYSIS. NACHLASS.}
\begingroup\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.3}
\[\begin{array}{r@{\;}c|c}
&\theta=76^0&\theta=81^0\\\cline{2-3}
\log\operatorname{tg}\left(45^0+\dfrac\theta2\right)&9{,}95945&0{,}04298\\[3pt]
\operatorname{tg}\theta&0{,}60323&0{,}80029\\
&9{,}35622&9{,}24269\\
kf&\underline{9{,}45406}&\underline{9{,}45406}\\
{}[\cos p&9{,}90216&9{,}78863]\\
p&-37.\ 2.\ 0\text{[\textsuperscript{*})]}&[-52.\ 4.\ 22]\\
\sin p&9{,}77980&9{,}89696\\
f\text{ in Sec.}&\underline{5{,}13070}&\underline{5{,}13070}\\
&4{,}91050&5{,}02766\\
\cos\theta&9{,}38368&9{,}19433\\
{}[M-p\text{ in Sec. }=]&336372&681286\\
&93.\ 26.\ 12\text{[\textsuperscript{*})]}&189.\ 14.\ 46
\end{array}\]
\endgroup
\par\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe die Fußnote \textsuperscript{***}) auf der vorigen Seite.]\par}
\vspace{2cm}\begin{center}\rule{.32\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\SourceLeaf{436}\NoSourceHead
\HistoricTitle{BRIEFWECHSEL.}
\NumberedItem{1}
\HistoricTitle{\textsc{Gauss} an C. F. \textsc{Hindenburg}.}
\begin{flushright}Braunschweig d. 8\textsuperscript{ten} Oct. 1799.\end{flushright}
\noindent\hspace*{.18\linewidth}Wohlgeborener\par
\noindent\hspace*{.18\linewidth}Hoch zu verehrender Herr Professor.

\indent Ich nehme mir die Freiheit, Ew. Wohlgeboren hiemit ein Exemplar einer vor Kurzem von mir fertig gewordenen kleinen Schrift[\textsuperscript{*})] zukommen zu lassen, und bitte dasselbe als ein geringes Zeichen meiner Verehrung von Dero grossen Verdiensten gütigst anzunehmen. Vielleicht haben Dieselben auf eine oder die andere Art Gelegenheit zum allgemeinen Bekanntwerden dieser Schrift etwas beizutragen; mir aber wird es die grösste Freude sein, wenn Ew. Wohlgeboren derselben den schätzbarsten Beifall gönnen wollen. Erlauben Dieselben mir nur die eine Bemerkung, dass die Kürze, Gedrungenheit, womit sie geschrieben ist, in mehr als Einer sehr wichtigen Ursache ihren Grund hat; zwar hat das die Folge, dass nicht jeder gleich beim ersten flüchtigen Durchlesen sich des Ganzen bemächtigt; allein diess hat bei einem Aufsatze, der eigentlich nur für die Geübtere bestimmt sein kann, Nichts auf sich, und ich habe schon mehrere überzeugende Belege, dass man bei aufmerksamer nicht übereilter Lectüre keine Dunkelheit darin gefunden hat.

\indent Es sind schon drittehalb Jahre, dass ich mir einmal die Freiheit nahm Ew. Wohlgeboren zu schreiben und Denenselben einen kleinen Aufsatz über
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Demonstratio nova etc.} Helmstadii 1799, Werke III, S. 1.]
\par}
\clearpage\SourceLeaf{437}\ArithmeticHead{430}{L}{ANALYSIS. BRIEFWECHSEL.}
\noindent das wichtige Theorem \textsc{von Lagrange} zu communiciren[\textsuperscript{*})], wovon Hr. H[of] R[ath] \textsc{Kästner} in Göttingen damals die Besorgung gütigst übernehmen wollen. Da ich nicht gefunden, dass Ew. Wohlgeboren davon in Dero \textls[120]{Archiv} Gebrauch gemacht und ich auch von Denenselben auf mein Schreiben keine Antwort erhalten habe, so muss ich fast daraus schliessen, dass dasselbe Ihnen nicht zu Händen gekommen sei. Dem sei indess wie ihm wolle, so ist es mir gegenwärtig aus mehreren Ursachen lieb, dass mein Beweis jenes Lehrsatzes \textls[120]{nicht} gedruckt ist, theils weil ich das \textsc{Laplace}sche Verfahren[\textsuperscript{**})], welches mir damals noch unbekannt war, weit vorziehe und für eleganter und subtiler halte, theils weil ich nach der Hand zu dem Theorem selbst erhebliche Erweiterungen gefunden habe[\textsuperscript{***})], welche ich bekannt machen werde, sobald andere Arbeiten mir Musse dazu lassen. Indessen würde es mir lieb sein wenn Ew. Wohlgeboren mich zu unterrichten die Güte haben wollten, ob Dieselben gedachten Aufsatz erhalten haben oder nicht, und im ersten Fall mir denselben wieder zurückschicken, zumal da Dieselben nach der ausführlichen Bearbeitung dieser Gegenstände von meinem verehrungswürdigsten Freunde, Herrn Prof. \textsc{Pfaff}[\textsuperscript{\ensuremath{\dagger}})] ohnehin keinen Gedanken mehr haben könnten, Gebrauch davon zu machen.

\indent Von meinen in voriger Messe angekündigten \textit{Disquiss. Arithmett.} ist, leider, der Druck durch verschiedene verdriessliche Umstände sehr verzögert; das Werk wird etwa zwischen 30 und 40 Bogen stark werden, wovon kaum die Hälfte abgedruckt ist; indessen hoffe ich den Druck, welcher seit einigen Monaten ganz unterbrochen gewesen ist, bald wieder in raschen Gang zu bringen und das Ganze dann bald zu vollenden.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Dieser Aufsatz ist nach einer im Nachlaß (Fb, Kapsel 46a) befindlichen Handschrift abgedruckt Werke VIII, S. 76; vergl. auch die Tagebuchaufzeichnung Nr. 49 vom 27. Dezember 1796.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe den VII. Abschnitt der Abhandlung von \textsc{Laplace} \textit{Mémoire sur l’usage du calcul aux différences partielles dans la théorie des suites}, Histoire de l’Acad. des Sciences, Année 1777, Paris 1780, Mémoires etc. S. 113; vergl. \textit{Mécanique céleste} I, Paris, an VII (1798—99), livre II, Nr. 22.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) Siehe die Tagebuchaufzeichnung Nr. 86 vom Mai 1798.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Außer der Arbeit von \textsc{J. Fr. Pfaff}, die \textsc{Gauss} in dem \textsc{Hindenburg} eingereichten Aufsatze anführt, (siehe Werke VIII, S. 76 letzte Zeile) \textit{Analysis einer wichtigen Aufgabe des Herrn de la Grange}, Archiv der r. u. a. Mathematik \textbf{1}, Heft 1, S. 81, kommen noch in Betracht die Aufsätze \textit{Allgemeine Summation einer Reihe, worin höhere Differenziale vorkommen}, ebenda \textbf{1}, Heft 3, 1795, S. 337 und \textbf{2}, Heft 5, 1796, S. 67, ferner \textit{Auszug aus einem Briefe vom Herrn Prof. Pfaff an den Herausgeber}, ebenda \textbf{2}, Heft 7, 1797, S. 347 und \textit{Disquisitiones analyticae}, Helmstadii 1797, 3. Abhandlung: \textit{Investigatio serierum transcendenter summabilium}, S. 65—132.]
\par}
\clearpage\SourceLeaf{438}\ArithmeticHead{431}{R}{GAUSS AN SCHUMACHER.}
\indent Mit der vollkommensten Verehrung habe ich die Ehre zu beharren Ew. Wohlgeboren
\begin{flushright}ganz ergebenster Diener\par Doctor \textsc{Gauss}.\end{flushright}
\NumberedItem{2}
\HistoricTitle{\textsc{Gauss} an \textsc{Schumacher}.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 51.]}
\noindent {\ensuremath{{.}\;{.}\;{.}\;{.}}} Über {\ensuremath{{.}\;{.}\;{.}}} die Convergenz der Reihe für die Mittelpunktsgleichung, kann ich für jetzt mich nicht weiter auslassen. Da ich, lange vor 1817 (wo ich \textsc{Carlinis} Abh[andlung] in den Effem. für 1818[\textsuperscript{*})] erhielt) die Aufgabe selbst auf eine ohne allen Vergleich kürzere Art aufgelöset hatte, so habe ich damals diese Abhandl[ung] ebenso wie jetzt \textsc{Jacobis} Aufsatz[\textsuperscript{**})] nur ganz flüchtig angesehen, und nachdem ich in jener die Übereinstimmung des Hauptresultats mit dem meinigen bemerkt hatte, nicht weiter gelesen; daher war das von \textsc{Jacobi} jetzt gerügte Versehen von mir nicht bemerkt.
\begin{flushright}Stets der Ihrige\hspace*{.18\linewidth}\par C. F. \textsc{Gauss}.\end{flushright}
\indent Göttingen, 4. Dec[ember] 1849.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Ricerche sulla convergenza della serie che serve alla soluzione del problema di Keplero}, Memoria di \textsc{Francesco Carlini}, Milano 1817; auch als \textls[120]{Appendice} zu den Effemeridi di Milano 1818.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Über die annähernde Bestimmung sehr entfernter Glieder in der Entwickelung der elliptischen Coordinaten, nebst einer Ausdehnung der Laplaceschen Methode zur Bestimmung der Functionen grosser Zahlen}, Astronomische Nachrichten \textbf{28}, Nr. 665, März 1849, S. 257, \textsc{Jacobis} Werke VII, S. 175.]
\par}

\NumberedItem{3}
\HistoricTitle{\textsc{Gauss} an \textsc{Schumacher}.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 53.]}
\indent Ich kann nicht unterlassen, eine Unrichtigkeit, die sich in den Schluss meines letzten Briefes eingeschlichen hat, sogleich zu berichtigen. Ich schrieb diesen Schluss bloss nach dem, was ich von \textsc{Jacobis} Aufsatz (seit März 1849,
\clearpage\SourceLeaf{439}\ArithmeticHead{432}{L}{ANALYSIS. BRIEFWECHSEL.}
\noindent nach damals nur flüchtiger Ansicht) im Gedächtniss hatte oder zu haben glaubte, indem ich denselben gar nicht selbst wieder nachsah.

\indent Ich glaubte nemlich in \textsc{Jacobis} Aufsatz stehe, dass \textsc{Carlini} die Convergenz für die Mittelpunktsgleichung richtig, aber für den Radius Vector falsch angegeben habe; auch die Formel selbst hatte ich nur ihrer Form nach im Gedächtniss und meinte, dass sie mit meiner vor 40 oder mehreren Jahren [gefundenen] übereinstimmend gewesen sei. Das Wahre ist, dass meine Convergenzformel[\textsuperscript{*})] mit der von \textsc{Jacobi}[\textsuperscript{**})] übereinstimmt, nemlich wenn \(\varepsilon\) die Excentricität, \(e\) die Basis der hyp[erbolischen] Log[arithmen] bedeutet, so convergiren die Coefficienten jener Reihe langsamer als jede fallende geometrische Progression, deren Exponent kleiner ist als
\[
\frac{\varepsilon e^{\surd(1-\varepsilon\varepsilon)}}{1+\surd(1-\varepsilon\varepsilon)}
\]
\noindent oder als
\[
\operatorname{tg}\tfrac12\varphi\,{.}\,e^{\cos\varphi},\quad (\text{wenn }\varepsilon=\sin\varphi)
\]
\noindent aber etwas schneller als die geometr[ische] Progr[ession], deren Exponent dieser Grösse gleich ist.

\indent Geirrt habe ich also mich gestern ohne Zweifel\textsuperscript{***}), indem ich sagte, dass ich 1817 \textsc{Carlinis} Abhandl[ung] nur bis dahin angesehen habe, wo die Übereinstimmung in der Hauptsache (s. oben) hervorgetreten sei. Ohne Zweifel habe ich sie damals \textls[120]{gar nicht} näher angesehen, weil ich keine Lust hatte, eine 48 Seiten lange Abhandlung durchzulesen, die durch höchst verwickelte Rechnung eine Aufgabe auflösen sollte, die ich selbst (so weit es nöthig) schon lange vorher auf einer halben Octavseite aufgelöset hatte.

\indent Ich glaube mich übrigens bestimmt zu erinnern, dass ich damals, als ich meine Auflösung gefunden hatte (ich meine, in einem der ersten Jahre dieses Jahrhunderts[\textsuperscript{\ensuremath{\dagger}})], ich sogar die Richtigkeit jener Convergenzbestimmung durch
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe oben Abschnitt [VII.], art. [2.], Gleichung [28], S. 423.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe \textsc{Jacobi}, a. a. O., \textsc{Jacobis} Werke VII, S. 178 und 188, vergl. ferner die bald nach Abfassung dieses Briefes erschienene Bearbeitung der \textsc{Carlini}schen Abhandlung von \textsc{Jacobi}: \textit{Untersuchungen über die Convergenz der Reihe, durch welche das Keplersche Problem gelöst wird}, Astronomische Nachrichten \textbf{30}, Nr. 709—712, 1850, S. 197, \textsc{Jacobis} Werke VII, S. 189, insbesondere S. 237.]
\par}
\noindent\hspace*{\parindent}\textsuperscript{***}) Ohne Zweifel sage ich, weil ich in \textls[120]{diesem Augenblick} \textsc{Carlinis} Abhandlung nicht selbst nachgesehen habe, sondern bloss flüchtig den \textsc{Jacobi}schen Bericht.
\par{\small\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Vergl. die Angabe in dem folgenden Briefe vom 5. Februar 1850.]\par}
\clearpage\SourceLeaf{440}\ArithmeticHead{433}{R}{GAUSS AN SCHUMACHER.}
\noindent einen Fall in Concreto bei einer grossen Excentricität constatirt habe, worüber sich vielleicht noch ein Papier wird auffinden lassen.

\indent So viel heute in Eile, weil es mir unangenehm war, Ihnen gestern etwas unrichtiges aus dem Gedächtniss geschrieben zu haben.
\begin{flushright}Der Ihrige\hspace*{.15\linewidth}\end{flushright}
\noindent\hspace*{\parindent}Göttingen den 6. December 1849.\hfill C. F. \textsc{Gauss}.
\NumberedItem{4}
\HistoricTitle{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 5. Februar 1850.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 58.]}
\indent Von meiner Methode, den Grad der Convergenz der nach den Cosinus und Sinus der Vielfachen eines Winkels fortschreitenden, eine beliebige periodische Function ausdrückenden Reihe zu bestimmen, habe ich noch eine numerische Rechnung, welche sich auf ein Beispiel der Mittelpunktsgleichung bezieht, aufgefunden, welches Blatt wohl \(50\pm\) Jahre alt sein mag[\textsuperscript{*})]. Die Methode leistet aber viel mehr, als bloss einen genäherten Ausdruck für ein sehr weit vom Anfange entferntes Glied zu finden; sie ist auch geeignet, alle Glieder bis zum Anfang selbst hin, numerisch zu berechnen, und zwar mit aller zu wünschenden Schärfe. In dem Maasse ist jenes Beispiel damals nicht durchgeführt, was jetzt zu ergänzen mir die Zeit fehlt. Bei weitem mehr Zeit wird aber erfordert werden, um die ganze Theorie in einer mir selbst genügenden Gestalt\textsuperscript{**}) auszuführen. Ich bin nicht abgeneigt, eine mir zu Theil werdende Musse dazu zu verwenden, möglicherweise wird aber die Arbeit dann einen grössern Umfang erhalten, als sich für Aufnahme in die A[stronomischen] N[achrichten] eignet. \(\,{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\)
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe den Abschnitt VII, S. 420, insbesondere die Zahlentafel des art. 3., S. 424.]\par}
\noindent\hspace*{\parindent}\textsuperscript{**}) Sie sind ganz im Irrthum, wenn Sie glauben, dass ich darunter nur die letzte Politur in Beziehung auf Sprache und Eleganz der Darstellung verstehe. Diese kosten vergleichungsweise nur unbedeutenden Zeitaufwand; was ich meine, ist die \textls[120]{innere} Vollkommenheit. In manchen meiner Arbeiten sind solche Incidenzpunkte, die mich jahrelanges Nachdenken gekostet haben, und deren in kleinem Raum concentrirter Darstellung nachher niemand die Schwierigkeit anmerkt, die erst überwunden werden musste.
\par\smallskip\noindent{\small X1.}\hfill{\small 55}

\clearpage\SourceLeaf{441}\ArithmeticHead{434}{L}{ANALYSIS. BRIEFWECHSEL.}
\NumberedItem{5}
\HistoricTitle{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 1. September 1850.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 107.]}
\noindent \(\,{.}\;{.}\;{.}\;{.}\) Indem ich eben im Begriff war, diesen Brief zu schliessen, erhielt ich die von Ihnen übersandte \textsc{Prehn}sche Abhandlung[\textsuperscript{*})], von der ich doch erst flüchtig Einsicht nehmen wollte. Darf ich mich offen gegen Sie aussprechen, so glaube ich nicht, dass eine Reise des H[errn] Verfassers zu seiner Zufriedenheit ausfallen würde. Meine Anforderungen an mathematische Argumentation in Beziehung auf Strenge und Klarheit liegen in der That von denen des Verfassers soweit entfernt, dass ich an einer gegenseitigen Verständigung zweifle; wir stehen auf ganz verschiedenem Boden, wie Conservativer und Radicaler. Solche Gleichnisse hinken allerdings: in \textls[120]{diesem} Falle wäre ich der Radicale, der kein historisches Recht anerkennt, sondern nichts ohne strengen Beweis des Rechtstitel[s] gelten lässt. Der Unterschied ist aber, dass im Leben Conservativer und Radicaler ihre Ansprüche à tout prix realisiren, in der Wissenschaft aber die strengsten Forderungen nur zu unserer eigenen Befriedigung gemacht werden, und man den andern, der sich mit laxen oder unklarn Beweisen begnügen mag, gern gewähren lässt. Der eigentliche Kern der Sache ist wie mir deucht folgender.

\indent Es ist der Character der Mathematik der neueren Zeit (im Gegensatz gegen das Alterthum), dass durch unsere Zeichensprache und Namengebungen wir einen Hebel besitzen, wodurch die verwickeltsten Argumentationen auf einen gewissen Mechanismus reducirt werden. An Reichthum hat dadurch die Wissenschaft unendlich gewonnen, an Schönheit und Solidität aber, wie das Geschäft gewöhnlich betrieben wird, eben so sehr verloren. Wie oft wird jener Hebel eben nur mechanisch angewandt, obgleich die Befugniss dazu in den meisten Fällen gewisse stillschweigende Voraussetzungen implicirt. Ich fordere, man soll bei allem Gebrauch des Calculs, bei allen Begriffsverwen-
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Jeppe Prehn}, \textit{Über die Bedeutung der divergenten unendlichen Reihen, die Bestimmung ihrer Werthe, und über die Zulässlichkeit ihrer Anwendung bei analytischen Rechnungen}, \textsc{Crelles} Journal für Mathematik \textbf{41} (1850), S. 1, vergl. \textit{Berichtigungen}, ebenda S. 364, die letzteren sind nach dem am 28. November 1850 erfolgten Tode des Verfassers erschienen.]\par}
\clearpage\SourceLeaf{442}\ArithmeticHead{435}{R}{GAUSS AN SCHUMACHER.}
\noindent dungen sich immer der ursprünglichen Bedingungen bewusst bleiben, und \textls[120]{alle} Producte des Mechanismus niemals über die klare Befugniss hinaus als Eigenthum betrachten. Der gewöhnliche Gang ist aber der, dass man für die Analysis einen Character der Allgemeinheit in Anspruch nimmt, und dem \textls[120]{Andern}, der so herausgebrachte Resultate noch nicht für bewiesen anerkennt, zumuthet, er solle das Gegentheil nachweisen. Diese Zumuthung darf man aber nur an den stellen, der seinerseits \textls[120]{behauptet} ein Resultat sei falsch, nicht aber dem, der ein Resultat nicht für bewiesen anerkennt, welches auf einem Mechanismus beruhet, dessen ursprüngliche, wesentliche Bedingungen in dem vorliegenden Fall gar nicht zutreffen. So ist es sehr oft mit divergirenden Reihen. Reihen haben eine klare Bedeutung, wenn sie convergiren; diese Klarheit der Bedeutung fällt weg mit dieser Bedingung, und es ändert im Wesentlichen Nichts, ob man sich des Worts Summe oder Werth bedient. Der Raum eines Briefes ist aber viel zu klein, um alles weiter auszuführen. — Nehmen Sie meinetwegen statt obigen Gleichnisses einer Maschine das von Papiergeld. Es kann dies zu grossen Arbeiten vortheilhaftest benutzt werden, aber solide ist der Gebrauch nur, wenn ich gewiss bin, es jeden Augenblick in klingende Münze umsetzen zu können.

\indent Es scheint mir übrigens aus einigen Indicien hervorzugehen, dass der Verfasser mit \textls[120]{meinen} Arbeiten nicht bekannt ist. Er meint die Gültigkeit des Gebrauchs der divergenten Reihen sei allgemein unbedenklich anerkannt noch in den ersten Decennien des gegenwärtigen Jahrhunderts. Ich habe sie nie anerkannt; zwar niemals ex professo dagegen geschrieben, aber überall, wo eine Veranlassung war, die Zulässigkeit der Reihen nur unter der Bedingung der Convergenz als sich von selbst verstehend entschieden ausgesprochen. In diesem Augenblick würde ich nur [hinweisen] z. B. auf meine Schrift von 1799, p. 12[\textsuperscript{*})]. Meine Schrift von 1812 über die Reihe \(1+\frac{\alpha\beta}{1\,{.}\,\gamma}x\) \textit{etc.}[\textsuperscript{**})]. Die Anzeige meiner Schrift über die Anziehung der ellipt[ischen] Sphäroide in den Göttinger gelehrten Anzeigen 1813, p. 547, auch abgedruckt Monatliche Correspondenz 27. Bd. p. 424[\textsuperscript{***})]. Auch die Art wie H. \textsc{Pr[ehn]} über die
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Werke III, S. 9—10, Absatz 3.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Werke III, S. 123 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) Werke V, S. 281 oben.]
\par}
\par\smallskip\noindent\hfill{\small 55\textsuperscript{*}}
\clearpage\SourceLeaf{443}\ArithmeticHead{436}{L}{ANALYSIS. BRIEFWECHSEL.}
\noindent imaginären Grössen spricht, zeigt, dass er sich noch ganz auf dem Standpunkte befindet, auf dem man sich vor 1831 befand, und die gänzlich veränderte Gestalt dieser Lehre, die ich ihr gegeben habe, nur auf ein Paar Seiten, aber den Kern der Sache erschöpfend, gar nicht kennt. \(\,{.}\quad{.}\quad{.}\quad{.}\quad{.}\)

\NumberedItem{6}
\HistoricTitle{\textsc{Gauss} an H. G. \textsc{Grassmann}.}
\par\medskip\noindent\hspace*{.26\linewidth}Euer Wohlgeboren
\par\indent geehrtes Schreiben würde ich schon früher mit meinem gehorsamsten Danke für Ihr gütigst übersandtes Werk[\textsuperscript{*})] erwiedert haben, wenn ich nicht gewünscht hätte, über letzteres erst eine Ansicht fassen zu können. Zunächst bin ich lange vom Buchbinder aufgehalten; hernach, in einem Gedränge von andern heterogenen Arbeiten Ihr Buch durchlaufend glaube ich zu bemerken, dass die Tendenzen desselben \textls[120]{theilweise} denjenigen Wegen begegnen, auf denen ich selbst nun seit fast einem halben Jahrhundert gewandelt bin, und wovon freilich nur ein kleiner Theil 1831 in den Comment. der Göttingischen Societät[\textsuperscript{**})] und noch mehr in den Göttingischen Gelehrten Anzeigen (1831, Stück 64)[\textsuperscript{***})] gleichsam im Vorbeigehen erwähnt ist; nemlich die concentrirte Metaphysik der complexen Grössen, während von der unendlichen Fruchtbarkeit dieses Princips für Untersuchungen räumliche Verhältnisse betreffend zwar vielfältig in meinen Vorlesungen gehandelt[\textsuperscript{\ensuremath{\dagger}})], aber Proben davon nur hin und wieder, und, \textls[120]{als solche} nur dem aufmerksamen Auge erkennbar, bei andern Veranlassungen mitgetheilt sind[\textsuperscript{\ensuremath{\dagger\dagger}})]. Indessen scheint
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Die Wissenschaft der extensiven Grösse oder die Ausdehnungslehre} von \textsc{Hermann Grassmann}, I. Theil, \textit{Die lineale Ausdehnungslehre}. Leipzig 1844; Gesammelte mathem. und physikal. Werke I, 1, Leipzig 1894.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Theoria Residuorum biquadraticorum, Commentatio secunda}, Werke II, S. 93, siehe besonders S. 102 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) Werke II, S. 169, siehe besonders S. 175 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Vergl. die Auszüge aus einer Dezember 1839 bis Ostern 1840 gehaltenen Vorlesung über die \textit{Theorie der imaginären Grössen}: Werke VIII, S. 331—334 und 346—347.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger\dagger}}) Vergl. die bereits erwähnte Stelle, Werke II, S. 175, wo mit ähnlichen Worten auf die Inauguraldissertation von 1799 (Werke III, S. 1) und auf die Preisschrift von 1822 (Werke IV, S. 189) hingewiesen wird.]
\par}
\clearpage\SourceLeaf{444}\ArithmeticHead{437}{R}{GAUSS AN GRASSMANN.}
\noindent dies nur eine partielle und entferntere Ähnlichkeit in der Tendenz zu sein; und ich sehe wohl, dass um den eigentlichen Kern Ihres Werks herauszufinden, es nöthig sein wird, sich erst mit Ihren eigenthümlichen Terminologien zu familiarisiren. Da aber dazu, bei mir, nothwendig eine von andern Beschäftigungen freiere Zeit erforderlich sein wird, so darf ich jetzt nicht länger anstehen, Ihnen meinen ergebensten Dank für die gefällige Übersendung Ihres Werks auszusprechen, dem ich die Versicherung der besonderen Hochachtung beifüge, mit welcher ich beharre
\par\noindent\hspace*{.54\linewidth}Euer Wohlgeboren
\par\noindent\hspace*{.62\linewidth}ergebenster Diener
\par\noindent\hspace*{\parindent}Göttingen, 14. December 1844.\hfill C. F. \textsc{Gauss}.\hspace*{.06\linewidth}

\par\bigskip
\begingroup\small
\begin{center}BEMERKUNGEN ZU DEN ABSCHNITTEN V, VI, VII UND ZUM BRIEFWECHSEL.\end{center}
\begin{center}\textls[120]{Die Abschnitte} [V.] \textls[120]{und} [VI.], S. 400—419.\end{center}
\indent Im Nachlaß von \textsc{Gauss} finden sich \textls[120]{fünf} verschiedene Fassungen für den Anfang einer Abhandlung »\textit{Convergenz der Reihen, in welche die periodischen Functionen einer veränderlichen Grösse entwickelt werden}«.

\indent Die vier ältern Fassungen haben das gemeinsam, daß sie mit der Erörterung des Begriffs der »\textls[120]{Konvergenz einer Reihe}« beginnen und über diese Erörterung auch nicht wesentlich hinauskommen\textsuperscript{*}). Wir haben im Abschnitt [V.] die beiden ersten Artikel des \textls[120]{vierten} und ausführlichsten dieser ältern Entwürfe wiedergegeben; in der Handschrift folgen noch zwei Artikel, die Erörterungen über die Einteilung der Funktionen in explizite und implizite enthalten. Der Abdruck dieser beiden Artikel 3. und 4. erschien zwecklos. Dagegen haben wir die am Schluß des art. 1., oben S. 403, erwähnte Erweiterung, die sich auf einem einzelnen Blatte gefunden hat, als \textls[120]{Anhang} abgedruckt. Man wird in den Erörterungen dieses art. 1. und des Anhangs die Anfänge der Betrachtungen wiedererkennen, die \textsc{Paul du Bois-Reymond} als \textls[120]{Infinitärkalkül}\linebreak bezeichnet hat\textsuperscript{**}). Bei der Einführung der iterierten Logarithmen neben der Potenz, wodurch eine »nähere Anschmiegung erreicht werden kann« (oben S. 403), im \textls[120]{Anhang}, hätte \textsc{Gauss} auf \textsc{Abel}\textsuperscript{***}) verweisen können, falls er auch diese Untersuchungen nach 1831 angestellt haben sollte, was für die artt. 1. und 2. durch die Erwähnung der Anzeige von 1831 im art. 2., oben S. 405, feststeht. Während bei \textsc{Gauss} nur die einfache Exponentialgröße \(e^{\alpha n}\) auftritt, hat \textsc{P. du Bois-Reymond} a. a. O. seine Skalen noch durch iterierte Exponentialfunktionen erweitert. Wir bemerken auch, daß \textsc{P. du Bois-Reymond} ausdrücklich auf die Wichtigkeit des Infinitärkalküls für die Theorie der \textsc{Fourier}schen Reihen hinweist; es
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Der erste Entwurf enthält 3 Quartseiten, der zweite 3 Oktavseiten, der dritte 6 Quartseiten, der vierte 13 Quartseiten.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Siehe Annali di Matematica, 2. Serie \textbf{4}, 1870, S. 339; \textsc{Crelles} Journal für Mathematik \textbf{74}, 1872, S. 294; Mathem. Annalen \textbf{8}, 1875, S. 363; \textbf{11}, 1877, S. 149; vergl. auch A. \textsc{Pringsheim}, Mathem. Annalen \textbf{35}, 1890, S. 302 und \textit{Vorlesungen über Zahlen- und Funktionenlehre} I, 1, 1916, S. 224 ff.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) \textsc{Crelles} Journal für Mathematik \textbf{3}, 1828, S. 79, Oeuvres de N. H. \textsc{Abel}, nouvelle édition, I, 1881, S. 399.
\clearpage\SourceLeaf{445}\ArithmeticHead{438}{L}{ANALYSIS. NACHLASS.}
\noindent zeigt dies, daß die Untersuchungen des art. 1. und des \textls[120]{Anhangs} in naher Beziehung zu dem in dem Titel der Abhandlung bezeichneten Gegenstande stehen.

\indent Die Erörterungen des art. 2. des Abschnitts [V.] werden in der \textls[120]{fünften} Fassung, die wir in den artt. 1.—8. des Abschnitts [VI.] unverkürzt wiedergeben, weiter ausgebaut. Im Eingang zum art. 1. dieses Abschnitts wird von der in der Überschrift bezeichneten Aufgabe gesagt, daß sie »recht eigentlich« in die Analysis der komplexen Größen gehöre; es wird dann in den artt. 2.—5. in Auseinandersetzungen eingetreten, für die die Worte gelten, mit denen \textsc{Gauss} den art. 5. seiner \textit{Jubiläumsschrift} (Werke III, S. 79) abschließt, nämlich, daß ihr »Gegenstand die nach der Stetigkeit zusammenhängenden Größenkombinationen sind«, die zwar »einem höhern von Räumlichem unabhängigen Gebiete der allgemeinen abstrakten Größenlehre« angehören, »in welchem man sich \({.}\;{.}\;{.}\) [aber] nicht bewegen kann, ohne eine von räumlichen Bildern entlehnte Sprache«. Die in den artt. 6.—8. enthaltenen Untersuchungen über Integrale zeigen, daß \textsc{Gauss} beabsichtigt hat, die Untersuchungen der artt. 2.—5. auf die Lehre von der Integration im komplexen Gebiete anzuwenden\textsuperscript{*}). Leider hat sich im Nachlaß keine Aufzeichnung vorgefunden, die sich auf diese Anwendung bezieht, und auch keine, in der von der weitern Anwendung der Analysis der komplexen Größen auf den in der Überschrift bezeichneten Gegenstand die Rede wäre. Die Aufzeichnung, die wir dem Abschnitt [VI.] als art. 9. hinzugefügt haben, bezieht sich zwar auf einen hierher gehörigen Gegenstand, sie läßt aber auch kaum erkennen, was \textsc{Gauss} beabsichtigt haben mag. Dagegen werden wir nachher an der Hand der Stücke [2.]—[4.] des \textit{Briefwechsels} zeigen, daß die Wurzel der geplanten Abhandlung, von der uns in den Abschnitten [V.] und [VI.] nur einige einleitende Kapitel überkommen sind, in den im Abschnitt [VII.] zusammengestellten Aufzeichnungen enthalten ist, zu deren Deutung und Erklärung wir uns jetzt wenden.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) R. \textsc{Dedekind} berichtet in seiner Lebensbeschreibung \textsc{Riemanns} (siehe \textsc{Riemanns} Werke, 2. Auflage, 1891, S. 545), daß \textsc{Gauss}, als \textsc{Riemann} ihn 1851 vor der mündlichen Doktorprüfung besuchte, geäußert habe, er bereite seit Jahren eine Schrift vor, die denselben Gegenstand behandele, wie \textsc{Riemanns} Inauguraldissertation, sich aber freilich nicht darauf beschränke. Offenbar hat \textsc{Gauss} dabei an die hier in Rede stehende Abhandlung »\textit{Bestimmung der Convergenz der Reihen u.s.w.}« gedacht.
\par\endgroup
\ArithmeticHead{438}{L}{ANALYSIS. NACHLASS.}

\par\bigskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}\textls[120]{Erläuterungen zum Abschnitt} [VII.], S. 420—428.\end{center}
\indent Um das Verständnis der im Abschnitt [VII.] zusammengestellten, recht lückenhaften und nicht einheitlich entworfenen Aufzeichnungen zu erleichtern, geben wir hier zunächst eine zusammenfassende Darstellung ihres Inhalts, bei der auch auf die Erläuterung der Einzelheiten des Textes eingegangen werden soll.

\indent Es bedeute wie in der \textit{Theoria motus}, artt. 5., 6. (Werke, VII, 1906, S. 17, 19) \(v\) die wahre, \(E\) die exzentrische, \(M\) die mittlere Anomalie und wie im art. [2.] unseres Textes \(f=\sin\varphi\) die Exzentrizität\textsuperscript{**}); dann gelten die Gleichungen
\begin{equation}\tag*{(I)}
\begin{aligned}M&=E-f\sin E\qquad (\text{\textit{Theoria motus}, Gl. XII, S. 21})\end{aligned}
\end{equation}
\begin{equation}\tag*{(II)}
\operatorname{tang}\frac E2=\sqrt{\frac{1-f}{1+f}}\operatorname{tang}\frac v2
\qquad (\text{\textit{Theoria motus}, Gl. VII, S. 20}),
\end{equation}
\noindent also, siehe die Gl. [6], oben S. 421,
\begin{equation}\tag*{[6]$'$}
\frac{dv}{dM}=\frac{dv}{dE}\cdot\frac{dE}{dM}
=\frac{\sqrt{1-f^2}}{(1-f\cos E)^2}
=\frac{\cos\varphi}{(1-\sin\varphi\,{.}\,\cos E)^2}\mathpunct{\raisebox{.5ex}{.}}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{**}) Im art [1.] wird die Exzentrizität mit \(\varepsilon\), in der \textit{Theoria motus} mit \(e\) bezeichnet.
\clearpage\SourceLeaf{446}\ArithmeticHead{439}{R}{BEMERKUNGEN ZUR REIHENLEHRE. ABSCHNITT VII.}
\indent Es sei nun
\begin{equation}\tag*{(III)}
\frac{dv}{dM}=1+C_1\cos M+C_2\cos2M+C_3\cos3M+\cdotp\cdotp\cdotp,
\end{equation}
\noindent woraus sich durch Integration für die sogenannte \textls[120]{Mittelpunktsgleichung} \(v-M\) die Entwicklung
\begin{equation}\tag*{(IV)}
v-M=C_1\sin M+\frac{C_2}{2}\sin2M+\frac{C_3}{3}\sin3M+\cdotp\cdotp\cdotp
\end{equation}
\noindent ergibt. Die \(C_1,C_2,C_3,{.}\;{.}\;{.}\) sind Funktionen der Exzentrizität \(f\); \textls[120]{es handelt sich um eine asymptotische Darstellung von} \(\frac1n C_n\) \textls[120]{für große Werte von} \(n\).

\indent Die Lösung der Gleichung [7], oben S. 421,
\begin{equation}\tag*{[7]$'$}1-\sin\varphi\cos E=0\end{equation}
\noindent ist (siehe die Gln. [8], [11], wo diese Lösung mit \(E\) bezeichnet wird)
\[\mathfrak E=i\log\operatorname{cotang}\frac\varphi2.\]
\noindent Setzt man
\[\mathfrak M=\mathfrak E-f\sin\mathfrak E,\]
\noindent so ist (siehe die Gln. [9], [10], [12], wo diese Größe mit \(M\) bezeichnet wird)
\[\mathfrak M=i\log\operatorname{cotang}\frac\theta2,\]
\noindent für
\[\operatorname{tang}\frac\theta2=\operatorname{tang}\frac\varphi2 e^{\cos\varphi},\]
\noindent und also \(\mathfrak M\) die Lösung der Gleichung
\[1-g\cos M=0,\]
\noindent wo
\[g=\sin\theta\]
\noindent ist. Setzt man nun\textsuperscript{*})
\begin{equation}\tag*{($\ast$)}E=\mathfrak E+\varepsilon,\quad M=\mathfrak M+\mu,\end{equation}
\noindent so ist also
\[\mu=\varepsilon-f\{\sin(\mathfrak E+\varepsilon)-\sin\mathfrak E\}\]
\noindent und, da \(\cos\mathfrak E=\frac1f\) ist (siehe die Gl. [11], oben S. 422),
\begin{equation}\tag*{[13]$'$}
\mu=\frac12 f\sin\mathfrak E\,{.}\,\varepsilon^2+\frac16\varepsilon^3-\frac1{24}f\sin\mathfrak E\,{.}\,\varepsilon^4-\cdotp\;\cdotp,
\end{equation}
\noindent woraus (siehe die Gl. [14], oben S. 422)
\begin{equation}\tag*{[14]$'$}
\frac{d\mu}{d\varepsilon}=1-f\cos E=f\sin\mathfrak E\,{.}\,\varepsilon+\frac12\varepsilon^2-\frac16 f\sin\mathfrak E\,{.}\,\varepsilon^3-\cdotp\cdotp\cdotp
\end{equation}
\noindent folgt. Analog ist dann (siehe die Gl. [15], oben S. 422)
\begin{equation}\tag*{[15]$'$}
1-g\cos M=g\sin\mathfrak M\,{.}\,\mu+\frac12\mu^2-\frac16g\sin\mathfrak M\,{.}\,\mu^3+\cdotp\cdotp\cdotp.
\end{equation}

\indent Wir setzen nun (nach Gl. [30], oben S. 425\textsuperscript{**}))
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Über die Bedeutung dieser Substitution siehe weiter unten S. 445.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Die Formeln des art. [2.] von Gl. [16] an sind nichts anderes, als erste Annäherungen der Entwicklungen des art. [4.]; wir verfahren also hier zunächst im Anschluß an diesen art. [4.].
\clearpage\SourceLeaf{447}\ArithmeticHead{440}{L}{ANALYSIS. NACHLASS.}
\[\cos\varphi=p,\quad\cos\theta=q,\quad x=1-g\cos M,\quad y=1-f\cos E,\]
\noindent dann folgt nach [14]$'$
\begin{equation}\tag*{[14]$''$}
\begin{aligned}
\frac1{y^2}={}&\frac{-1}{p^2}\cdot\frac1{\varepsilon^2}\Bigl\{1+\frac1p i\varepsilon+\frac13\varepsilon^2+\frac5{12}\cdot\frac1p i\varepsilon^3+\cdotp\cdotp\cdotp\\
&\hspace{5em}-\frac34\cdot\frac1{p^2}\varepsilon^2-\frac12\cdot\frac1{p^3}i\varepsilon^3-\cdotp\cdotp\cdotp\Bigr\},
\end{aligned}
\end{equation}
\noindent und nach [15]$'$, indem man für \(\mu\) die Reihenentwicklung [13]$'$ einsetzt,
\begin{equation}\tag*{[15]$''$}
\begin{aligned}
x={}&\frac{-pq\varepsilon^2}{2}\Bigl\{1-\frac13\cdot\frac1p i\varepsilon-\frac1{12}\varepsilon^2+\frac1{60}\cdot\frac1p i\varepsilon^3+\cdotp\cdotp\cdotp\\
&\hspace{5em}+\frac14\frac pq\varepsilon^2-\frac16\cdot\frac1q i\varepsilon^3+\cdotp\cdotp\cdotp\Bigr\}.
\end{aligned}
\end{equation}
\noindent Multipliziert man diese beiden Ausdrücke miteinander und mit \(p\), so erhält man zunächst die Gleichung [31], oben S. 425, aus der dann die Gleichung [32] oder
\begin{equation}\tag*{[32]$'$}
\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}\Bigl\{1-\frac23\operatorname{cotang}\mathfrak E\,{.}\,\varepsilon+\cdotp\cdotp\cdotp\Bigr\}.
\end{equation}
\noindent folgt. Zieht man in [15]$''$ beiderseits die Quadratwurzel aus und berechnet aus der so entstehenden Gleichung \(\varepsilon\) durch Reihenumkehrung, so erhält man die Gleichung [33], oben S. 426, oder
\begin{equation}\tag*{[33]$'$}
\varepsilon=-i\sqrt{\frac{2(1-g\cos M)}{\cos\varphi\,{.}\,\cos\theta}}-\frac13 i\frac{1-g\cos M}{\cos^2\varphi\,{.}\,\cos\theta}-\cdotp\cdotp\cdotp.
\end{equation}
\noindent Setzt man diesen Wert von \(\varepsilon\) in [32] ein, so ergibt sich [34] oder
\begin{equation}\tag*{[34]$'$}
\frac{\cos\varphi}{(1-\sin\varphi\cos E)^2}=\frac{\cos\theta}{2(1-\sin\theta\cos M)}+\frac{\surd2}{3\cos^{\frac32}\varphi}\sqrt{\frac{\cos\theta}{1-\sin\theta\cos M}}+\cdotp\cdotp\cdotp.
\end{equation}

\indent Soweit ist alles ganz streng, und die auftretenden Reihenentwicklungen konvergieren für hinreichend kleine Werte von \(\varepsilon\) und \(\mu\), das heißt also, wenn \(E\) hinreichend nahe an \(\mathfrak E\), und \(M\) hinreichend nahe an \(\mathfrak M\) liegt. Bei der weiteren Rechnung ersetzt nun \textsc{Gauss} die auf den rechten Seiten der Gleichungen [32], [33], [34] auftretenden Reihen durch ihre ersten Glieder; in der Tat sind die Gleichungen [19], [21], [23] des art. [2.], oben S. 422, 423, nichts anderes als die in der angegebenen Weise reduzierten Gleichungen [32]$'$, [33]$'$, [34]$'$. Die Gleichung [23], das heißt [34]$'$ mit Vernachlässigung der nicht hingeschriebenen Glieder, bildet also jetzt den Ausgangspunkt für alles folgende.

\indent Setzt man, wie im art. [3.], oben S. 423, \(\operatorname{tang}\tfrac12\theta=\gamma\), so ergeben die Gleichungen [1]—[5] des art. [1.], oben S. 420\textsuperscript{*}), die Gleichungen [24] und [25], oben S. 423, das heißt die Entwicklungen von
\[\frac{\cos\theta}{1-g\cos M}\quad\text{und}\quad\sqrt{\frac{\cos\theta}{1-g\cos M}}\]
\noindent nach dem Kosinus der Vielfachen von \(M\). In der Entwicklung der Quadratwurzel lautet der Koeffizient von \(\cos nM\)
\[\begin{aligned}
&2(1-\gamma^2)^{\frac12}\frac12\cdot\frac34\cdotp\cdotp\cdotp\frac{2n-1}{2n}\gamma^n\Bigl(1+\frac12\cdot\frac{2n+1}{2n+2}\gamma^2\\
&\hspace{7em}+\frac12\cdot\frac34\cdot\frac{2n+1}{2n+2}\cdot\frac{2n+3}{2n+4}\gamma^4+\cdotp\cdotp\cdotp\Bigr).
\end{aligned}\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Um Übereinstimmung zwischen den Bezeichnungen der artt. [1.] und [3.] zu erzielen, hat man in den Gleichungen [3] und [5] zu nehmen \(\alpha=\gamma=\operatorname{tang}\frac\theta2\), also das dortige \(\theta\) gleich der Hälfte des hier mit \(\theta\) bezeichneten Winkels, und \(u=M\) zu setzen. Man vergl. übrigens den art. [5.] des Abschnitts [III.] über \(F(\alpha,\beta,\gamma,x)\), oben S. 345.
\par\endgroup
\ArithmeticHead{440}{L}{ANALYSIS. NACHLASS.}

\clearpage\SourceLeaf{448}\ArithmeticHead{441}{R}{BEMERKUNGEN ZUR REIHENLEHRE. ABSCHNITT VII.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent Da nun
\[
\lim_{n\to\infty}\Bigl(1+\frac12\cdot\frac{2n+1}{2n+2}\gamma^2+\frac12\cdot\frac34\cdot\frac{2n+1}{2n+2}\cdot\frac{2n+3}{2n+4}\gamma^4+\cdotp\cdotp\cdotp\Bigr)=(1-\gamma^2)^{-\frac12}
\]
\noindent ist, so ergibt sich dieser Koeffizient für große Werte von \(n\) gleich:
\[
2\gamma^n\frac12\cdot\frac34\cdotp\cdotp\cdotp\frac{2n-1}{2n}=2\gamma^n\frac{(2n)!}{2^{2n}(n!)^2},
\]
\noindent und hieraus folgt mit Benutzung der \textsc{Stirling}schen Näherungsformel
\[n!=n^n e^{-n}\sqrt{2\pi n}\]
\noindent der von \textsc{Gauss} in der Gleichung [27], S. 423, angegebene Näherungswert \(2\gamma^n\frac1{\sqrt{\pi n}}\). Nunmehr findet man mit Benutzung der Gleichung [23] für den Koeffizienten \(C_n\) der Entwicklung (III) S. 439 den in der Gl. [28], oben S. 423, angegebenen Wert, also für den Koeffizienten von \(\sin nM\) in der Entwicklung (IV) der Mittelpunktsgleichung den angenäherten Wert
\begin{equation}\tag*{[28]$'$}
\frac{C_n}{n}=\frac1n\Bigl(\operatorname{tg}\frac\varphi2 e^{\cos\varphi}\Bigr)^n\Bigl(1+\frac43\frac1{\sqrt{2n\pi\cos^3\varphi}}\Bigr).
\end{equation}

\indent In der Tabelle am Schluß des art. [3.], oben S. 424, hat \textsc{Gauss} für einen bestimmten Wert der Exzentrizität den Fehler berechnet, den man begeht, wenn man sich auf die durch die Gleichung [23], oben S. 423, dargestellte Annäherung beschränkt. Die 25 Zahlengruppen beziehen sich auf die 25 allemal um \(7^0\,30'\) wachsenden Werte der mittleren Anomalie \(M\) von \(0^0\) bis \(180^0\); die in einer Gruppe untereinander stehenden Zahlen bedeuten der Reihe nach:
\[
\begin{array}{r@{\,}l}
&\text{den Wert von }M\text{ (fett gedruckt)}\\[3pt]
&\log_{10}\cos\varphi\\[3pt]
&\log_{10}(1-f\cos E)^2\\[3pt]
&\log_{10}\frac12\cos\theta\\[3pt]
\pm&\log_{10}(1-g\cos M)^{-1},\ \text{jenachdem }M\lessgtr90^0,\\[5pt]
&\log_{10}\sqrt{\frac{2\cos\theta}{9\cos^3\varphi}}\\[5pt]
\pm&\log_{10}(1-g\cos M)^{-\frac12},\ \text{jenachdem }M\lessgtr90^0,\\[5pt]
&\dfrac{\cos\varphi}{(1-f\cos E)^2}\\[9pt]
&\dfrac12\dfrac{\cos\theta}{1-g\cos M}\\[9pt]
&\sqrt{\dfrac{2\cos\theta}{9\cos^3\varphi}}\ \dfrac1{\sqrt{1-g\cos M}}\\[9pt]
&\dfrac{\cos\varphi}{r^2}-\dfrac12\dfrac{\cos\theta}{1-g\cos M}-\sqrt{\dfrac{2\cos\theta}{9\cos^3\varphi}}\ \dfrac1{\sqrt{1-g\cos M}},
\end{array}
\]
\noindent wo \(r=1-f\cos E\) ist, so daß also die letzte Zahl den begangenen Fehler angibt. Der dieser Tabelle zugrunde liegende Wert der Exzentrizität ist hiernach
\[f=\sin\varphi=0{,}6550518\]
\noindent entsprechend dem Werte
\begin{equation}\tag*{($\ast$)}\log_{10}f=9{,}8162757-10.\end{equation}
\par\smallskip\noindent X1.\hfill 56
\clearpage\SourceLeaf{449}\ArithmeticHead{442}{L}{ANALYSIS. NACHLASS.}
\noindent Für diesen Wert der Exzentrizität ist auch der am Schluß von art. [3.], oben S. 425, angegebene Zahlenwert \(0{,}5508570\) des Ausdrucks [29] berechnet\textsuperscript{*}). Da der konstante Teil von
\[\frac{\cos\theta}{2(1-g\cos M)}\]
\noindent gleich \(\tfrac12\) ist, so ergibt also die Näherungsformel [23] für den konstanten Teil von \(\dfrac{dv}{dM}\) den Wert \(1{,}0508570\) statt 1. — Auch der Wert \(9{,}9046115\) für den Logarithmus des Ausdrucks [35], oben S. 426, und die Zahlenbeispiele des art. [5.], oben S. 427, sind für eben denselben Wert der Exzentrizität berechnet. Für die Beispiele des art. [5.] zeigt dies schon der dort angegebene Wert
\[\log_{10}kf=9{,}4540600,\]
\noindent den man in der Tat erhält, wenn man dem in (\(\ast\)) gegebenen Werte von \(\log_{10}f\) den Wert
\[\log_{10}k=\log_{10}\log_{10}e=9{,}6377843\]
\noindent hinzuzählt. In bezug auf den art. [5.] wäre noch zu bemerken, daß \(\theta\) hier einfach einen durch die Gleichung [36] erklärten Hilfswinkel bedeutet, also mit dem in den artt. [2.]—[4.] durch \(\theta\) bezeichneten Winkel nichts zu tun hat. Die Ausdrücke [37], [38] ergeben sich, wenn man in \(M=E-f\sin E\) einsetzt
\[E=p+i\log\operatorname{tang}(45^0+\tfrac12\theta)\]
\noindent und dann ausdrückt, daß \(M\) reell sein soll. Die Bezeichnung »Zug komplexer Werte«, die \textsc{Gauss} hier anwendet, ist im Abschnitt [VI.] art. 2., oben S. 408, erklärt. Wir kommen so auf den Zusammenhang, der zwischen den Abschnitten [V.], [VI.] und [VII.] besteht, und damit auch zu den hier in Betracht kommenden geschichtlichen Feststellungen.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Es ist: \(\log_{10}\cos\varphi=9{,}8782827-10;\ \log_{10}(\frac12\cos\theta)=9{,}0536038-10\), also \(\theta=76^0\,55'\,20''\).
\par\endgroup
\ArithmeticHead{442}{L}{ANALYSIS. NACHLASS.}

\par\bigskip\begingroup\small
\begin{center}\textls[120]{Erläuterungen zum Briefwechsel}, S. 429—437.\\
\textls[120]{Geschichtliches zu den Abschnitten} [V.], [VI.], [VII.].\end{center}
\indent In den Briefstellen [3.] und [4.] schreibt \textsc{Gauss}, daß er in den ersten Jahren des XIX. Jahrhunderts, beziehungsweise etwas mehr oder weniger als 50 Jahre vor dem 5. Februar 1850 eine Methode gefunden habe, um den »Grad der Konvergenz« trigonometrischer Reihen, insbesondere der Entwicklung der Mittelpunktsgleichung, zu bestimmen. Auch habe er damals die Richtigkeit dieser Konvergenzuntersuchung durch numerische Rechnung an einem Beispiel der Mittelpunktsgleichung für einen großen Wert der Exzentrizität bestätigt; seine »Konvergenzformel« für die Koeffizienten der Entwicklung der Mittelpunktsgleichung stimme mit der von \textsc{Jacobi} (siehe das Zitat oben S. 432 Fußnote **)) gegebenen überein.

\indent Dazu ist zuvörderst zu bemerken, daß der Ausdruck »Grad der Konvergenz« hier im Sinne des art. 1. von Abschnitt [V.], oben S. 400, den Grad der Annäherung der Reihenkoeffizienten an die Null bedeutet, wie denn auch die in der Briefstelle [3.] aus der »Konvergenzformel« gezogene Folgerung, nämlich die Vergleichung der Konvergenz der Reihenkoeffizienten mit der einer geometrischen Progression, ganz im Sinne dieses art. [1.] gehalten ist.

\indent Die Feststellung vom 5. Februar 1850 macht \textsc{Gauss} auf Grund einer von ihm damals aufgefundenen Aufzeichnung, die jene numerische Rechnung enthielt. Nun finden wir auf dem zweiten Zettel, der in den artt. [2.] und [3.] des Abschnitts [VII.] abgedruckt ist, einmal die mit der \textsc{Jacobi}schen völlig übereinstimmende
\clearpage\SourceLeaf{450}\ArithmeticHead{443}{R}{BEMERKUNGEN ZUR REIHENLEHRE. BRIEFWECHSEL.}
\noindent asymptotische Formel für die Entwicklungskoeffizienten der Mittelpunktsgleichung\textsuperscript{*}); ferner ist die Tabelle des art. [3.], wie wir oben S. 441 gesehen haben, für den Wert \(0{,}6550518\) der Exzentrizität gerechnet, und dieser Wert ist in der Tat als \textls[120]{groß} zu bezeichnen (siehe oben S. 433, erste Zeile), da er die Exzentrizitäten der großen Planeten erheblich übertrifft und schon nahe an der \textsc{Laplace}schen Grenze \(0{,}6627430\,{.}\;{.}\)\textsuperscript{**}) liegt. Auch die Angabe in der Briefstelle [3.], daß die Herleitung der Formel eine halbe Oktavseite einnehme, trifft für unsern Zettel wenn auch nicht buchstäblich, so doch dem Sinne nach zu, da die Entwicklung, die zu dem Ergebnis führt, in der Tat sehr kurz ist. Die Bemerkung der Briefstelle [4.], daß die Methode auch geeignet sei, alle Glieder numerisch zu berechnen, nicht nur die entfernten, und zwar mit jeder Genauigkeit, findet auf dem dritten Zettel ihre Bestätigung (siehe unsern art. [4.]); die auf diesem Zettel befindlichen nicht mit abgedruckten Zahlenrechnungen beziehen sich auch auf das im art. [3.] behandelte Beispiel, sind aber nicht zu Ende geführt, was mit der Briefstelle [4.] im Einklang steht.

\indent Es ist also unzweifelhaft, daß wir in den beiden Zetteln, die in den artt. [2.], [3.], [4.] abgedruckt sind, die von \textsc{Gauss} 1850 wiedergefundenen Aufzeichnungen vor uns haben. Was ihre Entstehungszeit anlangt, so können wir das »\(50\pm\)« des Briefes [4.] in Übereinstimmung mit der Angabe des Briefes [3.] genauer zu »\(50-\)« bestimmen, d. h. also die Abfassung \textls[120]{dieser} Aufzeichnungen in die ersten Jahre des XIX. Jahrhunderts setzen. Denn erstens bedient sich \textsc{Gauss} darin stets der Bezeichnung \(i\) für \(\sqrt{-1}\), was er im XVIII. Jahrhundert noch nicht getan hat, zweitens tritt am Schluß des art. [3.] die Darstellung des konstanten Teils von \((1-g\cos M)^{-\frac12}\) durch das arithmetisch-geometrische Mittel auf, und diese Darstellung hat \textsc{Gauss} erst um den 23. Dezember 1799 gefunden (siehe oben S. 183, 185 und die zugehörigen Bemerkungen S. 273—274). In dem Beispiel des \textls[120]{ersten} Zettels, oben S. 421, ist der Wert der Exzentrizität \(\varepsilon=0{,}254236\) den V. Elementen des kleinen Planeten Juno entnommen, die in der Monatlichen Correspondenz \textbf{11}, S. 476, Mai 1805 (Werke VI, S. 264) veröffentlicht sind, und die \textsc{Gauss} gestützt auf seine Beobachtung vom 20. Februar 1805 berechnet hatte. Die VI. Elemente der Juno, die \textsc{Gauss} am 25. August 1806 an die Monatliche Correspondenz gesandt hat (siehe Monatl. Corr. \textbf{14}, S. 378, Werke VI, S. 280, vergl. auch S. 279), geben die Exzentrizität \(0{,}254944\). Der erste Zettel ist also jedenfalls zwischen dem 20. Februar 1805 und dem 25. August 1806 geschrieben. Wahrscheinlich stammt auch der \textls[120]{vierte} Zettel aus dieser Zeit; \textsc{Gauss} würde also den Kunstausdruck »Zug komplexer Werte«, den er im Abschnitt [VI.] art. 2., oben S. 408, erklärt, schon zu Anfang des XIX. Jahrhunderts angewandt haben, was immerhin Rückschlüsse auf seine damalige Bewandertheit in der Analysis der komplexen Veränderlichen gestattet.

\indent Es sind aber noch andere, bis ins XVIII. Jahrhundert zurückreichende Spuren vorhanden, die auf \textsc{Gauss}ens Beschäftigung mit diesem Gegenstande hinweisen und die auch darüber hinaus einen Einblick in den ganzen Gedankenkreis gewähren, der für \textsc{Gauss} in diesem Zusammenhang in Betracht kam.

\indent Den Ausgangspunkt bildete für \textsc{Gauss} die noch in die Göttinger Studentenjahre fallende Beschäftigung mit dem \textsc{Lagrange}schen Lehrsatz, die in der Aufzeichnung Nr. 49 des \textit{Tagebuchs} vom 27. Dezember 1796 angezeigt ist, und für die der Brief [1.] an \textsc{Hindenburg}\textsuperscript{***}), sowie die Werke VIII, S. 76 abgedruckte
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Um den \textsc{Jacobi}schen Ausdruck (siehe \textsc{Jacobis} Werke VII, S. 188 und 237)
\[
\left\{\frac{e i^{\sqrt{1-ee}}}{1+\sqrt{1-ee}}\right\}^{p}
\left(\frac1p+\frac4{3\sqrt{2p^3\pi}}\frac1{\sqrt[4]{(1-ee)^3}}\right)
\]
\noindent mit dem \textsc{Gauss}schen in Übereinstimmung zu bringen, hat man zu setzen \(f=\sin\varphi\) für \(e\), \(e\) für \(i\) und \(n\) für \(p\); dann ergibt sich unmittelbar unsere Formel [28]$'$, oben S. 441.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textsc{Laplace}, \textit{Mécanique céleste}, t. V, 1825, Suppl. \textit{Sur le développement des coord. ellipt.} S. 11.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Die Urschrift dieses Briefes befindet sich im Privatbesitz; dem Abdruck liegt eine im \textsc{Gauss}archiv befindliche, von C. H. \textsc{Müller} angefertigte Abschrift zugrunde.
\par\smallskip\hfill 56\textsuperscript{*}
\clearpage\SourceLeaf{451}\ArithmeticHead{444}{L}{ANALYSIS. NACHLASS.}
\noindent Abhandlung mit der zugehörigen Bemerkung von R. \textsc{Fricke} zu vergleichen ist\textsuperscript{*}). \textsc{Gauss} wird wohl die Abhandlung von \textsc{Lagrange} \textit{Sur le problème de Képler}, die im 25. Bande (1769), 1771, S. 204 der Memoiren der Berliner Akademie\textsuperscript{**}) steht, auch schon um diese Zeit gekannt haben, da er die auf die Umkehrungsformel bezügliche, die im 24. Bande derselben Sammlung steht, in der Abhandlung Werke VIII, S. 76 selbst zitiert\textsuperscript{***}). In jener Abhandlung \textit{Sur le problème de Képler} gewinnt \textsc{Lagrange} die Entwicklungen der drei Größen \(E,r,v\) (in der Bezeichnung von \textsc{Gauss}) nach den Sinus bezw. Kosinus der Vielfachen der mittleren Anomalie \(M\), indem er aus den Gleichungen (I), (II), oben S. 438, und aus der Polargleichung der Ellipse durch Anwendung seiner Umkehrungsformel zuerst nach Potenzen der Größe \(f\sin M\) entwickelt, dann die Potenzen von \(\sin M\) durch die trigonometrischen Funktionen der Vielfachen von \(M\) ausdrückt und nach diesen ordnet; er setzt:
\[
\begin{aligned}
E&=M+\sum A_n\sin nM,\\
r&=1+\frac{f^2}{2}-\sum B_n\cos nM,\\
v&=M+\sum K_n\sin nM
\end{aligned}
\]
\noindent und drückt die \(A_n,B_n\) durch einfache, die \(K_n\) durch kompliziertere Reihen aus, die nach Potenzen der Exzentrizität \(f\) fortschreiten. Die Bestimmung des infinitären Verhaltens der Koeffizienten \(A_n,B_n\) kommt auf die Untersuchung der \textsc{Bessel}schen Funktion \(J_n(nf)\) und ihrer Derivierten für große Werte von \(n\) hinaus. Die oben S. 385 abgedruckte Notiz Nr. 82 des \textit{Tagebuchs} vom 16. Oktober 1797 zeigt, wie wir S. 389 nachgewiesen haben, daß \textsc{Gauss} sich etwa 10 Monate nach den Studien zur \textsc{Lagrange}schen Reihe mit der asymptotischen Darstellung der \textsc{Bessel}schen Funktion \(J_1(x)\) beschäftigt hat.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) An der von \textsc{Fricke} zitierten Stelle: \textsc{Sartorius v. Waltershausen}, \textit{Gauss zum Gedächtniss}, 1856, S. 22, wird gesagt, \textsc{Pfaff} habe damals (also im April 1797) den Aufsatz von \textsc{Gauss} an \textsc{Hindenburg} befördert; wie der Brief [1.] zeigt, war es aber nicht \textsc{Pfaff}, sondern \textsc{Kaestner}. Auch die Angabe \textsc{Sartorius v. Waltershausens}, \textsc{Hindenburg} sei bald nach Empfang des \textsc{Gauss}schen Manuskripts gestorben, trifft nicht zu, denn \textsc{C. Fr. Hindenburg} starb in Leipzig am 17. März 1808.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Oeuvres de \textsc{Lagrange} III, S. 113.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Unter den im Nachlaß befindlichen \textls[120]{Auszügen} aus Zeitschriften u.s.w. (Ca4) sind Bemerkungen zu den in den Bänden 1—25 der Berliner \textls[120]{Mémoires} enthaltenen mathematischen Abhandlungen vorhanden.
\par\endgroup
\ArithmeticHead{444}{L}{ANALYSIS. NACHLASS.}

\par\begingroup\small
\indent Weitere Spuren finden wir in den Tagebuchnotizen Nr. 83 vom April 1798 (eine asymptotische Formel), Nr. 86 vom Mai 1798 (die \textsc{Lagrange}sche Reihe), Nr. 87 vom Juni 1798 (die allgemeinen trigonometrischen Reihen), Nr. 88 vom 17. Juni 1798 (Beschäftigung mit \textsc{Laplace}), Nr. 104 vom 27. April 1800 (einen Satz über die Konvergenz trigonometrischer Reihen), Nr. 113 vom 25. Oktober 1800 (Hinweis auf \textls[120]{frühere} Beschäftigung mit einer asymptotischen Formel, vergl. eine Aufzeichnung in dem als Scheda A b bezeichneten Hefte des Nachlasses, die vom 5. Februar 1799 datiert ist, und den Brief an \textsc{Laplace} vom 30. Januar 1812, oben S. 371); zu allen diesen Notizen vergleiche man die Bemerkungen in dem unten folgenden Abdruck des \textit{Tagebuchs}. Endlich ist hier noch die briefliche Mitteilung zu erwähnen, die \textsc{Gauss} im Frühjahr 1799 an \textsc{v. Zach} in bezug auf die Zeitgleichungstafel von \textsc{Ulugh-Beigh}\textsuperscript{†}) hat gelangen lassen und die \textsc{Gauss} in seinen Briefen an \textsc{Olbers} vom 27. Januar 1812, Werke VIII, S. 140, und an \textsc{Schumacher} vom 3. Dezember 1831, ebenda, S. 138 erwähnt. Eine Aufzeichnung mit der Überschrift
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{†}) Ein Auszug aus dieser Tafel war in den Allgemeinen Geographischen Ephemeriden \textbf{3}, 1799, 2. Stück, Februar S. 182, 183 in einem Berichte von \textsc{Burckhardt} über die Tafeln des \textsc{Ulugh-Beigh} erschienen; S. 181 a. a. O. heißt es: »Die 8. Tafel enthält die Mittelpunkts Gleichung; sie ist für jede 6 Minuten der Anomalie bis auf Tertien berechnet«.
\clearpage\SourceLeaf{452}\ArithmeticHead{445}{R}{BEMERKUNGEN ZUR REIHENLEHRE. BRIEFWECHSEL.}
\noindent »\textls[120]{Mittelpunktsgleichung nach \textsc{Ulugh Bey} in Zeittertien}«, in der \textsc{Gauss} die erwähnte Zeitgleichungstafel benutzt, findet sich im Nachlaß (Astr. d. 7, Kapsel 90)\textsuperscript{*}).

\indent \textsc{Jacobi} sagt (a. a. O., \textsc{Jacobis} Werke VII, S. 175), es hätte vor \textsc{Carlini} (1817) kein anderer Mathematiker oder Astronom die Aufgabe behandelt, den Koeffizienten des Sinus eines sehr großen Vielfachen der mittleren Anomalie in der Entwicklung der Mittelpunktsgleichung annähernd zu bestimmen, eine Aufgabe, die zu den schwierigsten ihrer Art gehöre. Natürlich konnte \textsc{Jacobi} nicht wissen, daß \textsc{Gauss} schon lange vor \textsc{Carlini} diese Aufgabe \textls[120]{richtig} gelöst hatte (während ja \textsc{Carlinis} Lösung fehlerhaft war) und so zu einem Ergebnis gelangt war, das mit dem übereinstimmt, das \textsc{Jacobi} selbst etwa 50 Jahre später auf dem von \textsc{Carlini} vorgezeichneten Wege von neuem abgeleitet hat. —

\par\medskip\indent In der Briefstelle [4.] spricht \textsc{Gauss} von seiner Geneigtheit, seine Methode in einer ihm »selbst genügenden Gestalt auszuführen«, und bemerkt, daß die Arbeit »einen größeren Umfang erhalten« würde; auch \textsc{Sartorius v. Waltershausen} berichtet\textsuperscript{**}), daß \textsc{Gauss} nach seinem Doktorjubiläum (16. Juli 1849) »mit der Theorie der Konvergenz der Reihen« beschäftigt gewesen sei. Wir werden also die Entwürfe [V.] und [VI.] als Vorarbeiten zu der Abhandlung anzusehen haben, deren Plan \textsc{Gauss} in der Briefstelle [4.] erwähnt. Diese Entwürfe sind also nach dem 5. Februar 1850 entstanden\textsuperscript{***}), und wir können nunmehr über das, was jene geplante Abhandlung enthalten sollte, die folgenden zusammenfassenden Angaben machen. Auf eine Theorie der komplexen Größen sollte die Entwicklung der Lehre von dem Zusammenhang der Flächen (Analysis situs) folgen, die bestimmt war, der Lehre von der Integration im komplexen Gebiete als Grundlage zu dienen. Wahrscheinlich würde sich \textsc{Gauss} aber auch hier — ähnlich wie in dem Briefe an \textsc{Bessel} vom 18. Dezember 1811 (siehe oben S. 365, besonders S. 367 Fußnote) — auf die Integrale \textls[120]{einförmiger} Funktionen beschränkt haben, wenngleich die von \textsc{Dedekind} berichtete Äußerung (oben S. 438, Fußnote) auch der gegenteiligen Möglichkeit Raum gibt. Eine Erörterung der Eigenschaften allgemeiner (auch komplexer) Zahlenfolgen würde zu dem eigentlichen Gegenstande der Abhandlung übergeleitet haben, zur Bestimmung des infinitären Verhaltens der Koeffizienten einer allgemeinen trigonometrischen Reihe und der Untersuchung ihrer Konvergenz. Die Anwendung auf die Entwicklung der Mittelpunktsgleichung hätte den Abschluß gebildet\textsuperscript{†}).

\indent Wie \textsc{Gauss} die \textls[120]{allgemeinen} trigonometrischen Reihen zu behandeln gedachte, dafür gibt der Nachlaß kaum einen Fingerzeig; daß bei der Mittelpunktsgleichung die imaginäre Substitution (siehe oben die Gleichungen (\(\ast\)) auf S. 439)
\begin{equation}
E=i\log\operatorname{cotang}\frac\varphi2+\varepsilon\tag*{(**)}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) In dem erwähnten Briefe an \textsc{Olbers} vom 27. Januar 1812, Werke VIII, S. 140, schreibt \textsc{Gauss}, daß die Papiere, worin er 1799 die Methode der kleinsten Quadrate auf \textsc{Ulugh-Beighs} Zeitgleichungstafel angewandt hatte, verloren gegangen seien; allem Anschein nach hat \textsc{Gauss} sie 1850, zugleich mit den auf die Mittelpunktsgleichung bezüglichen Aufzeichnungen, wiedergefunden.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textit{Gauss zum Gedächtniss}, 1856, S. 69.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Im art. 2. des Abschnitts [VI.], oben S. 408, wird auf die \textit{Jubiläumsschrift} von 1849 Bezug genommen.
\par\noindent\hspace*{\parindent}\textsuperscript{†}) Nach den Akten der Philosophischen Fakultät zu Göttingen (vol. 117, S. 84) hat \textsc{Gauss} im Jahre 1833 drei Preisaufgaben vorgeschlagen, von denen die eine den Wortlaut hatte: »Enarrentur variae methodi problema \textsc{Kepleri} solvendi, imprimis per series infinitas revoceturque gradus convergentiae, quam hae offerunt, ad mensuram accuratam«. Die Fakultät hat aber eine andere der vorgeschlagenen Aufgaben (nämlich, die Trägheitsmomente der regelmäßigen Körper zu bestimmen) gewählt und gestellt.
\clearpage\SourceLeaf{453}\ArithmeticHead{446}{L}{ANALYSIS. NACHLASS.}
\noindent sofort auf Integrale im komplexen Gebiet führt, wenn man die Koeffizienten der Entwicklung in Integralform darstellt, ist einleuchtend. Die Bedeutung dieser Substitution erläutert J. \textsc{Horn} in einer brieflichen Mitteilung wie folgt:

\indent »Für die Entwicklung (III), oben S. 439, ist
\[
C_n=\frac1\pi\int_{-\pi}^{+\pi}\frac{dv}{dM}e^{inM}\,dM
=\frac{\cos\varphi}\pi\int_{-\pi}^{+\pi}e^{inM}\frac{dE}{1-f\cos E},
\]
\noindent oder, indem man\textsuperscript{*}) \(z=e^{iE}\) einführt,
\[
C_n=-\frac{i\cos\varphi}\pi\int F(z)(\Phi(z))^n\,dz,
\]
\noindent wobei
\[
F(z)=\frac1{z-\frac f2(z^2+1)},\quad
\Phi(z)=ze^{-\frac f2\left(z-\frac1z\right)}
\]
\noindent gesetzt ist und über den Kreis \(|z|=1\) integriert wird. Die Funktion \(F(z)\) hat die reellen singulären Stellen
\[
\begin{aligned}
z_0&=\frac{1-\sqrt{1-f^2}}f=\operatorname{tang}\frac\varphi2=e^{i\mathfrak E}<1,\\[4pt]
z_1&=\frac{1+\sqrt{1-f^2}}f=\operatorname{cotang}\frac\varphi2=e^{-i\mathfrak E}>1,
\end{aligned}
\]
\noindent die zugleich Nullstellen von \(\Phi'(z)\) sind. Der Integrationsweg \(|z|=1\) kann durch den Integrationsweg \(|z|=z_0\) ersetzt werden, der nur der singulären Stelle \(z_0\) ausweichen muß. Demgemäß hat man zu setzen
\[
z=z_0e^{i\varepsilon}
\]
\noindent oder, was dasselbe ist,
\[
E=\mathfrak E+\varepsilon=i\log\operatorname{cotg}\frac\varphi2+\varepsilon,
\]
\noindent und dies ist eben die von \textsc{Gauss} angewandte Substitution. Nimmt man als Integrationsweg den Kreis \(|z|=z_1\) mit Umgehung der singulären Stelle \(z_1\), so hat man
\[
z=z_1e^{\vartheta i}\ \text{oder}\ E=\vartheta-i\log\operatorname{cotg}\frac\varphi2,
\]
\noindent eine Substitution, die in einer Abhandlung von W. \textsc{Scheibner}\textsuperscript{**}) benutzt wird.«

\indent Soweit die Mitteilung von \textsc{Horn}\textsuperscript{***}).
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Vergl. für das folgende H. \textsc{Burkhardt}, \textit{Über Funktionen grosser Zahlen, insbesondere über die näherungsweise Bestimmung entfernter Glieder in den Reihenentwicklungen der Theorie der Keplerschen Bewegung}, Sitzungsberichte der Kgl. Bayerischen Akademie der Wissensch. 1914, S. 1.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) W. \textsc{Scheibner}, \textit{Über die asymptotischen Werthe der Coefficienten in den nach der mittleren Anomalie vorgenommenen Entwicklungen}, zuerst erschienen in den Berichten der Kgl. Sächsischen Gesellsch. der Wissensch. zu Leipzig, Mathem.-phys. Classe \textbf{8}, 1856, S. 40, dann gekürzt in den Mathematischen Annalen \textbf{17}, 1880, S. 545, siehe hier S. 551.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Man vergl. auch die in der erwähnten Abhandlung von \textsc{Burkhardt} angeführte Literatur, der noch hinzuzufügen wäre A. L. \textsc{Cauchy}, \textit{Mémoire sur divers points d'Analyse}, Mémoires de l'Académie des Sciences \textbf{8}, Paris 1829, S. 101, Oeuvres 1. série, II, S. 33.
\clearpage\SourceLeaf{454}\ArithmeticHead{447}{R}{BEMERKUNGEN ZUR REIHENLEHRE. BRIEFWECHSEL.}
\indent In dem auf S. 382 beginnenden Hauptstück haben wir das im Nachlaß befindliche Material gesammelt, das mit dieser unvollendet gebliebenen Abhandlung von \textsc{Gauss} im Zusammenhang steht. Der Brief [5.] gehört hierher, weil \textsc{Gauss} sich darin über seine Auffassung der Reihenkonvergenz ausspricht, der Brief [6.], weil darin von der »Metaphysik der komplexen Größen« gehandelt wird\textsuperscript{*}). Der Vollständigkeit wegen wäre noch eine Stelle in dem Briefe von \textsc{Gauss} an \textsc{Wolfgang Bolyai} vom 20. April 1848\textsuperscript{**}) zu nennen, wo von einem allgemeinen Kriterium für die Konvergenz der Reihensummen die Rede ist.
\par\hfill\textsc{Schlesinger}.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Die Urschrift des an \textsc{Grassmann} gerichteten Briefes befindet sich im Besitz der Familie \textsc{Grassmanns}; der Brief ist bereits abgedruckt bei V. \textsc{Schlegel}, \textit{H. Grassmann, sein Leben und seine Werke}, Leipzig 1878, S. 22—23 und in H. \textsc{Grassmanns} Gesammelten Werken I, 2, Leipzig 1896, S. 397. Der oben stehende Abdruck ist mit der Urschrift verglichen worden.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textit{Briefwechsel zwischen C. Fr. Gauss und W. Bolyai}, herausg. von F. \textsc{Schmidt} und P. \textsc{Stäckel}, Leipzig 1899, S. 133, 5); vergl. \textsc{Bolyais} Bemerkung, ebenda, S. 139 und die zu S. 133—134 gehörige Anmerkung \textsc{Stäckels}, ebenda, S. 195, 196.
\par\bigskip\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\endgroup
\ArithmeticHead{447}{R}{BEMERKUNGEN ZUR REIHENLEHRE. BRIEFWECHSEL.}

\clearpage\SourceLeaf{455}\SourceLeaf{456}\NoSourceHead
\pdfbookmark[0]{Geometrie}{orig-geometrie}\hypertarget{orig-geometrie}{}\zlabel{orig-geometrie}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries GEOMETRIE.\end{center}
\bigskip
\begin{center}\large NACHTRÄGE ZU DEN BÄNDEN IV UND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 57
\clearpage
\SourceLeaf{457}

\SourceLeaf{458}\NoSourceHead
\pdfbookmark[1]{Ansätze zur transzendenten Trigonometrie}{orig-transzendente-trigonometrie}
\HistoricTitle{NACHLASS.}
\bigskip
\HistoricTitle{[ANSÄTZE ZUR TRANSZENDENTEN TRIGONOMETRIE.]}
\HistoricCitation{[Aus Scheda Af, Mémoires de Mathématique, Bronsuic 1801.]}
\SourceGroup{I}
\noindent [S. 68]\par\smallskip
\noindent\begin{minipage}[c]{.68\linewidth}
\[
\begin{aligned}
\omega\partial\psi\Delta&=2i\psi(\omega\varphi\Delta)\\
\partial\Delta&=i\varphi(\omega\varphi\Delta)\\
\varphi(\omega\varphi\Delta)\omega\partial\psi\Delta&=2\partial\Delta\mathbin{.}\psi(\omega\varphi\Delta)\\
\psi'\Delta&=\frac{2\psi(\omega\varphi\Delta)}{\omega\varphi(\omega\varphi\Delta)}\\
\chi'\Delta&=\varphi\Delta\\
\psi'\Delta&=\frac{2\psi\{\omega\chi'\Delta\}}{\omega\chi'\{\omega\chi'\Delta\}}\\
\psi'\Delta\mathbin{.}\alpha\omega\omega\chi'\Delta&=2\beta\omega\omega\chi'\Delta^2\\
\alpha\psi'\Delta&=2[\beta]\chi'\Delta.
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[c]{.30\linewidth}\centering
\begin{tikzpicture}[x=.009cm,y=-.009cm,line width=.45pt]
\draw (33,383)--(100,148)--(270,326)--cycle;
\draw (83,206)--(210,341);
\draw (65,265)--(150,354);
\draw (48,324)--(92,368);
\draw (143,191)--(92,368);
\draw (185,234)--(150,354);
\draw (227,278)--(210,341);
\draw (339,50)--(322,466)--(373,466)--cycle;
\draw (324,423)--(370,423);
\draw (324,423)--(373,466);
\node[above,inner sep=2pt] at (339,50) {$\omega$};
\node[right,inner sep=2pt] at (380,255) {$\Delta$};
\node[left,inner sep=2pt] at (316,423) {$i$};
\end{tikzpicture}
\end{minipage}
\SourceGroup{II}
\begin{center}
\begin{tikzpicture}[x=.015cm,y=-.015cm,line width=.45pt]
\draw (0,99)--(238,12)--(241,88)--cycle;
\draw (204,25)--(207,90);
\node[left,inner sep=4pt] at (0,99) {$\omega$};
\node[below,inner sep=3pt] at (128,94) {$\Delta$};
\node[right,inner sep=3pt] at (241,51) {$\varphi(\omega,\Delta)$};
\node[above,inner sep=4pt] at (252,12) {$90^{0}-\psi(\omega,\Delta)$};
\end{tikzpicture}
\end{center}
\[
\frac{\partial\varphi(\omega,\Delta)}{\partial\Delta}=\psi(\omega,\Delta).
\]
\par\medskip\noindent\hfill 57\textsuperscript{*}
\clearpage\SourceLeaf{459}\ArithmeticHead{452}{L}{GEOMETRIE. NACHLASS.}
\noindent [S. 69]
\SourceGroup{III}
\begin{center}
\begin{tikzpicture}[x=.015cm,y=-.015cm,line width=.45pt]
\draw (0,99)--(281,19)--(277,108)--cycle;
\draw (254,28)--(256,34);
\draw (258,41)--(260,46);
\draw (261,53)--(263,58);
\draw (264,65)--(266,70);
\draw (267,77)--(269,82);
\draw (270,90)--(272,95);
\draw (274,102)--(276,107);
\node[below,inner sep=3pt] at (140,104) {$\chi$};
\end{tikzpicture}
\end{center}
\[
\begin{gathered}
\varphi(\omega,\Delta)\\
\psi\{\omega,\chi(\omega,\Delta)\}
\end{gathered}
\]
\[
\begin{aligned}
\Delta&=\chi\{\omega,\chi(\omega,\Delta)\}+\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\psi(\omega,\Delta)&=\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\varphi\{\omega,\chi(\omega,\Delta)\}&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\varphi(\omega,\Delta)&=\omega f\Delta+\omega\omega f'\Delta\\
\chi(\omega,\Delta)&=\Delta+\omega g\Delta+\omega\omega g'\Delta\\
\psi(\omega,\Delta)&=\omega+\omega\omega h'\Delta.
\end{aligned}
\]
\clearpage
\noindent [S. 70]
\SourceGroup{IV}
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (67,8)--(63,327);
\draw (67,8)--(20,120)--(63,327);
\draw (67,8)..controls (48,40) and (27,86)..(20,120)..controls (4,185) and (21,266)..(63,327);
\draw (20,120)--(66,121);
\draw (43,67)--(302,171)--(41,223);
\end{tikzpicture}
\end{center}
\[
\begin{aligned}
&\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\\
&\quad=\varphi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b)\}
\end{aligned}
\]
\[
\begin{aligned}
&\psi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\\
&\quad+\psi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b)\}\\
&\qquad=\psi(\Delta,\tfrac12 a)+\psi(\Delta,\tfrac12 b)
\end{aligned}
\]
\[
\begin{aligned}
&\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi^{0,1}(\Delta,\tfrac12 a)\partial\tfrac12 a\}\\
&\quad=\varphi\{2\varphi(\Delta,\tfrac12\partial a),\ \psi(\Delta,\tfrac12 a)\}
\end{aligned}
\]
\[
\begin{aligned}
\varphi(\Delta,a)&=\Delta f a+\Delta^3 f'a\\
\psi(\Delta,a)&=a+\Delta\Delta g a.
\end{aligned}
\]

\clearpage\SourceLeaf{460}\ArithmeticHead{453}{R}{BEMERKUNGEN ZUR TRANSZENDENTEN TRIGONOMETRIE.}
\begingroup\small
\GaussNewcommand{\GeomAngle}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=.75em,y=.75em,line width=.35pt]\draw (0,.35)--(.9,.65);\draw (0,.35)--(.9,.05);\draw (.15,.8)..controls (.6,.65) and (.6,.05)..(.15,-.1);\end{tikzpicture}}}}}
\HistoricTitle{BEMERKUNGEN.}
\indent Das als Scheda Af bezeichnete Heft enthält Aufzeichnungen der verschiedensten Art, die, wie wiederholte Datierungen zeigen, aus den Jahren 1801 bis 1803 stammen. Da die hier abgedruckten Notizen fast am Ende des Heftes stehen, ist anzunehmen, daß ihre Abfassung in das Jahr 1803 fällt. Neben der Aufzeichnung Nr. 99 des \textit{Tagebuchs}: \textls[120]{In principiis geometriae egregios progressus fecimus}, Br[unovici 1799] Sept., und den Äußerungen in dem Briefe an \textsc{Wolfgang Bolyai} vom 16. Dez. 1799, (Werke VIII, S. 159) bilden die vorstehenden Notizen das älteste Zeugnis für \textsc{Gauss}ens Beschäftigung mit den Grundlagen der Geometrie; sie sind um so wertvoller, als es sich in ihnen um Versuche handelt, einen Zugang zu der \textls[120]{transzendenten Trigonometrie} zu gewinnen, von der \textsc{Gauss} seinem Schüler \textsc{Wachter} bei dessen Besuch im April 1816 erzählt hat (Werke VIII, S. 176).

\indent Die Notiz [I.] enthält einen Ansatz, um für ein rechtwinkliges Dreieck, bei dem der eine spitze Winkel \(\omega\) so klein ist, daß man in den Reihenentwicklungen nach Potenzen von \(\omega\) von den Gliedern dritter und höherer Ordnung absehen darf, Beziehungen zwischen den Seiten und Winkeln zu finden. Es sei also im Dreieck \(ABC\) der Winkel bei \(C\) ein Rechter und der Winkel \(\omega\) bei \(A\) sehr klein: die Kathete \(AC\) werde mit \(\Delta\) bezeichnet. Dann ist in erster Näherung:
\begin{center}
\begin{tikzpicture}[x=.011cm,y=-.011cm,line width=.45pt]
\draw (278,0)--(65,292)--(0,385)--(278,385)--cycle;
\draw (65,292)--(278,292);
\draw (65,292)--(278,385);
\node[above] at (278,0) {$A$};
\node[left] at (65,292) {$B$};
\node[right] at (278,292) {$C$};
\node[left] at (0,385) {$B'$};
\node[right] at (278,385) {$C'$};
\node at (259,55) {$\omega$};
\node[right] at (283,150) {$\Delta$};
\node at (132,309) {$i$};
\node[right] at (283,338) {$\partial\Delta$};
\end{tikzpicture}
\end{center}
\begin{equation}BC=\omega\varphi(\Delta),\tag{1}\end{equation}
\begin{equation}\GeomAngle ABC=90^{0}-\omega-\omega\psi(\Delta),\tag{2}\end{equation}
\noindent wo \(\varphi(\Delta),\ \psi(\Delta)\) noch zu bestimmende Funktionen bedeuten. Die Winkelsumme im Dreieck \(ABC\) ist \(180^{0}-\omega\psi(\Delta)\), also, wenn die Funktion \(\psi(\Delta)\) positiv ist, kleiner als \(180^{0}\). Um die unbekannten Funktionen \(\varphi(\Delta)\) und \(\psi(\Delta)\) zu bestimmen, verlängere man \(AC\) um \(CC'=\partial\Delta\), errichte in \(C'\) auf \(AC'\) das Lot \(C'B'\), das die Verlängerung von \(AB\) in \(B'\) treffe, und ziehe \(BC'\); der Winkel \(CBC'\) werde mit \(i\) bezeichnet. Dann ergibt die Anwendung der Formel (1) auf das Dreieck \(BCC'\):
\begin{equation}\partial\Delta=i\varphi(\omega\varphi(\Delta)).\tag{3}\end{equation}
\noindent Das quergestreifte Dreieck in der Notiz [I.], S. 451 soll auf den \textls[120]{Inhalt} des Dreiecks hinweisen. Dieser ist in der antieuklidischen Geometrie der Abweichung der Winkelsumme von \(180^{0}\) proportional. Mithin wird der Inhalt des Dreiecks \(ABC\) proportional \(\omega\psi(\Delta)\) und daher ist der Inhalt des Vierecks \(BCC'B'\) proportional \(\omega\partial\psi(\Delta)\). Nun ist das Viereck \(BCC'B'\), bis auf Größen höherer Ordnung, doppelt so groß wie das Dreieck \(BCC'\), dessen Inhalt proportional \(i\psi(\omega\varphi(\Delta))\) ist, folglich gilt die Gleichung
\begin{equation}\omega\partial\psi(\Delta)=2i\psi(\omega\varphi(\Delta)).\tag{4}\end{equation}
\noindent Durch Verbindung von (3) und (4) gelangt man zu der Funktionalgleichung
\begin{equation}\psi'(\Delta)=\frac{2\psi(\omega\varphi(\Delta))}{\omega\varphi(\omega\varphi(\Delta))}\mathpunct{\raisebox{.45ex}{.}}\tag{5}\end{equation}
\noindent Um sie zu lösen, setzt \textsc{Gauss}
\begin{equation}\varphi(\Delta)=\chi'(\Delta)\tag{6}\end{equation}
\noindent und denkt sich \(\chi'(\Delta)\) nach Potenzen von \(\Delta\) entwickelt:
\begin{equation}\chi'(\Delta)=\alpha\Delta+\mathinner{\cdotp\cdotp\cdotp},\tag{7}\end{equation}
\clearpage\SourceLeaf{461}\ArithmeticHead{454}{L}{GEOMETRIE. NACHLASS.}
\noindent das konstante Glied fehlt, weil \(\varphi(0)=0\) ist. Jetzt wird nach (5):
\begin{equation}\psi'(\Delta)\{\alpha\omega^2\chi'(\Delta)+\mathinner{\cdotp\cdotp\cdotp}\}=2\psi(\omega\chi'(\Delta)),\tag{8}\end{equation}
\noindent mithin muß die Entwicklung von \(\psi(\Delta)\) nach Potenzen von \(\Delta\) mit einem Gliede \(\beta\Delta^2\) anfangen, und man hat, nach Potenzen von \(\omega\) entwickelnd:
\begin{equation}\psi'(\Delta)\mathbin{.}\alpha\omega^2\chi'(\Delta)+\mathinner{\cdotp\cdotp\cdotp}=2\beta\omega^2(\chi'(\Delta))^2+\mathinner{\cdotp\cdotp\cdotp},\tag{9}\end{equation}
\noindent woraus durch Vergleichung der Koeffizienten von \(\omega^2\) die Schlußformel von \textsc{Gauss} hervorgeht:
\begin{equation}\alpha\psi'(\Delta)=2\beta\chi'(\Delta).\tag{10}\end{equation}

\indent Um die Rechnung zu Ende zu führen, integriere man die Gleichung (10) und substituiere
\begin{equation}\psi(\Delta)=\frac{2\beta}{\alpha}\chi(\Delta)\tag{11}\end{equation}
\noindent in der Funktionalgleichung (5). Indem noch \(\omega\chi'(\Delta)=\xi\) gesetzt wird, geht diese über in die Differentialgleichung
\begin{equation}\xi\chi'(\xi)=2\chi(\xi),\tag{12}\end{equation}
\noindent mithin ist \(\chi(\xi)=\tfrac12\alpha\xi^2\) und
\begin{equation}\varphi(\xi)=\alpha\xi,\quad\psi(\xi)=\beta\xi^2.\tag{13}\end{equation}
\noindent Dabei ist \(\xi=\omega\chi'(\Delta)\). Indem man beachtet, daß von vornherein bei den Entwicklungen nach Potenzen von \(\omega\) von den Gliedern dritter und höherer Ordnung abgesehen wurde, ergibt sich schließlich, daß der Ansatz unter den gemachten Voraussetzungen zu den Gleichungen führt:
\begin{equation}
\left\{\begin{aligned}
\varphi(\Delta)&=\alpha\Delta+\ast+\alpha_3\Delta^3+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\Delta)&=\ast+\beta\Delta^2+\beta_3\Delta^3+\mathinner{\cdotp\cdotp\cdotp},
\end{aligned}\right.\tag{14}
\end{equation}
\noindent wobei die Koeffizienten \(\alpha,\ \alpha_3,\mathinner{\ldotp\ldotp\ldotp};\ \beta,\ \beta_3,\mathinner{\ldotp\ldotp\ldotp}\) \textls[120]{unbestimmt} bleiben.

\indent \textsc{Gauss} hat neben die letzten Formeln der Notiz [I.] geschrieben:
\[\varphi(\Delta)=\sin\Delta.\]
\noindent In der Tat wird die Funktionalgleichung (5) durch diese Annahme für \(\varphi(\Delta)\) in Verbindung mit
\[\psi(\Delta)=-(1-\cos\Delta)\]
\noindent erfüllt, wenn, den Voraussetzungen entsprechend, \(\sin(\omega\sin\Delta)\) durch \(\omega\sin\Delta\) und \(\cos(\omega\sin\Delta)\) durch \(1-\tfrac12\omega^2\sin^2\Delta\) ersetzt werden darf, und man wird so auf die in der \textls[120]{sphärischen Trigonometrie} geltenden Gleichungen geführt.

\indent Im Unterschied gegen die Notiz [I.] wird in der Notiz [III.] ein Ansatz versucht, bei dem \(\omega\) einen beliebigen spitzen Winkel bezeichnet. Einen Übergang hierzu bildet die kurze Notiz [II.], in der bereits \(\omega\varphi(\Delta)\) und \(\omega\psi(\Delta)\) durch \(\varphi(\omega,\Delta)\) und \(\psi(\omega,\Delta)\) ersetzt werden. Jedoch gilt die Gleichung
\[\frac{\partial\varphi(\omega,\Delta)}{\partial\Delta}=\psi(\omega,\Delta),\]
\noindent wie man sich leicht überzeugt, nur für kleine Winkel \(\omega\) im Sinne der Notiz [I.].

\indent In der Aufzeichnung [III.] handelt es sich um ein rechtwinkliges Dreieck mit dem spitzen Winkel \(\omega\), bei dem die Hypotenuse mit \(\Delta\) bezeichnet wird; die Katheten heißen \(\varphi(\omega,\Delta)\) und \(\chi(\omega,\Delta)\), der andere spitze
\clearpage\SourceLeaf{462}\ArithmeticHead{455}{R}{BEMERKUNGEN ZUR TRANSZENDENTEN TRIGONOMETRIE.}
\noindent Winkel wird gleich \(90^{0}-\psi(\omega,\Delta)\) gesetzt. Es ist also in der Figur:
\begin{center}
\begin{tikzpicture}[x=.013cm,y=-.013cm,line width=.45pt]
\draw (0,217)--(280,54)--(377,0)--(375,221)--cycle;
\draw (280,54)--(375,221);
\draw (225,41)--(250,26)..controls (254,29) and (259,27)..(258,22)--(287,5);
\node[left] at (0,217) {$A$};
\node[above] at (377,0) {$B$};
\node[right] at (375,221) {$C$};
\node[above left] at (280,54) {$D$};
\node[above] at (239,10) {$\Delta$};
\node[right] at (377,108) {$\varphi(\omega,\Delta)$};
\node[below] at (190,219) {$\chi(\omega,\Delta)$};
\end{tikzpicture}
\end{center}
\begin{equation}
\left\{\begin{aligned}BC&=\varphi(\omega,\Delta),\\AC&=\chi(\omega,\Delta),\\\GeomAngle ABC&=90^{0}-\psi(\omega,\Delta).\end{aligned}\right.\tag{I}
\end{equation}

\indent Um Beziehungen zwischen den Funktionen \(\varphi(\omega,\Delta),\ \chi(\omega,\Delta)\) und \(\psi(\omega,\Delta)\) zu gewinnen, fälle man von \(C\) das Lot \(CD\) auf die Hypotenuse \(AB\) und betrachte die rechtwinkligen Teildreiecke \(ACD\) und \(BCD\). Zunächst wird im Dreieck \(ACD\):
\begin{equation}
\left\{\begin{aligned}CD&=\varphi(\omega,\chi(\omega,\Delta)),\\AD&=\chi(\omega,\chi(\omega,\Delta)),\\\GeomAngle ACD&=90^{0}-\psi(\omega,\chi(\omega,\Delta)).\end{aligned}\right.\tag{II}
\end{equation}
\noindent Mithin ist im Dreieck \(BCD\) der Winkel \(BCD\) gleich \(\psi(\omega,\chi(\omega,\Delta))\) und daher:
\begin{equation}
\left\{\begin{aligned}
DB&=\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
CD&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\GeomAngle CBD&=90^{0}-\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}.
\end{aligned}\right.\tag{III}
\end{equation}
\noindent Nun ist \(AD+DB=AB,\ \GeomAngle CBD=\GeomAngle ABC\) und es müssen die beiden für \(CD\) gefundenen Werte übereinstimmen. Hieraus folgen die Funktionalgleichungen:
\begin{equation}
\left\{\begin{aligned}
\Delta&=\chi(\omega,\chi(\omega,\Delta))+\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\psi(\omega,\Delta)&=\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\varphi(\omega,\chi(\omega,\Delta))&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}.
\end{aligned}\right.\tag{IV}
\end{equation}

\indent Um aus ihnen die Funktionen \(\varphi,\chi,\psi\) zu bestimmen, entwickelt \textsc{Gauss} nach Potenzen von \(\omega\) und setzt:
\begin{equation}
\left\{\begin{aligned}
\varphi(\omega,\Delta)&=\omega f(\Delta)+\omega^2 f'(\Delta)+\omega^3 f''(\Delta)+\mathinner{\cdotp\cdotp\cdotp},\\
\chi(\omega,\Delta)&=\Delta+\omega g(\Delta)+\omega^2 g'(\Delta)+\omega^3 g''(\Delta)+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\omega,\Delta)&=\omega+\omega^2 h'(\Delta)+\omega^3 h''(\Delta)+\mathinner{\cdotp\cdotp\cdotp};
\end{aligned}\right.\tag{V}
\end{equation}
\noindent die Striche bedeuten hier nicht wie in der Notiz [I.] Ableitungen nach \(\Delta\), sondern sind als Indizes aufzufassen. Warum als Anfangsglieder der Entwicklungen \(\omega f(\Delta),\ \Delta\) und \(\omega\) angenommen sind, ergibt die Figur, indem man zur Grenze für \(\omega=0\) übergeht; vergl. auch die Gleichung (2) zur Notiz [I.].

\indent In der Scheda Af folgen noch einige flüchtig hingeworfene Zeilen, die zeigen, daß \textsc{Gauss} die Entwicklungen (V) in die Gleichungen (IV) eingesetzt hat, aber nicht zur Bestimmung der Koeffizienten vorgedrungen ist; ihr Abdruck erschien nicht erforderlich. Dagegen verdient erwähnt zu werden, daß \textsc{Gauss} dazwischen die Formel
\[
\operatorname{Arctang}(\cos\omega\mathbin{.}\operatorname{tang}\Delta)=\cos\omega\mathbin{.}\operatorname{t}[\operatorname{ang}\Delta]-\tfrac13\cos\omega^3\mathbin{.}\operatorname{t}[\operatorname{ang}\Delta^3+\mathinner{\cdotp\cdotp\cdotp}]
\]
\noindent vermerkt hat, deren linke Seite in der sphärischen Trigonometrie der Ausdruck für die Funktion \(\chi(\omega,\Delta)\) ist.

\indent Die Notiz [IV.] enthält einen anderen Ansatz, bei dem nur zwei zu bestimmende Funktionen auftreten. Um den Punkt \(O\) werde der Kreis mit dem Halbmesser \(\Delta\) beschrieben. Es seien \(AB\) und \(BC\)
\clearpage\SourceLeaf{463}\ArithmeticHead{456}{L}{GEOMETRIE. NACHLASS.}
\noindent zwei Sehnen mit den Zentriwinkeln \(a\) und \(b\). Von \(O\) fälle man auf \(AB\) das Lot \(OD\), auf \(AC\) das Lot \(BF\). Wenn dann die Funktionen \(\varphi(\omega,\Delta)\) und \(\psi(\omega,\Delta)\) dieselbe Bedeutung haben, wie in der Notiz [III.], so ist
\begin{center}
\begin{tikzpicture}[x=.013cm,y=-.013cm,line width=.45pt]
\draw (0,0)--(0,464)--(467,464);
\draw (0,0)--(209,133)--(422,268)--(445,366)--(467,464);
\draw (0,0)..controls (190,0) and (342,95)..(422,268)..controls (455,342) and (467,418)..(467,464);
\draw (0,0)--(346,345)--(467,464);
\draw (0,464)--(209,133);
\draw (0,464)--(422,268);
\draw (0,464)--(445,366);
\draw (422,268)--(346,345);
\node[above] at (0,0) {$A$};
\node[above right] at (422,268) {$B$};
\node[below] at (467,464) {$C$};
\node[above right] at (209,133) {$D$};
\node[right] at (460,366) {$E$};
\node[below left] at (346,345) {$F$};
\node[below] at (0,464) {$O$};
\node[below] at (210,467) {$\Delta$};
\node[inner sep=0pt] at (25,397) {$\tfrac12 a$};
\node[inner sep=0pt] at (58,418) {$\tfrac12 a$};
\node[inner sep=0pt] at (117,434) {$\tfrac12 b$};
\node[inner sep=0pt] at (125,453) {$\tfrac12 b$};
\end{tikzpicture}
\end{center}
\[
\begin{gathered}
AB=2\varphi(\Delta,\tfrac12 a),\quad BC=2\varphi(\Delta,\tfrac12 b),\\
\GeomAngle OAD=\GeomAngle OBD=90^{0}-\psi(\Delta,\tfrac12 a),\\
\GeomAngle OBE=\GeomAngle OCE=90^{0}-\psi(\Delta,\tfrac12 b),\\
\GeomAngle OAF=\GeomAngle OCF=90^{0}-\psi(\Delta,\tfrac12(a+b))
\end{gathered}
\]
\noindent und daher
\[
\begin{aligned}
\GeomAngle BAF&=\psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a),\\
\GeomAngle BCF&=\psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b).
\end{aligned}
\]
\noindent Mithin wird im Dreieck \(BAF\):
\[BF=\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\]
\noindent und im Dreieck \(BCF\):
\[BF=\varphi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12))-\psi(\Delta,\tfrac12 b)\}.\]
\noindent Dies ist die erste Funktionalgleichung des Textes. Die zweite erhält man aus der doppelten Zerlegung des Winkels \(ABC\):
\[\GeomAngle ABC=\GeomAngle ABF+\GeomAngle CBF=\GeomAngle OBD+\GeomAngle OBE.\]

\indent Die weiteren Rechnungen brechen sogleich wieder ab. \textsc{Gauss} hat noch für \(\varphi(\Delta,a)\) und \(\psi(\Delta,a)\) die Ausdrücke hingeschrieben, die in der sphärischen Trigonometrie gelten, nämlich
\[
\begin{aligned}
\varphi(\Delta,a)&=\Delta\sin a-\tfrac16\Delta^3\sin a\mathbin{.}\cos a^2+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\Delta,a)&=a-\tfrac12\Delta\Delta\sin a\mathbin{.}\cos a+\mathinner{\cdotp\cdotp\cdotp}.
\end{aligned}
\]

\indent Auf weitere Untersuchungen über die transzendente Trigonometrie deuten einige Figuren auf S. 71 der Scheda, von denen eine hier wiedergegeben sei. Was damit beabsichtigt ist, hat sich nicht feststellen lassen. Es ist bemerkenswert, daß die Werke VIII, S. 255—257 abgedruckte Notiz, in der \textsc{Gauss} eine Herleitung der transzendenten Trigonometrie gibt, ebenfalls auf geometrischen Konstruktionen und daraus folgenden Relationen für zwei unbekannte Funktionen beruht. Man vergleiche auch den in der zweiten Abteilung dieses Bandes abgedruckten Aufsatz »\textsc{Gauss} als Geometer«.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,0)--(63,13)--(296,56)--(64,100)--(-1,112)--cycle;
\draw (63,13)--(64,100);
\draw (0,0)--(64,100);
\draw (-1,112)--(63,13);
\end{tikzpicture}
\end{center}
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup\ArithmeticHead{456}{L}{GEOMETRIE. NACHLASS.}

\clearpage\SourceLeaf{464}\NoSourceHead
\pdfbookmark[1]{Zur sphärischen Trigonometrie}{orig-spherical-trigonometry}
\HistoricTitle{[ZUR SPHÄRISCHEN TRIGONOMETRIE.]}
\indent \{Die Fundamentalgleichung
\[
\cos c\cos A=\sin c\cot b-\sin A\cot B
\]
\noindent kann, mit Vertauschung der Buchstaben, noch auf folgende 5 Arten geschrieben werden:
\[
\begin{aligned}
\cos a\cos C&=\sin a\cot b-\sin C\cot B\\
\cos c\cos B&=\sin c\cot a-\sin B\cot A\\
\cos b\cos C&=\sin b\cot a-\sin C\cot A\\
\cos b\cos A&=\sin b\cot c-\sin A\cot C\\
\cos a\cos B&=\sin a\cot c-\sin B\cot C.
\end{aligned}
\]

\indent Die Form, in welcher diese Gleichungen hier geschrieben sind, eignet sich am besten dazu, um sie im Gedächtniss zu behalten. Denn da die vier Bestandtheile, welche hier in Betracht kommen, im Umfange des Dreiecks unmittelbar auf einander folgen, so kann man immer zwei derselben wie mittlere, und die beiden andern wie äussere ansehen. Alsdann sagt die Gleichung in Worten: Das Product der Cosinus der \textls[120]{beiden mittleren} Bestandteile ist gleich dem Producte aus dem Sinus der \textls[120]{mittleren Seite} mit dem Cotangens der \textls[120]{äusseren Seite}, vermindert um das Product aus dem Sinus des \textls[120]{mittleren Winkels} mit dem Cotangens des \textls[120]{äusseren Winkels}. Man beachte dabei die Ähnlichkeit, welche das Vorkommen von cos, sin und cot mit den \textsc{Napier}schen Regeln hat.

\indent Dieses mnemonische Hülfsmittel pflegte \textsc{Gauss} seinen Zuhörern mitzuteilen.\}
\par\vfill\noindent X\textsubscript{1}.\hfill 58
\clearpage\SourceLeaf{465}\ArithmeticHead{458}{L}{GEOMETRIE. NACHLASS.}
\begingroup\small
\HistoricTitle{BEMERKUNG.}
\indent In dem \textit{Lehrbuch der Elementar-Mathematik} von \textsc{Th. Wittstein}, 2. Band, 2. Abteilung: \textit{Stereometrie}, Hannover 1862, finden sich, wie im Vorwort, S. VIII, hervorgehoben wird, drei auf \textsc{Gauss} zurückgehende Stellen. Die auf inhaltsgleiche sphärische Dreiecke bezügliche Stelle, S. 119, deckt sich mit dem Werke VIII, S. 293 abgedruckten Briefe von \textsc{Gauss} an \textsc{Schumacher} vom 6. Jan. 1842. Die in der zweiten, S. 161, gegebene Herleitung der sogenannten \textsc{Mollweide}schen Gleichungen findet sich schon in dem Werke VIII, S. 289 abgedruckten Briefe von \textsc{Gauss} an \textsc{Gerling} vom 18. Februar 1815. Dagegen verdient die S. 146 des \textsc{Wittstein}schen Buches mitgeteilte Gedächtnisregel für die Fundamentalgleichung hier nachgetragen zu werden.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup

\clearpage\SourceLeaf{466}\NoSourceHead
\pdfbookmark[1]{Geometrie: Briefwechsel}{orig-geometry-correspondence}
\HistoricTitle{\textls[180]{BRIEFWECHSEL.}}
\NumberedItem{1}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 19. März 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 7—8.]}
\indent \{.\enspace.\enspace.\enspace.\quad Mir ist neulich ein Paradox vorgekommen, das ich so frei bin Ihnen vorzulegen. Ich kann es noch nicht genügend erklären.

\indent Bekanntlich ist, wenn man bei einem Vierecke \(ABCD\) einen Punct sucht, von dem die Summe der an die Winkelpuncte gezogenen Linien ein Minimum sey, der gesuchte Punct der Durchschnittspunct der Diagonalen \(E\). Lässt man nun die Puncte \(A,\ B\) in den Linien \(DA,\ BC\) immer mehr hinaufrücken, bis sie am Ende in \(F\) zusammenfallen, so fällt auch \(E\) zugleich in \(F\), das Viereck verwandelt sich in das Dreieck \(DFC\), und man hätte den Punct \(F\) als denjenigen, von dem die Summe der an die Winkelpuncte \(F,\ C,\ D\) des Dreiecks gezogenen Linien ein Minimum sey. Das ist aber bekanntlich nur wahr, wenn der Winkel \(F\geqq120^{0}\).
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,500)--(162,174)--(311,175)--(425,500)--cycle;
\draw (162,174)--(229,260)--(425,500);
\draw (0,500)--(229,260)--(311,175);
\draw[dash pattern=on 1.6pt off 2.9pt] (162,174)--(247,0)--(311,175);
\draw[fill=white] (0,500) circle[radius=4.8];
\draw[fill=white] (425,500) circle[radius=4.8];
\draw[fill=white] (162,174) circle[radius=4.8];
\draw[fill=white] (311,175) circle[radius=4.8];
\draw[fill=white] (229,260) circle[radius=4.8];
\node[above left] at (162,174) {$A$};
\node[right] at (311,175) {$B$};
\node[below] at (425,500) {$C$};
\node[below left] at (0,500) {$D$};
\node[below] at (229,265) {$E$};
\node[above] at (247,0) {$F$};
\end{tikzpicture}
\end{center}

\indent Noch mehr; man kann dieselbe Construction bei jedem der andern beiden Winkelpuncte des Dreiecks machen, und würde, wenn die Seiten des Dreiecks \(a,\ b,\ c\) sind, so 3 Gleichungen erhalten:
\par\vfill\noindent\hfill 58\textsuperscript{*}
\clearpage\SourceLeaf{467}\ArithmeticHead{460}{L}{GEOMETRIE. BRIEFWECHSEL.}
\[
\begin{aligned}
a+b&=\text{Minimum}\\
b+c&=\text{Minimum}\\
a+c&=\text{Minimum},
\end{aligned}
\]
\noindent also \(a+b=b+c=a+c\), welches absurd ist. Es folgt daraus \(a=b=c\).

\indent Ebenso wenn man das Viereck \(ABCD\) betrachtet, so ist der gesuchte Punct wiederum \(E\). Lässt man nun \(D\) auf \(AD\) immer gegen \(E\) rücken, bis dieser Punct in \(CB\) fällt, so verwandelt sich das Viereck in das Dreieck \(ABC\) und der gesuchte Punct muss, da der Schnitt aufhört, irgendwo in der Linie \(CB\) liegen. Offenbar erfüllt jeder Punct in dieser Linie (der zwischen \(C\) und \(B\) liegt\footnotemark{}) die Bedingung für die Puncte \(C,\ B\); soll er sie auch für den Punct \(A\) erfüllen, so muss es das Perpendikel von \(A\) auf \(CB\) seyn. Ebenso kann man bei jeder der andern beiden Seiten des Dreiecks raisonniren. Wenn also die Seiten \(s,\ s',\ s''\), die darauf gefällten Perpendikel \(p,\ p',\ p''\) sind, so hat man:
\footnotetext{auch \(C\) und \(B\) selbst. Dann ist
\[\begin{aligned}BC+BA&=\text{Minimum}\\CA+BC&=\text{Minimum},\end{aligned}\]
\noindent also \(CA=BA\), quod absurdum.}
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,161)--(232,0)--(522,161)--(300,340)--cycle;
\draw (0,161)--(268,161)--(522,161);
\draw (232,0)--(268,161)--(277,218)--(289,274)--(300,340);
\draw (0,161)--(277,218)--(522,161);
\draw (0,161)--(289,274)--(522,161);
\draw[fill=white] (0,161) circle[radius=4.8];
\draw[fill=white] (232,0) circle[radius=4.8];
\draw[fill=white] (522,161) circle[radius=4.8];
\draw[fill=white] (268,161) circle[radius=4.8];
\draw[fill=white] (277,218) circle[radius=4.8];
\draw[fill=white] (289,274) circle[radius=4.8];
\draw[fill=white] (300,340) circle[radius=4.8];
\node[above] at (232,0) {$A$};
\node[right] at (522,161) {$B$};
\node[left] at (0,161) {$C$};
\node[above right] at (268,161) {$E$};
\node[below right] at (277,218) {$D$};
\node[below right] at (289,274) {$D$};
\node[below right] at (300,340) {$D$};
\end{tikzpicture}
\end{center}
\[
\begin{aligned}
s+p&=\text{Min.}\\
s'+p'&=\text{Min.}\\
s''+p''&=\text{Min.},
\end{aligned}
\]
\noindent also \(s+p=s'+p'=s''+p''\), welches wiederum absurd ist, da bekanntlich:
\[sp=s'p'=s''p''.\text{\}}\]

\clearpage\SourceLeaf{468}\ArithmeticHead{461}{R}{GAUSS AN SCHUMACHER.}
\par\medskip\Needspace{4\baselineskip}\begin{center}[2]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 21. März 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 13—14.]}
\indent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\quad Was Ihr Viereck betrifft, so heisst doch die Aufgabe so: Vier Pkte \(a,\ b,\ c,\ d\) sind gegeben, man soll einen 5\,ten \(x\) finden, so dass \(ax+bx+cx+dx\) ein Minimum wird, und das ist von den 3 Durchschnittspunkten \(ab\) mit \(cd\), \(ac\) mit \(bd\), \(ad\) mit \(bc\) der eine, wo man für die Auswahl die Bedingung entweder leicht auf Anschauung reduciren, oder analytisch einkleiden könnte. Lassen Sie nun \(a,\ b,\ c\) fest sein und \(d\) dem \(c\) immer näher rücken, so bleibt diese Auflösung noch immer so lange richtig, als Sie nicht \(c\) mit \(d\) zusammenfallen lassen. Fällt aber \(c\) mit \(d\) zusammen, so erfordert Geist und Buchstabe der \textls[120]{mathematischen} Aufgabe, als solcher, dass Sie dann \(c\) \textls[120]{zweimahl} zählen, also in dem Dreieck \(abc\) \(ax+bx+2cx\) zu einem Minimum machen, wo sich die allgemeine Auflösung noch immer als richtig ausweiset.

\indent Ist bei einem 4 Eck nicht von der stricten mathematischen Aufgabe, wie sie oben ausgesprochen ist, sondern von dem kürzesten Verbindungssystem die Rede, so werden mehrere einzelne Fälle von einander unterschieden werden müssen, und es bildet sich so eine recht interessante mathematische Aufgabe, die mir nicht fremd ist, vielmehr habe ich bei Gelegenheit einer Eisenbahnverbindung zwischen Harburg, Bremen, Hannover, Braunschweig sie in Erwägung genommen und bin selbst auf den Gedanken gekommen, dass sie eine ganz schickliche Preisfrage für unsre Studenten bei Gelegenheit abgeben könnte. Die Möglichkeit verschiedener Fälle erläutern wohl hinreichend folgende Figuren:
\begin{center}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (3,99)--(171,0)--(352,155)--(0,284)--cycle;
\draw (3,99)--(81,106)--(171,0);
\draw (81,106)--(125,189);
\draw (0,284)--(125,189)--(352,155);
\draw[fill=white] (3,99) circle[radius=4];
\draw[fill=white] (171,0) circle[radius=4];
\draw[fill=white] (352,155) circle[radius=4];
\draw[fill=white] (0,284) circle[radius=4];
\draw[fill=white] (81,106) circle[radius=4];
\draw[fill=white] (125,189) circle[radius=4];
\node[left] at (3,99) {$a$};
\node[above] at (171,0) {$b$};
\node[below] at (0,284) {$c$};
\node[right] at (352,155) {$d$};
\node[right] at (81,106) {$x$};
\node[below] at (125,189) {$x'$};
\end{tikzpicture}\hspace{.45cm}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (5,73)--(361,0)--(275,329)--(0,327)--cycle;
\draw (5,73)--(64,220)--(0,327);
\draw (64,220)--(256,205);
\draw (361,0)--(256,205)--(275,329);
\draw[fill=white] (5,73) circle[radius=4];
\draw[fill=white] (361,0) circle[radius=4];
\draw[fill=white] (0,327) circle[radius=4];
\draw[fill=white] (275,329) circle[radius=4];
\draw[fill=white] (64,220) circle[radius=4];
\draw[fill=white] (256,205) circle[radius=4];
\node[left] at (5,73) {$a$};
\node[above] at (361,0) {$b$};
\node[below] at (0,327) {$c$};
\node[below] at (275,329) {$d$};
\node[above right] at (64,220) {$x$};
\node[above] at (256,205) {$x'$};
\end{tikzpicture}\hspace{.45cm}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (17,1)--(294,0)--(125,339)--(0,240)--cycle;
\draw (17,1)--(81,96)--(294,0);
\draw (81,96)--(0,240);
\draw[fill=white] (17,1) circle[radius=4];
\draw[fill=white] (294,0) circle[radius=4];
\draw[fill=white] (0,240) circle[radius=4];
\draw[fill=white] (125,339) circle[radius=4];
\draw[fill=white] (81,96) circle[radius=4];
\node[above] at (17,1) {$a$};
\node[above] at (294,0) {$b$};
\node[left] at (0,240) {$c$};
\node[below] at (125,339) {$d$};
\node[right] at (81,96) {$x$};
\end{tikzpicture}
\end{center}
\clearpage\SourceLeaf{469}\ArithmeticHead{462}{L}{GEOMETRIE. BRIEFWECHSEL.}
\noindent wo in der dritten Figur die Verbindung von \(c\) nach \(d\) direct gehen muss (was wirklich bei obigem Beispiel der Fall wird). Doch die Zeit drängt, also heute hiervon nicht mehr .\enspace.\enspace.\enspace.\enspace.\enspace.

\NumberedItem{3}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 2. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 24—25.]}
\indent \{.\enspace.\enspace.\enspace.\enspace.\enspace.\quad Bei Ihrem Problem der vortheilhaftesten Verbindung von 4 Städten, kann es auch vorkommen, dass eine Verbindung zwischen zweyen derselben ein grösseres Gewicht bekommt, weil diese Verbindung dem, der die Kosten der Eisenbahn hergiebt, wichtiger ist als die anderen. In diesem Falle würde die gebrochene Linie zwischen beiden Städten mehr der graden, die durch beide geht, genähert werden müssen. Ist es in dieser Rücksicht, dass die Verbindung von Braunschweig nach Hannover nach der graden Linie geht, also das höchste Gewicht hat, oder ist es von dem von mir erwähnten Gewicht abgesehen, eine Folge ihrer gegenseitigen Lage?\}

\NumberedItem{4}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 7. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 26—28.]}
\indent \{Ich muss Sie, mein theuerster Freund, noch einmal mit einer Kleinigkeit beschweren, nemlich mit der Auflösung der Aufgabe: wenn 4 Puncte gegeben sind, einen 5ten zu finden, von dem die an die gegebenen 4 gezogenen Linien ein Minimum sind. Ich kann nicht die in Ihrem Briefe angedeutete Auflösung, nemlich dass es einer von den Durchschnittspuncten der durch 2 dieser Puncte gezogenen Linien ist, finden. Um sie in den Stand zu setzen, besser darüber zu urtheilen, worin mein Fehler liegt, will ich Ihnen kurz darlegen, wie ich die Sache angegriffen habe.
\clearpage\SourceLeaf{470}\ArithmeticHead{463}{R}{SCHUMACHER AN GAUSS.}
\indent Zuerst nahm ich die Aufgabe sur le haut ton, und fing mit einer beliebigen Anzahl von Puncten an, deren rechtwinklichte Coordinaten \((a,b),\ (a',b'),\ (a'',b'')\ .\ .\ .\) u. s. w. sind. Wenn ich die Coordinaten des unbekannten Punctes \((x,y)\) setze, so ergeben sich gleich die Gleichungen
\[
\begin{aligned}
0&=\frac{x-a}{\surd\{(x-a)^2+(y-b)^2\}}+\frac{x-a'}{\surd\{(x-a')^2+(y-b')^2\}}\\
&\qquad{}+\frac{x-a''}{\surd\{(x-a'')^2+(y-b'')^2\}}+.\ .\ .\ \text{u. s. w.}\\[1em]
0&=\frac{y-b}{\surd\{(x-a)^2+(y-b)^2\}}+\frac{y-b'}{\surd\{(x-a')^2+(y-b')^2\}}\\
&\qquad{}+\frac{y-b''}{\surd\{(x-a'')^2+(y-b'')^2\}}+.\ .\ .\ \text{u. s. w.}
\end{aligned}
\]
\noindent Daraus fand ich dann, da \(\dfrac{y-b}{x-a}\) die Tangente des Winkels ist, den die durch die Puncte \((x,y),\ (a,b)\) gezogene Linie mit der Abscissenaxe\footnote{oder einer durch \((x,y)\) gezogenen Parallele mit der Abscissenaxe.} macht (diese Winkel mit \(w,\ w',\ w''\) u. s. w. bezeichnet), für das Minimum die beiden Gleichungen
\[
\text{(A)}\qquad\left\{\begin{aligned}
0&=\cos w+\cos w'+\cos w''+.\ .\ .\\
0&=\sin w+\sin w'+\sin w''+.\ .\ .,
\end{aligned}\right.
\]
\noindent und da die Lage der Abscissenaxe beliebig ist, da die gegebenen Abscissen, welche sich auf die angenommene Lage der Abscissenaxe bezogen, ganz aus diesen Ausdrücken verschwunden sind, so kann man die Winkel \(w,\ w',\ w''\ .\ .\ .\) von jeder beliebigen durch \((x,y)\) gezogenen Linie rechnen. Den Gleichungen (A) geschieht Genüge, wenn die vom \((x,y)\) an \((a,b),\ (a',b')\) u. s. w. gezogenen Linien lauter gleiche Winkel bilden, und für ein Viereck, dessen innere Winkel alle \(<180^{0}\) sind, durch den Durchschnittspunct der Diagonalen. Mehr kann ich aber nicht aus den Grundgleichungen herausbringen. Will ich \(x\) und \(y\) direct suchen, so komme ich auf mir unübersehbare Complication.

\indent Ich versuchte es noch für das Viereck auf eine andere Art. Sind \(A,\ B,\ C,\ D\) die gegebenen, \(X\) der gesuchte Punct, so nahm ich als Gegebene der Aufgabe \(a,\ b,\ c\) und die Winkel \(\alpha,\ \beta\), als Unbekannte die Winkel \(\varphi,\ u\). Die
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,353)--(90,117);
\draw (0,353)--(491,353)--(372,0);
\draw[dash pattern=on 1.6pt off 2.6pt] (0,353)--(236,237)--(372,0);
\draw[dash pattern=on 1.6pt off 2.6pt] (90,117)--(236,237)--(491,353);
\draw (95,353) .. controls (96,312) and (71,275) .. (34,264);
\draw (171,353) .. controls (172,319) and (162,293) .. (151,279);
\draw (382,353) .. controls (383,309) and (418,264) .. (457,252);
\draw (310,353) .. controls (311,317) and (324,292) .. (329,279);
\draw[fill=white] (0,353) circle[radius=4];
\draw[fill=white] (491,353) circle[radius=4];
\draw[fill=white] (372,0) circle[radius=4];
\draw[fill=white] (90,117) circle[radius=4];
\draw[fill=white] (236,237) circle[radius=4];
\node[left] at (0,353) {$A$};
\node[right] at (491,353) {$B$};
\node[above right] at (372,0) {$C$};
\node[above left] at (90,117) {$D$};
\node[above left] at (236,237) {$X$};
\node[below] at (246,353) {$a$};
\node[right] at (440,195) {$b$};
\node[left] at (45,235) {$c$};
\node at (65,299) {$\alpha$};
\node at (432,298) {$\beta$};
\node[right] at (175,323) {$\varphi$};
\node[left] at (307,323) {$u$};
\end{tikzpicture}
\end{center}
\clearpage\SourceLeaf{471}\ArithmeticHead{464}{L}{GEOMETRIE. BRIEFWECHSEL.}
\noindent Function
\[
\begin{aligned}
U={}&a\frac{\sin u}{\sin(\varphi+u)}+a\frac{\sin\varphi}{\sin(\varphi+u)}
+\surd\!\left(\frac{aa\sin\varphi^2}{\sin(\varphi+u)^2}+bb-2ba\frac{\sin\varphi}{\sin(\varphi+u)}\cos(\beta-u)\right)\\[1em]
&+\surd\!\left(\frac{aa\sin u^2}{\sin(\varphi+u)^2}+cc-2ca\frac{\sin u}{\sin(\varphi+u)}\cos(\alpha-\varphi)\right)
\end{aligned}
\]
\noindent soll dann ein Minimum seyn. Die Gleichungen \(\dfrac{\partial U}{\partial\varphi}=0\) und \(\dfrac{\partial U}{\partial u}=0\) sind aber auch für mich zu complicirt.

\indent Möchten Sie wohl, mein theuerster Freund, wenn Sie einen freien Augenblick haben, mir Ihre Methode mittheilen? Man könnte es wohl, wenn man sich gleiche Gewichte an 4 von einem Punct ausgehenden Fäden hängend vorstellte, die über Rollen in den Puncten \(A,\ B,\ C,\ D\) gingen, machen; wo dann das Gleichgewicht zu suchen wäre, bei dem die Gewichte den Verbindungspunct der Fäden in den gesuchten ziehen würden. Will man dann einigen Puncten eine grössere verhältnissmässige Wichtigkeit beilegen, so lässt sich das leicht durch grösseres an diesen Puncten angebrachtes Gewicht ausdrücken. Ich vermuthe aber, Sie haben einen rein analytischen oder geometrischen Weg gewählt .\enspace.\enspace.\enspace.\enspace.\}

\NumberedItem{5}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 13. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 30—32.]}
\indent Wegen der geometrischen Aufgabe bin ich sehr gern erbötig, mich Ihnen näher zu expliciren, sobald Sie, mein theuerster Freund, mir erst näher bezeichnen, was denn eigentlich Ihnen dabei einer nähern Explication bedürftig scheint. Obgleich ich Ihren Brief wiederholt gelesen habe, ist es mir doch nicht möglich gewesen, dieses daraus abzunehmen. Da nun aber der Gegenstand \textls[120]{viele Seiten} hat, und eine \textls[120]{complete} Auseinandersetzung von \textls[120]{Allem} ein kleines Buch füllen könnte, so würde ich, wenn ich auf gut Glück Eine Seite hervorhöbe, und alles was ich darüber sagen könnte, entwickelte, riskiren, mich ganz vergeblich abgequält zu haben, wenn sich nachher fände, dass das gar nicht der Ihnen dunkele Punkt gewesen sei. Sie leiten aus Ihrem
\clearpage\SourceLeaf{472}\ArithmeticHead{465}{R}{GAUSS AN SCHUMACHER.}
\noindent Calcul zwei Gleichungen ab:
\[
\text{(A)}\qquad\left\{\begin{aligned}
0&=\cos w+\cos w'+\cos w''+\cos w'''\ .\ .\ .\\
0&=\sin w+\sin w'+\sin w''+\sin w'''\ .\ .\ .\,.
\end{aligned}\right.
\]
\noindent Sie sagen ferner: diesen Gleichungen geschehe Genüge, wenn die von \((x,y)\) nach \((a,b),\ (a',b'),\ (a'',b'')\ .\ .\ .\) gezogenen Linien lauter gleiche Winkel bilden und für ein Viereck, dessen innere Winkel alle \(<180\) sind, durch den Durchschnitt der Diagonalen. (Ich verstehe dies so, dass Sie zwei Fälle als von selbst einleuchtend vorfinden 1) allgemein wenn \(w'-w=w''-w'=w'''-w''=\text{etc.}=w-w^n\), 2) wenn bei 4 Pkten \(w''=w+180^{0},\ w'''=w'+180^{0}\)). Mehr (fahren Sie fort) kann ich aber nicht aus den Grundgleichungen herausbringen.

\indent Ich weiss nun eigentlich nicht, was Sie denn mehr gewünscht haben. Ich kann also nur rathen. Z. B.

\indent 1) wollen Sie sich nicht mit der Aufgabe, wo nur von 4 Pkten die Rede ist (von welcher allein in unsern frühern Briefen die Rede gewesen ist), beschäftigen, sondern auch mit einer grössern Zahl? Eine solche \textls[120]{allgemein} betrachtet wird immer auf höhere Gleichungen führen müssen,

\indent 2) oder wenn Sie, wie der Anfang Ihres Briefes vermuthen lässt, sich \textls[120]{nur} mit 4 Pkten beschäftigen, was wünschen Sie in diesem Fall mehr? Ist es Ihnen vielleicht nicht einleuchtend, dass dann aus den Gleichungen (A) Ihr Schluss \textls[120]{mit Nothwendigkeit} folgt? Dies würde sich (sobald ich weiss, dass dies Ihr Bedenken ist) leicht erledigen können, oder

\indent 3) finden Sie Anstoss daran, dass das Resultat (Schnitt von 2 Diagonalen) nur für Vierecke gilt, deren Winkel alle \(<180^{0}\), und dass bei vier Punkten wie [die Figur sie zeigt], die ein Dreieck, mit dem vierten Pkte inwendig, bilden, nothwendig dieser vierte Pkt die Auflösung gibt? Dann würde sich die Metaphysik davon und \textls[120]{warum} hier die blinde Rechnung aus den Gleichungen (A) nicht zureicht, leicht aufhellen lassen\quad Oder verlangen Sie
\begin{center}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (77,0) circle[radius=3.3];
\draw (78,56) circle[radius=3.3];
\draw (0,98) circle[radius=3.3];
\draw (149,137) circle[radius=3.3];
\end{tikzpicture}
\end{center}
\par\vfill\noindent X1.\hfill59
\clearpage\SourceLeaf{473}\ArithmeticHead{466}{L}{GEOMETRIE. BRIEFWECHSEL.}
\indent 4) dass die Unterscheidung in beiden Fällen
\begin{center}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (64,2) circle[radius=3.3];
\draw (185,0) circle[radius=3.3];
\draw (0,102) circle[radius=3.3];
\draw (142,98) circle[radius=3.3];
\end{tikzpicture}\hspace{1.8cm}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (0,0) circle[radius=3.3];
\draw (60,50) circle[radius=3.3];
\draw (194,76) circle[radius=3.3];
\draw (2,116) circle[radius=3.3];
\end{tikzpicture}
\end{center}
\noindent auf eine analytische Bedingung reducirt werde, so würde sich das auch thun lassen, obwohl ich die Entwicklung in diesem Augenblick nicht gegenwärtig habe .\enspace.\enspace.\enspace.\enspace.

\NumberedItem{6}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 19. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 39—40.]}
\indent \{Ich sehe aus Ihrer Antwort, mein theuerster Freund, mit Beschämung, dass ich mich sehr undeutlich ausgedrückt haben muss. Vor allem bitte ich Sie überzeugt zu seyn, dass es nie meine Absicht gewesen ist, dass Sie sich \textls[120]{abquälen} sollten, ein Missverständniss, das ich kaum möglich gehalten hätte, wenn ich auch vergessen habe hinzuzufügen, dass meine Bitten nur unter der Voraussetzung gemacht waren, dass Sie sie in einigen müssigen Augenblicken erfüllen konnten.

\indent Es kann jetzt nicht von dem, was ich wünschte, mehr die Rede seyn; es sei mir nur erlaubt historisch zu bemerken, dass ich in Bezug auf Ihren Brief vom 21. März (in dem Sie den Punct, der dem gesuchten Minimum bei einem Viereck \(abcd\) entspricht, in \textls[120]{einen} der 3 Durchschnittspuncte der Linien \(ab,\ cd;\ ac,\ bd;\ ad,\ bc\) legen) \textls[120]{diese 3 Puncte} aus den Gleichungen zwischen den Cosinussen und Sinussen von \(w\) abzuleiten suchte, aber nur, wenn alle inneren Winkel \(<180^{0}\), den Durchschnittspunct der Diagonalen finden konnte, und daher zu wissen wünschte, wie man diese 3 Puncte \textls[120]{durch Rechnung} aus den bekannten Gleichungen finden könnte.

\indent Ich wünschte ferner zu wissen, ob sich die gesuchten Coordinaten \(x,y\) aus den Gleichungen zwischen den Coordinaten finden lassen, wobei ich schon für das Viereck auf unübersehbare Complication stiess.

\indent Dass aus den Gleichungen für \(\sin\) und \(\cos\) der Winkel \(w\) mein Schluss mit Nothwendigkeit folge, hatte ich freilich nicht bewiesen, ich vermuthe aber
\clearpage\SourceLeaf{474}\ArithmeticHead{467}{R}{SCHUMACHER AN GAUSS.}
\noindent der Beweis wird sich aus dem Umstande, dass die Lage der Linie, von welcher die Winkel \(w\) gezählt werden, \textls[120]{beliebig} ist, herleiten lassen.

\indent Nachdem ich so das, was ich sagen wollte, erklärt habe, bitte ich Sie herzlich, meinen Wunsch als nicht gemacht anzusehen und weiter nicht zu beachten .\enspace.\enspace.\enspace.\enspace.\}

\NumberedItem{7}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 21. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 44—45.]}
\indent Es scheint, mein theuerster Freund, dass Sie den von mir ungeschickter Weise gebrauchten Ausdruck abquälen härter auslegen als er gemeint war. Ich übernehme gern (wie ich glaube öfters bewiesen zu haben) selbst weitläuftige Auseinandersetzungen, wenn ich weiss, Ihnen damit eine Gefälligkeit zu erweisen. Ich wollte nur sagen, dass ich vorher gewiss zu sein wünschte, \textls[120]{welches} der dunkle Punkt sei, um nicht zu riskiren, das zu thun, was die Römer hircum mulcere nannten.

\indent In der That bin ich es bei dem fraglichen Gegenstande noch immer nicht. Es lässt sich

\indent 1) aus Ihren Gleichungen \textls[120]{beweisen}, dass nur der Durchschnittspunkt zweier Seitenpaare ihnen Genüge leistet.

\indent Es scheint aber nach Ihrem Briefe, dass Sie auf die Entwicklung dieses Beweises, der die \textls[120]{Nothwendigkeit} zeigt, keinen Werth legen, und \textls[120]{in dieser Ungewissheit} enthalte ich mich jetzt der Entwicklung.

\indent Dann aber hat auch die analytische Auflösung, den Punkt zu finden, wo zwei durch zwei Paare gegebener Punkte gezogene Linien einander schneiden, gar keine Schwierigkeit. In der That, wenn es die beiden Paare \(a,b\) mit \(a',b'\) und \(a'',b''\) mit \(a''',b'''\) sind, so hat man die beiden Gleichungen
\[
\begin{aligned}
x(b'-b)+y(a-a')+a'b-ab'&=0\\
x(b'''-b'')+y(a''-a''')+a'''b''-a''b'''&=0,
\end{aligned}
\]
\noindent woraus \(x\) und \(y\) durch Elimination folgen.

\indent Und ebenso erhält man die beiden andern Durchschnittspunkte .\enspace.\enspace.\enspace.\enspace.
\par\vfill\noindent\hfill59\textsuperscript{*}

\clearpage\SourceLeaf{475}\ArithmeticHead{468}{L}{GEOMETRIE. BRIEFWECHSEL.}
\begingroup\small
\HistoricTitle{BEMERKUNG.}
\indent Daß bei einem ebenen Viereck, dessen Winkel kleiner als \(180^{0}\) sind, der Schnittpunkt der Diagonalen den Punkt kleinster Entfernungssumme liefert, hatte bereits \textsc{J. Fr. A. Fagnano} bewiesen: \textit{Problemata quaedam ad methodum maximorum et minimorum spectantia}, Nova acta eruditorum anni 1775, Lipsiae 1779, S. 281. Die Verallgemeinerung auf \(n\) Punkte haben \textsc{Tédenat} und \textsc{L’Huilier} behandelt, Annales de mathématiques pures et appliquées publiées par \textsc{Gergonne} \textbf{1}, 1810—11, S. 285 und 291; bei ihnen findet sich auch schon die von \textsc{Schumacher} in dem Briefe [4.] hergeleitete Gleichung (A).

\indent Die Worte: \textls[120]{hircum mulcere}, deren sich \textsc{Gauss} im ersten Absatz der Briefstelle [7.] bedient, sind eine Anspielung auf den Vers in \textsc{Vergil}s \textit{Bucolica}, Ecloga III, 91:
\begin{center}Atque idem iungat vulpes et mulgeat hircos.\end{center}

\indent Die beiden im dritten Bande des Briefwechsels zwischen \textsc{Gauss} und \textsc{Schumacher} als Nr. 528 und Nr. 529 abgedruckten Briefe (unter [7.] ist der erste Teil von Nr. 528 wiedergegeben), bilden in Wirklichkeit einen einzigen Brief, dem das Datum des 21. April 1836 zukommt; dies geht mit voller Deutlichkeit daraus hervor, daß \textsc{Schumacher} in dem Briefe Nr. 531 den \textsc{Gauss}schen Brief vom 21. April »Ihren vorletzten Brief« nennt (a. a. O. S. 53 und 54), so daß also zwischen Nr. 529 und Nr. 530 kein Brief von \textsc{Gauss} an \textsc{Schumacher} liegt, während \textsc{Gauss} auf \textsc{Schumacher}s Brief Nr. 527 vom 19. April nicht \textls[120]{vor} dem 21. April antworten konnte.

\indent Die hier abgedruckten Briefstellen sind nach den im \textsc{Gauss}archiv befindlichen Handschriften ohne jede Anderung wiedergegeben.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup

\clearpage\SourceLeaf{476}\NoSourceHead
\pdfbookmark[1]{Mannigfaltigkeiten von n Dimensionen}{orig-manifolds-n}
\HistoricTitle{[MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.]}
\begin{center}[I.]\end{center}
\HistoricTitle{ÜBER DIE ERMITTELUNG DES KLEINSTEN WERTHES\\ FÜR DAS MAASS DES ZWANGES.}
\HistoricCitation{[\textsc{A. Ritter}, \textit{Ueber das Princip des kleinsten Zwanges}, Inaugural-Dissertation, Göttingen 1853, S. 20—23.]}
\indent \{Die Regel, welche die Mathematik für das Aufsuchen der grössten und kleinsten Werthe einer »stetigen« Funktion angiebt, ist bekanntlich die: man variire die Funktion und setze die Coefficienten der von einander unabhängigen Variationen gleich Null; die Auflösung der hierdurch erhaltenen Gleichungen ergiebt die gesuchten Werthe der unabhängigen Veränderlichen. Die Gleichung \(dZ=0\) würde daher unsere Aufgabe sofort zum Abschluss bringen unter der Voraussetzung, dass \(Z\) eine stetige Funktion ist; sie ist der Ausdruck für das \textsc{Lagrange}sche Princip, also identisch mit derjenigen, welche aus der Verbindung des Princips der virtuellen Geschwindigkeiten mit dem \textsc{Dalembert}schen Princip sich ergiebt. Sie enthält in der That die allgemeinen Gesetze der Bewegung eines Systems materieller Punkte für alle die Fälle, wo die Bedingungen, denen die Bewegung unterworfen ist, sich durch »Gleichungen« ausdrücken lassen.

\indent Anders verhält es sich indessen, wenn unter den gegebenen äusseren Beschränkungen auch solche vorkommen, welche nur durch »Ungleichungen«, z. B. von der Form
\[
f(\xi,\eta,\zeta,.\ .\ .)\geqq 0
\]
\noindent auszudrücken sind. In diesem Falle wird die Funktion \(Z\) unstetig, und der Anwendung jener Regel muss dann eine Untersuchung desjenigen Theils ihrer
\clearpage\SourceLeaf{477}\ArithmeticHead{470}{L}{GEOMETRIE. NACHLASS.}
\noindent Werthen-Reihe vorangehen, welcher bei der vorliegenden Frage in Betracht kommt.

\indent Mit Hülfe jeder gegebenen Bedingungs-Gleichung lässt sich Eine der veränderlichen Grössen in der Funktion \(Z\) eliminiren. Nennen wir den Inbegriff aller Werthe einer von \(N\) veränderlichen Grössen abhängigen Funktion für alle Combinationen dieser Grössen von \(-\infty\) bis \(+\infty\) einen \textls[120]{analytischen Raum von} \(N\) \textls[120]{Dimensionen}\footnote{Die hierdurch wesentlich erleichterte Ausdrucksweise möge diese Einkleidung entschuldigen.}, so wird die Berücksichtigung jeder »Gleichung«, die Wirkung haben, dass sie die Anzahl der Dimensionen des analytischen Raumes der Funktion \(Z\) um Eine vermindert. Jede »Ungleichung« dagegen beschränkt das Gebiet der Veränderlichkeit, ohne eine Dimension hinwegzunehmen, sie theilt den ganzen analytischen Raum der Funktion in zwei Theile, deren Einer als »möglich«, während der andere als »unmöglich« betrachtet werden soll.

\indent Unsere Aufgabe schreibt nun vor: es soll unter allen »möglichen« Werthen-Combi\-nationen diejenige gesucht werden, welche die Funktion \(Z\) zu einem Minimum macht. Unsere nächste Sorge wird daher die sein: die Ausdehnung des »möglichen« Gebietes in dem analytischen Raum jener Funktion kennen zu lernen. Es sei nun durch Berücksichtigung sämmtlicher »Gleichungen« die Anzahl seiner Dimensionen bis auf \(n\) vermindert, und die Anzahl der noch zu berücksichtigenden »Ungleichungen« sei \(=\mu\); dann wird, wenn wir den ganzen analytischen Raum von \(n\) Dimensionen mit \(\mathfrak{R}_n\) bezeichnen, die Wirkung der Ungleichungen die sein: dass sie das mögliche Gebiet auf ein begrenztes Stück des Raumes \(\mathfrak{R}_n\) einschränkt, und zwar wird dieses Stück, welches wir \(\mathfrak{r}_n\) nennen, immer noch einen Raum von \(n\) Dimensionen bilden.

\indent Es sind nun zwei Fälle möglich: entweder liegt der Punkt, welcher die gesuchte Werthen-Combination repräsentirt, »innerhalb« des Raumes \(\mathfrak{r}_n\), oder er liegt in der Begrenzung desselben. Um uns hierüber Aufschluss zu verschaffen, suchen wir zunächst denjenigen Punkt des Raumes \(\mathfrak{R}_n\) auf, welcher das absolute Minimum der Funktion \(Z\) repräsentirt, d. h. wir suchen nach der bekannten Regel ihr Minimum, ohne die Ungleichungen zu berücksichtigen. Findet sich dann, dass die Substitution der gefundenen Werthe alle Unglei-
\clearpage\SourceLeaf{478}\ArithmeticHead{471}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent chungen positiv macht, so ist die Aufgabe gelöst, und es ist so gut als wären gar keine Ungleichungen vorhanden gewesen.

\indent Im entgegengesetzten Falle ist der Punkt in der Begrenzung des Stückes \(\mathfrak{r}_n\) zu suchen, und die anzuwendende Methode wird im Allgemeinen folgende sein. Vorausgesetzt: dass die Ungleichungen von einander unabhängig sind, d. h. dass keine von ihnen in einer oder mehreren der anderen enthalten ist, werden die Grenzen des Stücks \(\mathfrak{r}_n\) durch \(\mu\) Räume von \(n-1\) Dimensionen gebildet, und je \(n\) von diesen Grenz-Räumen schneiden sich in Einem Punkte; oder — wenn \(n>\mu\) — alle Grenz-Räume haben Einen Raum von \(n-\mu\) Dimensionen gemeinschaftlich. Der erste Schritt ist nun der: dass wir Einen der Durchschnittspunkte (im ersten Falle) oder Einen Punkt des Durchschnitts-Raums (im letzteren) aufsuchen; dieser Punkt bildet den Ausgangspunkt für unsere Untersuchung. Wir finden ihn, indem wir irgend ein Werthen-System aufsuchen, welches \(n\) von den Ungleichungen \(=\) Null und die übrigen positiv, oder — wenn \(n>\mu\) — welches alle \(\mu\) Ungleichungen \(=\) Null werden lässt. Von diesem Punkte ausgehend untersuchen wir weiter: in welcher Richtung wir von ihm fortschreiten müssen, um den Werth der Funktion \(Z\) am schnellsten abnehmen zu lassen, oder auf welche Weise eine gegebene Aenderung von \(Z\) durch möglich kleinste Aenderung des Werthen-Systems zu erreichen ist, wobei als Maass der letzteren die Summe der Quadrate der einzelnen Aenderungen betrachtet werden kann. In der gefundenen Richtung lassen wir dann den Punkt sich ändern, bis entweder derjenige Punkt, in welchem die Funktion ein Minimum wird, erreicht ist, oder bis eine der vorher positiven Ungleichungen aufhört erfüllt zu sein, d. h. Null wird. Im ersteren Falle ist die Aufgabe gelöst, im letzteren bildet der gefundene Punkt den Ausgangspunkt für eine ähnliche Untersuchung, welche ihrerseits dann wieder zu einem anderen Punkte führt, der entweder selbst das Minimum repräsentirt, oder wieder als Ausgangspunkt für einen dritten Schritt dient — kurz die ganze Operation wird so lange fortgesetzt, bis man zu einem Werthen-Systeme gelangt, welches die Eigenschaft besitzt, dass jede »mögliche« Aenderung desselben mit einem Grösserwerden der Funktion \(Z\) verbunden ist. Die Grenz-Räume, in deren gemeinschaftlichem Durchschnittsraum der endlich gefundene Punkt liegt, repräsentiren die »wirksamen« Ungleichungen, d. h. diejenigen, welche als Gleichungen erfüllt werden.
\clearpage\SourceLeaf{479}\ArithmeticHead{472}{L}{GEOMETRIE. NACHLASS.}
\indent Die Aufgabe würde daher vollkommen die nämliche gewesen sein, wenn diese wirkenden Ungleichungen von vornherein als Gleichungen, die übrigen Ungleichungen aber gar nicht gegeben wären. Die mögliche Veränderlichkeit der Funktion \(Z\) wäre dann schon durch die Natur der Aufgabe auf die richtige Anzahl der »unabhängigen« Veränderlichen beschränkt und innerhalb dieser Beschränkung eine stetige gewesen; und in diesem Falle würde also der Anwendung des \textsc{Lagrange}schen Princips oder der hiernach modificirten Gleichung \(dZ=0\) Nichts entgegengestanden haben; während sonst, in der Ungewissheit über die wirkenden Ungleichheiten, oder über die wirklich unabhängigen Veränderlichen, jenes Princip, um allgemein gültig zu sein, nur in der Form \(dZ\geqq 0\) ausgesprochen werden dürfte, also in Form einer Ungleichung, eines indirecten Urtheils. Dem Sinne nach würde es in dieser Fassung mit dem \textsc{Gauss}schen Princip übereinstimmen, ohne jedoch die Eleganz der Form und die unmittelbare Evidenz des letzteren zu erreichen.\}
\ClosingRule

\clearpage\SourceLeaf{480}\NoSourceHead
\pdfbookmark[2]{Bestimmung des kleinsten Werthes der Summe}{orig-manifolds-II}
\begin{center}[II.]\end{center}
\HistoricTitle{BESTIMMUNG DES KLEINSTEN WERTHES DER SUMME}
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2=R^2
\]
\HistoricTitle{FÜR \(m\) GEGEBENE UNGLEICHUNGEN \(u\geqq 0\).}
\HistoricCitation{[Aus der Vorlesung \textit{Über die Methode der kleinsten Quadrate}, Wintersemester 1850/51, nachgeschrieben von \textsc{August Ritter}.]}
\begin{center}[1.]\end{center}
\indent Die gegebenen Ungleichungen seien linear und ihre Anzahl grösser als die der Variabeln. Für diesen Fall ist das Verfahren folgendes. Wir setzen \(n\) von den Ungleichungen gleich 0 und zwar eine solche Combination von \(n\) Ungleichungen, bei welcher die übrigen \(m-n\) positiv werden, d. h. wir suchen für die Grössen
\[
x_1,\ x_2,\ .\ .\ .,\ x_n
\]
\noindent ein System von Werthen
\[
k_1,\ k_2,\ .\ .\ .,\ k_n,
\]
\noindent welche \(n\) von den Ungleichungen zu 0, die übrigen \(m-n\) positiv werden lassen. Von diesem bestimmten Werthen-System gehen wir nun aus und untersuchen zunächst, wie man dasselbe ändern muss, damit die Summe ihrer Quadrate am schnellsten abnehme, oder, was dasselbe bedeutet, wie man eine vorgeschriebene Abnahme jener Summe durch eine möglichst geringe Aenderung des Werthen-Systems erreichen kann. Als Maass der letzteren betrachten wir die Wurzel aus der Summe der Quadrate der einzelnen Aenderungen. Unter allen Combinationen \(\delta x_1,\ \delta x_2,\ .\ .\ .,\ \delta x_n\), welche eine vorgeschriebene
\par\vfill\noindent X1.\hfill60
\clearpage\SourceLeaf{481}\ArithmeticHead{474}{L}{GEOMETRIE. NACHLASS.}
\noindent Aenderung \(-2\lambda_1\) unserer Funktion bewirken, suchen wir also diejenige heraus, bei welcher die Grösse
\[
\sqrt{\delta x_1^2+\mathinner{\cdotp\cdotp\cdotp}+\delta x_n^2}
\]
\noindent den kleinsten Werth annimmt. Um dies analytisch auszudrücken, haben wir die Variation der Grösse \(R^2\) gleich \(-2\lambda_1\) zu setzen, nachdem wir darin die Werthe \(k_1,.\ .\ .,k_n\) für die Grössen \(x_1,.\ .\ .,x_n\) substituirt haben, und dann zu untersuchen, wie unter dieser Bedingung und unter den aus der Variation von
\[
u_1=0,\quad u_2=0,\quad .\ .\ .,\quad u_n=0
\]
\noindent hervorgehenden Bedingungen
\[
\delta u_1\geqq 0,\quad\delta u_2\geqq 0,\quad .\ .\ .,\quad\delta u_n\geqq 0
\]
\noindent die Grösse
\[
\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}+\delta x_n^2=R_1^2
\]
\noindent ein Minimum wird. Wir haben also jetzt in Bezug auf die Grössen \(\delta x_1,.\ .\ .,\delta x_n\) genau dieselbe Aufgabe zu lösen wie vorher in Bezug auf \(x_1,.\ .\ .,x_n\), nur dass wir statt wie vorhin \(n\) jetzt nur \(n-1\) Variabeln haben (denn Eine kann mittelst der Gleichung
\[
\delta(R^2)=-2\lambda_1
\]
\noindent eliminirt werden) und statt der \(m\) früheren Ungleichungen nur \(n\). Wenden wir daher dasselbe Verfahren auf diese neue Aufgabe an. —

\indent Wir suchen wieder zuerst eine Combination von Werthen für \(\delta x_1,.\ .\ .,\delta x_n\), welche \(n-1\) von den Ungleichungen zu 0 und die letzte positiv macht und die Gleichung
\[
\delta(R^2)+2\lambda_1=0
\]
\noindent [befriedigt]; seien diese Werthe
\[
l_1,\ l_2,\ .\ .\ .,\ l_n.
\]
\noindent Von dieser Combination von Werthen ausgehend suchen wir dann die kleinste Aenderung dieses Werthen-Systems, welche eine vorgeschriebene Abnahme der Funktion \(R_1^2\) um \(2\lambda_2\) hervorbringt. Die Aenderungen \([\xi_1,\xi_2,.\ .\ .,\xi_n]\) der einzelnen Werthe müssen dabei also folgenden Bedingungen genügen:
\[
\delta^2(R^2)=0,\quad\delta(R_1^2)=-2\lambda_2;\quad\delta^2u_1\geqq0,\quad\delta^2u_2\geqq0,\quad .\ .\ .,\quad\delta^2u_{n-1}\geqq0,
\]
\clearpage\SourceLeaf{482}\ArithmeticHead{475}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent und wie schon bemerkt soll die Summe ihrer Quadrate \(\xi_1^2+\xi_2^2+\mathinner{\cdotp\cdotp\cdotp}+\xi_n^2=R_2^2\) ein Minimum dabei sein. Dies ist wiederum eine der ursprünglichen völlig analoge Aufgabe; wir haben aber statt der \(n\) Variabeln jetzt nur \(n-2\) (weil zwei von ihnen aus den beiden Gleichungen \([\delta R^2+2\lambda_1=0,\ \delta R_1^2+2\lambda_2=0]\) eliminirt werden können) und statt der \(m\) Ungleichungen nur \(n-1\).

\indent Die Auflösung dieser dritten Aufgabe führt wieder auf eine ähnliche vierte, diese auf eine fünfte etc., wobei jedesmal die folgende Eine Veränderliche und Eine Ungleichung weniger enthält als die ihr vorhergehende Aufgabe.

\indent Im weiteren Verlauf dieses Verfahrens können nun zwei verschiedene Fälle eintreten: entweder es lässt sich bis zum letzten Schritte, wo man es nur noch mit Einer Veränderlichen und 2 Ungleichungen zu thun hat, ohne Hinderniss verfolgen; oder aber es tritt schon vorher ein solches ein, welches der Fortsetzung des Verfahrens in der bisherigen Weise ein Ende macht.

\indent Bei jeder neuen Aufgabe tritt nämlich, wie wir gesehen haben, die Frage auf: wie man durch eine möglichst geringe Aenderung des vorliegenden Werthen-Systems eine gewisse Abnahme der Funktion \(R^2\) um \(2\lambda\) erreichen könne. Es kann nun der Fall eintreten — und darin besteht eben das erwähnte mögliche Hinderniss —, dass eine solche Abnahme der Grösse \(R^2\) überhaupt durch keine Aenderung des Werthen-Systems erreicht werden kann, eben weil sie durch Substitution der betreffenden Werthe schon ihren kleinsten Werth erhalten hat.

\indent In beiden Fällen ist man zu gewissen End-Werthen gelangt, welche der letzten Partial-Aufgabe genügen, und es fragt sich nun, wie man diese Werthe zur Auflösung der Haupt-Aufgabe weiter benutzen kann. Zuvor ist jedoch noch zu bemerken, dass in dem ersten Falle, wo die Natur der Aufgabe es mit sich bringt, dass man das angegebene Verfahren bis zu dem letzten Schritte verfolgen muss, eben in Bezug auf diesen letzten Schritt das Verfahren — wenn auch an sich dasselbe bleibend — doch in seiner Darstellung etwas anders aussehen wird. Bevor man nämlich zur Lösung der letzten Aufgabe schreitet, wo man also \(n-1\) Gleichungen und 2 Ungleichungen hat für die Grössen, deren Minimalwerthe man sucht, hat man zu erwägen, dass nunmehr die Aenderung des Werthen-Systems nur noch in einer einzigen Weise ge-
\par\vfill\noindent\hfill60\textsuperscript{*}
\clearpage\SourceLeaf{483}\ArithmeticHead{476}{L}{GEOMETRIE. NACHLASS.}
\noindent schehen kann, da durch die Aenderung Eines Werthes die aller übrigen schon bedingt ist. Die Frage nach der Art und Weise der Aenderung des Werthen-Systems, wie sie bei allen vorhergehenden Schritten auftrat, ist hier also überflüssig, und es handelt sich hier nur um die Grösse dieser Aenderung, und diese ergiebt sich daraus, dass das zugehörige letzte \(\lambda\), welches eine Funktion derselben ist, Null werden muss, wenn nicht schon vorher die Aenderung den Punkt erreicht, wo die letzte übriggebliebene Ungleichung aufhört erfüllt zu werden. In beiden Fällen erhält \(\lambda\) einen bestimmten Werth, und die Werthe, welche die vorhergehende Minimal-Gleichung erfüllen, sind demnach gefunden.

\indent Die Benutzung dieser Werthe zur Lösung der Haupt-Aufgabe geschieht nun in folgender Weise. Das Erfülltsein der letzten Minimal-Gleichung hat für die ihr vorhergehende die Bedeutung: dass sie die Art und Weise angiebt, wie man die in der vorhergehenden substituirten bestimmten Werthe verändern muss, um sie am schnellsten abnehmen zu lassen. Um sie nun zu einem wirklichen Minimum zu machen, brauchen wir nur die Werthe wirklich in der angegebenen Weise so weit zu ändern, bis entweder die entsprechende Grösse \(\lambda\) zu 0 wird oder die überzählige positiv gelassene Ungleichheit aufhört erfüllt zu sein. Die hierdurch erhaltenen Werthe geben dann an, in welcher Weise das in der vorhergehenden Minimal-Gleichung substituirte Werthen-System geändert werden muss, um sie am schnellsten abnehmen zu lassen, wodurch man in den Stand gesetzt wird, auch sie zu einem wirklichen Minimum zu machen; und so kann man rückwärtsgehend Eine Minimal-Gleichung nach der andern zu einem wirklichen oder relativen Minimum machen, bis man endlich auch die Haupt-Gleichung
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent zu einem solchen gemacht hat.

\indent Die Aufgabe ist gelöst, wenn bei zunehmender Aenderung der Werthe \(x_1,.\ .\ .,x_n\) die Variation von \(R^2\) Null wird; sie ist dagegen noch nicht erledigt, wenn die Aenderung des Werthen-Systems durch das Nullwerden Einer oder mehrerer der vorhin positiv gelassenen \(m-n\) Ungleichungen aufgehalten wird. In diesem Falle ist das ganze bis dahin beschriebene Verfahren noch einmal in Bezug auf die jetzt Null gewordenen Ungleichungen zu wiederholen.
\clearpage\SourceLeaf{484}\ArithmeticHead{477}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent Man sucht wieder die Richtung, in der man das neue Werthen-System ändern muss, um \(R^2\) am schnellsten abnehmen zu lassen, ändert dasselbe dann demgemäss, soweit es die Ungleichungen zulassen, etc. und wiederholt das Verfahren so oft, bis endlich
\[
\delta(R^2)\geqq0
\]
\noindent wird, in welchem Falle die wirklichen Minimalwerthe der Grössen \(x_1,.\ .\ .,x_n\) gefunden sind.

\begin{center}[2.]\end{center}
\indent Sind \(n\) Veränderliche vorhanden, so können nicht mehr als \(n\) Bedingungsungleichheiten wirksam sein, und dieselben als Gleichungen betrachtet geben unmittelbar die Minimalwerthe, wenn sie alle wirksam sind.

\indent Nennen wir den analytischen Ort für den Werth der Funktion von \(n\) Variabeln: einen Punkt, wenn alle \(n\) einen bestimmten Werth haben, eine Linie für \(n-1\), eine Fläche für \(n-2\), einen Raum für \(n-3\) etc., so ist in unserer Aufgabe der Punkt zu suchen, welcher einer bestimmten Combination der \(n\) Variabeln entspricht. Der Punkt ist also \textls[120]{gefunden}, wenn \(n\) Ungleichheiten wirksam sind, er ist auf einer Linie zu suchen, wenn \(n-1\) wirksam sind, auf einer Fläche, wenn \(n-2\) etc.

\indent Die Funktion, welche ein Minimum werden soll, ist die Summe der Quadrate sämmtlicher Coordinaten oder das Quadrat der Entfernung des gesuchten Punktes vom Ursprung, das Quadrat des radius vector im weiteren Sinn genommen. Sind gar keine Ungleichheiten gegeben, so ist der Ursprung selbst der gesuchte Punkt. Ist Eine wirksame Ungleichheit gegeben, so liegt der Punkt in einem Mannigfaltigen von \(n-1\) Dimensionen, und zwar so, dass er dem Ursprung möglichst nahe liegt; für 2 Wirksame in einer Mannigfaltigkeit von \(n-2\) Dimensionen etc. Jede hinzukommende wirksame Ungleichheit entfernt den Punkt vom Ursprung und beschränkt seinen Spielraum zugleich um Eine Dimension. Die ganze Schwierigkeit liegt im Aufsuchen der wirksamen Ungleichungen.

\indent [Es soll]
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2=\mathrm{Min[imum]}
\]
\noindent [sein, und] es seien [die Ungleichungen] gegeben:
\clearpage\SourceLeaf{485}\ArithmeticHead{478}{L}{GEOMETRIE. NACHLASS.}
\[
\begin{array}{@{}l@{\qquad}l@{}}
a_1'x_1+a_2'x_2+\mathinner{\cdotp\cdotp\cdotp}+b'=u';&u'\geqq0,\\
a_1''x_1+a_2''x_2+\mathinner{\cdotp\cdotp\cdotp}+b''=u'';&u''\geqq0,\\
\multicolumn{2}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .}\\
a_1^{(m)}x_1+a_2^{(m)}x_2+\mathinner{\cdotp\cdotp\cdotp}+b^{(m)}=u^{(m)};&u^{(m)}\geqq0,
\end{array}
\]
\noindent wobei wir voraussetzen, dass alle linearen Gleichungen \(u',u'',.\ .\ .\) auf die Form gebracht sind, dass die Summe der Quadrate ihrer Coefficienten \(=1\) ist. Dann ist das Verfahren folgendes:

\indent Man sucht zuerst ein System von Werthen der \(x_1,x_2,.\ .\ .\), welches \(n\) von den Ungleichungen zu 0 macht und die übrigen \(m-n\) positiv. Dann bekommt man \(x_1,x_2,.\ .\ .\) als Funktionen von \(u',.\ .\ .,u^{(n)}\) und zwar, worin letztere \(=0\) gesetzt sind. Substituirt man diese Funktionen in \(u^{(n+1)},.\ .\ .,u^{(m)}\), so hat man
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)&\left\{\begin{array}{@{}r@{}l@{}}
u^{(n+1)}={}&A_1'u'+A_2'u''+\mathinner{\cdotp\cdotp\cdotp}+A_n'u^{(n)}+C',\\
u^{(n+2)}={}&A_1''u'+A_2''u''+\mathinner{\cdotp\cdotp\cdotp}+A_n''u^{(n)}+C'',\\
\multicolumn{2}{c}{.\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .}\\
u^{(m)}={}&A_1^{(m-n)}u'+A_2^{(m-n)}u''+\mathinner{\cdotp\cdotp\cdotp}+A_n^{(m-n)}u^{(n)}+C^{(m-n)},
\end{array}\right.
\end{array}
\]
\noindent worin also, nachdem die Werthe \(u',.\ .\ .,u^{(n)}\) gleich 0 gesetzt sind, nur die Constanten \(C',.\ .\ .,C^{(m-n)}\) bleiben, welche dann nach der obigen Voraussetzung positive Grössen sein sollen. Diesem Werthen-System entspricht dann ein Punkt, welcher in dem von sämmtlichen Ungleichungen abgegrenzten Spielraume liegt, und zwar in der Begrenzung desselben. Den Ungleichungen genügt er demnach, aber im Allgemeinen noch nicht der Bedingung: dass das Quadrat seines Abstandes vom Ursprung der Coordinaten ein Minimum sei. Es kann vielmehr andere Punkte der Begrenzung geben, welche ebenfalls \(n\) von den Ungleichungen gleich 0 und die übrigen positiv machen, dabei aber dem Ursprung näher liegen. Solchen Punkten entsprechen aber Systeme von Werthen der Grössen \(x_1,.\ .\ .,x_n\), welche nicht mehr sämmtliche \(u',.\ .\ .\ u^{(n)}\) zu 0 machen; es werden vielmehr einige von ihnen unwirksam d. h. positiv, und an ihrer Stelle ebensoviele der \(u^{(n+1)},.\ .\ .,u^{(m)}\) zu 0 werden.

\indent Um nun von unserem durch die \(n\) Gleichungen \([u'=0,.\ .\ .,u^{(n)}=0]\) fixirten Ausgangspunkte, den wir als Durchschnittspunkt von \(n\) Mannigfaltigkeiten von \(n-1\) Dimensionen vorstellen, zu solchen näher liegenden Punkten zu gelangen, müssen wir dem Punkte \([x_1,.\ .\ .,x_n]\) eine gewisse Beweglichkeit einräumen, d. h. den Grössen \(u',.\ .\ .,u^{(n)}\), deren Funktion seine Lage ist, eine
\clearpage\SourceLeaf{486}\ArithmeticHead{479}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent gewisse Veränderlichkeit von ihrem augenblicklichen Werthe 0 aus nach der positiven Seite hin. Um aber gleich die wirksamste Ortsveränderung mit ihm vorzunehmen, d. h. diejenige, mittelst welcher er sich innerhalb der ihm auferlegten Beschränkungen am schnellsten dem Ursprung der Coordinaten nähert, bilden wir zunächst aus den Formeln \(u',u'',.\ .\ .,u^{(n)}\) einen Ausdruck für den radius vector unseres Punktes oder für die Summe
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent und erhalten daraus
\[
\begin{array}{@{}l@{\qquad}l@{}}
(2)&\left\{\begin{array}{@{}r@{}l@{}}
x_1={}&k_1+\alpha_1'u'+\alpha_1''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_1^{(n)}u^{(n)},\\
x_2={}&k_2+\alpha_2'u'+\alpha_2''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_2^{(n)}u^{(n)},\\
\multicolumn{2}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .}\\
x_n={}&k_n+\alpha_n'u'+\alpha_n''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_n^{(n)}u^{(n)}.
\end{array}\right.
\end{array}
\]
\indent Wir untersuchen jetzt, wie die Summe der Quadrate dieser Ausdrücke:
\[
R^2=x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent am schnellsten zu verkleinern ist, d. h. welche von den Grössen \(u',.\ .\ .,u^{(n)}\) wir veränderlich annehmen müssen, um der Variation
\[
\delta(R^2)
\]
\noindent den grössten negativen Werth zu ertheilen. Stellen wir also in der vollständigen Variation die mit \(\delta u',\delta u'',.\ .\ .\) multiplicirten Glieder resp. zusammen, so haben wir nur nach den Factoren derselben zu sehen:
\[
\delta(R^2)=A\delta u'+B\delta u''+\mathinner{\cdotp\cdotp\cdotp}+L\delta u^{(n)}.
\]
\noindent Hat zum Beispiel der Factor \(L\) den grössten negativen Werth, so wissen wir, dass eine Aenderung von \(u^{(n)}\) den Punkt am schnellsten dem Coordinaten-Ursprung nähert. Wir geben also der Grösse \(u^{(n)}\) einen von 0 verschiedenen Werth und lassen denselben so lange zunehmen, bis in Einer der Gleichungen (1) das Glied \(A_nu^{(n)}\) einen ebenso grossen negativen Werth erhält, als das positive Glied \(C\); oder wenn dies nicht der Fall ist, bis der Factor \(L\) durch diese Aenderung aufhört, negativ zu sein, in welchem letztern Falle der gesuchte Punkt gefunden ist. Im ersteren Fall setzt man diejenige der Gleichungen (1), welche 0 wird, an die Stelle von \(u^{(n)}\), welche letztere nunmehr
\clearpage\SourceLeaf{487}\ArithmeticHead{480}{L}{GEOMETRIE. NACHLASS.}
\noindent als unwirksam wegzustreichen ist. Mit den übrigen \(m-1\) Ungleichungen setzt man nun das Verfahren in derselben Weise fort, und zwar so lange, bis in dem Ausdruck \(\delta(R^2)\) sämmtliche Coefficienten positiv.

\indent Mittelst der übrig bleibenden Gleichungen kann man dann ebenso viele \(x,.\ .\ .\) aus der Minimal-Gleichung eliminiren und dann nach den gewöhnlichen Regeln verfahren. Man sucht ein Werthen-System, welches \(n\) von den Ungleichheiten zu 0, die übrigen \(m-n\) positiv macht — wir nennen diese Werthe \(k_1,k_2,.\ .\ .,k_n\) —, und bestimmt dann durch Variation der Grösse \(R^2\) diejenige Aenderung des Werthen-Systems, welche \(R^2\) am schnellsten vermindert, d. h. die kleinste Aenderung des Werthen-Systems, welche eine bestimmte Abnahme der Grösse \(R^2\) um \(\lambda\) bewirkt. Als Maass der Aenderung des Werthen-Systems nehmen wir dabei
\[
\sqrt{\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}}.
\]
\noindent Wir haben also in dem Ausdruck
\[
2\{x_1\delta x_1+x_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}\}
\]
\noindent für \(x_1,x_2,.\ .\ .\) die Werthe \(k_1,k_2,.\ .\ .\) zu setzen und ihn dann \(=-[2]\lambda_1\) zu setzen:
\[
\begin{array}{@{}l@{\qquad}l@{}}(3)&k_1\delta x_1+k_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_1.\end{array}
\]
\noindent Ferner soll sein
\[
\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}.
\]
\noindent Um die Aenderung des Werthen-Systems \(\delta x_1,\delta x_2,.\ .\ .\) zu finden, welche diese Quadratsumme am schnellsten vermindert, oder die kleinste Aenderung derselben, welche eine bestimmte Verminderung \(\lambda_2\) bewirkt, haben wir wieder
\[
\delta x_1\delta^2x_1+\delta x_2\delta^2x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_2
\]
\noindent und
\[
\delta^2x_1^2+\delta^2x_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}.
\]
\noindent Ferner haben wir durch Variation der Gleichung (3):
\[
k_1\delta^2x_1+k_2\delta^2x_2+\mathinner{\cdotp\cdotp\cdotp}=0.
\]
\noindent Wenn wir dann in der Gleichung (3) für \(\delta x_1,.\ .\ .\) ihre Werthe in \(\delta u_1,.\ .\ .\)
\clearpage\SourceLeaf{488}\ArithmeticHead{481}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent ausgedrückt setzen:
\[
-\lambda_1=K_1\delta u_1+K_2\delta u_2+\mathinner{\cdotp\cdotp\cdotp}+K_n\delta u_n,
\]
\noindent so wird der grösste positive Coefficient \(K_n\) entscheiden, welche Grösse \(u_n\) durch ihre Aenderung zur Verminderung der ursprünglichen Function am meisten beiträgt. Wir ändern deshalb diese, d. h. wir setzen \(u_n>0\) statt \(u_n=0\), und behalten also noch \(n-1\) Gleichungen \(u=0\) übrig, mithin auch
\[
\delta u_1\geqq0,\ \delta u_2\geqq0,\ .\ .\ .,\ \delta u_{n-1}\geqq0.
\]
\noindent Bezeichnen wir \(\delta^2x=\delta(\delta x)\) mit \(\xi\), so soll:
\[
\begin{gathered}
\xi_1\delta x_1+\xi_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_2;\\
\xi_1^2+\xi_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}
\end{gathered}
\]
\noindent [sein].

\begingroup\small
\begin{center}\bfseries BEMERKUNG.\end{center}
\indent Daß \textsc{Gauss} sich mit »Mannigfaltigkeiten von mehr als zwei Dimensionen« beschäftigt hat, zeigt eine Andeutung am Schluss der Selbstanzeige der \textit{Theoria residuorum biquadraticorum, commentatio secunda} vom 23. April 1831, Werke II, S. 178, und bestätigt ein Bericht von \textsc{Sartorius v. Waltershausen} über ein Gespräch mit \textsc{Gauss}, das zwischen 1847 und 1855 stattgefunden hat. »Wir können uns, sagte er, etwa in Wesen hineindenken, die sich nur zweier Dimensionen bewußt sind; höher über uns stehende würden vielleicht in ähnlicher Weise auf uns herabblicken, und er habe, fuhr er scherzend fort, gewisse Probleme hier zur Seite gelegt, die er in einem höhern Zustand später geometrisch zu behandeln gedächte« (\textsc{Gauss} zum Gedächtnis, Leipzig 1856, S. 81). Daß diese Gedanken auf eine frühe Zeit zurückgehen, wird durch einen Brief \textsc{Wachters} an \textsc{Gauss} vom 12. Dezember 1816 wahrscheinlich gemacht, der eine zwischen beiden Männern im April 1816 stattgehabte Unterhaltung widerspiegelt. \textsc{Wachter} schreibt\footnote{Siehe P. \textsc{Stäckel}, \textit{F. L. Wachter}, Mathematische Annalen \textbf{54}, 1901, S. 49, wo S. 61—69 der ganze Brief veröffentlicht ist. Werke VIII, S. 175 sind nur die auf die anti-Euklidische Geometrie bezüglichen Stellen abgedruckt.}:

\indent »Vor kurzem suchte ich die Construction des Fundamentalkörpers, (das, was der Würfel für den Raum von 3 Dimensionen) allgemein für einen Raum von beliebig vielen Dimensionen. Ich fand, daß dieses, \textls[120]{wofern eine gewisse Schlußart richtig ist}, mit der Zahl der rechten Winkel um einen Punkt in der Ebene zusammenhänge, daß nämlich der Raum \(n\) Dimensionen haben würde, wenn die Summe der rechten Winkel um einen Punkt herum \(=2^{n-1}\), und daß dann die Zahl der \textls[120]{Ecken} des Fundamentalkörpers in diesem Raum von \(n\) Dimens[ionen] durch \(2^n\), die Zahl der Begränzungen der ersten Art von der Dimension \((n-1)\) für jede Ecke durch \(n\), und die Zahl derselben, der Gränzkörper von der Dim[ension] \((n-1)\), für den ganzen Körper durch \(2n\), die Zahl der Begränzungen\begingroup\makeatletter\def\@makefnmark{\hbox{\normalfont\@thefnmark}}\makeatother\GaussNewcommand{\thefootnote}{[**)]}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In der Handschrift steht \textls[120]{Berührungen}.]}\endgroup\ der zweiten Art von der Dim[ension] \((n-2)\) durch \(4n\), sein körperlicher Inhalt, wenn die Seite \(L\), durch \(L^n\), und seine Diagonale durch \(L\sqrt{n}\) gegeben werde. —
\par\vfill\noindent X1.\hfill61
\clearpage\SourceLeaf{489}\ArithmeticHead{482}{L}{GEOMETRIE. NACHLASS.}
\noindent Von einer andern Seite läßt sich zeigen: daß \textls[120]{wenn es möglich, daß eine gerade Linie Zweige habe}, sie derselben unendlich viele, und \textls[120]{auch der Raum unendlich viele Dimensionen} haben würde. Auf \textls[120]{gewisse Weise} könnte man sagen, daß auch in Ihrer, der anti-euklidischen Geometrie, der Raum unendlich viele Dimensionen habe, die aber alle wieder im unendlichen liegen. Nämlich es sei \(BAC\) ein rechter Winkel, \(AD\) die Constante für das rechtwinklichte asymptotische Dreieck, dessen anderer Winkel \(=45^0\); der rechte Winkel \(BAC\) werde durch \(AD\) halbiert, dann ließe sich dieselbe Construction durch \(DE,EF\) u.s.w. an den Punkten \(D,E,F\) u.s.w. wiederholen, ohne daß die Linie \(AC\) jemals erreicht würde, — und dieses auf analoge Art räumlich gedacht gäbe innerhalb des von drei rechtwinklichten Ebenen begränzten Raumes körperliche Ecken, welche zuerst durch 3 Ebenen von \(45^0\) Oeffnung begränzt, der Reihe nach durch eben so viel Körper von der Dimension 3, 4, 5 u.s.w. bis \(\infty\), begränzt gedacht werden könnten.«

\indent Auch der Brief von \textsc{Gauss} an \textsc{Grassmann} vom 14. Dezember 1844 (siehe oben S. 436) ist in diesem Zusammenhang zu erwähnen; sagt doch \textsc{Gauss} darin, dass \textsc{Grassmanns} Tendenzen teilweise denjenigen Wegen begegneten, auf denen er selbst nun seit fast einem halben Jahrhundert gewandelt sei, und bezeichnet er als ein Zeugnis für diese Bestrebungen die oben erwähnte Selbstanzeige vom Jahre 1831. Man vgl. hierzu auch noch die Andeutungen im art. 5. der \textit{Beiträge zur Theorie der algebraischen Gleichungen} vom Jahre 1849, Werke III, S. 79\footnote{Die von \textsc{Gauss} begehrte Lehre von den »nach der Stetigkeit zusammenhängenden Größencombinationen« hat \textsc{Riemann} in dem Habilitationsvortrag vom 10. Juni 1854 begründet, \textsc{Riemanns} Werke, 2. Aufl., S. 272. Bei der Entwicklung des Begriffs mehrfach ausgedehnter Größen verweist \textsc{Riemann} (a. a. O. S. 273 ausdrücklich auf die oben im Text genannten Veröffentlichungen von \textsc{Gauss}.}.

\indent Eine weitere, ausgiebigere Quelle ist A. \textsc{Ritter} (1826—1908), der von Michaelis 1850 bis 1853 in Göttingen studiert hat und 1853 unter \textsc{Gauss} mit einer Abhandlung \textit{Ueber das Princip des kleinsten Zwanges} promoviert worden ist. Daß die unter [I.] abgedruckten, den siebenten Abschnitt der Dissertation bildenden Ausführungen auf Anregungen von \textsc{Gauss} zurückgehen, würde nur den Wert einer Vermutung haben, wenn nicht der auf der Bibliothek der Technischen Hochschule zu Aachen aufbewahrte handschriftliche Nachlaß \textsc{Ritters} die Ausarbeitung einer Vorlesung über die Methode der kleinsten Quadrate enthielte, die dieser im Wintersemester 1850/51 bei \textsc{Gauss} gehört hat. Den Schluß der Handschrift bildet nämlich die unter [II.] abgedruckte Notiz, die, wie es scheint, den Inhalt der beiden letzten Vortragstunden wiedergibt.

\indent Ob \textsc{Ritter} die Gedanken von \textsc{Gauss} überall richtig aufgefasst hat, muß dahingestellt bleiben; immerhin macht gerade die Stelle, die sich auf Mannigfaltigkeiten von \(n\) Dimensionen bezieht, einen Vertrauen erweckenden Eindruck. Die Behandlung des Minimumsproblems ist in verschiedener Beziehung unvollständig. Es genüge hier zu bemerken, daß man nicht immer Punkte finden kann, für die \(n\) der Ausdrücke \(u_1,.\ .\ .,u_m\) verschwinden, während gleichzeitig die andern \(m-n\) positiv ausfallen. Zum Beispiel verschwinden für \(n=3\) und \(m=8\), wenn es sich um das Innere eines von acht Dreiecken begrenzten Achtflächers handelt, in jeder der sechs Ecken vier der Ausdrücke \(u_1,.\ .\ .,u_8\). Im übrigen vergleiche man den in der zweiten Abteilung dieses Bandes abgedruckten Aufsatz »\textsc{Gauss} als Geometer«.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\endgroup

\clearpage\SourceLeaf{490}\NoSourceHead
\pdfbookmark[1]{Nachbildung des Tagebuchs (Notizenjournals)}{orig-diary-facsimile-title}
\vspace*{0.26\textheight}
\begin{center}
{\Large\textls[180]{NACHBILDUNG}\\[5pt]\textls[180]{DES TAGEBUCHS}}\par
\medskip
{\large (NOTIZENJOURNALS)}\par
\medskip
VON\par
\medskip
{\Large\textls[180]{C. F. GAUSS}}\par
\medskip
1796 MART. 30 — 1814 JUL. 9
\end{center}
\vfill
\noindent{\footnotesize C F Gauss Werke Band X1}

\clearpage\SourceLeaf{492}\NoSourceHead
\begingroup\itshape
\begin{center}1796\end{center}
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{Principia quibus innititur sectio circuli,}\\
\hspace*{2em}\underline{ac divisibilitas eiusdem geometrica in}\\
\hspace*{2em}\underline{septendecim partes} \&c.\hfill Mart 30\quad Brunsv.

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{Numerorum primorum non omnes}\\
\hspace*{2em}\underline{numeros infra ipsos residua quadratica}\\
\hspace*{2em}\underline{esse posse demonstratione munitum.}
\begin{flushright}Apr. 8.\quad Ibid.\end{flushright}

\noindent\underline{Formulae pro cosinibus angulorum periphe}\\
\hspace*{2em}\underline{riae submultiplorum expressionem gene-}\\
\hspace*{2em}\underline{raliorem \rlap{\raisebox{1.1ex}[2ex][0pt]{\scriptsize non}}admittent nisi in duab. periodis}
\begin{flushright}Apr. 12.\quad Ibid\end{flushright}

\noindent\makebox[1.2em][l]{\tikz[baseline=-.1ex,x=1ex,y=1ex]{\draw[line width=.45pt] (0,0)--(.45,.55)--(.45,1.15); \draw[line width=.45pt] (.45,.55)--(1.05,.2);}}\underline{Amplificatio normae residuorum ad residua}\\
\hspace*{2em}\underline{et mensuras non indivisibiles.}
\begin{flushright}Apr. 29\quad Gotting.\end{flushright}

\noindent Numeri cuiusvis divisibilitas varia in binos primos
\begin{flushright}Mai. 14\quad Gott\end{flushright}

\noindent\makebox[1.2em][l]{\tikz[baseline=-.1ex,x=1ex,y=1ex]{\draw[line width=.45pt] (0,0)--(.45,.55)--(.45,1.15); \draw[line width=.45pt] (.45,.55)--(1.05,.2);}}Coefficientes aequationum per radicum potestates\\
\hspace*{2em}additas facile dantur\hfill Mai. 23 Gott.

\medskip
\noindent Transformatio seriei \(1-2+8-64\,{.}\) in fractionem\\
\hspace*{2em}continuam
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.center)]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(2\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(8\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.2,-4.4) {\(12\)};
\draw (6.4,-4.9)--(8.0,-4.9);
\node[inner sep=0] at (7.2,-5.5) {\(1+\)};
\node[inner sep=0] at (9,-5.5) {\(32\)};
\draw (8.2,-6)--(9.8,-6);
\node[inner sep=0] at (9,-6.6) {\(1+\)};
\node[inner sep=0] at (11,-6.6) {\(56\)};
\draw (9.9,-7.1)--(12.1,-7.1);
\node[inner sep=0] at (11,-7.7) {\(1+128\)};
\node[anchor=west,inner sep=0] at (14,-3.8) {Mai. 24 G.};
\end{tikzpicture}
\end{center}
\[
1-1+1.3-1.3.7+1.3.7.15=
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.center)]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(1\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(6\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.4,-4.4) {\(12\)};
\draw (6.3,-4.9)--(8.5,-4.9);
\node[inner sep=0] at (7.4,-5.5) {\(1+28\)};
\node[anchor=east,inner sep=0] at (-2,-3.8) {\& aliae};
\end{tikzpicture}
\end{center}
\endgroup

\clearpage\SourceLeaf{493}\NoSourceHead
\begingroup\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\GaussNewcommand{\DiaryStet}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);\draw[line width=.6pt,dotted] ([yshift=-.3ex]t.south west)--([yshift=-.3ex]t.south east);}}
\noindent Scalam simplicem in \rlap{\raisebox{1.6ex}[2ex][0pt]{\scriptsize seriebus}}\DiaryStrike{\SourceUncertain{fractionibus}{functionibus}} variatim recurrentibus\\
\hspace*{2em}esse functionem similem secundi ordinis scalarum\\
\hspace*{2em}componentium\hfill 26 Mai.

\medskip
\noindent Comparationes infinitorum in numeris primis \&\\
\hspace*{2em}factoribus. \DiaryStrike{num.} cont.~--\hfill --\quad 31 M. G.

\medskip
\noindent Scala ubi seriei termini sunt producta vel adeò functiones\\
\hspace*{2em}quaecunque terminorum quotcunque serierum\hfill 3 Iun. G.

\medskip
\noindent Formula pro summa factorum numeri cuiusvis\\
\hspace*{2em}compositi \SourceUncertain{f. gener.}{f. genis.} \(\dfrac{a^{n+1}-1}{a-1}\)\,\DiaryStrike{\SourceUncertain{propria}{struck word not readable}}\hfill 5 Iun G.

\medskip
\noindent Periodorum summa omnibus \DiaryStet{infra} modulum numeris\\
\hspace*{2em}pro elementis sumtis fact. g\=en \(\SourceUncertain{((n+1)a-na)a^{n-1}}{((x+1)a-x)a^{x-1}}\).\hfill 5 Iun. G

\medskip
\noindent Leges distributionis\quad --\,--\quad ---------\quad --\,--\,--\hfill 19 Iun G

\medskip
\noindent Factorum Summae in \SourceUncertain{Infinito}{Infinitum} \(=\frac{\pi\pi}{6}\) sum. Num.\hfill 20 Iun. G.

\medskip
\noindent\underline{\SourceUncertain{Cöpi}{Cōpi} de multiplicatoribus (in formis divisorum}\\
\underline{formm. qu.) connexis cogitare}\quad --\,--\hfill 22 Iun G

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{Nova theorematis aurei demonstratio} a priori\\
\hspace*{2em}\underline{toto \SourceUncertain{cölo}{cōlo} diversa eaque haud parum elegans}\hfill 27 Iun.

\medskip
\noindent\underline{Quaeque partitio numeri \(a\) in \SourceUncertain{tria}{trea} \SourceUncertain{\(\square\)}{\(\Delta\)} dat formam in}\\
\hspace*{2em}\underline{\SourceUncertain{tria}{trea} \(\square\) separabilem.}\hfill 3 Iul

\medskip

\medskip
\noindent\makebox[1.2em][l]{\(\ast\ast\)}\underline{\(\mathrm{E}\;\Upsilon\mathrm{PHKA}\)}\quad\underline{num.}\ \(=\Delta+\Delta+\Delta\).\ --\,--\hfill 10 Iul. Gött

\medskip
\noindent\underline{Determinatio Euleriana formarum in quibus numeri compo}\\
\underline{siti plus unâ vice continentur}

\medskip
\noindent Principia componendi scalas serierum variatim recurrentium\\
\hspace*{\fill}16 Iul. Gött.

\medskip
\noindent Methodus Euleriana pro demonstranda relatione inter \DiaryStrike{\SourceUncertain{producta}{puncta}}\\
\hspace*{2em}rectangula sub segmentis rectarum sese secantium in \SourceUncertain{section.}{sectionib.}\\
\hspace*{2em}conicis ad \underline{omnes} curvas applicatum.\hfill 31 Iul. G.
\endgroup

\clearpage\SourceLeaf{494}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{\(a^{2^n\mp1\,(\SourceUncertain{p}{P})}\equiv1\) semper solvere in \SourceUncertain{potestate}{potestati}}.\hfill Aug 3\quad \SourceUncertain{Gött}{Gott}

\medskip
\noindent\underline{Rationem theorematis aurei quomodo \SourceUncertain{\DiaryStrike{altius}}{altius, alter} profun}\\
\llap{\smash{\rule[-2.3\baselineskip]{.6pt}{3.1\baselineskip}\hspace{1.5pt}\rule[-2.3\baselineskip]{.6pt}{3.1\baselineskip}}\hspace{.8em}}\underline{dius perscrutari \SourceUncertain{oporteat}{oportiat} perspexi et ad hoc accingor}\\
\underline{supra \SourceUncertain{\DiaryStrike{primum}}{primum, primam} quadraticas aequationes egredi cona}\\
\underline{tus. Inventio formularum \SourceUncertain{qui}{quae} semper per \SourceUncertain{\DiaryStrike{pr}}{pr, per} primos:}\\
\underline{\({}^n\!\surd1\) (numerice) dividi possunt.}\hfill Aug.\ 13\quad Ibid.

\medskip
\noindent Obiter \((a+b\surd-1)^{m+n\surd-1}\) evolutum\hfill\textemdash.\,14

\medskip
\noindent\underline{Rei summa iamiam intellecta. Restat ut singu}\hfill\textemdash\ 16. G.\\
\hspace*{6em}\underline{la muniantur}

\medskip
\noindent\underline{\((a^p)\equiv(a)\) mod.\ \(p\). , \(a\) radix aequationis cuiusvis}\\
\hspace*{2em}\underline{quomodocunque irrationalis.}\hfill \SourceUncertain{18:}{18.}

\medskip
\noindent Si \underline{\(P,Q\) functio\rlap{\raisebox{-1.5ex}[0pt][0pt]{\scriptsize nes}} alg.\ Quantitatis indeterminatae fuerint inc.}\\
\hspace*{2em}\underline{Datur \(tP+uQ=1\) \DiaryStrike{tum} in algebra tum specia}\hfill 19 G\\
\makebox[2em][l]{-\,\(\cdot\)}\underline{ta tum numerica}.

\medskip
\noindent Exprimuntur potestates radicum aequationis propositae\\
\hspace*{4em}aggregatae per coefficientes aequationis lege perquam\\
\hspace*{4em}simplici. {\footnotesize(cum aliis quibusdam geometr.\ in Exerc.)}\quad.\hfill 21. G

\noindent Summatio seriei infinitae \(1+\frac{x^n}{1\ldots n}+\frac{x^{2n}}{1\ldots 2n}\) \&c\,\SourceUncertain{/}{)}\hfill eod.

\medskip
\noindent\makebox[1.2em][l]{\(\substack{\ast\\\ast}\)}\underline{Minutiis quibusdam exceptis feliciter scopum}\\
\hspace*{1.2em}\underline{attigi scil.\ si \(p^{n}\equiv1\) (mod \(\pi\)) fore \(x^\pi-1\) compositum}\\
\hspace*{1.2em}\underline{e factoribus gradum \(n\) non excedentibus \SourceUncertain{\DiaryStrike{adeo}}{adeo, adeoq} \& proin}\\
\hspace*{1.2em}\underline{aequationem conditionalem fore solubilem.}\hfill Sept.\ 2 G:\\
\hspace*{1.2em}vnde duas theor: aurei demonstr. deduxi.

\medskip
\noindent Numerus fractionum inaequalium quarum denominatores certum limitem\\
\hspace*{4em}non \SourceUncertain{superat}{superant} ad numerum fractionum omnium quarum num.\ aut\\
\hspace*{4em}denom.\ sint diversi infra eundem limitem in infinito ut \(6:\pi\pi\)\hfill Sept.\ 6.

\medskip
\endgroup

\clearpage\SourceLeaf{495}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent Methodus facilis inveniendi aeq: in \(y\) ex\hfill Sept. 14\\
\hspace*{2em}aeq. in \(x\) si ponatur \(x^n+ax^{n-1}+bx^{n-2}\ldotp\,\ldotp\,\ldotp=y\)

\medskip
\noindent fractiones quarum denominator continet quantitates irrationa-\\
\hspace*{2em}les (quomodocunque?) in alias transmutare\\
\hspace*{2em}ab hoc incommodo liberatas.\hfill Sept. 16

\medskip
\noindent\underline{Coefficientes aeq: auxiliariae eliminationi inservientis}\\
\hspace*{2em}\underline{ex radicibus aeq: datae determinati}\hfill eod.

\medskip
\noindent Nova methodus qua resolutionem aequationum universalem\\
\hspace*{2em}investigare forsitanque invenire licebit\hfill Sept. 17.\\
\hspace*{2em}Scil. transm: aeq: in aliam cuius radices
\[
\alpha\varrho'+\beta\varrho''+\gamma\varrho'''+\ldotp\,\ldotp\,\ldotp
\quad\text{ubi}\quad{}^n\!\surd1=\alpha,\beta\ \text{pp.}\quad\&\quad n\ \text{numerus}
\]
\hspace*{2em}aequationis gradum denotans

\medskip
\noindent\underline{In mentem mihi venit radices aeq. \(x^n-1\) ex aeq., communes}\\
\hspace*{2em}\underline{radices habentibus elicere ut adeo plerumque tantum}\\
\hspace*{2em}\underline{aequationes coefficientibus rationalibus gaudent\DiaryStrike{ibus}es}\\
\hspace*{2em}\underline{resolvi oporteat}\hfill Sept. 29 Bruns.

\medskip
\endgroup

\clearpage\SourceLeaf{496}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\underline{Aequationis \(x^p-1=0\) radices per integros}\\
\hspace*{2em}\underline{multiplicati aggregati cifram producere}\\
\hspace*{2em}\underline{non possunt.}\hfill\(\odot\)\quad Oct. 9. Brunsv.

\medskip
\noindent\underline{Quaedam sese obtulerunt de multiplicatoribus}\\
\hspace*{2em}\underline{aequationum ut certi termini eiiciantur, quae}\\
\hspace*{2em}\underline{praeclara pollicentur}\hfill\(\odot\)\quad Oct 16. Bruns.

\medskip
\noindent\underline{lex detecta: quando et demonta erit}\\
\hspace*{2em}\underline{systema ad perfectionem evexerimus}\hfill Oct 18 Brunsv.

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{Vicimus GEGAN}\hfill Oct. 21. Bruns.

\medskip
\noindent formula interpolationis elegans\hfill Nov. 25 G.

\medskip
\noindent Incepi Expressionem \(1-\dfrac1{2^\omega}+\dfrac1{3^\omega}\mathpunct{\raisebox{-1.2ex}{.}}\,\cdotp\,\cdotp\,\cdotp\) in seriem\\
\hspace*{2em}transmutare secundum potestates ipsius\\
\hspace*{2em}\(\omega\) progredientem.\hfill Nov. 26. G

\medskip
\noindent Formulae trigonometricae per series expressae
\begin{flushright}per Dec.\end{flushright}

\noindent Differentiationes generalissimae\hfill Dec. 23.

\medskip
\noindent Curvam parabolicam quadrare suscepi.\\
\hspace*{2em}cuius puncta quotcunque dantur\hfill Dec. 26.

\medskip
\noindent Demonstrationem genuinam Theorematis La Grangiani\\
\hspace*{2em}detexi\hfill Dec. 27
\endgroup

\clearpage\SourceLeaf{497}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent Curvam \shortstack[b]{lemniscatam\\\DiaryStrike{elasticam}} a
\(\displaystyle\int\frac{dx}{\surd(1-x^4}\Big)\) pendentem\\
\hspace*{2em}perscrutari cöpi\hfill Jan. 8

\medskip
\noindent Criterii Euleriani rationem sponte detexi\hfill Jan. 10.

\medskip
\noindent Integrale complet. \(\displaystyle\int\frac{dx}{{}^n\!\surd(1-x^n)}\) ad circ. quadr. reducere\\
\hspace*{2em}commentus sum.\hfill Jan. 12.

\medskip
\noindent\underline{Supplementum eximium ad polygonorum descriptio-}\\
\hspace*{2em}\underline{nem inveni. sc. si \(a,b,c,d\) sint factores primi}\\
\hspace*{2em}\underline{numeri primi \raisebox{1ex}{\(p\)} unitate truncati tunc ad polygona \(p\) laterum}\\
\hspace*{2em}\underline{nihil aliud requiri quam ut \(\underline{\underline{1^0}}\) arcus indefinitus in \(a,b,c\)}\\
\hspace*{2em}\underline{\(d\).. partes secetur \(2^0\) ut polygona \(a,b,c,d\).. laterum}\\
\hspace*{2em}\underline{describantur.}\hfill Gotting. Januar. 19

\medskip
\noindent\underline{Forma \(aa+bb+cc\) quod ad divisores}\\
\hspace*{2em}\underline{\(-bc-ac-ab\)}\\
\hspace*{2em}\underline{attinet convenit cum hac \(aa+3bb\)}\hfill Febr. 6

\medskip
\noindent Amplificatio prop. penult. p. 1. scilicet
\[
1-a+a^3-a^6+a^{10}\ldotp\,\ldotp\,\ldotp\,\ldotp\ =\qquad\text{Febr. 16}
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[anchor=north west,align=left,inner sep=0] at (-6,-1) {Unde facile\\omnes series\\ubi exp. ser. sec.\\ordinis constituunt\\transformantur};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (2,-1.1) {\(a\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1+\)};
\node[inner sep=0] at (4.6,-2.2) {\(a^2-a\)};
\draw (3.2,-2.7)--(6,-2.7);
\node[inner sep=0] at (4.1,-3.3) {\(1+\)};
\node[inner sep=0] at (6.4,-3.3) {\(a^3\)};
\draw (5.4,-3.8)--(8,-3.8);
\node[inner sep=0] at (6.4,-4.4) {\(1+\)};
\node[inner sep=0] at (9.2,-4.4) {\(a^4-a^2\)};
\draw (7.7,-4.9)--(10.7,-4.9);
\node[inner sep=0] at (8.6,-5.5) {\(1+\)};
\node[inner sep=0] at (11,-5.5) {\(a^5\)};
\draw (9.7,-6)--(13.1,-6);
\node[inner sep=0] at (11.4,-6.6) {\(1+\text{\&c.}\)};
\end{tikzpicture}
\end{center}
\endgroup

\clearpage\SourceLeaf{498}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent Formularum integralium formae
\[
\int e^{-t^a}dt\qquad\text{et}\qquad\int\frac{du}{{}^{\beta}\!\surd1+u^\gamma)}
\]
\noindent inter se comparationem institui.\hfill Mrt 2.

\medskip
\noindent Cur \DiaryStrike{plures} ad aequationem perveniatur\\
\hspace*{2em}gradus \(nn^{\underline{\underline{ti}}}\) dividendo curvam lemniscatam\\
\hspace*{2em}in \(n\) partes\quad.\kern.4em.\kern.4em\raisebox{.25ex}{\rule{.45em}{.3pt}}\kern.4em\raisebox{.25ex}{\rule{.7em}{.3pt}}\hfill Mart. 19

\medskip
\noindent A potestatibus Integr. \(\displaystyle\int\frac{dx}{\surd(1-x^4)}\)\raisebox{1.2ex}{\((0-1)\)} pendet
\[
\Sigma\left(\frac{mm+6mn+nn}{(mm+nn)^4}\right)^k
\]

\medskip
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.25pt] (0,-.65)--(.27,1.05);
\draw[line width=.25pt] (.18,-.65)--(.45,1.05);
\draw[line width=.25pt] (.37,-.65)--(.64,.95);
\draw[line width=.7pt] (-.17,.6)--(.8,.53);
\draw[line width=.7pt] (-.17,.32)--(.8,.25);
\draw[line width=.7pt] (-.17,-.12)--(.8,-.13);
}\quad Lemniscata geometrice in quinque\\
\hspace*{2em}partes dividitur\hfill Mrt. 21.
\endgroup

\clearpage\SourceLeaf{499}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\underline{Demonstrationes elegantiores pro nexu}\\
\hspace*{2em}\underline{divisorum formae \(\square-a,\ +1.\) cum \(-1,\pm2\)}\\
\hspace*{2em}\underline{inveni}\hfill Jun 17 Gotting

\medskip
\noindent\underline{Deductionem secundam theoriae polygonorum}\\
\hspace*{2em}\underline{excolui}\hfill Jul. 17 Gotting

\medskip
\noindent\underline{Per utranque methodum monstrari potest}\\
\hspace*{2em}\underline{\underline{puras} tantum aequationes solvi opor}\\
\hspace*{2em}\underline{tere.}

\medskip
\noindent\underline{Quod Oct. 1. per ind. invenimus demonstratione}\\
\hspace*{2em}\underline{munivimus}\hfill Jul. 20.
\endgroup

\clearpage\SourceLeaf{500}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (.10,-.25)--(.32,.85);
\draw[line width=.3pt] (.03,-.65)--(.09,-.45);
\draw[line width=.3pt] (.25,-.7)--(.53,.75);
\draw[line width=.8pt] (-.02,.42) .. controls (.2,.14) .. (.62,.17);
\draw[line width=.8pt] (-.10,-.19) .. controls (.2,-.42) .. (.62,-.39);
}\quad\underline{Radicum aeq. \(x^n=1\) periodi plures eandem summam habere}\\
\hspace*{2em}\underline{non possunt demonstratur}\hfill Jul. 27. Gott
\endgroup

\clearpage\SourceLeaf{501}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.6pt] ([yshift=.1ex]t.west)--([yshift=.1ex]t.east);}}
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.1,-1)--(.45,1.1);
\draw[line width=.3pt] (.12,-1)--(.64,1.12);
\draw[line width=.3pt] (.35,-.95)--(.84,1.05);
\draw[line width=.7pt] (.02,.85)--(.99,.55);
\draw[line width=.7pt] (-.01,.52)--(.96,.24);
\draw[line width=.7pt] (-.06,.2)--(.93,-.08);
}\quad Plani possibilitatem demonstravi.\hfill Jul. 28
\par\noindent\hfill Gotting.

\medskip
\noindent\underline{Quod Jul. 27. inscrips. errorem involvit: sed eo felicius}\\
\underline{nunc rem exhausimus, quoniam probare possumus nullum}\\
\underline{periodum esse posse numerum \DiaryStrike{fract} rationalem.}\hfill Aug 1

\medskip
\noindent\underline{Quomodo. periodorum numerum duplicando}\\
\hspace*{2em}\underline{signa adornare oporteat}

\medskip
\noindent\underline{Functionum primarum multitudinem per analysin}\\
\hspace*{2em}\underline{simplicissimam erui.}\hfill Aug 26

\medskip
\noindent\underline{Demonstratum, viaque ad multa maiora per intro\={d}.}\\
\hspace*{2em}\underline{Modulorum multiplicium strata}\hfill Aug. 31.

\medskip
\noindent Aug. 1. \underline{generalius ad quosvis modulos adaptatur}
\par\noindent\hfill Sept. 4.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.15,-.9)--(.55,1);
\draw[line width=.3pt] (.13,-1)--(.93,1.12);
\draw[line width=.3pt] (.03,.43)--(.5,-.85);
\draw[line width=.3pt] (.35,.6)--(.8,-.89);
\draw[line width=.7pt] (-.02,.35)--(.91,.3);
\draw[line width=.7pt] (-.12,-.35)--(.96,-.34);
}\quad\underline{Principia detexi, ad quae congruentiarum secundum}\\
\hspace*{2em}\underline{modulos multiplices resolutio ad congruentias secund}\\
\hspace*{2em}\underline{modulum linearem reducitur}\hfill Sept. 9

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (-.05,-.85)--(.25,.95);
\draw[line width=.4pt] (.24,-1)--(.55,1.1);
\draw[line width=.25pt] (.48,-1.4)--(.72,.85);
\draw[line width=.5pt] (-.02,.6)--(1,.48);
\draw[line width=.8pt] (.22,.12)--(.87,.08);
\draw[line width=.8pt] (.06,-.22)--(1.02,-.37);
}\quad\underline{Aequationes habere radices imaginarias}\\
\hspace*{2em}\underline{methodo genuina demonstratum.}\hfill Bruns. Oct.
\par\noindent\hspace*{3em}Prom. in dissert. pecul. Mense Aug. 1799:
\endgroup

\clearpage\SourceLeaf{502}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent Nova theorematis Pythagoraei Dem.\hfill Bruns. Oct. 16

\medskip
\noindent Positis
\[
l(1+x)=\varphi'x;\qquad l(1+\varphi'x)=\varphi''x;\qquad l(1+\varphi''x)=\varphi'''x
\]
\noindent\&c. erit \(\displaystyle\varphi^i x={}^3\!\surd\frac1{\frac32 i}\quad+\)\hfill Brunsv. Apr.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (-.08,-.8)--(.27,.88);
\draw[line width=.3pt] (.13,-.85)--(.48,.94);
\draw[line width=.25pt] (.34,-.85)--(.8,1.15);
\draw[line width=.3pt] (.55,-.86)--(1.04,1.15);
\draw[line width=.25pt] (.8,-.75)--(1.3,1.18);
\draw[line width=.6pt] (-.02,.85)--(1.19,.82);
\draw[line width=.7pt] (.05,.53)--(1.3,.52);
\draw[line width=.8pt] (.03,.19)--(1.2,.18);
\draw[line width=.7pt] (-.04,-.13)--(1.26,-.07);
\draw[line width=.8pt] (-.24,-.46)--(1.35,-.44);
}\quad\underline{Classes dari in quavis ordine; hincque}\\
\hspace*{2em}\underline{numerorum in terna quadrata discerpibilitas}\\
\hspace*{2em}\underline{ad theoriam solidam reducta}\hfill Brunsv. Apr.

\medskip
\noindent Demonstrationem genuinam compositionis virium\\
\hspace*{2em}eruimus\hfill Gotting. Mai.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (.1,-.55)--(.28,.85);
\draw[line width=.25pt] (.4,-.65)--(.62,.82);
\draw[line width=.6pt] (.06,.18)--(.92,-.01);
\draw[line width=.6pt] (-.08,-.26)--(.9,-.48);
}\quad Calculus probabilitatis contra La Place defensus
\par\noindent\hfill Gott. Jun 17.
\endgroup

\clearpage\SourceLeaf{503}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent Problema eliminationis ita solutum ut nihil\\
\hspace*{2em}amplius desiderari possit.\hfill Gott. Jun.

\medskip
\noindent Varia elegantiuscula circa attractione\raisebox{-.45ex}{m}\\
\hspace*{2em}sphaerae

\medskip
\[
\begin{aligned}
&1+\frac19\frac{1\,.\,3}{4\,.\,4}+\frac1{81}\frac{1\,.\,3\,.\,5\,.\,7}{4\,.\,4\,.\,8\,.\,8}
+\frac1{729}\frac{1\,.\,3\,.\,5\,.\,7\,.\,9\,.\,11}{4\,.\,4\,.\,8\,.\,8\,.\,12\,.\,12}\ .\,.\,.\,.\ =\\
&\qquad1{,}02220\ .\,.\,.\ =\frac{1{,}3110\ .\,.}{3{,}1415\ .\,.}\surd6
\end{aligned}
\]
\par\noindent\hfill Jul

\medskip
\[
\begin{aligned}
\mathit{Arc.\,sin.\,lem.}\,\mathit{sin}\,\varphi
&=\frac\varpi\pi\varphi\\
&\quad+\left(\frac\varpi\pi-\frac2\varpi\right)\mathit{sin}\,2\varphi\\
&\quad+\biggl(\frac{11}2\frac\varpi\pi-\frac{12}\varpi\quad\mathit{sin}\,4\varphi
\end{aligned}
\]

\medskip
\[
\begin{aligned}
\mathit{sin}^{5}&=0{,}4775031\ .\,.\quad\mathit{sin}\ -\\
&\quad+0{,}03
\end{aligned}
\]
\endgroup

\clearpage\SourceLeaf{504}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.45pt] (0,-.9)..controls(-.2,-.65)and(.05,.3)..(.45,1.5);
\draw[line width=.45pt] (.23,-.65)--(.76,1.65);
\draw[line width=.55pt] (-.1,.65)--(.8,-.18);
\draw[line width=.55pt] (-.1,.28)--(.7,-.48);
}\quad De lemniscata, elegantissima omnes exspectationes\\
\hspace*{2em}superantia acquisivimus et quidem\\
\hspace*{2em}per methodos quae campum prorsus\\
\hspace*{2em}novum nobis aperiunt.\hfill Gott. Jul.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.45pt] (.2,-.4)--(.33,.53);
\draw[line width=.5pt] (0,.22)--(.53,-.14);
\draw[line width=.5pt] (0,-.13)--(.46,.24);
}\quad Solutio problematis ballistici\hfill Gott Jul

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.1,-.35)--(.36,.45);\draw[line width=.3pt] (.28,-.38)--(.56,.48);
\draw[line width=.4pt] (0,.2)--(.6,.04);\draw[line width=.4pt] (0,-.03)--(.59,-.16);
}\quad Cometarum theoriam perfectiorem reddidi\hfill Gott \shortstack{J\\ul}

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.6pt] (-.05,-.5)--(.39,.75);\draw[line width=.6pt] (.22,-.42)--(.7,.65);
\draw[line width=.8pt] (-.1,.29)--(.85,.02);\draw[line width=.8pt] (-.1,-.02)--(.83,-.18);
}\quad Formas superiores considerare coepimus
\par\noindent\hfill Br. Febr. 14
\par\noindent\hfill\raisebox{.2ex}{\scriptsize 1799}

\medskip
\noindent Formulas novas \underline{exactas} pro parallaxi\\
\hspace*{2em}eruimus\quad
\tikz[baseline=.1ex,x=1em,y=1em]{\draw[line width=.5pt] (0,0)..controls(3,.25)and(6,-.45)..(8,.3);}
\quad Br. Apr. 8

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.05,-.5)--(.42,.58);\draw[line width=.3pt] (.2,-.48)--(.68,.62);
\draw[line width=.4pt] (-.06,.16)--(.65,.23);\draw[line width=.4pt] (-.1,-.06)--(.67,-.02);
}\quad Terminum medium arithmetico-geometricum\\
\hspace*{2em}inter \(1\) et \(\surd2\) esse \(=\frac\pi\varpi\) usque\\
ad figuram undecimam comprobavimus, qua re\\
demonstrata prorsus novus campus in analysi\\
certo aperietur\hfill Br. Mai 30.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.4pt] (.07,-.35)--(.34,.5);\draw[line width=.4pt] (.24,-.37)--(.53,.52);
\draw[line width=.6pt] (-.02,.23)--(.62,.08);\draw[line width=.6pt] (-.03,-.01)--(.6,-.13);
}\quad In principiis Geometriae egregios progressus\\
\hspace*{2em}fecimus\hfill Br. Sept.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.12,-.3)--(.24,.4);\draw[line width=.3pt] (.29,-.32)--(.41,.4);
\draw[line width=.4pt] (.02,.16)--(.58,.12);\draw[line width=.4pt] (.02,-.03)--(.6,-.05);
}\quad Circa terminos medios arithmetico-geometricos\\
\hspace*{2em}multa nova deteximus.\hfill Br. Novemb.
\endgroup

\clearpage\SourceLeaf{505}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryCancelFive}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.5pt] ([xshift=-.05em,yshift=.65ex]t.south west)--([xshift=.08em,yshift=-.4ex]t.north east);\draw[line width=.5pt] ([xshift=.1em,yshift=-.4ex]t.north west)--([xshift=-.05em,yshift=.1ex]t.south east);}}
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.1,-.4)--(.31,.48);\draw[line width=.3pt] (.3,-.42)--(.51,.46);
\draw[line width=.4pt] (0,.25)--(.65,.17);\draw[line width=.4pt] (0,.03)--(.61,-.02);
}\quad\DiaryCancelFive{Qu} Medium arithmetico-geometricum tamquam\\
\hspace*{2em}quotientem duarum functionum transscendentium\\
\hspace*{2em}repraesentabile\DiaryCancelFive{m} esse iam pridem inveneramus:\\
\hspace*{2em}nunc alteram harum functionum. ad quantitates\\
\hspace*{2em}integrales reducibilem esse deteximus.\hfill Helmst.
\par\noindent\hfill Dec. 14

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.05,-.6)--(.2,.65);\draw[line width=.3pt] (.17,-.5)--(.43,.68);\draw[line width=.3pt] (.35,-.45)--(.63,.61);
\draw[line width=.6pt] (-.1,.39)--(.82,.31);\draw[line width=.6pt] (-.11,.15)--(.78,.09);\draw[line width=.6pt] (-.1,-.07)--(.77,-.12);
}\quad Medium Arithmetico-Geometricum ipsum est quantitas\\
\hspace*{2em}integralis\quad\tikz[baseline=(t.base)]{
\node[inner sep=0pt] (t) {\strut Dem};
\draw[line width=.4pt] ([xshift=-3em,yshift=-.1ex]t.west)..controls([xshift=-1em,yshift=.1ex]t.west)..([yshift=-.1ex]t.west)--([xshift=2em,yshift=-.1ex]t.east);
}\hfill Dec. 23

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.18,-.5)--(.2,.55);\draw[line width=.3pt] (.36,-.53)--(.42,.6);
\draw[line width=.45pt] (.04,.3)--(.67,.04);\draw[line width=.45pt] (.03,.08)--(.59,-.18);
}\quad In theoria formarum trinariarum. formas reductas\\
\hspace*{2em}assignare contigit\hfill 1800. Febr. 13

\medskip
\noindent Seriem \(a\cos A+a'\cos(A+\varphi)+a''\cos(A+2\varphi)+\text{etc.}\)\\
ad limitem convergit, si \(a,a',a''\) etc. constituunt progressionem\\
sine mutatione signi ad \(0\) continuo convergentem.\\
Demonstratum\hfill Brunov. Apr. 27.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.55pt] (.1,.7)--(-.2,-.5);\draw[line width=.55pt] (.37,.65)--(.07,-.53);\draw[line width=.55pt] (.63,.63)--(.34,-.53);\draw[line width=.55pt] (.89,.64)--(.6,-.83);\draw[line width=.55pt] (1.12,.88)--(.85,-1.03);\draw[line width=.55pt] (1.4,.92)--(1.03,-1.18);
\draw[line width=.6pt] (-.04,.74)--(1.35,.53);\draw[line width=.6pt] (-.2,.41)--(1.52,.49);\draw[line width=.6pt] (-.25,.19)--(1.33,.23);\draw[line width=.6pt] (-.3,-.05)--(1.25,-.03);\draw[line width=.6pt] (-.31,-.27)--(1.17,-.29);\draw[line width=.6pt] (-.35,-.5)--(1.25,-.58);
}\quad Theoriam quantitatum transcendentium
\[
\int\frac{dx}{\surd(1-\alpha xx)(1-\beta xx)}
\]
\noindent ad summam universalitatem perduximus
\par\noindent\hfill Brunov. Mai. 6

\medskip
\noindent\tikz[baseline=-.4ex,x=.65em,y=.65em]{
\draw[line width=.35pt] (.05,1.05)..controls(-.14,.6)and(.08,-.55)..(.07,-1.56);
\draw[line width=.35pt] (.3,1.82)..controls(.35,.5)and(.24,-.25)..(.3,-1.56);
\draw[line width=.35pt] (.67,2.48)--(.63,1.04)--(.7,-1.56);
\draw[line width=.5pt] (1.02,2.42)--(1.02,1.05)..controls(.86,.2)and(1.15,-.3)..(1.02,-1.82);
\draw[line width=.35pt] (1.51,2.43)--(1.49,1.02)..controls(1.4,.4)and(1.64,-.3)..(1.48,-1.56);
\draw[line width=.35pt] (1.9,2.05)--(1.95,1.08)--(1.88,-1.56);
\draw[line width=.4pt] (2.22,1.93)--(2.28,1.03)..controls(2.2,.3)and(2.37,-.6)..(2.18,-1.8);
\draw[line width=.35pt] (2.53,1.02)..controls(2.43,.4)and(2.55,-.25)..(2.53,-1.56);
\draw[line width=.35pt] (.2,1.78)--(2.62,1.57);\draw[line width=.4pt] (.1,1.09)..controls(.9,1.18)and(1.8,.92)..(2.51,1.06);
\draw[line width=.45pt] (-.14,.43)..controls(.9,.5)and(1.4,.66)..(2.7,.32);\draw[line width=.4pt] (-.01,.15)--(2.67,.02);
\draw[line width=.45pt] (-.15,-.37)..controls(.6,-.23)and(2,-.4)..(3.47,-.39);
\draw[line width=.4pt] (-.12,-.78)..controls(1,-.56)and(1.8,-.75)..(2.61,-.6)..controls(3,-.49)and(3.46,-.7)..(3.58,-.45);
\draw[line width=.4pt] (.17,-1.03)--(2.63,-.96);\draw[line width=.6pt] (.07,-1.56)--(2.56,-1.56)--(2.93,-1.45);
\draw[line width=.35pt] (.05,1.05)..controls(-.35,1.1)and(-.32,.43)..(.25,.43);
\draw[line width=.35pt] (2.2,1.03)..controls(2.7,1.38)and(2.76,.65)..(2.2,.72);
\draw[line width=.35pt] (1.02,1.05)..controls(1.36,.9)and(.92,.22)..(1.17,.16)..controls(1.7,.19)and(1.45,.65)..(1.03,.49);
\draw[line width=.35pt] (.07,-1.05)..controls(.07,-1.5)and(.18,-1.87)..(.47,-1.68)..controls(.83,-1.38)and(.35,-1.26)..(.3,-1.07);
\draw[line width=.35pt] (2.18,-1.3)..controls(2.35,-1.86)and(2.54,-1.58)..(2.51,-1.17)..controls(2.47,-.95)and(2.2,-1.17)..(2.18,-1.3);
}\quad Incrementum ingens huius theoriae \underline{\underline{Brunov. Mai.}} 22\\
\hspace*{2em}invenire contigit, per quod simul omnia praecedentia\\
nec non Theoria mediorum arithmetico geometricorum pulcher-\\
rime nectuntur infinitiesque augentur.
\endgroup

\clearpage\SourceLeaf{506}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryCancelSix}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.7pt] ([xshift=-.06em,yshift=.05ex]t.west)..controls([yshift=.25ex]t.center)..([xshift=.08em,yshift=-.08ex]t.east);}}
\noindent\tikz[baseline=-.25ex,x=.85em,y=.85em]{
\draw[line width=.5pt] (.15,-.65)--(.62,1.05);\draw[line width=.4pt] (.34,-.68)--(.86,1.04);\draw[line width=.4pt] (.55,-.7)--(1.03,1.03);\draw[line width=.35pt] (.78,-.65)--(1.25,1.02);\draw[line width=.4pt] (.98,-.65)--(1.36,.82);
\draw[line width=.6pt] (.19,.7)--(1.48,.56);\draw[line width=.5pt] (.13,.42)--(1.34,.33);\draw[line width=.45pt] (.13,.18)--(1.23,.04);\draw[line width=.5pt] (.09,.04)--(1.35,-.14);\draw[line width=.45pt] (.12,-.18)--(1.34,-.28);
\draw[line width=.4pt] (1.62,-.25)--(2.08,1.01);\draw[line width=.35pt] (1.66,-.64)--(2.25,1.2);\draw[line width=.35pt] (1.94,-.69)--(2.4,1.08);\draw[line width=.35pt] (2.05,-.59)--(2.54,1.16);\draw[line width=.4pt] (2.2,-.34)--(2.65,1.2);\draw[line width=.35pt] (2.28,-.23)--(2.74,1.07);
\draw[line width=.45pt] (1.8,.84)--(2.96,.46);\draw[line width=.45pt] (1.82,.5)--(2.94,.25);\draw[line width=.5pt] (1.54,.41)--(2.88,.09);\draw[line width=.6pt] (1.73,.16)--(2.89,-.09);\draw[line width=.45pt] (1.83,.07)--(2.56,-.26);
}\quad Numeratorem et denominatorem sinus lemni-\\
scatici (universalissime accepti) ad quantitates integra-\\
les reducere contigit; simul omnium functionum\\
lemniscaticarum quae excogitari possunt, evolutiones\\
in series infinitas ex principiis genuinis haustae,\\
inventum pulcherrimum sane nullique praecedentium inferius

\medskip
Praeterea iisdem diebus principia deteximus secundum\\
quae series arithmetico-geometricae interpolari debent, ita\\
ut \DiaryCancelSix{omnes} terminos in progressione data ad \DiaryCancelSix{term} indicem quem-\\
cumque rationalem pertinentes per aequationes algebraicas\\
exhibere iam in potestate sit.\hfill Mai. ult. Jun 2. 3.

\medskip
\noindent\tikz[baseline=-.3ex,x=.8em,y=.8em]{
\draw[line width=.35pt] (.02,-.65)--(.61,.65);\draw[line width=.35pt] (.12,-.65)--(.76,.69);\draw[line width=.35pt] (.32,-.6)--(.98,.67);
\draw[line width=.5pt] (.31,.65)--(1.01,-.02);\draw[line width=.45pt] (.19,.35)--(.86,-.3);\draw[line width=.45pt] (.07,.05)--(.72,-.51);
\draw[line width=.35pt] (1.22,-.55)--(1.78,.6);\draw[line width=.35pt] (1.37,-.62)--(1.94,.67);\draw[line width=.35pt] (1.57,-.58)--(2.16,.65);
\draw[line width=.5pt] (1.49,.67)--(2.06,.02);\draw[line width=.45pt] (1.38,.41)--(1.97,-.27);\draw[line width=.45pt] (1.29,.09)--(1.84,-.52);
}\quad Inter duos numeros datos \tikz[baseline=(lo.base)]{
\node[inner sep=0pt,outer sep=0pt] (lo) {\strut duo};
\node[inner sep=0pt,outer sep=0pt,anchor=south] (hi) at ([xshift=-.4em,yshift=.4ex]lo.north) {\strut ut};
\draw[line width=.5pt] ([xshift=-.03em,yshift=.05ex]lo.west)--([xshift=.12em,yshift=-.05ex]lo.east);
\draw[line width=.3pt] ([yshift=-.22ex]lo.south west)--([yshift=-.1ex]lo.south east);
\draw[line width=.5pt] ([xshift=-.04em,yshift=.1ex]hi.west)..controls([yshift=.3ex]hi.center)..([xshift=.22em,yshift=.06ex]hi.east);
} semper dantur\\
infinite multi termini medii tum arithmetico geometrici tum\\
harmonico geometrici, quorum nexum mutuum ex asse\\
perspiciendi felicitas nobis est facta.\hfill Junio 3. Brunov.

\medskip
\noindent\tikz[baseline=-.3ex,x=.7em,y=.7em]{
\draw[line width=.3pt] (.02,-.4)--(.7,.7);\draw[line width=.3pt] (.26,-.57)--(.99,.85);
\draw[line width=.45pt] (.27,.67)..controls(.4,.23)and(.62,.12)..(.83,.04);
\draw[line width=.45pt] (.04,.16)..controls(.35,-.1)and(.5,-.12)..(.75,-.15);
\draw[line width=.4pt] (0,-.03)..controls(.25,-.47)and(.48,-.41)..(.7,-.46);
}\quad Theoriam nostram iam ad Transcendentes\\
ellipticas immediate applicavimus\hfill Junio 5

\medskip
\noindent\tikz[baseline=-.3ex,x=.6em,y=.6em]{
\draw[line width=.35pt] (.12,-.5)--(.62,.62);\draw[line width=.3pt] (.3,-.54)--(.86,.64);
\draw[line width=.4pt] (.37,.55)--(1.04,.35);\draw[line width=.4pt] (.23,.27)--(.89,.11);\draw[line width=.4pt] (.11,-.04)--(.75,-.13);
}\quad Rectificatio Ellipseos tribus Modis di-\hfill Juni 10\\
versis absoluta.

\medskip
\noindent\tikz[baseline=-.3ex,x=.6em,y=.6em]{
\draw[line width=.5pt] (.24,-.5)--(.3,.79);\draw[line width=.4pt] (.42,-.57)--(.54,.74);\draw[line width=.4pt] (.59,-.7)--(.78,.62);
\draw[line width=.5pt] (0,.45)--(.81,.32);\draw[line width=.5pt] (0,.14)--(.77,.01);\draw[line width=.5pt] (.02,-.18)--(.68,-.22);
}\quad Calculum Numerico-Exponentialem omnino no-\\
vum invenimus\quad\tikz[baseline=-.3ex,x=1em,y=1ex]{
\draw[line width=.35pt] (0,.15)--(.55,.1);\draw[line width=.6pt] (1.2,.2)--(1.8,.13);\draw[line width=.4pt] (2.5,.22)--(2.82,.14);\draw[line width=.5pt] (3.6,.45)--(3.82,.05);\draw[line width=.45pt] (4.4,.4)--(4.72,.28);
}\hfill Jun 12

\medskip
\noindent Problema e calculo probabilitatis circa fractiones continuas olim\\
frustra tentatum solvimus\hfill Oct. 25
\endgroup

\clearpage\SourceLeaf{507}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryHashSeven}{\tikz[baseline=-.3ex,x=.7em,y=.7em]{\draw[line width=.4pt](.08,-.65)--(.48,.8);\draw[line width=.4pt](.48,-.7)--(.78,.85);\draw[line width=.45pt](-.05,.35)..controls(.4,.4)and(.7,.25)..(1.05,.24);\draw[line width=.45pt](-.08,.02)--(.98,-.11);}}
\noindent\begin{minipage}[t]{.15\linewidth}\vspace{0pt}
\tikz[x=.11em,y=.11em]{
\draw[line width=.4pt] (7,40)..controls(14,50)and(25,55)..(34,55)..controls(48,54)and(56,47)..(56,36)..controls(56,27)and(49,17)..(43,10)..controls(36,3)and(31,0)..(25,0)..controls(12,0)and(6,6)..(3,16)..controls(0,25)and(0,31)..(4,37);
\draw[line width=.4pt] (17,39)..controls(21,37)and(23,32)..(28,28)..controls(33,25)and(37,25)..(42,24);
\draw[line width=.4pt] (18,38)..controls(21,30)and(25,20)..(28,9);
\draw[line width=.45pt] (30,43)..controls(29,34)and(26,26)..(23,19)..controls(21,15)and(19,14)..(18,13);
\draw[line width=.4pt] (32,43)..controls(33,31)and(35,23)..(39,13);
\draw[line width=.4pt] (38,36)--(14,28);
\draw[line width=.4pt] (38,36)..controls(34,28)and(31,18)..(29,9);
\draw[line width=.4pt] (42,23)--(18,13);
\draw[line width=.65pt] (14,25)..controls(22,20)and(30,17)..(38,12);
\draw[line width=.5pt] (16,39)..controls(12,39)and(13,44)..(16,45)..controls(20,46)and(21,40)..(16,39);
\draw[line width=.45pt] (30,43)..controls(26,44)and(29,50)..(32,50)..controls(36,50)and(36,44)..(32,43)--(30,43);
\draw[line width=.45pt] (38,36)..controls(34,37)and(38,42)..(41,42)..controls(45,40)and(42,36)..(38,36);
\draw[line width=.5pt] (42,24)..controls(41,28)and(43,32)..(45,31)..controls(49,29)and(48,23)..(45,22)--(42,23)--(42,24);
\draw[line width=.5pt] (38,12)..controls(36,13)and(38,16)..(41,15)..controls(46,12)and(42,8)..(39,10)--(38,12);
\draw[line width=.55pt] (28,9)..controls(24,9)and(24,3)..(27,2)..controls(32,2)and(33,8)..(29,9)--(28,9);
\draw[line width=.5pt] (18,13)..controls(14,17)and(11,11)..(12,8)..controls(15,5)and(20,10)..(19,13)--(18,13);
\draw[line width=.6pt] (14,28)..controls(10,33)and(5,28)..(5,23)..controls(7,18)and(14,22)..(14,25)--(14,28);
}
\end{minipage}\hfill\begin{minipage}[t]{.82\linewidth}\vspace{0pt}
\noindent Nov. 30, Felix fuit dies quo multitudinem\\
classium formar binar. per triplicem methodum\\
assignare largitum est nobis puta 1) per prod. infin.
\end{minipage}
\par\noindent 2) per aggregatum infinitum, 3) per aggregatum fini-\\
tum cotangentium seu logarithm. sinuum. Brun.

\medskip
\noindent\DiaryHashSeven\quad Dec. 3. Methodum quartam \raisebox{1.15ex}{\small ex} omnibus simplicissimam\\
deteximus pro dett. negativis ex sola multit. nume-\\
ror \(\rho;\rho'\) etc. petitam si \(Ax+\rho,Ax+\rho'\) etc. sunt\\
formae lineares divisor for \(\Box+D\) \raisebox{.45ex}{.}\hfill Ibid.
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\tikz[baseline=-.25ex,x=.6em,y=.6em]{
\draw[line width=.45pt](.1,-.5)--(.75,.67);\draw[line width=.35pt](.28,-.55)--(.85,.55);\draw[line width=.45pt](.12,.55)--(.83,-.2);\draw[line width=.4pt](0,.25)--(.72,-.42);
}\quad Impossibile esse ut sectio circuli ad aequationes inferi-\\
ores quam theoria nostra suggerit reducatur demon-\\
stratum\hfill Brunov. Apr. 6
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\underline{Iisdem diebus Pascha Iudaeorum per methodum novam}\\
\underline{determinare docuimus}\quad (Apr. 1)
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\tikz[baseline=-.25ex,x=.65em,y=.65em]{\draw[line width=.5pt](0,.13)--(.75,.2);\draw[line width=.45pt](.2,-.25)--(.48,.63);\draw[line width=.4pt](.15,.48)--(.64,-.12);}\quad\underline{Methodus quinta theorema fundamentale demonstrandi}\\
\underline{se obtulit adiumento theorematis elegantissimi theoriae sectionis circuli}
\par\noindent\hspace*{12em}puta
\[
\begin{array}{r@{\;}cccc@{\;}l|l}
\displaystyle\sum\left.\begin{matrix}\mathit{sin}\\\mathit{cos}\end{matrix}\right\}\frac{nn}{a}P=
&\multicolumn{1}{c|}{\begin{matrix}+\surd a\\+\surd a\end{matrix}}
&\multicolumn{1}{c|}{\begin{matrix}0\\+\surd a\end{matrix}}
&\multicolumn{1}{c|}{\begin{matrix}0\\0\end{matrix}}
&\begin{matrix}+\surd a\\0\end{matrix}&
&\begin{matrix}\text{\itshape substituendo pro }n\\\text{\itshape omnes numeros}\end{matrix}\\[5pt]
\text{\itshape prout }a\equiv&0&1&2&3&(\mathrm{mod.}\ 4)&\text{\itshape a }0\text{\itshape usque ad }a-1
\end{array}
\]
\noindent\hfill Brunsv. Mai. medio
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\DiaryHashSeven\quad\underline{Methodus nova simplicissima expeditissi}\\
\underline{ma \tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut moti};\draw[line width=.65pt] ([yshift=.1ex]t.west)..controls([yshift=-.1ex]t.center)..([xshift=.08em,yshift=.03ex]t.east);\draw[line width=.4pt] ([xshift=.1em,yshift=-.4ex]t.west)--([xshift=.04em,yshift=-.35ex]t.east);} elementa orbitarum corporum coele}\\
\underline{stium investigandi}.\hfill Brunsv. Sept. m

\medskip
\noindent\DiaryHashSeven\quad Theoriam motus Lunae aggressi sumus\hfill Aug.
\endgroup

\clearpage\SourceLeaf{508}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryHashEight}{\tikz[baseline=-.3ex,x=.7em,y=.7em]{\draw[line width=.45pt](.05,-.6)--(.5,.75);\draw[line width=.4pt](.35,-.62)--(.75,.76);\draw[line width=.4pt](-.08,.29)--(.97,.12);\draw[line width=.4pt](-.09,.04)--(.91,-.14);}}
\noindent\underline{Formulas permultas novas in Astronomia Theorica}\\
\underline{utilissimas eruimus} .\kern.25em.\hfill 1801 Mense Octobr

\medskip
\noindent\tikz[baseline=-.4ex,x=.65em,y=.65em]{
\draw[line width=.45pt](.45,.83)..controls(-.18,.88)and(-.25,-.7)..(.25,-.72)..controls(.95,-.68)and(1.05,.69)..(.45,.83);
\draw[line width=.5pt](.15,-.45)--(.34,.52);\draw[line width=.5pt](.45,-.5)--(.62,.54);\draw[line width=.55pt](.02,.22)--(.74,.16);\draw[line width=.55pt](0,-.08)--(.68,-.15);
}\quad\underline{Demonstratio theorematis venustissimi supra 1801 Mai. commemorati}\\
\underline{quam per 4 annos et ultra omni contentione quaesiveramus tandem}\\
\underline{perfecimus.\quad Comment}\quad rec. I\hfill 1805. Aug 30.

\medskip
\noindent Theoriam interpolationis ulterius excoluimus\hfill 1805
\tikz[baseline=(n.base)]{\node[inner sep=0pt,outer sep=0pt] (n) {\strut Nov};\node[inner sep=0pt,outer sep=0pt,anchor=base west] (br) at ([yshift=.7ex]n.base east) {br};\draw[line width=.35pt] ([xshift=.04em,yshift=-.05ex]n.base east)--([xshift=-.03em,yshift=-.75ex]br.base east);}

\medskip
\noindent\DiaryHashEight\quad\underline{Methodum, ex duobus locis heliocentricis corporis circa solem moventis}\\
\underline{eiusdem \tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut orbitam};\draw[line width=.65pt] ([yshift=.1ex]t.west)..controls([yshift=-.05ex]t.center)..([xshift=.08em,yshift=.04ex]t.east);} Elementa determinandi novam perfectissimam}\\
\underline{deteximus.}\hfill 1806. Januar.

\medskip
\noindent\DiaryHashEight\quad\underline{Methodum e tribus planetae locis geocentricis eius orbitam determi-}\\
\underline{nandi ad summum perfectionis gradum eveximus}\hfill 1806. Mai.

\medskip
\noindent\DiaryHashEight\quad\underline{Methodus nova ellipsin et hyperbolam ad parabolam reducendi}
\par\noindent\hfill 1806 April.

\medskip
\noindent\DiaryHashEight\quad Eodem circiter tempore resolutionem functionis \(\dfrac{x^p-1}{x-1}\) in factores\\
quatuor absolvimus.

\medskip
\noindent\DiaryHashEight\quad\underline{Methodus nova e quatuor planetae locis geocentricis, quorum}\\
\underline{\makebox[\linewidth][l]{duo extremi sunt incompleti eius orbitam determinandi\hfill 1807 Jan21}}

\medskip
\noindent\DiaryHashEight\quad Theoria Residuorum cubicorum et biquadraticorum incepta\hfill 1807 Febr. 15\\
ulterius exculta et completa reddita febr. 17. Demonstratione adhuc eget:

\medskip
\noindent\DiaryHashEight\quad Demonstratio huius theoriae per methodum elegantissimam inventa\hfill 1807 febr 22\\
ita ut penitus perfecta sit nihilque amplius desideretur.\\
Hinc simus residua et non residua quadratica egregie illustrantur.
\endgroup

\clearpage\SourceLeaf{509}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStarNine}{\tikz[baseline=-.3ex,x=.65em,y=.65em]{\draw[line width=.6pt](.15,-.43)--(.49,.58);\draw[line width=.55pt](-.08,.24)--(.75,-.13);\draw[line width=.65pt](.02,-.22)--(.66,.35);}}
\noindent Theoremata, quae theoriae praecedenti incrementa maximi\\
pretii adiungunt, demonstratione eleganti munita \(\{\) scilicet pro\\
quibusnam radicibus primitivis statuere oporteat ipsum \(b\) positivum\\
pro quibusque negativum \(aa+27bb=4p;\quad aa+4bb=p\ \}\)\hfill Febr 24

\medskip
\noindent Theoria divisionis \raisebox{.9ex}{\scriptsize in}\kern-.1em\tikz[baseline=-.3ex,x=.3em,y=.65em]{\draw[line width=.4pt](0,-.3)--(.65,.85);}\kern.1em periodos \underline{tres} (art. 358) ad\\
principia longe simpliciora reducta\hfill 1808. May 10

\medskip
\noindent Aequationem \(X-1=0\), quae continet omnes radices\\
primitivas aequationis \(x^n-1=0\), in factores\\
cum coefficientibus rationalibus discerpi non posse,\\
demonstr. pro valoribus compositis ipsius \(n\)\hfill 1808 Jun. 12

\medskip
\noindent\DiaryStarNine\quad Theoriam formarum cubicarum, solutionem aequ.\\
\(x^3+ny^3+nnz^3-3nxyz=1\) aggressus sum\hfill Dec. 23

\medskip
\noindent Series ad Media arithmeticogeometrica pertinentes fusius evolutae
\par\noindent\hfill 1809 Jun 20

\medskip
\noindent\DiaryStarNine\quad Quinquesectionem pro mediis arithm: Geom. absol.\hfill 1809 Jun 29
\endgroup

\clearpage\SourceLeaf{510}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent Catalogum praecedentem per fata iniqua iterum interruptum
initio anni 1812 resumimus. In mense Nov. 1811 contigerat
demonstrationem theorematis fundamentalis in doctrina aequationum
pure analyticam completam reddere; sed quum nihil
chartis servatum fuerit, pars quaedam
\tikz[baseline=(m.base)]{
\node[anchor=base west,inner sep=0pt,font=\scriptsize\itshape] (e) at (0,1.4ex) {essentialis};
\node[anchor=base west,inner sep=0pt,font=\itshape] (m) at (0,0) {memoriae};
\draw[line width=.4pt] (-.2em,-.6ex) .. controls (-.5em,1ex) and (.2em,1ex) .. (e.south east);
}
penitus exciderat. Hanc per satis longum temporis intervallum
frustra quaesitam tandem feliciter redinvenimus 1812 febr. 29

\medskip
\noindent\underline{Theoriam Attractionis Sphaeroidis Elliptici in puncta}\\
\underline{extra solidum sita prorsus novam invenimus}
\par\noindent\hfill Seeberg. 1812. Sept. 26

\medskip
\noindent\underline{Etiam partes reliquas eiusdem theoriae per methodum}\\
\underline{novam mirae simplicitatis absolvimus}\hfill 1812 Oct. 15 Gott

\medskip
\noindent Subtilissimum hoc est omnium eorum quae umquam
perfecimus. Vix itaque operae pretium est, his intermiscere
mentionem quarumdam simplificationum ad calculum
orbitarum parabolicarum pertinentium.

\medskip
\noindent Observatio per inductionem facta gravissima theoriam residuorum biquadraticorum
cum functionibus lemniscaticis elegantissime nectens. Puta si \(a+bi\) est
numerus primus \(a-1+bi\) per \(2+2i\) divisibilis, multitudo omnium solutionum
congruentiae \(1=xx+yy+xxyy\ (\mathrm{mod}\ a+bi)\), inclusis \(x=\infty,\ y=\pm i,\)
\(x=\pm i,\ y=\infty\) fit \(=(a-1)^2+bb\)
\par\noindent\hfill 1814 Jul 9
\endgroup

\clearpage\SourceLeaf{511}

\clearpage\SourceLeaf{512}\NoSourceHead
\pdfbookmark[1]{Abdruck des Tagebuchs (Notizenjournals) mit Erläuterungen}{orig-diary-printed-title}
\vspace*{.20\textheight}
\begin{center}\Large
ABDRUCK DES TAGEBUCHS\\[5pt]
(NOTIZENJOURNALS)\\[5pt]
MIT ERLÄUTERUNGEN.
\end{center}
\vfill\noindent\hfill61\textsuperscript{*}
\clearpage\SourceLeaf{514}\NoSourceHead
\begin{center}\bfseries
VORBEMERKUNGEN ZUM ERSTEN ABDRUCK DES TAGEBUCHS
\end{center}
\noindent in der »\textit{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}«, Beiträge zur Gelehrtengeschichte Göttingens, Berlin 1901; siehe auch Mathematische Annalen \textbf{57}, 1903, S. 1—34\footnote{Diese \textls[120]{Vorbemerkungen} werden hier mit Weglassung einiger nur für den ersten Abdruck in Betracht kommender Stellen und mit einigen durch die gegenwärtigen Verhältnisse bedingten Abänderungen wiedergegeben.}.

\medskip
\indent Die tagebuchartigen Aufzeichnungen von \textsc{Gauss} füllen in der Urschrift 19 kleine Oktavseiten in einem unscheinbaren Heftchen, welches sich seit \textsc{Gauss}' Tode in der Familie weiter vererbt hat und uns durch Vermittlung von Herrn \textsc{Stäckel} im Sommer 1898 seitens des Enkels von \textsc{Gauss}, des Herrn C. \textsc{Gauss} in Hameln, zur Benutzung bei der Weiterführung der Gesamtausgabe von \textsc{Gauss}' Werken zur Verfügung gestellt wurde. Herr C. \textsc{Gauss} hat später — unter Wahrung seines persönlichen Eigentumsrechts — in dankenswerter Weise verfügt, daß besagtes Heftchen dauernd im hiesigen \textsc{Gauss}archiv aufbewahrt werden soll.

\indent Die außerordentliche wissenschaftliche Bedeutung dieses \textit{Tagebuchs} oder \textit{Notizenjournals} (wie es \textsc{Gauss} selbst gelegentlich in einem Brief an \textsc{Olbers} nennt; siehe Nr. 88 des folgenden Abdrucks) ist bereits im zweiten derjenigen Berichte, welche der K. Gesellschaft der Wissenschaften alljährlich über den Stand der Herausgabe von \textsc{Gauss}' Werken erstattet werden, unter Mitteilung einiger charakteristischer Stellen hervorgehoben worden\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen 1899, Geschäftliche Mitteilungen, Heft 1. (Abgedruckt Mathematische Annalen \textbf{53}, 1899, S. 45—48.)}\endgroup, — sie tritt nicht minder in dem Bande VIII von \textsc{Gauss}' Werken hervor, wo wir vielfach auf die Angaben des \textit{Tagebuchs} verweisen konnten. Nach dem von der K. Gesellschaft angenommenen allgemeinen Plane für die Weiterführung der Gesamtausgabe soll dasselbe in Band X der Werke ausführlich publiziert und bearbeitet werden. Aber es ist bis dahin noch ein langer Weg, dessen Ende noch nicht mit Sicherheit abzusehen sein dürfte. Ich glaube also auf allgemeine Zustimmung rechnen zu dürfen, wenn ich das \textit{Tagebuch} hier vorab als Beitrag zu der von der K. Gesellschaft der Wissenschaften anläßlich ihres 150jährigen Bestehens geplanten historischen Festschrift in \textls[120]{vorläufiger Form} veröffentliche. Die endgültige Bearbeitung in Band X wird damit nichts an ihrem Werte verlieren, sie wird aber dadurch, daß das Material schon jetzt zur öffentlichen Kenntnis und öffentlichen Diskussion kommt, erleichtert werden.

\indent Zwei Dinge dürfen ja wohl gleich hier vorab hervorgehoben werden, welche dem \textit{Tagebuch} einen unvergleichlichen biographischen Wert verleihen.

\clearpage\SourceLeaf{515}\ArithmeticHead{486}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\indent Das eine ist der unmittelbare, sozusagen persönliche Einblick, den wir gerade für die entscheidenden Jahre 1796—1800 in den wissenschaftlichen Werdegang des jungen \textsc{Gauss} gewinnen\footnote{\textsc{Gauss} ist am 30. April 1777 geboren, war also, als er das \textit{Tagebuch} am 30. März 1796 begann, noch nicht ganz 19 Jahre alt.}. Da ist noch keine Spur der abgeschlossenen Reife des wissenschaftlichen Urteils oder auch der vornehmen Zurückhaltung, wie sie \textsc{Gauss} in späteren Lebensjahren zu eigen waren. Wichtiges und Unwichtiges wechselt ab; neben Entdeckungen von der größten Tragweite finden sich Trivialitäten, wie sie der Anfänger zu überwinden hat; überall aber tritt der persönliche Anteil, den \textsc{Gauss} an seinen Mühen und Erfolgen nimmt, in überquellender Weise zu Tage. Und dabei immer wieder die Eigenart seines mathematischen Genius: induktiv, an der Hand von Zahlenrechnungen, die Resultate zu finden, um hinterher langsam, in härtester Arbeit, die Beweise zu zwingen.

\indent Das andere ist die Verknüpfung der einzelnen wissenschaftlichen Fortschritte, die \textsc{Gauss} gelingen, und die genaue Datierung bestimmter Entdeckungen. Man kann allerdings den Wunsch nicht unterdrücken, \textsc{Gauss} möchte bei seinen Aufzeichnungen mit größerer Konsequenz vorgegangen sein und sich außerdem nicht so vielfach mit bloßen Andeutungen begnügt haben. Manche Frage nach der Entstehung von \textsc{Gauss}' späteren mathematischen Auffassungen und Ideen wird sich auch mit Hilfe des \textit{Tagebuches} niemals beantworten lassen und andererseits wird uns manche Tagebuchnotiz dauernd unverständlich bleiben. Trotzdem ist der Fortschritt, der sich aus einem genauen Vergleich der einzelnen Nummern des \textit{Tagebuches} mit den erhaltenen Stücken des Nachlasses ergeben muß, zweifellos ein sehr bedeutender. Ich habe bei dieser ersten Publikation als meine Hauptaufgabe angesehen, in dieser Hinsicht die Wege nur erst zu ebnen, und bin nur nach \textls[120]{einer} Seite weiter gegangen, indem ich nämlich das Material aus den Jahren 1797—1800 heranzog, welches sich auf die \textit{Theorie der elliptischen Funktionen} bezieht. Das Hauptergebnis meiner betreffenden Studien findet sich in einer Bemerkung zu Nr. 111 des \textit{Tagebuches}: die Fachgenossen müssen entscheiden, wie weit sie dasselbe als gesicherten Besitz anerkennen und dementsprechend die bisher geltende Auffassung abändern wollen.

\indent Hinsichtlich, der Art der im folgenden gegebenen Veröffentlichung und der hinzugefügten Bemerkungen mögen übrigens folgende Angaben vorausgeschickt werden.

\indent Zunächst, was die Notizen des \textit{Tagebuches} selbst betrifft, so habe ich mich bei deren Wiedergabe keineswegs genau an die Äußerlichkeiten des Originals gebunden. Vor allen Dingen habe ich im Interesse der Übersichtlichkeit und der bequemeren Bezugnahme die sämtlichen Sätze durchlaufend numeriert. Die Angaben über Ort und Zeit wurden möglichst gleichförmig gestaltet, und auch dem Text, wo es wünschenswert schien, hin und wieder ein Wort oder eine Silbe (die dann in eckige Klammern eingeschlossen sind) hinzugefügt. Leicht erkennbare sprachliche Unrichtigkeiten wurden verbessert. Die Formeln wurden herausgehoben und in moderner Weise gedruckt. Einer Anzahl Nummern hat \textsc{Gauss} gewisse Marken vorangestellt, um deren Wichtigkeit hervorzuheben, ferner ist eine große Zahl der Notizen, insbesondere derjenigen zahlentheoretischen Inhalts, im Original mit roter Tinte unterstrichen; im Druck wurden sowohl die Marken wie auch die Unterstreichungen weggelassen. Es scheint, als seien die Unterstreichungen erst hinterher angebracht und darauf bezüglich, ob \textsc{Gauss} die einzelne Notiz bei späteren Arbeiten benutzt hat oder nicht.

\indent Dann aber, was die Bemerkungen angeht, die den einzelnen Nummern zugesetzt sind, so haben sie vorwiegend den Zweck, den aktenmäßigen Wert des mitgeteilten Materials zu erhöhen. Hierzu schien vor allen Dingen der Hinweis auf parallellaufende Zeitangaben in den bisherigen Veröffentlichungen von \textsc{Gauss}' Werken oder Briefen erwünscht. Besonderen Dank habe ich Herrn \textsc{Dedekind} für einige erläuternde Bemerkungen zu sagen, die mit seiner Namensunterschrift den in Betracht kommenden Nummern hinzugefügt worden sind. Hierüber hinaus habe ich verschiedentlich auf den handschriftlichen Nachlaß von \textsc{Gauss}, wie
\clearpage\SourceLeaf{516}\ArithmeticHead{487}{R}{VORBEMERKUNGEN ZUM TAGEBUCH.}
\noindent er zur Zeit im hiesigen \textsc{Gauss}archiv aufbewahrt wird, Bezug genommen und insbesondere bei denjenigen Nummern, die sich auf die elliptischen Funktionen in den Jahren 1797—1800 beziehen, solche Stücke des Nachlasses abgedruckt, die nun erst an der Hand des \textit{Tagebuchs} ihre volle Bedeutung gewinnen. Für die Jahre 1796, 1797 ist in dieser Hinsicht ein mit Schreibpapier durchschossenes Exemplar des Lehrbuchs von \textsc{Leiste}: \textit{Die Arithmetik und Algebra}, Wolfenbüttel 1790, (114 pag.) besonders wertvoll, in dem \textsc{Gauss} damals auf dessen freie Seiten eine Reihe der interessantesten Eintragungen gemacht hat (wie er ja überhaupt in die Bücher seiner Bibliothek vielfach Notizen eintrug, gleich als wollte er jedes leere Blatt ausnutzen, das Dauer zu besitzen schien)\footnote{Die Notizen aus \textsc{Leiste} werden in der Folge so zitiert, daß jedesmal die Druckseite angegeben wird, \textls[120]{neben} der sie sich in dem durchschossenen Exemplare befinden.}. Für die Jahre 1798—1800 kommen dann neben losen Zetteln, die sich zufällig erhalten haben, insbesondere die sogenannten \textls[120]{Schedae} in Betracht, d. h. Notizheftchen, welche in ungeregelter Aufeinanderfolge Zahlenrechnungen und Bemerkungen der verschiedensten Art, vielfach auch die Ansätze zu zusammenhängenden Darstellungen enthalten; das Nähere hierüber ist unten bei den einzelnen Nummern mitgeteilt. —

\indent Ich habe noch nach verschiedenen Seiten hin für vielfache Unterstützung, die ich bei meiner Arbeit fand, Dank auszusprechen. Herr \textsc{Brendel} dahier (der jetzige Generalredaktor der \textsc{Gauss}ausgabe) hat mich durch seine große Kenntnis des Nachlasses weitgehend unterstützt. Nicht minder bin ich den Bearbeitern von Band VIII der \textsc{Gauss}schen Werke, den Herren \textsc{Börsch}, \textsc{Fricke} und \textsc{Stäckel}, sowie den Herren \textsc{Fueter} und \textsc{Sommer} dahier für vielfache Bemerkungen und sonstige Hilfe verpflichtet. Der Mitwirkung von Herrn \textsc{Dedekind} gedachte ich schon oben; sie erstreckte sich schließlich auf fast alle Teile des \textit{Tagebuchs} und ist mir besonders wertvoll gewesen.
\par\indent Göttingen, den 3. Juli 1901.
\par\noindent\hfill F. \textsc{Klein}.

\bigskip
\begin{center}\bfseries
VORBEMERKUNG ZU DEM HIER FOLGENDEN ABDRUCK\\
DES TAGEBUCHS.
\end{center}
\indent Die Auffindung des \textit{Tagebuchs} durch \textsc{Stäckel} und seine erste Herausgabe durch \textsc{Klein} bedeuten die Eröffnung eines neuen Abschnitts in der \textsc{Gauss}forschung, die durch diesen Stoff neubelebt und in die Bahnen zuverlässiger geschichtlicher Untersuchung geleitet worden ist. Die nachfolgende vom Unterzeichneten besorgte Ausgabe schließt sich eng an die erste an, nur konnten die Bemerkungen vermehrt und ausführlicher gestaltet werden; namentlich bei solchen Aufzeichnungen, die sonst nirgendwo berührte Gegenstände betreffen, haben sie oft die Form von kleinen Abhandlungen angenommen. Die einzelnen Bemerkungen sind mit den Namen ihrer Urheber unterzeichnet; der bei vielen Nummern diesen Namen vorangestellte Name \textsc{Kleins} soll darauf hinweisen, daß die betreffende Aufzeichnung in der ersten Ausgabe erläutert war, und daß der wesentliche Inhalt jener Erläuterung in die jetzt vorliegende Bemerkung eingearbeitet worden ist. Die meisten Nummern sind jetzt verständlich; die wenigen, die keine Bemerkungen zeigen, haben sich nicht aufklären lassen.

\indent Dem Abdruck des \textit{Tagebuchs} in den Werken ist eine photographische Nachbildung dieser wichtigen Urkunde vorangestellt worden, die alle Einzelheiten der Handschrift deutlich hervortreten läßt. Wir machen besonders auf die in den \textit{Vorbemerkungen} von \textsc{Klein} erwähnten Marken und auf die roten Unterstreichungen aufmerksam, die in der Nachbildung im Halbton wiedergegeben sind.
\par\noindent\hfill\textsc{Schlesinger}.
\ClosingRule

\clearpage\SourceLeaf{517}\NoSourceHead
\pdfbookmark[1]{Abdruck des Tagebuchs mit Erläuterungen: 1–6}{orig-diary-printed-1}
\begin{center}\bfseries
ABDRUCK DES TAGEBUCHS (NOTIZENJOURNALS)\\
MIT ERLÄUTERUNGEN.
\end{center}
\begingroup
\GaussNewcommand{\DiaryCeres}{\tikz[baseline=-.1ex,x=1.8ex,y=1.8ex,line width=.06em]{\draw (.05,.65) .. controls (.28,1.13) and (.85,1.03) .. (.8,.55) .. controls (.8,.12) and (.15,.12) .. (.03,.42);\draw (.1,.4)--(.1,-.15);\draw (-.08,.05)--(.34,.05);}}
\GaussNewcommand{\DiaryPallas}{\tikz[baseline=-.1ex,x=1.8ex,y=1.8ex,line width=.06em]{\draw (0,.45)--(.35,1)--(.7,.45)--cycle;\draw (.35,.45)--(.35,-.15);\draw (.12,.1)--(.58,.1);}}
\NumberedItem{1}
\indent Principia quibus innititur sectio circuli, ac divisibilitas eiusdem geometrica in septendecim partes etc.
\par\noindent\hfill[1796] Mart. 30.\quad Brunsv[igae]

\medskip\begingroup\small
\indent Das gleiche Datum Werke I, S. 476 (handschriftliche Bemerkung zum art. 365. der \textit{Disquis. Arithm.}). Vergl. die oben S. 3 abgedruckte Anzeige im Intelligenzblatt der allgemeinen Litteraturzeitung Nr. 66 vom 1. Juni 1796. Zur Geschichte der Entdeckung vergl. den oben S. 121 abgedruckten Brief an \textsc{Gerling} vom 6. Januar 1819, ferner zwei Stellen aus Briefen von W. \textsc{Bolyai}, die nach dem Abdruck in dem \textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, herausgegeben von P. \textsc{Stäckel} und F. \textsc{Schmidt}, Leipzig 1899, S. 144 und 152 hier wiedergegeben seien. Am 12. April 1855 schreibt \textsc{Bolyai} an den Wiener Astronomen \textsc{Kreil} »und (im \textit{Disquis. Arithm.} pag. 662) \(\cos\frac{P}{17}=\ldotp\,\ldotp\,\ldotp\) war noch vor 1797 erfunden, weil er es bei mir dann an einem Abende in Göttingen sagte« und am 13. Juli 1855 an W. \textsc{Sartorius v. Waltershausen}: »\(\ldotp\,\ldotp\,\ldotp\) nur einmal sah ich an ihm eine mäßige Freude, wo er die kleine Tafel, auf welcher er das 17eck \textit{Disquis. Arithm.} p. 662 berechnet hat, zum Andenken mir gab, und [die] ich nun als etwas interessantes [nach Göttingen] hinschicke«.

\indent Auf S. 77 der 1801 begonnenen Scheda Af hat \textsc{Gauss} die folgende Zusammenstellung für ihn wichtiger Daten eingetragen:
\begin{center}
\setlength{\fboxsep}{9pt}\fbox{\begin{tabular}{rlll}
1. & Jan. & 1801 & \DiaryCeres\ entdeckt\\
19. & Febr. & 1803 & \DiaryPallas\ wiedergefunden\\
28. & März & 1802 & \DiaryPallas\ entdeckt\\
30. & März & 1796 & Construction des 17 Ecks\\
30. & April & 1777 & \(\ast\)\\
7. & Dec. & 1801 & \DiaryCeres\ wiedergefunden
\end{tabular}}
\end{center}
\noindent\centerline{Es bedeutet hier \DiaryCeres\ Ceres, \DiaryPallas\ Pallas.}
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup\endgroup

\clearpage\SourceLeaf{518}\ArithmeticHead{489}{R}{1796 MART. 30—1796 APR. 29.}
\NumberedItem{2}
\indent Numerorum primorum non omnes numeros infra ipsos residua quadratica esse posse demonstratione munitum.
\par\noindent\hfill[1796] Apr. 8.\quad Ibid. [Brunsvigae]

\medskip\begingroup\small
\indent Die Zeitangabe stimmt mit einer Werke I, S. 475 wiedergegebenen handschriftlichen Bemerkung von \textsc{Gauss} überein, wo die Worte des art. 130. der \textit{Disquisitiones arithmeticae} (Werke I, S. 98, 99) »Postquam rigorose demonstravimus, quemvis numerum primum formae \(4n+1\), et positive et negative acceptum, alicuius numeri primi ipso minoris non-residuum esse \(\ldotp\,\ldotp\,\ldotp\)« mit folgender Bemerkung begleitet werden: »hanc demonstrationem deteximus 1796 Apr. 8.« Im Anschluß an diesen Satz gibt \textsc{Gauss} im art. 131. der \textit{Disquisitiones arithmeticae} den ersten seiner sechs Beweise des quadratischen Reziprozitätsgesetzes, bezüglich dessen es Werke I, S. 475 weiter heißt: »Theorema fundamentale per inductionem detectum 1795 Martio. Demonstratio prima, quae in hac sectione traditur, inventa 1796 Apr.«. Der Wortlaut der Tagebuchnotiz Nr. 2 stimmt aber nicht mit dem Satze des art. 130. sondern mit dem sehr viel einfacheren des art. 96. der \textit{Disquisitiones arithmeticae} (Werke I, S. 74) überein. \textsc{Gauss} muß also entweder die Beweise \textls[120]{beider} Sätze am 8. April 1796 gefunden haben, oder die Tagebuchnotiz ist verschrieben und sollte lauten: Numeros primos non omnium numerorum infra ipsos etc. Das letztere ist darum anzunehmen, weil der im Texte der Tagebuchnotiz angezeigte Beweis dafür, daß quadratische Reste einer Primzahl nicht alle unter ihr liegenden Zahlen sein können, \textsc{Gauss} sicher schon bekannt war, als er (März 1795) das Fundamentaltheorem durch Induktion fand, während er den Beweis des im art. 130. enthaltenen Satzes, daß wenigstens eine Primzahl \(p'<p=4n+1\) vorhanden sei, von der \(p\) Nichtrest ist, wie Werke II, S. 4 (1808) berichtet wird, ein ganzes Jahr lang (nämlich März 1795 bis April 1796) trotz angestrengtester Arbeit nicht zu zwingen vermochte.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{3}
\indent Formulae pro cosinibus angulorum peripheriae submultiplorum expressionem generaliorem non admittent nisi in duab[us] periodis.
\par\noindent\hfill[1796] Apr. 12.\quad Ibid. [Brunsvigae]

\NumberedItem{4}
\indent Amplificatio normae residuorum ad residua et mensuras non indivisibiles.
\par\noindent\hfill[1796] Apr. 29.\quad Götting[ae]

\medskip\begingroup\small
\indent Diese Notiz bezieht sich auf das verallgemeinerte quadratische Reziprozitätsgesetz, das \textsc{Gauss} später im art. 133. der \textit{Disquisitiones arithmeticae}, Werke I, S. 101, entwickelt hat; wegen des Datums vergl. die Bemerkung zu diesem Artikel, Werke I, S. 476.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup
\par\vfill\noindent\small X 1.\hfill62\hspace*{.43\linewidth}\normalsize

\clearpage\SourceLeaf{519}\ArithmeticHead{490}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{5}
\indent Numeri cuiusvis divisibilitas varia in binos primos.
\par\noindent\hfill[1796] Mai. 14.\quad Gött[ingae]

\medskip\begingroup\small
\indent Es ist hier offenbar der Satz gemeint, daß jede gerade Zahl als die Summe zweier Primzahlen dargestellt werden kann. Man bezeichnet diesen empirischen Satz gemeinhin als \textsc{Goldbach}schen, unter Berufung auf die Briefe \textsc{Goldbachs} und \textsc{Eulers} vom 7. und 30. Juni 1742\footnote{Siehe P. H. \textsc{Fuss}, \textit{Correspondance mathématique et physique etc.} I, St. Petersburg 1843, S. 127 und 135.}. Anscheinend geht diese Bezeichnung auf eine Notiz in den Nouvelles Annales de Mathématiques \textbf{14}, 1855, S. 117 zurück, die von dem damaligen Herausgeber \textsc{Terquem} herrührt\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{S. 293 desselben Bandes findet sich eine \textit{Note sur le théorème de Goldbach} von \textsc{Desboves}.}\endgroup. Im 18. Bande (1859) derselben Zeitschrift, S. 2 des Bulletin de Bibliographie etc., bemerkt \textsc{Terquem} jedoch, daß sich der gedachte Satz auf S. 379 der 3. Ausgabe von E. \textsc{Warings} \textit{Meditationes algebraicae}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Editio tertia recensita et aucta, Cantabrigiae 1782. Die erste Ausgabe war 1770 erschienen.}\endgroup findet, wo es heißt: »Omnis par numerus constat e duobus primis numeris et omnis impar numerus vel est primus numerus, vel constat e tribus primis numeris etc.«\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{Vergl. auch die Aufsätze von \textsc{Catalan} und von \textsc{Eneström}, Bulletino di bibliografia e di storia delle scienze matem. e fisiche, pubbl. da B. \textsc{Boncompagni} \textbf{17}, 1884, S. 457, 458.}\endgroup.
\par\noindent\hfill\textsc{Stäckel. Schlesinger.}
\par\endgroup

\NumberedItem{6}
\indent Coefficientes aequationum per radicum potestates additas facile dantur.
\par\noindent\hfill[1796] Mai. 23.\quad Gött[ingae]

\medskip\begingroup\small
\indent Hierzu, wie auch zu der Nr. 28 vom 21. August 1796, vergl. man die oben S. 127, 128 abgedruckte Aufzeichnung aus \textsc{Leiste}.
\par\noindent\hfill\textsc{Klein}.
\par\endgroup

\NumberedItem{7}
\indent Transformatio seriei
\[
1-2+8-64\ldotp\,\ldotp\,\ldotp
\]
\noindent in fractionem continuam:
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(2\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(8\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.2,-4.4) {\(12\)};
\draw (6.4,-4.9)--(8,-4.9);
\node[inner sep=0] at (7.2,-5.5) {\(1+\)};
\node[inner sep=0] at (9,-5.5) {\(32\)};
\draw (8.2,-6)--(9.8,-6);
\node[inner sep=0] at (9,-6.6) {\(1+\)};
\node[inner sep=0] at (11,-6.6) {\(56\)};
\draw (9.9,-7.1)--(12.1,-7.1);
\node[inner sep=0] at (11,-7.7) {\(1+128\)};
\node[anchor=west,inner sep=0] at (13,-7.7) {\(\ldotp\,\ldotp\,\ldotp\)};
\end{tikzpicture}
\end{center}

\clearpage\SourceLeaf{520}\ArithmeticHead{491}{R}{1796 MAI. 14—1796 MAI. 24.}
\[
1-1+1.3-1.3.7+1.3.7.15+\ldotp\,\ldotp\,\ldotp
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.6,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(1\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(6\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.4,-4.4) {\(12\)};
\draw (6.3,-4.9)--(8.5,-4.9);
\node[inner sep=0] at (7.4,-5.5) {\(1+28\)};
\node[anchor=west,inner sep=0] at (9.3,-5.5) {\(\ldotp\,\ldotp\,\ldotp\)};
\end{tikzpicture}
\end{center}
\noindent et aliae.
\par\noindent\hfill[1796] Mai. 24.\quad G[ottingae]

\medskip\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\indent In sein Exemplar von \textsc{Lamberts} \textit{Tafeln} hat \textsc{Gauss} die Umformung der divergenten Reihe
\begin{equation*}\tag*{(1)}
1-mx+m.\overline{m+n}xx-m.\overline{m+n}.\overline{m+2n}x^3+\text{ etc. in inf.}
\end{equation*}
\noindent in den Kettenbruch
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.2) {\(1+\)};
\node[inner sep=0] at (2.2,-1.2) {\(mx\)};
\draw (1.2,-1.7)--(3.3,-1.7);
\node[inner sep=0] at (2.2,-2.4) {\(1+\)};
\node[inner sep=0] at (4.5,-2.4) {\(nx\)};
\draw (3.5,-2.9)--(6.2,-2.9);
\node[inner sep=0] at (4.5,-3.6) {\(1+\)};
\node[inner sep=0] at (7.6,-3.6) {\((m+n)x\)};
\draw (5.8,-4.1)--(9.4,-4.1);
\node[inner sep=0] at (7.6,-4.8) {\(1+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\noindent eingetragen, die \textsc{Euler} zuerst in seiner Abhandlung \textit{De seriebus divergentibus}, Novi Comment. Acad. Petrop. \textbf{5} (1754/55) 1760, S. 205, siehe besonders S. 232, als Verallgemeinerung der analogen Umformung der Reihe
\begin{equation*}\tag*{(1a)}
1-1x+1.2x^2-1.2.3x^3+1.2.3.4x^4-\ldotp\,\ldotp\,\ldotp\text{ in inf.}
\end{equation*}
\noindent behandelt hatte\footnote{\textsc{Euler} ist später auf jene Reihe (1) in einer besondern Abhandlung Nova Acta Acad. Petrop. \textbf{2} (1784) 1788, S. 36 zurückgekommen. Auf die »Summation« der Reihe (1a) für \(x=1\) bezieht sich die oben S. 382 abgedruckte Aufzeichnung von \textsc{Gauss}, vergl. die zugehörige Bemerkung S. 385. Die Umformung der Reihe (1) in den Kettenbruch gibt \textsc{Gauss} auch im art. 14. der \textit{Disquisitiones circa seriem}, 1812, Werke III, S. 138, Gl. [86].}. Den \textsc{Euler}schen Gedanken der Umformung einer divergenten Reihe in einen Kettenbruch wendet \textsc{Gauss} in unsrer Tagebuchaufzeichnung auf zwei Beispiele an. Bei beiden erweist sich aber nicht nur die Reihe, sondern auch der Kettenbruch als divergent. Auf das erste Beispiel kommen wir in der Bemerkung zu der Aufzeichnung Nr. 58 vom 16. Februar 1797 zurück, in Bezug auf das zweite Beispiel ist folgendes zu bemerken.

\indent An der erwähnten Stelle von \textsc{Gauss}' Exemplar der \textsc{Lambert}schen Tafeln findet sich auch die Umformung:
\begin{equation*}\tag*{(2)}
x-axx+abx^3-abcx^4+\text{etc.}
\end{equation*}
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.8,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.5) {\(\dfrac1x\)};
\node[inner sep=0] at (.9,-1.5) {\(+\)};
\node[inner sep=0] at (2.2,-1.5) {\(1\)};
\draw (1.2,-2)--(3.3,-2);
\node[inner sep=0] at (2.2,-3) {\(\dfrac1a\)};
\node[inner sep=0] at (3.1,-3) {\(+\)};
\node[inner sep=0] at (4.7,-3) {\(1\)};
\draw (3.7,-3.5)--(7.7,-3.5);
\node[inner sep=0] at (5.2,-4.7) {\(\dfrac{a}{b-a}\dfrac1x\)};
\node[inner sep=0] at (7.5,-4.7) {\(+\)};
\node[inner sep=0] at (9.2,-4.7) {\(1\)};
\draw (8.2,-5.2)--(12.8,-5.2);
\node[inner sep=0] at (10,-6.4) {\(\dfrac{(b-a)^2}{ab(c-b)}\)};
\node[inner sep=0] at (12.5,-6.4) {\(+\)};
\node[inner sep=0] at (14.3,-6.4) {\(1\)};
\draw (13.3,-6.9)--(18.5,-6.9);
\node[inner sep=0] at (17,-9.1) {\(\dfrac{ab(c-b)^2\dfrac1x}{(b-a)\{cd(b-a)-bc(c-a)+ab(c-b)\}}\)};
\node[anchor=west,inner sep=0] at (28,-9.1) {\(+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\par\vfill\noindent\hfill62\textsuperscript{*}
\par\endgroup

\clearpage\SourceLeaf{521}\ArithmeticHead{492}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\noindent Mit Hilfe dieser Formel kann für
\[
a=2^1-1,\quad b=2^2-1,\quad c=2^3-1,\quad\ldotp\,\ldotp\,\ldotp
\]
\noindent das Beispiel unsrer Tagebuchaufzeichnung gerechnet werden. Setzt man allgemein
\begin{equation*}\tag*{(3)}
c_0x-c_1x^2+c_2x^3-c_3x^4+\ldotp\,\ldotp\,\ldotp\text{ in inf.}
\end{equation*}
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.north)]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.6) {\(\dfrac{a_1}{x}\)};
\node[inner sep=0] at (1,-1.6) {\(+\)};
\node[inner sep=0] at (2.5,-1.6) {\(1\)};
\draw (1.5,-2.1)--(3.5,-2.1);
\node[inner sep=0] at (2.5,-2.9) {\(a_2+\)};
\node[inner sep=0] at (4.7,-2.9) {\(1\)};
\draw (3.7,-3.4)--(5.8,-3.4);
\node[inner sep=0] at (4.7,-4.5) {\(\dfrac{a_3}{x}\)};
\node[inner sep=0] at (5.8,-4.5) {\(+\)};
\node[inner sep=0] at (7.7,-4.5) {\(1\)};
\draw (6.7,-5)--(10,-5);
\node[inner sep=0] at (8.4,-5.8) {\(a_4+\text{etc.}\)};
\end{tikzpicture}
\qquad
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.north)]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(b_0\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.6) {\(\dfrac1x\)};
\node[inner sep=0] at (1,-1.6) {\(+\)};
\node[inner sep=0] at (2.5,-1.6) {\(b_1\)};
\draw (1.5,-2.1)--(3.6,-2.1);
\node[inner sep=0] at (2.5,-2.9) {\(1+\)};
\node[inner sep=0] at (4.7,-2.9) {\(b_2\)};
\draw (3.7,-3.4)--(5.8,-3.4);
\node[inner sep=0] at (4.7,-4.5) {\(\dfrac1x\)};
\node[inner sep=0] at (5.8,-4.5) {\(+\)};
\node[inner sep=0] at (7.3,-4.5) {\(b_3\)};
\draw (6.3,-5)--(8.5,-5);
\node[inner sep=0] at (7.3,-5.8) {\(1+\)};
\node[inner sep=0] at (9.7,-5.8) {\(b_4\)};
\draw (8.6,-6.3)--(12,-6.3);
\node[inner sep=0] at (10.3,-7.4) {\(\dfrac1x+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\noindent so ist
\begin{equation*}\tag*{(4)}
b_0=c_0=\frac1{a_1},\quad b_1=\frac1{a_1a_2},\quad b_2=\frac1{a_2a_3},\quad\ldotp\,\ldotp\,\ldotp,\quad b_m=\frac1{a_ma_{m+1}},\quad\ldotp\,\ldotp\,\ldotp
\end{equation*}
\noindent und zur Bestimmung der \(a_2,a_3,\ldotp\,\ldotp\,\ldotp\) dienen die bekannten Formeln\footnote{Siehe z. B. T.-J. \textsc{Stieltjes}, \textit{Recherches sur les fractions continues}, Annales de la Faculté des Sciences de Toulouse \textbf{8}, 1894, Abhandlung J., S. 26.}
\begin{equation*}\tag*{(5)}
a_{2n}=\frac{A_n^2}{B_nB_{n-1}},\quad a_{2n+1}=\frac{B_n^2}{A_nA_{n+1}}\qquad(n=1,2,3,\ldotp\,\ldotp\,\ldotp),
\end{equation*}
\noindent wo \(A_0,B_0\) gleich 1 ist und für \(n\geqq1\) die Determinantendarstellungen
\begin{equation*}\tag*{(6)}
A_n=|c_{i+k-2}|,\quad B_n=|c_{i+k-1}|\qquad(i,k=1,2,\ldotp\,\ldotp\,\ldotp,n)
\end{equation*}
\noindent gelten. Für das \textsc{Gauss}sche Beispiel, d. h. für
\begin{equation*}\tag*{(7)}
c_0=1,\quad c_k=1(2-1)(2^2-1)\ldotp\,\ldotp\,\ldotp(2^k-1)\qquad(k=1,2,3,\ldotp\,\ldotp\,\ldotp)
\end{equation*}
\noindent findet man\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Die Berechnung der Determinanten \(A_n,B_n\) gestaltet sich am einfachsten, wenn man beachtet, daß für die Determinanten
\[
(\nu,n)=|c_{\nu+i+k-2}|\qquad(i,k=1,2,\ldotp\,\ldotp\,\ldotp,n)
\]
die Rekursionsformel
\[
(\nu,n)=c_\nu.c_{n-1}\,2^{(n-1)\nu+\frac12n(n-1)}(\nu+1,n-1)
\]
gilt, aus der sich sofort
\[
\begin{aligned}
(\nu,n)={}&c_\nu c_{\nu+1}\ldotp\,\ldotp\,\ldotp c_{\nu+n-1}c_{n-1}c_{n-2}\ldotp\,\ldotp\,\ldotp c_1\,.
\\[-2pt]&2^{\frac12n(n-1)(n+\nu-1)-\frac16(n-2)(n-1)n}
\end{aligned}
\]
ergibt. Man hat dann
\[
A_n=(0,n),\quad B_n=(1,n).
\]
}\endgroup\ die Werte
\begin{equation*}\tag*{(8)}
a_{2n}=\frac1{2^n-1},\quad a_{2n+1}=\frac1{2^n}\qquad(n=1,2,3,\ldotp\,\ldotp\,\ldotp),
\end{equation*}
\noindent also in Übereinstimmung mit den Angaben von \textsc{Gauss}:
\[
b_0=1,\quad b_1=1,\quad b_2=2,\quad b_3=6,\quad b_4=12,\quad b_5=28
\]
\noindent und allgemein
\[
b_{2n}=2^{2n}-2^n,\quad b_{2n+1}=2^n(2^{n+1}-1).
\]
\par\endgroup

\clearpage\SourceLeaf{522}\ArithmeticHead{493}{R}{1796 MAI. 24—1796 MAI. 31.}
\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\noindent Aus der Konvergenz der mit den Werten (8) gebildeten Reihe \(\displaystyle\sum_{k=1}^{\infty}a_k\) folgt nach M. A. \textsc{Stern}\footnote{Siehe \textsc{Stern}, \textit{Über die Kennzeichen der Convergenz eines Kettenbruchs}, \textsc{Crelles} Journal für Mathem. \textbf{37}, 1848, S. 255, besonders S. 260.} die \textls[120]{Divergenz} des mit eben diesen Werten gebildeten Kettenbruchs für jeden Wert von \(z=\dfrac1x\). Für \(z=1\) ergibt sich das \textsc{Gauss}sche Beispiel. Da die \(a_k\) positiv sind, so ist auf den divergenten Kettenbruch die Theorie von \textsc{Stieltjes}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Siehe a. a. O. S. 36 ff.}\endgroup anwendbar.
\par\noindent\hfill\textsc{Schlesinger}.
\par\endgroup

\NumberedItem{8}
\indent Scalam simplicem in seriebus variatim recurrentibus esse functionem similem secundi ordinis scalarum componentium.
\par\noindent\hfill[1796] 26. Mai.

\medskip\begingroup\small
\indent Bedeutet \(G(x)\) eine ganze rationale Funktion von \(x\) von \((n-1)\)-tem oder niedrigerem Grade und entwickelt man
\[
\frac{G(x)}{1-a_1x-a_2x^2-\ldotp\,\ldotp\,\ldotp-a_nx^n}
\]
\noindent in die unendliche Reihe \(s_0+s_1x+s_2x^2+\ldotp\,\ldotp\,\ldotp\), so ist
\[
s_{n+t}=a_1s_{n+t-1}+a_2s_{n+t-2}+\ldotp\,\ldotp\,\ldotp+a_ns_t\qquad(t=0,1,2,\ldotp\,\ldotp\,\ldotp).
\]
\noindent Eine solche Reihe nennt A. \textsc{de Moivre} (\textit{Miscellanea analytica de seriebus et quadraturis}, Londini 1730, S. 27, siehe auch schon Philosophical Transactions, London 1722, S. 162) \textls[120]{rekurrent} und bezeichnet die Zahlen \(a_1,a_2,\ldotp\,\ldotp\,\ldotp,a_n\) als \textls[120]{Index} oder \textls[120]{Scala relationis}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Vergl. auch die Kapitel IV, XIII und XVII von \textsc{Eulers} \textit{Introductio in analysin infinitorum} I, Lausannae 1748, wo \textsc{Moivre} angeführt und die Bezeichnung scala gebraucht wird, sowie desselben Verfassers \textit{Institutiones calculi differentialis} I, 1755, § 46, L. Euleri Opera omnia, ser. I, vol. 10, S. 45.}\endgroup. Sowohl hier als auch in den Aufzeichnungen Nr. 10 und Nr. 20, die sich auf denselben Gegenstand beziehen, denkt sich \textsc{Gauss} anscheinend den Nenner in Faktoren zerlegt und die zum Nenner gehörige \textls[120]{einfache} Skala aus den zu den Faktoren gehörigen Skalen \textls[120]{komponiert}. Hier in der Nr. 8, wo von einer Funktion zweiten Grades die Rede ist, hat er vermutlich die Zerlegung des Nenners in zwei Faktoren im Auge, wogegen sich die Nr. 20 auf den Fall von drei und mehr Faktoren beziehen könnte. Die Zerlegung des Nenners in ein Produkt von Faktoren ersten Grades und die Entwicklung der reziproken Werte dieser Faktoren in geometrische Reihen kommt im art. 1. der aus dem Nachlaß herausgegebenen \textit{Theoria interpolationis methodo nova tractata} (Werke III, S. 265) vor. Ein Beispiel einer rekurrenten Reihe für \(n=2,\ a_1=\frac12,\ a_2=-\frac12\) findet sich im art. 4. des nachgelassenen Bruchstücks \textit{Grundbegriffe der Lehre von den Reihen} (oben S. 393).
\par\noindent\hfill\textsc{Klein. Loewy.}
\par\endgroup

\NumberedItem{9}
\indent Comparationes infinitorum in numeris primis et factoribus cont[entorum].
\par\noindent\hfill[1796] 31. Mai.\quad G[ottingae]

\medskip\begingroup\small
\indent Diese Aufzeichnung, sowie die Nr. 13 vom 19. Juni 1796 beziehen sich wohl auf die oben S. 11, 12 abgedruckten Eintragungen in \textsc{Schulzes} \textit{Tafeln}, die vom Mai 1796 datiert sind.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\clearpage\SourceLeaf{523}\ArithmeticHead{494}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{10}
\indent Scala ubi seriei termini sunt producta vel adeo functiones quaecunque terminorum quotcunque serierum.
\par\noindent\hfill[1796] 3. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Vergl. die Bemerkung zu der Nr. 8.
\par\endgroup

\NumberedItem{11}
\indent Formula pro summa factorum numeri cuiusvis compositi:
\[
\text{f[actum] gener[ale]}\ \frac{a^{n+1}-1}{a-1}.
\]
\par\noindent\hfill[1796] 5. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent Diese Notiz spricht den Satz aus, daß wenn eine Zahl \(N\) in Primzahlpotenzen zerlegt gleich \(\Pi a^n\) ist, die Summe der Teiler von \(N\) durch das Produkt (factum)
\[
\Pi\frac{a^{n+1}-1}{a-1}
\]
\noindent dargestellt wird.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\NumberedItem{12}
\indent Periodorum summa omnibus infra modulum numeris pro elementis sumtis:
\[
\text{fact[um] gen[erale]}\ ((n+1)a-na)a^{n-1}
\]
\par\noindent\hfill[1796] 5. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent Der Ausdruck Periode hat hier sicher die gleiche Bedeutung wie in den \textit{Disquisitiones arithmeticae} art. 46, Werke I, S. 39. Ist \(N\) teilerfremd zu \(p\) und \(d\) der Exponent, zu dem \(N\) modulo \(p\) gehört oder allgemeiner, für den
\[
N^d\equiv1\ (\mathrm{mod.}\,p)
\]
\noindent wird, so nennt dort \textsc{Gauss} die Potenzen
\[
1,\ N,\ N^2,\ \ldotp\,\ldotp\,\ldotp,\ N^{d-1}
\]
\noindent oder ihre Reste modulo \(p\) eine Periode. Die Wendung »omnibus infra modulum numeris pro elementis sumtis« zeigt, daß in unserer Aufzeichnung der Modulus \(p\) als Primzahl gedacht ist. Nun ist für die \textls[120]{Summe} aller dieser Perioden, auch wenn ihre einzelnen Glieder durch die Reste nach dem Modul \(p\) ersetzt werden, ein dem angedeuteten Produkte ähnlicher Ausdruck nicht vorhanden. Würde unter \textls[120]{Periode} nur die Anzahl ihrer Glieder verstanden, so wäre die periodorum summa, da \(\varphi(d)\) Zahlen zum Exponenten \(d\) gehören, die auf alle Teiler \(d\) von \(p-1\) bezogene Summe \(\sum d.\varphi(d)\), für die man, wenn man in Primfaktoren zerlegt
\[
p-1=\Pi a^n
\]
\endgroup
\clearpage\SourceLeaf{524}\ArithmeticHead{495}{R}{1796 IUN. 3.—1796 IUN. 20.}
\begingroup\small
\noindent gedacht wird, den Ausdruck
\[
\Pi\frac{a^{2n+1}+1}{a+1}
\]
\noindent erhält. Zieht man nur die voneinander verschiedenen Perioden in Betracht, so ergibt sich (siehe die vorhergehende Nr. 11)
\[
\sum d=\Pi\frac{a^{n+1}-1}{a-1};
\]
\noindent beides stimmt nicht. Nimmt man aber den Ausdruck \textls[120]{Summa} im Sinne von \textls[120]{Gesamtheit} oder \textls[120]{Anzahl}, so besagte unsere Notiz nichts anderes als den Satz (\textit{Disquis. arithm.} art. 39., Werke I, S. 31)
\[
\sum\varphi(d)=p-1=\Pi a^n,
\]
\noindent was, wenn die Formel von \textsc{Gauss} richtig geschrieben ist, mit ihr übereinstimmen würde; doch wäre dann die dem Faktor des Produkts gegebene Form sehr wunderlich.

\indent Wahrscheinlich liegt aber hier ein Schreibfehler vor und der Faktor soll
\[
((n+1)a-n)a^{n-1}
\]
\noindent lauten. Bildet man nämlich für alle Reste modulo \(p\) oder, was auf dasselbe hinauskommt, für alle Exponenten \(k=1,2,\ldotp\,\ldotp\,\ldotp,p-1\) und für eine primitive Wurzel \(g\) von \(p\) die Potenzen
\[
1,\ g^k,\ g^{2k},\ \ldotp\,\ldotp\,\ldotp,\ g^{(p-2)k},
\]
\noindent so erscheint für die \(\varphi(d)\) Werte von \(k\), die teilerfremd sind zu dem Teiler \(d\) von \(p-1\), je eine \(d\)-gliedrige Periode \(\delta=\dfrac{p-1}{d}\)mal, und man erhält so eine \textls[120]{Summa} — im Sinne von Gesamtheit oder Anzahl — von
\[
\sum_{d\delta=p-1}\varphi(d).\delta
\]
\noindent Perioden. Hier ist aber
\[
\begin{aligned}
\sum_{d\delta=p-1}\varphi(d).\delta
&=(p-1)\Pi\left(1+\frac{a-1}{a}+\frac{a(a-1)}{a^2}+\ldotp\,\ldotp\,\ldotp+\frac{a^{n-1}(a-1)}{a^n}\right)\\
&=\Pi a^n.\Pi\left(1+n\frac{a-1}{a}\right)\\
&=\Pi((n+1)a-n)a^{n-1}.
\end{aligned}
\]
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\NumberedItem{13}
\indent Leges distributionis.
\par\noindent\hfill[1796] 19. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Vergl. die Bemerkung zu der Nr. 9.
\par\endgroup

\NumberedItem{14}
\indent Factorum Summae in Infinito \(=\dfrac{\pi\pi}{6}.\)Sum[mam] Num[erorum].
\par\noindent\hfill[1796] 20. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Vergl. die Notiz Nr. 31 vom 6. September 1796 und die oben S. 14 abgedruckte Aufzeichnung aus den \textit{Exercitationes Mathematicae} sowie die zugehörigen Bemerkungen oben S. 17, 18.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{525}\ArithmeticHead{496}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{15}
\indent Coepi de multiplicatoribus (in formis divisorum form[aru]m qu[adraticarum]) connexis cogitare.
\par\noindent\hfill[1796] 22. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent Vergl. Werke I, S. 476, wo zur Überschrift der Sectio quinta der \textit{Disquisitiones arithmeticae} »de formis aequationibusque indeterminatis secundi gradus« vermerkt ist: Inde a Iun. 22. 1796. Bezüglich der Begriffe »Multiplicatores connexi« und »Forma divisorum« vergl. die oben S. 80 abgedruckte Aufzeichnung, wo im ersten Satze von \textls[120]{Formen der Divisoren} und im art. 1. von \textls[120]{verbundenen}, im art. 4. von \textls[120]{zusammenhängenden} Multiplikatoren die Rede ist, sowie die zugehörigen Bemerkungen S. 83.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{16}
\indent Nova theorematis aurei demonstratio a priori toto coelo diversa eaque haud parum elegans.
\par\noindent\hfill[1796] 27. Iun.

\medskip\begingroup\small
\indent Vergl. Werke I, S. 476, Bemerkung zum art. 262. der \textit{Disquisitiones arithmeticae}, wo indes als Datum für die Auffindung dieses zweiten Beweises des quadratischen Reziprozitätsgesetzes, in Übereinstimmung mit \textsc{Gauss}' eigener Notiz in seinem Handexemplar der \textit{Disquisitiones arithmeticae}, 1796, Juli 27. angegeben ist. Aus der Reihenfolge der Nummern 15, 16, 17 des \textit{Tagebuchs} ergibt sich aber, daß Juli ein Schreibfehler ist. Wegen der Bezeichnung des Reziprozitätsgesetzes der quadratischen Reste als »theorema aureum« vergl. den Artikel 17 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 44, 45.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{17}
\indent Quaeque partitio numeri \(a\) in tria \(\square\) dat formam in tria \(\square\) separabilem.
\par\noindent\hfill[1796] 3. Iul.

\medskip\begingroup\small
\indent Man vergl. zu dieser und zu der folgenden Nr. 18 die oben S. 78 abgedruckte Aufzeichnung aus dem \textsc{Leiste}, ferner den Artikel 12 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 29, 30. Unter dem Zeichen \(\square\) ist Quadratzahl bezw. Quadrat einer Linearform, unter \textls[120]{Forma} ohne Zweifel \textls[120]{binäre} quadratische Form zu verstehen; somit weist diese Notiz schon auf die allgemeinen Ergebnisse hin, die im art. 280. der \textit{Disquisitiones arithmeticae}, Werke I, S. 318 dargestellt sind.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\clearpage\SourceLeaf{526}\ArithmeticHead{497}{R}{1796 IUN. 22.—1796 IUL.}
\par\medskip\Needspace{4\baselineskip}\begin{center}[18.\footnotemark]\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zwischen den Notizen Nr. 17 und Nr. 18 steht in der Handschrift noch eine Aufzeichnung, die \textsc{Gauss} durchstrichen hat und die darum nur schwer lesbar ist (vergl. die Nachbildung). Sie lautet wie folgt:]
\begin{center}[17a.]\end{center}
\indent Summa trium quadratorum continue proportionalium numquam primus esse potest: conspicuum exemplum novimus et quod congruum videtur. Confidamus.
\par\noindent\hfill[1796] 9. Iul.
\par\medskip\indent Wenn die drei Quadrate ganzer Zahlen \(x^2,y^2,z^2\) in laufender Proportion stehen, ist
\[
x:y:z=1:\frac{m}{n}:\frac{m^2}{n^2}.
\]
\noindent Als Summe der drei Quadrate ergibt sich also die zerlegbare Form
\[
m^4+m^2n^2+n^4=(m^2+mn+n^2)(m^2-mn+n^2),
\]
\noindent die \textls[120]{im allgemeinen} keine Primzahl darstellt. Vielleicht hat \textsc{Gauss} zunächst die Möglichkeit
\[
m^2+mn+n^2=p,\quad m^2-mn+n^2=1
\]
\noindent übersehen, die für \(m=n=1,\ p=3\) eintritt. Bei dem »conspicuum exemplum« war wohl für \(m\) oder \(n\) eine von Eins verschiedene ganze Zahl genommen worden.
\par\noindent\hfill\textsc{Bachmann.}}
\endgroup
\indent {ΕΥΡΗΚΑ!} num[erus]\(=\triangle+\triangle+\triangle\).
\par\noindent\hfill[1796] 10. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent Vergl. die Bemerkung zu der Nr. 17; es soll zum Ausdruck gebracht werden, daß jede Zahl als Summe von drei Dreieckszahlen dargestellt werden kann.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{19}
\indent Determinatio Euleriana formarum in quibus numeri compositi plus una vice continentur.
\par\noindent\hfill[1796 Iul.\quad Gottingae]

\medskip\begingroup\small
\indent Gemeint sind hier jedenfalls die Methoden, die \textsc{Euler} für die Entscheidung der Frage angegeben hat, ob eine vorgegebene Zahl von der Form \(4n+1\) eine Primzahl ist oder nicht; siehe die §§ 40—43 der Abhandlung \textit{De numeris, qui sunt aggregata duorum quadratorum}, Novi Comm. Acad. Petropol. \textbf{4} (1752/53) 1758, S. 3—40, insbesondere S. 29 ff.\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{L. Euleri Opera omnia, series I, vol. 2, S 295. Vergl. auch noch die Abhandlung \textit{Quomodo numeri praemagni sint explorandi, utrum sint primi nec ne}, Novi Comm. Acad. Petrop. \textbf{13} (1768) 1769, S. 67—88, Opera omnia, ser. I, vol. 3, S. 112.}\endgroup\ und \textit{Extrait d’une lettre de M. Fuss à M. Béguelin}, Nouv. Mémoires de l’Académie de Berlin (1776) 1779, S. 340—346\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{L. Euleri Opera omnia, ser. I, vol. 3, S. 421; diese Note ist ein ausführlicher Bericht über den Inhalt der erst nach \textsc{Eulers} Tode veröffentlichten, 1801 erschienenen Abhandlung \textit{De formulis speciei \(mxx+nyy\) ad numeros primos explorandos idoneis, earumque mirabilibus proprietatibus}, Nova Acta Acad. Petrop. \textbf{12} (1794) 1801, S. 22—46, die also \textsc{Gauss} im Juli 1796 nicht gekannt haben kann.}\endgroup. Im \textsc{Leiste} finden sich an mehreren Stellen nach diesen Methoden ausgeführte Rechnungen, so heißt es z. B. bei S. 48:
\par\endgroup
\par\smallskip\noindent\small X 1.\hfill 63\normalsize

\clearpage\SourceLeaf{527}\ArithmeticHead{498}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\indent Discerpend. 283009 in bina quadrata
\[
4225+528^2,
\]
\noindent also Primzahl.
\par\noindent\hfill\textsc{Stäckel. Schlesinger.}
\par\endgroup

\NumberedItem{20}
\indent Principia componendi scalas serierum variatim recurrentium.
\par\noindent\hfill[1796] 16. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent Vergl. die Bemerkung zu der Nr. 8. Daß \textsc{Gauss} sich auch noch im folgenden Monat mit rekurrenten Reihen beschäftigt hat, zeigt der vom 28. August 1796 datierte art. [3.] der \textit{Exercitationes mathem.}, oben S. 139.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{21}
\indent Methodus Euleriana pro demonstranda relatione inter rectangula sub segmentis rectarum sese secantium in sectionibus conicis ad omnes curvas applicata[\footnotemark].
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht \textls[120]{applicatum}.]}\endgroup
\par\noindent\hfill[1796] 31. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent \textsc{Euler} gibt in der \textit{Introductio in analysin infinitorum}, Lausannae 1748, II, § 92, 93 einen einfachen Beweis für den im wesentlichen schon von \textsc{Apollonius} (Buch 3, § 17, 19, 22) erkannten Satz: Werden durch einen Punkt \(O\) zwei Geraden gezogen, die einen Kegelschnitt in den Punkten \(A,\ B\) und \(A',\ B'\) treffen, so hat, wenn nur die Geraden ihre Richtung beibehalten, das Verhältnis der Produkte \(OA.OB\) und \(OA'.OB'\) für alle Lagen von \(O\) denselben Wert. Daß der Beweis sich auf Kurven höherer Ordnung übertragen läßt, ist \textsc{Euler} nicht entgangen; an einer spätern Stelle der \textit{Introductio} hat er dies für die Kurven dritter Ordnung ausführlich dargelegt und sagt dann (§ 247): Atque similis proprietas in lineas quarti, quinti atque superiorum ordinum competet.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{22}
\indent \(a^{2^n\mp1\,(p)}\equiv1\) semper solvere in potestate.
\par\noindent\hfill[1796] Aug. 3.\quad Gott[ingae]

\medskip\begingroup\small
\indent Diese Aufzeichnung besagt vermutlich, daß \textsc{Gauss}, wenn \(p\) eine Primzahl von der Form \(2^n\mp1\) ist, die Funktion \(x^p-1\) in Bezug auf einen Primzahlmodul in ihre Primfunktionfaktoren zu zerlegen vermochte. Vergl. \textit{Analysis Residuorum}, Werke II, S. 229 und S. 199—211; S. 209 wird der Fall \(p=31=2^5-1\) modulo 331 behandelt.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{528}\ArithmeticHead{499}{R}{1796 IUL.—1796 AUG. 18.}
\NumberedItem{23}
\indent Rationem theorematis aurei quomodo profundius perscrutari oporteat perspexi et ad hoc accingor supra quadraticas aequationes egredi conatus. Inventio formularum, quae semper per primos: \({}^{n}\!\surd1\) (numerice) dividi possunt.
\par\noindent\hfill[1796] Aug. 13.\quad Ibid. [Gottingae]

\medskip\begingroup\small
\indent Siehe Werke II, S. 230. Gemeint sind die Ausdrücke \(x^\pi-1\), für die \(p^n\equiv1\ (\mathrm{mod.}\,\pi)\). — Im letzten Satze des Textes hat die Handschrift \textls[120]{qui} statt \textls[120]{quae}.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{24}
\indent Obiter \((a+b\sqrt{-1})^{m+n\sqrt{-1}}\) evolutum.
\par\noindent\hfill[1796 Aug.] 14.

\medskip\begingroup\small
\indent Bei S. 111 des \textsc{Leiste} steht eine Aufzeichnung: »\textit{Canon quantitatum imaginariarum exponentialium}« mit Ausdrücken für \(a^{\surd-1}\) und \((a+b\surd-1)^{n\surd-1}\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{25}
\indent Rei summa iamiam intellecta. Restat ut singula muniantur.
\par\noindent\hfill[1796 Aug.] 16.\quad G[ottingae]

\medskip\begingroup\small
\indent Da diese Aufzeichnung, ebenso wie die Nummern 22, 23, 26, 27, in der Handschrift rot (in der Nachbildung im Halbton) unterstrichen ist, bezieht sie sich wahrscheinlich auf einen der in den genannten Nummern behandelten arithmetischen Gegenstände, während die Nr. 24 nur eine gelegentlich (obiter) gemachte Bemerkung darstellt.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{26}
\indent \((a^p)\equiv(a)\ \mathrm{mod.}\,p,\ a\) radix aequationis cuiusvis quomodocunque irrationalis.
\par\noindent\hfill[1796 Aug.] 18.\quad [Gottingae]

\medskip\begingroup\small
\indent Es ist dies der Satz, der im art. 350. der \textit{Analysis Residuorum}, Werke II, S. 224, in der Form
\[
(P,\rho^\tau)\equiv P\ (\mathrm{mod.}\,\tau)
\]
\noindent ausgesprochen ist. Es bedeutet also hier \((a)\) eine ganze rationale Funktion von \(x\), die für \(x=a\) verschwindet, und entsprechend \((a^p)\) die Funktion, deren Wurzeln die \(p\)-ten Potenzen der Wurzeln der ersten Funktion sind; \(p\) Primzahl.
\par\noindent\hfill\textsc{Dedekind. Bachmann.}
\par\endgroup
\par\smallskip\noindent\hfill 63\textsuperscript{*}

\clearpage\SourceLeaf{529}\ArithmeticHead{500}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{27}
\indent Si \(P,Q\) functiones alg[ebraicae] quantitatis indeterminatae fuerint inc[ognitae]. Datur:
\[
tP+uQ=1
\]
\noindent in algebra tum speciata tum numerica.
\par\noindent\hfill[1796 Aug.] 19.\quad G[ottingae]

\medskip\begingroup\small
\indent Siehe für die algebra numerica (Zahlentheorie) \textit{Analysis Residuorum}, art. 335., Werke II, S. 215, für die algebra speciata oder speciosa (Buchstabenrechnung) \textit{Demonstratio nova etc.}, 1816, art. 2., Werke III, S. 35.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{28}
\indent Exprimuntur potestates radicum aequationis propositae aggregatae per coefficientes aequationis lege perquam simplici (cum aliis quibusdam geometr[icis] in Exerc[itationibus]).
\par\noindent\hfill[1796 Aug.] 21.\quad G[ottingae]

\medskip\begingroup\small
\indent Vergl. die Bemerkung zu der Nr. 6, oben S. 490. Der art. [2.] der dort angeführten Leisteaufzeichnung (oben S. 128) zeigt, daß es sich hier um die \textls[120]{explizite} Darstellung der Potenzsummen der Wurzeln durch die Koeffizienten einer algebraischen Gleichung handelt. Für \(n=1,2,3,4\) finden sich diese Formeln bei \textsc{Albert Girard} in der \textit{Invention nouvelle en l’Algèbre}, Amsterdam 1629 (neue Ausgabe Leyden 1884), die allgemeine Darstellung mit dem von \textsc{Gauss} gefundenen Bildungsgesetz gibt \textsc{Waring} in den \textit{Miscellanea analytica de aequationibus algebraicis etc.}, Cambridge 1762\footnote{Vergl. hierzu L. \textsc{Saalschütz}, Bibliotheca mathematica (3) \textbf{9}, 1908, S. 65.}. In \textsc{Eulers} \textit{Introductio in analysin infinitorum}, Lausannae 1748, Liber I, § 166, S. 128 findet man bloss die \textsc{Newton}schen Formeln, die keine independente, sondern nur eine rekurrente Darstellung der Potenzsummen geben. In der Abhandlung \textit{Observationes circa radices aequationum}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Novi Comm. Acad. Petrop. \textbf{15} (1770) 1771, S. 51.}\endgroup\ hat auch \textsc{Euler} eine independente Darstellung der Potenzsummen abzuleiten versucht, doch ist er zu keinem so übersichtlichen Bildungsgesetz gelangt, wie es bei \textsc{Waring} und \textsc{Gauss} vorliegt. Wie wenig bekannt \textsc{Warings} Darstellung geblieben war, geht u. a. daraus hervor, daß von ihr in \textsc{Klügels} \textit{Mathematischem Wörterbuch} I, Leipzig 1803, wo S. 467 und 507 (fälschlich als 495 numeriert) von den \textsc{Newton}schen und den expliziten \textsc{Girard}schen Formeln gehandelt wird, nicht die Rede ist. Auch die im art. [1.] der Leisteaufzeichnung (oben S. 127) angegebene explizite Darstellung der Gleichungskoeffizienten durch die Potenzsummen findet sich bei \textsc{Waring} a. a. O., und zwar gibt \textsc{Waring} die allgemeinen Formeln für ein beliebiges \(n\), während \textsc{Gauss} sich auf die vier ersten Koeffizienten beschränkt.

\indent Die in unserer Tagebuchnotiz erwähnten \textit{Exercitationes Mathematicae}, die oben S. 138 abgedruckt sind, haben bei den artt. [1.], [2.] in der Tat dieselbe Zeitangabe, 21. August 1796.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\clearpage\SourceLeaf{530}\ArithmeticHead{501}{R}{1796 AUG. 19—1796 SEPT. 2.}
\NumberedItem{29}
\indent Summatio Seriei infinitae
\[
1+\frac{x^n}{1\ldotp\,\ldotp\,\ldotp n}+\frac{x^{2n}}{1\ldotp\,\ldotp\,\ldotp2n}\ \text{etc.}
\]
\noindent\hfill eod[em die, 1796 Aug. 21.]

\medskip\begingroup\small
\indent Die Reihe befriedigt die Differentialgleichung
\[
\frac{d^n u}{dx^n}=u
\]
\noindent mit den Anfangsbedingungen, daß für \(x=0,\ u=1\) und die \(n-1\) ersten Derivierten gleich Null sind. Daraus ergibt sich
\[
\sum_{\nu=0}^{\infty}\frac{x^{\nu n}}{(\nu n)!}=\frac1n\sum_{\kappa=1}^{n}e^{x\left(\cos\frac{2\kappa\pi}{n}+i\sin\frac{2\kappa\pi}{n}\right)};
\]
\noindent vergl. die Bemerkung zum art. [3.] der \textit{Exercitationes mathematicae}, oben S. 143, 144. Über Funktionen dieser Art, die \textsc{Hoene-Wronski} (\textit{Philosophie des Mathématiques}, Paris 1811) als \textls[120]{Sinus} bezw. \textls[120]{Kosinus höherer Ordnung} bezeichnet hat, gibt es eine umfangreiche Literatur, die bei S. \textsc{Günther}, \textit{Die Lehre von den . . . Hyperbelfunktionen}, Halle 1881, und bei K. \textsc{Wallner}, Programm der K. Realschule Rothenburg o. T. 1913, zusammengestellt ist.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\par\medskip\Needspace{4\baselineskip}\begin{center}[30].\end{center}
\indent Minutiis quibusdam exceptis feliciter scopum attigi scil[icet] si
\[
p^n\equiv1\ (\mathrm{mod}\,\pi),
\]
\noindent fore \(x^\pi-1\) compositum e factoribus gradum \(n\) non excedentibus \textls[120]{et proin aequationem conditionalem fore solubilem}; unde duas theor[ematis] aurei demonstr[ationes] deduxi.
\par\noindent\hfill[1796] Sept. 2.\quad G[ottingae]

\medskip\begingroup\small
\indent Siehe \textit{Analysis Residuorum} art. 360., Werke II, S. 230, sowie die Tagebuchnotizen Nr. 23 vom 13. August 1796 und Nr. 68 vom 21. Juli 1797. Die \textls[120]{aequatio conditionalis} ist vermutlich dieselbe, die \textsc{Gauss} sonst \textls[120]{aequatio auxiliaris} genannt hat, vergl. \textit{Analysis Residuorum} artt. 365. und 366., Werke II, S. 233, 234, wo sich die beiden Beweise des »theorematis aurei« finden. Die \textls[120]{Minutia excepta} sind die am Ende des art. 363., Werke II, S. 232 erwähnten Schwierigkeiten, die erst in der Tagebuchnotiz Nr. 68 als behoben angemerkt werden.
\par\noindent\hfill\textsc{Dedekind. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{531}\ArithmeticHead{502}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{31}
\indent Numeros fractionum inaequalium quarum denominatores certum limitem non superant ad numerum fractionum omnium quarum num[eratores] aut denom[inatores] sint diversi infra eundem limitem in infinito ut \(6:\pi\pi\).
\par\noindent\hfill[1796] Sept. 6.

\medskip\begingroup\small
\indent Vergl. die Bemerkung zu der Nr. 14, oben S. 495.
\par\endgroup

\NumberedItem{32}
\indent Si \(\displaystyle\int\frac{dx}{\surd(1-x^3)}\) stat[uatur] \(\Pi:x=z\) et \(x=\Phi:z\), erit
\[
\begin{aligned}
\Phi:z={}&z-\frac18z^4+\frac1{112}z^7-\frac1{1792}z^{10}+\frac3{1792.52}z^{13}\\
&-\frac{3.185}{1792.52.14.15.16}z^{16}\ \ldotp\,\ldotp\,\ldotp
\end{aligned}
\]
\noindent\hfill[1796] Sept. 9.

\medskip\begingroup\small
\indent Vergl. den art. [5.] der \textit{Exercitationes mathematicae}, oben S. 140 und die zugehörige Anmerkung S. 144. Im Zähler des Koeffizienten von \(z^{16}\) muß es statt 185 heißen 165\footnote{Der Koeffizient von \(z^{16}\) lautet nämlich, vergl. S. 140 letzte Zeile
\[
-\frac{1.3.3.5.5.9.9.11.11.15}{1.2.3.4.5.6.7.8.9.10.11.12.13.14.15}\mathpunct{\raisebox{.5ex}{\normalfont .}}
\]
}. Das hier betrachtete Integral kommt auch in der oben S. 152 abgedruckten Leisteaufzeichnung vor. In der Werke VIII, S. 93 abgedruckten, aus dem Jahre 1800 stammenden Aufzeichnung untersucht \textsc{Gauss} die Umkehrung des Integrals \(\displaystyle\int\frac{dx}{\sqrt{1+x^3}}\). Vergl. auch die folgende Notiz Nr. 33.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{33}
\indent Si
\[
\Phi:\int\frac{dx}{\surd(1-x^n)}=x
\]
\noindent erit:
\[
\Phi:z=z-\frac{1.z^n}{2.n+1}A+\frac{n-1.z^n}{4.2n+1}B-\frac{nn-n-1.[z^n]}{2.n+1.3n+1}C\ \ldotp\,\ldotp\,\ldotp
\]
\noindent\hfill[1796] Sept. 14.

\medskip\begingroup\small
\indent Hier bedeutet (vergl. die Bemerkung zum art. [5.] der \textit{Exercitationes mathematicae}, oben S. 144) \(A\) das erste Glied der Reihe, also \(z\), \(B\) das zweite, also \(+\frac{1.z^n}{2(n+1)}.z\), \(C\) das dritte, also \(\frac{(n-1)z^n}{4(2n+1)}.\frac{1.z^n}{2(n+1)}.z\) u.s.w. Diese Schreibweise wird auf \textsc{Newton} zurückgeführt. Für \(n=3\) ergeben sich die in der vorhergehenden Nummer betrachteten Ausdrücke.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{532}\ArithmeticHead{503}{R}{1796 SEPT. 6—1796 SEPT. 17.}
\NumberedItem{34}
\indent Methodus facilis inveniendi aeq[uationem] in \(y\) ex aeq[uatione] in \(x\), si ponatur:
\[
x^n+ax^{n-1}+bx^{n-2}\ \ldotp\,\ldotp\,\ldotp=y.
\]
\noindent\hfill[1796 Sept. 16.]

\medskip\begingroup\small
\indent \textsc{Gauss} hat wohl die sogenannte \textsc{Tschirnhausen}sche Transformation im Auge: Aus einer Gleichung: \(x^m+Ax^{m-1}+Bx^{m-2}+\ldotp\,\ldotp\,\ldotp+M=0\) soll die transformierte Gleichung in \(y\) abgeleitet werden, wenn \(y=x^n+ax^{n-1}+bx^{n-2}+\ldotp\,\ldotp\,\ldotp\) ist. Es könnte dann mit der \textls[120]{bequemen Methode}, die Gleichung in \(y\) zu finden, die mittels der Potenzsummen gemeint sein, die für den besondern Fall \(y=x^\tau\) im art. 348. der \textit{Analysis Residuorum}, Werke II, S. 223 als \textls[120]{Solutio prima} auseinandergesetzt ist. Man hätte so eine unmittelbare Anknüpfung an die Notiz Nr. 28 vom 21. August 1796.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{35}
\indent Fractiones quarum denominator continet quantitates irrationales (quomodocunque?) in alias transmutare ab hoc incommodo liberatas.
\par\noindent\hfill[1796] Sept. 16.

\medskip\begingroup\small
\indent Vermutlich handelt es sich um die Umwandlung einer gebrochenen rationalen Funktion einer Wurzel einer algebraischen Gleichung in eine ganze rationale Funktion dieser Wurzel. Ausführlich behandelt \textsc{Gauss} die »principia talis transformationis, quum in libris algebraicis non inveniantur« im art. 11. der \textit{Methodus nova integralium valores per approximationem inveniendi} (Werke III, S. 177). Auf die Möglichkeit einer solchen Umwandlung wird auch schon im art. 360. III der \textit{Disquisitiones arithmeticae} (Werke I, S. 453) hingewiesen.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{36}
\indent Coefficientes aeq[uationis] auxiliariae eliminationi inservientis ex radicibus aeq[uationis] datae determinati.
\par\noindent\hfill eod[em die, 1796 Sept. 16.]

\medskip\begingroup\small
\indent Vermutlich hängt diese Aufzeichnung mit den Untersuchungen über Elimination zusammen, von denen in der Aufzeichnung Nr. 89 des \textit{Tagebuchs} vom Juni 1798 die Rede ist.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{37}
\indent Nova methodus qua resolutionem aequationum universalem investigare forsitanque invenire licebit. Scil[icet] transm[utetur] aeq[uatio] in aliam, cuius
\clearpage\SourceLeaf{533}\ArithmeticHead{504}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\noindent radices
\[
\alpha\rho'+\beta\rho''+\gamma\rho'''+\ldotp\,\ldotp\,\ldotp,
\]
\noindent ubi
\[
{}^{n}\!\surd1=\alpha,\ \beta,\ \gamma\ \text{etc.}
\]
\noindent et \(n\) numerus aequationis gradum denotans.
\par\noindent\hfill[1796] Sept. 17.

\medskip\begingroup\small
\indent Diese Aufzeichnung zeigt, daß \textsc{Gauss} mit Hilfe der sogenannten \textsc{Lagrange}schen Resolvente\footnote{Siehe \textsc{Lagrange}, \textit{Réflexions sur la résolution algébrique des équations}, Nouveaux Mémoires de l’Académie, année 1770, Berlin 1772, S. 134 und \textit{Suite des réflexions etc.}, ebenda, année 1771, Berlin 1773, S. 138, besonders S. 163 der \textit{Suite}, Oeuvres III, S. 331. Eine deutsche Übersetzung beider Teile dieser Abhandlung findet sich in \textit{Leonh. Eulers Einleitung in die Analysis des Unendlichen}, . . . übersetzt und mit . . . Zusätzen begleitet von J. A. Chr. \textsc{Michelsen}, 3. Buch: \textit{Die Theorie der Gleichungen aus den Schriften der Hrn. Euler und de la Grange}, Berlin 1791, S. 271 ff.; der zweite Teil beginnt auf S. 378. \textsc{Gauss} hat das \textsc{Michelsen}sche \textit{dritte Buch} spätestens im April 1797 gekannt, da er es in der Abhandlung \textit{Neuer Beweis des Lagrangeschen Lehrsatzes} (Werke VIII, S. 76) anführt, die er etwa im April 1797 (nämlich dritthalb Jahre vor dem 8. Oktober 1799, siehe den Brief an \textsc{Hindenburg} von diesem Tage, oben S. 429) durch \textsc{Kaestner} hat an \textsc{Hindenburg} senden lassen; vergl. auch die Tagebuchnotiz Nr. 49 vom 27. Dezember 1796. Die Arbeit von \textsc{Lagrange}, \textit{Réflexions sur la résolution etc.}, von der hier die Rede ist, meint \textsc{Pfaff} in dem oben S. 101 abgedruckten Briefe, wenn er S. 104, Zeile 5, 4 v. u. von »der früheren Abhandlung von \textsc{La Grange}, die bekanntlich auch von \textsc{Michelsen} deutsch übersetzt ist« spricht.}\ die algebraische Auflösbarkeit der allgemeinen algebraischen Gleichung untersucht und damals noch an die Möglichkeit gedacht hat, die Auflösung auf diese Weise auch wirklich zu finden. Daß \textsc{Gauss} sich viel mit dieser Frage beschäftigt hat, geht aus einer Stelle des nicht veröffentlichten Teiles des \textls[120]{Caput sextum} der \textit{Analysis Residuorum}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Über diese Handschrift (Ea 9, Kapsel 40) vergleiche man die Bemerkungen, die R. \textsc{Dedekind} dem Abdruck zweier Abschnitte, Werke II, S. 240 hinzugefügt hat, und den Artikel 2 von P. \textsc{Bachmanns} Aufsatz »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 6; danach ist das 6. Kapitel der \textit{Analysis Residuorum} vermutlich vor dem 20. Juli 1797 verfaßt worden.}\endgroup\ hervor, wo es im art. 262. heißt:
\par\endgroup

\indent Post illustrissimorum Geometrarum labores repetitos nulla spes superesse videtur Aequationum solutionem generalem possibilem esse (i. e. reductionem ad aequationes puras\textsuperscript{\(\dagger\))}). Sed tamen maxime est memorabile, aequationes omnes, ad quas solutio aequationis \(x^n=1\) ducit, resolvi sive ad puras eiusdem gradus reduci posse . . . .
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}
\par\indent \(\dagger\)) Nos etiam huic rei multum operae impendimus; et tantum non de impossibilitate sumus certi. Forsan, quae in hoc genere meditati sumus et quae forsan ad demonstrationem rigorosam huius impossibilitatis ducere possunt, alia occasione publici iuris faciemus.

\clearpage\SourceLeaf{534}\ArithmeticHead{505}{R}{1796 SEPT. 17.—1796 OCTOB. 1.}
\begingroup\small
\indent Diese Stelle zeigt auch, daß \textsc{Gauss} schon im Jahre 1797 zu der Überzeugung gelangt war, die allgemeine algebraische Gleichung sei durch Wurzelziehen nicht auflösbar; öffentlich ausgesprochen hat er diese Überzeugung erst im art. 9. der \textit{Inauguraldissertation} (1799, Werke III, S. 17) und im art. 359. der \textit{Disquisitiones arithmeticae} (1801, Werke I, S. 449).

\indent Die Anwendung der \textsc{Lagrange}schen Resolvente auf die Kreisteilungsgleichung (siehe \textit{Disquisitiones arithmeticae} art. 360., Werke I, S. 450) ist erst in den Tagebuchnotizen Nr. 65 und Nr. 66 vom Juli 1797 angezeigt.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{38}
\indent In mentem mihi venit radices aeq[uationis] \(x^n-1\ [=0]\) ex aeq[uationibus] communes radices habentibus elicere ut adeo plerumque tantum aequationes coefficientibus rationalibus gaudentes resolvi oporteat.
\par\noindent\hfill[1796] Sept. 29. Bruns[vigae\textsuperscript{*)}]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zwischen dem 17. und dem 29. September 1796 scheint \textsc{Gauss} von Göttingen nach Braunschweig abgereist zu sein. Es wären dann die Tagebuchnotizen Nr. 4 bis Nr. 37 in Göttingen geschrieben; bei der Nr. 38 beginnt auch andere Tinte.]}\endgroup

\medskip\begingroup\small
\indent Wahrscheinlich hat \textsc{Gauss} hier die Zurückführung der Auflösung der Gleichung \(x^n=1\) auf
\[
x^{a^\alpha}=1,\quad x^{{a'}^{\alpha'}}=1,\quad x^{{a''}^{\alpha''}}=1,\quad\ldotp\,\ldotp\,\ldotp
\]
\noindent im Auge, wenn \(n=a^\alpha.{a'}^{\alpha'}.{a''}^{\alpha''}\ \ldotp\,\ldotp\,\ldotp\) ist und \(a,a',a'',\ldotp\,\ldotp\,\ldotp\) lauter verschiedene Primzahlen bedeuten, vergl. \textit{Disquisitiones arithmeticae}, art. 336. (Werke I, S. 413) und art. 366. (Werke I, S. 463); hier ist auch noch weiter von der Zurückführung der Gleichungen die Rede, deren Grad eine Primzahlpotenz ist, auf solche vom Primzahlgrad, was aber die Kenntnis der Lösungen von \(x^\alpha=1,\ x^{\alpha'}=1,\ x^{\alpha''}=1,\ldotp\,\ldotp\,\ldotp\), also die Einführung von Irrationalitäten erfordert. Vergl. auch den ersten Absatz des art. [2.] des nachgelassenen Bruchstücks \textit{Über die Unzerlegbarkeit der Kreisteilungsgleichung}, oben S. 118\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Die Angabe von \textsc{Gauss} oben S. 118 Zeile 7 v. u., die Zahlen \(\beta,\beta',\ldotp\,\ldotp\,\ldotp\) seien Divisoren von
\[
a^{\alpha-1}(a-1),\ {a'}^{\alpha'-1}(a'-1),\ \ldotp\,\ldotp\,\ldotp
\]
trifft nicht zu, es kommen vielmehr für \(\beta\) nur die \(a^{\alpha-1}(a-1)\) Zahlen in Frage, die kleiner als \(a^\alpha\) und zu \(a^\alpha\) teilerfremd sind, und entsprechend für \(\beta',\beta'',\ldotp\,\ldotp\,\ldotp\).}\endgroup, und besonders den art. 238. des aus dem Jahre 1797 stammenden 6. Kapitels der \textit{Analysis Residuorum}, Werke II, S. 199.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{39}
\indent Aequatio tertii gradus est haec:
\[
x^3+xx-nx+\frac{nn-3n-1-mp}{3}=0,
\]
\noindent ubi \(3n+1=p\) et \(m\) numerus resid[uorum] cubic[orum] similes sui excipientes. Unde sequitur si \(n=3k\), fore \(m+1=3l\); si \(n=3k\pm1\), fore \(m=3l\).
\par\vfill\noindent\textsc{X1.}\hfill64
\clearpage\SourceLeaf{535}\ArithmeticHead{506}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\indent Sive
\[
z^3-3pz+pp-8p-9pm=0.
\]
\noindent Hoc [modo]\(m\) penitus determinatum, \(m+1\) semper \(\square+3\square\).
\par\noindent\hfill[1796] Octob. 1. Bruns[vigae]

\medskip\begingroup\small
\indent Es bedeutet hier \(m\) die Anzahl der Lösungen der Kongruenz
\[
1+g^{3t}\equiv g^{3z}\ (\operatorname{mod.}p),
\]
\noindent also dasselbe, was im art. 358. der \textit{Disquisitiones arithmeticae}, Werke I, S. 445 mit \((\mathfrak K,\mathfrak K)=a-1\) bezeichnet wird\footnote{Die dort mit \(n,m\) bezeichneten Größen heißen in unserer Tagebuchnotiz \(p,n\).}. Setzt man ferner, unter Beibehaltung der dortigen Zeichen \(k,a,b,c,\ k=2a-b-c\), so ist
\[
m=\frac{k+n}{3}-1.
\]
\noindent Die erste der obigen Gleichungen nimmt dann die Gestalt an
\[
x^3+x^2-nx-\tfrac19(kp+n)=0
\]
\noindent und geht durch die Substitution \(z=3x+1\) in die zweite Gleichung über. Da zudem nach art. 358. der \textit{Disquisitiones arithmeticae}, Werke I, S. 447, Gleichung II,
\[
m+1=\frac{k+n}{3}=a^2+b^2+c^2-ab-ac-bc
\]
\noindent ist, so folgt
\[
\begin{aligned}
4(m+1)&=(2a-b-c)^2+3(b-c)^2,\\
&=(2b-a-c)^2+3(a-c)^2\\
&=(2c-a-b)^2+3(b-c)^2.
\end{aligned}
\]
\noindent Da nach Werke I, S. 447, Gleichung I, \(a+b+c=n\), also gerade ist, so ist eine der Zahlen \(a,b,c\), etwa \(a\), und die Summe und die Differenz der beiden andern, \(b\pm c\), gerade, also
\[
m+1=\left(a-\frac{b+c}{2}\right)^2+3\left(\frac{b-c}{2}\right)^2.
\]
\noindent Die zweite Gleichung hat \textsc{Gauss} auch in sein Exemplar von \textsc{Lamberts} \textit{Tabellen}, S. 223 eingeschrieben, und zwar in der Form
\[
z^3-3pz-p(9a-(p+1))\ [=0]
\]
\noindent mit der Angabe
\[
4p=3NN+(9a-p-1)^2;
\]
\noindent hier haben \(p,a\) die obige Bedeutung und man hat, wie aus den sieben letzten Zeilen von S. 447, Werke I hervorgeht, \(N=3(b-c)\) zu nehmen. Beispiele findet man in der oben S. 111 abgedruckten Leisteaufzeichnung. Vergl. auch die Tagebuchnotiz Nr. 67 vom 20. Juli 1797, ferner den Artikel 15 des \textsc{Bachmann}schen Aufsatzes, Werke X2, S. 39.

\indent Im Texte muß es statt \textls[120]{excipientes} wohl heißen \textls[120]{excipientium}.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{536}\ArithmeticHead{507}{R}{1796 OCTOB. 1.—1796 OCT. 21.}
\NumberedItem{40}
\indent Aequationis
\[
x^p-1=0
\]
\noindent radices per integros multiplicatae aggregatae cifram producere non possunt.
\par\noindent\hfill[1796] \(\odot\) Oct. 9. Brunsv[igae]

\medskip\begingroup\small
\indent Wenn \(p\) eine Primzahl ist, so bedeutet die Aussage, daß die primitiven Wurzeln von \(x^p-1=0\) mit ganzen Zahlen multipliziert nicht die Summe Null geben können, die Irreduzibilität der Kreisteilungsgleichung; siehe den art. 341. der \textit{Disquisitiones arithmeticae}, Werke I, S. 417. Für einen zusammengesetzten Exponenten vergleiche man die Tagebuchaufzeichnung Nr. 136 vom 12. Juni 1808.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{41}
\indent Quaedam sese obtulerunt de multiplicatoribus aequationum, ut certi termini eiiciantur, quae praeclara pollicentur.
\par\noindent\hfill[1796] \(\odot\) Oct. 16. Bruns[vigae]

\medskip\begingroup\small
\indent Unter multiplicatores versteht \textsc{Gauss} hier wohl Transformationen, möglicherweise \textsc{Tschirnhausen}sche, also solche von der in der Nr. 34 betrachteten Form. Man hätte dann die vorliegende Aufzeichnung auf die Beseitigung gewisser Gleichungskoeffizienten durch \textsc{Tschirnhausen}sche Transformationen zu beziehen. Die Wendung »praeclara pollicentur« scheint anzudeuten, daß die Frage nach der Auflösbarkeit der allgemeinen Gleichung durch Wurzelgrößen das Ziel dieser Untersuchungen gebildet habe, und die beiden folgenden, für sich nicht zu deutenden Nummern 42, 43 können Fortschritte auf dem hier eingeschlagenen Wege ankündigen. Die rote Unterstreichung in der Handschrift würde dann auf die in der Bemerkung zu der Nr. 37 genannten Veröffentlichungen in der \textit{Dissertation} und in den \textit{Disquisitiones arithmeticae} zu beziehen sein.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{42}
\indent Lex detecta: quando et demon[stra]ta erit systema ad perfectionem evexerimus.
\par\noindent\hfill[1796] Oct. 18. Brunsv[igae]

\NumberedItem{43}
\indent Vicimus GEGAN.
\par\noindent\hfill[1796] Oct. 21, Bruns[vigae]
\par\vfill\noindent\hfill64\textsuperscript{*}

\clearpage\SourceLeaf{537}\ArithmeticHead{508}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{44}
\indent Formula interpolationis elegans.
\par\noindent\hfill[1796] Nov. 25. G[ottingae]

\medskip\begingroup\small
\indent \textsc{Gauss} hat vielleicht hier die sogenannte \textsc{Lagrange}sche Interpolationsformel gemeint. Sie findet sich in \textsc{Lagranges} \textit{Leçons élémentaires sur les mathématiques} (Oeuvres de \textsc{Lagrange} VII, S. 286), die nach den Angaben in den Oeuvres zuerst in den zwei Ausgaben der Séances des Écoles normales, an III (1794—1795) erschienen sind und dann wieder im Journal de l’École Polytechnique, tome 2 (1812) abgedruckt wurden. Vorher war übrigens schon \textsc{Waring} zu dieser Formel gelangt. (Vgl. A. \textsc{von Braunmühl}, Bibliotheca mathematica (3) 2, 1904, S. 95 und 96). Bei \textsc{Gauss} steht die fragliche Formel in der aus seinem Nachlaß herausgegebenen Abhandlung \textit{Theoria interpolationis methodo nova tractata} (Werke III, S. 273), deren erster Entwurf nach \textsc{Schering} (ebenda, S. 328) aus dem Jahre 1805 zu stammen scheint. Auch in dem Aufsatz \textit{Über Interpolation} von J. F. \textsc{Encke} (Berliner Astronomisches Jahrbuch, 1830, Ges. math. u. astron. Abhandlungen, Berlin 1888, S. 4), der aus den bei \textsc{Gauss} im Jahre 1812 gehörten Vorlesungen hervorgegangen ist, spielt die Interpolationsformel eine grundlegende Rolle; endlich findet sie sich im art. 7. der Abhandlung \textit{Methodus nova integralium valores per approximationem inveniendi} (1814, Werke III, S. 172).
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{45}
\indent Incepi Expressionem
\[
1-\frac1{2^\omega}+\frac1{3^\omega}\ \cdotp\,\cdotp\,\cdotp
\]
\noindent in seriem transmutare secundum potestates ipsius \(\omega\) progredientem.
\par\noindent\hfill[1796] Nov. 26. G[ottingae]

\medskip\begingroup\small
\indent Mit der hier von \textsc{Gauss} betrachteten Reihe hat sich \textsc{Euler} in der Arbeit, Histoire de l’Académie Berlin, 17 (1761) 1768, Mémoires, S. 83 beschäftigt (vergl. E. \textsc{Landau}, Bibliotheca mathem. (3) 7, S. 69). Daß diese Reihe nur dann unbedingt konvergiert, wenn der reelle Teil von \(\omega\), \(\Re(\omega)\), größer ist als Eins, daß sie ferner, wie unsere Tagebuchnotiz angibt, in eine gewöhnliche Potenzreihe von \(\omega\) verwandelt werden kann und daß diese Potenzreihe dann beständig konvergent ist, folgt aus \textsc{Riemanns} Abhandlung, Monatsberichte der Berliner Akademie 1859, S. 671, Werke, 2. Aufl. 1892, S. 145. Nach neueren Untersuchungen ist die ursprüngliche Reihe für \(0<\Re(\omega)\leqq1\) bedingt konvergent.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{46}
\indent Formulae trigonometricae per series expressae.
\par\noindent\hfill[1796] per Dec.

\NumberedItem{47}
\indent Differentiationes generalissimae.
\par\noindent\hfill[1796] Dec. 23.

\medskip\begingroup\small
\indent Es handelt sich jedenfalls um die Differentiation mit einem Index, der keine positive ganze Zahl ist.
\par\endgroup
\clearpage\SourceLeaf{538}\ArithmeticHead{509}{R}{1796 NOV. 25—1797 IAN. 7.}
\begingroup\small
\noindent Versuche, die sich auf solche Verallgemeinerungen beziehen, finden sich schon bei \textsc{Leibniz} in verschiedenen Briefen\footnote{Eine Zusammenstellung der einschlägigen Briefstellen gibt C. W. \textsc{Borchardt} in \textsc{Boncompagnis} Bulletino di bibliografia 2, 1869, S. 277, Ges. Werke, 1888, S. 486.}. \textsc{Gauss} hat wohl an \textsc{Euler} angeknüpft, siehe dessen Abhandlung \textit{De progressionibus transcendentibus etc.}, Comm. Acad. Petrop. 5 (1730/31) 1738, S. 36, besonders S. 55. Im Nachlaß von \textsc{Gauss} findet sich keine Spur dieser Untersuchungen.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{48}
\indent Curvam parabolicam quadrare suscepi, cuius puncta quotcunque dantur.
\par\noindent\hfill[1796] Dec. 26.

\medskip\begingroup\small
\indent Hierher gehörige Formeln finden sich bei S. 13 des \textsc{Leiste}.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{49}
\indent Demonstrationem genuinam theorematis \textsc{La Grang}iani detexi.
\par\noindent\hfill[1796] Dec. 27.

\medskip\begingroup\small
\indent Aus dem oben S. 429 abgedruckten Briefe von \textsc{Gauss} an C. F. \textsc{Hindenburg} vom 8. Oktober 1799 geht hervor, daß \textsc{Gauss} etwa im April 1797 einen Aufsatz mit seinem Beweise des \textsc{Lagrange}schen Lehrsatzes durch \textsc{Kaestner} an \textsc{Hindenburg} hat senden lassen, damit dieser den Aufsatz in seinem Archiv der reinen und angew. Mathematik veröffentliche. Die Veröffentlichung ist unterblieben und, wie \textsc{Sartorius v. Waltershausen}\textsuperscript{*)} berichtet, »kam das eingesandte Manuskript nie wieder zum Vorschein«. Es befindet sich jedoch im Gaussarchiv eine Handschrift dieses Beweises, die Werke VIII, S. 76 abgedruckt ist. Eine etwas andere Darstellung desselben Beweises mit weniger Text ist im \textsc{Leiste} neben den Druckseiten 10—12 aufgezeichnet. Vergl. auch die Nr. 86 vom Mai 1798.
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{\textit{Gauss zum Gedächtniss}, 1856, S. 22; einige irrtümliche Angaben, die sich an dieser Stelle finden, sind schon oben S. 444 berichtigt worden.}\endgroup
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{50}
\[
\left.\begin{aligned}
\int\surd\sin x.dx&=2\int\frac{yy\,dy}{\surd(1-y^4)}\\[.5ex]
\int\surd\operatorname{tang}x.dx&=2\int\frac{dy}{{}^{4}\!\surd(1-y^4)}\\[.5ex]
\int\surd\frac1{\sin x}.dx&=2\int\frac{dy}{\surd(1-y^4)}
\end{aligned}\right\}\quad yy=\genfrac{}{}{0pt}{}{\sin}{\cos}x.
\]
\noindent\hfill1797 Ian. 7.

\medskip\begingroup\small
\indent Zu dem ersten und dritten der hier auftretenden Integrale vergl. die in dem Abschnitt [I.] der \textit{Ältesten Untersuchungen über lemniskatische Funktionen}, art. [1.], S. 145 und art. [3.], S. 146 wiedergegebenen
\par\endgroup
\clearpage\SourceLeaf{539}\ArithmeticHead{510}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent Leisteaufzeichnungen, sowie die dazugehörigen Bemerkungen S. 149, wo auch Literaturnachweise gegeben sind. Das zweite Integral ist ein besonderer Fall des in der Nr. 53 vom 12. Januar 1797 aufgezeichneten Integrals \(\displaystyle\int\frac{dx}{\sqrt[n]{1-x^n}}\), das durch die Substitution\footnote{Für \(n=4\) ist diese Substitution bei S. 27 des \textsc{Leiste} ausgeführt; ebenda bei S. 104 finden sich mit der Überschrift »\textls[120]{Untersuchungen über das Integral} \(\displaystyle y=\int\frac{dx}{{}^{4}\!\surd(1-x^4)}\)« Reihenentwicklungen und numerische Rechnungen.}\ \(z^n=\frac{1-x^n}{x^n}\) in \(\displaystyle-\int\frac{z^{n-2}\,dz}{1+z^n}\) übergeht und so wieder als besonderer Fall des in der Nr. 54 betrachteten Integrals \(\displaystyle\int\frac{x^n\,dx}{1+x^m}\) erscheint.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{51}
\indent Curvam (elasticam) lemniscatam a
\[
\int\frac{dx}{\surd(1-x^4)}
\]
\noindent pendentem perscrutari coepi.
\par\noindent\hfill[1797] Ian. 8.

\medskip\begingroup\small
\indent Damit stimmt überein die auf dem letzten Blatte der Scheda Ac befindliche Notiz: »Functiones lemniscaticas considerare coeperamus 1797. Januar. 8.«, siehe oben S. 206. Daß \textsc{Gauss} schon früher die Umkehrung des lemniskatischen Integrals in eine Reihe entwickelt hatte (siehe den art. [6.] der \textit{Exercitationes mathematicae}, oben S. 141), steht mit diesen Angaben nicht im Widerspruch, sondern zeigt, daß \textsc{Gauss} erst am 8. Januar 1797 die volle Bedeutung des lemniskatischen Integrals erkannt und es zum Ausgangspunkte einer selbständigen Theorie gemacht hat, während es ihm früher nur als ein einzelner Fall des allgemeinen Integrals
\[
\int\frac{dx}{\surd(1-x^n)}
\]
\noindent erschienen war (siehe die Tagebuchaufzeichnungen Nr. 32 und Nr. 33 vom September 1796). Die wahre Eigenart des Falles \(n=4\) hat \textsc{Gauss} durch Anwendung des \textsc{Euler}schen Additionstheorems erkannt; dies zeigen die oben S. 147 ff. in den artt. [4.]—[7.] abgedruckten Leistenotizen. Daß diese Notizen mit den am 8. Januar 1797 begonnenen Untersuchungen in Verbindung stehen, geht auch schon aus dem äußerlichen Merkmal hervor, daß hier wie dort in der Überschrift das Wort \textit{elastica} durchstrichen und an seine Stelle \textit{lemniscata} gesetzt ist.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{52}
\indent Criterii \textsc{Euler}iani rationem sponte detexi.
\par\noindent\hfill[1797] Ian. 10.

\medskip\begingroup\small
\indent Die beiden folgenden Notizen Nr. 53, 54 (vergl. auch Nr. 50) zeigen, daß es sich um das \textsc{Euler}sche (richtiger \textsc{Newton}sche) Kriterium für die sogenannten binomischen Integrale \(\int x^{m-1}(a+bx^n)^{\frac\mu\nu}\,dx\) handelt. Siehe \textsc{Euler}, \textit{Institutiones calculi integralis} I, 1768, § 104, Opera omnia, ser. I, vol. 11, S. 62.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{540}\ArithmeticHead{511}{R}{1797 IAN. 7—1797 IAN. 19.}
\NumberedItem{53}
\indent Integrale completum
\[
\int\frac{dx}{{}^{n}\!\surd(1-x^n)}
\]
\noindent ad circ[uli] quadr[aturam] reducere commentus sum.
\par\noindent\hfill[1797] Ian. 12.

\medskip\begingroup\small
\indent Vergl. die Bemerkung zu der Nr. 50 und die Nr. 59 vom 2. März 1797. Im § 352 von \textsc{Eulers} \textit{Institutiones calculi integralis} I, 1768, Opera omnia, ser. I, vol. 11, S. 226, wird für dieses \textit{integrale completum} der Wert
\[
\int\limits_0^1\frac{dx}{{}^{n}\!\surd(1-x^n)}=\frac\pi{n\sin\frac\pi n}
\]
\noindent gegeben; im § 353 werden dann die einfachsten Fälle \(n=2,3,4,6\) berechnet. \textsc{Gauss} will sagen, daß, da \(\sin\frac\pi n\) für ein beliebiges \(n\) durch Wurzeln aus ganzen Zahlen dargestellt werden kann, der betreffende Integralwert, was seinen transzendenten Charakter angeht, nur von \(\pi\) abhängt.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{54}
\indent Methodus facilis
\[
\int\frac{x^n\,dx}{1+x^m}
\]
\noindent determinandi.
\par\noindent\hfill[1797 Ian.]

\medskip\begingroup\small
\indent Hierher gehörige Formeln und Rechnungen findet man aufgezeichnet im \textsc{Leiste} bei den Seiten 27, 91, 92; sie schließen sich durchweg an die Methode an, nach der \textsc{Euler} diese Integrale behandelt, siehe \textit{Institutiones calculi integralis} I, 1768, art. 77., Opera omnia, ser. I, vol. 11, S. 41, oder auch \textit{Methodus integrandi formulas differentiales rationales unicam variabilem involventes}, Comm. Acad. Petrop. 14 (1744/6), 1751, S. 3, Opera omnia, ser. I, vol. 17, S. 70, besonders die artt. 44—59.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{55}
\indent Supplementum eximium ad polygonorum descriptionem inveni. Sc[ilicet], si \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) sint factores primi numeri primi \(p\) unitate truncati, tunc ad polygoni \(p\) laterum descriptionem nihil aliud requiri quam ut:
\par\indent \(1^0.\) arcus indefinitus in \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) partes secetur,
\par\indent \(2^0.\) ut polygona \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) laterum describantur.
\par\noindent\hfill Gotting[ae, 1797] Ian. 19.

\medskip\begingroup\small
\indent Hier ist jedenfalls Folgendes gemeint. Bedeuten wie im Texte \(a,b,c,\ldotp\,\ldotp\,\ldotp\) die Primteiler von \(p-1\)
\par\endgroup
\clearpage\SourceLeaf{541}\ArithmeticHead{512}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent und setzt man
\[
p-1=aA,\quad A=bB,\quad B=cC,\quad\ldotp\,\ldotp\,\ldotp,
\]
\noindent so bestimmen sich die \(A\)-gliedrigen Perioden nach der im art. 352. der \textit{Disquisitiones arithmeticae}, Werke I, S. 431 entwickelten Methode durch eine Gleichung \(a\)-ten Grades, die durch Auflösung von \(x^a=1\) und Teilung eines gewissen Winkels in \(a\) gleiche Teile gelöst wird; darauf die \(B\)-gliedrigen Perioden durch eine Gleichung \(b\)-ten Grades, die durch Auflösung von \(x^b=1\) und Teilung eines gewissen Winkels in \(b\) gleiche Teile gelöst wird u.s.w.; vergl. die Bemerkung zu der Nr. 66.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{56}
\indent Theoremata de res[iduis] \(-1,\mp2\) simili methodo demonstrata ut cetera. . . .
\par\noindent\hfill Gott[ingae, 1797] Febr. 4.

\medskip\begingroup\small
\indent Dieselbe Zeitangabe Werke I, S. 476, Anmerkung zum art. 145. der \textit{Disquisitiones arithmeticae}, Werke I, S. 110.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{57}
\indent Forma
\[
aa+bb+cc-bc-ac-ab,
\]
\noindent quod ad divisores attinet, convenit cum hac:
\[
aa+3bb.
\]
\noindent\hfill[1797] Febr. 6.

\medskip\begingroup\small
\indent Setzt man
\[
a^2+b^2+c^2-bc-ac-ab=\alpha,
\]
\noindent so ist
\[
(2a-b-c)^2+3(b-c)^2=4\alpha.
\]
\noindent Jeder ungerade Primteiler der ersten Form ist also auch Teiler der Form \(x^2+3y^2\). Umgekehrt, ist \(p\) ein Teiler der letzteren, so gibt es eine ungerade Zahl \(A\), für die
\[
A^2\equiv-3\ (\operatorname{mod.}p)
\]
\noindent ist; setzt man \(B=1\), so ist also:
\[
A^2+3B^2\equiv0\ (\operatorname{mod.}p).
\]
\noindent Wählt man dann
\[
a=0,\quad b=\frac{A+B}{2},\quad c=\frac{A-B}{2},
\]
\noindent so ist \(p\) auch Teiler der ersten Form.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{542}\ArithmeticHead{513}{R}{1797 IAN. 19—1797 FEBR. 16.}
\par\medskip\begin{center}[58].\end{center}
\indent Amplificatio prop[ositionis] penult[imae] p[aginae] 1, scilicet
\[
1-a+a^3-a^6+a^{10}\ldotp\,\ldotp\,\ldotp
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (2,-1.1) {\(a\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1+\)};
\node[inner sep=0] at (4.6,-2.2) {\(a^2-a\)};
\draw (3.2,-2.7)--(6,-2.7);
\node[inner sep=0] at (4.1,-3.3) {\(1+\)};
\node[inner sep=0] at (6.4,-3.3) {\(a^3\)};
\draw (5.4,-3.8)--(8,-3.8);
\node[inner sep=0] at (6.4,-4.4) {\(1+\)};
\node[inner sep=0] at (9.2,-4.4) {\(a^4-a^2\)};
\draw (7.7,-4.9)--(10.7,-4.9);
\node[inner sep=0] at (8.6,-5.5) {\(1+\)};
\node[inner sep=0] at (11,-5.5) {\(a^5\)};
\draw (9.7,-6)--(13.1,-6);
\node[inner sep=0] at (11.4,-6.6) {\(1+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\indent Unde facile omnes series, ubi exp[onentes] ser[iem] sec[undi] ordinis constituunt, transformantur.
\par\noindent\hfill[1797] Febr. 16.

\medskip\begingroup\small
\indent Die »Propositio penultima« der ersten Seite des \textit{Tagebuchs}, auf die hier Bezug genommen wird, ist das erste Beispiel der Notiz Nr. 7 vom 24. Mai 1796, das für \(a=2\) aus der hier angegebenen Formel hervorgeht. Eine Umformung, die der hier von \textsc{Gauss} aufgezeichneten nahe verwandt ist, findet sich ohne Beweis in einem \textit{Theorema} betitelten Aufsatze von G. \textsc{Eisenstein}\footnote{\textsc{Crelles} Journal f. Mathematik \textbf{29}, 1846, S. 96, Mathematische Abhandlungen von G. \textsc{Eisenstein}, Berlin 1847, S. 175; vergl. auch die zweite Fußnote auf der folgenden Seite.}; beide Umformungen sind als besondere Fälle in einer Gleichung enthalten, die \textsc{Eisenstein} in der Abhandlung \textit{Théorèmes sur les formes cubiques etc.}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Crelles} Journal f. Mathematik \textbf{27}, 1844, S. 75, siehe besonders S. 78.}\endgroup ebenfalls ohne Beweis angegeben hat. Ein Beweis dieser \textsc{Eisenstein}schen Gleichung kann aus einem Briefe von \textsc{Stieltjes} an \textsc{Hermite}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Siehe \textit{Correspondance d’Hermite et de Stieltjes} II, Paris 1905, S. 423—425, vergl. auch das Briefbruchstück Nr. 387, S. 340.}\endgroup entnommen werden. Die \textsc{Gauss}sche Umformung ergibt sich in folgender Weise aus den oben S. 492 in der Bemerkung zu der Notiz Nr. 7. angegebenen allgemeinen Formeln. Setzt man daselbst in (3) und (6)
\[
c_0=r^{\frac14},\quad c_1=r^{(\frac12+1)^2},\quad c_2=r^{(\frac12+2)^2},\quad c_3=r^{(\frac12+3)^2},\quad\ldotp\,\ldotp\,\ldotp,
\]
\noindent so ist
\[
\begin{aligned}
A_n&=r^{\frac12n(\frac12+2n-2)}\bigl|r^{(i+k-2)^2}\bigr|&\qquad(i,k&=1,2,\ldotp\,\ldotp\,\ldotp,n),\\
B_n&=r^{\frac32n(\frac32+2n-2)}\bigl|r^{(i+k-2)^2}\bigr|&\qquad(i,k&=1,2,\ldotp\,\ldotp\,\ldotp,n),
\end{aligned}
\]
\noindent und für die als Faktor auftretende Determinante findet man\begingroup\GaussNewcommand{\thefootnote}{\(\dagger\))}\footnote{Vergl. \textsc{Stieltjes}, a. a. O. S. 424, Gleichung (\(\gamma\)).}\endgroup
\[
\bigl|r^{(i+k-2)^2}\bigr|=r^{n(n-1)^2}(r^2-1)^{n-1}(r^4-1)^{n-2}\ldotp\,\ldotp\,\ldotp(r^{2n-2}-1).
\]
\noindent Die Ausdrücke (5) und (4) oben S. 492 ergeben also
\[
b_0=r^{\frac14},\quad b_{2n}=r^{2n}(r^{2n}-1),\quad b_{2n+1}=r^{4n+2}\qquad(n=0,1,2,\ldotp\,\ldotp\,\ldotp),
\]
\noindent was nach Unterdrückung des Faktors \(r^{\frac14}\) in Reihe und Kettenbruch für \(x=1,\ r^2=a\) mit der Forme
\par\vfill\noindent X 1.\hfill65
\par\endgroup

\clearpage\SourceLeaf{543}\ArithmeticHead{514}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent von \textsc{Gauss} übereinstimmt. Reihe und Kettenbruch von \textsc{Gauss} konvergieren\footnote{Vergl. \textsc{Eisenstein}, Mathem. Abhandlungen, S. 176.} für \(|a|<1\), sie sind also in dem ersten Beispiele der Nr. 7, wo \(a=2\) ist, beide divergent.

\indent Die Tagebuchaufzeichnung, von der hier die Rede ist, stellt das älteste \textls[120]{unmittelbare} Zeugnis dafür dar, daß \textsc{Gauss} sich mit den Potenzreihen beschäftigt hat, deren Exponenten eine arithmetische Reihe zweiter Ordnung bilden, vergl. die Bemerkungen oben S. 262, 266 und den in der zweiten Abteilung dieses Bandes abgedruckten Aufsatz »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.

\indent \textsc{Eisenstein} ist im Juli 1844 nach Göttingen gekommen (siehe \textit{Briefwechsel zwischen Gauss und Schumacher} IV, Altona 1862, S. 265, 266); der vom Dezember 1843 datierte Aufsatz im 27. Bande des \textsc{Crelle}schen Journals ist also sicher nicht unmittelbar von \textsc{Gauss} beeinflußt. Dagegen könnte dem \textit{Theorema} im 29. Bande des Journals eine persönliche Anregung von \textsc{Gauss} vorangegangen sein; man ist versucht, die einleitenden Worte\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{»Invenit vir clarissimus \textsc{Gauss} [\textit{Summatio quarundam serierum singularium}, 1811, art. 8., Werke II, S. 20] aequalitatem inter duas expressiones abstrusiores hancce
\[
1+x+x^3+x^6+x^{10}+\text{etc.}=\frac{1-x^2}{1-x}.\frac{1-x^4}{1-x^3}.\frac{1-x^6}{1-x^5}.\frac{1-x^8}{1-x^7}\ \text{etc.}
\]
\noindent Non minus memorabilis videatur eiusdem seriei evolutio sequens
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[anchor=east,inner sep=0] at (-1.2,-.5) {\(1+x+x^3+x^6+x^{10}+\text{etc.}=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1-\)};
\node[inner sep=0] at (2,-1.1) {\(x\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1-\)};
\node[inner sep=0] at (4.5,-2.2) {\(x^2-x\)};
\draw (3.2,-2.7)--(5.8,-2.7);
\node[inner sep=0] at (4.5,-3.3) {\(1-\text{etc.}\)};
\node[anchor=west,inner sep=0] at (6,-2.7) {«};
\end{tikzpicture}
\end{center}
}\endgroup geradezu für die Wiedergabe einer von \textsc{Gauss} getanen Äußerung zu halten.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{59}
\indent Formularum integralium formae:
\[
\int e^{-t^\alpha}dt\quad\text{et}\quad\int\frac{du}{{}^{\beta}\!\surd(1+u^\gamma)}
\]
\noindent inter se comparationem institui.
\par\noindent\hfill[1797] M[a]rt. 2.

\medskip\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\indent Wahrscheinlich sind hier die zwischen den Grenzen \(0\) und \(+\infty\) genommenen bestimmten Integrale gemeint. Die Substitutionen
\[
t^\alpha=x\quad\text{beziehungsweise}\quad u^\gamma=\frac{x}{1-x}
\]
\noindent ergeben nämlich
\begin{equation*}\tag*{(1)}
\int_0^{+\infty}e^{-t^\alpha}dt=\frac1\alpha\int_0^{+\infty}e^{-x}x^{\frac1\alpha-1}dx,
\end{equation*}
\begin{equation*}\tag*{(2)}
\int_0^{+\infty}\frac{du}{\sqrt[\beta]{1+u^\gamma}}=\frac1\gamma\int_0^1x^{\frac1\gamma-1}(1-x)^{\frac1\beta-\frac1\gamma-1}dx,
\end{equation*}
\par\endgroup

\clearpage\SourceLeaf{544}\ArithmeticHead{515}{R}{1797 FEBR. 16—1797 MART.}
\begingroup\small
\noindent so daß die Beziehung zwischen den Integralen (1) und (2) auf die bekannte Gleichung zwischen den \textsc{Euler}schen Integralen hinauskommt, die \textsc{Euler} in der Abhandlung \textit{Evolutio formulae integralis \(\int x^{f-1}dx\,(lx)^{\frac mn}\) integratione a valore \(x=0\) ad \(x=1\) extensa}\footnote{Novi Commentarii Acad. Petrop. \textbf{16} (1771), 1772, S. 91, L. \textsc{Euleri} Opera omnia, ser. I, vol. 17, S. 316, siehe insbesondere § 25, S. 330 und das \textit{Supplementum}, S. 354 der Opera.} angegeben hat, und die in den jetzt üblichen Bezeichnungen so lautet:
\[
\mathrm{B}(p,q)=\frac{\Gamma(p)\Gamma(q)}{\Gamma(p+q)};
\]
\noindent vergl. auch den art. 28. der \textsc{Gauss}schen Abhandlung \textit{circa seriem} vom Jahre 1812, Werke III, S. 251.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{60}
\indent Cur ad aequationem perveniatur gradus \(nn^{\mathrm{ti}}\) dividendo curvam lemniscatam in \(n\) partes.
\par\noindent\hfill[1797] M[a]rt. 19.

\medskip\begingroup\small
\indent Während der Grad der Gleichung, von der die Teilung des Kreises in \(n\) gleiche Teile abhängt, gleich der Anzahl der Teile ist, so ergab sich für die mit Hilfe des \textsc{Euler}schen Additionstheorems gebildete Gleichung, von der die Teilung der Lemniskate in \(n\) Teile abhängt, der Grad gleich \(n^2\). Der Grund hierfür, d. h. die Bedeutung nicht nur der \(n\) realen, sondern auch der \(n^2-n\) komplexen Wurzeln\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Vergl. oben S. 162 das »Determ. rad. imag.« für die Fünfteilung. Im Text der Tagebuchaufzeichnung hieß das zweite Wort (vergl. die Nachbildung) ursprünglich \textls[120]{plures}; \textsc{Gauss} wollte also etwa schreiben: Warum mehr als \(n\) Wurzeln vorhanden sind u.s.w.}\endgroup, ergibt sich nur aus der \textls[120]{doppelten Periodizität} der lemniskatischen Funktion. \textsc{Gauss} hatte also am 19. März 1797 bereits die doppelte Periode entdeckt. Damit war ihm der Weg geöffnet zur Auffindung der Nullstellen und Unendlichkeitsstellen von sinus und cosinus lemniscaticus und zur Darstellung dieser Funktionen als Quotienten doppelt unendlicher Produkte; siehe die oben S. 153 ff. in den art. [2.]—[6.] abgedruckten Leisteaufzeichnungen. Ferner fand er sich genötigt, seine Funktionen auch für komplexe Werte des Arguments zu betrachten. In der Tat findet sich auf dem letzten Blatte des \textit{Tagebuchs}, mit dem etwas verwischten, aber noch deutlich erkennbaren Datum »1797, Apr. 15.«, also im unmittelbaren Anschluß an die in den Tagebuchnotizen Nr. 60 bis Nr. 63 angezeigten Entdeckungen, die Aufzeichnung:
\par\endgroup
\indent \textls[120]{Quantitates imaginariae:} Quaeritur criterium generale, secundum quod\linebreak functiones plurium variabilium complexae ab incomplexis dignosci possint.

\begingroup\small
\indent Zur Lemniskatenteilung selbst vergl. die oben S. 160 ff. im Abschnitt [III.] zusammengestellten Aufzeichnungen, ferner die Tagebuchnotiz Nr. 62, und die berühmte Stelle im art. 335. des siebenten Abschnitts der \textit{Disquisitiones arithmeticae} (1801), Werke I, S. 412, 413.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{61}
\indent A potestatibus Integ[ralis]
\[
\int\frac{dx}{\surd(1-x^4)}\qquad(0\ldotp\,\ldotp\,\ldotp1)
\]
\par\vfill\noindent\hfill65\textsuperscript{*}

\clearpage\SourceLeaf{545}\ArithmeticHead{516}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\noindent pendet
\[
\Sigma\left(\frac{mm+6mn+nn}{(mm+nn)^4}\right)^k.
\]
\noindent\hfill[1797 Mart.]

\medskip\begingroup\small
\indent Es ist für positive ganzzahlige Werte von \(k\)
\[
S_k=\sum_{m,n}\left\{\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}\right\}^k
=\frac12\sum_{m,n}\left\{\frac1{(m+n\sqrt{-1})^4}+\frac1{(m-n\sqrt{-1})^4}\right\}^k,
\]
\noindent wo \(m,n\) alle Paare ganzer Zahlen mit Ausnahme von \(m=0,n=0\) durchlaufen. Die \(S_k\) lassen sich also in einfacher Weise durch die
\[
s_k=\sum_{m,n}\frac1{(m+n\sqrt{-1})^{4k}}\qquad(k=1,2,3,\ldotp\,\ldotp\,\ldotp)
\]
\noindent ausdrücken, und von dieser Summe läßt sich leicht zeigen, daß sie sich von der \(k\)-ten Potenz der Größe
\[
\Pi=\int_0^1\frac{dx}{\sqrt{1-x^4}}
\]
\noindent nur durch einen rationalen Zahlenfaktor unterscheidet. Man braucht dazu nur auf die Formeln zurückzugreifen, die \textsc{Gauss} um dieselbe Zeit (März 1797) in den \textsc{Leiste} eingetragen hat, und die in dem Abschnitt [II.] über \textit{Lemniskatische Funktionen}, oben S. 153 ff. abgedruckt sind. Man nehme nämlich von den einzelnen Faktoren des doppelt unendlichen Produkts, das in der Darstellung von \(\operatorname{sinlemn}x\), oben art. [2.], S. 153 den Zähler bildet, den Logarithmus, also \(\displaystyle\log\left(1-\frac1{(m+n\sqrt{-1})^4}\frac{x^4}{\Pi^4}\right)\), entwickle diesen nach Potenzen von \(\displaystyle\left\{\frac1{m+n\sqrt{-1}}\frac{x}{\Pi}\right\}^4\) und summiere in bezug auf \(m,n\) wie angegeben. Man erhält dann für den Logarithmus des Zählers von \(\operatorname{sinlemn}x\), abgesehen von dem Gliede \(\log x\), eine nach Potenzen von \(\dfrac{x^4}{\Pi^4}\) fortschreitende Reihe, in der der Koeffizient von \(-\dfrac1k\dfrac{x^{4k}}{\Pi^{4k}}\) gleich \(s_k\) ist. Vergleicht man diese Reihe mit der auf anderm Wege erhaltenen Entwickelung dieses Zählerlogarithmus (siehe oben art. [10.], S. 159 den »log. Numeratoris«), wo die Koeffizienten rationale Zahlen sind, so ergibt sich die Richtigkeit unserer Aussage. Man wird mit Sicherheit behaupten können, daß \textsc{Gauss} diesen Gedankengang verfolgt hat, da es sich so am ungezwungensten erklärt, weshalb \textsc{Gauss} damals gerade auch die Entwickelungen der Logarithmen von Zähler und Nenner des \(\operatorname{sinlemn}x\) aufgezeichnet hat; vergl. auch die sehr viel spätere Aufzeichnung (auf S. 88 des Mai 1809 begonnenen Handbuchs 19, Be), die Werke III, S. 408 abgedruckt ist. Allerdings würde dann das \(mm+6mn+nn\) in unserer Tagebuchnotiz als Schreibfehler für \(m^4-6m^2n^2+n^4\) gelten müssen, was aber umso eher angeht, als die Größe
\[
\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}
\]
\noindent in dem Doppelprodukt oben S. 153 wirklich vorkommt und auch die Summe \(S_1\) noch an zwei andern Stellen dieser Leisteaufzeichnung (oben S. 155, 156) erscheint. \textsc{Gauss} würde dann hier zum ersten Male in der Entwicklungsgeschichte der elliptischen Funktionen die Klasse von Reihen betrachtet haben, die in allgemeinster Form in \textsc{Eisensteins} Abhandlung \textit{Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{35}, 1847, S. 153, Mathematische Abhandlungen, 1847, S. 213.} auftreten.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{546}\ArithmeticHead{517}{R}{1797 MART.—1797 MART. 29.}
\NumberedItem{62}
\indent Lemniscata geometrice in quinque partes dividitur.
\par\noindent\hfill[1797] M[a]rt. 21.

\medskip\begingroup\small
\indent »Geometrice« heißt mit Zirkel und Lineal. Die Gleichung für die Fünfteilung siehe oben S. 161 ff. artt. [4.] und [5.], die algebraische Darstellung ihrer reellen Wurzeln ebenda und S. 163, art. [6.]. Vergl. auch die bei der Nr. 60 angeführte Stelle der \textit{Disquisitiones arithmeticae}, wobei jedoch zu bemerken ist, daß schon der Graf \textsc{Fagnano} im II. Bande der \textit{Produzioni matematiche} (Pesaro, 1750), S. 356 ff.\footnote{Opere matematiche del \textsc{Marchese G. C. de’ Toschi di Fagnano}, II, 1911, S. 304 ff. \textit{Metodo per misurare la lemniscata}, Schediasma II.} gezeigt hat, daß die Lemniskate sich »algebraisch« in gleiche Teile zerlegen lasse, wenn die Anzahl der Teile in einer der drei Formen \(2.2^m,\ 3.2^m,\ 5.2^m\) enthalten ist, wo \(m\) eine positive ganze Zahl bedeutet. Anknüpfend an die bei der Nr. 60 erwähnte Stelle der \textit{Disquisitiones arithmeticae} und durch Anwendung der von \textsc{Gauss} für die Kreisteilung geschaffenen Methode hat N. H. \textsc{Abel} in seinen \textit{Recherches sur les fonctions elliptiques} (\textsc{Crelles} Journal für Mathematik \textbf{2}, 1827, und \textbf{3}, 1828, Oeuvres, nouvelle édition, I, 1881, S. 261 ff.) nachgewiesen, daß die Teilung der Lemniskate in \(n\) gleiche Teile für diejenigen Werte von \(n\) mit Zirkel und Lineal bewirkt werden kann, für die dies beim Kreise möglich ist (siehe Oeuvres I, S. 314 und 361).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{63}
\indent Inter multa alia Curvam Lemniscatam spectantia observavi:
\par\indent [1)] Numeratorem sinus decompositi, arcus duplicis esse \(=\)
\par\noindent 2 Num. Denom. Sinus \(\times\) Num. Den[om]. Cos. arcus simpl[icis];
\par\indent [2)] Denominatorem vero \(=(\text{Num. sin.})^4+(\text{Denom. sin.})^4\).
\par\indent [3)] Iam si hic denominator pro arcu \(\pi^l\) ponatur \(\theta\), erit Denom[inator] sin arcus \(k\pi^l,=\theta^{kk}\).
\par\indent [4)] Iam
\[
\theta=4{,}810480,
\]
\indent [5)] cuius numeri logarithmus hyperbolicus est
\[
=1{,}570796\quad\text{i. e.}\ =\tfrac12\pi,
\]
\noindent quod maxime est memorabile, cuiusque proprietatis demonstratio gravissima analyseos incrementa pollicetur.
\par\noindent\hfill[1797] Mart. 29.

\medskip\begingroup\small
\indent Man findet die hier zusammengestellten fünf Aussagen in den oben S. 156 ff. artt. [7.] und [8.] abgedruckten Leisteaufzeichnungen entwickelt. Setzt man wie a. a. O.
\[
\operatorname{sin\,lemn}\varphi=\frac{M(\varphi)}{N(\varphi)},\quad\operatorname{cos\,lemn}\varphi=\frac{\mu(\varphi)}{\nu(\varphi)},
\]
\par\endgroup

\clearpage\SourceLeaf{547}\ArithmeticHead{518}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent so ist nach den beiden ersten Aussagen (siehe oben S. 157)
\[
\begin{aligned}
M(2\varphi)&=2M(\varphi)N(\varphi)\mu(\varphi)\nu(\varphi),\\
N(2\varphi)&=M(\varphi)^4+N(\varphi)^4.
\end{aligned}
\]
\indent Die hier in der Tagebuchaufzeichnung mit \(\pi^l\) bezeichnete Größe wird in der Leistehandschrift mit \(\Pi\) bezeichnet, wir haben dafür in dem Abdruck das von \textsc{Gauss} später stets benutzte \(\varpi\) gesetzt. Die hier mit \(\theta\) bezeichnete Größe heißt im \textsc{Leiste} (siehe oben S. 157) \(2a^4\); es ist also nach der dritten Aussage (siehe oben S. 157)
\[
N(\varpi)=\theta,\quad N(k\varpi)=\theta^{kk}
\]
\noindent für ein ganzes positives \(k\). Ferner ist nach der vierten und fünften Aussage (siehe oben S. 158)
\[
N(\varpi)=4{,}81048,\quad\log4{,}81048=1{,}5708=\frac\pi2.
\]
\noindent Die »demonstratio« der hier nur durch numerische Rechnung erkannten Eigenschaft [5)] gelingt \textsc{Gauss} erst im Juli 1798; vergl. die Bemerkungen zu der Tagebuchaufzeichnung Nr. 92.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{64}
\indent Demonstrationes elegantiores pro nexu divisorum formae \(\square-a,+1\) cum \(-1,\pm2\) inveni.
\par\noindent\hfill[1797] Iun. 17.\quad Gotting[ae]

\medskip\begingroup\small
\indent Dies bezieht sich auf die in den artt. 147.—150. der \textit{Disquisitiones arithmeticae}, Werke I, S. 113 behandelte Frage. Es werden dort bezüglich der Teiler von \(x^2-\alpha\) die Fälle unterschieden:
\par\indent 1) \(\alpha\) von der Form \(4n+1\) oder \(-(4n-1)\),
\par\indent 2) \(\alpha\) von der Form \(-(4n+1)\) oder \(4n-1\),
\par\indent 3) \(\alpha\) von der Form \(\pm(4n+2)\).
\par\noindent Man würde also die Aufzeichnung zu lesen haben: Demonstrationes elegantiores pro nexu divisorum formae \(\square-\alpha\) cum \(+1,-1,\pm2\) inveni. (Nach einer Mitteilung von S. \textsc{Gundelfinger} in einem Briefe an F. \textsc{Klein} vom 10. April 1903.)
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{65}
\indent Deductionem secundam theoriae polygonorum excolui.
\par\noindent\hfill[1797] Iul. 17.\quad Gotting[ae]

\medskip\begingroup\small
\indent Vergl. die folgende Notiz.
\par\endgroup

\NumberedItem{66}
\indent Per utranque methodum monstrari potest \textls[120]{puras} tantum aequationes solvi oportere.
\par\noindent\hfill[1797 Iul.]

\medskip\begingroup\small
\indent Außer der Methode des art. 352. der \textit{Disquisitiones arithmeticae} (Werke I, S. 431) hat \textsc{Gauss} für die Lösung der Kreisteilungsgleichung noch eine auf der Anwendung der \textsc{Lagrange}schen Resolvente (vergl.
\par\endgroup

\clearpage\SourceLeaf{548}\ArithmeticHead{519}{R}{1797 MART. 29—1797 IUL. 23.}
\begingroup\small
\noindent die Tagebuchnotiz Nr. 37) beruhende Methode angegeben, die im art. 360. der \textit{Disquisitiones arithmeticae} (Werke I, S. 450) auseinandergesetzt ist. Am Schluß des art. 18. der nachgelassenen Abhandlung \textit{Disquisitionum circa aequationes puras ulterior evolutio} (Werke II, S. 263) spricht \textsc{Gauss} von gewissen allgemeinen Untersuchungen, »quae theoriam \textls[120]{secundam} aequationum purarum in art. 360. \textit{Disquiss. Arithm.} inchoatam magis illustrant«; daraus geht hervor, daß er in der Tagebuchnotiz Nr. 65 mit der \textls[120]{deductio secunda} eben die Methode des art. 360. meint.\linebreak Es scheint übrigens, daß \textsc{Gauss} das Wesen dieser Methode schon erkannt hatte, als er die Tagebuchnotiz Nr. 55 schrieb, und daß es sich bei Nr. 65 nur mehr um die vollständige Durchführung handelte. Die Notiz Nr. 66 hebt hervor, daß beide Methoden die Lösung der Kreisteilungsgleichung durch reine Gleichungen, d. h. durch Wurzelziehen ermöglichen. Vergl. den Artikel 15 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 37.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{67}
\indent Quod Oct. 1. per ind[uctionem] invenimus demonstratione munivimus.
\par\noindent\hfill[1797] Iul. 20.

\medskip\begingroup\small
\indent Siehe oben S. 505 die Notiz Nr. 39 vom 1. Oktober 1796 und die zugehörige Anmerkung. Der Beweis findet sich im art. 358. der \textit{Disquisitiones arithmeticae}, Werke I, S. 445.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{68}
\indent Casum singularem solutionis congruentiae
\[
x^n-1\equiv0
\]
\noindent (scilicet quando cong[ruentia] aux[iliaris] radices aequales habet), qui tam diu nos vexavit, felicissimo successu vicimus, ex congruentiarum solutione, si modulus est numeri primi \textls[120]{potestas}.
\par\noindent\hfill[1797] Iul. 21.

\medskip\begingroup\small
\indent Vergl. hierzu die \textit{Annotatio} zum art. 251. der \textit{Analysis Residuorum}, Werke II. S. 209, und die zu diesem Artikel gehörige Bemerkung von \textsc{Dedekind} ebenda, S. 241, ferner das Ende des art. 363. ebenda S. 232 und den art. 372. ebenda S. 237. Siehe auch den Artikel 16 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 42.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{69}
\indent Si
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\begin{equation*}\tag*{(A)}
x^{\mu+\nu}+ax^{\mu+\nu-1}+bx^{\mu+\nu-2}+\ldotp\,\ldotp\,\ldotp+n
\end{equation*}
\noindent per
\begin{equation*}\tag*{(B)}
x^\mu+\alpha x^{\mu-1}+\beta x^{\mu-2}+\ldotp\,\ldotp\,\ldotp+m
\end{equation*}
\par\endgroup

\clearpage\SourceLeaf{549}\ArithmeticHead{520}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\noindent dividatur atque omnes coefficientes in (A) \(a,b,c,\) etc. sint numeri integri, coefficientes vero omnes in (B) rationales, etiam hi omnes erunt integri ultimumque \(n\) ultimus \(m\) metietur.
\par\noindent\hfill[1797] Iul. 23.

\medskip\begingroup\small
\indent Dieser Satz wird im art. 42. der \textit{Disquisitiones arithmeticae}, Werke I, S. 34 bewiesen. \textsc{Gauss} benutzt ihn auch im art. 341. der \textit{Disquisitiones arithmeticae}, Werke I, S. 418, 419 beim Beweise der Irreduzibilität der Kreisteilungsgleichung für den Fall eines Primzahlgrades. Mithin muß \textsc{Gauss} die Aussage der Tagebuchnotiz Nr. 40, die ja auf den Satz des art. 341. hinausläuft, am 9. Oktober 1796 entweder anders als in den \textit{Disquisitiones arithmeticae} oder noch nicht vollständig bewiesen haben. Vergl. auch die Anmerkung zum art. 42. der \textit{Disquisitiones arithmeticae}, Werke I, S. 475, wo das Datum 1797 Jul. 22. angegeben ist. — In der Handschrift stehen in den Exponenten der Ausdrücke (A), (B) die Buchstaben \(m,n\) statt \(\mu,\nu\).
\par\noindent\hfill\textsc{Klein.\quad Loewy.}
\par\endgroup

\NumberedItem{70}
\indent Forsan omnia producta ex
\[
(a+b\rho+c\rho^2+d\rho^3+\ldotp\,\ldotp\,\ldotp)
\]
\noindent designante \(\rho\) omnes radices prim[itivas] aeq[uationis] \(x^n=1\) ad formam
\[
(x-\rho y)(x-\rho^2y)\ldotp\,\ldotp\,\ldotp
\]
\noindent reduci possunt[\textsuperscript{*})]\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht \textls[120]{potest}.]}\endgroup. Est enim:
\[
\begin{aligned}
(a+b\rho+c\rho^2)\times(a+b\rho^2+c\rho)&={}\\
&(a-b)^2+(a-b)(c-a)+(c-a)^2
\end{aligned}
\]
\[
\begin{aligned}
(a+b\rho+c\rho^2+d\rho^3)\times(a+b\rho^3+c\rho^2+d\rho)&={}\\
&(a-c)^2+(b-d)^2
\end{aligned}
\]
\[
\begin{aligned}
&(a+b\rho+c\rho^2+d\rho^3+e\rho^4+f\rho^5)\times\qquad=(a+b-d-e)^2\\
&\qquad-(a+b-d-e)(a-c-d-f)+(a-c-d-f)^2\\
&\hspace{15em}=(a+b-d-e)^2\\
&\qquad+(a+b-d-e)(b+c-e-f)+(b+c-e-f)^2.
\end{aligned}
\]
\noindent\hfill Vid. Febr. 4.

\indent Falsum est. Hinc enim sequeretur, e binis numeris in forma Pr[oducti] e \((x-\rho y)\) contentis productum in eadem forma esse, quod facile refutatur.
\par\noindent\hfill[1797 Iul.]

\medskip\begingroup\small
\indent Im zweiten und dritten Gliede der letzten Gleichung scheinen einige Vorzeichen verschrieben zu sein, denn es gilt die Identität:
\[
\begin{aligned}
&-(a+b-d-e)(a-c-d+f)+(a-c-d+f)^2\\
&\qquad=-(a+b-d-e)(b+c-e-f)+(b+c-e-f)^2.
\end{aligned}
\]
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{550}\ArithmeticHead{521}{R}{1797 IUL. 23—1797 AUG. 1.}
\NumberedItem{71}
\indent Radicum aeq[uationis] \(x^n=1\) periodi plures eandem summam habere non possunt demonstratur.
\par\noindent\hfill[1797] Iul. 27.\quad Gott[ingae]

\medskip\begingroup\small
\indent Vergl. die Notiz Nr. 73 vom 1. August 1797.
\par\endgroup

\NumberedItem{72}
\indent Plani possibilitatem demonstravi.
\par\noindent\hfill[1797] Iul. 28.\quad Gotting[ae]

\medskip\begingroup\small
\indent Am 6. März 1832 schreibt \textsc{Gauss} an \textsc{Wolfgang Bolyai} (Werke VIII, S. 224): »Um die Geometrie vom Anfange an ordentlich zu behandeln, ist unerläßlich, die Möglichkeit eines Planums zu beweisen; die gewöhnliche Definition enthält zu viel, und implicirt eigentlich subreptive schon ein Theorem. Man muß sich wundern, daß alle Schriftsteller von \textsc{Euklid} bis auf die neuesten Zeiten so nachlässig dabei zu Werk gegangen sind«. Wohl veranlaßt durch den Brief an \textsc{Bolyai} hat \textsc{Gauss} im März 1832 seine \textit{Begründung des Planum} im Handbuch 19, Be, S. 153 aufgezeichnet, sie ist abgedruckt Werke VIII, S. 194; an derselben Stelle findet man auch unter [2.] eine kurze, aus der Zeit zwischen 1820 und 1830 stammende Notiz über die Notwendigkeit eines Beweises für die Möglichkeit der Ebene. Man vergleiche ferner den Brief an \textsc{Bessel} vom 27. Jan. 1829, Werke VIII, S. 200.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{73}
\indent Quod Iul. 27. inscrips[imus] errorem involvit: sed eo felicius nunc rem exhausimus, quoniam probare possumus nullum periodum esse posse numerum rationalem.
\par\noindent\hfill[1797] Aug. 1.

\medskip\begingroup\small
\indent Würden die Notizen Nr. 71 und 73 auf die Kreisteilung, nämlich auf die Einheitswurzeln vom Primzahlgrad bezogen, so wären sie unmittelbare Folgerungen aus der Aussage der Notiz Nr. 40 vom 9. Oktober 1796, d. h. aus der Irreduzibilität der Kreisteilungsgleichung; dann wäre aber bei Nr. 71 nichts Falsches. Wie S. \textsc{Gundelfinger} in einem Briefe an \textsc{Klein} vom 10. April 1903 bemerkt, wird aber \textsc{Gauss} in der Nr. 71 unter \(n\) jedenfalls eine beliebige zusammengesetzte Zahl verstanden haben, und es kämen demnach hier Sätze in Betracht, wie sie zuerst E. E. \textsc{Kummer}\footnote{E. E. \textsc{Kummer}, \textit{Theorie der idealen Primfaktoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist}, Abhandlungen der Akademie der Wissensch. zu Berlin (1856) 1857, Mathem. Abh., S. 1; siehe auch zwei Abhandlungen von L. \textsc{Fuchs} in \textsc{Crelles} Journal f. Mathematik \textbf{61}, 1863, S. 374 und \textbf{65}, 1866, S. 74, \textsc{Fuchs}' Werke I, S. 53 und S. 69.} aufgestellt hat. Bedeutet \(n\) eine zusammen-
\par\endgroup
\par\vfill\noindent X1.\hfill66

\clearpage\SourceLeaf{551}\ArithmeticHead{522}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent gesetzte Zahl, so enthält die Nr. 71 in der Tat einen Irrtum, indem die Perioden \textls[120]{einer Gruppe} (nach \textsc{Kummer} a. a. O. § 2) dann einander gleich werden können, wenn sie verschwinden. Dies kann \textsc{Gauss}, wenn er, wie sehr wahrscheinlich, die Perioden ebenso wie \textsc{Kummer} definiert hat, nachträglich sehr wohl erkannt haben und die Nr. 73 bedeutet dann, wenn auch keinen Ersatz für die Aussage der Nr. 71, so doch einen erheblichen Fortschritt in der Erkenntnis dieser Verhältnisse. Unter einer \textls[120]{rationalen} Zahl wäre in der Nr. 73 eine \textls[120]{von Null verschiedene} zu denken.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{74}
\indent Quomodo periodorum numerum duplicando signa adornare oporteat.
\par\noindent\hfill[1797 Aug.]

\medskip\begingroup\small
\indent Hier ist wohl folgendes gemeint. Geht man von den \(e\) Perioden mit \(f\) Gliedern \(\eta_i\) (Voraussetzung ist ein gerades \(f\)) zu den \(2e\) Perioden mit \(\dfrac f2\) Gliedern \(\eta'_i\) über, so sind diese durch jene mittels quadratischer Gleichungen bestimmt und es fragt sich, welches Vorzeichen der bei der Auflösung dieser Gleichungen auftretenden Quadratwurzeln einer jeden der kleinern Perioden zukommt.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{75}
\indent Functionum primarum multitudinem per analysin simplicissimam erui.
\par\noindent\hfill[1797] Aug. 26.

\medskip\begingroup\small
\indent Der Anfang einer bezüglichen Tabelle ist bei S. 5 des \textsc{Leiste} aufgezeichnet; man vergl. die artt. 343, 344. der \textit{Analysis Residuorum}, Werke II, S. 220.
\par\noindent\hfill\textsc{Dedekind.}
\par\endgroup

\NumberedItem{76}
\indent \textls[120]{Theorema:} Si
\[
1+ax+bxx+\text{etc.}+mx^\mu
\]
\noindent est functio secundum modulum \(p\) prima, erit:
\[
d+x+x^p+x^{pp}+\text{etc.}+x^{p^{\mu-1}}
\]
\noindent per hanc f[un]ct[io]nem s[e]c[un]d[u]m hunc modulum divisibilis etc. etc.
\par\noindent\hfill[1797] Aug. 30.

\medskip\begingroup\small
\indent Vergl. den art. 356. der \textit{Analysis Residuorum}, Werke II, S. 227.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{552}\ArithmeticHead{523}{R}{1797 AUG. 1—1797 OCT.}
\NumberedItem{77}
\indent Demonstratum, viaque ad multa maiora per introd[uctionem] modulorum multiplicium strata.
\par\noindent\hfill[1797] Aug. 31.

\medskip\begingroup\small
\indent Vergl. die Nr. 76. Siehe den art. 372. der \textit{Analysis Residuorum}, Werke II, S. 237.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{78}
\indent Aug. 1. generalius ad quosvis modulos adaptatur.
\par\noindent\hfill[1797] Sept. 4.

\medskip\begingroup\small
\indent Hier ist Aug. 1. wohl ein Schreibfehler für Aug. 31., denn es handelt sich ohne Zweifel um den allgemeinsten Fall dessen, was in der Nr. 76 für einen Primzahlmodul, in der Nr. 77 für einen Modul, eine Primzahlpotenz ist, bewiesen worden und nun für einen ganz beliebigen Modul erledigt wird. Mit der Nr. 73 vom 1. August hat diese Notiz offenbar nichts zu tun.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{79}
\indent Principia detexi, ad quae congruentiarum secundum modulos multiplices resolutio ad congruentias secundum modulum linearem reducitur.
\par\noindent\hfill[1797] Sept. 9.

\medskip\begingroup\small
\indent Vergl. die Nr. 77 vom 31. August 1797, ferner die artt. 372 ff. der \textit{Analysis Residuorum}, Werke II, S. 237.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{80}
\indent Aequationes habere radices imaginarias methodo genuina demonstratum.
\par\noindent\hfill Bruns[vigae, 1797] Oct.
\par\indent Prom[ulgatum] in dissert[atione] pecul[iari\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] mense Aug. 1799.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Demonstratio nova theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores primi vel secundi gradus resolvi posse.} Helmstadii apud C. G. \textsc{Fleckeisen}, 1799.]}\endgroup

\medskip\begingroup\small
\indent Siehe Werke III, S. 1. \textsc{Gauss} ist auf Grund dieser Dissertation am 16. Juli 1799\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Siehe den Brief an W. \textsc{Bolyai} vom 16. Dezember 1799, \textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, herausgegeben von F. \textsc{Schmidt} und P. \textsc{Stäckel}, Leipzig 1899, S. 34. In seiner Schrift: \textit{K. F. Gauss, Zwölf Kapitel aus seinem Leben}, Leipzig 1878, bezeichnet L. \textsc{Hänselmann}, S. 47, fälschlich den 14. Juli als den Tag, an dem »das Diplom ausgefertigt« wurde. Daß der 16. Juli der richtige Tag ist, wird bestätigt von P. \textsc{Zimmermann}, \textit{Zum Gedächtnis an Karl Friedrich Gauss}, Braunschweigisches Magazin \textbf{5}, 1899, Heft 15; dieser hat die Akten der Helmstedter Fakultät eingesehen. Das Gesuch von \textsc{Gauss} war am 26. Juni 1799 eingereicht worden und bereits am 28. Juni erstattete \textsc{Pfaff}, der die Dissertation schon kannte (vergl. die oben S. 99—105 abgedruckten Briefe), sein Gutachten. Die mündliche Prüfung wurde erlassen und das Diplom, wie es scheint, vor dem Druck der Dissertation ausgestellt, nachdem die Gebühren durch den Herzog von Braunschweig bezahlt worden waren.}\endgroup{} von der philosophischen Fakultät der Universität Helmstedt zum Doktor promoviert worden.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup
\par\vfill\noindent\hfill66\textsuperscript{*}

\clearpage\SourceLeaf{553}\ArithmeticHead{524}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{81}
\indent Nova theorematis \textsc{Pythagoraei} dem[onstratio].
\par\noindent\hfill Bruns[vigae, 1797] Oct. 16.

\medskip\begingroup\small
\indent Der Beweis ist im Nachlaß vorhanden:
\par\endgroup
\begin{center}
\textbf{Nova theorematis pythagoraei demonstratio.}\par\medskip
\rule{.31\linewidth}{.35pt}\par
{\small[Zettel in Ff, Kapsel 41.]}\par
\rule{.31\linewidth}{.35pt}
\end{center}
\begin{center}
\begin{tikzpicture}[x=.92cm,y=.92cm,line width=.55pt]
\coordinate (D) at (0,0);\coordinate (A) at (1.9,0);
\coordinate (B) at (4.8,0);\coordinate (F) at (9.5,0);
\coordinate (C) at (1.9,3.8);
\draw (A)--(C)--(B)--cycle;
\draw[dash pattern=on 3pt off 3pt] (D)--(A) (B)--(F) (D)--(C)--(F);
\draw[dash pattern=on 3pt off 3pt] (0,0)..controls(.01,.28)and(.04,.54)..(.07,.78);
\draw[dash pattern=on 3pt off 3pt] (9.5,0)..controls(9.51,.28)and(9.46,.62)..(9.39,.92);
\draw[dash pattern=on 3pt off 3pt] (1.48,3.52)..controls(1.76,3.76)and(2.05,3.99)..(2.34,4.16);
\node[below] at (D) {$D$};\node[below] at (A) {$A$};
\node[below] at (B) {$B$};\node[below] at (F) {$F$};
\node[above left,inner sep=2pt] at (C) {$C$};
\end{tikzpicture}
\end{center}
\begin{center}\textls[120]{Theorema.}\end{center}
\indent Si trianguli \(ABC\) angulus sit rectus, erit
\[
AB^{\mathrm{qu}}+AC^{\mathrm{qu}}=BC^{\mathrm{qu}}.
\]
\noindent\textls[120]{Demonstr[atio].}
\par\indent Producatur \(AB\) utrinque fiatque
\[
BD=BF=BC.
\]
\noindent Tum triangula \(CBD,\ CBF\) erunt isocelia et anguli
\[
BDC=BCD;\quad BCF=BFC.
\]
\noindent At
\[
BDC+DCB+BCF+CFB=2\text{ Rectis.}
\]
\noindent Quare \(DCB+BCF\) erit \(=\) Recto. Hinc Angulus \(CDA=ACF\) et triangula

\clearpage\SourceLeaf{554}\ArithmeticHead{525}{R}{1797 OCT. 16—1798 APR.}
\noindent\(ACD,\ AFC\) similia. Quare
\[
AC:AD=AF:AC
\]
\noindent et \(AC^{\mathrm{qu}}=\) Rectg. sub \(AD\) et \(AF\) i. e. sub \(BC-AB\) et \(BC+AB\). Hinc (\textsc{Eucl.} Elem. II)
\[
AC^{\mathrm{qu}}=BC^{\mathrm{qu}}-AB^{\mathrm{qu}}
\]
\noindent et
\[
AC^{\mathrm{qu}}+AB^{\mathrm{qu}}=BC^{\mathrm{qu}}\qquad\qquad QED.
\]

\NumberedItem{82}
\indent Seriei
\[
x-\frac12x^2+\frac1{12}x^3-\frac1{144}x^4\ldots
\]
\noindent summam consideravimus invenimusque eam \(=0\), si
\[
2\surd x+\frac3{16}\frac1{\surd x}-\frac{21}{1024}\frac1{\surd{.}3x}\ldots=\left(k+\frac14\right)\pi.
\]
\par\noindent\hfill Brunsv[igae, 1797] Oct. 16.

\medskip\begingroup\small
\indent Eine Erläuterung und Bestätigung dieser Aufzeichnung findet man oben S. 388—389. Hier möge nur wiederholt werden, daß in der Gleichung linker Hand im dritten Gliede statt \(\surd{.}3x\) gelesen werden muß \(\sqrt{x^3}\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{83}
\indent Positis:
\[
l(1+x)=\varphi'x;\quad l(1+\varphi'x)=\varphi''x;\quad l(1+\varphi''x)=\varphi'''x,\quad\text{etc.}
\]
\noindent erit
\[
\varphi^i x={}^3\!\surd\frac1{\frac32 i}+\cdots.
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\par\noindent\hfill Brunsv[igae, 1798] Apr.\footnotemark
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Die Unterbrechung in den Eintragungen vom 16. Oktober 1797 bis zum April 1798 läßt darauf schließen, daß \textsc{Gauss}, als er sich Mitte Oktober 1797 nach Göttingen begab, das Tagebuch in Braunschweig zurückgelassen hatte. Erst nach seiner Rückkehr setzt er die Aufzeichnungen fort.]}
\par\endgroup

\medskip\begingroup\small
\indent In dieser Aufzeichnung wird die von einer Funktion \(l(1+x)\) gebildete \(i\)-te Iterierte \(\varphi^{(i)}(x)\) durch eine Reihe dargestellt, von der das allein angegebene erste Glied vermuten läßt, daß sie zur Bestimmung des asymptotischen Verhaltens von \(\varphi^{(i)}(x)\) für große Werte des Index \(i\) dienen soll. Welche Funktion \textsc{Gauss} hier unter \(l(1+x)\) versteht, läßt sich unmittelbar weder aus der Aufzeichnung selbst noch aus
\par\endgroup

\clearpage\SourceLeaf{555}\ArithmeticHead{526}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent andern Stücken des Nachlasses feststellen. Man könnte daran denken, \(l(1+x)\) mit dem natürlichen Logarithmus oder mit der in dem \textit{Specimen termini medii etc.} (oben, S. 172) auftretenden Funktion, die im art. [3.] (oben, S. 174) mit \(l(1+x)\) bezeichnet wird, zu identifizieren, d. h. also in der Umgebung von \(x=0\) zu setzen
\begin{equation}
l(1+x)=x-\frac{x^2}{2}+\frac{x^3}{3}-\frac{x^4}{4}+\cdots\tag*{(1)}
\end{equation}
\noindent oder
\begin{equation}
l(1+x)=x-\frac{x^2}{4}+\frac{x^3}{8}-\frac9{112}x^4+\cdots;\tag*{(2)}
\end{equation}
\noindent aber diese beiden Möglichkeiten scheiden aus, da, wie sich alsbald zeigen wird, für die beiden Funktionen (1), (2) das Anfangsglied der Entwicklung der \(i\)-ten Iterierten anders lautet, als \textsc{Gauss} es angibt. Wir wollen vielmehr fragen, was sich aus dem \textsc{Gauss}schen Anfangsgliede für die Funktion \(l(1+x)\) erschließen läßt, wenn wir annehmen, daß diese Funktion in der Umgebung von \(x=0\) in der Form
\begin{equation}
l(1+x)=x+a_2x^2+a_3x^3+\cdots\tag*{(3)}
\end{equation}
\noindent entwickelbar ist.

Setzt man
\begin{equation}
l(1+x)=x_1,\quad l(1+x_1)=x_2,\quad\ldots,\quad l(1+x_i)=x_{i+1},\quad\ldots,\tag*{(4)}
\end{equation}
\noindent so gilt für \(x_i=\varphi^{(i)}(x)\) die Funktional- oder Differenzengleichung
\begin{equation}
x_{i+1}=x_i+a_2x_i^2+a_3x_i^3+\cdots.\tag*{(5)}
\end{equation}
\noindent Diese Gleichung ist als besonderer Fall in der Gleichung
\begin{equation}
\begin{gathered}
x_{i+1}=ax_i+\sum A_{\lambda\mu}\left(\frac1i\right)^\lambda x_i^\mu
\qquad(\lambda=1,\ \mu=0;\ \lambda+\mu\geqq1)
\end{gathered}\tag*{(6)}
\end{equation}
\noindent enthalten, die J. \textsc{Horn} unter der Voraussetzung \(a\ne1\) im ersten Teile seiner Abhandlung \textit{Laplacesche Integrale als Lösungen von Funktionalgleichungen}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{146}, 1915, S. 95.} untersucht. Den Fall \(a=1\), der nach (5) gerade für uns hier in Betracht kommt\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Die Begründung dafür, daß hier nur die Form (5), also die Form (3) der Entwicklung von \(l(1+x)\) in Betracht kommt, geben wir weiter unten.}\endgroup, hat \textsc{Horn} a. a. O. nicht behandelt; in einer brieflichen Mitteilung gibt er darüber die folgenden Erörterungen. Die Gleichung (5), oder wie wir schreiben wollen:
\begin{equation}
x_{i+1}=x_i+a_{m+1}x_i^{m+1}+a_{m+2}x_i^{m+2}+\cdots,\tag*{(7)}
\end{equation}
\noindent wo \(a_{m+1}\ne0\) sein soll, wird formal durch eine Reihe von der Form
\begin{equation}
x_i=\sum C_{\lambda\mu}i^{-\frac{\lambda+1}{m}}\left(\frac{\log i}{i}\right)^\mu
\qquad(\lambda,\mu=0,1,2,\ldots)\tag*{(8)}
\end{equation}
\noindent befriedigt, in der die Koeffizienten durch Rekursionsformeln bestimmt werden, bis auf \(C_{m0}\), das als willkürliche Konstante (oder periodische Funktion von \(i\) mit der Periode 1) anzusehen ist. Der Anfangskoeffizient \(C_{00}\) ergibt sich, da
\[
\begin{aligned}
x_{i+1}-x_i&=C_{00}\left\{(i+1)^{-\frac1m}-i^{-\frac1m}\right\}+\cdots\\
&=C_{00}i^{-\frac1m}\left\{\left(1+\frac1i\right)^{-\frac1m}-1\right\}+\cdots\\
&=-\frac{C_{00}}m i^{-\frac{m+1}{m}}+\cdots,
\end{aligned}
\]
\[
a_{m+1}x_i^{m+1}+\cdots=a_{m+1}C_{00}^{m+1}i^{-\frac{m+1}{m}}+\cdots
\]
\par\endgroup

\clearpage\SourceLeaf{556}\ArithmeticHead{527}{R}{1798 APR.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent ist, aus der Gleichung
\[
-\frac{C_{00}}m=a_{m+1}C_{00}^{m+1};
\]
\noindent die Reihe (8) lautet also, wenn wir nur das Anfangsglied hinschreiben,
\begin{equation}
x_i=\sqrt[m]{-\frac1{ma_{m+1}i}}+\cdots.\tag*{(9)}
\end{equation}

Um Übereinstimmung mit dem Anfangsgliede von \textsc{Gauss} zu erzielen, hat man zu nehmen
\begin{equation}
m=3,\quad a_{m+1}=-\tfrac12,\tag*{(10)}
\end{equation}
\noindent d. h. für \(l(1+x)\) eine Entwicklung in der Umgebung von \(x=0\) von der Form
\begin{equation}
l(1+x)=x-\frac{x^4}{2}+x^5\mathfrak{P}(x),\tag*{(11)}
\end{equation}
\noindent wo \(\mathfrak{P}(x)\) eine beliebige in der Umgebung von \(x=0\) konvergente gewöhnliche Potenzreihe bedeutet. Dagegen würde für die Annahmen (1) bezw. (2) das Anfangsglied der Entwicklung (8) \(\frac2i\) bezw. \(\frac4i\) lauten.

\textsc{Horn} bemerkt weiter, daß nunmehr mit Hilfe der von ihm sonst angewandten Methoden die Reihe (8) mit den Lösungen der Differenzengleichung (7) in Verbindung zu bringen und, um aus (8) eine asymptotische Reihe für die \(i\)-te Iterierte \(x_i\) zu erhalten, das noch willkürliche \(C_{m0}\) in der Weise zu bestimmen wäre, daß die entsprechende Lösung von (7) die Anfangsbedingung \(x_0=x\) erfüllt.

Will man sich aber darauf beschränken, die quantitative Bedeutung des \textls[120]{ersten} Gliedes der Reihe (8) hervortreten zu lassen, so bedarf es nur der sehr viel einfacheren Methoden, die L. \textsc{Leau}\footnote{\textit{Étude sur les équations fonctionnelles etc.} Thèses, Paris 1897, auch Annales de la Faculté des Sciences de Toulouse \textbf{11}, Abhandlung E.} angegeben hat. Da bei \textsc{Gauss} nur das erste Glied angegeben ist, so erscheint diese Beschränkung gerechtfertigt. Als weitere Vereinfachung wollen wir annehmen, daß die Koeffizienten \(a_{m+1},\ a_{m+2},\ldots\) in der Gleichung (7) reell sind, und daß auch \(x\) eine reelle Veränderliche bedeute, eine Annahme, die \textsc{Gauss} im Jahre 1798 sicher gemacht haben wird. Wir schließen uns nun an \textsc{Leau}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{A. a. O., Chapitre III, S. 29 ff.}\endgroup an.

Nach (7) oder
\begin{equation}
x_i=x_{i-1}+a_{m+1}x_{i-1}^{m+1}+a_{m+2}x_{i-1}^{m+2}+\cdots\tag*{(7)$'$}
\end{equation}
\noindent hat man
\begin{equation}
\frac1{x_i^m}=\frac1{x_{i-1}^m}-h(x_{i-1}),\tag*{(12)}
\end{equation}
\noindent wo
\begin{equation}
h(x)=\frac1{x^m}-\frac1{x_1^m}=ma_{m+1}+\cdots\tag*{(13)}
\end{equation}
\noindent in der Umgebung von \(x=0\) holomorph ist. Aus (12) folgt
\[
\frac1{x_i^m}=\frac1{x^m}-\left\{h(x)+h(x_1)+\cdots+h(x_{i-1})\right\}
\]
\noindent oder
\begin{equation}
x_i^m=\frac{x^m}{1-(h(x)+\cdots+h(x_{i-1}))x^m}.\tag*{(14)}
\end{equation}
\noindent Setzt man
\begin{equation}
h(x)=ma_{m+1}(1+\delta(x)),\tag*{(15)}
\end{equation}
\par\endgroup

\clearpage\SourceLeaf{557}\ArithmeticHead{528}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent so ist \(\delta(0)=0\) und \(\delta(x)\) in der Umgebung von \(x=0\) holomorph. Um einen bestimmten Fall vor Augen zu haben, nehmen wir an, daß \(a_{m+1}\) \textls[120]{negativ} sei; für die bei \textsc{Gauss} vorliegende Form (11) von \(l(1+x)\) tritt dies wirklich ein. Dann ist für hinreichend kleine positive Werte von \(x\) \textls[120]{erstens} \(0<x_1<x\), und man kann \textls[120]{zweitens} \(x\) so klein wählen, daß \(|\delta(x)|<K<1\) sei. Ein in dieser Weise abgegrenzter Bereich positiver Werte von \(x\) heiße \(G\). Liegt \(x\) innerhalb \(G\), so gilt also das gleiche von jedem \(x_i\) und es ist folglich auch \(|\delta(x_i)|<K<1\); wir haben also nach (14) und (15)
\begin{equation}
x_i^m=\frac{x^m}{1-ima_{m+1}x^m\left(1+\frac1i(\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1}))\right)},\tag*{(16)}
\end{equation}
\noindent und da
\[
\frac1i|\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1})|<K<1
\]
\noindent ist, so folgt \(\displaystyle\lim_{i\to\infty}x_i^m=0\), also auch \(\displaystyle\lim_{i\to\infty}x_i=0\). Für ein dem Bereiche \(G\) angehöriges \(x\) und ein beliebig kleines positives \(\varepsilon\) kann man also \(k\) so groß wählen, daß für \(i\geqq k\), \(|\delta(x_i)|<\varepsilon\) ist. Dann ist
\[
\frac1i|\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1})|<\frac{kK+(i-k)\varepsilon}{i},
\]
\noindent wo die rechte Seite für \(i\to\infty\) den Grenzwert \(\varepsilon\) hat. Schreibt man nun (16) in der Form
\[
ix_i^m=\frac1{-ma_{m+1}+\frac1{ix^m}-ma_{m+1}\frac1i\bigl(\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1}\bigr)},
\]
\noindent so erkennt man, daß sich \(ix_i^m\) von \(-\frac1{ma_{m+1}}\) beliebig wenig unterscheidet, wenn \(i\) hinreichend groß gewählt wird. Es ist also, wenn \(x\) dem Bereiche \(G\) angehört,
\[
\lim_{i\to\infty}ix_i^m=-\frac1{ma_{m+1}},
\]
\noindent oder etwas anders geschrieben
\begin{equation}
\lim_{i\to\infty}\sqrt[m]{i}\left(x_i-\sqrt[m]{-\frac1{ma_{m+1}i}}\right)=0,\tag*{(17)}
\end{equation}
\noindent also insbesondere für den bei \textsc{Gauss} vorliegenden Fall (10)
\begin{equation}
\lim_{i\to\infty}\sqrt[3]{i}\left(\varphi^{(i)}(x)-\sqrt[3]{\frac1{\frac32 i}}\right)=0.\tag*{(18)}
\end{equation}

\textsc{Gauss} hat für seine Funktion \(l(1+x)\) unzweifelhaft die Reihe (8) bezw. (9) formal aufgestellt und dabei den Grenzwert (18) vor Augen gehabt. Wie wir gesehen haben, folgt aus den Angaben unserer Tagebuchaufzeichnung für \(l(1+x)\) nur die Form (11). Daß tatsächlich nur der Ansatz (3) für die Darstellung von \(l(1+x)\) in der Umgebung von \(x=0\) den Angaben der Tagebuchnotiz entspricht, geht daraus hervor, daß für den Ansatz
\begin{equation}
l(1+x)=a_1x+a_2x^2+\cdots,\tag*{(3)$'$}
\end{equation}
\noindent wo \(a_1\ne1\) ist, also für die Differenzengleichung
\begin{equation}
x_{i+1}=a_1x_i+a_2x_i^2+\cdots,\tag*{(5)$'$}
\end{equation}
\noindent wenn \(0<|a_1|<1\) vorausgesetzt wird, nach \textsc{Koenigs} (\textit{Recherches sur les intégrales de certaines équations}
\par\endgroup

\clearpage\SourceLeaf{558}\ArithmeticHead{529}{R}{1798 APR.—1798 MAI.}
\begingroup\small
\noindent\textit{fonctionnelles}, Annales de l'École Norm. Sup. 2. série \textbf{1}, 1884, Supplém. S. 1) die Gleichung
\[
\lim_{i\to\infty}\frac{x_i}{a_1^i}=B(x)
\]
\noindent gilt, wo \(B(x)\) in der Umgebung von \(x=0\) holomorph, in \(x=0\) von der ersten Ordnung Null und \(B'(0)=1\) ist.

Man vergl. die geschichtlichen Bemerkungen oben S. 443, 444.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{84}
\indent Classes dari in quovis ordine; hincque numerorum in terna quadrata discerpibilitas ad theoriam solidam reducta.
\par\noindent\hfill Brunsv[igae, 1798] Apr.

\medskip\begingroup\small
\indent \textsc{Gauss} hat hier wohl absichtlich \textls[120]{ordine} geschrieben statt, wie man zunächst erwarten würde, \textls[120]{genere}, weil im art. 287. der \textit{Disquisitiones arithmeticae}, Werke I, S. 336, der Nachweis gesondert für jede der beiden Ordnungen (proprie et improprie primitivi) geführt wird. Ganz genau müßte es heißen: Classes dari in quovis genere cuiusvis ordinis. Vergl. die Angabe Werke I, S. 476, Bemerkung zum art. 287. III der \textit{Disquisitiones arithmeticae}, »Demonstratione primum munita sunt Mense Aprili 1798«.
\par\noindent\hfill\textsc{Klein.}\quad\textsc{Bachmann.}
\par\endgroup

\NumberedItem{85}
\indent Demonstrationem genuinam compositionis virium eruimus.
\par\noindent\hfill Gotting[ae, 1798] Mai.

\medskip\begingroup\small
\indent Im Nachlaß haben sich keine auf diesen Beweis bezügliche Aufzeichnungen gefunden, aber in einem Briefe von F. L. \textsc{Wachter} an \textsc{Gauss}, datiert Altenburg, den 16. Dezember 1814, wird er erwähnt. Es heißt dort:

»\,.\ .\ . Den \textsc{Duchayla}schen Beweis für das Kräfteparallelogramm habe ich deswegen unrichtig genannt, weil ihm, in der Gestalt, die ihm \textsc{Poisson} in seiner Mechanik gegeben, die Beweiskraft mangelt. Ihr Beweis scheint mir noch wesentlich verschieden zu sein, weil er streng auf dem Begriff einer festen Ebene beruht, \textsc{Poisson} hingegen \textls[120]{ausdrücklich} nur auf den Satz sich stützt: daß es gleich sey, an welchem Punkte einer festen Linie eine Kraft wirkt, und dieser Satz scheint mir völlig unzureichend zu seyn .\ .\ .«.

Über \textsc{Wachter} vergl. P. \textsc{Stäckel}, Mathematische Annalen \textbf{54}, 1901, S. 49. \textsc{Duchaylas} wesentlich geometrischer Beweis findet sich in der Correspondance de l'école polytechnique, Nr. 4, Paris 1808; \textsc{Poisson} hat ihm in seinem \textit{Traité de mécanique}, Paris 1811, T. I, S. 11, eine analytische Gestalt gegeben.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup
\par\bigskip\noindent X1.\hfill67\hspace*{.14\linewidth}

\clearpage\SourceLeaf{559}\ArithmeticHead{530}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{86}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\indent Theorema \textsc{la Grange} de transformatione functionum\footnotemark\ ad functiones quotcunque variabilium extendi.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{In der Handschrift steht \textls[120]{functionem}.]}
\par\noindent\hfill Gotting[ae, 1798] Mai.
\par\endgroup

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\indent Im Nachlaß findet sich keine Aufzeichnung, die hier in Betracht kommen könnte, aber in dem oben S. 429 abgedruckten Briefe an \textsc{Hindenburg} vom 8. Oktober 1799 erwähnt \textsc{Gauss} die hier angezeigte Verallgemeinerung der Umkehrungsformel von \textsc{Lagrange}\footnote{Daß es sich hier wirklich um den Umkehrungssatz von \textsc{Lagrange} handelt, wird dadurch außer Zweifel gesetzt, daß, wie die Handschrift erkennen läßt, \textsc{Gauss} ursprünglich statt \textls[120]{transformatione} schreiben wollte \textls[120]{reversione}.} und bemerkt, daß er inzwischen das Verfahren von \textsc{Laplace} zum Beweise dieser Formel, das ihm im April 1797 noch unbekannt war, kennen gelernt habe. Nun enthält der VIII. Abschnitt derselben Abhandlung von \textsc{Laplace}, in deren VII. Abschnitt jenes Verfahren entwickelt ist (siehe die zweite Fußnote auf S. 430), eine Verallgemeinerung des \textsc{Lagrange}schen Satzes auf Funktionen von zwei und mehr Veränderlichen\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Eine vereinfachte Darstellung dieser Verallgemeinerung von \textsc{Laplace} gibt G. \textsc{Darboux}, \textit{Sur la série de Laplace}, Comptes Rendus de l'Acad. des Sciences \textbf{68}, Paris 1869, S. 324, vergl. auch T.-J. \textsc{Stieltjes}, \textit{Sur une généralisation de la série de Lagrange}, Annales de l'École Normale (3) \textbf{2}, 1885, S. 93.}\endgroup. \textsc{Gauss} hat also bei seiner Verallgemeinerung jedenfalls an \textsc{Laplace} angeknüpft. Es ist dies darum besonders bemerkenswert, weil \textsc{Gauss} um diese Zeit, also etwa in der ersten Hälfte des Jahres 1798, überhaupt angefangen hat, sich mit den Schriften von \textsc{Laplace} zu beschäftigen, vergl. die Notiz Nr. 88 und die zugehörigen Bemerkungen.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{87}
\indent Series
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{equation}
1+\frac14+\left(\frac{1\,.\,1}{2\,.\,4}\right)^2+\left(\frac{1\,.\,1\,.\,3}{2\,.\,4\,.\,6}\right)^2+\text{etc.}=\frac4\pi\tag*{[1]}
\end{equation}
\par\endgroup
\noindent simul cum theoria generali serierum involventium sinus et cosinus angulorum arithmetice crescentium.
\par\noindent\hfill[1798] Iun.

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}
\indent Welche Teile der allgemeinen Lehre von den trigonometrischen Reihen \textsc{Gauss} im Auge hatte, als er die vorstehende Notiz schrieb, ergibt sich aus den Anfangsworten des oben S. 433 abgedruckten Briefes an \textsc{Schumacher} vom 5. Februar 1850. Danach handelte es sich um die »Methode, den Grad der Konvergenz« einer solchen Reihe zu bestimmen, d. h. also um die Untersuchung des asymptotischen Verhaltens des allgemeinen Gliedes für große Werte des Stellenzeigers, und zwar insbesondere bei der Entwicklung der Mittelpunktsgleichung nach den Sinus der Vielfachen der mittleren Anomalie. Wir wissen ja auch z. B. aus den Bemerkungen zu \textsc{Ulugh-Beighs} Tafeln\footnote{Diese Bemerkungen hatte \textsc{Gauss} im Frühjahr 1799 brieflich an v. \textsc{Zach} mitgeteilt, vergl. die genauen Angaben oben S. 444 in den Bemerkungen zum \textit{Briefwechsel} der \textit{Reihenlehre}.}, daß diese Untersuchungen von \textsc{Gauss} bis in die letzten Jahre des achtzehnten Jahrhunderts zurückreichen. Das Studium der Schriften von \textsc{Laplace}, mit dem
\par\endgroup

\clearpage\SourceLeaf{560}\ArithmeticHead{531}{R}{1798 MAI.—1798 IUN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent \textsc{Gauss} nach dem Zeugnis der Tagebuchnotizen Nr. 86 und Nr. 88 um die hier in Rede stehende Zeit beschäftigt war, ist auch für diese Untersuchungen von Bedeutung gewesen.

Mit diesen geschichtlichen Feststellungen läßt sich auch das Auftreten der Reihe [1] in Einklang bringen. Diese Reihe für \(\frac4\pi\) hat \textsc{Gauss} auch in seinen Abdruck des zweiten Bandes von \textsc{Schulzes} Tafelwerk eingeschrieben und zwar mit dem Zusatz »\textsc{Euler}, H. d. l'A. 1778, p. 609«. In der Tat findet man in der Histoire de l'Académie des Sciences für das Jahr 1778 (Paris 1781), beginnend auf S. 603 der Mémoires: \textit{Extraits de différentes lettres de M. Euler à M. le Marquis de Condorcet}, und in dem dritten Briefe (vom 12./23. September 1776), der auf S. 606 beginnt, wird S. 609 (L. \textsc{Euleri} Opera omnia, ser. I, vol. 18, S. 77) die Reihe [1] durch Betrachtung von Integralen der Form
\[
\int_0^1 dx\left(\log\frac1x\right)^\lambda=\int_0^\infty u^\lambda e^{-u}\,du,
\]
\noindent also von \(\Pi\)-Funktionen (in der Bezeichnung der \textit{Disquisitiones circa seriem}, 1812, Werke III, S. 151), gewonnen. Da bei dieser Herleitung trigonometrische Reihen nicht ins Spiel kommen, so muß \textsc{Gauss}, als er die Tagebuchnotiz schrieb, ein von dem \textsc{Euler}schen abweichendes Verfahren im Sinn gehabt haben. Dazu kommt, daß in \textsc{Schulzes} \textit{Tafeln} neben der Reihe [1] noch die Reihe
\begin{equation}
1+\frac{1\,.\,1}{2\,.\,4}+\frac{1\,.\,1\,.\,3\,.\,3}{2\,.\,4\,.\,4\,.\,6}+\frac{1\,.\,1\,.\,3\,.\,3\,.\,5\,.\,5}{2\,.\,4\,.\,4\,.\,6\,.\,6\,.\,8}+\cdots\text{ in inf.}=\frac4\pi\tag*{[2]}
\end{equation}
\noindent eingeschrieben ist; \textsc{Gauss} dürfte also auf \textls[120]{beide} Reihen durch ein einheitliches Verfahren gekommen sein, das auf einer Entwicklung in eine trigonometrische Reihe beruhte. Im Nachlaß findet sich keine Aufzeichnung, die hierüber Aufklärung gibt, man ist also auf Vermutungen angewiesen. Nun hat \textsc{James Ivory} in demselben Jahre, aus dem auch unsere Tagebuchnotiz stammt, eine Abhandlung veröffentlicht\footnote{J. \textsc{Ivory}, \textit{A new series for the rectification of the Ellipsis; together with some observations on the Evolution of the Formula} \((a^2+b^2-2ab\cos\Phi)^n\), Transactions of the Royal Society of Edinburgh \textbf{4}, 1798, Part II, S. 177—190. Auf diese wenig bekannte Abhandlung verweist H. \textsc{Burkhardt}, \textit{Encyklopädie der mathem. Wissenschaften} II A 12, S. 883.}, in der jene \textsc{Euler}sche Reihe [1] nach einer Methode hergeleitet wird, die sich in einem \textsc{Gauss} durchaus vertrauten Gedankenkreise bewegt, und die mit den nötigen Abänderungen auch zur Ableitung der Reihe [2] benutzt werden kann. Sie gründet sich auf die von \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{J. L. \textsc{Lagrange}, \textit{Solution de différents problèmes de calcul intégral}, Miscell. Taurin. \textbf{3}, 1762—1765, Oeuvres I, Paris 1867, S. 469, insbesondere S. 620 ff.; \textit{Recherches sur les inégalités des Satellites de Jupiter}, Prix de l'Académie des Sciences \textbf{9}, Paris 1766, Oeuvres VI, Paris 1873, S. 63, insbesondere S. 88.}\endgroup gegebene trigonometrische Entwicklung
\begin{equation}
\begin{aligned}
(a^2+b^2-2ab\cos\theta)^n&=(a-be^{\theta\sqrt{-1}})^n(a-be^{-\theta\sqrt{-1}})^n\\
&=P+2Q\cos\theta+2R\cos2\theta+\cdots\text{ in inf.},
\end{aligned}\tag*{(3)}
\end{equation}
\noindent deren Koeffizienten \(P,Q,R,\ldots\) in der Form von Potenzreihen der Größe \(\frac ba\) dargestellt werden. Diese Entwicklung war namentlich ihrer astronomischen Anwendungen wegen sehr bekannt und berühmt; \textsc{Gauss} wird sie 1798 ebensogut gekannt haben wie \textsc{Ivory}. Nach dem art. 6. der \textit{Disquisitiones circa seriem} vom Jahre 1812, wo \textsc{Gauss} diese Entwicklung wiedergibt, hat man insbesondere für den von \(\theta\) freien Teil
\begin{equation}
\begin{aligned}
P&=\frac1{2\pi}\int_0^{2\pi}(a^2+b^2-2ab\cos\theta)^n\,d\theta\\
&=\frac1\pi\int_0^\pi(a^2+b^2-2ab\cos2\varphi)^n\,d\varphi
\end{aligned}\tag*{(4)}
\end{equation}
\par\bigskip\noindent\hfill67*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{561}\ArithmeticHead{532}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent die zwiefache Darstellung (siehe Werke III, S. 128, 129)
\begin{equation}
\begin{aligned}
P&=a^{2n}F\left(-n,-n,1,\frac{b^2}{a^2}\right)\\
&=(a+b)^{2n}F\left(-n,\frac12,1,\frac{4ab}{(a+b)^2}\right).
\end{aligned}\tag*{(5)}
\end{equation}
\noindent Mit freier Benutzung der \textsc{Ivory}schen Abhandlung läßt sich nun der Beweis für die Entwicklungen [1] und [2] wie folgt erbringen.

Bedeutet \(\varphi\) die exzentrische Anomalie, \(x\) die Exzentrizität einer Ellipse, deren große Achse gleich 1 ist, so hat man
\[
1-x^2\cos^2\varphi=1-\frac{x^2}{2}-\frac{x^2}{2}\cos2\varphi=a^2+b^2-2ab\cos2\varphi,
\]
\noindent für
\[
a=\frac{1+\sqrt{1-x^2}}2,\quad b=\frac{1-\sqrt{1-x^2}}2,\quad x^2=\frac{4ab}{(a+b)^2},
\]
\noindent so daß also \(x\) als das Verhältnis zwischen dem geometrischen und dem arithmetischen Mittel von \(a,b\) erscheint (\textsc{Landen}sche Transformation). Für \(n=\frac12\) ergibt sich aus (4) mit Benutzung der ersten Reihendarstellung in (5) für das vollständige elliptische Integral zweiter Gattung, d. h. für den halben Ellipsenumfang:
\[
\begin{aligned}
&\int_0^\pi(1-x^2\cos^2\varphi)^{\frac12}\,d\varphi\\
&=\int_0^\pi(a^2+b^2-2ab\cos2\varphi)^{\frac12}\,d\varphi\\
&=a\pi\biggl(1+\left(\frac12\right)^2\frac{b^2}{a^2}+\left(\frac{1\,.\,1}{2\,.\,4}\right)^2\frac{b^4}{a^4}\\
&\hspace{3em}+\left(\frac{1\,.\,1\,.\,3}{2\,.\,4\,.\,6}\right)^2\frac{b^6}{a^6}+\cdots\biggr).
\end{aligned}
\]
\noindent Setzt man hierin \(x=1\), also \(a=\frac12,\ \frac ba=1\), so erhält man die Reihe [1]. Für \(n=-\frac12\) und mit Benutzung der zweiten Reihendarstellung in (5) ergibt sich die von \textsc{Gauss} oft angewandte Entwicklung des vollständigen Integrals erster Gattung
\[
\begin{aligned}
&\int_0^\pi\frac{d\varphi}{\sqrt{1-x^2\cos^2\varphi}}\\
&=\int_0^\pi\frac{d\varphi}{\sqrt{a^2+b^2-2ab\cos2\varphi}}\\
&=\pi\biggl(1+\left(\frac12\right)^2x^2+\left(\frac{1\,.\,3}{2\,.\,4}\right)^2x^4\\
&\hspace{3em}+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^2x^6+\cdots\biggr),
\end{aligned}
\]
\noindent aus der die Gleichung
\[
\begin{aligned}
&\int_0^1d(x^2)\frac1\pi\int_0^\pi\frac{d\varphi}{\sqrt{1-x^2\cos^2\varphi}}\\
&\qquad=1+\left(\frac12\right)^2\cdot\frac12+\left(\frac{1\,.\,3}{2\,.\,4}\right)^2\cdot\frac13+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^2\cdot\frac14+\cdots
\end{aligned}
\]
\noindent hervorgeht. Linker Hand findet man nach Vertauschung der Integrationsfolge sofort den Wert \(\frac4\pi\), womit die Entwicklung [2] gewonnen ist. Die Annahme, daß das Verfahren von \textsc{Gauss} dem hier befolgten ähnlich gewesen sein mag, wird auch dadurch gestützt, daß im art. [3.] des Abschnitts [VII.] der \textit{Reihenlehre}, der von der Konvergenz der Entwicklung der Mittelpunktsgleichung handelt (siehe oben S. 423), die Entwicklung (3) für \(n=-\frac12\) benutzt wird.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{562}\ArithmeticHead{533}{R}{1798 IUN.—1798 IUN. SIVE IUL.}
\NumberedItem{88}
\indent Calculus probabilitatis contra \textsc{La Place} defensus.
\par\noindent\hfill Gott[ingae, 1798] Iun. 17.

\medskip\begingroup\small
\indent Auf diese Aufzeichnung nimmt \textsc{Gauss} in zwei Briefstellen unmittelbar Bezug, nämlich in dem Briefe an \textsc{Olbers} vom 24. Januar 1812 (abgedruckt Werke VIII, S. 140) und in dem an \textsc{Laplace} vom 30. Januar 1812 (abgedruckt S. 371 dieses Bandes). An \textsc{Olbers} schreibt \textsc{Gauss}: »Unter meinen Papieren finde ich, daß ich im Junius 1798 .\ .\ .\ .\ .\ .\ . zuerst \textsc{Laplaces} Methode gesehen und die Unverträglichkeit derselben mit den Grundsätzen der Wahrscheinlichkeitsrechnung in einem kurzen Notizen-Journal über meine mathematischen Beschäftigungen angezeigt habe« und in dem Briefe an \textsc{Laplace} heißt es (siehe oben S. 373): »le mois de Juin 1798 est l’époque où je l’ai rapprochée [nämlich die Methode der kleinsten Quadrate] aux principes du calcul des probabilités«. Daraus geht hervor, daß es sich in unserer Aufzeichnung um die von \textsc{Gauss} im art. 186. der \textit{Theoria motus} (1809, Werke VII, 1906, S. 254) besprochene Methode von \textsc{Laplace-Boscovich} handelt, die \textsc{Laplace} im XI. Abschnitt seiner Abhandlung \textit{Sur quelques points du Système du monde}, Histoire de l’Académie des Sciences, Année 1789, Paris 1793, Mémoires etc. S. 32 auseinandersetzt, und daß \textsc{Gauss} diese Abhandlung im Juni 1798 kennen gelernt hat. Man vergl. auch die Einleitung des Aufsatzes von A. \textsc{Galle} »\textsc{Gauss} als Geodät«, Werke XI 2.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{89}
\indent Problema eliminationis ita solutum, ut nihil amplius desiderari possit.
\par\noindent\hfill Gott[ingae, 1798] Iun.

\medskip\begingroup\small
\indent Mit der Eliminationstheorie, auf die sich auch schon die Tagebuchnotiz Nr. 36 vom 16. September 1796 bezieht, hat sich \textsc{Gauss} beschäftigt, als er die Beweise seiner Vorgänger \textsc{Euler} und \textsc{Lagrange} für den Fundamentalsatz der Algebra einer kritischen Prüfung unterzog. (Vgl. die Tagebuchnotiz Nr. 80 vom Oktober 1797.) Im art. 8. der \textit{Dissertation} (1799, Werke III, S. 13) lesen wir bei der Besprechung des \textsc{Euler}schen Beweises: »Ceterum operae pretium esse videtur, in formulas illas, quae \(\alpha,\beta\) etc. rationaliter per \(u,B,C\) etc. exprimant, profundius et generalissime inquirere; de qua re aliisque ad eliminationis theoriam (argumentum haudquaquam exhaustum) pertinentibus alia occasione fusius agere suscipiam«. Über \textsc{Lagrange} und seine Kritik des \textsc{Euler}schen Beweises spricht sich \textsc{Gauss} im art. 12. der \textit{Dissertation} (Werke III, S. 20) aus. Auf diesen Punkt bezieht sich auch die Bemerkung von \textsc{Pfaff} in dem oben abgedruckten Briefe vom 8. Juli 1799, S. 104 unten und S. 105 dieses Bandes.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{90}
\indent Varia elegantiuscula circa attractionem sphaerae.
\par\noindent\hfill[1798 Iun. sive Iul.]

\clearpage\SourceLeaf{563}\ArithmeticHead{534}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{91a}
\[
\begin{aligned}
&1+\frac19\frac{1\,.\,3}{4\,.\,4}+\frac1{81}\frac{1\,.\,3\,.\,5\,.\,7}{4\,.\,4\,.\,8\,.\,8}+\frac1{729}\frac{1\,.\,3\,.\,5\,.\,7\,.\,9\,.\,11}{4\,.\,4\,.\,8\,.\,8\,.\,12\,.\,12}\ldots=1{,}02220\ldots\\
&\qquad=\frac{1{,}3110\ldots}{3{,}1415\ldots}\surd6\left[=\frac\varpi2\frac1\pi\sqrt6\right].
\end{aligned}
\]
\par\noindent\hfill[1798] Iul.

\NumberedItem{91b}
\[
\operatorname{arc.\,sin\,lem.}\sin\varphi-\operatorname{arc.\,sin\,lem.}\cos\varphi=\varpi-\frac{2\varphi\varpi}\pi
\]
\[
\begin{aligned}
\operatorname{sin\,lemnisc.}[a]&=0{,}95500598\sin[a]\\
&\quad-0{,}0430495\ \sin3[a]\\
&\quad+0{,}0018605\ \sin5[a]\\
&\quad-0{,}0000803\ \sin7[a]
\end{aligned}
\]
\[
\begin{aligned}
\sin^2\operatorname{lem.}[a]&=0{,}4569472=\frac\pi{\varpi\varpi}\\
&\quad-[0{,}4569472]\cos2[a]\ldots
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{arc.\,sin\,lem.}\sin\varphi
&=\frac\varpi\pi\varphi+\left(\frac\varpi\pi-\frac2\varpi\right)\sin2\varphi\\
&\quad+\left(\frac{11}2\frac\varpi\pi-\frac{12}\varpi\right)\sin4\varphi+\ldots
\end{aligned}
\]
\[
\begin{aligned}
\sin^5[\varphi]&=0{,}4775031\sin[\varphi]\\
&\quad+0{,}03\,.\,.\,.\,.\,.\,.\ [\sin3\varphi]\\
&\quad .\quad .\quad .\quad .\quad .\quad .
\end{aligned}
\]

\medskip\begingroup\small
\indent Die Aufzeichnungen der Nr. 91a und b stehen im engsten Zusammenhang mit den oben S. 168 ff. in den artt. [4.]—[6.] abgedruckten Notizen. Die Reihe der Nr. 91a findet sich im art. [5.], oben S. 169, der die Aufzeichnungen auf der Rückseite des Leistetitels wiedergibt, und dient dort zur Berechnung von \(\frac\varpi\pi\); \textsc{Gauss} hat sie später (im November 1799) auf S. 7 der Scheda Ac (abgedruckt oben S. 184 Gleichung [3]) noch einmal hingeschrieben.

Die trigonometrischen Reihen der Nr. 91b finden sich im wesentlichen im art. [4.], oben S. 168. Bei der Entwicklung von \(\operatorname{arc\,sin\,lem}s\) ist hier \(s=\sin\varphi\) gesetzt und \(\varphi\) im Bogenmaß gedacht, während S. 168 \(\varphi\) in Graden ausgedrückt erscheint; darum lautet das erste Glied rechts vom Gleichheitszeichen hier \(\frac\varpi\pi\varphi\), dort \(\varphi^0\). Für den Koeffizienten von \(\sin2\varphi\) sind auf S. 9 der Scheda Ac zwei, oben S. 184 Gln. [4], [5] abgedruckte Reihenentwicklungen angegeben. Die Entwicklung des art. [6.], oben S. 170, erscheint als unmittelbare Umkehrung der hier angegebenen Formel für \(\operatorname{arc\,sin\,lem}\sin\varphi\), wenn man dort \(\varphi\) mit \(\chi\) vertauscht, also \(\operatorname{sin\,lem}\chi=\operatorname{sin\,circ}\varphi\) setzt. In der Entwicklung von \(\operatorname{sin\,lem}a\) ist hier ebenso wie auf S. 168 auf \textls[120]{beiden} Seiten der Gleichung \(a\) im Gradmaß zu denken, man hätte also, behufs Zurückführung auf das Bogenmaß, für \(180^0\) links vom Gleichheitszeichen die halbe Lemniskatenlänge \(\varpi\), dagegen rechts vom Gleichheitszeichen die halbe Kreislänge \(\pi\) zu setzen. Vergl. die Bemerkung zu der folgenden Nr. 92.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{564}\ArithmeticHead{535}{R}{1798 IUL.}
\NumberedItem{92}
\indent De lemniscata, elegantissima omnes exspectationes superantia acquisivimus et quidem per methodos, quae campum prorsus novum nobis aperiunt.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent Die hier angezeigten Ergebnisse finden sich in der Scheda Aa, die im Juli 1798 begonnen worden ist. Unter der Überschrift: \textit{Scheda prima. De curva lemniscata} beginnt S. 3 der Scheda eine Zusammenfassung älterer Formeln, die im wesentlichen Werke III, S. 413—415 bis dahin, wo es heißt »Spätere Bemerkung« (diese stammt aus dem Handbuch 16, Bb, S. 72), abgedruckt ist. Das eigentlich Neue beginnt auf S. 6 der Scheda mit den Worten:
\par\begingroup\normalsize
\indent »Si valores sc [i. e. sinuscirculi], qui reddunt ipsum sl [i. e. sinumlemniscaticum]\(=0\) secundum regulas notas productum infinitum generare concipiuntur, nec non valores ipsius sc qui reddunt ipsum \(\mathrm{sl}=\infty\) .\ .\ .\ .\ .«
\par\endgroup
\noindent u.s.w., wie Werke III, S. 415, beginnend im art. [4.], gedruckt ist. \textsc{Gauss} knüpft also unmittelbar an die in der Nr. 91b des \textit{Tagebuchs} und in der Aufzeichnung oben S. 168, art. [4.], gegebenen Ansätze an, wonach \(\operatorname{sin\,lem}\varphi\) als Funktion von \(s=\sin\varphi\) betrachtet wird. Aus der Kenntnis der Null- und Unendlichkeitsstellen von \(\operatorname{sin\,lem}\varphi\) und \(\operatorname{cos\,lem}\varphi\) (siehe oben S. 153 ff., die artt. [2.], [5.], [6.]) ergeben sich dann unmittelbar die Werte von \(s\), die diesen Stellen entsprechen, in der Form von Exponentialgrößen, wie sie in den Ausdrücken für \(P\varphi,Q\varphi,p\varphi\) und \(q\varphi\) Werke III, S. 416 auftreten. \(P\varphi\) ist die oben S. 168, art. [3.] und S. 170, art. [6.] eingeführte Funktion; vergl. Werke III, S. 416, art. [5.], eine Aufzeichnung, die jedoch nicht aus der Scheda Aa, sondern von losen Zetteln aus späterer Zeit stammt.

Die jetzt gewonnene Darstellung von \(P\varphi,Q\varphi\) in der Form einfach unendlicher Produkte liefert auch die in der Tagebuchnotiz Nr. 63 (vom 29. März 1797) gemeinte \textit{demonstratio} des damals nur durch Induktion gefundenen Resultats (vergl. auch oben, S. 158 letzte Zeile)
\[
\theta=N\varpi=e^{\frac\pi2},
\]
\noindent sie brachte also wirklich, wie \textsc{Gauss} damals voraussagte, \textit{gravissima analyseos incrementa} mit sich. Daß \textsc{Gauss} diese Bestätigung sofort vorgenommen hat, zeigt eine in der Scheda Aa aufgezeichnete, aber Werke III nicht mit abgedruckte Tafel der Werte von \(e^{\frac12 k\pi}\) und \(e^{-\frac12 k\pi}\) für \(k=1,2,3,4,5,6\) und dann S. 8—13 der Scheda die Werke III, S. 431, beginnend mit »\textit{Ecce iam computum pro} \(e^{\frac12\pi}\)« bis S. 432 abgedruckte sehr genaue Berechnung von \(e^{\frac12\pi}\) und \(e^{-\frac12\pi}\). Dazwischen steht (noch auf S. 7 der Scheda) die Werke III, S. 417, art. [6.] wiedergegebene Partialbruchdarstellung und (auf S. 8 der Scheda) die den Schluß des art. [6.] bildende Entwicklung des sinus lemniscaticus, und zwar in der Form:
\[
\mathrm{sl}\,\varphi=\frac\pi\varpi\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\,\mathrm{sc}\,\varphi-\frac\pi\varpi\frac4{e^{\frac32\pi}-e^{-\frac32\pi}}\,\mathrm{sc}\,3\varphi\quad\text{etc.}
\]
\noindent Es ist dies also genau die in der Nr. 91b und oben S. 168 gegebene Entwicklung von \(\operatorname{sin\,lem}\varphi\) nach den Sinus der Vielfachen von \(\varphi\), nur erscheinen die Koeffizienten, die dort bloß numerisch angegeben waren, hier in einer das allgemeine Gesetz aufzeigenden analytischen Form. Aber auch hier hat \textsc{Gauss} auf beiden Seiten der Gleichung \(\varphi\) im Gradmaß gedacht (vergl. die Bemerkung bei der Nr. 91); beim Abdruck Werke III, S. 417 hat der Herausgeber \textsc{Schering} beiderseits auf Bogenmaß reduziert; die von ihm mit \(\psi\) bezeichnete
\par\endgroup

\clearpage\SourceLeaf{565}\ArithmeticHead{536}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent Größe hat also den Wert
\[
\psi=\frac{\varphi^0}{180^0}.
\]

Mit denselben Änderungen gegen die Handschrift sind dann Werke III, S. 417, art. [7.] noch die auf den Seiten 14, 15 der Scheda stehenden Formeln für \(\log P,\ \log Q,\ \log p,\ \log q\) und \(\log\operatorname{sin\,lem}\varphi\) abgedruckt. Damit sind die zu der hier besprochenen Tagebuchnotiz Nr. 92 gehörigen Aufzeichnungen erschöpft. Vergl. die Bemerkungen zu den Nummern 94, 95, 98.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{93}
\indent Solutio problematis ballistici.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent Der Nachlaß enthält keine auf dieses Problem bezüglichen Aufzeichnungen. Dagegen hat \textsc{Gauss} in einem am 15. August 1842 an \textsc{Encke} geschriebenen Briefe einige Gedanken über die Art, wie ballistische \textls[120]{Versuche} anzustellen sind, ausgesprochen. Diesen Brief sowie die Anfrage \textsc{Enckes}, die ihm vorhergegangen war, findet man unter den Nachträgen zur Physik, Werke XI 1, S. 49 ff. abgedruckt.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{94}
\indent Cometarum theoriam perfectiorem reddidi.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent Auf die zur Theorie der lemniskatischen Funktionen gehörigen Entwicklungen der Scheda Aa, die bis zur S. 15 gehen und bei der Nr. 92 besprochen worden sind, folgt auf S. 16 die Überschrift: \textit{Scheda secunda. De motu cometarum.} Unter dieser Überschrift finden sich aber die Differentialgleichungen des Zweikörperproblems für die \textls[120]{Erde} und daran anschließende Entwicklungen, die sich bis zur S. 20 der Scheda erstrecken und kaum über die Ableitung des Flächensatzes und des Integrals der lebendigen Kraft hinausgehen; sie enthalten nichts, was sich im besonderen auf die Kometenbewegung bezieht. \textsc{Gauss}’ Untersuchungen über die Bahnbestimmung der Kometen fallen in eine spätere Zeit.
\par\noindent\hfill\textsc{Klein. Brendel.}
\par\endgroup

\NumberedItem{95}
\indent Novus in analysi campus se nobis aperuit, scilicet investigatio functionum etc.
\par\noindent\hfill[1798] Oct.

\medskip\begingroup\small
\indent Nach den bei der Nr. 94 erwähnten Aufzeichnungen finden wir auf S. 21 ff. der Scheda Aa wieder Entwicklungen zur Theorie der lemniskatischen Funktionen, die man mit den hier angekündigten Fortschritten in Verbindung zu setzen hat. Was auf S. 21, 22 der Scheda steht, ist Werke III, S. 418, soweit noch art. [7.] reicht, abgedruckt. Es folgen dann S. 23—25 der Scheda Rechnungen, die darauf hinzielen, aus den Entwicklungen von \(\log P,\ \log Q\) analoge trigonometrische Reihenentwicklungen für \(P,Q\) selbst zu
\par\endgroup

\clearpage\SourceLeaf{566}\ArithmeticHead{537}{R}{1798 IUL.—1798 OCT.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent erhalten. Es gelingt dies zunächst in der Weise, daß die Koeffizienten numerisch gefunden werden; so steht z. B. auf S. 25
\[
\begin{array}{r@{\;}r@{\quad}r@{}c@{}l@{\;}l}
P\varphi={}&0{,}8346268416&7407316&.&4&\sin\varphi\\
{}+{}&62694861&2274007&.&5&(\sin\varphi)^3\\
{}+{}&874&5689900&.&5&(\sin\varphi)^5\\
{}+{}&&238&.&56&(\sin\varphi)^7,
\end{array}
\]
\noindent wo, wie S. 24 bemerkt wird, der Koeffizient von \(\sin\varphi\) nichts anderes ist als \(\frac\varpi\pi\), und daraus wird nun weiter die Form
\[
\begin{array}{r@{\;}r@{\quad}r@{\;}l}
P\varphi={}&0{,}8393290109&26691403&\sin\varphi\\
{}-{}&15673988&60966741&\sin3\varphi\\
{}+{}&54&66056449&\sin5\varphi\\
{}-{}&&\ldots37&\sin7\varphi
\end{array}
\]
\noindent gewonnen. Das Gesetz der Koeffizienten in dieser Entwicklung und in der analogen für \(Q\varphi\) scheint \textsc{Gauss} durch numerische Induktion gefunden zu haben, das zeigen die auf S. 29—33 befindlichen Rechnungen für \(e^{-\frac14\pi},\ e^{-\pi},\ e^{-\frac94\pi}\). Auf S. 27 und 28 stehen die Werke III, S. 418 im art. [8.] abgedruckten Formeln für \(\operatorname{sin\,lem}\varphi,\ P\varphi,\ Q\varphi\)\footnote{Auch bei diesen ist im Abdruck beiderseits auf Bogenmaß reduziert.}. Diese endgültigen Darstellungen von \(P,Q\):
\begin{equation}
\left\{\begin{aligned}
P\varphi&=2^{\frac34}\surd\frac\pi\varpi\left(\frac{\sin\varphi}{e^{\frac14\pi}}-\frac{\sin3\varphi}{e^{\frac94\pi}}+\frac{\sin5\varphi}{e^{\frac{25}4\pi}}-\ldots\right),\\[1ex]
Q\varphi&=\frac{\sqrt{\frac\pi\varpi}}{2^{\frac14}}\left(1+\frac{2\cos2\varphi}{e^\pi}+\frac{2\cos4\varphi}{e^{4\pi}}+\ldots\right)
\end{aligned}\right.\tag*{(*)}
\end{equation}
\noindent hat \textsc{Gauss} wohl durch Einsetzen in die auf S. 23 der Scheda aufgezeichnete Gleichung
\[
\begin{aligned}
\frac d{[d\varphi]}\frac PQ&=\frac1Q\frac{dP}{d\varphi}-\frac P{QQ}\frac{dQ}{d\varphi}=\surd\left(1-\frac{P^4}{Q^4}\right)\\
QP'-PQ'&=\surd(Q^4-P^4)
\end{aligned}
\]
\noindent bestätigt (vergl. auch die Leistenotiz oben S. 167, art. [2.]).

Die angegebenen Reihen für \(P,Q\) liefern auch sofort die S. 28 der Scheda unmittelbar anschließend (wie in dem Abdruck Werke III, S. 418, art. [8.]) aufgezeichneten Reihen
\begin{equation}
\left\{\begin{aligned}
\surd\frac\varpi\pi&=1-2e^{-\pi}+2e^{-4\pi}-2e^{-9\pi}+\ldots,\\[1ex]
\frac12\surd\frac\varpi\pi&=e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}4\pi}+\ldots,
\end{aligned}\right.\tag*{(**)}
\end{equation}
\noindent die den Zusammenhang herstellen zwischen der lemniskatischen Periode und den nach Potenzen von \(e^{-\pi}\) bezw. \(e^{-\frac14\pi}\) fortschreitenden Reihen, deren Exponenten die Quadratzahlen sind. Die auf S. 26 der Scheda stehende Aufzeichnung\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Vergl. oben S. 277.}\endgroup
\par\bigskip\noindent X1.\hfill68\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{567}\ArithmeticHead{538}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\indent »Investigatio factorum progressionis infinitae
\[
1+x+x^3+x^6+x^{10}+x^{15}+x^{21}+\text{etc.}=S\text{«}
\]
\noindent zeigt, daß \textsc{Gauss} durch die Entdeckung der beiden Reihen (**) veranlaßt worden ist, seine älteren Untersuchungen über Potenzreihen, deren Exponenten eine arithmetische Progression zweiter Ordnung bilden, zu vergleichen. Von solchen Untersuchungen liegen Spuren vor im art. [9.] der \textit{Exercitat. mathem.} (1796), oben S. 142, in der Tagebuchnotiz Nr. 58 vom 16. Februar 1797, die wieder auf Nr. 7 vom 24. Mai 1796 zurückweist, und in einer mündlichen Überlieferung (Werke III, S. 493, Zeile 3—6), wonach \textsc{Gauss} die Beziehungen zwischen dem arithmetisch-geometrischen Mittel und den Potenzreihen, deren Exponenten Quadratzahlen sind, schon 1794 gekannt haben soll. \textsc{Gauss} konnte also hier einen Zusammenhang zwischen der lemniskatischen Periode und dem arithmetisch-geometrischen Mittel \textls[120]{vermuten}, einen Zusammenhang, der ihm in der Tagebuchnotiz Nr. 98 vom 30. Mai 1799 zur \textls[120]{Gewißheit} geworden ist (\textls[120]{certo} aperietur heißt es dort, gleichsam als Bekräftigung des hier stehenden .\ .\ . nobis aperuit).

Die Reihen (**) hat \textsc{Gauss} in der Tat sofort dazu benutzt, um den Wert von \(\surd\frac\varpi\pi\) auf 26 Dezimalstellen zu berechnen (S. 28 der Scheda, mit Änderung der Reihenfolge abgedruckt Werke III, S. 418, 419, art. [8.]), und auf einem etwa aus derselben Zeit stammenden Zettel (in Fh, Nr. 2, Kapsel 50, demselben, auf dem die Werke III, S. 420, art. [12.] abgedruckten Reihen aufgezeichnet sind) wird diese Zahl ins Quadrat erhoben\footnote{Es heißt dort:
\par\medskip\begingroup\normalsize\centering
Evectio numeri \(0{,}91357913815611682140724\) ad quadratum\par\endgroup
\medskip\noindent und als Ergebnis der Rechnung
\[
\left[\frac\varpi\pi=\right]0{,}8346268416740731872812057352513.
\]
}, also \(\frac\varpi\pi\) vermittelst der ins Quadrat erhobenen Reihen (**) berechnet. Die Vergleichung von
\[
\frac\varpi\pi=4\left(e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}4\pi}+\ldots\right)^2
\]
\noindent mit der z. B. im Leiste (siehe oben S. 176, Gl. [6.]) aufgezeichneten Reihe
\[
4\left(z^{\frac12}+z^{\frac92}+z^{\frac{25}4}+\ldots\right)^2
\]
\noindent liegt dann sehr nahe; sie stimmen für \(z=e^{-\frac12\pi}\) überein.

Als die der Notiz Nr. 95 zugrunde liegenden Entdeckungen können wir also ansehen: Die Aufstellung der trigonometrischen Reihenentwicklungen für den Zähler und Nenner des sinus lemniscaticus, die im wesentlichen mit den \textsc{Jacobi}schen Thetafunktionen für den lemniskatischen Fall übereinstimmen, die Darstellung der lemniskatischen Periode durch Reihen, deren Exponenten die Quadratzahlen sind und möglicherweise hieran anschließend die Wiederaufnahme der Untersuchungen über das arithmetisch-geometrische Mittel (vergl. oben S. 172 ff. und die zugehörigen Bemerkungen S. 260, 261). Auf den von \textsc{Gauss} bei der Entwicklung der Theorie der lemniskatischen Funktionen 1798 eingeschlagenen Weg wirft die Bemerkung ein helles Licht, die \textsc{Gauss} in dem oben S. 248 abgedruckten Briefe an \textsc{Bessel} vom 30. März 1828, in bezug auf \textsc{Abel} macht. Vergl. die Abschnitte III und IV des Aufsatzes »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X 2.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{568}\ArithmeticHead{539}{R}{1798 OCT.—1799 APR. 8.}
\NumberedItem{96}
\indent Formas superiores considerare coepimus.
\par\noindent\hfill Br[unsvigae] Febr. 14. 1799.

\medskip\begingroup\small
\indent Dasselbe Datum auch Werke I, S. 476, Bemerkung zum art 266. der \textit{Disquisitiones arithmeticae}, Werke I, S. 299. In der im November 1798 begonnenen Scheda Ab findet sich eine Reihe auf die ternären quadratischen Formen bezüglicher Aufzeichnungen, die mit den Worten beginnen:
\par\begingroup\normalsize
\indent Huiusmodi functiones
\[
ax^2+a'x^{\prime2}+a''x^{\prime\prime2}+2bx'x''+2b'xx''+2b''xx'
\]
\noindent formas superiores vocamus.
\par\endgroup
\noindent\hfill\textsc{Klein.}
\par\endgroup

\providecommand{\DiaryBracketNote}[2]{\textnormal{[#1)]}\begingroup\GaussNewcommand{\thefootnote}{[#1)}\stepcounter{footnote}\footnotetext{#2]}\endgroup}
\providecommand{\DiaryMoon}{\tikz[baseline=-.15ex,x=.65ex,y=.65ex]{\draw[line width=.35pt] (.32,.6)..controls(-.42,.6)and(-.42,-.6)..(.32,-.6)..controls(-.18,-.44)and(-.18,.44)..(.32,.6);}}
\providecommand{\DiaryAquarius}{\tikz[baseline=-.1ex,x=.4ex,y=.4ex]{\draw[line width=.45pt](0,.7)--(.3,.9)--(.6,.7)--(.9,.9)--(1.2,.7)--(1.5,.9);\draw[line width=.45pt](0,.1)--(.3,.3)--(.6,.1)--(.9,.3)--(1.2,.1)--(1.5,.3);}}
\NumberedItem{97}
\indent Formulas novas \textls[120]{exactas} pro parallaxi eruimus.
\par\noindent\hfill Br[unsvigae, 1799] Apr. 8.

\medskip\begingroup\small
\indent Diese Formeln (für die Mondparallaxe) hat \textsc{Gauss} an verschiedenen Stellen aufgezeichnet, und zwar wie es seine Gewohnheit war, auf leeren Blättern von Büchern seiner Bibliothek. In unmittelbarem Zusammenhang mit unserer Tagebuchnotiz scheint die folgende Eintragung zu stehen, die sich auf den hintern Einbandseiten von \textsc{Klügels} \textit{Analytischer Geometrie}, 1770, (Nr. 739 der \textsc{Gauss}bibliothek) findet:
\par\begingroup\normalsize
\indent Ist des Mondes Declination \(=d\), sein Stundenwinkel \(=h\), Horizontalparallaxe \(=\pi\), Polhöhe \(=\varphi\), so ist (genau)
\[
\operatorname{cotg}\text{ par[allaxis] Asc[ensionis] r[ectae]}=\frac{\cos d}{\cos\varphi\sin h\sin\pi}-\operatorname{cotg}h
\]
\indent Diameter im Horizont \(=\Delta\)
\par\indent Vergrösserter Diameter \(=\Delta'\)
\[
\begin{aligned}
\sin\tfrac12\Delta'&=\frac{\sin\frac12\Delta\sin(h+p)\cos d'}{\sin h\cos d}\\[1ex]
\operatorname{tang}d'&=\frac{\sin(h+p)}{\sin h}\left(\operatorname{tang}d-\frac{\sin\pi\sin\varphi}{\cos d}\right)
\end{aligned}
\]
\begin{center}\fbox{\strut REV. GALEN}\ \DiaryBracketNote{*}{Siehe die unerklärliche Buchstabenverbindung GALEN auch oben S. 187 aus Scheda Ac.}\end{center}
\par\endgroup

Am ausführlichsten ist von diesen Formeln in einem Briefe die Rede, den \textsc{Gauss} in Braunschweig am 17. April 1799 geschrieben hat und der gegenwärtig in der Autographensammlung \textsc{Darmstaedter} der Königlichen Bibliothek zu Berlin aufbewahrt wird. Es heißt in diesem Briefe:
\par\bigskip\noindent\hfill68*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{569}\ArithmeticHead{540}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\indent Ich habe seit meinem letzten Briefe das Brouillon wieder gefunden von der Berechnung der Bedeckung des \(\tau\) \DiaryAquarius\DiaryBracketNote{*}{\(\tau\) aquarii.}. Ich hatte diese meistens ad normam \textsc{Bohnenberger}\DiaryBracketNote{**}{\textit{Anleitung zur geographischen Ortsbestimmung vorzüglich vermittelst des Spiegelsextanten} von M. J. G. F. \textsc{Bohnenberger}, Göttingen 1795, §§ 187—190, S. 341 ff.} geführt, weil ich damals mich nicht gleich in diesen Arbeiten genug orientirt hatte, um Ihnen das Resultat sogleich angeben zu können, wie Sie damals wünschten. Daraus sehe ich also, wie \textsc{Bohnenberger} die Längenparallaxe u.s.w. berechnet hat (mit Ausnahme der sphäroidischen Gestalt der Erde, auf die ich damals nicht Rücksicht genommen hatte, weil ich irrig voraussetzte, die Horizontalpar[allaxe] in dem Berliner Jahr B[uch] gelte für Berlin) und dass seine Methode nicht Näherung sei. In der That sind auch die exacten Formeln für Jemand, der in der analytischen Trigon[ometrie] nur mässig geübt ist, so leicht zu finden, dass es unbegreiflich sein würde, wenn sie noch von Niemand entwickelt wären. Indess muss ich gestehen, dass die \textls[120]{Form}, in der B[\textsc{ohnenberger}] sie darstellt\DiaryBracketNote{***}{Siehe a. a. O. S. 346 unten, beziehungsweise S. 350.}, mir weniger bequem scheint als die meinige, obgleich er vielleicht das Gegentheil geglaubt haben mag. Er richtet es nemlich so ein, dass man alles vermittelst der trigonometrischen Tafeln machen kann; allein ich glaube, dass der Grund davon ein Vorurtheil ist. .\ .\ . Meine Formeln werde ich also zwar nicht bekannt machen, zumal da sie wahrscheinlich schon in andern Büchern stehen werden (vielleicht in \textsc{Cagnoli}\DiaryBracketNote{\ensuremath{\dagger}}{\textit{Traité de Trigonométrie rectiligne et sphérique etc.} par M. \textsc{Cagnoli}, traduit de l’Italien par M. \textsc{Chompré}, Paris 1786.}) aber rechnen werde ich doch immer nach ihnen. Dies sind sie:
\par\smallskip
\begin{tabular}{@{\hspace{\parindent}}ll@{}}
\(\pi\)&Horizontalparallaxe unterm Aequator\\
\(\pi'\)&verbesserte Horiz. Par.\\
\(\rho\)&Entfernung vom Mittelpunkte der Erde\\
\(\beta\)&Breite des Zeniths\\
\(\lambda\)&Länge des Zeniths\\
\(b\)&Breite des \DiaryMoon\ [Mondes]\\
\(l\)&Länge des \DiaryMoon\\
\multicolumn{2}{@{\hspace{\parindent}}l@{}}{\(\delta=l-\lambda\)}\\
\(r\)&Halbmesser des \DiaryMoon
\end{tabular}

\clearpage\SourceLeaf{570}\ArithmeticHead{541}{R}{1799 APR. 8.}
\noindent\begin{tabular}{@{\hspace{\parindent}}ll@{}}
\(r'\)&Vergrösserter Halbmesser\\
\(b'\)&Scheinbare Breite [des Mondes]\\
\(p\)&Längenparallaxe
\end{tabular}
\[
\begin{array}{r@{\quad}rcl}
\mathrm{I.}&\sin\pi'&=&\rho\sin\pi\\[1ex]
\mathrm{II.}&\operatorname{cotang}p&=&\displaystyle\frac{\cos b}{\cos\beta\sin\delta\sin\pi'}-\operatorname{cotang}\delta\\[2ex]
\mathrm{III.}&\operatorname{tang}b'&=&\displaystyle\frac{\sin\delta+p}{\sin\delta}\left(\operatorname{tang}b-\frac{\sin\pi'\sin\beta}{\cos b}\right)\\[2ex]
\mathrm{IV.}&\sin r'&=&\displaystyle\frac{\sin\delta+p}{\sin\delta}\,.\,\frac{\cos b'}{\cos b}\sin r\text{[*)].}
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\stepcounter{footnote}\footnotetext{Die Formeln II, III, IV stimmen für \(\rho=1,\ \beta=\varphi,\ b=d,\ \delta=h,\ r=\frac12\Delta,\ r'=\frac12\Delta',\ b'=d'\) mit den oben aus \textsc{Klügel} mitgeteilten überein. \textsc{Gauss} hat sie mit den nachfolgenden Gebrauchsformeln in den hier benutzten Bezeichnungen in seinen 1798 erworbenen Abdruck von \textsc{Röslers} \textit{Handbuch der praktischen Astronomie}, 1788, eingeschrieben.]}\endgroup

Zur Ausübung sind in den meisten Fällen folgende Formeln die bequemsten.

I. Man suche den Logarithmen einer Zahl \(M\) nach der Formel
\[
\frac1M=\cos b-\rho\sin\pi\cos\beta\cos\delta,
\]
\noindent dann wird
\[
\begin{array}{r@{\quad}rcl}
\mathrm{II.}&\operatorname{tang}p&=&M\rho\sin\pi\cos\beta\sin\delta\\
\mathrm{III.}&\operatorname{tang}b'&=&M\sin b\cos p-M\rho\cos p\sin\beta\sin\pi\\
\mathrm{IV.}&\sin r'&=&M\cos b'\cos p\sin r,
\end{array}
\]
\begin{quote}
(wofür man \textls[120]{allemal} die Näherung
\[
r'=M\cos b'\cos p\,.\,r
\]
\noindent brauchen darf).
\end{quote}
Nach den letztern Formeln habe ich die Berechnung für Seeberg als Beispiel beigelegt. Ich merke nur noch an, dass das was \textsc{Bohnenberger} \(N\) nennt (nach meinem Brouillon\DiaryBracketNote{**}{Die Bezeichnung \(N\) kommt bei \textsc{Bohnenberger} nicht vor; \textsc{Gauss} hatte wohl die auf S. 350 der \textit{Anleitung} stehenden Näherungsformeln vor Augen, in denen der gemeinsame Nenner \(\cos B\,(\sin\frac12 A)^2\) in der Bezeichnung von \textsc{Gauss} gleich \(\frac1{2M}\) ist.}) immer gleich ist dem Logarithm von \(2M\) .\ .\ .\ .\ .

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{***)}
\indent Die \textsc{Gauss}schen Formeln finden sich im Wesentlichen bei \textsc{Bohnenberger} a. a. O. § 187, S. 344—346\footnote{\textsc{Gauss}’ Bezeichnungen weichen von denen \textsc{Bohnenbergers} etwas ab, vergl. die Zusammenstellung der Bezeichnungen bei \textsc{Bohnenberger} a. a. O. S. 345.}; die Formel für die Längenparallaxe (II. der \textsc{Gauss}schen Formeln) hat nach \textsc{Bohnenbergers} Zitat bereits »\textsc{Lexell} in den Berliner Ephemeriden für 1777, S. 152 u. f.« bekannt gemacht.
\par\endgroup

\clearpage\SourceLeaf{571}\ArithmeticHead{542}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\indent Die zu Anfang unserer Briefstelle erwähnte Bedeckung von \(\tau\) aquarii ist wohl diejenige, die nach den Allgemeinen geographischen Ephemeriden \textbf{3}, 1799, S. 202 am 13. Dezember 1798 stattgefunden hat und von dem damaligen K. Preuß. Obersten und General-Quartiermeister bei der Neutralitäts-Armee \textsc{von Lecoq} in Preußisch-Minden beobachtet worden ist. Die Vergleichung mit den im \textsc{Gauss}archiv befindlichen Briefen \textsc{von Lecoqs} an \textsc{Gauss} zeigt, daß der hier im Auszug mitgeteilte Brief vom 17. April 1799 an \textsc{von Lecoq} gerichtet ist. In seinem Bericht \textit{Über die trigonometrische Aufnahme in Westphalen}\footnote{Monatliche Correspondenz \textbf{8}, 1803, S. 136 ff., S. 197 ff.} schreibt \textsc{von Lecoq} (S. 139): »Im astronomischen Theile ist mir der Doctor \textsc{Gauss} von großem Nutzen gewesen; seine Ausrechnungen und Briefe haben zu meinem Unterrichte viel beygetragen .\ .\ .«.
\par\noindent\hfill\textsc{Galle.}
\par\endgroup

\NumberedItem{98}
\indent Terminum medium arithmetico-geometricum inter \(1\) et \(\surd2\) esse \(=\frac\pi\varpi\) usque ad figuram undecimam comprobavimus, qua re demonstrata prorsus novus campus in analysi certo aperietur.
\par\noindent\hfill Br[unsvigae, 1799] Mai. 30.

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{**)}
\indent Der hier niedergelegten Bemerkung, sie mag dem Zufall oder einer Vermutung ihre Entstehung verdanken, muß die genaue Berechnung der beiden Größen \(\frac\pi\varpi\) und \(M(\sqrt2,1)\) vorhergegangen sein. Für \(\frac\pi\varpi\) läßt sich dies auch in der Tat nachweisen. Nach der \textsc{Euler}schen Beziehung\footnote{Siehe \textit{Institutiones calculi integralis} I (1768), § 334, Opera omnia, ser. I, vol. 11, S. 210, vergl. oben S. 150, Gl. (3), wo infolge eines Druckfehlers \(\frac\pi2\) statt \(\frac\pi4\) steht.}
\[
\int_0^1\frac{dx}{\sqrt{1-x^4}}\cdot\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\frac\pi4
\]
\noindent st nämlich
\begin{equation*}
\tag*{(*)}2\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\frac\pi\varpi,
\end{equation*}
\noindent da ja
\[
\varpi=2\int_0^1\frac{dx}{\sqrt{1-x^4}}
\]
\GaussNewcommand{\thefootnote}{***)}
\noindent ist. Den bei \textsc{Stirling}\footnote{\textit{Methodus Differentialis etc.}, Londini 1730, S. 57.} auf 17 Dezimalstellen berechneten Wert des Integrals \(\displaystyle\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}\), d. h. der \textit{Ordinata Curvae Elasticae} hat \textsc{Gauss} damals sicherlich gekannt (vergl. oben S. 145); auf das Schutzblatt des \textsc{Leiste} hat er neben den dort notierten Näherungswert \(1{,}198\pm\) des Integrales (*) mit genau denselben Schriftzügen, wie sie die Tagebuchnotiz Nr. 98 zeigt, die Zeichen »\(=\frac\pi\varpi\)« hingeschrieben (siehe oben S. 146,
\par\endgroup

\clearpage\SourceLeaf{572}\ArithmeticHead{543}{R}{1799 APR. 8—1799 SEPT.}
\begingroup\small
\noindent art. [3.]). Ferner tritt die Größe \(\frac\pi\varpi\) auf, wenn man aus der Gleichung
\[
\sin\text{ lemn }\varphi=\sin\text{ circuli }\chi
\]
\noindent (siehe oben S. 170, art. [6.]) \(\chi\) durch \(\varphi\) in Bogenmaß darstellen will. Endlich haben die Darstellungen der Zähler und Nenner von sinus lemniscaticus, \(P\varphi,Q\varphi\), wie sie in der Scheda Aa (Werke III, S. 418 und oben S. 537) und auch in der Scheda Ac (siehe oben S. 195, Gleichung [8], [9]) gegeben sind, beide den Faktor \(\sqrt{\frac\pi\varpi}\). — In bezug auf \(M(\sqrt2,1)\) wissen wir nur, daß es als Beispiel in der Scheda Ab (siehe oben S. 174) und auch im \textsc{Leiste} (siehe oben S. 180, dort allerdings \(M(1,\sqrt{\frac12})\)) auftritt, aber diese beiden Stellen sind wohl erst nach der in der Tagebuchnotiz Nr. 98 gemachten Bemerkung geschrieben. Die Veranlassung \(M(\sqrt2,1)\) zu betrachten, könnte für \textsc{Gauss} vielleicht in einer Bemerkung \textsc{Stirlings} gelegen haben, der auf S. 57 seines angeführten Werkes im Exemplum IV sagt: »Quod si longitudini Elasticae adiiciatur sua Ordinata, habebitur numerus \(1{,}\ 9100\ 9889\ 4513\ 8559\ 8\), qui est semiperipheria Ellipseos habentis \(1\) et \(\sqrt2\) pro Axibus«. Es ist in der Tat
\[
\int_0^1\frac{dx}{\sqrt{1-x^4}}+\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\int_0^1 dx\sqrt{\frac{1+x^2}{1-x^2}}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent In der Abhandlung von 1800 hat \textsc{Gauss} im Exemplum 4. den Wert von \(M(\sqrt2,1)\) auf 19 Dezimalstellen berechnet (siehe Werke III, S. 364).

\indent Die Voraussage, daß der Beweis für dieses Ineinandergreifen der lemniskatischen Funktionen mit dem agM. sicher ein neues Feld der Analysis eröffnen werde, zeigt, eine wie hohe Bedeutung \textsc{Gauss} der Bemerkung vom 30. Mai 1799 beigelegt hat. Dies kommt auch darin zum Ausdruck, daß er diese Bemerkung an \textsc{Joh. Friedr. Pfaff} brieflich mitgeteilt hat. Aus der oben S. 232 abgedruckten Antwort \textsc{Pfaffs} vom 24. November 1799 geht hervor, daß \textsc{Gauss}, als er an \textsc{Pfaff} über den Gegenstand schrieb, noch nicht im Besitz des Beweises der Gleichung
\[
\frac\pi\varpi=M(\sqrt2,1)
\]
\noindent gewesen ist. Die vollständige Durchführung dieses Beweises scheint ihm erst im November 1799 gelungen zu sein (siehe die Bemerkungen zu den Abschnitten [II.] bis [IV.] der \textit{Theorie des agM.}, oben S. 273 und die Tagebuchnotiz Nr. 100). Die Tragweite der Bemerkung der Nr. 98 für die Entwicklung von \textsc{Gauss}’ Gedankengang besteht darin, daß \textsc{Gauss} durch sie auf die Wichtigkeit des \textls[120]{reziproken Wertes} des agM. aufmerksam wurde, während er früher (vergl. das \textit{Specimen}, oben S. 172) nur das agM. selbst betrachtet hatte. Vergl. dafür auch den Schluß des art. 5. der Abhandlung von 1800, Werke III, S. 366.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{99}
\indent In principiis Geometriae egregios progressus fecimus.
\par\noindent\hfill Br[unsvigae, 1799] Sept.

\medskip\begingroup\small
\indent Für diese Arbeiten über die ersten Gründe der Geometrie siehe den Brief von \textsc{Gauss} an \textsc{Wolfgang Bolyai} vom 16. Dezember 1799, Werke VIII, S. 159. Wahrscheinlich stammt auch der Beweis des Lehr-
\par\endgroup

\clearpage\SourceLeaf{573}\ArithmeticHead{544}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent satzes vom Flächeninhalt des Dreiecks, den \textsc{Gauss} in dem Briefe an \textsc{Wolfgang Bolyai} vom 6. März 1832 mitteilt (Werke VIII, S. 221), aus dieser frühen Zeit; vergl. den Aufsatz »\textsc{Gauss} als Geometer«, Werke X\,2.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{100}
\indent Circa terminos medios arithmetico-geometricos multa nova deteximus.
\par\noindent\hfill Br[unsvigae, 1799] Novemb.

\medskip\begingroup\small
\indent Man wird als Belege für die hier angezeigten Entdeckungen die Leisteaufzeichnungen im Abschnitt [II.], oben S. 177 und die artt. [1.]—[3.] aus der Scheda Ac des Abschnitts [IV.], oben S. 184 anzusehen haben. Natürlich sind nicht alle diese Entdeckungen im November gemacht worden, die Eintragung ins \textit{Tagebuch} wird vielmehr nur die Bedeutung haben, daß vor der Abreise nach Helmstedt ein Teil der erlangten Ergebnisse in die damals begonnene Scheda Ac eingetragen worden ist.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{101}
\indent Medium arithmetico-geometricum tamquam quotientem duarum functionum transscendentium repraesentabile esse iam pridem inveneramus; nunc alteram harum functionum ad quantitates integrales reducibilem esse deteximus.
\par\noindent\hfill Helmst[adii, 1799] Dec. 14.

\medskip\begingroup\small
\indent Der erste Satz bezieht sich auf die Quotientendarstellung [7], oben S. 186, der zweite auf die Formeln [13]—[16] des art. [4.], oben S. 187, nach denen der Zähler dem reziproken Werte von
\[
\int_0^1\frac{dr}{\sqrt{(1-r^2)(x^2-r^2)}}
\]
\noindent gleich gefunden wird. Das ursprünglich irrtümlicherweise hingeschriebene Integral zweiter Gattung hat \textsc{Gauss} vergessen durchzustreichen.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{102}
\indent Medium Arithmetico-Geometricum ipsum est quantitas integralis. Dem[onstratum].
\par\noindent\hfill[1799] Dec. 23.

\medskip\begingroup\small
\indent Man könnte diese Notiz mit der Gleichung [20], oben S. 187, in Verbindung bringen, die ja vermöge der Integraldarstellung [16] von \(Q\) auch eine Integraldarstellung für den reziproken Wert des agM. liefert; für eine solche Verbindung spräche auch das hier wie dort später hinzugeschriebene demonstr[atum]. Dagegen wäre es nicht recht verständlich, weshalb \textsc{Gauss} neun Tage (14.—23. Dezember) gebraucht haben sollte, um aus der Darstellung [16] die Folgerung [20] zu ziehen; auch machen die Aufzeichnungen auf S. 11 der Scheda Ac dem Ansehen der Schriftzüge nach den Eindruck, unmittelbar hintereinander geschrieben zu
\par\endgroup

\clearpage\SourceLeaf{574}\ArithmeticHead{545}{R}{1799 SEPT.—1800 APR. 27.}
\begingroup\small
\noindent sein. Und in der Tat scheint die fast wörtliche Übereinstimmung mit der Bemerkung im art. 8. der Abhandlung von 1800, Werke III, S. 370: »hoc itaque modo media nostra arithmetico-geometrica ad quantitates integrales revocata sunt« eher darauf hinzudeuten, daß es sich hier darum handelt, daß der reziproke Wert des agM. als das Integral einer einfachen Differentialgleichung definiert werden kann, so daß der Abschnitt [III.], oben S. 181, hier als Beleg heranzuziehen wäre.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{103}
\indent In theoria formarum trinariarum formas reductas assignare contigit.
\par\noindent\hfill1800 Febr. 13.

\medskip\begingroup\small
\indent Dasselbe Datum Werke I, S. 476, Bemerkung zum art. 272. der \textit{Disquisitiones arithmeticae}, Werke I, S. 307. Während die Notizen Nr. 100 bis Nr. 102 mit den Aufzeichnungen auf S. 7—15 der Scheda Ac (siehe oben S. 184—193) in Verbindung stehen, gehört zu dieser Notiz eine Eintragung auf S. 22 der Scheda, die Werke II, S. 311 abgedruckt ist.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{104}
\indent Series\DiaryBracketNote{*}{Die Handschrift hat \textls[120]{Seriem}.}
\[
a\cos A+a'\cos(A+\varphi)+a''\cos(A+2\varphi)+\text{etc.}
\]
\noindent ad limitem convergit, si \(a,a',a''\) etc. constituunt progressionem sine mutatione signi ad \(0\) continuo convergentem. Demonstratum.
\par\noindent\hfill Brunov[ici, 1800] Apr. 27.

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\indent Es ist hier der Satz ausgesprochen, daß die Reihen
\[
\begin{aligned}
a+a'\cos\varphi+a''\cos2\varphi+\cdots,\\
a'\sin\varphi+a''\sin2\varphi+\cdots
\end{aligned}
\]
\noindent konvergieren, wenn die \(a,a',a'',\ldots\) \textls[120]{monoton}\footnote{Das liegt in dem \textls[120]{continuo} des Tagebuchtextes. Ohne diese Einschränkung ist der Satz bekanntlich nicht richtig.} der Null zustreben. Dieser Satz ist zuerst veröffentlicht und bewiesen von \textsc{Hjalmar Holmgren}, Journal de Mathématiques \textbf{16}, 1851, S. 186, mit einer überflüssigen Einschränkung schon von \textsc{C. J. Malmsten}, Nova acta Upsal. \textbf{12}, 1844, S. 255.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{575}\ArithmeticHead{546}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{105}
\indent Theoriam quantitatum transcendentium:
\[
\int\frac{dx}{\surd(1-\alpha xx)(1-\beta xx)}
\]
\noindent ad summam universalitatem perduximus.
\par\noindent\hfill Brunov[ici, 1800] Mai. 6.

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\indent Die Aufdeckung des Zusammenhangs zwischen dem agM. und dem vollständigen elliptischen Integral erster Gattung, sowie die in dem besondern Falle der lemniskatischen Funktionen gewonnenen Einsichten, führten \textsc{Gauss} zu der Erkenntnis, daß die Größen
\begin{equation*}
\tag*{(*)}\frac c{M(1,c)},\quad\frac c{M(1,s)}\qquad(s=\sqrt{1-c^2})
\end{equation*}
\noindent (siehe den art. [7.], oben S. 190, aus Scheda Ac, S. 13) für das elliptische Integral mit dem Modul \(s\) die analoge Rolle spielen, wie die Größe
\[
\frac1{M(\sqrt2,1)}=\frac\varpi\pi\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent auf die sie sich für \(s=\sqrt{\frac12}\) reduzieren, für die Lemniskate. Daß \textsc{Gauss}’ Auffassung dieser Größen (der Periodizitätsmoduln) dem neuern Standpunkte sehr nahe gewesen sein muß, zeigt die folgende Aufzeichnung, die sich auf einem Zettel ohne Datum findet:
\par\begingroup\normalsize
\indent Der Radicalfehler, woran meine bisherigen Bestrebungen, den Geist der elliptischen Function zu verkörpern, gescheitert sind, scheint \textls[120]{der} zu sein, dass ich dem Integral
\begin{equation*}
\tag*{(**)}\int\frac{d\varphi}{\surd(1-e^2\sin\varphi^2)}
\end{equation*}
\noindent die Bedeutung als Ausdruck eines endlichen Theils der Kugelfläche habe unterlegen wollen, während es wahrscheinlich nur einen unendlich schmalen Kugelsector ausdrücken soll.
\par\endgroup
\indent Offenbar bedeutet hier die »Kugelfläche« den Ort der komplexen Veränderlichen, der »endliche Theil«, dessen »Ausdruck« das Integral (**) sein sollte, den Fundamentalbereich oder das Periodenparallelogramm; wenn dann \textsc{Gauss} von »einem unendlich schmalen Kugelsektor« spricht, so zeigt dies, daß er damals, als er diesen Zettel schrieb, es für wahrscheinlich hielt, daß man die reellen Größen (*) selbst, oder genauer (vergl. oben S. 194 Gln. [1])
\[
\frac{2\pi}{M(1,\sqrt{1-e^2})},\quad\frac{2\pi}{M(1,e)}
\]
\noindent als die Periodizitätsmoduln des Integrals (**), für \(e\) reell und kleiner als Eins, anzusehen habe. Am 6. Mai hatte er sich zur völligen Klarheit über diese Verhältnisse durchgerungen, und damit war der Weg frei für weitere Fortschritte. Vergl. den Abschnitt IV des Aufsatzes »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X\,2.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{576}\ArithmeticHead{547}{R}{1800 MAI. 6—1800 MAI. 22.}
\NumberedItem{106}
\indent Incrementum ingens huius theoriae Brunov. Mai. 22 invenire contigit, per quod simul omnia praecedentia nec non theoria mediorum arithmetico-geometricorum pulcherrime nectuntur infinitiesque augentur.
\par\noindent\hfill[Brunovici, 1800 Mai. 22.]

\medskip\begingroup\small
\indent Es handelt sich hier um die in der Scheda Ac, S. 26 ff. aufgezeichneten Entdeckungen, die oben im Abschnitt [V.] der \textit{Theorie des agM.}, S. 194 ff. artt. [1.]—[8.] abgedruckt sind. »Omnia praecedentia« bedeutet die Theorie der lemniskatischen Funktionen. Der Zusammenhang mit dem agM. tritt besonders im art. [5.] hervor; er besteht darin, daß die im art. [3.] aufgestellten Formeln für die Transformation zweiter Ordnung der Funktionen
\[
T\varphi,\ W\varphi,\ T\left(\frac\varpi2-\varphi\right),\ W\left(\frac\varpi2-\varphi\right)
\]
\noindent (die im wesentlichen nichts anderes sind als die \textsc{Jacobi}schen Thetafunktionen), wenn man \(\varphi=0\) setzt, für die Reihen
\[
W0,\ T\frac\varpi2,\ W\frac\varpi2
\]
\noindent die Beziehungen des agM. liefern. Der Zusammenhang zwischen dem agM. und den Reihen, deren Exponenten die Quadratzahlen sind, erscheint also hier gleichsam als die Projektion der Transformationsformeln des art. [3.] auf die Ebene \(\varphi=0\).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{107}
\indent Iisdem diebus circa (Mai. 16.) problema chronologicum de festo paschali eleganter resolvimus.
\par\indent(Promulgatum in \textsc{Zachii} Comm. liter. Aug. 1800, p. 121, 223.)
\par\noindent\hfill[1800 Mai. 16.]

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\indent Der erste, der das Osterfest aus der Jahreszahl mittels arithmetischer Regeln zu bestimmen versucht hat, scheint \textsc{Lambert}\footnote{\textsc{Joh. Heinrich Lambert}, \textit{Einige Anmerkungen über die Kirchenrechnung}, Astronom. Jahrbuch für das Jahr 1778, Berlin 1776, S. 210.} gewesen zu sein, und zwar gilt seine Regel für den julianischen Kalender. Nach \textsc{Carlini}\GaussNewcommand{\thefootnote}{**)}\footnote{\textit{Formole analitiche pel calcolo della Pasqua} di \textsc{Lodovico Ciccolini}, Roma 1817, Biblioteca italiana \textbf{13}, 1819, S. 346. Nach dem anschließenden Briefe ebenda S. 350, \textit{Al signor Francesco Carlini astronomo di Brera} ist \textsc{Carlini} als der Verfasser der Besprechung anzusehen.} sind unter den Vorläufern von \textsc{Gauss} noch \textsc{Oriani}\GaussNewcommand{\thefootnote}{***)}\footnote{\textsc{Barnaba Oriani}, \textit{De usu fractionum continuarum ad inveniendos cyclos calendarii novi et veteris}, Effemeridi di Milano 1786.} und die Patres \textsc{Canovai} und \textsc{del Ricco}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{\textsc{Stanislao Canovai} e \textsc{Gaëtano del Ricco}, \textit{Elementi di fisica matematica}, Firenze 1788.} zu nennen, die arithmetische Formeln zur Lösung von Aufgaben der Kirchenrechnung aufgestellt haben. Was \textsc{Gauss} im Jahre 1800 von diesen Arbeiten gekannt haben mag, hat sich nicht feststellen
\par\bigskip\noindent\hfill69*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{577}\ArithmeticHead{548}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent lassen. Seine allgemeine Osterformel, die sowohl für den julianischen als auch für den gregorianischen Kalender gilt, veröffentlichte er unter dem Titel \textit{Berechnung des Osterfestes} in \textsc{v. Zachs} Monatlicher Correspondenz der Erd- und Himmelskunde, August 1800, S. 121, Verbesserungen S. 223, Werke VI, S. 73; vergl. \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 12. September 1807, Werke VI, S. 82, ferner \textit{Eine leichte Methode, den Ostersonntag zu finden}, Astronom. Jahrbuch für das Jahr 1814, Berlin 1811, S. 273, und die durch \textsc{P. Tittel} veranlaßte \textit{Berichtigung zu dem Aufsatze: Berechnung des Osterfestes u.s.w.}, Zeitschrift für Astronomie, herausgeg. von \textsc{v. Lindenau} und \textsc{Bohnenberger} \textbf{1}, 1816, S. 158\footnote{Die beiden letztgenannten Aufsätze sind im VI. Bande der Werke nicht enthalten; sie werden mit noch einigen zur Chronologie gehörigen Nachlaßstücken im Bande XI\,1 abgedruckt.}. Daß die \textsc{Gauss}sche Osterregel in ihrer ursprünglichen Form vom Jahre 4200 an ihre Gültigkeit verliert, hat zuerst \textsc{Français}\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{J. F. Français}, \textit{Solution directe des principaux problèmes du calendrier}, Annales de Mathématiques pures et appliquées \textbf{4}, 1813, S. 273.} öffentlich festgestellt und gleichzeitig die folgende Abänderung angegeben, durch die die \textsc{Gauss}sche Vorschrift unbeschränkte Geltung erlangt: Bezeichnet man den Quotienten, der sich bei der Division der ganzen Zahl \(a\) durch die ganze Zahl \(b\) ergibt, durch \(Q\left(\frac ab\right)\), bedeutet \(A\) die Jahreszahl und setzt man \(k=Q\left(\frac A{100}\right)\), so hat man die Zahl \(p\), die nach \textsc{Gauss} ursprünglicher Festsetzung (Werke VI, S. 78) gleich \(Q\left(\frac k3\right)\) zu nehmen ist, nach \textsc{Français} durch die Formel
\[
p=Q\left(\frac{k-Q\left(\frac{k-17}{25}\right)}3\right)
\]
\noindent zu bestimmen, was mit der von \textsc{Gauss} in der Zeitschrift für Astronomie 1816 angegebenen Festsetzung\GaussNewcommand{\thefootnote}{***)}\footnote{Siehe auch die Werke VI, S. 79, Zeile 5 v. u. abgedruckte handschriftliche Bemerkung.}
\[
p=Q\left(\frac{8k+13}{25}\right)
\]
\noindent übereinstimmt, aber für die Rechnung etwas bequemer ist.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{108}
\indent Numeratorem et denominatorem sinus lemniscatici (universalissime accepti) ad quantitates integrales reducere contigit; simul omnium functionum lemniscaticarum, quae excogitari possunt, evolutiones in series infinitas ex principiis genuinis haustae; inventum pulcherrimum sane nullique praecedentium inferius.
\par\indent Praeterea iisdem diebus principia deteximus, secundum quae series arithmetico-geometricae interpolari debent, ita ut terminos in progressione data ad indicem quemcumque rationalem pertinentes per aequationes algebraicas exhibere iam in potestate sit.
\par\noindent\hfill[1800] Mai. ult. Iun. 2. 3.

\medskip\begingroup\small
\indent Der \textit{sinus lemniscaticus universalissime acceptus} ist die in der Scheda Ac, S. 26, siehe oben S. 194, nach der Analogie des sinus lemniscaticus aufgebaute Funktion \(S\varphi\). Die Zurückführung des Zählers und
\par\endgroup

\clearpage\SourceLeaf{578}\ArithmeticHead{549}{R}{1800 MAI. 16—1800 MAI. ULT. IUN. 2. 3.}
\begingroup\small
\noindent des Nenners dieser Funktion, d. h. der Funktionen \(T\varphi\) und \(W\varphi\), auf \textit{quantitates integrales} liefert den unmittelbaren Nachweis dafür, daß ihr Quotient \(x=S\varphi\) der Differentialgleichung
\[
\left(\frac{dS\varphi}{d\varphi}\right)^2=(1+\mu^2x^2)(1-x^2)
\]
\noindent Genüge leistet. Dieser Nachweis ist in der Scheda Ac nicht aufgezeichnet und hat sich auch in keinem andern aus dieser Zeit herrührenden Teile des Nachlasses gefunden. Er ist uns jedoch in zwei späteren Fassungen erhalten, die sich beide in dem Handbuch 16, Bb (begonnen November 1801) befinden. Die ältere, die wahrscheinlich aus dem Jahre 1825 stammt, steht S. 111, 112 des Handbuchs und ist mit Änderungen gegen die Handschrift Werke III, S. 401, 402, unverändert oben S. 308—310 abgedruckt; die spätere, die nach \textsc{Gauss}’ eigener Angabe im August 1827 verfaßt ist, steht S. 139 des Handbuchs und ist Werke III, S. 473, art. [5.] abgedruckt. Daß wir aber diesen Nachweis für die Zeit unserer Tagebuchnotiz in Anspruch nehmen dürfen, folgt daraus, daß er wesentlich auf den Formeln für die Transformation zweiter Ordnung der Funktionen
\[
T\varphi,\ W\varphi,\ T\left(\frac\varpi2-\varphi\right),\ W\left(\frac\varpi2-\varphi\right)
\]
\noindent beruht, die auf S. 31 der Scheda Ac aufgezeichnet sind (siehe oben S. 195, 196, art. [3.]), so daß dieser Umstand erst den Grund dafür erkennen läßt, weshalb \textsc{Gauss} diese Transformationsformeln in der Scheda Ac entwickelt. Ferner wird die für die Ausführung jenes Nachweises erforderliche Formel, S. 111 des Handbuchs 16, Bb,
\[
ab'-ba'=\frac12ab(a^4-b^4),
\]
\noindent (siehe oben S. 310) von der \textsc{Gauss} a. a. O. sagt, daß \textls[120]{der Beweis davon tiefer liegt,} in der Scheda Af, S. 13 (abgedruckt oben S. 212, art. [5.]) als besonderes \textit{Theorema} abgeleitet; diese Scheda Af ist aber ganz im Jahre 1801 geschrieben worden. —
\par\indent Die im zweiten Satze des ersten Absatzes unseres Tagebuchtextes bezeichnete Entwicklung »aller nur denkbaren lemniskatischen Funktionen in unendliche Reihen aus genuinen Prinzipien abgeleitet« bezieht sich auf die S. 41 und 43 der Scheda Ac befindlichen Rechnungen (abgedruckt oben S. 202, art. [10.] und S. 204, art. [12.]), die auf die Ableitung der berühmten Identität zwischen den Reihen- und den Produktentwicklungen der Thetafunktionen:
\[
\begin{aligned}
&(1+\alpha x)(1+\alpha x^3)(1+\alpha x^5)\ldots\left(1+\frac x\alpha\right)\left(1+\frac{x^3}\alpha\right)\left(1+\frac{x^5}\alpha\right)\\
&\qquad=P\left(1+x\left(\alpha+\frac1\alpha\right)+x^4\left(\alpha^2+\frac1{\alpha^2}\right)+x^9\left(\alpha^3+\frac1{\alpha^3}\right)+\ldots\right),
\end{aligned}
\]
\noindent wo \(P\) von \(\alpha\) unabhängig ist, hinzielen. Vermöge dieser Identität ist \textsc{Gauss} nämlich imstande, für eine beliebige Thetafunktion die durch Kenntnis ihrer Nullstellen gegebene Produktentwicklung in eine Reihenentwicklung umzusetzen.
\par\indent Der zweite Absatz der Notiz Nr. 108 betrifft die Gleichung für die Teilung der Perioden. Eine darauf bezügliche Aufzeichnung aus dieser Zeit ist uns nicht erhalten.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{579}\ArithmeticHead{550}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{109}
\indent Inter duos numeros datos semper dantur infinite multi termini medii tum arithmetico geometrici tum harmonico geometrici, quorum nexum mutuum ex asse perspiciendi felicitas nobis est facta.
\par\noindent\hfill[1800] Iunio 3.\quad Brunov[ici]

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\indent Eine mit dieser Notiz gleichzeitige Aufzeichnung, die sich auf die unendlich vielen Werte des agM. bezieht, ist uns nicht erhalten. Dagegen steht der »nexus mutuus« auf einem Zettel, der oben S. 218 ff., art. [2.]—[6.], abgedruckt ist, und der schon durch das Wasserzeichen FHF 1810 auf eine wesentlich spätere Zeit verwiesen wird; er dürfte (vergl. die Bemerkungen oben S. 282) etwa 1825 geschrieben sein. Die hier in Betracht kommende Stelle ist namentlich die Formel
\begin{equation*}
\tag*{(*)}\frac1{(\mu)}=\frac1\mu+\frac{4ik}\lambda,
\end{equation*}
\noindent wo
\[
\mu=M(m,n),\quad\lambda=M(m,\sqrt{m^2-n^2})
\]
\noindent ist und \((\mu)\) einen der Werte bedeutet, die man für das agM. zwischen \(m\) und \(n\) erhält, wenn man »für ein \(n',n'',n'''\) etc. einen negativen Wert wählt«. Die Formel (*) setzt überdies voraus, daß wenn der reale Teil von \(\frac\mu\lambda\) wesentlich positiv ist, das gleiche auch für den realen Teil von \(\frac{(\mu)}\lambda\) gilt (vergl. oben S. 281). Der Weg, auf dem \textsc{Gauss} zu diesem Ergebnis vorgedrungen ist, kann, da Aufzeichnungen aus der Zeit der Entdeckung fehlen, nicht mit voller Sicherheit angegeben werden. Die Aufzeichnung von 1825 weist darauf hin, daß \textsc{Gauss} die Formel (*) wohl aus der Darstellung der \(m,n,\sqrt{m^2-n^2}\) mit Hilfe der Thetanullreihen \(p,q,r\) gefunden hat (siehe besonders den art. [6.] oben S. 222, 223, wo der allgemeinste Wert von \(M\) aufgestellt wird, für den \(\frac{q^2}{p^2}=\frac nm\) ungeändert bleibt). Die Wendungen »ex asse perspiciendi« und das sonst nur bei zahlentheoretischen Ergebnissen vorkommende »felicitas nobis est facta« (siehe die Nummern 30, 73, 114, 141 des \textit{Tagebuchs}) geben der Annahme Raum, daß \textsc{Gauss} auch sogleich die Beziehungen zur Theorie der binären quadratischen Formen durchschaut haben wird.
\par\indent Das \textls[120]{harmonische Mittel} zwischen zwei Zahlen \(m,n\) ist durch die Gleichung
\[
m_1=\frac{2mn}{m+n}
\]
\noindent erklärt. Der Algorithmus des \textls[120]{harmonisch-geometrischen Mittels} ist demnach:
\[
\begin{gathered}
\frac1{m_{\varkappa+1}}=\frac12\left(\frac1{m_\varkappa}+\frac1{n_\varkappa}\right),\quad\frac1{n_{\varkappa+1}}=\sqrt{\frac1{m_\varkappa}\cdot\frac1{n_\varkappa}}\\
(\varkappa=0,1,2,\ldots;\ m_0=m,\ n_0=n),
\end{gathered}
\]
\noindent so daß sich
\[
\lim_{\varkappa\to\infty}m_\varkappa=\lim_{\varkappa\to\infty}n_\varkappa=\frac{mn}{M(a,b)}
\]
\noindent ergibt, wodurch das harmonisch-geometrische Mittel auf das agM. zurückgeführt ist\footnote{Vergl. \textsc{Th. Lohnstein}, Zeitschrift für Math. und Physik \textbf{33} (1888), S. 316.}. In der Scheda Ac findet sich auf S. 20 die folgende Notiz:
\par\endgroup

\clearpage\SourceLeaf{580}\ArithmeticHead{551}{R}{1800 IUNIO 3—1800 IUN. 12.}
\indent Terminus constans expressionis
\[
\frac{A\,d\varphi}{\surd(f+2g\cos\varphi+h\cos\varphi^2)}
\]
\noindent est Medium Geometrico harmonicum inter
\[
\frac{A}{\mathord{\raisebox{-.25ex}{\scalebox{1.45}[2.0]{$\surd$}}}\dfrac{\surd((f+h)^2-4gg)+f-h}{2}}
\quad\text{et}\quad\frac{A}{{}^{4}\!\surd((f+h)^2-4gg)}.
\]
\medskip\begingroup\small
\noindent An einer andern, oben S. 14—16 abgedruckten Stelle der Scheda Ac, hat \textsc{Gauss} in Verbindung mit gewissen mittleren Werten der Zahlentheorie ein \textls[120]{arithmetisch-harmonisches Mittel} betrachtet (siehe besonders S. 16, art. [3.]).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{110}
\indent Theoriam nostram iam ad transcendentes ellipticas immediate applicavimus.
\par\noindent\hfill1800 Iunio 5.

\medskip\begingroup\small
\indent\textls[120]{Transcendentes ellipticae} sind (vergl. den oben bei der Nr. 105 wiedergegebenen Zettel) Integrale erster Gattung. Man wird also diese Notiz auf den Algorithmus beziehen, den \textsc{Gauss} z. B. auf den oben S. 227, 228, artt. [10.] und [12.] abgedruckten Zetteln und im art. 18. der \textit{Determinatio attractionis}, Werke III, S. 354 entwickelt hat, und der nach dem geeignet normierten Integral erster Gattung mit veränderlicher oberer Grenze als Grenzwert hinstrebt. Vergl. auch den »bilinearen Algorithmus« der Scheda An, oben S. 213.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{111}
\indent Rectificatio Ellipseos tribus modis diversis absoluta.
\par\noindent\hfill[1800] Iun. 10.

\medskip\begingroup\small
\indent Zwei dieser Methoden sind auf dem oben S. 227 ff. abgedruckten Zettel und zwar in den artt. [12.] und [13.] wiedergegeben. Vergl. auch die Anzeige der Abhandlung \textit{Determinatio attractionis}, Werke III, S. 360 und den art. 17. dieser Abhandlung selbst, ebenda S. 354.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{112}
\indent Calculum Numerico-Exponentialem omnino novum invenimus.
\par\noindent\hfill[1800] Iun. 12.

\medskip\begingroup\small
\indent Es handelt sich vermutlich um die numerischen Berechnungen von Potenzen der Zahl \(e\), die in einem besondern Päckchen gesammelt im Nachlaß vorhanden (Fh, Nr. 2, Kapsel 50) und Werke III, S. 426—431 unter der Überschrift \textit{Sammlung von Rechnungen, vornehmlich solchen, bei denen von meinen Methoden, die}
\par\endgroup

\clearpage\SourceLeaf{581}\ArithmeticHead{552}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\textit{Factoren grosser Zahlen zu finden, und von den Wolframschen Logarithmentafeln Gebrauch gemacht ist} abgedruckt sind. Es werden daselbst die gesuchten Exponentialgrößen durch Produkte ganzer Zahlen approximiert, und da man die Logarithmen nach \textsc{Wolfram} sehr genau kennt, so bleibt nur noch \(e^\delta\) zu berechnen, wo \(\delta\) eine sehr kleine, sehr genau bekannte Zahl ist.
\par\indent Die \textsc{Wolfram}schen Tafeln\footnote{\textit{Natürliche oder hyperbolische Logarithmen bis auf 48 Decimalstellen, von Herrn Wolfram berechnet.}}, auf die \textsc{Gauss} in der Überschrift ausdrücklich hinweist, sind zum ersten Male in der \textsc{Schulze}schen \textit{Sammlung logarithmischer u.s.w. Tafeln} veröffentlicht worden; einen Abdruck dieser Tafeln hat \textsc{Gauss} im Jahre 1791, als er zum ersten Male in Braunschweig bei Hofe vorgestellt wurde, von dem damaligen braunschweigischen Staatsminister Geheimen Rat \textsc{Feronce v. Rothenkreuz} zum Geschenk erhalten\GaussNewcommand{\thefootnote}{**)}\footnote{Vergl. \textsc{L. Hänselmann}, \textit{K. F. Gauss}, Leipzig 1878, S. 25, 26.}. Dieser Abdruck mit vielen handschriftlichen Eintragungen von \textsc{Gauss} (vergl. oben S. 11, in der Überschrift) befindet sich im \textsc{Gauss}archiv.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{113}
\noindent\hspace*{\parindent}Problema e calculo probabilitatis circa fractiones continuas olim frustra tentatum solvimus.
\par\noindent\hfill[1800] Oct. 25.

\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{***)}
\noindent\hspace*{\parindent}Das Problem, von dem hier die Rede ist, erwähnt \textsc{Gauss} in dem oben S. 371 abgedruckten Briefe an \textsc{Laplace} vom 30. Januar 1812, in dem er von einer Aufgabe der Wahrscheinlichkeitsrechnung schreibt, mit der er sich vor 12 Jahren beschäftigt habe. Es handelt sich danach um die folgende Frage: Es sei \(M\) eine unbekannte, zwischen 0 und 1 gelegene Größe, für die alle Werte in gleichem Maße wahrscheinlich sind; man verwandle \(M\) in einen Kettenbruch
\[
M=\cfrac1{a'+\cfrac1{a''+\text{etc.}}}
\]
\noindent mit positiven ganzzahligen Nennern \(a',a'',\ldots\) und frage nach der Wahrscheinlichkeit \(P(n,x)\) dafür, daß der Wert des Kettenbruchs
\[
\cfrac1{a^{(n+1)}+\cfrac1{a^{(n+2)}+\text{etc.}}}
\]
\noindent zwischen den Grenzen 0 und \(x\) liege, wo auch \(x\) einen positiven echten Bruch bedeutet. — Hieraus geht hervor, daß eine in dem als Scheda Ab bezeichneten Hefte des Nachlasses befindliche Aufzeichnung vom 5. Februar 1799\footnote{Diese Aufzeichnung hat \textsc{Schlesinger} in der Scheda Ab bemerkt und für den nachstehenden Abdruck bearbeitet.} die Untersuchungen wiedergibt, auf die \textsc{Gauss} in der vorliegenden Tagebuchnotiz mit den Worten hinweist: \textit{olim frustra tentatum.} Wir lassen zunächst diese ältere Aufzeichnung hier folgen.
\par\endgroup

\clearpage\SourceLeaf{582}\ArithmeticHead{553}{R}{1800 IUN. 12—1800 OCT. 25.}
\HistoricTitle{Disquisitiones ad Calculum probabilitatis pertinentes.\quad Febr. 5.}
\HistoricCitation{[Aus Scheda Ab, Exercitationes atque Schedae analyticae, 1798 Nov., S. 5 und 4.]}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent\hspace*{\parindent}Quantitas quaedam incognita \(A\), quae supponitur iacere inter 0 et 1, ita ut probabilitas eam iacere inter binos arctiores limites aeque-distantes eadem sit, transmutatur in fractionem continuam formae\textsuperscript{[*)]}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext[1]{In der Handschrift sind die im folgenden auftretenden Nenner statt mit \(a',a'',a''',\ldots\) mit [1], [2], [3], \(\ldots\) bezeichnet.]}
\[
\cfrac1{a'+\cfrac1{a''+\cfrac1{a'''+\text{etc.}}}}
\]
\noindent Quanta est probabilitas, ut aliquis denominatorum \(a',a'',a'''\) etc., cuius locus datur, numero integro dato sit aequalis?
\par\noindent\hspace*{\parindent}Brevitatis gratia designamus per \(\varphi'x\) probabilitatem fractionem primariam esse inter 0 et \(x\); per \(\varphi''x\) prob[abilitatem] fractionem secundam
\[
\cfrac1{a''+\cfrac1{a'''+\text{etc.}}}
\]
\noindent iacere inter 0 et \(x\); similiterque \(\varphi'''x\) etc. Tum erit
\begin{equation*}\tag*{[1]}\varphi'x=x,\end{equation*}
\begin{equation*}\tag*{[2]}\varphi^{n+1}x=\varphi^n1-\varphi^n\frac1{1+x}+\varphi^n\frac12-\varphi^n\frac1{2+x}+\text{etc.}\end{equation*}
\noindent Quare erit
\begin{equation*}\tag*{[3]}\varphi''x=1\left[-\frac1{1+x}\right]+\frac12\left[-\frac1{2+x}\right]+\frac13\left[-\frac1{3+x}\right]+\ldots\text{\textsuperscript{[**)]}}.\end{equation*}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext[2]{In der Handschrift lautet diese Stelle: »Quare \(\varphi''x\) erit \(=1+\frac12+\ldots+\frac1x\)«, was aber nur für positive ganzzahlige Werte von \(x\) gilt, vergl. \textit{Disquisitiones circa seriem}, 1812, art. 31., Gl. [67], Werke III, S. 154.]}
\noindent\begin{minipage}[t]{.50\linewidth}
\small
\begin{equation*}\tag*{[4]}\varphi^{n+1}\frac12=1-\varphi^n\frac23+\ldots,\end{equation*}
\[
\left[\psi x=\varphi^n\frac1x,\quad\psi'x=\varphi^{n+1}\frac1x,\right]
\]
\[
\begin{aligned}
\psi'\frac1x&=\psi1-\psi(1+x)\\
&\quad+\psi2-\psi(2+x)\\
&\quad+\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}
\end{aligned}
\]
\end{minipage}\hfill\vrule width.3pt\hfill\begin{minipage}[t]{.45\linewidth}
\small
\[
\begin{aligned}
\varphi''\frac12&=\frac22-\frac23+\frac24-\frac25+\ldots\\[1ex]
\varphi''\frac23&=\frac33-\frac35+\frac36-\frac38+\ldots\\[1ex]
\varphi''\frac25&=\frac55-\frac57+\frac5{10}-\frac5{12}+\ldots
\end{aligned}
\]
\end{minipage}
\par\noindent{\small X1.\hfill70}
\par\endgroup

\clearpage\SourceLeaf{583}\ArithmeticHead{554}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup
\GaussNewcommand{\arraystretch}{1.8}
\[
\begin{array}{c|c|c}
x&\varphi''x&\varphi'''x\\\hline
0&0&\\
1&1&\\
\frac12=0{,}5&2-2\,l2=0{,}6137&0{,}5748\\
\frac13=0{,}333\ldots&3-\frac32\,l3-\frac\pi{\surd12}=0{,}4451818&\\
\frac23=0{,}666\ldots&\frac32-\frac32\,l3+\frac\pi{\surd12}=0{,}7590&
\end{array}
\]
\endgroup
\noindent{\small[S. 4]}\par
\noindent\hspace*{\parindent}Tam complicatae evadunt, ut nulla spes superesse videatur.
\ClosingRule

\par\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent\hspace*{\parindent}Dazu ist folgendes zu bemerken. Wenn die erste Stufe der Kettenbruchentwicklung des positiven echten Bruches \(M\)
\[
M=\frac1{a'+\mu}
\]
\noindent ist, wo \(a'\) eine positive ganze Zahl und \(\mu\) wieder einen echten Bruch bedeutet, so können die positiven echten Brüche \(M\) nach den Werten von \(a'\) in \textls[120]{Klassen} eingeteilt werden und die Werte einer Klasse werden in abnehmender Folge durchlaufen, wenn \(\mu\) von 0 einschließlich bis 1 ausschließlich wächst; es sind die Zahlen des Intervalls von \(\frac1{a'}\) bis \(\frac1{a'+1}\), dessen Länge \(\frac1{a'}-\frac1{a'+1}\) ist.
\par\noindent\hspace*{\parindent}Nach der Fragestellung von \textsc{Gauss} werden jetzt die Zahlen herausgehoben, bei denen \(\mu\) zwischen 0 und \(x\) liegt, wo \(0<x<1\). In der Klasse \(a'\) sind dies die Zahlen zwischen \(\frac1{a'}\) und \(\frac1{a'+x}\). Sind diese gleich wahrscheinlich, so liefert also das Intervall den Beitrag \(\frac1{a'}-\frac1{a'+x}\), und da das Gesamtintervall der Werte \(M\) die Länge 1 hat, so ergibt sich für die gesuchte Wahrscheinlichkeit in Übereinstimmung mit der Gleichung [3] auf voriger Seite
\begin{equation*}\tag*{(5)}P(1,x)=\varphi''(x)=\sum_{a'=1}^{\infty}\left\{\frac1{a'}-\frac1{a'+x}\right\}=\Psi(x)-\Psi(0),\end{equation*}
\noindent wenn (vergl. die \textit{Disquis. circa seriem}, 1812, Werke III, S. 153)
\[
\Psi(x)=\frac{d\log\Pi(x)}{dx}
\]
\noindent die logarithmische Ableitung der \textsc{Gauss}schen \(\Pi\)-Funktion bedeutet. Damit ist die Angabe von \textsc{Gauss} in dem Briefe an \textsc{Laplace} (siehe oben S. 372), daß \(P(1,x)\) von der inexplikablen Funktion \textsc{Eulers}
\[
1+\frac12+\frac13+\ldots+\frac1x
\]
\noindent abhänge, bestätigt.
\par\noindent\hspace*{\parindent}Beim nächsten Schritt wird
\[
M=\cfrac1{a'+\cfrac1{a''+\nu}}
\]
\noindent gesetzt, wo \(a',a''\) ganze, positive Zahlen sind und \(\nu\) einen echten Bruch bedeutet. Man findet
\par\endgroup

\clearpage\SourceLeaf{584}\ArithmeticHead{555}{R}{1800 OCT. 25.}
\par\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\[
P(2,x)=\varphi'''(x)=\sum_{a'=1}^{\infty}\sum_{a''=1}^{\infty}\left\{\cfrac1{a'+\cfrac1{a''+x}}-\cfrac1{a'+\cfrac1{a''}}\right\},
\]
\noindent indem die Zahlen der Klasse \(a'\) in Unterklassen nach dem Werte der Zahlen \(a''\) eingeteilt werden, die jetzt, wenn \(\nu\) von 0 bis 1 wächst, in zunehmender Folge durchlaufen werden.
\par\noindent\hspace*{\parindent}Allgemein ist\footnote{Für diesen Absatz benutzen wir eine briefliche Mitteilung von \textsc{O. Perron}.}
\[
P(n,x)=\varphi^{(n+1)}(x)=\sum_{a',\ldots,a^{(n)}}\left|\cfrac1{a'+\cfrac1{a''+\ddots\cfrac1{a^{(n)}}}}-\cfrac1{a'+\cfrac1{a''+\ddots\cfrac1{a^{(n)}+x}}}\right|.
\]
\noindent Bezeichnet man den \(n\)-ten Näherungsbruch des Kettenbruchs für \(M\) mit \(\frac{A_n}{B_n}\), wo
\[
|A_nB_{n-1}-A_{n-1}B_n|=1
\]
\noindent ist, so erhält man
\begin{equation*}\tag*{(6)}
\begin{aligned}
P(n,x)&=\sum_{a',\ldots,a^{(n)}}\left|\frac{A_n}{B_n}-\frac{A_n+xA_{n-1}}{B_n+xB_{n-1}}\right|\\
&=\sum_{a',\ldots,a^{(n)}}\frac{x}{B_n(B_n+xB_{n-1})}.
\end{aligned}
\end{equation*}
\noindent Da nun
\[
B_{n+1}=a^{(n+1)}B_n+B_{n-1}
\]
\noindent ist, so ergibt sich
\[
\begin{aligned}
P(n+1,x)&=\sum_{a',\ldots,a^{(n+1)}}\frac{x}{(a^{(n+1)}B_n+B_{n-1})(a^{(n+1)}B_n+B_{n-1}+xB_n)}\\[1ex]
&=\sum_{a',\ldots,a^{(n)}}\sum_{a^{(n+1)}=1}^{\infty}\Biggl\{\frac{\dfrac1{a^{(n+1)}}}{B_n\left(B_n+\dfrac1{a^{(n+1)}}B_{n-1}\right)}\\[1ex]
&\hspace{9em}-\frac{\dfrac1{a^{(n+1)}+x}}{B_n\left(B_n+\dfrac1{a^{(n+1)}+x}B_{n-1}\right)}\Biggr\},
\end{aligned}
\]
\noindent also indem man die \(n\)-fache Summe nach (6) auswertet
\begin{equation*}\tag*{(7)}P(n+1,x)=\sum_{\nu=1}^{\infty}\left\{P\left(n,\frac1\nu\right)-P\left(n,\frac1{\nu+x}\right)\right\},\end{equation*}
\noindent und dies ist nichts anderes, als die von \textsc{Gauss} aufgestellte Gleichung [2].
\par\noindent\hspace*{\parindent}Nach der Tagebuchaufzeichnung Nr. 113 ist es \textsc{Gauss} im Oktober 1800 gelungen »das Problem zu lösen«. Gemeint ist damit der von ihm in dem Briefe an \textsc{Laplace} (oben S. 372) angegebene asymptotische Wert
\begin{equation*}\tag*{(8)}\lim_{n\to\infty}P(n,x)=\frac{\log(1+x)}{\log2}.\end{equation*}
\noindent Wie \textsc{Gauss} diesen Wert gefunden haben mag, hat sich nicht feststellen lassen. Unter der Voraussetzung, daß \(\displaystyle\lim_{n\to\infty}P(n,x)=f(x)\) existiert, ergibt sich aus (7)
\begin{equation*}\tag*{(9)}f(x)=\sum_{\nu=1}^{\infty}\left\{f\left(\frac1\nu\right)-f\left(\frac1{\nu+x}\right)\right\}\end{equation*}
\noindent und diese Funktionalgleichung wird offenbar durch den Wert
\begin{equation*}\tag*{(10)}f(x)=\text{const.}\log(1+x)\end{equation*}
\par\noindent\hfill70*
\par\endgroup

\clearpage\SourceLeaf{585}\ArithmeticHead{556}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent befriedigt. Da für \(P(n,x)\) als Wahrscheinlichkeit sofort \(P(n,1)=1\) folgt, ist auch \(f(1)=1\), mithin ergibt sich aus (10) in Übereinstimmung mit (8)
\[
f(x)=\frac{\log(1+x)}{\log2}.
\]
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{114}
\noindent\hspace*{\parindent}Nov. 30. Felix fuit dies, quo multitudinem classium formar[um] binar[iarum] per triplicem methodum assignare largitum est nobis; puta:
\begin{enumerate}
\item per prod[uctum] infin[itum],
\item per aggregatum infinitum,
\item per aggregatum finitum cotangentium seu logarithm[orum] sinuum.
\end{enumerate}
\par\noindent\hfill Brun[ovici, 1800 Nov. 30.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Siehe Werke II, S. 285. Vergl. auch die folgende Nummer.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{115}
\noindent\hspace*{\parindent}Dec. 3. Methodum quartam ex omnibus simplicissimam deteximus pro\linebreak det[erminantibus] negativis ex sola multit[udine] numeror[um] \(\rho,\rho'\) etc. petitam, si \(Ax+\rho,Ax+\rho'\), etc. sunt formae lineares divisor[um] for[mae] \(\Box+D\).
\par\noindent\hfill Ibid. [Brunovici, 1800 Dec. 3.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Siehe Werke II, S. 286. Vergl. zu den Nummern 114 und 115 auch die oben S. 91 abgedruckten Aufzeichnungen und den Schluß des oben S. 235 abgedruckten Briefes von \textsc{Pfaff} vom 8. Dezember 1800, ferner Werke I, S. 476 die Bemerkung und ebenda S. 466 das Additamentum zu dem art. 306. X der \textit{Disquisitiones arithmeticae}, Werke I, S. 375, sowie endlich den Art. 27 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten« Werke X2, S. 66.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{116}
\noindent\hspace*{\parindent}Impossibile esse, ut sectio circuli ad aequationes inferiores, quam theoria nostra suggerit, reducatur, demonstratum.
\par\noindent\hfill Brunov[ici, 1801] Apr. 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Dieselbe Aussage findet sich auch in den \textit{Disquisitiones arithmeticae} (1801) und zwar im art. 365. (Werke I, S. 462) für den Fall, wo die Anzahl \(n\) der Teile, in die der Kreis zu teilen ist, eine Primzahl, im art. 366. (ebenda, S. 463) für die Fälle, wo diese Anzahl eine Primzahlpotenz und eine beliebige zusammengesetzte Zahl ist. Wahrscheinlich sind diese Bemerkungen ebenso wie die entsprechenden, ihnen im
\par\endgroup

\clearpage\SourceLeaf{586}\ArithmeticHead{557}{R}{1800 OCT. 25—1801 APR. 6.}
\par\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent art. 336. (ebenda, S. 413) voraufgehenden erst während der Drucklegung eingefügt worden\footnote{Vergl. auch den oben S. 121 abgedruckten Brief von \textsc{Gauss} an \textsc{Gerling} vom 6. Januar 1819, wo es (oben S. 125) heißt: »Alles hängt dabei von den Factoren der Zahl \(\frac12(p-1)\) ab; ist diese Zahl eine Potenz von 2, z. B. \(p=3,\ 5,\ 17,\ 257,\ 65537\), so kommen bloß quadratische Gleichungen vor; hingegen z. B. für \(p=31\), wo \(\frac12(p-1)=3\mathord{.}5\), ist eine cubische und eine Gleichung vom 5. Grade unausweichlich«.}. Ein Beweis für \textsc{Gauss}' Behauptung ist aber weder in seinen Veröffentlichungen noch in seinem Nachlasse enthalten, auch ist ein Beweis, der nur solche Hilfsmittel benutzt, wie \textsc{Gauss} sie im Jahre 1801 sonst angewandt hat, bisher nicht veröffentlicht worden. Es soll darum hier ein elementarer Beweis ohne \textsc{Galois}sche Theorie gegeben werden; er gründet sich auf den folgenden \textls[120]{Satz}:
\par\noindent\hspace*{\parindent}Gegeben sei eine Gleichung \(J(x)=0\) vom \(n\)-ten Grade, deren Koeffizienten dem Rationalitätsbereiche \(P\) angehören und die in \(P\) irreduzibel ist. Eine Wurzel \(\xi_1\) dieser Gleichung sei rational mit Koeffizienten aus \(P\) dargestellt durch die Größen \(\rho_1,\rho_2,\ldots,\rho_k\), wo \(\rho_1\) einer Gleichung \(X_1(x)=0\) genügt, deren Koeffizienten \(P\) angehören, und die in \(P\) irreduzibel ist, \(\rho_2\) einer Gleichung \(X_2(x)=0\), deren Koeffizienten dem durch Adjunktion von \(\rho_1\) erweiterten Rationalitätsbereiche \((P,\rho_1)\) angehören und die in diesem Bereiche irreduzibel ist u.s.w., endlich \(\rho_k\) einer Gleichung \(X_k(x)=0\), deren Koeffizienten dem Rationalitätsbereiche \((P,\rho_1,\rho_2,\ldots,\rho_{k-1})\) angehören und die in diesem Bereiche irreduzibel ist. \textls[120]{Dann ist das Produkt der Grade aller Gleichungen \(X_1(x)=0,\ X_2(x)=0,\ldots,\ X_k(x)=0\) durch den Grad \(n\) von \(J(x)=0\) teilbar.}
\par\noindent\hspace*{\parindent}Adjungiert man nämlich dem Bereiche \(P\) der Reihe nach \(\rho_1,\rho_2,\ldots\), so sei \(\rho_\alpha\) die erste dieser Größen, durch deren Adjunktion \(J(x)=0\) reduzibel wird; die Wurzel \(\xi_1\) genügt dann in dem Rationalitätsbereiche \((P,\rho_1,\rho_2,\ldots,\rho_\alpha)\) einer irreduziblen Gleichung, deren Grad \(n'\) kleiner als \(n\) ist. Es sei \(h_\alpha\) der Grad der in \((P,\rho_1,\rho_2,\ldots,\rho_{\alpha-1})\) irreduziblen Gleichung \(X_\alpha(x)=0\), der \(\rho_\alpha\) genügt; dann ist nach dem Satze von \textsc{Kronecker-Kneser}\GaussNewcommand{\thefootnote}{**)}\footnote{Dieser Satz lautet wie folgt: Sind \(J_1(x)=0\) und \(J_2(x)=0\) zwei im Rationalitätsbereiche \(P\) irreduzible Gleichungen der Grade \(n_1\) und \(n_2\) mit den Wurzeln \(\eta_1\) und \(\eta_2\) und sind die Grade der irreduziblen Gleichungen, denen \(\eta_1\) nach Adjunktion von \(\eta_2\) und \(\eta_2\) nach Adjunktion von \(\eta_1\) genügen, \(n'_1\) und \(n'_2\), so ist \(\frac{n_1}{n'_1}=\frac{n_2}{n'_2}\). Siehe \textsc{A. Kneser}, Mathem. Annalen \textbf{30}, 1887, S. 195, \textsc{Crelles} Journal für Mathem. \textbf{106}, 1890, S. 51, \textsc{O. Hölder}, Mathem. Annalen \textbf{38}, 1891, S. 309, \textsc{G. Frobenius}, ebenda \textbf{70}, 1911, S. 457. Der Beweis, den \textsc{Kneser} im 106. Bande des \textsc{Crelles}chen Journals für diesen Satz gibt, erfordert nur die einfachsten Hilfsmittel. Vgl. auch \textsc{A. Loewy}, Jahresbericht der deutschen Mathematikervereinigung 1917.} \(\frac n{n'}=\frac{h_\alpha}{h'_\alpha}\), wenn \(h'_\alpha\) der Grad derjenigen irreduziblen Gleichung ist, die nach Adjunktion von \(\xi_1\) zum Rationalitätsbereiche \((P,\rho_1,\rho_2,\ldots,\rho_{\alpha-1})\) durch \(\rho_\alpha\) befriedigt wird. Bei weiterer Adjunktion der auf \(\rho_\alpha\) folgenden Größen bleibe die Gleichung \(n'\)-ten Grades für \(\xi_1\) irreduzibel bis zur Adjunktion von \(\rho_\beta\). In dem Bereiche \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_\beta)\) genüge \(\xi_1\) einer irreduziblen Gleichung vom Grade \(n''<n'\). Bezeichnet dann \(h_\beta\) den Grad der im Bereiche \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\beta-1})\) irreduziblen Gleichung \(X_\beta(x)=0\), der \(\rho_\beta\) genügt, und \(h'_\beta\) den Grad der irreduziblen Gleichung, die sich für \(\rho_\beta\) im Bereiche \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\beta-1},\xi_1)\) ergibt, so ist \(\frac{n'}{n''}=\frac{h_\beta}{h'_\beta}\). Derart fortfahrend erhält man die weiteren Beziehungen
\[
\frac{n''}{n'''}=\frac{h_\gamma}{h'_\gamma},\quad\frac{n'''}{n^{(4)}}=\frac{h_\delta}{h'_\delta},\quad\cdots.
\]
\noindent Da \(\xi_1\) schließlich rational in \(\rho_1,\rho_2,\ldots,\rho_k\) wird, also einer Gleichung ersten Grades genügt, so ergibt sich die Beziehung \(\frac{n^{(t-1)}}1=\frac{h_\tau}{h'_\tau}\), wo \(t\leqq k\) und \(h_\tau\) der Grad jener irreduziblen Gleichung \(X_\tau(x)=0\) ist, deren Wurzel \(\rho_\tau\) bewirkt, daß \(\xi_1\) rational bekannt wird, während \(h'_\tau\) den Grad der irreduziblen Gleichung bedeutet, der \(\rho_\tau\) in dem Rationalitätsbereiche \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\tau-1},\xi_1)\) genügt. Die Multiplikation der gefundenen
\par\endgroup

\clearpage\SourceLeaf{587}\ArithmeticHead{558}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent Beziehungen liefert
\[
\frac{h_\alpha\mathord{.}h_\beta\ldots h_\tau}{n}=h'_\alpha\mathord{.}h'_\beta\ldots h'_\tau.
\]
\par\noindent\hspace*{\parindent}Da sich das Produkt \(h_\alpha\mathord{.}h_\beta\ldots h_\tau\) als durch \(n\) teilbar erweist, trifft dies umsomehr für das Produkt der Grade aller Hilfsgleichungen \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) zu, und damit ist unser Satz bewiesen.
\par\noindent\hspace*{\parindent}Der bequemeren Ausdrucksweise wegen wollen wir unter einer \textls[120]{Gleichungskette} \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) für \(\rho_1,\rho_2,\ldots,\rho_k\) ein Gleichungssystem verstehen, bei dem \(\rho_i\) \((i=1,2,\ldots,k)\) stets Wurzel von \(X_i=0\) ist und \(X_1=0\) Koeffizienten aus dem ursprünglichen Rationalitätsbereiche \(P\), \(X_2=0\) aus dem durch \(\rho_1\) erweiterten, u.s.w. schließlich \(X_k=0\) aus dem Bereiche \((P,\rho_1,\rho_2,\ldots,\rho_{k-1})\) besitzt. Die Irreduzibilität der Gleichungen \(X_i=0\) in den Rationalitätsbereichen, denen ihre Koeffizienten angehören, wird hier \textls[120]{nicht} vorausgesetzt.
\par\noindent\hspace*{\parindent}Wir ziehen nun aus unserem Satz die folgenden Schlüsse:
\par\noindent\hspace*{\parindent}\textls[120]{Corollar I.} Die irreduzible Gleichung \(J(x)=0\) mit Koeffizienten aus \(P\) habe den Grad \(n=p_1\mathord{.}p_2\ldots p_f\), wobei \(p_1,p_2,\ldots,p_f\) lauter (auch eventuell gleiche) Primzahlen bedeuten. Es sei eine Gleichungswurzel \(\xi_1\) irgendwie als rationale Funktion von Größen \(\rho_1,\rho_2,\ldots,\rho_k\) mit Koeffizienten aus \(P\) mittels einer Gleichungskette \(Y_1=0,\ Y_2=0,\ldots,\ Y_k=0\) für \(\rho_1,\rho_2,\ldots,\rho_k\) dargestellt, und man ersetze jede Hilfsgleichung \(Y_i=0\), die in dem Rationalitätsbereiche \((P,\rho_1,\rho_2,\ldots,\rho_{i-1})\), dem ihre Koeffizienten angehören, reduzibel ist, durch die irreduzible Gleichung \(X_i=0\), der \(\rho_i\) genügt, also durch eine Gleichung von niedrigerem Grade. Dann ist für das so gebildete Gleichungssystem, das wir mit \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) bezeichnen, nach unserem Satze erstens das Produkt der Grade aller Gleichungen \(X_i=0\) \((i=1,2,\ldots,k)\) durch \(p_1\mathord{.}p_2\ldots p_f\) teilbar, und zweitens enthält dieses System mindestens \(f\) Gleichungen der Grade \(p_1,p_2,\ldots,p_f\) oder wenigstens eine Gleichung, deren Grad eine zusammengesetzte Zahl ist. Diese zusammengesetzte Zahl ist wenigstens durch eine und, wenn \(k<f\) ist, sogar durch zwei der Primzahlen \(p_1,p_2,\ldots,p_f\) teilbar.
\par\noindent\hspace*{\parindent}Alles dies ergibt sich unmittelbar aus der Tatsache, daß das Produkt der Grade von \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) durch \(p_1\mathord{.}p_2\ldots p_f\), den Grad von \(J(x)=0\), teilbar ist und \(p_1,p_2,\ldots,p_f\) lauter Primzahlen sind.
\par\noindent\hspace*{\parindent}\textls[120]{Corollar II.} Hat man eine Wurzel \(\xi_1\) der im Rationalitätsbereiche \(P\) irreduziblen Gleichung \(J(x)=0\) vom \(n\)-ten Grade mittels einer Gleichungskette \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) für die Größen \(\rho_1,\rho_2,\ldots,\rho_k\) durch diese Größen rational mit Koeffizienten aus \(P\) dargestellt und ist das Produkt der Grade aller Gleichungen der Kette gleich \(n\), so sind die Gleichungen \(X_i=0\) \((i=1,2,\ldots,k)\) in den Bereichen, denen ihre Koeffizienten angehören, irreduzibel. Sind weiter hierbei noch die Grade aller Gleichungen der Kette Primzahlen \(p_1,p_2,\ldots,p_k\), so kann man \textls[120]{nicht unter die Grade der Gleichungen \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) heruntersteigen und nicht mit einer Kette niedrigerer Gleichungen operieren.}
\par\noindent\hspace*{\parindent}Wäre nämlich, wenn das Produkt der Grade der Gleichungen der Kette gleich \(n\) ist, eine der Gleichungen \(X_i=0\) reduzibel, so könnte man sie durch einen ihrer irreduziblen Faktoren ersetzen, wodurch das Produkt der Grade der Hilfsgleichungen \(<n\) würde; dies stünde aber mit unserem Satze im Widerspruch. Mithin erweisen sich die Gleichungen \(X_i=0\) ausnahmslos als irreduzibel. Sind ferner die Grade der Gleichungen \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) Primzahlen \(p_1,p_2,\ldots,p_k\) und ist \(p_1\mathord{.}p_2\ldots p_k=n\), so besagt Corollar I, daß man nicht unter die Grade \(p_1,p_2,\ldots,p_k\) der Gleichungskette \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) heruntersteigen kann.
\par\noindent\hspace*{\parindent}Ist die Anzahl \(n\) der Teile, in die der Kreis geteilt werden soll, eine \textls[120]{Primzahl} und wird \(n-1\) irgendwie zerlegt in \(n-1=\alpha\mathord{.}\beta\ldots\zeta\), so führt \textsc{Gauss} im art. 352. der \textit{Disquisitiones arithmeticae}, (Werke I, S. 431) die Auflösung der Kreisteilungsgleichung \(X=0\), von der er im art. 341. (Werke I, S. 417) zeigt, daß sie irreduzibel ist, zurück auf eine Gleichungskette \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) von den Graden
\par\endgroup

\clearpage\SourceLeaf{588}\ArithmeticHead{559}{R}{1801 APR. 6.}
\par\begingroup\small
\noindent\(\alpha,\beta,\ldots,\zeta\). Diese Gleichungen sind nach Corollar II in den Bereichen, denen ihre Koeffizienten angehören, irreduzibel. Wählt man die Zerlegungszahlen \(\alpha,\beta,\ldots,\zeta\) sämtlich als Primzahlen, so erfüllt die Gleichungskette von \textsc{Gauss} sämtliche Bedingungen unseres Corollars II. Mithin ist die Behauptung der \textsc{Gauss}schen Tagebuchnotiz für einen Primzahlgrad, d. h. also die Behauptung des art. 365. der \textit{Disquisitiones arithmeticae} (Werke I, S. 462) bewiesen.
\par\noindent\hspace*{\parindent}Im allgemeinen Fall, wo der Grad \(N=a^\alpha\mathord{.}b^\beta\ldots\) ist und \(a,b,\ldots\) lauter verschiedene Primzahlen bedeuten, gilt Folgendes: Die Kreisteilungsgleichung \(X=0\) vom Grade \(\varphi(N)=a^{\alpha-1}(a-1)b^{\beta-1}(b-1)\ldots\) ist irreduzibel. Ihre Auflösung wird zurückgeführt auf die Hilfsgleichungen, die bei der Teilung des Kreises in \(a,b,\ldots\) Teile auftreten und auf \(\alpha-1\) Gleichungen \(a\)-ten Grades, \(\beta-1\) Gleichungen \(b\)-ten Grades u.s.w. Man kann also die Auflösung der Gleichung \(X=0\) auf eine Gleichungskette zurückführen, die nur Gleichungen vom Primzahlgrade enthält, und für die das Produkt der Grade gleich dem Grade \(\varphi(N)\) von \(X=0\) ist. Nach unserem Corollar II ist es \textls[120]{unmöglich, die Grade der Gleichungen dieser Kette zu erniedrigen, und jede andere für die Lösung von \(X=0\) benutzbare Kette würde mindestens eine gleiche Anzahl von Gleichungen derselben Grade oder wenigstens eine Gleichung enthalten, deren Grad eine größere, zusammengesetzte Zahl ist.}
\par\noindent\hspace*{\parindent}\textsc{Gauss}' in den \textit{Disquisitiones arithmeticae} art. 366. (Werke I, S. 463) enthaltene eigene Aussage für den allgemeinen Fall (quando vero [numerus \(\varphi(N)\)] factores primos alios quam 2 puta \(p,p'\) etc. implicat, aequationes gradus \(p\)-ti, \(p'\)-ti etc. nullo modo evitari possunt) ist übrigens nicht so genau wie die obige und wie die von \textsc{Gauss} für den Fall einer Primzahlpotenz (a. a. O. tunc enim [si circulus in \(a^\alpha\) partes secandus est] praeter eas aequationes, quae ad sectionem in \(a\) partes requiruntur, necessario adhuc \(\alpha-1\) alias \(a\)-ti gradus solvere oportet; etiam has nullo modo nec evitare nec deprimere licet), wo nämlich nicht nur davon, daß die in \(\varphi(N)\) enthaltenen Primzahlen als Gradzahlen nicht vermieden bezw. nicht unterschritten werden können, sondern auch von ihrer Vielfachheit die Rede ist. Z. B. für die Teilung des Kreises in \(3^2\mathord{.}7\) Teile könnte man, da \(\varphi(N)=2^2\mathord{.}3^2\) ist, nach \textsc{Gauss} a. a. O. nur die Unvermeidlichkeit von Gleichungen zweiten und dritten Grades aussagen, während nach dem oben Bewiesenen zwei Gleichungen zweiten und zwei Gleichungen dritten Grades unvermeidlich sind. Vielleicht hängt dies damit zusammen, daß \textsc{Gauss} bei der Abfassung der \textit{Disquisitiones arithmeticae} noch nicht im Besitz des Beweises für die Irreduzibilität der \textls[120]{allgemeinen} Kreisteilungsgleichung war, den er nach Nr. 136 des \textit{Tagebuchs} erst am 12. Juni 1808 gefunden hat. Das, was \textsc{Gauss} für den allgemeinen Fall in den \textit{Disquisitiones arithmeticae} ausspricht (siehe oben), kann nämlich aus seinen Angaben für den Fall der Primzahlpotenz \textls[120]{unmittelbar} gefolgert werden. Denn, hat man die Kreisteilungsgleichung für den Fall \(N=a^\alpha\mathord{.}b^\beta\ldots\) gelöst, so hat man sie auch für die in \(N\) enthaltenen einzelnen Primzahlpotenzen \(a^\alpha,b^\beta,\ldots\) mitgelöst. Folglich sind nach \textsc{Gauss}' Angaben über die Primzahlpotenzgrade die Primfaktoren von \((a-1)a^{\alpha-1}\) bezw. \((b-1)b^{\beta-1}\) u.s.w., d. h. alle Primfaktoren von \(\varphi(N)=a^{\alpha-1}(a-1)b^{\beta-1}(b-1)\ldots\) als Gradzahlen unvermeidlich; inbezug auf die Vielfachheit versagt dieses Verfahren. Daß \textsc{Gauss} für die Primzahlpotenz auch die Vielfachheit genau bezeichnet, deutet darauf hin, daß er zur Zeit der Veröffentlichung der \textit{Disquisitiones arithmeticae} die Irreduzibilität der Kreisteilungsgleichung für einen Primzahlpotenzgrad schon gekannt haben dürfte. In der Tat läßt sich diese durch eine leichte Abänderung des im art. 341. der \textit{Disquisitiones arithmeticae} (Werke I, S. 417) enthaltenen Beweises für den Primzahlgrad erschließen, während für den allgemeinen Fall eines beliebigen Grades andere Hilfsmittel erforderlich sind.
\par\noindent\hspace*{\parindent}In den artt. 365. und 366. der \textit{Disquisitiones arithmeticae} (Werke I, S. 462, 463) hat \textsc{Gauss} aus seiner allgemeinen Aussage über die Unvermeidlichkeit der durch seine Theorie gegebenen Hilfsgleichungen den Schluß gezogen, daß der Kreis mit Zirkel und Lineal nur dann in \(N\) gleiche Teile geteilt werden kann, wenn \(\varphi(N)=2^k\) ist, d. h. wenn \(N\) von ungeraden Primteilern bloß solche von der Form \(2^m+1\) und zwar
\par\endgroup

\clearpage\SourceLeaf{589}\ArithmeticHead{560}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent nur in der ersten Potenz enthält. Dieses besondere Ergebnis hat zuerst \textsc{L. Wantzel}\footnote{\textsc{L. Wantzel}, \textit{Recherches sur les moyens de reconnaître si un Problème de Géométrie peut se résoudre avec la règle et le compas}, Journal de Mathém. \textbf{2}, 1837, S. 366. Der bekannte elementare Beweis, wie er von \textsc{J. Petersen}, \textit{Theorie der algebraischen Gleichungen}, Kopenhagen 1878, S. 156 und von \textsc{F. Klein}, \textit{Vorträge über ausgewählte Fragen der Elementargeometrie}, Leipzig 1895, S. 4 gegeben wird, ist eine Verschärfung des in seiner ursprünglichen Form unzureichenden Beweises von \textsc{Wantzel} auf derselben Grundlage.} zu beweisen versucht, indem er den folgenden Satz aufstellte: Soll sich eine Wurzel einer irreduziblen Gleichung durch Quadratwurzeln, d. h. durch eine Kette von Hilfsgleichungen zweiten Grades finden lassen, so muß der Gleichungsgrad notwendig eine Potenz von 2 sein. Die \textsc{Wantzel}sche Aussage folgt unmittelbar aus unserem oben bewiesenen Satze.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{117}
\noindent\hspace*{\parindent}Iisdem diebus Pascha Iudaeorum per methodum novam determinare docuimus.
\par\noindent\hfill [1801] (Apr. 1.)
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\noindent\hspace*{\parindent}Über die Einrichtung des jüdischen Kalenders dürfte \textsc{Gauss} sich aus \textsc{Christian Wolfs} \textit{Elementa matheseos universae}\footnote{Tomus IV., qui geographiam cum hydrographia, chronologiam etc. complectitur, handelt im Cap. VII. der \textit{Elementa chronologiae}, S. 182, de calendariis iudaico et muhamedano. In dem von \textsc{Gauss} 1800 erworbenen Abdruck des \textsc{Wolf}schen Werkes findet sich eine handschriftliche Eintragung \textit{Die Berechnung des Neumonds Tisri für jedes jüdische Jahr A}, die Werke XI1 zum Abdruck gelangt.} unterrichtet haben. Seine \textit{Berechnung des jüdischen Osterfestes} ist in \textsc{v. Zachs} Monatlicher Correspondenz der Erd- und Himmelskunde \textbf{5}, Mai 1802, S. 435 veröffentlicht worden (Werke VI, S. 80); den ersten Beweis der \textsc{Gauss}schen Regel gab \textsc{Cisa Gresy}\GaussNewcommand{\thefootnote}{***)}\footnote{\textsc{Chevalier Cisa Gresy}, \textit{Démonstration des formules de M. Gauss pour déterminer le jour de Pâque des juifs}, Correspondance astronom. \textbf{1}, 1818, S. 556.} auf Veranlassung des Freiherrn \textsc{von Zach}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{Siehe ebenda, S. 568.}; \textsc{Ch. Z. Slonimsky}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger})}\footnote{\textsc{Ch. Z. Slonimsky}, \textit{Eine allgemeine Formel für die gesamte jüdische Kalenderberechnung}, \textsc{Crelles} Journal für Mathematik \textbf{28}, 1844, S. 179.} hat die \textsc{Gauss}sche Formel so ausgestaltet, daß sie auf alle Fragen des jüdischen Kalenders eines Jahres Auskunft erteilt; einen durchsichtigen Beweis gab \textsc{M. Hamburger}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger\dagger})}\footnote{\textsc{M. Hamburger}, \textit{Ableitung der Gaussschen Formel zur Bestimmung des jüdischen Osterfestes}, ebenda \textbf{116}, 1896, S. 90.}.
\par\noindent\hfill\textsc{Klein.\quad Loewy.}
\par\endgroup

\NumberedItem{118}
\noindent\hspace*{\parindent}Methodus quinta theorema fundamentale demonstrandi se obtulit adiumento theorematis elegantissimi theoriae sectionis circuli, puta
\clearpage\SourceLeaf{590}\ArithmeticHead{561}{R}{1801 APR. 6—1801 SEPT. MEDIO.}
\[
\begin{array}{r@{\;}cccc@{\;}l}
\displaystyle\sum\left.\begin{matrix}\sin\\\cos\end{matrix}\right\}\frac{nn}{a}P=
&\multicolumn{1}{c|}{\begin{gathered}+\surd a\\+\surd a\end{gathered}}
&\multicolumn{1}{c|}{\begin{gathered}0\\+\surd a\end{gathered}}
&\multicolumn{1}{c|}{\begin{gathered}0\\0\end{gathered}}
&\begin{gathered}+\surd a\\0\end{gathered}&\\[5pt]
\text{prout }a\equiv&0&1&2&3&(\mathrm{mod.}\ 4)
\end{array}
\]
\noindent substituendo pro \(n\) omnes numeros a 0 usque ad \((a-1)\).
\par\noindent\hfill Bruns[vigae, 1801] Mai. medio.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Vergl. hierzu die oben S. 23 abgedruckte Aufzeichnung \textit{Theorema novissimum pulcherrimum}. Siehe auch die Notiz Nr. 123 vom 30. August 1805.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{119}
\noindent\hspace*{\parindent}Methodus nova simplicissima expeditissima elementa orbitarum corporum coelestium investigandi.
\par\noindent\hfill Brunsv[igae, 1801] Sept. m[edio]
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}\textsc{Gauss} hatte sich schon seit längerer Zeit mit dem Studium der theoretischen Astronomie und nach Ausweis der Scheda Ac (begonnen Nov. 1799), S. 23, auch mit der \textsc{Olbers}schen Methode der Bestimmung parabolischer Bahnen\footnote{\textsc{W. Olbers}, \textit{Abhandlung über die leichteste und bequemste Methode, die Bahn eines Cometen zu berechnen}, Weimar 1797, Sein Leben und seine Werke I, Berlin 1894, S. 3.} beschäftigt, als der am 1. Januar 1801 von \textsc{Piazzi} in Palermo entdeckte erste kleine Planet \textls[120]{Ceres} bei seinem bevorstehenden Wiedererscheinen gegen Ende des Sommers 1801 von den Astronomen vergeblich am Himmel gesucht wurde. Die Schwierigkeit der Bahnbestimmung lag hauptsächlich darin, daß die Beobachtungen von \textsc{Piazzi} sich nur über den kurzen Zeitraum von 42 Tagen erstreckten, für welchen Fall die bis dahin üblichen Methoden nicht ausreichten. Die Aufgabe, durch genauere Bestimmung seiner Bahn die Wiederauffindung doch noch zu ermöglichen, übte auf \textsc{Gauss} eine starke Anziehungskraft aus und er verwandte von nun ab einen großen Teil seiner Arbeitszeit zu Untersuchungen und Rechnungen zur Bahnbestimmung, aus denen schließlich als vollendetes Werk die \textit{Theoria motus} (erschienen 1809) hervorging.
\par\noindent\hspace*{\parindent}Auf welche besondere Methode die vorstehende Eintragung Bezug nimmt, ob auf die in der Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde, Juni 1802, abgedruckte\GaussNewcommand{\thefootnote}{**)}\footnote{\textit{Vorschriften, um aus der geocentrischen Länge und Breite eines Himmelskörpers, dem Orte seines Knotens, der Neigung der Bahn, der Länge der Sonne und ihrem Abstände von der Erde abzuleiten: Des Himmelskörpers heliocentrische Länge in der Bahn, wahren Abstand von der Sonne und wahren Abstand von der Erde}, Werke VI, S. 87.} oder auf eine Vorgängerin dieser, läßt sich nicht entscheiden, da die ältesten im Nachlaß, namentlich in den Schedae Ag und Ah vorhandenen Aufzeichnungen und Rechnungen über diesen Gegenstand erst aus dem November 1801 stammen. Das gleiche gilt von der Tagebucheintragung Nr. 121.
\par\noindent\hspace*{\parindent}In der Vorrede zur \textit{Theoria motus} (Werke VII, 1906, S. 7) sagt \textsc{Gauss}:
\par\noindent\hspace*{\parindent}»satis mirum videtur, problema generale
\begin{quote}
Determinare orbitam corporis coelestis, absque omni suppositione hypothetica, ex observationibus tempus haud magnum complectentibus neque adeo delectum, pro applicatione methodorum specialium, patientibus
\end{quote}
\par\endgroup
\par\medskip\noindent\small X1.\hfill 71\normalsize

\clearpage\SourceLeaf{591}\ArithmeticHead{562}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent usque ad initium huius saeculi penitus propemodum neglectum esse, vel saltem a nemine serio ac digne tractatum, quum certe theoreticis propter difficultatem atque elegantiam sese commendare potuisset, etiamsi apud practicos de summa eius utilitate nondum constaret. Scilicet invaluerat apud omnes opinio, \textls[120]{impossibilem} esse talem determinationem completam ex observationibus breviori temporis intervallo inclusis, male sane fundata, quum nunc quidem certissimo iam evictum sit, orbitam corporis coelestis ex observationibus bonis paucos tantummodo dies complectentibus, absque ulla suppositione hypothetica, satis approximate iam determinari posse.
\GaussNewcommand{\thefootnote}{[*)]}
\par\noindent\hspace*{\parindent}Incideram in quasdam ideas, quae ad solutionem problematis magni de quo dixi facere videbantur, mense Septembri a. 1801, tunc in labore plane diverso occupatus\footnotemark.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . eodem circiter tempore rumor de planeta novo Ian. 1. istius anni in specula Panormitana detecto per omnium ora volitabat, moxque ipsae observationes inde ab epocha illa usque ad 11. Febr. ab astronomo praestantissimo \textsc{Piazzi} institutae ad notitiam publicam pervenerunt.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . Unquamne opportunius experiri potuissem, ecquid valeant ideolae meae ad usum practicum, quam si tunc istis ad determinationem orbitae Cereris uterer, qui planeta inter 41 illos dies geocentrice arcum trium tantummodo graduum descripserat, et post annum elapsum in coeli plaga longissime illinc remota indagari debebat? Prima haecce methodi applicatio facta est mense Oct. 1801, primaque nox serena, ubi planeta ad normam numerorum inde deductorum quaesitus est (Dec. 7, 1801 a clar. \textsc{de Zach}) transfugam observationibus reddidit«.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Vergl. die folgende Nr. 120.]}
\par\noindent\hspace*{\parindent}Siehe auch die \textit{Anzeige} der \textit{Theoria motus}, Werke VI, S. 56 und den Brief an \textsc{Olbers} vom 25. Mai 1802, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 48.
\par\noindent\hspace*{\parindent}Vergl. die Nummern 122, 125, 126, 127, 129.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\providecommand{\DiaryMoonRight}{\tikz[baseline=0pt,x=1ex,y=1ex]{\draw[line width=.4pt](0,1.3)..controls(1.16,1.3)and(1.16,0)..(0,0)..controls(.8,.08)and(.8,1.22)..(0,1.3);}}
\providecommand{\DiaryCeres}{\tikz[baseline=0pt,x=1ex,y=1ex]{\draw[line width=.45pt](.05,.65)..controls(.45,.2)and(.95,.65)..(.75,1.1)..controls(.58,1.53)and(.16,1.5)..(.02,1.22);\draw[line width=.45pt](.05,.65)--(.05,0);\draw[line width=.45pt](-.22,.3)--(.38,.3);}}
\NumberedItem{120}
\noindent\hspace*{\parindent}Theoriam motus Lunae aggressi sumus.
\par\noindent\hfill [1801] Aug.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Die um diese Zeit entstandene \textit{Theorie der Bewegung des Mondes} ist im Nachlaß vorhanden und Werke VII, 1906, S. 611—639 abgedruckt. In einem Briefe an \textsc{Schumacher} vom 23. Januar 1842 (\textit{Briefwechsel zwischen Gauss und Schumacher} IV, Altona 1862, S. 51) schreibt \textsc{Gauss}:
\par\endgroup
\par\noindent\hspace*{\parindent}Eben im Sommer 1801 hatte ich mir vorgesetzt, ähnliche Arbeit über den \DiaryMoonRight\ [Mond] auszuführen, aber kaum hatte ich die theoretischen Vorarbeiten angefangen (denn diese sind es, auf welche in der Vorrede meiner \textit{Th[eoria] M[otus] C[orporum] C[oelestium]} angespielt wird), als das Bekanntwerden von \textsc{Piazzis} \DiaryCeres\ [Ceres] Beob[achtungen] mich in eine ganz andere Richtung zog.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Die in diesem Briefe erwähnte Stelle aus der Vorrede zur \textit{Theoria Motus} ist oben bei der Nr. 119 abgedruckt. Augenscheinlich sind die Tagebucheintragungen Nr. 119 und Nr. 120 gleichzeitig gemacht.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\clearpage\SourceLeaf{592}\ArithmeticHead{563}{R}{1801 SEPT. 7. MEDIO—1805 AUG. 30.}
\NumberedItem{121}
\noindent\hspace*{\parindent}Formulas permultas novas in Astronomia Theorica utilissimas eruimus.
\par\noindent\hfill 1801 Mense Octobr.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Siehe die beiden vorhergehenden Eintragungen, sowie die folgende.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{122}
\noindent\hspace*{\parindent}Annis insequentibus 1802, 1803, 1804 occupationes astronomicae maximam otii partem abstulerunt, calculi imprimis circa planetarum novorum theoriam instituti. Unde evenit, quod hisce annis catalogus hicce neglectus est. Dies itaque, quibus aliquid ad matheseos incrementa conferre datum est, memoriae exciderunt.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Im November 1801 hatte \textsc{Gauss} mehrere Bahnen der Ceres berechnet, die \textsc{Piazzis} Beobachtungen (Vergl. die Bemerkung zu der Nr. 120) hinreichend gut darstellten, und die nebst einer Ephemeride zur Aufsuchung unter der Überschrift \textit{Fortgesetzte Nachrichten über den längst vermutheten neuen Haupt-Planeten unseres Sonnen-Systems} in der Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde, Dezember 1801 (Werke VI, S. 199), veröffentlicht wurden. Die Rechnungen nebst den Rechnungsvorschriften finden sich ganz oder doch zum größten Teil in den bei der Nr. 119 genannten Schedae Ag und Ah. Hiernach wurde Ceres auch am 7. Dezember von \textsc{von Zach} aufgefunden und ihre Identität durch eine weitere Beobachtung von \textsc{Olbers} am 1. Januar 1802 bestätigt.
\par\noindent\hspace*{\parindent}\textsc{Gauss} benutzte die neuen Beobachtungen sogleich zu einer genaueren Bahnbestimmung und vertiefte sich auf lange Zeit, auch noch über das Jahr 1804 hinaus, so in die Bahnberechnungen der Ceres und der später entdeckten Pallas, daß er seine übrigen Untersuchungen fast ganz liegen ließ. Die Schedae Ai, Ak, Al sind voll von solchen Berechnungen. Im Jahre 1802 beschäftigte er sich außerdem mit der Berechnung der Störungen der Ceres, welche Werke VII, 1906, S. 377 ff. abgedruckt sind.
\par\noindent\hspace*{\parindent}An der eigentlichen Verbesserung seiner Methode zur Bahnbestimmung scheint \textsc{Gauss} auch in dieser Zeit weniger gearbeitet zu haben, denn aus den Eintragungen Nr. 125 bis Nr. 127 ist zu schließen, daß die Form, in der diese Methode uns in der \textit{Theoria motus} entgegentritt, erst im Jahre 1806 entstanden ist.
\par\noindent\hspace*{\parindent}Man vergleiche \textsc{Gauss}' Briefwechsel mit \textsc{Olbers} und Werke VI.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{123}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent\hspace*{\parindent}Demonstratio theorematis venustissimi supra 1801 Mai.\footnotemark\ commemorati, quam per 4 annos et ultra omni contentione quaesiveramus, tandem perfecimus. Comment[ationes] rec[entiores], I.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Nr. 118, oben S. 560.]}
\par\noindent\hfill 1805 Aug. 30.
\par\endgroup
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Es handelt sich um die Untersuchungen der im I. Bande der Commentationes societatis regiae \mbox{scien-}
\par\endgroup
\par\medskip\noindent\hfill 71\textsuperscript{*}
\clearpage\SourceLeaf{593}\ArithmeticHead{564}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent tiarum Gottingensis recentiores veröffentlichten Abhandlung \textit{Summatio quarumdam serierum singularium} (vorgelegt am 24. August 1808), Werke II, S. 9, siehe auch die Anzeige ebenda S. 155. Eine lebhafte Schilderung seiner fortgesetzten, lange vergeblich gebliebenen Bemühungen um den Beweis und seines endlichen Erfolgs gibt \textsc{Gauss} in dem oben S. 24 abgedruckten Briefe an \textsc{Olbers} vom 3. September 1805. Vergl. den Artikel 18 des \textsc{Bachmann}schen Aufsatzes, Werke X2, S. 45.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{124}
\noindent\hspace*{\parindent}Theoriam interpolationis ulterius excoluimus.
\par\noindent\hfill 1805 Novbr.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Das im Oktober 1805 begonnene Handbuch, betitelt \textit{Mathematische Brouillons} (18, Bd), wird mit einer Aufzeichnung über Interpolation eröffnet, die (vergl. die Bemerkung von \textsc{Schering} Werke III, S. 328) als ein erster Entwurf der Werke III, S. 265 aus dem Nachlaß abgedruckten Abhandlung \textit{Theoria interpolationis methodo nova tractata} anzusehen ist. Daraus folgt im Einklang mit unserer Tagebuchnotiz, daß diese Abhandlung nicht vor dem November 1805 verfaßt sein kann. Andererseits ist sie aber jedenfalls vor dem 25. August 1806 geschrieben, weil bei dem im art. 41. (Werke III, S. 325) gegebenen Beispiel die Exzentrizität der Juno entsprechend den V. Elementen dieses kleinen Planeten gleich \(0{,}254236\) genommen wird, vergl. die auf eben diesen Wert bezügliche Bemerkung, oben S. 443.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{125}
\noindent\hspace*{\parindent}Methodum ex duobus locis heliocentricis corporis circa solem moventis eiusdem elementa determinandi novam perfectissimam deteximus.
\par\noindent\hfill 1806 Ianuar.
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}\textsc{Gauss} berichtet hierüber in dem Briefe an \textsc{Olbers} vom 3. Februar 1806 (\textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 287); man vergleiche die Bemerkungen zu den Nummern 120 und 122 und die artt. 88.—97. der \textit{Theoria motus} (Werke VII, 1906, S. 112), sowie den Bericht\footnote{\textit{Über die Aufgabe: »Aus zwey ihrer Grösse und Lage nach gegebenen Radii Vectores und der verflossenen Zeit die elliptischen Elemente der Planetenbahn zu bestimmen«}. Nach § 88—97 der \textit{Theoria motus corporum coelestium etc. etc.} des Hrn. Prof. \textsc{Gauss}. [Der ungenannte Verfasser ist vermutlich \textsc{v. Zach}.]} über die letzteren in der Monatlichen Correspondenz \textbf{20}, 1809, S. 322. — Im Nachlaß finden sich die entsprechenden Untersuchungen im Handbuch 18, Bd, S. 52 und an anderen Stellen. Bei seinen früheren Bahnbestimmungen hat sich \textsc{Gauss} einer weniger vollkommenen Methode bedient.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{126}
\noindent\hspace*{\parindent}Methodum e tribus planetae locis geocentricis eius orbitam determinandi ad summum perfectionis gradum eveximus.
\par\noindent\hfill 1806 Mai.
\clearpage\SourceLeaf{594}\ArithmeticHead{565}{R}{1805 AUG. 30—1807 FEBR. 17.}
\par\begingroup\small
\noindent\hspace*{\parindent}Man vergleiche \textit{Theoria motus}, liber secundus, artt. 115—163. (Werke VII, 1906, S. 155). Im Nachlaß stehen die entsprechenden Untersuchungen im Handbuch 18, Bd, S. 94.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{127}
\noindent\hspace*{\parindent}Methodus nova ellipsin et hyperbolam ad parabolam reducendi.
\par\noindent\hfill 1806 April.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Man vergleiche \textit{Theoria motus}, artt. 33 ff., Werke VII, 1906, S. 45, sowie im Nachlaß das Handbuch 18, Bd, S. 70.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{128}
\noindent\hspace*{\parindent}Eodem circiter tempore resolutionem functionis \(\frac{x^p-1}{x-1}\) in factores quatuor absolvimus.
\par\noindent\hfill [1806 April.—Mai.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Im art. 22. der am 5. April 1825 der Gesellschaft der Wissenschaften vorgelegten \textit{Theoria Residuorum biquadraticorum Commentatio prima}, Werke II, S. 89 sagt \textsc{Gauss} in bezug auf die hier angezeigte Zerlegung, daß sie im engsten Zusammenhang stehe mit den in den artt. 15.—20. jener Abhandlung enthaltenen Untersuchungen, und daß sie sich mit Hilfe dieser Untersuchungen ohne Schwierigkeit vollständig erledigen lasse. Sed — fährt er fort — hanc tractationem ad aliam occasionem nobis reservamus. Im Nachlaß hat sich keine auf diesen Gegenstand bezügliche Aufzeichnung vorgefunden.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{129}
\noindent\hspace*{\parindent}Methodus nova e quatuor planetae locis geocentricis, quorum duo extremi sunt incompleti, eius orbitam determinandi.
\par\noindent\hfill 1807 Ian. 21.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Man vergleiche den Brief von \textsc{Gauss} an \textsc{Olbers} vom 27. Januar 1807, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 320, sowie \textit{Theoria motus}, liber secundus, artt. 164.—171., Werke VII, 1906, S. 222, ferner im Nachlaß das Handbuch 18, Bd, S. 133.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{130}
\noindent\hspace*{\parindent}Theoria Residuorum cubicorum et biquadraticorum incepta
\par\noindent\hfill 1807 Febr. 15,

\NumberedItem{131}
\noindent ulterius exculta et completa reddita Febr. 17. Demonstratione adhuc eget:
\par\noindent\hfill [1807 Febr. 17.]
\clearpage\SourceLeaf{595}\ArithmeticHead{566}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{132}
\noindent\hspace*{\parindent}Demonstratio huius theoriae per methodum elegantissimam inventa ita ut penitus perfecta sit nihilque amplius desideretur.
\par\noindent\hspace*{\parindent}Hinc simul residua et non residua quadratica egregie illustrantur.
\par\noindent\hfill 1807 Febr. 22.

\NumberedItem{133}
\noindent\hspace*{\parindent}Theoremata, quae theoriae praecedenti incrementa maximi pretii adiungunt, demonstratione eleganti munita (scilicet pro quibusnam radicibus primitivis statuere oporteat ipsum \(b\) positivum pro quibusque negativum,
\[
aa+27bb=4p;\quad aa+4bb=p).
\]
\par\noindent\hfill [1807] Febr. 24.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}In den Nummern 130—133 sind die Ergebnisse der \textit{Theoria Residuorum biquadraticorum, Commentatio prima} (vorgelegt am 5. April 1825), Werke II, S. 65 gemeint. In dieser Abhandlung (a. a. O. S. 67) und in ihrer Anzeige (ebenda S. 165), ebenso in dem Briefe an \textsc{Dirichlet} vom 30. Mai 1828 (ebenda, zweiter Abdruck, S. 516) setzt \textsc{Gauss} den Anfang seiner Beschäftigung mit den biquadratischen Resten auf 1805; in dem Briefe an \textsc{Sophie Germain} vom 30. April 1807 (siehe oben S. 70, insbesondere S. 72) wird »der letzte Winter« — also die Zeit der hier vorliegenden Tagebuchaufzeichnungen erwähnt. Vergl. auch die Bemerkung zu der Nr. 128, sowie die Werke VIII, S. 3—11 und 15—19 abgedruckten Nachlaßstücke und die zugehörigen Bemerkungen, ferner die oben S. 37 abgedruckte Aufzeichnung und die Briefstellen an \textsc{Sophie Germain} (oben S. 72, I, II) und an \textsc{Olbers} (oben S. 75).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{134}
\noindent\hspace*{\parindent}Demonstrationem omnino nova[m] theorematis fundamentalis principiis omnino elementaribus innixam deteximus.
\par\noindent\hfill [1807] Maii 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}In einem am 8. Mai 1807 begonnenen und am 12. desselben Monats abgeschlossenen Briefe an \textsc{Olbers} (Siehe \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 357, besonders S. 359, 360) schreibt \textsc{Gauss}:
\par\endgroup
\noindent\hspace*{\parindent}Hierbei alle meine von Mlle. \textsc{Sophie Germain} erhaltenen Briefe. Personalia weiss ich eigentlich weiter keine, als die sich daraus abnehmen lassen. Bloss von einem franz[ösischen] Officier, der im Nov[ember] 1806 hier durchkam, erfuhr ich, dass \textsc{Sophie Germain}, unter der ich aber damals meinen \textsc{Leblanc} noch nicht ahndete, ein in Paris sehr geehrter und bewunderter Name sei. Neulich als ich ihr antwortete und einige Arithmetica \mbox{mit-}
\clearpage\SourceLeaf{596}\ArithmeticHead{567}{R}{1807 FEBR. 22—1808 IUN. 12.}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent theilte\footnotemark\ wurde ich dadurch veranlasst, wieder eine Untersuchung vorzunehmen, und gleich zwei Tage nachher gelang mir eine äusserst angenehme neue Entdeckung. Es ist ein neuer, sehr zierlicher und kurzer Beweis des Fundamentalsatzes art. 1[31. der \textit{Disquisitiones arithmeticae}], dessen erster, sehr mühsamer (obwol im Grunde auch einfacher, aber langes Detail erfordernder) Beweis mich über ein Jahr gekostet hatte.\enspace .\enspace .\enspace .
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Siehe den Brief vom 30. April 1807, oben S. 70.]}
\par\endgroup
\par\begingroup\small\GaussNewcommand{\thefootnote}{**)}
\noindent\hspace*{\parindent}Nach der durch das \textit{Tagebuch}\footnote{Vergl. die Nr. 118 vom Mai 1801, oben S. 560.} gegebenen Zählung handelt es sich bei der vorliegenden Aufzeichnung und in der Briefstelle an \textsc{Olbers} um den \textls[120]{sechsten} Beweis des Reziprozitätsgesetzes der quadratischen Reste. Die zugehörige Abhandlung führt den Titel \textit{Theorematis arithmetici demonstratio nova} (Werke II, S. 1, vergl. auch die \textit{Anzeige} ebenda S. 151); sie wurde der Königl. Gesellschaft der Wissenschaften am 15. Januar 1808 vorgelegt, also früher als die in den Tagebuchaufzeichnungen Nr. 118 und Nr. 123 angezeigte \textit{Summatio quarumdam serierum singularium} (Werke II, S. 9, vorgelegt am 24. August 1808). Daraus erklärt es sich, daß \textsc{Gauss} die \textit{demonstratio nova} in der \textit{Anzeige}, Werke II, S. 153, abweichend von der Zählung des \textit{Tagebuchs}, als \textls[120]{fünften} Beweis bezeichnet. Vergl. auch den Artikel \textbf{20} des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten« Werke X2, S. 50.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{135}
\noindent\hspace*{\parindent}Theoria divisionis in periodos \textls[120]{tres} (art. 358) ad principia longe simpliciora reducta.
\par\noindent\hfill 1808 Maii 10.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Hier sind wohl die Prinzipien gemeint, die in dem Aufsatze \textit{Disquisitionum circa aequationes puras ulterior evolutio}, Werke II, S. 243, dargelegt sind. Die Artikelnummer bezieht sich auf die \textit{Disquisitiones arithmeticae}, Werke I, S. 445.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{136}
\noindent\hspace*{\parindent}Aequationem
\[
X-1=0,
\]
\noindent quae continet omnes radices primitivas aequationis
\[
x^n-1=0,
\]
\noindent in factores cum coefficientibus rationalibus discerpi non posse, demonstr[atum] pro valoribus compositis ipsius \(n\).
\par\noindent\hfill 1808 Iun. 12.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Vergl. die Notiz Nr. 40 vom 9. Oktober 1796, in der die Irreduzibilität der Kreisteilungsgleichung für den Fall, wo \(n\) eine Primzahl ist, angezeigt wird. Daß \textsc{Gauss} die Irreduzibilität für den Fall, wo \(n\)
\par\endgroup
\clearpage\SourceLeaf{597}\ArithmeticHead{568}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent eine Primzahlpotenz ist, schon bei Abfassung der \textit{Disquisitiones arithmeticae} gekannt haben dürfte, ist in der Bemerkung zu der Nr. 116, oben S. 559, auseinandergesetzt worden. Von dem Beweise der Irreduzibilität im allgemeinen Fall enthält der Nachlaß nur das oben S. 116 abgedruckte Bruchstück, aus dem man aber nicht auf das Beweisverfahren schließen kann, das \textsc{Gauss} im Auge hatte. Auch eine Reihe von Einzelheiten in diesem Bruchstück bleiben unklar, so vor allem die letzten Zeilen von S. 117; vergl. auch die Bemerkung zu der Nr. 38. Im Text der obigen Tagebuchnotiz Nr. 136 dürfte, wie \textsc{Dedekind} beim ersten Abdruck bemerkt hat, die Form \(X-1=0\) der Gleichung ein Schreibfehler für \(X=0\) sein; diese Vermutung wird durch das S. 116 abgedruckte Bruchstück bestätigt. Über die verschiedenen Arten von Irreduzibilitätsbeweisen für die Kreisteilungsgleichung sehe man M. \textsc{Ruthinger}, \textit{Die Irreducibilitätsbeweise der Kreisteilungsgleichung}, Straßburger Dissertation 1907.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{137}
\noindent\hspace*{\parindent}Theoriam formarum cubicarum, solutionem aequ[ationis]
\[
x^3+ny^3+nnz^3-3nxyz=1
\]
\noindent aggressus sum.
\par\noindent\hfill [1808] Dec. 23.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Vergl. die Ausführungen von R. \textsc{Fricke}, Werke VIII, S. 24—26 und eine Bemerkung von \textsc{Schering}, Werke II, S. 398. Die dort zitierte, Werke II, S. 243 abgedruckte Abhandlung \textit{Disquisitionum circa aequationes puras ulterior evolutio} stammt (siehe die Bemerkung von \textsc{Dedekind} a. a. O. S. 265 und die Tagebuchnotiz Nr. 135) in der Tat aus dem Jahre 1808.
\par\noindent\hspace*{\parindent}Vergl. den Artikel \textbf{25} des \textsc{Bachmann}schen Aufsatzes Werke X2, S. 60.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{138}
\noindent\hspace*{\parindent}Theorema de residuo cubico 3 per methodum specialem elegantem demonstratum per considerat[iones] valorum \(\frac{x+1}{x}\), ubi terni semper habent \(a\), \(a\varepsilon\), \(a\varepsilon\varepsilon\) exceptis duobus, qui dant \(\varepsilon\), \(\varepsilon\varepsilon\), hi vero sunt
\[
\frac{1}{\varepsilon-1}=\frac{\varepsilon\varepsilon-1}{3},\quad
\frac{1}{\varepsilon\varepsilon-1}=\frac{\varepsilon-1}{3}
\]
\noindent adeoque productum \(\equiv\frac{1}{3}\).
\par\noindent\hfill 1809 Ian. 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Hier ist \(\varepsilon\) nicht als dritte Wurzel aus 1, sondern als rationale Wurzel der Kongruenz
\[
\varepsilon^2+\varepsilon+1\equiv0\ \text{(mod.\ }p\text{)}
\]
\noindent aufzufassen, wo \(p\) eine natürliche Primzahl von der Form \(3n+1\) bedeutet.
\par\noindent\hfill\textsc{Dedekind.}
\par\endgroup

\clearpage\SourceLeaf{598}\ArithmeticHead{569}{R}{1808 IUN. 12—1812 FEBR. 29.}
\NumberedItem{139}
\noindent\hspace*{\parindent}Series ad Media arithmetico geometrica pertinentes fusius evolutae.
\par\noindent\hfill 1809 Iun. 20.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Man kann annehmen, daß der Brief \textsc{Schumachers} an \textsc{Gauss} vom 2. April 1808 (abgedruckt oben S. 242, [4.]), namentlich die darin erwähnte Aufgabe des \textsc{Pedrayes} (vergl. \textsc{Gauss}' Antwortschreiben vom 17. September 1808, abgedruckt oben S. 243, [5.]) die äußere Veranlassung dazu geboten hat, daß \textsc{Gauss} die Untersuchungen über elliptische Funktionen, die seit 1800 zurückgetreten waren, wieder aufnahm. An die hier zu besprechende Tagebuchaufzeichnung erinnert der Anfang der im III. Bande der Werke, S. 446 abgedruckten nachgelassenen Abhandlung, die S. 221—233 des im Oktober 1805 begonnenen Handbuchs 18, Bd aufgezeichnet ist. Diese Abhandlung beginnt nämlich mit den Worten: »Die Theoreme in Beziehung auf diejenigen Reihen und unendlichen Producte, welche zu der Theorie der Arithmetisch Geometrischen Mittel gehören, ordnen wir so«. Da sie unmittelbar auf eine astronomische Rechnung folgt, der die Bemerkung beigefügt ist: »geendiget d. 28. April 1809« (vergl. \textsc{Scherings} Bemerkung, Werke III, S. 494) ist ihr Zusammenhang mit unserer Tagebuchnotiz gesichert. Dasselbe gilt von der oben S 213 abgedruckten Aufzeichnung, die den Seiten 37—40 der Scheda An entnommen ist; auf S. 35 der Scheda, am Schluß einer astronomischen Rechnung findet sich nämlich die Angabe: »geendigt d. 2. May 1809«.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{140}
\noindent\hspace*{\parindent}Quinquesectionem pro mediis arithm[etico] Geom[etricis] absol[vimus].
\par\noindent\hfill 1809 Iun. 29.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Die Fünfteilung der Perioden wird in der bei der Nr. 139 genannten Abhandlung des Handbuchs 18 Bd, siehe Werke III, S. 456 ff. entwickelt.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{141}
\noindent\hspace*{\parindent}Catalogum praecedentem per fata iniqua iterum interruptum initio anni 1812 resumimus. In mense Nov. 1811 contigerat demonstrationem theorematis fundamentalis in doctrina aequationum pure analyticam completam reddere; sed quum nihil chartis servatum fuerit, pars quaedam essentialis memoriae penitus exciderat. Hanc per satis longum temporis intervallum frustra quaesitam tandem feliciter redinvenimus.
\par\noindent\hfill 1812 Febr. 29.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Es handelt sich um die \textit{Demonstratio nova altera} des Fundamentalsatzes der Algebra, vorgelegt am 7. Dezember 1815, Commentationes soc. reg. sc. Gottingensis rec. \textbf{3}, 1816, Werke III, S. 31; vergl. die Anzeige ebenda, S. 105. In einem Briefe an \textsc{Olbers} vom 19. Februar 1826, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II2, Berlin 1909, S. 439, schreibt \textsc{Gauss}:
\par\endgroup
\par\medskip\noindent\textbf{X1.}\hfill72
\clearpage\SourceLeaf{599}\ArithmeticHead{570}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\noindent\hspace*{\parindent}Ich habe in meinem wissenschaftlichen Leben öfters den Fall gehabt, dass ich durch äussere Umstände veranlasst, Beschäftigungen, die nicht glückten, bei Seite legte, und die allerdings später glückten, z. B. mein Beweis für das Haupttheorem der Lehre von den Gleichungen, der in dem 3. Bande unsrer Comment[ationes] steht; aber ich habe nachher die 10fache Anstrengung gehabt, nur erst wieder auf den Punkt zu kommen, auf dem ich schon früher mehr als einmahl gewesen war.
\par\begingroup\small
\noindent\hspace*{\parindent}Vergl. auch die Bemerkung von M. \textsc{Brendel}, Werke VII, 1906, S. 610.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{142}
\noindent\hspace*{\parindent}Theoriam Attractionis Sphaeroidis Elliptici in puncta extra solidum sita prorsus novam invenimus.
\par\noindent\hfill Seeberg[ae], 1812 Sept. 26.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Siehe die folgende Nummer. Die Ortsangabe bezieht sich auf die Sternwarte Seeberg bei Gotha.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{143}
\noindent\hspace*{\parindent}Etiam partes reliquas eiusdem theoriae per methodum novam mirae simplicitatis absolvimus.
\par\noindent\hfill 1812 Oct. 15.\quad Gott[ingae.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Die Abhandlung: \textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum, methodo nova tractata} wurde am 18. März 1813 der Königl. Societät d. W. übergeben und ist im zweiten Bande der Commentationes, Göttingen 1813 veröffentlicht worden; sie ist abgedruckt Werke V, S. 1—22. In der Selbstanzeige (Gött. gel. Anzeigen, 5. April 1813, Werke V, S. 281) heißt es: »Der Verfasser der gegenwärtigen Abhandlung, welcher seit lange schon die Überzeugung hatte, daß die \textls[120]{echte} Auflösungsmethode jener berühmten Aufgabe erst noch gefunden werden müsse, wurde vor einem halben Jahre veranlaßt, sich mit derselben näher zu beschäftigen«. Am 15. November 1812 schreibt \textsc{Gauss} an \textsc{Gerling} über diese Untersuchung das folgende:
\par\endgroup
\noindent\hspace*{\parindent}In der letzten Zeit habe ich mich mit der berühmten Aufgabe der Anziehung der elliptischen Sphäroide beschäftigt. Ich habe die Freude gehabt, eine Auflösung zu finden, deren Einfachheit und Eleganz alle meine Erwartungen noch übertroffen hat. Ich werde sie sobald es sich thun lässt in einer Vorlesung der Societät übergeben.
\par\begingroup\small
\noindent\hspace*{\parindent}Vergl. auch den Brief von \textsc{Gauss} an \textsc{Laplace} vom 5. November 1812, oben S. 379 und die zugehörigen Bemerkungen S. 380, sowie den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 31. Dezember 1812, \textit{Briefwechsel} I, Altona 1860, S. 95.
\par\noindent\hfill\textsc{Klein.\quad Stäckel,}
\par\endgroup

\clearpage\SourceLeaf{600}\ArithmeticHead{571}{R}{1812 FEBR. 29—1814 IUL. 9.}
\NumberedItem{144}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent\hspace*{\parindent}Fundamentum theoriae residuorum biquadraticorum \textls[120]{generalis}, per septem\linebreak propemodum annos summa contentione sed semper frustra quaesitum tandem feliciter deteximus eodem die, quo filius\footnotemark\ nobis natus est.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Dieser am 23. Oktober 1813 geborene zweite Sohn aus \textsc{Gauss}' zweiter Ehe mit \textsc{Minna Waldeck} hieß \textsc{Wilhelm}, widmete sich der Landwirtschaft und folgte später seinem älteren Bruder \textsc{Eugen} nach Amerika]}
\par\noindent\hfill 1813 Oct. 23.\quad Gott[ingae].
\par\endgroup

\NumberedItem{145}
\noindent\hspace*{\parindent}Subtilissimum hoc est omnium eorum, quae umquam perfecimus. Vix itaque operae pretium est, his intermiscere mentionem quarumdam simplificationum ad calculum orbitarum parabolicarum pertinentium.
\par\medskip\begingroup\small
\indent Vergl. zu den Nummern 144 und 145 die folgende Stelle aus dem Briefe von \textsc{Gauss} an \textsc{Dirichlet} vom 30. Mai 1828, Werke II, zweiter Abdruck, S. 516: »Die ganze Untersuchung, deren Stoff ich schon seit 23 Jahren vollständig besitze, die Beweise der Haupttheoreme aber (zu welchen das in der ersten Commentation noch \textls[120]{nicht} zu rechnen ist), seit etwa 14 Jahren — (obwohl ich wünsche und hoffe, an letzteren, den Beweisen, noch einiges vereinfachen zu können) — habe ich auf ungefähr drei Abhandlungen berechnet«. Man sehe auch die Bemerkung zu der Nr. 133 sowie den letzten Absatz des Artikels \textbf{22} von \textsc{Bachmanns} Aufsatz, Werke X2, S. 56.
\par\indent In Bezug auf die in der Nr. 145 erwähnten Vereinfachungen zur Berechnung parabolischer Bahnen vergleiche man die Abhandlung \textit{Observationes Cometae secundi a. MDCCCXIII}, Werke VI, S. 25, sowie Werke VII, 1906, S. 338—349.
\par\noindent\hfill\textsc{Klein.\quad Brendel.}
\par\endgroup

\NumberedItem{146}
\noindent\hspace*{\parindent}Observatio per inductionem facta gravissima theoriam residuorum biquadraticorum cum functionibus lemniscaticis elegantissime nectens. Puta si \(a+bi\) est numerus primus, \(a-1+bi\) per \(2+2i\) divisibilis, multitudo omnium solutionum congruentiae
\begingroup\GaussNewcommand{\thefootnote}{[**)]}
\[
1\equiv xx+yy+xxyy\ \text{(mod.\ }a+bi\text{)}\text{\footnotemark},
\]
\GaussNewcommand{\thefootnote}{[**)}
\footnotetext{In der Handschrift steht statt des Kongruenzzeichens \(\equiv\) das Gleichheitszeichen \(=\).]}
\par\endgroup
\noindent inclusis
\[
x=\infty,\quad y=\pm i;\quad x=\pm i,\quad y=\infty,
\]
\noindent fit
\[
=(a-1)^2+bb.
\]
\par\noindent\hfill 1814 Iul. 9.
\par\medskip\noindent\hfill72\textsuperscript{*}
\clearpage\SourceLeaf{601}\ArithmeticHead{572}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\indent Die Anzahl Lösungen der Kongruenz \(\text{(mod.\ }a+bi\text{)}\) ist die gleiche wie die der Kongruenz
\[
2\equiv(1+x^2)(1+y^2)\ \text{(mod.\ }p\text{)},
\]
\noindent wo \(p=a^2+b^2\), in reellen ganzen Zahlen (nach \textsc{Dedekind}, Brief an \textsc{Klein}). Man hat also zu suchen, wie groß die Anzahl der Lösungen von
\[
2\equiv u\mathbin{.}v\ \text{(mod.\ }p\text{)}
\]
\noindent ist, bei denen gleichzeitig \(u-1\), \(v-1\) quadratische Reste von \(p\) sind. \textsc{Dedekind} hat für alle Primzahlen \(p<100\) auf diese Weise die \textsc{Gauss}sche Aussage bestätigt gefunden. Andererseits hat R. \textsc{Fricke} (Brief an \textsc{Klein}) darauf hingewiesen, daß die \textls[120]{Gleichung}
\[
1=x^2+y^2+x^2y^2
\]
\noindent die zwischen
\[
x=\sin\operatorname{lemn}u,\quad y=\cos\operatorname{lemn}u
\]
\noindent bestehende Beziehung ist. Der Zusammenhang aber der Theorie der biquadratischen Reste mit den lemniskatischen Funktionen, der durch die Anzahl der Lösungen jener Kongruenz vermittelt wird, bleibt aufzuklären.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\bigskip
\begin{center}SCHLUSSBEMERKUNG\textsuperscript{*)}.\end{center}
\begingroup\small
\indent Hinter der Nr. 146, mit der die Aufzeichnungen des \textit{Tagebuchs} als solche schließen, sowie auch zwischendurch eingeheftet, finden sich in der Handschrift noch einige Blätter, die mit verschiedenartigen, teils mathematischen, teils nicht mathematischen Aufzeichnungen beschrieben sind\textsuperscript{**)}. Auf der Innenseite der Einbanddecke endlich stehen in eine Falte hineingeschrieben die folgenden Sinnsprüche:
\par\endgroup
\begin{center}
Nil Desperare.\\[.5\baselineskip]
Habeant sibi.\\[.5\baselineskip]
QVA EXEAS HABES.
\end{center}
\noindent\rule{.25\linewidth}{.3pt}
\begingroup\footnotesize
\par\indent *) Diese \textls[120]{Schlußbemerkung} und das folgende \textls[120]{Sachverzeichnis} sind mit einigen geringfügigen Änderungen aus der ersten Ausgabe des \textit{Tagebuchs} übernommen worden.
\par\indent **) Eine dieser Aufzeichnungen mathematischen Inhalts ist oben S. 515 in der Bemerkung zu der Nr. 60 wiedergegeben.
\par\endgroup
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{602}
\NoSourceHead
\begingroup
\GaussNewcommand{\DiaryIndexLine}[2]{\par\noindent\hangindent=#1\hspace*{#1}#2\par}
\GaussNewcommand{\DiaryIndexHeading}[1]{\par\Needspace{5\baselineskip}\begin{center}\bfseries #1\end{center}}
\begin{center}\Large\bfseries SACHVERZEICHNIS ZUM TAGEBUCH.\end{center}
\DiaryIndexHeading{I. ZAHLENTHEORIE.}
\DiaryIndexLine{0pt}{A) Anzahlbestimmungen und asymptotische Gesetze: Nr.\ 9, 11, 12, 13, 14, 31.}
\DiaryIndexLine{0pt}{B) \textsc{Goldbach}scher Satz: Nr.\ 5.}
\DiaryIndexLine{0pt}{C) Quadratische Reste.}
\DiaryIndexLine{1.4em}{a) Restcharaktere von $-1$, $\pm2$: Nr.\ 56.}
\DiaryIndexLine{1.4em}{b) Reziprozitätsgesetz\footnote{Die hier folgende Zählung der Beweise entspricht den Angaben des \emph{Tagebuchs}; vergl.\ den Artikel \textbf{20} des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten« Werke X\textsubscript{2}, S.\ 50.}.}
\noindent\hspace*{2.8em}\begin{tabular}{@{}r@{\quad}l@{}}
1. Beweis:&Nr.\ 2.\\
2. Beweis:&Nr.\ 16.\\
3. und 4. Beweis:&Nr.\ 23, 25, 30, 68.\\
5. Beweis:&Nr.\ 118, 123.\\
6. Beweis:&Nr.\ 134.
\end{tabular}\par
\DiaryIndexLine{1.4em}{c) Allgemeine Restcharaktere: Nr.\ 4, 64.}
\DiaryIndexLine{0pt}{D) Kubische und biquadratische Reste: Nr.\ 130, 131, 132, 133, 138, 144, 145, 146.}
\DiaryIndexLine{0pt}{E) Kongruenzen.}
\DiaryIndexLine{1.4em}{a) Nr.\ 22, 26.}
\DiaryIndexLine{1.4em}{b) Nr.\ 68, 75, 76, 77, 78, 79, 146.}
\DiaryIndexLine{0pt}{F) Formen.}
\DiaryIndexLine{1.4em}{a) Quadratische binäre Formen: Nr.\ 15, 19.}
\DiaryIndexLine{2.8em}{Insbesondere Klassenanzahl: Nr.\ 84, 114, 115.}
\DiaryIndexLine{1.4em}{b) Quadratische ternäre Formen: Nr.\ 17, 18, 57, 96, 103.}
\DiaryIndexLine{1.4em}{c) Kubische Formen: Nr.\ 137.}
\DiaryIndexLine{0pt}{G) Kreisteilungszahlen: Nr.\ 70.}
\DiaryIndexHeading{II. ALGEBRA.}
\DiaryIndexLine{0pt}{A) Existenz der Wurzeln: Nr.\ 80, 141.}
\DiaryIndexLine{0pt}{B) Teilbarkeit ganzer Funktionen: Nr.\ 69.}
\DiaryIndexLine{0pt}{C) Potenzsummen der Wurzeln: Nr.\ 6, 28.}
\DiaryIndexLine{0pt}{D) Umformung und algebraische Auflösbarkeit allgemeiner Gleichungen: Nr.\ 34, 35, 37, 41, 42, 43.}
\DiaryIndexLine{0pt}{E) Elimination: Nr.\ 36, 89.}
\DiaryIndexLine{0pt}{F) Unbestimmte Gleichung ersten Grades: Nr.\ 27.}
\DiaryIndexLine{0pt}{G) Kreisteilung.}
\DiaryIndexLine{1.4em}{a) Allgemeine Auflösung. Konstruktion der Polygone: Nr.\ 1, 38, 55, 65, 66, 74, 116.}
\DiaryIndexLine{1.4em}{b) Kubische und biquadratische Resolventen: Nr.\ 39, 67, 128, 135.}
\DiaryIndexLine{1.4em}{c) Irreduzibilität und Verwandtes: Nr.\ 3, 40, 71, 73, 136.}
\clearpage
\SourceLeaf{603}
\ArithmeticHead{574}{L}{SACHVERZEICHNIS ZUM TAGEBUCH.}
\DiaryIndexHeading{III. ANALYSIS.}
\DiaryIndexLine{0pt}{A) Kettenbrüche: Nr.\ 7, 58, 113.}
\DiaryIndexLine{0pt}{B) Interpolation und mechanische Quadratur: Nr.\ 44, 48, 124.}
\DiaryIndexLine{0pt}{C) Differentialrechnung: Nr.\ 47.}
\DiaryIndexLine{0pt}{D) Integralrechnung: Nr.\ 50, 52, 53, 54, 59.}
\DiaryIndexLine{0pt}{E) Unendliche Reihen.}
\DiaryIndexLine{1.4em}{a) \textsc{Lagrange}scher Umkehrungssatz: Nr.\ 49, 86.}
\DiaryIndexLine{1.4em}{b) Rekurrente Reihen: Nr.\ 8, 10, 20.}
\DiaryIndexLine{1.4em}{c) Besondere Reihenentwicklungen: Nr.\ 24, 32, 33, 45, 46.}
\DiaryIndexLine{1.4em}{d) Summierung besonderer Reihen: Nr.\ 29, 87.}
\DiaryIndexLine{1.4em}{e) Trigonometrische Reihen: Nr.\ 87, 104.}
\DiaryIndexLine{1.4em}{f) Asymptotische Entwicklungen: Nr.\ 82, 83, 113.}
\DiaryIndexLine{0pt}{F) Lemniskatische Integrale und Funktionen: Nr.\ 50, 51, 60, 61, 62, 63, 91a, 91b, 92, 95, 98, 112, 146.}
\DiaryIndexLine{0pt}{G) Arithmetisch-geometrisches Mittel: Nr.\ 98, 100, 101, 102, 106, 108, 109, 139, 140.}
\DiaryIndexLine{0pt}{H) Allgemeine elliptische Integrale und Funktionen: Nr.\ 105, 106, 108, 110, 111.}
\DiaryIndexHeading{IV. GEOMETRIE.}
\DiaryIndexLine{0pt}{A) \textsc{Pythagorei}scher Lehrsatz: Nr.\ 81.}
\DiaryIndexLine{0pt}{B) Grundlagen der Geometrie: Nr.\ 72, 99.}
\DiaryIndexLine{0pt}{C) Algebraische Kurven: Nr.\ 21.}
\DiaryIndexHeading{V. WAHRSCHEINLICHKEITSRECHNUNG.}
\DiaryIndexLine{0pt}{Nr.\ 88, 113.}
\DiaryIndexHeading{VI. MECHANIK.}
\DiaryIndexLine{0pt}{A) Zusammensetzung von Kräften: Nr.\ 85.}
\DiaryIndexLine{0pt}{B) Anziehung von Kugel und Ellipsoid: Nr.\ 90, 142, 143.}
\DiaryIndexLine{0pt}{C) Ballistisches Problem: Nr.\ 93.}
\DiaryIndexHeading{VII. ASTRONOMIE.}
\DiaryIndexLine{0pt}{A) Parallaxe: Nr.\ 97.}
\DiaryIndexLine{0pt}{B) Berechnung des Osterfestes: Nr.\ 107, 117.}
\DiaryIndexLine{0pt}{C) Planetenbahnen: Nr.\ 119, 121, 122, 125, 126, 129.}
\DiaryIndexLine{0pt}{D) Kometenbahnen: Nr.\ 94, 121, 127, 145.}
\DiaryIndexLine{0pt}{E) Mondbewegung: Nr.\ 120.}
\ClosingRule
\endgroup

\clearpage
\SourceLeaf{604}
\NoSourceHead
\begin{center}\Large\bfseries BERICHTIGUNGEN.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\medskip
S.\ 7. Die Überschrift soll lauten: Vorrede. Mathematische Abhandlungen besonders aus dem Gebiete der Höheren Arithmetik und der Elliptischen Functionen von Dr.\ G.\ \textsc{Eisenstein}. Berlin 1847.

S.\ 110, Zeile 1, 2. Die Urschrift des Briefes von \textsc{Gauss} an \textsc{Drobisch} vom 14.\ August 1834 befindet sich im \textsc{Gauss}archiv.

S.\ 148, in der Formel für $s_4$ (letzte Gleichung des art.\ [6.]) muß der Nenner des zweiten Bruches lauten $1+20s^4-26s^8+20s^{12}+s^{16}$.

S.\ 150, Gleichung (3) muß lauten $AB=\dfrac{\pi}{4}$.

S.\ 171, Zeile 9 ist das Komma hinter \textls[120]{Scheda} zu streichen.

»\quad »\,, Zeile 20, 21 in der Klammer ist zu lesen: es folgen nämlich auf die dreizehnte Decimalstelle 0 noch die Stellen 73164.

S.\ 188, wo die Nummer [24] zweimal auftritt, ist das erste Mal [23] zu lesen.

S.\ 192, letzte Zeile ist statt $\left(\dfrac{1}{2}\right)^2$ zu lesen $\left(\dfrac{1}{2}\right)^3$.

S.\ 251, zweite Fußnote ist statt S.\ 247 zu lesen S.\ 249.

S.\ 254, Gleichung (19) ist statt $\left(\dfrac{1\mathbin{.}3}{2\mathbin{.}4}\right)^2k^2$ zu lesen $\left(\dfrac{1\mathbin{.}3}{2\mathbin{.}4}\right)^2k^4$.

S.\ 379, dritte Fußnote ist statt \emph{novo} zu lesen \emph{nova}.

S.\ 389, in der Fußnote ist statt $\dfrac{1}{2}\pi\left(k+\dfrac{1}{2}\right)$ zu lesen $\dfrac{1}{2}\pi\left(k+\dfrac{1}{4}\right)$.

S.\ 444, vorletzte Textzeile und

S.\ 445, erste Fußnote ist statt 27.\ Januar zu lesen 24.\ Januar.

S.\ 509, fünfte Zeile der Bemerkung zu der Nr.\ [49] ist statt *) zu lesen **).

S.\ 535, Zeile 11 ist hinter »$=0$« ein Komma zu setzen.
\ClosingRule

\clearpage
\SourceLeaf{605}
\NoSourceHead
\begin{center}\large\bfseries BEMERKUNGEN ZUR ERSTEN ABTEILUNG\\DES ZEHNTEN BANDES.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\medskip
Die vorliegende erste Abteilung des zehnten Bandes von \textsc{Gauss}’ Werken enthält zunächst einige kleinere, bisher in den Werken noch nicht abgedruckte Veröffentlichungen, dann eine Reihe von Nachlaßstücken und Briefstellen aus den verschiedenen Gebieten der Reinen Mathematik, die eine erneute Durchforschung der Handschriften von \textsc{Gauss} noch zu Tage gefördert hat, endlich eine Nachbildung des wissenschaftlichen \emph{Tagebuchs} oder \emph{Notizenjournals} und einen Abdruck des Textes dieser wichtigen Urkunde mit ausführlichen Erläuterungen. Die Nachlaßstücke und Briefstellen sind entsprechend den in den Werken bisher befolgten Grundsätzen nach ihrer Zugehörigkeit zur \emph{Arithmetik}, \emph{Algebra}, \emph{Analysis} und \emph{Geometrie} in Gruppen zusammengefaßt worden; über Einzelheiten unterrichtet am besten das nachstehende \emph{Inhaltsverzeichnis}. Es möge nur noch erwähnt werden, daß, mit Rücksicht auf den Zusammenhang mit den hier zum ersten Male veröffentlichten Stücken, einzelne schon im dritten und achten Bande der Werke ganz oder teilweise abgedruckte Aufzeichnungen noch einmal wiedergegeben worden sind; der Gesamtumfang dieser Wiederholungen beträgt etwa 20 Seiten. Zur Bequemlichkeit für eine spätere Nachprüfung wurden die Stellen, wo sich die Urschriften der hier abgedruckten Nachlaßstücke befinden, durch Angabe der zur Zeit im \textsc{Gauss}archiv angewandten Bezeichnungsweise kenntlich gemacht. Über diese Bezeichnungsweise sei hier — ohne damit der in einem folgenden Bande zu gebenden ausführlichen Beschreibung des Nachlasses vorgreifen zu wollen — das nachstehende bemerkt.

Die kleinen Notizheftchen, die \textsc{Gauss} von 1798 ab benutzt und anfangs als \emph{Schedae} bezeichnet hat, tragen den Leitbuchstaben A und werden durch die kleinen Buchstaben a, b, .\,.\,., n unterschieden; wir haben also die Schedae Aa, Ab, .\,.\,., An. Die steif gebundenen \textls[120]{Handbücher}, deren erstes im Jahre 1800 begonnen wurde, sind mit dem Leitbuchstaben B und weiter mit a, b, .\,.\,., h bezeichnet; die den so gebildeten Zeichen Ba, Bb, .\,.\,. vorgestellten Zahlen 15, 16, .\,.\,. entsprechen der ältern Nummerierung der Nachlaßstücke, wie sie der in dem \emph{Verzeichniss der Handschriften im Preussischen Staate}, I.\ \emph{Hannover}, 3.\ \emph{Göttingen}, 3.\ (Berlin 1894), S.\ 101—113, enthaltene Katalog des \textsc{Gauss}schen Nachlasses von \textsc{Wilhelm Meyer} gibt. Neben den Schedae und Handbüchern kommen für die abgedruckten Nachlaßstücke noch einzelne Druckwerke in Betracht, die \textsc{Gauss} besessen und deren unbedruckte Seiten oder Durchschußblätter er mit wissenschaftlichen Aufzeichnungen beschrieben hat, so namentlich der \textsc{Leiste} (siehe oben, S.\ 78, Fußnote), ferner eine Reihe von losen Zetteln, die mit den Leitbuchstaben E beziehungsweise F versehen sind, jenachdem sie zahlentheoretischen oder analytischen Inhalts sind.

Die wiedergegebenen Briefstellen wurden, so weit uns die Urschriften zugänglich waren, nach diesen abgedruckt oder mit ihnen verglichen. Bei den Nachlaßstücken und Briefen wurde die Schreibung der
\clearpage
\SourceLeaf{606}
\ArithmeticHead{577}{R}{BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ZEHNTEN BANDES.}
\fancyhead[C]{\scriptsize BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ZEHNTEN BANDES.}
\noindent Vorlage unverändert beibehalten, dagegen bei allem, was von den Bearbeitern herrührt, durchweg die neuere allgemeine deutsche Rechtschreibung angewandt. Wie in den früheren Bänden sind Einschaltungen der Bearbeiter in den \textsc{Gauss}schen Text in eckige Klammern [\,], Abdrücke von Briefstellen und Mitteilungen, die nicht von \textsc{Gauss} herrühren, in geschweifte Klammern $\bigl\{\bigr\}$ gesetzt.

Die Auswahl der in diesem Bande abgedruckten \textls[120]{arithmetischen} Nachlaßstücke\linebreak erfolgte im Einvernehmen mit P.\ \textsc{Bachmann}, der auch die Erläuterungen zu vielen dieser Stücke verfaßt hat. Die \textls[120]{geometrischen} Stücke hat P.\ \textsc{Stäckel} herausgegeben und erklärt. Die Bearbeitung der übrigen Teile dieses Bandes, wie auch die allgemeine Redaktion lag in den Händen von L.\ \textsc{Schlesinger}, der dabei von P.\ \textsc{Stäckel} und vom Unterzeichneten unterstützt wurde. Bei der Erläuterung einzelner Nachlaßteile und Tagebuchaufzeichnungen haben, wie an den betreffenden Stellen kenntlich gemacht ist, außer den bereits Genannten noch M.\ \textsc{Brendel}, R.\ \textsc{Dedekind} †, L.\ \textsc{Fejér}, R.\ \textsc{Fricke}, A.\ \textsc{Galle}, S.\ \textsc{Gundelfinger} †, J.\ \textsc{Horn}, E.\ \textsc{Landau}, A.\ \textsc{Loewy}, O.\ \textsc{Perron}, K.\ \textsc{Schwering} mitgewirkt.

Die dem Text eingefügten Erläuterungen zu den abgedruckten Stücken werden weiterhin durch die \emph{Aufsätze über Gauss’ wissenschaftliche Tätigkeit auf den einzelnen Gebieten der Mathematik} ergänzt. Diese Aufsätze sollen soweit sie sich auf Reine Mathematik beziehen in der zweiten Abhandlung des vorliegenden zehnten Bandes abgedruckt werden, soweit sie Physik, Astronomie und Geodäsie betreffen, zusammen mit den noch nicht veröffentlichten auf diese Gebiete bezüglichen Stücken des Nachlasses im elften Bande. Vor dem Abdruck in den Werken werden sie in der von \textsc{Brendel}, \textsc{Schlesinger} und mir herausgegebenen Sammlung: \emph{Materialien für eine wissenschaftliche Biographie von Gauss} dem Urteil der Fachgenossen unterbreitet.
\begin{flushright}\textsc{F. Klein.}\end{flushright}
\ClosingRule

\clearpage
\SourceLeaf{607}
\NoSourceHead
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\begin{center}\Large\bfseries\textls[120]{INHALT.}\end{center}
\begin{center}\large\bfseries GAUSS WERKE BAND X{\normalsize 1}.\\NACHTRÄGE ZUR REINEN MATHEMATIK.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\begin{center}\bfseries KLEINERE VERÖFFENTLICHUNGEN.\end{center}
\ContentsRow{0pt}{Zur Kreisteilung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{3}
\ContentsRow{1.4em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{4}
\ContentsRow{0pt}{Vorrede zum \emph{Lehrbuch der Astronomie} von \textsc{Joseph Piazzi}, übersetzt von J.\ H.\ \textsc{Westphal}}{.\,.}{—}{5}
\ContentsRow{0pt}{Eine in Deutschland erfundene Rechenmaschine}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{6}
\ContentsRow{1.4em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{6}
\ContentsRow{0pt}{Vorrede zu den \emph{Mathematischen Abhandlungen} von G.\ \textsc{Eisenstein}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{7}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ARITHMETIK.\end{center}
\noindent\emph{Nachlass und Briefwechsel.}\par
\ContentsRow{.5em}{Einige asymptotische Gesetze der Zahlentheorie}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{11}
\ContentsRow{1.9em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{16}
\ContentsRow{.5em}{Zur Entstehungsgeschichte der Disquisitiones arithmeticae. \textsc{Gauss} an v.\ \textsc{Zimmermann} 1797 März 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{19}
\ContentsRow{1.9em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{21}
\par\medskip\noindent\textls[120]{Zur Theorie der Potenzreste.}\par
\noindent\hspace*{.5em}\textls[120]{Quadratische Reste.}\par
\ContentsRow{1em}{I.\quad Über einige Summen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{22}
\ContentsRow{1.9em}{\textsc{Gauss} an \textsc{Olbers}, 1805 September 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{24}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{25}
\ContentsRow{1em}{II.\quad Bestimmung des Dezidenten in der Lehre von den quadratischen Resten}{.\,.\,.\,.\,.\,.}{—}{26}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{27}
\ContentsRow{1em}{II.\quad Fünfter Beweis des Fundamentalsatzes bei den quadratischen Resten}{.\,.\,.\,.\,.\,.\,.}{—}{28}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{32}
\endgroup

\clearpage
\SourceLeaf{608}
\ArithmeticHead{579}{R}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{1em}{IV.\quad Dritter Beweis des Fundamentalsatzes bei den quadratischen Resten in einer neuen Einkleidung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{33}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{36}
\noindent\hspace*{.5em}\textls[120]{Kubische und biquadratische Reste.}\par
\ContentsRow{1em}{V.\quad Zwei Sätze über kubische und biquadratische Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{37}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{37}
\ContentsRow{1em}{VI.\quad Zur Lehre von den ganzen komplexen Zahlen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{38}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{50}
\ContentsRow{1em}{VII.\quad Beweis eines Satzes aus der höhern Arithmetik zur Theorie der biquadratischen Reste gehörig}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{51}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,\raisebox{.25em}{.}\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{52}
\ContentsRow{1em}{VIII.\quad Zum Reziprozitätsgesetz der quadratischen und der biquadratischen Reste}{.\,.\,.\,.\,.}{—}{53}
\ContentsRow{3.3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{54, 55}
\ContentsRow{1em}{IX.\quad Hauptmomente des Beweises für die biquadratischen Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{56}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{57}
\ContentsRow{1em}{X.\quad Zur Theorie der biquadratischen Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{58}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{64}
\ContentsRow{1em}{XI.\quad Beweis des Reziprozitätssatzes für die biquadratischen Reste, der auf die Kreisteilung gegründet ist}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{65}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{69}
\noindent\hangindent=1.9em\hspace*{1em}XII.\quad Zur Geschichte der Theorie der kubischen und biquadratischen Reste.\par
\ContentsRow{3.3em}{\textsc{Gauss} an \textsc{Sophie Germain}, 1807 April 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{70}
\ContentsRow{3.3em}{\textsc{Gauss} an \textsc{Olbers}, 1807 Juli 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{74}
\ContentsRow{3.3em}{\textsc{Gauss} an \textsc{Olbers}, 1816 März 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{75}
\ContentsRow{3.3em}{\textsc{Gauss} an \textsc{Bessel}, 1816 Dezember 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\par\medskip\noindent\textls[120]{Zur Theorie der Formen.}\par
\ContentsRow{1em}{I.\quad Über Polygonalzahlen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{78}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{79}
\ContentsRow{1em}{II.\quad Über die Anzahl der Zerlegungen einer Primzahl in drei Quadrate}{.\,.\,.\,.\,.\,.\,.\,.}{—}{80}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{83}
\ContentsRow{1em}{III.\quad Über ternäre quadratische Formen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{86}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{90}
\ContentsRow{1em}{IV.\quad Zur Bestimmung der Klassenanzahl}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{91}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{91}
\ContentsRow{1em}{V.\quad Zur Theorie der Formen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{92}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{95}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ALGEBRA.\end{center}
\noindent\emph{Briefwechsel.}\par
\noindent\hspace*{.5em}\textls[120]{Zum Fundamentalsatz der Algebra.}\par
\ContentsRow{2em}{1.\ \textsc{Pfaff} an \textsc{Gauss}, 1799 Mai 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{99}
\Needspace{4\baselineskip}
\ContentsRow{2em}{2.\ \textsc{Pfaff} an \textsc{Gauss}, 1799 Juli 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{101}
\begin{flushright}73\textsuperscript{*}\end{flushright}
\endgroup

\clearpage
\SourceLeaf{609}
\ArithmeticHead{580}{L}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{2em}{3.\ \textsc{Gauss} an \textsc{Drobisch}, 1834 August 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{106}
\ContentsRow{2em}{4.\ \textsc{Gauss} an \textsc{Schumacher}, 1840 Juni 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{108}
\ContentsRow{2em}{5.\ \textsc{Gauss} an \textsc{Möbius}, 1849 August 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{109}
\ContentsRow{2em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{109}
\par\medskip\noindent\emph{Nachlass und Briefwechsel.}\par
\noindent\hspace*{.5em}\textls[120]{Über die Kreisteilungsgleichung.}\par
\ContentsRow{1em}{I.\quad Über die Perioden von $\dfrac{p-1}{3}$ und $\dfrac{p-1}{4}$ Gliedern}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{111}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{113}
\ContentsRow{1em}{II.\quad Der goldene Lehrsatz}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{114}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{115}
\ContentsRow{1em}{III.\quad Die Unzerlegbarkeit der Kreisteilungsgleichung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{116}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{119}
\ContentsRow{1em}{IV.\quad Über das regelmäßige Siebenzehneck}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{120}
\ContentsRow{3em}{1.\ \textsc{Pfaff} an \textsc{Gauss}, 1802 März 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{120}
\ContentsRow{3em}{2.\ \textsc{Gauss} an \textsc{Gerling}, 1819 Januar 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{121}
\par\medskip\noindent\hspace*{.5em}\textls[120]{Allgemeines zur Lehre von den Gleichungen.}\par
\ContentsRow{1em}{V.\quad Die Beziehungen zwischen den Koeffizienten der Gleichung und den Potenzsummen ihrer Wurzeln}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{127}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{128}
\ContentsRow{1em}{VI.\quad Algebraischer Lehrsatz}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\ContentsRow{3em}{1.\ Nachlaß}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\ContentsRow{3em}{2.\ \textsc{Gauss} an \textsc{Schumacher}, 1833 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{130}
\ContentsRow{3em}{3.\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{131}
\ContentsRow{3em}{4.\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{132}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{133}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ANALYSIS.\end{center}
\ContentsRow{0pt}{Nachträgliche Bemerkung zu der S.\ 36—64 des VIII.\ Bandes abgedruckten Abhandlung: \emph{De integratione etc.}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{137}
\par\medskip\noindent\emph{Nachlass und Briefwechsel.}\par
\ContentsRow{.5em}{Exercitationes Mathematicae}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{138}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{143}
\par\medskip\noindent\hspace*{.5em}\textls[120]{Alteste Untersuchungen über lemniskatische Funktionen.}\par
\ContentsRow{1em}{I.\quad Reihenentwicklungen und Additionstheoreme}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{145}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{149}
\ContentsRow{1em}{II.\quad Doppelte Periodizität, Produktdarstellung und Reihenentwicklungen von Zähler und Nenner}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{152}
\ContentsRow{1em}{III.\quad Teilung der Lemniskate}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{160}
\ContentsRow{3em}{Bemerkungen zu den Abschnitten II und III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{164}
\ContentsRow{1em}{IV.\quad Vermischte Formeln zur Theorie der lemniskatischen Funktionen}{.\,.\,.\,.\,.\,.\,.\,.}{—}{167}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{170}
\endgroup

\clearpage
\SourceLeaf{610}
\ArithmeticHead{581}{R}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\noindent\textls[120]{Zur Theorie des arithmetisch-geometrischen Mittels.}\par
\ContentsRow{1em}{I.\quad Specimen termini medii si nomine uti licet arithmetico-geometrici}{.\,.\,.\,.\,.\,.\,.\,.}{Seite}{172}
\ContentsRow{1em}{II.\quad Reihenentwicklungen und Beziehungen zum Ellipsenumfang}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{177}
\ContentsRow{1em}{III.\quad Differential- und Funktionalgleichungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{181}
\ContentsRow{1em}{IV.\quad Investigatio functionum quae ex evolutione mediorum arithmetico-geometricorum oriuntur}{}{—}{184}
\ContentsRow{1em}{V.\quad Theoria sinus lemniscatici universalissime accepti}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{194}
\ContentsRow{1em}{VI.\quad Differentiatio mediorum arithmetico-geometricorum}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{207}
\ContentsRow{1em}{VII.\quad Algorithmi ad media arithmetico-geometrica pertinentes}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{209}
\ContentsRow{1em}{VIII.\quad Der bilineare Algorithmus}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{213}
\ContentsRow{1em}{IX.\quad Die Beziehung zwischen den unendlich vielen Werten des\linebreak arithmetisch-geometrischen Mittels. Unmittelbare Anwendung der Theorie auf die elliptischen Transzendenten und auf die Rektifikation der Ellipse}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{217}
\par\medskip\noindent\hspace*{1em}\emph{Briefwechsel:}\par
\ContentsRow{2em}{1.\ \textsc{Pfaff} an \textsc{Gauss}, 1799 November 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{232}
\ContentsRow{2em}{2.\ \textsc{Pfaff} an \textsc{Gauss}, 1800 Dezember 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{234}
\ContentsRow{3em}{Anhang zu 2: aus \textsc{Schumachers} \emph{Gaussiana}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{236}
\ContentsRow{2em}{3.\ \textsc{Gauss} an \textsc{Bessel}, 1805 September 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{237}
\ContentsRow{2em}{4.\ \textsc{Schumacher} an \textsc{Gauss}, 1808 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{242}
\ContentsRow{2em}{5.\ \textsc{Gauss} an \textsc{Schumacher}, 1808 September 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{243}
\ContentsRow{2em}{6.\ \textsc{Schumacher} an \textsc{Gauss}, 1816 April 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{245}
\ContentsRow{2em}{7.\ \textsc{Gauss} an \textsc{Schumacher}, 1816 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{247}
\ContentsRow{2em}{8.\ \textsc{Gauss} an \textsc{Bessel}, 1828 März 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{248}
\ContentsRow{3em}{Anhang zu 8: a.\ \textsc{Pfaff} an \textsc{Gauss}, 1824 Oktober 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{249}
\ContentsRow{5em}{b.\ \textsc{Gauss} an \textsc{Pfaff}, 1825 März 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{250}
\noindent\hspace*{1em}Bemerkungen.\par
\ContentsRow{2em}{Abriß der Theorie des arithmetisch-geometrischen Mittels}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{251}
\ContentsRow{2em}{Erläuterungen zu I}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{257}
\ContentsRow{2em}{Erläuterungen zu II}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{261}
\ContentsRow{2em}{Erläuterungen zu III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{266}
\ContentsRow{2em}{Erläuterungen zu IV}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{268}
\ContentsRow{2em}{Erläuterungen zu V}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{274}
\ContentsRow{2em}{Erläuterungen zu VI und VII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{278}
\ContentsRow{2em}{Erläuterungen zu VIII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{279}
\ContentsRow{2em}{Erläuterungen zu IX}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{280}
\ContentsRow{2em}{Erläuterungen zum Briefwechsel}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{283}
\par\medskip\noindent\textls[120]{Zur Theorie der transscendenten Functionen gehörig.}\par
\ContentsRow{1em}{I.\quad Entwickelungen und Umformungen der unendlichen Reihen und Produkte}{.\,.\,.\,.\,.}{—}{287}
\ContentsRow{1em}{II.\quad Lösung des Umkehrproblems für das elliptische Integral erster Gattung}{.\,.\,.\,.\,.\,.}{—}{308}
\ContentsRow{1em}{III.\quad In den kleinsten Teilen ähnliche Abbildung der Fläche einer Ellipse auf die Fläche eines Kreises}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{311}
\noindent\hspace*{1em}Bemerkungen.\par
\ContentsRow{2em}{Erläuterungen zu I und II}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{320}
\ContentsRow{2em}{Erläuterungen zu III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{323}
\endgroup

\clearpage
\SourceLeaf{611}
\ArithmeticHead{582}{L}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\noindent\textls[120]{Zur Theorie der unendlichen Reihe} $F(\alpha,\beta,\gamma,x)$.\par
\ContentsRow{1em}{I.\quad Entwicklungen in Kettenbrüche}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{326}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{330}
\ContentsRow{1em}{II.\quad Allgemeines über die Reihe $F(\alpha,\beta,\gamma,x)$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{332}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{337}
\ContentsRow{1em}{III.\quad Einiges über die unendliche Reihe $1+\dfrac{\alpha\mathord{.}\beta}{1\mathord{.}\gamma}\,x+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{338}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{353}
\ContentsRow{1em}{IV.\quad Nachträge zum art.\ 6.\ der Abhandlung von 1812}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{355}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{359}
\par\medskip\noindent\hspace*{1em}\emph{Briefwechsel:}\par
\ContentsRow{2em}{1.\ \textsc{Gauss} an \textsc{Bessel}, 1810 Oktober 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{360}
\ContentsRow{2em}{2.\ \textsc{Gauss} an \textsc{Olbers}, 1811 Oktober 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{361}
\ContentsRow{2em}{3.\ \textsc{Gauss} an \textsc{Bessel}, 1811 November 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{362}
\ContentsRow{2em}{4.\ \textsc{Gauss} an \textsc{Bessel}, 1811 Dezember 18}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{365}
\ContentsRow{2em}{5.\ \textsc{Gauss} an \textsc{Laplace}, 1812 Januar 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{371}
\ContentsRow{2em}{6.\ \textsc{Gauss} an \textsc{Bessel}, 1812 Mai 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{374}
\ContentsRow{2em}{7.\ \textsc{Gauss} an \textsc{Laplace}, 1812 November 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{378}
\ContentsRow{2em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{379}
\par\medskip\noindent\textls[120]{Zur Lehre von den Reihen.}\par
\noindent\hspace*{1em}I.\quad Neue Methode die Summe der divergierenden Reihe\par
\[1-1+2-6+24-\text{etc.}=0{,}5963\,\mathord{.}\,\mathord{.}\,\mathord{.}\]
\ContentsRow{2em}{zu finden}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{382}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{385}
\ContentsRow{1em}{II.\quad Grundbegriffe der Lehre von den Reihen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{390}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{395}
\ContentsRow{1em}{III.\quad Fragen zur Metaphysik der Mathematik}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{396}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{397}
\ContentsRow{1em}{IV.\quad Darstellung von diskontinuierlichen Funktionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{398}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{399}
\ContentsRow{1em}{V.\quad Convergenz der Reihen, in welche die periodischen Functionen einer veränderlichen Größe entwickelt werden}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{400}
\ContentsRow{1em}{VI.\quad Bestimmung der Convergenz der Reihen, in welche die periodischen Functionen einer veränderlichen Größe entwickelt werden}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{407}
\ContentsRow{1em}{VII.\quad Über die Konvergenz der Entwicklung der Mittelpunktsgleichung}{.\,.\,.\,.\,.\,.\,.\,.}{—}{420}
\par\medskip\noindent\hspace*{1em}\emph{Briefwechsel:}\par
\ContentsRow{2em}{1.\ \textsc{Gauss} an \textsc{F. Hindenburg}, 1799 Oktober 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{429}
\ContentsRow{2em}{2.\ \textsc{Gauss} an \textsc{Schumacher}, 1849 Dezember 4}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{431}
\ContentsRow{2em}{3.\ \textsc{Gauss} an \textsc{Schumacher}, 1849 Dezember 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{431}
\ContentsRow{2em}{4.\ \textsc{Gauss} an \textsc{Schumacher}, 1850 Februar 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{433}
\ContentsRow{2em}{5.\ \textsc{Gauss} an \textsc{Schumacher}, 1850 September 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{434}
\ContentsRow{2em}{6.\ \textsc{Gauss} an \textsc{H. G. Grassmann}, 1844 Dezember 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{436}
\par\smallskip\noindent\hspace*{1em}Bemerkungen zu den Abschnitten V, VI, VII und zum Briefwechsel.\par
\ContentsRow{2em}{Die Abschnitte V und VI}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{437}
\endgroup

\clearpage
\SourceLeaf{612}
\ArithmeticHead{583}{R}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{2em}{Erläuterungen zum Abschnitt VII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{438}
\ContentsRow{2em}{Erläuterungen zum Briefwechsel. Geschichtliches zu den Abschnitten V, VI, VII}{.\,.}{—}{442}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}GEOMETRIE.\end{center}
\noindent\emph{Nachlass.}\par
\ContentsRow{1em}{Ansätze zur transzendenten Trigonometrie}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{451}
\ContentsRow{2em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{453}
\ContentsRow{1em}{Zur sphärischen Trigonometrie (aus \textsc{Wittsteins} \emph{Lehrbuch der Elementar-Mathematik}, 1862)}{}{—}{457}
\ContentsRow{2em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{458}
\par\medskip\noindent\emph{Briefwechsel:}\par
\ContentsRow{1em}{1.\ \textsc{Schumacher} an \textsc{Gauss}, 1836 März 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{459}
\ContentsRow{1em}{2.\ \textsc{Gauss} an \textsc{Schumacher}, 1836 März 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{461}
\ContentsRow{1em}{3.\ \textsc{Schumacher} an \textsc{Gauss}, 1836 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{462}
\ContentsRow{1em}{4.\ \textsc{Schumacher} an \textsc{Gauss}, 1836 April 7}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{462}
\ContentsRow{1em}{5.\ \textsc{Gauss} an \textsc{Schumacher}, 1836 April 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{464}
\ContentsRow{1em}{6.\ \textsc{Schumacher} an \textsc{Gauss}, 1836 April 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{466}
\ContentsRow{1em}{7.\ \textsc{Gauss} an \textsc{Schumacher}, 1836.\ April 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{467}
\ContentsRow{1em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{468}
\par\medskip\noindent\textls[120]{Mannigfaltigkeiten von} $n$ \textls[120]{Dimensionen.}\par
\noindent\hspace*{1em}I.\quad Über die Ermittelung des kleinsten Werthes für das Maaß des Zwanges.\par
\ContentsRow{2em}{(Aus der \emph{Inauguraldissertation} von A. Ritter, Göttingen 1853, S.\ 20—23)}{.\,.\,.\,.\,.}{—}{469}
\noindent\hangindent=2em\hspace*{1em}II.\quad Bestimmung des kleinsten Werthes der Summe $x_1^2+x_2^2+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}+x_n^2=R^2$ für $m$ gegebene Ungleichungen $u\geqq0$.\par
\ContentsRow{2em}{(Aus \textsc{Gauss}’ Vorlesung \emph{Über die Methode der kleinsten Quadrate}, Wintersem.\ 1850/51)}{}{—}{473}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{481}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\begin{minipage}[c]{.78\linewidth}\centering NACHBILDUNG DES TAGEBUCHS (NOTIZENJOURNALS) VON C. F. GAUSS,\par 1796 MART. 30—1814 IUL. 9.\end{minipage}\(\left.\vphantom{\begin{array}{c}1\\2\\3\end{array}}\right\}\)\begin{minipage}[c]{.14\linewidth}zwischen-\\geheftet.\end{minipage}\end{center}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}ABDRUCK DES TAGEBUCHS (NOTIZENJOURNALS) MIT ERLAEUTERUNGEN.\end{center}
\ContentsRow{0pt}{\emph{Vorbemerkungen zum ersten Abdruck des Tagebuchs}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{485}
\ContentsRow{0pt}{\emph{Vorbemerkung zu dem hier folgenden Abdruck des Tagebuchs}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{487}
\par\medskip
\ContentsRow{0pt}{1.\quad Siebzehntheilung des Kreises, 1796 März 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{488}
\ContentsRow{0pt}{2.\quad Zum ersten Beweise des Reziprozitätsgesetzes der quadratischen Reste, 1796 April 8}{.\,.\,.}{—}{489}
\ContentsRow{0pt}{3.\quad Zur Kreisteilung, 1796 April 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{489}
\ContentsRow{0pt}{4.\quad Allgemeiner quadratischer Restcharakter, 1796 April 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{489}
\ContentsRow{0pt}{5.\quad \textsc{Goldbach}scher Satz, 1796 Mai 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{490}
\ContentsRow{0pt}{6.\quad Potenzsummen der Wurzeln einer Gleichung, 1796 Mai 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{490}
\endgroup

\clearpage
\SourceLeaf{613}
\ArithmeticHead{584}{L}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{7.\quad Kettenbrüche, 1796 Mai 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{490}
\ContentsRow{0pt}{8.\quad Rekurrente Reihen, 1796 Mai 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{493}
\ContentsRow{0pt}{9.\quad Asymptotische Gesetze der Zahlentheorie, 1796 Mai 31}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{493}
\ContentsRow{0pt}{10.\quad Rekurrente Reihen, 1796 Juni 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{494}
\ContentsRow{0pt}{11, 12.\quad Teiler und Perioden von Zahlen, 1796 Juni 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{494}
\ContentsRow{0pt}{13, 14.\quad Asymptotische Gesetze der Zahlentheorie, 1796 Juni 19, 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{495}
\ContentsRow{0pt}{15.\quad Binäre quadratische Formen, 1796 Juni 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{496}
\ContentsRow{0pt}{16.\quad Zweiter Beweis des Reziprozitätssatzes der quadratischen Reste, 1796 Juni 27}{.\,.\,.\,.\,.}{—}{496}
\ContentsRow{0pt}{17, 18.\quad Ternäre quadratische Formen, 1796 Juli 3, 10}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{496,497}
\ContentsRow{0pt}{19.\quad Binäre quadratische Formen, 1796 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{497}
\ContentsRow{0pt}{20.\quad Rekurrente Reihen, 1796 Juli 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{21.\quad Algebraische Kurven, 1796 Juli 31}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{22.\quad Binomische Kongruenzen, 1796 August 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{23.\quad Zum 3.\ und 4.\ Beweise des Reziprozitätssatzes der quadratischen Reste, 1796 August 13}{.}{—}{499}
\ContentsRow{0pt}{24.\quad Komplexe Größen, 1796 August 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{25.\quad Zahlentheoretisches (vielleicht zu Nr.\ 23 gehörig), 1796 August 16}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{26.\quad Kongruenzen, 1796 August 18}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{27.\quad Unbestimmte Gleichung ersten Grades, 1796 August 19}{.\,.\,.\,.\,.\,.\,.\,\hspace{.55em}.\,.\,.\,.\,.}{—}{500}
\ContentsRow{0pt}{28.\quad Potenzsummen der Wurzeln, 1796 August 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{500}
\ContentsRow{0pt}{29.\quad Sinus bezw.\ Kosinus höherer Ordnung, 1796 August 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{501}
\ContentsRow{0pt}{30.\quad Zum 3.\ und 4.\ Beweise des Reziprozitätssatzes der quadratischen Reste, 1796 September 2}{.}{—}{501}
\ContentsRow{0pt}{31.\quad Asymptotisches Gesetz der Zahlentheorie, 1796 September 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{502}
\ContentsRow{0pt}{32, 33.\quad Umkehrung von Integralen, 1796 September 9 und 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{502}
\ContentsRow{0pt}{34.\quad \textsc{Tschirnhausen}sche Transformation, 1796 September 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{35.\quad Umformung von Funktionen der Gleichungswurzeln. 1796 September 16}{.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{36.\quad Elimination, 1796 September 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{37.\quad \textsc{Lagrange}sche Resolvente, 1796 September 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{38.\quad Einheitswurzeln, 1796 September 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{505}
\ContentsRow{0pt}{39.\quad Kubische Resolvente der Kreisteilungsgleichung, 1796 Oktober 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{505}
\ContentsRow{0pt}{40.\quad Irreduzibilität der Kreisteilungsgleichung für Primzahlgrad, 1796 Oktober 9}{.\,.\,.\,.\,.\,.}{—}{507}
\ContentsRow{0pt}{41.—43.\quad Über algebraische Gleichungen, 1796 Oktober 16, 18, 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{507}
\ContentsRow{0pt}{44.\quad Interpolationsformel, 1796 November 25}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{45.\quad Eine Potenzreihe, 1796 November 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{46.\quad Trigonometrische Formeln, 1796 Dezember}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{47.\quad Allgemeine Differentiation, 1796 Dezember 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{48.\quad Quadratur parabolischer Kurven, 1796 Dezember 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{49.\quad \textsc{Lagranges} Umkehrungssatz bewiesen, 1796 Dezember 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{50.\quad Integralformeln, 1797 Januar 7}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{51.\quad Lemniskatische Funktionen begonnen, 1797 Januar 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{510}
\ContentsRow{0pt}{52.—54.\quad Integralrechnung, 1797 Januar 10, 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{510,511}
\ContentsRow{0pt}{55.\quad Konstruktion der regelmäßigen Vielecke, 1797 Januar 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{511}
\ContentsRow{0pt}{56.\quad Restcharaktere von $-1$, $\pm2$, 1797 Februar 4}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{512}
\ContentsRow{0pt}{57.\quad Quadratische ternäre Formen, 1797 Februar 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{512}
\ContentsRow{0pt}{58.\quad Kettenbruch; Potenzreihe, deren Exponenten eine arithmetische Reihe zweiter Ordnung bilden, 1797 Februar 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{513}
\endgroup

\clearpage
\SourceLeaf{614}
\ArithmeticHead{585}{R}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{59.\quad Integralrechnung, 1797 März 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{514}
\ContentsRow{0pt}{60.\quad Teilung der Lemniskate, 1797 März 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{515}
\ContentsRow{0pt}{61.\quad Eine Potenzreihe aus der Lehre der lemniskatischen Funktionen, 1797 März}{.\,.\,.\,.\,.}{—}{515}
\ContentsRow{0pt}{62.\quad Fünfteilung der Lemniskate, 1797 März 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{517}
\ContentsRow{0pt}{63.\quad Über die lemniskatischen Funktionen, 1797 März 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{517}
\ContentsRow{0pt}{64.\quad Allgemeine Restcharaktere, 1797 Juni 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{65.\quad Zur Lehre von den regelmäßigen Vielecken, 1797 Juni 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{66.\quad Algebraische Lösung der Kreisteilungsgleichung, 1797 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{67.\quad Vergl.\ Nr.\ 39, 1797 Juli 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{68.\quad Binomische Kongruenz, 1797 Juli 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{69.\quad Teilbarkeit ganzer Funktionen, 1797 Juli 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{70.\quad Kreisteilungszahlen, 1797 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{520}
\ContentsRow{0pt}{71.\quad Vergl.\ Nr.\ 73, 1797 Juli 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{72.\quad Möglichkeit der Ebene bewiesen, 1797 Juli 28}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{73.\quad Einheitswurzeln von zusammengesetztem Grade, 1797 August 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{74.\quad Perioden von Einheitswurzeln, 1797 August}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{522}
\ContentsRow{0pt}{75.—79.\quad Über Kongruenzen, 1797 August 26, 30, 31, September 4, 9}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{522,523}
\ContentsRow{0pt}{80.\quad Erster Beweis der Wurzelexistenz, 1797 Oktober}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{523}
\ContentsRow{0pt}{81.\quad Beweis des \textsc{Pythagore}ischen Satzes, 1797 Oktober 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{524}
\ContentsRow{0pt}{82, 83.\quad Asymptotische Reihenansätze, 1797 Oktober 16, 1798 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{525}
\ContentsRow{0pt}{84.\quad Klassen binärer quadratischer Formen, 1798 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{526}
\ContentsRow{0pt}{85.\quad Zusammensetzung von Kräften, 1798 Mai}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{529}
\ContentsRow{0pt}{86.\quad Verallgemeinerung des Umkehrungssatzes von \textsc{Lagrange}, 1798 Mai}{.\,.\,.\,.\,.\,.\,.\,.}{—}{530}
\ContentsRow{0pt}{87.\quad Eine besondere Reihe und über allgemeine trigonometrische Reihen, 1798 Juni}{.\,.\,.\,.}{—}{530}
\ContentsRow{0pt}{88.\quad Wahrscheinlichkeitsrechnung, 1798 Juni 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{89.\quad Elimination, 1798 Juni}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{90.\quad Anziehung der Kugel, 1798 Juni oder Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{91a, b.\quad Lemniskatische Funktionen, 1798 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{534}
\ContentsRow{0pt}{92.\quad Neues über die Lemniskate, 1798 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{535}
\ContentsRow{0pt}{93.\quad Das ballistische Problem, 1798 Juli}{.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{94.\quad Theorie der Kometen, 1798 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{95.\quad Ein neues Feld der Analysis, 1798 Oktober}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{96.\quad Höhere Formen, 1799 Februar 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{539}
\ContentsRow{0pt}{97.\quad Parallaxe, 1799 April 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{539}
\ContentsRow{0pt}{98.\quad Numerische Übereinstimmung von $M(\sqrt{2},1)$ und $\dfrac{\pi}{\varpi}$, 1799 Mai 30}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{542}
\ContentsRow{0pt}{99.\quad Grundlagen der Geometrie, 1799 September}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{543}
\ContentsRow{0pt}{100.\quad Neues über das agM, 1799 November}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{544}
\ContentsRow{0pt}{101, 102.\quad Integraleigenschaften des agM, 1799 Dezember 14, 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{544}
\ContentsRow{0pt}{103.\quad Ternäre Formen, 1800 Februar 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{545}
\ContentsRow{0pt}{104.\quad Konvergenz einer trigonometrischen Reihe, 1800 April 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{545}
\ContentsRow{0pt}{105.\quad Mehrdeutigkeit des elliptischen Integrales, 1800 Mai 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{546}
\ContentsRow{0pt}{106.\quad Bedeutende Ergänzung dieser Theorie, 1800 Mai 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{547}
\ContentsRow{0pt}{107.\quad Osterformel, 1800 Mai 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{547}
\Needspace{4\baselineskip}
\ContentsRow{0pt}{108.\quad Der sinus lemniscaticus universalissime acceptus, 1800 Ende Mai bis Juni 2, 3}{.\,.\,.\,.}{—}{548}
\par\noindent X{\small 1}.\hfill 74\par
\endgroup

\clearpage
\SourceLeaf{615}
\ArithmeticHead{586}{L}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{109.\quad Mehrdeutigkeit des agM., 1800 Juni 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{550}
\ContentsRow{0pt}{110.\quad Anwendung auf die elliptischen Transzendenten, 1800 Juni 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{111.\quad Rektifikation der Ellipse, 1800 Juni 10}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{112.\quad Numerische Berechnung von Exponentialgrößen, 1800 Juni 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{113.\quad Eine Aufgabe der Wahrscheinlichkeitsrechnung, 1800 Oktober 25}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{552}
\ContentsRow{0pt}{114, 115.\quad Bestimmung der Klassenanzahl binärer quadratischer Formen, 1800 November 30, Dezember 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{556}
\ContentsRow{0pt}{116.\quad Unvermeidlichkeit der Hilfsgleichungen bei der Kreisteilung, 1801 April 6}{.\,.\,.\,.\,.\,.}{—}{556}
\ContentsRow{0pt}{117.\quad Formel für das jüdische Osterfest, 1801 April 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{560}
\ContentsRow{0pt}{118.\quad Zum fünften Beweise des Reziprozitätssatzes der quadratischen Reste, 1801 Mitte Mai}{.\,.}{—}{560}
\ContentsRow{0pt}{119.\quad Bahnbestimmung der Himmelskörper, 1801 Mitte September}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{561}
\ContentsRow{0pt}{120.\quad Mondbewegung, 1801 August}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{562}
\ContentsRow{0pt}{121.\quad Neues zur theoretischen Astronomie, 1801 Oktober}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{122.\quad Astronomische Tätigkeit während der Jahre 1802, 1803, 1804}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{123.\quad Fünfter Beweis des Reziprozitätssatzes der quadratischen Reste, 1805 August 30}{.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{124.\quad Über Interpolation, 1805 November}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{564}
\ContentsRow{0pt}{125, 126, 127.\quad Bahnbestimmung der Himmelskörper, 1806 Januar bis Mai}{.\,.\,.\,.\,.\,.\,.\,.}{—}{564,565}
\ContentsRow{0pt}{128.\quad Biquadratische Resolvente der Kreisteilungsgleichung, 1806 April bis Mai}{.\,.\,.\,.\,.\,.}{—}{565}
\ContentsRow{0pt}{129.\quad Bahnbestimmung eines Planeten aus vier geocentrischen Orten, 1807 Januar 21}{.\,.\,.\,.}{—}{565}
\ContentsRow{0pt}{130—133.\quad Biquadratische und kubische Reste, 1807 Februar 15, 17, 22, 24}{.\,.\,.\,.\,.\,.\,.}{—}{565,566}
\ContentsRow{0pt}{134.\quad Sechster Beweis des Reziprozitätssatzes der quadratischen Reste, 1807 Mai 6}{.\,.\,.\,.\,.}{—}{566}
\ContentsRow{0pt}{135.\quad Die kubische Resolvente der Kreisteilungsgleichung, 1808 Mai 10}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{567}
\ContentsRow{0pt}{136.\quad Irreduzibilität der Kreisteilungsgleichung für einen zusammengesetzten Grad, 1808 Juni 12}{}{—}{567}
\ContentsRow{0pt}{137.\quad Kubische Formen, 1808 Dezember 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{568}
\ContentsRow{0pt}{138.\quad Kubische Reste, 1809 Januar 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{568}
\ContentsRow{0pt}{139.\quad Reihen zum agM., 1809 Juni 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{140.\quad Fünfteilung des agM., 1809 Juni 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{141.\quad Über den zweiten Beweis der Wurzelexistenz, 1812 Februar 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{142, 143.\quad Anziehung der elliptischen Sphäroide, 1812 September 26, Oktober 15}{.\,.\,.\,.\,.\,.}{—}{570}
\ContentsRow{0pt}{144, 145.\quad Biquadratische Reste; Kometenbahnen, 1813 Oktober 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{571}
\ContentsRow{0pt}{146.\quad Zusammenhang zwischen biquadratischen Resten und lemniskatischen Funktionen, 1814 Juli 9}{.\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{571}
\ContentsRow{0pt}{\emph{Schlussbemerkung}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{572}
\ContentsRow{0pt}{\emph{Sachverzeichnis zum Tagebuch}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{573}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\ContentsRow{0pt}{\emph{Berichtigungen}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{575}
\ContentsRow{0pt}{\emph{Bemerkungen zur ersten Abteilung des zehnten Bandes}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{576}
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
\par\bigskip\begin{center}\small Göttingen, Druck der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).\end{center}
\endgroup

\clearpage\SourceLeaf{617}\NoSourceHead
\begingroup
\GaussNewcommand{\BandRow}[3]{\par\noindent\hangindent=6em\hangafter=1\makebox[3em][l]{#1}\makebox[2em][r]{#2}\hspace{1em}#3\par}
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.6pt}%
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\begin{center}
{\LARGE\bfseries C. F. \textls[100]{GAUSS WERKE}}\par\smallskip
HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\\
ZU GÖTTINGEN.\par\medskip
{\small IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par\medskip
\rule{.17\linewidth}{.4pt}\par\medskip
{\large A.\quad AUSGABE AUF DRUCKPAPIER.}
\end{center}
{\fontsize{9}{10.5}\selectfont
\BandRow{Band}{I.}{DISQUISITIONES ARITHMETICAE.\enskip Zweiter Abdruck 1870.\enskip Preis Mk \SourceUncertain{20}{26} —}
\BandRow{}{II.}{HÖHERE ARITHMETIK.\enskip Zweiter Abdruck.\enskip 1876.\enskip Preis Mk 20.—.}
\BandRow{}{}{Nachtrage zum ersten Abdruck des zweiten Bandes.\enskip 1876.\enskip Preis Mk. 2.—}
\BandRow{}{III.}{ANALYSIS.\enskip Zweiter Abdruck.\enskip 1876.\enskip Preis Mk. 20.—.}
\BandRow{}{IV.}{WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE.\enskip Zweiter Abdruck 1880 Preis Mk. 25.—.}
\BandRow{}{V.}{MATHEMATISCHE PHYSIK.\enskip Zweiter Abdruck.\enskip 1877.\enskip Preis Mk 25 —.}
\BandRow{}{VI.}{ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE \SourceUncertain{1874}{1871}.\enskip Preis Mk. 33 —.}
\BandRow{}{VII.}{THEORIA MOTUS UND THEORETISCH-ASTRONOMISCHER NACHLASS\enskip Parabolische Bewegung, Storungen der Ceres und der Pallas, Theorie des Mondes\SourceUncertain{)}{'}\enskip 1906 Preis Mk. 30.—.}
\BandRow{}{VIII}{ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE (Nachträge zu Band I—IV.)\enskip 1900.\enskip Preis Mk. \SourceUncertain{24}{21}.—.}
\BandRow{}{IX.}{GEODÄSIE.\enskip (Fortsetzung von Band IV.)\enskip 1903.\enskip Preis Mk. 26.—.}
\BandRow{}{X.}{Abteilung 1.\enskip NACHLASS UND BRIEFWECHSEL ZUR REINEN MATHEMATIK. (Nachträge zu Bd. I—IV und VIII.\enskip TAGEBUCH.\enskip 1917.\enskip Preis Mk. 38.—.}
\BandRow{}{X.}{Abteilung 2.\enskip AUFSÄTZE UBER GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER REINEN MATHEMATIK.\enskip Unter der Presse.}
\BandRow{}{XI}{Abteilung 1.\enskip NACHLASS UND BRIEFWECHSEL ZUR PHYSIK, ASTRONOMIE UND CHRONOLOGIE.\enskip Unter der Presse.}
\BandRow{}{XI.}{Abteilung 2.\enskip AUFSÄTZE UBER GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER ANGEWANDTEN MATHEMATIK\enskip In Vorbereitung.}
\BandRow{}{XII.}{BIOGRAPHISCHES NEBST EINEM GENERALREGISTER\enskip In Vorbereitung}
}
\begin{center}
{\large B.\quad AUSGABE AUF SCHREIBPAPIER.}
\end{center}
{\fontsize{9}{10.5}\selectfont
\par\noindent Band I—VI (nur vollständig abzugeben).\enskip Preis Mk. 180.—.
\par\noindent Band VII.\enskip Preis Mk. 37.—.
\par\noindent Band VIII.\enskip Preis Mk. 30.—.
\par\noindent Band IX.\enskip Preis Mk. 32.—.
\par\noindent Band X.\enskip Abteilung 1.\enskip Preis Mk. 46.—.
\par}
\begin{center}\rule{.17\linewidth}{.4pt}\end{center}
{\normalsize Berichte über den Stand der Herausgabe von \textsc{Gauss}' Werken werden, von 1898 beginnend, regelmäßig in den Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mitteilungen) veröffentlicht.\par}
\par\medskip\hrule height .4pt\vspace{1.5pt}\hrule height .4pt\medskip
\begin{center}GÖTTINGEN, {\small\textsc{Gedruckt in der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).}}\end{center}
\end{minipage}}
\endgroup

\clearpage
\NoSourceHead\selectlanguage{english}
\pdfbookmark[0]{About this edition}{orig-edition-notice}\hypertarget{orig-edition-notice}{}\zlabel{orig-edition-notice}
\begin{center}\Large About this edition\end{center}
\noindent Carl Friedrich Gauss, \textit{Werke}, Volume X, Part 1: \textit{Nachträge zur reinen Mathematik}. Published by the Königliche Gesellschaft der Wissenschaften zu Göttingen, in commission with B. G. Teubner, Leipzig, 1917.

This partial original-language edition contains \textit{Kleinere Veröffentlichungen}: its title and four publications on printed pages 3–8, including Zimmermann's appended note and Schlesinger's historical editorial remarks. It also contains the \textit{Arithmetik} section title and Gauss's \textit{Einige asymptotische Gesetze der Zahlentheorie}, groups I–IV, with the complete historical commentary on printed pages 16–18. The letter to v. Zimmermann dated 12 Merz 1797 and its historical editorial note follow on printed pages 19–21. The quadratic-residue notes then follow through groups I–IV, including the 1805 letter to Olbers, the determination of the decident, the fifth proof of quadratic reciprocity, and their historical commentary on printed pages 22–36. Groups V–VI contain the cubic and biquadratic residue notes and the notes, tables and lattice diagram on complex integers, with their historical commentary on printed pages 37–50. Groups VII–X follow on printed pages 51–64: further biquadratic-residue notes, the general fundamental theorem, the notion of an intensor and the theory of the residue $1+i$, with their diagrams, numerical tables and Bachmann’s historical commentary. Groups XI–XII contain further residue formulas and the correspondence on cubic and biquadratic residues: the letter to Sophie Germain of 30 April 1807, two excerpts to Olbers and one to Bessel, with Schlesinger’s historical remarks, on printed pages 65–77. The notes on the theory of forms, groups I–V, include polygonal numbers, representations by three squares, ternary quadratic forms, class numbers and complex forms, with Bachmann’s and Schlesinger’s historical commentary on printed pages 78–95. The Algebra section title and five letters concerning the fundamental theorem of algebra follow: two from Johann Friedrich Pfaff to Gauss and three from Gauss to Drobisch, Schumacher and Möbius, with Schlesinger’s historical commentary on printed pages 99–110. The notes on the circle-division equation, groups I–III, follow on printed pages 111–119: periods, the golden theorem and irreducibility, with Schlesinger’s historical commentary. The correspondence on the regular seventeen-sided polygon follows on printed pages 120–126: Pfaff to Gauss in 1802, with Pfleiderer’s construction, and Gauss to Gerling in 1819, with the complete historical footnotes. The notes on coefficients and power sums follow on printed pages 127–128, then the algebraic theorem and three letters to Schumacher on printed pages 129–134, with Schlesinger’s and Alfred Loewy’s historical commentary. The Analysis title, Klein’s attribution note and the complete \textit{Exercitationes mathematicae}, with Schlesinger’s historical remarks, follow on printed pages 137–144. The early lemniscatic-function notes, subsection I on series expansions and addition theorems, follow with their complete historical remarks on printed pages 145–151. Subsection II follows on printed pages 152–159 with ten entries on double periodicity, product representations and series expansions of numerators and denominators, including the historical numerical calculations and editorial footnotes. Subsection III follows on printed pages 160–166 with seven entries on division of the lemniscate, the numerical calculations and editable diagram, and Schlesinger’s complete historical remarks on subsections II–III. Subsection IV follows on printed pages 167–171 with six entries of miscellaneous formulas and Schlesinger’s complete historical remarks. The notes on the arithmetic-geometric mean follow through subsections I–VIII on printed pages 172–216, including the historical series, numerical calculations and relations to the perimeter of an ellipse, differential and functional equations, the nine entries on functions arising from the arithmetic-geometric mean, an editable geometric diagram, and the fourteen entries of the general theory of the lemniscatic sine with both historical manuscript-variant footnotes, followed by the notes on differentiation and the five entries on algorithms for arithmetic-geometric means and the three entries on the bilinear algorithm with its historical manuscript-variant footnote. Subsection IX, entries [1]–[14], follows on printed pages 217–231 with the relations between the infinitely many arithmetic-geometric means, the numerical examples, series transformations, elliptic integrals and rectification of the ellipse. The correspondence on printed pages 232–251 contains all eight letters: Pfaff to Gauss in 1799 and 1800, with the complete appendix from H. C. Schumacher’s Gaussiana; Gauss to Bessel in 1805 on coefficient tables and continued fractions; the exchanges between Schumacher and Gauss in 1808 and 1816 concerning Pedrayes’s problem, higher transcendental functions and arithmetic-geometric means; and Gauss to Bessel in 1828, with the two appended letters between Pfaff and Gauss. The historical postscripts and footnotes are included. The editorial introduction and the complete four-section outline of the theory of the arithmetic-geometric mean follow on printed pages 251–257, including the algorithms, differential relations, series and integral representations and their historical footnotes. The complete historical explanation of subsection I follows on printed pages 257–261, including the analysis explicitly credited to J. Horn, the inverse-function discussion and the historical account of the manuscript chronology. The complete historical explanation of subsection II follows on printed pages 261–266, with the series, elliptic-integral relations, notation distinctions, historical corrections and manuscript discussion. The complete historical explanation of subsection III follows on printed pages 266–267, including the limiting argument, its nonconstant counterexample and the connection with the lemniscatic integral. The complete historical explanation of subsection IV follows on printed pages 268–274, including the Euler and Jacobi discussion, series and integral formulas, manuscript chronology and the complete historical notes. The complete historical explanation of subsection V follows on printed pages 274–278, with the lemniscatic-sine and theta-function formulas, the transformations, the historical discussion and all six notes. The complete historical explanation of subsections VI–VII follows on printed pages 278–279, with the derivative formula and the discussion of the modular function. The complete explanation of subsection VIII follows on printed pages 279–280, including its theta-function relations, historical discussion and two notes. The complete historical explanation of subsection IX follows on printed pages 280–283, including the modular-function discussion, series, ellipsoid formulas and all seven notes. The complete historical explanations of the correspondence follow on printed pages 283–286, with the power-series argument, the quotation from Gauss’s letter to Olbers, the biographical discussion, all seven notes and Schlesinger’s signature. The notes belonging to the theory of transcendental functions follow through subsection I, entries [1]–[16], on printed pages 287–307, including the series and product identities, the arithmetic-geometric mean and elliptic-integral relations, and all eighteen historical notes. Subsection II follows on printed pages 308–310 with the solution of the inversion problem for the elliptic integral of the first kind. Subsection III follows through its opening and entries [2]–[8] on printed pages 311–320, including both editable diagrams, the coefficient series, the inverse series, the potential formulas and all seven historical footnotes. The historical introduction and complete explanations of subsections I–III follow on printed pages 320–325, including the theta transformations, reference table, manuscript chronology, elliptic integrals, all five historical footnotes and Schlesinger’s signature. The series notes on $F(\alpha,\beta,\gamma,x)$ begin with the complete four articles on continued fractions, including both sets of auxiliary series, the historical manuscript-variant footnote, the theorem and transformation. Their complete historical remarks follow on printed pages 330–331, with the comparison formulas, Lambert note, manuscript chronology and Schlesinger’s signature. Section II contains all five articles and Schlesinger’s historical remarks on printed pages 332–337, with the series relations, differential transformations, continued fractions, numerical values, logarithmic derivatives and complete logarithmic calculations. Section III includes its title, all ten articles and Schlesinger’s historical remarks on printed pages 338–354, giving relations through number (46), the coefficient table, parameter shifts, differential equations and transformations, products and series, continued fractions and arithmetic-geometric mean formulas, with the historical footnotes. Section IV includes its title, all six articles and Schlesinger’s historical remark on printed pages 355–359, giving two further series relations, the trigonometric expansion and its coefficient recurrence, a transformation with its sixth-power example, differential equations for a further series and arguments about incomplete sums, with the historical notes. The correspondence includes the seven letters: Gauss to Bessel of 21 October 1810, Gauss to Olbers of 17 October 1811, Gauss to Bessel of 21 November and 18 December 1811, Gauss to Laplace of 30 January 1812, Gauss to Bessel of 5 May 1812, and Gauss to Laplace of 5 November 1812, on the logarithmic integral, transcendental and factorial functions, definitions, complex integration, logarithms, continued fractions, probability, least squares and ellipsoidal attraction, with all historical notes, on printed pages 360–379. Schlesinger’s complete remarks follow on printed pages 379–381, with quotations from Legendre and Laplace and the historical account of the manuscripts and certified copies. The following notes on series begin with the title and articles 1–8 of the method for summing a divergent series, including the differential relations, coefficient expansions, numerical calculation, entries from Leiste and the Tagebuch, and historical manuscript notes, on printed pages 382–385. Schlesinger’s complete commentary on printed pages 385–389 discusses Euler’s divergent series, asymptotic expansions and Bessel functions, with its historical quotations, references and notes. Section II, on the basic concepts of series, comprises six articles and Schlesinger’s remarks on printed pages 390–395. Section III, Questions on the metaphysics of mathematics, follows with its five entries, lattice diagram and Schlesinger’s remark on printed pages 396–397. Section IV gives six series for discontinuous functions and Schlesinger’s remark on printed pages 398–399. Section V contains its introduction, both printed articles on convergence and imaginary quantities, and the appendix on printed pages 400–406. Section VI follows with all nine articles on complex quantities, their boundaries, integration and periodic expansions, including the boundary diagram, through printed page 419. Section VII includes all five articles on the convergence of the midpoint-equation expansion, with the numerical tables and historical editorial notes, through printed page 428. The following correspondence includes the letter to C. F. Hindenburg of 8 October 1799, the letters to Schumacher of 4 and 6 December 1849, 5 February and 1 September 1850, and the letter to H. G. Grassmann of 14 December 1844, with their historical notes, on printed pages 429–437. The historical remarks on sections V and VI and the complete mathematical explanation of section VII follow on printed pages 437–442. The complete historical commentary on the correspondence follows on printed pages 442–447, including the manuscript chronology, J. Horn’s quoted calculation, all historical notes and Schlesinger’s signature. The Geometry title and the four notes of Ansätze zur transzendenten Trigonometrie follow on printed pages 451–452, with all five diagrams. Stäckel’s complete historical commentary follows on printed pages 453–456, with its four diagrams, functional equations and spherical-trigonometry formulas. The note on spherical trigonometry and Stäckel’s historical remark follow on printed pages 457–458, retaining the attribution to Wittstein’s textbook. The Geometry correspondence includes letters [1]–[7], dated 19 March–21 April 1836, on printed pages 459–467, with nine diagrams and the historical footnotes. Stäckel’s historical closing remark follows on printed page 468. The notes on manifolds of n dimensions begin with section [I], Über die Ermittelung des kleinsten Werthes für das Maass des Zwanges, on printed pages 469–472, with the quotation from A. Ritter’s 1853 dissertation and its historical footnote. Section [II] follows with parts [1] and [2] on printed pages 473–481, from the 1850/51 lecture Über die Methode der kleinsten Quadrate as recorded by August Ritter, followed by Stäckel’s historical remark on printed pages 481–482. The diary section follows with its historical title and the complete first manuscript sheet, containing the seven entries dated 30 March–24 May 1796 and both continued fractions, transcribed as editable text and drawings. The title of the printed diary, the complete historical prefaces by Felix Klein and Ludwig Schlesinger, and entries 1–146 with their complete historical commentary follow on source leaves 512–615, through entry 146, the closing note, the complete diary subject index, the historical correction list Klein’s concluding remarks on the volume and the complete printed contents and printer imprint. Five further manuscript entries on source leaf 495, from Methodus facilis through resolvi oporteat, ten prose entries on source leaf 496, from Aequationis through detexi, and six entries on source leaf 497, corresponding to printed entries 51–53, 55 and 57–58, together with four entries on source leaf 498 corresponding to printed entries 59–62, and four entries on source leaf 499 corresponding to printed entries 64–67, and the final entry on source leaf 500 corresponding to printed entry 71, together with eight entries on source leaf 501 corresponding to printed entries 72–75 and 77–80, and five entries on source leaf 502 corresponding to printed entries 81, 83–85 and 88, are included. Source leaf 503 is represented by the two opening prose entries, the first series corresponding to printed 91a, and the two final separate formulas corresponding to part of printed 91b; its intervening calculations remain outside this selection. Eight manuscript entries on source leaf 504, corresponding to printed entries 92–94 and 96–100, are included; entry 95 remains outside this selection. Source leaf 505 includes the six entries corresponding to printed entries 101–106; the calendar note 107 remains outside this selection. Source leaves 506–507 contain the complete manuscript entries corresponding to printed entries 108–120. Source leaf 508 includes the entries corresponding to printed entries 121 and 123–132; entry 122 remains excluded. Source leaf 509 includes the manuscript entries corresponding to printed entries 133, 135–137 and 139–140; entries 134 and 138 remain excluded. Source leaf 510 includes the manuscript entries corresponding to printed entries 141–143 and 145–146; entry 144 remains excluded. Source leaf 511 is blank and is represented by an anchor. The manuscript entries on source leaves 493 and 494, corresponding to printed entries 8–31, are included, except the cancelled entry printed as 17a, whose cancellation is unresolved in the facsimile. The rest of the reproduced manuscript text on source leaves 495–510 is outside the current transcription. The source PDF scope is \GaussXOneEditionScope. Blank leaves 9, 17, 103, 105 and 143 are accounted for in the editable source without added reader blanks. The framed title of the 1917 wrapper on source leaf 2, the half-title on source leaf 4 and its blank verso on leaf 5, and the title page on leaf 6 are included, and so is the publisher’s list of the back wrapper on leaf 617. The blank leaves 3, 7 (a library stamp only) and 616 are not represented.

The source is the Göttingen Digitisation Centre scan, identifier PPN236018647. The PDF's modern introductory leaf precedes the historical scan; its PDF leaf numbers are one greater than the corresponding IIIF canvas numbers.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236018647}{Read the historical source at the Göttingen Digitisation Centre.}

A second scan of the 1917 volume, held by the Hong Kong University of Science and Technology Library, supplies the legible margins of the Germain, Pfaff and analysis correspondence and is compared for printed pages 65–482 and 485–577, the unnumbered correction leaf and the complete printed contents and printer imprint.

\noindent\href{https://lbezone.hkust.edu.hk/rse/?p=13258}{Historical Gauss volumes at HKUST Library.}

The text is AI-transcribed and AI-typeset. Gauss's writing and the historical contributions of Johann Friedrich Pfaff, E. A. W. Zimmermann, Ludwig Schlesinger, Bachmann, Alfred Loewy, Felix Klein, H. C. Schumacher, J. Horn, Stäckel and Galle retain their original authorship. The cited Italian work is by Joseph Piazzi; the cited historical German translation is by Johann Heinrich Westphal. No translation of this historical text is supplied here. Source leaves 2, 6, 493, 494 and 617 were added on 9 December 2026. They were AI-transcribed by Claude Opus 5.5 at effort xhigh (Message Batches API, 8 December 2026) and compared line by line with the Göttingen scan, corrected and typeset by Claude Opus 5.5 at effort max (9 December 2026); the two diary pages were also compared with the editors’ printed transcription of the same entries in this volume. No Hong Kong or other second copy was used for these leaves. The title on leaf 2 stands in two printed frames, a heavy outer and a thin inner rule, whose right sides lie beyond the edge of the scan; the publisher’s device below the frames is cut off by the lower edge of the scan and is not reproduced. On leaf 6 the engraved portrait and the publisher’s device (a building in a double circle, without text) are images cut from the Göttingen scan at full resolution; every printed word of the page is text. The type sizes of the title lines approximate the print.

The manuscript entries on source leaf 493 retain the interlinear seriebus above a crossed word read as fractionibus (qualified; functionibus is possible), the crossed num. before cont., the crossed and restored infra with its dotted underline, the abbreviations f. gener., fact. gēn and formm., the dashes that fill the lines, the single and double stars, the Greek word \(\mathrm{E}\;\Upsilon\mathrm{PHKA}\) and applicatum. Qualified readings: the crossed word after the first fraction of 5 June, read as propria; the letters of the formula \(((n+1)a-na)a^{n-1}\), read as \(n\) with the editors (\(x\) is possible in the facsimile); Infinito (Infinitum is possible); the squares after tria, of which the first is quickly drawn; the strokes over o in Cöpi and cölo; tria or trea; the crossed word before rectangula, read as producta (puncta is possible); section. at the right edge. The entry of 9 July 1796, cancelled by dense vertical strokes, is left out: only its first words, Summa trium quadratorum continue, can be read in the facsimile, and the editors’ transcription of it (entry 17a, in the note to entry 18) is not substituted.

The manuscript entries on source leaf 494 retain the exponent \(2^n\mp1\) with the letter in parentheses read as p (it has the shape of a capital P), the three crossed words in the entry of 13 August, the double marginal bar beside that entry, the crossed tum and the divided specia-ta in the entry of 19 August, the small nes below functio, the stacked stars of the entry of 2 September and its crossed word, and the separate line vnde duas theor: aurei demonstr. deduxi. Qualified readings: the crossed words altius (alter is possible), primum (primam), pr (per) and adeo (adeoq); potestate (potestati is possible); Gött, with two points over the o (the editors print Gott[ingae]); oporteat (the ink is closer to oportiat); qui, as written (the editors print quae); 18: or 18.; the stroke after \&c, read as a solidus; superat (superant, if the mark over the word is a nasal stroke). The ink reads Numerus at the head of the entry of 6 September, where the editors print Numeros.

The publisher’s list on source leaf 617 stands in a printed frame. Its worn figures retain qualified readings: the price of Band I as 20 (the second figure keeps only its left side; 26 is possible), the year of Band VI as 1874 (1871 is possible), the price of Band VIII as 24 (21 is possible) and the raised mark after Theorie des Mondes as the top of a closing parenthesis. The forms Nachtrage, Storungen and UBER without umlaut and the unclosed parenthesis after VIII are retained as printed.

Historical spellings, wording, formulas and punctuation are retained without mathematical correction. In Schlesinger's quotation on printed page 4, the source visibly spaces the words as ``gegebe nhat''; that spacing is preserved without asserting the printer's intention. The second denominator series in I [4] has two terminal dots; its neighbouring series have three. In II [1], the small numerator coefficient is read as $1/8$ and the power as $4$ from the enlarged printed contours; the denominator retains $(l2)(l3)(l4)(l5)$. Modern fonts, including the bold representation of two historical blackletter inscriptions, spacing and reflow do not reproduce the identity or dimensions of historical type. All text, formulas, tables, rules and diagrams are editable LaTeX; no source-page images form this edition's body.

In the quadratic-residue notes, the repeated final factor in I [1] and the differing exponent parentheses on printed page 31 are retained. The notation in group II uses two fraction bars. On printed page 30, three small exponent contours are represented as $u$ where they differ from neighbouring $\mu$ forms; their original printing intent, including the possibility of defective type, remains uncertain. The historical notes and corrections are retained in their original positions.

In group VI, blank index cells, repeated entries and the printed signs are preserved. Detached horizontal ink on printed page 44 and small tails on certain final digits are not confidently separate mathematical signs. The lattice diagram is an editable drawing of the observed point pattern, lines and labels; its regular spacing and stroke widths do not reproduce the irregularities of the printed impression.

In group VIII, both small displayed exponents of $i$ are represented by $\rho$, although the surrounding historical prose mentions $\rho$ and $\rho'$. A distinct raised prime is not visible in the second contour; the original printing intent remains uncertain. The intensor diagrams and the $A/B$ diagram preserve the observed labels and connections in editable drawings. Group X retains the printed numerical pairs without recomputation, the nested brackets, the literal $[b]$, the underbrace and its term in their observed positions, and the crossed four-circle reference mark. Its two wide tables are reflowed in successive groups of columns. Detached ink is not treated as additional mathematical content.

In group XI, the Göttingen scan does not show a closing parenthesis after the exponent expression $\tfrac12(a+A-2$ on printed page 69; the HKUST scan shows it. The body retains the Göttingen reading without asserting the original printing intent. Group XII retains the historical French spellings, the example list ending in 94, the literal numerical equalities, the raised zero in $7^0\,6'$, the omission points and Gauss’s quoted corrections. No arithmetic has been substituted for the printed numbers.

The notes on forms preserve the open square and triangle symbols, the numerical decompositions, matrix entries, blank cells and unbarred roots. In group II, both displayed substitutions for $f$ and $g$ have positive signs in the source. The historical discussion of the depression method is Bachmann’s commentary. The forms in group V retain the differing primed factors and repeated products as printed.

The algebra correspondence retains its underlining, letterspacing, omission points and unbarred roots. The crossed-stroke sign in Pfaff’s reference to Newton is represented by \# without expanding the historical abbreviation. The letters and their historical editorial notes retain their distinct authorship.

The circle-division notes retain the two empty root-expression cells, unbarred roots and nested exponents. Products printed without parentheses remain unparenthesized. The integral-shaped abbreviation is retained in the text together with the historical explanation.

The seventeen-sided-polygon construction is an editable drawing of the printed lines, arcs and labels. Its stroke dimensions represent the observed construction without claiming historical printing identity. The letters and the editor’s quoted account of Huguenin retain their distinct authorship.

The power-sum formulas retain their printed coefficients and signs, including the negative term involving $C$ in the general expression. The algebraic note retains the unbarred root and raised zeros. The letters retain their omission points and the historical statement that a letter’s ending is missing. Loewy’s discussion is historical editorial commentary; its quoted wording, inequalities and open question remain part of the original text.

The \textit{Exercitationes} retain their recursive coefficient notation, unbarred roots, unparenthesized products and literal omission points. The three unlabelled figures are editable drawings of the observed strokes and connections. In the product on printed page 144, the Göttingen scan lacks the opening parenthesis visible in the HKUST copy; the principal reading is retained. A detached mark between the plus-minus sign and the number on printed page 142 has a low contour in the principal and an extended vertical contour in the counterpart; it is not confidently a separate mathematical sign. Small coefficient digits touching fraction bars remain qualified by their enlarged contours. Klein’s attribution correction and Schlesinger’s remarks are historical editorial writing, not AI-authored commentary.

The early lemniscatic notes preserve the unbarred roots, blank numerical cells and intermediate values. In entry [3], the small exponent has an upper 2 and an ink-filled lower contour read as 3; the representation $2/3$ remains qualified by those contours. In entry [4], the Göttingen scan lacks a closing parenthesis visible in the HKUST copy, whose thin column rules are also absent from the principal. Entry [7] lacks a visible opening bracket before its page locator in the principal. Its third right-hand root contains two adjacent stacked digit columns, 2 over 2 and 4 over 5, with an interruption between their horizontal strokes; the positions are retained without assigning a multiplication meaning or resolving the original compositorial intent. Schlesinger’s historical corrections remain in his remarks and footnotes.

In subsection II, the cubic contours in entry [1] vary from open to ink-filled and 8-like; 3 is a qualified reading, including the exponent on 1,766. The printed 0,8 is retained without recomputation. The two initial product rows in entry [2] have no intervening fraction bar. The historical corrections to the coefficients of $x^{12}$ remain in their footnotes, without replacement of the earlier formulas. The numerical stacks retain their omitted signs and blank cells; entry [9] retains the closing square bracket after the decimal prefix $0,$. Entry [8] has no visible opening bracket before S. 67; its repeated $\lambda\lambda$ exponent is retained. The roots are unbarred where printed without an overbar; the root in the historical footnote defining $\varpi$ has an overbar. Detached ink is not assigned an additional linguistic meaning.

Subsection III preserves the coefficient arrays, blank positions, three hollow squares, repeated index factors and literal numerical calculations. The lemniscate diagram is an editable drawing with two crossing lobes and four transverse marks. Its geometry and stroke dimensions represent the observed figure without claiming identity with the printed strokes. The small denominator in the exponent $1/4$ in entry [7] is ink-filled in the principal and clearer in the counterpart; the small fourth-power contours retain this qualification. Historical editorial corrections remain in Schlesinger’s remarks and footnotes.

Subsection IV retains the incomplete expressions, absent signs, unlabelled numerical values and differing uses of $\pi$ and $\varpi$. The powers omitted from two coefficient numerators remain absent; Schlesinger’s discussion is retained as historical commentary. Small fourth-power contours are ink-filled in the principal and clearer in the counterpart. The HKUST copy has a gathering mark 22-star on printed page 171 that is not visible in the principal.

The arithmetic-geometric-mean notes preserve the exponent shaped as $u$, the stars and blank terms, the differing root bars, leading and trailing primes, the overbar over $1+\nu$, and the unmatched closing brace in II [40]. The three small cubic powers in II [7]–[9] include ink-filled and 8-like contours; 3 remains a qualified reading. The small fourth powers and fractional exponents retain their observed positions. The Göttingen page references S. 48 and S. 56 have only low fragments before S.; the complete opening brackets visible in the HKUST copy are not supplied in the principal body. S. 83 lacks a visible opening bracket in both copies. Detached marks are not assigned additional mathematical or linguistic meaning. The printed numbers and the two historical manuscript-variant footnotes remain without recomputation or correction.

Subsections III–IV retain the unclosed parentheses, the absence of a terminal equality after the first Hinc expression, the ten literal points before (1), the unbarred fourth root, the repeated label [24], and the absent [23]. The printed denominators 36384 and 8024 and the entry 0,8472130.8 are retained. In IV [6], the principal has a gap between the final denominator factors 16 and 20 where HKUST shows a point; no point is supplied. The second exponent in the initial definition of $t$ on printed page 192 has a 6-like contour in the principal and a closed 8 in HKUST; 8 is retained as a qualified reading. Small cubic contours elsewhere include ink-filled forms. The final preceding identity has a square on its first coefficient, while the following proof begins with a cube. The triangular figure retains its lines, hatching and five labels as editable geometry; modern stroke dimensions do not claim historical type identity.

Subsection V retains the fourteen entries, the unclosed source citation and the unmatched brackets, the separate leading primes, the differing barred and unbarred roots, and the literal numerical omission points. On printed page 197, the period notation has two separate serif vertical strokes without a connecting top bar in both scans; it is represented by $\mathrm{II}$ without identifying its intended mathematical role. The low point after $\mu$ in the opening differential has no assigned multiplication meaning. In [16], the first inner closing parenthesis survives as a low fragment; its following outer parenthesis and terminal period are retained. HKUST has a comma at that terminal position. Formula [17] retains its final $\sin\varphi$ and its differing bracket position. The historical two-row calculation and both manuscript-variant footnotes retain their printed signs.

The small cubic and fifth-power contours in V include ink-filled forms. In the final $W\varphi$ product, the last two displayed denominators are represented as $a^3$; the final principal contour supports a qualified 3 reading, whereas the HKUST contour resembles 5. The differing numerator powers and the two positive exponential powers in [13] remain unchanged. These qualified glyph readings do not establish the original printing intent. Detached ink and damaged parenthesis fragments are not assigned additional primes or operators. The two scans and modern reflow do not establish historical type identity.

Subsection VI retains $M(xy)$ without a supplied comma and the unchanged derivative numerators where the denominators carry primes. Its final differential expression has two stacked rows without a joining sign or fraction bar; the unfinished parentheses remain unfinished. The damaged closing parenthesis in the first differentiation formula is complete in the HKUST copy. Detached low ink beneath the first $dx$ is not confidently linguistic. Subsection VII retains the nested unbarred roots, the terminal minus after $2ff'$, the term $zz^{9/2}$ and the distinct differential notations. The small fourth power on $b$ in the $2ff'$ expression is ink-filled in both scans; 4 is a qualified reading. Several small cubic contours, including the denominator $f^3$, are also ink-filled or 8-like; 3 remains a qualified reading. The original printing intent is not established by these representations.

Subsection VIII retains the two leading primes in the opening recurrence and the denominator $4x$ in [4]. The first sine-root series on printed page 215 has two visible omission points in its denominator in the principal scan; the HKUST copy has a faint third middle point. Its small numerator exponent 9 is ink-filled and 3-like in the principal, and clearer in HKUST. Small cubic contours also include ink-filled forms. On printed page 216, the first numerator root lacks an opening parenthesis while retaining its closing parenthesis in both scans. The main expression and its historical manuscript-variant footnote retain their differing signs. The footnote's raised terminal point has no multiplication meaning. Detached marks beside the $x^4$ expression and [5] are not confidently additional linguistic or mathematical content. Damaged title and citation brackets retain the forms supported by the counterpart; qualified glyph readings do not establish original printing intent.

Subsection IX, entries [1]–[9], retains the literal numerical tables and their blank cells, the appended half-fractions, the descending six-fraction staircase and the different root bars. The short horizontal stroke above the leading zero of $0{,}2100421$ on printed page 219 is represented by an overbar; it is absent from the HKUST copy, and no negative-value interpretation or original printing intention is asserted. The small cubic contours in the proof and its historical manuscript-variant footnote include ink-filled and 8-like forms; 3 remains a qualified reading. The bracketed exponent $[-1]$, the final root $\surd(\delta+\gamma M)$ and the repeated $A''A''$ remain as printed. Raised terminal points carry no multiplication meaning. Detached ink is not assigned additional mathematical content. The historical editor's footnote and manuscript citations retain their original authorship.

The concluding entries of subsection IX retain the unbarred roots, the literal bracketed tangent operators, the repeated factors and the differing coefficient groupings in the ellipse formulas. The numerical examples and omission points are transcribed as printed. Raised punctuation has no multiplication meaning. The closing rule after printed page 231 in the HKUST copy is absent from the principal and is not supplied in its body. Detached ink above the first quotient on that page is not assigned additional mathematical content.

In the analysis correspondence, the omission points, differing coefficient forms and Pfaff’s historical correction footnote are retained. The second letter’s left-margin losses in the Göttingen scan are supplied by the HKUST copy. A detached mark after the comma following “verliehren” is absent from that copy and is not confidently linguistic. The four root indices at the start of printed page 237 retain their short underlying strokes; the radicands have no overbars. Raised terminal punctuation has no multiplication meaning.

In the letter to Bessel of 3 September 1805, the fourth defining fraction retains the small denominator power read as $f^3$; its closed contour leaves the original printing intent uncertain. Weak closing-parenthesis contours in the first continued fraction are supported by the clearer HKUST copy. The bold coefficients and letters correspond to the red manuscript characters identified by the historical footnote. The printed May date in the 1808 letter and its historical April correction remain separate, as do the body’s $xx+uu=1$ and the footnote’s manuscript reading $xx+yy=1$.

The four-section historical outline retains the repeated equation number (8), the square on $c$ in (4), the second $k^2$ term in (19), and $x^{10}$ in (35). The unequal signs have vertical strokes. The weak closing parentheses in (29) and after the references to (33) and (12a) are supported by the HKUST copy. The eighth point of the last omission row in (5)$\prime$ is raised in both scans; its position supplies no additional operator. Detached ink is not assigned mathematical or linguistic content.

The explanation of subsection I retains the gamma-function argument $8/6$, the repeated $xx$, the starred epsilon exponents and the positive fourth-power term in the long footnote. Its two unstarred constants are epsilon, distinct from the Latin $e$ in the gamma-function formulas. The Nielsen reference reads ``l. (1)'' in both copies; no preceding letter is supplied. Small cubic contours and damaged parentheses retain qualified glyph identity. The period after 365, visible in the HKUST copy but absent from the principal, is not supplied. Detached ink has no assigned linguistic or mathematical meaning.

The explanation of subsection II retains $663$, $41/16048$, the reference to III, page 261, and the absent factor $a$ in the second term of the displayed formula for $q$. The two-prime reference on printed page 265 and the missing closing parenthesis after the reference on printed page 264 are preserved. Bold and italic $L$ and $M$ follow the historical editor’s explicit distinctions. The faint numerator $9$ in the coefficient for beta and weak parenthesis contours retain qualified glyph identity; the second scan supplies the closing parenthesis in the denominator of $[29]'$. Detached ink is not assigned extra mathematical meaning.

In the explanation of subsection III, the principal reference to page 149, article [8.], has a damaged closing square bracket and no visible outer closing parenthesis before the comma; the latter, visible in the HKUST copy, is not supplied. Weak parentheses elsewhere retain their qualified readings from the two copies. Both unbarred roots, the overbar on $c$ and the exponent $2\pi i/\log2$ are preserved.

In the explanation of subsection IV, the principal Euler series has two visible points in each of two omission runs, where the HKUST copy has three. The principal lacks a visible opening square bracket at the K-prime note marker and an opening parenthesis before the page-188 reference; the closing forms remain. In the first series of the faculty-prize note, the principal has a gap between the numerator factors 3 and 5, where HKUST has a point. These fuller counterpart forms are not supplied. The damaged beta, small cubic exponents and broken punctuation elsewhere retain qualified readings. The date 14. Dezember 1798 and the historical editor’s numerical corrections remain as printed. Fraktur and italic z remain distinct.

In the explanation of subsection V, the principal first theta-series argument has no visible parentheses; the second lacks its opening parenthesis and argument separator. The fourth series has a gap where the HKUST copy shows a minus, and the last W relation lacks a closing argument parenthesis. The principal also omits the separator in the first doubled-argument expression in the following prose. These gaps are retained. In the cited title on printed page 277, the principal reads \textit{Summa io}; the fuller t contour in HKUST is not supplied. Broken parentheses, small powers and the low closing-parenthesis fragment in the squared Q expression retain qualified identities. The differing signs in the exponential denominators, barred and unbarred roots, and historical corrections remain unchanged.

The explanation of subsections VI–VII retains the repeated products, all prime strokes, the two terminal points in its heading and the decimal $0{,}1660958116$. The weak closing-parenthesis contours in the reciprocal-mean formulas remain qualified. Detached ink near the derivative is not assigned a new symbol. The historical editor’s correction remains in its original discussion.

The explanation of subsection VIII retains the identical lower indices 01 in the numerator and denominator of its relation $[5]^{\prime\prime}$. The absent opening parenthesis before \textit{vergl.}, the missing closing parenthesis in the first theta argument of $[5]^{\prime}$, the missing opening parenthesis in its second theta argument, and the absent argument separator in the first right-hand theta expression on printed page 280 are retained. Other weak parenthesis and exponent contours have qualified readings; fuller forms in the comparison scan do not replace the principal readings. Incidental detached ink is not assigned additional symbols.

The explanation of subsection IX distinguishes Fraktur and italic $M$, and upright and italic $a,b$. It retains $b=1-a$, both occurrences of $a^{\prime\prime}$ in the final four-relation note, the repeated factors and the printed positions of the squares after $T^{\prime\prime}$. The inline root on printed page 282 and the root in the integral of the following note have no overbars; the former has no opening parenthesis. The damaged numerator letter in the third relation of that note is read as $b^{\prime}$ with qualified confidence: both scans show an open lower contour and a taller left stroke, and the surrounding notation supports the reading without establishing the original printing intent. Weak parentheses elsewhere remain qualified. The two raised terminal points carry no multiplication meaning.

The correspondence commentary retains the historical correction of Pfaff’s coefficients, all repeated factors and indices, the spelling \textit{angentium} in the Latin title, and the unaccented Greek quotation. The low points in the denominators and the raised terminal punctuation are retained in their respective positions; the latter has no multiplication meaning. The letter quotation and the continuing historical note retain their complete wording.

In the transcendental-function notes, entry [1] retains the missing opening parenthesis in the left exponent of [1] on printed page 288, the differing manuscript variants in the historical notes, and the second note marker without a closing parenthesis. On printed page 289, the small denominator glyph following $1+$ is represented as $\xi^{\prime}$: both scans show short horizontal contours and a descending lower stroke, distinct from the neighbouring $\mu$ forms. Its glyph identity and original printing intent remain qualified; contextual expectation does not replace the printed contour. The unbarred roots, repeated factors and positions of the squares are retained. The raised terminal point has no multiplication meaning.

In entry [2], the third numerator of $P$ begins with a qualified reading $x^{2n}$, and the first expansion of $R$ has the denominator exponent $n-2$. The repeated products and visible gaps between factors are preserved. In entry [3], a gap in the principal denominator on printed page 292 is retained without supplying the minus visible in the comparison copy. Small powers and damaged parentheses have qualified readings.

The heavier function brackets in entry [4] follow the distinction stated in the historical footnote. Its weak parenthesis contours retain qualified readings. The crescent-shaped reference marks in entries [4]–[5] are editable outlines representing the observed form without assigning an astronomical meaning or reproducing historical type. Entry [5] retains the final $y^9$, distinct from the preceding $x^9$ terms, and the historical note's manuscript exponent $9/2$ remains separate from the printed formula's $9/4$. Literal omission points, repeated factors and differing signs are preserved without recomputation.

Entries [6]–[9] preserve the observed repeated factors and differing series signs. The principal copy has incomplete parentheses in the product fraction of entry [6] and lacks an opening parenthesis in the denominator of entry [7]; the fuller forms in the comparison copy are not supplied. Other visible parenthesis fragments retain qualified readings. Entry [6] has two separated omission points at the end of its opening display, where the comparison copy has an additional faint point. The small eighth-power exponents in entry [9] retain the reading $1/8$ from both enlarged witnesses. Its historical manuscript-variant note has three visible points in the principal copy and four in the comparison copy. The unbarred root and the raised terminal punctuation are retained; the latter has no multiplication meaning. These forms are transcribed without recomputing the identities.

Entry [10] retains two absent opening parentheses in the principal product on printed page 297. Its small exponent in the second factor has the qualified reading $12$ in the principal, against $13$ in the comparison copy. The historical note on printed page 298 retains its two rows of factors without introducing fraction bars or parentheses. Its $1-x^{10}$ and the identity’s quarter-power exponent $25/4$ follow the enlarged sources. The historical notes and their different markers remain separate from the body formulas.

Entry [11] preserves the two-row arrangements inside the braces, the repeated-letter products, the different squared and cubed bracket factors, and the literal five-point leaders. Its small exponent in the $t$ expansion reads $52$ in both enlarged copies. The comparison copy’s 38-star footer is absent from the principal and is not inserted into its body. Worn parenthesis contours remain qualified; modern reflow does not reproduce the original type.

Entry [12] retains $x^{87}$ in the printed formula and the historical note reporting $x^{67}$ in the manuscript. In the second expansion after “Nun ist ferner”, the principal has a gap followed by two visible points after $x^{24}$; the comparison copy also shows a faint preceding point. The principal’s visible sequence is retained. The two-row arrangements, repeated-letter factors and different powers of bracketed expressions remain as printed.

Entry [13] preserves the nine unbarred root signs, their indices, the repeated-letter factors and the printed numerical values. Its five parallel calculation blocks are arranged in two groups, with the original numerical sequences, blank positions and rules retained. The small parameter typeform is represented by $\alpha$; a closely similar italic $a$ remains a qualified alternative. The distinct flat-topped glyph in $\pi/\varpi$ is kept distinct from $\omega$. Raised terminal points carry no multiplication meaning. Both historical notes, including the note printed below entry [14]’s opening, belong to entry [13].

Entry [14] retains the final $y^6$ denominator in its opening product, repeated-letter factors, seven unbarred roots and the three distinct historical notes. The damaged exponent in $(1+\varepsilon^3)n$ on printed page 305 is read as $3$, supported by the clearer HKUST copy. The opening parenthesis before $\varepsilon+\varepsilon^4$ in that page’s final left member is not established in the principal image and is left absent; the HKUST copy shows it. In the final historical note, the square-root bar covers both $q/p$ and $P/Q$. The separate omission line contains twelve literal points. Raised terminal points carry no multiplication meaning.

Entry [15] preserves $48b^4$ in the coefficient of $[B]$ and the repeated-letter products. In the definition of $B$, the principal image shows one omission point in the numerator and two in the denominator; the HKUST copy shows three in each position. Only the visible principal points are represented. The fragmented exponent $6$ in the second polynomial is supported by the clearer HKUST copy. These differences do not imply a mathematical emendation.

Entry [16] retains both printed $T^3$ terms, including $6ttT^3$, without changing the displayed polynomial to agree with the following factored expression. Its two fourth roots have no overbars; the printed positions of the tangent and sine powers, the repeated products and the equation label are retained.

Subsection II retains the printed $9/2$ exponent in the opening series for $R$, the differing coefficient signs, the historical question mark and four unbarred roots. On printed page 308 the Göttingen scan shows two omission points where the HKUST scan shows three, and no visible period before the citation’s closing bracket where HKUST has one; the body follows the Göttingen impression. Two damaged exponent numerators are represented as $25$ with support from the second scan, without asserting the printing intent of the weakened contours.

In subsection III the manuscript-deletion markers and the historical note remain with the text. The editable circle drawings retain intersection and containment, including the smaller circle’s displacement within the larger one. The coefficient series retain their unfinished parentheses and omission stars. The Göttingen impression shows a low round point after $16786k^{10}$ which is absent from HKUST; it is retained without multiplication meaning or certainty about printing intent. The damaged parenthesis in the definition of $k$ and several small power contours are read with the second scan. The first manuscript-page reference retains the Göttingen form [S 172].

Entry III [4] retains both plus signs at the historical line join in the formula for $\log t$, the unfinished parentheses and terminal signs in the coefficient series, and the star above the omission points. The final $\log t$ series has two visible omission points in the Göttingen impression and three in HKUST; the body retains two. The final $u^9$ in the preceding series has a damaged principal contour corroborated by the second scan. The dated manuscript annotation and its historical footnote remain unchanged.

Entry III [5] retains the positive initial $u/U$ in the logarithm series and the later negative cosine terms. The printed $B^{\prime\prime\prime}\cos3E$ in [11] remains distinct from the sine term in [10]. The trailing plus sign, $2/2$, repeated-letter products and historical note are retained without mathematical correction. Small cubic powers and a fragmented parenthesis retain their qualified readings from the two scans; detached ink is not supplied as additional content.

Entry III [6] preserves both $1/8$ factors in the summation exponents, the repeated-letter products and the three unbarred roots. The first denominator in [18] has no closing parenthesis before its second root; the damaged remaining parentheses retain their observed positions. The small parameter is represented by $\alpha$; a closely resembling italic $a$ remains a qualified alternative. The fragmented opening bracket of S. 224 and the small powers retain their source qualifications. The historical \textit{bedarf Berichtigung} annotation and its footnote remain alongside the printed formula, without retrospective alteration.

Entry III [7] retains the differing signs and repeated factors in its expressions for $B$, including the positive initial term of $B/A^3$. The small cubic contours and the final digit of the exponent $13$ are ink-filled in the two scans; the reading retains its qualification. The obscured final letter of \textit{einfach} in the Göttingen copy is legible in HKUST. The historical annotation and manuscript-variant note retain their authorship and wording.

Entry III [8] retains its revised formulas and both historical notes, including the editor’s statement about the integral sign absent from the manuscript. The signs, repeated factors, unbarred roots and differing products remain as printed; the historical corrections are not applied retrospectively to preceding entries. Small ink-filled cubic contours retain the earlier qualification.

The historical commentary retains the page range 436--415 in its note about Hattendorff’s copy. Its account of manuscript comparison belongs to the historical editor. In the first theta-function expression for $P(x,y)$ on printed page 321, the argument divider has a short raised vertical contour; an editable stroke preserves that position without extending it or identifying it as a prime. The later expressions have full-height dividers.

The commentary on printed page 324 retains the ratio $P/Q$ beside the theta ratio with indices $00/10$, and its differing asterisk counts in the text and footnote. On printed page 325, the inner parenthesis in $(r(\lambda))^2$ is a qualified reading of a fragmentary principal contour, supported by the other scan. The first theta argument divider has only a short low vertical contour. The following numerator in the definition of $k$ has no established divider in the principal; the other scan shows a broken bar. The final integral retains the absent opening parenthesis before $1-\tau^2$. These readings are not algebraic emendations.

The continued-fraction notes preserve repeated products and the printed coefficient $5\mathord{.}10\mathord{.}12$ in $T$. The historical footnote gives $\frac59s^4$ within the last term, whereas the body has $\frac39s^6$. On printed page 328, two principal ellipses show only two separated points, and one denominator has $13\ 15$ without a visible product point. The other scan shows a third point in the final left-hand series. The detached horizontal segment at the start of the first continued-fraction rule is treated as part of the interrupted rule; its printing intent remains qualified.

In article [3.], the third nonconstant coefficient of $Q$ retains the $2$-shaped numerator digit visible in both scans. Its exact printing intent remains qualified; the surrounding pattern has not been substituted. Product points absent in the principal are left absent, including gaps within several coefficient strings and the theorem in article [4.]. The other scan supplies clearer points in several of those positions. The transformation ends with two visible principal points in each continued fraction, whereas the other scan has three. Both roots in article [3.] have no overbar.

\par The historical remarks on printed pages 330–331 retain the word form ``autet'' without a supplied initial letter. In the first $G$ expression, the Göttingen scan has no punctuation between $2$ and $\frac{13}{2}$; the comparison copy shows a low point at that position. The closing parenthesis of the inline $F$ expression on printed page 331 is a qualified reading of its surviving upper and lower fragments, supported by the second scan. The three terminal points after the four division relations include a weak final contour. The comparison copy’s 42-star gathering mark is absent from the Göttingen impression and is not inserted into its body.

\par In section II, articles [1]–[3], damaged braces and parentheses are retained as qualified readings, supported where legible by the comparison copy. Two small cubic exponents on printed page 333 are ink-filled; their reading as $3$ remains qualified. The transformed equation retains the positive second term and the unsquared factor $16(1-t)$. The last denominator of the general continued fraction remains $C.C+\gamma$. The specialized fraction has four diagonal omission points and two separated points in the principal right-hand denominator; the comparison copy has three in the latter position. A detached segment aligned with a fraction rule is not assigned an additional operator meaning. The complete historical transformation note is retained.

\par Article [4] preserves the printed numerical values and their historical qualification. Several small denominators in the $F$ arguments touch the fraction bars and have $3$-like contours in the Göttingen scan; the reading as $5$ is qualified, with clearer corresponding stems in the comparison copy. The three cubic denominator exponents in $\Lambda^{\prime\prime\prime}z$ are heavily inked and remain qualified. In the fourth-order term on printed page 335, the first denominator has no established opening parenthesis in the principal and is retained as $z+1)^4$; the comparison copy has the opening parenthesis. Thirteen literal omission points follow the expansion. Detached spots and a protrusion adjoining a parenthesis are not assigned additional mathematical meanings.

\par Article [5] retains the printed calculation stacks, blank digit positions and differing numerical endings, including $93424$, $94762$ and $94586$. No values have been recalculated. The bracket in the opening $2\log_{10}e$ line closes immediately after $0,$. The roots have no overbars, including the fourth root of $8$. The integral denominator’s opening parenthesis is a qualified reading of its broken principal contour, supported by the comparison copy. Interrupted calculation rules are represented as rules; their detached segments receive no additional operator meaning. The nine-row numerical table retains the row labelled only $0{,}75$, the final $564$ in the first row, and eighteen omission points.

\par The historical remarks to section II preserve the first reference $[3]$ without a terminal point, the later $[3.]$, the reference to article $[4.]$ for the generalization, and »Zur der Formel«. The principal has no visible point after »vergl« before »oben S.~145«; the comparison copy has one. The fourth root carries an overbar; the square root of $\pi$ does not. The incomplete gathering siglum is represented by its two visible diagonal strokes, without assigning a separate letter identity. Their modern geometry does not reproduce the historical type.

\par Section III begins with the printed repeated products, four terminal omission points and the nine numbered relations. The first coefficient numerator on printed page 339 remains $\alpha+r.\beta+r$ without added parentheses; the later two occurrences of $x-xx$ remain unchanged. The point after $(\alpha+r)/\alpha$ is raised and has no multiplication meaning. The damaged closing parenthesis in the initial derivative fraction and the opening parenthesis before $\alpha+r$ in the combined coefficient remain qualified readings of the contours in both copies. The historical wording, including »Hingegen werden sich«, »Werthe« and »seyn«, is retained.

\par Article [2] retains the six-row coefficient table and its three blank coefficient cells. In the fourth row, the right-hand numerator begins $Cr+\alpha)$: neither copy supplies an opening parenthesis between $C$ and $r$. The denominator retains the qualified, partly broken opening parenthesis in $\alpha(r+\gamma)$. Equation (26) has a prime on both occurrences of $F$ in both copies; both are retained. The repeated $\gamma\gamma$ in (13), $x-xx$ and the order $\beta+\alpha$ in (23) and (24) remain unchanged. Fragmentary parentheses elsewhere are read from their surviving curved strokes and the corresponding positions in the other copy; their exact printing condition remains uncertain. Detached spots beside the equations and the counterpart table are not assigned additional mathematical meaning. The complete starred historical note and its literal opening bracket followed by a comma are retained.

\par Article [3] retains the four differential equations for $P$ and $Q$, the leading minus in the differential quotient, the exponent $-\gamma$, the repeated factors in the product for $A$ and the printed positive value $1/\pi$. The two omission groups contain three points each. The terminal point after $1/\pi$ is raised near the fraction bar and has no multiplication meaning. The final series keeps its unparenthesized repeated factors and both literal denominator products. The partly broken inner parenthesis in the first equation for $P$ and the final small $\beta$ retain their qualified contour readings; the other copy provides corresponding curves and the lower part of $\beta$. The detached mark below »allgemein« in the principal and the counterpart spot below the product are not additional punctuation.

\par Article [4] retains the three distinct continued-fraction endings: equation (39) ends with a denominator $1-\mathrm{etc.}$; equation (40) places »etc.« below the last coefficient without another fraction bar; equation (41) places it after the last $x$. The products retain their unparenthesized factors and low points, and equation (41) keeps $xx$ beside $x^3$. The partly broken argument parentheses in the principal are read with the corresponding curves in the other copy; their upper fragments are not additional primes. The historical bracketed footnote and its separate equation remain part of the text.

\par Article [5] retains the unbarred root, the four literal coefficient series, $ff$ beside $f^2$, $A^{(0)}$ beside $A^0$, and the Roman index IV. No equation label (42) is visible beside the four series in either copy, and none is supplied. The point above the comma after $fA^{(\gamma-1)}$ in the principal is represented by a semicolon-shaped pair; the other copy shows a comma alone. This preserves the principal contour without settling its printing intent. The continued fraction (46) ends with the printed $1+\mathrm{etc.}$. Both bracketed historical notes and the X 1./44 signature remain in the text.

\par Article [6] retains eleven unbarred roots, the expressions $\operatorname{tang}\theta^2$ and $\cos\theta^2$, the repeated products $\xi\xi$, $\zeta\zeta$, $\xi^\prime\xi^\prime$ and $ff$, and the Roman indices I, II, IX and X. The two numerical continued fractions retain their distinct coefficients and endings. The reference (42) remains as printed. The closing historical note gives the angle with a raised zero and one prime stroke; its manuscript calculation is not supplied by the printed passage.

\par Article [7] distinguishes the Fraktur constants $\mathfrak{A},\mathfrak{B}$ and their primes from italic $A,B$, and retains the repeated products $xx$, $tt$ and $\mu\mu$. Its three raised terminal points are punctuation without multiplication meaning. The partly broken digit in $2\mu$ and weakened parentheses retain qualified readings from both scans; the short parenthesis fragments beside $F$ are not represented as extra primes. The bracketed label [31a], the letterspacing of \textls[120]{erstlich} and \textls[120]{Zweitens}, and the historical note concerning later additions remain in the text.

\par Article [8] retains the six Roman labels, the repeated $xx$, the six unbarred roots and the two occurrences of $\mathfrak{A}$ in relation V. Relation IV has a point at the end of its first line and another at the beginning of the continuation in both scans; both positions are preserved. Its exponent $\gamma-\beta-1$ and final parameter $i+\gamma$ remain unchanged. The definition of $\Pi z$ retains the integral without displayed limits and gives its limits in the prose; the product has three literal omission points after 4. Weak parenthesis contours remain qualified readings of the two scans.

\par Article [9] retains the three coefficient rows, the repeated $xx$, the unreduced fractions $2/2$ and $2/3$, and the three primes in the expression for $R$. Its factor sequences and low product points are preserved without added grouping parentheses. The points after the first definitions of $A$ and $B$ are raised punctuation without multiplication meaning. Small fraction digits and thin parenthesis contours remain qualified readings of the scans.

\par Article [10] uses Latin $a$ and retains its five relations for $\Pi a$, including the three-point omission sequences, the product points, the three primes and the bracketed second condition $[\text{pro }f=\infty]$. The derivative expansion has no terminal punctuation after that bracket. The final operator is printed as cotang; the closing rule precedes the historical remarks.

\par Schlesinger’s historical remarks retain their three paragraphs, both bibliographical notes, the signature and the printed references. After \emph{dürften}, the principal scan has a comma-shaped mark; the counterpart has an additional upper point. After the reference S. 221, a period is visible in the counterpart but absent from the principal image. The text follows the principal at both positions without asserting the original printing intent. The root in $b_1=\sqrt{ab}$ has a bar. Detached ink below an equality, near a parameter and in the margins is not treated as an additional mathematical sign. The historical editorial discussion is preserved without using it to alter Gauss’s text.

\par The opening of section IV retains the bracketed title, the May 1809 source description and the first two articles. In the principal image, points are absent within the spaced abbreviation $\text{u s w}$ and after 1809 in the source description, and between the first two factors of the second series numerator; corresponding points are visible in the other scan. The principal’s visible spacing is retained. Both copies have a low point after $\alpha+1$ in the first relation’s final $F$ expression; it is preserved without an assigned multiplication meaning. The coefficient display contains nineteen literal omission points, and its two shorter omissions contain three points each. Repeated $ff$, all indices, the bracketed word [zweite], the historical note and the raised-star printer’s signature remain unchanged. Broken parenthesis contours and the last digit of the reference S. 289 remain qualified readings of the two scans.

\par Article 3 retains the bracketed denominator $n[+1]$, three omission points and a terminal point after the opening minus sign, the complete sixth-power expansion and its unparenthesized factors. The final bracketed factor $[{.}\,f^6]$ and the absence of a product point between the two denominator $\Pi$ factors are preserved. Thin or interrupted parenthesis contours remain qualified by comparison of the two scans. The historical footnote’s raised terminal point has no assigned multiplication meaning. Modern line breaks do not reproduce the historical layout.

\par Article 4 retains the printed unbalanced parenthesis sequence $((\alpha+1)(\beta+1)-(\gamma+1)\delta+1))$, visible in both scans; no opening parenthesis is supplied before $\delta+1$. The repeated products $xx$ and $tt$, the $ddP$ numerators and the squared $x$ and $t$ in the differential denominators remain unchanged. The final raised terminal point is punctuation without an assigned multiplication meaning. A detached mark beside the other scan’s first second-derivative fraction is not treated as an additional operator.

\par Article 5 preserves the two three-point omissions in the quotient for $S$ and the two five-point omissions between $d$, $g$ and $p$, without supplying signs. Its two paragraphs, the four displayed sign comparisons, the three-line prose list and the bracketed manuscript note remain distinct. Historical spellings, including allemahl, nehmlich, Summirung and nachweiset, are retained.

\par Article 6 retains $1-\theta$ in the displayed $B_\mu$ expression and $1+\theta$ in the following inline $F$ expression, as printed in both copies. The indices in the two occurrences of $b_{\mu+1}$ are represented in lowered type; their thin contours and shallow historical lowering remain qualified by the enlarged scans. The principal image has a gap between the first two numerator factors $k\ k-1$ in the concluding series, where the other copy shows a point; the principal reading is retained. Schlesinger’s complete signed remark, its historical dating statements and its citations remain part of the historical text.

\par In the letter to Bessel of 21 October 1810, no period is supplied after ``wie Sie, where both scans show a gap. The staggered series retain their trailing signs, repeated letter products, braces and all omission points. The small cubic exponents follow the principal contours; the other scan has closed, eight-like forms in some positions, especially the final inline denominator. These glyph readings remain qualified.

\par The letter to Olbers of 17 October 1811 retains ``unexplicabeln, the repeated $xx$, $ddy/dx^2$ and all literal omission points. The seventh point in the opening line is a narrow vertical contour in both scans. A small upper mark immediately before the citation’s Roman II remains uncertain and is not assigned a separate linguistic sign. The HKUST copy alone shows the footer ``X1. and ``46; these are not present on the principal leaf.

\par The letter to Bessel of 21 November 1811 retains the two raised factorial notations $a^{bIc}$ and $1^{xI1}$, with the final 1 at the same raised baseline as $xI$. The serifed separating contours are represented by italic $I$ without assigning them a multiplication meaning. Small cubic contours and closely touching fraction bars remain qualified. All historical brackets, ten notes and the distinct sine expressions are retained. The complete second scan supplies letters clipped at the principal scan’s left margin in the da Cunha and Göttingische Anzeigen notes.

\par The letter of 18 December 1811 retains the differing dagger markers, the unbarred root, the raised commas, the absent punctuation after S. 444 and after anhängt, and the printed numerical sequence with 18 above its first zero. The closing parenthesis after $1{,}0+0{,}001i$ survives as separated arcs in the principal scan and more clearly in the second scan. The historical numerical correction remains in its editorial note; it is not applied to the letter.

\par The letter to Laplace of 30 January 1812 retains its historical French spellings, bracketed insertions, continued fractions and both twenty-seven-point omission lines. The opening parenthesis before $n$ in the limiting relation survives as two separate arcs in the Göttingen scan and is clearer in the second scan; it is not an additional prime. The historical note’s differing year remains in the note without changing the letter.

\par The letter to Bessel of 5 May 1812 retains its two unbarred roots, raised zeros, numerical values and historical editorial notes. The first logarithmic series has no plus sign before etc. The Göttingen scan shows no terminal point after zeigt in the Cauchy note; the point in the second scan is not added to the principal text. The raised terminal point in the manuscript-variant note is punctuation, not multiplication.

The opening notes on series retain the bracketed equality in the title and the five differential relations, including repeated $xx$ and the Roman derivative indices IV and V. The Göttingen citation has no visible period after 46a; the second scan has one. A small low mark after the second differential relation occurs only in the second scan; no terminal point is added to the principal text. Detached ink above the first $\xi$ is not treated as an accent.

The numerical calculation on printed page 383 retains its blank digit positions and the point after 125. Article [6] has no visible period in its principal heading, although the second scan has one. Its integral quotient retains the printed colons; the raised terminal point is punctuation without multiplication meaning. The historical manuscript correction remains in its note.

Articles [7.]–[8.] retain the unbarred root signs, repeated letter products and unreduced numerical factors. The historical note to [17] preserves the point and baseline 3 following its first root sign. The entries retain their printed brackets and the date Brunsv[igae,] Oct. 16. [1797].

In Schlesinger’s commentary, the principal witness has two omission points in the Mascheroni relation and the generating series for the coefficients \(\gamma\). Its date reads “16 Oktober 1797”; the other scan has a point after 16. The missing opening parenthesis before “siehe a. a. O. S. 426)” is retained. The raised terminal point in \((\beta)\) is punctuation. The historical commentary and its mathematical assessments are Schlesinger’s.

In section II, the principal scan has a point after “unterscheidet” before “alle”, and after “vorgestellt” before “das”. The other scan shows a comma at the latter position. The printed sequence of prime numbers begins with 1. These forms and the incomplete punctuation in “u s. f.” are retained.

In article 3, the reading “wäre” uses the clearer second scan where the principal has a low fragment at r. The fourth example retains “Z B” and the absent point before the comma in “u. s. f ,” from the principal impression. The wording “eine untere Grenzen”, “folge” and “so wohl” remains as printed.

The diagram in Questions on the metaphysics of mathematics retains its sixteen open points and twenty-four connecting segments in editable form. Its drawn contours and dimensions do not reproduce the historical printed impression.

The discontinuous-function series retain the unreduced products and fractions, repeated letters and raised zeros of the source. The three elevated omission points and following lower terminal point in the second formula remain distinct from its denominator points.

The historical note after the second article on convergence states that two further manuscript articles were not printed. The present scope comprises the text of the printed edition.

The conclusion of the explanation of section VII preserves the eleven-row account of the numerical table, both paired inequality signs, the repeated factors and all printed logarithms and angle values. No values have been recalculated. The four small cosine cubes have clearer open contours in the Göttingen scan and more closed contours in the comparison copy; the reading as 3 remains qualified. The detached spot below the equation label on printed page 441 is not assigned punctuation or operator meaning.

In J. Horn’s quoted calculation on printed page 446, the opening parenthesis in $F(z)$ and the parentheses around $z^2+1$ in its denominator are interrupted or absent in the Göttingen scan and legible in the Hong Kong copy. Their transcription follows the latter witness. The distinct printed forms tang, cotang and cotg, the Fraktur $\mathfrak E$, the prime on $\Phi$, the order $\vartheta i$ and the signed integration limits are retained. The historical account and its stated comparisons with manuscripts belong to Schlesinger and the named contributors.

The five diagrams accompanying the four opening geometry notes are encoded as editable lines, curves and labels. Their incidence, seven separate interior strokes in the third group and all printed labels are retained; modern dimensions and fonts do not reproduce the original drawing or type. The repeated factors, bracketed beta and superscript comma in $\psi^{0,1}$ are retained. Detached spots beside the denominator in group II and between or below the diagrams are not established as additional linguistic or mathematical signs.

Stäckel’s historical commentary on printed pages 453–456 retains its two asterisks, literal omission points, repeated products and the placements of the powers in the Arctang and final cosine expressions. The second $BF$ formula on printed page 456 contains $\psi(\Delta,\tfrac12))$ as printed; no missing argument is supplied. The opening parentheses beside $\varphi$ on page 454 and $\psi$ on page 456 have detached upper contours in the Göttingen scan; comparison with the Hong Kong copy does not establish separate primes. The first paragraph’s interrupted opening parenthesis is legible in that copy. The alpha coefficients, including the subscripted forms in equation (14), retain the qualification attached to their close alpha/a contours. The raised point after equation (5) is terminal punctuation. Incidental strokes and specks are not assigned additional mathematical meaning. The four diagrams and the curved angle signs are editable drawings; their modern dimensions do not establish historical type identity. Stäckel’s explanations and statements about the manuscripts retain their historical authorship.

In Schumacher’s letter of 7 April 1836, several parentheses in the coordinate equations are interrupted in the Göttingen scan; the HKUST witness supports the parenthesis readings. The opening parenthesis in the first squared trigonometric denominator of \(U\) is likewise faint in Göttingen and clearer in HKUST. These are qualified readings of the printed forms. The roots have no overbars, and powers retain their positions after the trigonometric arguments.

In the letter of 13 April 1836, no punctuation is visible after “aufhellen lassen” in the Göttingen witness; the faint low point in HKUST is not supplied in the text. In the letter of 19 April, “Punct,” follows the comma visible in both witnesses; a detached upper speck in Göttingen is not treated as a semicolon.

The diary manuscript is represented by editable text, underlines, marginal strokes and continued-fraction layouts. Modern type and dimensions do not reproduce Gauss’s handwriting. The first sheet retains the raised insertion of “non,” its abbreviations and the visible endings of both series. The Göttingen witness has one clear point after the first series; the Hong Kong copy shows additional faint points. No trailing plus or ellipsis is supplied after the second series or its continued fraction. The initial letter of “septendecim,” some abbreviation points and the terminal ligatures are qualified handwritten readings. An upper fragment beside the point before 15 does not securely establish a colon; it is not assigned a second punctuation or division sign. The two three-stroke marginal marks receive no letter or operator identification. The title’s footer follows the Göttingen initials without supplied points. Incidental strokes, detached ink and differences in rule continuity are not assigned additional linguistic meaning.

The comma after “Hinsichtlich” in Klein’s preface is retained from both printed witnesses. Detached upper specks near “der Art” do not establish an additional quotation mark. Klein’s account of the earlier diary edition’s expansions, corrections and omissions, and Schlesinger’s account of the contributors, retain their historical wording and authorship. These accounts do not authorize changing the separately transcribed manuscript.

The Ceres and Pallas signs in the diary’s dated table are represented by editable curves and strokes. Modern type, stroke dimensions and formula reflow do not reproduce the historical printing. The faint closing parenthesis after c minus b in the fourth denominator of the continued fraction in the commentary to entry 7 remains a qualified reading of both witnesses. The formula printed in entry 12 and Bachmann’s later proposed correction are retained separately in their historical positions.

In the printed note containing the deleted entry 17a, the numerator exponent in \(m^2/n^2\) is congested in the Göttingen witness; the Hong Kong copy supports the reading 2. The editors’ transcription of that deleted entry remains distinct from the unresolved manuscript cancellation. The printed “applicata” and its note reporting manuscript “applicatum,” and the separate “qui” and “quae” statements, retain their historical positions. Barred and unbarred roots, the elevated “(p)” in entry 22 and the period outside “[30]” are retained.

Entry 32 retains its printed coefficient 185 and the historical editor’s correction to 165 separately. Its first cubic exponent is heavily inked in the Göttingen witness and clearer in the Hong Kong copy. The raised point after the footnote’s product fraction is terminal punctuation. The differing denominator forms in entry 33 and its commentary are retained without inserted parentheses or algebraic rewriting. Detached ink below a variable or above an integral sign is not assigned an additional sign.

The broken closing bracket in entry 38 is legible in the Hong Kong witness. Entry 39 retains its repeated final squared difference and the distinct original wording and historical editorial correction. Entry 49 retains the differing single-asterisk reference and double-asterisk note marker. The unbarred roots of entries 50–53 remain distinct from the barred root in the commentary to entry 50.

The diagram in diary entry 81 preserves the five printed labels, solid and dashed connections and three short curved marks as editable geometry. Additional fine marks in the Göttingen impression are absent from the Hong Kong copy and are not confidently identified as printed labels or relations. Entry 82 retains the root followed by a baseline point and \(3x\); the historical editor’s correction remains in its commentary.

In the commentary on diary entry 83, the unnumbered fraction for \(ix_i^m\) on printed page 528 retains the single visible closing curve after its final index in the Göttingen impression. The Hong Kong copy shows two curves there. Damaged type or imaging cannot be excluded. The broken closing parenthesis after \(x\) in equation (18) remains identifiable. The exponent \(m+2\) in equation (7), congested in the Göttingen copy, follows the clearer second digit in the Hong Kong copy.

In the commentary on diary entry 87, the small curved stroke to the left of the infinity limit on printed page 531 appears only in the Göttingen copy. It is not confidently a minus sign, and no mathematical meaning is assigned to it. Repeated factors and the distinct lower and middle product points in the series are retained.

In the commentary on diary entry 92, the letters o in Produkte and u in nur on printed page 535 have broken contours in both copies. These readings use the surviving contours and the linguistic context; the scans do not establish intact letterforms.

In diary entry 97, the first formulas III and IV retain the printed numerator \(\sin\delta+p\) without supplied parentheses. The Moon crescents and Aquarius sign are editable drawings of the observed symbols. A detached low mark after “ihnen.” in the Göttingen scan is absent from the other copy and is not confidently a separate linguistic sign. Galle’s concluding account and the historical credit to Chompré remain part of the historical text.

Entry 98’s historical explanation reads “st nämlich” in both scanned copies; no initial letter is supplied. Its final integral relation has a raised terminal point, represented as punctuation without multiplication meaning. A small detached mark beside \(\varpi\) before an equality in the Göttingen copy is not treated as an additional sign. The quoted numerical value and the historical note about a printing error are retained without recalculation or retrospective emendation.

In entry 101’s displayed integral, the mark after \(r^2\) in the first factor has only a lower curved stroke in both witnesses. Its representation as a damaged closing parenthesis is a qualified reading, not a claim that the complete printed form is established. On printed page 545 the HKUST copy has the gathering marks “X1.” and “69”, which are not visible in the principal scan and are not added to its historical body.

In der Erläuterung zu Tagebucheintrag 108 ist die öffnende Klammer vor \(1+\mu^2x^2\) in beiden Druckzeugen nur unterbrochen erhalten. Die Klammerlesung bleibt entsprechend qualifiziert; die moderne Type stellt den beschädigten Druck nicht nach.

In the final formula of the commentary to diary entry 113, the opening parenthesis before \(x\) survives only as a low fragment in the principal scan; the HKUST copy shows the complete parenthesis. The column divider on printed page 553 is also much clearer in the HKUST copy. The editable parenthesis and divider represent these readings without claiming to reproduce the damaged printing.

A low isolated point between Mense and Octobr. in diary entry 121 appears in the principal scan but not in the Hong Kong copy. It is not confidently identifiable as punctuation and is not added to the text.

The terminal mark after Stäckel in the commentary to diary entry 143 is comma-shaped in the principal scan. The heavier mark in the Hong Kong copy does not establish the original printing intent; a comma is retained.

The HKUST copy has the gathering marks \textnormal{X\textsubscript{1}.} and \textnormal{73} below Klein’s concluding remarks (printed page 577); these are not visible on the corresponding principal leaf. They are recorded here as a witness variant outside the principal body. Klein’s historical account of the edition and its contributors is retained as his text.

On printed contents page 579, the fourth leader point in the row referring to page 52 stands above the other points. Its raised position is retained without assigning it a mathematical meaning; the modern type does not reproduce the original printing geometry.

On printed contents page 581, the twelfth leader position in the row referring to page 280 has a comma-shaped contour in both witnesses. It is represented by a comma without assigning it a mathematical meaning or determining the intended printing.

On printed contents page 583, the principal has a separate low point between 1836 and April in the letter dated April 21. The HKUST witness has no corresponding point. The point is retained without assigning it a mathematical meaning; an incidental ink mark remains an alternative to intended punctuation.

On printed contents page 584, the principal has twelve visible leader points in the row for entry 27, with a wider interval after the seventh. The HKUST witness has thirteen points. The principal sequence and wider interval are retained; the modern spacing does not reproduce the original printing dimensions.

On printed contents page 585, the second leader position for entry 93 has a comma-shaped contour in both witnesses, represented without mathematical meaning. The principal’s final digit in the date 1799 December 23 is ink-filled; the clearer HKUST reading supports 3 without establishing the principal type’s printing condition.

On printed contents page 586, the tenth leader position for entry 146 has a comma-shaped contour in both witnesses. It is represented by a comma without assigning it a mathematical meaning.

The half-title preserves the smaller baseline 1 in BAND X 1. The comparison copy has the same title and a blank verso; its library watermark and show-through are not historical printed text.

The five manuscript entries on source leaf 495 preserve their abbreviations, the unbarred root, six prime strokes and two three-point omissions. The date Sept. 14 remains beside the Methodus row without reassignment. The final digit of Sept. 16 is heavily inked and retains a qualified reading. The deleted ending ibus before es in gaudentibus is represented as editable crossed text. Comparison also uses the original Mathematisches Tagebuch, Cod. Ms. Gauß Math. 48 Cim., leaf 2v, held by the Göttingen library (\href{https://gdz.sub.uni-goettingen.de/id/DE-611-HS-3382323}{digital manuscript}). Modern type, crossing lines and monochrome underlines do not reproduce the handwriting or ink. Detached flecks and the narrow strokes beside elicere are not assigned additional linguistic meaning.

The ten manuscript prose entries on source leaf 496 preserve the forms multiplicati aggregati, demonta and La Grangiani, the date abbreviations, underlines and two round pointed markers. The original diary leaf 3r supplies an additional witness. The open zero contour in the first equation and the heavily inked ending of secundum retain qualified readings. A low point beside the second denominator is represented without multiplication meaning. Detached flecks between the following prose entries are not assigned additional linguistic meaning. The final integral group remains outside this selection because its crossed-out matter is not securely legible. Modern type and reflow do not reproduce the handwriting or ink.

On manuscript leaf 497 the crossed word elasticam and the replacement lemniscatam are retained. The two strokes above o in cöpi are represented by an umlaut, with the precise linguistic intent remaining qualified; the printed coepi is not substituted. The raised interlinear p, the two raised-zero ordinals, the manuscript wording ad polygona p laterum, the four points after the series and the complete continued fraction are preserved. The handwritten fourth power and the looped date digit 6 retain qualified readings. Entries corresponding to printed 54 and 56 remain outside the selection because the crowded numerator and crossed-out word are not securely resolved. Comparison includes the original diary leaf 3v; modern type, underlines and reflow do not reproduce the handwriting or ink.

The four manuscript entries on source leaf 498 retain the a-shaped exponent, the qualified beta root index, the unbarred roots, the right parenthesis without a supplied opening partner, the raised (0-1), and the sum with numerator mm+6mn+nn. The crossed word plures is represented as editable text; its heavier final strokes are corroborated by the historical printed note. The date abbreviations and double-underlined ordinal ending remain qualified handwriting readings. Two short points and two longer marks after partes are represented without subtraction meaning. The three-by-three marginal stroke pattern receives no assigned mathematical meaning. The final entry is excluded because its cancellation before pollicetur is unresolved. The original diary leaf 4r is an additional witness; modern type and strokes do not reproduce handwriting or ink.

The four manuscript entries on source leaf 499 preserve the square mark, the qualified a-shaped glyph, the order of the signs and the point after +1 without multiplication meaning. The form utranque, the abbreviation ind., the date forms and the additional emphasis under puras are retained. The original diary leaf 4v shows Demonstrationes without a separate textual cancellation; the darkened reproduced strokes are not expanded into deleted letters. The following entries remain excluded because their cancellations and continuation have not been fully established. Modern type and monochrome underlines do not reproduce the handwriting or ink.

The final manuscript entry on source leaf 500 retains the abbreviation aeq., its equation, the date Jul. 27. Gott, both underlines and the adjacent stroke pattern. The pattern is represented by editable paths without assigning it a symbol identity. Comparison also uses original diary leaf 5r. Modern type and stroke geometry do not reproduce the handwriting or ink; detached flecks are not assigned additional linguistic meaning.

The eight manuscript entries on source leaf 501 retain their abbreviations, dates, underlining and three marginal stroke patterns. The crossed word before rationalem is read fract, with moderate confidence because the crossing obscures the upper joins; it is not expanded. The second occurrence following congruentias is retained as secund: the final letter has a returning hook, but separate letters um are not established. The abbreviation ending in d with an upper stroke remains unexpanded. The low point after Quomodo and the final colon after 1799 are retained. Comparison also uses original diary leaf 5v. Modern type and editable strokes do not reproduce the handwriting or ink.

The five manuscript entries on source leaf 502 preserve their abbreviations and dates. The iterated-function formula retains nine prime strokes, the unbarred cube root and the final plus without a supplied ellipsis. Its first 1 and denominator i are heavily inked and retain qualified readings. The manuscript has quavis, unlike the printed quovis; the two-part punctuation after ordine is represented as a semicolon. Both marginal stroke patterns and the three underlines remain editable. Comparison also uses original diary leaf 6r. Modern type and stroke geometry do not reproduce the handwriting or ink; faint detached marks are not assigned additional linguistic meaning.

Source leaf 503 is included selectively: its two opening prose entries, the first series and the two final separate formulas. The middle calculations remain outside this selection because their cancellations and overwritten figures are unresolved. The lowered terminal form in attractionem is read as m; the retouched radicand in the unbarred root is read as 6. Both retain qualified glyph confidence. Literal omission points, the missing closing parenthesis and the final incomplete fifth-power expression are retained without the bracketed supplements of the printed transcription. Comparison also uses original diary leaf 6v. Modern type and reflow do not reproduce the handwriting or ink.

Source leaf 504 contains eight selected manuscript entries, corresponding to printed entries 92–94 and 96–100. Entry 95 is excluded because the crossed date remains unresolved. The small year 1799 retains qualified digit confidence. The divided Jul, underlining, connecting stroke, marginal stroke patterns and unbarred root are represented in editable form. Detached spots are not assigned mathematical or linguistic meaning. Comparison also uses original diary leaf 7r; modern type and strokes do not reproduce the handwriting.

Source leaf 505 contains the six manuscript entries corresponding to printed entries 101–106. The deleted Qu and final m in the opening entry retain qualified readings, as do the retraced first A of the trigonometric series, the date numeral 6 and the continuation rime. Seriem, the unbarred root, repeated letter products, unexpanded abbreviations and marginal stroke patterns are retained. Entry 107 remains excluded because its cancellation and faint final annotation are unresolved. Comparison also uses original diary leaf 7v. Modern strokes and fonts do not reproduce the handwriting or ink.

Source leaf 506 contains six complete manuscript entries corresponding to printed entries 108–113, compared also with original diary leaf 9r. The crossed-out omnes, term, duo and raised ut are retained with qualified readings where the ink obscures letter contours. The retouched date 12, unexpanded dates, seven marginal patterns and five separate omission strokes are preserved. Modern fonts and editable paths represent the content and positions without reproducing the handwriting or ink.

Source leaf 507 contains the seven manuscript entries corresponding to printed entries 114–120. The unexpanded dett., raised ex, semicolon between the first two rho symbols, cancelled moti, marginal figure, four unbarred roots and unexpanded dates are retained. Readings obscured by cancellation or retracing remain qualified. Comparison also uses original diary leaf 9v. Modern fonts and editable paths represent content and positions without reproducing the handwriting or ink.

Source leaf 508 includes the manuscript entries corresponding to printed entries 121 and 123–132; entry 122 remains excluded because its cancelled wording is unresolved. The two low points after eruimus, capital Elementa, cancelled orbitam, unexpanded dates and raised br with its lower bar are retained. The manuscript reading simus is qualified against the printed counterpart simul; the joined letters of Hinc and other retraced contours also retain qualification. Comparison uses original diary leaf 10r. Modern fonts and editable paths do not reproduce the handwriting or ink.

Source leaf 509 includes the manuscript entries corresponding to printed entries 133, 135–137 and 139–140. The crowded opening-word ending in entry 134 and cancelled or altered mathematics in entry 138 remain unresolved, and these entries are excluded. The raised in and insertion stroke, underlined tres, unexpanded dates and abbreviations, X−1=0, repeated letter products and marginal stars are retained. Retouched letters, the evolutae ending and faint punctuation retain qualified readings. Original diary leaf 10v provides an additional witness; its extra terminal marks after 24 are not established in the principal reproduction. Modern fonts and paths do not reproduce the handwriting or ink.

Source leaf 510 includes the manuscript entries corresponding to printed entries 141–143 and 145–146. Entry 144 remains excluded because its cancelled word is unresolved. The raised essentialis and insertion stroke, four underline runs, repeated letter products, single equality in the congruence statement, unexpanded dates and Gott are retained. The compressed Seeberg. and retouched b contours remain qualified readings. The short mark above operae is not confidently a separate linguistic sign. Original diary leaf 12r supplies an additional witness; terminal marks visible only there are not supplied to the principal reproduction. Modern fonts and editable paths do not reproduce handwriting or ink.

%% file: gauss_werke_10_1_english.tex
\selectlanguage{english}
\providecommand{\SourceUncertain}[2]{#1}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\SourceHead}[1]{\fancyhead[L]{\small #1}\fancyhead[C]{\small SHORTER PUBLICATIONS.}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}}
\GaussNewcommand{\ArithmeticHead}[3]{\fancyhead{}\fancyhead[#2]{\small #1}\fancyhead[C]{\small #3}}
\GaussNewcommand{\NumberedItem}[1]{\par\medskip\Needspace{4\baselineskip}\begin{center}[#1.]\end{center}}
\GaussNewcommand{\SourceGroup}[1]{\par\bigskip\begin{center}\large [#1.]\end{center}}
\GaussNewcommand{\HistoricTitle}[1]{\begin{center}\large\bfseries #1\end{center}}
\GaussNewcommand{\HistoricCitation}[1]{\par\smallskip\hrule\smallskip\begin{center}\small #1\end{center}\smallskip\hrule\medskip}
\GaussNewcommand{\ClosingRule}{\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}}
\GaussNewcommand{\thefootnote}{*)}
\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\clearpage\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\GaussNewcommand{\GaussXOneEditionScope}{2, 4--6, 8--492, 493 teilweise, 494, 495--505 teilweise, 506--507, 508--510 teilweise, 511--615 und 617}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\SourceLeaf{2}\NoSourceHead
\begingroup
\setlength{\fboxsep}{8pt}%
\setlength{\fboxrule}{1.2pt}%
\noindent\fbox{\setlength{\fboxrule}{.4pt}\fbox{\begin{minipage}[t][.86\textheight][t]{\dimexpr\textwidth-36pt\relax}
\begin{center}
\vspace*{.08\textheight}
{\huge\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{1.1cm}
{\Huge\bfseries WORKS\par}
\vspace{1.9cm}
{\large TENTH VOLUME, FIRST PART\par}
\vspace{1.9cm}
{\footnotesize PUBLISHED\par}
\vspace{.8cm}
{\scriptsize BY THE\par}
\vspace{.8cm}
{\large ROYAL SOCIETY OF SCIENCES\par}
\vspace{.8cm}
{\scriptsize AT\par}
\vspace{.8cm}
{\Large\textls[400]{GÖTTINGEN}\par}
\vfill
{\large ON COMMISSION WITH B. G. TEUBNER IN LEIPZIG\par}
\vspace{.6cm}
{\large 1917.\par}
\vspace{.6cm}
\end{center}
\end{minipage}}}
\endgroup
\clearpage

\SourceLeaf{4}\NoSourceHead
\vspace*{.28\textheight}
\begin{center}
{\Large WORKS OF CARL FRIEDRICH GAUSS\par}
\vspace{1.3cm}
{\large VOLUME X\,\normalsize 1.\par}
\end{center}
\clearpage
\SourceLeaf{5}

\SourceLeaf{6}\NoSourceHead
\begin{center}
{\huge\bfseries CARL FRIEDRICH GAUSS}\par
\vspace{2.2\baselineskip}
{\fontsize{40}{44}\selectfont\bfseries WORKS}\par
\vspace{3.5\baselineskip}
{\large\bfseries TENTH VOLUME, FIRST PART.}\par
\vspace{2.5\baselineskip}
\includegraphics[width=.34\linewidth]{orig_X1_s006_portrait.png}\par
\vspace{2.5\baselineskip}
{\small PUBLISHED}\par
\smallskip
{\scriptsize\bfseries BY THE}\par
\smallskip
{\large ROYAL SOCIETY OF SCIENCES}\par
\smallskip
{\scriptsize\bfseries AT}\par
\smallskip
{\large\textls[400]{GÖTTINGEN.}}\par
\smallskip
{\bfseries ON COMMISSION WITH B. G. TEUBNER IN LEIPZIG.}\par
\smallskip
{\large\bfseries 1917.}\par
\vspace{3\baselineskip}
\includegraphics[width=.16\linewidth]{orig_X1_s006_teubner_emblem.png}
\end{center}
\clearpage

\SourceLeaf{8}\NoSourceHead
\pdfbookmark[0]{Shorter Publications}{en-kleinere}\hypertarget{en-kleinere}{}\zlabel{en-kleinere}
\vspace*{.28\textheight}
\begin{center}\Large\bfseries SHORTER PUBLICATIONS.\end{center}
\clearpage
\SourceLeaf{9}

\SourceLeaf{10}\NoSourceHead
\pdfbookmark[1]{On Cyclotomy}{en-kreistheilung}
\HistoricTitle{[ON CYCLOTOMY.]}
\HistoricCitation{Intelligenzblatt der allgemeinen Litteraturzeitung Nr. 66, 1. June 1796, S. 554.}
\begin{center}\textbf{III. NEW DISCOVERIES.}\end{center}

It is known to every beginner in geometry that various regular polygons, namely the triangle, pentagon, pentadecagon, and those that arise by repeatedly doubling the number of sides of one of them, can be constructed geometrically. One had already come this far in \textsc{Euklid}'s time, and it seems that since then one has generally persuaded oneself that the domain of elementary geometry extends no further: at least I know of no successful attempt to extend its limits in this direction.

All the more deserving of attention, it seems to me, is the discovery that \textit{besides those regular polygons, a number of others, e.g. the heptadecagon, admit of geometric construction.} This discovery is really only a corollary of a theory of greater scope that is not yet quite complete, and it is to be presented to the public as soon as that theory has been completed.

\begin{center}
C. F. \textsc{Gauss}, from Braunschweig.\\
Student of mathematics at Göttingen.
\end{center}
\ClosingRule

It deserves to be noted that Mr. \textsc{Gauss} is now in his 18th year and has devoted himself here in Braunschweig to philosophy and classical literature with just as much success as to higher mathematics.

\noindent On 18. April 96
\begin{flushright}E. A. W. \textsc{Zimmermann}, Prof.\end{flushright}
\vfill\begin{flushright}\small 1\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{11}\SourceHead{4}
\begin{center}\small\textbf{REMARK ON THE PRECEDING NOTICE.}\end{center}
\begingroup\small\par\indent
This announcement of the discovery of the geometric constructibility of the regular heptadecagon is \textsc{Gauss}'s first publication. \textsc{Sartorius v. Waltershausen} remarks\footnote{\textsc{Gauss} zum Gedächtnis, Leipzig 1856, S. 16.}: »It was chiefly this discovery, which he valued very highly to the end of his life, that gegebe nhat his life a definite direction, for from that day on he was firmly resolved to devote his life to mathematics alone«. Cf. the first entry in the diary, dated 30. March 1796. In the first sentence of the text the original publication has »quadrilateral« in place of »pentagon«; cf., however, Werke II, S. 186, line 15 v. u. In the preface to the \textit{Disqu. Arithm.} (Werke I, S. 6) \textsc{Gauss} refers to this announcement in the words: »The plan of this work, which I had publicly pledged to publish as early as five years ago, . . .«
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{12}\NoSourceHead
\pdfbookmark[1]{Preface to Piazzi's Lehrbuch der Astronomie}{en-piazzi}
\HistoricTitle{PREFACE.}
\HistoricCitation{Lehrbuch der Astronomie by \textsc{Joseph Piazzi}.\\
Translated from the Italian by \textsc{Johann Heinrich Westphal}.\\
Berlin, published by G. Reimer, 1822.}

The original of this work appeared in the year 1817 under the title \textls[100]{Lezioni elementari di astronomia ad usu del real osservatorio di Palermo} in two volumes at Palermo, and was intended in the first instance for the astronomical lectures that the author was to give. Although we have no lack of elementary writings on astronomy, and some of them are excellent of their kind, one will nevertheless, given the diversity of readers' prior knowledge and purposes, not regard the addition of a new one as superfluous, especially one by an author who has rendered such distinguished services to several branches of the science. I therefore do not doubt that the translation of this work into our language by a scholar who has already demonstrated his thorough understanding in works of his own will be welcome to all friends of astronomy who are prevented from reading the original either by the language or by the difficulty of obtaining Italian works. Here and there the translator has added, in short insertions, some things that the author could not yet have known when he published the original, and the last section, concerning the calculation of cometary orbits, is by the translator alone, who thought he would render the readers a service by putting \textsc{Olbers}'s method in place of the imperfect indirect one chosen by the author.

May this work contribute to fostering a more than superficial acquaintance with a science that offers such varied material for noble and invigorating nourishment of the mind.

\bigskip\noindent Göttingen, 20. October 1821.\hfill C. F. \textsc{Gauss}.
\clearpage

\SourceLeaf{13}\NoSourceHead
\pdfbookmark[1]{A calculating machine invented in Germany}{en-rechenmaschine}
\HistoricTitle{A CALCULATING MA-\\CHINE INVENTED IN GERMANY.}
\HistoricCitation{\textsc{Dinglers} \textit{Polytechnisches Journal} Bd. 52 (1834), S. 237,\\
taken from the periodical \textit{Le National}, 27. March 1834.}

Mr. \textsc{Schiereck}, professor of mathematics at Frankfurt a. M., has submitted to the French Academy of Sciences a dissertation on the theory of numbers. Enclosed with this treatise is a testimonial from Mr. \textsc{Gauss}, the celebrated geometer at Göttingen, which reads as follows:

Mr. \textsc{Schiereck} has shown me a model of a calculating machine that he has invented for carrying out the arithmetic operations. I attest with pleasure that this machine achieves its intended purpose very easily, and that this will be still more the case after the improvements that the inventor intends to make to it. This ingenious invention is all the more valuable because this machine can be manufactured at little cost.

\bigskip\begin{center}\small\textbf{REMARK.}\end{center}
\begingroup\small\par\indent
R. \textsc{Mehmke} had the foregoing communication reprinted in the 48th volume of the Zeitschrift für Mathematik und Physik, S. 318. Joseph Friedrich \textsc{Schiereck}, a native of Posen, had studied in Göttingen. Nothing more specific could be ascertained about his calculating machine. He died in November 1842. Cf. H. E. \textsc{Scriba}, Biographisch-literarisches Lexikon der Schriftsteller des Großherzogtums Hessen im 19. Jahrhundert; 2nd part, S. 638 ff.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{14}\NoSourceHead
\pdfbookmark[1]{Preface to Eisenstein's Gesammelte Abhandlungen}{en-eisenstein}
\HistoricTitle{PREFACE.}
\HistoricCitation{Gesammelte Abhandlungen by G. \textsc{Eisenstein}, Berlin 1848. S. 1, 2.}

The papers, first published in the various volumes of \textsc{Crelle}'s Journal für Mathematik and collected here, deal partly with higher arithmetic, partly with the theory of transcendental functions that go beyond logarithms and circular functions, and partly with the connection between these two great fields, which are among the most beautiful and fruitful in the whole range of mathematics. Higher arithmetic offers an inexhaustible wealth of interesting truths, and indeed truths that are not isolated but are intimately related and reveal ever new, even unexpected connections as the science develops further. A large part of its teachings also derives a new attraction from the peculiarity that important theorems, with their content expressed in simple form, are readily suggested to us by induction, although their proofs lie so deep that one arrives at them only after many fruitless attempts, and then usually only by laborious, artificial paths, while the simpler methods remain hidden for a long time. In the field of transcendental functions, too, there is no lack of similar attractions and similar phenomena.

All who have worked in these fields have felt drawn to their distinctive beauties: probably no one has expressed this as often as \textsc{Euler}, who in particular repeats, in almost all his numerous papers on higher arithmetic, the statement of how much pleasure these investigations give him, and how much recreation and renewed strength he finds in them for other work closer to immediate practical application. With equal animation he expresses his surprise on learning
\par\clearpage\SourceLeaf{15}\SourceHead{8}\noindent
that his own solution of a fundamen\-tal problem concerning transcendental functions, on which he had worked for many years, had been far surpassed in simplicity by a new solution of the same problem by \textsc{Lagrange}. »I was utterly astounded«, (he says in Acta Acad. Petrop. T. 3.) »when this was reported to me.«

The present papers contain so much that is excellent and sound that they secure for the author an honorable place beside his predecessors, whose work they worthily continue. For their collection, thanks are due from all those to whom they thereby become more accessible.

\bigskip\noindent Göttingen in September 1847.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\ClosingRule
\clearpage

\SourceLeaf{16}\NoSourceHead
\pdfbookmark[0]{Arithmetic}{en-arithmetik}\hypertarget{en-arithmetik}{}\zlabel{en-arithmetik}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries ARITHMETIC.\end{center}
\bigskip
\begin{center}\large SUPPLEMENTS TO VOLUMES I, II AND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 2
\clearpage
\SourceLeaf{17}

\SourceLeaf{18}\NoSourceHead
\pdfbookmark[1]{Some asymptotic laws of number theory}{en-asymptotische}
\begin{center}\large POSTHUMOUS PAPERS.\end{center}
\HistoricTitle{SOME ASYMPTOTIC LAWS OF NUMBER THEORY.}
\SourceGroup{I}
\HistoricCitation{[Manuscript entry in the book:] \textsc{Johann Carl Schulze}, Neue und erweiterte Sammlung logarithmischer . . . . Tafeln. I, Berlin 1778; [in \textsc{Gauss}'s hand] \textbf{Gauß. 1791.}}

\noindent\small [On the verso of the last leaf.]\normalsize
\NumberedItem{1}
\par\indent Prime numbers below \(a\ (=\infty)\)
\[
\frac{a}{la}.
\]
\ClosingRule
\NumberedItem{2}
\par\indent Numbers composed of two factors
\[
\frac{lla.a}{la},
\]
\noindent (probably) composed of 3 factors
\[
\frac{\frac12(lla)^2a}{la},\ .\,.\,.
\]
\noindent and so on to infinity.
\ClosingRule
\vfill\begin{flushright}\small 2\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{19}\ArithmeticHead{12}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\NumberedItem{3}
\[
1+\frac12+\frac13+\frac15+\frac17+\frac1{11}+.\,.\,.+\frac1x
=\text{(for }x\text{ infinite) }llx+V.
\]
\noindent I suspect that \(V\) is constant and approximately \(1,266\ .\,.\,.\)
\begin{flushright}1796 Mai.\end{flushright}
\ClosingRule
\NumberedItem{4}
\par\indent Numbers that have no equal f[actors]
\[
\frac{a}{1+\frac14+\frac19+.\,.\,.},
\]
\noindent those that have at most 2 equal factors
\[
\frac{a}{1+\frac18+\frac1{27}+.\,.}
\]
\noindent those that have at most 3 equal factors
\[
\frac{a}{1+\frac1{16}+\frac1{81}+.\,.\,.},
\]
\noindent and so on to infinity.
\ClosingRule
\NumberedItem{5}
\[
\frac21.\frac32.\frac54.\frac76.\,.\,.\frac{x}{x-1}
=(x\text{ infinite})\,a.lx
\]
\noindent \(a\) is constant and approximately \(1,874\).
\ClosingRule
\bigskip\noindent\small [On the verso of the rear flyleaf]\normalsize
\NumberedItem{6}
\par\indent Number of factors up to \(n\)
\[
(lln+1)n.
\]
\clearpage

\SourceLeaf{20}\ArithmeticHead{13}{R}{ASYMPTOTIC LAWS.}
\SourceGroup{II}
\HistoricCitation{[Manuscript entries at S. 209 of the book:]\\
J. H. \textsc{Lambert}, Zusätze zu den Logarithmischen und Trigonometrischen Tabellen . . .,\\
Berlin, published by Haude \& Spener, 1770; [in \textsc{Gauss}'s hand] \textbf{K. Gauß. 1793.}}
\NumberedItem{1}
\par\indent The number of all numbers composed solely of the factors 2, 3, 5, 7 below \(n\) is
\[
\frac{\frac18(ln)^4}{(l2)(l3)(l4)(l5)}\ \text{more or less.}
\]
\ClosingRule
\NumberedItem{2}
\par\indent From \(2\,.\,.\,.\,n\) below \(m\)
\[
\frac{ln}{lm}m.
\]

\SourceGroup{III}
\HistoricCitation{[From the diary.]}
\NumberedItem{1}
\par\indent Sums of factors at infinity \(=\frac{\pi\pi}{6}\). S[um] of Num[bers]
\begin{flushright}[1796] 20. Jun. G[ottingae].\end{flushright}
\ClosingRule
\NumberedItem{2}
\par\indent The number of unequal fractions whose denominators do not exceed a certain limit is to the number of all fractions whose num[erators] or denom[inators] are different below the same limit, at infinity as \(6:\pi\pi\)
\begin{flushright}[1796] Sept. 6.\end{flushright}
\ClosingRule
\clearpage
\SourceLeaf{21}\ArithmeticHead{14}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\HistoricCitation{[From the »Exercitationes Mathematicae«.]}
\NumberedItem{3}
\[
\text{Lim.}\ \frac{\sum\text{ coprime to }n\text{ below }n}{nn}
\]
\noindent (Coprime numbers up to \(P+30n\)) are
\[
(4-1)(3^2-1)(5^2-1)n=576n
\]
\noindent therefore from
\[
P\ .\,.\,.\ Pn\quad\text{in general}\quad
\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.\,.\,.\,nn.
\]
\noindent If \(P:n=\infty:1\)
\par\noindent and hence
\[
\text{Limit sought}=\frac12.\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.\,.\,.
=\frac3{\pi\pi}=\frac3{9,8696}=0,3039+
\]

\SourceGroup{IV}
\HistoricCitation{[From Scheda Ac, Varia, Nov. 1799, S. 19.]}
\NumberedItem{1}
\par\indent Taking \(\varphi\) as in Disqu. Ar. art. [38], the sum of the series
\[
1+\frac{\varphi2}{4}+\frac{\varphi3}{9}+\frac{\varphi4}{16}+.\,.\,.+\frac{\varphi n}{nn}
\]
\noindent can be represented very nearly by
\[
\frac6{\pi\pi}\log n+\text{Const.}
\]
\[
\text{Const.}=0,71\pm
\]
\noindent It will, however, be
\clearpage
\SourceLeaf{22}\ArithmeticHead{15}{R}{ASYMPTOTIC LAWS.}
\[
\begin{aligned}
\frac{\pi\pi}{6}\text{Const.}&=0,5772156\\
&\quad+\tfrac13\log2+\tfrac18\log3+\tfrac1{24}\log5
\end{aligned}
\]
\[
\begin{array}{r@{\;}r@{\;}l}
\text{mo[re] or le[ss]}={}&0,5772156&\\
&{}+0,569974&=\frac6{\pi\pi}(\tfrac14\log2+\tfrac19\log3+\tfrac1{16}\log4)\\
\cline{2-2}
&1,1471896&
\end{array}
\]
\noindent hence Const. \(=0,697413\).
\ClosingRule
\NumberedItem{2}
\par\indent Putting the mean value of the num[ber] of gen[era]
\[
=a\log N+\beta=M,
\]
\noindent the mean value will be for
\[
\GaussNewcommand{\arraystretch}{1.35}
\begin{array}{r|l}
\multicolumn{1}{c}{N}&\\
8n+0&2M-5a\log2\\
1&M+\tfrac32a\log2\\
2&M+\tfrac12a\log2\\
3&\tfrac12M+\tfrac34a\log2\\
4&M-\tfrac12a\log2\\
5&M+\tfrac32a\log2\\
6&M+\tfrac12a\log2\\
7&\tfrac12M+\tfrac34a\log2\\
3n+0&\tfrac32M-\tfrac98a\log3\\
3n+1&\tfrac34M+\tfrac9{16}a\log3\\
3n+2&\tfrac34M+\tfrac9{16}a\log3\\
5n+0&\tfrac53M-\tfrac{25}{18}a\log5\\
\text{not divisible by 5}&\tfrac56M+\tfrac{25}{72}a\log5
\end{array}
\]
\ClosingRule
\clearpage
\SourceLeaf{23}\ArithmeticHead{16}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\NumberedItem{3}
\[
\GaussNewcommand{\arraystretch}{1.05}
\begin{array}{l|ll|l}
&&\text{mean}&\\
a&&&\\
&a''&\text{arithm.}&a,a'\\
a'&&&\\
&a'''&\text{harm.}&a',a''\\
a''&&&\\
&a^{\mathrm{IV}}&\text{arithm.}&a'',a'''\\
a'''&&&\\
&&\text{etc.}&\\
\text{etc.}&&&
\end{array}
\]
\[
\begin{aligned}
a^\infty&=a+\frac23\frac{a'-a}{a'}+\frac23.\frac{14}{15}\left(\frac{a'-a}{a'}\right)^2.\,.\,.\\
&=a\frac{a'+a}{2a}.\frac{7a'+a}{6a'+2a}.\frac{31a'+a}{30a'+2a}.
\end{aligned}
\]
\ClosingRule
\HistoricCitation{[From Scheda Ae, Varia, Julius 1800, S. 39.]}
\NumberedItem{4}
\par\indent Let, for the number
\[
\begin{aligned}
a^\alpha b^\beta c^\gamma d^\delta\ .\,.\,.&=M,\\
(\alpha+1)(\beta+1)(\gamma+1)\ .\,.\,.&=\varphi M,
\end{aligned}
\]
\noindent it will be
\[
\sum\varphi M\ \text{very nearly}\ M(\log M+0,15443)+?
\]
\clearpage

\SourceLeaf{23b}\ArithmeticHead{16}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\pdfbookmark[2]{Remarks on the asymptotic laws}{en-asymptotic-remarks}
\begin{center}\small\bfseries REMARKS ON THE ASYMPTOTIC LAWS OF NUMBER THEORY.\end{center}
\begingroup\small\par\indent
In the foregoing, those records from the posthumous papers which concern »asymptotic laws« and so-called »mean values« of number theory have been assembled. The records reproduced under [III] [1] and [2] belong to the »\textit{Tagebuch}«, printed in full elsewhere in this volume, and the note reproduced under [III] [3] to the »\textit{Exercitationes mathematicae}« (1796), likewise printed further below. They are, however, to be explained here together with the others because of their connection in subject matter\footnote{The following remarks have been composed using the discussions contained in the IX. Bericht über den Stand der Herausgabe von \textsc{Gauss}' Werken (Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen 1911, S. 26 ff.) by P. \textsc{Bachmann} and E. \textsc{Landau}, as well as some written communications from P. \textsc{Bachmann}. The symbols \(O\) and \(o\) to be used have the following meaning (cf. for example \textsc{Landau}, Handbuch der Lehre von der Verteilung der Primzahlen I, Leipzig and Berlin 1909, S. 31 and 61): Let \(f(x)\) and \(g(x)\) be two real functions defined for all real values of \(x\) from a certain value onward, \(g(x)\) being positive; then \(f(x)=O(g(x))\) means that there are two numbers \(\xi\) and \(A\) such that for \(x\geqq\xi\)
\[
|f(x)|<Ag(x)
\]
holds, and \(f(x)=o(g(x))\) means that
\[
\lim_{x\to\infty}\frac{f(x)}{g(x)}=0.
\]
}.
\clearpage
\SourceLeaf{24}\ArithmeticHead{17}{R}{REMARKS.}
The proof of theorem [I] [1], according to which the number of prime numbers below \(a\) is represented asymptotically by \(\frac{a}{\log a}\), was given by J. \textsc{Hadamard} (Bulletin de la Soc. Mathém. \textbf{24}, 1896, S. 199) and Ch. J. \textsc{de la Vallée Poussin} (Annales de la Société scientif. de Bruxelles \textbf{20}, 2\textsuperscript{nd} part, 1896, S. 360--361). Cf. also the letter printed in Werke II, S. 444 ff., from \textsc{Gauss} to \textsc{Encke}.

The proof of [I] [2] is contained in a paper by E. \textsc{Landau} (Bulletin de la Soc. Mathém. \textbf{28}, 1900, S. 25), where it is shown that the asymptotic equality between the number of all numbers \(\leqq a\) composed of \(k\) prime factors and
\[
\frac1{(k-1)!}\frac{a(\log\log a)^{k-1}}{\log a}
\]
holds.

For the assertion contained in [I] [3], F. \textsc{Mertens} (\textsc{Crelles} Journal \textbf{78}, 1874, S. 52) has in the form
\[
\sum_{p\text{ prime number}\leqq x}\frac1p
=\log\log x+C-\sum_{m=2}^{\infty}\sum_p\frac1{mp^m}+O\left(\frac1{lx}\right)
\]
given a proof, where \(C\) denotes the \textsc{Euler-Mascheroni} constant. Accordingly, the constant which \textsc{Gauss} denotes by \(V\) would have the value 1,26149, which differs somewhat from that conjectured by \textsc{Gauss}.

The assertion [I] [4] was proved by L. \textsc{Gegenbauer} (Denkschriften der K. Akademie d. Wiss. Wien \textbf{49}, 1885, Abt. 1, S. 47).

The proof of [I] [5] follows from the treatise cited under [3] by \textsc{Mertens} (loc. cit. S. 53).

The theorem [I] [6] is probably a not entirely accurate statement of the formula
\[
\sum_{p\leqq x}\left[\frac{x}{p}\right]=x.\log\log x+(V-1)x+o(x),
\]
which follows from the theorems [I] [1] and [3].

In [II] [1], \(l4\) and \(l5\) in the denominator are probably a slip of the pen for \(l5\) and \(l7\), but even then the formula would not be quite accurate, since, as \textsc{Gram} (K. Danske Vid. Selsk. Skr. Ser. 6, Bd. 7, 1890--1894, S. 1) has shown, the asymptotic equality between the correct value of the number in question and
\[
\frac1{24}.\frac{(\log n)^4}{\log2.\log3.\log5.\log7}
\]
holds.

We have not been able to determine the meaning of [II] [2].

The statement [III] [1] was proved by \textsc{Dirichlet} (Abhandl. der K. preuß. Akad. d. Wissenschaften 1849, Werke \textbf{2}, 1897, S. 59). For if, following \textsc{Dirichlet}, one denotes the sum of the divisors of \(n\) by \(f(n)\), then, according to \textsc{Gauss}, one has for
\par\vfill\noindent X\textsubscript{1}.\hfill 3
\clearpage
\SourceLeaf{25}\ArithmeticHead{18}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\[
\frac{f(1)+f(2)+.\,.\,.+f(n)}{\frac12n(n+1)}
\]
\noindent the asymptotic value \(\frac{\pi^2}{6}\), which is evidently what the equation proved by \textsc{Dirichlet} loc. cit.
\[
f(1)+f(2)+.\,.\,.+f(n)=\frac{\pi^2}{12}n^2+O(n.\log n)
\]
amounts to.

The statements [III] [2] and [3] find in the formula proved by \textsc{Dirichlet} (loc. cit., S. 60--64)
\[
\varphi(1)+\varphi(2)+.\,.\,.+\varphi(n)=\frac3{\pi^2}n^2+O(n^\delta)
\]
their expression, where \(\varphi(n)\) denotes the number of numbers relatively prime to \(n\) and not greater than \(n\), and \(\delta\) a quantity lying between 1 and 2. In [III] [3] the case \(n=30\) is considered. For \(n=30\) one has
\[
\sum_{m=1}^{30}\varphi(m)=278.
\]
\noindent Now, however, one has
\[
(4-1)(3^2-1)(5^2-1)=576=2.288,
\]
\noindent thus \textit{approximately}
\[
\begin{aligned}
\frac{\displaystyle\sum_{m=1}^{30}\varphi(m)}{30.30}
&=\frac12\frac{(2^2-1)(3^2-1)(5^2-1)}{2^2.3^2.5^2}
=\frac12\left(1-\frac1{2^2}\right)\left(1-\frac1{3^2}\right)\left(1-\frac1{5^2}\right)\\
&=\frac12.\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.
\end{aligned}
\]
\noindent Analogously, one then has in general \textit{approximately}
\[
\frac{\displaystyle\sum_{m=1}^n\varphi(m)}{nn}
=\frac12\prod_p\left(1-\frac1{p^2}\right)
=\frac12\prod\frac{p-1.p+1}{pp}.
\]

From the same formula of \textsc{Dirichlet} one can also deduce the asymptotic expression given in [IV] [1].

In [IV] [2] we find a formula for the mean value of the number of genera of binary quadratic forms of determinant \(N\), which appears in a much sharper formulation in artt. 301--302 of the \textit{Disqu. Arithm.}

The proof of [IV] [4] follows from the cited treatise by \textsc{Dirichlet} (loc. cit. S. 52--57); the constant given by \textsc{Gauss} agrees in all five decimal places with the correct value \(2C-1\), where \(C\) denotes the \textsc{Euler-Mascheroni} constant.

One should also compare articles 26 and 27 of the essay by P. \textsc{Bachmann} »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, printed in the second division of this volume.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule
\clearpage
\endgroup

\SourceLeaf{26}\NoSourceHead
\pdfbookmark[1]{On the Genesis of the Disquisitiones Arithmeticae}{en-entstehung}
\HistoricTitle{[ON THE GENESIS OF THE DISQUI-\\SITIONES ARITHMETICAE.]}
\begin{center}\large \textsc{Gauss} to v. \textsc{Zimmermann}.\end{center}
\begin{flushleft}\hspace*{.18\linewidth}Honorable Sir\\
\hspace*{.18\linewidth}Most Esteemed Court Councillor.\end{flushleft}

Every new proof of the eagerness with which Your Honor seizes every opportunity to be of service to me increases my admiration and reverence for your kindness and strengthens me in my endeavor to make myself worthy of it, which I have so much reason to regard as my most sacred duty.

I feel to the full how flattering to me is the honor that Your Honor gives me hope of receiving. May God grant the noble prince a long life, and what may not the sciences expect from him, since he deems even a work of interest to only a few not unworthy of his favor; how greatly I wish I could offer one of greater public utility or greater brilliance.

I enclose here, in accordance with Your Honor's request, a somewhat detailed plan of it; you will see from it that the chief purpose can only be to exercise the understanding and to shed new light on subjects that the greatest geometers of our time have deemed worthy of their most diligent investigations. It seems to me that \textsc{Euler}'s dictum is not mistaken: »The solution of any problem that has been attempted in vain by the greatest minds is always of the greatest importance«. And this same great man has expressed the view in several places that investigations of this kind are still more useful for exercising acumen than geometry itself.
\vfill\begin{flushright}\small 3\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{27}\ArithmeticHead{20}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}\par\indent By my estimate the whole work will amount to about 400 articles, of which on average approximately two might fill a printed quarto page. I therefore estimate the whole at about one alphabet; in octavo perhaps a little less. That I have not made this plan too extensive, but rather am obliged to leave a number of things for the reader to develop, you will be able to infer from the fact that I have of necessity had to include the essentials of my predecessors' investigations, and that those of \textsc{Euler} together amount to approximately 50, those of \textsc{La Grange} to about 30, and a single treatise by \textsc{Le Gendre} to 12 sheets. I would be undertaking the impossible if there were not some repetitions among them and if the lengthiest calculations were not greatly condensed by my methods. I can dispense with copperplate engravings proper; but I have a large stock of tables of various kinds, which I extend still further in my spare hours and some of which may perhaps be very useful in making further discoveries in this field. I must at least give samples of several of them. For instance, a table is certainly the most convenient means of determining the factors of numbers. I enclose a small sample of it. The dots mean nothing other than that the number at the top is a quadratic residue of the number on the left; the absence of dots means the opposite. Its use would be most convenient if one cut out the individual strips A, B, C, D etc. and mounted them on thin cardboard or sheet metal. Certain rods are then laid together as circumstances require, and one usually sees with the greatest rapidity which numbers are \textls[120]{not} factors. In the work itself, however, just a small sample of the table will suffice; for this is only one single application of the table. Any other sign may also serve in place of the dots. — — I must further add that if I am under no constraint at all as regards the title, I would call the work simply Disquisitiones Arithmeticae, since its contents could hardly be characterized more precisely.

Court Councillor \textsc{Kästner} has promised to arrange for me to make the acquaintance of Professor \textsc{Hindenburg}; I have submitted a paper to him for his perusal, and I intend to send it to \textsc{Hindenburg} once he has told me his opinion of it.
\clearpage
\SourceLeaf{28}\ArithmeticHead{21}{R}{GAUSS TO V. ZIMMERMANN.}\par\indent It is a very pleasant task for me to give Your Honor news of my young Swiss. He is from Thun in the canton of Bern and had already acquired in Bern, under \textsc{Tralles}'s guidance, a good knowledge of mathematics, which he has been extending here for half a year with the greatest success. He will remain here until Michaelmas and then go to Paris; before he leaves Deutschland he intends to visit several more places there, and he will not fail to see Braunschweig as well. His name is \textsc{Beckh}.

I am happy to be able to call myself, with the deepest reverence and gratitude,
\begin{flushright}
Honorable Court Councillor,\\[.4em]
Your Honor's\\[.4em]
most devoted servant
\end{flushright}
\noindent Göttingen, the 12\textsuperscript{th} of March 1797.\hfill\textsc{Gauss}.

\bigskip\begin{center}\small\bfseries REMARK.\end{center}
\begingroup\small\par\indent
The letter printed here in its original spelling is at present in the possession of the Royal Library in Berlin. The superscription reads
\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{To His Honor}\\
&Court Councillor\\
&\quad v. \textsc{Zimmermann}\\
under cover.&\qquad Braunschweig
\end{tabular}
\end{center}
\noindent Two later letters from \textsc{Gauss} to v. \textsc{Zimmermann} dated 22 November and 24 December 1797, which likewise relate to the \textit{Disqu. Arithm.}, are published in excerpts in the work by L. \textsc{Hänselmann}, \textit{Karl Friedrich Gauss. Zwölf Kapitel aus seinem Leben}, Leipzig 1878, S. 34--37. Cf. article 2 of \textsc{Bachmann}'s paper »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.

The dictum of \textsc{Euler} quoted on S. 19, lines 4, 3 v. u., was entered by \textsc{Gauss} on the front flyleaf of his copy of \textsc{Lambert}'s \textit{Zusätzen}, with the source reference: \textsc{Euler}, Comm. N. Petr. XI, p. 153; it is indeed found in the treatise: \textit{De motu corporis ad duo centra virium fixa attracti}, Novi comm. Acad. Petrop. \textbf{11} (1765) 1767, S. 152--184, on S. 153. The judgment of \textsc{Euler} mentioned on S. 19, Z. 2 v. u. reads: »Therefore, since it is customary to recommend geometrical proofs for acquiring the ability to reason, as they involve the fullest use of the rules of reasoning, I wonder whether arithmetical proofs may not be much better suited to this purpose: for in these much greater care must be taken lest we stray from the rules prescribed by the logicians, since it is usually all too difficult not to slip into error« and is found in the treatise: \textit{Specimen de usu observationum in mathesi pura}, Novi comment. Acad. Petrop. \textbf{6} (1756/7), 1761, S. 185--230, on S. 187. The »small sample« of the table used to determine the factors of numbers, mentioned on S. 20, line 18, is found in the \textit{Disqu. Arithm.}, Werke I, S. 469, and the instructions for its use in the same work, S. 404, 405.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{029}\NoSourceHead
\pdfbookmark[0]{On the Theory of Power Residues}{en-potenzreste}\hypertarget{en-potenzreste}{}\zlabel{en-potenzreste}
\HistoricTitle{[ON THE THEORY OF POWER RESIDUES.]}
\bigskip
\HistoricTitle{[QUADRATIC RESIDUES.]}
\SourceGroup{I}
\HistoricTitle{[ON SOME SUMS.]}
\NumberedItem{1}
\HistoricCitation{[From Scheda Ae, July 1800, S. 28.]}
\begin{center}\textit{Theorem to be proved.}\end{center}
\[
\begin{array}{rl}
n&\text{an odd number}\\
r&\text{a root of the equation }x^n-1=0
\end{array}
\]
\[
\left.\begin{array}{c}R\\N\end{array}\right\}
\text{denote any }
\left\{\begin{array}{l}\text{residue}\\\text{nonresidue}\end{array}\right\}
\begin{array}{l}\text{of }n,\ <n,\\\text{relatively prime to }n\text{.}\end{array}
\]
\noindent The product of
\[
(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\ldots(r^{n-2}-r^{n-2})
\]
\noindent expands to
\[
\Sigma r^R-\Sigma r^N.
\]
\noindent It has already been proved that this product expands either to $\Sigma r^R-\Sigma r^N$ or to $\Sigma r^N-\Sigma r^R$.
\ClosingRule
\clearpage

\SourceLeaf{030}\ArithmeticHead{23}{R}{ON SOME SUMS.}
\NumberedItem{2}
\HistoricCitation{[From Scheda Ae, July 1800, S. 31.]}
\begin{center}\textit{The latest and most beautiful theorem.}\end{center}
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{Sums}&\begin{gathered}
\sin\frac0nP+\sin\frac1nP+\sin\frac4nP+\sin\frac9nP+\ldots+\sin\frac{(n-1)^2}{n}P\\[1ex]
\cos\frac0nP+\cos\frac1nP+\cos\frac4nP+\cos\frac9nP+\ldots+\cos\frac{(n-1)^2}{n}P
\end{gathered}
\end{array}
\]
\begingroup
\GaussNewcommand{\SumCell}[1]{\makebox[1.5em]{$#1$}}
\ifdefined\SumBraceBox\else\newsavebox{\SumBraceBox}\fi
\sbox{\SumBraceBox}{$\left\{\vphantom{\begin{array}{c}\surd n\\\surd n\end{array}}\right.$}
\[
\begin{array}{r@{}l}
\text{are}={}&\usebox{\SumBraceBox}\begin{array}{c|c|c|c|}
\SumCell{\surd n}&\SumCell{0}&\SumCell{0}&\SumCell{\surd n}\\
\SumCell{\surd n}&\SumCell{\surd n}&\SumCell{0}&\SumCell{0}
\end{array}\\[-.5ex]
\text{for }n\equiv{}&\hspace{\wd\SumBraceBox}\underbrace{\begin{array}{|c|c|c|c|}\hline
\SumCell{0}&\SumCell{1}&\SumCell{2}&\SumCell{3}
\end{array}}_{\text{mod. }4}
\end{array}
\]
\endgroup
\ClosingRule
\NumberedItem{3}
\HistoricCitation{[From Scheda Ae, July 1800, S. 32.]}
\noindent First $n\equiv1\ (\mathrm{mod.}\ 8)$
\[
\Sigma\cos\frac{RP}{n}-\Sigma\cos\frac{NP}{n}=+\surd n.
\]
\noindent Second $n\equiv5\ (\mathrm{mod.}\ 8)$
\[
\Sigma\cos\frac{RP}{n}-\Sigma\cos\frac{NP}{n}=+\surd n.
\]
\noindent Third $n\equiv3\ (\mathrm{mod.}\ 8)$
\[
\Sigma\sin\frac{RP}{n}-\Sigma\sin\frac{NP}{n}=+\surd n.
\]
\noindent Fourth $n\equiv7\ (\mathrm{mod.}\ 8)$
\[
\Sigma\sin\frac{RP}{n}-\Sigma\sin\frac{NP}{n}=+\surd n.
\]
\ClosingRule
\clearpage

\SourceLeaf{031}\ArithmeticHead{24}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\NumberedItem{4}
\begin{center}\textsc{Gauss to Olbers.}\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 267 ff.]}
\begin{flushright}Braunschweig, 1805 September 3.\end{flushright}
\par\indent I hope that it is only the press of your work, and not illness or anything else unpleasant, that is to blame for my not having had the pleasure of a letter from you for so long. My occupations, too, have for some time not been such as to offer much material to communicate to the geometer, and their results still less to the sympathetic friend. I have been led by various circumstances — partly by some letters from \textsc{Le Blanc} in Paris, who has studied my \textit{Disqu. Arith.} with genuine passion, made himself thoroughly familiar with them, and made a number of quite elegant communications to me about them, partly by the presence of a friend who is now also studying that work and often seeks my advice — and partly also by a kind of distaste for, or at least fatigue with, lifeless mechanical calculation, to take a break from it for once and take up my beloved arithmetical investigations again. You may still remember from our conversations in Bremen, especially on the fine afternoon we spent in the Vahr, that I have long had a very considerable collection of investigations, not so much in my desk as in my mind, which provide sufficient material for a second volume of the \textit{Disqu. Arith.}, and which, in my judgment at least, are just as remarkable as those contained in the first. But at the same time you may also remember my complaints about a theorem that is very interesting in itself and also serves as the foundation or capstone for a very considerable part of those investigations, that I had already known for over 2 years at the time, and that had thwarted all my efforts to find a satisfactory proof. This theorem is already in my \textit{Disq.} pg. 636\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{Werke I, S. 442, 443.]}\textsuperscript{]}\endgroup\ or rather
\clearpage
\SourceLeaf{032}\ArithmeticHead{25}{R}{GAUSS TO OLBERS.}
\noindent only a special case of it, namely the one in which $n$ is a prime number and to which, moreover, the other cases could be reduced here. What is written there from »Whatever root, therefore, etc.« to »are very remarkable« is rigorously proved there, but what follows, namely the determination of the sign of the root, is precisely what has always tormented me. This deficiency has spoiled for me everything else I found; and in 4 years scarcely a week can have gone by in which I did not make one or another fruitless attempt to untie this knot — and once again with particular vigor of late. But all the brooding and all the searching have been in vain; each time I have had to lay down my pen again in sorrow. At last, a few days ago, it was accomplished — not, however, through my laborious searching, but solely, I would say, by the grace of God. The riddle was solved as suddenly as lightning strikes; I myself would not be able to trace the guiding thread between what I knew before, what I had used in my last attempts — and what led to success. Strangely enough, the solution of the riddle now seems easier than many other things that probably did not hold me up for as many days as this did years, and surely no one, when I present this subject one day, will have any inkling of the long predicament in which it put me.
\par\medskip\noindent\makebox[\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\bigskip
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent The foregoing notes [1]—[3] belong to the theory of quadratic residues insofar as they constitute the first preliminary studies for the investigations that \textsc{Gauss} published in 1808 in the treatise \textit{Summatio quarundam serierum singularium} (Werke II, S. 9 ff.). For the history one may consult, besides letter [4], the diary entries Nr. 118 of May 1801 and Nr. 123 of 30. August 1805, as well as article 18 of \textsc{Bachmann}'s paper »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage
\endgroup

\SourceLeaf{033}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[DETERMINATION OF THE DECIDENT IN THE THEORY OF QUADRATIC RESIDUES.]}
\HistoricCitation{[From Notebook 18, Bd. Mathematische Brouillons, October 1805, S. 164.]}
\begingroup
\GaussNewcommand{\Decident}[2]{\left(\frac{\underline{#1}}{#2}\right)}
\par\indent Let us denote by $\Decident{k}{p}$ the number of products among the following
\[
k,\ 2k,\ 3k,\ \ldots,\ \tfrac12(p-1)k,
\]
\noindent whose least positive residues modulo $p$ fall below $\tfrac12p$; further, by $[x]$ the integer immediately less than the quantity $x$. You will have
\begin{align*}
1)\qquad \Decident{k}{p}&=\left[\frac{2k}{p}\right]+\left[\frac{4k}{p}\right]+\left[\frac{6k}{p}\right]+\ldots+\left[\frac{(p-1)k}{p}\right]\\
&\quad-2\left[\frac{k}{p}\right]-2\left[\frac{2k}{p}\right]-2\left[\frac{3k}{p}\right]-\ldots-2\left[\frac{\tfrac12(p-1)k}{p}\right],\\[1ex]
2)\qquad [x]+[-x]&=-1,\\[1ex]
3)\qquad \Decident{k}{p}+\Decident{-k}{p}&=\tfrac12(p-1),\\[1ex]
4)\qquad \Decident{k}{p}&=\tfrac14(p\mp1)(k-1)-3\left[\frac{k}{p}\right]-\left[\frac{2k}{p}\right]-3\left[\frac{3k}{p}\right]-\ldots\\
&=\tfrac14(p\mp1)(k-1)\\
&\quad-2\left\{\left[\frac{k}{p}\right]+\left[\frac{3k}{p}\right]+\left[\frac{5k}{p}\right]+\ldots+\left[\frac{\tfrac12(p-3)k}{p}\right]\right\}\\
&\quad-\left\{\left[\frac{k}{p}\right]+\left[\frac{2k}{p}\right]+\left[\frac{3k}{p}\right]+\ldots+\left[\frac{\tfrac12(p-1)k}{p}\right]\right\}.
\end{align*}
\clearpage
\SourceLeaf{034}\ArithmeticHead{27}{R}{DETERMINATION OF THE DECIDENT.}
\[
\begin{aligned}
\relax[x]+[2x]+[3x]+\ldots+[nx]&=0\left[\frac1x\right]\\
&\quad+1\left\{\left[\frac2x\right]-\left[\frac1x\right]\right\}\\
&\quad+2\left\{\left[\frac3x\right]-\left[\frac2x\right]\right\}\\
&\qquad\vdots\\
[nx]=h\qquad&\quad+h\left\{n-\left[\frac hx\right]\right\}
\end{aligned}
\]
\[
\left.\begin{aligned}
\relax[x]+[2x]+[3x]+\ldots+\overset{h}{[nx]}&\\
{}+\left[\frac1x\right]+\left[\frac2x\right]+\left[\frac3x\right]+\ldots+\left[\frac hx\right]&
\end{aligned}\right\}=nh.
\]
\begin{center}\textbf{REMARK.}\end{center}
\small
\par\indent The foregoing note constitutes preliminary work for the third proof of the law of reciprocity (Comm. Gott. 16, 1808, Werke II, S. 1 ff.). The formula proved here appears there as the \textit{Theorem} of art. 5 (Werke II, S. 7). Since the advance calculation of the positions of Juno and Ceres for the year 1808 is found on subsequent pages of the notebook, this note should probably be dated to 1806—1807. Cf. article 20 of \textsc{Bachmann}'s paper »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule
\vfill\hfill 4*\par
\clearpage\endgroup

\SourceLeaf{035}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{FIFTH PROOF OF THE FUNDAMENTAL THEOREM ON QUADRATIC RESIDUES.}
\HistoricCitation{[From Notebook 21, Bg. Essays, notes, and calculations relating to mathematics and astronomy. Begun September 1813, S. 4—5.]}
\par\indent I) Let $p$ be an (odd) prime number, $a$ a primitive root for the modulus $p$, and $x$ a quantity that remains indeterminate. We denote by $fx$ the function
\[
[1+]x+x^a+x^{aa}+x^{a^3}+x^{a^4}+x^{a^5}+\text{etc.}+x^{a^{p-2}}.
\]
\noindent One easily sees that
\[
fx-([1+]x+xx+x^3+\text{etc.}+x^{p-1})
\]
\noindent must be divisible by $1-x^p$, since the numbers $1,a,aa,a^3\ldots,a^{p-2}$ are congruent to the numbers $1,\allowbreak2,\allowbreak3,\allowbreak4,\allowbreak\ldots,\allowbreak p-1$ modulo $p$ (without regard to the order). Thus $fx$ has
\[
1+x+xx+\text{etc.}+x^{p-1}=\tfrac{1-x^p}{1-x}
\]
\noindent as a divisor. Thus, in general, if $n$ denotes any integer, $f(x^n)$ will also be divisible by $\frac{1-x^{np}}{1-x^n}$. But one can easily prove that
\[
\tfrac{1-x^{np}}{1-x^n}\text{ is divisible by }\tfrac{1-x^p}{1-x}
\]
\noindent if $n$ is not divisible by $p$; in this case, therefore, $f(x^n)$ will also be divisible by $\frac{1-x^p}{1-x}$. On the other hand, one easily sees that if $n$
\clearpage
\SourceLeaf{036}\ArithmeticHead{29}{R}{FIFTH PROOF OF THE FUNDAMENTAL THEOREM.}
\noindent is divisible by $p$, $f(x^n)-p$ w[ill] be divisible by $1-x^p$ and hence also by $\frac{1-x^p}{1-x}$.

II) Further, let
\[
x-x^a+x^{aa}-x^{a^3}+\text{etc.}-x^{a^{p-2}}
\]
\noindent be denoted by $\xi$. Then
\[
+x\xi-(x^2-x^{a+1}+x^{aa+1}-x^{a^3+1}+\text{etc.}-x^{a^{p-2}+1})=0
\]
\noindent and the quantities
\begingroup\small
\[
\begin{aligned}
-x^a\xi&-(x^{2a}-x^{aa+a}+x^{a^3+a}-x^{a^4+a}+\text{etc.}-x^{a^{p-1}+a}),\\
+x^{aa}\xi&-(x^{2aa}-x^{a^3+aa}+x^{a^4+aa}-x^{a^5+aa}+\text{etc.}-x^{a^p+aa}),\\
-x^{a^3}\xi&-(x^{2a^3}-x^{a^4+a^3}+x^{a^5+a^3}-x^{a^6+a^3}+\text{etc.}-x^{a^{p+1}+a^3}),\\
+x^{a^4}\xi&-(x^{2a^4}-x^{a^5+a^4}+x^{a^6+a^4}-x^{a^7+a^4}+\text{etc.}-x^{a^{p+2}+a^4})
\end{aligned}
\]
\begin{center}etc. up to\end{center}
\[
-x^{a^{p-2}}\xi-(x^{2a^{p-2}}-x^{a^{p-1}+a^{p-2}}+x^{a^p+a^{p-2}}-x^{a^{p+1}+a^{p-2}}+\text{etc.}-x^{a^{2p-4}+a^{p-2}})
\]
\endgroup
\noindent are each separately divisible by $1-x^p$. If one adds everything together, it is therefore clear that
\[
\xi\xi-f(x^2)+f(x^{a+1})-f(x^{aa+1})+f(x^{a^3+1})-\text{etc.}+f(x^{a^{p-2}+1})
\]
\noindent will be divisible by $1-x^p$, and hence also by $\frac{1-x^p}{1-x}$. But it is well known that among the numbers
\[
2,\ a+1,\ aa+1,\ a^3+1\text{ etc. up to }a^{p-2}+1
\]
\noindent only one, namely $a^{\frac12(p-1)}+1$, is divisible by $p$: according to the preceding theorem, therefore,
\[
\xi\xi\mp f(x^{a^{\frac12(p-1)}+1})
\]
\noindent and consequently $\xi\xi\mp p$ will be divisible by $\frac{1-x^p}{1-x}$, where the upper or lower sign applies according as $\tfrac12(p-1)$ is even or odd, i.e. according as $p$ is of the form $4m+1$ or $4m-1$.
\clearpage

\SourceLeaf{037}\ArithmeticHead{30}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\par\indent III) Let $q$ now be any odd (positive) number, so that $\tfrac12(q-1)$ is an integer. Consequently,
\[
(\xi\xi)^{\frac12(q-1)}-(\pm p)^{\frac12(q-1)}
\]
\noindent will be divisible by $\xi\xi-(\pm p)$, and hence also by $\frac{1-x^p}{1-x}$; the former quantity can also be written as follows:
\[
\xi^{q-1}\mp p^{\frac12(q-1)},
\]
\noindent where the upper sign will apply when at least one of the numbers $p,q$ is of the form $4m+1$, and the lower, on the other hand, when both are of the form $4m+3$.

IV) If we now assume further that $q$ too is a prime number distinct from $p$, it follows from the theorem given in the \textit{Disqu. Ar.} p. 46\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{Werke I, S. 42.]}\textsuperscript{]}\endgroup\ that
\[
\xi^q-(x^q-x^{aq}+x^{aaq}-x^{a^3q}+x^{a^4q}-\text{etc.}-x^{a^{p-2}q})
\]
\noindent will be divisible by $q$, or of the form $q\mathbf X$, so that $\mathbf X$ denotes a function with integer coefficients throughout. Now $q$ is congruent modulo $p$ to a power of $a$; let $q\equiv a^\mu$. Thus
\begingroup\small
\[
\begin{aligned}
&x^q-x^{aq}+x^{aaq}-\text{etc.}-x^{a^{p-2}q}\\
&\qquad-(x^{a^u}-x^{a^{u+1}}+x^{a^{\mu+2}}-x^{a^{\mu+3}}+\text{etc.}-x^{a^{p+\mu-2}})
\end{aligned}
\]
\endgroup
\noindent is divisible by $1-x^p$; it is, however, by this same quantity that
\[
x^{a^u}-x^{a^{\mu+1}}+x^{a^{\mu+2}}-x^{a^{\mu+3}}+\text{etc.}-x^{a^{p+\mu-2}}\mp\xi
\]
\noindent will also be divisible, where the upper or lower sign applies according as $\mu$ is even or odd, i.e. according as $q$ is a quadratic residue or nonresidue of $p$. To avoid causing confusion with the double signs, we will assume that the letter $\varepsilon$ denotes the quantity $+1$ in the former case and the quantity $-1$ in the second; consequently,
\[
x^q-x^{aq}+x^{aaq}-x^{a^3q}+\text{etc.}-x^{a^{p-2}q}-\varepsilon\xi
\]
\clearpage

\SourceLeaf{038}\ArithmeticHead{31}{R}{FIFTH PROOF OF THE FUNDAMENTAL THEOREM.}
\noindent or
\[
\xi^q-q\mathbf X-\varepsilon\xi
\]
\noindent will be divisible by $1-x^p$; it follows also, since by III) $\xi^q\mp\xi p^{\frac12(q-1)}$ is divisible by $\frac{1-x^p}{1-x}$, that
\[
\mp\xi p^{\frac12(q-1)}+q\mathbf X+\varepsilon\xi
\]
\noindent or
\[
q\mathbf X+(\varepsilon\mp p^{\frac12(q-1)})\xi
\]
\noindent will be divisible by $\frac{1-x^p}{1-x}$. It is therefore also by the same function that
\[
q\xi\mathbf X+(\varepsilon-(\pm p)^{\frac12q-1})\xi\xi
\]
\noindent and consequently also
\[
q\xi\mathbf X\pm p[\varepsilon-(\pm p)^{\frac12q-1}]
\]
\noindent are divisible, where the upper signs refer to the form $4m+1$ and the lower to the form $4m-1$ of $p$. Now if we assume that, when $\xi\mathbf X$ is divided by $\frac{1-x^p}{1-x}$ in the usual way, the remainder
\[
ax^{p-2}+bx^{p-3}+cx^{p-4}+\text{etc.}+l=R
\]
\noindent is obtained, then it is evident also that
\[
qR\pm p(\varepsilon-(\pm p)^{\frac12q-1})
\]
\noindent will be divisible by $\frac{x^p-1}{x-1}$, which is possible only if that quantity is identically $=0$. Thus we have
\[
lq\pm p\,(\varepsilon-(\pm p)^{\frac12(q-1)})=0,
\]
\noindent consequently,
\[
p(\varepsilon-(\pm p)^{\frac12q-1})
\]
\noindent is divisible by $q$, and hence so is $\varepsilon-(\pm p)^{\frac12q-1}$, a quantity that can also be represented by $\varepsilon\mp p^{\frac12(q-1)}$, if the upper sign is taken in the case where at least one of the quantities $p,q$ is of the form $4m+1$, and the lower, on the other hand, when both have the form $4m+3$. From this, therefore, we draw the conclusion:
\clearpage

\SourceLeaf{039}\ArithmeticHead{32}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\par\indent If $q$ is a quadratic residue of $p$, then, according to the rule just stated for the signs,
\[
p^{\frac12(q-1)}\equiv\pm1\ (\mathrm{mod.}\ q),
\]
\noindent so that $p$ too is a quadratic residue of $q$, provided at least one of the prime numbers $p,q$ is of the form $4m+1$, and a nonresidue of $q$ if both have the form $4m+3$.

If, on the other hand, $q$ is a quadratic nonresidue of $p$, so that $\varepsilon=-1$, then
\[
p^{\frac12(q-1)}\equiv\mp1\ (\mathrm{mod.}\ q),
\]
\noindent and consequently $p$ too is a nonresidue of $q$ in the former case and a residue in the other.

This is precisely the fundamental theorem itself.
\ClosingRule
\bigskip
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent The foregoing treatise, which dates from September of the year 1813, is a German presentation, differing only slightly from the Latin text of the \textit{Demonstratio sexta} (1818, Werke II, S. 55 ff.), of this proof of the law of reciprocity; the numbering of the proofs here is the reverse of that in the published treatise. Cf. Article 20 of \textsc{Bachmann}'s essay »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage
\endgroup

\SourceLeaf{040}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{THIRD PROOF OF THE FUNDAMENTAL THEOREM ON QUADRATIC RESIDUES IN A NEW GUISE.}
\HistoricCitation{[From Notebook 21, Bg, S. 6—8.]}
\par\indent 1. Let $m,M$ be two positive odd [coprime] numbers and let $mM=\mu$. We denote
\begingroup\small
\[
\begin{array}{r@{\ }l@{\ }r@{\ }l@{\quad}l}
\text{by }f&\text{the set of the}&\tfrac12(m-1)&\text{numbers}&1,2,3,\ldots,\tfrac12(m-1),\\
f'&&\tfrac12(m-1)&&\tfrac12(m+1),\tfrac12(m+3),\ldots,m-1,\\
F&&\tfrac12(M-1)&&1,2,3,\ldots,\tfrac12(M-1),\\
F'&&\tfrac12(M-1)&&\tfrac12(M+1),\tfrac12(M+3),\ldots,M-1,\\
\varphi&&\tfrac12(\mu-1)&&1,2,3,\ldots,\tfrac12(\mu-1),\\
\varphi'&&\tfrac12(\mu-1)&&\tfrac12(\mu+1),\tfrac12(\mu+3),\ldots,\mu-1.
\end{array}
\]
\endgroup
\noindent The numbers $f',F',\varphi'$ are consequently identical with $m-f,\ M-F,\ \mu-\varphi$.

2. We further denote by $A,B,C,D$, respectively, the sets of the least positive residues that, modulo $\mu$, all the numbers
\[
fM+Fm,\ fM+F'm,\ f'M+Fm,\ f'M+F'm
\]
\noindent give. The number of numbers in each will evidently be $\tfrac14(m-1)(M-1)$, so the total number will be $(m-1)(M-1)$. Further, one readily sees that they will all be distinct from one another and that none will be divisible by $m$ or by $M$; from this one concludes that, taken together, they are identical with the set of all numbers divisible neither by $m$ nor by $M$ that lie between the limits $0$ and $\mu$, i.e., in the two series $\varphi$ and $\varphi'$.
\vfill\noindent\small X$_1$.\hfill5\par\normalsize
\clearpage

\SourceLeaf{041}\ArithmeticHead{34}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\par\indent We also note that all the numbers $f'M+F'm$ are identical with
\[
(m-f)M+(M-F)m
\]
\noindent i.e., with
\[
2\mu-(fM+Fm);
\]
\noindent the numbers $D$ will therefore be the complements of the numbers $A$ to $\mu$, and for a similar reason the numbers $C$ will be the complements of the numbers $B$ to $\mu$.

3. We divide the numbers $A,B,C,D$ respectively into two classes $\alpha$ and $\alpha'$, $\beta$ and $\beta'$, $\gamma$ and $\gamma'$, $\delta$ and $\delta'$, so that $\alpha,\beta,\gamma,\delta$ contain those that are less than $\tfrac12\mu$, whereas $\alpha',\beta',\gamma',\delta'$ contain those that are greater than $\tfrac12\mu$. Taken together, $\alpha,\beta,\gamma,\delta$ will thus represent all the numbers divisible neither by $m$ nor by $M$ that are in $\varphi$, just as $\alpha',\beta',\gamma',\delta'$ together will represent the corresponding numbers in $\varphi'$. Now, since $Fm$ evidently gives all the numbers divisible by $m$ in $\varphi$ and $fM$ all those divisible by $M$ in $\varphi$, and all these numbers must be distinct (none can be divisible by both $m$ and $M$), $\varphi$ evidently consists of $\alpha,\beta,\gamma,\delta,Fm$ and $fM$; and similarly $\varphi'$ consists of $\alpha',\beta',\gamma',\delta'$, $F'm$ and $f'M$.

4. The number of numbers that pass from $A,B,C,D$ into the classes $\alpha,\beta,\gamma,\delta$ still remains undetermined, to be sure; but this much is clear: since $\delta$ and $\delta'$ together are the complements of $\alpha$ and $\alpha'$ together to $\mu$, $\delta$ will necessarily be the complements of $\alpha'$ and $\delta'$ the complements of $\alpha$. Likewise, $\gamma,\gamma'$ must be the complements of $\beta'$ and $\beta$ to $\mu$, respectively. Thus, if $p$ denotes the number of numbers in $\alpha$ and $q$ the number in $\beta$, there are
\[
\begin{array}{ll}
\text{in }\delta'\text{ likewise}&p\\
\text{in }\gamma'\text{ likewise}&q\\
\text{in }\alpha'\text{ or in }\delta\text{ on the other hand}&\tfrac14(m-1)(M-1)-p\\
\text{in }\beta'\text{ or in }\gamma\quad\text{however}&\tfrac14(m-1)(M-1)-q.
\end{array}
\]
\par\indent 5. The least residues of the $\tfrac12(m-1)$ numbers $fM$ modulo $m$ lie partly in $f$ and partly in $f'$; let the number of the latter be $n$, so the number of the former is $\tfrac12(m-1)-n$. Likewise, the least residues of the $\tfrac12(M-1)$ numbers $Fm$ modulo $M$ lie partly in $F$ and partly in $F'$; with the number of the latter set $=N$, that of the former will be $=\tfrac12(M-1)-N$.
\clearpage

\SourceLeaf{042}\ArithmeticHead{35}{R}{THIRD PROOF OF THE FUNDAMENTAL THEOREM.}
\par\indent 6. Let us now count all the numbers in $\varphi'$ that are congruent modulo $m$ to one of the numbers $fM$. Since $\varphi'$ is composed of $\alpha',\beta',\gamma',\delta',f'M$, $F'm$, and since all the numbers $\alpha',\beta'$ evidently have the property in question and none of the others has it, the required number will evidently be $=\tfrac12(m-1)(M-1)-p-q$. On the other hand, $\varphi'$ evidently also consists of the numbers
\[
\begin{array}{lll}
\tfrac12(\mu+1),&\tfrac12(\mu+3)&,\ldots,\tfrac12(M+1)m-1\\
\tfrac12(M+1)m,&\tfrac12(M+1)m+1,&\ldots,\tfrac12(M+3)m-1\\
\tfrac12(M+3)m,&\tfrac12(M+3)m+1,&\ldots,\tfrac12(M+5)m-1\\
\tfrac12(M+5)m,&\tfrac12(M+5)m+1,&\ldots,\tfrac12(M+7)m-1\\
\multicolumn{3}{c}{\text{etc. up to}}\\
(M-1)m,&(M-1)m+1,&\ldots,\mu-1
\end{array}
\]
\noindent or
\begingroup\small
\[
\begin{array}{l@{\quad}c}
&\begin{gathered}\text{among which numbers}\\\text{with the property in question}\\\text{are found}\end{gathered}\\
\tfrac12(M-1)m+f'&n\\
\tfrac12(M+1)m,\ \tfrac12(M+1)m+f,\ \tfrac12(M+1)m+f'&\tfrac12(m-1)\\
\tfrac12(M+3)m,\ \tfrac12(M+3)m+f,\ \tfrac12(M+3)m+f'&\tfrac12(m-1)\\
\tfrac12(M+5)m,\ \tfrac12(M+5)m+f,\ \tfrac12(M+5)m+f'&\tfrac12(m-1)\\
\multicolumn{1}{c}{\text{etc.}}&\\
(M-1)m,\quad(M-1)m+f,\quad(M-1)m+f',&\tfrac12(m-1).
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}In this way, then, the total number amounts to $n+\tfrac14(M-1)(m-1)$, and one thus has the equation
\[
n=\tfrac14(m-1)(M-1)-p-q.
\]
\par\indent 7. If we similarly separate out from $\varphi'$ all the numbers that are congruent modulo $M$ to one of the numbers $Fm$, these are the numbers $\alpha'$ and $\gamma'$, so their number is $\tfrac14(m-1)(M-1)-p+q$. The same number, however, is found by a second decomposition of $\varphi'$ into
\[
\tfrac12M(m-1)+F',\ f'M,\ f'M+F,\ f'M+F'
\]
\noindent $=N+\tfrac14(M-1)(m-1)$. We thus have\par
\[
N=-p+q.
\]
\par\vfill\noindent\hfill5*\par
\clearpage

\SourceLeaf{043}\ArithmeticHead{36}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\par\indent 8. It follows, then, that
\[
N-n=2q-\tfrac14(m-1)(M-1);
\]
\noindent so $N$ and $n$ are both even or both odd whenever $\tfrac14(m-1)(M-1)$ is even, i.e., whenever at least one of the numbers $m,M$ is of the form $4k+1$; on the other hand, of $N,n$ one must necessarily be even and the other odd when $\tfrac14(m-1)(M-1)$ is odd, i.e., when the two numbers $m,M$ are both of the form $4k+3$.

\textit{From this the fundamental theorem follows of itself.}

In this guise of the proof, its true crux stands out more clearly than in the one in which the proof in the Göttingischen Commentationen Bd. XVI\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{1808, Werke II, S. 1 ff.]}\textsuperscript{]}\endgroup\ appears.
\begin{flushright}Novbr. 12. [1813]\end{flushright}
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent The foregoing »new guise« of the third proof (Werke II, S. 1) differs (cf. article 20 of \textsc{Bachmann}'s essay »Über \textsc{Gauss}' zahlentheoretische Arbeiten«) from the fifth proof (1818, Werke II, S. 51 ff.) only in its development.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{044}\NoSourceHead
\HistoricTitle{[CUBIC AND BIQUADRATIC RESIDUES.]}
\SourceGroup{V}
\HistoricTitle{[TWO THEOREMS ON CUBIC AND BIQUADRATIC RESIDUES.]}
\HistoricCitation{[From Notebook 18, Bd. Mathematische Brouillons, October 1805, cover.]}
\par\indent If for a prime number $p$ a representation in the form
\[
aa+27bb
\]
\noindent is possible, then $2$ is a cubic residue of $p$.

If for the same prime number a representation in the form
\[
aa+64bb
\]
\noindent is possible, then $\pm2$ is a biquadratic residue of $p$.
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent Cf. in this connection the note printed in Werke VIII, S. 6, as well as the \textit{Theoria Residuorum Biquadraticorum, Commentatio secunda} (1832) art. 24, Werke II, S. 95, 96.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{045}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{[ON THE THEORY OF COMPLEX INTEGERS.]}
\HistoricCitation{[A slip of paper in Ec2, box 43.]}
\NumberedItem{1}
\par\indent\textit{If $a,b$ are relatively prime, then either both $ax+by$ and $ay-bx$ or neither will be divisible by $aa+bb$.}

\textit{Pr[oof.]}

If one multiplies the two identities
\[
\begin{aligned}
(a-bi)(x+iy)&=ax+by+(ay-bx)i\\
(a+bi)(\alpha-\beta i)&=a\alpha+b\beta+(b\alpha-a\beta)i
\end{aligned}
\]
\noindent together, one obtains, identically,
\[
\begin{gathered}
(aa+bb)\{\alpha x+\beta y+(\alpha y-\beta x)i\}=(a\alpha+b\beta)(ax+by)+\\
+(a\beta-b\alpha)(ay-bx)+\{(a\alpha+b\beta)(ay-bx)+(ax+by)(b\alpha-a\beta)\}i.
\end{gathered}
\]
\par\indent If, therefore, one determines $\alpha,\beta$ so that
\[
a\alpha+b\beta=1,
\]
\noindent then one obtains
\[
\begin{aligned}
(aa+bb)(\alpha x+\beta y)+(b\alpha-a\beta)(ay-bx)&=ax+by\\
(aa+bb)(\alpha y-\beta x)-(b\alpha-a\beta)(ax+by)&=ay-bx.
\end{aligned}
\]
\par\indent The $\begin{pmatrix}\text{first}\\\text{second}\end{pmatrix}$ equation proves that if $\begin{pmatrix}ay-bx\\ax+by\end{pmatrix}$ is divisible by $aa+bb$, then $\begin{pmatrix}ax+by\\ay-bx\end{pmatrix}$ will be so as well.
\clearpage

\SourceLeaf{046}\ArithmeticHead{39}{R}{ON COMPLEX INTEGERS.}
\NumberedItem{2}
\par\indent If a prime number
\[
p=3n+1=x^2+3y^2,
\]
\noindent then
\[
2x\equiv\frac{\tfrac32n(\tfrac32n-1)\ldots(n+1)}{1\ldots\tfrac12n}\qquad(\mathrm{m[od.]}\ p)
\]
\par\indent Under the same assumption one has
\[
4p=l^2+27m^2
\]
\noindent and
\[
l\equiv\frac{-(n+1)(n+2)\ldots2n}{1.2\ldots n}.
\]
\par\indent If a prime number
\[
p=8n+1=a^2+2b^2,
\]
\noindent then
\[
2a\equiv\frac{4n\ldots(3n+1)}{1\ldots n};
\]
\noindent if
\[
p=8n+3=a^2+2b^2,
\]
\noindent then
\[
2a\equiv\frac{(4n+1)\,4n\ldots(3n+2)}{1\ldots n}.
\]
\ClosingRule
\NumberedItem{3}
\HistoricCitation{[Slip of paper in Ec3, box 43]}
\par\indent The modulus $a+ib$ and $aa+bb=D$.

Least residue of $x+iy\ (\mathrm{mod.}\ a+bi)$
\[
x+iy-(a+ib)\left\{\left[\frac{ax+by}{D}\right]+i\left[\frac{ay-bx}{D}\right]\right\}.
\]
\clearpage

\ifcsname ResidueTable\endcsname\expandafter\renewenvironment\else\expandafter\newenvironment\fi{ResidueTable}[1]{\begingroup\small\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}\[\begin{array}{#1}}{\end{array}\]\endgroup}
\GaussNewcommand{\PowerTitle}{\begin{center}\textit{Powers of the primitive root.}\end{center}}
\GaussNewcommand{\IndexTitle}{\begin{center}\textit{Indices of the elementary quantities.}\end{center}}
\SourceLeaf{047}\ArithmeticHead{40}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\begin{center}Modulus $-7+10i,\quad D=149.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&10&-6-2i&20&+2+3i&30&-3-5i\\
1&-1-i&11&-6+i&21&+1-5i&31&+5-2i\\
2&+2i&12&-3-2i&22&+1-6i&32&+3+4i\\
3&+2-2i&13&+1+5i&23&-5i&33&-6+3i\\
4&-4&14&-3+4i&24&+2-5i&34&-1-4i\\
5&+4+4i&15&+7-i&25&-7i&35&-3+5i\\
6&-7+2i&16&+2+i&26&-3i&36&+1+8i\\
7&-1-2i&17&-1-3i&27&-3+3i&37&+i\\
8&-1+3i&18&-2+4i&28&+6&&\text{etc.}\\
9&+4-2i&19&+6-2i&29&+4+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&37&+5+2i&61&+5-6i&18&-3-10i&99\\
+1+i&75&+5-2i&31&-3+8i&9&-7+8i&76\\
+1-i&38&+1+6i&122&-3-8i&15&-7-8i&54\\
+1+2i&81&+1-6i&22&+5+8i&50&-11&107\\
+1-2i&127&+5+4i&72&+5-8i&77&-11+4i&59\\
-3&137&+5-4i&121&+9+4i&17&-11-4i&8\\
-3+2i&57&-7&136&+9-4i&56&-7-10i&101\\
-3-2i&12&-7+2i&6&+1+10i&43&&\\
+1+4i&108&-7-2i&104&+1-10i&102&&\\
+1-4i&140&+5+6i&132&-3+10i&76&&
\end{ResidueTable}
\clearpage

\SourceLeaf{048}\ArithmeticHead{41}{R}{ON COMPLEX INTEGERS.}
\begin{center}Modulus $-11+4i,\quad D=137.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&9&-2+5i&18&-2-2i&27&+3-2i\\
1&+1+2i&10&-1-3i&19&+2-6i&28&+3-7i\\
2&-3+4i&11&-6-i&20&+3+2i&29&+6+3i\\
3&-6i&12&-2i&21&-5-3i&30&-4+4i\\
4&+1-2i&13&+4-2i&22&+5-2i&31&+3+3i\\
5&+5&14&+4-5i&23&+5-3i&32&+4-6i\\
6&+1-i&15&-1-4i&24&-4&33&+1-5i\\
7&+3+i&16&-4-2i&25&+3i&34&+i\\
8&-3-4i&17&+4+i&26&+5-i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&34&+1-4i&119&-7-2i&32&+1+10i&\\
+1+i&40&+5+2i&111&+5+6i&&+1-10i&\\
+1-i&6&+5-2i&22&+5-6i&&-3+10i&\\
+1+2i&1&+1+6i&125&-3+8i&&-3-10i&\\
+1-2i&4&+1-6i&45&-3-8i&&-7+8i&\\
-3&127&+5+4i&51&+5+8i&&-7-8i&\\
-3+2i&95&+5-4i&105&+5-8i&&-11&58\\
-3-2i&88&-7&98&+9+4i&97&-11-4i&104\\
+1+4i&83&-7+2i&13&+9-4i&114&&
\end{ResidueTable}
\begin{center}Modulus $11,\quad D=121.$\end{center}
\begin{center}[\textit{Powers of the primitive root.}]\end{center}
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&8&+3+4i&16&+4+2i&24&+4\\
1&+3-2i&9&-5-5i&17&+5-2i&25&+1+3i\\
2&+5-i&10&-3-5i&18&-5i&26&-2-4i\\
3&+2-2i&11&+3+2i&19&+1-4i&27&-3+3i\\
4&+2+i&12&+2&20&-5-3i&28&-3+4i\\
5&-3-i&13&-5-4i&21&+1+i&29&-1-4i\\
6&+3i&14&-1-2i&22&+5+i&30&+i\\
7&-5-2i&15&+4-4i&23&-5+4i&&
\end{ResidueTable}
\vfill\noindent\small X$_1$.\hfill6\par\normalsize
\clearpage

\SourceLeaf{049}\ArithmeticHead{42}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
i&30&+1-4i&19&-7-2i&56&+1+10i&111\\
+1+i&21&+5+2i&67&+5+6i&39&+1-10i&21\\
+1-i&111&+5-2i&17&+5-6i&69&-3+10i&5\\
+1+2i&74&+1+6i&112&-3+8i&57&-3-10i&55\\
+1-2i&94&+1-6i&32&-3-8i&27&-7+8i&98\\
-3&36&+5+4i&73&+5+8i&40&-7-8i&118\\
-3+2i&61&+5-4i&83&+5-8i&80&&\\
-3-2i&71&-7&24&+9+4i&46&&\\
+1+4i&89&-7+2i&16&+9-4i&26&&
\end{ResidueTable}
\bigskip
\begin{center}Modulus $-7+8i,\quad D=113$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&8&+7&16&+4+3i&24&+4\\
1&+1-4i&9&+1-5i&17&+2+3i&25&+5-i\\
2&+1+6i&10&+4-3i&18&-1-4i&26&-5+2i\\
3&+2-4i&11&+1+3i&19&-2-i&27&-6\\
4&+2+2i&12&-2&20&+1-i&28&+i\\
5&+3+2i&13&+5&21&+5+2i&&\\
6&+4-2i&14&-1+3i&22&-1-2i&&\\
7&-3-3i&15&+3&23&+6+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&28&+1+4i&74&-7&64&+5-8i&12\\
+1+i&48&+1-4i&1&-7+2i&55&+9+4i&70\\
+1-i&20&+5+2i&21&-7-2i&53&+9-4i&3\\
+1+2i&78&+5-2i&82&+5+6i&42&+1+10i&97\\
+1-2i&47&+1+6i&2&+5-6i&32&+1-10i&110\\
-3&71&+1-6i&107&-3+8i&24&-3+10i&31\\
-3+2i&45&+5+4i&7&-3-8i&25&-3-10i&49\\
-3-2i&61&+5-4i&59&+5+8i&39&-7-8i&20
\end{ResidueTable}
\clearpage

\SourceLeaf{050}\ArithmeticHead{43}{R}{ON COMPLEX INTEGERS.}
\begin{center}Modulus $-3+10i,\quad D=109$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&-4+2i&14&-4+i&21&+1-5i\\
1&-1-2i&8&-2+3i&15&-4+4i&22&+2-4i\\
2&-3+4i&9&-2-2i&16&+2+i&23&+3i\\
3&+1-i&10&+1-4i&17&-5i&24&+6-3i\\
4&-3-i&11&+1+5i&18&+3-2i&25&-5+4i\\
5&+4-3i&12&-4&19&+3-i&26&+3+3i\\
6&-2i&13&-3-5i&20&+5-2i&27&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&27&+1+4i&95&-7&26&+5-8i&63\\
+1+i&30&+1-4i&10&-7+2i&67&+9+4i&57\\
+1-i&3&+5+2i&102&-7-2i&58&+9-4i&59\\
+1+2i&55&+5-2i&20&+5+6i&94&+1+10i&66\\
+1-2i&97&+1+6i&69&+5-6i&88&+1-10i&87\\
-3&50&+1-6i&76&-3+8i&6&-3-10i&83\\
-3+2i&72&+5+4i&38&-3-8i&106&&\\
-3-2i&35&+5-4i&79&+5-8i&86&&
\end{ResidueTable}
\bigskip
\begin{center}Modulus $+1+10i,\quad D=101$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&-1+3i&14&+3+3i&21&-2+5i\\
1&+1+i&8&-4+2i&15&-1-4i&22&+3+2i\\
2&+2i&9&+4-3i&16&+3-5i&23&+0-5i\\
3&-2+2i&10&-3+2i&17&-2-i&24&-5-4i\\
4&-4&11&-5-i&18&-1-3i&25&+i\\
5&-4-4i&12&-3+4i&19&+2-4i&&\\
6&+1+2i&13&+3&20&-4-i&&
\end{ResidueTable}
\vfill\hfill6*\par
\clearpage

\SourceLeaf{051}\ArithmeticHead{44}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&25&-3-2i&72&+5+4i&74&-3+8i&94\\
+1+i&1&+1+4i&65&+5-4i&91&-3-8i&3\\
+1-i&76&+1-4i&45&-7&43&+5+8i&58\\
+1+2i&6&+5+2i&96&-7+2i&82&+5-8i&59\\
+1-2i&42&+5-2i&11&-7-2i&89&+9+4i&86\\
-3&63&+1+6i&29&+5+6i&30&+9-4i&18\\
-3+2i&10&+1-6i&83&+5-6i&99&+1-10i&77
\end{ResidueTable}
\bigskip
\begin{center}Modulus $+9+4i,\quad D=97.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&+4+i&14&-3&21&-3+i\\
1&+1+i&8&+3+5i&15&-3-3i&22&-4-2i\\
2&+2i&9&+2-i&16&-4+3i&23&-2-6i\\
3&-2+2i&10&+3+i&17&+2+3i&24&+i\\
4&-4&11&+2+4i&18&+3-4i&&\\
5&+5&12&+2-3i&19&-2-5i&&\\
6&-4+i&13&+5-i&20&-1+2i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r}
+i&24&-3-2i&84\\
+1+i&1&+1+4i&78\\
+1-i&73&+1-4i&79\\
+1+2i&33&+5+2i&22\\
+1-2i&68&+5-2i&43\\
-3&14&+1+6i&80\\
-3+2i&41&+1-6i&87
\end{ResidueTable}
\clearpage

\SourceLeaf{052}\ArithmeticHead{45}{R}{ON COMPLEX INTEGERS.}
\begin{center}Modulus $+5+8i,\quad D=89.$\end{center}
\begin{center}[\textit{Powers of the primitive root.}]\end{center}
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&6&-5&12&+4+2i&18&-2+i\\
1&+1-i&7&+3&13&-2+3i&19&-1+3i\\
2&-2i&8&+3-3i&14&-4-3i&20&+2+4i\\
3&-2-2i&9&+5+2i&15&+1-4i&21&+1-6i\\
4&-4&10&-1+2i&16&+2+3i&22&+i\\
5&+4-i&11&+1+3i&17&+5+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&22&-3+2i&38&+1+6i&56&-7-2i&\\
+1+i&23&-3-2i&35&+1-6i&21&+5+6i&\\
+1-i&1&+1+4i&27&+5+4i&26&+5-6i&\\
+1+2i&84&+1-4i&15&+5-4i&33&-3+8i&\\
+1-2i&54&+5+2i&9&-7&83&-3-8i&\\
-3&51&+5-2i&52&-7+2i&63&+5-8i&
\end{ResidueTable}
\bigskip
\begin{center}Modulus $-3+8i,\quad D=73.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&5&+4-i&10&+4-3i&15&-1-3i\\
1&+1+i&6&-3&11&-1-2i&16&-1+4i\\
2&+2i&7&-3-3i&12&+1-3i&17&-2-5i\\
3&-2+2i&8&-3+2i&13&+4-2i&18&+i\\
4&-4&9&+3+2i&14&-2-i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&18&-3+2i&8&+1+6i&13&-7-2i&1\\
+1+i&1&-3-2i&45&+1-6i&3&+5+6i&61\\
+1-i&55&+1+4i&23&+5+4i&69&+5-6i&57\\
+1+2i&47&+1-4i&52&+5-4i&31&-3-8i&62\\
+1-2i&32&+5+2i&66&-7&51&&\\
-3&6&+5-2i&35&-7+2i&10&&
\end{ResidueTable}
\clearpage

\SourceLeaf{053}\ArithmeticHead{46}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\begin{center}Modulus $+5+6i,\quad D=61.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&-4&8&-1+4i&12&-3\\
1&-1-i&5&-1-2i&9&+1+2i&13&-2-3i\\
2&+2i&6&-1+3i&10&+3-i&14&+5\\
3&+2-2i&7&-2+3i&11&+1+4i&15&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&15&-3&12&+5+2i&19&+5-4i&46\\
+1+i&31&-3+2i&58&+5-2i&6&-7&53\\
+1-i&16&-3-2i&22&+1+6i&4&-7+2i&55\\
+1+2i&35&+1+4i&11&+1-6i&29&-7-2i&56\\
+1-2i&39&+1-4i&38&+5+4i&32&+5-6i&1
\end{ResidueTable}
\bigskip
\begin{center}Modulus $-7+2i,\quad D=53.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&-4&8&-3i&12&-4-2i\\
1&+1+i&5&-2+3i&9&-4-i&13&+i\\
2&+2i&6&+2-i&10&+1+2i&&\\
3&-2+2i&7&+3+i&11&-3+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&13&-3&47&+5+2i&51&+5-4i&16\\
+1+i&1&-3+2i&30&+5-2i&15&-7&28\\
+1-i&40&-3-2i&18&+1+6i&27&-7+2i&17\\
+1+2i&19&+1+4i&24&+1-6i&7&&\\
+1-2i&36&+1-4i&25&+5+4i&9&&
\end{ResidueTable}
\clearpage

\SourceLeaf{054}\ArithmeticHead{47}{R}{ON COMPLEX INTEGERS.}
\begin{center}Modulus $7,\quad D=49.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&+3i&8&-2&12&+i\\
1&+1-2i&5&-1+3i&9&-2-3i&&\\
2&-3+3i&6&-2-2i&10&-1+i&&\\
3&+3+2i&7&+1+2i&11&+1+3i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&12&+1-2i&1&+1+4i&29&+1+6i&34\\
+1+i&46&-3&16&+1-4i&11&+1-6i&46\\
+1-i&34&-3+2i&45&+5+2i&42&+5+4i&9\\
+1+2i&7&-3-2i&27&+5-2i&6&+5-4i&15
\end{ResidueTable}
\bigskip
\begin{center}Modulus $+5+4i,\quad D=41.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&3&+1-3i&6&+2+2i&9&-1-3i\\
1&-2+i&4&-2i&7&-1+2i&10&+i\\
2&-1+i&5&-3&8&-4&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&10&+1-2i&27&+1+4i&8&+1+6i&15\\
+1+i&32&-3&5&+1-4i&39&+1-6i&33\\
+1-i&22&-3+2i&3&+5+2i&4&+5-4i&32\\
+1+2i&31&-3-2i&6&+5-2i&29&&
\end{ResidueTable}
\bigskip
\begin{center}Modulus $+1+6i,\quad D=37.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&3&+2+2i&6&-1+2i&9&+i\\
1&-1+i&4&+2-i&7&-3i&&\\
2&-2i&5&-1+3i&8&-2+3i&&
\end{ResidueTable}
\clearpage

\SourceLeaf{055}\ArithmeticHead{48}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&9&+1-2i&24&+1+4i&2&+1-6i&11\\
+1+i&28&-3&34&+1-4i&3&&\\
+1-i&19&-3+2i&32&+5+2i&5&&\\
+1+2i&13&-3-2i&17&+5-2i&10&&
\end{ResidueTable}
\begin{center}Modulus $+5+2i,\quad D=29.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&2&-2i&4&+1+2i&6&-3+i\\
1&-1+i&3&+2+2i&5&+2+i&7&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&7&+1+2i&4&-3+2i&13&+1-4i&1\\
+1+i&22&+1-2i&26&-3-2i&9&+5-2i&11\\
+1-i&15&-3&3&+1+4i&20&&
\end{ResidueTable}
\begin{center}Modulus $+1+4i,\quad D=17.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r||r|r}
0&1&1&+1-2i&2&-2&3&+1-i&4&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r||r|r}
+i&4&+1-i&3&+1-2i&1&-3+2i&7&+1-4i&10\\
+1+i&7&+1+2i&6&-3&3&-3-2i&5&&
\end{ResidueTable}
\begin{center}Modulus $-3+2i,\quad D=13.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&1&+1-i&2&-2i&3&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&3&+1-i&1&+1-2i&11&-3-2i&7\\
+1+i&4&+1+2i&10&-3&2&&
\end{ResidueTable}
\clearpage

\SourceLeaf{056}\ArithmeticHead{49}{R}{ON COMPLEX INTEGERS.}
\begin{center}Modulus $3,\quad D=9.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r}
0&+1&1&+1-i&2&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&2&1+i&3&1+2i&1&1-2i&3
\end{ResidueTable}
\begin{center}Modulus $1+2i,\quad D=5.$\end{center}
\begin{center}\textit{Primitive root.}\end{center}
\[+i\]
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&1&1+i&3&1-i&2&1-2i&1
\end{ResidueTable}
\begin{center}
\begin{tikzpicture}[x=.23cm,y=.23cm,line width=.45pt,font=\scriptsize]
\foreach \x in {0,...,24}{\foreach \y in {0,...,24}{\fill (\x,\y) circle[radius=.075];}}
\foreach \x in {0,6,12,18,24}{\draw (\x,0)--(\x,24);}
\foreach \y in {0,6,12,18,24}{\draw (0,\y)--(24,\y);}
\draw[line width=.65pt] (2,8)--(10,21)--(23,13)--(15,0)--cycle;
\draw[line width=.6pt] (8.5,4)--(12.5,10.5)--(19,6.5)--(15,0)--cycle;
\draw[line width=.6pt] (12.5,10.5)--(15,0) (8.5,4)--(19,6.5);
\foreach \x/\y in {2/8,10/21,23/13,12.5/10.5}{\draw[fill=white] (\x,\y) circle[radius=.16];}
\node[fill=white,inner sep=.1pt] at (12.6,3.0) {$0$};
\node[fill=white,inner sep=.1pt] at (15.6,4.0) {$1$};
\node[fill=white,inner sep=.1pt] at (14.6,7.4) {$2$};
\node[fill=white,inner sep=.1pt] at (11.6,6.5) {$3$};
\node[below] at (12,-.7) {$13+8i$};
\end{tikzpicture}
\end{center}
\vfill\noindent\small X$_1$.\hfill7\par\normalsize
\clearpage

\SourceLeaf{057}\ArithmeticHead{50}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\begin{center}$481\quad\text{Div. per }9+20i$\end{center}
\begin{ResidueTable}{r|r}
52+169i&208+195i\\
65+91i&221+117i\\
78+13i&234+39i\\
130+182i&74+111i\\
143+104i&148+222i\\
156+26i&185+37i
\end{ResidueTable}
\bigskip
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent For note [2], one should compare the relevant remarks in Article 21 of \textsc{Bachmann}'s paper »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.

Note [3] agrees fully (according to a communication from P. \textsc{Bachmann}) with the relevant determinations in the \textit{Commentatio secunda} (Werke II, S. 113 ff.) on biquadratic residues. For each of the moduli considered, the tables first give the residues\footnote{But these are not in every case the \textls[120]{least} residues according to the formula given in the text (S. 39).} of the first $\tfrac14(D-1)$ \textit{powers of a primitive root} up to the residue $i$, from which the residues of the subsequent powers can easily be obtained. Then follow the \textit{indices} for the unit $i$ and the prime factors $1+i$ and $\alpha+\beta i$, for which $\alpha\equiv1\ (\mathrm{mod.}\ 4)$ and the norm $\alpha^2+\beta^2$ is less than $D$, except for the prime number $a+bi$ itself.

For the moduli $-3+2i$, $3$ and $1+2i$, the manuscript has \textls[120]{elementary root} instead of \textls[120]{primitive root}.

In the large, tilted inner square (drawn in red in the manuscript), the figure contains a complete residue system modulo $13+8i$, a quarter of which is cut off by the smaller square.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{058}\NoSourceHead
\SourceGroup{VII}
\HistoricTitle{PROOF OF A THEOREM IN HIGHER ARITHMETIC BELONGING TO THE THEORY OF BIQUADRATIC RESIDUES.}
\HistoricCitation{[From Notebook 21, Bg, S. 5, 6.]}
\par\indent Let $a$ be a positive or negative integer of the form $4m+1$, and $n$ a positive integer having no divisor in common with $a$. Let $f$ denote the collection of the numbers $1,2,3,\ldots,n$, $f'$ the odd ones among them, and $f''$ the even ones; further, let $g$ denote the numbers $\tfrac12f''$, or all the numbers $1,2,3,\ldots,\tfrac12n$ or $1,2,3,\ldots,\tfrac12(n-1)$, according as $n$ is even or odd, and $h$ the remaining numbers $\tfrac12n+1$, $\tfrac12n+2,\ldots,n$ or $\tfrac12(n+1)$, $\tfrac12(n+3),\ldots,n$. One then has
\[
\tfrac14n(a-1)=\sum\left[\frac{fa}{4n}+\frac14\right]+\sum\left[\frac{fa}{4n}+\frac12\right]
\]
\[
\begin{aligned}
\tfrac14n(a-1)&=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{ha}{2n}\right]
=\sum\left[\frac{ga}{2n}+\frac12\right]-\sum\left[\frac{ga}{2n}\right]+\sum\left[\frac{fa}{2n}\right]\\
&=\sum\left[\frac{ga}{2n}+\frac12\right]-\sum\left[\frac{ga}{2n}\right]+\sum\left[\frac{fa}{4n}\right]+\sum\left[\frac{fa}{4n}+\frac12\right]\\
&=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{f'a}{4n}\right]+\sum\left[\frac{fa}{4n}+\frac12\right],
\end{aligned}
\]
\noindent consequently
\[
\sum\left[\frac{fa}{4n}+\frac14\right]=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{f'a}{4n}\right]
\]
\noindent and
\[
\sum\left[\frac{fa}{4n}+\frac12\right]-\sum\left[\frac{fa}{4n}+\frac14\right]=\sum\left[\frac{f'a}{4n}+\frac12\right]-\sum\left[\frac{f'a}{4n}\right].
\]
\noindent But now one has
\[
\left[\frac{ha}{4n}+\frac12\right]-\left[\frac{ha}{4n}+\frac14\right]=\left[\frac{(n-h)a}{4n}+\frac12\right]-\left[\frac{(n-h)a}{4n}+\frac14\right],
\]
\par\vfill\noindent\hfill7*\par
\clearpage

\SourceLeaf{059}\ArithmeticHead{52}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\noindent thus
\[
\sum\left[\frac{fa}{4n}+\frac12\right]-\sum\left[\frac{fa}{4n}+\frac14\right]=2\sum\left[\frac{ga}{4n}+\frac12\right]-2\sum\left[\frac{ga}{4n}+\frac14\right],
\]
\noindent when $n$ is odd,
\[
=2\sum\left[\frac{ga}{4n}+\frac12\right]-2\sum\left[\frac{ga}{4n}+\frac14\right]-\left[\frac a8+\frac12\right]+\left[\frac a8+\frac14\right],
\]
\noindent when $n$ is even.

The theorem can thus also be expressed as follows:\newline
»The sum of all
\[
\left[\frac{f'a}{4n}+\frac12\right]-\left[\frac{f'a}{4n}\right],
\]
\noindent where $f'$ denotes all the odd numbers up to $n$ inclusive, is equal to twice the sum of all
\[
\left[\frac{ga}{4n}+\frac12\right]-\left[\frac{ga}{4n}+\frac14\right],
\]
\noindent when $g$ denotes all the numbers up to $\tfrac12n$, except that for $g=\tfrac12n$ only half the value must be counted«.
\ClosingRule
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent\textsc{Gauss} has not indicated more precisely the occasions on which the theorem given here can be used in the theory of biquadratic residues; presumably it served him in transformations like those that occur in the \textit{Commentatio secunda}, art. 73—75, Werke II, S. 143 ff. and in related notes.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{060}\NoSourceHead
\SourceGroup{VIII}
\HistoricTitle{[ON THE RECIPROCITY LAW FOR QUADRATIC AND BIQUADRATIC RESIDUES.]}
\HistoricCitation{[On a cover sheet in Ec2, Box 43.]}
\NumberedItem{1}
\begin{center}\textit{The fundamental theorem for quadratic residues.}\end{center}
\par\indent Let
\[
\begin{aligned}
\left(\frac ba\right)&=1&&\text{if }b\mathrm{R}a\\
\left(\frac ba\right)&=-1&&\text{if }b\mathrm{N}a.
\end{aligned}
\]
\noindent Then ($a,b$ odd and positive) one has
\[
2\left(\frac ba\right)\left(\frac ab\right)=1+\left(\frac{-1}a\right)+\left(\frac{-1}b\right)-\left(\frac{-1}a\right)\left(\frac{-1}b\right).
\]
\NumberedItem{2}
\par\indent The distinct numbers to which all numbers are congruent modulo $a+ib$ can best be represented in \textit{two} collections; namely
\[
\begin{array}{rl}
1)&\alpha+i\alpha',\ \text{where }\alpha,\alpha'\text{ range over all the even numbers between }-a\text{ and }+a,\\
2)&\beta+i\beta',\ \text{where }\beta,\beta'\text{ range over all the odd numbers between }-b\text{ and }+b
\end{array}
\]
\noindent represented.
\clearpage

\SourceLeaf{061}\ArithmeticHead{54}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\NumberedItem{3}
\par\indent If $a+bi$, $a'+b'i$ are prime numbers; $a,a'$ odd, $b,b'$ even, and
\[
\begin{aligned}
(a'+b'i)^{\tfrac14(aa+bb-1)}&\equiv i^\mu\ (\mathrm{mod.}\ a+bi)\\
(a+bi)^{\tfrac14(a'a'+b'b'-1)}&\equiv i^{\mu'}\ (\mathrm{mod.}\ a'+b'i),
\end{aligned}
\]
\noindent then
\[
\mu-\mu'-\tfrac12\{(a'-1)b+(a-1)b'+bb'\}
\]
\noindent is divisible by $4$.

Elegant in real numbers, as follows:
\[
\begin{gathered}p=aa+bb\\\pi=\alpha\alpha+\beta\beta\end{gathered}
\qquad a\equiv\alpha\equiv1\ (\mathrm{mod.}\ 4)
\]
\[
\begin{aligned}
\text{Character }\frac{a\alpha+b\beta}{p}&=\text{Character }\frac{a\alpha+b\beta}{\pi}+\tfrac14(a\alpha+b\beta-1)\\
\text{Character }\frac{a\alpha-b\beta}{p}+\text{Character }\frac{a\alpha-b\beta}{\pi}&=\tfrac14(a\alpha-b\beta-1).
\end{aligned}
\]
\par\indent The F[undamental] T[heorem] can be generalized still more elegantly as follows.

Let $m,m'$ be odd complex numbers,\newline
\hspace*{6em}$p,p'$ their norms,
\[
\begin{aligned}
m&\equiv i^\lambda\ (\mathrm{mod.}\ 2+2i)\\
m'&\equiv i^{\lambda'}\ (\mathrm{mod.}\ 2+2i);
\end{aligned}
\]
\noindent Then one has
\[
\mathrm{Ch}\frac m{m'}-\mathrm{Ch}\frac{m'}m=\tfrac14(p'-1)\lambda-\tfrac14(p-1)\lambda'+\tfrac18(p-1)(p'-1).
\]
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent By $\mathrm{Ch}\frac m{m'}$, $\mathrm{Ch}\frac{m'}m$ the exponents $\rho$ and $\rho'$, respectively, in the congruences
\[
m^{\frac{p-1}{4}}\equiv i^\rho\ (\mathrm{mod.}\ m'),\quad m'^{\frac{p'-1}{4}}\equiv i^\rho\ (\mathrm{mod.}\ m)
\]
\noindent are meant here.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\clearpage\endgroup

\SourceLeaf{062}\ArithmeticHead{55}{R}{ON THE RECIPROCITY LAW.}
\NumberedItem{4}
\HistoricCitation{[From Notebook 21, Bg, S. 24.]}
\par\indent The fundamental theorem for biquadratic residues is
\[
\mathrm{Dec.}\frac{A+Bi}{a+bi}-\mathrm{Dec.}\frac{a+bi}{A+Bi}=\tfrac12(A-1)b+\tfrac12(a-1)B+\tfrac12Bb.
\]
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent It has not been possible to date the notes [1]—[3.]. For [4.] the lower limit for the date is the end of the year 1813.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{063}\NoSourceHead
\SourceGroup{IX}
\HistoricTitle{MAIN POINTS OF THE PROOF FOR BIQUADRATIC RESIDUES.}
\HistoricCitation{[A slip of paper in Ec3, box 43.]}
\par\indent Residue $a+bi=m$, modulus $A+Bi=M$, both $\equiv1\ (\mathrm{mod.}\ 2+2i)$.

1. One forms the first quadrant of $M$ and obtains its variegation by division by $m$.

2. One is to connect the point $0$ in any manner, but without leaving the ligaments of the variegation, to $\dfrac{m-1}{1+i}$ by the line $l$ and likewise draw the lines $(l',l'',l''')$
\[
il+m,\ -l+(1+i)m,\ -il+im.
\]
\noindent The whole square, apart from the central square, which in any case has intensor $0$, is thereby divided symmetrically into $4$ parts; between $l$ and $l'$ lies $Q$, between $l'$ and $l''$ lies $Q'$, etc.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=.012cm,line width=.8pt,font=\small]
\draw (0,327)--(340,447)--(455,121)--(110,0)--cycle;
\draw (0,327)--(200,323)--(200,206);
\draw (110,0)--(116,206)--(250,203)--(248,123)--(455,121);
\draw (340,447)--(337,245)--(200,245);
\draw (250,245)--(248,123);
\node at (-14,335) {$m$};\node at (110,-20) {$0$};
\node at (115,113) {$l$};\node at (120,325) {$l'$};
\node at (337,320) {$l''$};\node at (340,125) {$l'''$};
\node at (85,245) {$Q$};\node at (255,336) {$Q'$};
\node at (370,205) {$Q''$};\node at (185,98) {$Q'''$};
\end{tikzpicture}
\end{center}
\clearpage

\SourceLeaf{064}\ArithmeticHead{57}{R}{BIQUADRATIC RESIDUES.}
\par\indent 3. Let $-iQ'''=Q^{\mathrm{IV}}$. We put in place of $Q'''$ its variegation $Q^{\mathrm{IV}}$; but since all its squares have intensors that are smaller by $1$ than the intensors of $Q'''$, the whole area of $Q^{\mathrm{IV}}$ will still have to be added. The arrangement thus looks as follows:
\begin{center}
\begin{tikzpicture}[x=.012cm,y=.012cm,line width=.8pt,font=\small]
\draw (0,324)--(335,457)--(465,128);
\draw (0,324)--(130,0);
\draw (0,324)--(0,125)--(-85,125)--(-85,0)--(130,0)--(130,216)--(255,216)--(255,128)--(465,128);
\draw (0,324)--(209,324)--(209,216);
\draw (335,457)--(335,257)--(209,257);
\draw (255,257)--(255,216);
\fill (118,327)--(128,324)--(118,321)--cycle;
\node at (100,260) {$Q$};\node at (260,350) {$Q'$};
\node at (360,210) {$Q''$};\node at (15,74) {$Q^{\mathrm{IV}}$};
\end{tikzpicture}
\end{center}
\par\indent 4. Likewise let
\[
Q''-im=Q^{\mathrm{V}},\ im-iQ'=Q^{\mathrm{VI}};
\]
\noindent the intensors of $Q^{\mathrm{VI}}$ are the negatives of those of $Q$, just as are those of $Q^{\mathrm{V}}$ . . . .
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent For this fragment cf. the »\textit{Vorbereitungen zur allgemeinen Theorie der biquadratischen Reste}« Werke II, S. 326—331. By »variegation of the first quadrant of $M$ by division by $m$« is presumably meant the square with the vertices $0$, $\dfrac M m$, $(1+i)\dfrac M m$, $i\dfrac M m$. The concept of the intensor is defined loc. cit. in art. 4, Werke II, S. 328. Instead of »ligaments« \textsc{Gauss} there uses the expression »ligatures«; one is probably not mistaken in assigning an earlier date to the fragment than to the »Vorbereitungen«. The same presumably holds for notes among the posthumous papers in Notebook 18, Bd (begun October 1805) S. 248—256 and for other studies found in Scheda An, S. 74—88, of which \textsc{Schering} appears to have made use in his footnote Werke II, S. 334, but which are not suitable for publication on account of their all too sketchy form.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule
\vfill\noindent X$_1$.\hfill8\par
\clearpage\endgroup

\SourceLeaf{065}\NoSourceHead
\SourceGroup{X}
\HistoricTitle{ON THE THEORY OF THE BIQUADRATIC RESIDUE $1+i$.}
\HistoricCitation{[Two slips of paper in Ec3, Box 43.]}
\NumberedItem{1}
\par\indent Modulus $a+bi=p$, $b$ even and positive, $aa+bb=D$.

1. Let $\Omega$ be the collection of the numbers $x+iy$, where
\[
\frac{x+iy}{a+bi}=\xi+i\eta,
\]
\noindent and $\xi,\eta$ are between $0$ and $\tfrac12$.

2. One is to divide $\Omega$ into two classes $M$ and $N$, where for $M$ $\xi-\eta$ is positive, for $N$ negative, and denote the counts of the numbers contained in $M$ and $N$ by $m,n$. One then has
\[
m+n=\tfrac14(D-1).
\]
\par\noindent\hspace*{\parindent}3. The decident of
\[
\begin{array}{rccl}
1+i&\text{is then}&\equiv&3m+2n\\
1-i&&\equiv&2m+n\\
-1+i&&\equiv&3n\\
-1-i&&\equiv&m
\end{array}
\]
\par\noindent\hspace*{\parindent}4. By induction we have found that if among the numbers
\[
\left[\frac ab\right],\left[\frac{3a}b\right],\left[\frac{5a}b\right],\left[\frac{7a}b\right],\ldots,\left[\frac{(b-1)a}b\right]
\]
\clearpage

\SourceLeaf{066}\ArithmeticHead{59}{R}{ON THE THEORY OF THE BIQUADRATIC RESIDUE $1+i$.}
\noindent there are $\mu$ even and $\nu$ odd in all, the relation
\[
m-\mu=n-\nu
\]
\noindent will be obtained, whereby $m$ and $n$ are determined.

5. Example $p=9+14i$
\[
\left[\frac9{14}\right],\left[\frac{27}{14}\right],\left[\frac{45}{14}\right],\left[\frac{63}{14}\right],\left[\frac{81}{14}\right],\left[\frac{99}{14}\right],\left[\frac{117}{14}\right]=0,\ 1,\ 3,\ 4,\ 5,\ 7,\ 8;
\]
\[
\mu=3,\ \nu=4
\]
\noindent\hspace*{\parindent}[Example] $p=5+12i$
\[
\left[\frac5{12}\right],\left[\frac{15}{12}\right],\left[\frac{25}{12}\right],\left[\frac{35}{12}\right],\left[\frac{45}{12}\right],\left[\frac{55}{12}\right]=0,\ 1,\ 2,\ 2,\ 3,\ 4;
\]
\[
\mu=4,\ \nu=2.
\]
\par\noindent\hspace*{\parindent}6. One has $\mu+\nu=\tfrac12b$,
\[
\nu=\left[\frac ab\right]+\left[\frac{3a}b\right]+\left[\frac{5a}b\right]+\ldots-2\left[\frac a{2b}\right]-2\left[\frac{3a}{2b}\right]-2\left[\frac{5a}{2b}\right]\ldots
\]
\noindent The first part becomes $=\tfrac14(a-1)b$, provided $a$ is positive,
\[
\begin{aligned}
\nu={}&\tfrac14(a-1)b+2\left[\frac ab\right]+2\left[\frac{2a}b\right]+2\left[\frac{3a}b\right]+\ldots+2\left[\frac{\tfrac12b\mathpunct{.}a}b\right]\\
&-2\left[\frac a{2b}\right]-2\left[\frac{2a}{2b}\right]-2\left[\frac{3a}{2b}\right]-\ldots-2\left[\frac{ba}{2b}\right]\\
={}&\tfrac14(a-1)b+2\varphi(b,a)-2\varphi(2b,a)\\
={}&-\tfrac14(a-1)b-2\varphi(a,b)+2\varphi(a,2b).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Now one has
\[
\begin{aligned}
2\varphi(a,2b)-2\varphi(a,b)&=\tfrac12(a-1)(b-1)\\
&\quad-4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-3)b}a\right]\right\}
\end{aligned}
\]
\centerline{when $a\equiv1\ (\mathrm{mod.}\ 4)$,}
\[
\begin{aligned}
{}={}&\tfrac12(a+1)(b-1)\\
&-4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\right\}
\end{aligned}
\]
\centerline{when $a\equiv3\ (\mathrm{mod.}\ 4)$,}
\noindent thus
\[
\begin{array}{cll}
\equiv0\ \mathrm{mod.}\ 4,&\text{when $a$ is of the form}&8n+1,8n+7\\
\equiv2\ \mathrm{mod.}\ 4,&\text{when $a$ is of the form}&8n+3,8n+5.
\end{array}
\]
\par\vfill\noindent\hfill8*\par\clearpage

\SourceLeaf{067}\ArithmeticHead{60}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\par\indent[7.] Furthermore, one obtains
\[
\begin{aligned}
m&=\tfrac18(D-1)+\tfrac14b-\nu\\
n&=\tfrac18(D-1)-\tfrac14b+\nu.
\end{aligned}
\]
\noindent Thus the decident of $1+i$
\[
\begin{aligned}
{}&=\tfrac58(D-1)+\tfrac14b-\nu\\
&=\tfrac58(D-1)+\tfrac14ab+h,
\end{aligned}
\]
\noindent where
\[
\begin{array}{rclllll}
h={}&0&\text{for}&a&\text{[of the]}&\text{form}&8n+1,8n+7,\\
&2&\text{„}&\text{„}&\text{„\quad „}&\text{„}&8n+3,8n+5;
\end{array}
\]
\noindent in its place one may also put $\dfrac{aa-1}{4}$.
\[
\begin{aligned}
\tfrac18\{5aa+5bb-5+2ab+2aa-2\}&=\tfrac18(7aa+2ab+5bb-7)\\
&\equiv\tfrac18(-aa+2ab-3bb+1),
\end{aligned}
\]
\noindent since the difference
\[
{}=aa+bb-1.
\]
\noindent Thus the theorem is proved, the above induction being assumed to be correct.
\begin{center}\textit{Larger table of $m,n$,}\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{center}
\begin{tabular}{r|r||r|r||r|r||}
$1+2i$&1.0&$3+2i$&1.2&$5+2i$&4.3\\
$1+4i$&3.1&$3+4i$&4.2&$5+4i$&4.6\\
$1+6i$&6.3&$3+6i$&6.5&$5+6i$&9.6\\
$1+8i$&10.6&$3+8i$&9.9&$5+8i$&11.11\\
$1+10i$&13.10&$3+10i$&15.12&$5+10i$&16.15\\
$1+12i$&21.15&$3+12i$&19.17&$5+12i$&22.20\\
$1+14i$&28.21&$3+14i$&26.25&$5+14i$&27.28\\
$1+16i$&36.28&$3+16i$&35.31&$5+16i$&37.33\\
$1+18i$&45.36&$3+18i$&43.40&$5+18i$&44.43\\
$1+20i$&55.45&$3+20i$&52.50&$5+20i$&54.52\\
$1+22i$&66.55&$3+22i$&64.59&$5+22i$&65.62
\end{tabular}
\par\medskip
\begin{tabular}{r|r||r|r||r|r}
$7+2i$&6.7&$9+2i$&11.10&$11+2i$&15.16\\
$7+4i$&7.9&$9+4i$&13.11&$11+4i$&18.16\\
$7+6i$&9.12&$9+6i$&14.15&$11+6i$&18.21\\
$7+8i$&16.12&$9+8i$&16.20&$11+8i$&23.23\\
$7+10i$&20.17&$9+10i$&25.20&$11+10i$&25.30\\
$7+12i$&25.23&$9+12i$&29.27&$11+12i$&36.30\\
$7+14i$&31.30&$9+14i$&34.35&$11+14i$&40.39\\
$7+16i$&38.38&$9+16i$&42.42&$11+16i$&49.45\\
$7+18i$&46.47&$9+18i$&51.50&$11+18i$&55.56\\
$7+20i$&55.57&$9+20i$&61.59&$11+20i$&66.64\\
$7+22i$&69.64&$9+22i$&72.69&$11+22i$&76.75
\end{tabular}
\end{center}\endgroup
\par\indent The number of even and odd [numbers] in the first quadrant deserves special investigation. It is equal to the total number in $A$ and $B$, respectively.
\clearpage

\SourceLeaf{068}\ArithmeticHead{61}{R}{ON THE THEORY OF THE BIQUADRATIC RESIDUE $1+i$.}
\begin{center}
\begin{tikzpicture}[x=.75cm,y=.75cm,line width=.4pt]
\draw (0,0)--(0,2)--(2,2)--(2,0)--cycle;
\draw (0,0)--(2,2);
\node at (.57,1.46) {$B$};\node at (1.46,.55) {$A$};
\node[anchor=east,inner sep=1pt] at (0,0) {$\tfrac12m$};
\node[anchor=west,inner sep=1pt] at (2,0) {$0$};
\node[anchor=west,inner sep=1pt] at (2,2) {$\tfrac12mi$};
\end{tikzpicture}
\par\smallskip The sign of $i$ makes no difference.
\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{center}
\begin{tabular}{r|r@{\qquad}r|r@{\qquad}r|r}
$1+2i$&0.1&$5+6i$&6.9&$1+10i$&12.13\\
$3+2i$&2.1&$1+8i$&8.8&$3+10i$&14.13\\
$1+4i$&2.2&$7+4i$&8.8&$7+8i$&12.16\\
$3+4i$&2.4&$3+8i$&8.10&$11+2i$&16.15\\
$5+2i$&4.3&$9+2i$&10.11&$11+4i$&18.16\\
$1+6i$&4.5&$7+6i$&12.9&$1+12i$&18.18\\
$5+4i$&6.4&$5+8i$&10.12&$9+8i$&20.16\\
$7+2i$&6.7&$9+4i$&12.12&$7+10i$&18.19
\end{tabular}
\par\medskip
\begin{tabular}{r|r@{\qquad}r|r}
$11+6i$&20.19&$3+14i$&26.25\\
$5+12i$&20.22&$13+6i$&25.25\\
$13+2i$&22.21&\multicolumn{1}{r}{}&\\
$9+10i$&20.25&\multicolumn{1}{r}{}&\\
$11+8i$&24.22&\multicolumn{1}{r}{}&\\
$13+4i$&22.24&\multicolumn{1}{r}{}&\\
$7+12i$&24.24&\multicolumn{1}{r}{}&\\
$1+14i$&24.25&\multicolumn{1}{r}{}&
\end{tabular}
\end{center}\endgroup
\noindent That the numbers in the first column are always even is proved from the fact that, if the sum of all the numbers in the first quadrant is $=t+iu$, and
\[
(a-bi)(t+iu)=T+iU
\]
\noindent is set,
\[
T+U=\tfrac18(pp-1)
\]
\noindent is obtained, etc.
\NumberedItem{2}
\par\indent The above lemma, based only on induction, is replaced by the following.

For $a,b-a$ positive, one has
\[
M=-P+Q-R
\]
\noindent where
\[
\begin{aligned}
P&=\left[\frac ba\right]+\left[\frac{2b}a\right]+\left[\frac{3b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\\
&=\varphi(a,b)=\tfrac14(a-1)b-\varphi(b,a)
\end{aligned}
\]
\[
\begin{aligned}
Q&=\left[\tfrac12b+\frac a{2b}\right]+\left[\tfrac12b+\frac{3a}{2b}\right]+\left[\tfrac12b+\frac{5a}{2b}\right]+\ldots+\left[\tfrac12b+\frac{(b-1)a}{2b}\right]\\
&=\tfrac14bb+\varphi(2b,a)-\varphi(b,a)
\end{aligned}
\]
\[
\begin{aligned}
R&=\left[\frac{b+a}{b-a}\right]+\left[\frac{2(b+a)}{b-a}\right]+\left[\frac{3(b+a)}{b-a}\right]+\ldots+\left[\frac{\tfrac12(b-a-1)(b+a)}{b-a}\right]\\
&=\varphi(b-a,b+a).
\end{aligned}
\]
\clearpage

\GaussNewcommand{\GaussCrossFour}{\tikz[baseline=-.5ex,x=1em,y=1em,line width=.4pt]{\draw(.10,.10)--(.90,.60) (.10,.60)--(.90,.10);\draw(.05,.07)circle(.065) (.95,.63)circle(.065) (.05,.63)circle(.065) (.95,.07)circle(.065);}}
\SourceLeaf{069}\ArithmeticHead{62}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\noindent Thus
\[
M=\tfrac14bb-\tfrac14(a-1)b+\varphi(2b,a)-\varphi(b-a,b+a).
\]
\noindent Now one has
\[
\begin{aligned}
\varphi(b-a,b+a)&=\varphi(b-a,2b)-\tfrac18(b-a)^2+\tfrac18\\
&=\tfrac12(b-a-1)b-\tfrac18(b-a)^2+\tfrac18-\varphi(2b,b-a)\\
&=\tfrac38bb-\tfrac14ab-\tfrac18aa-\tfrac12b+\tfrac18-\varphi(2b,b-a).
\end{aligned}
\]
\noindent Thus
\[
M=\tfrac18aa-\tfrac18bb+\tfrac34b-\tfrac18+\varphi(2b,a)+\varphi(2b,b-a).
\]
\par\noindent\hspace*{\parindent}\GaussCrossFour\ Now, since $a$ is odd and $b$ is even, one obtains
\[
\begin{aligned}
\varphi(2b,b-a)={}&\left[\frac{b-a}{2b}\right]+\left[\frac{3(b-a)}{2b}\right]+\left[\frac{5(b-a)}{2b}\right]+\left[\frac{7(b-a)}{2b}\right]\\
&+\ldots+\left[\frac{(b-1)(b-a)}{2b}\right]\\
&+\left[\frac{b-a}b\right]+\left[\frac{2(b-a)}b\right]+\left[\frac{3(b-a)}b\right]+\ldots+\left[\frac{\tfrac12b(b-a)}b\right],
\end{aligned}
\]
\noindent or, if the first terms are taken in reverse order,
\[
\begin{aligned}
{}={}&\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\\
&+\frac{b-a-1}2+\frac{b-a-3}2+\frac{b-a-5}2+\ldots-\frac{a-1}2\\
&-\left[\frac ab\right]-\left[\frac{2a}b\right]-\left[\frac{3a}b\right]-\ldots-\left[\frac{\tfrac12ba}b\right]+1+2+3+\ldots+\tfrac12b-1.
\end{aligned}
\]
\noindent Thus
\[
\begin{aligned}
\varphi(2b,a)+\varphi(2b,b-a)={}&2\left\{\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\right\}\\
&+\frac{b(b-a-1)}4
\end{aligned}
\]
\noindent and
\[
\begin{aligned}
M={}&2\left\{\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\right\}\\
&+\tfrac18(D-1)+\tfrac12b-\tfrac14ab,
\end{aligned}
\]
\[
\begin{array}{cl}
(\#)&\begin{aligned}
M&=2\varphi(2b,a)-2\varphi(b,a)+\tfrac18(D-1)+\tfrac12b-\tfrac14ab\\
&=-2\varphi(a,2b)+2\varphi(a,b)+\tfrac18(D-1)+\tfrac14ab
\end{aligned}
\end{array}
\]
\begingroup\footnotesize
\[
\begin{array}{cll}
&&\text{according as}\\
(\ast)&\left\{\begin{aligned}
M&=-\tfrac12(a-1)(b-1)+4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-3)b}a\right]\right\}\quad a\equiv1\\[1.5ex]
M&=-\tfrac12(a+1)\underbrace{(b-1)+4\Bigl\{\left[\frac ba\right]}_{\displaystyle+\tfrac18(D-1)+\tfrac14ab}+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\Bigr\}\quad a\equiv3
\end{aligned}\right.&\begin{array}{l}\vphantom{\dfrac11}\\[-1ex](\mathrm{mod.}\ 4)\end{array}
\end{array}
\]
\endgroup
\clearpage

\SourceLeaf{070}\ArithmeticHead{63}{R}{ON THE THEORY OF THE BIQUADRATIC RESIDUE $1+i$.}
\par\indent One also has
\[
\begin{aligned}
\varphi(a,b)+\varphi(a,2b)={}&\tfrac14(a+1)(b-1)\\
&+2\left\{\left[\frac{2b}a\right]+\left[\frac{4b}a\right]+\left[\frac{6b}a\right]+\ldots+\left[\frac{[\tfrac14a]\mathpunct{.}2b}a\right]\right\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Let
\[
\varepsilon=\pm1\quad\text{for}\quad a\equiv\pm1\ (\mathrm{mod.}\ 4),
\]
\noindent then is
\[
\begin{array}{rlr}
(a-\varepsilon)b&\text{by}&8\\
(a-\varepsilon)(a+2+\varepsilon)&\text{by}&16\\
(a-\varepsilon)(a+3\varepsilon)[b]&\text{by}&32
\end{array}
\]
\noindent divisible.
\[
\begin{aligned}
M&\equiv\tfrac12(a-\varepsilon)+\tfrac18(D-1)+\tfrac14ab\\
&\equiv\tfrac12(a-\varepsilon)+\tfrac18((a+b)^2-1).
\end{aligned}
\]
\NumberedItem{3}
\par\indent The above formula $(\ast)$ can also be written as follows:
\[
\begin{aligned}
M={}&\tfrac18(D-1)+\tfrac14ab+\tfrac12(a\mp1)\\
&-4\left\{\left[\frac{b+a}{2b}\right]+\left[\frac{b+2a}{2b}\right]+\left[\frac{b+3a}{2b}\right]+\ldots+\left[\frac{b+\tfrac12ba}{2b}\right]\right\}.
\end{aligned}
\]
\noindent Namely, directly from $(\#)$
\[
\begin{aligned}
M={}&\tfrac18(D-1)-\tfrac14ab+\tfrac12b\\
&+2\left[\frac a{2b}\right]+2\left[\frac{2a}{2b}\right]+2\left[\frac{3a}{2b}\right]+\ldots+2\left[\frac{\tfrac12ba}{2b}\right]\\
&+2\left[\frac{(\tfrac12b+1)a}{2b}\right]+\ldots+2\left[\frac{ba}{2b}\right]\\
&-2\left[\frac ab\right]-2\left[\frac{2a}b\right]-2\left[\frac{3a}b\right]-\ldots-2\left[\frac{\tfrac12ba}b\right]
\end{aligned}
\]
\[
\begin{aligned}
{}={}&\tfrac18(D-1)-\tfrac14ab+\tfrac12b\\
&-2\left[\frac{a+b}{2b}\right]-2\left[\frac{2a+b}{2b}\right]-2\left[\frac{3a+b}{2b}\right]-\ldots-2\left[\frac{\tfrac12(b-1)a+b}{2b}\right]\\
&-2\left[\frac{\tfrac12ba+b}{2b}\right]+2\left[\frac{(b-1)a}{2b}\right]+2\left[\frac{(b-2)a}{2b}\right]\\
&+\ldots+2\left[\frac{(\tfrac12b+1)a}{2b}\right]+2\left[\frac{ba}{2b}\right]
\end{aligned}
\]
\[
\begin{aligned}
{}={}&\tfrac18(D-1)+\tfrac14ab+2\left[\frac{a+2}4\right]\\
&-4\left\{\left[\frac{b+a}{2b}\right]+\ldots+\left[\frac{b+\tfrac12ba}{2b}\right]\right\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}The form of the transformation can probably be shortened to advantage already from the symbol \GaussCrossFour\ onward. Perhaps even earlier.
\clearpage

\SourceLeaf{071}\ArithmeticHead{64}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent For [1.] art. 1, 2, 3 cf. \textit{Commentatio secunda} art. 72 (Werke II, S. 143), where the symbols $m,n$ are replaced by $g,g'$ and $D=a^2+b^2$ by $p$. The theorem to be proved stands at the end of art. 76.

In [2.] $M$ means the same as $m$ in [1.]. The initial formula $M=-P+Q-R$ is nothing other than the expression for $g$ as a sum of greatest integers, which is taken as the starting point in art. 74 and from which the formula for $M$ before the symbol \GaussCrossFour\ is derived in exactly the same way. The formula for $M$ at the symbol $\#$ is the final formula for the $g$ of art. 74. The further transformations, which yield for $M$ the same expression that is given for $g$ in art. 75 (S. 148, Z. 2), differ from those of the \textit{Commentatio secunda}, where »the form of the transformation is shortened to advantage already from the symbol \GaussCrossFour\ onward«. Since the theorem in [1.] is obtained from a lemma founded on induction and this is »replaced« in [2.] by another, one may suppose that the expression which \textsc{Gauss}, for $g$ in art. 74 of the \textit{Commentatio secunda}, \textls[120]{derived} was likewise certain to him only on inductive grounds at the time these considerations were written down; the agreement of the further developments with those of the \textit{Commentatio secunda}, however, gives reason to suppose that they are not of much earlier date than the \textls[120]{proof} of the supplementary theorem for $1+i$ given in the latter.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{072}\NoSourceHead
\SourceGroup{XI}
\HistoricTitle{[PROOF OF THE RECIPROCITY THEOREM FOR BIQUADRATIC RESIDUES, WHICH IS BASED ON CYCLOTOMY.]}
\HistoricCitation{[Slip in Ec3, box 43.]}
\NumberedItem{1}
\par\indent In the domain of complex integers, $m$ a complex odd prime, $m'$ its conjugate, $\left[\dfrac km\right]$ the one of the four units $1,\ i,\ -1,\ -i$ to which
\[
k^{\frac14(mm'-1)}
\]
\noindent is congruent modulo $m$.
\[
\left(\frac kM\right)=\text{product of all }\left[\frac km\right],
\]
\noindent where one substitutes for $m$ all the individual prime factors [of $M$].
\NumberedItem{2}
\noindent $p$ a real positive prime $\equiv1\ (\mathrm{mod.}\ 4)=mm'$\par
\noindent $q$ a real positive prime $\equiv1$\hspace{2em}, different from $p$ and $=nn'$\par
\noindent The real parts of $m,n\equiv1\ (\mathrm{mod.}\ 4)$\par
\noindent $x$ a quantity left indeterminate\par
\noindent $\mathrm X=\dfrac{x^p-1}{x-1}$\par
\noindent $e$ a primitive root for the modulus $m$, namely one such that
\[
e^{\frac14(p-1)}\equiv i\ (\mathrm{mod.}\ m)
\]
\vfill\noindent X$_1$.\hfill9\par\clearpage

\SourceLeaf{073}\ArithmeticHead{66}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\noindent or
\[
\left(\frac em\right)=i.
\]
\[
\begin{aligned}
x+ix^e-x^{ee}-ix^{e^3}+x^{e^4}+\text{etc.\,\,}-ix^{e^{p-2}}&=T\\
x^q+ix^{qe}-x^{qee}-ix^{qe^3}+x^{qe^4}+\text{etc.\,\,}-ix^{qe^{p-2}}&=U.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}This being assumed, one has
\[
\begin{aligned}
TT&\equiv-m\bigl(x-x^e+x^{ee}-x^{e^3}+\text{etc.\,\,}-x^{e^{p-2}}\bigr)\ (\mathrm{mod.}\ \mathrm X)\\
&\equiv-mV\ (\mathrm{mod.}\ \mathrm X).
\end{aligned}
\]
\noindent Follows immediately from application of the principles (\textit{Disqu. Ar.} art. 345), using the theorems given in the \textit{Theoria Res. Biquadr.} artt. 18—20[*)].

And since, as is well known,
\[
VV\equiv p\ (\mathrm{mod.}\ \mathrm X),
\]
\noindent one obtains
\[
T^4\equiv mmp\equiv m^3m'\ (\mathrm{mod.}\ \mathrm X).
\]
\par\noindent\hspace*{\parindent}Further, one has (\textit{Disqu. Arithm.} art. 53[**)])
\[
T^q\equiv U\ (\mathrm{mod.}\ q).
\]
\par\noindent\hspace*{\parindent}It is also easy to see that
\[
\left(\frac qm\right)U\equiv T\ (\mathrm{mod.}\ \mathrm X).
\]
\par\noindent\hspace*{\parindent}From the combination of these three theorems it follows readily, in a manner similar to that in \textit{Theorematis fundamentalis demonstrationes et ampliat. novae}, art. 6[***)]
\[
\left(\frac qm\right)(m^3m')^{\frac14(q-1)}\equiv1\ (\mathrm{mod.}\ q),
\]
\noindent consequently also mod. $n$ and mod. $n'$.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Werke I, S. 422; II, S. 82ff.]\par
\noindent[**) Werke I, S. 43.]\par
\noindent[***) Werke II, S. 58.]\par
\endgroup\clearpage

\SourceLeaf{074}\ArithmeticHead{67}{R}{PROOF OF THE BIQUADRATIC RECIPROCITY LAW.}
\par\indent These two congruences are equivalent to the equations
\[
\begin{aligned}
\left(\frac qm\right)\left(\frac mn\right)^3\left(\frac{m'}n\right)&=1\\
\left(\frac qm\right)\left(\frac m{n'}\right)^3\left(\frac{m'}{n'}\right)&=1
\end{aligned}
\]
\noindent or, what is the same thing,
\[
\begin{aligned}
\left(\frac qm\right)\left(\frac{m'}n\right)&=\left(\frac mn\right)\\
\left(\frac qm\right)\left(\frac{m'}{n'}\right)&=\left(\frac m{n'}\right).
\end{aligned}
\]
\noindent Now, since in general
\[
\left(\frac{m'}n\right)\left(\frac m{n'}\right)=1,\quad\left(\frac{m'}{n'}\right)\left(\frac mn\right)=1,
\]
\noindent one obtains, on multiplying the above equations respectively by $\left(\dfrac m{n'}\right)$, $\left(\dfrac mn\right)$
\[
\left(\frac qm\right)=\left(\frac mn\right)\left(\frac m{n'}\right)=\left(\frac mq\right).
\]
\NumberedItem{3}
\par\indent The second case is that in which $q\equiv3\ (\mathrm{mod.}\ 4)$.
\[
\begin{aligned}
T&=x+ix^e-x^{ee}-ix^{e^3}+\ldots\\
T_1&=x-ix^e-x^{ee}+ix^{e^3}+\ldots\\
U&=x^q+ix^{qe}-x^{qee}-ix^{qe^3}+\ldots\\
U_1&=x^q-ix^{qe}-x^{qee}+ix^{qe^3}+\ldots
\end{aligned}
\]
\[
\left(\frac qm\right)U\equiv T\ (\mathrm{mod.}\ \mathrm X)
\]
\[
U_1\equiv T_1\left(\frac qm\right)\ (\mathrm{mod.}\ \mathrm X)
\]
\[
T^q\equiv U_1\ (\mathrm{mod.}\ q)
\]
\[
TT_1\equiv(-1)^{\frac14(p-1)}p\ (\mathrm{mod.}\ \mathrm X)
\]
\[
T^{q+1}\equiv\left(\frac qm\right)\mathpunct{.}(-1)^{\frac14(p-1)}\mathpunct{.}p\ (\mathrm{mod.}\ \mathrm X;\ q)
\]
\[
T^{q+1}\equiv\left(\frac{-q}m\right)p
\]
\par\vfill\noindent\hfill9*\par\clearpage

\SourceLeaf{075}\ArithmeticHead{68}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\[
T^4\equiv mmp
\]
\[
T^{q+1}\equiv m^{\frac12(q+1)}p^{\frac14(q+1)}\equiv\left(\frac{-q}m\right)p.
\]
\begingroup\small
\begin{center}
\begin{tabular}{@{}c@{\quad}c@{\quad}c@{}}
\multicolumn{1}{l}{Thus}&\multicolumn{2}{c}{Thus}\\[.7ex]
\begin{tabular}{@{}c@{}}
$m^{\frac12(q+1)}p^{\frac14(q-3)}\equiv\left(\dfrac{-q}m\right)$\\[1ex]
Raised to the power $\tfrac12(q-1)$\\[1ex]
$m^{\frac14(qq-1)}p^{\frac18(q-3)(q-1)}\equiv\left(\dfrac{-q}m\right)^{\frac12(q-1)}$
\end{tabular}
&\multicolumn{1}{|c|}{\begin{tabular}{c}$q\equiv3\ (\mathrm{mod.}\ 8)$\\[1ex]$\left(\dfrac mq\right)\equiv\left(\dfrac{-q}m\right)$\\[1ex]\strut\end{tabular}}
&\begin{tabular}{c}$q\equiv7\ (\mathrm{mod.}\ 8)$\\[1ex]$\ast$ below\\[1ex]?\end{tabular}
\end{tabular}
\end{center}\endgroup
\par\indent In this case the above equation becomes
\[
\left(\frac mq\right)\mathpunct{.}p^{\frac12(q-1)}\equiv\left(\frac{-q}m\right)^3\ (\mathrm{mod.}\ q).
\]
\noindent At the same time, however, one has in general (for $q\equiv3\ (\mathrm{mod.}\ 4)$)
\[
\left(\frac mq\right)^2\equiv p^{\frac12(q-1)}\ (\mathrm{mod.}\ q),
\]
\noindent whence
\[
\left(\frac mq\right)^3\equiv\left(\frac{-q}m\right)^3
\]
\noindent thus
\[
\left(\frac mq\right)=\left(\frac{-q}m\right).
\]
\noindent(One will put $-q=k$, thus
\[
\left(\frac mk\right)=\left(\frac km\right)
\]
\noindent in general, if $k$ is a prime $\equiv1\ (\mathrm{mod.}\ 4)$, positive or negative.)
\NumberedItem{4}
\par\indent For application to two-term complex numbers, two theorems must first be noted.

1) $\left(\dfrac kl\right)=1$, if $k,l$ are two real numbers with no common divisor and $l$ is odd.
\clearpage

\SourceLeaf{076}\ArithmeticHead{69}{R}{PROOF OF THE BIQUADRATIC RECIPROCITY LAW.}
\par\indent 2) $\left(\dfrac il\right)=i^{\frac12(l-1)}$, if $l\equiv1\ (\mathrm{mod.}\ 4)$, thus
\[
{}=(-1)^{\frac14(l-1)}.
\]
\noindent Let
\[
a+bi=m,\quad A+Bi=M
\]
\noindent have no common divisor; $a,A$ both $\equiv1$.
\[
\begin{aligned}
\left(\frac{a+bi}{A+Bi}\right)\left(\frac A{A+Bi}\right)&=\left(\frac{aA+bAi+(A+Bi)(a-bi)}{A+Bi}\right)\\
&=\left(\frac{aA+bB}{A+Bi}\right)=\left(\frac{A+Bi}{aA+bB}\right)
\end{aligned}
\]
\noindent or, since
\[
\left(\frac A{A+Bi}\right)=\left(\frac{Bi}A\right)=\left(\frac iA\right)=i^{\frac12(A-1)},
\]
\noindent one obtains
\[
\left(\frac mM\right)i^{\frac12(A-1)}=\left(\frac M{aA+bB}\right)
\]
\noindent and likewise
\[
\left(\frac{M_1}{m_1}\right)i^{\frac12(a-1)}=\left(\frac{m_1}{aA+bB}\right),
\]
\noindent thus, on multiplying,
\[
\begin{aligned}
\left(\frac mM\right)\left(\frac{M_1}{m_1}\right)i^{\frac12(a+A-2}&=\left(\frac{Mm_1}{aA+Bb}\right)\\
&=\left(\frac{aA+bB+(aB-bA)i}{aA+bB}\right)\\
&=\left(\frac i{aA+Bb}\right)=i^{\frac12(aA+bB-1)}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Consequently
\[
\begin{aligned}
\left(\frac mM\right)\left(\frac{M_1}{m_1}\right)&=i^{\frac12(aA+bB-1-A-a+2)}=i^{\frac12((a-1)(A-1)+bB)}\\
&=i^{\frac12bB}=\varepsilon,
\end{aligned}
\]
\noindent thus $\pm1$ according as $\tfrac12b,\tfrac12B$ are not both odd [or] both odd. Thus
\[
\left(\frac mM\right)=\varepsilon\left(\frac Mm\right)\qquad\text{Q. E. D.}
\]
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent Cf. the discussion relating to this proof in article 23 of \textsc{Bachmann}'s paper »Über \textsc{Gauss}' zahlentheoretische Arbeiten«. \textsc{Schering} remarks (Göttinger Nachrichten 1879, S. 384) that \textsc{Gauss}, in a letter to \textsc{Eisenstein} (as the latter reported to \textsc{Riemann} and \textsc{Riemann} in turn orally to \textsc{Schering}), is said to have given the outlines of his proof of the biquadratic reciprocity theorem with the aid of cyclotomy; unfortunately the letters from \textsc{Gauss} to \textsc{Eisenstein} have not been found again.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{077}\NoSourceHead
\SourceGroup{XII}
\HistoricTitle{[ON THE HISTORY OF THE THEORY OF CUBIC AND BIQUADRATIC RESIDUES.]}
\begin{center}\large\textsc{Gauss} to \textsc{Sophie Germain}.\end{center}
\par\indent Your letter of 20 Fevrier, which, however, did not reach me until 12 Mars,
has been for me a source of as much pleasure as surprise. How sweet to my heart is the acquisition
of so flattering and precious a friendship.
The keen interest you took in my fate during this disastrous war deserves
the most sincere gratitude. Assuredly, your letter to General
\textsc{Pernety} would have been very useful to me if I had had occasion to seek
special protection from the French government. Fortunately, the
events and consequences of the war have not touched me too closely thus far,
although I am convinced that they will have a great influence on the future course
of my life. But how can I describe to you my admiration and astonishment
on seeing my esteemed correspondent Mr. \textsc{Leblanc} transformed into this
illustrious personage, who gives so brilliant an example of what I would
find hard to believe. A taste for the abstract sciences in general and especially
for the mysteries of numbers is very rare: this is not surprising; the enchanting
charms of this sublime science are revealed in all their beauty
only to those who have the courage to study it in depth. But when a person of
that sex which, owing to our customs and prejudices, must encounter infinitely
more obstacles and difficulties than men in becoming familiar with these
thorny investigations, nevertheless knows how to overcome these barriers and penetrate what
is most hidden in them, she must undoubtedly have the noblest courage,
quite extraordinary talents, and superior genius. Indeed, nothing
could prove to me in a more flattering and less equivocal way that
\clearpage
\SourceLeaf{078}\ArithmeticHead{71}{R}{GAUSS TO SOPHIE GERMAIN.}
\noindent the attractions of this science, which has embellished my life with so many pleasures, are not
chimerical, than the predilection with which you have honored it.

The learned notes with which all your letters are so richly filled
have given me a thousand pleasures. I have studied them with attention, and I admire the
ease with which you have penetrated all the branches of arithmetic,
and the sagacity with which you have been able to generalize and perfect them. I
ask you to take it as evidence of this attention if I venture to add
a remark on a passage of your last letter. It seems to me that the
converse proposition, namely »\textls[100]{if the sum of the }$n^{\mathrm{emes}}$\textls[100]{ powers of two
arbitrary numbers is of the form }$hh+nff$\textls[100]{, the sum of these numbers
themselves will be of the same form}« is stated a little too generally.
Here is an example in which this rule fails:
\[
\begin{gathered}
15^{11}+8^{11}=8649755859375+8589934592={}\\
8658345793967=1595826^2+11\mathpunct{.}745391^2
\end{gathered}
\]
\noindent Nevertheless $15+8=23$ cannot be expressed in the form $xx+11yy$.

The same is true of the proposition: \textls[100]{if one of the factors of the formula }
$yy+nzz$ \textls[100]{(}$n$\textls[100]{ being a prime number) is of the form }$(1,0,n)$\textls[100]{,
the other necessarily belongs to the same form.} Your proof
proves only that no \textls[100]{indefinite} form other than one that
is equivalent to $(1,0,n)$, when multiplied by the form $(1,0,n)$, can give the
product $(1,0,n)$, but this proof does not extend to
\textls[100]{definite} numbers. For the determinant $-n$, let $C$ be any class of forms
but not equivalent either to the principal class or to another \textls[100]{ambiguous} class; let $D$ be
the class resulting from the doubling of $C$ (which will be different from the principal class);
finally let $D'$ be the inverse class of $D$. It follows that the composition
of $C+C+D'$ yields the principal class. Thus if the two numbers $f,g$
can be represented by a form of the class $C$, and the number $h$ by
a form of the class $D'$, the product $fg\times h$ can be expressed in the form $(1,0,n)$; but
it is easy [to see] that $fg$ can be expressed not only by $D$ or $D'$ but also by
$(1,0,n)$. We have here, then, the case in which a factor $fg$ and the product $fg\mathpunct{.}h$ are
of the form $(1,0,n)$, without, however, the other factor necessarily belonging to it.
Moreover, one readily sees that the first factor must be composite,
\clearpage
\SourceLeaf{079}\ArithmeticHead{72}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\noindent otherwise the proposition would be true. In the example above, the factor
$\dfrac{15^{11}+8^{11}}{23}$ contains the divisor $67$.

For five years astronomical work — to which, to say so in
passing, I owe above all the fortunate situation that I enjoyed during the lifetime of
our duke, the unfortunate victim of his faithful attachment to the house of
Prusse — has prevented me from giving myself over as much as before to my predilection
for arithmetic and the other branches of analysis. I have not
neglected it altogether, however. Quite the contrary, I have gradually gathered
a great number of investigations, which will one day furnish another volume
— if not two — certainly no less interesting than the first. Indeed,
last winter I succeeded in adding to them an entirely new branch.
It is the theory of cubic residues and biquadratic residues, carried to a
degree of perfection equal to that attained by the theory of quadratic residues.
I count this theory, which sheds new light on quadratic residues,
among the most curious investigations I have therefore ever pursued. I
could not give you an idea of it without writing a separate memoir. Here,
however, is a particular theorem that may serve as a small sample.

I. Let $p$ be a prime number of the form $3n+1$. I say that $2$ (i.e.
$+2$ and $-2$) is a cubic residue modulo $p$ if $p$ can be expressed in the form $xx+27yy$;
that $2$ is a cubic nonresidue modulo $p$ if $4p$ can be expressed in this form. E.g. 7.
13. 19. 31. 37. 43. 61. 67. 73. 79. 94. You will find only $31=4+27$,
$43=16+27$, and $2\equiv4^3\ (\mathrm{mod.}\ 31)$, $2\equiv(-9)^3\ (\mathrm{mod.}\ 43)$.

II. Let $p$ be a prime number of the form $8n+1$. I say that $+2$ and
$-2$ will be biquadratic residues or nonresidues modulo $p$, according as $p$ is or
is not of the form $xx+64yy$. For example, among the numbers 17. 41. 73. 89.
97. 113. 137 you find only $73=9+64$, $89=25+64$, $113=49+64$,
and $25^4\equiv2\ (\mathrm{mod.}\ 73)$, $5^4\equiv2\ (\mathrm{mod.}\ 89)$, $20^4\equiv2\ (\mathrm{mod.}\ 113)$.

The proofs of these theorems and of the more general ones
are intimately connected with delicate investigations. — Here is another proposition
concerning quadratic residues, whose proof is less hidden: I do not
add it, so as not to deprive you of the pleasure of working it out yourself,
if you find it worthy of occupying a few moments of your leisure.
\clearpage
\SourceLeaf{080}\ArithmeticHead{73}{R}{GAUSS TO SOPHIE GERMAIN.}
\par\indent Let $p$ be a prime number. Let the $p-1$ numbers less than $p$ be divided
into two classes
\[
\begin{aligned}
A\;&.\ .\ .\ .\ .\ .\ .\ .\ .\;1,2,3,4,\ldots,\tfrac12(p-1)\\
B\;&.\ .\ .\ .\ .\ .\ .\ .\ .\;\tfrac12(p+1),\ \tfrac12(p+3),\ \tfrac12(p+5),\ldots,p-1.
\end{aligned}
\]
\noindent Let $a$ be any number not divisible by $p$. Multiply all the numbers in
$A$ by $a$; take their least residues modulo $p$, and let there be,
among these residues, $\alpha$ belonging to $A$ and $\beta$ belonging to $B$, so that
$\alpha+\beta=\tfrac12(p-1)$. I say that $a$ is a quadratic residue modulo $p$ when $\beta$ is even,
and a nonresidue when $\beta$ is odd.

Several very remarkable consequences can be drawn from this proposition;
among other things, it provides the means of extending the induction by which
one gathers special cases of the fundamental theorem \textls[100]{as far as one
wishes}, which could not be done by the methods set forth in art. 116—124[*)].

I have given in my work two rigorous proofs of this famous
theorem, and I have \textls[100]{three others} besides, all entirely different from
one another; two of them can even be carried out in two different
ways each: thus I could maintain that I can prove it in
\textls[100]{seven} different ways. The other proofs, which I would prefer for
their elegance to the two given in my work, will be published as soon as
I find the opportunity. By the way, in the first proof, which
is found in section IV, a slight error has slipped in that I did not notice
until I could no longer point it out. The correction must therefore be made
as follows.

p. 146 (case (4)) l. 21 read as follows: »It is readily seen, however, that from
this equation one can deduce the following: $a'pRh\ldots(\alpha)$, $\pm ahRa'\ldots(\beta)$, $\pm ahRp\ldots(\gamma)$.
From $(\alpha)$ it follows, just as in (2), that $h$ is a residue either of both $a'$, $p$ or of neither
of them. But the former case is impossible, because from $hRa'$ and $(\beta)$ there would follow
$aRa'$ contrary to the hypothesis. Therefore one must have $hNp$ and hence, by $(\gamma)$, $aNp$.
Q. E. D.«[**)]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Werke I, S. 87—94.]\par
\noindent[**) In Werke I, S. 108, the passage is corrected in accordance with the note that \textsc{Gauss} appended to art. 2 of the treatise \textit{Theorematis arithmetici demonstratio nova}, Comm. Soc. Reg. scient. Gotting. 16, 1808; Comm. classis mathem. ad annos 1801—1805, S. 70; cf. Werke I, S. 477.]\par
\endgroup
\noindent X$_1$.\hfill10\par\clearpage
\SourceLeaf{081}\ArithmeticHead{74}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\par\indent Moreover, on page 144 there is a misprint that has not been pointed out,
namely art. 139 line 3, in place of $\pm aNp$ one should read $\pm aRp$[*)].

I would have replied to your letter sooner, but the discovery of a new
planet by Mr. \textsc{Olbers} distracted me a little. From the first calculation that
I made of its orbit, I find its motion to be considerably faster
than that of Cérès, Pallas, and Junon, namely $978''$ per day. The inclination of
the orbit, $7^0\,6'$. The eccentricity, 0,1. This planet is much brighter
than Cérès, Pallas, and Junon, and I hope to find it among the observations in
the histoire celeste, perhaps even among those of \textsc{Flamsteed}. I have just
completed an extensive work on my own methods for determining
the orbits of the planets. But although I wrote it in German, I
find it very difficult to get a bookseller to take it on.

The war has suspended all commerce; several of our leading booksellers
have refused it. I am now negotiating with another who shows himself a little
more courageous. If he shall find this undertaking to his advantage, perhaps he will be
encouraged thereby to risk the publication of a second volume of my \textit{disquisitiones}.

Continue, Miss, to favor me with Your friendship and Your
correspondence, which are my pride, and be assured that I am and shall
always be, with the highest esteem,
\begin{flushright}
Your most sincere admirer\\
\textsc{Ch. Fr. Gauss.}
\end{flushright}
\noindent\begin{tabular}{c}Bronsvic, this 30 April 1807\\the day of my birth.\end{tabular}
\ClosingRule

\begin{center}\large\textsc{Gauss} to \textsc{Olbers}.\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 376, 377.]}
\begin{flushright}Braunschweig, 1807 July 21.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent On my return I found here some letters from Paris
from \textsc{Bouvard}, \textsc{Lagrange} and \textsc{Sophie Germain} .\ .\ .\ .\quad My letter \textsc{Lagrange}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent[*) This misprint is corrected in Werke I, S. 107.]\par\endgroup
\clearpage
\SourceLeaf{082}\ArithmeticHead{75}{R}{GAUSS TO OLBERS.}
\noindent did indeed, as he himself writes[*)], at once read aloud at the \textls[100]{Institute} and the \textls[100]{Bureau
of Longitudes} .\ .\ .\ .\ .

\textsc{Lagrange} still takes a very keen interest in astronomy
and higher arithmetic; the two test theorems (for which primes
2 is a cubic or a biquadratic residue), which I also communicated to you
some time ago, he regards as »the most beautiful and
most difficult things there can be to prove«. But \textsc{Sophie Germain} has sent me the proofs
of them; I have not yet, to be sure, been able to go through them, but I
believe they are sound; at least she has approached the matter from the right
side, though they are somewhat more elaborate than will be necessary. .\ .\ .\ .
\ClosingRule
\begin{center}\large\textsc{Gauss} to \textsc{Olbers}.\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 629.]}
\begin{flushright}Göttingen, 1816 March 21.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent For your news concerning the Paris prizes I am very
much obliged to you. I admit, to be sure, that \textsc{Fermat}'s theorem as an isolated
proposition holds little interest for me, for one can easily formulate a great many such
propositions that one can neither prove nor disprove. But
I am nevertheless prompted by this to take up again some old ideas for a \textls[100]{great} extension
of higher arithmetic. To be sure, this
theory is one of those things in which one cannot foresee to what extent one will succeed
in attaining distant goals dimly in view. A lucky
star must also lend its aid, and my situation and so many distracting
duties do not, to be sure, allow me to pursue such meditations as I did
in the happy years 1796—1798, when I worked out the principal parts of my
\textit{Disquisitiones Arithmeticae}. But I am convinced that if \textls[100]{fortune}
should do more than I may expect, and if I should succeed in taking some major steps in that
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) The letter from \textsc{Lagrange} of 31. May 1807 is printed in \textit{Oeuvres de Lagrange} t. XIV, 1892, S. 298.]\par
\endgroup
\noindent\hfill10*\par\clearpage
\SourceLeaf{083}\ArithmeticHead{76}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\noindent theory, even \textsc{Fermat}'s proposition will appear there only as one of the least
interesting corollaries.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .
\ClosingRule
\begin{center}\large\textsc{Gauss} to \textsc{Bessel}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 246.]}
\begin{flushright}Göttingen 23. December 1816.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent For several months I have been occupied with certain investigations in higher
arithmetic, to which I have returned once more and which have plagued me
for nearly 12 years now. They belong to the class of those
in which one cannot say in advance: this is what I will do, but in which, perhaps
after 999 unsuccessful attempts, a lucky 1000-th combination
leads to the goal. I have now indeed reached the goal, though still
by a path that is not short enough. The subject is the theory of
biquadratic residues, which I may already have mentioned to you
several times. This brooding over a matter, without any communicable
results coming of it, has also set me back in other things and especially in
my correspondence. I shall now write down only enough of it
for the new ideas still hovering in the air at least
to be preserved in my memory.
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent The letter to \textsc{Sophie Germain} reproduced here in its original spelling was first published in 1879
by Prince B. \textsc{Boncompagni} as a facsimile. The original manuscript is now
in the \textsc{Gauss} Archive, while two earlier letters and one later letter from \textsc{Gauss} to the same recipient are kept in the
\textls[100]{National Library} in Paris. The letters from \textsc{Sophie Germain} to \textsc{Gauss} have been
published under the title: \textit{Cinq lettres de Sophie Germain à Charles Frédéric Gauss publiées par
B. Boncompagni d’après les originaux possédés par la Société Royale des sciences à Göttingen. Berlin 1880.}
On the significance of the letter of 30. April 1807 printed here, cf. E. \textsc{Schering}, Göttinger Nachrichten
1879, S. 381ff.

The news to which \textsc{Gauss} refers in the letter to \textsc{Olbers} of 21. March 1816 is
contained in a letter of 7. March 1816 that \textsc{Olbers} addressed to \textsc{Gauss} from Bremen*). It concerns
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent*) W. \textsc{Olbers}, Sein Leben und seine Werke II, 1, S. 626.\par
\clearpage
\SourceLeaf{084}\ArithmeticHead{77}{R}{REMARK.}
\noindent a prize problem set by the Paris Academy for 1818, of which \textsc{Olbers} writes: [it] »seems to me
to be made expressly for you, dear \textsc{Gauss}.« The problem reads, so far as it is relevant here, in
\textsc{Olbers}'s translation as follows:

».\ .\ . Now, then, only the other theorem remains to be proved: \textls[100]{Namely, that there is no power
other than the square that can be decomposed into two other powers
of the same degree.}«
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{085}\NoSourceHead
\HistoricTitle{[ON THE THEORY OF FORMS.]}
\SourceGroup{I}
\HistoricTitle{[ON POLYGONAL NUMBERS.]}
\HistoricCitation{[Entry in the \textsc{Leiste}*), S. 68.]}
\NumberedItem{1}
\par\indent The series of polygonal numbers can also be continued backward,
and in this way, in all cases except for triangular numbers and square numbers,
one arrives at numbers that are quite different from the others.
\begin{center}Pentagonal numbers\end{center}
\[
100,\ 77,\ 57,\ 40,\ 26,\ 15,\ 7,\ 2,\ 0,\ 1,\ 5,\ 12,\ 22,\ 35,\ 51,\ 70,\ 92,\ 117\ldots
\]
\begin{center}Hexagonal numbers\end{center}
\[
105,\ 78,\ 55,\ 36,\ 21,\ 10,\ 3,\ 0,\ 1,\ 6,\ 15,\ 28,\ 45,\ 66\ldots
\]
\NumberedItem{2}
\par\indent Every number consists of three triangular numbers.
\par\noindent\hspace*{\parindent}\begin{tabular}{@{}lclcl@{}}
Every number of the form&$8n+1$&three&$\square$&$i,pp,pp;\ i,pi,pi$ —\\
&$8n+3$&three&$\square$&$i,i,i$ —\\
&$8n+5$&three&$\square$&$i,pp,pi$ —\\
&$8n+7$&four&$\square$&$i,i,i,pi$ —
\end{tabular}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) The reference is to the interleaved copy of \textsc{Chr. Leiste}, \textit{Die Arithmetik und Algebra}, Wolfenbüttel 1790, which \textsc{Gauss} owned and whose interleaves he used to make scientific entries from 1796 until after 1797. The page number refers to the page of Leiste's text opposite which \textsc{Gauss}'s entry is found.]\par
\endgroup\clearpage
\SourceLeaf{086}\ArithmeticHead{79}{R}{ON POLYGONAL NUMBERS.}
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\par\indent The preceding entry refers to the text on S. 68 of \textsc{Leiste}'s work,
which deals with polygonal numbers. Such remarks pertaining to the text are found only very rarely on the interleaves; besides the one printed here, for pages 9, 36, 37, 44,
105, 108 we have noticed others.

For the preceding entry cf. the diary entries Nr. 17 and 18 of 3. and
10. July 1796 and the remarks relating to them in article 12 of \textsc{Bachmann}'s paper
»Über \textsc{Gauss}' zahlentheoretische Arbeiten«. The notation means:
\begin{center}\begin{tabular}{rl}
$i$&odd,\\
$pp$&evenly even,\\
$pi$&evenly odd.
\end{tabular}\end{center}
\par\indent The »series of pentagonal numbers continued backward« is already found in \textsc{Euler}'s treatise \textit{Observatio de summis divisorum}, Novi Comment. Acad. Petrop. 5 (1754/5) 1760, S. 64, Opera omnia,
ser. I, vol. 2, S. 380; he gives the numbers 2, 7, 15, 26, 40, 57, 77, 100, 126.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{087}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[ON THE NUMBER OF DECOMPOSITIONS OF A PRIME NUMBER INTO THREE SQUARES.]}
\HistoricCitation{[A slip of paper in Ea 5, box 40.]}
\par\indent If $A$ is a prime number, there are as many forms of the divisors
$4n+1$ of $\square+A\square$ as there are different ways for $A$ to be
decomposed into three squares.
\par\medskip\noindent\hspace*{\parindent}\textls[100]{Pr[oof.]}
\par\noindent\hspace*{\parindent}1.\quad\textit{Every decomposition of $A$ into three squares gives a form or a multiplier.}

For if
\[
A=aa+bb+cc,
\]
\noindent then one obtains in this way the multiplier $aa+bb$ with $\dfrac{ca}{b}$ or $\dfrac{cb}{a}$. —
\[
aa+bb;\ aa+cc;\ bb+cc
\]
\noindent are linked and consequently give only one form.
\par\noindent\hspace*{\parindent}2.\quad\textit{Every multiplier gives a decomposition of $A$.}

One may assume that this holds for all numbers less than $A$
(by the method of descent), hence that the multiplier $(=\triangle)=mm+nn+pp$, so that $mm+nn$ is a multiplier of $A$ or
\[
(mm+nn)A=xx+(mm+nn+pp)yy
\]
\noindent and hence
\[
A=yy+\frac{ppyy+xx}{mm+nn}=yy+zz+ww.
\]
\clearpage
\SourceLeaf{088}\ArithmeticHead{81}{R}{DECOMPOSITIONS OF A PRIME NUMBER INTO THREE SQUARES.}
\noindent Both theorems hold not only for prime numbers but also for composite numbers. (Cor. $(zz+ww)(mm+nn+pp)=xx+App.$)

3.\quad It therefore remains for us to prove that if $A$ is a prime number,
no multiplier (in the restricted sense) can belong to more than one decomposition.
This is not always the case with composite numbers;
e.g., the decompositions of 185 into
\[
4+81+100\ \text{and}\ 36+49+100
\]
\noindent give a multiplier 85 with $\dfrac{10\mathpunct{.}9}{2}$ and $\dfrac{10\mathpunct{.}7}{6}$, both equal to 45. The smallest
multiplier is 9, so that
\[
1\mathpunct{.}2+2\mathpunct{.}9-2\mathpunct{.}10=0\ \text{and}\ 1\mathpunct{.}6+2\mathpunct{.}7-2\mathpunct{.}10=0.
\]
\par\noindent\hspace*{\parindent}4.\quad Suppose, then, that
\[
A=aa+bb+cc=a'a'+b'b'+c'c'
\]
\noindent and that both decompositions give associated multipliers, so that
\[
(aa+bb)(a'a'+b'b')=\square+A\square
\]
\noindent or if
\[
\begin{gathered}
a'a'+b'b'=mm+nn+pp=\triangle,\\
am+bn+cp=0
\end{gathered}
\]
\noindent (because
\[
a'a'+b'b'=(aa+bb)xx+2qxy+ryy=\square+\square+\square).
\]
\par\noindent\hspace*{\parindent}Hence it would have to be the case that
\[
(mm+nn)A=\square+\triangle\square,
\]
\noindent and
\[
mm+nn=\square+\triangle\square
\]
\noindent (because $A=\square+\triangle\square$ is a prime number), which is possible only if
\[
mm+nn=\square;
\]
\noindent we must therefore now put
\[
a'a'+b'b'=ff+gg,
\]
\par\vfill\noindent X$_1$.\hfill11\par\clearpage
\SourceLeaf{089}\ArithmeticHead{82}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\noindent so that
\[
af+bg=0,
\]
\noindent hence if
\[
\begin{gathered}
\frac ab=\frac{\mu t}{\mu u},\\
f=\nu u;\ g=\nu t,
\end{gathered}
\]
\noindent and so we would finally have for $A$ the two decompositions
\[
\mu\mu tt+\mu\mu uu+cc
\]
\noindent and
\[
\nu\nu tt+\nu\nu uu+c'c',
\]
\noindent which cannot be the case if $A$ is a prime number; hence
\[
\mu=\nu
\]
\noindent and the two decompositions are the same.
\begin{center}\textls[100]{Explanations.}\end{center}
\par\indent 1) If $aa+bb$ and $a'a'+b'b'\ (=\triangle)$ are associated, then
\[
(aa+bb)\triangle=xx+(aa+bb+cc)yy,
\]
\noindent from which there follows at once a decomposition of $\triangle$ into three squares, one of
which is $=yy$. One will easily find that these squares
\[
mm+nn+pp
\]
\noindent are such that
\[
am+bn+cp=0.
\]
\par\noindent\hspace*{\parindent}2) If
\[
aa'+bb'+cc'=0,
\]
\noindent one can always put
\[
(aa+bb+cc)(a'a'+b'b')=AA+(a'a'+b'b'+c'c')BB
\]
\noindent and
\[
(a'a'+b'b'+c'c')(aa+bb)=A'A'+(aa+bb+cc)B'B';
\]
\noindent one should put
\[
B=c;\ B'=c'\ \text{and}\ A=ab'-a'b=A'.
\]
\ClosingRule\clearpage

\SourceLeaf{090}\ArithmeticHead{83}{R}{DECOMPOSITIONS OF A PRIME NUMBER INTO THREE SQUARES.}
\begin{center}\textit{Addendum:}\par\medskip
Decomposition of nonprime numbers into three squares.\end{center}
\begin{center}\begin{tabular}{@{}rl@{}}
\textbf{10}&9, 1 $\vert$\\
\textbf{18}&9, 9 — 16, 1, 1 $\vert$\\
\textbf{21}&16, 4, 1 $\vert$\\
\textbf{22}&9, 9, 4 $\vert$\\
\textbf{25}&16, 9 $\vert$\\
\textbf{26}&25, 1 — 16, 9, 1 $\vert$\\
\textbf{27}&9, 9, 9 — 25, 1, 1 $\vert$\\
\textbf{30}&25, 4, 1 $\vert$\\
\textbf{33}&25, 4, 4 — 16, 16, 1 $\vert$\\
\textbf{34}&25, 9 — 16, 9, 9 $\vert$\\
\textbf{35}&25, 9, 1 $\vert$\\
\textbf{38}&36, 1, 1 — 25, 9, 4 $\vert$\\
\textbf{42}&25, 16, 1 $\vert$\\
\textbf{45}&36, 9 — 25, 16, 4 $\vert$\\
\textbf{46}&36, 9, 1 $\vert$\\
\textbf{49}&36, 9, 4 $\vert$\\
\textbf{50}&49, 1 — 25, 25 — 25, 16, 9 $\vert$\\
\textbf{51}&49, 1, 1 — 25, 25, 1 $\vert$\\
\textbf{54}&49, 4, 1 — 36, 9, 9 $\vert$\\
\textbf{57}&49, 4, 4 — 25, 16, 16 $\vert$\\
\textbf{58}&49, 9 $\vert$\\
\textbf{62}&49, 9, 4 — 36, 25, 1 $\vert$\\
\textbf{65}&64, 1 — 49, 16 — 36, 25, 4 $\vert$\\
\textbf{66}&64, 1, 1 — 49, 16, 1 — 25, 25, 16 $\vert$
\end{tabular}\end{center}
\begin{center}\textit{Selections}\end{center}
\begin{center}\begin{tabular}{@{}rl@{}}
\textbf{205}&196, 9 — 169, 36 — 144, 36, 25 $\vert$\\
\textbf{221}&196, 25 — 196, 16, 9 — 169, 36, 16 — 121, 100 — 121, 64, 36 $\vert$
\end{tabular}\end{center}
\par\bigskip\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\indent This note by \textsc{Gauss} is probably to be regarded as an early attempt to reach the goal that
he attained with his famous theorem in art. 291 of the \textit{Disquisitiones Arithmeticae}. In the terminology of the time, a divisor of $x^2+Ay^2$ means any prime number $\Delta$ of which a multiple is
representable by the form, and for which therefore $M\Delta=x^2+Ay^2$ holds, or, more generally, a quadratic form $\Delta x^2+2qxy+ry^2$
with determinant $-A$, whose first coefficient is equal to $\Delta$ and by which the multiplier $M$ can then also be represented. If $\Delta=4n+1$, it also follows from $\left(\dfrac{-A}{\Delta}\right)=1$ that $\left(\dfrac\Delta A\right)=1$ and
\[
(-1)^{\frac{\Delta-1}{2}}=1,
\]
\noindent so the form belongs to the principal genus. On this interpretation \textsc{Gauss}'s theorem would thus read:
\textls[100]{If }$A$\textls[100]{ is a prime number, there are as many forms} (classes) \textls[100]{of the principal genus as there are different ways of decomposing }$A$\textls[100]{ into three squares}, a statement that would not be quite correct.

In the attempt to clarify the course of the proof, let $A=4n+1$ also be assumed.

\textls[100]{On 1.} If $A=a^2+b^2+c^2$ and $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$, then
\[
x^2+Ay^2=x^2+(a^2+b^2+c^2)y^2
\]
\noindent is equal, for $x=ac$, $y=b$ or $x=bc$, $y=a$, respectively, to
\[
(a^2+b^2)(b^2+c^2)\ \text{or}\ (a^2+b^2)(a^2+c^2),
\]
\par\vfill\noindent\hfill11*\par\clearpage
\SourceLeaf{091}\ArithmeticHead{84}{L}{ARITHMETIC.\quad POSTHUMOUS PAPERS.}
\noindent thus there correspond to each decomposition of $A$ a divisor $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$ and a form
\[
(a^2+b^2)x^2+2qxy+ry^2
\]
\noindent with determinant $-A$, by which the other divisors, $b^2+c^2$, $a^2+c^2$, can also be represented; these
three \textls[100]{linked} or \textls[100]{associated} divisors or multipliers thus give only one form.
\par\noindent\hspace*{\parindent}\textls[100]{On 2.} If $\Delta$, of the form $4n+1$, is a prime divisor of $x^2+Ay^2$, i.e.
\[
M\mathpunct{.}\Delta=x^2+Ay^2,
\]
\noindent then since $\left(\dfrac{-A}{\Delta}\right)=1$, one also has $\left(\dfrac{-\Delta}{A}\right)=1$, and hence also
\[
N\mathpunct{.}A=x^2+\Delta y^2.
\]
\noindent Now if the assertion in 2. holds for the prime number $\Delta$, there corresponds to the divisor $A=4n+1$ a decomposition
\begin{equation*}\Delta=m^2+n^2+p^2\tag*{(1)}\end{equation*}
\noindent and the multiplier $N=m^2+n^2$. Accordingly one obtains
\begin{equation*}(m^2+n^2)A=x^2+(m^2+n^2+p^2)y^2\tag*{(2)}\end{equation*}
\noindent or
\[
A=\frac{x^2+p^2y^2}{m^2+n^2}+y^2,
\]
\noindent hence a decomposition of $A$ into three squares
\begin{equation*}A=a^2+b^2+c^2,\tag*{(3)}\end{equation*}
\noindent if one writes $y=c$ and
\[
x^2+p^2c^2=(m^2+n^2)(a^2+b^2)=(an-bm)^2+(am+bn)^2
\]
\noindent d. i.
\[
x^2=(an-bm)^2,\quad p^2c^2=(am+bn)^2,
\]
\noindent whence
\[
(am+bn+cp)(am+bn-cp)=0
\]
\noindent so that, with a suitable designation of the bases of the squares and choice of their signs,
\begin{equation*}am+bn+cp=0\tag*{(4)}\end{equation*}
\noindent follows. Furthermore, equation (2) takes the form
\begin{equation*}(m^2+n^2)(a^2+b^2+c^2)=(an-bm)^2+(m^2+n^2+p^2)c^2.\quad\text{—}\tag*{(5)}\end{equation*}
\noindent How, however, a »method of descent« leading to a proof of the assertion in 2.
is to be derived from this consideration remains unclear.
\par\noindent\hspace*{\parindent}\textls[100]{On 4.} If $A=a^2+b^2+c^2$ with $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$ and $A=a'^2+b'^2+c'^2$ were two decompositions
of $A$ to which one and the same prime divisor $\Delta=4n+1$ belonged, then on the one hand there would be an equation
\[
(a^2+b^2)\Delta=x^2+Ay^2=x^2+(a'^2+b'^2+c'^2)y^2,
\]
\noindent and on the other hand, therefore, by the theorem in 2., that $\Delta$ is the sum of two of the three squares $a'^2,b'^2,c'^2$, say
\[
\Delta=a'^2+c'^2
\]
\noindent would have to be the case. From
\[
(a^2+b^2)\Delta=x^2+Ay^2=x^2+(a^2+b^2+c^2)y^2
\]
\clearpage
\SourceLeaf{092}\ArithmeticHead{85}{R}{DECOMPOSITIONS OF A PRIME NUMBER INTO THREE SQUARES.}
\noindent one obtains, however (see 2.),
\[
\Delta=m^2+n^2+p^2,\quad am+bn+cp=0
\]
\noindent and equation (5), or
\[
(m^2+n^2)A=x^2+\Delta y^2.
\]
\noindent Since
\[
A=b'^2+(a'^2+c'^2)=b'^2+\Delta\,1^2
\]
\noindent and $A$ is a prime number, one infers from this that
\[
m^2+n^2=r^2+\Delta s^2=r^2+(m^2+n^2+p^2)s^2
\]
\noindent which requires $s=0$. The decomposition of $\Delta$ would thus be
\[
\Delta=a'^2+c'^2=r^2+p^2,
\]
\noindent and accordingly, for equation (4), the simpler form
\[
ar+cp=0\ \text{i.e.}\ aa'+cc'=0
\]
\noindent would result. This gives the relations $a=\mu t$, $c=\mu u$, $a'=\nu t$, $c'=\nu u$, and hence, if one puts $t^2+u^2=S$, the two decompositions of $A$
\[
A=b^2+S\mu^2,\quad A=b'^2+S\nu^2,
\]
\noindent which must be identical with one another, since $A$ is a prime number. One would thus obtain $b=b'$, $\mu=\nu$, and the two
decompositions of $A$ assumed to be different would be equal to one another.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{093}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[ON TERNARY QUADRATIC FORMS.]}
\HistoricCitation{[Entry in \textsc{Leiste}, S. 111.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}For the possibility of the expression
\[
a\square+b=c\square
\]
\noindent the following is required:
\[
\begin{array}{rl}
1)&\text{that }+bc\text{ be a residue modulo }a\text{,}\\
2)&\text{that }-ab\text{ be a residue modulo }c\text{,}\\
3)&\text{that }+ac\text{ be a residue modulo }b\text{.}
\end{array}
\]
\noindent More generally, for the possibility of the equation
\[
a\square+b\square=c\square
\]
\noindent it is necessary that
\[
\left.\begin{array}{rl}
1)&+ac\text{ a residue modulo }b\\
2)&-ab\text{ a residue modulo }c\\
3)&+bc\text{ a residue modulo }a
\end{array}\right\}\text{ hold.}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}Most generally, for the possibility of the equation
\[
axx+byy+czz=0
\]
\noindent it is required,
\clearpage
\SourceLeaf{094}\ArithmeticHead{87}{R}{ON TERNARY QUADRATIC FORMS.}
\noindent\hspace*{\parindent}I) that $a,b,c$ do not all have the same sign,\par
\noindent\hspace*{\parindent}II) that
\[
\begin{array}{cccc}
&&&\shortstack{\scriptsize greatest common\\\scriptsize divisor}\\
\multicolumn{1}{c|}{-bc}&\multicolumn{1}{c|}{\text{be}}&\multicolumn{1}{c|}{a\times}&b,c\\
\multicolumn{1}{c|}{-ac}&\multicolumn{1}{c|}{\text{residues}}&\multicolumn{1}{c|}{b\times}&c,a\\
\multicolumn{1}{c|}{-ab}&\multicolumn{1}{c|}{\text{modulo}}&\multicolumn{1}{c|}{c\times}&a,b\\
\multicolumn{1}{c|}{\shortstack{\scriptsize freed from\\\scriptsize their square\\\scriptsize factors}}&\multicolumn{1}{c|}{}&\multicolumn{1}{c|}{}&
\end{array}
\]
\ClosingRule
\HistoricCitation{[From Scheda Ae, Varia, Julius 1800, S. 3—5.]}
\NumberedItem{3}
\begin{center}PROBLEM.\\[6pt]
\textbf{To transform a ternary form of determinant 0 into a binary form.}\\[6pt]
\textit{Sol[ution] Case I.}\end{center}
\noindent\hspace*{\parindent}If all the coefficients of the adjoint form are 0.\par
\noindent\hspace*{\parindent}Let the given form be
\[
=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\]
\noindent and $a,a',a''$ will have the same sign. Let $m$ be their greatest common divisor taken with the same
sign, and it will also divide $b,b',b''$. Then one has
\[
\begin{gathered}
axx+a'yy+a''zz+2byz+2b'xz+2b''xy\\
=m(\mathfrak{A}x+\mathfrak{B}y+\mathfrak{C}z)^2
\end{gathered}
\]
\noindent and $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ will have no common divisor.
Take
\[
\alpha,\beta,\gamma,\quad\alpha',\beta',\gamma',\quad\alpha'',\beta'',\gamma''
\]
\noindent so that
\[
\begin{aligned}
\alpha\mathfrak{A}+\beta\mathfrak{B}+\gamma\mathfrak{C}&=1,\\
\beta'\gamma''-\beta''\gamma'&=\mathfrak{A},\\
\gamma'\alpha''-\gamma''\alpha'&=\mathfrak{B},\\
\alpha'\beta''-\alpha''\beta'&=\mathfrak{C}
\end{aligned}
\]
\clearpage
\SourceLeaf{095}\ArithmeticHead{88}{L}{ARITHMETIC. POSTHUMOUS PAPERS.}
\noindent and $f$ will be transformed by the substitution
\[
\begin{array}{ccc}\alpha,&\alpha',&\alpha''\\\beta,&\beta',&\beta''\\\gamma,&\gamma',&\gamma''\end{array}
\]
\noindent into the form
\[
\left(\begin{array}{ccc}m,&0,&0\\0,&0,&0\end{array}\right)
\]
\begin{center}\textit{Case II.}\end{center}
\noindent\hspace*{\parindent}If the condition in I does not hold for the given form, it will certainly hold for the form
adjoint to it. Let $\alpha,\alpha',\alpha''$ etc. therefore be determined so that this
adjoint form under the substitution
\[
\begin{array}{ccc}\alpha,&\alpha',&\alpha''\\\beta,&\beta',&\beta''\\\gamma,&\gamma',&\gamma''\end{array}
\]
\noindent is transformed into
\[
\left(\begin{array}{ccc}M,&0,&0\\0,&0,&0\end{array}\right)
\]
\noindent and the given form will be transformed by the substitution adjoint to that one into a form of the following kind
\[
\left(\begin{array}{ccc}0,&a',&a''\\b,&0,&0\end{array}\right)
\]
\noindent and the determinant of the binary form $(a',b,a'')$ will be $M$.
\NumberedItem{4}
\begin{center}PROBLEM.\par\medskip\textbf{To solve the equation}
\[
axx+a'x'x'+a''x''x''+2(bx'x''+b'xx''+b''xx')=0,
\]
\textbf{the determinant of this ternary form $f$ is assumed to be $=D$.}\end{center}
\noindent\hspace*{\parindent}The nature of the solution consists in finding a ternary form of determinant
$D^3$ whose coefficients are all divisible by $D$ and which is contained in $f$.
\clearpage
\SourceLeaf{096}\ArithmeticHead{89}{R}{ON TERNARY QUADRATIC FORMS.}
\noindent\hspace*{\parindent}1) If the equation is solvable, such a form will exist.\par
\noindent Then a form of the following kind equivalent to the given form can be found
\[
\left(\begin{array}{ccc}0,&a',&a''\\b,&b',&0\end{array}\right)
\]
\noindent which under the substitution
\[
\begin{array}{ccc}1,&0,&0\\0,&b',&0\\0,&0,&a'b'\end{array}
\]
\noindent is transformed into
\[
D\left(\begin{array}{ccc}0,&1,&a'a''\\b,&1,&0\end{array}\right)
\]
\noindent which has the required property.
\NumberedItem{5}
\begin{center}\textbf{Algorithm by which, if possible, one arrives at such a form.}\end{center}
\noindent\hspace*{\parindent}I.\quad Given a proper form
\[
f=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\quad\text{det. }D=Mmm,
\]
\noindent with adjoint
\[
F=\left(\begin{array}{ccc}Am,&A'm,&A''m\\Bm,&B'm,&B''m\end{array}\right)
\quad\text{det. }=MMm^4.
\]
\noindent Then one has
\[
f\equiv(h,h',h'')^2\quad(\mathrm{mod.}\ m);
\]
\noindent let
\[
\begin{gathered}
\beta'\gamma''-\beta''\gamma'=h\text{ etc.}\\
ah+a'h'+a''h''=1,
\end{gathered}
\]
\noindent $f$ is transformed by the substitution
\[
\begin{array}{ccc}m\alpha,&\beta,&\gamma\\m\alpha',&\beta',&\gamma'\\m\alpha'',&\beta'',&\gamma''\end{array}
\]
\noindent into a form of the following kind
\par\smallskip\noindent{\scriptsize X1.}\hfill{\small 12}\par
\clearpage
\SourceLeaf{097}\ArithmeticHead{90}{L}{ARITHMETIC. POSTHUMOUS PAPERS.}
\[
\left(\begin{array}{ccc}mma,&a'm,&a''m\\bm,&b'm^2,&b''m^2\end{array}\right)
\]
\noindent and the determinant of the form
\[
\left(\begin{array}{ccc}ma,&a',&a''\\b,&mb',&mb''\end{array}\right)
\]
\noindent will be $Mm$. Condition for the possibility of the equation
\[
\begin{aligned}
f&=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\mathinner{.\,.\,.}\,Mmm\,\mathinner{.\,.\,.}
\left(\begin{array}{ccc}Am,&A'm,&A''m\\Bm,&B'm,&B''m\end{array}\right)\\[6pt]
F&=\left(\begin{array}{ccc}A,&A',&A''\\B,&B',&B''\end{array}\right)
\mathinner{.\,.\,.}\,MMm\,\mathinner{.\,.\,.}
\left(\begin{array}{ccc}aM,&a'M,&a''M\\bM,&b'M,&b''M\end{array}\right)
\end{aligned}
\]
\[
\boxed{\begin{aligned}
\frac{Mf}{\square}\;&R\;\frac{m}{\square}\\[4pt]
\frac{mF}{\square}\;&R\;\frac{M}{\square}\\[4pt]
-\frac{MmfF}{\square}\;&R\;\text{greatest common divisor of }\frac{m}{\square},\frac{M}{\square}
\end{aligned}}
\]
\begin{center}\small REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Note [1.] dates from a very early period, about 1796; note [2.] was added in a different
hand, evidently later. For [3.], compare artt. 281 (end) and 299 of the
\textit{Disquisitiones Arithmeticae} [Werke I, S. 323 and 358]. In [4.] the conditions for the solvability
of a ternary quadratic equation are given. These were stated by H. St. \textsc{Smith} (Proc. of the Royal
Society London \textbf{13}, 1864, S. 110, Papers I, S. 410) and proved by \textsc{Arnold Meyer} (\textsc{Crelles} Journal
f. Mathematik \textbf{98}, 1885, S. 177), and agree completely with those contained in the foregoing note
by \textsc{Gauss}. Cf. article \textbf{12} of \textsc{Bachmann}'s paper »Über
\textsc{Gauss}’ zahlentheoretische Arbeiten«. In the foregoing, $\frac{m}{\square}$ etc. denote the numbers freed from their greatest
square divisor.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{098}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[ON THE DETERMINATION OF THE CLASS NUMBER.]}
\HistoricCitation{[From Scheda Ae, Varia, Julius 1800, S. 36.]}
\noindent\hspace*{\parindent}Let $2E$ be the number after which the form of the div[isors] recurs,
\[
\cos\frac{P}{4E}+i\sin\frac{P}{4E}=\cos A+i\sin A=\rho,
\]
\noindent then one has
\[
\begin{aligned}
&\frac{\surd D}{E}\{\operatorname{cotg}A\pm\operatorname{cotg}3A\pm.\,.\,.\pm\operatorname{cotg}nA\}\quad n<E\\[4pt]
={}&\frac{\surd D}{2E}\{\operatorname{cotg}A\pm\operatorname{cotg}3A\pm.\,.\,.\pm\operatorname{cotg}nA\}\quad n<2E.
\end{aligned}
\]
\ClosingRule
\HistoricCitation{[From Scheda Af, Mémoires de Mathematiques, Bronsuic 1801, S. 78.]}
\noindent\hspace*{\parindent}Let $2E$ be the number after which the forms of the divisors recur
\[
\rho^{2E}=1,
\]
\noindent then the number of quadratic forms is
\[
\begin{aligned}
={}&\frac{\surd D}{E}\left\{\tfrac{1+\rho}{1-\rho}\pm\tfrac{1+\rho^3}{1-\rho^3}\pm.\,.\,.\pm\tfrac{1+\rho^n}{1-\rho^n}\right\}&\quad n<E\\
&&\text{(approximately)}\\[4pt]
={}&\frac{\surd D}{2E}\left\{\tfrac{1+\rho}{1-\rho}\pm\tfrac{1+\rho^3}{1-\rho^3}\pm.\,.\,.\pm\tfrac{1+\rho^n}{1-\rho^n}\right\}&\quad n<2E.
\end{aligned}
\]
\begin{center}\small REMARK.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In this connection, compare the diary notes Nr. 114 of 30. Oktober and Nr. 115 of 3. Dezember 1800.
Also Werke II, S. 285, 286 and the corresponding notes by R. \textsc{Dedekind} ibid., S. 297,
as well as article \textbf{27} of \textsc{Bachmann}'s paper »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\par\smallskip\noindent\hfill{\small 12\textsuperscript{*}}\par
\clearpage

\SourceLeaf{099}\NoSourceHead
\SourceGroup{V}
\HistoricTitle{[ON THE THEORY OF FORMS.]}
\HistoricCitation{[A slip in Ed3, box 44.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}We denote by $p$ a prime number to be regarded as a modulus; by
$x,y,z\,.\,.\,.$ indeterminate numbers without restriction (or rather $0,1,2,.\,.\,.,
p-1$); by $t,u,v\,.\,.\,.$ indeterminate numbers not divisible by $p$ (or rather
$1,2,3,.\,.\,.,p-1$); by $R$ a fixed quadratic residue, by $N$
a fixed nonresidue. Of the paired entries, the
first refers to the case $p\equiv1$, the other to the case $p\equiv3$ (mod. 4).
\begin{center}Number of solutions of the congruences.\end{center}
\[
\begin{array}{lr|l}
xx&\equiv0&1\\
xx+yy&\equiv0&2p-1,\ 1\\
xx-yy&\equiv0&2p-1\\
xx+yy-zz&\equiv0&pp\\
xx+yy+zz&\equiv0&pp\\
tt+uu+R&\equiv0&p-5,\ p+1\\
tt+uu+N&\equiv0&p-1,\ p-3\\
tt+uu&\equiv0&2p-2,\ 0\\
\llap{\smash{\raisebox{-.5\normalbaselineskip}{$\left\{\vphantom{\begin{array}{c}x\\x\end{array}}\right.$}}}xx+yy+R&\equiv0&p-1,\ p+1\\
xx+yy+N&\equiv0&p-1,\ p+1\\
tt-uu+R&\equiv0&p-5,\ p-3\\
tt-uu+N&\equiv0&p-1,\ p-3\\
tt-uu&\equiv0&2p-2
\end{array}
\]
\clearpage
\SourceLeaf{100}\ArithmeticHead{93}{R}{ON THE THEORY OF FORMS.}
\[
\begin{array}{lr|l}
xx-yy+R&\equiv0&p-1\\
xx-yy+N&\equiv0&p-1\\
xx+x'x'+x''x''+x'''x'''&\equiv0&p^3+pp-p\\
xx+yy+zz+R&\equiv0&pp+p\\
xx+yy+zz+N&\equiv0&pp-p\\
xx+x'x'+x''x''-x'''x'''&\equiv0&p^3+pp-p,\ p^3-pp+p\\
xx+yy-zz+R&\equiv0&pp+p,\ pp-p\\
xx+yy-zz+N&\equiv0&pp-p,\ pp+p.
\end{array}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}The deductions of \textsc{Lagrange}, \textit{Mem. de l’Ac. de Berlin} 1770, p. 126, are
greatly simplified by the use of complex quantities.

If we denote by $p',q'$ the conjugates of the complex numbers $p,q$,
then we have the original equation
\[
Aa=pp'+qq',
\]
\noindent which for brevity we also write as
\[
Aa=(p,q).
\]
\noindent It is assumed that $p$ and $a$ are relatively prime; one therefore takes
\[
m\equiv\frac{q}{p}\quad(\mathrm{mod.}\ a)
\]
\noindent and sets
\[
1+mm'=ab.
\]
\noindent Then one has, in integers,
\[
Ab=\left(\frac{p+mq}{a},\ \frac{q-pm}{a}\right)=(r,s).
\]
\noindent If one goes on to set
\[
m+n\equiv0\quad(\mathrm{mod.}\ b)\quad\text{and}\quad1+nn'=bc,
\]
\noindent then one has, in integers,
\[
Ac=\left(\tfrac{r+n's}{b},\ \tfrac{s-nr}{b}\right)
\]
\noindent u.\,s.\,f.
\clearpage
\SourceLeaf{101}\ArithmeticHead{94}{L}{ARITHMETIC. POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}For in general one has
\[
\begin{aligned}
(p,q)\mathbin{.}(1,m)&=(p+mq,\ q-m'p)\\
&=(p+m'q,\ q-mp)\\
(p,q)\mathbin{.}(P,Q)&=(pP+qQ,\ qP'-pQ')\\
&=(pP-qQ,\ qP'+pQ')\\
&=(pP-qQ,\ q'P+p'Q)\\
&=(pP-q'Q',\ pQ+q'P').
\end{aligned}
\]
\NumberedItem{3}
\noindent\hspace*{\parindent}If we go higher, all this is only a very special case
of a much more general investigation, which can be stated as follows:

\textit{One is to investigate the general properties of the indeterminate form}
\[
\tfrac12(a+a')xx'+bx'y+b'xy'+\tfrac12(c+c')yy'.
\]
\par\noindent\hspace*{\parindent}What is the determinant here?\par
\noindent\hspace*{\parindent}Nothing other than
\[
bb'-\tfrac14(a+a')(c+c')=\Delta.
\]
\noindent If we denote such a form by
\[
(a,b,c),
\]
\noindent where $a,c$ are real, then it is transformed into
\[
\begin{aligned}
&\left(c,mc-b',\ \tfrac{(mc-b)(m'c'-b')-\Delta}{c}\right)\\
={}&(c,mc-b',\ a-mb'-m'b+mm'c)\\
={}&ctt'+(mc-b')t'u+(m'c-b)tu'\\
&\quad +(a-mb'-m'b+mm'c)uu'
\end{aligned}
\]
\noindent by the substitution
\[
\begin{aligned}x&=-u\\y&=t+mu\end{aligned}
\]
\noindent or conversely
\[
\begin{aligned}t&=mx+y\\u&=-x.\end{aligned}
\]
\clearpage
\SourceLeaf{102}\ArithmeticHead{95}{R}{ON THE THEORY OF FORMS.}
\noindent\hspace*{\parindent}The following are equivalent
\[
\begin{array}{c|c}
\text{properly}&\text{improperly}\\
a,b,c&a,-b,c\\
a,ma+b,a-mb'-m'b+mm'c&c,b',a\\
c,-b',a&
\end{array}
\]
\begin{center}\small REMARK.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}The foregoing notes date from a later period; this is evident from the fact that on the
back of the slip on which they are written the following remark appears:
\begin{center}\normalsize
\textsc{Jacobi}, Decomposition of numbers into 4 squares,\\
\textsc{Crelle} \textbf{3}, 2; also \textbf{12}, 2\footnote{The papers mentioned by \textsc{Gauss} and written by \textsc{Jacobi} are: \textit{Note sur la décomposition d’un nombre
donné en quatre carrés}, \textsc{Crelle}'s Journal f. Mathem. \textbf{3} (1828), S. 191, \textsc{Jacobi}'s Werke I, S. 245 and \textit{De
compositione numerorum e quattuor quadratis}, \textsc{Crelle}'s Journal f. Mathem. \textbf{12} (1834), S. 167, \textsc{Jacobi}'s
Werke VI, S. 245.}.
\end{center}
\noindent\hspace*{\parindent}The »deductions of \textsc{Lagrange}« mentioned in [2.] refer to the »\textls[120]{Theorem}: If the sum of
four squares is divisible by a prime number greater than the square root of the same sum, this
number will necessarily be equal to the sum of four squares.« (Oeuvres de \textsc{Lagrange} III (1869), S. 193;
the title of the paper is: \textit{Démonstration d’un théorème d’Arithmétique}).

Noteworthy in [3.] is the appearance of what are now called \textsc{Hermite}an forms. Cf. the
pertinent discussion in article \textbf{12} of \textsc{Bachmann}'s essay »Über \textsc{Gauss}’ zahlentheoretische
Arbeiten«.

The auxiliary formula in No. [2.]
\[
(p,q)\mathbin{.}(P,Q)=(pP+qQ,\ qP'-pQ')
\]
\noindent is also found in a note in handbook \textbf{19}, Be, S. 147, which is printed in Werke III, S. 384
and which certainly dates from after 1825.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{103}
\SourceLeaf{104}\NoSourceHead
\pdfbookmark[0]{Algebra}{en-algebra}\hypertarget{en-algebra}{}\zlabel{en-algebra}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries ALGEBRA.\end{center}
\bigskip
\begin{center}\large SUPPLEMENTS TO VOLUMES I, III AND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 13
\clearpage
\SourceLeaf{105}

\SourceLeaf{106}\NoSourceHead
\pdfbookmark[1]{Correspondence on the fundamental theorem of algebra}{en-algebra-briefwechsel}
\HistoricTitle{CORRESPONDENCE\\[6pt][ON THE FUNDAMENTAL THEOREM OF ALGEBRA.]}
\NumberedItem{1}
\begin{center}\large\textsc{Pfaff} to \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt 30. May 1799\end{flushright}
\begin{center}Your Honor.\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}I have already made a note of various minor points in your paper that were written incorrectly or overlooked in
haste, in order to point them out to you when I return it,
so that at the time of printing, when one's thoughts are fixed on more important matters, they are not inadvertently
overlooked again. For example, § 18 reads: similarly $T$ everywhere \underline{between 7 and 9},
between \underline{15 and 17} etc. and in general between $\underline{8k+7}$ and $\underline{8k+9}$
will have a negative value; where the underlined words should read: between 5 and 7,
13 and 15, $8k+5$ and $8k+7$. Also earlier: $T$ .\,.\,. will have a positive value
.\,.\,.\,.\,.\,. from $8k+3$ up to $8k+5$, instead of $8k+1$ to $8k+3$.
I had also intended to write you some further remarks on the matter and on your presentation:
but, especially because of an interruption that came up this very afternoon and could hardly
be avoided, I have been left with too little time today, and yet I did not want to keep you
waiting another mail day for a reply, since you expressly wished the
whole matter to be expedited. There is, however, one circumstance, insignificant in itself, that I must
still mention. You will yourself admit that the consideration of the curves and their
branches, on whose necessary intersection your proof rests,
\par\vfill\noindent\hfill 13\textsuperscript{*}\par
\clearpage
\SourceLeaf{107}\ArithmeticHead{100}{L}{ALGEBRA.\quad CORRESPONDENCE.}
\noindent is somewhat involved and abstract. Would it therefore not be useful and serve to clarify matters
if, say, for a concrete case for which the theorem to be proved is already
established on other grounds, such as $m=4$, you were to set out the nature of these curves more precisely
and illustrate it by a drawing, for which you might also, if need be, choose the coefficients
$A,B,C,\,.\,.\,.$ suitably? This would hardly be an excrescence
from which the concinnity of the whole might suffer. You have also been almost too
sparing with figures, since you use Fig. 2 in different senses and for different purposes,
the points marked with numbers representing something quite different in § 18 from what they represent in § 20.
I am of the opinion that in writing one must impose upon oneself the duty of seeing also to
the convenience of the readers, even if this were to entail some inconvenience
to oneself. Next to the substantive content, order and clarity are, after all, always the
foremost formal qualities of any exposition. I have no objection to the order in which you
set out your ideas, but for the majority of readers the clarity could
still be improved somewhat. In both respects \textsc{Euler} is more to be recommended as a model than the
recent French mathematicians. You will not take these remarks as a reproach:
but I also hope that you will not regard them as mere advice given for the sake of advising,
but will thereby become more attentive in the future to a point that really
is more important for the good of science than one is apt to believe.

I commend myself to your continued friendly remembrance, and remain with the utmost
\begin{flushright}
\begin{tabular}{c}respect\\Your most devoted friend\\J. F. \textsc{Pfaff}.\end{tabular}
\end{flushright}
\noindent\hspace*{\parindent}P.S. Many regards to Mr. C[ourt] C[ouncillor] v. Z[\textsc{immermann}].
When you were here you spoke of \textsc{Bachet}’s \textit{Problemes plaisans.}
I did not immediately recall at the time that I have the book myself, which is therefore at your
disposal on request.\}
\ClosingRule
\clearpage

\SourceLeaf{108}\ArithmeticHead{101}{R}{PFAFF TO GAUSS.}
\NumberedItem{2}
\begin{center}\large\textsc{Pfaff} to \textsc{Gauss}.\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}\{I was pleased that you took my few insignificant remarks
in good part, and even wish for more. It is one of the merits of
mathematics that there is not much to dispute in it, and that one seldom experiences the unpleasant impression
produced by insistence on being right. — Your request for further remarks,
and for an indication of the passages that might be clearer, I cannot, however, now
fulfill as I would wish, since for that I would have to go over your treatise, which I had meanwhile lost sight of,
again more carefully than my time allows, as I have 3 lecture courses
to give, as well as occupations of my own that I can all the less put aside now,
since I intend to make a journey to my native country at Michaelis. —

A few trifles that had struck me, some of which I mentioned last time
(mostly errors in writing and usage), I do not now even think it necessary to point out, partly
because your remark about sin. and cos., that the readers will work it out for themselves,
would apply here too, and partly because before printing you will in any case go carefully over the whole
yourself once more. — When I said that your treatise might still gain in clarity
here and there, I was guided by the overall impression it had made on me at the first reading,
and will probably also make on other readers; much of that, however, is certainly
due to the brevity which, as you say, you deliberately chose. That you mean to give, for the last
figure, the equation and with it a concrete example will, I too believe,
help to clarify matters; at first I thought it would be still more helpful if, rather than at the end
in a note, you were to develop such an example before the general investigation,
in preparation for what follows; but this may seem to you too lengthy for your purpose.
I had thought of placing it somewhere between § 16 and § 18, in place
of § 17. You say in your letter that you added the whole of \underline{§ 18} as a preliminary merely to make it easier
to understand, and that at first
\par\clearpage
\SourceLeaf{109}\ArithmeticHead{102}{L}{ALGEBRA.\quad CORRESPONDENCE.}
\noindent you intended to omit it altogether. No doubt by that you mean
\underline{§ 17}, and I must confess that this § has not been altogether clear to me,
especially since one might ask why the lower powers of $r=\infty$ are omitted in comparison with the first ones,
since the coefficient of the latter becomes $=0$ (a doubt that, incidentally, might be removed by
considering the equations between $y$ and $x$). As for § 18,
on looking at it again I could easily see that the points (1) (3) (5)
.\,.\,. are not shown in figure 2 (as the number of points in the figure,
going only up to 15, might already have shown). Nevertheless, this interpretation, which otherwise
does no violence at all to the rest of the meaning, was quite natural, since the words in § 18 »Having denoted a point
on the circumference .\,.\,. by (1)« suggest the figure, and one is more inclined to understand straight
lines as the sides of angles than to suppose, without a reminder, that somewhat curved sides are meant.
If, as you write, you add something further to prevent any misunderstanding,
so much the better. — The note to § 20 is also in this respect
somewhat obscure, and is probably miswritten in one way or another. At this very § 18 one reads
as a note »I suppose the sum $S$ to be \underline{greater} than $\surd\frac12$; otherwise the radius $R$
must be taken \underline{greater than} 1«. There must be a slip of the pen here, and it must
no doubt read: $S$ \underline{less} than $\surd\frac12$. But then the
difficulty would arise as to whether and why this restrictive sense is admissible. That the
line set $=1$ is arbitrary naturally has no bearing on this.
Further, you say: the sum
\[
A\sin(m-1)\varphi+\frac BR\sin(m-2)\varphi+\frac C{R^2}\sin(m-3)\varphi
+\frac D{R^3}\sin(m-4)\varphi+\mathrm{ec.}
\]
\noindent certainly cannot be greater than $S\,(=A+B+C+D+\mathrm{ec.})$.
Here again one may ask the reason, since you take $R<1$, so that
$\frac1R,\ \frac1{R^2},\ \frac1{R^3}$ etc. are greater than 1.
Incidentally, I do not know why it should not also be permissible to take $R$ greater than 1
(the total sine is indeed $=1$, but of course does not come into consideration here).
For $R>1$ both difficulties would then disappear. For these reasons, as far as I can judge
the matter at present, a small change therefore seems to me necessary, one that could easily
be made. —
\par\clearpage
\SourceLeaf{110}\ArithmeticHead{103}{R}{PFAFF TO GAUSS.}
\noindent\hspace*{\parindent}Your presentation of the truly ingenious and simple proof by
\textsc{d’Alembert} has turned out to be perhaps a little too compressed, so that a reader who does not himself have the
treatise might find it hard to follow at once. Perhaps
the main points on which it depends (namely the expression of $x$ by
a convergent series in $X$, for small values of $X$, and the inference from small
values to larger ones) could be brought out a little more clearly. In the meantime, a further difficulty
has occurred to me in \textsc{d’Alembert}'s proof. For if, following \textsc{Bougainville}, a
general algebraic equation between $x$ and $X$ is assumed, it is indeed possible
(with the aid of \textsc{Newton}'s \#ogramms) to represent $x$ by a series in powers of $X$,
but for the coefficients of this series one often obtains
\textls[120]{equations of higher degree} in turn, so that those coefficients too may turn out to be \textls[120]{impossible},
in which case one could not assume without proof that they are of the form $a+b\surd-1$.
Thus the proof, if presented in its \textls[120]{full generality at once}, might contain a kind
of logical circle. Yet it might still be possible to answer this objection.
— Just as I am writing this letter, in trying to develop \textsc{d’Alembert}'s proof for myself in a
different way, I have come upon another difficulty, but I have no time now
to think further about the matter. Yet perhaps one can already gather from the following simple example
what is at issue and what I mean by it. Specifically, let the quadratic equation be:
$y=Ax-Bx^2$, then $x$ is represented by a \textls[120]{convergent} series in $y$
(and is at the same time possible) if $\frac yB<\frac{A^2}{4B^2}$. One could now take new values of $y$ and $x$,
namely $y'=y+\eta$, $x'=x+\chi$, and form two equations, one between $y$
and $x$, the other between $\eta$ and $\chi$. Now since in the first $y$ has the bound just mentioned,
and in the other $\eta$ also has a certain bound, one might conclude that $y+\eta=y'$
would have a \textls[120]{greater} bound than the previous one, and so on indefinitely.
But this inference would of course be incorrect, as one also sees if one works out the equation
for $\eta$.

It is:
\[
\eta=(A-2Bx)\chi-B\chi^2
\]
\noindent so the bound for it is:
\[
\frac\eta B<\frac{(A-2Bx)^2}{4B^2}.
\]
\clearpage
\SourceLeaf{111}\ArithmeticHead{104}{L}{ALGEBRA.\quad CORRESPONDENCE.}
\noindent But from the first equation one has
\[
x=\frac A{2B}\pm\surd\left(\frac{A^2}{4B^2}-\frac yB\right)
\]
\noindent hence
\[
\frac{(A-2Bx)^2}{4B^2}=\frac{A^2}{4B^2}-\frac yB,
\]
\noindent consequently
\[
\frac\eta B<\frac{A^2}{4B^2}-\frac yB,
\]
\noindent from which nothing further follows but
\[
\frac\eta B+\frac yB\ \text{i.e.}\ \frac{y'}B<\frac{A^2}{4B^2},
\]
\noindent the previous bound. In general, the smallness of the values of $x$ for which
the series converges is not \textls[120]{absolute}, but depends on the coefficients,
and these \textls[120]{change with the equation}. The more general development of these
remarks and of their more precise connection with \textsc{d’Alembert}'s inferences, to which they
relate, I cannot undertake now; in the meantime I would be glad if you thought them
(as well as the previous objection to \textsc{D’Al.}'s proof) worthy of further consideration. —

I happened to have the volume of the Berlin Memoires for 1772 at home, but had not yet read the treatise by
\textsc{La Grange} on \textls[120]{impossible roots}, on the mail day
when I was informed that you wished to see it. Since the arithmetical content
was important to you, I did not wish to keep you waiting, and so at once read the paper by
\textsc{La Grange} as far as was necessary to get a clear view of the main points,
especially as the matter is presented with great clarity. You will see from this treatise
that \textsc{La Grange} seeks to fill the gaps in \textsc{Euler}'s proof, particularly
as regards both the proposition \textsc{Foncenex} noted as not evident and the determination
of possible values of $\alpha,\ \beta$ etc. in terms of $u$ (§ 7 of your Dissert.).
With regard to the 2\textsuperscript{nd} point, it may still matter whether the propositions
on elimination in the earlier treatise by \textsc{La Grange} (which, as is well known, was also
translated into German by \textsc{Michelsen}) have been proved with full rigor. In particular,
the following difficulty has occurred to me in this connection: If $r$ equations in $r$ unknown quantities
$u,\ \alpha,\ \beta,\,.\,.\,.\ \lambda,\ \mu\,.\,.\,.$ are given, then
\textls[120]{in general} one can always express $\alpha,\ \beta,\,.\,.\,.\ \lambda,\ \mu,\,.\,.\,.$
\par\clearpage
\SourceLeaf{112}\ArithmeticHead{105}{R}{PFAFF TO GAUSS.}
\noindent rationally in terms of $u$ (as follows immediately from the process of elimination),
but the values of these quantities may become indeterminate, $\alpha=\frac00$, not
only for \textls[120]{equal} values from the equation for $u$, but for \textls[120]{every}
$u$ (in which case one does not in fact obtain an equation of the first degree for $\alpha$).
Yet a closer examination of elimination for the case immediately under
consideration here might remove this difficulty.

I have already detained you too long with this letter. I shall therefore add nothing further,
except that further news and communications from you will always be very welcome to me,
and that I remain with the most sincere esteem
\par\medskip
\noindent\begin{minipage}[b]{.35\linewidth}
\begin{center}Helmstedt,\\8. Jul. 1799\end{center}
\end{minipage}\hfill
\begin{minipage}[b]{.5\linewidth}
\begin{center}Your\\most devoted friend\\J. F. \textsc{Pfaff}.\end{center}
\end{minipage}\par\medskip
\noindent\hspace*{\parindent}P.S. If in Braunschweig or Wolfenbüttel \textsc{Cheyne}’s
\textit{Methodus fluxionum}[*)] is to be had, you would oblige me by lending it
for a short time. To Mr. C[ourt] C[ouncillor] \textsc{Zimmermann} I ask you to convey my most obe[dient]
respects, as also to Mr. Mining Councillor \textsc{Volckmar}, whose closer acquaintance, recently made here,
was very agreeable to me. Just now the following also occurs to me,
which might perhaps, after all, also deserve consideration. The equations $T=0$ and $U=0$, expanded in $x$ and $y$,
would, on elimination, give equations for $x$ and for $y$, each of which would necessarily have a real root.
Could this not be derived from known theorems on the real roots of equations of the
$2r^{\mathrm{ten}}$ and $2r-1^{\mathrm{ten}}$ degree? However, the
proof might perhaps still be no easier than with \textsc{Foncenex}’s procedure.
Moreover, a closer examination of the equations for $x$ and $y$ would in any case be good.
With \textsc{Foncenex}, $u$ need not be real, but here \textls[120]{it is necessary} for $x$ and $y$
to be real. But I will detain you no longer with fleeting thoughts.\}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) \textsc{George Cheyne}, \textit{Fluxionum methodus inversa sive
quantitatum fluentium leges generaliores,} Lond. 1704.]
\par\endgroup
\vfill\noindent X\textsubscript{1}.\hfill 14
\clearpage

\SourceLeaf{113}\ArithmeticHead{106}{L}{ALGEBRA.\quad CORRESPONDENCE.}
\NumberedItem{3}
\begin{center}\large\textsc{Gauss} to \textsc{Drobisch}.\end{center}
\begin{center}Honored Sir\\Highly Esteemed Professor.\end{center}
\noindent\hspace*{\parindent}A few days ago the work that Your Honor's kind letter
had already announced some weeks earlier reached me from \textsc{Dietrich}'s bookshop,
and I now hasten to offer you my most cordial thanks for both.
This valuable work will surely help to spread more widely in Germany the love of more refined
mathematical investigations.

I was all the more pleased to note that you
had entered into the fundamental views on imaginary quantities that I first made known in outline[*)] a few years ago,
though I had already held them for nearly 40 years, since in general few seem to have a feeling for the elucidation of
the metaphysics of mathematics, and in particular most so-called
professional philosophers, when they venture into mathematics, sell us nothing but a sick man's dreams as philosophy.
But the representation of imaginary quantities by the relations of points in the plane
is not so much their very essence, which must be conceived at a higher and more general level, as,
for us human beings, the purest or perhaps the only wholly pure example of their application. I have
often expounded my theory orally, and have then found that it is very easily grasped
and retains nothing at all that is abstruse.

I gave a review of \textsc{Fourier}'s work in the local g[elehrten] A[nzeigen] 1833 February p. 321[**)];
while doing justice there to what is really meritorious in it,
I at the same time gave an indication, albeit only a faint one, of what I
criticize in it. There I deliberately, concerning the specious phrase that the missing
roots become imaginary, a phrase that is at bottom what the English
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) Review of the \textit{Theoria residuorum biquadraticorum,
Comm. secunda,} 1831, Werke II, S. 174 ff.]\par
\noindent\hspace*{\parindent}[**) Werke III, S. 110 ff.]\par
\endgroup
\clearpage
\SourceLeaf{114}\ArithmeticHead{107}{R}{GAUSS TO DROBISCH.}
\noindent call unfair, said nothing further; but I can prove with the utmost clarity
that a connection between the \textls[120]{individual} imaginary \textls[120]{pairs of roots}\linebreak
and \textls[120]{specific} places where roots fail to appear does \textls[120]{not} exist,
and I reserve this for development on another occasion.

I was pleased that you acknowledge the simplicity and, as it were, directness of my first
proof of 1799 concerning the roots. I am also far from denying
that my second proof is lengthy. One of my principal purposes in it was to show
what was really lacking in the wholly illusory attempts with which even geometers of the first rank
had formerly deceived themselves, and how it had to be supplied, and this could
not be done without going into detail. On the other hand, I cannot concede the charge of prolixity
if you extend it to the third as well. I consider it the shortest and
simplest of all three. It can also be made perceptible to the senses to the highest degree, something I
would, however, have had to regard as a digression there, where I wanted to present everything in purely algebraic form.
For the rest, however, I find \textsc{Cauchy}'s proof in its fundamental idea
just as elegant, and if I were to confine myself to one, I would even give this one
the preference. But it is probably most instructive to develop both fundamental ideas, and indeed
there is something quite delightful to the understanding in contemplating what is, as it were,
the geometric meaning of both. I had given a concise presentation, but one containing absolutely everything essential,
of my third proof in the G. G. A. 1816 p. 338 f.[*)].

With assurances of my highest esteem and devotion, I have the honor to remain
\par\medskip
\noindent\begin{minipage}[c]{.52\linewidth}Göttingen, 14. August 1834.\end{minipage}\hfill
\begin{minipage}[c]{.45\linewidth}
\begin{center}Your Honor's\\obedient servant\\C. F. \textsc{Gauss}.\end{center}
\end{minipage}\par\medskip
\noindent\hspace*{\parindent}I ask you to remind Professor \textsc{Möbius}, with my best regards, to
send promptly the magnetic observation of the 6., 7. of this month, which we here await all the more
eagerly, since exceedingly striking anomalies were observed here on the 7.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke III, S. 107.]\par}
\vfill\noindent\hfill 14\textsuperscript{*}\par
\clearpage

\SourceLeaf{115}\ArithmeticHead{108}{L}{ALGEBRA.\quad CORRESPONDENCE.}
\NumberedItem{4}
\begin{center}\large\textsc{Gauss} to \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 1840 June 20.\end{flushright}
\noindent\hspace*{\parindent}Enclosed, my dearest friend, I return to you
\textsc{Clausen}'s paper. I read it with pleasure, although it is,
in its essential content, only an analytic formulation of the principle
which I indicated in geometric form in the last (24th) article of my work of 1799[*)],
and I also noted there (end of Art. 23) that its crux
really coincides with \textsc{d’Alembert}'s principle. Nevertheless, the turn
that Mr. \textsc{Clausen} has given it makes it, beyond doubt, fully
worthy of inclusion in the A. N.[**)]. The execution, however, is not entirely satisfactory, nor does it measure up to the rigor of the ancients,
since from the mere fact that a quantity changes [itself] unceasingly in one and the same direction,
e.g., as in \textsc{Clausen}, a negative real quantity that can always decrease still further (in absolute value),
it is not yet evident that it can actually attain every value lying in its path,
and thus attain the value 0 in \textsc{Clausen}'s case. I myself noted this circumstance in
the last lines of that work, and at the same time noted that it can indeed be remedied,
but precisely because this, \textls[120]{in the spirit of the rigor of the ancients}, cannot be done without
some complication, I did not subsequently carry out this procedure
myself.\quad . . . . . . . . . . . . . . . . . . .
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) Werke III, S. 29.]\par
\noindent\hspace*{\parindent}[**) The paper dated 16. June 1840 by \textsc{Thomas Clausen},
\textit{Beweis, dass die algebraischen Gleichungen Wurzeln von der Form $a+bi$ haben,} is
printed in Astronomische Nachrichten \textbf{17} (1840), column 325 ff.]\par
\endgroup
\clearpage

\SourceLeaf{116}\ArithmeticHead{109}{R}{GAUSS TO MÖBIUS.}
\NumberedItem{5}
\begin{center}\large\textsc{Gauss} to \textsc{Möbius}.\end{center}
\begin{center}Highly esteemed friend!\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}For the treatise you have just sent I offer my warmest
thanks. I have, to be sure, had to defer a closer reading until I have more leisure.
The subject belongs to a field from which you have already reaped many a fine fruit.
I should like to recommend to your consideration another analogous subject, for the investigation of which I myself
am unlikely to have leisure for a long time to come. I mean the different
shapes and crossings of the curves $T=0$ or $U=0$ in my work of 1799[*)] according to
the degree of the function in question. I mean the enumeration of all the different cases
for the configuration of the infinite branches. Other \textls[120]{related} matters have
occupied me a great deal, and for the lecture I recently gave at the Society[**)] I had originally intended
to make an account of the main points of that investigation the 3rd part; but I would have needed
much more leisure to prepare this account than I had
at my disposal.

I commend myself to your kind remembrance earnestly and most devotedly
\par\medskip\noindent\hfill C. F. \textsc{Gauss}.\par
\noindent\hspace*{\parindent}Göttingen 13. August 1849.
\par\bigskip
\begin{center}\small REMARKS ON THE FOREGOING CORRESPONDENCE.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}The \textsc{Gauss} Archive holds a total of twenty letters from
\textsc{Johann Friedrich Pfaff} to \textsc{Gauss}. The letters from \textsc{Gauss} to
\textsc{Pfaff}, with the exception of one dated 21. March 1825, could not be found.
This one is printed in the \textit{Sammlung von Briefen gewechselt zwischen
Joh. Friedr. Pfaff und .\,.\,. andern,} edited by Dr. \textsc{Carl Pfaff}, Leipzig 1853,
S. 277 ff. The two foregoing letters from \textsc{Pfaff} shed an interesting sidelight
on the period in which \textsc{Gauss}'s inaugural dissertation was written.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}[*) \textit{Demonstratio nova etc.,} Werke III, S. 1; see especially
art. 17, S. 10.]\par
\noindent\hspace*{\parindent}[**) \textit{Beiträge zur Theorie der algebraischen Gleichungen,}
read at the meeting of the Royal Society of Sciences on 16. July 1849,
Werke III, S. 71.]\par
\endgroup
\clearpage
\SourceLeaf{117}\ArithmeticHead{110}{L}{ALGEBRA.\quad CORRESPONDENCE.}
\begingroup\small
\noindent\hspace*{\parindent}The letter from \textsc{Gauss} to \textsc{Drobisch}, printed here from a
copy held in the \textsc{Gauss} Archive (the original is in private hands),
is of interest for the assessment that \textsc{Gauss} makes in it of the various methods of proof
for the fundamental theorem. The work by \textsc{Moritz Wilhelm Drobisch}
mentioned in it bears the title: \textit{Grundzüge der Lehre von den höheren
numerischen Gleichungen nach ihren analytischen und geometrischen Eigenschaften,}
Leipzig 1834, XXX $+$ 341 S. with 2 copperplates; on S. 94 ff. it gives the proof of the existence of roots
according to \textsc{Gauss}'s inaugural dissertation. The remark that \textsc{Gauss} makes in the letter
about his second and third proofs was prompted by a footnote on S. 94 of the book by
\textsc{Drobisch}, which reads: »The same celebrated geometer's
\textit{dem. nova altera etc.,} Gottingae 1816 [Werke III, S. 31] and \textit{demonstratio tertia,}
ibid. eod. ao. [Werke III, S. 57] could not be used here, partly because of the length of the proof,
partly because of the auxiliary means employed in it«.
The proof of existence given by \textsc{Cauchy} in the \textit{Analyse algébrique,} 1821, S. 329
(Oeuvres, 2. série, t. III, 1897, S. 274) *) is developed by
\textsc{Drobisch} loc. cit. S. 88 ff.; it is well known, however, that this proof of \textsc{Cauchy}'s
must be completed in light of the 4th objection that \textsc{Gauss} raised in 1799 against \textsc{d’Alembert}'s proof
(Werke III, S. 10), cf. what \textsc{Gauss} says in letter
[4.] about \textsc{Clausen}'s proof. \textsc{Gauss} himself, in a lecture course
that he gave from New Year's Day to Easter 1840 on the \textit{theory of imaginary quantities,}
presented the above-mentioned proof of \textsc{Cauchy} alongside his first and third proofs.
A written account of this lecture course by \textsc{E. Heine} (cf. Werke VIII, S. 330, 345)
is held in the \textsc{Gauss} Archive. As regards the remarks that \textsc{Gauss} makes about
the work by \textsc{Fourier} and the review of it, cf. the passages printed further below
from letters that \textsc{Gauss} wrote to \textsc{Schumacher}. The expression used by \textsc{Gauss}
\textls[120]{a sick man's dreams} (S. 106, line 17) comes from \textsc{Horaz}, \textit{Ars poëtica} 7,
where it is said of a book: »whose unreal images will be fashioned like a sick man's dreams«.

The letter to \textsc{Schumacher} of 20. June 1840 is missing from the edition prepared by C. A. F. \textsc{Peters}
of the \textsc{Gauss-Schumacher} correspondence. It is the reply to
\textsc{Schumacher}'s letter Nr. 697, printed in the third volume, S. 379.
The original is held in the \textsc{Gauss} Archive.

The letter to A. F. \textsc{Möbius} is held, together with several others from \textsc{Gauss}
addressed to the same recipient, in the \textsc{Möbius} Archive of the Royal Saxon Society of Sciences
in Leipzig **); the treatise that \textsc{Gauss} thanks him for sending is probably
\textit{Über die Grundformen der Linien dritter Ordnung} (Abhandlungen der mathem.-phys.
Classe der K. S. Gesellschaft der Wissensch. \textbf{1}, Leipzig 1852***), S. 1,
\textsc{Möbius}'s Werke \textbf{II}, S. 89).
\par\hfill\textsc{Schlesinger.}\par
\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) This proof has more recently been traced back to J. R. \textsc{Argand};
see the anonymously published work \textit{Essai sur une manière de représenter
les quantités imaginaires,} Paris 1806, § 31 and Annales de mathématiques pures et appliquées
\textbf{5}, 1815, S. 201, both republished by J. \textsc{Hoüel}, Paris 1874.\par
\noindent\hspace*{\parindent}**) Cf. H. \textsc{Liebmann}, \textit{Aus dem Möbiusarchiv,}
Berichte der math.-phys. Klasse der K. S. Gesellsch. d. Wissensch. zu Leipzig \textbf{32}, 1910,
S. 198; the letter from which an excerpt is printed here was not found until after this article
appeared. It should also be noted that the letter from \textsc{Gauss} to \textsc{Möbius}
of 17. October 1843 is now held in the \textsc{Gauss} Archive.\par
\noindent\hspace*{\parindent}***) 1852 is the year in which the first volume of the
Abhandlungen was completed; \textsc{Möbius}'s treatise itself had already been issued in 1849.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{118}\NoSourceHead
\begin{center}\large\textls[120]{POSTHUMOUS PAPERS AND CORRESPONDENCE.}\end{center}
\HistoricTitle{[ON THE CYCLOTOMIC EQUATION.]}
\SourceGroup{I}
\begin{center}[ON THE PERIODS OF $\dfrac{p-1}{3}$ AND $\dfrac{p-1}{4}$ TERMS.]\end{center}
\NumberedItem{1}
\HistoricCitation{[Entry in \textsc{Hellwig}*), last cover page.]}
\noindent\hspace*{\parindent}Equations for the sums of the one-third periods of ${}^{6n+1}\!\surd1$.
\[
3x=z-1
\]
\[
\begin{array}{r@{\qquad}l@{\quad}l}
7.&x^3+x^2-2x-1=z^3-21z-7&\displaystyle\sum{}^3\!\surd\frac{21\pm21\surd-3}{2}\\[8pt]
13.&x^3+x^2-4x+1=z^3-39z+65&\displaystyle\sum{}^3\!\surd\frac{39\pm39\surd-3}{2}.
\end{array}
\]
\NumberedItem{2}
\HistoricCitation{[Entry in \textsc{Leiste}, S. 8.]}
\noindent\hspace*{\parindent}For the solution of the equation $x^p=1$, conditional equations:
\begin{center}\textit{of the second degree}\end{center}
\[
\begin{array}{r|l}
xx+x-n=0&\text{for }p=4n+1\\
xx+x+n=0&\text{for }p=4n-1
\end{array}
\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) The reference is to the copy of J. Chr. L. \textsc{Hellwig},
\textit{Anfangsgründe der allgemeinen Mathematik etc.,} Braunschweig 1777, in which \textsc{Gauss}
entered several scientific remarks.]\par}
\clearpage
\SourceLeaf{119}\ArithmeticHead{112}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
\begin{center}\textit{of the third degree}\end{center}
\begin{center}
\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.6}
\resizebox{\linewidth}{!}{$\begin{array}{r|l|l|l}
\hline\hline
p&\multicolumn{1}{c|}{\text{eq. 1.}}&\text{eq. 2. from the first }z=3x+1&\text{The two parts of each root}\\
\hline\hline
7&x^3+x^2-2x-1=0&z^3-21z-7=0&{}^3\!\surd(7\pm21\surd-3):2\\
13&x^3+x^2-4x+1=0&z^3-39z+65=0&{}^3\!\surd(-65\pm39\surd-3):2\\
19&x^3+x^2-6x-7=0&z^3-57z-133=0&{}^3\!\surd(133\pm57\surd-3):2\\
31&x^3+x^2-10x-8=0&z^3-93z-4\mathpunct{.}\,31=0&\\
37&x^3+x^2-12x+7=0&z^3-111z+11\mathpunct{.}\,37=0&
\end{array}$}
\end{center}
\noindent\hspace*{\parindent}General form of the second equation
\par\medskip
\noindent\begin{minipage}[t]{.49\linewidth}
\[z^3-3pz-kp\]
\noindent $k$ is determined as follows:\par
\noindent let
\[p=tt+3uu\]
\noindent and one will have
\[k=\pm t\pm3u.\]
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\[\begin{aligned}
\text{Root}&={}^3\!\surd(kp\pm l\surd-3):2\\
l&=p(t\pm u)
\end{aligned}\]
\end{minipage}
\NumberedItem{3}
\HistoricCitation{[From Notebook 18, Bd, October 1805, S. 147.]}
\begin{center}\textbf{Cube.}\end{center}
\noindent\hspace*{\parindent}Let
\[4p=aa+27bb.\]
\noindent One should set
\[\frac a{\surd4p}=\cos\varphi,\qquad\frac{b\surd27}{\surd4p}=\sin\varphi.\]
\noindent Then the period of $\frac13(p-1)$ terms is
\[=-\tfrac13+\tfrac23\cos\tfrac13\varphi\surd p.\]
\begin{center}\textbf{Fourth power.}\end{center}
\noindent\hspace*{\parindent}Let
\[p=aa+4bb,\]
\[\frac a{\surd p}=\cos\varphi,\qquad\frac{2b}{\surd p}=\sin\varphi\]
\clearpage
\SourceLeaf{120}\ArithmeticHead{113}{R}{ON THE PERIODS OF THE CYCLOTOMIC EQUATION.}
\noindent The period of $\frac14(p-1)$ terms
\[\begin{aligned}
&=-\tfrac14+\tfrac14\surd p+\tfrac12\surd p\cos\tfrac12\varphi\\
&=\Pi
\end{aligned}\]
\[\Pi^0+i\Pi'-\Pi''-i\Pi'''=\surd p\mathpunct{.}\,{}^4\!\surd\frac{a+b\surd-4}{a-b\surd-4}.\]
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}For the notes [1.] and [2.] one should compare the diary entries Nr. 39
of 1. Oct. 1796 and Nr. 67 of 20. July 1797, and for [3.] the diary entry Nr. 128 from the year 1806.
We can accordingly regard the preceding notes as the first after the discovery.
Cf. \textit{Disquisitiones Arithmeticae} art. 358 (Werke I, S. 445) and the relevant remarks
in article 15 of \textsc{Bachmann}'s paper »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{121}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{THE GOLDEN THEOREM.}
\NumberedItem{1}
\HistoricCitation{[A slip of paper in Ea5, box 40.]}
\noindent\hspace*{\parindent}1. Let $p$ be a prime number and let $p-1$ have the factors $e$, $f$.
Z. B. 67; $66=6\mathpunct{.}\,11$.

2. As is well known, the irrational values of ${}^p\!\surd1$ can be divided into $e$ (6) classes,
each containing $f$ (11) terms, in such a way that, if one takes a primitive root in each,
the exponents of the others form a geometric progression whose exponents
$={}^f\!\surd1$ modulo $p$.

3. The sums of these $e$ classes are roots of an equation of degree $e$, which can
easily be given in each case.

4. \textit{This equation is solvable for every prime modulus} $={}^f\!\surd1$ modulo $p$.
\par\noindent\hspace*{\parindent}\textls[120]{Example}
\[7=\text{pr.}=1+2\mathpunct{.}\,3\]
\noindent Primitive root ${}^7\!\surd1=\rho$.
\par\noindent\hspace*{\parindent}There is an equation for
\[
\begin{array}{ll}
\rho+\rho^6=a&\\
\rho^2+\rho^5=b&x^3+x^2-2x-1=0\\
\rho^4+\rho^3=c&
\end{array}
\]
\noindent This equation has real roots for every prime modulus $14n\pm1$.
For example, for 13 the roots are 7, 9, 10.
\ClosingRule
\clearpage
\SourceLeaf{122}\ArithmeticHead{115}{R}{THE GOLDEN THEOREM.}
\NumberedItem{2}
\HistoricCitation{[Entry in \textsc{Leiste}, S. 108.]}
\begin{center}\textit{General theorem to be proved.}\end{center}
\noindent\hspace*{\parindent}1. Let $p$ be prime and, if possible, let $p-1$ be split into the factors $e$, $f$.
For example, $43=p$; $42=3\mathpunct{.}\,14$.

2. This being given, there is always an equation of degree $e$, whose roots are $\Sigma({}^p\!\surd1)^z$,
with $f$ terms, modulo $p$. In our case there is the equation
\[x^3+Axx+Bx+C=0,\]
\noindent whose roots are
\[
\begin{array}{r@{\qquad}l}
1)&\varepsilon+\varepsilon^{(\rho^3)}+\varepsilon^{(\rho^6)}+\varepsilon^{(\rho^9)}+\cdots+\varepsilon^{(\rho^{39})}\\[4pt]
2)&\varepsilon^\rho+\varepsilon^{(\rho^4)}+\varepsilon^{(\rho^7)}+\cdots\\[4pt]
3)&\varepsilon^{\rho\rho}+\varepsilon^{(\rho^5)}+\cdots
\end{array}
\]
\noindent where $\varepsilon={}^p\!\surd1$, and $\rho$ is a primitive root with modulus $p$.

I say that all the roots (resid: $\int$) of this equation are real for any modulus
$m$, when
\[m^e\equiv1\text{ modulo }p.\]
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Cf. the relevant remarks in Article 17 of \textsc{Bachmann}'s
paper »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«; also the note printed there (in a footnote
to Article 15), which \textsc{Gauss} entered in \textsc{Lambert}'s \textit{Tabellen},
S. 223. In [2.] the abbreviation (resid: $\int$) means
\textls[120]{residues of the sums}, i.e. residues of the periods.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{123}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[THE IRREDUCIBILITY OF THE\\CYCLOTOMIC EQUATION.]}
\HistoricCitation{[From Notebook 18, Bd, October 1805, S. 198–199.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}The primitive roots of the equation
\[x^{a^\alpha b^\beta c^\gamma d^\delta\cdots}-1=0\]
\noindent or
\[x^n-1=0,\]
\noindent where $a,b,c,d$ etc. denote distinct prime numbers, are contained in the equation
\begin{center}
\resizebox{\linewidth}{!}{$\displaystyle
\frac{x^n-1\mathpunct{.}\,x^{\frac n{ab}}-1\mathpunct{.}\,x^{\frac n{ac}}-1\mathpunct{.}\,x^{\frac n{bc}}-1\text{ etc. }x^{\frac n{abcd}}-1\text{ etc. etc.}}
{x^{\frac na}-1\mathpunct{.}\,x^{\frac nb}-1\mathpunct{.}\,x^{\frac nc}-1\mathpunct{.}\,x^{\frac nd}-1\text{ etc. }x^{\frac n{abc}}-1\mathpunct{.}\,x^{\frac n{abd}}-1\mathpunct{.}\,x^{\frac n{bcd}}-1\text{ etc. etc.}}=0$}
\end{center}
\noindent or
\[X=0.\]
\noindent The value of $X$ at $x=1$ is equal to 1 if there is more than one factor in the exponent
$n$, or $=a$ if $n=a^\alpha$. If one sets the number of factors $a,b,c,d$ etc. $=\nu$,
then there are
\[
\left.\begin{array}{r}\text{in the numerator}\\[14pt]\text{in the denominator}\end{array}\right\}
\text{of }X
\left\{\begin{array}{l}
1+\dfrac{\nu\mathpunct{.}\nu-1}{1\mathpunct{.}2}+\dfrac{\nu\mathpunct{.}\nu-1\mathpunct{.}\nu-2\mathpunct{.}\nu-3}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}+\text{etc.}\\[14pt]
\nu+\dfrac{\nu\mathpunct{.}\nu-1\mathpunct{.}\nu-2}{1\mathpunct{.}2\mathpunct{.}3}+\ldots
\end{array}\right.
\]
\noindent factors, or $2^{\nu-1}$ in each.
\clearpage
\SourceLeaf{124}\ArithmeticHead{117}{R}{THE IRREDUCIBILITY OF THE CYCLOTOMIC EQUATION.}
\noindent\hspace*{\parindent}If $X$ had a factor of degree $\lambda$ whose coefficients
were all rational, it can be shown

1) that $\lambda$ would have to be divisible by $a^{\alpha-1}(a-1)$, $b^{\beta-1}(b-1)$, $c^{\gamma-1}(c-1)$
etc.,

2) that then the function whose roots are all the primitive roots of the equation
\[x^{b^\beta c^\gamma d^\delta\cdots}-1=0\]
\noindent would also have to have a factor of degree $\dfrac\lambda{a^{\alpha-1}(a-1)}$,
all of whose coefficients by means of roots of the equation
\[x^{a^\alpha}-1=0\]
\noindent could be expressed rationally.

The following would constitute the main points of the proof.

I. If $a,b,c,d$ etc. are integers, $R$ is a root of the equation $x^\beta-1=0$
and $p$ is a prime number $=k\beta+1$, then for
\[(a+bR+cR^2+dR^3+\ldots)^\beta\]
\noindent in expanded form, no congruence
\[\equiv0\ (\text{mod. }p,\ x^{\beta-1},\ x^{\beta-2},\ldots)\]
\noindent can hold.

\textls[120]{Pro}[of]: If
\[(a+bR+cR^2+\ldots)^\beta\equiv0\]
\noindent then one would also have
\[(a+bR+cR^2+\ldots)^{\beta k+1}\equiv0;\]
\noindent but that power is
\[\equiv a+bR+cR^2+\text{etc.}\equiv(b-a)R+(c-a)R^2+\text{etc.},\]
\noindent consequently it would have to be the case that
\[a\equiv b\equiv c\text{ etc.},\]
\noindent but from this it would follow that
\[a^2+b^2+c^2+\ldots-ab-ac-\text{etc.}\equiv0\ (\text{mod. }pp).\]
\clearpage
\SourceLeaf{125}\ArithmeticHead{118}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
\NumberedItem{2}
\noindent\hspace*{\parindent}Equation
\[x^{a^\alpha{a'}^{\alpha'}{a''}^{\alpha''}{a'''}^{\alpha'''}}-1=0\]
\noindent or
\[x^n-1=0.\]
\noindent [The] equation of the primitive roots $X=0$ has
\[n\frac{a-1\mathpunct{.}a'-1\mathpunct{.}a''-1\ldots}{a\mathpunct{.}a'\mathpunct{.}a''\ldots}\]
\noindent degrees. Let $X$ have the rational divisor $Y$, and let [$\rho$] be a root
of the equation $Y=0$; [for] this $\rho$ one may assume
\[\rho=rr'r''\ldots,\]
\noindent so that for $r,r',r''$ etc. primitive roots of the equations
\[x^{a^\alpha}-1=0,\quad x^{{a'}^{\alpha'}}-1=0\text{ etc.}\]
\noindent are taken. Let $\sigma$ further be a root of the equation
\[\frac XY=0,\]
\noindent then one may assume
\[\sigma=r^\beta{r'}^{\beta'}{r''}^{\beta''}\ldots,\]
\noindent so that for $\beta,\beta',\beta''$ etc. divisors of
\[a^{\alpha-1}(a-1),\quad{a'}^{\alpha'-1}(a'-1),\quad{a''}^{\alpha''-1}(a''-1)\text{ etc.}\]
\noindent are taken.

All the roots that form a complete system can be expressed as follows:
\[g,g',g'',\ldots\text{ radices primit. congr. }x^{a^{\alpha-1}(a-1)}\equiv1\ (\text{mod. }a^\alpha)\text{ etc.}\]
\[r^{g^{\lambda x}}{r'}^{{g'}^{\mu x+\mu'x'}}{r''}^{{g''}^{\nu x+\nu'x'+\nu''x''}}\ldots,\]
\clearpage
\SourceLeaf{126}\ArithmeticHead{119}{R}{THE IRREDUCIBILITY OF THE CYCLOTOMIC EQUATION.}
\noindent where $\lambda,\mu',\nu'$ etc. are divisors of $a^{\alpha-1}(a-1),\ldots$
\[\begin{aligned}
&\frac{\mu a^{\alpha-1}(a-1)}\lambda\text{ divisible by }\mu'\\[5pt]
&\frac{\nu a^{\alpha-1}(a-1)}\lambda,\quad\frac{\nu\nu'{a'}^{\alpha'-1}(a'-1)}{\mu'}\text{ divisible by }\nu''\text{ etc.}
\end{aligned}\]
\noindent [and] where for
\[\begin{array}{rl}
x&\text{all integers }0,1,2,\ldots,(a^{\alpha-1}(a-1):\lambda)-1\\[5pt]
x'&\text{all integers }0,1,2,\ldots,({a'}^{\alpha'-1}(a'-1):\mu')-1\\[5pt]
x''&\text{all integers }0,1,2,\ldots,({a''}^{\alpha''-1}(a''-1):\nu'')-1
\end{array}\]
\noindent are to be substituted. Here the whole system consists of
\[\frac{n(a-1)(a'-1)(a''-1)\ldots}{a\mathpunct{.}a'\mathpunct{.}a''\ldots\lambda\mathpunct{.}\mu'\mathpunct{.}\nu''\ldots}\]
\noindent roots, and all the roots of the equation $X=0$ fall into $\lambda\mu'\nu''$ etc.
systems, $\mu<\mu',\ \nu,\nu'<\nu''$ etc.
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}According to diary entry Nr. 136, \textsc{Gauss} proved the irreducibility
of the equation satisfied by the primitive solutions of $x^n=1$ for a composite $n$
on 12 June 1808. The foregoing note probably dates from this time,
since it is preceded in the same notebook by astronomical calculations that determine the positions of the minor planets
Juno and Ceres for 1808. Cf. also the relevant remarks in Article 14
of \textsc{Bachmann}'s paper »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{127}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[ON THE REGULAR HEPTADECAGON.]}
\NumberedItem{1}
\begin{center}\large\textsc{Pfaff} to \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt, 22. March 1802.\end{flushright}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}I recently received \textsc{Langsdorf}'s compendium [*)],
but have not yet looked through it; it is now at the bookbinder's. Prof. \textsc{Pfleiderer}, who
may well be regarded as the representative of the genuinely geometric method in Germany,
is, as he stated in a letter to me, not satisfied with it. In that same letter
he also communicated to me a geometric construction of the 17-gon, based on your formulas
or on those that I had sent him as an extract from your first MS.
As far as I remember, I did not communicate this construction to you last time;
in his own words it is as follows:

»To the diameter $CH$ of the given circle, at its endpoint $C$, let there be drawn the perpendicular straight line $PN$: from it
let there be cut off first $CF=\tfrac14CH$; then $FM,FN$, each $=FH$. At the points
$L,O$ let the straight lines $CM,CN$ be bisected: and after there have been drawn to the center $D$ of the given circle the straight lines $LD,OD$,
from the perpendicular $PN$ let there be cut off $LP=LD,\ OQ=OD$. To the straight line $CQ$ let there be applied
a rectangle $(CSQ)$ equal to the rectangle contained by $DC$ and $CP$, and exceeding by a square
(which is done if a perpendicular to the straight line $PN$ is drawn at the point $Q$ with $QR=CP$, and on the diameter
$DR$ a circle is described cutting the straight line $CP$ at $S$). Finally, with center $C$ and radius $CS$,
let there be de-
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) K. Chr. v. \textsc{Langsdorf},
\textit{Anfangsgründe der reinen elementaren und höheren Mathematik u. s. w.,}
Erlangen 1802.]\par}
\clearpage
\SourceLeaf{128}\ArithmeticHead{121}{R}{ON THE REGULAR HEPTADECAGON.}
\noindent scribed a circle, cutting the given circle at $B$. $HB$ will be a side of the regular polygon
of XVII sides, to be inscribed in the given circle«.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt,font=\small,
  aux/.style={dash pattern=on 1.3pt off 1.4pt,line width=.35pt}]
\draw (934,819) circle[radius=135];
\draw (798,375)--(798,1090);
\draw (798,819)--(1069,819);
\draw[aux] (360,752)--(798,752);
\draw[aux] (798,654)--(934,819);
\draw[aux] (798,922)--(934,819)--(983,763);
\draw[aux] (798,752)..controls(848,748)and(896,779)..(934,819);
\draw[aux] (934,819)..controls(938,797)and(934,768)..(932,747);
\draw[aux] (1045,719)..controls(1055,749)and(1063,780)..(1069,819);
\draw[aux] (414,752)..controls(418,730)and(427,701)..(435,683);
\draw[aux] (414,752)--(476,761);
\draw[aux] (649,784)--(701,792);
\draw (670,784)--(669,793);
\draw[aux] (873,811)--(934,819);
\draw[aux] (798,435)..controls(821,434)and(841,438)..(860,444);
\draw[aux] (757,541)..controls(789,551)and(816,564)..(838,583);
\draw[aux] (798,558)--(856,563);
\draw (798,482)--(802,482);
\draw (798,1020)--(803,1020);
\draw (798,558) circle[radius=3];
\fill (798,819) circle[radius=1.8];
\fill (1063,773) circle[radius=1.8];
\node[anchor=east,inner sep=1pt] at(798,432){$P$};
\node[anchor=east,inner sep=1pt] at(798,478){$M$};
\node[anchor=east,inner sep=1pt] at(798,554){$S$};
\node[anchor=east,inner sep=1pt] at(798,649){$L$};
\node[anchor=south east,inner sep=1pt] at(798,752){$F$};
\node[anchor=north east,inner sep=1pt] at(798,752){$Q$};
\node[anchor=east,inner sep=1pt] at(798,827){$C$};
\node[anchor=east,inner sep=1pt] at(798,925){$O$};
\node[anchor=east,inner sep=1pt] at(798,1020){$N$};
\node[anchor=north,inner sep=1pt] at(414,752){$R$};
\node[anchor=south west,inner sep=1pt] at(1063,773){$B$};
\node[anchor=west,inner sep=1pt] at(1069,815){$H$};
\node[anchor=north,inner sep=0pt] at(934,819){$D$};
\end{tikzpicture}
\end{center}
\noindent\hspace*{\parindent}I found a construction quite some time ago,
which I will communicate to you on some other occasion.
.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.

Continue to hold in friendly remembrance
\begin{flushright}\begin{tabular}{c}your most devoted friend\\J. Fr. \textsc{Pfaff}.\}\end{tabular}\end{flushright}

\NumberedItem{2}
\begin{center}\large\textsc{Gauss} to \textsc{Gerling}.\end{center}
\noindent\hspace*{\parindent}You were probably vexed, my dearest \textsc{Gerling}, that I did not comply with your request
to send your treatise back to you before the end of last year.
In part, I wished to give you the necessary information about the polygons; but I could never
find the leisure for it, since practical work in particular absorbs almost all
my time. In part, I hoped to have for you a
\par\vfill\noindent X1.\hfill16\par
\clearpage
\SourceLeaf{129}\ArithmeticHead{122}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
\noindent copy of my lecture on the attraction of elliptic rings [*)] that I could enclose,
which also contains much else that is likely to interest you, e.g. the first outlines
of my arithmetic-geometric means; but although I already had this lecture
in proof a few weeks ago, I have still not received any printed copies.
But I must not delay my reply any longer.

First of all, I thank you most cordially for sending me your paper, which I read with great
pleasure. Your results are remarkable, and I very much hope that you will pursue these
experiments further.

I believe that you are wrong to shy away from the theory of polygons in my D. A.,
and that you need only try it to find, as you surely will, that everything is very easy.
If I now spend a couple of hours writing on this subject,
it is in the hope that the very gaps that must necessarily remain in a fragmentary
account of the division into 17 parts that I give here will spur you
to draw the general theory from the source. For me at least, the
investig[ations] of higher arithmetic are and remain by far the most beautiful part of mathematics,
and the pleasure I find in even the most beautiful astronomical investigation
is nothing at all compared with that afforded by higher arithmetic.

The constructibility of the 17-gon can be proved very easily and briefly by purely synthetic means.

Let
\[360^0=17\varphi.\]
\noindent I set
\[\begin{array}{l|l}
\cos\varphi+\cos4\varphi=a&a+b=e\\
\cos2\varphi+\cos8\varphi=b&c+d=f\\
\cos3\varphi+\cos5\varphi=c&\text{Thus by a known theorem}\\
\cos6\varphi+\cos7\varphi=d&1)\ e+f=-\tfrac12.
\end{array}\]
\noindent By a simple expansion, taking into account that
\[\cos n\varphi=\cos(17-n)\varphi,\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) \textit{Determinatio attractionis etc.,} 1818,
Werke III, S. 331.]\par}
\clearpage
\SourceLeaf{130}\ArithmeticHead{123}{R}{ON THE REGULAR HEPTADECAGON.}
\noindent one finds
\[\begin{array}{l|l}
2ab=e+f=-\tfrac12&2bc=a+2c+d\\
2ac=2a+b+d&2bd=a+2b+c\\
2ad=b+c+2d&2cd=e+f=-\tfrac12.
\end{array}\]
\noindent Hence
\[2ac+2ad+2bc+2bd=4a+4b+4c+4d\]
\noindent d. i.
\[2ef=-2\]
\noindent or
\[\makebox[0pt][r]{\hspace*{-10em}2)\hspace{8em}}ef=-1.\]
\noindent\hspace*{\parindent}One thus sees from 1) and 2) that $e$ and $f$ are roots of the equation
\[xx+\tfrac12x-1=0\]
\noindent so that one is equal to
\[=-\tfrac14+\surd\tfrac{17}{16},\ \text{die andre }=-\tfrac14-\surd\tfrac{17}{16}.\]
\noindent That the first is $=e$, the other $=f$, is apparent from a cursory acquaintance with the
numerical values; if one does not wish to use them, the investigation calls for deeper inquiry
(especially for polygons in \textls[120]{general}) and cannot be developed here.
See my treatise \textit{Summatio quarundam serierum singularium} 1808 [*)].

Furthermore, $a$ and $b$ are roots of the equation
\[xx-ex-\tfrac14=0\]
\noindent and thus have the values
\[\begin{aligned}
&\tfrac12e\pm\surd(\tfrac14+\tfrac14ee)\\
&=-\tfrac18+\tfrac18\surd17\pm\tfrac18\surd(34-2\surd17).
\end{aligned}\]
\noindent That the upper sign must apply to $a$, the lower to $b$, is easy to see in
\textls[120]{this} case, since
\[a-b=(\cos\varphi-\cos2\varphi)+(\cos4\varphi-\cos8\varphi)\]
\noindent must plainly be positive. In a similar way one obtains
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke II, S. 9.]\par}
\par\vfill\noindent\hfill16\textsuperscript{*}\par
\clearpage
\SourceLeaf{131}\ArithmeticHead{124}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
\[\begin{aligned}
c&=-\tfrac18-\tfrac18\surd17+\tfrac18\surd(34+2\surd17)\\
d&=-\tfrac18-\tfrac18\surd17-\tfrac18\surd(34+2\surd17).
\end{aligned}\]
\noindent Finally, it is now evident that $\cos\varphi$ and $\cos4\varphi$ are the roots of the quadratic
equation (since the product $\cos\varphi\ \cos4\varphi=\tfrac12c$)
\[xx-ax+\tfrac12c\ [=0],\]
\noindent hence
\[\begin{aligned}
\cos\varphi&=+\tfrac12a+\surd(\tfrac14aa-\tfrac12c)\\
\cos4\varphi&=+\tfrac12a-\surd(\tfrac14aa-\tfrac12c).
\end{aligned}\]
\noindent Now, since
\[2aa=2+b+2c\]
\noindent is obtained, it follows that
\[\begin{aligned}
\cos\varphi&=\tfrac12a+\surd(\tfrac14+\tfrac18b-\tfrac14c)\\
&=-\tfrac1{16}+\tfrac1{16}\surd17+\tfrac1{16}\surd(34-2\surd17)
\overset{*}{+}\tfrac18\surd\{17+3\surd17\\
&\qquad\qquad{}-\surd(34-2\surd17)-2\surd(34+2\surd17)\}.
\end{aligned}\]
\noindent This is the same formula that appears in my D. A. p. 662 [*)], except that there,
owing to a misprint, the $+$ marked here with $*$ has been replaced by a $-$,
or, what amounts to the same thing, the formula there represents not $\cos\varphi$ but $\cos4\varphi$,
i.e. $\sin\dfrac{90^0}{17}$, and thus half the side of the 34-gon. — The other cosines
are given by quite similar expressions.

In the D. A. I preferred, in place of $\cos n\varphi$, the quantity
\[\cos n\varphi+\surd-1\sin n\varphi\]
\noindent i.e. the root of the equation $x^{17}-1=0$, the use of which makes everything much
more elegant.

The account above is sufficient in itself. In general, when it is a question of dividing the
circle into $p$ parts, where $p$ is a prime number, what matters is that the
$\dfrac{p-1}{2}$ cosines of the arcs
\[\frac{360}p,\ 2\mathpunct{.}\frac{360}p,\ 3\mathpunct{.}\frac{360}p,\ldots,
\frac12(p-1)\mathpunct{.}\frac{360}p\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke I, S. 462, where the misprint has been corrected.]\par}
\clearpage
\SourceLeaf{132}\ArithmeticHead{125}{R}{ON THE REGULAR HEPTADECAGON.}
\noindent be divided into groups in such a way as to yield results similar to those obtained here,
and this rests solely [on] arithmetic principles that the 3rd section of my
\textit{Disq} contains. Everything here depends on the factors of the number $\tfrac12(p-1)$;
if this number is a power of 2, e.g.
\[p=3,\ 5,\ 17,\ 257,\ 65\,537,\]
\noindent then only quadratic equations occur; but for $p=31$, for example, where
$\tfrac12(p-1)=3\mathpunct{.}5$, a cubic equation and one of the 5th degree are unavoidable.

I have not hitherto mentioned the history of that discovery anywhere in public;
but I can give it very precisely. The day was 29. März 1796, and chance played
no part in it at all. Even earlier, everything concerning the division of the roots of the equation
\[\frac{x^p-1}{x-1}=0\]
\noindent into two groups had been found by me—the beautiful theorem at the bottom of D. A. p. 637 [*)]
depends on this—namely in the winter of 1796 (my first semester in Göttingen), without my having recorded the day.
By reflecting intently on how all the roots are connected with one
another on arithmetic grounds, I succeeded during a vacation stay in Braunschweig,
on the morning of the day in question (before I had gotten out of bed), in seeing this connection
with the utmost clarity, so that I could make the particular application to the 17-gon and carry out the numerical
verification on the spot. To be sure, further investigations in the
7th section of the D. A. were added later. I announced this discovery in the Jenaische
Literaturzeitung, where my notice was presumably printed about May or Junius 1796 [**)].
The printing of my \textit{Disq. Arith.} began in April 1798, proceeded slowly, was several times
interrupted altogether (because the printer moved away from Braunschweig, so that from sheet R onward a different typeface
was used), and was completed in the summer of 1801.

In the year 1798 or 1799 there came a certain \textsc{Huguené} or \textsc{Huguenot} (a
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke I, S. 443.]\par
\noindent\hspace*{\parindent}[**) See S. 3 of this volume; the notice did in fact appear in Juni 1796.]\par}
\clearpage
\SourceLeaf{133}\ArithmeticHead{126}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
\noindent Prussian officer) through Braunschweig, where v. \textsc{Zimmermann} told him of my
investigations. At his request I gave him a short paper containing the theory
of the 17-gon in full (much as above, but in much greater detail), and he kept it.
This man is said to have had the effrontery afterward, in a work he had printed
[*)], which, however, I have not seen myself, to present this matter in such a way
that the reader might believe it to be \textsc{Huguenot}'s own work! Unfortunately, however,
this book is said not even to have been printed until several years after the appearance of my D. A.,
which makes his impudence all the more ridiculous [**)]. — In any case, I may rely on your discretion
and your judgment, should you find it fitting to mention
anything of the history. .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.

Farewell, dearest \textsc{Gerling}, and soon gladden with a few lines
\begin{flushright}Your most devoted\end{flushright}
\noindent\hspace*{\parindent}Göttingen d. 6. Januar 1819.\hfill C. F. G.\par
\medskip
Just now, as I am about to send off the package, some offprints of my lecture
are being brought to me; I therefore take this opportunity to enclose one for you as well.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) \textit{Mathematische Beyträge zur weiteren Ausbildung
angehender Geometer,} by the K. Preuss. captain in the Field Artillery Corps, v. \textsc{Huguenin},
Königsberg, at Goebbels \& Unzer, 1803.]\par
\noindent\hspace*{\parindent}[**) \textsc{Gauss} was inaccurately informed about v. \textsc{Huguenin}'s book.
For on S. 283 of this book one finds the following footnote:
»That the 17-gon could be inscribed in a circle by means of quadratic equations
was first discovered by a young geometer from Braunschweig, whose name, as I recall,
is \textsc{Gaus}: he made this known to some scholars, and since this aroused astonishment and
perhaps some disbelief, he gave some account of his procedure. At that time
(in the year 1796) I was in Braunschweig, where I learned of this together with all that was known about this
unexpected solution, and had the pleasure, following this clue,
of working out his \textls[120]{own solution} in a short time; the solution given here,
however, is my own and entirely different from that one; I shall therefore be at liberty
to make this known here as my property, while I leave the publication of the first solution,
which was entirely trigonometric, to its inventor himself«.]\par}
\ClosingRule
\clearpage

\clearpage
\SourceLeaf{134}\NoSourceHead
\pdfbookmark[1]{General remarks on the theory of equations}{en-gleichungen-allgemeines}
\HistoricTitle{[GENERAL REMARKS\\ON THE THEORY OF EQUATIONS].}
\SourceGroup{V}
\HistoricTitle{[THE RELATIONS BETWEEN THE COEFFICIENTS\\
OF AN EQUATION AND THE POWER SUMS OF ITS ROOTS.]}
\HistoricCitation{[Entry in \textsc{Leiste}, S. 6, 7.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Let there be given the equation
\[x^n-Ax^{n-1}+Bx^{n-2}-Cx^{n-3}+\ldots=0\]
\noindent whose roots are
\[x',\ x'',\ x''',\ldots\ x^N.\]
\noindent\hspace*{\parindent}Let
\[\begin{aligned}
\Sigma x&=(1)\\
\Sigma xx&=(2)\\
\Sigma x^3&=(3)
\end{aligned}\]
\noindent\& so on: then
\[\begin{aligned}
A&=(1)\\
B&=\tfrac12(1)^2-\tfrac12(2)\\
C&=\tfrac16(1)^3-\tfrac12(1)(2)+\tfrac13(3)\\
D&=\tfrac1{24}(1)^4-\tfrac14(1)^2(2)+\tfrac18(2)^2+\tfrac13(1)(3)-\tfrac14(4).
\end{aligned}\]
\noindent\hspace*{\parindent}Let, for example,
\[(1)=-1;\quad(2)=-3;\quad(3)=+17;\quad(4)=-27.\]
\clearpage
\SourceLeaf{135}\ArithmeticHead{128}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
\noindent The fundamental equation will be
\[x^4+x^3+2xx-4x+3=0\]
\[(\text{Obiter }=(xx+\tfrac12x+\tfrac52)^2-13(\tfrac12x+\tfrac12)^2)\]
\NumberedItem{2}
\[\begin{aligned}
(1)&=A\\
(2)&=AA-2B\\
(3)&=A^3-3AB+3C\\
(4)&=A^4-4AAB+6B^2+4AC-4D\\
(5)&=A^5-5A^3B+5AB^2+5AAC-5BC-5AD+5E\\
(6)&=A^6-6A^4B+9A^2B^2-2B^3+6A^3C+3CC-12ABC\\
&\quad{}-6AAD+6AE-6F+6BD
\end{aligned}\]
\[\begin{aligned}
(n)&=A^n-nA^{n-2}B+\frac{n\mathpunct{.}n-3}{1\mathpunct{.}2}A^{n-4}B^2
-\frac{n\mathpunct{.}n-4\mathpunct{.}n-5}{1\mathpunct{.}2\mathpunct{.}3}A^{n-6}B^3\ldots\\[6pt]
&\ldots-nA^{n-3}C+\frac{n\mathpunct{.}n-5}{1\mathpunct{.}2}A^{n-6}CC
-\frac{n\mathpunct{.}n-7\mathpunct{.}n-8}{1\mathpunct{.}2\mathpunct{.}3}A^{n-9}C^3\ldots
\end{aligned}\]
\noindent see the following page for the general rule.

The coefficient of the term $a^mb^nc^pd^q\ldots$ (if $A$ denotes the number of permutations
of this expression)
\[=\frac A{m+n+p+\ldots}(m+2n+3p+\ldots).\]
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}For the foregoing note, cf. the diary entries
Nr. 6 of 23. Mai 1796 and Nr. 28 of 21. August 1796 as well as the relevant remarks
in Article 15 of \textsc{Bachmann}'s paper »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\clearpage
\SourceLeaf{136}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{[ALGEBRAIC THEOREM.]}
\NumberedItem{1}
\HistoricCitation{[From Notebook 21, Bg, S. 76.]}
\noindent\hspace*{\parindent}An entirely new view of equations rests on the following. The
infinite plane, which represents all complex quantities, is sharply divided
into $n$ planar regions, each with one of the roots of the equation
\[
fx=0
\]
as the one to which it belongs; each dividing line has a root of the equation
\[
f'x=0
\]
belonging to it, and at all points of any one dividing line the imaginary part of
$fx$ is constant.

It will be instructive to analyze the equation
\[
fx=2x^5+5x^4+20x^3+40xx+80x+g
\]
for various suitably chosen values of the last term.

One has
\[
f'x=10(x^4+2x^3+6xx+8x+8)=10(xx+4)(xx+2x+2)
\]
whose roots are thus
\[
\begin{array}{rcl@{\qquad}l}
\alpha&=&+2i&\raisebox{-1.2ex}{$f\alpha=-80-64i+g$}\\
\alpha'&=&-2i&\\[.6ex]
\beta&=&-1+i&\raisebox{-1.2ex}{$f\beta=+42+10i+g$}\\
\beta'&=&-1-i&
\end{array}
\]
\par\vfill\noindent X 1.\hfill17\par
\clearpage
\SourceLeaf{137}\ArithmeticHead{130}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
\noindent Thus one has
\[
\begin{array}{r@{\quad}l@{\quad}l}
\mathrm{I.}&\text{for }g=+35\tfrac{23}{61}&\operatorname{Mod.}f\alpha=\operatorname{Mod.}f\beta=\tfrac{10}{61}\surd226505\\[.7ex]
\mathrm{II.}&\text{for }g=-49\tfrac79&\operatorname{Ang.}f\alpha=\operatorname{Ang.}f\beta'=180^0+\operatorname{Arc.\ tg.}\tfrac97\\[.7ex]
&&\operatorname{Ang.}f\alpha'=\operatorname{Ang.}f\beta=180^0-\operatorname{Arc.\ tg.}\tfrac97\\[.7ex]
\mathrm{III.}&\text{for }g=-36\tfrac{12}{17}&\operatorname{Ang.}f\alpha+180^0=\operatorname{Ang.}f\beta=\operatorname{Arc.\ tg.}\tfrac{37}{21}\\[.7ex]
&&\operatorname{Ang.}f\alpha'+180^0=\operatorname{Ang.}f\beta'=-\operatorname{Arc.\ tg.}\tfrac{37}{21}.
\end{array}
\]
\noindent\hspace*{\parindent}It is worth analyzing the equation
\[
fx=x^5-4x^4+8x^3-8xx+4x+g=0=x(xx-2x+2)^2+g,
\]
where
\[
\begin{aligned}
f'x&=(5xx-6x+2)(xx-2x+2)\\
&=5\left(x-\frac{3+i}{5}\right)\left(x-\frac{3-i}{5}\right)(x-(1+i))(x-(1-i)).
\end{aligned}
\]
In particular with regard to the line on which
\[
f(a+bi)=f(a-bi).
\]
\ClosingRule

\NumberedItem{2}
\begin{center}\large\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 2. April 1833.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. II. Altona 1860, S. 328.}
\noindent\hspace*{\parindent}I thank you very much, dearest friend, for kindly sending me
the ruled paper. I find it very useful, especially for drawings
of every kind that are based on rectangular coordinates, provided that
the greatest accuracy is not required, and in any case it never is in my
drawings, since I never make them in order to infer anything definitively from them by
measurement; thus for plotting terrestrial points,
perhaps even for small star charts, for depicting the course of the barometer,
variations of the magnetic needle, etc. etc., and no less for drawings
that concern purely mathematical matters, for example in connection with
the imaginary roots of equations, and it is precisely with subjects
of the latter kind that I have been much occupied of late.
\clearpage
\SourceLeaf{138}\ArithmeticHead{131}{R}{GAUSS TO SCHUMACHER.}
\noindent Since you have probably read my review of \textsc{Fourier}[*)] by now, you may be interested
in the observation that on S. 324[**)] (»but
as long as .\,.\,.\,.\,.\,. must remain doubtful«) I deliberately expressed myself in measured terms there,
but not because I \textls[120]{myself} remained uncertain about the existence or nonexistence
of such a connection, but because the
G. G. A. was not the place for me to express myself more definitely on the matter.
I believe I can show as clearly as possible that such a connection
does \textls[120]{not} exist, but this will be possible only when I take
the opportunity to publish my investigations into the roots of equations
in a fully developed form. You know that I write slowly,
but this is chiefly because I am never satisfied
unless as much as possible is contained in a small space, and writing concisely takes much more
time than writing at length. Those investigations, when I
do set them out, must take up only a moderate number of sheets; if I were to present them as
expansively as \textsc{Fourier}'s book is written, I might
need only $\tfrac14$ as much time and several large quarto volumes.
.\,.\,.\,.\,.\,.
\NumberedItem{3}
\begin{center}\large\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 1836. Junius 20.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. III. Altona 1861, S. 68--69.}
\noindent .\,.\,.\,.\,.\,.\,.\,.\quad The course of lectures I am giving has prompted me
in recent days to return to the theory of equations, on which I
have now gained an entirely new point of view, as a result of which
it seems to me not unlikely that a bridge can \textls[120]{nevertheless} be built between
\textsc{Fourier}'s critical points and certain pairs of imaginary roots.
About 3 years ago, in a letter to you, I expressed the opposite
opinion, but of course I had not then
worked out all the details bearing on the subject, which, when one has a
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke III, S. 119.]\par
\noindent\hspace*{\parindent}[**) Werke III, S. 121, lines 10--12.]\par}
\par\vfill\hfill17*\par
\clearpage
\SourceLeaf{139}\ArithmeticHead{132}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
\noindent negative proposition to prove, is necessary if one is to be quite certain. The
general insights that work well in 999 cases may on the 1000th occasion
end by leading into a blind alley. This time, correct my
perhaps overly categorical assertions of that time, but note at the same time that I
have not without reason made “few but ripe” my motto for everything to be
\textls[120]{published}. General insights are born
in a single hour, but to make something mature out of them often takes a great deal of detailed work,
lasting a long time, often years, which one foresees one
can certainly carry through if one sets about it, although even then
a number of similar births of the second and third rank, which must now
come on command, are still needed. To beget is pleasant, but to give birth is
troublesome. As for my present point of view,
very time-consuming details would also have to be worked out first, in order to follow all the ramifications,
and I do, not, think that I, with so many different things under
\par\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\begin{center}\small[The end of the letter is missing.]\end{center}
\NumberedItem{4}
\begin{center}\large\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, den 24. Juni 1836.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. III. Altona 1861. S. 72.}
\noindent .\,.\,.\,.\,.\,.\quad In the last few days I have pursued my ideas on equations
further, but the result is rather the opposite and serves instead
to confirm me in my earlier view that a general, nonarbitrary connection, inherent in the nature
of the matter, between the
individual critical points and the individual pairs of imaginary roots
does not exist at all. It even seems to me that in my last letter I did
an injustice to the expression of my earlier view in an older letter,
since now (after a long interruption) that earlier view was \textls[120]{not}
\textls[120]{at once} present to my mind with the same freshness with which I had grasped it
at the time. This much, however, remains certain in any case: that with such negative propositions, [for]
the transformation of subjective conviction into an objective one (for others)
\clearpage
\SourceLeaf{140}\ArithmeticHead{133}{R}{GAUSS TO SCHUMACHER.}
\noindent a most daunting amount of detailed work would be required. To
make the differences among the cases truly apparent, one would have to represent a great
many equations in concrete form by means of curves; each
curve would have to be drawn point by point, and the determination of a
single point already requires lengthy calculations. You probably cannot tell
from Fig. 4 in my first paper of 1799 how much work
the accurate drawing of this curve required, and yet by comparison
this is only a very simple case beside many that would have to be
considered here. .\,.\,.\,.\,.\,.
\par\bigskip\begin{center}\textbf{REMARKS.}\end{center}
{\small
\noindent\hspace*{\parindent}\textbf{I.} One can convince oneself of the correctness of the proposition stated by \textsc{Gauss} in the note [1.]
as follows, according to an oral communication from F. \textsc{Klein}. If one sets $f(x)=w$ and denotes
the roots of the equation $f'(x)=0$ — which for simplicity may all be assumed distinct —
by $\alpha_1,\alpha_2,\ldots,\alpha_{n-1}$, then the points $w=f(\alpha_1),f(\alpha_2),\ldots,f(\alpha_{n-1})$ are the simple finite
branch points of the algebraic function $x$ of $w$. If one imagines the
$n$-sheeted \textsc{Riemann} surface belonging to this function to be constructed by drawing branch cuts through the branch points $f(\alpha_1)$,
$f(\alpha_2),\ldots,f(\alpha_{n-1})$ parallel to the real $w$-axis and, say, along the cut issuing from
$f(\alpha_\varkappa)$, gluing sheets $1$ and $\varkappa+1$ together, then the mapping of the sheets
of this surface onto the $x$-plane yields the $n$ regions, bounded by the images of the branch cuts,
that are referred to in \textsc{Gauss}'s proposition. In the manuscript this proposition is immediately preceded by
the theorem printed in Werke III, S. 112 and Werke VIII, S. 32, together with an example. The two propositions belong
together and fall, as the opening words of the note [1.] also show, under the »entirely
new point of view« that \textsc{Gauss} mentions in the letter excerpt [3.].
\par\hfill\textsc{Schlesinger}.\par\medskip
\noindent\hspace*{\parindent}\textbf{II.} The remarks made in the excerpts [2.]—[4.] from the letters to \textsc{Schumacher}, and also earlier in the letter to \textsc{Drobisch}
(S. 106, 107), which relate to \textsc{Fourier}'s \textit{Analyse des équations déterminées} (Paris,
1831, in German in \textsc{Ostwald}'s Classics Nr. 127), call for consideration of \textsc{Gauss}'s review of this
work (Werke III, S. 119), since some assertions in this review need correction. The statement in
Werke III, S. 121, line 4, »It is indeed true that the equation $X=0$ contains, \textls[120]{in all},
exactly as many pairs of imaginary roots as there are such losses or critical places«,
does not hold under the definition of critical places given loc. cit. S. 120, lines 5 to 1 v. u.,
as is already shown by the example of the equation $(x-b)^n-c=0$, where $n$ is to be an even number $\geqq4$, $b$ any
real number, and $c$ positive. Despite its $n-2$ distinct imaginary roots, the equation would have no
critical place in \textsc{Gauss}'s sense. We define (cf. Archiv der Mathem. und Physik (3) \textbf{16}, 1910,
S. 157) a critical place as follows: Let $f(x)=0$ denote an equation of the $n^{\mathrm{ten}}$ degree with
real coefficients, $f'(x),f''(x),\ldots$ the derivatives of $f(x)$, and $\alpha$ a real quantity; in the sequence $f(\alpha)$,
$f'(\alpha),\ldots,f^{(n)}(\alpha)$ let $e$ be the number of vanishing intermediate functions *), and $c$ and $d$ the numbers
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) Thus if, for example, $f(\alpha)=f'(\alpha)=\cdots=f^{(l-1)}(\alpha)=0$, these first $l$ vanishing
quantities are not to be counted in determining $e$.
\par}
\clearpage
\SourceLeaf{141}\ArithmeticHead{134}{L}{ALGEBRA.\quad POSTHUMOUS PAPERS.}
{\small\noindent of sign changes and permanences of sign, respectively, interrupted by an odd number of missing terms, and
$\sigma=e-c+d$. If $\sigma\geqq2$, let $\alpha$ be called a critical place of $f(x)=0$ *). With this definition
the following \textls[120]{more precise} form of \textsc{Fourier}'s proposition holds: Let $a$ and $a'$ be any two real numbers $(a<a')$;
if $Z_a$ and $Z_{a'}$ denote the respective numbers of sign changes in the sequences
\[
\begin{array}{r@{\qquad}l}
(1)&f(a),\ f'(a),\ f''(a),\ \ldots,\ f^{(n)}(a),\\[.5ex]
(2)&f(a'),\ f'(a'),\ f''(a'),\ \ldots,\ f^{(n)}(a')
\end{array}
\]
and if $2\lambda$ is the sum of all the numbers $\sigma$, which by definition are never odd, corresponding to all the critical places lying between
$a$ and $a'$ for $f(x)=0$, then one always has
\[
\begin{array}{r@{\qquad}l}(3)&Z_a-Z_{a'}-2\lambda\geqq0\end{array}
\]
and the number defined by the left-hand side of (3) gives the \textls[120]{exact} number of roots lying between the bounds
$a$ and $a'$ and satisfying $f(x)=0$, each root counted according to its multiplicity. In the case
where the bounds $a$ and $a'$ are critical points or roots of $f(x)=0$, in forming
$2\lambda$ and counting the roots of the equation, $a$ is to be excluded, $a'$ included **). For $a=-\infty$,
$a'=+\infty$ one obtains the following theorem, which is to take the place of \textsc{Gauss}'s statement: The
number of all imaginary roots of $f(x)=0$ is equal to the sum of all the numbers $\sigma$ that correspond to all the
critical points lying between $-\infty$ and $+\infty$ for $f(x)=0$. — From inequality
(3) it follows that, if between $a$ and $a'$ there lies a critical point for which $\sigma>2$, then $Z_a-Z_{a'}>2$ must hold.
Accordingly, the assertion of \textsc{Gauss} (Werke III, S. 120, line 11 v. u.), according to which »all the individual
differences $g'-g,\ g''-g',\ g'''-g''$ etc. can only be either $=1$ or $=2$« when one chooses the bounds
close enough, does not hold. That one can nothing always make $g'-g$ $\leqq2$ was known to \textsc{Fourier}, as
is evident from his »rule of the double sign« (loc. cit. S. 103), where he also mentions the example of an
equation with 14 imaginary roots. The definition of the critical points given above is
in essence likewise only a more precise formulation of the aforementioned rule of \textsc{Fourier}.

That one cannot »build a bridge between \textsc{Fourier}'s critical points and particular pairs of imaginary
roots« (cf. the passage in the letter [3.]) follows from the example $(x-b)^n+c=0$ ($n$ even,
$b$ real, $c>0$), with the single critical point $b$ and $n$ distinct imaginary roots. Still open,
however, is the following question: Suppose that for $f(x)=0$ the number $m$ of critical points is no greater than $\dfrac n2$
and that for each of them $\sigma=2$ ***); is there then »a connection free from arbitrariness« (cf. the passage in the letter [4.]) between
these $m$ individual critical points and $m$ pairs of imaginary roots of the equation $f(x)=0$?
\par\hfill\textsc{Alfred Loewy}.\par
\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) In the example, $b$ is a critical point with $e=n-1$, $c=1$, $d=0$, hence $\sigma=n-2$.
\par\noindent\hspace*{\parindent}**) The »exceptional case« set aside by \textsc{Gauss}, Werke III, S. 120, line 8, precludes
any of the quantities in the series (1), (2) from becoming equal to zero. This is thus a somewhat stronger
restriction than the requirement that $a$ and $a'$ be neither roots of the equation nor critical points.
\par\noindent\hspace*{\parindent}***) Even the case $\sigma=2$ arises not only in accordance with \textsc{Gauss}'s indication, which allows only $d=1$,
but in the most general way for an arbitrary integer $e$, when $c=e-1$, $d=1$
or $c=e-2$, $d=0$. This follows from $\sigma=2$ and from the relation which, by the definition of the numbers $c,d,e$,
is always valid: $e\geqq c+d$.
\par}
\ClosingRule

\clearpage
\clearpage
\SourceLeaf{142}\NoSourceHead
\pdfbookmark[0]{Analysis}{en-analysis}\hypertarget{en-analysis}{}\zlabel{en-analysis}
\vspace*{2in}
\HistoricTitle{ANALYSIS.}
\begin{center}SUPPLEMENTS TO VOLUMES III AND VIII.\end{center}
\clearpage
\SourceLeaf{143}
\SourceLeaf{144}\ArithmeticHead{137}{R}{}
\begin{center}\bfseries
SUPPLEMENTARY REMARK ON THE TREATISE PRINTED ON S. 36--64 OF VOLUME VIII:
DE INTEGRATIONE FORMULAE DIFFERENTIALIS $(1+n\cos\varphi)^\nu d\varphi$.
\end{center}
\noindent\hspace*{\parindent}A regrettable error that crept in during the earlier publication of
items relating to analysis from \textsc{Gauss}'s posthumous papers must be corrected here (as I,
incidentally, as early as 1902 in my \textit{Bericht über den Stand der Herausgabe von Gauss’ Werken} of that time,
Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen S. 12,
explained).

In 1893, \textsc{Wilhelm Meyer} (Göttingen) found in the records of the Royal Society
of Sciences a manuscript entitled \textit{De integratione formulae differentialis} $(1+n\cos\varphi)^\nu d\varphi$
that contained neither an author's name nor any indication of the place and time of composition,
but whose handwriting was so similar to that of the young \textsc{Gauss} that there seemed to be no
doubt about the author. Thus it was published by E. \textsc{Schering} in the Nachrichten von der K. Gesellschaft der
Wissenschaften for the year 1893, S. 617--646, as the work of \textsc{Gauss}, and was also reprinted in Bd. VIII
of the Werke, 1900, S. 35--64, although R. \textsc{Fricke} (who edited the contributions to analysis in Bd. VIII)
noticed a number of discrepancies, which he set out in the note on
S. 64 of that volume.

Quite independently of this, \textsc{Conrad Müller}, who was then at my prompting
engaged in studies of the mathematicians active at the University of Göttingen around the close of the 18th century, told me shortly afterward
one day (1902) that he had found in the Göttingischen Anzeigen of 1800,
issue 31, a review by \textsc{Kästner} of a work submitted by \textsc{Thibaut}, which
contained essentially a summary of the contents written by the author himself. The comparison then showed
at once that this was precisely the aforementioned work, which had thus been wrongly attributed to \textsc{Gauss}.
There can now indeed be no doubt: the author is not \textsc{Gauss} but \textsc{Thibaut}.
\par\noindent\hfill\textsc{Klein}.\par
\ClosingRule
\vfill\noindent\small X1.\hfill18\hspace*{.15\linewidth}\normalsize
\clearpage

\SourceLeaf{145}\NoSourceHead
\HistoricTitle{POSTHUMOUS PAPERS.}
\pdfbookmark[1]{Mathematical exercises}{en-exercitationes}
\HistoricTitle{MATHEMATICAL EXERCISES.}
\HistoricCitation{[Slip in Fh, box 50.]}
\NumberedItem{1}
\begin{center}\itshape Elementary proof of the proposition on products of cosines.\end{center}
\[\begin{aligned}
\sin\tfrac1{13}\pi\mathpunct{.}\cos\tfrac1{13}\pi&=\tfrac12\sin\tfrac2{13}\pi\\
\tfrac12\sin\tfrac2{13}\pi\mathpunct{.}\cos\tfrac2{13}\pi&=\tfrac14\sin\tfrac4{13}\pi
\end{aligned}\]
\noindent\& so on, and if finally
\[\sin\frac{2^n\pi}{13}=\pm\sin\frac1{13}\pi\]
\noindent then
\[\frac1{2^n}=\pm\cos\frac1{13}\pi\mathpunct{.}\cos\frac2{13}\pi\mathpunct{.}\cos\frac4{13}\pi\ldots\cos\frac{2^{n-1}}{13}\pi.\]
\noindent In the same way it is proved that the product
\[\cos\frac m{13}\pi\mathpunct{.}\cos\frac{2m}{13}\pi\ldots\cos\frac{2^{n-1}m}{13}\pi\]
\noindent gives the same product. These truths can also be proved just as easily without any calculation
by mere inspection of the polygon.
\par\noindent\hfill\textit{Aug. 21. 96.}\par
\ClosingRule
\clearpage
\SourceLeaf{146}\ArithmeticHead{139}{R}{MATHEMATICAL EXERCISES.}
\NumberedItem{2}
\noindent\hspace*{\parindent}There is a very easy geometric proof of the proposition that
\[\cos0+\cos\tfrac{2\pi}n+\cos\tfrac{4\pi}n+\cos3\tfrac{2\pi}n+\ldots+\cos(n-1)\tfrac{2\pi}n\ \text{esse}=0,\]
\noindent if the polygon is considered in this position:
\begin{center}
\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.55pt]
\draw[dash pattern=on 2.3pt off 3.2pt] (25,452)--(1228,452);
\draw[dash pattern=on 2.3pt off 3.2pt] (270,38)--(270,457);
\draw[dash pattern=on 2.3pt off 3.2pt] (318,296)--(318,457);
\draw[dash pattern=on 2.3pt off 3.2pt] (971,294)--(971,454);
\draw[dash pattern=on 2.3pt off 3.2pt] (1015,33)--(1015,454);
\draw (275,36)--(318,296)--(519,457)--(777,457)--(971,294)--(1014,33);
\end{tikzpicture}
\end{center}
\noindent\hfill\textit{On the same day.}\par
\ClosingRule
\NumberedItem{3}
\noindent\hspace*{\parindent}The sum of series having periods whose sum $=0$ is conveniently found
if the individual terms are multiplied by successive powers of a variable $x$,
whence the sum of this series, which is recurrent, is expressed as follows:
\[\frac{a+bx+cxx+\ldots}{1-x^n},\]
\noindent which in our case $x=1$ takes this form $\frac00$. If the value of this expression
is investigated by the known rules, one will arrive at the same results that the l[ate]
D[\textsc{aniel}] \textsc{Bern[oulli]} had derived from a metaphysical principle, namely that of sufficient reason.
\par\noindent\hfill\textit{Aug. 28. 96.}\par
\ClosingRule
\vfill\noindent\hfill18\textsuperscript{*}\hspace*{.12\linewidth}\par
\clearpage
\SourceLeaf{147}\ArithmeticHead{140}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{4}
\[\text{Lim. }\frac{\Sigma\,\text{pr. ad }n\text{ infra }n}{nn}\]
\noindent (Relatively prime numbers up to $P+30n$) number
\[(4-1)(3^2-1)(5^2-1)n=576n\]
\noindent hence from
\[P\ldots Pn\quad\text{in general}\quad
\frac{1\mathpunct{.}3}{2\mathpunct{.}2}\mathpunct{.}\frac{2\mathpunct{.}4}{3\mathpunct{.}3}\mathpunct{.}\frac{4\mathpunct{.}6}{5\mathpunct{.}5}\ldots nn.\]
\noindent If $P:n=\infty:1$
\par\noindent and accordingly
\[\begin{aligned}
\text{The limit sought}&=\tfrac12\mathpunct{.}\frac{1\mathpunct{.}3}{2\mathpunct{.}2}\mathpunct{.}\frac{2\mathpunct{.}4}{3\mathpunct{.}3}\mathpunct{.}\frac{4\mathpunct{.}6}{5\mathpunct{.}5}\ldots\\
&=\frac3{\pi\pi}=\frac3{9{,}8696}=0{,}3039+
\end{aligned}\]
\ClosingRule
\NumberedItem{5}
\noindent\hspace*{\parindent}If $\Phi$ denotes a function such that
\[\Phi:\int\frac{dx}{\surd(1-x^3)}=x,\]
\noindent then
\[\begin{aligned}
\Phi x={}&x-\tfrac12\mathpunct{.}\tfrac14Ax^3+\tfrac36\mathpunct{.}\tfrac17Bx^3-\tfrac58\mathpunct{.}\tfrac1{10}Cx^3\\
&+\tfrac1{13}\mathpunct{.}\tfrac9{12}Dx^3-\tfrac1{16}\mathpunct{.}\tfrac{11}{14}Ex^3
(+\tfrac1{19}\mathpunct{.}\tfrac{15}{18}Fx^3-\tfrac1{22}\mathpunct{.}\tfrac{17}{21}Gx^3+\ldots)
\end{aligned}\]
\noindent Or more neatly
\[\begin{aligned}
={}&x-\frac{1\mathpunct{.}3}{2\mathpunct{.}3\mathpunct{.}4}Ax^3
+\frac{3\mathpunct{.}5}{5\mathpunct{.}6\mathpunct{.}7}Bx^3
-\frac{5\mathpunct{.}9}{8\mathpunct{.}9\mathpunct{.}10}Cx^3\\
&+\frac{9\mathpunct{.}11}{11\mathpunct{.}12\mathpunct{.}13}Dx^3
-\frac{11\mathpunct{.}15}{14\mathpunct{.}15\mathpunct{.}16}Ex^3+\ldots
\end{aligned}\]
\ClosingRule
\clearpage
\SourceLeaf{148}\ArithmeticHead{141}{R}{MATHEMATICAL EXERCISES.}
\NumberedItem{6}
\noindent\hspace*{\parindent}If
\[\Phi:\int\frac{dx}{\surd(1-x^4)}=x,\]
\noindent then
\[\Phi x=x-\frac1{10}x^5+\frac1{120}x^9-\frac{11}{15600}x^{13}+\frac{211}{13000\mathpunct{.}272}x^{17}-\ldots\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\ClosingRule
\NumberedItem{7}
\noindent\hspace*{\parindent}Let the bodies $A,B,C$ \&c rest on a hor[izontal] plane (which we take to be
frictionless), connected in any manner by strings; let a force be applied to the string at $E$ in the direction of
$EF$, so that the point $E$ is always drawn along this line; one seeks the motion
of the bodies $A,B,C,\ldots$
\begin{center}
\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.55pt]
\draw (163,89) circle[radius=24];
\draw (464,85) circle[radius=34];
\draw (111,495) circle[radius=70];
\draw (357,414) circle[radius=50];
\draw (185,84)--(430,85);
\draw (157,113)--(122,426);
\draw (456,119)--(378,367);
\draw (178,479)--(310,435);
\draw (407,423)--(670,470);
\draw (670,470)--(636,287) .. controls (623,235) and (690,224) .. (702,280)--(678,457);
\draw (430,747)--(978,88);
\draw (438,762)--(993,99);
\end{tikzpicture}
\end{center}
\ClosingRule
\NumberedItem{8}
\noindent\hspace*{\parindent}To investigate the regular polyhedra that arise from polygons of this
shape
\clearpage
\SourceLeaf{149}\ArithmeticHead{142}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line width=.55pt]
\draw (301,28)--(470,542)--(36,220)--(570,222)--(132,530)--cycle;
\end{tikzpicture}
\end{center}
\noindent How many different forms can a polyg[on] hav[e]?
\[\text{Resp[onsio]: }\frac{\text{Num: primorum infra }N\text{ ad }N}{2}\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\ClosingRule
\NumberedItem{9}
\noindent\hspace*{\parindent}To expand the prod[ucts]
\[\begin{gathered}
1-x\mathpunct{.}1-x^2\mathpunct{.}1-x^3\mathpunct{.}1-x^4\ldots\\
1-x\mathpunct{.}1-x^2\mathpunct{.}1-x^4\ldots
\end{gathered}\]
\ClosingRule
\NumberedItem{10}
\noindent\hspace*{\parindent}To find
\[\text{Lim: }\frac{\Sigma\,\text{pr. ad }n\text{ infra }n}{nn}\]
\[\pm\quad0{,}307.\]
\ClosingRule
\NumberedItem{11}
\noindent\hspace*{\parindent}From the eq[uations]
\[\begin{array}{r|r|r|r}
0=Aa'&=Aa''&=Aa'''&=Aa^{\mathrm{IV}}\\
+Ba''&+Ba'''&+Ba^{\mathrm{IV}}&+Ba'\\
+Ca'''&+Ca^{\mathrm{IV}}&+Ca'&+Ca''\\
+Da^{\mathrm{IV}}&+Da'&+Da''&+Da'''
\end{array}\]
\clearpage

\SourceLeaf{150}\ArithmeticHead{143}{R}{MATHEMATICAL EXERCISES.}
\noindent follow: \textls[120]{or}
\[A=B=C=D=0\]
\noindent\textls[120]{or}
\[a'=a''=a'''=a^{\mathrm{IV}}=0.\]
\begin{center}\bfseries REMARKS ON THE MATHEMATICAL EXERCISES.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Concerning [1.] and [2.] it should be noted that on the same day, 21. August 1796, the two diary entries
Nr. 28. and Nr. 29. were made; in Nr. 28. explicit reference is made to the \textit{Exercitationes mathematicae}.

The note [3.] arose (according to a written communication from P. \textsc{Stäckel}) in connection with the study
of three treatises by \textsc{Daniel Bernoulli}, which are contained in the Novi Comment. Acad. Petrop.
\textbf{16} (1771), S. 71, \textbf{17} (1772), S. 5, \textbf{18} (1773), S. 3 and have series of the form
\[a_1+a_2+\ldots+a_n+a_1+a_2+\ldots+a_n+a_1+a_2+\ldots\text{ in inf.}\]
\noindent as their subject, where
\[a_1+a_2+\ldots+a_n=0\]
\noindent holds. D. \textsc{Bernoulli} calls the first $n$ terms $a_1,a_2,\ldots,a_n$ the \textls[120]{period}.\linebreak
If one sums term by term and denotes by $s_\varkappa$ the sum of the first $\varkappa$ terms of the series, then one has
\[s_n=0,\ s_{n+1}=s_1,\ s_{n+2}=s_2,\ldots,s_{2n}=0,\ldots\]
\noindent and since the $n$ sums $s_1,s_2,\ldots,s_n$ are thus on an equal footing, D. \textsc{Bernoulli} concludes,
much as \textsc{Leibniz} does with
\[1-1+1-1+\ldots,\]
\noindent that the true value of the sum is the arithmetic mean of the first $n$ partial sums; this constitutes
(see loc. cit. \textbf{18}, S. 5) the »metaphysical reasoning«. —

\textsc{Gauss} sets up the power series
\[a_1+a_2x+a_3x^2+\ldots+a_nx^{n-1}+a_1x^n+\ldots,\]
\noindent which for $x=1$ becomes the series under consideration and arises formally from the expansion of the fraction
\[\frac{a_1+a_2x+a_3x^2+\ldots+a_nx^{n-1}}{1-x^n}\]
\noindent For $x=1$ the limit obtained »by the known rules« is
\[-\frac{a_2+2a_3+3a_4+\ldots+(n-1)a_n}{n},\]
\noindent which, since $s_n=0$, agrees with the arithmetic mean of the first $n$ partial sums.

We note further that D. \textsc{Bernoulli} obtains series of the kind considered here from
\[\begin{gathered}
\sin x+\sin2x+\sin3x+\ldots,\\
\cos x+\cos2x+\cos3x+\ldots
\end{gathered}\]
\clearpage
\SourceLeaf{151}\ArithmeticHead{144}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent by setting $x$ equal to an aliquot part of $\pi$. On this point cf. diary note Nr. 29. Reference should also be made to
the relevant more recent literature\footnote{Cf. G. \textsc{Frobenius}, \textsc{Crelles} Journal f. Mathematik \textbf{89} (1880), S. 262;
O. \textsc{Hölder}, Mathem. Annalen \textbf{20} (1882), S. 535 and numerous works following on from these.}.

For [4.] and [10.] cf. the explanations on S. 18 of this volume.

The inversion of an elliptic integral considered in [5.] also occurs in note Nr. 32 of the
\textit{diary} dated 9. September 1796 and is generalized in diary note Nr. 33 of 14. September.
Both here and in diary note Nr. 33, \textsc{Gauss} uses a distinctive recursive
notation for the terms of a series; namely, $A$ denotes the first, $B$ the second, $C$ the third
term of the series in question, etc. This is the notation that J. \textsc{Stirling}\GaussNewcommand{\thefootnote}{**)}\footnote{J. \textsc{Stirling},
\textit{Methodus Differentialis sive Tractatus de summatione et interpolatione serierum infinitarum}, Londini 1730, S. 3.}
uses and traces back to \textsc{Newton}\GaussNewcommand{\thefootnote}{***)}\footnote{Loc. cit. S. 31.}.
That \textsc{Gauss} was studying \textsc{Stirling} at the time in question is also clear from other evidence, cf. further below.

\textsc{Gauss} later called the function denoted by $\Phi$ in [6.] the \textls[120]{lemniscatic sine}; the series
expansion given here also occurs several times in the »\textsc{Leiste}« (at S. 20 only up to $x^9$, at S. 86 and
on the cover exactly as here, cf. further below) and on the slip printed in Werke III, S. 404--406,
\textit{Elegantiores integralis $\displaystyle\int\frac{dx}{\surd(1-x^4)}$ proprietates}\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{See Werke III, S. 405, [4.]},
where the region of convergence is also given.

The »Answer« in [8.] suggests that \textsc{Gauss} was prompted by geometric considerations
to investigate the number-theoretic limits considered in [4.] and [10.].

The products considered in [9.] point to the study of \textsc{Euler}'s writings. The first belongs
to the theory of elliptic functions, cf. the paper by the undersigned printed in the second part of this volume,
»Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, and Werke III, S. 434, 440, 464.
The second
\[1-x)(1-x^2)(1-x^{2^2})(1-x^{2^3})\ldots\]
\noindent is found in \textsc{Euler}'s treatise \textit{De partitione numerorum} Novi Comment. Acad. Petrop. \textbf{3} (1750/51)
1753, S. 125, printed in Comment. arithmeticae I, 1849, S. 73 and L. \textsc{Euleri} Opera omnia, Ser. I, vol. 2,
S. 285.

For [11.] cf. the note printed in Werke VIII, S. 30, 31.
\par\noindent\hfill\textsc{Schlesinger}.\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{152}\NoSourceHead
\HistoricTitle{[EARLIEST INVESTIGATIONS\\ ON LEMNISCATIC FUNCTIONS.]}
\SourceGroup{I}
\begin{center}\bfseries [SERIES EXPANSIONS AND ADDITION THEOREMS.]\end{center}
\GaussNewcommand{\thefootnote}{*)}
\HistoricCitation{[Entries in \textsc{Leiste}\footnotemark.]}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. the footnote on S. 78.]}
\NumberedItem{1}
\noindent{\small [Cover]}
\[
\int\frac{dp}{\surd(1-p^4)}=\left[\frac{\pi}{4}\right]\frac{2}{\int\surd\sin x\,dx}=1{,}311031
\]
\noindent according to \textsc{Stirling}: \textit{De summatione et interpolatione serierum}
\GaussNewcommand{\thefootnote}{[**)]}\footnotemark
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Methodus differentialis sive Tractatus de summatione et interpolatione serierum infinitarum}, by \textsc{Jacobo Stirling}, Londini 1730, S. 58.]}
\[\begin{gathered}1{,}31102877714605987\\[6pt]1{,}2453.\end{gathered}\]
\ClosingRule
\vfill\noindent X1.\hfill19\par
\clearpage
\SourceLeaf{153}\ArithmeticHead{146}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{2}
\noindent{\small [Cover]}
\[\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.65}
\begin{array}{rrrrrl}
1[\varphi]&-\dfrac1{10}[\varphi^5]&-\dfrac1{24}[\varphi^9]&-\dfrac5{208}[\varphi^{13}]&-\dfrac{35}{17.128}[\varphi^{17}]&\ldots\\
&&+\dfrac1{20}&+\dfrac7{120}&+\dfrac9{208}&\ldots\\
&&&-\dfrac7{200}&+\dfrac1{64}&\ldots\\
&&&&-\dfrac{57}{800}&\ldots\\
&&&&+\dfrac{57}{2000}&\ldots\\\hline
1[\varphi]&-\dfrac1{10}[\varphi^5]&+\dfrac1{120}[\varphi^9]&-\dfrac{11}{15600}[\varphi^{13}]&+\dfrac{211}{3536000}[\varphi^{17}]&\ldots
\end{array}\]
\[\begin{gathered}
\left[\frac1{10}=\right]\frac12\mathpunct{.}\frac15,\qquad
\left[\frac1{120}=\right]\frac38\mathpunct{.}\frac15\mathpunct{.}\frac19,\\[5pt]
\left[\frac{11}{15600}=\right]\frac{33}{80}\frac{1.1.1}{5.9.13},\qquad
\left[\frac{211}{3536000}=\right]\frac{211.9}{3200}\mathpunct{.}\frac{1.1.1.1}{5.9.13.17}.
\end{gathered}\]
\ClosingRule
\NumberedItem{3}
\noindent{\small [Flyleaf]}
\[\begin{aligned}
\int\surd\sin x\,dx&=\tfrac23x^{\frac23}-\int dx(\surd x-\surd\sin x)\\
&=2\int\frac{pp\,dp}{\surd(1-p^4)}
\end{aligned}\]
\begin{flushright}
$\begin{array}{r}
0{,}7849171\\1363706\\1{,}6337417\\1794738\\1{,}5163437\\2928571\\\hline
4{,}543704
\end{array}\quad\begin{array}{l}\vphantom{0{,}7849171}\\\vphantom{1363706}\\\vphantom{1{,}6337417}\\\vphantom{1794738}\\\vphantom{1{,}5163437}\\\vphantom{2928571}\\\times\dfrac{\pi}{12}=1{,}189539\end{array}$
\end{flushright}
\[\text{\textsc{Fuss}}\quad1{,}198\pm=\frac{\pi}{\varpi}\]
\begin{center}\textsc{Euler} with my reduction applied $1{,}198122.$\end{center}
\ClosingRule
\clearpage
\SourceLeaf{154}\ArithmeticHead{147}{R}{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\LEMNISCATIC FUNCTIONS.}}
\NumberedItem{4}
\noindent{\small [S. 16]}
\par\noindent\hspace*{\parindent}For the (elastic) lemniscate curve one has
\[\begin{array}{ll}s&\text{Sehne eines Bogens}\\c&\text{Sehne des Compl[ements] des B[ogens]}\end{array}\]
\[ss+cc+ccss=1\]
\noindent Chord of the doub[le arc]
\[\frac{2(s+s^3c}{1+s^4}=\frac{2sc}{1-sscc}=\frac{2sc}{ss+cc}\]
\noindent Cochord of the doub[le arc]
\[\frac{1-2ss-s^4}{1+2ss-s^4}=\frac{cc-ss}{1+ccss}=\frac{cc-ss}{2-ss-cc}\]
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{llll}
\text{Chord of the sum}&\dfrac{s'c+sc'}{1-s'sc'c}&\text{o[f the] diff[erence]}&\dfrac{s'c-sc'}{1+s'sc'c}\\
\text{Cochord of the sum}&\dfrac{c'c-s's}{1+s'sc'c}&\text{o[f the] diff[erence]}&\dfrac{c'c+s's}{1-s'sc'c}
\end{array}\]
\noindent{\small [S. 17--18 after a rather long calculation]}
\par\medskip\noindent[Chord of the double arc]
\[sc\frac{2+2ss}{1+s^4}=sc\frac{2+2cc}{1+c^4}\]
\noindent[Cochord of the double arc]
\[\frac{1-2ss-s^4}{1+2ss-s^4}=\frac{1-2cc-c^4}{1+2cc-c^4}\]
\noindent[Chord of the triple arc]
\[s\frac{3-6s^4-s^8}{1+6s^4-3s^8}\]
\noindent[Cochord of the triple arc]
\[c\frac{3-6c^4-c^8}{1+4cc-6c^4+4c^6+c^8}=c\frac{1+6s^4-3s^8}{1+4ss-6s^4+4s^6+s^8}.\]
\ClosingRule
\clearpage
\NumberedItem{5}
\noindent{\small [S. 20]}
\par\noindent\hspace*{\parindent}Thus if one divides the whole circumference here too into $360^0$, one has
\[\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.65}\begin{array}{crl}
\text{chord}&&\\\text{arc}&&\\
0&0&\\
30^0&&=\mathop{\surd}\nolimits\dfrac{1-\surd(\surd12-3)}{1+\surd(\surd12-3)}=\dfrac{1-\surd(\surd12-3)}{\surd(4-\surd12)}\\
45^0&0{,}6435943&=\surd(\surd2-1)\\
60^0&0{,}8253788&={}^4\!\surd(\surd12-3)=\surd(\surd\tfrac32-\surd\tfrac12){}^8\!\surd3\\
90^0&1&
\end{array}\]
\ClosingRule
\vfill\noindent\hfill19\textsuperscript{*}\par
\clearpage
\SourceLeaf{155}\ArithmeticHead{148}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{6}
\noindent{\small [S. 20--21]}
\[\begin{aligned}
d\sin&=\frac{2}{c+\frac1c}d\varphi=\frac{1+ss}{cs}d\varphi\\[5pt]
d\cos&=\frac{-2}{s+\frac1s}d\varphi\\[5pt]
\sin&=\varphi-\frac1{10}\varphi^5+\frac1{120}\varphi^9+\ldots\\
\cos&=1-\varphi\varphi+\tfrac12\varphi^4-\ldots
\end{aligned}\]
\[\begin{aligned}
\frac1{\sin}&=\frac1\varphi+\frac1{10}\varphi^3+\ldots\\
\frac1{\cos}&=1+\varphi\varphi+\frac12\varphi^4+\ldots
\end{aligned}\]
\[\varphi=s+\frac12\mathpunct{.}\frac15s^5+\frac12\mathpunct{.}\frac34\mathpunct{.}\frac19s^9+\frac{1.3.5}{2.4.6}\mathpunct{.}\frac1{13}s^{13}+\ldots\]
\noindent By analogy with the circle let one call
\[\frac sc\ldots t,\]
\noindent then one has
\[dt=\left(\frac12\left(1+\frac1{cc}\right)+\frac12\left(\frac1{cc}+\frac{ss}{cc}\right)\right)d\varphi.\]
\[s\,4=sc\frac{1+ss}{1+s^4}\frac{[4(1-5s^4-5s^8+s^{12})(1+s^4)]}{1+20s^4-26s^8-20s^{12}+s^{16}}.\]
\ClosingRule
\NumberedItem{7}
\noindent{\small S. 24]}
\par\noindent\hspace*{\parindent}Concerning p. 16
\[\begin{aligned}
\varphi1&=\varphi\surd\tfrac12+\varphi\surd\tfrac13\\[4pt]
\varphi\surd\tfrac12-\varphi\surd\tfrac13&=\varphi\tfrac17\\[4pt]
\varphi\surd\tfrac12-\varphi\surd\tfrac13&=\varphi1-\varphi\surd\tfrac22\tfrac45\\[4pt]
\varphi1&=\varphi\surd\frac1m+\varphi\surd\frac{m-1}{m+1}\\[4pt]
\varphi\surd\frac1m-\varphi\surd\frac{m-1}{m+1}&=\varphi\frac{mm-2m-1}{mm+2m-1}.
\end{aligned}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{156}\ArithmeticHead{149}{R}{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\LEMNISCATIC FUNCTIONS.}}
\NumberedItem{8}
\noindent{\small [S. 54]}
\par\noindent\hspace*{\parindent}Determination of the first two coefficients of the expression
\[\frac1{\surd(1+\sin\varphi^2)}=a+b\cos2\varphi-c\cos4\varphi-d\cos6\varphi\ldots\]
\[\begin{aligned}
a={}&1-\frac12\mathpunct{.}\frac14\mathpunct{.}\frac21
+\frac12\mathpunct{.}\frac34\mathpunct{.}\frac1{16}\mathpunct{.}\frac{4.3}{1.2}\\
&\quad-\frac12\mathpunct{.}\frac34\mathpunct{.}\frac56\mathpunct{.}\frac1{64}\mathpunct{.}\frac{6.5.4}{1.2.3}+\ldots\\
={}&1-\frac{1.1}{2.2}+\frac{1.1.3.3}{2.2.4.4}-\ldots\\
={}&\int\frac{dx}{\surd(1-x^4)}(0\ldots1)\times\frac2\pi=\frac{2A}\pi=0{,}83462
\end{aligned}\]
\[\begin{aligned}
b&=\frac14-\frac14\mathpunct{.}\frac{3.3}{2.6}\mathpunct{.}\frac{5.5}{4.8}+\text{etc.}\\
&=2a-\frac2A.
\end{aligned}\]
\begin{center}\bfseries REMARKS.\end{center}
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}The notes [I.] are to be considered in connection with the diary entries No. 50 of 7 and No. 51 of 8 January 1797.
The articles [1.], [3.], [4.], [8.] indicate that \textsc{Gauss}, in his investigations,
took the study of \textsc{Euler}'s treatise \textit{De miris proprietatibus curvae elasticae}\footnote{Acta Acad. Petrop. 1782, II (1786), S. 34, Opera omnia, Ser. I, vol. 21, S. 91; the following citations refer to the Opera.}
as his starting point. The »rectangular elastica« is given by the equation
\begin{equation}y=\int_0^x\frac{x^2dx}{\sqrt{1-x^4}}\tag{1}\end{equation}
\noindent in rectangular coordinates; the integral
\begin{equation}z=\int_0^x\frac{dx}{\sqrt{1-x^4}}\tag{2}\end{equation}
\noindent measures its arc length. \textsc{Jacob} and \textsc{Johann Bernoulli} had shown\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Jac. Bernoulli}, Acta erudit. 1694, S. 276 and 336, Opera, Genevae 1744, S. 601 and 608; \textsc{Joh. Bernoulli}, Acta erudit. 1694, S. 394, Opera omnia, Lausannae 1742, I, S. 119.}
that the integral (2) also expresses the arc length of the lemniscate. \textsc{Gauss}, in [4.] and likewise in No. 51 of the \textit{diary},
first named the integral (2) after the elastica, but then crossed out the word \textit{elastica} and wrote \textit{lemniscate} above it.

The integrals in artt. [1.] and [3.] are to be taken between the limits 0 and 1 with respect to $p$, and between
0 and $\frac\pi2$ with respect to $x$. If we set (cf. art. [8.] and Werke III, S. 150)
\clearpage
\SourceLeaf{157}\ArithmeticHead{150}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[\int_0^1\frac{dp}{\sqrt{1-p^4}}=A,\qquad\int_0^1\frac{p^2dp}{\sqrt{1-p^4}}=B,\]
\noindent then according to \textsc{Euler} (loc. cit. S. 106) we have
\begin{equation}AB=\frac\pi2.\tag{3}\end{equation}

The value $1{,}311031$ given in [1.] for $A$ is found in \textsc{Euler}\GaussNewcommand{\thefootnote}{*)}\footnote{Cf. the statement in \textsc{Gauss}, Werke III, S. 412 (from Scheda Aa, S. 3).},
loc. cit. S. 104; the value used in [3.] in the calculation of $2B$, namely $B=0{,}599061$, is found in the same work, S. 99.
The value given by \textsc{Gauss} in [1.] from \textsc{Stirling} shows that \textsc{Euler}'s value of $A$ is too small;
correspondingly, \textsc{Euler}'s value of $B$ is too large\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Stirling} gives, loc. cit. S. 57, $B=0{,}59907011\ 736779611$; cf. \textsc{Gauss}, Werke III, S. 150.}.
Next to \textsc{Fuss}'s value $1{,}198\pm$ in [3.] stands the »$=\frac\pi\varpi$«, which \textsc{Gauss} evidently
added only later (in different handwriting and ink); his notation
\[\varpi=2\int_0^1\frac{dp}{\sqrt{1-p^4}}\]
\noindent was introduced only later (see Werke III, S. 404\GaussNewcommand{\thefootnote}{***)}\footnote{Reproduction of a slip (Fh, box 50) that \textsc{Schering} (Werke III, S. 493) regarded as the earliest note on the theory of lemniscatic functions. Thus \textsc{Schering} seems to have known neither the \textit{Exercitat. mathem.} nor the \textsc{Leiste}. The latter is also apparent from \textsc{Schering}'s remark (Werke III, S. 496, lines 19--21); cf. further below, in section [III.], the notes printed from \textsc{Leiste}.}).
We call attention already at this point to the great significance that this number $\frac\pi\varpi$ has in the development of \textsc{Gauss}'s work on this subject.
The number $1{,}2453$ was also evidently written by \textsc{Gauss} next to [1.] at a later time; we shall learn its significance in section [II.].

We have also found the series appearing in art. [2.] in art. [6] of the \textit{Exercitat. mathem.} (S. 141 of this volume)
for the inverse of the integral (2); here it is derived directly from the series
\[x+\frac1{10}x^5+\frac1{24}x^9+\frac5{208}x^{13}+\ldots\]
\noindent for the integral (2), which also appears, e.g., in [6.]. For the addition and multiplication formulas
in [4.], the formula for $s\,4$, i.e., for the lemniscatic sine of four times the arc, at the end of [6.],
as well as for the series expansions in [6.], cf. the notes printed in Werke III, S. 404, 405, 406\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{In Werke III, S. 405, art. [3.], the denominator in the formula for $\cos\operatorname{lemn}2\varphi$ must read $1+2ss-s^4$ instead of $1+2ss+s^4$; cf. the formula above for the »cochord of twice the arc«.}.

The following should be noted concerning the notation. »Chord of an arc« means the inverse
of the integral (2), in which $z$ represents the arc length and $x$ the radius vector issuing from the double point — thus precisely the chord —
for the lemniscate. \textsc{Gauss} then changed the notation $s$ to sin in art. [6.]; later he writes
sl or sin lemn. for it. The »chord of the complement« is (cf. Werke III, S. 404) for
\clearpage
\SourceLeaf{158}\ArithmeticHead{151}{R}{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\LEMNISCATIC FUNCTIONS.}}
\[\int_0^1\frac{dx}{\sqrt{1-x^4}}-\int_0^x\frac{dx}{\sqrt{1-x^4}}\]
\noindent the corresponding chord; it is denoted by $c$, cos, later by cl or cos lemn.

The formulas for the »chord of the sum and difference« in [4.] are found in \textsc{Euler}, loc. cit. S. 111. In [7.]
$\varphi$ is the integral (2); in the last equation of this article the right-hand side must read
\[\varphi\frac{-mm+2m+1}{mm+2m-1}.\]

Expansions in cosines of multiples of the angle $\varphi$ for expressions of the form
$(1-2z\cos\varphi+z^2)^\nu$ or $(1-\alpha\cos\varphi)^\nu$ were first applied by \textsc{Euler}\GaussNewcommand{\thefootnote}{*)}\footnote{\textit{Pièce qui a remporté le prix de l’Académie des Sciences en 1748 sur les inégalités du mouvement de Saturne et de Jupiter} (Paris, 1749).}
in perturbation theory. \textsc{Gauss} certainly knew them from art. 279 of volume I of the
\textit{Institutiones calculi integralis}\GaussNewcommand{\thefootnote}{**)}\footnote{L. \textsc{Euleri} Opera omnia, Series I, vol. 11, S. 165 ff.}.
The series expansions for the coefficients $a$ and $b$ in [8.] are obtained directly by the method set out by \textsc{Euler} in the passage cited;
the integral representation of $a$ and $b$ was probably obtained by \textsc{Gauss} through a comparison of the series he had found with those that \textsc{Euler}, in the treatise
on the elastica, gave for the integrals $A$ and $B$\GaussNewcommand{\thefootnote}{***)}\footnote{L. \textsc{Euleri} Opera omnia, Series I, vol. 21, S. 98; in \textsc{Euler} one has: $A=c$, $B=a$.};
the numerical value that \textsc{Gauss} gives for $\frac{2A}\pi$ is also found in this treatise by \textsc{Euler} (loc. cit. S. 104).
That \textsc{Gauss} should already at that time have applied \textsc{d’Alembert}'s method of termwise integration between the limits 0 and $2\pi$
in order to find the integral representation of the coefficients seems unlikely. Cf. also the excerpts from Scheda Ac further below
under \textit{On the Theory of the Arithmetic-Geometric Mean}, section [IV.], art. [2.], and Werke III, S. 128.

The composition of artt. [1.]—[7.] may be assigned to the first days of January 1797; [8.] should probably be dated somewhat later,
but in any case before 19 March of the same year (cf. the remarks on [II.]).
\par\noindent\hfill\textsc{Schlesinger}.\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{159}\NoSourceHead
\SourceGroup{II}
\begin{center}\bfseries [DOUBLE PERIODICITY, PRODUCT REPRESENTATION AND SERIES-\\EXPANSIONS OF THE NUMERATOR AND DENOMINATOR.]\end{center}
\HistoricCitation{[Entries in \textsc{Leiste}.]}
\NumberedItem{1}
\noindent{\small [S. 39]}
\[\int\frac{dx}{\surd(1-x^3)}\]
{\small\[
\frac{x\left(1-\frac{x^6}{729u^6}\right)\left(1-\frac{x^6}{729.2^6.u^6}\right)\left(1-\frac{x^6}{729.3^6.u^6}\right)\ldots}
{\left(1-\frac{x^3}{2^3.u^3}\right)\left(1-\frac{x^3}{5^3.u^3}\right)\left(1-\frac{x^3}{8^3.u^3}\right)\ldots\left(1+\frac{x^3}{u^3}\right)\left(1+\frac{x^3}{4^3.u^3}\right)\ldots}
\]}
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{rl}
1+\dfrac1{4^3}+\dfrac1{7^3}+\dfrac1{10^3}+\ldots={}&1{,}01\\
\dfrac1{2^3}+\dfrac1{5^3}+\dfrac1{8^3}+\dfrac1{11^3}+\ldots={}&0{,}13\\\cline{2-2}
&0{,}8
\end{array}\]
\[\frac{1{,}766^3}{6}=0{,}9\]
\[{}^3\!\surd(1-x^3)=
\frac{\left(1-\frac{x^3}{u^3}\right)\left(1-\frac1{4^3}\frac{x^3}{u^3}\right)\ldots\left(1+\frac1{2^3}\frac{x^3}{u^3}\right)\ldots}
{\left(1-\frac1{2^3}\frac{x^3}{u^3}\right)\ldots\left(1+\frac{x^3}{u^3}\right)\ldots}.
\]
\clearpage
\SourceLeaf{160}\fancyhead{}\fancyhead[R]{\small153}\fancyhead[C]{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\ LEMNISCATIC FUNCTIONS.\quad II.}}
\NumberedItem{2}
\noindent{\small [S. 62]}
\par\indent Chord o[f] \(x=\)
\[x\left(1+\frac{x^4}{\Pi^4}\right)\left(1+\frac{x^4}{16\Pi^4}\right)\left(1+\frac{x^4}{81\Pi^4}\right)\ldots\]
\[\left(1-\frac{x^4}{\Pi^4}\right)\left(1-\frac{x^4}{16\Pi^4}\right)\ldots\]
{\small\[\times\text{Prod. ex}\left(1-\frac{2(m^4-6m^2n^2+n^4)}{(mm+nn)^4}\left(\frac{x}{\Pi}\right)^4+\frac1{(mm+nn)^4}\frac{x^8}{\Pi^8}\right)\]}
\begin{center}taking for \(m,n\) all unequal integers\end{center}
\[{}:\left(1+\frac{4x^4}{\Pi^4}\right)\left(1+\frac{4x^4}{81\Pi^4}\right)\left(1+\frac{4x^4}{625\Pi^4}\right)\ldots\]
{\small\[\times\text{Pr. ex}\left(1-\frac{2(m^4-6m^2n^2+n^4)}{(mm+nn)^4}\left(\frac{2x}{\Pi}\right)^4+\frac1{(mm+nn)^4}\left(\frac{2x}{\Pi}\right)^8\right)\]}
\begin{center}taking for \(m,n\) all unequal odd numbers\end{center}
\NumberedItem{3}
\noindent{\small [S. 63--64]}
\GaussNewcommand{\thefootnote}{*)}
\[\sin x=x\frac{1-\frac1{60}x^4-\frac1{10080}x^8+\frac1{10080.11700}x^{12}\ldots}
{1+\frac1{12}x^4-\frac1{10080}x^8+\frac1{1296000}x^{12}\ldots}\left[=\frac{Mx}{Nx}\text{\footnotemark}\right]\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The coefficients of \(x^{12}\) are incorrect; they should read \(\dfrac{23}{259459200}\) in the numerator and \(\dfrac{17}{19958400}\) in the denominator.]}
\noindent With the numerator set \(=y\), one will have
\[x=y+\frac1{60}y^5-\frac{13}{10080}y^9+\ldots\]
\noindent Calculation using this formula for \(22^0\frac12\)
\[1{,}311028777=\Pi\left[=\int_0^1\frac{dp}{\surd(1-p^4)}\right]\]
\vfill\noindent X1.\hfill20\par
\clearpage
\SourceLeaf{161}\ArithmeticHead{154}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent\begin{minipage}[t]{.30\linewidth}
\[\GaussNewcommand{\arraystretch}{1.9}\begin{array}{lr}
\Pi^4&2{,}954160\\\Pi^5&3{,}873119\\\Pi^8&8{,}72\\\Pi^9&11{,}43
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.65\linewidth}
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}311028&[=\Pi]\\
-&64552&\left[=\frac1{60}\Pi^5\right]\\
-&1134&\left[=\frac1{10080}\Pi^9\right]\\\cline{1-2}
&1{,}245342&[=M\Pi]
\end{array}\]
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rl}
1{,}2461884376&\left[=1+\frac{\Pi^4}{12}\right]\\
8658392&\left[=\frac1{10080}\Pi^8\right]\\\cline{1-1}
1{,}2453225984&\\
21961&{}^{[*)]}\\\cline{1-1}
1{,}24534456&[=N\Pi]
\end{array}\]
\end{minipage}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The number is incorrect because the coefficient of \(x^{12}\) in the formula for \(\sin x\) is erroneous.]}
\NumberedItem{4}
\noindent{\small [S. 86]}
\[1[\varphi]-\frac1{10}[\varphi^5]+\frac1{120}[\varphi^9]-\frac{11}{15600}[\varphi^{13}]+\frac{211}{3536000}[\varphi^{17}]-\text{etc.}\]
\[\begin{aligned}
\sin(t+u\surd-1)&=\frac{\sin t\cos u\surd-1+\sin u\surd-1.\cos t}{1-\sin u\surd-1.\cos u\surd-1.\cos t\sin t}\\[6pt]
&=\frac{\sin t+\cos t\sin u\cos u.\surd-1}{\cos u-\cos t\sin u\sin t.\surd-1}.
\end{aligned}\]
\NumberedItem{5}
\noindent{\small [S. 88]}
\[\begin{gathered}
0;\qquad\pm\Pi;\qquad2\Pi;\qquad3\Pi;\qquad4\Pi\quad\text{etc.}\\
0\pm\Pi\surd-1;\qquad\pm\Pi\pm\Pi\surd-1\quad\text{etc.}\\
0\pm2\Pi\surd-1;\qquad\pm\Pi\pm2\Pi\surd-1\quad\text{etc. etc.}
\end{gathered}\]
\[\left(1-\frac{x^4}{\Pi^4}\right)\left(1-\frac{x^4}{16\Pi^4}\right)\left(1-\frac{x^4}{81\Pi^4}\right)\ldots\]
\clearpage
\SourceLeaf{162}\fancyhead{}\fancyhead[R]{\small155}\fancyhead[C]{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\ LEMNISCATIC FUNCTIONS.\quad II.}}
\[\begin{array}{r|rcr|l}
&0&&0&\\\Pi\pm&1&\pm&1&\surd-1\\&2&&2&\\&3&&3&\\&4&&4&\\&5&&5&
\end{array}\]
\[\Sigma\frac1{\rho^4}=2\left(\frac11+\frac1{16}+\frac1{81}+\text{etc.}\right)\]
\[\Sigma\frac{m^4-6m^2n^2+n^4}{(mm+nn)^4}.\]
\NumberedItem{6}
\noindent{\small [S. 89]}
\[\begin{aligned}
\cos(t+u\surd-1)&=\frac{\frac{\cos t}{\cos u}-\sin t\sin u\surd-1}{1+\frac{\cos t}{\cos u}\sin t\sin u\surd-1}\\[6pt]
&=\frac{\cos t-\sin t\cos u\sin u\surd-1}{\cos u-\sin u\cos t\sin t\surd-1}.
\end{aligned}\]
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{c|c@{\quad}l}
\text{Thus the }\cos=0\text{ for}&=\infty\text{ for}&\\
t=(2k+1)R&u=(2k+1)R&\\u=2kR&t=2kR&,[R=90^0=\Pi].
\end{array}\]
\[\begin{aligned}
\cos u={}&\frac{\left(1-\frac{4xx}{\Pi\Pi}\right)\left(1-\frac{4xx}{9\Pi\Pi}\right)\left(1-\frac{4xx}{25\Pi\Pi}\right)\ldots}
{\left(1+\frac{4xx}{\Pi\Pi}\right)\left(1+\frac{4xx}{9\Pi\Pi}\right)\left(1+\frac{4xx}{25\Pi\Pi}\right)\ldots}\\[9pt]
&\times\left(\frac{1-\frac{2(mm-nn)}{(mm+nn)^2}\frac{xx}{\Pi\Pi}+\frac{x^4}{(mm+nn)^2\Pi^4}}
{1+\frac{2(mm+nn)}{(mm+nn)^2}\frac{xx}{\Pi\Pi}+\frac{x^4}{(mm+nn)^2\Pi^4}}\right)
\end{aligned}\]
\begin{center}Taking for\end{center}
\[\left\{\begin{array}{c}m\\n\end{array}\right\}\text{ all }
\left\{\begin{array}{l}\text{odd}\\\text{even}\end{array}\text{ values}\right\}\]
\[1-xx+\tfrac12x^4-\tfrac3{10}x^6\ldots\quad[=\cos\text{ lemn }x]\]
\vfill\hfill\(20^*\)\par
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{163}\ArithmeticHead{156}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[\frac{16}{\Pi^4}(1{,}014678)+\Sigma\frac{m^4-6m^2n^2+n^4}{(mm+nn)^4}\]
\[\frac{1-\frac12xx-\frac1{24}x^4-\frac1{240}x^6\ldots}{1+\frac12xx-\frac1{24}x^4+\frac1{240}x^6\ldots}
\left[=\cos\text{ lemn }x=\frac{\mu x}{\nu x}\right].\]
\NumberedItem{7}
\noindent{\small [S. 66]}
\par\indent\textls[120]{Numerator} for \(\sin90^0\)\quad
\(\left[90^0\text{ heisst }\dfrac{360^0}{4},\text{ also }=\int_0^1\dfrac{dp}{\surd(1-p^4)}=\Pi\right]\)
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}31102878&[=\Pi]\\
-&6455202&\left[=\frac1{60}\Pi^5\right]\\
-&113514&\left[=\frac1{10080}\Pi^9\right]\\\cline{1-2}
&1{,}24534162&\\
+&300&\\\cline{1-2}
&1{,}24534462&[=M\Pi]
\end{array}\]
\noindent\textls[120]{Denominator}
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}2461884&\left[=1+\frac{\Pi^4}{12}\right]\\
-&86583&\left[=\frac1{10080}\Pi^8\right]\\\cline{1-2}
&1{,}24532257&\\
+&2196&\\\cline{1-2}
&1{,}24534453&[=N\Pi]
\end{array}\]
\[\begin{array}{cccl}
\left(N\dfrac{1[\varphi]}{1+\surd-1}\right)^2&-&\left(M\dfrac{1[\varphi]}{1+\surd-1}\right)^2&=\mu[\varphi]\\
&+&&=\nu[\varphi]{}^{[*)]}
\end{array}\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the manuscript the letters \(m,n\) are used here; in accordance with art. [9.] we have used the symbols \(\mu,\nu\).]}
\[\left(N\frac{1[\varphi]}{1+\surd-1}\right)^4-\left(M\frac{1[\varphi]}{1+\surd-1}\right)^4=N(1+\surd-1)[\varphi].\]
\clearpage
\SourceLeaf{164}\fancyhead{}\fancyhead[R]{\small157}\fancyhead[C]{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\ LEMNISCATIC FUNCTIONS.\quad II.}}
\noindent Hence
\[N^4+M^4=N2[\varphi].\]
\NumberedItem{8}
\noindent{\small S. 67]}
\par\indent Let \(1{,}24\ldots=a[=M\Pi=N\Pi]\)
\[\GaussNewcommand{\arraystretch}{1.3}\begin{gathered}
N\varpi=2a^4{}^{[*)]}\\
N2\varpi=(2a^4)^4\\
N4\varpi=(2a^4)^{16}\\
N8\varpi=(2a^4)^{64}\\
\text{etc.}\\
N\lambda\varpi=(2a^4)^{\lambda\lambda}\\[6pt]
M2[\varphi]=2MN\surd(N^4-M^4)
\end{gathered}\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the manuscript the following formulas have, in place of \(\varpi\), the usual \(\Pi\), so that this letter would here denote twice the quantity it denotes above in art. [3.], S. 64 of \textsc{Leiste}; here, therefore, the notation later consistently used by \textsc{Gauss}
\[\varpi=2\int_0^1\frac{dp}{\sqrt{1-p^4}}\]
was employed.]}
\noindent{\small [S. 70]}
\[\GaussNewcommand{\arraystretch}{1.7}\begin{array}{rl}
[\nu^2=]MM+NN={}&1+1[\varphi^2]+\frac16[\varphi^4]-\frac1{30}[\varphi^6]+\frac{17}{2520}[\varphi^8]\ldots\\\hline
\nu={}&1+\frac12[\varphi^2]-\frac1{24}[\varphi^4]+\frac1{240}[\varphi^6]+\frac{17}{40320}[\varphi^8]\ldots
\end{array}\]
\[\begin{gathered}
N2[\varphi]=M^4+N^4\\
M2[\varphi]=2MN\mu\nu\\[5pt]
\mu\nu=N(1+\surd-1)[\varphi]\\[5pt]
\mu\mu=\frac{NN-MM}{NN+MM}\nu\nu
\end{gathered}\]
\[\begin{aligned}
\mu2[\varphi].\nu2[\varphi]&=M(1+\surd-1)[\varphi]^4+N(1+\surd-1)[\varphi]^4\\
&[=N2(1+\surd-1)\varphi].
\end{aligned}\]
\clearpage
\SourceLeaf{165}\ArithmeticHead{158}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent{\small [S. 71]}
\[\begin{aligned}
N4[\varphi]={}&M^{16}+4M^{12}N^4+6M^8N^8+4M^4N^{12}+N^{16}\\
&+16(N^8\nu^8-N^8\nu^6\mu^2-\nu^8N^6M^2).
\end{aligned}\]
\NumberedItem{9}
\noindent{\small [S. 71]}
\par\indent At \(45^0\left[=\frac{\varpi}{4}\right]\)\par
\noindent\begin{minipage}[t]{.52\linewidth}
\begin{center}Numerator of the sine\end{center}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rrl}
&0{,}65551439&\left[=\frac{\varpi}{4}\right]\\
-&201725&\\-&221&\\\cline{1-2}
&0{,}65349493&\left[=M\frac{\varpi}{4}\right]
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.43\linewidth}
\begin{center}Denominator of the sine\end{center}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rrl}
&1{,}01538678&\\-&338&\\\cline{1-2}
&1{,}01538340&\left[=N\frac{\varpi}{4}\right]
\end{array}\]
\end{minipage}
{\small\[\begin{array}{rl@{\qquad}rl}
\left[\log_{10}M\frac{\varpi}{4}=\right]&9{,}8152422&0{,}0066301&\left[=\log_{10}N\frac{\varpi}{4}\right]\\[10pt]
\left[4\log_{10}M\frac{\varpi}{4}=\right]&2609688&0{,}0265204&\left[=4\log_{10}N\frac{\varpi}{4}\right]
\end{array}\]}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rl}
\left[\left(M\frac{\varpi}{4}\right)^4=0{,}\right]&18237647\\
\left[\left(N\frac{\varpi}{4}\right)^4=\right]&1{,}06291846\\\cline{2-2}
\left[M\frac{\varpi}{2}=\right]&1{,}24534493,
\end{array}\]
\noindent which therefore confirms the \textls[120]{first} calculation above [see art. 3].
\[\Pi=1{,}245344\left[=M\frac{\varpi}{2}=N\frac{\varpi}{2}=a,\text{ siehe art. 8}\right]\]
\[\begin{array}{rl@{\qquad}rl}
l\Pi&0{,}0952896&&\\[8pt]
[4\log_{10}\Pi=]&0{,}3811584&2{,}40524&[=\Pi^4]\\[8pt]
&&4{,}81048&=N\varpi\ [=2\Pi^4]
\end{array}\]
\[\log\text{ hyp. dieser Zahl }=1{,}5708=\tfrac12\pi\text{ Circuli?}\]
\clearpage
\SourceLeaf{166}\fancyhead{}\fancyhead[R]{\small159}\fancyhead[C]{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\ LEMNISCATIC FUNCTIONS.\quad II.}}
\NumberedItem{10}
\noindent{\small [S. 72--73]}
{\small\[\GaussNewcommand{\arraystretch}{1.75}\begin{array}{rrrrl}
\log\text{ of the denom[inator]}={}&\frac1{12}x^4&-\frac1{10080}x^8&+\frac{17}{19958400}x^{12}&\ldots\\
&&-\frac1{288}x^8&+\frac1{120960}[x^{12}]&\ldots\\
&&&+\frac1{5184}[x^{12}]&\ldots\\\cline{2-5}
[\log N=]&\frac1{12}x^4&-\frac1{280}x^8&+\frac1{4950}x^{12}&-\frac1{78000}x^{16}\ldots
\end{array}\]}
\[\log\text{ Numeratoris}=\log x-\frac1{60}x^4-\frac1{4200}x^8-\frac1{321750}x^{12}-\frac1{19890000}x^{16}\ldots\]
\[d\log\sin=\frac{\surd(1-\sin^4)}{\sin}\,d\text{ arc}\]
\[s=\frac{\varphi}{1+\frac1{10}s^4\ldots}\]
\[s=\varphi-\left(\frac1{10}s^5+\frac1{24}s^9\ldots\right)\]
\[ls=l\varphi-\frac1{10}[\varphi^4]+\frac1{300}[\varphi^8]-\frac1{4875}[\varphi^{12}]\ldots\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{167}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[DIVISION OF THE LEMNISCATE.]}
\HistoricCitation{[Entries in \textsc{Leiste}.]}
\NumberedItem{1}
\noindent{\small [S. 69]}
\par\indent The division of the lemniscate into seven parts gives the equation:
\[16(1-x^4)\left(\begin{array}{rrrrr}1&-5&-5&+1&\\\hline1&+20&-26&+20&+1\end{array}\right)^2
=\left(\begin{array}{rrrrr}3&\ast&-6&\ast&-1\\\hline1&\ast&+6&\ast&-3\end{array}\right)^2.\]
\NumberedItem{2}
\noindent{\small [S. 87]}
\par\indent Let \(\sin\tfrac15kR=(k)\); then one will obtain the roots of the equation: \((0),\ \pm(4),\ \pm(2),\)
\par\medskip
\noindent\begin{minipage}{.55\linewidth}
\[\begin{gathered}
\frac{(0)+(5)(4)(1)\surd-1}{(1)-(0)(5)\ldots}\\[9pt]
\frac{(4)+(1)(4)(1)\surd-1}{(1)-(4)(4)(1)\surd-1}\\[9pt]
\frac{(2)-(3)(4)(1)\surd-1}{(1)+(2)(3)(4)\surd-1}
\end{gathered}\]
\end{minipage}\hfill\begin{minipage}{.4\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.65pt]
\draw (0,0) .. controls (-.7,.6) and (-1.45,.9) .. (-1.8,.35)
 .. controls (-2.3,-.45) and (-.9,-.8) .. (0,0)
 .. controls (.75,.6) and (1.6,.85) .. (1.85,.25)
 .. controls (2.15,-.5) and (.9,-.9) .. (0,0);
\draw (-1.03,.40)--(-.92,.69);
\draw (-1.56,-.62)--(-1.40,-.33);
\draw (1.39,.34)--(1.50,.63);
\draw (.88,-.66)--(1.02,-.37);
\end{tikzpicture}
\end{minipage}
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{lc|}
\pm1,\ \surd-1\left[\begin{array}{c}\frac{(0)}{(2)}\\(4)\end{array}\right|&
\dfrac{(4)}{(1)}.\dfrac{1+(1)(1)\surd-1}{1-(4)(4)\surd-1}\\[6pt]
&\dfrac{(2)}{(3)}\ \dfrac{1+(3)(3)\surd-1}{1-(2)(2)\surd-1}
\end{array}\]
\clearpage
\SourceLeaf{168}\fancyhead{}\fancyhead[R]{\small161}\fancyhead[C]{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\ LEMNISCATIC FUNCTIONS.\quad III.}}
\NumberedItem{3}
\noindent{\small [S. 90--91]}
\par\medskip
\begingroup\small\setlength{\arraycolsep}{3pt}
\noindent\begin{minipage}[b]{.38\linewidth}
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{rrl}
1&1{,}31102877&\left[=\frac{\varpi}{2}\right]\\
2&1{,}71879545&\\4&2{,}95416&\\5&3{,}87311&\\6&5{,}07777&\\8&8{,}72765&\\9&11{,}44320&\\10&15{,}00&
\end{array}\]
\end{minipage}\hfill\begin{minipage}[b]{.58\linewidth}
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{rrl}
\multicolumn{3}{l}{[\cos18^0]}\\
&0{,}965425785&[=\mu18^0]\\
&1{,}034180311&[=\nu18^0]\\[5pt]
\multicolumn{3}{l}{\sin36^0}\\
&0{,}524411511&\left[=\frac{\varpi}{5}\right]\\
-&661011&\\-&292&\\\cline{1-2}
&0{,}523750208&[=M36^0]\\
&1{,}006302208&\left[=1+\frac1{12}\left(\frac{\varpi}{5}\right)^4\right]\\
-&567&\\\cline{1-2}
&[1{,}006301641&=N36^0]
\end{array}\]
\end{minipage}
\endgroup
\[\begin{aligned}
[\sin]\,36^0&=\\[-2pt]
&\frac{0{,}523750208}{1{,}006301641}=0{,}5204703904.\\[12pt]
[\sin]\,72^0&=\cos18^0\\[-2pt]
&\frac{0{,}965425785}{1{,}034180311}=0{,}9335177577.
\end{aligned}\]
\NumberedItem{4}
\noindent{\small [S. 102]}
\par\indent The division of the lemniscate into 5 parts leads to this equation
\[\frac{9-36x^4+30x^8+12x^{12}+x^{16}}{1+12x^4+30x^8-36x^{12}+9x^{16}}=\frac{4(1-x^4)}{1+2x^4+x^8}\]
\[\left.\GaussNewcommand{\arraystretch}{1.35}\begin{array}{rrrrrrr}
9&-36&+30&+12&+1&&\\
&+18&-72&+60&+24&+2&\\
&&+9&-36&+30&+12&+1\\
-4&-48&-120&+144&-36&&\\
&+4&+48&+120&-144&+36&\\\hline
5&-62&-105&+300&-125&+50&+1
\end{array}\right\}=0.\]
\par\noindent{\small X1.}\hfill{\small21}
\clearpage
\SourceLeaf{169}\ArithmeticHead{162}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent[Roots of this equation of the 24th degree are \(\sin\text{ lemn }\frac{k\varpi}{5}\) for \(k=1,2,3,4\); the remaining ones are imaginary, thus:]
\begin{center}\textit{Determination of the imaginary roots.}\end{center}
\[\frac{\square}{\square}=\frac{4(1-x^4)}{\square},\]
\noindent[set \(x^4=y\); then one has]
\[(3-6y-yy)(1+y)=2(1+6y-3yy)\surd(1-y)\]
\[\begin{gathered}
S=\surd720-26\ [=12\surd5-26]\\[5pt]
\left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4+\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4\right]
\end{gathered}\]
{\small\[\begin{array}{rl}
349-156\surd5&\\
-9+\phantom{15}4\surd5&\\\cline{1-1}
340-152\surd5&\left[=\frac12\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4-\frac12\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]^2.
\end{array}\]}
\noindent Two roots of the above equation are
\[\begin{aligned}
&+0{,}0733810047\ \left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]\\
&+0{,}7594355\ \left[=\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4\right].
\end{aligned}\]
\NumberedItem{5}
\noindent{\small [S. 100--101]}
\par\indent Solution of the equation
\[5-62x-105xx+300x^3-125x^4+50x^5+x^6\ [=0^{*)}]\]
\noindent[A numerical calculation follows, apparently by the rule of false position].
\par\indent Thus a root
\[=0{,}07338100477\ \left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]\]
\noindent and consequently
\[\sin36^0=0{,}52047024\ [={}^4\!\surd0{,}073381].\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The \(x\) in this equation is the fourth power of the unknown denoted in the same way in art. [4.]; the equation thus has the roots \(\left(\sin\text{ lemn }\frac{k\varpi}{5}\right)^4\) for \(k=1,2,3,4\).]}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{170}\fancyhead{}\fancyhead[R]{\small163}\fancyhead[C]{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\ LEMNISCATIC FUNCTIONS.\quad III.}}
But from this a second root follows
\[=16\frac{(1-t)^2t}{(1+t)^2}\]
{\small\[\GaussNewcommand{\arraystretch}{1.4}\begin{array}{rrl}
l16={}&1{,}2041200&\\
lt={}&0{,}8655836-2&\begin{aligned}&[=\log_{10}0{,}073381\ldots\\&=\log_{10}(\sin\text{ lemn }36^0)^4]\end{aligned}\\
l(1-t)^2={}&0{,}9338025-1&\\
-l(1+t)^2={}&0{,}8769844-1&\\\cline{2-2}
&0{,}8804905-1&\begin{aligned}&[=\log_{10}]\ 0{,}7594348\\&[=\log_{10}(\sin\text{ lemn }72^0)^4].\end{aligned}
\end{array}\]}
\noindent Thus
\[l\sin72^0=0{,}9701226\]
\noindent and
\[\sin72^0=0{,}9335179.\]
\NumberedItem{6}
\HistoricCitation{[A slip of paper Fh Nr. 1, box 50.]}
\HistoricTitle{Calculations relating to the lemniscate.}
{\small\[\begin{gathered}
(\sin0{,}4)^4+(\sin0{,}8)^4=12\surd5-26\ [^{*)}]\\
=2(0{,}4164078649\quad9873817845\quad5042012387\quad65741)
\end{gathered}\]}
{\small\[\begin{gathered}
\bigl(\tfrac12(\sin0{,}8)^4-\tfrac12(\sin0{,}4)^4\bigr)^2=340-152\surd5\\
=0{,}1176674200\quad3196614580\quad5602352846\quad01228.
\end{gathered}\]}
\noindent From this, the root
\[\begin{array}{rrrr}
0{,}3430268503&0761971797&7310507555&85731\\
&&-0463415326&98758\\\cline{3-4}
&&6847092228&86973
\end{array}\]
\noindent Thus
\[(\sin0{,}4)^4=0{,}0733810146\quad9111846047\quad7731504831\quad80010\]
\noindent From this, the root
\[(\sin0{,}4)^2=0{,}2708893033\quad8999814497\quad30710\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\(\sin0{,}4\) and \(\sin0{,}8\) denote \(\sin\frac{4\varpi}{10}\) and \(\sin\frac{8\varpi}{10}\), i.e., they thus denote \(\sin\text{ lemn }\frac{2\varpi}{5}\) and \(\sin\text{ lemn }\frac{4\varpi}{5}\).]\par\medskip\noindent\hfill{\normalsize21\textsuperscript{*}}}
\clearpage
\SourceLeaf{171}\ArithmeticHead{164}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[(\sin0{,}8)^4=0{,}7594347153\quad0635789643\quad2352519994\quad51472\]
\noindent From this, the root
\[(\sin0{,}8)^2=0{,}8714555153\quad9155336074\quad646029.\]
\NumberedItem{7}
\HistoricCitation{[In \textit{Sammlung von Rechnungen usw.} Fh Nr. 2, box 50.]}
\HistoricTitle{Calculations concerning the lemniscate.}
\noindent\((\sin0{,}4)^4\) and \((\sin0{,}8)^4\) are roots of the equation[s]
\[\begin{aligned}
p^4+q^4&=\surd720-26\\
(pp+qq)^2&=14\surd5-30\\
(pp-qq)^2&=10\surd5-22\\
pp+qq&=5^{\frac14}(3-5^{\frac12})
\end{aligned}\]
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\ArithmeticHead{164}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{center}\small REMARKS ON SECTIONS [II.] AND [III.].\end{center}
\par\indent The integral appearing in [II.] [1.] and its inverse had initially been considered by \textsc{Gauss} alongside the lemniscatic integral, as diary entry Nr. 32 of 9. September 1796 and art. [5.] of the \textit{Exercitat. mathem.} show (see above, S. 140 of this volume). What is striking there as here is the use of the letter \(x\) in two senses, especially in the last formula of the article, where, moreover, \({}^3\!\surd(1-x^3)\) is a slip of the pen for \(\surd(1-x^3)\). The series that stand between the two quotients of infinite products point to an investigation of the convergence of the products; cf. also [II.] [5.].

In [II.] [2.] and [3.] the function \(\sin\text{ lemn }x\) appears as a quotient, in the one case of doubly infinite products, in the other of everywhere convergent power series. The \(\Pi\) occurring here as well as in [II.] [5.] and [6.] has the meaning
\[\Pi=\frac{\varpi}{2}=\int_0^1\frac{dp}{\sqrt{1-p^4}}.\]

In [II.] [5.] the zeros of the lemniscatic sine function are represented schematically; the series \(\sum\frac1{\rho^4}\) and
\[\sum\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}=\tfrac12\sum\left\{\frac1{(m+n\surd-1)^4}+\frac1{(m-n\surd-1)^4}\right\}\]
point here too (cf. [II.] [1.]) to investigations of convergence\footnote{In entry Nr. 61 of the \textit{diary} (19.--21. March 1797), an expression reminiscent of the latter series is connected with \(\Pi\).}.
\clearpage
\SourceLeaf{172}\fancyhead{}\fancyhead[R]{\small165}\fancyhead[C]{\scriptsize REMARKS ON SECTIONS II. AND III.}
[II.] [4.] also belongs in this context; here we find the power series for \(\sin\text{ lemn }x\) that has already been considered several times; then, however, the decomposition of the value of this function for a \textls[120]{complex argument} is given with the aid of the addition theorem and the formulas
\[\begin{aligned}
\sin\text{ lemn }u\surd-1&=\surd-1\sin\text{ lemn }u,\\
\cos\text{ lemn }u\surd-1&=\frac1{\cos\text{ lemn }u}
\end{aligned}\]
(cf. Werke III, S. 411). The analogous investigations for the lemniscatic cosine follow in [II.] [6.], arranged more clearly than those for the lemniscatic sine function.

The numerical calculations carried out in [II.] [3.] are repeated with greater precision in [II.] [7.]. In [II.] [7.] and [8.] the symbols used by \textsc{Gauss}, \(M,N,\mu,\nu\), denote the numerators and denominators of \(\sin\text{ lemn}\) and of \(\cos\text{ lemn}\), thus
\[\begin{aligned}
M&=x-\frac1{16}x^5-\frac1{10080}x^9+\frac{23}{259459200}x^{13}+\ldots,\\
N&=1+\frac1{12}x^4-\frac1{10080}x^8+\frac{17}{19958400}x^{12}+\ldots,\\
\mu&=1-\frac12x^2-\frac1{24}x^4-\frac1{240}x^6-\ldots,\\
\nu&=1+\frac12x^2-\frac1{24}x^4+\frac1{240}x^6-\ldots;
\end{aligned}\]
\textsc{Gauss} later denoted the same functions (cf. Werke III, S. 405, 406) by \(P,Q,p,q\); we shall encounter these notations again among the irregular (cf. S. 170, footnote) notes in Leiste further below in Section [IV.], art. [1.], [2.].

The series for \(\mu\) and \(\nu\) were also entered by \textsc{Gauss} with the notation \(p,q\) on the front flyleaf of volume I. of his copy of \textsc{Schulze}'s \textit{Tafeln}.

In [II.] [3.] and [7.] the value
\[a=M\frac{\varpi}{2}=N\frac{\varpi}{2}\]
is first calculated with the aid of the power series for \(M\) and \(N\). \textsc{Gauss} had also written this number (1,2453) to four decimal places on the cover of \textsc{Leiste} (see above, [I.] [1.], S. 145). In [II.] [7.] and [8.] the expressions for \(N2\varphi\) and \(M2\varphi\) in terms of \(M\varphi\) and \(N\varphi\) are then given, as is the representation of \(N\lambda\varpi\) for any positive integer \(\lambda\) as a power of \(a\). These results receive special mention in entry Nr. 63 of the \textit{diary}, dated 29. March. In [II.] [8.] the values \(M\frac{\varpi}{4}\) and \(N\frac{\varpi}{4}\) are then calculated, and with the aid of the formula for \(M2\varphi\) the value \(M\frac{\varpi}{2}\) calculated directly in [II.] [3.] is confirmed. The formula for \(N2\varphi\) then yields
\[N\varpi=2\left(M\frac{\varpi}{2}\right)^4,\]
and \textsc{Gauss} now finds by \textls[120]{numerical induction} the equation
\[N\varpi=e^{\frac{\pi}{2}}.\]
This result is described in the same entry Nr. 63 of the \textit{diary} as \textls[120]{most remarkable}.
\clearpage
\SourceLeaf{173}\ArithmeticHead{166}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
The relations given in [II.] [7.] and [8.] between the four functions \(M,N,\mu,\nu\) are also found in fuller form on S. 63 of notebook 16, Bb (begun in November 1801), printed in Werke III, S. 410, 411; the formulas of [II.] [10.] are worked out further in the notebook begun in May 1809 (19, Be), on S. 80, 81, printed in Werke III, S. 408.

In [III.] the notes in Leiste concerning the division of the lemniscate are assembled with two other notes\footnote{Although these have already been printed in Werke III, S. 421, art. [13.], the printed version is incomplete and distorted by incorrect interpretation of the symbols used by \textsc{Gauss}.\ClosingRule}, all of which, however, to judge by the manuscript, date from the same time. This time, moreover, is fixed with the greatest precision by diary entries Nr. 60 of 19. March and Nr. 62 of 21. March 1797.

In [III.] [1.] only the coefficients are indicated in the equation of degree 48 that yields the division into seven parts. The equation reads as follows according to a communication by letter from \textsc{K. Schwering}:
{\small\[16(1-x^4)\left(\frac{1-5x^4-5x^8+x^{12}}{1+20x^4-26x^8+20x^{12}+x^{16}}\right)^2=\left(\frac{3-6x^4-x^8}{1+6x^4-3x^8}\right)^2;\]}
\noindent it is obtained by substituting in
\[\begin{array}{l@{\qquad\qquad}c}(\ast)&(\sin\text{ lemn }4\varphi)^2=(\sin\text{ lemn }3\varphi)^2\end{array}\]
on both sides the expressions from Section [I.], artt. [4.] and [6.], in terms of \(x=\sin\text{ lemn }\varphi\), and then suppressing the factor \(x^2\). One then sees that to equation (\(\ast\)) there corresponds the condition
\[7\varphi=2(m+m'\surd-1)\varpi\]
for integers \(m,m'\).

In [III.] [2.] \(\sin\) again denotes \(\sin\text{ lemn}\), and \(R\) stands (as already in [II.] [6.]) for \(90^0\), and thus denotes \(\frac{\varpi}{2}\). The small figure also shows that this concerns the division of the lemniscate into five parts.

In [III.] [3.] the \textls[120]{transcendental determination} of the real roots of the division equation is then carried out. The small table on the left gives the powers of \(\frac{\varpi}{2}\); a smaller table of this kind had already appeared above in [II.] [3.], and a similar one, but calculated with much greater precision --- and thus certainly assembled later ---, is found on S. 3 of Scheda Aa (begun in July 1798), printed in Werke III, S. 413.

The artt. [4.] and [5.] of Section [III.] have been made intelligible by the insertions added by the editor. The »Determination of the imaginary roots« (S. 162) is dealt with in diary entry Nr. 60 of 19. March 1797; cf. also Section [III.], art. [2.]. The end of [4.], from »\(S=\surd720-26\)« onward, may have been entered somewhat later, perhaps after the discovery recorded in Nr. 63 of the diary that the division into five parts could be carried out \textls[120]{geometrically}, i.e., with straightedge and compass. For the \textls[120]{algebraic representation} of the roots is not found in \textsc{Leiste}, but only on the slips printed in [6.] and [7.].

The connection with the diary entries Nr. 60---Nr. 63 shows that notes assembled in Sections [II.] and [III.] record discoveries that were made between 19. and 29. March 1797.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{174}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[MISCELLANEOUS FORMULAS\\ ON THE THEORY OF LEMNISCATIC FUNCTIONS.]}
\HistoricCitation{[Entries in \textsc{Leiste}.]}
\NumberedItem{1}
\noindent [S. 26]
{\small\[\begin{aligned}
P.nx={}&nQ^{nn-1}P-\frac{n.nn-1.nn+6}{60}Q^{nn-5}P^5\\
&-\frac{n^6-13n^4+36nn+420n.nn-1}{10080}Q^{nn-9}P^9\ldots
\end{aligned}\]}
\[lP.nx=ln+lP+(nn-1)lQ-\frac{nn-1.nn+6}{60}\frac{P^4}{Q^4}\]
\[\left.\begin{aligned}
&-\frac{1-14+49+384-420}{10080}\\[5pt]
&-\frac{1+10+13-60+36}{7200}
\end{aligned}\right\}\frac{P^8}{Q^8}\ldots\]
\NumberedItem{2}
\noindent [S. 78]
\[\begin{gathered}
\frac{QdP-PdQ}{QQ}=\surd\left(1-\frac{P^4}{Q^4}\right)[dx]\\
Q\frac{dP}{dx}-P\frac{dQ}{dx}=pq\\
q\frac{dp}{dx}-p\frac{dq}{dx}=PQ
\end{gathered}\]
{\small\[(QP''-PQ'')(QP'-PQ')=2Q^3Q'-P^3P'=4Q^3Q'-4P^3P'\]}
\[\begin{array}{l@{\qquad\qquad}l}
(1)&\left\{\begin{aligned}
Q^2P''-PQQ''&=-2P^3\\
PPQ''-PQP''&=2Q^3
\end{aligned}\right.
\end{array}\]
\clearpage
\SourceLeaf{175}\ArithmeticHead{168}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[\begin{aligned}
P(P+Q)Q''-Q(P+Q)P''&=2(Q^3+P^3)\\
\mathrm{I}\ldots\ PQ''-QP''&=2QQ-2QP+2PP\\
\mathrm{II}\ldots\ QP''-PQ''&=2QQ+2QP+2PP
\end{aligned}\]
\NumberedItem{3}
\noindent [S. 90]
\[\frac{x-\frac1{60}x^5-\frac1{10080}x^9\ldots}{e^{\frac12\frac{xx}{\varpi\varpi}\pi}}\]
\NumberedItem{4}
\noindent [S. 92---93]
\[\begin{aligned}
\sin\text{ lemn }a={}&0{,}9550060\sin a\\
&-0{,}0430
\end{aligned}\]
\[\begin{aligned}
\sin\text{ lemn }a={}&0{,}95500599\sin a\\
&-0{,}04304950\sin3a\\
&+0{,}00186048\sin5a\\
&-0{,}00008040\sin7a\\
&+0{,}00000347\sin9a\\
&-0{,}00000015\sin11a\\
&+0{,}00000001\sin13a
\end{aligned}\]
\noindent With \(\sin\varphi^0=s\) and \(\varphi\) expressed in degrees, the arc whose lemniscatic sine \(=s\) will be, in degrees,
\[\begin{array}{r@{\;}l@{\qquad}l}
={}&\varphi^0&\\
+{}&4^0{,}933559\sin2\varphi&\left(\frac{90}{\pi}-\frac{90}{\varpi\varpi}\qquad0{,}0861\right.\\
+{}&0{,}317820\sin4\varphi&\\
&0{,}030313\sin6\varphi&\\
&0{,}003414\sin8\varphi&\\
&0{,}000422\sin10\varphi&\\
&0{,}000055\sin12\varphi&\\
&0{,}000007\sin14\varphi&\\
&0{,}000001\sin16\varphi&
\end{array}\]
\clearpage
\SourceLeaf{176}\fancyhead{}\fancyhead[R]{\small169}\fancyhead[C]{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\ LEMNISCATIC FUNCTIONS.\quad IV.}}
\[\int\frac{d\varphi}{\surd(\frac32-\frac12\cos2\varphi)}.\]
\NumberedItem{5}
\noindent [Verso of the title page]
\[\Pi=\frac{\pi\surd2}{4}\left\{1+\left(\frac12\right)^2\frac12+\left(\frac38\right)^2\frac14+\left(\frac5{16}\right)^2\frac18+\ldots\right\}\]
\[\frac{d\varphi}{\surd(\frac32-\frac12c)}\left[=\surd\frac23\right]\frac{d\varphi}{\surd(1-\frac13c)}\]
\[\left[\frac1{\surd(1-\frac13c)}=\right]1+\frac12.\frac13c+\frac12.\frac34.\frac19cc+\ldots\]
{\small\[\left[\surd\frac32.\frac{\varpi}{\pi}=\right]1+\frac12.\frac12.\frac34.\frac19+\frac12.\frac12.\frac34.\frac34.\frac56.\frac78.\frac1{81}+\ldots\]}
\[\GaussNewcommand{\arraystretch}{1.15}\begin{array}{r@{}r@{\quad}l}
&[0{,}]816496580927726&[=\surd\frac23]\\
&17010345435994&\\
&1033614740034&\\
&78956681530&\\\cline{1-2}
&834619497785284&\\
&6682531640&\\
&599571589&\\
&55862862&\\
&5344024&\\
&521297&\\
&51583&\\
&5169&\\
&523&\\
&53&\\
&6&\\\cline{1-2}
\left[\frac{\varpi}{\pi}=\right]\quad&0{,}834626841674030&
\end{array}\]
\par\vfill\noindent X1.\hfill22
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{177}\ArithmeticHead{170}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{6}
\HistoricCitation{[Slip in Fh Nr. 2, box 50.]}
\par\indent On setting \(\sin\text{ lemn }\varphi=\sin\text{ circ. }\chi\), one will have
\[\begin{array}{r@{\;}r@{\;}l}
\chi=\frac{\pi}{\varpi}\varphi-{}&0{,}086266&\sin2\varphi\\
+{}&1866&\sin4\varphi\\
-{}&53&\sin6\varphi\\
+{}&2&\sin8\varphi
\end{array}\]
\noindent [On the verso]
\[Px=\frac{x-\frac1{60}x^5-\frac1{10080}x^9\ldots}{e^{\frac12\frac{xx}{\varpi\varpi}\pi}}\]
\[Q(1+\surd-1)\pi=4e^{\frac12\varpi}.\]
\begin{center}\small REMARKS.\end{center}
\GaussNewcommand{\thefootnote}{*)}
\par\indent The notes in Leiste reproduced in artt. [1.] through [5.] are classed as \textls[120]{irregular}\footnote{Whereas the notes in Leiste reproduced in sections [I.], [II.], [III.] were made in consecutive order and correspond to the diary entries of the year 1797, the notes collected in this section [IV.] were entered in spaces left blank on interleaves on which \textsc{Gauss} had previously written notes on other subjects. In the text and in what follows we refer to such notes in Leiste as \textls[120]{irregular}. Cf. article 2 of the essay »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.}.
In [1.], [2.], \(P,Q\) are the numerator and denominator, formerly denoted by \(M,N\), of the lemniscatic sine; \textsc{Gauss} also used these designations on the slip printed in Werke III, S. 404---406, art. [1.]---[4.], and much later in notebooks 16, Bb and 19, Be (see Werke III, S. 408---412). For the formulas in [1.], compare Werke III, S. 411, 412; in the coefficients of \(\frac{P^8}{Q^8}\) the powers of \(n\) are to be supplied in the numerators. The note [3.] appears irregular even in its outward form, owing to the symbol \(\varpi\) for the lemniscatic half-period; the quotient written down is the function that, from July 1798 onward, was consistently denoted in Scheda Aa\GaussNewcommand{\thefootnote}{**)}\footnote{Scheda Aa was begun in July 1798; its contents are connected with diary entries Nr. 92, 94, 95 (July---October 1798). It was probably completed in October 1798, for Scheda Ab begins in November 1798.} (see Werke III, S. 416 ff.) by \(P\), for which the property
\[P(\varpi+x)=-P(x)\]
\clearpage
\SourceLeaf{178}\fancyhead{}\fancyhead[R]{\small171}\fancyhead[C]{\scriptsize\shortstack{EARLIEST INVESTIGATIONS ON\\ LEMNISCATIC FUNCTIONS.\quad IV.}}
\noindent holds and which can be characterized as \textsc{Jacobi}'s theta function \(H(x)\)\GaussNewcommand{\thefootnote}{*)}\footnote{Cf., for example, \textsc{Jacobi}'s Werke I, S. 224.} for the lemniscatic case, whereas the functions \(M,N\) correspond to \textsc{Weierstrass}'s Al-functions\GaussNewcommand{\thefootnote}{**)}\footnote{Cf. \textsc{Weierstrass}'s Werke I, S. 6.\ClosingRule}. The same quotient is also found on the slip printed in [6.]. The series expansions occurring there and in [4.], in sines of multiples of an angle, point to diary entry Nr. 91 b of July 1798. The number appearing in [4.] in the first expression for \(\sin\text{ lemn }a\) as the coefficient of \(\sin a\) was originally also written in the same form (with 60 in the 6th and 7th decimal places) in the \textit{diary}; the expansion that then follows in [4.] is much more complete and more accurate in the 7th and 8th decimal places than that in the \textit{diary}, so it is in any case later, \textls[120]{and this entire group of notes is thereby dated to July 1798, shortly before the beginning of Scheda, Aa.}

The integral written down at the end of [4.] establishes the connection with note [5.], which contains a more skillful and more precise execution of the calculation begun in [I.] [8.] (above, S. 149 of this volume). In [5.], \(\Pi\) again denotes the quarter-period
\[\Pi=\int_0^1\frac{dp}{\sqrt{1-p^4}}=\frac{\varpi}{2};\]
if one sets \(p=\sqrt{1-\xi^2}\) in this integral, one obtains the form
\[\Pi=\frac1{\sqrt2}\int_0^1\frac{d\xi}{\sqrt{(1-\xi^2)(1-\frac12\xi^2)}},\]
from which the first series given in [5.] for \(\Pi\) follows. The series for
\[\sqrt{\frac32}.\frac{\varpi}{\pi}=\sqrt6\frac{1{,}3110\ldots}{3{,}1415\ldots}\]
is also found in diary entry Nr. 91 a (July 1798). The numerical calculation carried out with the aid of this series yields a value for \(\frac{\varpi}{\pi}\) that is indeed much more accurate than the one given in [I.] [8.], but on S. 24 of Scheda Aa an even more accurate value is calculated (for the digit 3 in the fourteenth decimal place is followed by the further digits 164), so that the calculation given here is the earlier one. Thus [5.] too is dated to July 1798, although the possibility still remains open that the first series for \(\Pi\) was written down before the other notes, at a time when \textsc{Gauss} still used \(\Pi\) and not \(\frac{\varpi}{2}\) as the symbol for the quarter-period.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{179}\NoSourceHead
\HistoricTitle{ON THE THEORY\\ OF THE ARITHMETIC-GEOMETRIC MEAN.}
\SourceGroup{I}
\HistoricTitle{A [SPECIME]N OF THE MEAN TERM, IF ONE MAY USE THE NAME\\ ARITHMETIC-GEOMETRIC.}
\HistoricCitation{[Slip in Ff, box 46a.]}
\NumberedItem{1}
\begin{center}Modulus of \(2=0{,}82781\)\end{center}
\[ly=\int u dz\]
\[u=1+z-\frac12zz+\frac14z^3-\frac1{16}z^4\ldots\]
{\small\begin{equation}\tag*{[1]}
\left\{\begin{aligned}
\mathrm{Tm.}(1+x)&=1+z\\
&=1+\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\frac{31}{2048}x^5\\
&\phantom{=1}{}-\frac{195}{16384}x^6+\frac{305}{32768}x^7\ldots
\end{aligned}\right.
\end{equation}}
\begin{equation}\tag*{[2]}\begin{aligned}
1+x={}&1+2z+\frac12zz-\frac14z^3+\frac3{16}z^4-\frac5{32}z^5\\
&+\frac{23}{256}z^6-\frac5{128}z^7\ldots
\end{aligned}\end{equation}
\begin{equation}\tag*{[3]}\begin{gathered}
\text{Base whose modulus is }u,\ =1+u+\frac{uu}{4}\;\ast+\frac{u^4}{448}-\frac{u^5}{2240}\ldots
\end{gathered}\end{equation}
\begin{equation}\tag*{[4]}
\left\{\begin{gathered}
\text{Square whose side is equal}\\
\text{to the other part of this series after 1}\\
=uu+\frac{u^3}{1.2}+\frac{u^4}{1.2.8}+\frac{u^5}{1.2.8.14}+\frac{u^6}{2.8.14.20}\ldots
\end{gathered}\right.
\end{equation}
\clearpage
\SourceLeaf{180}\fancyhead{}\fancyhead[R]{\small173}\fancyhead[C]{\scriptsize A SPECIMEN OF THE ARITHMETIC-GEOMETRIC MEAN TERM.}
\noindent But if we suppose that the law evident in th[is series] is true, the former or the root \(=\)
\[u+\frac{uu}{4}\;\ast+\frac{u^4}{448}-\frac{u^5}{2240}+\frac{24}{23296}u^6\ldots\]
\NumberedItem{2}
\noindent Let, for example, \(u=0{,}1\) and let [us] use that series for the calculation
\[\text{Quant. (cuius mod. }=u)=1+\surd\left(uu+\tfrac12u^3+\tfrac1{16}u^4+\ldots\right)\]
\[\GaussNewcommand{\arraystretch}{1.1}\begin{array}{r@{\;}l}
\multicolumn{1}{l}{0{,}01}&\\
\multicolumn{1}{l}{0{,}0005}&\\
\multicolumn{1}{l}{0{,}00000625}&\\
.\quad.\quad.\quad.\quad44642857142857&\\
223214285714&\\
858516484&\\
2682864&\\
7060&\\
16&\\\cline{1-1}
0{,}010506294866932634995&\text{[*)]}
\end{array}\]
\[\varepsilon^{\ast0{,}1\ast}=1{,}1024994\;\text{[**)]}\]
\[\surd(\varepsilon^{\ast t\ast})=1+\frac12t\;\ast\;\ast+\frac1{896}t^4-\frac1{1280}t^5-\frac9{17920}t^6-\ldots\]
\[\begin{gathered}
\lambda(1+z)\text{ more or less }\surd(1+z)-2\\
=z-\frac14zz+\frac18z^3-\frac9{112}z^4+\frac{131}{2240}z^5\ldots
\end{gathered}\]
\[\varepsilon=2{,}251877,\quad\varepsilon^{-1}=0{,}2528383,\quad1:\varepsilon^{-1}=3{,}955096\]
\[\lambda(1+z)=z-\frac14zz+\frac18z^3\;\ast.\]
\ClosingRule
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the manuscript the penultimate digit reads 8 instead of 9.]}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In the manuscript this number reads, 1,01024994.]}
\clearpage
\SourceLeaf{181}\ArithmeticHead{174}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\HistoricCitation{[From Scheda Ab, Exercitationes atque Schedae analyticae, 1798 Nov., S. 20ff.]}
\NumberedItem{3}
\noindent [S. 20]
\[\begin{aligned}
1{,}1892071150027&\quad[=\sqrt{1.\sqrt2}]\\
1{,}4142135623730&\quad[=\sqrt2].
\end{aligned}\]
\ClosingRule
\noindent [S. 21]
\[l(1+x)=x-\frac14xx+\frac18x^3-\frac9{112}x^4\ldots\]
{\footnotesize\begin{equation}\tag*{[5]}
\left\{\begin{aligned}
&\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}\quad x^4+\ldots[=\mathrm{Tm.}(1+x)-1]\\[5pt]
&-\frac1{16}x^2+\frac1{64}[x^3]-\frac9{1024}\quad[x^4+\ldots=-\tfrac14(\mathrm{Tm.}(1+x)-1)^2]\\[5pt]
&\hspace{4em}+\frac1{64}[x^3]-\frac3{512}\quad[x^4+\ldots=\tfrac18(\mathrm{Tm.}(1+x)-1)^3]\\[5pt]
&\hspace{8em}-\frac1{16}\quad[.\tfrac9{112}x^4+\ldots=-\tfrac9{112}(\mathrm{Tm.}(1+x)-1)^4]
\end{aligned}\right.
\end{equation}}
\begin{equation}\tag*{[6]}l(1+x)=x-\frac14xx+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots\end{equation}
{\small\begin{equation}\tag*{[7]}
\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\frac{31}{2048}x^5+\ldots[=\mathrm{Tm.}(1+x)-1]
\end{equation}}
\ClosingRule
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{r@{\quad}l}
0{,}19814&[=\mathrm{Tm.}\sqrt2-1]\\
-\quad981&\\\cline{1-1}
18833&\\
+\quad97&\\\cline{1-1}
18931&\\
12&\\
18921&
\end{array}\]
\clearpage
\SourceLeaf{182}\fancyhead{}\fancyhead[R]{\small175}\fancyhead[C]{\scriptsize A SPECIMEN OF THE ARITHMETIC-GEOMETRIC MEAN TERM.}
\NumberedItem{4}
{\footnotesize\begin{equation}\tag*{[8]}
\left\{\begin{aligned}
&1+x-\frac14xx+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5[+\ldots=1+l(1+x)]\\[5pt]
&\quad+\frac14x^2-\frac18x^3+\frac5{64}[x^4]-\frac{25}{448}\quad[x^5+\ldots=\tfrac14l(1+x)^2]\\[5pt]
&\hspace{8em}+\frac1{448}x^4-\frac1{448}\quad[x^5+\ldots=\tfrac1{448}l(1+x)^4]\\[5pt]
&\hspace{12em}-\frac1{2240}\quad[x^5+\ldots=\tfrac{-1}{2240}l(1+x)^5]
\end{aligned}\right.
\end{equation}}
\ClosingRule
{\footnotesize\begin{equation}\tag*{[9]}
\left\{\begin{aligned}
&x-\frac12xx+\frac13x^3-\frac14x^4+\frac15\quad[x^5-\ldots=\log(1+x)]\\[5pt]
&\quad+\frac14xx-\frac13x^3+\frac{11}{48}x^4-\frac5{24}\quad[x^5+\ldots=\tfrac14\log(1+x)^2]\\[5pt]
&\hspace{5em}+\frac1{24}x^3-\frac1{16}x^4+\frac7{96}\quad[x^5-\ldots=\tfrac1{24}\log(1+x)^3]\\[5pt]
&\hspace{9em}+\frac1{336}x^4-\frac1{168}\quad[x^5+\ldots=\tfrac1{336}\log(1+x)^4]\\[5pt]
&\hspace{13em}-\frac1{6720}\quad[x^5+\ldots=\tfrac{-1}{6720}\log(1+x)^5]
\end{aligned}\right.
\end{equation}}
\ClosingRule
\noindent [S. 23]
\[\begin{aligned}
u&=\tfrac14z^3-\tfrac12z^u\\
&+\tfrac12z^3
\end{aligned}\]
\begin{equation}\tag*{[10]}\begin{aligned}
\relax[\mathrm{Tm.}(1+2y)-1=]z={}&y-\tfrac14y^2+\tfrac14y^3-\tfrac{21}{64}y^4\\
&+\tfrac{31}{64}y^5-\tfrac{195}{256}y^6+\tfrac{305}{256}y^7\text{ etc.}
\end{aligned}\end{equation}
\begin{equation}\tag*{[11]}y=z+\tfrac14z^2-\tfrac18z^3+\tfrac3{32}z^4-\tfrac5{64}[z^5+\ldots].\end{equation}
\NumberedItem{5}
\noindent [S. 25]
\begin{equation}\tag*{[12]}y=2z+\tfrac12zz-\tfrac14z^3+\tfrac3{16}z^4-\tfrac5{32}z^5+\tfrac{23}{256}z^6+\ldots\end{equation}
\begin{equation}\tag*{[13]}2\varphi z=\varphi(2z+\tfrac12zz-\tfrac14z^3\text{ etc.}).\end{equation}
\ClosingRule
\clearpage
\SourceLeaf{183}\ArithmeticHead{176}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent [S. 26]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{r@{\quad}l@{\qquad}l}
&2&1\\
&1{,}5&1{,}41421356\ [=\surd2]\\
{}[\tfrac12(1{,}5+\surd2)=]&1{,}45710678&
\end{array}\]
\[\partial\frac1M=\frac{\partial M}{M^2},\quad M\frac{1+x}{2\surd x},\quad M'\frac{1+x}{2\surd x}.\]
\ClosingRule
\noindent [S. 38]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{r@{\;}r@{\quad}l}
M\frac12\quad&[0{,}]7283955&\\
&[0{,}]86419775&[=\tfrac12(1+0{,}7283955)]\\
&[0{,}]85346079&[=\surd0{,}7283955]\\
&85882927&[=\tfrac12(0{,}86419775+0{,}85346079)]\\
&1260&\\[5pt]
M^2\frac12={}&0{,}85882094&[=M(M\tfrac12)]\\
&0{,}92941047&[=\tfrac12(1+0{,}85882094)]\\
&672597&\\\cline{2-2}
&92806822&\\
&6718&\\[10pt]
M^4\frac12={}&0{,}9280677&
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{184}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[SERIES EXPANSIONS AND RELATIONS\\ TO THE CIRCUMFERENCE OF THE ELLIPSE.]}
\HistoricCitation{[Entries in \textsc{Leiste}.]}
\NumberedItem{1}
\noindent [S. 25]
\begin{equation}\tag*{[1]}1-\frac{1.1}{2.2}BB-\frac{1.1.1.3}{2.2.4.4}B^4-\text{ etc.}\end{equation}
\begin{equation}\tag*{[2]}B+\frac14B^3+\frac9{64}B^5\ldots=4z+8z^5\end{equation}
\begin{equation}\tag*{[3]}B=4z-16z^3-376z^5\end{equation}
\begin{equation}\tag*{[4]}\text{Circumf.}=1-4z^2+20z^4+800z^6\end{equation}
\ClosingRule
\noindent [S. 26]
\begin{equation}\tag*{[5]}\begin{gathered}
\text{Circumference of the ellipse}\\
=1-\frac{1.1}{2.2}BB-\frac{1.1.1.3}{2.2.4.4}B^4\text{ etc.}
\end{gathered}\end{equation}
\begin{equation}\tag*{[6]}B+\frac14B^3+\frac14.\frac9{16}B^5\ldots=(2z^{\frac12}+2z^{\frac92}+\text{etc.})^2=rr\end{equation}
\begin{equation}\tag*{[7]}=\frac{2bbrdr}{BBdB}-\frac{rr}{B^3}\end{equation}
\begin{equation}\tag*{[8]}\frac{2Bbbrdr-rrdB}{B^3dB}=C\frac{r^4bbxdp}{B^4pdx}\end{equation}
\[\frac{2bbrdr}{BBdB}-\frac{bb}{BB}\qquad\frac{bb}{BdB}\left(\frac{2dr}{r}-\frac{dB}{B}\right)\]
\begin{equation}\tag*{[9]}\frac{2BBbbdr-rBdB}{r^3bb[dB]}=C\frac{xdp}{pdx}.\end{equation}
\par\vfill\noindent X1.\hfill23
\clearpage
\SourceLeaf{185}\ArithmeticHead{178}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{2}
\noindent [S. 37]
\begin{equation}\tag*{[10]}\int\frac{\frac{bb}{a}+\left(\frac{aa-bb}{a}\right)ss}{\surd\left(1-\frac{aa-bb}{aa}ss\right)}[ds].\end{equation}
\ClosingRule
\begin{equation}\tag*{[11]}\mathbf{M}\nu=\frac12+\frac12\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}\mathbf{M}\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}\end{equation}
\begin{equation}\tag*{[12]}\mathbf{M}\frac{2\surd x}{1+x}=\frac12+\frac12x\mathbf{M}x\end{equation}
\begin{equation}\tag*{[13]}\mathbf{M}x=\frac12+\frac1{16}xx+\frac1{32}x^4+\frac{41}{2048}x^6+\ldots\end{equation}
\ClosingRule
\begin{center}The circumference of the ellipse whose axes are \(a,b\) is\end{center}
\begin{equation}\tag*{[14]}\pi\frac{bb}{a}\left|K\surd\frac{aa-bb}{aa}\right|\left(1+\frac{aa-bb}{bb}\mathbf{M}\surd\frac{aa-bb}{aa}\right)\end{equation}
\begin{equation}\tag*{[15]}=\pi\frac{bb}{a}\frac{1+N\surd\frac{aa-bb}{bb}}{\text{Mean between 1 and }\frac ba}\end{equation}
\begin{equation}\tag*{[16]}N\nu=\nu\nu\mathbf{M}\nu=\frac12\nu\nu+\nu.N\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}.\end{equation}
\NumberedItem{3}
\noindent S. 48]
\begin{equation}\tag*{[17]}q=\frac\pi2a\left(1-\frac{1.1}{2.2}\left(\frac{aa-bb}{aa}\right)-\frac{1.1.1.3}{2.2.4.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\right)\end{equation}
\begin{equation}\tag*{[18]}\frac{aa}{M(a,b)}=a\left(1+\frac{1.1}{2.2}\left(\frac{aa-bb}{aa}\right)+\frac{1.1.3.3}{2.2.4.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\right)\end{equation}
\begin{equation}\tag*{[19]}\frac{a}{M(a,b)}-\frac{2q}{\pi a}=\frac12\left(\frac{aa-bb}{aa}\right)+\frac{1.1.3}{2.2.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\end{equation}
\ClosingRule
\clearpage
\SourceLeaf{186}\fancyhead{}\fancyhead[R]{\small179}\fancyhead[C]{\scriptsize SERIES.\quad RELATIONS TO THE CIRCUMFERENCE OF THE ELLIPSE.}
\NumberedItem{4}
\noindent [S. 49]
\begin{equation}\tag*{[20]}K\frac{2x^{\frac12}}{1+x}=(1+x)Kx\end{equation}
\begin{equation}\tag*{[21]}K\surd(1-xx)=Hx\qquad\frac{1-x}{1+x}=y\end{equation}
\begin{equation}\tag*{[22]}K\frac{1-x}{1+x}=H\frac{2x^{\frac12}}{1+x}\end{equation}
\begin{equation}\tag*{[23]}\frac{2y^{\frac12}}{1+y}=\surd(1-xx)\end{equation}
\begin{equation}\tag*{[24]}H\frac{2x^{\frac12}}{1+x}=\frac{1+x}{2}Hx\end{equation}
\begin{equation}\tag*{[25]}Hx=\frac2{1+x}H\frac{2x^{\frac12}}{1+x}\end{equation}
\begin{equation}\tag*{[26]}\frac{2x^{\frac12}}{1+x}={}'x\end{equation}
\begin{equation}\tag*{[27]}\frac{1-\surd(1-xx)}{1+\surd(1-xx)}=x'\end{equation}
\begin{equation}\tag*{[28]}\frac12+\frac14x'+\frac18x'x''+\text{etc.}=\mathbf{M}x.\end{equation}
\ClosingRule
\NumberedItem{5}
\noindent S. 83]
\begin{equation}\tag*{[29]}L\frac{2\nu^{\frac12}}{1+\nu}=\frac{1+\nu}{2}\nu L\nu+\frac{\nu+1}{2}K\nu\qquad\frac LK=\mathbf M\end{equation}
\begin{equation}\tag*{[30]}\mathbf M\frac{2\nu^{\frac12}}{1+\nu}=\frac12+\frac12\nu\mathbf M\nu\end{equation}
\begin{equation}\tag*{[31]}1)\quad\frac2{1+\nu}\left(K\frac{2\nu^{\frac12}}{1+\nu}-L\frac{2\nu^{\frac12}}{1+\nu}\right)=K\nu-\nu L\nu\end{equation}
\begin{flushright}(Verification)\end{flushright}
\begin{equation}\tag*{[32]}2)\qquad K\frac{2\nu^{\frac12}}{1+\nu}=(1+\nu)K\nu.\end{equation}
\ClosingRule
\par\vfill\hfill23\textsuperscript{*}
\clearpage
\SourceLeaf{187}\ArithmeticHead{180}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent [S. 88]
\begin{equation}\tag*{[33]}1+\frac12.\frac12\nu\nu+\frac12.\frac12.\frac34.\frac34\nu^4+\text{etc.}=K\end{equation}
\begin{equation}\tag*{[34]}\frac12\nu+\frac12.\frac12.\frac34\nu^3+\frac{1.1.3.3.5}{2.2.4.4.6}\nu^5+\text{etc.}=\mathbf L\end{equation}
\begin{equation}\tag*{[35]}K\nu=\frac1{M\surd(1-\nu\nu)}=\frac1{\overline{1+\nu}M\frac{1-\nu}{1+\nu}}\end{equation}
\begin{equation}\tag*{[36]}\frac{\partial K}{\partial\nu}=\nu\frac{\partial\mathbf L}{\partial\nu},\quad\frac{\nu\partial\nu K}{\partial\nu}=\frac{\partial\nu\mathbf L}{\partial\nu}\end{equation}
\begin{equation}\tag*{[37]}K'=\nu\mathbf L',\quad\nu K+\nu\nu K'=\mathbf L+\nu\mathbf L'\end{equation}
\begin{equation}\tag*{[38]}K+\left(\nu-\frac1\nu\right)K'=L\end{equation}
\begin{equation}\tag*{[39]}(1+\nu)K\nu=K\frac{2\sqrt\nu}{1+\nu}\end{equation}
\begin{equation}\tag*{[40]}(1+\nu)K'\nu+K\nu=K'\frac{2\sqrt\nu}{1+\nu}\Big\}\times\frac{1-\nu}{(1+\nu)^2\nu^{\frac12}}.\end{equation}
\NumberedItem{6}
\noindent S. 56]
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{r@{\quad}l@{\quad}l@{\quad}l}
\ldots{}'a&a&a'&a''\\
{}'b&b&b'&b''\\
{}'A&A&A'&A''\\
{}'B&B&B'&B''
\end{array}\qquad\begin{array}{l@{\;}l}
A=a+b&\\
B=a-b&\\\cline{1-1}
A'=a&=\tfrac12({}'a+{}'b)\\
B'=\surd(aa-bb)&=\tfrac12({}'a-{}'b)\\\hline
A''=\tfrac14({}''a+{}''b)&\\
B''=\tfrac14({}''a-{}''b)&
\end{array}\]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{l@{\qquad}l}
3{,}38889961&0{,}025313952\\
1{,}70710678&0{,}29289322\\
1&0{,}70710675\ [=\surd\tfrac12]\\
0{,}8535533912&0{,}8408964152
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{188}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[DIFFERENTIAL AND FUNCTIONAL EQUATIONS.]}
\HistoricCitation{[Two slips in Ff, box 46a.]}
\NumberedItem{1}
\noindent [First slip]
\par\indent Setting
\[\begin{aligned}
y&=x^{-1}+\frac14x^{-3}+\frac14.\frac9{16}x^{-5}+\frac14.\frac9{16}.\frac{25}{36}x^{-7}\text{ etc.}\\
&\hspace{17em}(=\varphi x
\end{aligned}\]
\noindent one obtains
\[xy+(3xx-1)\frac{dy}{dx}+x(xx-1)\frac{d^2y}{dx^2}=0.\]
\noindent Now, setting \(x=\frac12(t+t^{-1})\), one has
\[\begin{aligned}
\frac{dt}{dx}&=\frac2{1-t^{-2}}\\
\frac{dy}{dx}&=\frac{dy}{dt}.\frac2{1-t^{-2}}\\
\frac{d^2y}{dx^2}&=\left(\frac2{1-t^{-2}}\right)^2\frac{d^2y}{dt^2}
-\frac1{t^3}\left(\frac2{1-t^{-2}}\right)^3\frac{dy}{dt}.
\end{aligned}\]
\noindent Hence
{\small
\[\begin{aligned}
&\frac{tt+1}{2t}y+\frac{3t^4+2tt+3}{2tt-2}.\frac{dy}{dt}\\
&\quad+\frac{tt+1}{2t}\left(\frac{tt-1}{2t}\right)^2
\left\{\left(\frac{2tt}{tt-1}\right)^2\frac{d^2y}{dt^2}
-\left(\frac{2t}{tt-1}\right)^3\frac{dy}{dt}\right\}
\end{aligned}\]}
\noindent or
\[\frac{tt+1}{2t}y+\frac{3t^4+1}{2tt-2}.\frac{dy}{dt}+\frac{t(tt+1)}2\frac{d^2y}{dt^2}=0\]
\noindent or
\[(t^4-1)y+t(3t^4+1)\frac{dy}{dt}+tt(t^4-1)\frac{d^2y}{dt^2}=0.\]
\noindent Hence one easily deduces
\clearpage
\SourceLeaf{189}\ArithmeticHead{182}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[y=2\left(t^{-1}+\frac14t^{-5}+\frac14.\frac9{16}t^{-9}+\frac14.\frac9{16}.\frac{25}{36}t^{-13}+\text{etc.}\right)\]
\noindent or
\[\varphi\frac12\left(t+\frac1t\right)=2t\varphi tt.\]
\noindent Setting \(x=\frac1p\), one has
\[y-p(1+pp)\frac{dy}{dp}+pp(1-pp)\frac{d^2y}{dp^2}=0.\]
\ClosingRule
\NumberedItem{2}
\noindent [Second slip]
\par\indent If
\[\varphi x=x^{-1}+\frac14x^{-3}+\frac{1.9}{4.16}x^{-5}+\text{etc.},\]
\noindent then it has been proved that
\[2x\varphi xx=\varphi\frac{xx+1}{2x}\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\ (1).\]
\par\indent Let
\[\frac{\sqrt{xx-1}}{\varphi\surd\frac{xx}{xx-1}}=\Psi x,\]
\noindent from which, on setting \(\surd\frac{xx}{xx-1}=u\), it follows
\[\varphi u=\frac1{\sqrt{uu-1}.\Psi\surd\frac{uu}{uu-1}}.\]
\noindent Then the functional equation (1) gives
\[\frac{2x}{\sqrt{x^4-1}.\Psi\surd\frac{x^4}{x^4-1}}
=\frac1{\frac{xx-1}{2x}\Psi\frac{xx+1}{xx-1}},\]
\noindent hence
\[\Psi\surd\frac{x^4}{x^4-1}=\surd\frac{xx-1}{xx+1}.\Psi\frac{xx+1}{xx-1}.\]
\noindent If one sets \(\frac{xx-1}{xx+1}=tt\), then one has \(xx=\frac{1+tt}{1-tt}\) and
\[\Psi\frac{1+tt}{2t}=\frac1t\Psi tt.\]
\par\indent Now, however, one also has
\[M\frac{1+tt}{2t}=\frac1t Mtt.\]
\clearpage
\SourceLeaf{190}\ArithmeticHead{183}{R}{\scriptsize DIFFERENTIAL AND FUNCTIONAL EQUATIONS.}
\noindent If one therefore sets in general
\[\frac{\Psi z}{Mz}=Fz,\]
\noindent then one has
\[F\frac{1+tt}{2t}=Ftt,\]
\noindent from which one easily concludes that \(Fz\) must be a constant.
\par\indent Now for \(u=\infty\), one has \(\varphi u=\frac1u\); thus \(\Psi\surd\frac{uu}{uu-1}\) or \(\Psi1=1\).
But one also has \(M1=1\), consequently the constant \(=1\) and therefore
\[Mx=\frac{\sqrt{xx-1}}{\varphi\surd\frac{xx}{xx-1}}.\]
\noindent Thus \(\frac1{Mx}\) [is] the part of the expression independent of \(V\)
\[\frac1{\surd xx-1.\surd\left(\frac{xx}{xx-1}-\cos V^2\right)}\]
\noindent or also the part independent of \(V\) in
{\small\[\frac1{\surd(xx-\cos V^2(xx-1))}
=\frac1{\surd(xx\sin V^2+\cos V^2)}
=\frac1{\surd(1+(xx-1)\sin V^2)},\]}
\noindent and consequently
\[\frac1{M\surd(1+y)}=\frac1{\surd(1+y\sin V^2)}
\quad\begin{gathered}\text{(with the parts involving the angle }V\\\text{omitted)}\end{gathered}\]
\noindent Moreover, it is immaterial whether one writes \(\sin V^2\) or \(\cos V^2\).
\[\varphi x=1+\frac14x^2+\frac{1.9}{4.16}x^4\text{ etc.}\]
\[\varphi s=\frac1{Mc}=\frac{\operatorname{tang}}{sM\frac1c}\]
\[\begin{array}{rr}
0&0\\
30^0&0{,}728395\\
45^0&0{,}847213\\
60^0&0{,}931808\\
90^0&1.
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{191}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[INVESTIGATION OF THE FUNCTIONS THAT ARISE FROM THE EXPANSION OF\\ ARITHMETIC-GEOMETRIC MEANS.]}
\HistoricCitation{[Extracts from the Scheda Ac. Varia, Novbr. 1799.\\
Chiefly on the Integral \(\displaystyle\int\frac{\partial\varphi}{\surd(1+\mu\mu\sin\varphi^2)}\). 22. XI. S. 7 ff.]}
\NumberedItem{1}
\noindent [S. 7]
\begin{equation}\tag*{[1]}\frac{\varpi}{\pi}
=\left(1+\left(\frac12\right)^2\frac12
+\left(\frac12.\frac34\right)^2\frac14
+\left(\frac12.\frac34.\frac56\right)^2\frac18\ldots\right)\surd\frac12\end{equation}
{\small
\begin{equation}\tag*{[2]}\begin{aligned}
=\biggl(1&+\frac{1.2.3}{2.4.4}.\frac19
+\frac{1.2.3.5.6.7}{2.4.4.6.8.8}.\frac1{81}\\
&+\frac{1.2.3.5.6.7.9.10.11}{2.4.4.6.8.8.10.12.12}.\frac1{729}\ldots\biggr)\surd\frac23
\end{aligned}\end{equation}
\begin{equation}\tag*{[3]}\begin{aligned}
=\biggl(1&+\frac14.\frac34.\frac19+\frac14.\frac34.\frac58.\frac78.\frac1{81}\\
&+\frac{1.3.5.7.9.11}{4.4.8.8.12.12}.\frac1{729}\ldots\biggr)\surd\frac23.
\end{aligned}\end{equation}}
\noindent [S. 9]
{\small
\begin{equation}\tag*{[4]}\begin{aligned}
\frac{\varpi}{\pi}-\frac2{\varpi}
=\biggl(&\frac12.\frac13+\frac12.\frac34.\frac34.\frac56.\frac1{27}\\
&+\frac12.\frac34.\frac34.\frac56.\frac56.\frac78.\frac9{10}.\frac1{243}+\text{etc.}\biggr)\surd\frac16
\end{aligned}\end{equation}
\begin{equation}\tag*{[5]}\begin{aligned}
\frac{\varpi}{\pi}-\frac2{\varpi}
=\biggl(&\frac14.\frac13+\frac14.\frac34.\frac58.\frac1{27}
+\frac14.\frac34.\frac58.\frac78.\frac9{12}.\frac1{243}\\
&+\frac14.\frac34.\frac58.\frac78.\frac9{12}.\frac{11}{12}.\frac{13}{16}.\frac1{2187}\ .\,.\biggr)\sqrt{\frac23}.
\end{aligned}\end{equation}}
\ClosingRule
\clearpage
\SourceLeaf{192}\ArithmeticHead{185}{R}{\scriptsize EXPANSION OF ARITHMETIC-GEOMETRIC MEANS.}
\NumberedItem{2}
\noindent [S. 9]
\begin{equation}\tag*{[6]}\frac1{\surd(1-cz)}=A+A'c+A''c2+A'''c3+\text{etc.}\end{equation}
{\small
\[\begin{aligned}
A&=1+\frac{1.3}{4.4}zz+\frac{1.3.5.7}{4.4.8.8}z^4+\frac{1.3.5.7.9.11}{4.4.8.8.12.12}z^6+\text{etc.}\\
A'&=2z\left(\frac14+\frac{1.3.5}{4.4.8}zz+\frac{1.3.5.7.9}{4.4.8.8.12}z^4+\frac{1.3.5.7.9.11.13}{4.4.8.8.12.12.16}z^6+\text{etc.}\right)\\
A''&=2z^2\left(\frac{1.3}{4.8}+\frac{1.3.5.7}{4.4.8.12}zz+\frac{1.3.5.7.9.11}{4.4.8.8.12.16}z^4+\text{etc.}\right)\\
A'''&=2z^3\left(\frac{1.3.5}{4.8.12}+\frac{1.3.5.7.9}{4.4.8.12.16}zz+\frac{1.3.5.7.9.11.13}{4.4.8.8.12.16\ 20}z^4+\text{etc.}\right)\\
&\text{etc.}
\end{aligned}\]}
\[\begin{aligned}
2zA-4A'+3zA&=0\\
3zA'-8A''+5zA'''&=0\\
5zA''-12A'''+7zA^{\mathrm{IV}}&=0\\
\text{etc.}
\end{aligned}\]
\[\frac{A'}A=\cfrac{2z}{4-\cfrac{9zz}{8-\cfrac{25zz}{12-\cfrac{49zz}{16-\text{etc.}}}}}\]
\noindent The constant term of the two expressions
\[\begin{gathered}
(4+4z+zz\cos\varphi^2)^{-\frac12}\\
(4+(8z+4zz)\cos\varphi^2)^{-\frac12}
\end{gathered}\]
\noindent is the same and is in fact
\[\frac1{2\ \text{Term. med. Ar. G. inter 1 et }1+z}.\]
\par\vfill\noindent X1.\hfill24
\clearpage
\SourceLeaf{193}\ArithmeticHead{186}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{3}
\noindent [S. 10]
\par\indent The arithmetic-geometric mean between \(1\) and \(x\) can be represented by a formula of this kind, particularly useful whenever \(x\) is a sufficiently large number
\begin{equation}\tag*{[7]}Mx=\frac{C(x-\alpha x^{-1}-\beta x^{-3}-\gamma x^{-5}-\text{etc.})}
{\log.(4x-ax^{-1}-bx^{-3}-cx^{-5}-\text{etc.})}.\end{equation}
\noindent Here the constant factor
\[C=\frac12\pi=1{,}57079632\ldots;\]
\[\alpha=\frac14;\ \beta=\frac5{64};\ \gamma=\frac{11}{256};\
\delta=\frac{469}{36384};\ \varepsilon=\frac{1379}{2^{16}}\ldots;\]
\[a=1;\ b=\frac9{32};\ c=\frac{19}{128};\ d=\frac{4769}{49152};\]
{\small\begin{equation}\tag*{[8]}\text{Denominator}=\log.4x-\frac14x^{-2}-\frac{13}{128}x^{-4}-\frac{23}{384}x^{-6}-\frac{2701}{2^{16}}x^{-8}\end{equation}}
\ClosingRule
\begin{equation}\tag*{[9]}\begin{gathered}
\text{Obs[ervation]: The numerator, without the factor }C,\text{ for }x=2,\text{ becomes}\\
=M3=1{,}863617.
\end{gathered}\end{equation}
\par\indent Setting the denominator \(=\log.z\), one will have
{\small\begin{equation}\tag*{[10]}\left\{\begin{aligned}
x={}&\frac14z+z^{-1}+\frac12z^{-3}-2z^{-5}-\frac14z^{-7}-3z^{-9}-\frac12z^{-11}+6z^{-13}\\
&+\frac34z^{-15}-22z^{-17}-3\frac12z^{-19}+64z^{-21}\\
={}&\frac1{\frac4z-\frac{16}{z^3}+\frac{56}{z^5}-\frac{160}{z^7}}.
\end{aligned}\right.\end{equation}}
\par\indent Setting the numerator \(=Cy\), one will have
\begin{equation}\tag*{[11]}x=y+\frac14y^{-1}+\frac1{64}y^{-3}-\frac1{256}y^{-5}-\frac{23}{16384}y^{-7}\end{equation}
\noindent The denominator for \(x=1+t\) becomes
\clearpage
\SourceLeaf{194}\ArithmeticHead{187}{R}{\scriptsize EXPANSION OF ARITHMETIC-GEOMETRIC MEANS.}
\begin{equation}\tag*{[12]}=-\frac{A}{\log.\frac18t-\frac1{16}tt+\frac5{128}t^3-\frac7{256}t^4+\frac{337}{16384}t^5},\end{equation}
\[A\text{ proxime}=4{,}9348=\frac12\pi\pi.\]
\NumberedItem{4}
\noindent [S. 11]
\begin{equation}\tag*{[13]}\text{Setting the numerator}=\frac CQ\end{equation}
\noindent one will have
\begin{equation}\tag*{[14]}Q=\frac1x+\left(\frac12\right)^2x^{-3}
+\left(\frac{1.3}{2.4}\right)^2x^{-5}
+\left(\frac{1.3.5}{2.4.6}\right)^2x^{-7}+\text{etc.}\end{equation}
\begin{equation}\tag*{[15]}Q=\text{The part of }(xx-\cos\varphi^2)^{-\frac12},\text{ in which }\varphi\text{ does not occur}\end{equation}
\begin{equation}\tag*{[16]}\begin{gathered}
=\frac1{\frac12\pi}\times\text{the value of the integral}\\
\int\surd\frac{1-rr}{xx-rr}dr\qquad\int\frac{dr}{\surd(1-rr)(xx-rr)}\\
\text{from }r=0\text{ to }r=1\\
\text{treating }x\text{ as constant}
\end{gathered}\end{equation}
\begin{equation}\tag*{[17]}\text{Setting }\frac12\frac{\surd x-1}{\surd x+1}=q\end{equation}
\noindent the numerator will be
\begin{equation}\tag*{[18]}=-A:\log.(q+2q^5+15q^9+150q^{13}\end{equation}
\begin{equation}\tag*{[19]}=-A:\log.\varphi q.\end{equation}
\noindent The coefficients of the series are derived from the equation
\[\left(\varphi\surd\frac{q}{1+4qq}\right)^2=\varphi q\]
{\small\[\left(\text{Forsan }\varphi q=q+\frac{1.2}{1.1}q^5+\frac{1.2.5.6}{1.1.2.2}q^9+\frac{1.2.5.6.9.10}{1.1.2.2.3.3}q^{13}\right)\]}
\begin{equation}\tag*{[20]}M\surd(1-kk)=\frac{k\text{ Numerator for }\frac1k}{C}\quad\text{proof GALEN}\end{equation}
\par\vfill\hfill24*
\clearpage
\SourceLeaf{195}\ArithmeticHead{188}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{equation}\tag*{[21]}\text{Obser[vation:]}\qquad\frac{M\sin75^0}{M\sin15^0}=\surd3\end{equation}
{\small\begin{equation}\tag*{[22]}\left\{\begin{array}{rrrrl}
1&-4&+32&-176&\\
&&-12&+192&1-4zz+20z^4-64z^6\ldots=\text{Perimeter of the ellipse}\\
&&&-80&
\end{array}\right.\end{equation}}
\NumberedItem{5}
\noindent [S. 12]
\begin{equation}\tag*{[24]}\left\{\begin{gathered}
\text{Setting the constant term of the expression}\\
(1+\mu\cos\varphi^2)^{-\frac12}\\
=A,\text{ one will have}\\
M\surd(1+\mu)=\frac1A
\end{gathered}\right.\end{equation}
\begin{equation}\tag*{[24]}\left\{\begin{gathered}
\text{The constant term of the expression }\left(hh-2\cos\varphi+\frac1{hh}\right)^{-\frac12}\\
\text{is}=\frac1{\text{the mean term between }h-\frac1h\text{ and }h+\frac1h}
\end{gathered}\right.\end{equation}
\begin{equation}\tag*{[25]}\begin{gathered}
\text{If for }(\mu\mu-\cos\varphi^2)^{-\frac12}\text{ the series}\\
A+2B\cos2\varphi+\text{etc.}\\
\text{is conceived as the expansion and one sets}\\
A=F\mu,\ B=G\mu
\end{gathered}\end{equation}
\noindent then one will have
\begin{equation}\tag*{[26]}\left\{\begin{aligned}
F\frac12\left(\mu+\frac1\mu\right)&=2\mu F\mu\mu\\
G\frac12\left(\mu+\frac1\mu\right)&=\frac1\mu G\mu\mu+\frac1\mu F\mu\mu
\end{aligned}\right.\end{equation}
\par\indent Setting
\begin{equation}\tag*{[27]}\frac{Gx}{Fx}=Hx\qquad x,\ x',\ x''\text{ etc.}\end{equation}
\noindent one will have
\begin{equation}\tag*{[28]}\begin{aligned}
Hx&=\frac1{2x'}+\frac1{4x'x''}+\frac1{8x'x''x'''}\text{ etc.}\\
&=\frac18x^{-2}+\frac1{16}x^{-4}+\frac{41}{8024}x^{-6}\text{ etc.}
\end{aligned}\end{equation}
\[Hxx=2xxH\frac12\left(x+\frac1x\right)-1\]
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{196}\ArithmeticHead{189}{R}{\scriptsize EXPANSION OF THE ARITHMETIC-GEOMETRIC MEANS.}
{\small\begin{equation}\tag*{[29]}\left\{\begin{aligned}
&\frac{\partial\log.\left(\frac14s+\frac1{16}s^3+\left[\frac{17}{512}s^5+.\,.\right]\right)}{\partial s}\\
&\quad=\frac{1+\frac34[s^2]+\frac{85}{128}[s^4]+\frac{315}{512}[s^6]\ldots}
{s+\frac14[s^3]+\frac{17}{128}[s^5]+\frac{45}{512}[s^7]\ldots}\\
&\quad=\left[\frac1s\right]\left(1+\frac12[s^2]+\frac{13}{32}[s^4]+\frac{23}{64}[s^6]\ldots\right)
\end{aligned}\right.\end{equation}}
\NumberedItem{6}
\noindent [S. 13]
\[\begin{aligned}
x&=x\\
x'&=(x+\surd(xx-1))^2
\end{aligned}\]
{\small\[\begin{array}{rr|rr|rr}
\varphi&M\sin\varphi&\varphi&M\sin\varphi&\varphi&[M\sin\varphi]\\
0&0&&&&\\
5&0{,}4099431&35&0{,}7719980&65&0{,}9525779\\
10&0{,}5009995&40&0{,}8115373&70&0{,}9696118\\
15&0{,}5674713&45&0{,}8472130.8&75&0{,}9828890\\
20&0{,}6271771&50&0{,}8791266&80&0{,}9923894\\
25&0{,}6803557&55&0{,}9073216&85&0{,}9980965\\
30&0{,}7283955&60&0{,}93180839162&90&1{,}0000000
\end{array}\]}
\ClosingRule
\begin{equation}\tag*{[30]}\left\{\begin{aligned}
Me^x&=1+\frac12x+\frac3{16}xx+\frac5{96}x^3+\frac{11}{1024}x^4+\ldots\\
e^{-\frac12x}Me^x&=1+\frac1{16}xx+\frac1{3072}x^4+\frac{23}{737280}x^6+\ldots\\
&=M\frac12\left(e^{\frac12x}+e^{-\frac12x}\right)
\end{aligned}\right.\end{equation}
\begin{equation}\tag*{[31]}\text{If one sets }M\sin\varphi=A-\alpha\cos2\varphi-\beta\cos4\varphi-\text{etc.}\end{equation}
\clearpage
\SourceLeaf{197}\ArithmeticHead{190}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[\begin{array}{r|r}
\text{for }\varphi=&\text{One will have }A-\gamma\cos2\varphi-\zeta\cos4\varphi\\
0^0&0{,}6212056\\
15&0{,}7566142\\
30&0{,}7832460\\
45&0{,}7991911\\
60&0{,}8103679\\
75&0{,}8168167\\
90&0{,}8189303
\end{array}\]
\[\frac1{M\sin60^0}=1{,}0731820072.\]
\ClosingRule
\NumberedItem{7}
\noindent [S. 13]
\begin{equation}\tag*{[32]}\frac14s+\frac1{16}s^3+\frac{17}{512}s^5+\ldots=z\end{equation}
\begin{equation}\tag*{[33]}\text{1)}\quad Ps=1+4zz+4z^4\quad *\quad+4z^8\end{equation}
\begin{equation}\tag*{[34]}=(2z+2z^9+2z^{25}+\ldots)^2+(1+2z^4+2z^{16}+\ldots)^2\end{equation}
\begin{equation}\tag*{[35]}\text{2)}\quad sPs=2(2z+2z^9+\ldots)\times(1+2z^4+2z^{16}+\ldots)\end{equation}
\begin{equation}\tag*{[36]}Px=1+\frac14xx+\frac{1.9}{4.16}x^4+\text{etc.}\end{equation}
\begin{equation}\tag*{[37]}Mc=\frac1{Ps}\end{equation}
{\small\begin{equation}\tag*{[38]}Ms=\frac{\pi}{-2Ps\times\log.\left(\frac14s+\frac1{16}s^3+\frac{17}{512}s^5+\frac{45}{2048}s^7+\frac{18893}{196608}s^9\right)}\end{equation}}
\begin{equation}\tag*{[39]}\begin{aligned}
\frac{Pc}{Ps}&=-\frac2\pi\log.\left(\frac14s+\frac1{16}s^3+\text{etc.}\right)\\
&=-\frac2\pi\log.\left(\frac14t-\frac1{16}t^3+\frac{17}{512}t^5-\frac{45}{2048}t^7+\text{etc.}\right).
\end{aligned}\end{equation}
\clearpage
\SourceLeaf{198}\ArithmeticHead{191}{R}{\scriptsize EXPANSION OF THE ARITHMETIC-GEOMETRIC MEANS.}
\NumberedItem{8}
\noindent [S. 14]
\begin{equation}\tag*{[40]}\text{Putting }P\cos\varphi=N+a\cos2\varphi+b\cos4\varphi+\text{etc.}\end{equation}
\noindent one will have
\[\begin{aligned}
N&=1{,}393203\\
a&=0{,}581803\\
b&=0{,}309601\\
c&=0{,}209449\\
d&=0{,}157960\\
e&=0{,}126704
\end{aligned}\]
\[\begin{aligned}
-\frac1\pi\log.(1-\cos2\varphi)&=+0{,}220635\\
&\phantom{=}+0{,}636620\cos2\varphi\\
&\phantom{=}+0{,}318310\cos4\varphi\\
&\phantom{=}+0{,}212207\cos6\varphi\\
&\phantom{=}+0{,}159155\cos8\varphi\\
&\phantom{=}+0{,}127324\cos10\varphi
\end{aligned}\]
\[\begin{aligned}
a&=\frac12\left(\frac{5.5}{4.6}.\frac{9.9}{8.10}.\frac{13.13}{12.14}\text{ etc. to infinity}\right)^2\\
b&=\frac29N\\
N&=\left(\frac{3.3.7.7.11.11.15}{2.4.6.8.10.12.14}\text{ etc. to infinity}\right)^2
=2\frac{\varpi\varpi}{\pi\pi}
\end{aligned}\]
\[2aN=\frac{16}{\pi\pi}\qquad a=\frac4{\varpi\varpi}\]
\[\frac{\varpi}{\surd8}=\frac{4.6.8.10.12.14}{5.5.9.9.13.13}\text{ etc.}\]
\[\frac{\varpi}2=\frac32.\frac45.\frac76.\frac89.\frac{11}{10}.\frac{12}{13}\ldots\]
\NumberedItem{9}
{\small\begin{equation}\tag*{[41]}\begin{aligned}
&1+\left(\frac12\right)^3x^2+\left(\frac12.\frac34\right)^3x^4
+\left(\frac12.\frac34.\frac56\right)^3x^6+\text{etc.}\\
&=\left(1+\left(\frac14\right)^2x^2+\left(\frac14.\frac58\right)^2x^4
+\left(\frac14.\frac58.\frac9{12}\right)^2x^6+\text{etc.}\right)^2.
\end{aligned}\end{equation}}
\clearpage
\SourceLeaf{199}\ArithmeticHead{192}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{center}\textit{Proof.}\end{center}
\par\indent Put
\[1+\left(\frac14\right)^2x^4+\left(\frac14.\frac58\right)^2x^8+\text{etc.}=t\]
\noindent and one will have, on putting
\[x(x^4-1)\frac{d^2t}{dx^2}+(3x^4-1)\frac{dt}{dx}+x^3t=R,\]
\[R=0.\]
\noindent Hence also
\[0=x\frac{dR}{dx}+R;\]
\noindent and likewise
\[0=2xt\frac{dR}{dx}+2\left(t+3x\frac{dt}{dx}\right)R,\]
\noindent whence one obtains (after expansion)
{\small\[\begin{aligned}
0={}&xx(x^4-1)\left(2t\frac{d^3t}{dx^3}+6\frac{dt}{dx}.\frac{d^2t}{dx^2}\right)\\
&+3x(3x^4-1)\left(2t\frac{d^2t}{dx^2}+2\frac{dt}{dx}.\frac{dt}{dx}\right)\\
&+(19x^4-1)2t\frac{dt}{dx}+8x^3tt
\end{aligned}\]}
\noindent or, on putting \(tt=u\),
{\small\[0=xx(x^4-1)\frac{d^3u}{dx^3}+3x(3x^4-1)\frac{d^2u}{dx^2}
+(19x^4-1)\frac{du}{dx}+8x^3u,\]}
\noindent to which equation the following is found to correspond
\[u=1+\left(\frac12\right)^3x^4+\left(\frac{1.3}{2.4}\right)^3x^8+\text{etc.}\]
\noindent [S. 15]
\par\indent Now since
\[t=\frac{\surd8}{\pi}\int\frac{dz}{{}^{4}\!\surd(1-z^4)(1-x^4z^4)}\]
\noindent from \(z=0\) to \(z=1\), one obtains, for \(x=1\),
\[t=\frac{\surd8}{\pi}.\frac{\varpi}2=\frac{\varpi}{\pi}\surd2\]
\noindent and therefore
\[1+\left(\frac12\right)^2+\left(\frac{1.3}{2.4}\right)^3+\left(\frac{1.3.5}{2.4.6}\right)^3+\ldots
=2\frac{\varpi\varpi}{\pi\pi}.\]
\clearpage
\SourceLeaf{200}\ArithmeticHead{193}{R}{\scriptsize EXPANSION OF THE ARITHMETIC-GEOMETRIC MEANS.}
\begin{center}\textit{The same by another method.}\end{center}
\par\indent The value of the series
\[1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+\left(\frac{1.3.5}{2.4.6}\right)^3+\text{etc.}\]
\noindent is obtained as
\[=\frac4{\pi\pi}\int\int\frac{d\varphi\,d\psi}{\surd(1-\cos\varphi^2\cos\psi^2)}\]
\noindent from \(\varphi=0\) to \(\varphi=90^0\) and from \(\psi=0\) to \(\psi=90^0\).
\par\indent Thus, on setting
\[\cos\varphi\cos\psi=\cos v,\]
\noindent the same value is obtained as
\[=\frac4{\pi\pi}\int\int\frac{d\varphi\,dv}{\surd(\cos\varphi^2-\cos v^2)}\]
\noindent and specifically from \(v=0\) to \(v=90^0\) and from \(\varphi=0\) to \(\varphi=v\). Finally, on setting
\[\varphi+v=f,\ v-\varphi=g\]
\noindent our expression will be
\[=\frac2{\pi\pi}\int\int\frac{df\,dg}{\surd\sin f.\sin g}\]
\noindent from \(g=0\) to \(g=90^0\) and from \(f=g\) to \(f=180^0-g\).
But it is not difficult to prove that the integral has the same value if it is taken from \(f=0\) to \(f=90^0\) and from \(g=0\) to \(g=90^0\), whence its value is deduced
\[=2\frac{\varpi\varpi}{\pi\pi},\]
\noindent as above.
\begin{flushright}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.65pt]
\draw (38,41)--(167,160)--(167,283)--(38,283)--cycle;
\draw (38,283)--(167,160);
\draw (38,51)--(49,51);
\draw (38,62)--(61,62);
\draw (38,71)--(71,71);
\draw (38,79)--(79,79);
\draw (38,89)--(90,89);
\draw (38,99)--(101,99);
\draw (38,106)--(109,106);
\draw (38,115)--(118,115);
\draw (38,124)--(128,124);
\draw (38,132)--(137,132);
\draw (38,142)--(148,142);
\draw (38,150)--(157,150);
\draw (38,159)--(166,159);
\draw (38,167)--(160,167);
\draw (38,177)--(149,177);
\draw (38,185)--(141,185);
\draw (38,195)--(130,195);
\draw (38,203)--(122,203);
\draw (38,214)--(110,214);
\draw (38,222)--(102,222);
\draw (38,232)--(91,232);
\draw (38,242)--(81,242);
\draw (38,251)--(72,251);
\draw (38,259)--(63,259);
\draw (38,268)--(54,268);
\draw (38,276)--(45,276);
\node[anchor=east,font=\small] at (37,40) {180};
\node[anchor=east,font=\small] at (36,167) {90};
\node[anchor=east,font=\small] at (36,219) {\(f\)};
\node[anchor=north,font=\small] at (103,284) {\(g\)};
\node[anchor=north west,font=\small] at (165,284) {90};
\end{tikzpicture}
\end{flushright}
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{201}\NoSourceHead
\SourceGroup{V}
\HistoricTitle{[THEORY OF THE LEMNISCATIC SINE\\TAKEN IN THE MOST GENERAL SENSE.]}
\HistoricCitation{[From Scheda Ac, Miscellanea Novbr. 1799, S.\ 26ff.}
\NumberedItem{1}
\noindent [S.\ 26]
\begin{center}\textit{Problem.}\end{center}
\par\indent Setting
\[\frac{du}{\surd(1+\mu.\cos u)}=d\varphi,\]
\noindent so that
\[\varphi=u+A'\sin u+A''\sin2u+A'''\sin3u\text{ etc.,}\]
\noindent find \(u\) by a series of the form
\[u=\varphi+a'\sin\varphi+a''\sin2\varphi+a'''\sin3\varphi\text{ etc.}\]
\ClosingRule
\begin{equation*}\tag*{[1]}
\frac{\pi}{M\surd(1+\mu\mu)}=\varpi,\qquad
\frac{\pi}{\mu M\surd\left(1+\frac1{\mu\mu}\right)}=\varpi'
\end{equation*}
\begin{equation*}\tag*{[2]}
Sn\varpi=\frac{\pi}{\mu\varpi}\left(
\frac{4\sin n\pi}{e^{\frac12\frac{\varpi'}\varpi\pi}+e^{-\frac12\frac{\varpi'}\varpi\pi}}
-\frac{4\sin3n\pi}{e^{\frac32\frac{\varpi'}\varpi\pi}+e^{-\frac32\frac{\varpi'}\varpi\pi}}+\text{etc.}\right).
\end{equation*}
\NumberedItem{2}
\noindent [S.\ 26]
\begin{equation*}\tag*{[3]}
S\varphi=\frac{T\varphi}{W\varphi},\qquad T90^0=\surd\cos v,\qquad(\operatorname{tg}v=\mu)
\end{equation*}
\clearpage
\SourceLeaf{202}\ArithmeticHead{195}{R}{}
\fancyhead[C]{\scriptsize THEORY OF THE LEMNISCATIC SINE TAKEN IN THE MOST GENERAL SENSE.}
\begin{equation*}\tag*{[4]}
W\varphi=\surd\frac\pi\varpi\,{}^4\!\surd\frac1{1+\mu\mu}
\left\{1+\frac{2\cos2n\pi}{e^{\frac{\varpi'}\varpi\pi}}+\frac{2\cos4n\pi}{e^{4\frac{\varpi'}\varpi\pi}}+\text{etc.}\right\},
\end{equation*}
\begin{equation*}\tag*{[5]}
\left[{}^4\!\surd\frac1{1+\mu^2}\surd\frac\pi\varpi\right]=\surd M\cos v
\end{equation*}
\begin{equation*}\tag*{[6]}
T\varphi=\surd\frac\pi\varpi\,{}^4\!\surd\frac1{\mu\mu(1+\mu\mu)}
\left\{\frac{2\sin n\pi}{e^{\frac14\frac{\varpi'}\varpi\pi}}-\frac{2\sin3n\pi}{e^{\frac94\frac{\varpi'}\varpi\pi}}+\text{etc.}\right\}
\end{equation*}
\noindent Constant term of \((Sn\varpi)^2\)
\begin{equation*}\tag*{[7]}
=\frac{8\pi\pi}{\mu\mu\varpi\varpi}
\left\{\frac{e^{-\frac{\varpi'}\varpi\pi}+4e^{-4\frac{\varpi'}\varpi\pi}+9e^{-9\frac{\varpi'}\varpi\pi}+\ldots}
{1+2e^{-\frac{\varpi'}\varpi\pi}+2e^{-4\frac{\varpi'}\varpi\pi}+\ldots}\right\}.
\end{equation*}
\ClosingRule
\noindent [S.\ 29]
{\small
\begin{equation*}\tag*{[8]}
\frac1{\operatorname{sin\,lemn}\varphi}=\frac\pi\varpi\left(\frac1{\sin\varphi}
-\frac4{e^\pi+1}\sin\varphi-\frac4{e^{3\pi}+1}\sin3\varphi-\frac4{e^{5\pi}+1}\sin5\varphi-\text{etc.}\right)
\end{equation*}}
\begin{equation*}\tag*{[9]}
\begin{aligned}
\frac1{P\varphi}=\frac\pi\varpi\Bigl(&\frac1{\sin\varphi}-4(e^{-2\pi}-e^{-6\pi}+e^{-12\pi}-\text{etc.})\sin\varphi\\
&-4(e^{-4\pi}-e^{-10\pi}+e^{-18\pi}-\text{etc.})\sin3\varphi\\
&-4(e^{-6\pi}-e^{-14\pi}+e^{-24\pi}-\text{etc.})\sin5\varphi\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\Bigr)
\end{aligned}
\end{equation*}
\ClosingRule
\NumberedItem{3}
\noindent S.\ 31]
\begin{equation*}\tag*{[10]}
\begin{aligned}
(T\varphi)^2={}&A(1+2e^{-2\frac{\varpi'}\varpi\pi}\cos4\varphi+2e^{-8\frac{\varpi'}\varpi\pi}\cos8\varphi+\text{etc.})\\
&-2B(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+e^{-\frac92\frac{\varpi'}\varpi\pi}\cos6\varphi+\text{etc.}),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[11]}
A=\frac{\cos v\surd M\cos v}{2\cos\frac12v},\quad B=\frac{\cos v\surd M\cos v}{2\sin\frac12v},
\end{equation*}
{\small
\begin{equation*}\tag*{[12]}
(W\varphi)^2=C(1+2e^{-2\frac{\varpi'}\varpi\pi}\cos4\varphi+\text{etc.})
+2D(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+\text{etc.})
\end{equation*}}
\par\hfill25\textsuperscript{*}
\clearpage
\SourceLeaf{203}\ArithmeticHead{196}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{equation*}\tag*{[13]}
\left\{\begin{aligned}
C&=\frac{(1+\cos v)\surd M\cos v}{2\cos\frac12v}=\cos\tfrac12v\surd M\cos v,\\
D&=\frac{(1-\cos v)\surd M\cos v}{2\sin\frac12v}=\sin\tfrac12v\surd M\cos v,
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[14]}
\begin{aligned}
&(1-\cos v)(T\varphi)^2+\cos v(W\varphi)^2\\
&\qquad=\frac{\cos v}{\cos\frac12v}\surd M\cos v
\left(1+2e^{-\frac{2\varpi'}\varpi\pi}[\cos4\varphi]+\ldots\right),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[15]}
\begin{aligned}
&-(1+\cos v)(T\varphi)^2+\cos v(W\varphi)^2\\
&\qquad=\frac{2\cos v}{\sin\frac12v}\surd M\cos v
\left(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+\ldots\right),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[16]}
\left\{\begin{aligned}
\bigl(T([\tfrac12]\varpi-\varphi)\bigr)^2&=\cos v\bigl((W\varphi)^2-(T\varphi)^2\bigr).\\
\bigl(W([\tfrac12]\varpi-\varphi)\bigr)^2&=\frac{\sin v^2(T\varphi)^2+\cos v^2(W\varphi)^2}{\cos v},
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[17]}
\begin{aligned}
&T\varphi W([\tfrac12\varpi-]\varphi)\\
&=\left[\frac{\sqrt{2\cos v.M\cos v}}{{}^4\!\surd\sin v}\right]
\Bigl\{2e^{-\frac18\frac{\varpi'}\varpi\pi}\sin\varphi
-2e^{-\frac98\frac{\varpi'}\varpi\pi}\sin3\varphi\\
&\hspace{13em}+2e^{-\frac{25}8\frac{\varpi'}\varpi\pi}\sin\varphi-\text{etc.}\Bigr\}.
\end{aligned}
\end{equation*}
\ClosingRule
\noindent [S.\ 32]
{\small
\[\begin{aligned}
(S\varphi)^2=P+2Q\Biggl\{&\frac{\cos2\varphi}{e^{\frac{\pi\varpi'}\varpi}-e^{-\frac{\pi\varpi'}\varpi}}
-\frac{2\cos4\varphi}{e^{2\frac{\varpi'\pi}\varpi}-e^{-2\frac{\varpi'\pi}\varpi}}\\
&+\frac{3\cos6\varphi}{[e^{3\frac{\varpi'\pi}\varpi}-e^{-3\frac{\varpi'\pi}\varpi}]}-\ldots\Biggr\}.
\end{aligned}\]}
\NumberedItem{4}
\noindent [S.\ 33]
\par\indent For the equation
\[\frac{dx}{\surd(1+\mu\mu xx)(1-xx)}+\frac{dy}{\surd(1+\mu\mu yy)(1-yy)}=0\]
\noindent the complete integral is
\[\frac{y\surd(1+\mu\mu xx)(1-xx)+x\surd(1+\mu\mu yy)(1-yy)}{1+\mu\mu xxyy}=\text{Const.}\]
\clearpage
\SourceLeaf{204}\ArithmeticHead{197}{R}{}
\fancyhead[C]{\scriptsize THEORY OF THE LEMNISCATIC SINE TAKEN IN THE MOST GENERAL SENSE.}
\noindent Therefore, setting
\[\int\frac{dx}{\surd(1+\mu\mu xx)(1-xx)}=u\]
\noindent and
\[\begin{aligned}
x&=Fu\\1&=F\tfrac12\mathrm{II}\\y&=Fw\\
x'&=F(\tfrac12\mathrm{II}-u)\\y'&=F(\tfrac12\mathrm{II}-w)
\end{aligned}\]
\noindent one obtains
\begin{equation*}\tag*{1)}
\frac{y\sqrt{1+\mu\mu xx.1-xx}+x\sqrt{1+\mu\mu yy.1-yy}}{1+\mu\mu xxyy}=F\overline{u+w}.
\end{equation*}
\noindent Hence, setting \(y=1\), one obtains
\[\surd\frac{1-xx}{1+\mu\mu xx}=F(\tfrac12\mathrm{II}+u)=F(\tfrac12\mathrm{II}-u)=Gu=x'\]
\noindent and
\[1=xx+x'x'+\mu\mu xx x'x'\quad.\quad.\quad.\quad\mathrm I\]
\[\frac{yx'+xy'+\mu\mu xx'(xy+x'y')}{1+\mu\mu xxyy}=F\overline{u+w}.\]
\NumberedItem{5}
\noindent [S.\ 34]
\par\indent Let
\begin{equation*}\tag*{[18]}
\frac1{e^{\frac\pi2.\frac{M\cos\varphi}{M\sin\varphi}}}=z
\end{equation*}
\begin{align*}
1+2z^4+2z^{16}+2z^{36}+\ldots&=p\tag*{[19]}\\
2z+2z^9+2z^{25}+\ldots&=q\tag*{[20]}
\end{align*}
\noindent and one will have
\begin{equation*}\tag*{[21]}
\left\{\begin{aligned}
\frac1{M\cos\varphi}&=pp+qq\\
\frac{\sin\varphi}{M\cos\varphi}&=2pq\\
\frac{\cos\varphi}{M\cos\varphi}&=pp-qq
\end{aligned}\right.
\end{equation*}
\clearpage
\SourceLeaf{205}\ArithmeticHead{198}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[\mu=\operatorname{tg}\varphi\]
\begin{equation*}\tag*{[22]}
\left\{\begin{aligned}
\varpi&=\frac{\pi\cos\varphi}{M\cos\varphi},\\
\varpi'&=\frac{\pi\cos\varphi}{M\sin\varphi},
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[23]}
\frac\pi2.\frac{M\dfrac{pp-qq}{pp+qq}}{M\dfrac{2pq}{pp+qq}}=\log.\frac1z
\end{equation*}
\begin{equation*}\tag*{[24]}
\frac{\cos\frac12\varphi}{\surd M\cos\varphi}=p,\quad
\frac{\sin\frac12\varphi}{\surd M\cos\varphi}=q.
\end{equation*}
\par\indent If \(\psi\) is taken so that
\[\sin\psi=\operatorname{tg}\tfrac12\varphi^2,\]
\noindent then one will have
\begin{equation*}\tag*{[25]}
\frac1{e^{\frac\pi2.\frac{M\cos\psi}{M\sin\psi}}}=z^2
\end{equation*}
\begin{equation*}\tag*{[26]}
\left\{\begin{aligned}
p'&=\tfrac12\surd(pp+qq)+\tfrac12\surd(pp-qq)\\
q'&=\tfrac12\surd(pp+qq)-\tfrac12\surd(pp-qq)\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.
\end{aligned}\right.
\end{equation*}
\ClosingRule
\NumberedItem{6}
\noindent [S.\ 35]
\[\frac1{\surd(1-\mu\mu\sin\varphi^2)}=A-2A'\cos2\varphi+2A''\cos4\varphi-\text{etc.}\]
\[A=1+\frac12.\frac12\mu\mu+\frac{1.1.3.3}{2.2.4.4}\mu^4+\frac{1.1.3.3.5.5}{2.2.4.4.6.6}\mu^6+\text{etc.}\]
\[A'=\frac18\mu^2+\frac3{32}\mu^4+\frac{75}{1024}\mu^6\ldots\]
\[\frac{\partial A'\mu\mu}{\partial\mu}=\frac12\mu^3+\frac{1.1.3.3}{2.2.4.4}\mu^5\times4+\ldots=\mu\mu\frac{\partial A}{\partial\mu}.\]
\ClosingRule
\clearpage\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{206}\ArithmeticHead{199}{R}{}
\fancyhead[C]{\scriptsize THEORY OF THE LEMNISCATIC SINE TAKEN IN THE MOST GENERAL SENSE.}
\NumberedItem{7}
\noindent [S.\ 37]
\[\operatorname{sl}n\varpi=\operatorname{t[ang]}u\pi\]
\[\frac\pi\varpi du=\operatorname{cl}n\varpi dn\]
\[\operatorname{cl}n\varpi=\frac\pi\varpi\left(\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\operatorname{c[o]s}n\pi+\ldots\right)\]
\[\pi u=\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\sin n\pi
+\frac13.\frac4{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3n\pi+\text{etc.}\]
\par\hfill Pro[ved.]
\[1+2p\cos\varphi+2pp\cos2\varphi+\text{etc.}=\frac{\frac1p-p}{\frac1p+p-2\cos\varphi}\]
\[1-2p\cos\varphi+2pp\cos2\varphi-\text{etc.}=\frac{\frac1p-p}{\frac1p+p+2\cos\varphi}\]
\[p\cos\varphi+p^3\cos3\varphi+\text{etc.}=\frac{\left(\frac1p-p\right)\cos\varphi}{\left(\frac1p+p\right)^2-4\cos\varphi^2}\]
\[2p\sin\varphi+\frac23p^3\sin3\varphi+\text{etc.}=\operatorname{Arctg}\frac{2\sin\varphi}{\frac1p-p}\]
\[\frac12\pi u=\operatorname{Arctg}\frac{2\sin\varphi}{e^{\frac12\pi}-e^{-\frac12\pi}}
-\operatorname{Arctg}\frac{2\sin\varphi}{e^{\frac32\pi}-e^{-\frac32\pi}}+\text{etc.}\]
\ClosingRule
\clearpage
\SourceLeaf{207}\ArithmeticHead{200}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{8}
\noindent [S.\ 37]
\begin{center}\textbf{Problem.}\end{center}
\par\indent Sum the series
\[\begin{aligned}
&\left(\frac1{x+\frac1x}\right)^2+\left(\frac1{x^3+\frac1{x^3}}\right)^2
+\left(\frac1{x^5+\frac1{x^5}}\right)^2\ldots\\
&\qquad=\frac{\dfrac1{xx}+\dfrac4{x^8}+\dfrac9{x^{18}}+\dfrac{16}{x^{32}}\ldots}
{1+\dfrac2{xx}+\dfrac2{x^8}+\dfrac2{x^{18}}\ldots}
\end{aligned}\]
\ClosingRule
\noindent [S.\ 38]
\[{}'S\varphi=\frac1{GS\varphi+H\frac1{S\varphi}}\qquad\sin v=\operatorname{tg}\frac12{}'v^2\]
\begin{equation*}\tag*{1)}G+H=1\end{equation*}
\begin{equation*}\tag*{2)}
\begin{aligned}
&\surd\left(\frac1{\sin{}'v\operatorname{tang}{}'v}-\frac1{\operatorname{tang}{}'v}\right)
\times\surd\left(\frac1{\sin v\operatorname{tg}v}-\frac1{\operatorname{tg}v}\right)\times\\
&\qquad\left(G+H\frac1{\dfrac1{\sin v\operatorname{tg}v}-\dfrac1{\operatorname{tg}v}}\right)=1
\end{aligned}
\end{equation*}
\[\frac{1+\cos{}'v}2=H\]
\[\frac{1-\cos{}'v}2=G.\]
\ClosingRule
\noindent [S.\ 39]
\[\begin{aligned}
\operatorname{sl}\left(\tfrac12\varpi+(\tfrac12+k)\varpi'\varepsilon\right)
&=-\operatorname{cl}(\tfrac12+k)\varpi'\varepsilon\\
&=-\frac1{c'(\frac12+k)\varpi'}=\frac1{s'k\varpi'}
\end{aligned}\]
\[\frac1{\operatorname{sl}\left(\frac12\varpi+(\frac12+k)\varpi'\varepsilon\right)+u}=s'(k\varpi'-u\varepsilon)\]
\[\frac{\partial s}{\partial\varphi}=\surd(1-xx)\surd\left(1+\frac{xx}{\mu\mu}\right)\]
\clearpage
\SourceLeaf{208}\ArithmeticHead{201}{R}{}
\fancyhead[C]{\scriptsize THEORY OF THE LEMNISCATIC SINE TAKEN IN THE MOST GENERAL SENSE.}
{\small
\[\begin{array}{c|c|c}
\frac12\varpi+(\frac12+k)\varpi'\varepsilon&0&
\frac12\left(e^{(\frac12+k)\frac{\varpi'}\varpi\pi}+e^{-(\frac12+k)\frac{\varpi'}\varpi\pi}\right)\\[1.2em]
\frac12\varpi+(\frac12+k)\varpi'\varepsilon+u&\mp u\varepsilon&
.\quad.\quad.\quad.\quad.\quad.\qquad\qquad+\nu
\end{array}\]}
\ClosingRule
\[\begin{aligned}
(P\varphi)^2={}&\frac{\surd\frac\pi\varpi}{2^{\frac74}\cos\frac18\pi}
\left(1+2e^{-2\pi}\cos4\varphi+2e^{-8\pi}\cos8\varphi+\text{etc.}\right)\\
&-\frac{\surd\frac\pi\varpi}{2^{\frac74}\sin\frac18\pi}
\left(2e^{-\frac12\pi}\cos2\varphi+2e^{-\frac92\pi}\cos6\varphi
+2e^{-\frac{25}2\pi}\cos10\varphi+\text{etc.}\right)
\end{aligned}\]
\[\begin{aligned}
(Q\varphi)^2={}&2^{\frac34}\cos\frac18\pi\surd\frac\pi\varpi
\left(1+2e^{-2\pi}\cos4\varphi+\ldots\right)\\
&+2^{\frac34}\sin\frac18\pi\surd\frac\pi\varpi
\left(2e^{-\frac12\pi}\cos2\varphi+\text{etc.}\right)
\end{aligned}\]
\NumberedItem{9}
\noindent [S.\ 40]
\par\indent The series
\[1-x-x^3+x^6+x^{10}-\text{etc.}\]
\noindent appears to be produced by the expansion of the infinite product
{\small
\[(1-x)(1-x^3)(1-x^5)(1-x^7)(1-x^9)\ldots(1-x^4)(1-x^8)(1-x^{12})\ldots\]}
\par\indent On setting
\[(1-z)(1-zz)(1-z^3)\ldots=\Pi z\]
\noindent one will have
\begin{equation*}\tag*{1)}\frac{\Pi z\Pi z^4}{\Pi z^2}=1-z-z^3+z^6+z^{10}\ldots\end{equation*}
\begin{equation*}\tag*{2)}\frac{\Pi z\Pi z}{\Pi z^2}=1-2z+2z^4-2z^9+2z^{16}-\text{etc.}\end{equation*}
\begin{equation*}\tag*{3)}\frac{(\Pi zz)^2}{\Pi z}=1+z+z^3+[z^6+z^{10}+\ldots]\end{equation*}
{\small
\[\begin{aligned}
(\Pi z)^3={}&(1-z-z^3+z^6+z^{10}\ldots)(1-2z+2z^4-2z^9+2z^{16}\ldots)\\
&\qquad(1-2z^2+2z^8-2z^{18}\ldots)\\
={}&(1+z+z^3+z^6\ldots)(1-2z+2z^4\ldots)^2
\end{aligned}\]}
\par\noindent X1.\hfill26
\clearpage
\SourceLeaf{209}\ArithmeticHead{202}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[p=\frac{(\Pi(-z^4))^2}{\Pi z^8};\quad
q=\frac{2z\Pi(-z^8)\Pi z^{32}}{\Pi z^{16}}=\frac{2z(\Pi z^{16})^2}{\Pi z^8}\]
\[\begin{array}{c|c}
\begin{aligned}
p-q&=\frac{\Pi z.\Pi z}{\Pi z^2}\\[.8em]
p+q&=\frac{\Pi(-z)\Pi(-z)}{\Pi zz}\\[.8em]
\frac{\Pi z\Pi(-z)}{\Pi zz}&=\frac{\Pi zz\Pi zz}{\Pi z^4}
\end{aligned}
&\begin{aligned}
q&=\frac{2z\Pi z^{16}\Pi z^{16}}{\Pi z^8}\\[.8em]
p&=\frac{(\Pi z^8)^5}{(\Pi z^4)^2(\Pi z^{16})^2}\\[.8em]
p-q&=\frac{\Pi z\Pi z}{\Pi zz}\\[.8em]
p+q&=\frac{(\Pi zz)^5}{(\Pi z)^2(\Pi z^4)^2}
\end{aligned}
\end{array}\]
\[\frac1{M\cos\varphi}=\frac{(\Pi z^4)^6}{(\Pi zz)^4}\quad\text{\textit{Demonstr.}}\]
\NumberedItem{10}
\noindent [S.\ 41]
\par\indent If
\[\begin{aligned}
&(1-a^2z^2)(1-a^2z^4)(1-a^2z^6)\ldots\left(1-\frac1{a^2}z^2\right)\left(1-\frac1{a^2}z^4\right)\ldots\\
&\hspace{15em}\times\left(a-\frac1a\right)
\end{aligned}\]
\noindent is assumed to produce
\[P\left(a-\frac1a\right)+Q\left(a^3-\frac1{a^3}\right)+R\left(a^5-\frac1{a^5}\right)\ldots,\]
\noindent then the following will be produced
{\small
\[\begin{gathered}
(1-a^2z^4)(1-a^2z^6)\ldots\times\left(1-\frac1{aa}\right)\left(1-\frac1{a^2}zz\right)\ldots\times\left(az-\frac1{az}\right)\\
P\left(az-\frac1{az}\right)+Q\left(a^3z^3-\frac1{a^3z^3}\right)+\text{etc.}
\end{gathered}\]}
\noindent Therefore
\[\begin{aligned}
&\frac{1-aazz}{1-\frac1{aa}}\left(P\left(az-\frac1{az}\right)+Q\left(a^3z^3-\frac1{a^3z^3}\right)+\text{etc.}\right)
\times\frac{a-\frac1a}{az-\frac1{az}}\\
&\qquad=P\left(a-\frac1a\right)+Q\left(a^3-\frac1{a^3}\right)\ldots
\end{aligned}\]
\noindent Hence it follows
\[Q=zzP,\quad R=z^4Q,\quad S=z^6R\text{ etc.}\]
\ClosingRule
\clearpage\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{[*)}
\SourceLeaf{210}\ArithmeticHead{203}{R}{}
\fancyhead[C]{\scriptsize THEORY OF THE LEMNISCATIC SINE TAKEN IN THE MOST GENERAL SENSE.}
\[\frac{(\Pi z^4)^6}{(\Pi zz)^4}=\frac1{M\cos\zeta};\quad
\frac{(\Pi y^4)^6}{(\Pi yy)^4}=\frac1{M\cos\eta}\quad\text{[*)]}\]
\footnotetext{In the manuscript, to the left of the equals sign, \(M\) appears instead of \(\Pi\) in both cases.]}
\[\boxed{\begin{gathered}
\frac{(\Pi y^2)^6(\Pi z)^4}{(\Pi z^2)^6(\Pi y)^4}=-\frac{\log z}\pi=-\frac\pi{\log y}\\[.7em]
\log y\log z=\pi\pi
\end{gathered}}\]
\NumberedItem{11}
\noindent [S.\ 42]
{\small
\[\begin{aligned}
(P\varphi)^2&=0{,}3522376226\;6118372314&&=A\\
&-0{,}3535519576\;3585935635\cos2\varphi&&=2B[e^{-\frac12\pi}]\\
&+0{,}0013155679\;2352259042\cos4\varphi&&=2Ae^{-2\pi}\\
&-0{,}0000012329\;5741446398\cos6\varphi&&=2B[e^{-\frac12\pi}]e^{-4\pi}\\
&+0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,.\;0856752170\cos8\varphi&&=2Ae^{-8\pi}\\
&-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,.\; .\,.\,.\,.\,.\,.\;1494\cos10\varphi&&=2B[e^{-\frac12\pi}]e^{-12\pi}
\end{aligned}\]}
\[\begin{aligned}
(P\varphi)^2={}&A(1+2e^{-2\pi}\cos4\varphi+2e^{-8\pi}\cos8\varphi+2e^{-18\pi}\cos12\varphi\text{ etc.})\\
&-2B(e^{-\frac12\pi}\cos2\varphi+e^{-\frac92\pi}\cos6\varphi+e^{-\frac{25}2\pi}\cos10\varphi\text{ etc.})
\end{aligned}\]
\[B=(1+\surd2)A,\quad
A=\frac{\surd\frac\pi\varpi}{\cos22\frac12{}^0\surd8[{}^4\!\surd2]}.\]
\noindent [S.\ 43]
\[0=\frac{2^{\frac14}\cos0{,}25}{\surd\frac\pi\varpi}A-\frac{2^{\frac14}\sin0{,}25}{\surd\frac\pi\varpi}B\]
\[\surd\frac12=\frac{2^{\frac14}\cos0{,}25}{\surd\frac\pi\varpi}A+\frac{2^{\frac14}\sin0{,}25}{\surd\frac\pi\varpi}B\]
\[A=2^{-\frac74}\frac{\surd\frac\pi\varpi}{\cos0{,}25},\quad
B=2^{-\frac74}\frac{\surd\frac\pi\varpi}{\sin0{,}25}.\]
\par\hfill26\textsuperscript{*}
\clearpage
\SourceLeaf{211}\ArithmeticHead{204}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{12}
\par\indent If
\[\begin{aligned}
&(1+ax)(1+ax^3)(1+ax^5)\ldots\left(1+\frac xa\right)\left(1+\frac{x^3}a\right)\left(1+\frac{x^5}a\right)\ldots=K
\end{aligned}\]
\noindent is assumed to yield
\[+\frac R{aa}+\frac Qa+P+Qa+Raa+\ldots,\]
\noindent it will yield
{\small
\[\begin{gathered}
(1+ax^3)(1+ax^5)\ldots\left(1+\frac1{ax}\right)\left(1+\frac xa\right)\ldots
=K\times\frac{1+\frac1{ax}}{1+ax}\;\text{[*)]}\\
\ldots+\frac R{x^4}\frac1{aa}+\frac Q{xx}\frac1a+P+Qxxa+Rx^4aa+\ldots
\end{gathered}\]}
\footnotetext{In the manuscript, to the left of the equals sign, negative signs appear instead of positive signs.]}
\noindent Therefore]
\[\begin{aligned}
[K]&=\ldots\frac R{x^3}.\frac1a+\frac Qx+Pxa+Qx^3aa+\text{etc.}\\
&=\ldots Q\left[\frac1a+\right]P[+]Q[a+]R[aa+\ldots]\\
&=P\left(1+x\left(a+\frac1a\right)+x^4\left(aa+\frac1{aa}\right)+x^9\left(a^3+\frac1{a^3}\right)\ldots\right).
\end{aligned}\]
\ClosingRule
\par\indent If the square [of \(K\)] yields
\[+\frac Qa+P+Qa\text{ etc.,}\]
\noindent then one will have
{\small
\[\begin{gathered}
[\ldots+]\frac P{xxaa}[+]\frac Q{xxa}[+]\frac R{xx}[+]\frac S{xx}a[+]\frac T{xx}[aa+\ldots]\\
{}[=\ldots+]\frac R{x^4aa}[+]\frac Q{xxa}[+]P[+]Qxxa[+]Rx^4[aa+\ldots]
\end{gathered}\]}
\noindent [Therefore]
{\small
\[\begin{aligned}
[K^2={}]P[+]&Q\left[\left(a+\frac1a\right)+\right]Pxx\left[\left(aa+\frac1{aa}\right)+\right]
Qx^4\left[\left(a^3+\frac1{a^3}\right)+\right]\\
&Px^8\left[\left(a^4+\frac1{a^4}\right)+\right]Qx^{12}\left[\left(a^5+\frac1{a^5}\right)+\right]
Px^{18}\left[\left(a^6+\frac1{a^6}\right)+\text{etc.}\right]
\end{aligned}\]}
\clearpage
\SourceLeaf{212}\ArithmeticHead{205}{R}{}
\fancyhead[C]{\scriptsize THEORY OF THE LEMNISCATIC SINE TAKEN IN THE MOST GENERAL SENSE.}
\NumberedItem{13}
\noindent [S.\ 45]
\[\begin{aligned}
T&=0&\varphi&=k\varpi+\tfrac12l\varpi'\surd-1\\
W&=0&\varphi&=(k+\tfrac12)\varpi+(l+\tfrac12)\varpi\surd-1
\end{aligned}\]
{\small
\[\begin{aligned}
Tn\varpi={}&\frac\varpi\pi\sin n\pi
\left(1+\frac{4\sin n\pi^2}{\left(e^{\frac{\varpi'}\varpi\pi}-e^{-\frac{\varpi'}\varpi\pi}\right)^2}\right)\\
&\quad\left(1+\frac{4\sin n\pi^2}{\left(e^{2\frac{\varpi'}\varpi\pi}-e^{-2\frac{\varpi'}\varpi\pi}\right)^2}\right)\ldots
\end{aligned}\]}
\[Qn\varpi=\left(1-\frac{4\sin n\pi}{\left(e^{\frac12\frac{\varpi'}\varpi\pi}+e^{\frac12\frac{\varpi'}\varpi\pi}\right)^2}\right)\ldots\]
\ClosingRule
\[\begin{aligned}
&\sin\varphi\left(1-\frac{2\cos\varphi}{x+x^{-1}}\right)\left(1+\frac{2\cos\varphi}{x+x^{-1}}\right)
\left(1-\frac{2\cos\varphi}{xx+x^{-2}}\right)(1+\ldots)\text{ etc.}\\
&\qquad=\frac{\dfrac{\sin\varphi}{x^{\frac14}}-\dfrac{\sin3\varphi}{x^{\frac94}}+\dfrac{\sin5\varphi}{x^{\frac{25}4}}\ldots}
{\dfrac1{x^{\frac14}}+\dfrac1{x^{\frac94}}+\dfrac1{x^{\frac{25}4}}\ldots}
\end{aligned}\]
\noindent [S.\ 46]
\[\begin{aligned}
&\left(1-\frac{2\cos2\varphi}{xx+\frac1{xx}}\right)
\left(1-\frac{2\cos2\varphi}{x^6+\frac1{x^6}}\right)
\left(1-\frac{2\cos2\varphi}{x^{10}+\frac1{x^{10}}}\right)\text{ etc.}\\
&\qquad=\frac{1-\dfrac{2\cos2\varphi}{xx}+\dfrac{2\cos4\varphi}{x^8}-\dfrac{2\cos6\varphi}{x^{18}}+\text{etc.}}
{1+\dfrac2{x^8}+\dfrac2{x^{32}}+\text{etc.}}
\end{aligned}\]
\[\frac{x^4+1}{x^4+2xx+1}.\frac{x^{12}+1}{x^{12}+2x^6+1}\ldots
=\frac{1-\dfrac2{x^8}+\dfrac2{x^{32}}-\text{etc.}}{1+\dfrac2{x^2}+\dfrac2{x^8}+\text{etc.}}\]
\ClosingRule
{\small
\[\begin{aligned}
&1+2y+2y^4+2y^9+\ldots\\
&\qquad=\frac{(1+y)^2(1+y^3)^2(1+y^4)^2(1+y^5)^2(1+y^7)^2\ldots}
{(1+yy)(1+y^6)(1+y^8)(1+y^{10})(1+y^{14})\ldots}.
\end{aligned}\]}
\clearpage
\SourceLeaf{213}\ArithmeticHead{206}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{14}
\noindent [S.\ 51]
\[x=e^{\frac12\frac{\varpi\pi}{\varpi'}};\quad a=\cos\varphi+\varepsilon\sin\varphi\]
{\small
\[T\varphi=\frac\varpi\pi\sin\varphi\,
\frac{\begin{gathered}(1-x^4a^2)(1-x^8a^2)(1-x^{12}a^2)\ldots\\
\left(1-\frac{x^4}{a^2}\right)\left(1-\frac{x^8}{a^2}\right)\left(1-\frac{x^{12}}{a^2}\right)\text{ etc.}\end{gathered}}
{(1-x^4)^2(1-x^8)^2(1-x^{12})^2\text{ etc.}}\]
\[W\varphi=\frac{\begin{gathered}(1+xxaa)(1+x^6aa)(1+x^{10}aa)\ldots\\
\left(1+\frac{x^2}{aa}\right)\left(1+\frac{x^6}{a^3}\right)\left(1+\frac{x^8}{a^3}\right)\text{ etc.}\end{gathered}}
{(1+x^2)^2(1+x^6)^2(1+x^{10})^2\text{ etc.}}.\]
}
\ClosingRule
\begin{center}
We had begun to consider the lemniscatic functions\\
on 1797. Januar. 8.
\end{center}
\par\bigskip\centerline{\rule{.35\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{214}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{DIFFERENTIATION OF\\ARITH[METIC]-GEOM[ETRIC] MEANS.}
\HistoricCitation{[From Scheda Ae, Varia, Julius 1800, S.\ 6.]}
\begin{center}1.\end{center}
\par\indent Since for any value of \(n\) one has
\[M(x+nx,\;y+ny)=M(xy)+nM(x,y)\]
\noindent on differentiating with respect to \(n\) one will have
\[\begin{aligned}
\frac{dM(x+nx,y+ny)}{dn}
&=\frac{dM(x+nx,y+ny)}{d(x+nx)}.\frac{d(x+nx)}{dn}\\
&\quad+\frac{dM(x+nx,y+ny)}{d(y+ny)}.\frac{d(y+ny)}{dn}=M(x,y)
\end{aligned}\]
\noindent or
\[\frac{x\,dM(x,y)}{dx}+\frac{y\,dM(x,y)}{dy}=M(x,y).\]
\begin{center}2.\end{center}
\par\indent Further, one obtains
\begin{equation*}\tag*{(1)}
\frac{dM(x,y)}{dx}=\frac12\frac{dM(x,y)}{dx'}+\frac12\frac{y'}x\frac{dM(x,y)}{dy'}
\end{equation*}
\begin{equation*}\tag*{(2)}
\frac{dM(x,y)}{dy}=\frac12\frac{dM(x,y)}{dx'}+\frac12\frac{y'}y\frac{dM(x,y)}{dy'}.
\end{equation*}
\noindent Hence from (1)
{\small
\[\begin{aligned}
\frac{dM(x,y)}{dx}&=\frac12\frac Mx+\frac12\left(1-\frac{x'}x\right)\frac{dM(x',y')}{dx'}\\
&=M\left(\frac1{2x}+\frac14\frac1{xx'}(x-x')+\frac18\frac1{xx'x''}(x-x')(x'-x'')\ldots\right)
\end{aligned}\]}
\clearpage\SourceLeaf{215}\ArithmeticHead{208}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
{\small
\[\begin{aligned}
\frac{dM(x,y)}{dx}&=\frac12.\frac Mx+\frac{2x'(x'x'-y'y')}{x(xx-yy)}.\frac{dM(x',y')}{dx'}\\
&=\frac M{2x}\left(1+\frac{2(x'x'-y'y')}{xx-yy}+\frac{4(x''x''-y''y'')}{xx-yy}\ldots\right)
\end{aligned}\]
\[\begin{aligned}
\frac{dM(x,y)}{dy}&=\frac12.\frac M{x'}+\frac12\left(\frac{y'}y-\frac{y'}{x'}\right)\frac{dM(x',y')}{dy'}\\
&=\frac12.\frac M{x'}+\frac{2y'}y.\frac{x'x'-y'y'}{xx-yy}.\frac{dM(x',y')}{dy'}\\
&=\frac12.\frac M{x'}\left(1+2\frac{y'(x'x'-y'y')}{y(xx-yy)}+4\frac{y''(x''x''-y''y'')}{y(xx-yy)}\ldots\right)
\end{aligned}\]
\[dM(x,y)=M\times
\begin{array}{@{}l@{}}
dx\times\dfrac1{2x(xx-yy)}\{xx-yy+2(x'x'-y'y')+4(\ldots\quad\}\\[1.2em]
dy\times\dfrac1{2y(xx-yy)}\{xx-yy-2(x'x'-y'y')-4(\ldots\quad\}
\end{array}\]
}
\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{216}\NoSourceHead
\SourceGroup{VII}
\HistoricTitle{ALGORITHMS RELATING TO\\AR[ITHMETIC]-GE[OMETRIC] MEANS.}
\HistoricCitation{[From Scheda Af, Mémoires de Mathematique, Bronsuic 1801.]}
\NumberedItem{1}
\noindent [S.\ 11]
\[\boxed{\begin{gathered}
\begin{array}{ll}
a&b\\[.3em]
a'=\frac12(a+b)&b'=\surd ab\\[.3em]
a''=\frac12(a'+b')&b''=\surd a'b'\\[.3em]
a'''=\frac12(a''+b'')&b'''=\surd a''b''
\end{array}\\
\text{etc.}\\[.3em]
a^\infty=b^\infty=M(a,b)
\end{gathered}}\]
\[\boxed{\begin{gathered}
\begin{array}{ll}
A=a&B=\surd(aa-bb)\\[.3em]
A'=\frac12(A+B)&B'=\surd AB\\[.3em]
A''=\frac12(A'+B')&B''=\surd A'B'\\[.3em]
A'''=\frac12(A''+B'')&B'''=\surd A''B''
\end{array}\\
\text{etc.}\\[.3em]
A^\infty=B^\infty=M(A,B)
\end{gathered}}\]
\[\boxed{4(a'-b')(a'+b')=8(a'-b')a''=(a-b)^2}\]
\par\noindent X1.\hfill27
\clearpage\SourceLeaf{217}\ArithmeticHead{210}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{2}
{\small
\begin{equation*}\tag*{[1]}
\begin{aligned}
z&=\frac14\frac BA\frac a{a'}\surd\frac{a'}{a''}\;{}^4\!\surd\frac{a''}{a'''}\ldots\\
&=\frac{\frac14B}{\surd(a'\surd(a''\surd(a'''\surd(a^{\mathrm{IV}}\ldots\surd(a^n\ldots a^\infty)))))}
\end{aligned}
\end{equation*}
\[\begin{aligned}
\log z={}&\log B-\log4-\tfrac12(\log a'+\tfrac12(\log a''+\tfrac12(\log a'''+\tfrac12(\log a^{\mathrm{IV}}+\ldots\\
&\qquad\ldots+\tfrac12(\log a^n+\ldots+\log a^\infty)))))
\end{aligned}\]}
\begin{equation*}\tag*{[2]}z=e^{-\frac\pi2.\frac{M(a,b)}{M(A,B)}}\end{equation*}
\begin{equation*}\tag*{[3]}
\log\operatorname{brigg}\left(\log\frac1z\right)+0{,}1660958116=\log M(a,b)-\log M(A,B)
\end{equation*}
{\small
\begin{equation*}\tag*{[4]}
\frac{\partial z}z=\frac{\partial B(M(a,b))^2}{Bbb}
=\frac\pi2\frac{M(a,b)\partial M(A,B)-M(A,B)\partial M(a,b)}{M(A,B)^2}
\end{equation*}}
\begin{equation*}\tag*{[5]}ff=\frac{z\partial B}{Bbb\partial z}\end{equation*}
\[2ff'=\frac1{Bbb}-\frac{z\partial B}{BBbb\partial z}+\frac{2z\partial B}{b^4\partial z}-\]
\NumberedItem{3}
\[1+2zz+2z^8+2z^{18}\ldots=p=\surd\frac a{M(a,b)},\]
\[1-2zz+2z^8-2z^{18}\ldots=q=\surd\frac b{M(a,b)},\]
\[2z^{\frac12}+zz^{\frac92}+2z^{\frac{25}2}+\text{etc.}=r=\surd\frac B{M(a,b)}.\]
\[p^4=q^4+r^4\]
{\small
\[\begin{aligned}
p^4-2r^4=q^4-r^4=2q^4-p^4
&=1-24\left(\frac{zz}{1+zz}+\frac{3z^6}{1+z^6}+\frac{5z^{10}}{1+z^{10}}+\text{etc.}\right)\\
&=1-12z\frac{\partial(1+zz)(1+z^6)(1+z^{10})\ldots}{(1+zz)(1+z^6)(1+z^{10})\ldots}.
\end{aligned}\]}
\[\text{that product}={}^6\!\surd\frac{2z^{\frac12}pp}{qr}
={}^6\!\surd\frac{2z^{\frac12}a}{\surd bB}={} ^{12}\!\surd\frac{4zaa}{bB}.\]
\clearpage\SourceLeaf{218}\ArithmeticHead{211}{R}{ARITHMETIC-GEOMETRIC MEANS.}
\NumberedItem{4}
\noindent [S.\ 12]
\begin{equation*}\tag*{[6]}\frac{\partial z}z=\frac{\partial B}{Bbbff}=\frac{2\partial\varphi}{\sin2\varphi.ff}\end{equation*}
\begin{equation*}\tag*{[7]}\log z=-\frac\pi2.\frac Ff\end{equation*}
\[F=-\frac2\pi f\log z\]
\[\frac{\partial^2z}{z\partial B^2}-\frac{\partial z^2}{zz\partial B^2}=\frac1{Bbbff}\]
\[-\frac{\partial z^2}{zz\partial B^2}-\frac{\partial z\partial^2B}{z\partial B^3}=\frac1{Bbbff}\]
\[\frac{B''}{zB'^3}+\frac1{zzB'^2}+\frac1{Bbbff}=0\]
\begin{equation*}\tag*{[8]}zB''+B'+\frac{zzB'^3}{Bbbff}\;[=0]\end{equation*}
\ClosingRule
\[\partial\frac{rr}{pp}=\frac{2r}{p^3}(p\partial r-r\partial p)\]
\[q^4=\frac{2z}{pr\partial z}(p\partial r-r\partial p)\]
\[B'=\frac{q^4rr}{pp}=bbffB\]
\ClosingRule
\begin{equation*}\tag*{[9]}
\left\{\begin{aligned}
f={}&\mathrm{A}(1+\tfrac14xx+\tfrac14.\tfrac9{16}x^4\ldots)\\
&+\mathrm{B}(x^{-1}+\tfrac14x^{-3}+\tfrac14.\tfrac9{16}x^{-5}\ldots)
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[10]}-\frac\pi2(fF'-Ff')=\frac1{Bbb}\end{equation*}
\[\frac{\partial z}z=\frac{2\partial\varphi}{\sin2\varphi.ff},\]
\begin{equation*}\tag*{[11]}z=\tfrac12\sin2\varphi.ff\frac{\partial z}{\partial\varphi}\end{equation*}
\[\log z=\frac1{ff}\log\operatorname{tang}\varphi+\int\log\operatorname{tang}\varphi\frac{f'}{f^3}[2d\varphi]\]
\begin{equation*}\tag*{[12]}(x^3-x)f''+(3xx-1)f'+xf=0.\end{equation*}
\par\hfill27\textsuperscript{*}
\clearpage\SourceLeaf{219}\ArithmeticHead{212}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{5}
\noindent [S.\ 13]
\begin{center}\textit{Observation}\end{center}
\[\frac{\text{Med. inter }1\text{ et }\surd2-1}{\text{Med. inter }1\text{ et }\surd(2\surd2-2)}=\surd\frac12\]
\ClosingRule
\begin{center}\textbf{Theorem.}\end{center}
\[\frac{\partial^2m}{\partial z^2}.zz+\frac{\partial m}{\partial z}.z+\frac{ss}{m^3}=0\]
\[\left[\frac{ss}{m^3}\right]=r^4m\]
\[m=\frac1{pp},\quad m'=-\frac{2p'}{p^3},\quad m''=\frac{6p'p'}{p^4}-\frac{2p''}{p^3}\]
\[-2p''\frac{zz}{p^3}+6p'p'\frac{zz}{p^4}-2p'\frac z{p^3}+\frac{r^4}{pp}\;[=0]\]
\[2p''zz-\frac{6p'p'}pzz+2p'z-r^4p=0\]
\[2q''zz-\frac{6q'q'}qzz+2q'z+r^4q=0\]
\[r^4=2z\left(\frac{p'}p-\frac{q'}q\right).\]
\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{220}\NoSourceHead
\SourceGroup{VIII}
\HistoricTitle{[THE BILINEAR ALGORITHM.]}
\HistoricCitation{[From Scheda An, sacred to Ceres, Pallas, Iuno, Febr.\ 1805.]}
\NumberedItem{1}
\noindent [S.\ 37]
\par\indent Four quantities \(a,b,A,B\) are given; from them one forms in the following order
{\small\setlength{\arraycolsep}{3pt}
\[\begin{array}{lllll}
2a'=a+b,&b'b'=ab,&cc=aa-bb,&c=\frac12({}'a-{}'b),&cc=4a'c',\\[.5em]
2a''=a'+b',&b''b''=a'b',&c'^{2}=a'^{2}-b'^{2},&c'=\frac12(a-b),&c'^{2}=4a''c'',\\[.5em]
2a'''=a''+b'',&b'''^{2}=a''b'',&c''^{2}=a''^{2}-b''^{2},&c''=\frac12(a'-b'),&c''^{2}=4a'''c'''
\end{array}\]
\begin{center}etc.\end{center}}
\[\text{Grenze}=h.\]
\par\indent If one sets
\begin{equation*}\tag*{[1]}
\left\{\begin{aligned}
x^2&=\frac{c}{4a'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}
=\frac{ca'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}{4a'a''^{\frac12}a'''^{\frac14}\ldots}\\[.8em]
&=\frac{c}{4a'}\left(\frac{a'}{a''}\right)^{\frac12}\left(\frac{a''}{a'''}\right)^{\frac14}\left(\frac{a'''}{a^{\mathrm{IV}}}\right)^{\frac18}\ldots\\[.8em]
&=\frac{cb'^{\frac12}b''^{\frac14}\ldots}{4b''b'''^{\frac12}\ldots}
\end{aligned}\right.
\end{equation*}
\[x^4=\frac{a-b}{8a''}\left(\frac{a''}{a'''}\right)^{\frac12}\left(\frac{a'''}{a^{\mathrm{IV}}}\right)^{\frac14}\text{etc.,}\]
\noindent then
\begin{equation*}\tag*{[2]}
\left\{\begin{aligned}
a&=h(1+2x^4+2x^{16}+2x^{36}+\ldots)^2\\
b&=h(1-2x^4+2x^{16}-2x^{36}+\ldots)^2\\
c&=h(2x+2x^9+2x^{25}+\ldots)^2.
\end{aligned}\right.
\end{equation*}
\clearpage\SourceLeaf{221}\ArithmeticHead{214}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent Furthermore
\begin{equation*}\tag*{[3]}
\left\{\begin{gathered}
\begin{array}{ll}
A'=\frac12(A+B),& B'=\dfrac{2ABa'}{b'(A+B)}\\[.7em]
A''=\frac12(A'+B'),& B''=\dfrac{2A'B'a''}{b''(A'+B')}\\[.7em]
A'''=\frac12(A''+B''),& B'''=\dfrac{2A''B''a'''}{b'''(A''+B'')}
\end{array}\\
\text{etc.}
\end{gathered}\right.
\end{equation*}
\noindent If one determines \(H\) by the equation
\begin{equation*}\tag*{[4]}
H=\frac{hA'^{\frac12}A''^{\frac14}A'''^{\frac18}\ldots}{a'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}
=\frac{chA'^{\frac12}A''^{\frac14}A'''^{\frac18}\ldots}{4x}
\end{equation*}
\noindent and \(y\) by [equation [7] given further below], then
\begin{equation*}\tag*{[5]}
\left\{\begin{aligned}
A&=H\left(1+\left(y+\frac1y\right)x^4+\left(yy+\frac1{yy}\right)x^{16}+\text{etc.}\right)^2\\[.5em]
B&=H\left(1-\left(y+\frac1y\right)x^4+\left(yy+\frac1{yy}\right)x^{16}-\text{etc.}\right)^2
\end{aligned}\right.
\end{equation*}
\NumberedItem{2}
\noindent [S.\ 38]
\[\begin{gathered}
\frac ba=\cos2M,\quad\frac{a'}a=\cos M^2\\[.4em]
\frac{b'}{a'}=\cos2M'\\
\text{etc.}
\end{gathered}\]
\[\operatorname{tg}M^2=\sin2M'\]
\[a^\infty=a\cos M^2\cos M'^{2}\cos M''^{2}\text{ etc.}\]
\begin{equation*}\tag*{[6]}
\left\{\begin{gathered}
\sin\varphi\;\surd\sin2M=\operatorname{tg}\psi\\
\sin\varphi'\;\surd\sin2M'=\operatorname{tg}\psi'\\
\sin\varphi''\;\surd\sin2M''=\operatorname{tg}\psi''\\
\text{etc.}\\
\sin2\psi'=\operatorname{tg}\psi\;\surd\sin2M
\end{gathered}\right.
\end{equation*}
\[\frac{\sin\varphi'}{\sin\varphi}=\frac{\cos M^2}{\cos\psi'^{2}}\]
\clearpage\SourceLeaf{222}\ArithmeticHead{215}{R}{THE BILINEAR ALGORITHM.}
{\small
\[\begin{aligned}
\sin\varphi^\infty&=\sin\varphi\frac{\cos M^2.\cos M'^{2}.\cos M''^{2}\ldots}{\cos\psi'^{2}.\cos\psi''^{2}.\cos\psi'''^{2}\ldots}\\
&=\frac{a^\infty\sin\varphi}{a\cos\psi'^{2}.\cos\psi''^{2}.\cos\psi'''^{2}\ldots}
\end{aligned}\]}
\noindent [An example \(2M=75^0\) follows]
\ClosingRule
\par\medskip\noindent [S.\ 39]
\[\begin{aligned}
xx&=\frac{\sin2M}{4\cos M^2.\cos M'.\cos M''^{\frac12}.\cos M'''^{\frac14}\ldots}\\[.6em]
&=\frac{\operatorname{tang}M}{2\cos M'.\cos M''^{\frac12}.\cos M'''^{\frac14}\ldots}
\end{aligned}\]
\[\frac{2x+2x^9+\ldots}{1+2x^4+\mathord{.}\;\mathord{.}}=\surd\sin2M\]
\[\frac{1-2x^4+2x^{16}+\ldots}{1+2x^4+2x^{16}+\ldots}=\surd\cos2M\]
\[\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{1+\left(yy+\frac1{yy}\right)x^4+\left(y^4+\frac1{y^4}\right)x^{16}+\ldots}=\operatorname{tg}\psi\]
\begin{equation*}\tag*{[7]}y+\frac1y=2\sin\varphi^{(\infty)}\end{equation*}
\noindent [Numerical calculations follow].
\NumberedItem{3}
\noindent [S.\ 40]
\par\indent Another method:
\[\begin{aligned}
\operatorname{tg}\omega&=\operatorname{tg}\varphi\;\surd(1-\sin2M^2.\sin\varphi^2)\\[.6em]
\operatorname{tg}\omega'&=\operatorname{tg}2\omega.\surd\cos2M=\operatorname{tg}2\omega.\surd\frac ba\\[.6em]
\operatorname{tg}\omega''&=\operatorname{tg}2\omega'.\surd\cos2M'=\operatorname{tg}2\omega'.\surd\frac{b'}{a'}\\[.6em]
\operatorname{tg}\omega'''&=\operatorname{tg}2\omega''.\surd\cos2M''=\operatorname{tg}2\omega''.\surd\frac{b''}{a''}
\end{aligned}\]
\begin{center}etc.\end{center}
\noindent Then \(\varphi^\infty\) is the last term of the series \(\omega,\;\frac12\omega',\;\frac14\omega'',\;\frac18\omega'''\) etc.
\clearpage\SourceLeaf{223}\ArithmeticHead{216}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
{\small
\begin{equation*}\tag*{[8]}
\sin\varphi=\frac{1+2x^4+\ldots}{2x+2x^9+\ldots}.
\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{1+\left(yy+\frac1{yy}\right)x^4+\ldots}
\end{equation*}
\[\begin{gathered}
\surd(1-\sin2M^2.\sin\varphi^2)=\\[-.5em]
\frac{\surd\,1-2xx+2x^8+\ldots)\;\surd\left(1-xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right)+\ldots\right)}{1+\left(yy+\frac1{yy}\right)x^4+\ldots}
\end{gathered}\]}
\noindent [There follow transformations of the series occurring here into products, which are presented much more fully and clearly in the treatise Werke III, S.\ 446 ff.\ and which are therefore not printed; at the bottom of the same page there is also the formula:]
{\small
\begin{equation*}\tag*{[9]}
\begin{aligned}
\operatorname{tang}\varphi={}&\left[\frac1i.\right]
\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\ldots}\\[.6em]
&.\frac{1+2x^4+2x^{16}+\ldots}{1-2x^4+2x^{16}-\ldots}\;\text{[*)]}
\end{aligned}
\end{equation*}}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}
\par\smallskip\noindent [*) In the manuscript the second factor reads
\[\frac{1-2x^4+2x^{16}\ldots}{1+2x^4-2x^{16}\ldots}\mathpunct{\raisebox{.5ex}{.}}\Bigr]\]
\ClosingRule
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{224}\NoSourceHead
\SourceGroup{IX}
\HistoricTitle{[THE RELATION AMONG THE INFINITELY MANY VALUES OF THE ARITHMETIC-GEOMETRIC MEAN. DIRECT APPLICATION OF THE THEORY TO THE ELLIPTIC TRANSCENDENTS AND TO THE RECTIFICATION OF THE ELLIPSE.]}
\NumberedItem{1}
\HistoricCitation{[From Notebook 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, begun in May 1809, S.\ 6.]}
\par\indent Arithm[etic-geometric] mean between \(A\) and \(B=M\)
\[\begin{array}{ll}
a=A,&b=\surd(AA-BB)=C\\
a'=\frac12(a+b),&b'=\surd ab\\
a''=\frac12(a'+b'),&b''=\surd a'b'
\end{array}\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\begin{center}Mean [between \(a\) and \(b\)] \(=m\).\end{center}
{\small
\begin{equation*}\tag*{[1]}
M=\frac{k\pi m}{\log16+2\log\frac{a'}B-\log\frac{a'}{a''}-\frac12\log\frac{a''}{a'''}-\frac14\log\frac{a'''}{a^{\mathrm{IV}}}-\ldots}
\end{equation*}}
\begin{equation*}\tag*{[2]}
=\frac{\frac12k\pi m}{\log4+\log\frac{a'}B-\frac12\log\frac{a'}{a''}-\text{etc.}}
\end{equation*}
\begin{equation*}\tag*{[3]}\log\tfrac12k\pi=9{,}8339042\end{equation*}
\begin{equation*}\tag*{[4]}
\left.\begin{aligned}
c'c'+2c''c''+4c'''c'''+\text{etc.}\\
+C'C'+2C''C''+4C'''C'''+\text{etc.}
\end{aligned}\right\}=\frac12aa-\frac{2mM}{\pi}.
\end{equation*}
\ClosingRule
\par\bigskip\noindent\small X1.\hfill28\normalsize
\clearpage\SourceLeaf{225}\ArithmeticHead{218}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\HistoricCitation{[A leaf in Fg, box 46a, watermark FHF 1810.]}
\HistoricTitle{Arithmetic-geometric means.}
\NumberedItem{2}
\[\begin{aligned}
m&=\mu(1+2x+2x^4+2x^9+\text{etc.})^2\\
n&=\mu(1-2x+2x^4-2x^9+\text{etc.})^2\\
\surd(mm-nn)&=\mu(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\text{etc.})^2
\end{aligned}\]
\par\indent Let the AG mean between \(m\) and \(\surd(mm-nn)\) be \(=\lambda\). One then has
\[\lambda=\frac{\pi\mu}{\log\frac1x}\quad\text{oder}\quad x=e^{-\frac{\pi\mu}{\lambda}}.\]
\noindent For \textsc{Brigg}'s logarithms one obtains \(\lambda=\dfrac{a\mu}{\log\frac1x}\), where \(\log a=0{,}1349342\).
\par\indent One may also use the following formula:
\[\begin{aligned}
x&=\frac{mm-nn}{16m'.\surd m''.{}^4\!\surd m'''.{}^8\!\surd m^{\mathrm{IV}}.\mathbin{\&}\mathrm c}\\[.5em]
&=\frac{m-n}{8\surd m''.{}^4\!\surd m'''.{}^8\!\surd m^{\mathrm{IV}}\ldots}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\par\smallskip\hrule\vspace{2pt}\hrule
\begin{center}\textls[120]{Example}\end{center}
{\small\setlength{\tabcolsep}{10pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}\begin{tabular}{rrrr}
3,0000000&0,4771213&3,0000000&0,4771213\\
1,0000000&0,0000000&2,8284270&0,4515450\\\hline
2,0000000&0,3010300&2,9142135&0,4645214\\
1,7320508&0,2385606&2,9129510&0,4643332\\\hline
1,8660254&0,2709175&2,9135822&0,4644273\\
1,8612098&0,2697953&&\\\hline
1,8636176&0,2703568&0,2703567&9,6989700\\
1,8636159&0,2703564&0,2709175&0,5716671\\[-.6em]
\multicolumn{2}{c}{\rule{12.5em}{.4pt}}&\rule{5.5em}{.4pt}&\rule{5.5em}{.4pt}\\[-.5em]
1,8636167&0,2703566&0,2706371&9,1273029\\\cline{1-2}\noalign{\vskip2pt}\cline{1-2}
&&0,3010300&
\end{tabular}\end{center}}
\clearpage\SourceLeaf{226}\ArithmeticHead{219}{R}{\scriptsize THE INFINITELY MANY VALUES OF THE ARITHM.-GEOM.\ MEAN.}
\noindent\begin{minipage}[t]{.48\linewidth}
\[\begin{array}{lr}
a\ .\ .\ .\ .&0{,}1349342\\
\mu\ .\ .\ .\ .&0{,}2703566\\
\mathrm C.\lambda\ .\ .\ .&9{,}5355727\\\hline
&9{,}9408635\\
&0{,}8726970\\
x\ .\ .\ .\ .&9{,}1273030
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.48\linewidth}
\[0{,}6396307=\text{Canon }\left[=\frac\mu\lambda\right]\]
\end{minipage}
\par\medskip\hrule
\NumberedItem{3}
\par\indent The AG means take a different form if one chooses the negative value for one of \(n'\;n''\;n'''\;\&\mathrm c\): yet all the results are contained in the following form:
\begin{equation*}\tag*{[1]}
\frac1{(\mu)}=\frac1\mu+\frac{4ik}\lambda\mathpunct{\raisebox{.5ex}{.}}
\end{equation*}
\begin{center}\textls[120]{Example of an imaginary value of the AG mean.}\end{center}
{\small\setlength{\arraycolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\[\begin{array}{rrr rrr}
3{,}0000000&&0{,}4771213&0^0&&\\
1{,}0000000&&0{,}0000000&360^0&&\\\hline
2{,}0000000&&0{,}3010300&0^0&&\\
-1{,}7320508&&0{,}2385606&180^0&&\\\hline
0{,}1339746&&9{,}1270225&0^0&&\\
&+1{,}8612098i&0{,}2697953&90^0&&\\\hline
0{,}0669873&+0{,}9306049i&9{,}9698876&85^0&52'&58''{,}10\\
0{,}3530969&+0{,}3530969i&9{,}6984089&45&0&0\\\hline
\overline0{,}2100421&+0{,}6418509i&9{,}8295254&71&52&46{,}58\\
0{,}2836930&+0{,}6208239i&9{,}8341482&65&26&29{,}05\\\hline
0{,}2468676&+0{,}6313374i&9{,}8311572&68&38&36{,}05\\
0{,}2470649&+0{,}6324002i&9{,}8318368&68&39&37{,}82\\\hline
0{,}2469962\frac12&+0{,}6318688i&9{,}8314971&68&39&6{,}95\\
0{,}2469962\frac12&+0{,}6318685i&9{,}8314970&68&39&6{,}93\\\hline
0{,}2469962\frac12&+0{,}6318686\frac12i&9{,}8314970\frac12&68&39&6{,}94
\end{array}\]}
\[\frac1{(\mu)}=+0{,}5365910-1{,}3728774i=\frac1\mu+\frac{4i}\lambda.\]
\par\bigskip\hfill\small28\textsuperscript{*}\normalsize
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{227}\ArithmeticHead{220}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{4}
\HistoricTitle{A beautiful theorem.}
\begin{equation*}\tag*{[2]}
\frac{\dfrac{2\partial m}m-\dfrac{2\partial n}n}{mm-nn}
=\frac{\dfrac{\pi\partial\lambda}\lambda-\dfrac{\pi\partial\mu}\mu}{\lambda\mu}.
\end{equation*}
\par\indent The preceding equation can be integrated by means of a series if one puts it in the following form:
\[\frac{2\mu\mu}{mm-nn}\left(\frac{dm}m-\frac{dn}n\right)=-\pi d\frac\mu\lambda.\]
\par\indent The main point of the proof of the theorem overleaf is as follows. If one puts
\[\frac nm=a,\quad\frac{\surd(mm-nn)}m=b,\quad\frac m\lambda=A,\quad\frac m\mu=B,\]
\noindent then one has
\[\begin{aligned}
A&=1+\frac14aa+\frac14.\frac9{16}a^4+\frac{1.9.25}{4.16.64}a^6+\text{etc.}\\[.5em]
B&=1+\frac14bb+\frac14.\frac9{16}b^4+\frac{1.9.25}{4.16.64}b^6+\text{etc.}
\end{aligned}\]
\begin{equation*}\tag*{(1)}
aA+(3aa-1)\frac{dA}{da}+(a^3-a)\frac{ddA}{da^2}=0,
\end{equation*}
\[bB+(3bb-1)\frac{dB}{db}+(b^3-b)\frac{ddB}{db^2}=0,\;\text{[*)]}\]
\noindent whence
\begin{equation*}\tag*{(2)}
aB+(3aa-1)\frac{dB}{da}+(a^3-a)\frac{ddB}{da^2}=0.
\end{equation*}
\noindent From (1) and (2) it follows, if we take
\[\frac{BdA}{da}-\frac{AdB}{da}=u\]
\noindent as our substitution, that
\[(3aa-1)u+(a^3-a)\frac{du}{da}=0\]
\noindent or
\[(a^3-a)u=\text{Const.}\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}
\par\smallskip\noindent [*) The manuscript has \(b^3-a\) instead of \(b^3-b\).]
\clearpage\SourceLeaf{228}\ArithmeticHead{221}{R}{\scriptsize THE INFINITELY MANY VALUES OF THE ARITHM.-GEOM.\ MEAN.}
\par\indent Now for \(a=1,\;b=0\) one has
\[\begin{gathered}
A=\infty,\quad(a^3-a)A=0;\\[.4em]
B=1;\quad\frac{dA}{da}=\infty,\\[.5em]
(a^3-a)\frac{dA}{da}=-\frac2\pi,\quad\frac{dB}{da}=-\frac12,\\[.5em]
(a^3-a)u=-\frac2\pi.
\end{gathered}\]
\NumberedItem{5}
\begin{center}\textls[120]{Summation of a series in which the logarithms of the terms form an arithmetic progression of the second order.}\end{center}
\par\indent Let the logarithms of three successive terms be:
\[a-b-c,\quad a,\quad a+b-c\]
\noindent and those of another series
\[\alpha-\beta-\gamma,\quad\alpha,\quad\alpha+\beta-\gamma.\]
\noindent Now if
\[\begin{aligned}
\alpha&=a+\frac{bb}{4c}+\frac12\log k\pi-\frac12\log c\\[.5em]
\beta&=i.180^0.\frac bc\\[.5em]
\gamma&=\frac{kk\pi\pi}c,
\end{aligned}\]
\[\begin{aligned}
\tfrac12\log k\pi&=0{,}0674670.920.5\\
k\pi&=1{,}3643763538.418\\
kk\pi\pi&=1{,}86152283563\\
4kk\pi\pi&=7{,}4460913425,
\end{aligned}\]
\noindent then the sums of the two series are equal.
\clearpage\SourceLeaf{229}\ArithmeticHead{222}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{center}\textls[120]{Example.}\end{center}
\[\begin{array}{|r|r|r||}
4{,}2&&\\
&+4{,}7&\\
8{,}9&&-3{,}6\\
&+1{,}1&\\
{}[1]0{,}0&&-3{,}6\\
&-2{,}5&\\
7{,}5&&-3{,}6\\
&-6{,}1&\\
1{,}4&&
\end{array}\]
\noindent [There follows a logarithmic calculation for \(a=10,\;b=-0{,}7,\;c=1{,}8\), which gives:
\[\alpha=1{,}01832497,\quad\beta=-i.70^0,\quad\gamma=1{,}0341793.]\]
\NumberedItem{6}
\par\indent If
\begin{equation*}\tag*{[3]}
\frac nm=\frac{\mu(1-2e^{-M\pi}+2e^{-4M\pi}-2e^{-9M\pi}+\ldots)^2}{\mu(1+2e^{-M\pi}+2e^{-4M\pi}+2e^{-9M\pi}+\ldots)^2}
\end{equation*}
\noindent then in place of \(M\) one may put
\begin{equation*}\tag*{[4]}
M^*=\frac1{2ai}
\raisebox{-.8ex}{$\displaystyle+\frac1{2bi}$}
\raisebox{-1.6ex}{$\displaystyle+\frac1{2ci}$}
\raisebox{-2.4ex}{$\displaystyle+\frac1{2di}$}
\raisebox{-3.2ex}{$\displaystyle+\frac1{2ei}$}
\raisebox{-4ex}{$\displaystyle+\text{etc.}+\frac1M$}
\end{equation*}
\noindent where \(a,b,c,d,e\) etc. denote any odd number of real integers. Alternatively one may put
\begin{equation*}\tag*{[5]}
\frac{pM+2qi}{r+2sMi}=\frac{M+2(qr-psMM)i}{rr+4ssMM},
\end{equation*}
\noindent where \(p,q,r,s\) are arbitrary, provided that the condition
\[pr+4qs=1\]
\noindent is satisfied and that they are real integers.
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{230}\ArithmeticHead{223}{R}{\scriptsize THE INFINITELY MANY VALUES OF THE ARITHM.-GEOM.\ MEAN.}
\par\indent If one sets\par
\noindent\begin{minipage}[t]{.44\linewidth}
\[Pe^{-\pi t}=pt\]
\noindent then one has
\[\begin{aligned}
1)\quad&p(t+2ik)=pt\\[.7em]
2)\quad&pt=\frac1{\surd t}.p\frac1t
\end{aligned}\]
\end{minipage}\hfill\begin{minipage}[t]{.53\linewidth}
\[P(e^{-\pi t},\;e^{2\pi u})=p(t,u)\]
\noindent then one has
\[e^{-\frac{uu}{4\pi t}}\sqrt t.p(t,u)=p\left(\frac1t,\;\frac{iu}t\right)\]
\end{minipage}
\[\begin{gathered}
pt^4=p(t+i)^4+\left(\tfrac12p\tfrac14t-\tfrac12p(\tfrac14t+i)\right)^4\\[.6em]
pt=\tfrac12p\tfrac14t+\tfrac12p(\tfrac14t+i)\\[.6em]
pt+p(t+i)=2p4t\\[.6em]
p(t+i)=2p4t-pt=\frac1{\surd t}\left(p\frac1{4t}-p\frac1t\right).
\end{gathered}\]
\ClosingRule
\par\indent Setting \(e^{-\pi}=h\), one has
\[\sum h^{\alpha nn+2\beta n+\gamma}=\frac{h^{\gamma-\frac{\beta\beta}\alpha}}{\surd\alpha}\sum h^{\frac1\alpha nn+\frac{2\beta i}\alpha.n}\]
\ClosingRule
\[\begin{array}{ll}
2ei+\frac1M=M'&pM'=\surd M.pM\\[.7em]
2di+\frac1{M'}=M''&pM''=\surd M'.pM'\\[.7em]
2ci+\frac1{M''}=M'''&pM'''=\surd M''.pM''\\[.7em]
2bi+\frac1{M'''}=M^{\mathrm{IV}}&\text{etc.}\\[.7em]
2ai+\frac1{M^{\mathrm{IV}}}=M^{\mathrm V}&\\[.4em]
\text{etc.}&
\end{array}\]
\noindent or
\[\begin{aligned}
pM^{\mathrm V}&=\sqrt{MM'M''M'''M^{\mathrm{IV}}}.pM\\
pM^{\mathrm V}&=\surd[2bi,2ci,2di,2ei,M].pM.
\end{aligned}\]
\ClosingRule
\clearpage\SourceLeaf{231}\ArithmeticHead{224}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\HistoricCitation{[A leaf in Fg, box 46a.]}
\NumberedItem{7}
\par\indent Let
\[\alpha\delta-\beta\gamma=1\]
\noindent and
\[\frac{\alpha M-\beta i}{\delta+\gamma Mi}=N,\]
\[ac=bb+1,\quad AC=BB+1;\]
\noindent if here
\[M=\frac{1+bi}a,\quad N=\frac{1+Bi}A,\]
\noindent then the form \((a,b,c)\) passes into \((A,B,C)\) by the transf[ormation]
\[\begin{array}{rr}\delta&-\beta\\-\gamma&\alpha\end{array}\]
\par\indent We distinguish 6 cases according to the values modulo 2
\[\begin{array}{c|c|c|c|c|c|c}
\alpha&1&1&1&0&1&0\\
\beta&0&1&0&1&1&1\\
\gamma&0&0&1&1&1&1\\
\delta&1&1&1&1&0&0\\\hline
\multicolumn{1}{c}{}&\multicolumn{1}{c}{1}&\multicolumn{1}{c}{2}&\multicolumn{1}{c}{3}&\multicolumn{1}{c}{4}&\multicolumn{1}{c}{5}&\multicolumn{1}{c}{6}
\end{array}\]
\noindent One then has
\begin{equation*}\tag*{[6]}
\begin{array}{@{}c@{}c|c|c|c|c|c|c}
&\multicolumn{1}{c}{}&\multicolumn{1}{c}{1}&\multicolumn{1}{c}{2}&\multicolumn{1}{c}{3}&\multicolumn{1}{c}{4}&\multicolumn{1}{c}{5}&\multicolumn{1}{c}{6}\\
\smash{\raisebox{-1\normalbaselineskip}{$\displaystyle\left\{\vphantom{\begin{array}{c}a\\a\\a\end{array}}\right.$}}&hpN=&pM&qM&rM&qM&rM&pM\\
&hqN=&qM&pM&pM&rM&pM&rM\\
&hrN=&rM&rM&qM&pM&qM&qM
\end{array}
\end{equation*}
\[h^{[-1]}=i^\alpha\surd(\delta+\gamma M).\]
\clearpage\SourceLeaf{232}\ArithmeticHead{225}{R}{\scriptsize THE INFINITELY MANY VALUES OF THE ARITHM.-GEOM.\ MEAN.}
\NumberedItem{8}
\HistoricTitle{The reduction of \(pM,\;qM,\;rM\) to the simplest form.}
\par\indent Let \(M=\dfrac{\alpha+\beta i}{\delta-\gamma i}\), where \(\alpha,\beta,\gamma,\delta\) are real integers and the numerator and denominator have no common factor; one sets
\[\begin{aligned}
\alpha\alpha+\beta\beta&=A\\
\alpha\gamma+\beta\delta&=B\\
\gamma\gamma+\delta\delta&=C\\
\alpha\delta-\beta\gamma&=\surd(AC-BB)=D.
\end{aligned}\]
\par\indent One seeks the simplest form of det[erminant] \(-DD\) that is equivalent to the form \((A,B,C)\); let it be \((a,b,c)\).
\par\indent Then for the functions of \(M\) there are functions of
\[\frac{D+bi}a\]
\noindent to which they can be reduced. The algorithm is as follows
{\small\setlength{\arraycolsep}{8pt}
\[\begin{array}{lll}
\dfrac{D+Bi}A=M&DD+BB=AA'&B+B'=hA'\\[.9em]
\dfrac{D+B'i}{A'}=M'&DD+B'B'=A'A''&B'+B''=h'A''\\[.9em]
\dfrac{D+B''i}{A''}=M''&DD+B''B''=A''A''&B''+B'''=h''A'''
\end{array}\]}
\[\begin{array}{l}
\surd\dfrac{D+Bi}A.pM=pM'\text{ for even }h\\[.4em]
\hphantom{\surd\dfrac{D+Bi}A.pM}{}=qM'\text{ for odd }h\\[.5em]\hline\noalign{\vskip.5em}
\varepsilon^h\surd\dfrac{D+Bi}A.qM=rM'\qquad\varepsilon=\surd i\\[.5em]\hline\noalign{\vskip.5em}
\surd\dfrac{D+Bi}A.rM=qM'\text{ for even }h\\[.4em]
\hphantom{\surd\dfrac{D+Bi}A.rM}{}=pM'\text{ for odd }h
\end{array}\]
\par\indent If one derives from \(h,h',h''\), etc.\ the transformation of \((A,B,A')\) into \((a,b,c)\), its elements (whether they are even or odd) will determine which function of \(\dfrac{D+bi}a\) is so related to the given one of \(M\) that the latter has
\par\bigskip\noindent\small X1.\hfill29\normalsize
\clearpage\SourceLeaf{233}\ArithmeticHead{226}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[\varepsilon^H\surd\frac{D+Bi}A.\frac{D+B'i}{A'}.\frac{D+B''i}{A''}\ldots\]
\noindent as the factor by which it must be multiplied. Where \(M\) is not rational, one may set \(D=-1\) and construct the algorithm in the same way. Namely, if \(M=g+hi\), one starts from the form \(\dfrac1g,\;\dfrac hg,\;\dfrac{gg+hh}g\) (det.\ \(-1\)) and seeks its equivalents etc.
\NumberedItem{9}
\par\indent One has
{\footnotesize\setlength{\arraycolsep}{4pt}\GaussNewcommand{\arraystretch}{1.65}
\[\begin{array}{r|r|r|l}
\text{Ar.-G. M. between }1\quad\ldots\;0{,}2&0{,}5208016&\log\ldots\;9{,}7166723&=\dfrac1{pM^2}\\
1{,}2\ldots\;0{,}8&0{,}9898721&\log\ldots\;9{,}9955791&=\dfrac1{\left(p\dfrac1M\right)^2}\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{0{,}5261302}&9{,}7210932&M
\end{array}\]}
\noindent One seeks
{\small
\[\begin{aligned}
p(\tfrac17M+\tfrac67i)&=-0{,}4201578+0{,}3006159i\\[.4em]
&=q(\tfrac17M-\tfrac17i)\\[.4em]
&=r\left(\frac{7M}{1+MM}+\frac{7i}{1+MM}\right).\surd\frac{7(M+i)}{1+MM}
\end{aligned}\]
\[\begin{aligned}M&=\operatorname{cotg}\psi\\\psi&=62^0\,14'\,59''\\a&=\tfrac72\sin2\psi\\b&=7\sin\psi^2\end{aligned}\]
\[\begin{aligned}
r(a+bi)&=2A(\cos\tfrac14b\pi-i\sin\tfrac14b\pi)\\
&\quad+2A^9(\cos\tfrac94b\pi-i\sin\tfrac94b\pi)\\
&\qquad\text{etc.}
\end{aligned}\]}
\noindent\begin{minipage}[t]{.34\linewidth}
{\small\setlength{\arraycolsep}{2pt}
\[\begin{array}{r@{}r}
\multicolumn{2}{c}{\log A=-\frac14k\pi.a}\\[.4em]
\log\frac14k\pi={}&9{,}5328742\\
a\ldots{}&0{,}4600640\\\cline{2-2}
&9{,}9929382\\[.4em]
&0{,}9838711\\\cline{2-2}
A\ldots{}&9{,}0161289\\
2A\ldots{}&9{,}3171589\\
&0{,}39602\\\cline{2-2}
&9{,}71318\\
\multicolumn{2}{r}{\text{Correct.}}
\end{array}\]}
\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.61\linewidth}
\noindent One has
{\small
\[\int_0^\pi\frac{d\varphi}{\surd(1-\sin\varphi^2.\sin\lambda^2)}=\pi(pt)^2\]
\[\begin{aligned}
\int_0^\pi\frac{d\varphi}{\surd(1-\sin\varphi^2.\cos\lambda^2)}&=\pi\left(p\frac1t\right)^2\\
&=\pi t(pt)^2
\end{aligned}\]
\[\begin{aligned}qt&=pt.\surd\cos\lambda\\rt&=pt.\surd\sin\lambda.\end{aligned}\]}
\end{minipage}
\clearpage\endgroup

\begingroup
\clearpage\SourceLeaf{234}\ArithmeticHead{227}{R}{\scriptsize REPRESENTATION OF THE ELLIPTIC TRANSCENDENTS.}
\NumberedItem{10}
\HistoricCitation{[A slip in Fi Nr. 6, box 50.]}
\par\indent If one sets
\[\begin{aligned}
\operatorname{tg}T\surd\frac ab&=\operatorname{tg}T'\\[.5em]
\operatorname{tg}2T'\surd\frac{a'}{b'}&=\operatorname{tg}2T''\\[.5em]
\operatorname{tg}4T''\surd\frac{a''}{b''}&=\operatorname{tg}4T'''\\[.4em]
&\text{u.s.w.}
\end{aligned}\]
\noindent then one obtains
\[\begin{aligned}
\int\frac{dT}{\surd(aa\sin T^2+bb\cos T^2)}
&=\int\frac{dT'}{\surd(a'a'\sin2{T'}^2+b'b'\cos2{T'}^2)}\\[.7em]
&=\int\frac{dT''}{\surd(a''a''\sin2{T''}^2+b''b''\cos2{T''}^2)}\mathpunct{\raisebox{.5ex}{,}}
\end{aligned}\]
\noindent one also has
\[\frac{\sin2T}{\surd(aa\sin T^2+bb\cos T^2)}
=\frac{\sin2T'}{\surd(a'a'\sin2{T'}^2+b'b'\cos2{T'}^2)}\mathpunct{\raisebox{.5ex}{.}}\]
\HistoricCitation{[Two slips in Fi Nr. 6, box 50.]}
\noindent [First slip]
\NumberedItem{11}
\[\begin{aligned}
a&=\mu(1+2xx+2x^8+2x^{18}+\text{etc.})^2=\mu fx\\[.5em]
b&=\mu(1-2xx+2x^8-2x^{18}+\text{etc.})^2=\mu fix\\[.5em]
c&=\mu(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+\text{etc.})^2=\mu\ldots
\end{aligned}\]
\[aa-bb=16cc\]
\[a+b=2a',\quad ab=b'b',\quad cc=a'c',\quad a-b=8c'\text{ etc.}\]
\noindent \(x\) is the limit of
\[\frac ca,\quad\surd\frac{c'}{a'},\quad{}^4\!\surd\frac{c''}{a''},\quad{}^8\!\surd\frac{c'''}{a'''}\ldots\]
\noindent Furthermore, the arithmetic-geometric\ mean of \(a\) and \(4c\) is
\[=-\frac{\mu\pi}{2\log x}=\nu.\]
\par\bigskip\hfill\(29^*\)
\clearpage\SourceLeaf{235}\ArithmeticHead{228}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent Thus one has
\[\log x=-\tfrac12\frac{\mu\pi}{\nu}\mathpunct{\raisebox{.5ex}{.}}\qquad\operatorname{Log}\frac{k\pi}2=9{,}8339041884.\]
\NumberedItem{12}
\par\indent If one sets
\[\surd(aa\sin T^2+bb\cos T^2)=\Delta,\]
\[\int\frac{dT}{\Delta}=\frac\theta\mu\mathpunct{\raisebox{.5ex}{,}}\]
\noindent then one obtains \(\theta\) by the following algorithm
\[\begin{aligned}
\operatorname{tg}T\surd\frac ab&=\operatorname{tg}T'\\[.5em]
\operatorname{tg}2T'\surd\frac{a'}{b'}&=\operatorname{tg}2T''\\[.5em]
\operatorname{tg}4T''\surd\frac{a''}{b''}&=[\operatorname{tg}]4T'''\\[.5em]
\operatorname{tg}8T'''\surd\frac{a'''}{b'''}&=[\operatorname{tg}]8T^{\mathrm{IV}}\\[.4em]
&\text{etc.}
\end{aligned}\]
\noindent Then \(\theta=T^\infty.\)
\par\indent Furthermore, one has:
{\small
\[\operatorname{tg}\tfrac12T=
\frac{x^{\frac14}\sin\frac12\theta-x^{\frac94}\sin\frac32\theta+x^{\frac{25}4}\sin\frac52\theta-\text{etc.}}
{x^{\frac14}\cos\frac12\theta+x^{\frac94}\cos\frac32\theta+x^{\frac{25}4}\cos\frac52\theta+\text{etc.}}\]
\[\operatorname{tg}T'=
\frac{x^{\frac12}\sin\theta-x^{\frac92}\sin3\theta+x^{\frac{25}2}\sin5\theta-\text{etc.}}
{x^{\frac12}\cos\theta+x^{\frac92}\cos3\theta+x^{\frac{25}2}\cos5\theta+\text{etc.}}\]
\[\operatorname{tg}2T''=
\frac{x\sin2\theta-x^9\sin6\theta+x^{25}\sin10\theta-\text{etc.}}
{x\cos2\theta+x^9\cos6\theta+x^{25}\cos10\theta+\text{etc.}}\mathpunct{\raisebox{.5ex}{.}}\]}
\ClosingRule
\clearpage\SourceLeaf{236}\ArithmeticHead{229}{R}{ON THE RECTIFICATION OF THE ELLIPSE.}
\par\indent An independent calculation is as follows
\[\frac ab\operatorname{tg}T=\operatorname{tg}U\]
{\small
\[\begin{array}{ll}
\operatorname{tg}T'=\surd\operatorname{tg}T.\operatorname{tg}U,&U'=\tfrac12(T+U)\\[.5em]
\operatorname{tg}2T''=\surd\operatorname{tg}2T'.\operatorname{tg}2U',&U''=\tfrac12(T'+U')\\[.5em]
\operatorname{tg}4T'''=\surd\operatorname{tg}4T''.\operatorname{tg}4U'',&U'''=\tfrac12(T''+U'')
\end{array}\]}
\begin{center}u.s.w.\end{center}
\noindent Then
\[T^\infty=U^\infty=\theta\]
{\small
\[\begin{aligned}
&\int\surd(aa\sin T^2+bb\cos T^2)dT\\
&\quad=\frac\theta\mu\bigl(a'a'-2(a''a''-b''b'')-(4a'''a'''-b'''b''')\ldots\bigr)\\[.5em]
&\qquad+\tfrac12(a-b)\sin2U'-\tfrac12(a'-b')\sin4U''\\[.4em]
&\qquad-\tfrac12(a''-b'')\sin8U'''-\tfrac12(a'''-b''')\sin16U^{\mathrm{IV}}\ldots
\end{aligned}\]}
\noindent [Second slip]
\HistoricTitle{On the Rectification of the Ellipse.}
\NumberedItem{13}
\par\indent Let
\[\int\surd(aa\cos T^2+bb\sin T^2)dT=W.\]
\par\indent Let the series of arithmetic-geometric\ means be formed
\[\begin{array}{r|ll}
a,b&aa-bb=16cc&cc=a'c'\\[.4em]
a',b'&a'a'-b'b'=16c'c'&c'c'=a''c''\\[.4em]
a'',b''&a''a''-b''b''=16c''c''&c''c''=a'''c'''\\[.4em]
\text{etc.}&\text{etc.}&\text{etc.}\\[-.4em]
\begin{array}{c}.\\[-.8em].\\[-.8em].\end{array}&&\\
{}[M(a,b)=]\quad\alpha&&
\end{array}\]
\noindent One must then also set
\[\begin{array}{lll}
\dfrac{4\sin T}a=p&cp=\sin2u&p'=\dfrac p{\cos u^2}\\[.8em]
\dfrac{4\sin T'}{a'}=p'&c'p'=\sin2u'&p''=\dfrac{p'}{\cos{u'}^2}\\[.8em]
\dfrac{4\sin T''}{a''}=p''&c''p''=\sin2u''&\text{etc.}\\
\begin{array}{c}.\\[-.8em].\\[-.8em].\\[-.8em].\end{array}&\begin{array}{c}.\\[-.8em].\\[-.8em].\\[-.8em].\end{array}&
\end{array}\]
\clearpage\endgroup

\begingroup
\clearpage\SourceLeaf{237}\ArithmeticHead{230}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent Then, taking \(T=\theta\) as the final value, one has
{\small
\[\begin{aligned}
W&=\frac\theta\alpha(a'a'-32c''c''-64c'''c'''-128c^{\mathrm{IV}}c^{\mathrm{IV}}\ldots)\\
&\quad+8c'\cos T\sin T'+16c''\cos T'\sin T''+32c'''\cos T''\sin T'''+\ldots\\[.8em]
&=\frac\theta\alpha(a'a'-32c''c''-64c'''c'''-128c^{\mathrm{IV}}c^{\mathrm{IV}}\ldots)\\
&\quad+2a'p'\cos T+4a''p''\cos T'+8a'''p'''\cos T''\ldots
\end{aligned}\]}
\par\indent Up to\ a constant factor.
{\small\setlength{\arraycolsep}{6pt}
\[\begin{array}{r@{\;=\;}r@{}c@{}r|l}
a&302{,}78000&\quad&2{,}4811272&c\;\ldots\;0{,}7886597\\[.4em]
b&301{,}78000&\quad&2{,}4796904&c'\;\ldots\;9{,}0969100-10\\[.2em]\cline{1-2}\cline{4-4}\noalign{\vskip.2em}
a'&302{,}28000&\quad&2{,}4804094&c''\;\ldots\;5{,}7134110-10\\[.4em]
b'&302{,}27944&\quad&2{,}4804086&c'''\;\ldots\;8{,}9464130-20\\[.2em]\cline{1-2}\cline{4-4}\noalign{\vskip.2em}
\alpha&302{,}27977&\quad&2{,}4804090&
\end{array}\]}
\[\begin{array}{r@{\quad}r}
\text{Factor of }\theta\ldots&2{,}4804098\\[.4em]
\frac12\pi&0{,}1961199\\\cline{2-2}
\text{Terrestrial quadrant}&2{,}6765297\\[.4em]
&7{,}0000000\\\cline{2-2}
\text{Constant factor}&4{,}3234703\\[.4em]
&2{,}4811272\\\cline{2-2}
a&6{,}8045975
\end{array}\]
\noindent Thus the length of the arc
{\small
\[=\frac\theta{90^0}.10000000^{\mathrm m}+21060{,}580\cos T\sin T'+17{,}418\cos T'\sin T''.\]}
\NumberedItem{14}
\par\indent The angles are found
\[\begin{array}{l|ll}
\sin2u=g\sin T&g\;\ldots\;8{,}9095925&h\;\ldots\;9{,}9992822\\[.4em]
&g'\;\ldots\;7{,}2185606&h'\;\ldots\;9{,}9999996\\[-.3em]
\sin T'=\dfrac{h\sin T}{\cos u^2}&g''\;\ldots\;3{,}8350620&h''\quad0
\end{array}\]
\clearpage\SourceLeaf{238}\ArithmeticHead{231}{R}{ON THE RECTIFICATION OF THE ELLIPSE.}
\noindent\begin{minipage}[t]{.33\linewidth}
\noindent Z.\ B.\ \(51.31.48=\varphi\)
\[\begin{array}{r}
0{,}09986\\[.4em]
00144\\\hline
\end{array}\]
\noindent \(38.33.46=T\)
\[\begin{array}{r@{\;}r}
\sin T&9{,}79475\\[.4em]
&8{,}90959\\[.4em]
&9{,}99928\\\cline{2-2}
&9{,}79403\\[.4em]
&28\\\cline{2-2}
\sin T'&9{,}79431\\[.4em]
T'=&38.31.0
\end{array}\]
\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.62\linewidth}
\noindent Let the following also be introduced
\[\begin{aligned}
a\operatorname{tg}U&=b\operatorname{tg}T\\[.4em]
a'\operatorname{tg}U'&=b'\operatorname{tg}T'\\[.4em]
a''\operatorname{tg}U''&=b''\operatorname{tg}T''.
\end{aligned}\]
\noindent Then one has:
\[\sin T'=\frac{\sin\frac12(T+U)}{\cos\frac12(T-U)}\]
{\small
\[\begin{aligned}
\cos U'&=\frac{a\sin T'}{a'\operatorname{tg}T}=\frac{b\sin T'}{a'\operatorname{tg}U}\\[.6em]
&=\frac{b'\sin T'}{a'\surd\operatorname{tg}T.\operatorname{tg}U}\\[.6em]
\cos T'&=\frac{\sin U'}{\surd\operatorname{tg}T.\operatorname{tg}U}\\[.6em]
b'\cos T'&=\frac{a\sin U'}{\operatorname{tg}T}\\[.6em]
b'\cos T'&=\frac{b\sin U'}{\operatorname{tg}U}
\end{aligned}\]}
\end{minipage}
\[\begin{aligned}
\frac{\cos(T+U)}{\cos T\cos U}&=\frac{\cos(T'+U')\cos(T'-U')}{\cos{T'}^2}\\[.9em]
\frac{\cos(T+U)}{\sin T\sin U}&=\frac{\cos(T'+U')\cos(T'-U')}{\sin{U'}^2}\\[.9em]
\frac{2\cos(T+U)}{\surd\sin2T.\sin2U}&=\frac{\cos(T'+U').\cos(T'-U')}{\cos T'.\sin U'}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\clearpage\endgroup

\begingroup
\NoSourceHead
\SourceLeaf{239}
\pdfbookmark[1]{Correspondence: Pfaff to Gauss, 24. November 1799}{en-x1-correspondence-1}
\begin{center}\Large\bfseries\textls[120]{CORRESPONDENCE.}\end{center}
\NumberedItem{1}
\begin{center}\large\bfseries\textsc{Pfaff} to \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt, 24. November 1799.\end{flushright}
\begin{center}Dearest Friend\end{center}
\noindent\hspace*{1.2em}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\par
\noindent Now a few more words, as far as the shortness of time permits, on the mathematical matters your letter contains.\quad .\quad .\quad .\quad .\quad .

\par\indent I found the particular remark you made about the arithmetic-geometric mean between $1$ and $\surd2$ very interesting; the agreement here is certainly not accidental and isolated, but will encompass still more. — Easy as it is to find and prove the arithmetic-harmonic mean, it seems far from clear at first sight how the arithmetic-geometric mean is to be determined. I would have liked to have the leisure to go into this curious speculation. But I am so occupied with my lectures this winter that I will scarcely have enough time to finish preparing for the press my treatise on the inverse method of tangents, which in the meantime I have also had to set entirely aside again. Still, I could not resist the temptation to make at least an attempt just now, when your letter reminded me of it again, and I do want to say a few words about it. I set (without thereby restricting the investigation) $a=1$, $b=1+x$; this gives
\[
a'=\surd(1+x),\quad b'=1+\tfrac12x.
\]
\clearpage
\ArithmeticHead{233}{R}{PFAFF TO GAUSS.}
\SourceLeaf{240}
\noindent I then sought to express the $a$ and $b$ in general by series in $x$, and to determine the law of the coefficients.

\par\indent Let
\[
\begin{aligned}
a^n&=1+\alpha^n x+\beta^n x^2+\gamma^n x^3+\delta^n x^4\ldots\phantom{,}\\
b^n&=1+A^n x+B^n x^2+C^n x^3+D^n x^4\ldots,
\end{aligned}
\]
\noindent then one obtains 2 series of equations for the coefficients: one is easy:
\[
A^{n+1}=\frac{A^n+\alpha^n}{2};\quad
B^{n+1}=\frac{B^n+\beta^n}{2};\quad
C^{n+1}=\frac{C^n+\gamma^n}{2};\quad\text{etc.}
\]
\noindent for the other, the calculation is more involved because of the infinitinomial; I was unable to carry it any further than $\delta$ and $D$, but I am doubtful whether what I found up to that point is correct, since I calculated too hastily and unsystematically. Specifically, I obtained for \textls[120]{every} $n$ (exc[epting] what is to be exc[epted])
\[
\alpha^n=A^n=\tfrac12;\quad
\beta^n=B^n=-\tfrac1{16};\quad
\gamma^n=C^n=\tfrac1{32};\quad
\delta^n=D^n=-\frac5{2.128}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent It would indeed be striking if, from $a''$ and $b''$ onward, the series agreed at least in the first 5 terms. I would be curious to know how it continues, what law emerges, and whether for $n=\infty$ the series might be summed, at least for certain values of $x$. But time has scarcely sufficed to calculate this far, and I almost had too little time left to write to you as well.

\par\indent In any case, I shall not lose sight of this problem when I have more leisure, although this investigation, which may lead further, is in good hands with you. — Continue to entertain your friendly sentiments, which I value so highly, toward
\begin{flushright}
your most devoted Fr[iend]\\
\textsc{J. F. Pfaff.}\}
\end{flushright}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{234}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{241}
\pdfbookmark[1]{Pfaff to Gauss, 8. Dec. 1800}{en-x1-correspondence-2}
\NumberedItem{2}
\begin{center}\large\bfseries\textsc{Pfaff} to \textsc{Gauss}.\end{center}
\begin{center}\{Dearest Friend!\end{center}
\par\indent I offer you my heartfelt thanks for your friendly letter, the contents of which I found very interesting\quad .\quad .\quad .\quad .

\par\indent Your problem concerning the the last term of the series
\[
a,\ b,\ \left[\frac{a+b}{2},\ \surd\frac{b(a+b)}{2},\ \frac{a+b+\surd2b(a+b)}{4}\right],\ldots
\]
\noindent pleased me very much. When I received your package at noon yesterday, I intended to put off the solution until after I had finished a piece of business that is now weighing on me\quad .\quad .\quad .\quad .\quad .\quad Yesterday evening, however, when I came home, I could not refrain from looking at the problem more closely\quad .\quad .\quad .\quad .\quad .,\quad and very soon found the solution as well,\quad .\quad .\quad .\quad .\quad It is as follows
\[
f(a,b)=\frac{\surd(b^2-a^2)}{\operatorname{Arc}\cos\dfrac ab}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent or (for $b<a$),
\[
=\frac{\surd(a^2-b^2)}{\log\left(\dfrac{a+\surd(a^2-b^2)}b\right)}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent If $a=1$, $b=\sec\omega$, then one obtains
\[
f(1,\sec\omega)=\frac{\operatorname{tang}\omega}{\omega}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent which can be represented in a circle by a simple construction. Furthermore, one has
\[
\log\left(\frac{1+u}{1-u}\right)=\frac{2u}{f(1,\surd(1-u^2))}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent For $a=1$, $b=\sin\omega$, one has
\[
f(1,\sin\omega)=\frac{\cos\omega}{\log\operatorname{tg}\tfrac12\omega}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent .\quad .\quad .\quad .\quad .\quad For the sealed note and for the pleasure it has afforded me,
\clearpage
\ArithmeticHead{235}{R}{PFAFF TO GAUSS.}
\SourceLeaf{242}
\noindent I am much obliged to you. I am returning the note to you herewith: although, of course, I cannot doubt that our solutions agree, I would nevertheless be pleased if you would send the note back to me again sometime as a remembrance.\quad .\quad .\quad .\quad .

\par\indent I almost forgot to congratulate you in advance on your discovery. I am especially glad that h[igher] arithmetic has been brought into closer connection with analysis, since, having been spoiled early on, I have always worked more, and more willingly, with letters than with numbers.

\par\indent Continue to keep in your friendly remembrance
\begin{flushright}your most devoted friend\end{flushright}
\noindent\begin{tabular*}{\linewidth}{@{\hspace{1.2em}}l@{\extracolsep{\fill}}r@{}}
Helmstedt&\textsc{J. F. Pfaff.}\\
8. Dec. 1800.&
\end{tabular*}
\begin{center}\textls[120]{Postscript.}\end{center}
\par\indent There also follows herewith a small supplement to my previous letter to you, d[ear] f[riend], occasioned by a remark that will surely not have escaped you either.\quad .\quad .\quad .\quad .

\par\indent If your rule for the series $a,b\ldots$ is changed only by taking the geometric mean first and the arithmetic mean afterward, then
\[
f'(a,b)=\frac{\surd(ab-b^2)}{\operatorname{Arc}\cos\surd\dfrac ba}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent as follows at once from the fact that $f'(a,b)=f(b,\surd ab)$. If a similar interchange is made in your \textls[120]{arithmetic-}\linebreak\textls[120]{geometric mean}, then $M'(a,b)=M(b,a)$: as is immediately evident, since there too the $3^{\mathrm{te}}$ and $4^{\mathrm{te}}$ terms are merely interchanged. I confess, however, that I did not at first arrive at these two simple remarks by the simplest route\textsuperscript{*)}.
\begin{center}The r[est] as in the letter.\end{center}
\begin{flushright}\textsc{J. Fr. Pf.}\}\end{flushright}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent\textsuperscript{*)}strange that it did not occur to me at once that in the arithmetic-geometric mean the interchange mentioned makes no difference at all, so that of course $M(b,a)=M(a,b)$ as well.
\par\endgroup
\smallskip\noindent\small $30^{*}$
\clearpage
\endgroup

\begingroup
\ArithmeticHead{236}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{243}
\pdfbookmark[1]{Appendix to [2.]: Schumacher's Gaussiana}{en-x1-correspondence-2-appendix}
\HistoricTitle{Appendix to [2.]}
\HistoricCitation{[From H. C. \textsc{Schumacher}'s diary \textit{Gaussiana}, Göttingen, November 1808.]}
\par\indent \{Let $A$ and $B$ be two arbitrary quantities; let a series be formed in which all the succeeding terms are alternately the arithmetic mean and the geometric mean of the two preceding terms, as follows:
\[
a,\ b,\ \frac{a+b}{2},\ \surd\frac{ab+b^2}{2},\ \frac{a+b+\surd2b(a+b)}4,\ldots\}
\]
\ClosingRule
\begin{flushright}\small
\{Received from \textsc{Gauss} on the $2^{\mathrm{ten}}$\\
December 1808 Göttingen\\
H. C. S.\}
\end{flushright}
\par\indent Let $t$ and $u$ be determined so that the first quantity $A$ (the larger) $=\dfrac{tt+1}{tt-1}u$, and the other quantity $B$ (the smaller) $=\dfrac{2t}{tt-1}u$. Thus
\[
\begin{aligned}
A'&=\tfrac12(A+B)=\frac{tt+2t+1}{tt-1}.\frac u2\\[.6em]
B'&=\frac{t+1}{tt-1}.u\surd t
\end{aligned}
\]
\noindent will be obtained, or
\[
A'=\frac{t+1}{t-1}.\frac u2\qquad B'=\frac{2\surd t}{t-1}.\frac u2\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent It is clear from this that if one puts $t=t't'$, $u=2u'$,
\[
A'=\frac{t't'+1}{t't'-1}u'\qquad B'=\frac{2t'}{t't'-1}u'
\]
\noindent are obtained, and these expressions are entirely analogous to those for $A$ and $B$.

\par\indent But it is clear that if, further,
\[
\begin{array}{ll}
t'=t''t''&u'=2u''\\
t''=t'''t'''&u''=2u'''\\
\multicolumn{2}{c}{\text{etc.}}
\end{array}
\]
\noindent are taken, $A''$, $B''$ are determined by $t''$, $u''$, and $A'''$, $B'''$ likewise by $t'''$, $u'''$, just as $A$, $B$ are determined by $t$, $u$, hence in general
\clearpage
\ArithmeticHead{237}{R}{\scriptsize FROM SCHUMACHER'S GAUSSIANA.}
\SourceLeaf{244}
\GaussNewcommand{\IndexStrokeRoot}[1]{{}^{\underline{#1}}\!\surd}
\[
A^n=\frac{\IndexStrokeRoot{2^{n-1}}t+1}{\IndexStrokeRoot{2^{n-1}}t-1}.\frac u{2^n}
\qquad
B^n=\frac{\IndexStrokeRoot{2^n}t}{\IndexStrokeRoot{2^{n-1}}t-1}.\frac u{2^{n-1}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Now for $i=\infty$ one has
\[
i({}^i\!\surd t-1)=\log\operatorname{hyp}t
\]
\noindent and hence for $n=\infty$
\[
B^\infty=\frac u{\log t}=A^\infty.
\]
\noindent To determine $t$ and $u$, one has, moreover, $B(tt+1)=2At$ or
\[
t=\frac AB+\surd\left(\frac{AA}{BB}-1\right)
\]
\noindent if the larger root is taken for $t$, hence
\[
u=\surd(AA-BB)
\]
\[
A^\infty=B^\infty=\frac{\surd(AA-BB)}{\log\left\{\dfrac AB+\surd\left(\dfrac{AA}{BB}-1\right)\right\}}\mathpunct{\raisebox{.5ex}{.}}
\]
\clearpage
\endgroup

\begingroup
\ArithmeticHead{237}{R}{\scriptsize FROM SCHUMACHER'S GAUSSIANA.}
\SourceLeaf{244b}
\pdfbookmark[1]{[3.] Gauss to Bessel, 3. September 1805}{en-x1-correspondence-3}
\NumberedItem{3}
\begin{center}\textsc{Gauss} to \textsc{Bessel}.\quad Braunschweig, 3. September 1805.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 10—14.]}
\noindent .\quad .\quad .\quad .\quad .\quad .\quad You have most kindly permitted me to call now and then on your readiness to oblige in my astronomical work: once before you were kind enough to undertake a laborious calculation for me, and I again take the liberty of asking you to take on another. I have for some time been occupied with perturbation calculations, and chiefly for use with planets such as Pallas and Juno, which have a large eccentricity or inclination, I have devised a method of my own that admittedly involves much, very much work, but that cannot be held against it, since, in my judgment, all previous methods are wholly inadequate in such a case. A characteristic feature of this method is that the expansion
\clearpage
\ArithmeticHead{238}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{245}
\noindent of the coefficients of an expression of this kind
\[
\begin{aligned}
(aa+a'a'-2aa'\cos\varphi)^{-\frac12}
&=\tfrac12 A^0+A'\cos\varphi+A''\cos2\varphi\\
&\qquad{}+A'''\cos3\varphi\ \text{etc.}
\end{aligned}
\]
\noindent become necessary not, as in the methods hitherto in use, merely for one particular value of $a,a'$ but for a large number of different values. For example, in a calculation that I undertook for Ceres\textsuperscript{[*)]}, I needed 50; for Pallas and Juno still more will be required.

\par\indent Now I have at my disposal some special devices, based in part on investigations that appear quite unrelated, for determining those coefficients very rapidly. Yet their great number still makes the work laborious, and I therefore have it [in mind], especially since the work will have to be done several times for each planet (with the successively improved elements), to calculate a table once and for all, with the aid of which one could then \textls[120]{with very little work} give the coefficients sought, and on this occasion I am so immodest as to ask you for some assistance.

\par\indent It is plain that the table must not give $A^0,A'$ etc. themselves, since it would then have to have two arguments. On the other hand, for $aA^0,aA',aA''$ etc. or $a'A^0,a'A',a'A''$ etc. one needs only one argument, since these quantities are functions only of $\dfrac a{a'}$. It is not difficult, on setting $\dfrac a{a'}=f$ (on the assump[tion] that $a<a'$), to derive the following series:
\[
\begin{aligned}
\tfrac12 a'A^0&=1+\frac14ff+\frac14.\frac9{16}f^4+\frac14.\frac9{16}.\frac{25}{36}f^6+\text{etc.}\\[.7em]
&=1+\frac12.\frac12ff+\frac{1.3}{2.4}.\frac{1.3}{2.4}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{1.3.5}{2.4.6}f^6+\text{etc.}\\[.7em]
\tfrac12 a'A'&=\frac12 f\Bigl(1+\frac12.\frac34ff+\frac{1.3}{2.4}.\frac{3.5}{4.6}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{3.5.7}{4.6.8}f^6+\text{etc.}\Bigr)\\[.7em]
\tfrac12 a'A''&=\frac12.\frac34ff\Bigl(1+\frac12.\frac56ff+\frac{1.3}{2.4}.\frac{5.7}{6.8}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{5.7.9}{6.8.10}f^6+\text{etc.}\Bigr)
\end{aligned}
\]
\centerline{etc.}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) In the manuscript the corresponding symbol is used here and, in what follows, for Pallas and Juno as well.]\par\endgroup
\clearpage
\ArithmeticHead{239}{R}{GAUSS TO BESSEL.}
\SourceLeaf{246}
\noindent It is further known that the following equations hold:
\[
\begin{aligned}
A^0-2\left(f+\frac1f\right)A'+3A''&=0\\[.6em]
3A'-4\left(f+\frac1f\right)A''+5A'''&=0\\[.6em]
5A''-6\left(f+\frac1f\right)A'''+7A^{\mathrm{IV}}&=0\ \text{etc.}
\end{aligned}
\]
\noindent Ordinarily one calculates $A^0$ and $A'$ from the above series, and then from these, by means of the formulas just mentioned, $A''$, $A'''$, $A^{\mathrm{IV}}$ etc. But this procedure cannot be used for my purpose, »for if $A^0$ or $A'$ is even slightly\newline
»in error, e.g. by only 1 in the $7^{\mathrm{ten}}$ decimal place, the resulting errors\newline
»in $A''$, $A'''$ etc. grow ever larger, almost in geometric\newline
»progression; the smaller $f$ is, the more considerable this is, and one can obtain for\newline
»the more remote coefficients, e.g. for $A^{\mathrm X}$, which for Pallas may well\newline
»be needed, \textls[120]{entirely false} values.« To my knowledge this remark has not yet been made, but it is important. I have therefore devised an entirely different method by which I obtain, with ordinary tables of logarithms, the logarithms even of $A^{\mathrm X}$ accurately to the $6^{\mathrm{te}}$ digit. Before I explain it, I remark further that I do not enter $a'A^0,a'A',a'A'',a'A'''$ etc. in my table. 1) Logarithms are better suited to my purposes, 2) the logarithms of these quantities would vary too much and make interpolation too laborious. I have instead found it most expedient to use the logarithms of
\[
\begin{aligned}
A^0\surd(a'a'-aa)&=B^0\\[.5em]
\frac{A'}f\surd(a'a'-aa)&=B'\\[.5em]
\frac{A''}{ff}\surd(a'a'-aa)&=B''\\[.5em]
\frac{A'''}{f^3}\surd(a'a'-aa)&=B'''\ \text{etc.}
\end{aligned}
\]
\noindent as entries, and to take as the argument of the table the angle $(=W)$ whose tangent is $\dfrac a{a'}=f$. The table itself is to go from minute to minute, and for the present only as far as suffices for the three new planets, namely from $17^0$ to $35^0$. Naturally, however, I do not calculate the table di-
\clearpage
\ArithmeticHead{240}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{247}
\noindent rectly from minute to minute, but at first only from $32'$ to $32'$ and thereafter from $16'$ to $16'$ (namely from $33^0$ onward); the rest is then found just as accurately by interpolation methods of my own.

\par\indent Under my plan I accordingly need\newline
the logarithms of $B^0,B',B''\ldots B^{\mathrm X}$ for the values of $W$
\[
\begin{gathered}
16^0\,20',\quad16^0\,52',\quad17^0\,24'\ .\ .\ .\ .\ .\ 32^0\,20',\\
32^0\,36',\quad32^0\,52'\ .\ .\ .\ .\ .\ 36^0\,4'
\end{gathered}
\]
\noindent for 45 values in all. I now take upon myself
\begin{list}{}{\leftmargin=3em\itemsep=0pt\parsep=0pt\topsep=.5em}
\item[1)] the whole work of interpolation
\item[2)] the whole calculation for the last 17 values
\item[3)] the calculation of $B^0$ and $B'$ for the first 28
\end{list}
\noindent and ask you to undertake the calculation of the remaining coefficients for the first 28 values, from $16^0\,20'$ to $30^0\,44'$ inclus[ive].

\par\indent My method of calculation is then as follows.

\par\indent I set
\GaussNewcommand{\BesselMoon}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1cm,y=1cm]\draw[line width=.35pt] (.12,.16) .. controls (-.16,.16) and (-.16,-.16) .. (.12,-.16) .. controls (-.05,-.12) and (-.05,.12) .. cycle;\end{tikzpicture}}}}}
\[
\left.\begin{aligned}
B^0&=2N^0B'(1+ff)\\
3B'&=4N'B''(1+ff)\\
5B''&=6N''B'''(1+ff)\\
7B'''&=8N'''B^{\mathrm{IV}}(1+ff)\\
&\qquad\text{etc.}
\end{aligned}\right\}\ (\odot)
\]
\noindent which gives
\[
\left.\begin{aligned}
N^0&=1-\frac98\left(\frac f{1+ff}\right)^2\frac1{N'}\\[.6em]
N'&=1-\frac{25}{24}\left(\frac f{1+ff}\right)^2\frac1{N''}\\[.6em]
N''&=1-\frac{49}{48}\left(\frac f{1+ff}\right)^2\frac1{N'''}\\
&\qquad\text{etc.}
\end{aligned}\right\}\ (\BesselMoon)
\]
\par\indent By means of this formula one can readily represent $N^0,N',N''$ etc. by continued fractions; but the following expression, which I have arrived at, is far more useful still:
\clearpage
\ArithmeticHead{241}{R}{GAUSS TO BESSEL.}
\SourceLeaf{248}
\[
\frac1{N^n}=\cfrac{1+ff}{1-\cfrac{\frac1{(2n+3)^2-1}ff}{1-\cfrac{\frac{(2n+3)^2}{(2n+5)^2-1}ff}{1-\cfrac{\frac9{(2n+7)^2-1}ff}{1-\cfrac{\frac{(2n+5)^2}{(2n+9)^2-1}ff}{1-\cfrac{\frac{25}{(2n+11)^2-1}ff}{1-\cfrac{\frac{(2n+7)^2}{(2n+13)^2-1}ff}{1-\text{etc.}}}}}}}}
\]
\noindent where the alternating rule is plain enough. It follows that
\[
(1+ff)N^{\mathrm X}=1-\cfrac{\frac1{528}ff}{1-\cfrac{\frac{529}{624}ff}{1-\cfrac{\frac9{728}ff}{1-\cfrac{\frac{625}{840}ff}{1-\cfrac{\frac{\mathbf{25}}{\mathbf{960}}\mathbf{ff}}{1-\cfrac{\frac{\mathbf{729}}{\mathbf{1088}}\mathbf{ff}}{1-\cfrac{\frac{\mathbf{49}}{\mathbf{1224}}\mathbf{ff}}{1-\text{etc.}}}}}}}}
\]
\noindent Here you can safely neglect the red\textsuperscript{[*)]} quantities altogether, since they can scarcely amount to one unit in the $7^{\mathrm{ten}}$ decimal place. For the last values of $W$ I have taken a couple more.

\par\indent Now, by means of this formula I calculate $\log N^{\mathrm X}$, and thence, working backward by formula $(\BesselMoon)$, $N^{\mathrm{IX}},N^{\mathrm{VIII}}\ldots N^0$, all of which will be reliable to the $7^{\mathrm{te}}$ decimal place. I further calculate, by a special, exceedingly convenient method, which I shall also be glad to communicate to you in due course, $\log B^0$ and $\log B'$ (the latter merely as a check), and finally, from $\log B^0$ and the log[arithms] of $N^0,N'\ldots N^{\mathrm{IX}}$, by means of formulas $(\odot)$, the log[a-
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) The numbers and letters written in red ink in the manuscript are printed here in bold type.]\par\endgroup
\smallskip\noindent\small X 1.\hfill31\normalsize
\clearpage
\ArithmeticHead{242}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{249}
\noindent rithms] of $B',B''\ldots B^{\mathrm X}$; the logarithm of $B'$ must not differ from the one found by the other method by more than 2 in the $7^{\mathrm{ten}}$ place, in which case, to derive $B''$ from it, I ordinarily take the mean; if the difference is 1, I prefer the latter; if it is greater, there is certainly an error in one calculation or the other.
\par\noindent .\quad .\quad .\quad .\quad .
\clearpage
\endgroup

\begingroup
\ArithmeticHead{242}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{249b}
\pdfbookmark[1]{[4.] Schumacher to Gauss, 2. April 1808}{en-x1-correspondence-4}
\NumberedItem{4}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 1.]}
\par\indent \{You will be surprised, esteemed Professor, to receive a letter from a stranger, and perhaps find it a little too bold. Before you condemn me, however, I ask you to read the letter to the end; I hope you yourself will then admit that in this matter I could turn only to you.

\par\indent About 10 years ago a Spaniard, \textsc{Pedrayes}, set all mathematicians the task of integrating a differential equation that is printed in the Gött. Anz. and \textsc{Hindenburg}’s Archiv\textsuperscript{[*)]}. \textsc{Pfaff} has integrated it only for \textls[120]{one special} case (as far as I can still recall, he sets the two variables equal); otherwise, to my knowledge, nothing at all has been done, however outrageous it may seem that, while you, \textsc{Laplace}, and \textsc{Lagrange} are alive, a foreigner should be allowed to challenge such men in vain. To be sure, he says that new methods, methods he has invented, would be required for this, but might he not have arrived by detours at what one could have reached by a shorter route? And can what he has invented not be reinvented? I confess to you that when I happened to get hold of \textsc{Hindenburg}'s issue last year and learned of these circumstances from it, a shudder ran through me, my blood boiled, and at that very moment I resolved (smile if you will) to devote myself entirely to mathematics, to which I had felt irresistibly drawn even as a boy, and which I have since then, without a teacher,
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) Göttingische gelehrte Anzeigen 1798, 37th issue, S. 361, \textsc{Hindenburgs} Archiv der r. u. a. Mathematik, issue 9, 1799, S. 85.]\par\endgroup
\clearpage
\ArithmeticHead{243}{R}{SCHUMACHER TO GAUSS.}
\SourceLeaf{250}
\noindent pursued by self-study. — I had an opportunity here to become acquainted with the general of the Spanish troops, the Marquis of \textsc{Romaña}, and I obtained from him the promise that he would procure for me \textsc{Pedrayes}'s own solution.

\par\indent I had scarcely received the promise when I thought of you. Surely, Professor, you can solve the problem if you wish! How honorable it would be for Germany if you, \textls[120]{our pride}, were to give the solution here before it perhaps comes from Spain!

\par\indent If you would let me know in a few lines whether you are willing to spare a few hours of your precious time for this, you would oblige me infinitely.
\par\indent With the utmost respect
\begin{flushright}
Yours most devotedly\par\medskip
\textsc{Schumacher},
\end{flushright}
\noindent\begin{minipage}[t]{.40\linewidth}Altona, 2. April 1808.\end{minipage}\hfill\begin{minipage}[t]{.58\linewidth}\raggedleft
(Doctor of Laws, Palmaillenstrasse\\
in the house of Mrs. Conference Councillor \textsc{Schumacher}.)\}
\end{minipage}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{243}{R}{SCHUMACHER TO GAUSS.}
\SourceLeaf{250b}
\pdfbookmark[1]{[5.] Gauss to Schumacher, 17. September 1808}{en-x1-correspondence-5}
\NumberedItem{5}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 2.]}
\par\indent First of all I must ask your forgiveness, my dearest Doctor, for having left your esteemed letter of $2^{\mathrm{ten}}$ May\textsuperscript{[*)]} unanswered for so long. The sin of procrastination so easily becomes a habit when one is often occupied with work that takes up most of our time.

\par\indent As for the problem you mentioned, I must frankly confess to you that thus far I have not been able to bring myself to make it the subject of a special, serious investigation. I have the bad habit of taking \textls[120]{a lively} interest in mathematical subjects only where I may anticipate ingenious combinations of ideas and results that commend themselves by their elegance or generality,
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) So in the manuscript; it should be \textls[120]{April}.]\par\endgroup
\smallskip\noindent\hfill\small $31^{*}$\normalsize
\clearpage
\ArithmeticHead{244}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{251}
\noindent and if I am to speak candidly, I must say that nothing of the kind struck me in that problem. It may well be that I am mistaken, and that there really is more to \textsc{Pedrayes}'s problem than one can infer from his exposition, but in all probability not much can be expected from someone who states his problem so confusedly that one has no choice but to guess its meaning. Moreover, I hardly know whether you are not doing Professor \textsc{Pfaff}'s sol[ution] an injustice when you say that he integrated the equation only for a special case: if \textsc{Pfaff} has guessed the meaning of the problem, then the real point of the problem is not to integrate but to specify an equation between $x$ and $u$ for which that diff[erential]-equation can be integrated algebr[aically], and if there is a sol[ution] other than Mr. \textsc{Pfaff}'s, it seems that it will consist merely in setting up \textls[120]{a different} relation between $x$ and $u$ from the simplest one, $x=u$, e.g. perhaps one like $xx+uu=1$\textsuperscript{[*)]}.

\par\indent Perhaps I am in possession of truths that could serve to settle this matter. In integral calculus I have always been far less interested in what calls only for substitution, transformation, etc., in short, for the skillful handling of a certain mechanism to reduce integrals to algebraic or logarithmic or circular functions, than in the closer, deeper study of those transcendental functions that cannot be reduced to them. We now know how to handle circular and logarithmic functions as we do the 1 times 1, but the splendid gold mine that the interior of the higher functions contains is still almost entirely unknown territory. I formerly did a great deal of work on this and shall one day publish a separate major work on it, of which I have already given a hint in my \textit{Disquiss. arithm.} p. 593\textsuperscript{[**)]}. One is astonished at the extraordinary wealth of new, highly interesting truths and relations that functions of this kind offer (these include, among others, the functions with which the rectification of the ellipse and the hyperbola is connected). It might well be that it is precisely from these
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) The manuscript has $xx+yy=1$; in \textsc{Pedrayes}'s problem the two variables are called $x$ and $u$.]\par
\noindent [**) Art. 335, Werke I, S. 412—413.]\par\endgroup
\clearpage
\ArithmeticHead{245}{R}{GAUSS TO SCHUMACHER.}
\SourceLeaf{252}
\noindent investigations that the answer to the \textsc{Pedrayes} problem could be drawn, provided that it admits of a solution that is really of value: but even if I saw more clearly than I do at present that the whole problem could lead to something, I would still have to set this investigation aside for now, since I shall not throw myself back into this far-reaching subject until I can think of preparing that major work. But at present I am still burdened with too many other investigations, no less interesting to me, to do that.

\par\indent Should you have received Mr. \textsc{Pedrayes}'s solution, you would in any case oblige me greatly by communicating it, and it would certainly give me the greatest pleasure if I were to find that I had formed a mistaken conception of his problem. If, to be sure, you do not yet have it, you are hardly likely to receive it now through the Marquis \textsc{de Romana}.

\par\indent Of my work on the motion of the celestial bodies\textsuperscript{[*)]}, unfortunately only 17 sheets, thus about ${}^3\! /\! {}_5$ of the whole, are ready so far. I hope that the printing will be completed by Novbr.

\par\indent Will the version of \textsc{Carnot}'s \textit{Géométrie de Position} [Paris, Year XI-1803\textsuperscript{**)}] that you announced appear soon?

\par\indent With profound respect I have the honor to remain
\begin{flushright}Your Honor's\par\medskip most devoted servant\end{flushright}
\noindent Göttingen, 17. September 1808.\hfill\textsc{C. F. Gauss.}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) \textit{Theoria motus corporum coelestium}, Hamburgi 1809, Werke VII, 1906, S. 1 ff.; with regard to the printing of this work, cf. the letters from \textsc{Gauss} to \textsc{Olbers}, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 396, 409, 414, 419, 422, 431.]\par
\noindent [**) See: L. N. M. \textsc{Carnot}, \textit{Geometrie der Stellung}, translated from the French with notes by H. C. S. \textsc{Schumacher}, I, II, Altona 1808—1810.]\par\endgroup
\clearpage
\endgroup

\begingroup
\ArithmeticHead{245}{R}{GAUSS TO SCHUMACHER.}
\SourceLeaf{252b}
\pdfbookmark[1]{[6.] Schumacher to Gauss, 5. April 1816}{en-x1-correspondence-6}
\NumberedItem{6}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}. Kopenhagen, the $5^{\mathrm{ten}}$ April 1816.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 123—124.]}
\noindent .\enspace .\enspace .\enspace .\quad \{A countryman of yours is a professor of mathematics here. His name is \textsc{Degen}. Some time ago he told me that he had been working, ever since
\clearpage
\ArithmeticHead{246}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{253}
\noindent he was a pupil of \textsc{Tetens}, on certain arithmetic-geometric means that differ from yours. Specifically, he takes two quantities, of which $a$ is to be the larger and $b$ the smaller (the order is immaterial)
\[
\begin{array}{llll}
a,&\tfrac12(a+b)=a',&\tfrac12(a'+b')=a'',&\text{u. s. w.}\\[4pt]
b,&\surd ab=b',&\surd a'b'=b'',&\text{etc.}
\end{array}
\]
\par\indent He himself knows only that this series has a limit, which one soon finds. I have worked a great deal on this limit and have now been fortunate enough to find a connection with the ellipse, which I take the liberty of presenting to you. Since the limit of this series, as I have represented it, depends on $\dfrac{a}{b}$, I denote it by $M\left(\dfrac{b}{a}\right)$. I further call the very rapidly convergent series (formed from the differences of the successive $a,a',a''\ldots$)
\[
\frac{a-a'}{2a'}+\frac{a-a'}{2a'}\, .\,\frac{a'-a''}{2a''}
+\frac{a-a'}{2a'}\, .\,\frac{a'-a''}{2a''}\, .\,\frac{a''-a'''}{2a'''}+\ldots
\]
\noindent $\mathfrak{M}\left(\dfrac{b}{a}\right)$; then we have
\[
\frac12\pi\left(\frac{a'}{M\left(\dfrac{b}{a}\right)}-\frac{(a-a')\mathfrak{M}\left(\dfrac{b}{a}\right)}{M\left(\dfrac{b}{a}\right)}\right)
=\text{Quadrant of the Ellipse}\left(\frac{b'}{a'}\right),
\]
\noindent where the symbol $\left(\dfrac{b'}{a'}\right)$ denotes an ellipse with major axis $=1$ and minor axis $=\dfrac{b'}{a'}$. I have now informed \textsc{Degen} that I have found his limit, and I think it fair to wait and see whether he finds the same thing. When I wrote 14 days ago to \textsc{Lindenau}, I did not yet have the limit.

\par\indent Surely you have considered this too in connection with your means, and you would greatly oblige me with a few words about it.

\par\indent Farewell, dearest friend, and do not forget
\begin{flushright}your very own\par\medskip\textsc{Schumacher.}\}\end{flushright}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{247}{R}{GAUSS TO SCHUMACHER.}
\SourceLeaf{254}
\pdfbookmark[1]{[7.] Gauss to Schumacher, April 1816}{en-x1-correspondence-7}
\NumberedItem{7}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}. Göttingen, the\quad\quad April 1816.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 125—126.]}
\noindent .\enspace .\enspace .\enspace .\quad Have you really forgotten, then, that the arithmetic-geometric mean on which Mr. \textsc{Degen} is working is \textls[120]{exactly the same} as the one on which I have been working since 1791 and about which I could now write a fair-sized quarto volume? To be sure, I have also considered other ar[ithmetic-]geo[metric] means besides that one, but they are quite elementary\textsuperscript{[*)]}. That is the true one, on which you also read here a short treatise that I began in 1800 (in a blue octavo volume entitled \textit{Varia}\textsuperscript{[**)]}, in which one can still see, in your hand, a complete restoration of some passages rendered illegible by an inkblot).

\par\indent That treatise contains both a proof that, given an expression
\[
\frac{1}{\surd(g+h\cos\varphi)}
\]
\noindent of which the series
\[
A+B\cos\varphi+C\cos2\varphi+D\cos3\varphi\ldots
\]
\noindent is the expansion, $\dfrac1A$ is the arithmetic-geometric mean between the greatest and least values of $\surd(g+h\cos\varphi)$, i.e., between $\surd(g+h)$ and $\surd(g-h)$, and the proof that
\[
\begin{aligned}
d\operatorname{Med}(x,y)&=\operatorname{Med}(x,y)\times\\
&\quad\left\{\begin{aligned}
&\frac{dx}{x}\, .\,\left(\frac12+\frac14\, .\,\frac{x-x'}{x'}+\frac18\, .\,\frac{x-x'}{x'}\, .\,\frac{x'-x''}{x''}+\text{etc.}\right)\\[6pt]
{}+&\frac{dy}{y}\, .\,\left(\frac12-\frac14\, .\,\frac{x-x'}{x'}-\frac18\, .\,\frac{x-x'}{x'}\, .\,\frac{x'-x''}{x''}-\text{etc.}\right)
\end{aligned}\right\}
\end{aligned}
\]
\noindent This very formula, among others, was restored by you yourself.

\par\indent Using the means and their differentials, one can then readily determine the remaining coefficients $B,C,D$ etc., as well as, more generally, the coefficients of
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Cf. letter [2.] and the corresponding \textls[120]{Appendix}, above S. 234—237.]\par
\noindent [**) This volume is held under the designation »Handbuch 15, Ba« in the Gauss Archive; the treatise in question is on S. 3—18, and it is printed in Werke III, S. 361—374.]\par\endgroup
\clearpage
\ArithmeticHead{248}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{255}
\noindent $(g+h\cos\varphi)^{\frac12-k}$, where $k$ is any integer (this reduction is well enough known).

\par\indent In the second part of the treatise \textit{Disquisitiones Generales circa Seriem infinitam} $1+\dfrac{\alpha\, .\,\beta}{1\, .\,\gamma}x$ etc. (which I may soon publish) I shall begin to make known part of my investigations on arithmetic-geometric means.

\par\indent Farewell, dearest friend, and do not forget
\begin{flushright}your most devoted\par\medskip C. F. G[\textsc{auss.}]\end{flushright}
\ClosingRule
\clearpage
\endgroup

\begingroup
\ArithmeticHead{248}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{255b}
\pdfbookmark[1]{[8.] Gauss to Bessel, 30. March 1828, with appendix}{en-x1-correspondence-8}
\NumberedItem{8}
\begin{center}\textsc{Gauss} to \textsc{Bessel}. Göttingen, 30. March 1828.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 477.]}
\noindent .\enspace .\enspace .\enspace .\enspace .\enspace .\quad For the time being I shall probably not be able to get to writing up the investigations on transcendental functions that I have been carrying out for many years (1798), since a number of other matters still have to be dealt with first. Mr. \textsc{Abel}, as I see, has now anticipated me\textsuperscript{[*)]} and relieves me of the trouble with regard to about ${}^1\! /\! {}_3$ of these matters, especially since he has carried out all the developments with elegance and concision. He has taken exactly the same path that I took in 1798, so the great agreement of the results is not surprising. To my astonishment, this extends even to the form and in part to the choice of symbols, so that some of his formulas appear to be a \textls[120]{mere copy} of mine. To forestall any misinterpretation, however, I note that I do not recall having communicated anything about these matters to anyone.

\par\indent I cannot, however, say the same of a trifle of mine that you will find in the 1. issue of the 3. Bds of \textsc{Crelle}’s Journal\textsuperscript{[**)]}.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) See N. H. \textsc{Abel}, \textit{Recherches sur les fonctions elliptiques}, \textsc{Crelles} Journal für Mathematik \textbf{2} (1828), S. 101, Oeuvres, new edition, I, 1881, S. 263—351; this first part of the \textit{Recherches} appeared on 20. September 1827.]\par
\noindent [**) \textit{Beweis eines algebraischen Lehrsatzes}, \textsc{Crelles} Journal für Mathematik \textbf{3}, 1828, S. 1, Werke III, S. 65.]\par\endgroup
\clearpage
\ArithmeticHead{249}{R}{GAUSS TO BESSEL.}
\SourceLeaf{256}
\noindent Since coming to Göttingen I have very often presented this proof of \textsc{Harriot}’s theorem orally\textsuperscript{[*)]}; several years before his death\textsuperscript{[**)]}, the late \textsc{Pfaff} wrote to me, among other things, that it had been communicated to him in Halle by someone (as originating with me) who in turn had received it at second or third hand from Jena, from the late \textsc{Posselt}, I suppose; \textsc{Pfaff}, whose approval this proof had won, asked for my consent to make it known in a collection of treatises that he intended to publish. I of course gladly gave it to him; but to my knowledge the projected book did not appear. Whether this has any connection with the appearance of a proof based on the same basic idea in the last issue of the $2^{\mathrm{n}}$ volume of \textsc{Crelle}’s journal\textsuperscript{[***)]} (which I did not see until almost the same time as the $1^{\mathrm{ten}}$ of the 3. Bds, about 3 or 4 months after I had sent \textsc{Crelle} the paper), I must leave open.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .

\begin{center}\large Appendix to [8.]\end{center}
\begin{center}[a.]\par\medskip \textsc{Pfaff} to \textsc{Gauss}. Halle, 20. October 1824.\end{center}
\noindent \{.\enspace .\enspace .\enspace .\enspace .\quad Before I carry out my longstanding intention of publishing a textbook of algebraic and higher analysis (on which I often lecture), I plan to publish some treatises and further expositions of particular theories (as \textsc{Kaestner} also advised and did), and perhaps to make a start on this as early as the next Easter fair. The development of \textsc{Harriot}’s theorem is also among these. A few years ago I happened to receive from a student who had previously attended lectures on analysis in Jena given by Prof. v. \textsc{Münchow} a set of the latter’s lecture notes, in which a proof of \textsc{Harriot}’s theorem is also given as having originated with you and been communicated by you. In a manuscript that had long since been put into fair copy
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Cf. M. A. \textsc{Stern}, \textit{Über einen Satz von Gauss}, Göttinger Nachrichten 1869, S. 330, reprinted in Werke X2, S. 70.]\par
\noindent [**) See the two passages from letters reprinted as an \textls[120]{appendix} to this letter.]\par
\noindent [***) The reference is certainly to: \textit{Beweis des Harriotschen Satzes} by J. A. \textsc{Grunert}, \textsc{Crelles} Journal für Mathematik \textbf{2} (1828), S. 335—344.]\par\endgroup
\smallskip\noindent\small X1.\hfill 32\normalsize
\clearpage
\ArithmeticHead{250}{L}{ANALYSIS. CORRESPONDENCE.}
\SourceLeaf{257}
\noindent I included (with the changes required to connect it with the rest) your simple and ingenious proof, because its omission would have left a substantial gap in the treatise, and because I thought that with your other important and difficult investigations you would hardly get to making this proof known yourself so soon. I now take the present opportunity to ask your permission to publish it.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\}

\begin{center}[b.]\par\medskip \textsc{Gauss} to \textsc{Pfaff}. Göttingen, 21. March 1825.\end{center}
\HistoricCitation{[Sammlung von Briefen gewechselt zwischen \textsc{Joh. Friedrich Pfaff} und .\enspace .\enspace .\enspace .\ Anderen; herausg. by Dr. \textsc{Carl Pfaff}, Leipzig 1853, S. 277—278.]}
\noindent .\enspace .\enspace .\enspace .\enspace .\enspace .\quad Next summer my triangulation measurements will again take me away from Göttingen; I still have to extend a triangulation network from Barmen as far as Ostfriesland, the Nordsee, and Helgoland. I very much wish to complete in a single stretch all the work of this kind that is still outstanding, so that I can then devote the years of life that Heaven will yet grant me to working undisturbed in my study. One of the chief attractions of those measurements for me comes from the fact that they give me the opportunity to apply my own theoretical method for treating such measurements. After completing the measurements I shall prepare a separate work on them, probably of considerable length\textsuperscript{[*)]}. My prize essay on the transformation of surfaces is, I hear, now in press\textsuperscript{[**)]}. At present I am engaged in an investigation in higher arithmetic as a beginning of the theory of biquadratic residues; if possible, I shall submit the treatise to the
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) The following treatises appeared\par
\noindent\hspace{1.5em}\textit{Disquisitiones generales circa superficies curvas}, 1827, Werke IV, S. 217;\par
\noindent\hspace{1.5em}\textit{Untersuchungen über Gegenstände der höheren Geodaesie} I, 1843, ibid., S. 259; II, 1846, ibid., S. 301.]\par
\noindent [**) \textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem abgebildeten in den kleinsten Theilen ähnlich wird}, which appeared in Altona in 1825, Werke IV, S. 189; cf., with regard to the printing of this treatise, \textit{Briefwechsel zwischen C. F. Gauss und H. Schumacher} II, 1860. S. 5—7.]\par\endgroup
\clearpage
\ArithmeticHead{251}{R}{GAUSS TO PFAFF.}
\SourceLeaf{258}
\noindent Royal Society before my departure this year\textsuperscript{[*)]}. I eagerly look forward to your new work\textsuperscript{[**)]}. I count it an honor that you wish to include my proof of \textsc{Harriot}’s theorem in it: I have often presented it orally, though I do not know how it came into the hands of Professor \textsc{Münchow}. The fear that, having passed through several hands, it might perhaps have been distorted does not trouble me, since in that case you would have recognized this at once and would then first have communicated it to me for confirmation. As I have written it down for myself, it fills little more than an octavo page.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) The treatise \textit{Theoria residuorum biquadraticorum, Comment. prima}, Werke II, S. 65, was submitted to the Royal Society on 5. April 1825. According to the correspondence, \textsc{Gauss} set out on his journey around 20. April.]\par
\noindent [**) This work by \textsc{Pfaff} did not appear, cf. \textsc{Gauss} to \textsc{Bessel}, above S. 247; \textsc{Pfaff} died on 20. April 1825.]\par\endgroup
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\AgmNotEqual}{\mathrel{\ooalign{\hfil$=$\hfil\cr\hfil$|$\hfil\cr}}}
\ArithmeticHead{251}{R}{GAUSS TO BESSEL.}
\SourceLeaf{258b}
\pdfbookmark[1]{Remarks: Outline of the theory of the arithmetic-geometric mean}{en-x1-agm-abriss}
\HistoricTitle{REMARKS.}
\par\indent The notes printed above (beginning on S. 172) for the first time as a connected whole, taken together with the pieces from the posthumous papers already published in volumes III and VIII of the Werke and with artt. 16.—19. of the work published by \textsc{Gauss} himself, \textit{Determinatio attractionis} (1818, Werke III, S. 352), give virtually all that has come down to us of \textsc{Gauss}'s work on the theory of the \textls[120]{arithmetic-geometric mean}\textsuperscript{***)}. Some of the foregoing notes are so fragmentary that they require detailed explanations. For this purpose we shall use a fixed and uniform notation, which we shall choose by following \textsc{Gauss} closely and which we intend to set out here first, together with an outline of the theory of the AGM. The arrangement of this outline is also intended to illustrate the course of development of \textsc{Gauss}'s investigations in this field. The explanations proper then follow, arranged by section.
\begin{center}\textls[120]{Outline of the theory of the arithmetic-geometric mean.}\end{center}
\begin{center}1.\end{center}
\par\indent Let $a,b$ be two arbitrary numbers, $a\AgmNotEqual0$, $b\AgmNotEqual0$, $a^2\AgmNotEqual b^2$. We form the algorithm\textsuperscript{$\dagger$)}
\begin{equation*}\tag*{(1)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
a_1&=\dfrac{a+b}{2},& b_1&=\sqrt{ab},\\[5pt]
a_2&=\dfrac{a_1+b_1}{2},& b_2&=\sqrt{a_1b_1},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[4pt]
a_{n+1}&=\dfrac{a_n+b_n}{2},& b_{n+1}&=\sqrt{a_nb_n},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}
\end{array}\right.
\end{equation*}
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent ***) In what follows we always write AGM for short.
\par\indent $\dagger$) It is already found in \textsc{Lagrange}, \textit{Sur une nouvelle Méthode de calcul intégral}, Mémoires de l’Acad. de Turin, \textbf{2}, 1784—85, Oeuvres II, S. 251, see especially S. 272 ff., 304 ff.
\par}
\begin{flushright}32\textsuperscript{*}\end{flushright}
\clearpage
\ArithmeticHead{252}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{259}
\noindent Then there exists\textsuperscript{*)}
\begin{equation*}\tag*{(2)}
\lim_{n\to\infty}a_n=\lim_{n\to\infty}b_n=M(a,b)=M(a_n,b_n)
\end{equation*}
\noindent and this is called the AGM of $a$ and $b$. For any $\rho$ one has
\begin{equation*}\tag*{(3)}M(\rho a,\rho b)=\rho M(a,b).\end{equation*}
\par\indent If one sets
\begin{equation*}\tag*{(4)}c^2=\sqrt{a^2-b^2}\end{equation*}
\noindent and forms the algorithm
\begin{equation*}\tag*{(5)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
\bar a_1&=\dfrac{a+c}{2},& \bar c_1&=\sqrt{ac},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[4pt]
\bar a_{n+1}&=\dfrac{\bar a_n+\bar c_n}{2},&\bar c_{n+1}&=\sqrt{\bar a_n\bar c_n},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}
\end{array}\right.
\end{equation*}
\noindent which leads to the limit
\begin{equation*}\tag*{(6)}\lim_{n\to\infty}\bar a_n=\lim_{n\to\infty}\bar c_n=M(a,c)\end{equation*}
\noindent then a connection between the two algorithms (1) and (5) can be established by \textls[120]{backward extension}. To this end one forms:
\begin{equation*}\tag*{(4a)}c_n=\sqrt{a_n^2-b_n^2}\qquad(n=1,2,3,\ldots).\end{equation*}
\noindent Then one has
\begin{equation*}\tag*{(7)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
a&=a_1+c_1,&b&=a_1-c_1,\\[3pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[3pt]
a_{n-1}&=a_n+c_n,&b_{n-1}&=a_n-c_n.
\end{array}\right.
\end{equation*}
\noindent If one now forms in the same way
\begin{equation*}\tag*{$(1')$}
\left\{\begin{aligned}
&a_{-1}=a+c,\qquad b_{-1}=a-c,\\
&c_{-1}=\sqrt{a_{-1}^2-b_{-1}^2},\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[3pt]
&a_{-n-1}=a_{-n}+c_{-n},\qquad b_{-n-1}=a_{-n}-c_{-n},\\
&c_{-n-1}=\sqrt{a_{-n-1}^2-b_{-n-1}^2},
\end{aligned}\right.
\end{equation*}
\noindent then in the two sequences
\[
\begin{gathered}
\ldots a_{-2},\ a_{-1},\ a,\ a_1,\ a_2,\ldots\\
\ldots b_{-2},\ b_{-1},\ b,\ b_1,\ b_2,\ldots
\end{gathered}
\]
\noindent the relations established for positive indices also hold for negative indices, and furthermore one has
\begin{equation*}\tag*{(8)}\frac{1}{2^n}a_{-n}=\bar a_n,\qquad\frac{1}{2^n}c_{-n}=\bar c_n.\end{equation*}
\noindent The backward extension of algorithm (5) is obtained by setting
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) \textsc{Gauss} gives the existence proof (Werke III, S. 361) only for positive real $a,b$ and under the assumption that in algorithm (1) all square roots are chosen with the positive sign. The direct and complete existence proof for the most general case was first given by L. v. \textsc{Dávid}, \textsc{Crelles} Journal für Mathematik \textbf{135} (1907), S. 62.\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small253}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. OUTLINE OF THE THEORY.}
\SourceLeaf{260}
\begin{equation*}\tag*{(8)}\bar b_n^2=\bar a_n^2-\bar c_n^2\qquad(n=1,2,3,\ldots)\end{equation*}
\noindent and
\begin{equation*}\tag*{$(5)'$}
\left\{\begin{aligned}
&\bar a_{-1}=a+b,\qquad\bar c_{-1}=a-b,\\
&\bar b_{-1}=\sqrt{\bar a_{-1}^2-\bar c_{-1}^2},\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[3pt]
&\bar a_{-n-1}=\bar a_{-n}+\bar b_{-n},\qquad\bar c_{-n-1}=\bar a_{-n}-\bar b_{-n},\\
&\bar b_{-n-1}=\sqrt{\bar a_{-n-1}^2-\bar c_{-n-1}^2}\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,\raisebox{.4ex}{.}\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.
\end{aligned}\right.
\end{equation*}
\noindent Then for $n=1,2,3,\ldots$ one has
\begin{equation*}\tag*{(8a)}2^na_n=\bar a_{-n},\qquad2^nb_n=\bar b_{-n},\qquad2^nc_n=\bar c_{-n}\end{equation*}
\noindent and furthermore
\begin{equation*}\tag*{(9)}
\left\{\begin{aligned}
\lim_{n\to\infty}a_n&=\lim_{n\to\infty}b_n=\lim_{n\to\infty}\frac{\bar a_{-n}}{2^n}=\lim_{n\to\infty}\frac{\bar b_{-n}}{2^n}\\
&=M(a,b)=M(a_n,b_n)=M(a_{-n},b_{-n})\\
&=2^{-n}M(\bar a_{-n},\bar b_{-n})=2^nM(\bar a_n,\bar b_n),\\[6pt]
\lim_{n\to\infty}\bar a_n&=\lim_{n\to\infty}\bar c_n=\lim_{n\to\infty}\frac{a_{-n}}{2^n}=\lim_{n\to\infty}\frac{b_{-n}}{2^n}\\
&=M(a,c)=M(\bar a_n,\bar c_n)=M(\bar a_{-n},\bar c_{-n})\\
&=2^nM(a_n,c_n)=2^{-n}M(a_{-n},c_{-n}).
\end{aligned}\right.
\end{equation*}
\noindent Finally, the following equations hold
\begin{equation*}\tag*{(10)}
\left\{\begin{aligned}
\sqrt{a_n}+\sqrt{b_n}&=2\sqrt{a_{n+2}},\\
\sqrt{a_n}-\sqrt{b_n}&=2\sqrt{c_{n+2}}.
\end{aligned}\right.
\end{equation*}
\noindent where one is to take $a_0=a$, $b_0=b$, $c_0=c$.
\begin{center}2.\end{center}
\par\indent From the defining equations of the algorithm there follow (see Werke III, S. 373, cf. also the discussion by \textsc{Schering}, ibid. S. 380) the equations
\begin{equation*}\tag*{(11)}
\begin{aligned}
\frac{1}{c^2}d\log\frac ab&=\frac1{2^n}\frac1{c_n^2}d\log\frac{a_n}{b_n}\\
&=\frac1{2^n}\frac1{b_n^2}d\log\frac{c_n}{a_n}=\frac1{2^n}\frac1{a_n^2}d\log\frac{c_n}{b_n}.
\end{aligned}
\end{equation*}
\noindent Thus, if we let $n$ increase to infinity through positive integers, we have
\[\frac1{c^2}d\log\frac ab=-\lim_{n\to\infty}\frac1{2^n}\frac1{b_n^2}d\log\frac{a_n}{c_n}\]
\noindent or, since by (9)
\begin{equation*}\tag*{(12)}\frac1{2^n}\log\frac{4a_n}{c_n}=\frac{M(a,b)}{M(a,c)}\, .\,\frac{M(a_n,c_n)}{M(a_n,b_n)}\log\frac{4a_n}{c_n}\end{equation*}
\noindent holds,
\begin{equation*}\tag*{(13)}\frac1{c^2}d\log\frac ab=-C\frac1{M(a,b)^2}d\frac{M(a,b)}{M(a,c)},\end{equation*}
\noindent where for the moment
\begin{equation*}\tag*{(14)}C=\lim_{n\to\infty}\frac{M(a_n,c_n)}{M(a_n,b_n)}\log\frac{4a_n}{c_n}=\lim_{\varepsilon\to0}M(1,\varepsilon)\log\frac4\varepsilon\end{equation*}
\noindent has been set. To determine this limit, \textsc{Gauss} adopts the following procedure in the note [IX.] art. [4.], S. 220.
\clearpage
\ArithmeticHead{254}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{261}
\par\indent We set
\begin{equation*}\tag*{(15)}k=\sqrt{\frac{a^2-b^2}{a^2}}=\frac ca,\quad k'=\frac ba,\quad k^2+k'^2=1,\end{equation*}
\begin{equation*}\tag*{(16)}
\left\{\begin{aligned}
A&=\frac a{M(a,c)}=\frac1{M(1,k)},\\[4pt]
B&=\frac a{M(a,b)}=\frac1{M(1,k')}.
\end{aligned}\right.
\end{equation*}
\noindent Then equation (13) reads
\[-\frac1{c^2}d\log k'=-\frac C{a^2}(AdB-BdA)\]
\noindent or (cf. Werke III, S. 222, Gl. [96] and above [IX.] art. [4.], S. 220)
\begin{equation*}\tag*{(17)}\frac1C=k'(k'^2-1)\left(A\frac{dB}{dk'}-B\frac{dA}{dk'}\right).\end{equation*}
\noindent For $A,B$ the following series expansions hold
\begin{equation*}\tag*{(18)}
\begin{aligned}
A&=1+\frac14k'^2+\left(\frac{1\, .\,3}{2\, .\,4}\right)^2k'^4+\ldots\\
&=F\left(\frac12,\frac12,1,k'^2\right),\qquad |k'|<1,
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{(19)}
\begin{aligned}
B&=1+\frac14k^2+\left(\frac{1\, .\,3}{2\, .\,4}\right)^2k^2+\ldots\\
&=F\left(\frac12,\frac12,1,k^2\right),\qquad |k|<1,
\end{aligned}
\end{equation*}
\noindent which can be derived most simply by the method given by \textsc{Gauss} in the treatise of 1800 (Werke III, S. 366)\textsuperscript{*)}.
\par\indent It follows from them (cf. art. 8. of the treatise of 1800, Werke III, S. 370) first of all that with $A,B$ a system of linearly independent solutions of the differential equation
\begin{equation*}\tag*{(20)}k'(k'^2-1)\frac{d^2u}{dk'^2}+(3k'^2-1)\frac{du}{dk'}+k'u=0\end{equation*}
\noindent is formed. It follows from this by simple integration that the right-hand side of (17), and hence $C$ as well, is independent of $k'$ (see above [IX.] art. [4.], S. 220\textsuperscript{**)}).
\par\indent Furthermore, with the aid of the series expansions (18), (19) one can easily give the relation that connects the AGM with the quadrant of an ellipse.
\par\indent For an ellipse with semiaxes $a$ and $b$, $a>b$, one has the well-known representations of the quadrant $q$ by an integral and a series\textsuperscript{***)}
\begin{equation*}\tag*{(21)}
\left\{\begin{aligned}
q&=a\int_0^1\frac{(1-k^2x^2)dx}{\sqrt{(1-x^2)(1-k^2x^2)}}\\[4pt]
&=\frac\pi2a\left(1-\left(\frac12\right)^2\frac{k^2}1-\left(\frac{1\, .\,3}{2\, .\,4}\right)^2\frac{k^4}3-\ldots\right).
\end{aligned}\right.
\end{equation*}
\noindent Comparison with (19) yields (see [II.] above, art. [2.], Gl. [14], S. 178)
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Cf. H. v. \textsc{Mangoldt}, \textit{Über eine Stelle aus den von Gauss nachgelassenen Schriften über das arithm.-geom. Mittel}, Zeitschrift für Mathem. und Physik \textbf{20}, 1875, S. 362.
\par\indent **) Cf. also art. [4.] of section [VII.], S. 211.
\par\indent ***) See, for example, \textsc{Euler}, \textit{Animadversiones in Rectificationem Ellipsis}, Opuscula varii argumenti II (1750), S. 128; Opera omnia, ser. I, vol. 20, S. 21. Cf. [II.] above, art. [1.], S. 177.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small255}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. OUTLINE OF THE THEORY.}
\SourceLeaf{262}
\begin{equation*}\tag*{(22)}q=\frac\pi2a\left(k(1-k^2)\frac{dB}{dk}+(1-k^2)B\right).\end{equation*}
\par\indent Now it follows from the differential equation (20) by elementary means that
\begin{equation*}\tag*{(23)}\lim_{k\to1}(1-k)B=0,\end{equation*}
\noindent furthermore, it is \textls[120]{geometrically} evident that for fixed $a$ and for $b$ decreasing toward zero, the quadrant of the ellipse tends to the limit $a$, so that
\begin{equation*}\tag*{(24)}\lim_{k\to1}q=a\end{equation*}
\noindent holds. Thus (22) yields
\begin{equation*}\tag*{(25)}\lim_{k\to1}k(1-k^2)\frac{dB}{dk}=\frac2\pi.\end{equation*}
\par\indent Since $A$ depends on $k'$ in the same way as $B$ on $k$, it follows from (23) and (25) that
\begin{equation*}\tag*{(26)}\lim_{k'\to1}(1-k')A=0,\quad\lim_{k'\to1}k'(1-k'^2)\frac{dA}{dk'}=\frac2\pi,\end{equation*}
\noindent and since it is evident from (19) that
\[\lim_{k'\to1}B=1,\qquad\lim_{k'\to1}\frac{dB}{dk'}=-\frac12\]
\noindent hold, we find, by letting $k'$ converge to $1$ in equation (17),
\begin{equation*}\tag*{(27)}\frac1C=\frac2\pi\end{equation*}
\noindent whereby the limit (14) is found to be $\dfrac\pi2$, and hence equation
\begin{equation*}\tag*{(14a)}\lim_{\varepsilon\to0}M(1,\varepsilon)\log\frac4\varepsilon=\frac\pi2\end{equation*}
\noindent is obtained. Equation (13) accordingly takes the form
\begin{equation*}\tag*{(13a)}\frac1{c^2}d\log\frac ab=-\frac\pi2\frac1{M(a,b)^2}d\frac{M(a,b)}{M(a,c)},\end{equation*}
\noindent and from (12) one obtains, by letting $n$ increase to infinity,
\begin{equation*}\tag*{(12a)}\lim_{n\to\infty}\frac1{2^n}\log\frac{4a_n}{c_n}=\frac\pi2\, .\,\frac{M(a,b)}{M(a,c)}.\end{equation*}
\par\indent Equation (13a) was regarded by \textsc{Gauss} as extraordinarily important; he recorded it repeatedly, in [IX.] above, art. [4.], as a \textls[120]{Beautiful Theorem}, and in the note printed in Werke VIII, S. 98, as a \textls[120]{Most Elegant Theorem}.
\Needspace{10\baselineskip}
\begin{center}3.\end{center}
\par\indent The series convergent for $|x|<1$, whose exponents are the square numbers,
\begin{equation*}\tag*{(28)}\left\{\begin{aligned}p(x)&=1+2x+2x^4+2x^9+\ldots\\q(x)&=1-2x+2x^4-2x^9+\ldots\end{aligned}\right.\end{equation*}
\noindent satisfy (cf. Werke III, S. 466) the equations
\begin{equation*}\tag*{(29)}\left\{\begin{aligned}\tfrac12[p(x)^2+q(x)^2]&=p(x^2)^2,\\p(x)\, .\,q(x)&=q(x^2)^2.\end{aligned}\right.\end{equation*}
\clearpage
\ArithmeticHead{256}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{263}
\noindent If one therefore sets
\begin{equation*}\tag*{(30)}a=\mu p(x)^2,\qquad b=\mu q(x)^2,\end{equation*}
\noindent then one has
\begin{equation*}\tag*{(31)}a_n=\mu p(x^{2^n})^2,\quad b_n=\mu q(x^{2^n})^2.\quad(n=\pm1,\pm2,\ldots)\end{equation*}
\noindent The question now arises whether, for given $a,b$, the quantities $\mu$ and $x$ can always be determined so that equations (30) hold.
\par\indent Since
\[\lim_{n\to\infty}p(x^{2^n})=\lim_{n\to\infty}q(x^{2^n})=1\]
\noindent holds, the AGM of $p(x)^2$ and $q(x)^2$ is equal to one (cf. Werke III, S. 467, Theorem (23)), so we have
\begin{equation*}\tag*{(32)}\mu=M(a,b).\end{equation*}
\noindent If one now forms $r(x)$ so that
\[r(x)^4=p(x)^4-q(x)^4,\]
\noindent then it follows that
\begin{equation*}\tag*{(33)}c=M(a,b)r(x)^2\end{equation*}
\noindent and in general
\begin{equation*}\tag*{(33a)}c_n=M(a,b)r(x^{2^n})^2,\qquad(n=\pm1,\pm2,\ldots)\end{equation*}
\noindent and from the second of equations (10), with $n=0$, one obtains
\begin{equation*}\tag*{(34)}2r(x^4)=p(x)-q(x),\end{equation*}
\begin{equation*}\tag*{(35)}r(x)=2x^{\frac14}(1+x^2+x^6+x^{10}+\ldots)\end{equation*}
\noindent We thus have
\begin{equation*}\tag*{(36)}\lim_{n\to\infty}\left\{\frac{r(x^{2^n})}{2}\right\}^{\frac1{2^{n-2}}}=x,\end{equation*}
\noindent hence by (33)
\begin{equation*}\tag*{(37)}x=\lim_{n\to\infty}\left\{\frac{c_n}{4M(a,b)}\right\}^{\frac1{2^{n-1}}}=\lim_{n\to\infty}\left(\frac{c_n}{4a_n}\right)^{\frac1{2^{n-1}}}\end{equation*}
\noindent (cf. [IX.] above, art. [11.], S. 227)), so that by comparison with (12a) the determination
\begin{equation*}\tag*{(38)}x=e^{-\pi\frac{M(a,b)}{M(a,c)}}\end{equation*}
\noindent is obtained.
\Needspace{10\baselineskip}
\begin{center}4.\end{center}
\par\indent The relation of the AGM to the complete elliptic integral of the first kind is what the formulas (cf. (15), (16))
\begin{equation*}\tag*{(39)}
\left\{\begin{aligned}
A&=\frac a{M(a,c)}=\frac1{M(1,k)}=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-k'^2x^2)}}\\[6pt]
B&=\frac a{M(a,b)}=\frac1{M(1,k')}=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}}
\end{aligned}\right.
\end{equation*}
\clearpage
\fancyhead{}\fancyhead[R]{\small257}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION I.}
\SourceLeaf{264a}
\noindent express. For their derivation \textsc{Gauss} gave two different methods. In the earlier one\textsuperscript{*)}, it is first shown with the aid of the series expansion (18) of $A$ that in the expansion, in cosines of multiples of $\varphi$, of the function
\[\frac1{\sqrt{1-k'^2\cos^2\varphi}}=P+2Q\cos2\varphi+2R\cos4\varphi+\ldots\]
\noindent for the part independent of $\varphi$ the equation
\[P=\frac1{M(1,\sqrt{1-k'^2})}=A\]
\noindent holds, from which, by integration with respect to $\varphi$ between the limits $0$ and $\dfrac\pi2$, the integral representation (39) of $A$ then follows. In the later one\textsuperscript{**)}, directly by application of the \textsc{Landen} transformation\textsuperscript{***)}, the invariance of the integral
\[\int_0^{\frac\pi2}\frac{d\varphi}{\sqrt{a^2\cos^2\varphi+b^2\sin^2\varphi}}\]
\noindent under the transition from $a,b$ to $a_1,b_1$ is shown, and from this the representation (39) is obtained by passage to the limit.
\ClosingRule
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) See the notes [III.] art. [2.], S. 182 above, and [IV.] artt. [1.], [2.], S. 184, 185, and also the treatise of 1800, art. 8, Werke III, S. 370 and Werke VIII, S. 84.
\par\indent **) See the note [IX.] art. [10.], S. 227 above, and the \textit{Determinatio attractionis} (1818), art. 16, Werke III, S. 352.
\par\indent ***) This is already found in \textsc{Lagrange}, loc. cit., Oeuvres II, S. 273.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small257}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION I.}
\SourceLeaf{264b}
\pdfbookmark[1]{Explanatory notes on [I.]}{en-x1-agm-erlaeuterung-i}
\begin{center}\textls[120]{Explanatory notes on [I.], S. 172—176.}\end{center}
\par\indent In formula [1] of art. [1.], $\mathrm{Tm.}\,(1+x)$, which would be read as »Mean term of $1+x$«, denotes the agM. between $1+x$ and $1$, thus
\begin{equation*}\tag*{$[1]'$}\mathrm{Tm.}\,(1+x)=M(1+x,1),\end{equation*}
\noindent and the power series, which converges for $|x|<1$, is found (with a method for its derivation) in art. 5. of the treatise of 1800, Werke III, S. 365 Another method of arriving at this series expansion is given by \textsc{Pfaff} in his letter of 24. November 1799 (see Correspondence [1.], S. 232, cf. also the explanatory notes on it below). In [2] \textsc{Gauss} sets out the inverse of series [1].
\par\indent In [3] a new function is introduced, which \textsc{Gauss} designates as »Base whose modulus is $u$«, thus as the inverse of a function called »Modulus«\textsuperscript{$\dagger$)}. The latter appears at the end of art. [2.] as $\lambda(1+z)$; in art. [3.], taken from Scheda Ab, it is denoted by $l(1+x)$. The calculation indicated in art. [4.], formula [8], S. 175 above, shows that, as far as the first terms are concerned,
\begin{equation*}\tag*{$[3]'$}1+x=1+u+\frac{u^2}{4}+\frac{u^4}{448}-\frac{u^5}{2240}+\ldots\end{equation*}
\noindent and the actual inverse of the series
\begin{equation*}\tag*{$[6]'$}u=l(1+x)=x-\frac{x^2}{4}+\frac{x^3}{8}-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots\end{equation*}
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent $\dagger$) Cf. the statement at the beginning of art. [1.]; series [3] does indeed give, for $u=0{,}82781$, approximately the value $2$.\par}
\noindent X1.\hfill33\par
\clearpage
\ArithmeticHead{258}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{265}
\noindent coincide; for adding the series set one below the other in [8] gives $1+x$. The representation [4], S. 172 above, of $x^2$ leads to an analytic definition of the function Base whose modulus is $u$, or $1+x$. For it gives
\begin{equation*}\tag*{$[4]'$}x^2=u^2+\frac{u^3}{1\, .\,2}+\frac{u^4}{1\, .\,2\, .\,8}+\frac{u^5}{1\, .\,2\, .\,8\, .\,14}+\frac{u^6}{1\, .\,2\, .\,8\, .\,14\, .\,20}+\ldots,\end{equation*}
\noindent so, if we take in the usual way\textsuperscript{*)}
\[
P_u(k)=\int_0^u e^{-t}t^{k-1}dt=e^{-u}u^k\left\{\frac1k+\frac{u}{k(k+1)}+\frac{u^2}{k(k+1)(k+2)}+\ldots\right\}
\]
\noindent as the definition,
\begin{equation*}\tag*{$[4]''$}x^2=u^2+\frac{u^3}{1\, .\,2}\left\{1+e^{\frac u6}\left(\frac u6\right)^{-\frac13}P_{\frac u6}\left(\frac86\right)\right\}.\end{equation*}
\noindent From this it follows that
\[1+x=1+\sqrt{u^2+\frac{u^3}{2}\left(1+e^{\frac u6}\left(\frac u6\right)^{-\frac13}\int_0^{\frac u6}e^{-t}t^{\frac13}dt\right)}\]
\noindent or
\begin{equation*}\tag*{$[3]''$}x=u\sqrt{1+\frac u2\left(1+e^{\frac u6}u^{-\frac13}\frac16\int_0^u e^{-\frac u6}u^{\frac13}du\right)}.\end{equation*}
\noindent Accordingly, $x$ and $u$ satisfy the differential equation
\begin{equation*}\tag*{$(\alpha)$}du(16x^2-4u^2+ux^2)=12uxdx.\end{equation*}
\par\indent The more recent theory of first-order differential equations makes it possible to verify \textsc{Gauss}'s statements with the aid of this differential equation. I owe to the kindness of J. \textsc{Horn} the following analysis of the differential equation $(\alpha)$.
\par\indent »If one puts $u=x(1+w)$, our differential equation becomes
\begin{equation*}\tag*{$(\beta)$}x\frac{dw}{dx}=\frac{8w-x+12w^2-2xw+4w^3-xw^2}{12-8w+x-4w^2+xw},\end{equation*}
\noindent of which, for small values of $x$ and $w$,
\[x\frac{dw}{dx}=\frac23w-\frac1{12}x+\ldots\]
\noindent is the form. If, then, one puts $\xi=cx^{\frac23}$ ($c$ a constant), the differential equation $(\beta)$ has a power series
\[w=C_{10}x+C_{01}\xi+\ldots\]
\noindent in $x$ and $\xi$ as a solution, convergent for small $|x|$ and $|\xi|$. For $c=0$ one has the holomorphic solution in a neighborhood of $x=0$
\[w=C_1x+C_2x^2+C_3x^3+\ldots\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Cf. e.g. \textsc{Niels Nielsen}, \textit{Handbuch der Theorie der Gammafunktion}, Leipzig 1906, S. 25, l. (1), S. 28, Gl. (4), S. 210, Gl. (1).\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small259}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION I.}
\SourceLeaf{266}
\noindent If one determines the coefficients $C_1,C_2,C_3,\ldots$ in this solution by substitution into the differential equation and then returns to $u=x(1+w)$, one does indeed find for $u$ the series $[6]'$. — On the other hand, for $x^2=X$ the differential equation $(\alpha)$ reads:
\[6u\frac{dX}{du}=(16+u)X-4u^2;\]
\noindent it has the solution
\[X=Cu^{\frac83}e^{\frac u6}+\sum_{n=2}^{\infty}c_nu^n,\]
\noindent where $C$ is arbitrary, $c_2=1$, $(6n-16)c_n=c_{n-1}$. For $C=0$ one obtains for $X$ the \textls[120]{everywhere convergent} power series $[4]'$.«
\par\indent Thus far the communication from \textsc{Horn}.
\par\indent The relation of the function $l(1+x)$ to the agM. can be gathered from art. [3.]. The series written one below the other in [5], S. 174 above, give when added
\[\frac12x-\frac18x^2+\frac1{16}x^3-\frac9{224}x^4+\ldots,\]
\noindent i.e. $\frac12l(1+x)$. If, then, one substitutes the series [7]
\[z=\mathrm{Tm.}\,(1+x)-1=\frac12x+\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\ldots\]
\noindent into $l(1+x)$ in place of $x$, one has
\begin{equation*}\tag*{$[5]'$}l(1+z)=\frac12l(1+x).\end{equation*}
\noindent In art. [5.] this equation is given explicitly in a somewhat different form. For the $y$ in equation [12] there, S. 175 above, is identical with the $x$ in equation [2] of art. [1.], i.e. $y$ bears to $z$ the relation that the equation
\[1+z=\mathrm{Tm.}\,(1+y)=M(1+y,1)\]
\noindent expresses; thus, if one lets $\varphi z$ mean the same as $l(1+z)$, equation [13] agrees completely with $[5]'$.
\par\indent We now wish also to introduce into this functional equation $[5]'$ the inverse function of $u=l(1+x)$, that is, the function which \textsc{Gauss} in artt. [1.] and [2.] calls \textls[120]{Base whose modulus} $=u$, and for which in art. [2.], S. 173, he uses
\[\varepsilon^{*u*}=1+x=1+\sqrt{u^2+\frac12u^3+\frac1{16}u^4+\ldots}=1+u+\frac{u^2}{4}+\frac{u^4}{448}-\ldots\]
\noindent as his notation\textsuperscript{*)}; thus here $x^2$ is an \textls[120]{entire transcendental function} of $u$, cf. equations $[4]'$ and $[4]''$ above. Equation $[5]'$ then gives the representation
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) That $\varepsilon^{*u*}$ actually has this meaning follows from the fact that the series for $\surd(\varepsilon^{*t*})$, when squared, gives the series $1+t+\frac{t^2}{4}+\frac{t^4}{448}+\ldots$, and that the numerical values of $\varepsilon^{*0{,}1*}$, as well as of $\varepsilon=\varepsilon^{*1*}$ and of $\varepsilon^{-1}=\varepsilon^{*-1*}$, also agree. Thus, just as $l(1+x)$ recalls the logarithm, so the inverse function is meant to recall the exponential function. In art. [4.], S. 175, an attempt is made in [9] to establish a direct connection between the functions $l(1+x)$ and $\log(1+x)$; for adding the series written one below the other gives\par}
\begin{flushright}33\textsuperscript{*}\end{flushright}
\clearpage
\ArithmeticHead{260}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{267}
\begin{equation*}\tag*{$[5]''$}1+x=\varepsilon^{*u*},\qquad\mathrm{Tm.}\,(1+x)=1+z=\varepsilon^{*\frac u2*}\end{equation*}
\noindent which \textsc{Gauss} presumably had in mind when he introduced the notation used here. One may perhaps see the significance of the notes contained in section [I.] in the fact that \textsc{Gauss} \textls[120]{had the uniformization effected by the representation} $[5]''$ \textls[120]{for the agM.} $M(1+x,1)$ \textls[120]{as his aim.} That he later abandoned this path shows that he had become aware of its shortcomings. For the uniformization $[5]''$ holds only for that branch, represented in the neighborhood of $x=0$ by series [1], of $M(1+x,1)$, just as the functional relation $[5]'$ is restricted to the regions of convergence of the series for $z$ and for $l(1+x)$. How \textsc{Gauss} may have come to realize that the line of thought followed here is inadequate could no more be established from the posthumous papers that have come down to us than could the origin of the function $l(1+x)$. It is characteristic that \textsc{Gauss} makes use here of mere induction, dealing with series inversions, the substitution of one series into another, etc., by calculating the first 4 to 5 terms; this points to a very early date of composition.
\par\indent The slip from which artt. [1.] and [2.] come and which bears the heading placed here at the beginning of the whole of section [I.] is the oldest note on the agM. that we possess, and in any event the first in which the designation »agM.« is used\textsuperscript{*)}; it is probably older than the notes in artt. [3.]—[5.] of Scheda Ab, which date from the first months of the year 1799\textsuperscript{**)}. The notation used in Scheda Ab also differs from that on the slip: thus the function »Modulus of $1+x$« is denoted on the slip (see art. [2.]) by $\lambda(1+x)$, but in Scheda Ab (see art. [3.]) by $l(1+x)$, and for the agM., in place of the Tm. on the slip (art. [1.]), Scheda Ab (art. [5.]) uses the notation $M$, which was retained later as well.
\par\indent It is particularly noteworthy that on S. 26 of Scheda Ab (see art. [5.], S. 176) the \textls[120]{reciprocal value} of the agM. appears for the first time. In his treatise of the year 1800 (printed from the posthumous papers in Werke III, S. 361), \textsc{Gauss} makes the transition from the agM. itself to its reciprocal value in art. 6 (loc. cit., S. 366, 367) and announces it at the close of art. 5 (loc. cit., S. 366) in the following words: »Since these coefficients\textsuperscript{***)} exhibit no obvious law, we pass over these series and try another path, which will yield a more favorable outcome«. An experience finds expression in these words, and this can be nothing other than the remark recorded in diary entry Nr. 98 of 30. May 1799:
\begin{quote}»We have verified to the eleventh digit that the arithmetic-geometric mean between $1$ and $\surd2$ is $=\dfrac\pi\varpi$; once this fact is proved, an entirely new field in analysis will certainly open up«\end{quote}
\noindent which, in the particular case of $M(\surd2,1)$, indeed brings out the significance of precisely the reciprocal value of this quantity. If one notes that in Scheda Ab, namely in art. [3.], S. 174 above, the agM. between
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\[x-\frac14x^2+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots=l(1+x).\]
\noindent Incidentally, the function we used above for the representation of $x^2$, $P_u(k)$, reduces for $k=1$ to $1-e^{-u}$.
\par\indent *) The upper left corner of this slip has been torn off, making necessary the additions in square brackets in the heading on S. 172 and also in the first and third lines of text on S. 173.
\par\indent **) For Scheda Ab contains on S. 3 the date 1798, Nov. 28, on S. 4, Dec. 10 and on S. 5, 1799, Febr. 5. Our notes begin on S. 20.
\par\indent ***) The coefficients referred to are those of the series [1] (above, S. 172) for $M(1+x,1)$.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small261}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION II.}
\SourceLeaf{268a}
\noindent $1$ and $\surd2$ occurs\textsuperscript{*)}, then it becomes certain that this remark on $M(\surd2,1)$\textsuperscript{**)} prompted the step that led onto that promising »other path«, and that our notes in Scheda Ab were made in precisely those last days of May 1799. As for the expansions on the slip, i.e. artt. [1.] and [2.], there is no firm basis for dating them; should the $l(1+x)$ of diary entry Nr. 83 agree with the function defined by the series [6], the slip would have to have been written before April 1798; otherwise it could be connected with diary entry Nr. 95 of Oktober 1798, in which, as also in Nr. 98, the »new field in analysis« is indeed mentioned.
\par\indent The notes collected in sections [II.], [III.], [IV.] show the purposeful progress along the path taken after 30. Mai 1799 and the opening of the new field of analysis: the theory of the modular function and of elliptic functions. — Cf. section III. of the paper »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X2.
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) The number $0{,}19814$ is $M(\surd2,1)-1$ to five decimal places, cf. Werke III, S. 364, Example 4.
\par\indent **) As the previously mentioned letter [1.], S. 232, from \textsc{Pfaff} shows, \textsc{Gauss} communicated this remark to \textsc{Pfaff} by letter.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small261}\fancyhead[C]{\scriptsize REMARKS ON THE ARITHMETIC-GEOMETRIC MEAN. SECTION II.}
\SourceLeaf{268b}
\pdfbookmark[1]{Explanations of [II.]}{en-x1-agm-erlaeuterung-ii}
\begin{center}\textls[120]{Explanations of [II.], S. 177—180.}\end{center}
\par\indent Formulas [1], [5], [17] give the well-known\textsuperscript{***)} series expansion of the quadrant $q$ of the ellipse with semiaxes $a,b$ $(a>b)$ in powers of the quantity
\[B=\sqrt{\frac{a^2-b^2}{a^2}}\]
\noindent (see \textit{Abriß}, Gl. (21), S. 254, where one is to take $k=B$).
\par\indent In formulas [1], [5], the factor $\frac\pi2a$ is suppressed. Equation [18], if one omits the factor $a$ on both sides, represents the expansion of $\frac{a}{M(a,b)}$ in powers of $B$ (cf. \textit{Abriß}, Gl. (19), S. 254). \textsc{Gauss} probably found this expansion in the same way in which he derived it in art. 7 of the treatise of 1800 (Werke III, S. 361, see S. 367 there). We reproduce this derivation here and refer to a second method of derivation, which is contained in note [III.] and to which we shall return below.
\par\indent One has
\[\frac{a}{M(a,b)}=\frac{a}{M(a+c,a-c)}=\frac1{M(1+B,1-B)}=\frac1{M(1,\sqrt{1-B^2})};\]
\noindent if one now puts
\[B=\frac{2t}{1+t^2},\]
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent ***) Cf. the treatise by \textsc{Euler} cited above in the footnote on S. 254, where on S. 128 the series expansion for the quadrant of the ellipse is given in exactly the form used by \textsc{Gauss}. The agreement in notation as well confirms that \textsc{Gauss} knew that treatise by \textsc{Euler}; both \textsc{Euler} and \textsc{Gauss} use $q$; in place of \textsc{Euler}'s $n$, \textsc{Gauss} uses, in the formulas of art. [1.], $B$, but in later formulas of artt. [2.] and [5.], $\nu$; the letter $n$ was probably avoided by \textsc{Gauss}, since he was in the habit of using $n$ to denote an integer. On the first interleaves of \textsc{Leiste}, \textsc{Gauss} compiled for himself (apparently from \textsc{Fuss}'s list of 1783) a list of \textsc{Euler}'s works; thus he took a keen interest in \textsc{Euler} at a very early date.\par}
\clearpage
\ArithmeticHead{262}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{269}
\noindent then one obtains
\[M(1+B,1-B)=M(1,\sqrt{1-B^2})=M\left(1,\frac{1-t^2}{1+t^2}\right)=\frac1{1+t^2}M(1+t^2,1-t^2).\]
\noindent If, further, in the functional equation
\[M\left(1+\frac{2t}{1+t^2},\,1-\frac{2t}{1+t^2}\right)=\frac1{1+t^2}M(1+t^2,1-t^2)\]
\noindent one substitutes the expansion
\[\frac1{M(1+B,1-B)}=1+\alpha B^2+\beta B^4+\gamma B^6+\ldots\]
\noindent with undetermined coefficients, one finds
\[\alpha=\frac14,\ \beta=\frac14\,.\,\frac9{16},\ \gamma=\frac14\,.\,\frac9{16}\,.\,\frac{25}{36},\ldots\]
\par\indent The general connection between the arithmetic-geometric mean and the complete elliptic integral of the first kind was certainly not yet known to \textsc{Gauss} at the time when he entered those formulas in \textsc{Leiste} (see below).
\par\indent Thus the left-hand side of formula [2] and the first term of [6] give the expansion of
\[\frac{Ba}{M(a,b)}=\frac{\sqrt{a^2-b^2}}{M(a,b)}=\frac{c}{M(a,b)}.\]
\par\indent Equation [6] thus corresponds to formula (33) of the \textit{Abriß} if one puts $x=z^2$ there. It therefore contains the connection between the arithmetic-geometric mean and the series whose exponents form a second-order arithmetic progression or are the square numbers\textsuperscript{*)}.
\par\indent Equation [2] contains on its right-hand side only the first two terms of the series $r^2$; equation [3] is obtained from [2] or [6] by solving for $B$; \textsc{Gauss} was already well versed in such operations with series, their inversion and the like, at a very early date\textsuperscript{**)}.
\par\indent Incidentally, the coefficient of $z^5$ in [3] is incorrect; the series reads
\begin{equation*}\tag*{$[3]'$}B=4z-16z^3+56z^5-160z^7-\ldots\end{equation*}
\par\indent Equation [4] is obtained by substituting [3] into [1]; accordingly, in [4] the coefficient of $z^6$ is also incorrect; the correct formula reads
\begin{equation*}\tag*{$[4]'$}1-4z^2+20z^4+663z^6+\ldots\end{equation*}
\par\indent If we wish to emphasize the significance of formulas [3], [4] in modern terms, we shall say: \textls[120]{these formulas give the uniformization of the complete elliptic integral of the second kind as a function of the modulus} $B$ \textls[120]{by means of the modular function.} Of course, everything here is still purely formal, since an analytic determination of the variable
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) \textsc{Gauss} also considers such series in diary entry Nr. 58 of 16. Febr. 1797; cf. also \textsc{Schering}'s remark, Werke III, S. 493, lines 4—6, according to which \textsc{Gauss} is said to have known, in 1794, the connection between the arithmetic-geometric mean and the series whose exponents are the square numbers. \textsc{Gauss}, as he writes in April 1816 to \textsc{Schumacher} (see above, correspondence [7.], S. 247), had been studying the arithmetic-geometric mean since 1791. As \textsc{Gauss} states in the notice of his treatise \textit{Determinatio attractionis etc.} (Werke III, S. 360), he carried out his investigations of the arithmetic-geometric mean independently of the similar investigations of \textsc{Lagrange} (cf. above, S. 251, footnote) and \textsc{Legendre}.
\par\indent **) Cf., for example, diary entry Nr. 49 of 27. December 1796 and the methods of section [I.].
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small263}\fancyhead[C]{\scriptsize REMARKS ON THE ARITHMETIC-GEOMETRIC MEAN. SECTION II.}
\SourceLeaf{270}
\noindent $z$ is not yet given. This is obtained only later; see section [IV.]. Expression [7] has the value
\begin{equation*}\tag*{$[7]'$}\frac1{B^2}\left(\frac2\pi\frac qa-\frac{a}{M(a,b)}\right);\end{equation*}
\noindent from the equation (see \textit{Abriß}, equation (33))
\[r^2=\frac{c}{M(a,b)}\]
\noindent it follows, in fact, that
\[\frac{a}{M(a,b)}=\frac{r^2}{B}.\]
\par\indent Apart from the factor $-\frac1{B^2}$, the expression $[7]'$ also occurs in [19], above on S. 178; furthermore, it is related to the quantity $\mathbf L$ occurring in [34], above on S. 180, by
\begin{equation*}\tag*{$[7]''$}\frac{a}{M(a,b)}-\frac{2q}{\pi a}=\nu\mathbf L\qquad\left(\nu=B=\frac ca\right).\end{equation*}
\noindent We shall return to this relation below (S. 265).
\par\indent The meaning of the quantity $\mathbf M$ occurring in formulas [11]—[16], [28], [29], [30], above on S. 178, 179, is most easily seen as follows.
\par\indent In [35], above on S. 180, $M$ denotes the arithmetic-geometric mean; specifically, one has
\[M\sqrt{1-\nu^2}=M(1,\sqrt{1-\nu^2})\,\text{\textsuperscript{*)}},\]
\noindent thus one has
\begin{equation*}\tag*{$[35]'$}K(\nu)=\frac1{M(1,\sqrt{1-\nu^2})}\,\text{\textsuperscript{**)}}.\end{equation*}
\par\indent The series expansion [33] (cf. [2] and [6]) agrees with this, as does the functional equation [20], which is repeated in [32] and [39]. Equation [38], in which $K'$ denotes the derivative of $K$ with respect to $\nu$, can serve as the definition of the quantity $L$. From the functional equation [40] that holds for $K'$, in conjunction with [20], one then obtains the functional equation given in [29] for $L$; under the same number one finds the definition of $\mathbf M$ as the quotient of $L$ and $K$. Thus one has
\begin{equation*}\tag*{$[29]'$}\mathbf M(\nu)=1+\left(\nu-\frac1\nu\right)\frac{K'(\nu)}{K(\nu)}.\end{equation*}
\par\indent The quantity $L$ defined by [38] and the quantity $\mathbf L$ specified by the series expansion [34] are closely related\textsuperscript{***)}.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) The distinction between the letters $M$ and $\mathbf M$ is not made in \textsc{Gauss}'s manuscript.
\par\indent **) $K(\nu)$ thus differs from \textsc{Jacobi}'s
\[K=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}}\]
\noindent only by the factor $\frac2\pi$.
\par\indent ***) The distinction between the letters $\mathbf L$ and $L$ has likewise been interpolated by the editor (cf. footnote *)). \textsc{Gauss} probably changed the notation from that in an »original note«. Thus, for example, equation [38] originally read $\nu K+(\nu^2-1)K'=L$ and was then brought by corrections into the form reproduced above.
\par}
\clearpage
\ArithmeticHead{264}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{271}
\par\indent For $\mathbf L$, comparison of [34] with the series expansion (21) of the \textit{Abriß} for the quadrant $q$ of the ellipse first shows that
\begin{equation*}\tag*{$[34]'$}-\frac\pi2a\mathbf L=\frac{dq}{d\nu}\end{equation*}
\noindent holds (in (21) one is to take $k=\nu$)\textsuperscript{*)}. Furthermore, comparison of the series expansions [33], [34] and their derivatives with respect to $\nu$ leads to the differential relations [36] or [37]. Comparison of the equation that follows from [37]
\begin{equation*}\tag*{$[38]'$}\mathbf L=\nu K+(\nu^2-1)K'\end{equation*}
\noindent with [38] gives the relation between $\mathbf L$ and $L$:
\begin{equation*}\tag*{$[34]''$}L=\frac1\nu\mathbf L=\frac12+\frac12\,.\,\frac12\,.\,\frac34\nu^2+\frac{1\,.\,1\,.\,3\,.\,3\,.\,5}{2\,.\,2\,.\,4\,.\,4\,.\,6}\nu^4+\ldots,\end{equation*}
\noindent so that (cf. $[34]'$
\begin{equation*}\tag*{$[34]'''$}-\nu a\frac\pi2L=\frac{dq}{d\nu}\end{equation*}
\noindent holds\textsuperscript{**)}. — For the quantity defined by $[29]'$, $\mathbf M$, one immediately verifies the functional equation [30] or [12] ([11] is simply the inverse of [12]); from this the expansion [28] can be derived directly. The power series expansion [13]\textsuperscript{***)} is obtained either directly by applying the functional equation [12] or by dividing $[34]''$ by [33]. This twofold derivation of [13] provides a welcome confirmation of our interpretation of \textsc{Gauss}'s formulas.
\par\indent We note further that from the differential relations [37] one could at once derive the homogeneous linear differential equations of the second order which $K$ and $\mathbf L$ satisfy as functions of $\nu$. These differential equations belong (by $[38]'$) to the same \textls[120]{class} (in the sense of \textsc{Riemann}); $K$ and $\mathbf L$ are, in the later terminology of \textsc{Gauss} (\textit{Disquisitiones circa seriem}, 1812, Werke III, S. 130), \textls[120]{contiguous functions}.
\par\indent Now the representation [14] or [15] of the perimeter of the ellipse can be verified by comparison with the series expansions [5] or [17]. We give here a derivation by means of integral formulas.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) The same expansion for $\frac{dq}{d\nu}$ is found on page 129 of the above-mentioned treatise by \textsc{Euler}. \textsc{Euler} has $a=1$. The significance of the relation $[34]'$ will become apparent further below.
\par\indent **) Only when one takes account of the integral representation of $K$ does one recognize the true significance of the quantity that \textsc{Gauss} introduced as $L$. For from $[34]'''$ it follows at once that
\[L=\frac2\pi\int_0^1\frac{x^2dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}},\]
\noindent so that $L$, as a kind of counterpart to
\[K=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}},\]
\noindent presents itself. This is all the more remarkable since, as already mentioned, \textsc{Gauss} did not know the integral representation of $K$ at the time when he made these records.
\par\indent ***) In [13], probably owing to a slip of the pen, the coefficient of $x^6$ is incorrect; it reads $\frac{41}{16048}$ (cf. S. 188 above, art. [5.], equation [28]).
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small265}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION II.}
\SourceLeaf{272}
\par\indent From the integral representations of $q$ and $K$ there follow in the familiar way\textsuperscript{*)} the relations first established by \textsc{Legendre} (\textit{Exercices de calcul intégral} I, 1811, S. 61 u. ff.) (the so-called class relations) between the complete integrals of the first and second kinds:
\begin{equation*}\tag*{$(\alpha)$}\frac\pi2\frac{dK}{d\nu}=\frac qa\frac1{\nu(1-\nu^2)}-\frac\pi2\frac K\nu,\end{equation*}
\begin{equation*}\tag*{$(\beta)$}\frac1a\frac{dq}{d\nu}=\frac1a\frac q\nu-\frac\pi2\frac K\nu,\end{equation*}
\noindent of which the second, $(\beta)$, agrees exactly with equation $[7]''$ on S. 263. From $(\alpha)$ one obtains
\[q=a\nu(1-\nu^2)\frac\pi2\frac{dK}{d\nu}+(1-\nu^2)\frac\pi2K,\]
\noindent and, in view of the definition of $\mathbf M$ in $[29]'$:
\[q=\frac\pi2aK(1-\nu^2\mathbf M).\]
\noindent This formula is none other than \textsc{Gauss}'s recorded formula [14]. We have verified it once more because \textsc{Gauss}'s formulas [14] and [15] contain a number of slips of the pen, which may be due to the fact that \textsc{Gauss} had written $a$ instead of $b$ in an »original record« (cf. the integral formula [10]). The correct equations for the quadrant are:
\begin{equation*}\tag*{$[14]'$}q=\frac\pi2aK\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)\left\{1-\frac{a^2-b^2}{a^2}\mathbf M\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)\right\},\end{equation*}
\begin{equation*}\tag*{$[15]'$}q=\frac\pi2a\frac{1-N\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)}{\text{Mean between }1\text{ and }\dfrac ba},\end{equation*}
\noindent where $N$ is defined by equation [16]\textsuperscript{**)}.
\par\indent If in $[14]'$ one substitutes for $\mathbf M$ its value $\mathbf M=\frac LK$ or, in view of $[34]''$,
\[\mathbf M=-\frac2\pi\frac1{\nu a}\frac1K\frac{dq}{d\nu},\quad\nu=\sqrt{\frac{a^2-b^2}{a^2}},\]
\noindent then one obtains for $q$ the expression
\begin{equation*}\tag*{$[14]''$}q=\frac\pi2aK(\nu)+\nu\frac{dq}{d\nu},\end{equation*}
\noindent which agrees with the second of \textsc{Legendre}'s equations, $(\beta)$, and thus with $[7]''$.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Cf., for example, H. \textsc{Durège}, \textit{Theorie der elliptischen Funktionen} (Leipzig 1878), S. 290.
\par\indent **) While today the relation of the AGM to the complete integral of the first kind seems to us the most immediate, in the work of the earlier analysts (\textsc{Landen}, \textsc{Lagrange}) the relation to the complete integral of the second kind always comes to the fore first. \textsc{Schumacher} too, when he worked on the AGM on one occasion (letter of 5. April 1816, see above, correspondence [6.], S. 246), found formula $[15]'$ as his first result. The connection between the AGM and the quadrant of the ellipse was derived by \textsc{Gauss} in the »\textit{Determinatio attractionis}« (1818) (Werke III, S. 354, top) and in the notice of this treatise (ibid., S. 360) by other methods. Cf. also the posthumous treatise on the AGM dating from 1800 (Werke III, S. 261 ff., especially the formula on S. 373 for $dM(x,y)$, which also occurs in record [VI.], S. 208 above).
\par}
\noindent X1.\hfill34\par
\clearpage
\ArithmeticHead{266}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{273a}
\par\indent The record [6.] on S. 180 has no direct connection with those contained in artt. [1.]—[5.]; it is remarkable because it shows that \textsc{Gauss} already at that time considered not only the simple algorithm starting from $a,b$ but also the one starting from $a$ and $\sqrt{a^2-b^2}$, as well as the chains arising from both by backward extension (cf. \textit{Abriß}, Article 1. S. 252). The numerical example is connected with $M(\surd2,1)$ (cf. the diary note Nr. 98, S. 260 above).
\par\bigskip
\par\indent The records in Leiste collected in Section [II.] begin on page 25. Since the notes in Leiste corresponding to the diary notes of 1796 extend only to about page 16, it follows that the lower limit for the dates of all the records reproduced here is the year 1797; we will be able to give a precise dating only after discussing Sections [III.] and [IV.]. The notes [II.] are among the »irregular« entries (cf. S. 170 above, footnote *)), since they were entered in evidently later handwriting and ink in scattered places that had been left blank when the regular records were made. Their form is altogether fragmentary; they show numerous slips of the pen and errors of calculation (cf., for example, [13], [14], [3], [4]) and inconsistency in the notation used ($M,L$ in different senses, cf. S. 263 above). Thus in these notes we have before us not an edited account of completed results but calculations made in the course of the work, perhaps in part in continuation of earlier notes probably lost to us. There can be no doubt that such earlier notes existed, for, after all (cf. S. 262 above, footnote *)), \textsc{Gauss} had been working on the AGM since 1791; moreover, \textsc{Schering}'s statement that \textsc{Gauss} already knew in 1794 the connection between the AGM and the series whose exponents are the square numbers has a very high degree of intrinsic probability (cf. the diary records Nr. 58 of 16. February 1797 and Nr. 7 of 24. May 1796). As regards their content, the records [II.] contain essentially three elements:
\par\indent 1) The relation of the AGM to the quadrant of the ellipse,
\par\indent 2) the relation of the AGM to the series whose exponents are the square numbers and the consequent introduction of the quantity $z$,
\par\indent 3) the introduction, as a matter of principle, of the reciprocal value $K$ of the AGM (cf. S. 260 above) and its series expansion in positive integer powers of $\nu$ (see [2], [6], [18], [33]), which serves, as it were, as the foundation for the notes as a whole.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{266}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{273b}
\pdfbookmark[1]{Explanatory notes on [III.]}{en-x1-agm-erlaeuterung-iii}
\begin{center}\textls[120]{Explanatory notes on [III.], S. 181—183.}\end{center}
\par\indent The series $\varphi x$ on the first slip art. [1.] is obtained from the series (18) of the \textit{Abriss} (S. 254) by putting $k'=\frac1x$ in it and then multiplying by $\frac1x$ as well; it satisfies the same differential equation (20) S. 254 as the series (18), (19). With the aid of the differential equation, the functional equation (1) of art. [2.], S. 182 is derived, from which it is then to be inferred on the second slip art. [2.] that $\varphi$ represents the reciprocal value of an arithmetic-geometric mean, so that this is thus a new derivation of the series expansion for $\frac1{M(1,k)}$. The essential point here is the conclusion that a function $F(z)$ for which the functional equation
\begin{equation*}\tag*{$(\alpha)$}F\left(\frac{1+t^2}{2t}\right)=F(t^2)\end{equation*}
\noindent holds must be a constant (S. 183). If one puts
\[\xi=\frac1t,\quad G\left(\frac1{t^2}\right)=F(t^2),\]
\noindent then equation $(\alpha)$ reads:
\clearpage
\fancyhead{}\fancyhead[R]{\small267}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION III.}
\SourceLeaf{274}
\begin{equation*}\tag*{$(\beta)$}G\left(\frac{2\xi}{1+\xi^2}\right)=G(\xi^2).\end{equation*}
\noindent If one carries out algorithm (5) of the \textit{Abriss} (S. 252) and puts
\[k_n=\frac{\bar c_n}{a_n}=\frac{2\sqrt{k_{n-1}}}{1+k_{n-1}},\qquad(n=1,2,\ldots)\]
\noindent then it follows from $(\beta)$ that
\[G(k_0)=G(k_1)=\ldots=G(k_n).\]
\noindent Now, however, by (6) of the \textit{Abriss} (S. 252)
\[\lim_{n\to\infty}k_n=1.\]
\noindent If, therefore, the function $G(x)$ is such that $\displaystyle\lim_{x\to1}G(x)$ exists as a finite or infinitely large value independent of the path along which the variable $x$ approaches the point $x=1$, then for every $k_0$ for which $G(k_0)$ is finite and continuous,
\[G(k_0)=\lim_{n\to\infty}G(k_n)=\lim_{x\to1}G(x),\]
\noindent and hence it is indeed constant. This is not necessarily the case, however, if the function $G(x)$ does not satisfy the stated condition for $x=1$; thus, for example, the function
\[G(x)=\left\{\frac{iM(1,\sqrt{1-x^2})}{M(1,x)}\right\}^{\frac{2\pi i}{\log2}},\]
\noindent for which that condition is not satisfied, satisfies the functional equation $(\beta)$ without reducing to a constant.
\par\indent We further remark that the functional equation for $M(t)=M(t,1)$ used in art. [2.] agrees completely with that used in art. 5. of the treatise of 1800 (Werke III, S. 365).
\par\indent From the finding that the reciprocal value of $M(\surd1+y,1)$ and the term independent of $V$ in the expansion of
\[\frac1{\sqrt{1+y\sin^2 V}}\]
\noindent agree (see S. 183), it follows for $y=1$ that the reciprocal value of $M(\surd2,1)$ is equal to the constant term in the expansion of $(1+\sin^2 V)^{-\frac12}$. Concerning this constant term, however, \textsc{Gauss} had already recorded at the beginning of the year 1797 at S. 54 of \textsc{Leiste} (see above S. 149, art. [8.], that its equality to
\[\frac2\pi\int_0^1\frac{dx}{\sqrt{1-x^4}}=\frac\varpi\pi\]
\noindent holds; cf. also the entry on the reverse of the Leiste title page, above S. 169, art. [5.]. We have thus established here everything that is required for a proof of the remark in Nr. 98 of the \textit{Tagebuch} (see above S. 260).
\par\indent At the end of art. [2.], S. 183, $s$ and $c$ denote the sine and cosine of an angle; the small table gives, for the degrees in the first column, the values of $M(1,\sin\alpha^\circ)$; a more extensive and more accurate table of this kind is printed in Section [IV.] art. [6.], S. 189 from Scheda Ac; cf. the remarks on this section further below.
\begin{flushright}34\textsuperscript{*}\end{flushright}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{268}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{275}
\pdfbookmark[1]{Explanatory Notes on [IV.]}{en-x1-agm-erlaeuterung-iv}
\begin{center}\textls[120]{Explanatory Notes on [IV.], S. 184—193.}\end{center}
\par\indent The first 8 pages of Scheda Ac (begun in November 1799) contain notes on the analytic geometry of space and spherical trigonometry. Only on S. 7 does one find, among these geometrical notes but in careful handwriting and framed by lines, three lines containing the series expansions [1], [2], [3] (above, S. 184) for $\frac\varpi\pi$, the first and third of which have already been printed in Werke III, S. 423, art. [15.]. The first expansion [1] agrees with the series on the verso of the title page of \textsc{Leiste} and reproduced above, S. 169. The series [2] is also indicated there, and with its help the value of $\frac\varpi\pi$ is calculated to 15 decimal places. The same series [2] is also recorded in the \textit{diary}, Nr. 91a, with the date July 1798. The geometrical considerations end with S. 8, and on S. 9 there follow first the two series [4], [5] for $\frac\varpi\pi-\frac\pi\varpi$, the second of which is printed in Werke III, S. 423, art. [15]. Then follows the note in art. [2.], for which one may compare the conclusion of art. [2.] of the preceding Section [III.], S. 183, and also the letter to \textsc{Bessel} of 3. September 1805 (see above, Correspondence, [3.], S. 238). \textsc{Gauss} was probably led to these expansions by investigations belonging to theoretical astronomy. In [6], $c$ denotes the cosine of an angle, and $c2,c3,\ldots$ are the cosines of its multiples. The elegant continued fraction expansion for the quotient of the first two coefficients, $\frac{A'}A$, is noteworthy. This quotient, which is also considered in the note [25]—[28], S. 188, is, as the expansions [28], for example, show, closely connected with the function appearing in \textsc{Leiste}, $\mathbf M$ (cf. in particular Section [II.] Gl. [13] and [28])\textsuperscript{*)}. The connection of these expansion coefficients with the AGM is emphasized in a slightly different form in Gln. [23], [24] S. 188.
\par\indent Whereas the notes on the AGM considered so far were predominantly formal in nature, the notes in artt. [3.] and [4.] lead into the depths of this theory. The path that may have led \textsc{Gauss} to the important representation as a quotient [7] is brightly illuminated by equation [10], S. 186, when one compares it with the Leiste formulas in art. [1.] of Section [II.] S. 177.
\par\indent The behavior of the function $M(1,x)$, which \textsc{Gauss} denotes by $Mx$, for large values of $x$ is, to a first approximation, what the equation
\begin{equation*}\tag*{$(\alpha)$}\lim_{x\to\infty}\frac1xM(1,x)\log4x=\frac\pi2\end{equation*}
\noindent gives; this equation agrees with equation (14a) of our \textit{Outline} (S. 255). This equation does not occur explicitly in the notes to be discussed here, but, as we shall see, it underlies the representation as a quotient [7] and also plays an important role in later developments by \textsc{Gauss} concerning the AGM, particularly in the derivation of the »Beautiful Theorem«\textsuperscript{**)}, where a way of deriving the equation is also indicated; we have worked out these indications in Article 2. of the \textit{Outline}. The relation of the AGM to the ellipse quadrant comes into play here, for this relation makes it possible to apply the methods that \textsc{Euler} set out in the treatise mentioned above (S. 254, footnote), \textit{Animadversiones etc.}, in Opuscula varii argumenti II. In this treatise \textsc{Euler} investigates the behavior of the ellipse quadrant $q$ when the major axis has the fixed value 1
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Cf. also Werke III, S. 371, and \textsc{Gauss}'s letter to \textsc{Schumacher} of April 1816 (see above, Correspondence [7.], S. 247), and further the general formulas, Werke III, S. 128, 129, (\textit{Disquisitiones circa seriem etc.} 1812).
\par\indent **) See Section [IX.] art. [4.], S. 220.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small269}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION IV.}
\SourceLeaf{276}
\noindent throughout, while the minor axis $p$ approaches zero. First there follows the result, also evident geometrically, that
\[\lim_{p\to0}q=1\]
\noindent must hold. Consideration of the second-order linear differential equation that $q$ satisfies as a function of $p$ (loc. cit. S. 147):
\[p(1-p^2)\frac{d^2q}{dp^2}-(1+p^2)\frac{dq}{dp}+pq=0,\]
\noindent leads \textsc{Euler} to the ansatz (loc. cit. S. 155)
\[q=1+Ap^2+Bp^4+\,.\,.-\left(\frac12p^2+\beta p^4+\,.\,.\right)\log p.\]
\noindent For $A$, \textsc{Euler} first finds, inductively by numerical calculation, the value
\[A=\log2-\frac14,\]
\noindent which he then confirms by comparing the arc of the ellipse with an arc of a parabola. In the lecture written up by \textsc{Borchardt} and printed in excerpts in Volume I of \textsc{Jacobi}'s works, a lecture by \textsc{Jacobi}, one finds (S. 522—525) \textsc{Euler}'s method applied to the integral of the first kind. In \textsc{Borchardt}'s original write-up, which differs not inconsiderably from the printed text, the passage in question reads as follows:
\par\indent »One obtains as the limiting value for $\varkappa=0$
\[K'=\log\frac4{\varkappa}\ \text{\textsuperscript{*})]}.\]
\noindent This result was first found and published by \textsc{Euler} in the work Opuscula varii argumenti, which one can often obtain at auctions; it is also found in \textsc{Legendre} [\textit{Exercices de calcul intégral} I, 1811, § 72ff.]. The difficulty of its derivation did not lie in the form of the result, for it had long been known that in such expansions containing powers one must also add a logarithmic term; indeed, in our case one could even readily find that the limiting value was $=\log\frac n{\varkappa}$, but the numerical value of $n$ was very difficult to determine, as one can see by consulting \textsc{Legendre}, who does find the value $n=4$ but gives no rigorous proof of it.«
\par\indent As one sees at once, \textsc{Jacobi}'s equation is equivalent to equation $(\alpha)$ given above. Since \textsc{Gauss} knew the relation between the AGM and the ellipse quadrant (see Section [II.] Gln. [14], [15], S. 178), equation $(\alpha)$ or equation
\begin{equation*}\tag*{$(\beta)$}\lim_{p\to0}M(1,p)\log\frac4p=\frac\pi2\end{equation*}
\noindent may have been derived by him in the following way directly from \textsc{Euler}'s result. If we take $a=1$, then from formulas [14] (see the corrected formula $[14]'$ S. 265) and [35] of Section [II.] S. 180, on setting $\nu^2=1-p^2$, there follows the equation
\[\frac1{M(1,p)}=K(\nu)=\frac2\pi\left(\frac{1-p^2}{p}\frac{dq}{dp}+q\right).\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Here $K'=\displaystyle\int_0^{\frac\pi2}\frac{d\varphi}{\sqrt{1-(1-\varkappa^2)\sin^2\varphi}}$.\par}
\clearpage
\ArithmeticHead{270}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{277}
\par\indent Now, according to \textsc{Euler},
\[q=1+\left(\log2-\frac14\right)p^2-\frac12p^2\log p+p^4[\ldots],\]
\noindent hence
\[\frac{dq}{dp}=(2\log2-1)p-p\log p+p^3[\ldots]\]
\noindent and
\[\frac{1-p^2}{p}\frac{dq}{dp}+q=2\log2-\log p+p^2[\ldots],\]
\noindent from which equation $(\beta)$ follows at once. It is very likely that \textsc{Gauss} originally used this derivation, because from the formulas recorded in \textsc{Leiste}, those of Section [II.], one can proceed quite \textls[120]{directly} to it.
\par\indent By contrast, the path indicated by \textsc{Gauss} in the later note in Section [IX.] art. [4.] may rather be described as a \textls[120]{transfer} of the procedure outlined by \textsc{Euler} for the ellipse quadrant to the AGM, or to the function $K(\nu)$; for this too, \textsc{Gauss} already had all the necessary means at his disposal here, since he needed only to derive from the differential relations [37] of Section [II.] the second-order linear differential equation for $K(\nu)$ in order to be able to follow \textsc{Euler}'s procedure step by step.
\par\indent In any case, we can say \textls[120]{that} \textsc{Gauss} \textls[120]{investigated the behavior of} $M(1,x)$ \textls[120]{for large values of} $x$ \textls[120]{with the aid of the ellipse quadrant and indeed along a path outlined for him by} \textsc{Euler}\textls[120]{'s treatise »}\textit{Animadversiones etc.}\textls[120]{«.}
\begin{center}*\hspace{2cm}*\\[-.7ex]*\end{center}
\par\indent The further course of \textsc{Gauss}'s investigations is now plainly evident.
\par\indent By formula [3] in \textsc{Leiste} (Section [II.], S. 177), one has
\begin{equation*}\tag*{$[3]'$}B=4z-16z^3+56z^5-\ldots;\end{equation*}
\noindent if one sets therein
\[B=\frac1x,\quad z=\frac1{\mathfrak z},\]
\noindent then the formula
\begin{equation*}\tag*{$[10]'$}x=\frac1{\dfrac4{\mathfrak z}-\dfrac{16}{\mathfrak z^3}+\dfrac{56}{\mathfrak z^5}-\dfrac{160}{\mathfrak z^7}-\ldots}\end{equation*}
\noindent emerges, in agreement with [10], S. 186; we have written $\mathfrak z$ in place of \textsc{Gauss}'s $z$ solely for the sake of clarity, because later in [22], S. 188 and from [32], S. 190 onward) $z$ is used in the same sense as in \textsc{Leiste}.
\par\indent From $[10]'$ one obtains
\[\log\mathfrak z=\log\left(4x-\frac1x-\frac9{32}\frac1{x^3}-\ldots\right),\]
\noindent so that for equation $(\alpha)$ the alternative form
\[\lim_{x\to\infty}\frac1xM(1,x)\log\mathfrak z=C\]
\noindent can be written. This now prompts one to set
\[M(1,x)=\frac{C(x-\alpha x^{-1}-\beta x^{-3}-\ldots)}{\log\mathfrak z};\]
\noindent the coefficients $\alpha,\beta,\ldots$ can be determined numerically; their values are given in art. [3.], S. 186.
\clearpage
\fancyhead{}\fancyhead[R]{\small271}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION IV.}
\SourceLeaf{278}
\par\indent Now \textsc{Gauss} makes the »Observation« [9]. This leads him to conjecture that the numerator »with the factor $C$ omitted« might also in general be an AGM, and since the reciprocal of the AGM is easier to treat than the AGM itself, in [13] he sets the numerator $=\frac CQ$ and finds for $Q$ the expansion [14], from which he infers, in accordance with Section [III.] art. [2.], S. 182, the statement [15]. He now passes to the integral representation much as he had already done for $x=\sqrt2$ in the \textsc{Leiste} (see above S. 149, art. [8.]), but at first writes, probably as a result of a computational error, the incorrect
\[\int_0^1\sqrt{\frac{1-r^2}{x^2-r^2}}\,dr,\]
\noindent beside which he only later (in visibly different lettering and in different ink) places the integral of the first kind by way of correction\textsuperscript{*)}. The series expansion [14], which agrees exactly with the function $\varphi x$ in the note [III.] art. [1.], now shows $Q$ to be an AGM, as is stated in equation [20]. »Numerator for $\frac1k$« there means the numerator of the expression in [7] for $x=\frac1k$. The »demonstr[ated]« suggests that this was the proof of a conjecture entertained earlier (cf. above); the inexplicable combination of letters GALEN (ornate capitals) recalls the »we have won GEGAN« in diary entry Nr. 43 of 21 October 1796.
\par\indent The \textls[120]{general} insight now gained, that the reciprocal of the AGM is the complete integral of the first kind, not only furnishes a fresh proof of the remark made in the diary entry of 30 May 1799 (see above S. 260), but must also be regarded as decisive in leading \textsc{Gauss} to turn his attention henceforth to the general elliptic integral of the \textls[120]{first} kind as the true generalization of the lemniscatic integral. The »Perimeter of the Ellipse« occurs once more in equation [22]. The brief numerical calculation shows that \textsc{Gauss} here checked formula [4] of the \textsc{Leiste} (Section [II.], S. 177) by substituting into the expansion [1] (S. 177) the value [3]. But he again makes a computational error, for in place of $-176$ the correct entry is $+551$, so that in place of $-64z^3$ the correct value $+663z^3$ emerges.
\par\indent With formula [22] the meaning of the letter $z$ changes; henceforth $z$ is the reciprocal of the quantity denoted in [10] by the same letter (our $\mathfrak z$), and thus has the same meaning as in the formulas of the \textsc{Leiste}, Section [II.]. After some intermediate calculations \textsc{Gauss} expresses in [32] the quantity $z$ in terms of $s=\frac1x$; the logarithmic derivative of this expression is already considered in [29]. Here $s$ has the same meaning as $B$ in the Leiste formula [3], Section [II.], S. 177, so that [32] follows by inversion of the corrected series [3] or of the series occurring in $[10]'$, S. 270, for $x=\frac1s$, $\mathfrak z=\frac1z$. He now forms the function $P(s)$, which, according to the series expansion [36] (cf. [33] in the \textsc{Leiste}, Section [II.], S. 180) and according to [37] (cf. [35] in the \textsc{Leiste}, Section [II.], S. 180), the equation
\begin{equation*}\tag*{$[37]'$}M(1,\sqrt{1-s^2})=\frac1{P(s)}\end{equation*}
\noindent can be used to define. For in [37] the letter $c$ is used to mean $\sqrt{1-s^2}$; one may think here, for example, of cosine or of the notation familiar to \textsc{Gauss}, $c=\sqrt{a^2-b^2}$ for $a=1$, $b=s$. If in the series [36] one substitutes for $s$ its expression from $[10]'$
\begin{equation*}\tag*{$[10]''$}s=4z-16z^3+56z^5-160z^7-\ldots\end{equation*}
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) At this point (S. 187) the printed version reproduces the arrangement of the manuscript exactly.\par}
\clearpage
\ArithmeticHead{272}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{279}
\noindent then one obtains for $P(s)$ the representation [33], whose transformation into the sum of two squares [34] suggests itself quite readily. As for equation [35], \textsc{Gauss} then presumably used the formula known to him (\textsc{Leiste}, [6] Section [II.], S. 177)
\begin{equation*}\tag*{$[6]'$}sP(s)=s+\frac14s^3+\frac14\,.\,\frac9{16}s^5+\ldots=(2z^{\frac12}+2z^{\frac92}+\ldots)^2\end{equation*}
\noindent to derive it. Formula [38], together with its equivalent [39] (in the latter $c$ again means $\sqrt{1-s^2}$), is now nothing other than the representation as a quotient from [7] in the new notation; we can use the form
\begin{equation*}\tag*{$[38]'$}\log z=-\frac\pi2\frac{M(1,\sqrt{1-s^2})}{M(1,s)}\end{equation*}
\noindent to write it, and in this form it then agrees directly with the main formula (38) of our \textit{Outline} (S. 256). We shall encounter it again on S. 34 of Scheda Ac (Section [V.] art. [5.], S. 197).
\par\indent We see that \textsc{Gauss} has come into full possession of the theory of the AGM through these investigations. Whereas in the \textsc{Leiste} he defined the quantity $z$ only formally, namely by the series ansatz [6], S. 177, here he obtains the genuine analytic definition $[38]'$ of $z$ in terms of the AGM, i.e. he has now accomplished what is set out in article 3. of our \textit{Outline}. Finally, the connection between the AGM and the complete elliptic integral of the first kind gives him access to the general theory of elliptic functions, in that formula $[38]'$ expresses the quantity $-\frac2\pi\log z$ directly in terms of the period ratio\textsuperscript{*)}.
\par\indent The notes in Scheda Ac relating to this theory are contained in Section [V.]. Before we turn to it, we remark once again that the table contained in art. [6.] S. 189 is an extension of the one at the end of Section [III.], S. 183. Attention may further be drawn in a few words to the significance of the notes contained in artt. [8.] and [9.], which have also already been printed in Volume III of the Werke, S. 423—425\textsuperscript{**)}.
\par\indent In [31], S. 189, \textsc{Gauss} posits a trigonometric series for $M(1,\sin\varphi)$. But he seems to have satisfied himself that here too it is more expedient to expand the reciprocal, and finds that the coefficients of this expansion depend in a simple way on the lemniscatic period. In particular, the constant term $N$ turns out to be equal to $2\frac{\varpi^2}{\pi^2}$, a result connected with the theorem that is stated in art. [13.] of Section [I.] of the treatise »\textit{Zur Theorie der transcendenten Functionen gehörig}«\textsuperscript{***)} printed further below (and that \textsc{Gauss} there describes as belonging »among the principal theorems of this theory«). For in the formula for the maximum value of the function $\varphi a$ considered there, $\varpi$ denotes the lemniscatic period. The series identity proved in art. [9.] ([41], S. 191)
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) \textsc{Gauss}'s $z$ is nothing other than \textsc{Jacobi}'s $\sqrt q$.
\par\indent **) The printed version agrees on the whole with the original, although it is not philologically exact. In the first formula, however, there is a troublesome slip: \textsc{Schering}, in place of the expression on the right-hand side of [40], $P\cos\varphi$, put $\frac1{M(1,\cos\varphi)}$, whereas according to [37] it should read $\frac1{M(1,\sin\varphi)}$.
\par\indent ***) From notebook \textbf{16}, Bb; the treatise has already been printed in part in Werke III, S. 436. The passage in question here is found (with changes relative to the manuscript) on S. 441.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small273}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION IV.}
\SourceLeaf{280}
\noindent was proposed by \textsc{Gauss} in 1830 to the Faculty of Philosophy at Göttingen as a prize problem, but the problem was not set\textsuperscript{*)}.
\par\indent A comparison of Sections [II.], [III.], and [IV.] shows above all that the Leiste notes [II.] were written earlier than [III.] and [IV.]. First, the methods used in [II.] are much more primitive than those of Sections [III.] and [IV.], being purely formal; on the other hand, the series expansions given in [II.] for the reciprocal of the AGM and the formulas assembled there for the quadrant of the ellipse form the basis for the considerations of [III.] and [IV.]. But even the notes [II.] were probably written after 30 May 1799; for they contain all the means needed for the equation given in diary entry Nr. 98 of that day (see S. 260)
\[\frac\pi\varpi=M(\surd2,1)\]
\noindent to be proved, and there is also no doubt that \textsc{Gauss} wrote, on the flyleaf of the Leiste next to the value $1{,}198\pm$, the later addition »$=\frac\pi\varpi$« (see above S. 146, art. [3.] and the corresponding remark on S. 150) just around 30 May 1799. We shall probably have to date the notes [II.] to the summer months of 1799.
\par\indent For dating the notes [III.] and [IV.], the \textit{diary} provides the necessary clues. No. 100 of November 1799, »we have discovered many new things concerning arithmetic-geometric mean terms«, coincides in time with the beginning of Scheda Ac (November 1799, see the heading on S. 184); the first sentence of No. 101, written down in Helmstedt on 14. December 1798: »We had long since found that the arithmetic-geometric mean could be represented as the quotient of two transcendental functions«, evidently refers to equation [7], S. 186, and thus artt. [1.]—[3.], above on S. 184—187, are dated to November 1799; they were written while he was still in Braunschweig. The second sentence of No. 101, »we have now discovered that one of these functions is reducible to integral quantities«, refers to equations [13]—[16] of art. [4.], S. 187; these equations, and hence the whole of art. [4.], were thus written in Helmstedt as early as December\textsuperscript{**)}. The function $\varphi(x)$ in section [III.], S. 181, agrees, as already noted, with $Q$ in Eq. [15], S. 187; one also reads in No. 102 of the \textit{diary}, dated 23. December: »The arithmetic-geometric mean itself is an integral quantity«, which agrees almost word for word with the remark in the treatise of 1800, art. 8, Werke III, S. 370: »In this way, therefore, our arithmetic-geometric means have been reduced to integral quantities«. The latter passage refers to the second-order linear differential equation satisfied by the reciprocal value of the arithmetic-geometric mean; this differential equation is set up in section [III.], so one will have to associate the slip printed in [III.] with diary entry No. 102.
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) According to the faculty records, the problem proposed by \textsc{Gauss} reads as follows:
\par\noindent »Let it be proved by rigorous and elegant methods that equality holds between the infinite series
\[1+\left(\frac12\right)^3x+\left(\frac{1\,.\,3}{2\,.\,4}\right)^3xx+\left(\frac{1\,.\,3\quad5}{2\,.\,4\,.\,6}\right)^3x^3+\left(\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,6\,.\,8}\right)^3x^4+\text{etc.}\]
\noindent and the square of the infinite series
\[1+\left(\frac14\right)^2x+\left(\frac{1\,.\,5}{4\,.\,8}\right)^2xx+\left(\frac{1\,.\,5\,.\,9}{4\,.\,8\,.\,12}\right)^2x^3+\left(\frac{1\,.\,5\,.\,9\,.\,13}{4\,.\,8\,.\,12\,.\,16}\right)^2x^4+\text{etc.«}\]
\noindent As one sees, \textsc{Gauss} has here replaced the $x^2$ occurring in Scheda Ac with $x$. Equation [41] is also printed with the same change in Werke III, S. 424.
\par\indent **) A different ink is evidently used beginning at Eq. [13].
\par}
\par\smallskip\noindent X1.\hfill35
\clearpage
\ArithmeticHead{274}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{281a}
\par\indent The end of [III.], S. 183, has its immediate continuation in art. [5.] of [IV.], S. 188, and the table of values of $M\sin\varphi$ on S. 189 is furthermore a substantial extension of the one at the end of [III.], S. 183; \textsc{Gauss} must therefore have resumed making entries in Scheda Ac after 23. December 1799 and written artt. [5.]ff.\textsuperscript{*)} before 13. February 1800. For diary entry No. 103 of that day refers to the theory of ternary quadratic forms, and an entry dealing with these forms is found on S. 22 of the Scheda (printed in Werke II, S. 311). The diary notes made from 6. May 1800 onward, No. 105ff., again agree with the later notes in Scheda Ac, to the discussion of which we now turn.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Accordingly, the slip [III.] belongs, as regards both its time of composition and its contents, between artt. [4.] and [5.] of section [IV.] taken from Scheda Ac; it was placed first in print only so as not to interrupt the continuous reproduction of the contents of Scheda Ac.\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{274}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{281b}
\pdfbookmark[1]{Explanatory notes on [V.]}{en-x1-agm-erlaeuterung-v}
\begin{center}\textls[120]{Explanatory notes on [V.], S. 194—206.}\end{center}
\par\indent The function [2] is the one mentioned in diary entry Nr. 108 from the end of May 1800 as the »lemniscatic sine taken in the most general sense«\textsuperscript{**)}. It is formed by analogy with the lemniscatic sine, using the quantities $\varpi,\varpi'$ defined in [1] by the arithmetic-geometric mean. In fact, in Scheda Aa, S. 8, for example, we have the representation
\begin{equation*}\tag*{$[2]'$}\operatorname{sl}\varphi=\frac\pi\varpi\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\operatorname{sc}\varphi-\frac\pi\varpi\frac4{e^{\frac32\pi}-e^{-\frac32\pi}}\operatorname{sc}3\varphi\ \text{etc},\end{equation*}
\noindent where sl denotes the lemniscatic sine, sc the circular sine, i.e., the ordinary sine, and $\varphi$ is to be understood in \textls[120]{degree measure} on both sides\textsuperscript{***)}; thus if one wishes, as \textsc{Schering} did in printing this and similar formulas in Volume III of the Werke (S. 417 ff.), to reduce to \textls[120]{radian measure}, then for $\varphi=180^0$ one must take on the left half the perimeter of the lemniscate, $\varpi$, and on the right half the circumference of the circle, hence $\pi$; in doing so, the lemniscatic $\varpi$ is to be obtained from the $\varpi$ defined in [1] by setting $\mu=1$. For in this case (see diary entry Nr. 98, S. 260 above) one has
\begin{equation*}\tag*{$[1]'$}\varpi=\varpi'=\frac\pi{M(\surd2,1)}.\end{equation*}
\noindent For this value $\mu=1$, formula [2] immediately yields the representation $[2]'$ of the lemniscatic sine in the form given in Werke III, S. 417, art. [6.]\textsuperscript{\(\dagger\))}, i.e., with both sides reduced to radian measure.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent **) At a later point in Scheda Ac, namely on S. 39 (see art. [8] on S. 200 above), \textsc{Gauss} denotes the inverse function of the integral
\[\varphi=\int\frac{dx}{\sqrt{(1-x^2)\left(1+\frac{x^2}{\mu^2}\right)}}\]
\noindent simply by $x=\operatorname{sl}\varphi$, thus by the same symbol that he also frequently uses (see, for example, equation $[2]'$ immediately following in our text) for the lemniscatic sine in the narrower sense.
\par\indent ***) Cf. the note above, S. 170, art. [8.], where, however, $\varphi$ and $\chi$ are to be understood in radian measure, as indicated by the factor $\frac\pi\varpi$ accompanying $\varphi$.
\par\indent $\dagger$) In this formula \textsc{Schering} put $\psi$ in place of \textsc{Gauss}'s $n$; with the same change he also reproduced, in Werke III, S. 433—435, formula [2] and some of the other formulas collected in our section [V.].
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small275}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION V.}
\SourceLeaf{282}
\par\indent In art. [2.] the functions $T$ and $W$ are introduced; they are formed entirely by analogy with the lemniscatic $P,Q$ that \textsc{Gauss} had introduced in Scheda Aa (see Werke III, S. 415 art. [4.] ff., especially art. [8.], S. 418) and that also occur in Scheda Ac (see the formulas for $P^2$ and $Q^2$ in artt. [8.], S. 201 and [11.], S. 203). Here again, in the functions $T$ and $W$, $\varphi$ occurs in degree measure, as the equation $T\,90^0=\surd\cos\nu$ shows particularly clearly. It should be noted, however, that in this notation \textsc{Gauss} takes on the left, i.e., in $T\varphi,W\varphi$, simply $\varphi=n\varpi$, and on the right, i.e., under the trigonometric function symbol, likewise $\varphi=n\pi$, rather than taking $\varphi^0=n\,.\,180^0$, as we would expect him to.
\par\indent To bring out the relationship between the functions $T,W$ and \textsc{Jacobi}'s theta functions as clearly as possible, \textsc{Gauss}'s formulas contained in artt. [2.], [3.] and [5.] are to be reproduced here in the more recent notation, for which we shall follow H. \textsc{Weber}'s \textit{Elliptische Funktionen und algebraische Zahlen}, Braunschweig 1891.
\par\indent If one sets
\[q=e^{-\frac{\varpi'}\varpi\pi}\]
\noindent and
\[\begin{aligned}
\vartheta_{00}\,n|q&=1+2q\cos2n\pi+2q^4\cos4n\pi+2q^9\cos6n\pi+\ldots\\[4pt]
\vartheta_{11}\,n\,q)&=2q^{\frac14}\sin n\pi-2q^{\frac94}\sin3n\pi+2q^{\frac{25}4}\sin5n\pi-\ldots\\[4pt]
\vartheta_{10}(n|q)&=2q^{\frac14}\cos n\pi+2q^{\frac94}\cos3n\pi+2q^{\frac{25}4}\cos5n\pi+\ldots\\[4pt]
\vartheta_{01}(n|q)&=1\quad2q\cos2n\pi+2q^4\cos4n\pi-2q^9\cos6n\pi+\ldots
\end{aligned}\]
\noindent then, if we take, in agreement with \textsc{Gauss}, $\varphi=n\varpi$, we have
\[\begin{aligned}
W\varphi&=\sqrt{M(1,\cos\nu)}\,\vartheta_{00}(n|q)\\[4pt]
T\varphi&=\frac1{\sqrt\mu}\sqrt{M(1,\cos\nu)}\,\vartheta_{11}(n|q)\\[4pt]
T(\tfrac12\varpi-\varphi)&=\frac1{\sqrt\mu}\sqrt{M(1,\cos\nu)}\,\vartheta_{10}(n|q)\\[4pt]
W(\tfrac12\varpi-\varphi)&=\sqrt{M(1,\cos\nu)}\,\vartheta_{01}(n|q\,.
\end{aligned}\]
\noindent Formulas [10], [12] thus give $\vartheta_{11}^2(n|q),\vartheta_{00}^2(n|q)$ expressed in terms of $\vartheta_{00}(2nq^2)$ and $\vartheta_{10}(2n|q^2)$; formulas [14], [15] are equivalent to the following (see \textsc{Weber}, loc. cit., S. 79, 80):
\begin{equation*}\tag*{$[14]'$}\left\{\begin{aligned}
2\vartheta_{00}(0|q^2)\vartheta_{00}(2n|q^2)&=\vartheta_{00}^2(n|q)+\vartheta_{01}^2(n|q),\\[-1pt]
&\hspace{1em}\text{(\textsc{Weber} (16), S. 80)}\\[3pt]
2\vartheta_{00}(0|q^2)\vartheta_{10}(2n|q^2)&=\vartheta_{10}^2(n|q)-\vartheta_{11}^2(n|q),\\[-1pt]
&\hspace{1em}\text{(\textsc{Weber} (14), S. 80)}
\end{aligned}\right.\end{equation*}
\noindent where equations [16], which express the squares of the functions $\vartheta_{10}(n|q),\vartheta_{01}(n|q)$ in terms of those of the functions $\vartheta_{00}(n|q),\vartheta_{11}(n|q)$ (cf. \textsc{Weber}, loc. cit., S. 54), are to be used. Equations $[14]'$ thus give the so-called \textsc{Landen} transformation for the theta functions. By contrast, equation [17] gives the representation of $\vartheta_{11}(n|q^{\frac12})$ in terms of the product $\vartheta_{11}(n|q)\,\vartheta_{01}(n|q)$, namely:
\begin{equation*}\tag*{$[17]'$}\begin{gathered}
\vartheta_{10}(0|\sqrt q)\,\vartheta_{11}(n|\sqrt q)=2\vartheta_{01}(n|q)\,\vartheta_{11}(n|q),\\
\text{(\textsc{Weber} (10), S. 79)}
\end{gathered}\end{equation*}
\noindent thus the so-called \textsc{Gauss} transformation (cf. equation $[6]'$ below, S. 286.).
\par\smallskip\hfill35\textsuperscript{*}\par
\clearpage
\ArithmeticHead{276}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{283}
\par\indent With regard to the constants, we have
\begin{equation*}\tag*{$(\alpha)$}\begin{gathered}
\frac1{M(1,\cos\nu)}=\vartheta_{00}^2(0|q),\qquad\frac{\cos\nu}{M(1,\cos\nu)}=\vartheta_{01}^2(0|q),\\
\frac{\sin\nu}{M(1,\cos\nu)}=\vartheta_{10}^2(0|q);
\end{gathered}\end{equation*}
\noindent the third of these equations is nothing other than the second equation of [3]
\[T\,90^0=T\frac\varpi2=\sqrt{\cos\nu},\]
\noindent which amounts essentially to equation [6] of section [II.] (S. 177 above), recorded in \textsc{Leiste}, if one notes that our $q$ is equal to the $z^2$ there. —
\par\indent Furthermore, the following relations hold
\begin{equation*}\tag*{$(\beta)$}\left\{\begin{aligned}
\vartheta_{00}^2(0|q^2)+\vartheta_{10}^2(0|q^2)&=\vartheta_{00}^2(0|q)\\
\vartheta_{00}^2(0|q^2)-\vartheta_{10}^2(0|q^2)&=\vartheta_{01}^2(0|q)\\
2\vartheta_{00}(0|q^2)\,\vartheta_{10}(0|q^2)&=\vartheta_{10}^2(0|q),
\end{aligned}\right.\end{equation*}
\noindent and for
\[\begin{array}{l|l}
a_0=M(a_0,b_0)\,\vartheta_{00}^2(0|q)&a_1=M(a_0,b_0)\,\vartheta_{00}^2(0|q^2)\\
b_0=M(a_0,b_0)\,\vartheta_{01}^2(0|q)&b_1=M(a_0,b_0)\,\vartheta_{01}^2(0|q^2)\\
c_0=M(a_0,b_0)\,\vartheta_{10}^2(0|q)&c_1=M(a_0,b_0)\,\vartheta_{10}^2(0|q^2)
\end{array}\]
\noindent the relations of the arithmetic-geometric mean:
\[a_0=a_1+c_1,\quad b_0=a_1-c_1,\quad c_0=2\sqrt{a_1c_1}\]
\noindent are their counterparts. Using, as in our \textit{Abriß}, Article 3., S. 255, \textsc{Gauss}'s notation, one has
\[\vartheta_{00}(0|x)=p(x),\quad\vartheta_{01}(0|x)=q(x),\quad\vartheta_{10}(0|x)=r(x).\]
\noindent The notation in eqs. [19], [20] of art. [5.] differs somewhat from this.
\par\indent It is characteristic of the theory of general elliptic functions outlined here that \textsc{Gauss} does not pursue further the line of thought formulated in the \textit{Problem} at the beginning of art. [1.], S. 194, but, entirely independently of the elliptic integral and by analogy with the lemniscatic sine, forms the function $S\varphi$, the lemniscatic sine taken in the most general sense, with the two periods $2\varpi$ and $2\varpi'i$, which he in turn defined by equations [1] with the aid of the arithmetic-geometric mean. In the passage from the letter to \textsc{Bessel} (of 30 March 1828) printed above on S. 248, \textsc{Gauss} says that \textsc{Abel} followed the same path that he (\textsc{Gauss}) had taken in 1798; what is meant here is evidently the work on lemniscatic functions from the second half of 1798 (July-October), as recorded in Scheda Aa (printed in Werke III, S. 413—419, artt. [1.]—[4.], [6.]—[8.]) and noted in diary entries Nr. 92 and Nr. 95. At the same time, however, this statement by \textsc{Gauss} shows that, in developing the general theory of elliptic functions (for this is, after all, what \textsc{Abel} was concerned with), he proceeded entirely by analogy with the lemniscatic functions. In fact, in the notes reproduced in this section we also see lemniscatic formulas appearing again and again among the formulas relating to the general elliptic functions, as in art. [2.] and further on in artt. [7.], [8.], [11.]. The concluding remark of this section — which also concludes Scheda Ac — likewise shows that \textsc{Gauss}, regarding the entire class of functions treated here as rooted in the study of the lemniscate, named it after this curve.
\par\indent To derive the formulas collected in art. [3.] for the second-order transformation of the theta functions, i.e., in order for the squares of the four functions
\[T\varphi,\ W\varphi,\ W\left(\frac\varpi2-\varphi\right)\ T\left(\frac\varpi2-\varphi\right)\]
\clearpage
\fancyhead{}\fancyhead[R]{\small277}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION V.}
\SourceLeaf{284}
\noindent and to represent the product $T\varphi\,W\left(\frac\varpi2-\varphi\right)$, \textsc{Gauss} seems already to have made use here of a principle now known as \textsc{Hermite}'s transformation principle\textsuperscript{*)}. To be sure, this principle emerges with full clarity only in art. [12.] of section [I.] (printed further below from Handbook 16, Bb) of the treatise »\textit{Zur Theorie der transscendenten Functionen gehörig}«; cf. also art. [5.] of this section, where \textsc{Gauss} collects the transformation formulas and writes above them »to be derived from a general theorem, see below«, by which he means that very theorem of art. [12.]. From these transformation formulas there follow for the null values
\[W0,\ W\tfrac12\varpi,\ T\tfrac12\varpi\]
\noindent relations that directly yield the algorithm of the arithmetic-geometric mean and thus serve to confirm the formulas that \textsc{Gauss} collected in art. [5.], S. 197 above\textsuperscript{**)}. This article contains nothing essentially new compared with art. [7.] of section [IV.]; the only noteworthy features are the explicit representation of the quantity $z$ in Gln. [18] and [23] and the equation $\sin\psi=\operatorname{tg}^2\frac\varphi2$, which occurs again further on in art. [8.], S. 200, and gives the modulus of the \textsc{Landen} transformation.
\par\indent In art. [4.], S. 196, one finds the addition theorem for the integral
\[\varphi=\int\frac{dS}{\sqrt{(1-S^2)(1+\mu^2S^2)}};\]
\noindent by the transformation $S=\sin u$ this integral is converted into
\[\int\frac{du}{\sqrt{1+\mu^2\sin^2u}},\]
\noindent which \textsc{Gauss} placed on the title page of Scheda Ac; see the heading on S. 184.
\par\indent The lemniscatic formulas in art. [7.] (which, incidentally, like those in artt. [2.], [8.] and [11.], have in part already been printed in Werke III, S. 419, 420) require no explanation. In art. [8.] sl denotes — as already noted above — the lemniscatic sine taken in the most general sense. The formulas at the end of art. [8.] for the lemniscatic $(P\varphi)^2,(Q\varphi)^2$ are in part repeated and worked out numerically in art. [11.].
\par\indent In converting into products the power series whose exponents form an arithmetic progression of the second order, as discussed in art. [9.], \textsc{Gauss} was able to build on \textsc{Euler} and on his own earlier investigations. Of the latter we mention here only art. [9.] of the \textit{Exercitationes mathematicae}, S. 142 above, and the problem formulated on S. 26 of Scheda Aa (thus in the late summer of 1798):
\par\indent{\large Investigation of the factors of the infinite progression}\par
\[1+x+x^3+x^6+x^{10}+x^{15}+x^{21}+\text{etc.}=S.\]
\noindent The solution of this problem is given by Gl. 3) of art. [9.]; it is also found in the \textit{Summa io quarundam serierum singularium}, published in 1808, Werke II, S. 20. For the product denoted here by $\Pi z$, \textsc{Gauss} later used (see art. [4.] of section [I.] of the treatise that follows further below, \textit{Zur Theorie der}
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) See \textsc{Hermite}'s second letter to \textsc{Jacobi} of August 1844, \textsc{Crelle}'s Journal für Mathematik \textbf{32}, 1845, S. 176, Oeuvres de \textsc{Ch. Hermite}, I (1905), S. 18 ff., especially S. 24, 25.
\par\indent **) Cf. diary entry Nr. 106 of 22 May 1800, where it says: »by which all the foregoing [i.e., the theory of lemniscatic functions] and also the theory of arithmetic-geometric means are at the same time most beautifully linked and infinitely extended.«
\par}
\clearpage
\ArithmeticHead{278}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{285a}
\noindent\textit{transscendenten Functionen gehörig}, from Handbook 16, Bb, and the treatise printed in Werke III, S. 446 ff., from Handbook 18, Bd, S. 221—233) $[z]$ and (see art. 5 of the \textit{Hundert Theoreme über die neuen Transscendenten}, Werke III, S. 465) $Fz$. The letters $p,q$ have the same meaning here as in art. [5.]; for their expressions as given here, cf. Werke III, S. 446 ff., from Handbook 18, Bd.
\par\indent In art. [10.] the products depending on two variables $a,z$ appear as an entirely new element; their conversion into a series proceeds by a method that \textsc{Jacobi} (1829, \textsc{Jacobi}'s Werke I, S. 232) also devised later. In art. [12.] the product $K$, which represents the general theta function, and its square are thus each converted into a series, but the constant factors remain undetermined: $P$ in the first case, $P$ and $Q$ in the second. If, in converting $K$, one also includes the determination that $P=\frac1{\Pi x^2}$, one obtains the \textls[120]{famous identity} between the series and product representations of the theta functions in the form in which \textsc{Gauss} later repeatedly stated it (see section [I.], art. [4] of the treatise \textit{Zur Theorie der transscendenten Functionen gehörig} that follows below, and also \textit{Hundert Theoreme}, Werke III, S. 464, the fourth theorem). As is well known, \textsc{Jacobi} declared in a letter to P. H. \textsc{Fuss}\textsuperscript{*)} that this identity was »probably the most important and fruitful thing« that he »had invented in pure mathematics«. In artt. [13.], [14.], the applications to the functions $T$ and $W$ are given. In art. [14.] $\varepsilon$ denotes, just as in art. [8.], $\sqrt{-1}$. We note further that between art. [13.] and art. [14.], which concludes Scheda Ac, one finds an application of the theory of elliptic functions beginning on S. 47: \textit{Motus solidi a nullis viribus sollicitati}, on which \textsc{Schering} reports briefly in Werke III, S. 495.
\par\indent The notes discussed here correspond to diary entries Nr. 105—Nr. 108; they were accordingly written in May 1800 in Braunschweig. In this connection, cf. section V. of the essay »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) \textit{Briefwechsel zwischen Jacobi und Fuss}, herausg. by \textsc{Stäckel} and \textsc{Ahrens}, 1908, S. 60; see also Bibliotheca Mathematica, (3) \textbf{8}, S. 291.
\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{278}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{285b}
\pdfbookmark[1]{Explanatory notes on [VI.] and [VII.]}{en-x1-agm-erlaeuterung-vi-vii}
\begin{center}\textls[120]{Explanatory notes on [VI.] and [VII.], S. 207—212..}\end{center}
\par\indent The entry from Scheda Ae in section [VI.] may be regarded as preparatory work for the second part of the treatise of 1800 (Werke III, S. 372) and at the same time forms a supplement to it by carrying out some calculations only indicated in that treatise. In equations (1), (2) of art. 2. we have
\[x'=\tfrac12(x+y),\quad y'=\sqrt{xy},\]
\noindent likewise, in what follows $x'',y''$ etc. denote the subsequent elements in the algorithm of the AGM. In the formula on S. 208, Z. 5, certain factors are missing in the manuscript; the formula must read
\[\begin{aligned}
\frac{dM(x,y)}{dy}=\frac12\frac M{x'}\Bigl(&1+2\frac{y'(x'x'-y'y')}{y(xx-yy)}\,.\,\frac{x'}{x''}\\
&+4\frac{y''(x''x''-y''y'')}{y(xx-yy)}\,.\,\frac{x'}{x'''}+\ldots\Bigr).
\end{aligned}\]
\par\indent The entry from Scheda Af, section [VII.], goes well beyond the standpoint of the treatise of 1800 (Werke III, S. 361), in that it already contains all the essential components for an independent theory of the \textls[120]{modular function}. It acquires particular historical significance by establishing for the year 1801 results that were otherwise known only from entries to be dated considerably later. These include formula [1], the clearly arranged presentation of the expressions for $a,b,\sqrt{a^2-b^2}$ in terms of the series $p,q,r$ at the beginning of art. [3.], and the important relation [10], which was apparently derived here from the representation [2] independently of the differential equation [12].
\clearpage
\fancyhead{}\fancyhead[R]{\small279}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION VIII.}
\SourceLeaf{286a}
\noindent Compare art. [1.] of section [VIII.], S. 213, artt. [2.] and [4.] of section [IX.], S. 218 and 220, and also Werke III, S. 468, 469, all of which date from a much later period. In equation [3], S. 210, we have
\[0{,}1660958116=\log_{10}\frac2{m\pi},\]
\noindent where $m$ is the modulus of \textsc{Brigg}'s logarithms; in [5] and [7], respectively, we have
\[f=\frac1{M(a,b)},\quad F=\frac1{M(A,B)}.\]
\par\indent The \textit{Theorem} in art. [5.] should also be specially emphasized; for it plays an important role in the solution, given in Notebook 16, Bb, S. 111—112, of the inversion problem for the elliptic integral of the first kind (printed as an excerpt in Werke III, S. 401, 402, and in full here as section [II.] of the following chapter). \textsc{Gauss} cites it there (see Werke III, S. 401) with the remark »the proof of which, however, lies deeper«.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small279}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION VIII.}
\SourceLeaf{286b}
\pdfbookmark[1]{Explanatory notes on [VIII.]}{en-x1-agm-erlaeuterung-viii}
\begin{center}\textls[120]{Explanatory notes on [VIII.], S. 213—216.}\end{center}
\par\indent The quantity $x$ introduced by [1] is identical to the quantity denoted in Scheda Ac (see section [V.], equation [18], S. 197) by $z$; we have
\[x^4=e^{-\pi\frac{M(a,b)}{M(a,c)}}.\]
\noindent The representation [1] is obtained by passing to the limit in the repeated application of \textsc{Landen}'s transformation
\[\sin\psi=\operatorname{tg}^2\frac\varphi2\]
\noindent cf. above S. 198), and it is also found in the treatise from Notebook 18, Bd, Werke III, S. 448, where, however, the quantity denoted here by $x$ is denoted by $\sqrt[4]x$. The formulas [2], where $h=M(a,b)$, are already known to us from Schedae Ac and Af. The essentially new feature we encounter here is the algorithm [3]. \textsc{Gauss} apparently obtains it by the following line of reasoning.
\par\indent In more recent notation, equations [5] read (cf. above S. 275)
\begin{equation*}\tag*{$[5]'$}\begin{gathered}
A=H\,.\,\vartheta_{00}^2(v|q,\quad B=H\,.\,\vartheta_{01}^2\,v|q);\quad v=e^{2\pi iy},\ q=x^4.
\end{gathered}\end{equation*}
\noindent Thus we have
\begin{equation*}\tag*{$[5]''$}\frac BA=\frac{\vartheta_{01}^2(v|q)}{\vartheta_{01}^2(v|q)}.\end{equation*}
\noindent Just as from
\[\frac ba=\frac{\vartheta_{01}^2(0|q)}{\vartheta_{00}^2(0|q)}\]
\noindent one forms
\[\frac{b'}{a'}=\frac{\vartheta_{01}^2(0|q^2)}{\vartheta_{00}^2(0|q^2)},\]
\noindent so \textsc{Gauss} now forms from $[5]''$
\[\frac{B'}{A'}=\frac{\vartheta_{01}^2(2v|q^2)}{\vartheta_{00}^2(2v|q^2)}.\]
\noindent According to the formulas contained in Scheda Ac for the second-order transformation (see above, equations $[14]'$, $[17]'$, S. 275)
\clearpage
\ArithmeticHead{280}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{287a}
\[\begin{aligned}
2\vartheta_{00}(0|q^2)\,\vartheta_{00}(2v|q^2)&=\vartheta_{00}^2(v\,q)+\vartheta_{01}^2(v|q),\\
\vartheta_{01}(0|q^2)\,\vartheta_{01}(2v|q^2)&=\vartheta_{00}(v|q)\,\vartheta_{01}(v|q)
\end{aligned}\]
\noindent it follows from the above formulas
\begin{equation*}\tag*{$[5]'''$}\frac{B'}{A'}=\frac{AB}{\left(\frac{A+B}2\right)^2}\frac{a'}{b'}.\end{equation*}
\noindent \textsc{Gauss} now stipulates that, as in the AGM,
\[A'=\frac{A+B}2\]
\noindent is to hold: but then it follows from $[5]'''$
\[B'=\frac{2AB}{A+B}\frac{a'}{b'}.\]
\par\indent We can dispense with a further explanatory note on \textsc{Gauss}'s formulas, since they can readily be confirmed with the aid of the theory of theta functions; we add only that, for the relation stipulated in [6] between the successive values $\varphi,\varphi',\ldots$, the form
\begin{equation*}\tag*{$[6]'$}
\sin\varphi=\frac ac\frac{2\sin\varphi'\sqrt{\frac{c'}{a'}}}{1+\sin^2\varphi'\,.\,\frac{c'}{a'}}=\frac{2a\sin\varphi'}{(a+b)+(a-b)\sin^2\varphi'}
\end{equation*}
\noindent can serve as a representation\textsuperscript{*)}. This is the so-called \textsc{Gauss} transformation in the \textit{Determinatio attractionis} (1818), Werke III, S. 352. The representation of $\sin\varphi$ and $\operatorname{tang}\varphi$ in terms of theta functions in equations [8] and [9] agrees — apart from minor slips of the pen, which have been corrected in the text printed above on S. 216 — with that dating from 1827 in Notebook 16, Bb (printed in Werke III, S. 473, art. [5.]), if one sets $\vartheta=\varphi-\frac\pi2$ there. It is noteworthy that on S. 216 above, in equation [9] (in the denominator of $\operatorname{tang}\varphi$), the odd theta function also appears in the same form as loc. cit. S. 472\textsuperscript{**)}.
\par\indent The entry [VIII.] begins on S. 37 of Scheda An; on S. 35 of this notebook, at the end of an astronomical calculation, one finds the remark: »finished on 2. May 1809«. Our section [VIII.] is accordingly to be connected with diary entry Nr. 139 of 20. Juni 1809 »Series relating to arithmetic-geometric means expanded more fully«. Cf. also the treatise from Notebook 18, Bd, S. 221—233, which is printed in Werke III, S. 446, and (cf. \textsc{Schering}'s remark ibid. S. 494) dates from the same period.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) For $\sin2M=\frac ca$; cf. also formula $[14]'$, S. 275, from Scheda Ac.
\par\indent **) \textsc{Schering} remarks in Werke III, S. 390 (probably with reference to the preceding entry), that the determination of a real $y$ was »left unfinished by a gap«. In fact (see above S. 214, after Gl. [4]), at the point where the definition of $y$ should follow there is a gap, which could, however, be filled by a reference to equation [7] that follows in art. [2.]. Cf. also the entries reproduced in section [IX.], artt. [10.—12.], S. 227 ff.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{280}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{287b}
\pdfbookmark[1]{Explanatory Notes on [IX.]}{en-x1-agm-erlaeuterung-ix}
\begin{center}\textls[120]{Explanatory Notes on [IX.], S. 217—231.}\end{center}
\par\indent In \textsc{Schering}'s investigations on the AGM, which are printed in Werke III, S. 374, there are two equations, one on S. 377, line 3, the other on S. 380, lines 13, 14, which, \textsc{Schering} says on S. 380, \textsc{Gauss} recorded side by side. These equations are indeed contained in art. [1.] of
\clearpage
\fancyhead{}\fancyhead[R]{\small281}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. SECTION IX.}
\SourceLeaf{288}
\noindent section [IX.], the first agreeing with Gl. [1] and the second with Gl. [4]. The significance of the first equation in particular is clear from its connection with the »Beautiful Theorem« of art. [4.], S. 220; cf. article 2 of our \textit{outline} above, S. 255, and the discussions by \textsc{Schering} in article 13 of his paper, Werke III, S. 379, 380; the equation on the first line of S. 380 is nothing other than that »Beautiful Theorem«, which thus also agrees with the \textit{Theorema elegantissimum} printed in Werke VIII, S. 98 (cf. the remark by R. \textsc{Fricke}, loc. cit.). Moreover, equation [1] is completely identical with the historically very significant equation [7] of section [IV.] (above S. 186), which is recorded in Scheda Ac, S. 10. In [1], [2], [3], $k$ denotes the modulus of \textsc{Brigg}sian logarithms; cf. also art. [2.], S. 218, where the quantity denoted by $a$ is equal to $k\pi$. The manuscript also contains a formula for the circumference of the ellipse that agrees with the one given in the notice of the \textit{Determinatio attractionis} (Werke III, S. 360) and has therefore not been printed here.
\par\indent The record contained in art. [1.] dates from May 1809.
\par\indent The records reproduced in artt. [2.]—[9.] give a complete sketch of the theory of the modular function. The content of artt. [2.] and [4.] is contained in substance in Scheda Af (see artt. [2.], [3.], [4.] of section [VII.], S. 210, 211). Proposition [1] of art. [3.], S. 219, gives the \textit{mutual connection} that links the \textit{infinitely many terms of the arithmetic-geometric mean} to one another and that \textsc{Gauss}, according to entry Nr. 109 in the \textit{diary}, found on 3 June 1800 in Braunschweig. The following is to be noted concerning this fundamental theorem of the theory of the modular function.
\par\indent If $\mathfrak M(a,b)$ denotes an \textls[120]{arbitrary} nonzero value of the AGM between $a$ and $b$, with the signs of the square roots thus chosen in some manner in generating it by the algorithm of the AGM, then one always has
\begin{equation*}\tag*{$(\ast)$}\frac1{\mathfrak M(a,b)}=\frac\delta{M(a,b)}+\frac{i\gamma}{M(a,c)}\mathpunct{\raisebox{.5ex}{.}}\end{equation*}
\noindent If in this formula $M(a,b),\ M(a,c)$ denote \textls[120]{any} two fixed values of the AGM between $a$ and $b$ and between $a$ and $c=\sqrt{a^2-b^2}$, respectively, then $\delta,\gamma$ are integers for which the conditions
\[\delta\equiv1,\quad\gamma\equiv0\ (\text{mod. }4)\]
\noindent hold. If one calls two values $M(a,b),\ M(a,c)$ \textls[120]{associated} when the real part of the quotient $\frac{M(a,b)}{M(a,c)}$ is strictly positive, then one has\textsuperscript{*)} the following. If $M(a,b),\ M(a,c)$ denote two associated values, then in formula $(\ast)$ one has $\delta=1$ if and only if $\mathfrak M(a,b)$ and $M(a,c)$ are also associated values. This, then, is the meaning of \textsc{Gauss}'s formula [1], or\textsuperscript{**)}
\begin{equation*}\tag*{$[1]'$}\frac1{\mathfrak M(a,b)}=\frac1{M(a,b)}+\frac{4ik}{M(a,c)}\mathpunct{\raisebox{.5ex}{.}}\end{equation*}
\par\indent \textsc{Gauss} probably derived this formula from the theory of the series $p,q,r$, which he designates as the \textls[120]{summatory functions}\textsuperscript{***)}; this conjecture is based on art. [6.], S. 222, where the most general value of the quantity denoted there by $M$ is given in [5] and expanded into the continued fraction [4], in which the quotient
\[\frac nm=\frac{q^2}{p^2}\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) According to a communication from L. v. \textsc{Dávid}.
\par\indent **) Cf. Werke III, S. 378.
\par\indent ***) Werke III, S. 386 at the bottom; \textsc{Gauss} recorded this passage, i.e. the last five lines of this page, on the back cover of his personal copy of the \textit{Disquisitiones arithmeticae}.
\par}
\par\smallskip\noindent X1.\hfill36\par
\clearpage
\ArithmeticHead{282}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{289}
\noindent does not change its value. Here, then, one has
\[M=\frac{M(m,n)}{M(m,\sqrt{m^2-n^2})};\]
\noindent \textsc{Gauss} also uses the function symbols $p,q,r$ in artt. [6.], [7.], [8.], [9.] somewhat differently from his usual practice, in that the formulas
\[\begin{aligned}
p(t)&=1+2e^{-\pi t}+2e^{-4\pi t}+2e^{-9\pi t}+\ldots,\\
q(t)&=1-2e^{-\pi t}+2e^{-4\pi t}-2e^{-9\pi t}+\ldots,\\
r(t)&=2e^{-\frac14\pi t}+2e^{-\frac94\pi t}+2e^{-\frac{25}4\pi t}+\ldots
\end{aligned}\]
\noindent are the definitions he adopts; cf. the record printed in Werke VIII, S. 101 in art. [3.], which comes from notebook 25, Bh, S. 25 and was probably written about 1825. The fact that on S. 223, along with the formulas for the linear transformation of $pt$, the corresponding formulas for the theta function that depends on \textls[120]{both} variables are also recorded (cf. the detailed presentation of this theory in section [I.], artt. [1.] and [13.], of the treatise \textit{Zur Theorie der transscendenten Functionen gehörig} that follows below, especially the last equation of art. [13.]) appears noteworthy on account of the form in which \textsc{Gauss} writes the general theta function here, namely
\[\sum_n h^{\alpha n^2+2\beta n+\gamma},\]
\noindent where the binary quadratic form in the exponent makes the connection with number theory immediately apparent.
\par\indent In artt. [7.] and [8.] the behavior of the three summatory functions $p,q,r$ under integer linear transformation of $M$ is set out in the six different cases modulo 2, and with the aid of the reduction theory of binary quadratic forms of negative determinant the »simplest form« of $M$ is found. That in table [6], S. 224, one must take for $h$ the reciprocal of the value given in the manuscript and in Werke III, S. 386, namely $i^\alpha\surd\delta+\gamma t)$, has already been noted by P. \textsc{Pepin}\textsuperscript{*)}. For the rest, cf. section V of the paper »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.
\par\indent The two slips on which art. [1.]—[9.] are recorded date from a relatively late period; this is evident, among other things, from the fact that on the second slip (see above S. 226) the notation introduced by \textsc{Fourier} in 1822 for the limits of a definite integral is used. They were probably written about 1825, but, as already noted, their essential content dates from the year 1801. Extracts from these two slips are printed in Werke III, S. 378, 379, 385—386 and VIII, S. 99, 100—101.
\par\indent In artt. [10.] and [12.] the representation of the elliptic integral of the first and second kinds with a variable upper limit is given much as in the \textit{Determinatio attractionis}; the rectification of the ellipse is also treated in art. [13.] by a second method. The time at which these investigations originated is fixed by diary entries Nr. 110 and Nr. 111 as 5 to 10 June 1800. The \textit{elliptic transcendents}, to which, according to Nr. 110, \textsc{Gauss} now also applied his theory \textls[120]{directly}, are the integrals of the first kind, and by the direct application is meant the \textit{algorithm} that yields $\theta=T^\infty$ (see above S. 228). Of the three different methods by which \textsc{Gauss}, according to entry Nr. 111, carried out the rectification, two are developed here. The three slips themselves, printed in artt. [10.]—[14.], were evidently, in close succession but also very much later than 1800,
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) \textit{Introduction à la théorie des fonctions elliptiques d'après les Oeuvres posthumes de Gauss}, Memorie dell’ Accad. Pontif. de’ Nuovi Lincei \textbf{9}, 2, 1893, S. 103.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small283}\fancyhead[C]{\scriptsize REMARKS ON THE AGM. CORRESPONDENCE.}
\SourceLeaf{290a}
\noindent written\textsuperscript{*)}. For the calculation contained in art. [13.], S. 230, is based on \textsc{Walbeck}'s value for the flattening of the Earth, $\frac1{302{,}78}$, which dates from the year 1819\textsuperscript{**)} and with which \textsc{Gauss} worked in the twenties of the XIX century\textsuperscript{***)}. If one denotes by $\mathrm a$ the semimajor axis and by $\mathrm b$ the semiminor axis of the meridian ellipse, then one has
\[a=302{,}78=\frac{\mathrm a}{\mathrm a-\mathrm b},\quad b=1-a=\frac{\mathrm b}{\mathrm a-\mathrm b},\]
\noindent so that indeed
\[\frac1a=\frac{\mathrm a-\mathrm b}{\mathrm a}=\frac1{302{,}78}\]
\noindent is the flattening. The \textit{constant factor} is therefore $(\mathrm a-\mathrm b)^{-1}$, and the resulting value $\log_{10}\mathrm a=6{,}8045975$ agrees with the one calculated in Werke IX, S. 69 (there the semimajor axis is denoted by $a$); the ordinary series is used there to calculate the circumference of the ellipse; see \textsc{Leiste}, above S. 177, Gl. [5].
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) The first, which contains art. [10.], appears to have been removed from a book cover; the other two and yet a third, with numerical calculations and a repetition of formulas that are also on the others, were separated from the same sheet. In the formula of art. [10.], S. 227, line 9, the manuscript contains a slip, for the integral in the third term of the equation must read
\[\int\frac{dT''}{\surd(a''a''\sin4T''^2+b''b''\cos4T''^2)};\]
\noindent here, of course, one has
\[a'=\frac{a+b}2,\quad b'=\sqrt{ab},\quad a''=\frac{a'+b'}2,\quad a''=\sqrt{a'b'}.\]
\par\indent **) \textsc{Henric. Joh. Walbeck}, \textit{Dissertatio de forma et magnitudine telluris etc.} Aboae 1819.
\par\indent ***) Cf. the \textit{Zahlen, das Erdsphäroid betreffend}, printed in Werke IX, S. 69, and the accompanying remark ibid. S. 71, as well as the letters from \textsc{Gauss} to \textsc{Olbers} dated 18. April 1822, 6. Juli 1824, 1. März 1827, printed ibid. S. 369, 320, 377.
\par}
\clearpage
\endgroup

\begingroup
\fancyhead{}\fancyhead[R]{\small283}\fancyhead[C]{\scriptsize REMARKS ON THE AGM CORRESPONDENCE.}
\SourceLeaf{290b}
\pdfbookmark[1]{Explanatory Notes on the Correspondence}{en-x1-agm-erlaeuterung-briefwechsel}
\begin{center}\textls[120]{Explanatory Notes on the Correspondence.} S. 232—251.\end{center}
\par\indent According to letter [1.], \textsc{Gauss} communicated the remark recorded in diary entry No. 98 of 30 May 1799 (see above S 260) to \textsc{Pfaff} by letter\textsuperscript{$\dagger$)}. The explanations concerning the theory of the AGM that \textsc{Pfaff} thereupon gives in his letter are very noteworthy. Specifically, he observes that for $a=1,\ b=1+x$ the expansions of the successive arithmetic and geometric means in powers of $x$ agree at each stage in certain initial coefficients, and that these common coefficients are retained in all subsequent series expansions (hence also in the limiting series)\textsuperscript{$\dagger\dagger$)}. This observation is explained and confirmed by the following theorem, which at the same time answers the questions raised by \textsc{Pfaff}.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent $\dagger$) For the \textsc{Gauss-Pfaff} correspondence, cf. the remark on S. 109 of this volume.
\par\indent $\dagger\dagger$) \textsc{Pfaff} has indeed made an error in calculation, as he fears; for $\delta''=-\frac{11}{4.128}$, which therefore differs from $D''=-\frac5{2.128}$. Only from $n=3$ onward does one have
\[\delta^n=D^n=\frac12(\delta''+D'')=-\frac{21}{8.128}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent That the values found by \textsc{Pfaff} »for every $n$« for the coefficients of $x,x^2,x^3,x^4$ occur in the limiting series can be verified from the series given, for example, above on S. 172 in Gl. [1] for $\operatorname{Tm}(1+x)=M(1+x,1)$.
\par}
\par\smallskip\hfill36\textsuperscript{*}\par
\clearpage
\ArithmeticHead{284}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{291}
\par\indent If one forms from the series convergent for $|x|<\rho$
\[\begin{aligned}
a&=1+\alpha_1x+\alpha_2x^2+\ldots,\\
b&=1+\beta_1x+\beta_2x^2+\ldots
\end{aligned}\]
\noindent the algorithm of the AGM in such a way that all $a_n,b_n$ reduce to 1 for $x=0$, then the $a_n,b_n$ and $M(a,b)$ also appear in the form of power series that converge in a certain neighborhood\textsuperscript{*)} of $x=0$; in the series for $a_n,b_n$ the coefficients of like powers of $x$ agree up to and including the $(2^n-1)$th power, and these common coefficients are retained in all subsequent $a_{n+k},b_{n+k}$ and hence also in the limiting power series for $M(a,b)$\textsuperscript{**)}.
\par\indent For $a_1,b_1$ the theorem is immediately evident. If one assumes it proved for $a_k,b_k$ and thus sets
\[\begin{aligned}
a_k&=1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\alpha^{(k)}_{\lambda+1}x^{\lambda+1}+\ldots,\\
b_k&=1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\beta^{(k)}_{\lambda+1}x^{\lambda+1}+\ldots,
\end{aligned}\]
\noindent where $\lambda=2^k-1$, it is clear, first, that in the expansions of
\[a_{k+1}=\tfrac12(a_k+b_k),\quad b_{k+1}=\sqrt{a_kb_k}\]
\noindent the coefficients of the powers of $x$ up to and including the $(2\lambda+1)$th depend on
\[\varphi_1,\ldots,\varphi_\lambda,\ \alpha^{(k)}_{\lambda+1},\ldots,\alpha^{(k)}_{2\lambda+1},\ \beta^{(k)}_{\lambda+1},\ldots,\beta^{(k)}_{2\lambda+1}\]
\noindent for their determination. For the arithmetic mean, as \textsc{Pfaff} also notes, one has immediately\textsuperscript{***)}
\[a_{k+1}=s_{2\lambda+1}+\tfrac12(\alpha^{(k)}_{2\lambda+2}+\beta^{(k)}_{2\lambda+2})x^{2\lambda+2}+\ldots,\]
\noindent where the relation
\[\begin{aligned}
s_{2\lambda+1}={}&1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\tfrac12(\alpha^{(k)}_{\lambda+1}+\beta^{(k)}_{\lambda+1})x^{\lambda+1}\\
&+\ldots+\tfrac12(\alpha^{(k)}_{2\lambda+1}+\beta^{(k)}_{2\lambda+1})x^{2\lambda+1}
\end{aligned}\]
\noindent holds. But since in $s^2_{2\lambda+1}$ the terms up to and including $x^{2\lambda+1}$ agree with the corresponding terms in the product $a_kb_k$, it follows that in $b_{k+1}$ too the terms up to and including $x^{2\lambda+1}$ are given by $s_{2\lambda+1}$, which proves our theorem in general.
\par\indent For \textsc{Pfaff}'s remark on the \textls[120]{inverse method of tangents}, cf. the work \textit{Viro illustri A. G. Kaestner de problemate e geometria curvarum respondet Jo. Frid. Pfaff}, 1799, which was printed as a congratulatory pamphlet for the 80th birthday of \textsc{Kaestner} (27 September 1799), but does not contain the actual treatment of the geometric problem. This was instead to be given (according to leaf 3a, lines 15, 16 of the congratulatory pamphlet; cf. also the notice written by \textsc{Kaestner} himself, Göttingische gelehrte Anzeigen, 1799, III, S. 1761) in a separate \textit{Tractatus geometrico-analyticus de methodo angentium inversa}, which, however, never appeared.
\par\indent For the mean discussed in [2.] by \textsc{Pfaff}, cf. the excerpts collected in the »Appendix« to this letter from the »\textit{Gaussiana}« of \textsc{Schumacher}\textsuperscript{$\dagger$)}. The first lines enclosed in $\bigl\{\ \bigr\}$
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) This is determined on the one hand by $\rho$, and on the other by the requirement that it contain no root of the equations $a=0,\ b=0,\ a^2-b^2=0$ ($x=0$ excepted); cf. L. v. \textsc{Dávid}, \textsc{Crelle}'s Journal für Mathematik \textbf{140}, 1911, S. 292.
\par\indent **) See H. \textsc{Schapira}, \textit{Über ein allgemeines Princip algebraischer Iterationen}, Verhandlungen des Naturhistorisch-med. Vereins zu Heidelberg, N. F. \textbf{4}, 1887, S. 25 ff., where on S. 40—42 a general theorem is stated that includes the one given above as a special case.
\par\indent ***) Note that for \textsc{Pfaff}, $a^n$ denotes the geometric mean and $b^n$ the arithmetic mean.
\par\indent $\dagger$) This mean is treated in detail by C. W. \textsc{Borchardt}, In memoriam \textsc{Dominici Chelini},
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small285}\fancyhead[C]{\scriptsize REMARKS ON THE AGM CORRESPONDENCE.}
\SourceLeaf{292}
\noindent in this »Appendix« are taken from a record written by \textsc{Schumacher}, while what follows reproduces a record in \textsc{Gauss}'s own hand. The discovery on which \textsc{Pfaff}, at the close of his letter [2.], congratulates \textsc{Gauss} »in advance« is probably the representation of the class number of binary quadratic forms by infinite products and infinite series indicated in diary entries No. 114 of 30 November and No. 115 of 3 December 1800; cf. Werke II, S. 285, 286 and the remarks ibid., S. 297.
\par\indent For the letter to \textsc{Bessel} [3.], cf. the passages concerning the determination of the coefficients of the series expansion treated there, above on S. 183, 185, and also Werke VIII, S. 84. This letter to \textsc{Bessel} had been enclosed by \textsc{Gauss} in a letter to \textsc{Olbers} of 3 September 1805 (\textit{Wilhelm Olbers, sein Leben und seine Werke} II, \textit{Briefwechsel zwischen Olbers und Gauss} 1. Abt. 1900, S. 269), with the request that it be forwarded to its recipient. In the letter to \textsc{Olbers} he writes:
{\large
\par\indent »Meanwhile I shall continue the work I have begun on planetary perturbations, both as regards the general theory and as regards application to the asteroids. In the former it is of particular importance that the coefficients to which
\[\begin{aligned}
(a^2+a'^2-2aa'\cos\varphi)^{-\frac12}={}&A^0+2A'\cos\varphi+2A''\cos2\varphi\\
&+2A'''\cos3\varphi\ \text{etc.}
\end{aligned}\]
\noindent gives rise can readily be specified, because one needs them for a great many values of $a,a'$.«\par}
\noindent Cf. also the record probably dating from October 1802 in notebook 17, Bc (entitled »Astronomische Untersuchungen und Rechnungen vornehmlich über die Ceres-Ferdinandea, 1802«), S. 24, printed in Werke VII, S. 384, as well as letter [7.] from \textsc{Gauss} to \textsc{Schumacher}, but especially, in the treatise taken from notebook 19, Be, S. 36 ff. and printed further below, »\textit{Einiges über die unendliche Reihe} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$«, artt. [5.] and [6.], S. 42 ff. of the notebook, where the proofs of the formulas communicated in the letter to \textsc{Bessel} are given.
\par\indent For the problem that is mentioned in letter [4.] from \textsc{Schumacher} and in the reply [5.] from \textsc{Gauss} and is due to \textsc{Pedrayes}, cf. the detailed account in Section VI of the essay »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«. \textsc{Don Pedro Caro y Sureda Marquis de la Romaña} (1761—1811) was the commander of the Spanish troops that, on \textsc{Napoleon}'s orders, landed on the Danish islands during the months of March, April, and May of the year 1808 to form the vanguard of General \textsc{Bernadotte}'s army intended for operations against Sweden\textsuperscript{*)}.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\noindent Collectanea mathematica etc. 1881, S. 206—212, \textsc{Borchardt}'s Werke (1888), S. 455. \textsc{Schumacher}'s diary \textit{Gaussiana}, held in the Gauss Archive, dates from the time when \textsc{Schumacher} was staying in Göttingen to pursue astronomical studies under the guidance of \textsc{Gauss}, that is, from the winter of 1808/09 (cf. \textsc{Gauss} to \textsc{Olbers}, \textit{Wilhelm Olbers, sein Leben und seine Werke} II, 1, 1900, S. 430); it contains in part records by \textsc{Schumacher} of communications from \textsc{Gauss} and in part notes written by \textsc{Gauss} himself. With regard to the note reproduced in the appendix to [2.], cf. also the remark by \textsc{Schumacher} in the letter to \textsc{Gauss} of 8 June 1816, \textit{Briefwechsel zwischen Gauss und Schumacher} I, 1860, S. 127: »such as your elementary means, concerning which I keep a few slips in your handwriting among my {treasures}«.
\par\indent *) Cf. \textit{Biographie universelle}, \textbf{38} (1824), S. 497—504.
\par}
\clearpage
\ArithmeticHead{286}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{293}
\par\indent Of particular historical importance are the two letters [6.] and [7.]; cf. Section VIII. of the above-mentioned essay. \textsc{Carl Ferdinand Degen} was indeed a fellow countryman of \textsc{Gauss}, for he was born in Braunschweig on 1. November 1766; biographical information about him is to be found in the \textit{Festskrift ved hundredaarsjubilaeet for N. H. Abels födsel}, Kristiania 1902, article by \textsc{Holst}, S. 13, French translation: \textit{N. H. Abel, Mémorial publié à l’occasion du centenaire de sa naissance}, S. 14, 15. \textsc{Joh. Nik. Tetens} (1736—1807) was a professor in Kiel in 1776—1799, then a councillor of state in Kopenhagen. The statement by \textsc{Gauss} (see above S. 248) that in the second part of his treatise \textit{circa seriem} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$ he intended to make known something from his investigations on the arithmetic-geometric mean agrees with the original draft of this treatise, which we print further below (see the already mentioned treatise \textit{Einiges über die unendliche Reihe} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$ from Handbuch 19, Be, especially art. [5.]). In the later version (printed in Werke III, S. 207) of the continuation of the treatise of 1812 published by \textsc{Gauss} himself, the arithmetic-geometric mean is not explicitly mentioned, but in art. 46, Werke III, S. 217, equation [90], one has
\[F\Bigl(\frac12,\frac12,1,1-x\Bigr)=\frac1{M(1,\sqrt{x})}\mathpunct{\raisebox{.5ex}{.}}\]
\par\indent The statement by \textsc{Gauss} about \textsc{Abel} in letter [8.] is noteworthy because it casts a bright light on the path that \textsc{Gauss} took in 1798 with the lemniscatic functions and subsequently in 1800 with the general elliptic functions. \textsc{Gauss} also expresses himself in very similar terms in a letter to \textsc{Crelle} (see Werke III, S. 495, last paragraph) and in a letter to \textsc{Schumacher} dated 30. Mai 1828 (\textit{Briefwechsel zwischen Gauss und Schumacher} II, 1860, S. 177, 178). Cf. Section IX. of the essay mentioned several times.
\par\indent With regard to the second part of letter [8.] and the letter passages [a.] and [b.] relating to it, the following is to be noted. \textsc{Joh. Friedrich Posselt} (1794—1823) was professor of mathematics in Jena from 1819 as successor to \textsc{Karl Dietrich v. Münchow} (1778—1836), who was a professor in Jena in 1810—1818, then in Bonn. While \textsc{Gauss}'s memory with regard to events from his youth may be called almost infallible, here, in the year 1828, it does not prove equally reliable with regard to the occasion only a few years earlier; the letter from \textsc{Pfaff} was written not several years but exactly half a year before his death.
\par\indent With the exception of the letter passage [b], all the letter passages reproduced here, including those already published elsewhere, have been printed from the originals held in the Gauss Archive without any alteration.
\par\smallskip\hfill\textsc{Schlesinger.}\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\NoSourceHead
\SourceLeaf{294}
\pdfbookmark[0]{Pertaining to the theory of transcendental functions}{en-x1-transscendenten}\hypertarget{en-x1-transscendenten}{}\zlabel{en-x1-transscendenten}
\begin{center}\large\bfseries PERTAINING TO THE THEORY\\[.6em]OF TRANSCENDENTAL FUNCTIONS.\end{center}
\SourceGroup{I}
\begin{center}\large [EXPANSIONS AND TRANSFORMATIONS OF INFINITE\\ SERIES AND PRODUCTS.]\end{center}
\HistoricCitation{[From Notebook 16, Bb, Dedicated to the astronomical sciences, November 1801.]}
\NumberedItem{1}
\noindent {\small[S. 40]}\par
\par\indent Let
\[\sum e^{-\alpha(k+\omega)^2}=T,\]
\noindent where all positive and negative integers are substituted for $k$, and
\[T=A+2B\cos\omega P+2C\cos2\omega P+2D\cos3\omega P+\text{etc.},\]
\noindent then one has
\[\begin{gathered}
A=\int T d\omega,\quad B=\int T\cos\omega P.d\omega,\\
C=\int T\cos2\omega P.d\omega,\quad D=\int T\cos3\omega P.d\omega\ \text{u. s. w.},
\end{gathered}\]
\noindent with all the integrals taken from $\omega=0$ to $\omega=1$. It is clear, however, that those integrals between these limits and the integrals
\[\begin{gathered}
\int e^{-\alpha\omega\omega}d\omega,\quad\int e^{-\alpha\omega\omega}\cos\omega P.d\omega,\\
\int e^{-\alpha\omega\omega}\cos2\omega P.d\omega,\quad\int e^{-\alpha\omega\omega}\cos3\omega P.d\omega\ \text{etc.}
\end{gathered}\]
\noindent agree when the latter are taken from $\omega=-\infty$ to $\omega=+\infty$. Now since in general
\clearpage
\ArithmeticHead{288}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{295}
\[\begin{aligned}
&e^{-\alpha\omega\omega}\cos n\omega P\\
&=\tfrac12e^{-\alpha\omega\omega+in\omega P}+\tfrac12e^{-\alpha\omega\omega-in\omega P}\\
&=\tfrac12e^{-\frac{nnPP}{4\alpha}}\left(e^{-\alpha\left(\omega-\frac{inP}{2\alpha}\right)^2}+e^{-\alpha\left(\omega+\frac{inP}{2\alpha}\right)^2}\right),
\end{aligned}\]
\noindent it follows readily that
\[\int e^{-\alpha\omega\omega}\cos n\omega P.d\omega=e^{-\frac{nn\pi\pi}{\alpha}}\surd\frac\pi\alpha,\]
\noindent consequently
\[\begin{aligned}
T=\surd\frac\pi\alpha\Bigl(&1+2e^{-\frac{\pi\pi}{\alpha}}\cos\omega P+2e^{-4\frac{\pi\pi}{\alpha}}\cos2\omega P\\
&+2e^{-9\frac{\pi\pi}{\alpha}}\cos3\omega P+\text{etc.}\Bigr).
\end{aligned}\]
\par\indent In another form, as follows
\begin{equation*}\tag*{[1]}
\sum e^{-\alpha\,k+\omega)^2}=\surd\frac\pi\alpha.e^{-\alpha\omega\omega}.\sum e^{-\frac{\pi\pi}{\alpha}\left(k+\frac{\alpha\omega i}{\pi}\right)^2}.
\end{equation*}
\noindent More generally
\[\begin{aligned}
&\sum e^{-\alpha(k+\omega)^2}\bigl(\cos2(k+\omega)\alpha\psi+i\sin2(k+\omega)\alpha\psi\bigr)\\
&=\surd\frac\pi\alpha.\sum e^{-\frac{\pi\pi}{\alpha}\left(k-\frac{\alpha\psi}{\pi}\right)^2}\bigl(\cos2k\omega\pi-i\sin2k\omega\pi\bigr)[\text{*)}].
\end{aligned}\]
\noindent Or, setting $\alpha\alpha'=\pi\pi$ and $-\alpha\psi=\omega'\pi$,
\[\begin{aligned}
&\sum e^{-\alpha(k+\omega)^2}\bigl(\cos(2k+2\omega)\omega'\pi-i\sin(2k+2\omega)\omega'\pi\bigr)\\
&=\surd\frac\pi\alpha.\sum e^{-\alpha'(k+\omega')^2}\bigl(\cos2k\omega\pi-i\sin2k\omega\pi\bigr),\\[1em]
&\sum e^{-\alpha\left(k+\omega-\frac14\right)^2}-\sum e^{-\alpha\left(k+\omega+\frac14\right)^2}\\
&=4\surd\frac\pi\alpha.\left(e^{-\frac{\pi\pi}{\alpha}}\sin\omega P-e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P+\text{etc.}\right)[\text{**)}].
\end{aligned}\]
\ClosingRule
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) To the left of the equals sign the manuscript has $-i\sin2(k+\omega)\alpha\psi$.]
\par\indent [** To the right of the equals sign the manuscript has $-3e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P$.]
\par}
\clearpage
\ArithmeticHead{289}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\SourceLeaf{296}
\par\indent One can also express the theorem [1, S. 288] as follows:
\[\sum t e^{-\pi t^4kk-2\pi tt k\surd u-\frac12\pi u}\]
\noindent does not change in value when $t$ is changed to $\dfrac1t$ and $u$ to $-u$.
\ClosingRule
\par\indent The arithmetic-geometric mean between
\[(1+2x+\ldots)^2\quad\text{und}\quad\left(2x^{\frac14}+2x^{\frac94}+\text{u. s. w.}\right)^2\]
\noindent is $\dfrac\pi{\log\dfrac1x}\mathpunct{\raisebox{.5ex}{.}}$
\ClosingRule
\noindent {\small[S. 41]}\par
\par\indent The integral
\[\int\frac{d\varphi}{\surd(aa\cos\varphi^2+bb\sin\varphi^2)}\]
\noindent becomes equal to the integral
\[\int\frac{d\varphi'}{\surd(a'a'\cos\varphi'^2+b'b'\sin\varphi'^2)},\]
\noindent both taken from $\varphi$ and $\varphi'=0$, if
\[a'=\tfrac12(a+b),\quad b'=\surd ab\]
\noindent and
\[\frac1{\sin\varphi}=\frac{a+b}{2a}.\frac1{\sin\varphi'}+\frac{a-b}{2a}.\sin\varphi'\]
\[\begin{aligned}
\sin\varphi'&=\frac{a-\surd(aa\cos\varphi^2+bb\sin\varphi^2)}{(a-b)\sin\varphi}\\
&=\frac{(a+b)\sin\varphi}{a+\surd(aa\cos\varphi^2+bb\sin\varphi^2)}\text{\textsuperscript{*)}}
\end{aligned}\]
\noindent [are set.]
\Needspace{7\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) [in a different hand and in different ink in the margin]
\[\frac{a-b}{a+b}=\mu,\quad\frac{2\surd\mu'}{1+\xi'}=\mu,\quad\surd\left(1-\frac{bb}{aa}\right)=\mu,\]
\[\frac2{\mu\sin\varphi}=\sin\varphi'.\surd\mu'+\frac1{\sin\varphi'.\surd\mu'}.\]
\par}
\par\smallskip\noindent{\small X 1.}\hfill 37\par

\clearpage
\endgroup

\begingroup
\ArithmeticHead{290}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{297}
\NumberedItem{2}
\par\indent Let
\[\begin{aligned}
P={}&1+\frac{x^n.1-x^{2n+1}}{1+x^n.1+x^{n+1}}
+\frac{x^{2n}.1-x^{2n+2}.1-x^{n+1}}{1+x^n.1+x^{n+1}.1+x^{n+2}}\\
&+\frac{x^{2n}.1-x^{2n+3}.1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}+\text{etc.}
\end{aligned}\]
\[\begin{aligned}
Q={}&\frac{x^n}{1+x^n}+\frac{x^{2n}.1-x^{n+1}}{1+x^n.1+x^{n+1}}
+\frac{x^{3n}.1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n+2}}\\
&+\frac{x^{4n}.1-x^{n+1}.1-x^{n+2}.1-x^{n+3}}{1+x^n.1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}+\text{etc.}
\end{aligned}\]
\[R=P-Q.\]
\noindent If one first finds this difference by subtracting the first, second, third, etc., terms of the series $Q$ from the first, second, and third terms of the series $P$, one obtains
\[\begin{aligned}
R={}&\frac1{1+x^n}+\frac{x^n.1-x^n}{1+x^n.1+x^{n+1}}
+\frac{x^{2n}.1-x^n\,1-x^{n+1}}{1+x^n.1+x^{n+1}\,1+x^{n+2}}\\
&+\frac{x^{3n}.1-x^n\,1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n-2}.1+x^{n+3}}\ \text{etc.}
\end{aligned}\]
\noindent We denote this series by $\varphi(x,n)$.
\par\indent If one next finds that difference $R$ by subtracting the first, second, third, etc., terms of the series $Q$ from the second, third, fourth, etc., terms of the series $P$, one obtains
\[\begin{aligned}
R={}&1-\frac{x^{2n+1}}{1+x^{n+1}}-\frac{x^{3n+2}.1-x^{n+1}}{1+x^{n+1}.1+x^{n+2}}\\
&-\frac{x^{4n+3}\,1-x^{n+1}.1-x^{n+2}}{1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}-\text{u.s.w.}
\end{aligned}\]
\noindent or evidently
\[R=1-x^{2n+1}\varphi(x,n+1)\]
\noindent consequently
\[\varphi(x,n)=1-x^{2n+1}\varphi(x,n+1).\]
\noindent This inference is general as long as $n>1$; under this restriction one therefore has
\[\varphi(x,n)=1-x^{2n+1}+x^{4n+4}-x^{6n+9}+x^{8n+16}-\text{etc.}\]
\noindent In the case $n=0$, on the other hand, the last term of $Q$ is not to be regarded as vanishing. If one sets it $=T$, then the first value of $R$ will be $T$ less than the second, hence
\clearpage
\ArithmeticHead{291}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\SourceLeaf{298}
\[T=1-x\varphi(x,1)-\varphi(x,0)\]
\noindent or
\[\varphi(x,0)=1-x\varphi(x,1)-T=1-x+x^4-x^9+x^{16}-{.}{.}{.}-T,\]
\noindent hence, since
\par\noindent{\small[S. 42]}\par
\[\varphi(x,0)=\tfrac12\]
\noindent and
\[2T=\frac{1-x}{1+x}.\frac{1-xx}{1+xx}.\frac{1-x^3}{1+x^3}.\frac{1-x^4}{1+x^4}\ \text{etc.},\]
\noindent one obtains
\[\begin{gathered}
\frac{1-x}{1+x}.\frac{1-xx}{1+xx}.\frac{1-x^3}{1+x^3}.\frac{1-x^4}{1+x^4}\ \text{etc.}\\
=1-2x+2x^4-2x^9+2x^{16}-\text{etc.}
\end{gathered}\]
\noindent The left-hand side here is
\[\begin{aligned}
&1-x.1-x^3.1-x^5.1-x^7{.}{.}{.}\frac{1-xx}{1+x}.\frac{1-x^4}{1+xx}.\frac{1-x^6}{1+x^3}\ \text{etc.}\\
&=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)(1-x^5)^2(1-x^6)\ \text{etc.}
\end{aligned}\]
\noindent If we further denote
\[1-2x+2x^4-2x^9+2x^{16}\ \text{etc.}\ \text{mit}\ Fx,\]
\noindent then evidently
\[Fx.F(-x)=(Fxx)^2.\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{291}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\par\medskip\Needspace{4\baselineskip}\begin{center}[3]\end{center}
\par\indent If, in a similar way, one subtracts from the series
\[\begin{aligned}
&\frac{1-x^{2n+2}}{1-x^{n+1}}+\frac{x^n.1-x^{2n+4}.1-x^{n+2}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{2n}.1-x^{2n+6}.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}
\end{aligned}\]
\noindent the series
\[\begin{aligned}
&\frac{x^n.1-x^{n+2}}{1-x^{n+1}}+\frac{x^{2n}.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{3n}.1-x^{n+2}.1-x^{n+4}.1-x^{n+6}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}
\end{aligned}\]
\noindent then one obtains first
\[\begin{aligned}
&\frac{1-x^n}{1-x^{n+1}}+\frac{x^n.1-x^n.1-x^{n+2}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{2n}.1-x^n.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}=\psi(x,n)
\end{aligned}\]
\noindent and second
\par\smallskip\hfill 37\textsuperscript{*}\par
\clearpage
\ArithmeticHead{292}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{299}
\[\begin{aligned}
&1+x^{n+1}+\frac{x^{2n+3}.1-x^{n+2}}{1-x^{n+3}}
+\frac{x^{2n+3}.x^{n+2}.1-x^{n+2}.1-x^{n+4}}{1\quad x^{n+3}.1-x^{n+5}}+\text{etc.}\\
&\hspace{2em}=1+x^{n+1}+x^{2n+3}\psi(x,n+2).
\end{aligned}\]
\noindent One thus has, except for the case $n=0$,
\[\psi(x,n)=1+x^{n+1}+x^{2n+3}\psi(x,n+2)\]
\noindent hence
\[\psi(x,n)=1+x^{n+1}+x^{2n+3}+x^{3n+6}+x^{4n+10}+\text{etc.},\]
\noindent on the other hand, one has for the case $n=0$
\[\psi(x,0)=1+x+x^3\psi(x,2)-\frac{1-x^2.1-x^4.1-x^6}{1-x.1-x^3.1-x^5}\ \text{etc.},\]
\noindent hence
\begin{equation*}\tag*{[2]}
\frac{1-x^2.1-x^4.1-x^6{.}{.}{.}}{1-x.1-x^3.1-x^5{.}{.}{.}}=1+x+x^3+x^6+x^{10}+\text{etc.}
\end{equation*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\GaussNewcommand{\TransCrescent}{\tikz[baseline=-.1em,x=.09em,y=.09em]{\draw[line width=.4pt] (5,0) .. controls (-1,0) and (-1,8) .. (5,8) .. controls (0,7.5) and (0,.5) .. (5,0);}}
\ArithmeticHead{292}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\NumberedItem{4}
\noindent{\small[S. 43]}\par
\par\indent We denote
\[(1-x)(1-xx)(1-x^3)\ \text{etc.}\ \text{mit}\ \TransBracket{x}[\text{*)}],\]
\noindent so that
\[x\TransBracket{x^{24}}=x-x^{25}-x^{49}+x^{121}+x^{169}-x^{289}-x^{361}-\text{etc.}[\text{**)}],\]
\begin{equation*}\tag*{$[2]'$}
\left\{\begin{aligned}
&1+x+x^3+x^6+\text{etc.}\\
&=\frac{(1-xx)(1-x^4)(1-x^6){.}{.}{.}}{(1-x)(1-x^3)(1-x^5){.}{.}{.}}=\frac{\TransBracket{xx}^2}{\TransBracket{x}}\\
&=(1+x)(1+xx)(1+x^3)(1+x^4)(1+x^5){.}{.}{.}\\
&\qquad.(1-x^2)(1-x^4)(1-x^{16}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[3]}
\begin{aligned}
&1-2x+2x^4-2x^9+\text{etc.}\\
&=\frac{(1-x)(1-xx)(1-x^3){.}{.}{.}}{(1+x)(1+xx)(1+x^3){.}{.}{.}}=\frac{\TransBracket{x}^2}{\TransBracket{xx}}
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[4]}
\left\{\begin{aligned}
&1+2x+2x^4+2x^9+\text{etc.}\\
&=\frac{(1+x)(1-xx)(1+x^3){.}{.}{.}}{(1-x)(1+xx)(1-x^3){.}{.}{.}}=\frac{\TransBracket{xx}^5}{\TransBracket{x}^2\TransBracket{x^4}^2}\\
&=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)(1+x^5)^2{.}{.}{.}[\text{***)}]
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[5]}
\TransBracket{-x}=\frac{\TransBracket{xx}}{\TransBracket{x}\TransBracket{x^4}}.
\end{equation*}
\ClosingRule
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) To distinguish them from the brackets enclosing the editor's additions, the brackets used here by \textsc{Gauss} have been made heavier.]
\par\indent [**)] Follows from \# [S. 293], if in place of $x,y$ one writes $x^3,-x$ [and then in place of $x$ puts $x^{12}$].
\par\indent [***)] Expand the powers of the series.
\par}
\clearpage
\ArithmeticHead{293}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I}}
\SourceLeaf{300}
\[\begin{aligned}
&{.}{.}{.}\left[\left(1+\frac{x^{16}}{yy}\right)\left(1+\frac{x^8}{yy}\right)\right]\left(y+\frac1y\right)\\
&\qquad(1+x^8yy)(1+x^{16}yy)(1+x^{24}yy){.}{.}{.}\\
&=\frac1{\TransBracket{x^8}x}\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+{.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&(1+xy)(1+x^2y)(1+x^3y)(1+x^4y){.}{.}{.}\\
&\qquad\left(1+\frac xy\right)\left(1+\frac{x^2}y\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^4}y\right){.}{.}{.}\\
&=\frac1{\TransBracket{x}}\Biggl\{1+x\left(y-1+\frac1y\right)+x^3\left(yy-y+1-\frac1y+\frac1{yy}\right)\\
&\qquad+x^6\left(y^3-yy+y-1+\frac1y-\frac1{yy}+\frac1{y^3}\right){.}{.}{.}\Biggr\}
\end{aligned}\]
\ClosingRule
\[\TransBracket{x^3}=1-3x+5x^3-7x^6+9x^{10}-\text{etc.}\]
\noindent follows readily from \TransCrescent\ [S. 294], if one puts $y=1+\omega$ and forms from this the condition eq[uation].
\ClosingRule
\begin{equation*}\tag*{\#}
\left\{\begin{aligned}
&(1+xy)(1+x^3y)(1+x^5y){.}{.}{.}\left(1+\frac xy\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^5}y\right){.}{.}{.}\\
&=\frac1{\TransBracket{xx}}\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right)+x^9\left(y^3+\frac1{y^3}\right)+{.}{.}{.}\right\},
\end{aligned}\right.
\end{equation*}
\[\begin{aligned}
&\text{etc.}+x^{(\omega-1)^2}+x^{\omega\omega}+x^{(\omega+1)^2}+\text{etc.}\\
&=\frac{\TransBracket{xx}{.}{.}{.}1+x^{2\omega+3}.1+x^{2\omega+1}.1+x^{2\omega-1}.1+x^{2\omega-3}{.}{.}{.}}{x^{-\omega\omega}.x^{2\omega-1}.x^{2\omega-3}{.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransCrescent}{\tikz[baseline=-.1em,x=.09em,y=.09em]{\draw[line width=.4pt] (5,0) .. controls (-1,0) and (-1,8) .. (5,8) .. controls (0,7.5) and (0,.5) .. (5,0);}}
\ArithmeticHead{293}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I}}
\NumberedItem{5}
\par\indent To be derived from a more general theorem, see below [art. 12]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}.
\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}\\
&=(1-2xx+2x^8-2x^{18}{.}{.}{.})\left\{1-xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&\qquad\left\{1+x^4\left(yy+\frac1{yy}\right)+x^{16}\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}\\
&=(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+x^{\frac{49}2}{.}{.}{.})\left\{\left(y+\frac1y\right)x^{\frac12}+\left(y^3+\frac1{y^3}\right)x^{\frac92}+\text{etc.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^2\\
&\quad+\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^2\\
&=2(1+2xx+2x^8+2x^{18}{.}{.}{.})\left\{1+xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\clearpage
\ArithmeticHead{294}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{301}
\[\begin{aligned}
&\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{1+x^4\left(yy+\frac1{yy}\right)+x^{16}\left(y^4+\frac1{y^4}\right)+{.}{.}{.}\right\}^2\\
&=(1+2xx+2x^8+2x^{18}{.}{.}{.})\left\{1+xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^4\\
&\quad-\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^4\\
&=8(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}{.}{.}{.})^3\left\{\left(y+\frac1y\right)x^{\frac14}+\left(y^3+\frac1{y^3}\right)x^{\frac94}+\text{etc.}\right\}[\text{*)}]
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(yy+\frac1{yy}\right)+x^4\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}^4\\
&\quad-\left\{\left(y+\frac1y\right)x^{\frac14}+\left(y^3+\frac1{y^3}\right)x^{\frac94}+{.}{.}{.}\right\}^4\\
&=(1-2x+2x^4-2x^9{.}{.}{.})^3\left\{1-x\left(y^4+\frac1{y^4}\right)+x^4\left(y^{16}+\frac1{y^{16}}\right)-\text{etc.}\right\}
\end{aligned}\]
\begin{equation*}\tag*{\TransCrescent}
\left\{\begin{aligned}
&\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&\quad.\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&=(1-2x^8+2x^{32}{.}{.}{.})\left\{\left(yy-\frac1{yy}\right)xx-\left(y^6-\frac1{y^6}\right)x^{18}+\text{etc.}\right\}
\end{aligned}\right.
\end{equation*}
\[\begin{aligned}
&\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&=2(1+2x^8+2x^{32}{.}{.}{.})\left\{ \left(yy+\frac1{yy}\right)xx+\left(y^6+\frac1{y^6}\right)x^{18}+\text{etc.}\right\}
\end{aligned}\]
\[\begin{aligned}
&-\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)y^9+\left(y^5+\frac1{y^5}\right)x^{25}+{.}{.}{.}\right\}^2\\
&=4(x^2+x^{18}+x^{50}{.}{.}{.})\left\{1+\left(y^4+\frac1{y^4}\right)x^8+\left(y^8+\frac1{y^8}\right)x^{32}{.}{.}{.}\right\}
\end{aligned}\]
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) In the manuscript, on the right of the equals sign, the second factor has $x^{\frac92}$ instead of $x^{\frac94}$].\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{295}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I}}
\SourceLeaf{302}
\NumberedItem{6}
\noindent{\small[S. 44]}\par
\par\indent By induction we have found:
\[\begin{aligned}
&1+x+x^5+x^8+x^{16}+x^{21}+x^{33}{.}{.}{.}\\
&=(1+x)(1+x^5)(1-x^6)(1+x^7)(1+x^{11})\\
&\qquad(1-x^{12})(1+x^{13})(1+x^{17})(1-x^{18})(1+x^{19})\\
&=\frac{\TransBracket{xx}^2\TransBracket{x^3}\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^6}}
=\frac{\TransBracket{x^6}^2\TransBracket{-x}}{\TransBracket{-x^3}\TransBracket{xx}}\\
&=(1-x^3-x^9+x^{18}+x^{30}{.}{.}{.})(1+x)(1+x^3)(1+x^5){.}\quad{.},
\end{aligned}\]
\[\begin{aligned}
&\left(1+\left(y^3+\frac1{y^3}\right)x^9+\left(y^6+\frac1{y^6}\right)x^{36}+\text{etc.}\right)\\
&\qquad\left(\frac1y x+yyx^4+\frac1{y^4}x^{16}+y^5x^{25}+{.}{.}{.}\right)\\
&\qquad.\left(yx+\frac1{yy}x^4+y^4x^{16}+\frac1{y^5}x^{25}+{.}{.}{.}\right)\\
&=\left(1+\left(y^3+\frac1{y^3}\right)x^3+\left(y^6+\frac1{y^6}\right)x^{12}+{.}{.}{.}\right)
\frac{xx\TransBracket{x^{18}}^3}{\TransBracket{x^6}},
\end{aligned}\]
\noindent Factor
\[\frac{\TransBracket{x^{18}}^3}{\TransBracket{x^6}}
=\frac{(1-x^{18})(1-x^{18}\ (1-x^{36})(1-x^{36}){.}{.}{.}}
{(1-x^6\ (1-x^{12})(1-x^{24})(1-x^{30}){.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent Thus
\[\begin{aligned}
&(1-2x^{36}+2x^{144}-{.}{.}{.})\\
&\quad.\bigl\{(x-x^{25}-x^{49}+x^{121}+\text{etc.})^2\\
&\qquad\quad+(x^4-x^{16}-x^{64}+x^{100}+x^{196}-\text{etc.})^2\bigr\}\\
&=(1-2x^{12}+2x^{48}-2x^{108}+\text{etc.})\frac{xx\TransBracket{x^{18}}^3}{\TransBracket{x^6}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\[\frac{\TransBracket{x^{36}}^2}{\TransBracket{x^{72}}}
\left\{\TransBracket{x^{24}}^2+x^6\frac{\TransBracket{x^{12}}^2\TransBracket{x^{72}}^4}{\TransBracket{x^{36}}^2\TransBracket{x^{24}}^2}\right\}
=\frac{\TransBracket{x^{12}}^2\TransBracket{x^{18}}^3}{\TransBracket{x^{24}}\TransBracket{x^6}}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent Thus
\[\frac{\TransBracket{x}\TransBracket{x^4}^3\TransBracket{x^6}^2}{\TransBracket{xx}^2\TransBracket{x^3}^3\TransBracket{x^{12}}}
+x\frac{\TransBracket{x}\TransBracket{x^{12}}^3}{\TransBracket{x^3}^3\TransBracket{x^4}}=1;\]
\[\TransBracket{x^2}^{24}=16x\TransBracket{x}^8\TransBracket{x^4}^{16}+\TransBracket{x}^{16}\TransBracket{x^4}^8.\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{295}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I}}
\NumberedItem{7}
\par\indent Further found by induction:
\begin{equation*}\tag*{[6]}
\left\{\begin{aligned}
&1+x+x^2+x^5+x^7+x^{12}+x^{15}+{.}{.}{.}\\
&=(1+x)(1+x^2)(1-x^3)(1+x^4)(1+x^5)\\
&\qquad(1-x^6)(1+x^7)(1+x^8)(1-x^9){.}{.}{.}\\
&=\frac{(1-x^3)(1-x^6)(1-x^9)(1-x^{12})(1-x^{15})(1-x^{18}){.}{.}{.}}
{(1-x)(1-x^5)(1-x^7)(1-x^{11})\ 1-x^{13})(1-x^{17}){.}{.}{.}}\\
&=\frac{\TransBracket{xx}\TransBracket{x^3}^2}{\TransBracket{x}\TransBracket{x^6}}
\end{aligned}\right.
\end{equation*}
\clearpage
\ArithmeticHead{296}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{303}
\[\frac{4x(2)^3(6)(12)^2}{(1)(3)(4)^2}
=\frac{(2)^{10}}{(1)^4(4)^4}-\frac{(6)^{16}}{(3)^4(12)^4}[\text{*)}]\]
\[-4x\bigl[(1)\bigr]\frac{(3)(12)^3}{(4)(6)^2}
=\frac{(1)^4}{(2)^2}-\frac{(3)^4}{(6)^2}[\text{**)}].\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) Here one puts $(n)=\TransBracket{x^n}$.]
\par\indent [**) In the manuscript the factor $(1)$ is missing to the left of the equals sign.]
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{296}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\NumberedItem{8}
\noindent{\small[S. 45]}\par
\par\indent Found by induction:
\begin{equation*}\tag*{[7]}
\left\{\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(1+2x^3+2x^{12}+2x^{27}+{.}{.}{.})\\
&=2(1+x)(1+x^3)(1+x^5)(1+x^7){.}{.}{.}\\
&\qquad\times(1-x^5)(1-x^7)(1-x^{17})(1-x^{19}){.}{.}{.}\\
&\qquad\times(1-x^{12})(1-x^{24})(1-x^{36}){.}{.}{.}\\
&=\frac{2\TransBracket{xx}^2\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}}
\times(1-x^5)(1-x^7)(1-x^{17})(1-x^{19}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[8]}
\left\{\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})-(1+2x^3+2x^{12}+2x^{27}+{.}{.}{.})\\
&=2x(1+x)(1+x^3)(1+x^5)(1+x^7){.}{.}{.}\\
&\qquad\times(1-x)(1-x^{11})(1-x^{13})(1-x^{23}){.}{.}{.}\\
&\qquad\times(1-x^{12})(1-x^{24}){.}{.}{.}\\
&=\frac{2x\TransBracket{xx}^2\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}}
(1-x)(1-x^{11})(1-x^{13})(1-x^{23}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{296}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\NumberedItem{9}
\par\indent Found by induction:
\[\varepsilon-\varepsilon\varepsilon=\surd3\]
\[\begin{aligned}
&\{1+2x+2x^4+2x^9+{.}{.}{.}\}+(\varepsilon-\varepsilon\varepsilon)\{1+2x^3+2x^{12}+2x^{27}+{.}{.}{.}\}\\
&=-2\varepsilon\varepsilon(1-\varepsilon x)(1-\varepsilon\varepsilon x^3)(1-\varepsilon x^5)(1-\varepsilon\varepsilon x^7){.}{.}{.}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15})(1+x^{21}){.}{.}{.}\\
&\qquad\times(1-x^4)(1-x^8)(1-x^{12}){.}{.}{.}
\end{aligned}\]
\noindent The same sum would therefore be
\[\begin{aligned}
&=-2\varepsilon\varepsilon\{1-\varepsilon x-\varepsilon\varepsilon x^3+\varepsilon\varepsilon x^6+\varepsilon x^{10}-x^{15}-x^{21}+\varepsilon x^{28}+\varepsilon\varepsilon x^{36}-\text{etc.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}\\
&=\frac2{x^{\frac18}}\{-\varepsilon\varepsilon x^{\frac18}+x^{\frac98}+\varepsilon x^{\frac{25}8}-\varepsilon x^{\frac{49}8}-x^{\frac{81}8}+\varepsilon\varepsilon x^{\frac{121}8}-\text{etc.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15})\ \text{etc.}
\end{aligned}\]
\clearpage
\ArithmeticHead{297}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I}}
\SourceLeaf{304}
\noindent From which it follows
\begin{equation*}\tag*{1.}
\begin{aligned}
&1+2x+2x^4+2x^9+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}+2x^{\frac98}-x^{\frac{25}8}+x^{\frac{49}8}-2x^{\frac{81}8}-{.}{.}{.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{2.}
\begin{aligned}
&1+2x^3+2x^{12}+2x^{27}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}+x^{\frac{25}8}-x^{\frac{49}8}-x^{\frac{121}8}+x^{\frac{169}8}+{.}{.}{.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}[\text{*)}]
\end{aligned}
\end{equation*}
\[\text{Factor communis}=\frac{\TransBracket{x^6}^2}{\TransBracket{x^3}\TransBracket{x^{12}}}\mathpunct{\raisebox{.5ex}{.}}\]
\par\indent It also appears that
\begin{equation*}\tag*{[9]}
\left\{\begin{aligned}
&1+2x^9+2x^{36}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}-x^{\frac{25}8}+x^{\frac{49}8}-x^{\frac{121}8}-x^{\frac{169}8}{.}{.}{.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[10]}
\left\{\begin{aligned}
&x+x^4+x^{16}+x^{25}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac98}-x^{\frac{81}8}-x^{\frac{225}8}+x^{\frac{441}8}+x^{\frac{729}8}-{.}{.}{.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}\\
&=x\frac{\TransBracket{x^6}^2\TransBracket{x^9}\TransBracket{x^{36}}}{\TransBracket{x^3}\TransBracket{x^{12}}\TransBracket{x^{18}}},
\end{aligned}\right.
\end{equation*}
\noindent consequently
\[1-x-x^3+x^6+\text{etc.}=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}},\]
\noindent as required.
\begin{center}\textit{All is proved.}\end{center}
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) The manuscript reads $-x^{\frac{169}8}-{.}{.}{.}$]\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{297}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\NumberedItem{10}
\par\indent Found by induction:
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})-(1+2x^5+2x^{20}+{.}{.}{.})\\
&=2x\ 1+x^3)(1+x^{12})\ 1+x^{23}){.}{.}{.}(1+x^7)(1+x^{17}){.}{.}{.}\\
&\qquad(1-x^4)(1+x^8)(1+x^{12}){.}{.}{.}\\
&\qquad.(1-x^{10})(1-x^{20}){.}{.}{.}\ \text{**)}
\end{aligned}\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent **) $(1-x^4)(1+x^8)(1+x^{12}){.}{.}{.}$ is
\[\begin{aligned}
&(1-x^4)(1-x^{36})(1-x^{44})(1-x^{76}){.}{.}{.}\\
&\qquad(1+x^8)(1+x^{12})(1+x^{28})(1+x^{32}){.}{.}{.}.
\end{aligned}\]
\par}
\par\bigskip\noindent{\small X1.}\hfill38\par
\clearpage
\ArithmeticHead{298}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{305}
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(1+2x^5+2x^{20}+{.}{.}{.})\\
&=2(1+x)(1+x^9)(1+x^{11})(1+x^{19})(1+x^{21}){.}{.}{.}\\
&\qquad.(1+x^4)(1-x^{12})(1+x^{16})(1+x^{24})(1-x^{10})(1-x^{20}){.}{.}{.}\ \text{*)}
\end{aligned}\]
\[\begin{aligned}
&(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}+x^{\frac{49}4}+{.}{.}{.})+(x^{\frac54}+x^{\frac{45}4}+{.}{.}{.})\\
&=x^{\frac14}(1+x)(1-x^3)(1-x^7)(1+x^9)(1+x^{11}){.}{.}{.}\\
&\qquad.(1+xx)(1+x^4)(1+x^6)(1+x^8)(1-x^{10})(1+x^{12}){.}{.}{.}
\end{aligned}\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) better: $\begin{array}[t]{@{}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}l@{}}
1+x&1+x^3&1+x^4&1+x^6&1+x^7&1+x^9&1-x^{10}&1+x^{11}&1+x^{13}&1+x^{14}&\text{etc.}\\
&1-x^3&&&1-x^7&&&&1-x^{13}&&
\end{array}$\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{298}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\NumberedItem{11}
\noindent[S. 46]\par
\par\indent For the proof of the latter equation, the following seems useful:
\[\begin{aligned}
&(1+xy)(1-x^3y)\left(1-\frac{x^7}{y}\right)\left(1+\frac{x^9}{y}\right)\\
&\qquad(1+x^{11}y)(1-x^{13}y)\left(1-\frac{x^{17}}{y}\right)\left(1-\frac{x^{19}}{y}\right){.}{.}{.}
\end{aligned}\]
\noindent is expanded as
\[\begin{aligned}
&P\left\{\begin{aligned}
&1-x^4yy+x^{28}y^4-x^{72}y^6+{.}{.}{.}\\
&\phantom{1}{-}\frac{x^{16}}{yy}+\frac{x^{52}}{y^4}-\frac{x^{108}}{y^6}+{.}{.}{.}
\end{aligned}\right\}\\[1ex]
&{}+Q\left\{y-\frac{x^6}{y}\quad\begin{aligned}
&-x^{14}y^3+x^{48}y^5-{.}{.}{.}\\
&+\frac{x^{32}}{y^3}-\frac{x^{78}}{y^5}+{.}{.}{.}
\end{aligned}\right\}
\end{aligned}\]
\noindent where $P$ and $Q$ are functions of $x$ alone.

\par\indent If one sets $y=x^3$, the part multiplied by $Q$ vanishes, and one has
\[\begin{aligned}
&(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.}\\
&\qquad=P(1-2x^{10}+2x^{40}-2x^{90}\ \text{etc.}).
\end{aligned}\]
\noindent Thus
\[
P=\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.}
\]
\noindent If, on the other hand, one sets
\[
y=-\frac1x,
\]
\noindent then the first product vanishes, and one has
\clearpage
\ArithmeticHead{299}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\SourceLeaf{306}
\[\begin{aligned}
&P(1-xx-x^{18}+x^{24}+x^{56}-x^{66}{.}{.}{.})\\
&\qquad=\frac Qx(1-x^8-x^{12}+x^{36}+x^{44}-{.}{.}{.}).
\end{aligned}\]
\noindent Now here one has
\[\begin{aligned}
&\text{the factor of }P\ { .}\,{.}\,{.}\,{.}\,{.}\ \TransBracket{x^{20}}\\
&\qquad(1-x^2)(1-x^{18})(1-x^{22})(1-x^{38}){.}{.}{.}\\[.6ex]
&\text{the factor of }\frac Qx\ { .}\,{.}\,{.}\,{.}\,{.}\ \TransBracket{x^{20}}\\
&\qquad(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.},
\end{aligned}\]
\noindent consequently
\[
Q=\frac{x\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}(1-x^2)(1-x^{18})(1-x^{22})(1-x^{38}){.}{.}{.}
\]
\noindent Thus, if one sets
\[\begin{aligned}
(1+x)(1-x^3)(1-x^7)(1+x^9){.}{.}{.}&=t,\\
(1-x)(1+x^3)(1+x^7)(1-x^9){.}{.}{.}&=u,
\end{aligned}\]
\noindent then one has
\[\begin{aligned}
t&=P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&\qquad+Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.})
\end{aligned}\]
\noindent and
\[\begin{aligned}
u&=P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&\qquad-Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.}),
\end{aligned}\]
\noindent thus
\[\begin{aligned}
t+u&=2P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&=2P\TransBracket{x^{20}}(1-x^4)(1-x^{16})(1-x^{24})(1-x^{36}){.}{.}{.}\\
&=\frac{2\TransBracket{x^{20}}\TransBracket{x^4}}{\TransBracket{x^{10}}^2}\\
&=\frac2{x^{\frac14}}\frac{\TransBracket{x^{20}}\TransBracket{xx}}{\TransBracket{x^{10}}^2\TransBracket{x^4}}\times\{x^{\frac14}+x^{\frac94}+\text{etc.}\},
\end{aligned}\]
\[\begin{aligned}
t-u&=2Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.})\\
&=2Q\TransBracket{x^{20}}(1-x^6)(1-x^{14})(1-x^{26})(1-x^{34}){.}{.}{.}\\
&=\frac{2x\TransBracket{x^{20}}^3}{\TransBracket{x^{10}}^3}\frac{\TransBracket{xx}}{\TransBracket{x^4}}\\
&=\frac2{x^{\frac14}}\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}\frac{\TransBracket{xx}}{\TransBracket{x^4}}\times\{x^{\frac54}+x^{\frac{45}4}+{.}{.}{.}\}.
\end{aligned}\]
\noindent From this the theorem in question [see the last equation of art. 10.] then follows of itself.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{300}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{307}
\NumberedItem{12}
\noindent[S. 47]\par
\par\indent For the proof of the first propositions, however, one will proceed as follows.
\[\begin{aligned}
&(1-xy)(1+xxy)\left(1+\frac{x^8}{y}\right)\left(1-\frac{x^9}{y}\right)\\
&\qquad(1-x^{11}y)(1+x^{12}y)\ \text{etc.}
\end{aligned}\]
\noindent is expanded into
\[\begin{aligned}
&P\left\{\begin{aligned}
&1-x^3yy+x^{26}y^4-x^{69}y^6+{.}{.}{.}\\
&\phantom{1}{-}\frac{x^{17}}{yy}+\frac{x^{54}}{y^4}-\frac{x^{111}}{y^6}+{.}{.}{.}
\end{aligned}\right\}\\[1ex]
&{}+Q\left\{\begin{aligned}
&\phantom{{}-{}}y-x^{13}y^3+x^{46}y^5-{.}{.}{.}\\
&-\frac{x^7}{y}+\frac{x^{34}}{y^3}-\frac{x^{81}}{y^5}+{.}{.}{.}
\end{aligned}\right\}
\end{aligned}\]
\noindent where $P$ and $Q$ are functions of $x$ alone. To determine them, we first put $y=x^{\frac72}$, which gives
\[\begin{aligned}
&(1-x^9)(1-x^{11})(1-x^{29})(1-x^{31}){.}{.}{.}\\
&\qquad=P(1-2x^{10}+2x^{40}-{.}{.}{.})
=P\frac{\TransBracket{x^{10}}^2}{\TransBracket{x^{20}}}.
\end{aligned}\]
\noindent Second, we put
\[
y=\frac1x,
\]
\noindent which gives
\[\begin{aligned}
&P\{1-x-x^{19}+x^{22}+x^{58}{.}{.}{.}\}\\
&\qquad+\frac Qx\{1-x^9-x^{11}+x^{38}+x^{42}-x^{87}{.}{.}{.}\}=0,\ \text{[*)]}
\end{aligned}\]
\noindent thus
\[\begin{aligned}
Q&=-xP\frac{(1-x)(1-x^{19})(1-x^{21}){.}{.}{.}}{(1-x^9)(1-x^{11})(1-x^{29}){.}{.}{.}}\\
&=-x\left[\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}\right](1-x)(1-x^{19})(1-x^{21}){.}{.}{.}
\end{aligned}\]
\noindent Thus, if we put
\[\begin{aligned}
(1-x)(1+xx)(1+x^8)(1-x^9){.}{.}{.}&=t\\
(1-x^3)(1+x^4)(1+x^6)(1-x^7){.}{.}{.}&=u,
\end{aligned}\]
\noindent then one has (from $y=1$ and $y=xx$)
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) The manuscript has $x^{67}$ instead of $x^{87}$.]\par}
\clearpage
\ArithmeticHead{301}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\SourceLeaf{308}
\[\begin{aligned}
t&=P(1-x^3-x^{17}+x^{26}+x^{54}-{.}{.}{.})\\
&\qquad+Q(1-x^7-x^{13}+{.}{.}{.})\\[.8ex]
u&=P(1-x^7-x^{13}+x^{34}+x^{46}-{.}{.}{.})\\
&\qquad+Qxx(1-x^3-x^{17}+x^{26}+x^{54}{.}{.}{.}).
\end{aligned}\]
\ClosingRule
\par\indent But by a very similar procedure one also finds
\[\begin{aligned}
&(1-x^3y)(1+x^4y)\left(1+\frac{x^6}{y}\right)\left(1-\frac{x^7}{y}\right){.}{.}{.}\\
&=P\left(1-x^7yy-\frac{x^{13}}{yy}\quad\begin{aligned}
&+x^{34}y^4{.}{.}{.}\\
&+\frac{x^{46}}{y^4}{.}{.}{.}
\end{aligned}\right)\\[1ex]
&\qquad+Qxx\left(\begin{aligned}
&\phantom{{}-{}}y-x^{17}y^3+{.}{.}{.}\\
&-\frac{x^3}{y}+\frac{x^{26}}{y^3}-{.}{.}{.}
\end{aligned}\right).
\end{aligned}\]
\ClosingRule
\par\indent From this it follows that
\[\begin{aligned}
tx+u&=(P+Qx)\{1+x-x^4-x^7-x^{13}-x^{18}+x^{27}+x^{34}{.}{.}{.}\}\\
-tx+u&=(P-Qx)\{1-x+x^4-x^7-x^{13}+x^{18}-x^{27}+x^{34}{.}{.}{.}\}
\end{aligned}\]
\noindent or
\[\begin{aligned}
tx+u&=(P+Qx)\TransBracket{-x^5}(1+x)(1-x^4)(1-x^6)(1+x^9){.}{.}{.}\\
u-tx&=(P-Qx)\TransBracket{-x^5}(1-x)(1+x^4)(1+x^6)(1-x^9){.}{.}{.}
\end{aligned}\]
\noindent Now, furthermore, one has
\[\begin{aligned}
&(P+Qx)(1-x-x^{19}+x^{22}+{.}{.}{.})\\
&\qquad=-\frac Qx(1-xx+x^3-x^9-x^{11}+x^{21}+x^{24}{.}{.}{.})\\
&\qquad=-\frac Qx\TransBracket{-x^5}(1-xx)(1+x^3)(1+x^7)(1-x^8){.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
&(P-Qx)(1-x-x^{19}+x^{22}+{.}{.}{.})\\
&\qquad=-\frac Qx(1+xx-x^3-x^9-x^{11}-x^{21}+x^{24}\quad{.}{.})\\
&\qquad=-\frac Qx\TransBracket{-x^5}(1+xx)(1-x^3)(1-x^7)(1+x^8){.}{.}{.},
\end{aligned}\]
\noindent thus
\[\begin{aligned}
P+Qx&=\frac{\TransBracket{-x^5}}{\TransBracket{x^{10}}^2}(1-xx)(1+x^3)(1+x^7)(1-x^8){.}{.}{.}\\
P-Qx&=\frac{\TransBracket{-x^5}}{\TransBracket{x^{10}}^2}(1+xx)(1-x^3)(1-x^7)(1+x^8){.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
tx+u&=(1+x^5)^2(1+x^{15})^2{.}{.}{.}\\
&\qquad.(1+x)(1-xx)(1+x^3)(1-x^4)\\
&\qquad\phantom{.}(1-x^6)(1+x^7)(1-x^8)(1+x^9){.}{.}{.}
\end{aligned}\]
\clearpage
\ArithmeticHead{302}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{309}
\[\begin{aligned}
u-tx&=(1+x^5)^2(1+x^{15})^2{.}{.}{.}\\
&\qquad.(1-x)(1+xx)(1-x^3)(1+x^4)\\
&\qquad\phantom{.}(1+x^6)(1-x^7)(1+x^8)(1-x^9){.}{.}{.}
\end{aligned}\]
\noindent[S. 48]\par
\par\indent From this it follows that
\[\begin{aligned}
tx+u&=\frac{\TransBracket{xx}^3}{\TransBracket{x}\TransBracket{x^4}}\cdot\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}\\
&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}(1+2x+2x^4+2x^9{.}{.}{.})\\[1ex]
u-tx&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\cdot\frac{\TransBracket{x^{10}}^6}{\TransBracket{x^5}^3\TransBracket{x^{20}}^3}\\
&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}(1+2x^5+2x^{20}+2x^{45}{.}{.}{.}).
\end{aligned}\]
\noindent From which the theorem [the first two equations of art. 10., S. 297, 298] follows of itself.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\ArithmeticHead{302}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\NumberedItem{13}
\par\indent Among the principal propositions in this theory is the following theorem.
\par\indent If one denotes
\[\begin{aligned}
&\Bigl(e^{-\frac{P\alpha}{24}}-e^{-\frac{25P\alpha}{24}}-e^{-\frac{49P\alpha}{24}}\\
&\qquad+e^{-\frac{121P\alpha}{24}}+e^{-\frac{169P\alpha}{24}}-{.}{.}{.}\Bigr)\IndexSurd{4}\alpha\ \text{by }\varphi\alpha,
\end{aligned}\]
\noindent then one has
\[
\varphi\alpha=\varphi\frac1\alpha\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent This function has a maximum for $\alpha=1$, where its value
\[
=0{,}7682255,\quad\log\,{.}{.}{.}\ 9{,}8854887;
\]
\noindent the square [is $=$] $0{,}5901704$, $\surd\frac12$ divided by it
\[
=1{,}19814=\frac\pi\varpi\ \text{[*)]}.
\]
\Needspace{8\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*)] The above maximum [is] thus
\[
=\frac1{\IndexSurd{4}2\surd1{,}19814{.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Here is the numerical calculation:
\begin{center}
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l r|r|r|}
$\log P\ { .}\,{.}\,{.}\,{.}\,{.}$&$0{,}798179868358$&$1$&$9{,}8863019705$\\
$\log M\ { .}\,{.}\,{.}\,{.}\,{.}$&$9{,}6377843114$&$25$&$7{,}1575492622$\\
$\mathrm{C}.\log24\ { .}\,{.}\,{.}$&$8{,}619788758288$&$49$&$4{,}4287965540$\\\cline{2-2}
&$9{,}055752938046$&$121$&$6{,}2425384293$\\
\multicolumn{1}{r}{Number}&$0{,}11369802951$&\multicolumn{2}{c}{}\\
\end{tabular}
\par\medskip
\begin{tabular}{@{}r|r|r r@{}}
\multicolumn{1}{r}{}&\multicolumn{1}{c}{double}&\multicolumn{2}{c}{half}\\
$0{,}7696654$&$0{,}5923848$&&$0{,}8773058$\\
$14373\;1$&$21$&$-$&$379118$\\
$26\;8$&&$-$&$16383$\\\cline{1-1}
$0{,}7682254$&&$+$&$1$\\\cline{3-4}
\multicolumn{1}{r}{}&\multicolumn{1}{r}{$9{,}7726024$}&&$0{,}8377558$\\
\multicolumn{1}{r}{$9{,}8854887$}&\multicolumn{1}{r}{$0{,}0752575$}&&$0{,}0752575$\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{$9{,}8478599$}&&$9{,}9231174$\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{}&&$9{,}8478599$\\
\end{tabular}
\end{center}
\par}
\clearpage
\ArithmeticHead{303}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\SourceLeaf{310}
\noindent Furthermore, one has
\[
(\varphi2\lambda)^{24}=4(\varphi\lambda)^8(\varphi4\lambda)^8\{(\varphi\lambda)^8+(\varphi4\lambda)^8\}
\]
\[
\varphi\alpha=e^{-\frac\alpha{24}P}\IndexSurd{4}\alpha(1-e^{-\alpha P})(1-e^{-2\alpha P})(1-e^{-3\alpha P}){.}{.}{.}
\]
\noindent or
\[
\TransBracket{x}=\frac{\displaystyle\varphi\frac{-\log x}{P}\cdot\IndexSurd{24}\frac1x}{\displaystyle\IndexSurd{4}\frac{-\log x}{P}}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\par\indent Let
\[\begin{aligned}
&(1+xy)(1+x^3y)(1+x^5y){.}{.}{.}\\
&\qquad\left(1+\frac xy\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^5}y\right){.}{.}{.}=F(x,y),
\end{aligned}\]
\noindent then one has
\[\begin{aligned}
&F\left(e^{-\frac12\alpha P},e^{P\omega\surd\alpha}\right)e^{-\frac{P}{24\alpha}}\\
&\qquad=F\left(e^{-\frac12\frac P\alpha},e^{iP\omega\surd\frac1\alpha}\right)e^{-\frac{P\alpha}{24}}.\,e^{\frac12P\omega\omega}\ \text{[*)]}.
\end{aligned}\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*)] Thus, on putting $\log x\log x'=\pi\pi$, one has
\[
x^{\frac1{12}+\omega\omega}F(x,x^{2\omega})=F(x',e^{-iP\omega})x'^{\frac1{12}}.
\]
\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{303}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\NumberedItem{14}
\noindent [S. 49]
\par\indent If $\varepsilon$ is a root of the equation $x^5-1=0$, so that
\[
\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4=\surd5,
\]
\noindent then, since
\[
\frac2{1+\surd5}=\varepsilon+\varepsilon^4,\qquad
\frac{2\surd5}{1+\surd5}=2-\varepsilon-\varepsilon^4,
\]
\[\begin{aligned}
&(1+2x+2x^4+{.}{.}{.})+\surd5(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=2(1+\surd5)\frac{\TransBracket{xx}^2\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}}.\ \{u-tx(1-\varepsilon-\varepsilon^4)\}.
\end{aligned}\]
\par\indent The product
\[\begin{aligned}
&(1+\varepsilon y)(1-x\varepsilon\varepsilon y)\left(1-\frac{x\varepsilon^3}y\right)\\
&\quad(1+xx\varepsilon y)\left(1+\frac{xx\varepsilon^4}y\right)(1-x^3\varepsilon\varepsilon y)\left(1-\frac{x^3\varepsilon^3}y\right)\\
&\quad.(1+x^4\varepsilon y)\left(1+\frac{x^4\varepsilon^4}{y^6}\right)\ \text{etc.}
\end{aligned}\]
\clearpage
\ArithmeticHead{304}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{311}
\noindent has the form
\[\begin{aligned}
&M\Bigl(1-x\varepsilon^3yy-\frac{x^3\varepsilon\varepsilon}{yy}+x^6\varepsilon^6y^4\\
&\qquad+\frac{x^{10}\varepsilon^4}{y^4}-x^{15}\varepsilon^9y^6-\frac{x^{21}\varepsilon^6}{y^6}+\text{etc.}\Bigr)\\
&+N\Bigl(y-\frac{x\varepsilon\varepsilon}y-x^3\varepsilon^3y^3+\frac{x^6\varepsilon^4}{y^3}+x^{10}\varepsilon^6y^5-\frac{x^{15}\varepsilon^6}{y^5}{.}{.}{.}\Bigr).
\end{aligned}\]
\noindent If one sets
\[y=\varepsilon\surd x,\]
\noindent then the factor of $N$ becomes equal to $0$, hence
\[\begin{aligned}
&(1-\varepsilon^4x)(1-\varepsilon x^3)(1-\varepsilon^4x^5)(1-\varepsilon x^7){.}{.}{.}\\
&\quad=M(1-2xx+2x^8-2x^{18}{.}{.}{.})=M\frac{\TransBracket{xx}^2}{\TransBracket{x^4}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\noindent If one further sets
\[y=-\varepsilon^4,\]
\noindent then
\[\begin{aligned}
0={}&M(1-\varepsilon x-\varepsilon^4x^3+\varepsilon\varepsilon x^6+\varepsilon^3x^{10}-\text{etc.})\\
&-N\varepsilon^4(1-\varepsilon^4x-\varepsilon x^3+\varepsilon^3x^6+\varepsilon^2x^{10}-\text{etc.}).
\end{aligned}\]
\noindent From this
\[\begin{aligned}
&(1-\varepsilon x)(1-\varepsilon^4x^3)(1-\varepsilon x^5)(1-\varepsilon^4x^7){.}{.}{.}\\
&\quad=N\varepsilon^4\frac{\TransBracket{xx}^2}{\TransBracket{x^4}},
\end{aligned}\]
\noindent hence
\[\begin{aligned}
M&=\frac1{\TransBracket{xx}^2}(1-\varepsilon^4x-\varepsilon x^3+\varepsilon^3x^6{.}{.}{.}),\\[4pt]
N&=\frac\varepsilon{\TransBracket{xx}^2}(1-\varepsilon x-\varepsilon^4x^3+\varepsilon\varepsilon x^6{.}{.}{.}),\\[4pt]
M+N\varepsilon&=\frac1{\TransBracket{xx}^2}\{1+\varepsilon\varepsilon-(\varepsilon^4+\varepsilon^3)x{.}{.}{.}\}.
\end{aligned}\]
\noindent If one therefore sets
\[\begin{aligned}
&(1-x\varepsilon\varepsilon)(1-x\varepsilon^3)(1+xx\varepsilon)\\
&\qquad(1+xx\varepsilon^4)(1-x^3\varepsilon\varepsilon)(1-x^3\varepsilon^3){.}{.}{.}=m,\\
&(1-x\varepsilon)(1-x\varepsilon^4)(1+xx\varepsilon\varepsilon)\\
&\qquad(1+xx\varepsilon^3)(1-x^3\varepsilon)(1-x^3\varepsilon^4){.}{.}{.}=n,
\end{aligned}\]
\noindent then one obtains from
\[y=1,\quad y=\varepsilon\varepsilon\]
\[\begin{aligned}
(1+\varepsilon)m={}&M(1-x\varepsilon^3-x^3\varepsilon\varepsilon+x^6\varepsilon^6+x^{10}\varepsilon^4-{.}{.}{.})\\
&+N(1-x\varepsilon\varepsilon-x^3\varepsilon^3+x^6\varepsilon^4+x^{10}\varepsilon^6-{.}{.}{.}),\\[5pt]
(1+\varepsilon^3)n={}&M(1-x\varepsilon\varepsilon-x^3\varepsilon^3+x^6\varepsilon^4+x^{10}\varepsilon^6-{.}{.}{.})\\
&+N\varepsilon\varepsilon(1-x\varepsilon^3-x^3\varepsilon\varepsilon+x^6\varepsilon^6+x^{10}\varepsilon^4-{.}{.}{.}),
\end{aligned}\]
\clearpage
\ArithmeticHead{305}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\SourceLeaf{312}
\[\begin{aligned}
&(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(M+N\varepsilon)\{1+\varepsilon-x(\varepsilon\varepsilon+\varepsilon^4)-2x^3\varepsilon^3\\
&\hspace{9em}+x^6(\varepsilon^4+\varepsilon\varepsilon)+x^{10}(\varepsilon^6+1){.}{.}{.}\}\\[5pt]
&-(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(M-N\varepsilon)\{1-\varepsilon-x(\varepsilon\varepsilon-\varepsilon^4)+{.}{.}{.}\}.
\end{aligned}\]
\par\indent The series by which $M+N\varepsilon$ is multiplied is
\[\begin{aligned}
&=1+ix^{\frac12}\left\{ix^{\frac12}\varepsilon^4+\frac1{ix^{\frac12}\varepsilon^4}\right\}+x^2\left\{-x\varepsilon^3+\frac1{-x\varepsilon^3}\right\}+{.}{.}{.}\\
&=\TransBracket{-x}(1+\varepsilon)(1-\varepsilon x)(1-\varepsilon^4x)(1+\varepsilon xx)\\
&\qquad(1+\varepsilon^4xx)(1-\varepsilon x^3)(1-\varepsilon^4x^3){.}{.}{.}
\end{aligned}\]
\par\indent Furthermore, one has
\[\begin{aligned}
&(1-\varepsilon x-\varepsilon^4x^3{.}{.}{.})(M+N\varepsilon)\\
&\quad=N\left(\begin{aligned}&\phantom{+}\varepsilon^4-\varepsilon^3x-x^3+\varepsilon^2x^6{.}{.}{.}\\&+\varepsilon-\varepsilon\varepsilon x-x^3+\varepsilon^3x^6{.}{.}{.}\end{aligned}\right)\\
&\quad=\varepsilon N\left(1+ix^{\frac12}\left(i\varepsilon\varepsilon x^{\frac12}+\frac1{i\varepsilon\varepsilon x^{\frac12}}\right)+{.}{.}{.}\right)\\
&\quad=\varepsilon N\TransBracket{-x}(1+x^3)(1-\varepsilon^3x)(1-\varepsilon^2x)(1+\varepsilon^3xx){.}{.}{.}\ \text{[*)]},
\end{aligned}\]
\noindent hence
\[\begin{aligned}
&(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(1+\varepsilon+\varepsilon\varepsilon+\varepsilon^3)\frac{\TransBracket{xx}^4}{\TransBracket{x}^2\TransBracket{x^4}^2}.\ \frac{1-x^5}{1-x}.\ \frac{1+x^{10}}{1+xx}.\ \frac{1-x^{15}}{1-x^3}\ \frac{1+x^{20}}{1+x^4}{.}{.}{.}
\end{aligned}\]
\noindent or
\[\begin{aligned}
&(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n=(\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4)\\
&\qquad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\]
\noindent [S. 50]
\par\indent Likewise, the series by which $M-N\varepsilon$ is multiplied is the following
\[\begin{aligned}
&\TransBracket{-x}(1-\varepsilon)(1+\varepsilon x)(1+\varepsilon^4x)\\
&\qquad(1-\varepsilon xx)(1-\varepsilon^4xx){.}{.}{.};
\end{aligned}\]
\noindent furthermore, one has
\[\begin{aligned}
&(1-\varepsilon x-\varepsilon^4x^3{.}{.}{.})(M-N\varepsilon)\\
&\quad=(\varepsilon^4-\varepsilon)N\TransBracket{-x}(1+\varepsilon^3x)(1+\varepsilon^2x)\\
&\qquad(1-\varepsilon^3xx)(1-\varepsilon^2xx){.}{.}{.},
\end{aligned}\]
\noindent hence
\[\begin{aligned}
&-(\varepsilon^2+\varepsilon^3)m+\varepsilon+\varepsilon^4)n\\
&\quad=\frac{\TransBracket{xx}^4}{\TransBracket{x}^2\TransBracket{x^4}^2}(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)\frac{1+x^5}{1+x}.\ \frac{1-x^{10}}{1-x^2}.\ \frac{1+x^{15}}{1+x^3}{.}{.}{.}\ \text{[**)]}
\end{aligned}\]
\Needspace{6\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) In the manuscript the sign $-$ stands before the expression on the right-hand side of the equation.]
\par\indent [**) In the manuscript the right-hand side reads $\varepsilon-\varepsilon\varepsilon-\varepsilon\varepsilon+\varepsilon^4$.]
\par}
\par\medskip\noindent {\small X1.}\hfill39
\clearpage
\ArithmeticHead{306}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\SourceLeaf{313}
\par\indent Consequently, we have
\[\begin{aligned}
&(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n\\
&\quad=(\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4)\frac{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}(1+2x+2x^4+2x^9+{.}{.}{.}),\\[5pt]
&-(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n\\
&\quad=(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)\frac{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}(1+2x^5+2x^{20}+2x^{45}+{.}{.}{.}),
\end{aligned}\]
\noindent hence
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=-2(\varepsilon\varepsilon+\varepsilon^3)m\frac{\TransBracket{x^4}\TransBracket{x}\TransBracket{x^{10}}^2}{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}},\\[5pt]
&(1+2x+2x^4+2x^9+{.}{.}{.})-(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=-2(\varepsilon+\varepsilon^4)n\frac{\TransBracket{x^4}\TransBracket{x}\TransBracket{x^{10}}^2}{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\noindent Hence the product
\[\begin{aligned}
&(1+2x+{.}{.}{.})^2-5(1+2x^5+{.}{.}{.})^2\\
&\quad=-4\frac{1-x^5}{1-x}.\ \frac{1+x^{10}}{1+xx}.\ \frac{1-x^{15}}{1-x^3}{.}{.}{.}\ \frac{\TransBracket{x}^2\TransBracket{x^{10}}^4}{\TransBracket{x^5}^2\TransBracket{x^{20}}^2}\ \left[\frac{\TransBracket{x^4}^2}{\TransBracket{xx}^2}\right]\\
&\quad=-4\frac{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}{\TransBracket{x^5}\TransBracket{x^{20}}}\ \text{[*)]}.
\end{aligned}\]
\Needspace{12\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*)] Means, barring a calc[ulation] err[or],
\[\begin{aligned}
5PP-pp&=4\sqrt[6]{ppq^5\left(\frac r2\right)^5\frac{PP}{Q\frac R2}}\\[6pt]
5QQ-qq&=\left[4\sqrt[6]{qqp^5\left(\frac r2\right)^5\frac{QQ}{P\frac R2}}\right]\\[6pt]
\frac{5PP-pp}{5QQ-qq}&=\sqrt{\frac qp\frac PQ}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{306}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\NumberedItem{15}
\par\indent The division into seven parts leads to the following equation
\[\begin{aligned}
b&=\left(\frac{1-2x+2x^4-{.}{.}{.}}{1+2x+2x^4+{.}{.}{.}}\right)^2\\[6pt]
A&=\left(\frac{1+2x^7+2x^{28}+{.}{.}{.}}{1+2x+2x^4+{.}{.}{.}}\right)^2\\[6pt]
B&=\left(\frac{1-2x^7+2x^{28}-{.}\quad}{1+2x+2x^4+{.}\,{.}\;}\right)^2
\end{aligned}\]
\clearpage
\ArithmeticHead{307}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\SourceLeaf{314}
\[\begin{aligned}
&A^8-\frac47A^6+\frac{16-32bb}{49}A^5-\frac{30}{343}A^4+\frac{32-64bb}{2401}A^3\\
&\quad-\frac{20+768bb-768b^4}{16807}A^2+\frac{48-2144bb+6144b^4-4096b^6}{823\,543}A\\
&\quad-\frac1{823543}=0
\end{aligned}\]
\[\begin{aligned}
&B^8-\frac47bbB^6+\frac{16b^3-32b}{49}B^5-\frac{30b^4}{343}B^4+\frac{32b^5-64b^3}{2401}B^3\\
&\quad-\frac{20b^6+768b^4-768b^2}{16807}B^2+\frac{48b^4-2144b^5+6144b^3-4096b}{823\,543}[B]\\
&\quad-\frac1{823543}=0.
\end{aligned}\]
\noindent If in the first equation one replaces $bb$ by $1-bb$ and $A$ by $-A$,
then it is not changed.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\ArithmeticHead{307}{R}{{\scriptsize ON THE THEORY OF TRANSCENDENTAL FUNCTIONS. I.}}
\NumberedItem{16}
\noindent [S. 51]
\par\indent For trisection one has
\[
\begin{array}{ccc}
a&b&\dfrac ba=t\\[7pt]
A&B&\dfrac BA=T
\end{array}
\]
\begin{equation}
T^4+(12t-16t^3)T^3+6ttT^3-(16t-12t^3)T+t^4=0\tag*{1)}
\end{equation}
\noindent or
\[(T-t)^4=16(t-t^3)(T-T^3)\]
\[
\frac Aa=\frac{3t-t^3+T(1-3tt)}{3\{T(1-tt)+t(1-TT)\}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent If one sets
\[T=\operatorname{tang}H^2,\quad t=\operatorname{tang}h^2,\]
\noindent then one has
\[\begin{aligned}
\cos(h+H)&=\IndexSurd4\cos2h.\,\cos2H\\
\sin(h+H)&=\IndexSurd4\sin2h.\,\sin2H.
\end{aligned}\]
\noindent If one sets
\[T=\operatorname{tang}N,\quad t=\operatorname{tang}n,\]
\noindent then one has
\[\begin{aligned}
3\sin(2N-2n)^2&=4\sin(N+3n).\,\sin(3N+n)\\
\sin(N-n)^4&=\sin4n.\,\sin4N
\end{aligned}\]
\[
\frac{A\cos n}{a\cos N}=\frac{B\sin n}{b\sin N}=\frac{2\sin(N+3n)}{3\sin(2N-2n)}=\frac{\sin(2N-2n)}{2\sin(3N+n)}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\par\medskip\noindent\hfill39\textsuperscript{*}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\clearpage\SourceLeaf{315}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[SOLUTION OF THE INVERSION PROBLEM FOR THE ELLIPTIC\\ INTEGRAL OF THE FIRST KIND.]}
\HistoricCitation{[From Notebook 16, Bb, Dedicated to the astronomical sciences,\\ November 1801, S. 111—112]}
\par\indent If one sets
\[\begin{gathered}
1+2x\cos\varphi+2x^4\cos2\varphi+2x^9\cos3\varphi+2x^{16}\cos4\varphi+\text{etc.}=P,\\[5pt]
\frac{dP}{d\varphi}=P',\qquad\frac{dP'}{d\varphi}=P'',
\end{gathered}\]
\noindent then one obtains
\[\begin{aligned}
&P'P'-PP''\\
&=(4xx+16x^8+36x^{18}+64x^{32}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^4\cos4\varphi+\text{etc.})\\
&\quad+(2x^{\frac12}+18x^{\frac92}+50x^{\frac{25}2}+98x^{\frac{49}2}+\quad{.}{.})\\
&\qquad(x^{\frac12}\cos\varphi+x^{\frac92}\cos3\varphi+x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\noindent Furthermore
\[\begin{aligned}
PP&=(1+2xx+2x^8+2x^{18}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.})\\
&\quad+(4x^{\frac12}+4x^{\frac92}+4x^{\frac{25}2}+4x^{\frac{49}2}+\text{etc.})\\
&\qquad(x^{\frac12}\cos\varphi+x^{\frac92}\cos3\varphi+x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\noindent If in addition
\[
2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+2x^{\frac{25}2}\cos5\varphi+2x^{\frac{49}2}\cos7\varphi+\text{etc.}=B
\]
\noindent is set,
\[\begin{aligned}
BB={}&(2x+2x^9+2x^{25}+2x^{49}+\text{etc.})\\
&\qquad(1+2x^4\cos4\varphi+2x^{16}\cos8\varphi+2x^{36}\cos12\varphi+\text{etc.})\\
&+(1+2x^4+2x^{16}+2x^{36}+\text{etc.})\\
&\qquad(2x\cos2\varphi+2x^9\cos6\varphi+2x^{25}\cos10\varphi+\text{etc.})
\end{aligned}\]
\clearpage\SourceLeaf{316}\ArithmeticHead{309}{R}{SOLUTION OF THE INVERSION PROBLEM.}
\noindent or, better, if
\[\begin{aligned}
R={}&2x^{\frac14}\sin\tfrac12\varphi-2x^{\frac92}\sin\tfrac32\varphi\\
&+2x^{\frac{25}4}\sin\tfrac52\varphi-2x^{\frac{49}4}\sin\tfrac72\varphi+\text{etc.}
\end{aligned}\]
\noindent is set, one obtains
\[\begin{aligned}
RR={}&(2x^{\frac12}+2x^{\frac92}+2x^{\frac{25}2}+2x^{\frac{49}2}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.})\\
&-(1+2xx+2x^8+2x^{18}+\text{etc.})\\
&\qquad(2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi\\
&\qquad\quad+2x^{\frac{25}2}\cos5\varphi+2x^{\frac{49}2}\cos7\varphi+\text{etc.})
\end{aligned}\]
\noindent and
\[\begin{aligned}
&R'R'-RR''\\
&=\tfrac12(2x^{\frac12}+18x^{\frac92}+50x^{\frac{25}2}+98x^{\frac{49}2}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+2x^{18}\cos6\varphi+\text{etc.})\\
&\quad-(4xx+16x^8+36x^{18}+64x^{32}+\text{etc.})\\
&\qquad(2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+2x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\par\indent If one therefore sets
\[\begin{gathered}
1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.}=p,\qquad
1+2xx+2x^8+\text{etc.}=a,\\[5pt]
\frac{x\partial a}{\partial x}=a',\\[5pt]
2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+\text{etc.}=r,\qquad
2x^{\frac12}+2x^{\frac92}+\text{etc.}=b,\\[5pt]
\frac{x\partial b}{\partial x}=b',
\end{gathered}\]
\noindent then one obtains
\[\begin{aligned}
P'P'-PP''&=a'p+b'r,\qquad &PP&=ap+br,\\
R'R'-RR''&=b'p-a'r, &RR&=bp-ar,
\end{aligned}\]
\[\begin{aligned}
P^4+R^4&=(aa+bb)(pp+rr)\\
&=(aa+bb)^{\frac32}(1+2x\cos2\varphi+2x^4\cos4\varphi+2x^9\cos6\varphi+\text{etc.}),
\end{aligned}\]
\[
P'P'-PP''=\frac{aa'+bb'}{aa+bb}PP-\frac{ab'+ba'}{aa+bb}RR,
\]
\[
R'R'-RR''=\frac{ab'-ba'}{aa+bb}PP+\frac{aa'+bb'}{aa+bb}RR,
\]
\[\begin{aligned}
aa+bb&=(1+2x+2x^4+\text{etc.})^2,\\
aa'+bb'&=(1+2x+2x^4+\text{etc.})(2x+8x^4+\text{etc.}).
\end{aligned}\]
\clearpage\SourceLeaf{317}\ArithmeticHead{310}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\par\indent It should also be noted here (though the proof of this lies deeper)
\[ab'-ba'=\tfrac12ab(a^4-b^4),\]
\noindent therefore
\[
\frac{P'P'-PP''}{PP}-\frac{R'R'-RR''}{RR}=-\frac12\left(\frac{PP}{RR}+\frac{RR}{PP}\right)ab(aa-bb).
\]
\noindent One also finds
\[\begin{aligned}
PR'-RP'={}&(x^{\frac18}+3x^{\frac98}-5x^{\frac{25}8}-7x^{\frac{49}8}+9x^{\frac{81}8}+{.}{.}{.})\\
&.\,(x^{\frac18}\cos\tfrac12\varphi-x^{\frac98}\cos\tfrac32\varphi\\
&\qquad-x^{\frac{25}8}\cos\tfrac52\varphi+x^{\frac{49}8}\cos\tfrac72\varphi+\text{etc.}).
\end{aligned}\]
\par\indent The square of the second factor on the other side of the preceding equation is
\[\begin{aligned}
&=\tfrac12(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}+x^{\frac{49}4}+\text{etc.})\\
&\qquad(1-2x\cos2\varphi+2x^4\cos4\varphi-2x^9\cos6\varphi+\text{etc.})\\
&\quad+\tfrac12(1-2x+2x^4-2x^9+\text{etc.})\\
&\qquad(x^{\frac14}\cos\varphi+x^{\frac94}\cos3\varphi\\
&\qquad\quad+x^{\frac{25}4}\cos5\varphi+x^{\frac{49}4}\cos7\varphi[+\text{etc.}]).
\end{aligned}\]
\noindent The first factor is
\[=(aa+bb)\IndexSurd4\frac{(aa-bb)ab}{2}\quad?\]
\noindent Putting these together and making the requisite reductions, one obtains
\[\begin{aligned}
(PR'-RP')^2&=\tfrac14(aa+bb)(ap-br)(bp+ar)\\
&=\tfrac14((aa-bb)PP+2abRR)(2abPP-(aa-bb)RR).
\end{aligned}\]
\par\indent If one therefore sets
\[\frac RP\surd\frac{aa-bb}{2ab}=\sin\theta,\]
\noindent then one obtains
\[
\partial\varphi=\frac{2\partial\theta}{\surd\{(aa-bb)^2\cos\theta^2+(aa+bb)^2\sin\theta^2\}},
\]
\[
\cos\theta=\frac{2x^{\frac14}\cos\tfrac12\varphi+2x^{\frac94}\cos\tfrac32\varphi+2x^{\frac{25}4}\cos\tfrac52\varphi+\text{etc.}}{P}\surd\frac{aa+bb}{2ab}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{318}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[MAPPING, SIMILAR IN THE SMALLEST PARTS, OF THE AREA\\ OF AN ELLIPSE ONTO THE AREA OF A CIRCLE.]}
\HistoricCitation{[From Notebook 19, Be, Short essays from various parts\\ of mathematics, Begun in May 1809.]}
\noindent {\small[S 172]}
\begin{center}\bfseries Attraction in the plane, inversely proport[ional] to the distance.\end{center}
\par\indent Let a line returning into itself $=L$ be given. One wishes in general to determine every other $L'$ such that the annular region between the two exerts no attraction at all on the interior region.
\par\indent\textsubscript{*} The general solution comes down to this: with the coordinates of each point on $L$ denoted by $x,y$, further $x+yi$ by $t$, an indeterminate quantity by $\varphi$, and $\cos\varphi+i\sin\varphi$ by $\varepsilon$, $t$ is to be represented in the form of a function of $\varepsilon$, $t=f\varepsilon$. Then in general, with $t'$ denoting $x'+iy'$ on $L'$, one has $t'=af\varepsilon$.\textsuperscript{*}
\par\medskip\noindent
\begin{minipage}[c]{.25\linewidth}\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,line width=.6pt]
\draw (0,0) ellipse[x radius=1,y radius=.99];
\draw (.64,.94) circle[radius=.60];
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.70\linewidth}
\setlength{\parindent}{1.2em}
\par\indent\textsubscript{**} A beautiful theorem. If a line return[ing] into itself $L$ exerts the same attraction at every point of the unbounded region as another line $L'$, and the two intersect, then that equality also holds within the common region.
\end{minipage}
\par\medskip\noindent
\begin{minipage}[c]{.70\linewidth}
\setlength{\parindent}{1.2em}
\par\indent Perhaps something similar also if they do not intersect but one merely encloses the other?\textsuperscript{**}[*)]
\end{minipage}\hfill
\begin{minipage}[c]{.25\linewidth}\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,line width=.6pt]
\draw (0,0) circle[radius=1];
\draw (.04,-.19) circle[radius=.49];
\end{tikzpicture}
\end{minipage}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In the manuscript the paragraph placed above between \textsubscript{*}\ \textsuperscript{*} is crossed out in pencil, and the one placed between \textsubscript{**}\ \textsuperscript{**} in ink.]\par}
\clearpage\SourceLeaf{319}\ArithmeticHead{312}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{2}
\noindent {\small[S. 173]}
\par\indent The points of an ellipse have
\[2t=(a+b)\varepsilon+(a-b)\varepsilon^{-1}\]
\noindent as their representation.
\par\indent Here $t$ is determined by the equation
\[\begin{gathered}
(t+\surd(tt-(aa-bb)))^n\pm(t-\surd(tt-(aa-bb)))^n\\
=(a+b)^n\pm(a-b)^n.
\end{gathered}\]
\NumberedItem{3}
\noindent {\small[S. 176]}
\par\indent Let $x,y$ be, indef[initely], the coordinates of the points of an ellipse whose semiaxes $=a,b$, and let $x+yi=T$, and further let
\[\frac{aa-bb}{2(aa+bb)}=k.\]
\noindent Let $t$ further be a function of an indeterminate angle, $=\cos\varphi+i\sin\varphi$. For $T$, the form
\begin{equation}
t+At^3+Bt^5+Ct^7\,{.}{.}{.}\tag*{[1]}
\end{equation}
\noindent is to be obtained.
\par\indent If one sets $x-yi=T'$, then one obtains
\begin{equation}
T'=t^{-1}+At^{-3}+Bt^{-5}+Ct^{-7}\,{.}{.}{.}\tag*{[2]}
\end{equation}
\noindent and the coefficients are determined by the eq[uation]
\begin{equation}
k(TT+T'T')=TT'-\frac{2aabb}{aa+bb}\mathpunct{\raisebox{.5ex}{.}}\tag*{[3]}
\end{equation}
\noindent One finds
\clearpage\SourceLeaf{320}\ArithmeticHead{313}{R}{{\scriptsize MAPPING OF THE ELLIPSE ONTO THE CIRCLE.}}
\[\begin{aligned}
T={}&t\\
&+t^3(k-2k^3+3k^5-k^7\\
&+t^5(2kk-9k^4+24k^6-35k^8\\
&+t^7(5k^3-36k^5+142k^7-348k^9\\
&+t^9(14k^4-140k^6+740k^8\\
&+t^{11}(42k^5-540k^7+3600k^9\\
&+t^{13}(132k^6-2079k^8+16786k^{10}.\\
&+t^{15}(429k^7-8008k^9
\end{aligned}\]
\[\begin{aligned}
t={}&T-T^3(k-2k^3+3k^5-k^7\\
&+T^5(k^2-3k^4+6k^6-7k^8\\
&-T^7(k^3-4k^5+10k^7-24k^9
\end{aligned}\]
\[\begin{aligned}
TT={}&tt\\
&+t^4(2k-4k^3+6k^5-2k^7\\
&+t^6(5kk-22k^4+58k^6-84k^8\\
&+t^8(14k^3-98k^5+380k^7-920k^9\\
&+t^{10}(42k^4-408k^6+2115k^8\\
&+t^{12}(132k^5-1650k^7+10780k^9\\
&+t^{14}(429k^6-6578k^8\\
&+t^{16}(1430k^7-26026k^9\\
&+t^{18}(4862k^8\\
&+t^{20}(16796k^9
\end{aligned}\]
\noindent {\small[S. 177]}
\par\indent The first vertical series in $T$ is
\[=\frac{1-(1-4ktt)^{\frac12}}{2kt},\]
\noindent the second
\[=\frac{1-(1-2ktt-2kkt^4)(1-4ktt)^{-\frac12}}{2t^3},\]
\noindent the third
\[=\frac{k}{t^5}\left\{1-ktt-(1-7ktt+12kkt^4-2k^3t^6-k^4t^8).\,(1-4ktt)^{-\frac32}\right\}.\]
\noindent Here the constant part of $TT'$ is
\par\medskip\noindent X1.\hfill40
\clearpage\SourceLeaf{321}\ArithmeticHead{314}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[\begin{aligned}
&=1+kk\quad\ast\quad-k^6-k^8+k^{10}\,{.}{.}{.}\\
&=1:(1-kk+k^4\quad\ast\quad\ast\quad-k^{10}\,{.}{.}{.}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{314}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{4}
\par\indent It will be well, in place of $k$, to introduce
\begin{equation}
\lambda=\frac{a-b}{a+b},\tag*{[4]}
\end{equation}
\[k=\frac{\lambda}{1+\lambda\lambda},\]
\[
\lambda=k+k^3+2k^5+5k^7+14k^9+42k^{11}\,{.}{.}{.}=\frac{1-\surd(1-4kk)}{2k}\mathpunct{\raisebox{.5ex}{.}}
\]
\begin{equation}
\left\{\begin{aligned}
T={}&t+t^3(\lambda-3\lambda^3+10\lambda^5-29\lambda^7+73\lambda^9-{}\\
&+t^5(2\lambda\lambda-13\lambda^4+66\lambda^6-277\lambda^8+1007\lambda^{10}+{}\\
&+t^7(5\lambda^3-51\lambda^5+352\lambda^7-1932\lambda^9+{}\\
&+t^9(14\lambda^4-196\lambda^6+1720\lambda^8-11665\lambda^{10}-{}\\
&+t^{11}(42\lambda^5-750\lambda^7+8010\lambda^9-{}\\
&+t^{13}(132\lambda^6-2871\lambda^8+36190\lambda^{10}-{}\\
&+t^{15}(429\lambda^7-11011\lambda^9+{}
\end{aligned}\right.\tag*{[5]}
\end{equation}
\[\begin{aligned}
t={}&T-T^3(\lambda-3\lambda^3+10\lambda^5-29\lambda^7\\
&+T^5(\lambda^2-5\lambda^4+21\lambda^6-77\lambda^8
\end{aligned}\]
\begin{equation}
[T]=(1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+\overset{\ast}{{.}{.}{.}})(u+\lambda u^{-1}),\tag*{[5a]}
\end{equation}
\noindent if
\begin{equation}
u=\cos E+i\sin E,\tag*{[6]}
\end{equation}
\noindent $E$ being the eccentric anomaly.
\par\indent From this
\[\begin{aligned}
t={}&u+\lambda(u^{-1}-u^3)+\lambda\lambda(-u+u^5)+\lambda^3(-u^{-1}+2u^3-u^7)\\
&+\lambda^4(-u^{-3}+2u-2u^5+u^9)\,{.}{.}{.}
\end{aligned}\]
\noindent as well as
{\small\begin{equation}
\left\{\begin{aligned}
\log t={}&\log u+\lambda(u^{-2}-u^2)+\lambda\lambda(-\tfrac12u^{-4}+\tfrac12u^4)+{}\\
&+\lambda^3(\tfrac13u^{-6}-u^{-2}+u^2-\tfrac13u^6)+\lambda^4(-\tfrac14u^{-8}+\tfrac14u^8)\quad{.}{.}
\end{aligned}\right.\tag*{[7]}
\end{equation}}
\clearpage\SourceLeaf{322}\ArithmeticHead{315}{R}{{\scriptsize MAPPING OF THE ELLIPSE ONTO THE CIRCLE.}}
\[\begin{aligned}
u={}&t+\lambda(t^3-t^{-1})+\lambda\lambda(2t^5-t-t^{-3})+\lambda^3(5t^7-4t^3+t^{-1}-2t^{-5})\\
&+\lambda^4(14t^9-15t^5+2t+4t^{-3}-5t^{-7})\,{.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
\log u={}&\log t+\lambda(t^2-t^{-2})+\lambda\lambda(\tfrac32t^4-\tfrac32t^{-4})\\
&+\lambda^3(\tfrac{10}3t^6-2t^2+2t^{-2}-\tfrac{10}3t^{-6})\\
&+\lambda^4(\tfrac{35}4t^8-8t^4+8t^{-4}-\tfrac{35}4t^{-8}).
\end{aligned}\]
\begin{center}
\textit{Law found 1839 Oct. 9. S}[\textit{ee}] \textit{b}[\textit{elow}] \textit{S. 222}[*)].
\end{center}
\ClosingRule
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) There also follow the expansions of $T$, $TT$ and $TT'$ in powers of $\lambda$, in which the coefficients have been calculated up to and including $\lambda^{10}$.]\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{322b}\ArithmeticHead{315}{R}{{\scriptsize MAPPING OF THE ELLIPSE ONTO THE CIRCLE.}}
\noindent {\small[S. 222]}
\begin{center}\bfseries Grounds on which the series on S. 176, 177 rest.\end{center}
\NumberedItem{5}
\par\indent For the ellipse whose semimajor and semiminor axes are $1+\lambda,\ 1-\lambda$, let the complex expression for an arbitrary point be
\begin{equation}
(1+\lambda)\cos e+(1-\lambda)\sin e.\,i=u+\lambda u^{-1}.\tag*{[8]}
\end{equation}
\noindent For a second point let $E,U$ be what $e,u$ are for the former. The logarithm of the distance is thus the real part of
\[
\log(U-u)+\log\left(1-\frac{\lambda u^{-1}}{U}\right)
\]
\noindent or of
\[\begin{aligned}
&\frac uU-\frac12\frac{uu}{UU}-\frac13\frac{u^3}{U^3}\,{.}{.}{.}\\
&-\frac\lambda{uU}-\frac12\frac{\lambda\lambda}{uuUU}-\frac13\frac{\lambda^3}{u^3U^3}\,{.}{.}{.}\text{[**)]},
\end{aligned}\]
\noindent consequently
\begin{equation}
\left\{\begin{aligned}
&=-\cos(E-e)-\tfrac12\cos2(E-e)-\tfrac13\cos3(E-e)-\text{etc.}\\
&\quad-\lambda\cos(E+e)-\tfrac12\lambda\lambda\cos2(E+e)-\tfrac13\lambda^3\cos3(E+e)-\text{etc.}
\end{aligned}\right.\tag*{[9]}
\end{equation}
\par\indent If the mass $2\pi A$ is so distributed over the periphery of the ellipse that to each element the mass
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [**)] The device remains applicable when the two points lie on different ellipses with the same foci.\par}
\par\medskip\noindent\hfill$40^{\ast}$
\clearpage\SourceLeaf{323}\ArithmeticHead{316}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{equation}
de\left\{\begin{aligned}
&A+A'\cos e+A''\cos2e+A'''\cos3e+\text{etc.}\\
&\quad+B'\sin e+B''\sin2e+B'''\sin3e+
\end{aligned}\right\}\tag*{[10]}
\end{equation}
\noindent is assigned, then the potential of a mass, at the point of the ellipse to which $E$ refers, is
{\small\begin{equation}
-\pi\left\{\begin{aligned}
&(1+\lambda)A'\cos E+\tfrac12(1+\lambda\lambda)A''\cos2E+\tfrac13(1+\lambda^3)A'''\cos3E+{.}{.}{.}\\
&+(1-\lambda)B'\sin E+\tfrac12(1-\lambda\lambda)B''\sin2E+\tfrac13(1-\lambda^3)B'''\cos3E
\end{aligned}\right\}\tag*{[11]}
\end{equation}}
\noindent If, on the other hand, the same mass is concentrated at the center, then the potential is the real part of
\[2\pi A\log(U+\lambda U^{-1}),\]
\noindent [thus]
\begin{equation}
=2\pi A(\lambda\cos2E-\tfrac12\lambda\lambda\cos4E+\tfrac13\lambda^3\cos6E-{.}{.}{.}).\tag*{[12]}
\end{equation}
\noindent {\small[S. 223]}
\par\indent For both potentials to be equal in magnitude, the distribution must assign to each element of the periphery of the ellipse the mass
\begin{equation}
A\,de.\left(1-\frac{4\lambda}{1+\lambda\lambda}\cos2e+\frac{4\lambda\lambda}{1+\lambda^4}\cos4e-\frac{4\lambda^3}{1+\lambda^6}\cos6e\,{.}{.}{.}\right);\tag*{[13]}
\end{equation}
\noindent if this mass is put $=A\,dp$ and $p$ is reckoned from $e=0$, then
\[
p=e-\frac{2\lambda}{1+\lambda\lambda}\sin2e+\frac22.\frac{\lambda\lambda}{1+\lambda^4}\sin4e-\frac23.\frac{\lambda^3}{1+\lambda^6}\sin6e\,{.}{.}{.}
\]
\noindent which agrees with the formula on S. 177 [of the manuscript, see equation [7], above S. 314], if $ip$ denotes the imaginary part of $\log t$.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{323b}\ArithmeticHead{316}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{6}
\par\indent If [log] $t$ is the difference when one subtracts from the complete potential (i.e. with the imaginary part included) of the mass concentrated at the center the complete potential of the mass distributed over the ellipse, both evaluated at the point whose complex number is $u+\frac\lambda u$, then
\clearpage\SourceLeaf{324}\ArithmeticHead{317}{R}{{\scriptsize MAPPING OF THE ELLIPSE ONTO THE CIRCLE.}}
\begin{equation}
\begin{aligned}
\log t={}&\log u-\frac\lambda{1+\lambda\lambda}(uu-u^{-2})+\frac12\frac{\lambda\lambda}{1+\lambda^4}(u^4-u^{-4})\\
&-\frac13\frac{\lambda^3}{1+\lambda^6}(u^6-u^{-6})\quad\text{u.s.w.,}
\end{aligned}\tag*{[14]}
\end{equation}
\noindent which is the very series above.\quad[See Gl. [7], above S. 314].
\par\indent From this, further
\begin{equation}
t=u.\frac{1+\lambda u^{-2}}{1+\lambda uu}.\frac{1+\lambda^3uu}{1+\lambda^3u^{-2}}.\frac{1+\lambda^5u^{-2}}{1+\lambda^5uu}.\text{etc.}\tag*{[15]}
\end{equation}
\par\indent One can also give $t$ the following form, where
\[\mu\mu=\lambda\]
\noindent is put,
{\small\begin{equation}
\begin{aligned}
t&=\frac{1+\mu^4\left(\dfrac1{\mu\mu uu}+\mu\mu uu\right)+\mu^{16}\left(\dfrac1{\mu^4u^4}+\mu^4u^4\right)+{.}{.}{.}}{\mu\left(\dfrac1{\mu u}+\mu u\right)+\mu^9\left(\dfrac1{\mu^3u^3}+\mu^3u^3\right)+\mu^{25}\left(\dfrac1{\mu^5u^5}+\mu^5u^5\right)+{.}{.}{.}}\\[7pt]
&=u\frac{1+\mu\mu u^{-2}+\mu^6u^2+\mu^{12}u^{-4}+\mu^{20}u^4+{.}{.}{.}}{1+\mu\mu u^2+\mu^6u^{-2}+\mu^{12}u^4+\mu^{20}u^{-4}+{.}{.}{.}}.
\end{aligned}\tag*{[16]}
\end{equation}}
\noindent {\small[S. 224]}
\par\indent More elegantly still, one may put
\[u=\lambda^\alpha.\]
\noindent One then has
\begin{equation}
t=\frac{\sum\lambda^{\frac18(4n+1+2\alpha)^2}}{\sum\lambda^{\frac18(4n-1+2\alpha)^2}},\tag*{[17]}
\end{equation}
\noindent where for $n$ all integers, positive, negative, and $0$ included, are to be put.
\par\indent From this it follows,
\[t=f(\lambda,u)\]
\noindent being put,
\[f(\lambda,\lambda u)f(\lambda,u)=1.\]
\noindent The general equation is
\begin{equation}
\frac{dt}{\surd(aa+bbtt\,\surd(bb-aatt)}=\frac{i\,du}{u}=\frac{dT}{\surd(4\lambda-TT)},\tag*{[18]}
\end{equation}
\noindent where $h$ is related to $\lambda$ or $\mu$ by the equation
\clearpage\SourceLeaf{325}\ArithmeticHead{318}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
{\small\begin{equation}
h=\left(\frac{2\mu+2\mu^9+2\mu^{25}+{.}{.}{.}}{1+2\mu^4+2\mu^{16}+{.}{.}{.}}\right)^2=\frac{bb}{aa},\quad\text{\textit{requires correction}[*)]}\tag*{[19]}
\end{equation}}
\noindent [and] where
\begin{equation}
ab=2(\mu^{\frac12}+\mu^{\frac92}+\mu^{\frac{25}2}+{.}{.}{.})^2.\tag*{[20]}
\end{equation}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) See art. [8.], below S. 319.]\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{325b}\ArithmeticHead{318}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{7}
\par\indent The relation between $t$ and $T$, when in place of $T$ on S. 176 [of the manuscript, above S. 312, cf. Gl. [5a], S. 314] $T'$ is written
\begin{equation}
T'=T(1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+{.}{.}{.}),\tag*{[21]}
\end{equation}
\noindent is contained in
\begin{equation}
\begin{aligned}
\log\frac Tt={}&\frac1{2\pi}\int_0^{2\pi}\left(1-\frac{4\lambda}{1+\lambda\lambda}\cos2e+\frac{4\lambda\lambda}{1+\lambda^4}\cos4e-\frac{4\lambda^3}{1+\lambda^6}\cos6e\,{.}{.}{.}\right)\\
&\qquad.\log(u+\lambda u^{-1}-T).\,de.
\end{aligned}\tag*{[22]}
\end{equation}
\par\indent The part of the integral independent of $T$ is
{\small\begin{equation}
\left\{\begin{aligned}
&-\frac{2\lambda\lambda}{1+\lambda\lambda}+\frac12.\frac{2\lambda^4}{1+\lambda^4}-\frac13.\frac{2\lambda^6}{1+\lambda^6}+\text{etc.}\\
&=2\log\left\{\frac{1-\lambda\lambda}{1-\lambda^4}.\frac{1-\lambda^6}{1-\lambda^8}.\frac{1-\lambda^{10}}{1-\lambda^{12}}\,{.}{.}{.}\right\}=2\log\left\{\frac1{1+\lambda\lambda+\lambda^6+\lambda^{12}+\lambda^{20}+\lambda^{30}\,{.}{.}{.}}\right\}.
\end{aligned}\right.\tag*{[23]}
\end{equation}}
\noindent {\small[S. 225]}
\par\indent If one puts
\begin{equation}
t=AT+BT^3+CT^5+{.}{.}{.},\tag*{[24]}
\end{equation}
\noindent where it must not be forgotten that $A,B,C\,{.}{.}{.}$ and $T$ have a different meaning here than above on S. 176 [of the manuscript, above S. 312], then one has
{\small\begin{equation}
\left\{\begin{aligned}
A&=(1+\lambda\lambda+\lambda^6+\lambda^{12}+\lambda^{20}+\lambda^{30}\,{.}{.}{.})^2\\
&=1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+{.}{.}{.},
\end{aligned}\right\}\quad
\begin{gathered}
\text{\textit{Is the series }}\ast\ \text{\textit{S. 177}}\\
\text{[Gl. [5a], above S. 314]}
\end{gathered}\tag*{[25]}
\end{equation}}
\noindent where the coefficient of $\lambda^{2n}$ is related in a simple way to the number of decompositions of $4n+1$ into two squares[**)],
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [**) The manuscript has »depends«.]\par}
\clearpage\SourceLeaf{326}\ArithmeticHead{319}{R}{{\scriptsize MAPPING OF THE ELLIPSE ONTO THE CIRCLE.}}
\[\begin{aligned}
B&=-A\left(\frac\lambda{1+\lambda\lambda}+\frac{2\lambda^3}{1+\lambda^4}+\frac{3\lambda^5}{1+\lambda^6}+{.}{.}{.}\right)\\[4pt]
&=-A\left(\frac\lambda{(1-\lambda\lambda)^2}-\frac{\lambda^3}{(1-\lambda^4)^2}+\frac{\lambda^5}{(1-\lambda^6)^2}-{.}{.}{.}\right)\\[4pt]
&=-A\frac{d\log((1+\lambda\lambda)(1+\lambda^4)(1+\lambda^6)\,{.}{.}{.})}{2\,d\lambda}\\[4pt]
&=-A\frac{d\log A}{12\,d\lambda}+\frac{A\,d\log(1-2\lambda\lambda+2\lambda^8-2\lambda^{18}\,{.}{.}{.})}{6\,d\lambda}\\[4pt]
&=-A\{\lambda+\lambda^3+4\lambda^5+\lambda^7+6\lambda^9+4\lambda^{11}+8\lambda^{13}+\lambda^{15}+{.}{.}{.}\},
\end{aligned}\]
\noindent the coefficients of $\lambda^{2n+1}$ are here equal to the sum of all odd divisors of $2n+2$.
\par\indent One also has
\[\begin{aligned}
B&=-A\left(\frac\lambda{1-\lambda\lambda}+\frac{3\lambda^5}{1-\lambda^6}+\frac{5\lambda^9}{1-\lambda^{10}}+\frac{7\lambda^{13}}{1-\lambda^{14}}\,{.}{.}{.}\right)\\[4pt]
&=+A\frac{d\log(1-\lambda\lambda)(1-\lambda^6)(1-\lambda^{10})\,{.}{.}{.}}{2\,d\lambda},
\end{aligned}\]
\[\frac B{A^3}=\lambda-3\lambda^3+10\lambda^5-29\lambda^7\,{.}{.}{.}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{326b}\ArithmeticHead{319}{R}{{\scriptsize MAPPING OF THE ELLIPSE ONTO THE CIRCLE.}}
\NumberedItem{8}
\noindent {\small[S. 226]}
\par\indent The corrected result[*)] in its simplest form is, $\mu\mu=\lambda$ [being put,]
\begin{equation}
\left\{\begin{aligned}
1+2\mu^4+2\mu^{16}+2\mu^{36}+{.}{.}{.}&=a\\
2\mu+2\mu^9+2\mu^{25}+{.}{.}{.}&=b
\end{aligned}\right.\tag*{[19a]}
\end{equation}
\begin{equation}
\int\frac{dt}{\surd(aa-bbtt)(bb-aatt)}=\int\frac{dT}{\surd(4\mu\mu-TT)}\ \text{[**)]},\tag*{[18a]}
\end{equation}
\noindent thus
\begin{equation}
\left\{\begin{aligned}
&t+\frac16\left(\frac{bb}{aa}+\frac{aa}{bb}\right)t^3+\left(\frac3{40}\frac{b^4}{a^4}+\frac1{20}+\frac3{40}\frac{a^4}{b^4}\right)t^5+{.}{.}{.}\\[4pt]
&\qquad=\frac{ab}{2\mu}\left\{T+\frac1{24\mu\mu}T^3+\frac3{640\mu^4}T^5+{.}{.}{.}\right\},
\end{aligned}\right.\tag*{[26]}
\end{equation}
\noindent thus the first terms
\begin{equation}
T=\frac{2\mu}{ab}\left\{t+\frac{a^4+b^4-1}{6aabb}t^3+{.}{.}{.}\right\}.\tag*{[27]}
\end{equation}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) See the equations [18], [19], [20], above S. 317, 318.]\par
\indent [**) In the manuscript the integral sign is missing to the right of the equality sign.]\par}
\clearpage\SourceLeaf{327}\ArithmeticHead{320}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\par\indent Also, from the product expression given on S. 223 [of the manuscript] [equation [15], above S. 317], when first
\[u=\mu x\]
\noindent is written, from which
\[x+\frac1x=\frac T\mu\]
\noindent results, one easily derives
\[t=T\frac{(1-\mu^4)^2+\mu^6TT}{(1-\mu\mu)^2+\mu\mu TT}.\frac{(1-\mu^8)^2+\mu^{14}TT}{(1-\mu^6)^2+\mu^{10}TT}.\text{etc.}\]
\noindent or
{\small\[\begin{aligned}
t={}&\frac{(1-\mu^4)(1-\mu^8)(1-\mu^{12})\,{.}{.}{.}}{(1-\mu\mu)(1-\mu^6)(1-\mu^{10})\,{.}{.}{.}}.T.\\[6pt]
&\quad\frac{1+\dfrac{\mu^6}{(1-\mu^4)^2}TT}{1+\dfrac{\mu\mu}{(1-\mu\mu)^2}TT}.\frac{1+\dfrac{\mu^{14}}{(1-\mu^8)^2}TT}{1+\dfrac{\mu^{10}}{(1-\mu^6)^2}TT}\,{.}{.}{.},
\end{aligned}\]}
\noindent and from this the general expression for $\log\frac tT$ by means of a series in ascending even powers of $T$.
\par\bigskip\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{327b}\ArithmeticHead{320}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{center}\small\bfseries REMARKS ON THE THEORY OF TRANSCENDENTAL FUNCTIONS.\end{center}
\par\indent The words chosen here as the main heading belong in the manuscript to the treatise forming section [I.]; we have grouped it with the notes reproduced in sections [II.] and [III.], because all three pieces relate to the theory of elliptic functions.
\begin{center}\bfseries\textls[120]{Explanatory Notes on [I] and [II.], S. 287---311.}\end{center}
\par\indent The first part of art. [1.] contains the formula for the linear transformation of theta functions; for in more recent notation (cf. S. 275 above) one has
\[T=\sum_{k=-\infty}^{+\infty}e^{-a(k+\omega)^2}=e^{-a\omega^2}\vartheta_{00}\left(\frac{a\omega}{\pi i}\middle|e^{-a}\right)\]
\noindent and formula [1] reads
\begin{equation}
e^{-a\omega^2}\vartheta_{00}\left(\frac{a\omega}{\pi i}\middle|e^{-a}\right)=\sqrt{\frac\pi a}\,\vartheta_{00}\left(\omega\middle|e^{-\frac{\pi^2}a}\right),\tag*{[1]$'$}
\end{equation}
\noindent hence, if one puts $e^{-\frac{\pi^2}a}=q=e^{\tau\pi i}$ (cf., for example, \textsc{Weber}, \textit{Elliptische Funktionen und algebraische Zahlen}, Braunschweig 1891, S. 78, Gl. (11)),
\clearpage\SourceLeaf{328}\ArithmeticHead{321}{R}{{\scriptsize REMARKS ON THE THEORY OF TRANSCENDENTAL FUNCTIONS.}}
\begin{equation}
e^{-\frac{\pi i\omega^2}\tau}\vartheta_{00}\left(\frac\omega\tau\middle|e^{-\frac{\pi i}\tau}\right)=\sqrt{-i\tau}\,\vartheta_{00}(\omega\mid e^{\tau\pi i}).\tag*{[1]$''$}
\end{equation}
\noindent $P$ denotes in the equations of art. [1.], as it often does elsewhere in \textsc{Gauss} (see, e.g., \textit{Disquisitiones arithmeticae}, Werke I, S. 413), the circumference of the circle of radius one. For the formulas themselves, cf. the formulas on S. 223 above for $p\left(\frac1t,\frac{iu}t\right)$ and for $\sum h^{\alpha n^2+2\beta n+\gamma}$.
\par\indent The concluding remark of art. [1.] on the arithmetic-geometric mean contains what is also found in art. 16. of the \textit{Determinatio attractionis} (1818), Werke III, S. 352 at the bottom: \textsc{Landen}'s transformation. Its appearance here shows that \textsc{Gauss} had indeed recognized the significance of equation [1] as a transformation formula.
\par\indent In artt. [2.], [3], the power series whose exponents form a second-order arithmetic progression (theta-null series) are converted into products; cf. the earlier treatment in Scheda Ac, S. 201 above, art. [9.]. In art. [4.], \textsc{Gauss}, after summarizing these transformation equations, turns to the series and products (theta functions) that depend on the \textls[120]{two} variables $x$ and $y$. Equation $\#$ is the famous identity, already found in Scheda Ac (see S. 204 above), between the series and product representations of the theta function; cf. also the treatise \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 446, Gl. 6. in conjunction with Gl. 9. on S. 447 (this treatise comes from notebook 18, Bd, S. 221---223 and, since it corresponds to diary entry Nr. 139, was written in June 1809). In artt. [5.]---[10.] transformation formulas for the general theta function are set up by induction and then proved in artt. [11.], [12.] with the aid of what is now called \textsc{Hermite}'s transformation principle; cf. S. 277 above. For these formulas cf. also the treatise already mentioned, \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 446, and the \textit{Hundert Theoreme}, ibid. S. 461ff. In the latter treatise (which probably dates from around 1825), »special function symbols are introduced« for the three even theta functions (Werke III, S. 465); for $x=q$, $y=e^{2\pi vi}$ one has
\[P(x,y)=\vartheta_{00}(v\mathord{\raisebox{.75ex}{\rule{.3pt}{.65ex}}}q),\quad Q(x,y)=\vartheta_{01}(v\mid q),\quad R(x,y)=\vartheta_{10}(v\mid q);\]
\noindent to these is later added (1827, Werke III, S. 472) the symbol $S(x,y)$ for the odd theta function. We add, for some of the most important formulas, references to the corresponding passages in the later treatises mentioned above.
\par\medskip
{\small\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.0}
\noindent\begin{tabular}{@{}lclcccp{6.4cm}@{}}
In art. [3.],&for&[2]&cf.&Werke&III,&S. 447, Gl. 14. (also Werke II, S. 20),\\
art. [4.],&»&[3]&»&»&»,&S. 447, Gl. 10.,\\
&»&[4]&»&»&»,&S. 447, Gl. 11.,\\
&»&[5]&»&»&»,&S. 446, Gl. 5.,\\
art. [7.],&»&[6]&»&»&»,&S. 449, Gl. 24.,\\
art. [8.],&»&[7]&»&»&»,&S. 450, Gl. 36.,\\
&»&[8]&»&»&»,&S. 451, Gl. 41.,\\
art. [9.],&»&1.&»&»&»,&S. 450, Gl. 29., for $-x$ in place of $x$,\\
&»&2.&»&»&»,&S. 450, Gl. 30.,\quad »\qquad »\\
&»&[9]&»&»&»,&S. 449, Gl. 28.,\quad »\qquad »\\
&»&[10]&»&»&»,&S. 449, Gl. 25. and 27.
\end{tabular}\par}
\par\indent In art. [13.], $\varpi$ denotes the lemniscatic period; with the maximum value $\frac1{\sqrt[4]{2}}\sqrt{\frac\varpi\pi}$ found there one may compare the numerical values from Scheda Aa in Werke III, S. 418 art. [8.]. In the footnote on S. 302 above one has $M=\log_{10}e$.
\par\medskip\noindent{\small X~1.\hfill41}\par
\clearpage\SourceLeaf{329}\ArithmeticHead{322}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\par\indent In art. [14.] the so-called principle of \textsc{Hermite} is again applied to the transformation formulas with fifth roots of unity; one should regard these calculations as preparations for division into five parts, which is carried out in full only in the treatise \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 456---459. The formula in the footnote at the end of art. [14.] was written by \textsc{Gauss} in pencil in the margin; it agrees with the one in Werke III, S. 475 (dated 29. August 1827, from the same notebook 16, Bb, S. 140) for $5PP-pp$.
\par\indent Division into seven parts and division into three parts are carried out in artt. [15.], [16.].
\par\indent In notebook 16, Bb, there now follow on S. 51---53 further considerations that have already been printed in Werke III, S. 442ff., art. [8.], [9.] without substantial omissions and are therefore not reproduced here again; on the other hand, for the sake of continuity, art. [1.]---[7.] of the treatise beginning in Werke III, S. 436, which constitute only an extract from the text of notebook 16, Bb, had to be reprinted here with the text unabridged*).
\par\indent The date of composition of this section [I.] is established, as \textsc{Schering} (Werke III, S. 494, paragraph 3) indicates, by a communication from \textsc{Gauss} to \textsc{Schumacher} as the year 1808. The circumstances of this communication are as follows. When \textsc{Jacobi}'s first letter to \textsc{Schumacher} (dated 13. June 1827, see \textsc{Jacobi}'s Werke I, S. 31) arrived in Altona, \textsc{Gauss} happened to be visiting \textsc{Schumacher} (cf. \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 2, Berlin 1909, S. 484, footnote). During \textsc{Gauss}'s stay and with his »approval«, \textsc{Schumacher} wrote in his reply to \textsc{Jacobi}: »\textsc{Gauss} had already in 1808 worked out division into 3\,parts, 5\,parts and 7\,parts, and in doing so found the new scales of moduli relating to them« (see the \textit{Briefwechsel zwischen Gauss und Schumacher} II, S. 175, cf. also \textsc{Jacobi}'s first letter to \textsc{Legendre} dated 5. August 1827, \textsc{Jacobi}'s Werke I, S. 394, and further \textsc{Legendre} ibid. S. 398, \textsc{Jacobi} ibid. S. 416, \textsc{Legendre} ibid. S. 418, 428). Now in art. [14.], [15.], [16.] of our treatise we find investigations of division into five parts, seven parts and three parts; furthermore, on 6. August 1827, thus soon after his return home around 18 July from his journey, \textsc{Gauss} began on S. 132 of the same notebook 16, Bb, a set of notes that take up the investigations under discussion here but then go very substantially beyond them. These notes, which extend as far as S. 145 of the notebook, are printed in Werke III, S. 470---480. The statements from \textsc{Gauss} that \textsc{Schumacher} communicated to \textsc{Jacobi} thus certainly refer to our treatise [I.]. One may further assume that the external impetus that led \textsc{Gauss} in 1808 to resume work on the theory of elliptic functions was provided by \textsc{Schumacher}'s letter of 2. April 1808 (see S. 242 above, [4.]). Cf. section VI. of the essay »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«.
\par\indent On pages 63, 72, 73 of notebook 16, Bb, formulas concerning lemniscatic functions are recorded; these are reproduced in Werke III, S. 405, 406 interspersed with earlier notes, and from S. 409 line 5 v. u. to S. 412 interspersed with later notes. They are connected, as the passage in Werke III, S. 412 shows, with number-theoretic investigations.
\par\indent Pages 111---112 of this same notebook are the source of section [II.], to which we have already
\par\Needspace{12\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Prepared by \textsc{Hattendorff}, a \textls[120]{complete} transcript of treatise [I.] \linebreak with many of the calculations pertaining to it and also some other notes relating to \textsc{Gauss}'s posthumous papers was acquired after \textsc{Hattendorff}'s death in 1882 for the \textsc{Gauss} Archive. We collated this transcript in preparing the text for printing and were able to obtain from it some corrections to the manuscript. Cf. K. \textsc{Hattendorff}, \textit{Die elliptischen Functionen in dem Nachlasse von Gauss}, Hannover, 1869. For the formulas printed in Werke III, S. 436---415 from the treatise by \textsc{Gauss} under discussion here, P. \textsc{Pepin} gives a derivation on S. 94ff. of his work mentioned on S. 282 above.\par}
\clearpage\SourceLeaf{330a}\ArithmeticHead{323}{R}{{\scriptsize REMARKS ON THE THEORY OF TRANSCENDENTAL FUNCTIONS.}}
\noindent have referred to above, S. 279*). The same calculation is found in a somewhat condensed form in the aforementioned notes from the same notebook, which were begun on 6. August 1827 and printed in Werke III, S. 473, art. [5.]. Our section [II.] appears in the notebook after considerations on the theory of surfaces, which are printed in Werke VIII, S. 405---407 and which, as P. \textsc{Stäckel} remarks loc. cit., S. 407, were probably written in 1825; section [II.] would therefore also have to be assigned to that year. That \textsc{Gauss}, however, carried out this verification calculation as early as 1800---1801 is shown not only by diary entry Nr. 108 (cf. the explanations of this entry in the printed version of the \textit{diary} that follows below) but also by the fact that the theorem applied here
\[ab'-ba'=\tfrac12ab(a^4-b^4),\]
\noindent whose proof \textsc{Gauss} (above, S. 310) says lies deeper, is identical with the \textit{Theorem} in Scheda Af (1801), above, S. 212**).
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) An excerpt is printed in Werke III, S. 401, 402.
\par\indent **) On S. 53 of notebook 16, Bb, in connection with the calculation printed in Werke III, S. 445 and relating to the differential equations for the series $p,q$, this theorem appears in the form
\[p^4-q^4=-4\frac{x\,dq}{q\,dx}+\frac{4x\,dp}{p\,dx}\]
\noindent with a question mark. This formula is missing from the printed version in Werke III, S. 445.\par}
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{330b}\ArithmeticHead{323}{R}{{\scriptsize REMARKS ON THE THEORY OF TRANSCENDENTAL FUNCTIONS.}}
\begin{center}\bfseries\textls[120]{Explanatory notes on [III.], S. 311---320.}\end{center}
\par\indent This treatise consists of two parts written at different times. \textls[120]{The first}, containing artt. [1.]---[4.] and some additional formulas omitted in print, is found on S. 172---177 of notebook 19, Be; it probably dates from the year 1834, since on S. 184 of the notebook (printed in Werke V, S. 609, art. [7.]) one finds the date »1835, Januar 23«. In art. [1.] brief mention is made of the problem of representing, for a closed curve $L$ whose points have coordinates $x,y$, $x+yi$ as a function of $\cos\varphi+i\sin\varphi$, i.e. of mapping this curve onto the circle of radius one. In artt. [3.], [4.] \textsc{Gauss} seeks to solve this problem for the case where $L$ is an ellipse by positing for $T=x+yi$ the series [1] with real coefficients and determining the coefficients in such a way that the series [1] and its conjugate value [2] make equation [3], which is nothing other than
\[\frac{x^2}{a^2}+\frac{y^2}{b^2}=1,\]
\noindent hold upon substitution when $t=\cos\varphi+i\sin\varphi$. After the introduction of $\lambda$ in place of $k$ by means of equation [4], one obtains the expansion [5], from which one then establishes, by way of equation [5a], the connection between $t$ and the quantity defined by [6] as $u$. How \textsc{Gauss} arrived at this particular choice of the factor***) multiplying $u+\lambda u^{-1}$ on the right-hand side of equation [5a] is not apparent from the note; he was probably guided in this by numerical induction. The connection of this series, as well as of series [7], with the theory of elliptic functions is found by \textsc{Gauss} only about five years later (see the remark at the end of art. [4.]). For the representation given by equation [5a] of $x+yi$ when $x,y$ are the coordinates of a point on the ellipse, cf. art. [2.] and the note --- probably dating from a later time --- printed in Werke VIII, S. 341. The \textls[120]{second part} of our treatise likewise begins, in art. [5.], with this form of representation of an ellipse.
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent ***) \textsc{Gauss} later placed an $\ast$ there so as to be able to refer to this series; see art. [7.] S. 318.\par}
\par\medskip\hfill41\textsuperscript{*}\par
\clearpage\SourceLeaf{331}\ArithmeticHead{324}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\par\indent This second part is recorded on S. 222---226 of the same notebook 19, Be; the time of its composition is specified precisely in the note at the end of art. [4]. For an ellipse whose semiaxes are taken to be $1+\lambda$ and $1-\lambda$, one asks with what density the mass $2\pi A$ must be distributed over the periphery so that its \textls[120]{potential}*) at the points of the ellipse agrees with the potential of the mass concentrated at the center of the ellipse. In present-day terminology, therefore, the difference between these two potentials is nothing other than the \textsc{Green}'s function for the elliptical region with the center as pole, multiplied by $2\pi A$. In art. [6.] \textsc{Gauss} forms the difference of the \textls[120]{complete potentials}, i.e. he regards each of the two potentials \linebreak as completed by the addition of the so-called conjugate function to form a monogenic function of the complex variable $x+yi$, and these two functions as subtracted from one another; if one sets this difference equal to $\log t$, then $t$ evidently gives the mapping of the ellipse onto the unit circle with similarity in the smallest parts, i.e. the $t$ thus defined agrees with the quantity denoted in the same way in artt. [3.] and [4.]. In particular, series [14] is identical with [7], so that the »law has been found« for the latter series. The passage from the logarithms to the numbers leads to the product representation [15] of $t$, which can be translated directly into the usual notation of the theory of elliptic functions. For if one sets, as above S. 321,
\[\lambda^2=\mu^4=x=q,\quad\lambda u^2=\mu^2u^2=y=e^{2\pi iv},\]
\noindent then one has
\[t=\frac{P(x,y)}{Q(x,y)}=\frac{\vartheta_{00}(v\mid q)}{\vartheta_{10}(v\mid q)}\]
\noindent and the passage from [15] to [16] is effected by applying the often-mentioned identity between the product and series forms of the theta functions; see, e.g., equation $\#$ on S. 293.
\par\indent In equation [18], or in its corrected form [18a], S. 319, and likewise in [21], $T$ has the meaning
\[T=u+\lambda u^{-1},\]
\noindent whereas the quantity denoted in artt. [3.] and [4.] by $T$ is denoted in [21] by $T'$. In [22], $T$ is again to be taken in the sense of $U+\lambda U^{-1}$, where, accordingly, cf. art. [5.], S. 315,
\[U=\cos E+i\sin E\]
\noindent refers to a different point on the ellipse than $u$ does. From [22] one first obtains, for the reciprocal of the factor denoted in Gl. [24] by $A$, the product representation appearing in [23] under the logarithm sign, which, by virtue of the transformation already given in Scheda Ac (see above S. 201, art. [9.], Gl. 3), where $z=\lambda^2$ is to be taken), admits the reciprocal of
\[(1+\lambda^2+\lambda^6+\lambda^{12}+{.}{.}{.})^2\]
\noindent as an equivalent form. Thus the »law has been found« now also for the series $\ast$ appearing in Gl. [5a], above S. 314. In art. [8.] one has, in the notation usual elsewhere,
\[\begin{aligned}
a&=p(\mu^4)=p(\lambda^2)=\vartheta_{00}(0\mid\lambda^2),\\
b&=r(\mu^4)=r(\lambda^2)=\vartheta_{10}(0\mid\lambda^2),
\end{aligned}\]
\noindent and now from the well-known formula
\[2\vartheta_{00}(0\mid q^2)\vartheta_{10}(0\mid q^2)=\vartheta_{10}^2(0\mid q)\]
\noindent there follows the formula given in art. [6.], Gl. [20]
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent **) We draw particular attention to the fact that \textsc{Gauss} uses the designation \textls[120]{potential} in the text, and does so in a way from which one may infer that this technical term was entirely familiar to him at the time (1839). It is not found in the earlier part of the treatise, artt. [1.]---[4.].\par}
\clearpage\SourceLeaf{332}\ArithmeticHead{325}{R}{{\scriptsize REMARKS ON THE THEORY OF TRANSCENDENTAL FUNCTIONS.}}
\[ab=\tfrac12(r(\lambda))^2=\tfrac12\vartheta_{10}^2(0\mathord{\raisebox{-.3ex}{\rule{.3pt}{.6ex}}}\lambda).\]
\noindent Furthermore, it follows from [18a] that if
\[\tau^2=\frac{a^2}{b^2}t^2,\quad k=\frac{b^2}{a^2}=\frac{\vartheta_{10}^2(0\ \lambda^2)}{\vartheta_{00}^2(0\mid\lambda^2)}\]
\noindent are set,
\[\frac1{a^2}\int_0^\tau\frac{d\tau}{\sqrt{(1-\tau^2)(1-k^2\tau^2)}}=\int_0^T\frac{dT}{\sqrt{4\mu^2-T^2}}=\arcsin\frac T{2\mu}=i\log u,\]
\noindent hence in \textsc{Jacobi}'s notation
\[t=\sqrt{k}\,\sin\operatorname{am}\left(\frac{2K}\pi\arcsin\frac T{2\mu}\right)=\sqrt{k}\,\sin\operatorname{am}\left(\frac{2K}\pi i\log u\right),\]
\noindent where
\[a^2=\vartheta_{00}^2(0\mid\lambda^2)=\frac{2K}\pi=\frac2\pi\int_0^1\frac{d\tau}{\sqrt{1-\tau^2)(1-k^2\tau^2)}},\quad\lambda=\mu^2\]
\noindent hold. This formula agrees with the solution of the problem under discussion that H. A. \textsc{Schwarz} gave in the treatise \textit{Notizia sulla rappresentazione conforme di un’ area ellittica sopra un’ area circolare}, Annali di Matematica pura ed applicata, 2. serie, \textbf{3} (1870), S. 166, Gesammelte math. Abhandlungen II. 1890, S. 102.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\bigskip\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\clearpage\NoSourceHead\SourceLeaf{333}
\pdfbookmark[0]{On the theory of the infinite series F}{en-x1-reihe-F}\hypertarget{en-x1-reihe-F}{}\zlabel{en-x1-reihe-F}
\begin{center}\large\bfseries [ON THE THEORY OF THE INFINITE SERIES $F(\alpha,\beta,\gamma,x)$.]\end{center}
\SourceGroup{I}
\begin{center}\large\bfseries [EXPANSIONS INTO CONTINUED FRACTIONS.]\end{center}
\HistoricCitation{[From Notebook 18, Bd, Mathematische Brouillons, October 1805.]}
\NumberedItem{1}
\noindent{\small[S. 52]}\par
\par\indent Let $\sin\tfrac14\varphi=x$; then
\[\begin{aligned}
\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}
&=1+\frac65xx+\frac{6{.}8}{5{.}7}x^4+\frac{6{.}8{.}10}{5{.}7{.}9}x^6+\textit{etc.}\\[1em]
&=\cfrac{1}{1-\cfrac{\frac{3{.}6}{3{.}5}xx}{1+\cfrac{\frac2{5{.}7}xx}{1-\cfrac{\frac{5{.}8}{7{.}9}xx}{1-\cfrac{\frac{4{.}1}{9{.}11}xx}{1-\cfrac{\frac{7{.}10}{11{.}13}xx}{1-\frac{6{.}3}{13{.}15}xx\quad\text{etc.}}}}}}}
\end{aligned}\]
\noindent{\small[S. 54]}\par
\[\begin{aligned}
P&=1+\frac65xx+\frac65{.}\frac87x^4+\frac65{.}\frac87{.}\frac{10}9x^6+{.}{.}{.}\left[=\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}\right]\\[1em]
\alpha&=\frac65xx\\[1em]
Q&=1+\frac87xx+\frac87{.}\frac{10}9x^4+\frac87{.}\frac{10}9{.}\frac{12}{11}x^6+{.}{.}{.}\\[1em]
\beta&=-\frac2{35}xx
\end{aligned}\]
\clearpage\SourceLeaf{334}\ArithmeticHead{327}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad I.}}
\[\begin{aligned}
R&=1+\frac{2{.}8}9xx+\frac{3{.}8{.}10}{9{.}11}x^4+\frac{4{.}8{.}10{.}12}{9{.}11{.}13}x^6+{.}{.}{.}\\[1em]
\gamma&=\frac{5{.}8}{7{.}9}xx\\[1em]
S&=1+\frac{2{.}10}{11}xx+\frac{3{.}10{.}12}{11{.}13}x^4+\frac{4{.}10{.}12{.}14}{11{.}13{.}15}x^6+{.}{.}{.}\\[1em]
\delta&=\frac4{99}xx\\[1em]
T&=1+\frac{3{.}10}{13}xx+\frac{5{.}10{.}12}{13{.}15}x^4+\frac{10{.}10{.}12{.}14}{13{.}15{.}17}x^6+{.}{.}{.}\\[1em]
\varepsilon&=\frac{7{.}10}{11{.}13}xx\\[1em]
U&=1+\frac{3{.}12}{15}xx+\frac{6{.}12{.}14}{15{.}17}x^4+\frac{10{.}12{.}14{.}16}{15{.}17{.}19}x^6+{.}{.}{.}
\end{aligned}\]
\[\begin{gathered}
1=P-\alpha Q\\
P=Q-\beta R\\
Q=R-\gamma S\\
R=S-\delta T\\
S=T-\varepsilon U\\
\text{etc.}
\end{gathered}\]
\[P=\cfrac1{1-\alpha\frac QP}
=\cfrac1{1-\cfrac\alpha{1-\frac{\beta R}Q}}
=\cfrac1{1-\cfrac\alpha{1-\cfrac\beta{1-\frac{\gamma S}R}}}\quad\text{etc.}\]
\par\medskip\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\noindent{\small[S. 55---57]}\par
\par\indent If one sets $\sin\tfrac12\varphi=s$, then one obtains
\[\begin{aligned}
\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}
&=\cos\frac12\varphi\times\left\{1+\frac45ss+\frac{4{.}6}{5{.}7}s^4+\frac{4{.}6{.}8}{5{.}7{.}9}s^6{.}{.}{.}\right\}\\[.6em]
&=1+\frac{1{.}3}{2{.}5}ss+\frac{1{.}3}{2{.}4}\frac37s^4+\frac{1{.}3{.}5}{2{.}4{.}6}\frac39s^6{.}{.}{.}\text{[*)].}
\end{aligned}\]
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In the manuscript the last term reads $\dfrac{1{.}3{.}5}{2{.}4{.}6}{.}\dfrac59s^4$.]\par}
\clearpage\SourceLeaf{335a}\ArithmeticHead{328}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{2}
\[\begin{aligned}
&\frac{1+\frac31{.}\frac{12}{15}xx+\frac{3{.}4}{1{.}2}{.}\frac{12{.}14}{15{.}17}x^4{.}{.}{.}}{1+2\frac{12}{13}xx+3\frac{12{.}14}{13{.}15}x^4{.}{.}{.}}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{13{.}15}xx}{1-\cfrac{\frac{3{.}6}{15{.}17}xx}{1-\cfrac{\frac{11{.}14}{17{.}19}xx}{1-\frac{4{.}10}{19{.}21}xx\quad\text{etc.}}}}}
\end{aligned}\]
\[\begin{aligned}
&\frac{1+2\frac{12}{13}xx+3\frac{12{.}14}{13\ 15}x^4+{.}\quad{.}}{1+\frac{12}{11}xx+\frac{12{.}14}{11{.}13}x^4+{.}{.}{.}}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{11{.}13}xx}{1-\cfrac{\frac{2{.}2}{13{.}15}xx}{1-\text{etc.}}}}
\end{aligned}\]
\[\begin{aligned}
&1+\frac{12}{11}xx+\frac{12{.}14}{11{.}13}x^4{.}\quad{.}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{9{.}11}xx}{1+\cfrac{\frac2{11{.}13}xx}{1-{.}{.}{.}}}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{335b}\ArithmeticHead{328}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{3}
\noindent{\small[S. 59]}\par
\[\begin{aligned}
{}[P=]&1-\frac12[s^2]-\frac12{.}\frac14[s^4]-\frac{1{.}1{.}3}{2{.}4\ 6}[s^6]\\[.6em]
&\quad-\frac{1{.}1{.}3{.}5}{2\ 4{.}6{.}8}\bigl[s^8+{.}{.}{.}=\surd(1-s^2)\bigr]
\end{aligned}\]
\[{}[\alpha=]\frac{1{.}2}{1{.}3}[s^2]\]
\[\begin{aligned}
{}[Q=]&1+\frac12{.}\frac13[s^2]+\frac{1{.}3}{2{.}4}{.}\frac15[s^4]+\frac{1{.}2\ 5}{2{.}4{.}6}{.}\frac17[s^6]\\[.6em]
&\quad+\frac{1{.}3\ 5{.}7}{2{.}4{.}6{.}8}\frac19\left[s^8+{.}{.}{.}=\frac{\arcsin s}{s}\right]
\end{aligned}\]
\[{}[\beta=]\frac{1{.}2}{3{.}5}[s^2]\]
\[\begin{aligned}
{}[R=]&1+\frac12{.}\frac35[s^2]+\frac{1{.}3}{2{.}4}{.}\frac37[s^4]+\frac{1{.}3{.}5}{2{.}4{.}6}{.}\frac39[s^6]\\[.6em]
&\quad+\frac{1{.}3{.}5{.}7}{2{.}4{.}6{.}8}{.}\frac3{11}\left[s^8+{.}{.}{.}=\frac32\frac{\arcsin s-s\surd(1-s^2)}{s^3}\right]
\end{aligned}\]
\[{}[\gamma=]\frac{3{.}4}{5{.}7}[s^2]\]
\[\begin{aligned}
{}[S=]&1+\frac32{.}\frac37[s^2]+\frac{3{.}5}{2{.}4}{.}\frac{3{.}5}{7{.}9}[s^4]+\frac{3\ 5{.}7}{2{.}4\ 6}{.}\frac{3{.}5}{9{.}11}[s^6]\\[.6em]
&\quad+\frac{3{.}5{.}7{.}9}{2{.}4{.}6\ 8}{.}\frac{3{.}5}{11{.}13}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\[{}[\delta=]\frac{3{.}4}{7{.}9}[s^2]\]
\clearpage\SourceLeaf{336}\ArithmeticHead{329}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad I.}}
\[\begin{aligned}
{}[T=]&1+\frac32{.}\frac59[s^2]+\frac{3{.}5}{2{.}4}{.}\frac{5{.}7}{9{.}11}[s^4]+\frac{3{.}5{.}7}{2\ 4{.}6}{.}\frac{5{.}7}{11{.}13}[s^6]\\[.6em]
&\quad+\frac{3{.}5{.}7{.}9}{2{.}4{.}6{.}8}{.}\frac{5{.}7}{13{.}15}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\[{}[\varepsilon=]\frac{5{.}6}{9{.}11}[s^2]\]
\[\begin{aligned}
{}[U=]&1+\frac52{.}\frac5{11}[s^2]+\frac{5{.}7}{2{.}4}\frac{5{.}7}{11{.}13}[s^4]+\frac{5{.}7\ 9}{2{.}4{.}6}{.}\frac{5{.}7{.}9}{11{.}13{.}15}[s^6]\\[.6em]
&\quad+\frac{5{.}7{.}9{.}11}{2{.}4{.}6{.}8}{.}\frac{5{.}7{.}9}{13{.}15{.}17}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\begin{center}u.s.w.\end{center}
\noindent Thus
\[\frac\varphi{\cos\varphi}=\cfrac{s}{1-\cfrac{\frac23ss}{1-\cfrac{\frac2{15}ss}{1-\cfrac{\frac{12}{35}ss}{1-\cfrac{\frac{12}{63}ss}{1-\cfrac{\frac{30}{99}ss}{1-\text{etc.}}}}}}}\]
\clearpage\NumberedItem{4}
\noindent{\small[S. 60]}\par
\begin{center}\textls[120]{Theorem.}\end{center}
{\small
\[\begin{aligned}
&\frac{1+\frac{a{.}b}{1\ c}x+\frac{a\ a+1}{1{.}2}{.}\frac{b{.}b+1}{c{.}c+1}xx\ \text{etc.}}{1+\frac{c-a{.}c-b}{1{.}c}x+\frac{c-a\ c+1-a}{1\ 2}{.}\frac{c-b\ c+1-b}{c\ c+1}xx\ \text{etc}}\\[.6em]
&\quad=(1-x)^{-a-b+c}.
\end{aligned}\]
}
\par\medskip\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\noindent{\small[S. 122]}\par
\begin{center}\textls[120]{Transformation.}\end{center}
\[\begin{aligned}
&\cfrac1{1-\cfrac{\frac{\alpha{.}\beta}{\gamma{.}\gamma+1}x}{1-\cfrac{\frac{\gamma+1-\alpha{.}\gamma+1-\beta}{\gamma+1{.}\gamma+2}x}{1-\cfrac{\frac{\alpha+1{.}\beta+1}{\gamma+2{.}\gamma+3}x}{1-{.}\quad{.}}}}}\\[1em]
&\quad=\frac{\gamma(\gamma-\alpha-\beta)}{\gamma-\alpha{.}\gamma-\beta}
+\cfrac{\frac{\alpha\beta}{\gamma-\alpha{.}\gamma-\beta}}{1-\cfrac{\frac{\gamma-\alpha\ \gamma-\beta}{\gamma{.}\gamma+1}x}{1-\cfrac{\frac{\alpha+1\ \beta+1}{\gamma+1{.}\gamma+2}x}{1-{.}{.}}}}
\end{aligned}\]
\par\medskip\noindent{\small X1.}\hfill42\par
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{337}\ArithmeticHead{330}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{center}\bfseries REMARKS.\end{center}
\par\indent The notes collected here are scattered among astronomical calculations and expansions, with which, however, a direct connection is not always apparent. --- The function with which art. [1.] deals agrees, apart from the factor $\frac43$, with the function denoted in art. 90 of the \textit{Theoria motus} (1809) by $X$; see Werke VII (1906), S. 116, where the series and continued fraction expansions given here occur; cf. also the treatise \textit{circa seriem} (1812), Werke III, S. 137. The procedure by which the continued fraction is derived here from the series is the method of division dating back to \textsc{Lambert}*), and thus essentially the same as that employed in the general case in art. 12 of the treatise of 1812, Werke III, S. 134. The expansion given at the end of art. [1.] in powers of $\sin\frac12\varphi$ agrees with the series $R$ of art. [3.]; here we again see by the method of division:
\[Q-P=\alpha R,\quad R-Q=\beta S,\quad S-R=\gamma T,\quad T-S=\delta U,{.}{.}{.}\]
\noindent the continued fraction for $\frac\varphi{\cos\varphi}$ arise, where one must now set $s=\sin\varphi$. This continued fraction also appears in the treatise of 1812, Werke III, S. 137, Gleich. [35]. Of course, all the series occurring here are special cases of $F(\alpha,\beta,\gamma,x)$. The same applies to the series of art. [2.]; in the notation of the treatise of 1812, Werke III, S. 134, the first continued fraction of art. [2.] is:
\[\begin{aligned}
&G\left(\frac{12}2,2\ \frac{13}2,x^2\right),\\[.6em]
&\text{the second: }G\left(\frac{12}2,1,\frac{11}2,x^2\right),\\[.6em]
&\text{the third: }F\left(\frac{12}2,1,\frac{11}2,x^2\right);
\end{aligned}\]
\noindent cf. the expansions given in the Astronom. Jahrbuch for 1811, Werke VII (1906), S. 301, for $A$, and also Werke III, S. 209. With the aid of \textsc{Euler}'s treatise \textit{Specimen transformationis singularis serierum}, Nova Acta Acad. Petropol. \textbf{12} (1794) 1801, S. 58---70, \textsc{Gauss} also found the \textls[120]{general point of view}\linebreak for the special expansions of artt. [1.]---[3.]; from this treatise of \textsc{Euler}'s (\S\ 10, loc. cit. S. 61, 62) comes the »Theorem« of art. [4.]. The »Transformation« that follows, which in the notation of the treatise \textit{circa seriem}
\[\begin{aligned}
G(\alpha,\gamma-\beta,\gamma,x)&=\frac{\gamma(\gamma-\alpha-\beta)}{(\gamma-\alpha)(\gamma-\beta)}\\[.6em]
&\quad+\frac{\alpha\beta}{(\gamma-\alpha)(\gamma-\beta)}G(\gamma-\alpha,\beta,\gamma,x)
\end{aligned}\]
\noindent autet, is obtained from this theorem of \textsc{Euler}'s by using in addition the relation (see Werke III, S. 133, Gl. [19])
\begin{equation}
\begin{aligned}
F(\alpha,\beta+1,\gamma+1,x)&=F(\alpha,\beta,\gamma,x)\\[.6em]
&\quad+\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,{.}\,F(\alpha+1,\beta+1,\gamma+2,x),
\end{aligned}\tag*{($\ast$)}
\end{equation}
\noindent from which the continued fraction expansion for the quotient
\[G(\alpha,\beta,\gamma,x)=\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}\]
\par\Needspace{10\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) See J. H. \textsc{Lambert}, \textit{Mémoire sur quelques propriétés remarquables des quantités transcendantes circulaires et logarithmiques}, Histoire de l’Académie, Berlin (1761) 1768, Mémoires, S. 265; see especially S. 268. While \textsc{Lambert} undertakes an investigation of the convergence of the continued fractions for the special cases he considers, no such investigation is found in \textsc{Gauss}; cf. in this connection the remark on the treatise [III.] that follows farther below. It is also worth emphasizing that \textsc{Gauss} later made explicit reference to this treatise of \textsc{Lambert}'s; see the footnote in Werke X~2, S. 62.\par}
\clearpage\SourceLeaf{338}\ArithmeticHead{331}{R}{{\scriptsize REMARKS ON $F(\alpha,\beta,\gamma,x)$, SECTION I.}}
\noindent follows. \textsc{Gauss} thus knew, at the time when he carried out that »Transformation«, the relation ($\ast$) and with it the key to the whole theory of the series $F(\alpha,\beta,\gamma,x)$. This time can be determined with considerable accuracy. For on S. 43---45 of notebook 18, Bd, the investigation into the identity of the comet of 1772 with that of 1805 begins, the observations of the comet of 1772 being reduced and calculated anew there. \textsc{Gauss} reports on this calculation to \textsc{Olbers} on 3. January 1806; see \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 279. On the other hand, on S. 64ff. of the notebook there are reductions of observations of Pallas and Juno from February 1806. This fixes the date of the notes in artt. [1.]---[3.] and of the »Theorem« of [4.] at the beginning of the year 1806. But the »Transformation« also dates from the first third of this year, since the algebraic note on S. 147 of the notebook (printed above on S. 112, art. [3.]) dates, according to note Nr. 128 of the \textit{diary}, from the months of April---May 1806.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\bigskip\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\NoSourceHead\SourceLeaf{339}
\SourceGroup{II}
\begin{center}\large\bfseries [GENERAL CONSIDERATIONS ON THE SERIES $F(\alpha,\beta,\gamma,x)$.]\end{center}
\HistoricCitation{[From notebook 18, Bd, Mathematical Drafts, October 1805.]}
\NumberedItem{1}
\noindent{\small[S. 234]}\par
\par\indent Let
\[1+\frac{\alpha{.}\beta}{1{.}n}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}2{.}n{.}n+1}xx+{.}{.}{.}=\{\alpha,\beta,n\}=P\]
\begin{equation}
\{\alpha,\beta,n+1\}=\{\alpha,\beta,n\}-\frac{\alpha\beta x}{n{.}n+1}\{\alpha+1,\beta+1,n+2\},\tag*{1)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n\}=\{\alpha,\beta,n\}+\frac{\alpha x}{n}\{\alpha+1,\beta+1,n+1\},\tag*{2)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n+1\}=\{\alpha,\beta,n\}+\frac{\alpha(n-\beta)x}{n{.}n+1}\{\alpha+1,\beta+1,n+2\}.\tag*{3)}
\end{equation}
\noindent Thus
\begin{equation}
(n-\beta)\{\alpha,\beta,n+1\}+\beta\{\alpha,\beta+1,n+1\}=n\{\alpha,\beta,n\},\tag*{4)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n\}=\{\alpha+1,\beta,n\}+\frac{(\alpha-\beta)x}{n}\{\alpha+1,\beta+1,n+1\},\tag*{5)}
\end{equation}
\begin{equation}
\beta\{\alpha,\beta+1,n\}=\alpha\{\alpha+1,\beta,n\}-(\alpha-\beta)\{\alpha,\beta,n\}.\quad\text{good.}\tag*{6)}
\end{equation}
\NumberedItem{2}
\par\indent If in the d[ifferential] e[quation]
\[\begin{aligned}
&(x-xx)d^2P-(x-xx)\frac{dP\,d^2x}{dx}\\[.6em]
&\quad+\{\gamma-(\alpha+\beta+1)x\}\,dPdx-\alpha\beta Pdx^2\ [=0]
\end{aligned}\]
\noindent in place of $[x]$
\clearpage\SourceLeaf{340}\ArithmeticHead{333}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\[x=\frac{t}{t-1}\]
\noindent is subst[ituted], one obtains[*)
\[\begin{aligned}
&(1-t)(t-t^2)ddP+(1-t)(\gamma+(\alpha+\beta-1-\gamma)t)\,dPdt\\[.4em]
&\quad+\alpha\beta Pdt^2=0.
\end{aligned}\]
\noindent Further, one obtains for]
\[\begin{aligned}
x&=\frac{4t}{(1+t)^2},& dx&=\frac{4(1-t)dt}{(1+t)^3},\\[.7em]
ddx&=[-]\frac{8(2-t)dt^2}{(1+t)^4},& x-xx&=\frac{(1-t)^2[4t]}{(1+t)^4},
\end{aligned}\]
\[\begin{aligned}
&\frac{[4t](1-t)}{(1+t)^4}P''+\frac{[4t](4-2t)}{(1+t)^5}P'\\[.6em]
&\quad+\left\{\gamma-(\alpha+\beta+1)\frac{4t}{(1+t)^2}\right\}P'\frac4{(1+t)^3}
-\alpha\beta P\frac{16(1-t)}{(1+t)^6}\ [=0.]
\end{aligned}\]
\clearpage\NumberedItem{3}
\noindent{\small[S. 235]}\par
\[\frac{1+\frac{A{.}B+\beta}{1{.}C+\gamma}x+\frac{A{.}A+\alpha{.}B+\beta{.}B+2\beta}{1{.}2{.}C+\gamma{.}C+2\gamma}xx{.}{.}{.}}{1+\frac{A{.}B}{1{.}C}x+\frac{A{.}A+\alpha{.}B{.}B+\beta}{1{.}2{.}C{.}C+\gamma}xx{.}{.}{.}}\]
\[\begin{aligned}
&=\left\{\frac A\alpha,\ \frac B\beta,\ \frac C\gamma,\ \frac{\alpha\beta x}\gamma\right\}\ [=]\\[.8em]
&\quad\cfrac1{1-\cfrac{\frac{A{.}\beta C-\gamma B}{C{.}C+\gamma}x}{1-\cfrac{\frac{B+\beta{.}\alpha C+\alpha\gamma-A\gamma}{C+\gamma{.}C+2\gamma}x}{1-\cfrac{\frac{A+\alpha{.}\beta C+\beta\gamma-\gamma B}{C{.}C+\gamma}x}{\text{etc.}}}}}
\end{aligned}\]
\[C=1,\quad\gamma=0\]
\[\begin{aligned}
&\cfrac1{1-\cfrac{A\beta x}{1-\cfrac{(B+\beta)\alpha x}{1-\cfrac{(A+\alpha)\beta x}{1-\cfrac{(B+2\beta)\alpha x}{\begin{array}{@{}l@{}}{.}\\[-.5em]\kern.3em{.}\\[-.5em]\kern.6em{.}\\[-.5em]\kern.9em{.}\end{array}}}}}}\\[.8em]
&\quad=\frac{1+A(B+\beta)x+{.}{.}{.}}{1+ABx+{.}\quad{.}}
\end{aligned}\]
\[\operatorname{tang}[\varphi]=\cfrac\varphi{1-\cfrac{\frac{\varphi\varphi}3}{1-\cfrac{\frac{\varphi\varphi}{15}}{\text{etc.}}}}\]
\par\Needspace{5\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In the manuscript this transformation is not carried out in full; the result has therefore been supplied on the basis of Werke III, S. 218.]\par}
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{341}\ArithmeticHead{334}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{4}
\noindent{\small[S. 244]}\par
\[\begin{aligned}
\Pi\,0{,}2&=x\\
\Pi\,0{,}4&=y\\
\Pi\,0{,}6&=0{,}24\pi:y\sin72^0\\
\Pi\,0{,}8&=0{,}16\pi:x\sin36^0\\
\Pi\,9&=10{.}189{.}192\\
\Pi\,9{,}2&=x{.}1066{.}1023{.}966{.}768:10^9\\
\Pi\,9{,}4&=y{.}192^3{.}329{.}561{.}777\\
\Pi\,9{,}6&=\pi{.}96^4{.}462{.}988{.}989:y\sin72^0\\
\Pi\,9{,}8&=\pi{.}672^3{.}528{.}493{.}494:x\sin36^0\\
\Pi\,10{,}0&=100{.}189{.}192.
\end{aligned}\]
\par\indent [The logarithms are calculated to 12 decimal places using the values:]
\[\begin{aligned}
[\log_{10}]\,x\;&{.}\;{.}\;{.}\;9{,}962922504818,\\
{}[\log_{10}]\,y\;&{.}\;{.}\;{.}\;9{,}948052773504,
\end{aligned}\]
\noindent [which, however (cf. Werke III, S. 161), are incorrect from the 9th digit onward.]
\par\indent Now we find
\[\begin{aligned}
F(-\tfrac15,-\tfrac15,10,1)&=1{,}0041288636
=\frac{\Pi9{.}\Pi9{,}4}{\Pi9{,}2{.}\Pi9{,}2}\\[.8em]
F(-\tfrac15,-\tfrac15,10\tfrac15,1)&=1{,}0040454154
=\frac{\Pi9{,}2{.}\Pi9{,}6}{\Pi9{,}4{.}\Pi9{,}4}\\[.8em]
F(\tfrac15,\tfrac15,11,1)&=1{,}0038882487
=\left[\frac{\Pi10{.}\Pi9{,}6}{\Pi9{,}8{.}\Pi9{,}8}\right].
\end{aligned}\]
\begin{center}\rule{.22\linewidth}{.4pt}\end{center}
\[\begin{aligned}
\Lambda z&=\log1+\log2+\log3+{.}{.}{.}+\log k+z\log k\\
&\quad-\log(z+1)-\log(z+2)-{.}{.}{.}-\log(z+k)\\[.8em]
\Lambda'z&=-\frac1{z+1}-\frac1{z+2}-\frac1{z+3}-{.}{.}{.}-\frac1{z+k}+\log k\\[.8em]
\Lambda''z&=\frac1{(z+1)^2}+\frac1{(z+2)^2}+\frac1{(z+3)^2}+\text{etc.}\\[.8em]
\Lambda'''z&=-\frac2{(z+1)^3}-\frac2{(z+2)^3}-\frac2{(z+3)^3}-{.}{.}{.}
\end{aligned}\]
\begin{center}etc.\end{center}
\clearpage\SourceLeaf{342}\ArithmeticHead{335}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\[\begin{aligned}
\Lambda(z+\omega)&=\Lambda z+\omega\left(1+\frac12+\frac13+\text{etc.}+\frac1z-0{,}[57721\;{.}\;{.}\;{.}]\right)\\[.8em]
&\quad+\frac12\omega\omega\left(\frac1{(z+1)^2}+\frac1{(z+2)^2}+\frac1{(z+3)^2}+\text{etc.}\right)\\[.8em]
&\quad-\frac13\omega^3\left(\frac1{(z+1)^3}+\frac1{(z+2)^3}+\frac1{(z+3)^3}+\text{etc.}\right)\\[.8em]
&\quad+\frac14\omega^4\left(\frac1{z+1)^4}+\frac1{(z+2)^4}+\frac1{(z+3)^4}+\text{etc.}\right)
\end{aligned}\]
\[ {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.} \]
\noindent [On S. 245 there follows a table of the values of $\log_{10}\Pi z$ for values of $z$ from $9{,}20$ to $10{,}20$, in steps of $0{,}02$; the table has been calculated to 10 decimal places, but using the inaccurate values of $\log x$ and $\log y$.]
\clearpage
\endgroup

\begingroup
\clearpage\ArithmeticHead{335}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\NumberedItem{5}
\noindent{\small[S. 246]}\par
\begin{center}\textls[120]{Calculation of} $\displaystyle\log\varpi\left[=\log_{10}\int_0^1\frac{dx}{\surd(1-x^4)}\right]$\end{center}
\[\begin{aligned}
[\varpi=]\;&1{,}31102877714605987\\
{}[3\varpi=]\;&3{,}93308633143817961
\end{aligned}\]
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{r}
983\,271\,582\,859\,544\,902\\
15\,732\,345\,325\,752\,718\\
983\,271\,582\,859\,545\\ \hline
999\,987\,199\,768\,157\,165\\
9\,999\,871\,997\,682\\
2\,999\,961\,599\,305\\ \hline
1{,}000\,000\,199\,601\,754\,152
\end{array}\]
\clearpage
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{@{}r@{\;}r@{\qquad}r@{}}
[2\log_{10}e=0{,}]&86\,858\,896\,380\,650\,365&\\
&173\,717\,792\,761\,301&\\ \cline{2-2}
&86\,685\,178\,587\,889\,064&\\
&760\,015\,343\,33\phantom{0}&\\
&1\,737\,177\,927&\\
&65\,144\phantom{000}&\\
&869\phantom{000}&866\,859\,404\,064\\ \cline{2-2}
&86\,685\,940\,406\,423\phantom{000}&1\,733\,718\,808\\ \cline{3-3}
&8\,651\,333\phantom{000}&865\,125\,685\,256\\ \cline{2-2}
&[86\,685\,931\,755\,090]\phantom{000}&758\phantom{000}\\ \cline{3-3}
&&[865\,133\,26]\phantom{000}
\end{array}\]
\clearpage\SourceLeaf{343}\ArithmeticHead{336}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{@{}r@{\;}rrrr@{}}
339\;{.}\;{.}\;{.}&2{,}53019&96982&03082&16009\\
{}[225]\;{.}\;{.}\;{.}&2{,}35218&25181&11362&48416\\ \cline{2-5}
&4{,}88238&22163&14444&64425\\
&0&56457&91567&17660\\ \cline{2-5}
&88238&78621&06011&82085\\
&&866&85931&75509\\ \cline{2-5}
\log\varpi=&0{,}11761&22245&79919&93424\\
\multicolumn{4}{@{}l}{\text{a precise calculation gave}}&94762
\end{array}\]
\begin{center}\rule{.22\linewidth}{.4pt}\end{center}
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{@{}r@{\quad}rrrrrr@{}}
\varpi\;{.}\;{.}\;{.}&0{,}11761&22245&79919&94586&18858&564\\
\surd\pi\;{.}\;{.}\;{.}&0{,}24857&49363&47066&92717&56368&\\[1em]
\pi^{\frac14}\varpi^{\frac12}&0{,}18309&35804&63493&43651&87610&\\
\overset{\scriptscriptstyle4}{\surd}8&0{,}22577&24967&47985&89641&03042&\\ \cline{2-6}
\Pi\,0{,}25&9{,}95732&10837&15507&54010&84568&\\[.5em]
\left[\frac{\surd\pi}{\varpi}\right]&0{,}13096&27117&67146&98131&37517&\\[.5em] \cline{2-6}
\Pi-0{,}25&0{,}08828&37954&82654&52142&22085&\\
0{,}75&9{,}87506&12633&91700&04686&75501&\\ \cline{2-6}
\Pi\,0{,}75&9{,}96334&50588&74354&56828&97586&
\end{array}\]
\[ {.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.} \]
\noindent [There follows, by repeated application of the same procedure, the calculation of the logarithms of $\Pi\,1{,}75$, $\Pi\,2{,}75$, $ {.}\;{.}\;{.}\;\Pi\,11{,}75$ to 20 decimal places each. Then, starting from $\Pi\frac14$, the calculation of the logarithms of $\Pi\,1{,}25$, $\Pi\,2{,}25$, $ {.}\;{.}\;{.}\;\Pi\,12{,}25$.]
\par\bigskip\noindent{\small[S. 247]}\par
\[\Pi\,7{,}5=\frac{1001{.}8100}{1024}\,\surd\pi\]
\[\GaussNewcommand{\arraystretch}{1.25}\begin{array}{@{}r@{\quad}rrrr@{}}
\frac{1001}{1024}&9{,}99013&41208&39506&68853\\[.5em]
{}[8100]&3{,}90848&50188&78649&74918\\ \cline{2-5}
&3{,}89861&91397&18156&43771\\
{}[\surd\pi]&0{,}24857&49363&47066&92718\\ \cline{2-5}
\Pi\,7{,}5&4{,}14719&40760&65223&36489
\end{array}\]
\clearpage\SourceLeaf{344}\ArithmeticHead{337}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\noindent [There follows the calculation of the logarithms of $\Pi\,8{,}5$, $\Pi\,9{,}5$, $\Pi\,10{,}5$, $\Pi\,11{,}5$, then of $\Pi\,8{,}25$ through $\Pi\,13{,}00$, in steps of $0{,}25$, all to 20 decimal places.]
\endgroup

\begingroup
\ArithmeticHead{337}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\begin{center}\bfseries REMARKS.\end{center}
\par\indent The notes reproduced in artt. [1.]---[3] follow, in notebook 18, Bd, immediately after the treatise printed in Werke III, S. 446---460, which fills pages 221---233 of the notebook.
According to Nr. 140 of the \textit{diary}, this treatise is to be dated to June 1809; also in agreement with this is the remark at the end of S. 220 of the notebook (cf. the remark by \textsc{Schering}, Werke III, S. 494): »Completed on 28. April 1809.«
\par\indent Our artt. [1.]---[3.] were thus written down around the middle of 1809. --- Equations 1), 2), 3) of art. [1.] are relations between \textls[120]{contiguous series}*) and correspond to equations [16], [17], [19] of the treatise \textit{circa seriem}, Werke III, S. 133.
The differential equation given in art. [2.] already appears on S. 46, 47 of Scheda Am, begun in 1803, where the general series with $\alpha,\beta,\gamma$ also occurs; the two transformations carried out in art. [2.] are also printed from the posthumous papers in Werke III, S. 217 and 224, respectively.
The purpose of the generalization introduced in art. [4.] is evident from the example $C=1$, $\gamma=0$.
The following is to be noted concerning the numerical data in artt. [4.] and [5.], which probably also date from 1809. The first equations of art. [4.] for $\Pi\,0{,}6$ and $\Pi\,0{,}8$ have the formula
\[\Pi z\,{.}\,\Pi(1-z)=\frac{z(1-z)\pi}{\sin z\pi},\]
\noindent from Werke III, S. 148, as their basis.
The quantity denoted by $\Lambda z$ is the logarithm of the function defined in art. 18. of the treatise \textit{circa seriem}, Werke III, S. 144, equation [38], namely $\Pi(k,z)$.
For the the formula for $\Lambda(z+\omega)$, one should compare equation [60] of the same treatise, loc. cit. S. 153; the coefficient of $\omega$ on the right-hand side of our formula is, according to equation [67], Werke III, S. 154, nothing other than $\Psi z$; the number whose mantissa is not given in the manuscript is meant to be the \textsc{Euler-Mascheroni} constant.
In art. [5.] $\varpi$ denotes half the quantity denoted in the same way in the works on lemniscatic functions; the numerical value given for it is \textsc{Stirling}'s, cf. above S. 145; the value given in Werke III, S. 414 (taken from Scheda Aa, S. 3) differs from the value of $\log_{10}\varpi$ calculated here, beginning at the 9th decimal place.
In the calculation of $\log_{10}\Pi\frac14$, the formula
\[\Pi\frac14=\sqrt[4]{\frac18\pi\varpi^2},\]
\noindent and in that of $\log_{10}\Pi(-\frac14)$, the formula
\[\Pi(-\frac14)=\Pi\frac14\mathbin{\cdot}\frac{\surd\pi}{\varpi}\]
\noindent are used; cf. Werke III, S. 150. The values of $\log_{10}\Pi\frac14$ and $\log_{10}\Pi\frac34$ are also given to 20 decimal places in the table in Werke III, S. 161.
In each subsequent case the formula
\[\Pi(z+n)=\Pi z\,{.}\,(z+1)(z+2){.}{.}{.}(z+n)\]
\noindent from Werke III, S. 146, Gl. 45 is applied.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\Needspace{6\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) This German rendering of \textls[120]{contiguous series} is proposed by \textsc{Gauss} himself in the notice of the treatise \textit{circa seriem}, see Werke III, S. 199.\par}
\ClosingRule
\par\bigskip\noindent{\small\tikz[baseline=0pt,x=1em,y=1em]{\draw[line width=.45pt] (0,.75)--(.5,0); \draw[line width=.45pt] (.25,.375)--(0,0);}\,1.}\hfill 43
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\NoSourceHead\SourceLeaf{345}
\SourceGroup{III}
\begin{center}\large\bfseries SOME REMARKS ON THE INFINITE SERIES\end{center}
\[\begin{aligned}
&1+\frac{\alpha{.}\beta}{1{.}\gamma}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}2{.}\gamma{.}\gamma+1}xx\\[.5em]
&\quad+\frac{\alpha{.}\alpha+1{.}\alpha+2{.}\beta{.}\beta+1{.}\beta+2}{1{.}2{.}3{.}\gamma{.}\gamma+1{.}\gamma+2}x^3{.}{.}{.}{.}
\end{aligned}\]
\HistoricCitation{[From Notebook 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik,\\Begun in May 1809.]}
\NumberedItem{1}
\noindent{\small[S. 36]}\par
\par\indent We denote the value of this series, which always converges when $x$ is less than 1, by the symbol $F(\alpha,\beta,\gamma)$, and its derivative, or $\frac{dF(\alpha,\beta,\gamma)}{dx}$, by $F'(\alpha,\beta,\gamma)$. Thus we have at once
\begin{equation}
F'(\alpha,\beta,\gamma)=\frac{\alpha\beta}{\gamma}F(\alpha+1,\beta+1,\gamma+1).\tag*{(1)}
\end{equation}
\par\indent The ratio of the coefficients of $x^r$ in the three functions
\[F(\alpha,\beta,\gamma),\quad xF'(\alpha,\beta,\gamma),\quad F(\alpha+1,\beta,\gamma)\]
\noindent is evidently
\[1,\qquad r,\qquad \frac{\alpha+r}{\alpha}\mathpunct{\raisebox{.45ex}{.}}\]
\noindent From this we conclude
\begin{equation}
F(\alpha+1,\beta,\gamma)=F(\alpha,\beta,\gamma)+\frac{x}{\alpha}F'(\alpha,\beta,\gamma)\tag*{(2)}
\end{equation}
\noindent and in a similar manner
\begin{equation}
F(\alpha,\beta+1,\gamma)=F(\alpha,\beta,\gamma)+\frac{x}{\beta}F'(\alpha,\beta,\gamma).\tag*{(3)}
\end{equation}
\clearpage\SourceLeaf{346}\ArithmeticHead{339}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\noindent On the other hand, the coefficients of the same power of $x$ in $F'(\alpha,\beta,\gamma)$ and $F'(\alpha+1,\beta,\gamma)$ will in turn be proportional to
\[\frac{\alpha+r{.}\beta+r}{\gamma+r}\quad\text{und}\quad\frac{(\alpha+r+1)(\alpha+r)(\beta+r)}{\alpha(\gamma+r)}\]
\noindent and that in $xF'(\alpha+1,\beta,\gamma)$ to $\frac{(\alpha+r)r}{\alpha}$. The coefficient in
\[(1-x)F'(\alpha+1,\beta,\gamma)\]
\noindent is thus proportional to
\[\frac{(\alpha+r)(\alpha\beta+\beta+(\alpha+\beta-\gamma+1)r)}{\alpha(\gamma+r)},\]
\noindent consequently that in
\[(\alpha+1-\gamma)F'(\alpha,\beta,\gamma)-\alpha(1-x)F'(\alpha+1,\beta,\gamma)\]
\noindent is proportional to $-\beta(\alpha+r)$. Thus we have
\par\smallskip\noindent{\small[S. 37]}\par
\begin{equation}
F'(\alpha+1,\beta,\gamma)=\frac{\beta}{1-x}F(\alpha,\beta,\gamma)+\frac{\alpha-\gamma+1+\beta x}{\alpha(1-x)}F'(\alpha,\beta,\gamma)\tag*{(4)}
\end{equation}
\noindent and it is likewise evident that
\begin{equation}
F'(\alpha,\beta+1,\gamma)=\frac{\alpha}{1-x}F(\alpha,\beta,\gamma)+\frac{\beta-\gamma+1+\alpha x}{\beta(1-x)}F'(\alpha,\beta,\gamma).\tag*{(5)}
\end{equation}
\noindent By combining (2) and (4) we further conclude
\begin{equation}
F(\alpha-1,\beta,\gamma)=\frac{\alpha-\gamma+\beta x}{\alpha-\gamma}F(\alpha,\beta,\gamma)-\frac{x-xx}{\alpha-\gamma}F'(\alpha,\beta,\gamma)\tag*{(6)}
\end{equation}
\noindent and likewise
\begin{equation}
F(\alpha,\beta-1,\gamma)=\frac{\beta-\gamma+\alpha x}{\beta-\gamma}F(\alpha,\beta,\gamma)-\frac{x-xx}{\beta-\gamma}F'(\alpha,\beta,\gamma),\tag*{(7)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta,\gamma)=-\frac{(\alpha-1)\beta}{\alpha-\gamma}F(\alpha,\beta,\gamma)+\frac{(\alpha-1)(1-x)}{\alpha-\gamma}F'(\alpha,\beta,\gamma),\tag*{(8)}
\end{equation}
\begin{equation}
F'(\alpha,\beta-1,\gamma)=-\frac{(\beta-1)\alpha}{\beta-\gamma}F(\alpha,\beta,\gamma)+\frac{(\beta-1)(1-x)}{\beta-\gamma}F'(\alpha,\beta,\gamma).\tag*{(9)}
\end{equation}
\par\indent It is clear from this that, in general, from $F(\alpha,\beta,\gamma)$ and $F'(\alpha,\beta,\gamma)$
\[F(\alpha+k,\beta+l,\gamma)\quad\text{und}\quad F'(\alpha+k,\beta+l,\gamma)\]
\noindent can be derived by rational operations for any integer values of $k$ and $l$, whether they are positive or negative.
\par\bigskip\noindent\hfill 43\textsuperscript{*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{347}\ArithmeticHead{340}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{2}
\par\indent The coefficient of $x^r$ in $F(\alpha,\beta,\gamma-1)$ is proportional to $\frac{\gamma-1+r}{\gamma-1}$, so that
\begin{equation}
F(\alpha,\beta,\gamma-1)=F(\alpha,\beta,\gamma)+\frac{x}{\gamma-1}F'(\alpha,\beta,\gamma).\tag*{(10)}
\end{equation}
\noindent Finally, the coefficients in $xF'(\alpha,\beta,\gamma-1)$ and $F'(\alpha,\beta,\gamma-1)$ are proportional to the numbers
\[\frac{r(\gamma-1+r)}{\gamma-1}\quad\text{und}\quad\frac{(\alpha+r)(\beta+r)}{\gamma-1},\]
\noindent consequently the coefficient in $(1-x)F'(\alpha,\beta,\gamma-1)$ is proportional to
\[\frac{\alpha\beta+(\alpha+\beta+1-\gamma)r}{\gamma-1},\]
\noindent thus
\begin{equation}
F'(\alpha,\beta,\gamma-1)=\frac{\alpha\beta}{(\gamma-1)(1-x)}F(\alpha,\beta,\gamma)+\frac{(\alpha+\beta+1-\gamma)x}{(\gamma-1)(1-x)}F'(\alpha,\beta,\gamma).\tag*{(11)}
\end{equation}
\noindent Finally, it follows from the combination of equations (10) and (11) that
\begin{equation}
F(\alpha,\beta,\gamma+1)=-\frac{(\alpha+\beta-\gamma)\gamma}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(12)}
\end{equation}
\begin{equation}
F'(\alpha,\beta,\gamma+1)=\frac{\alpha\beta\gamma}{(\alpha-\gamma)(\beta-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma\gamma(1-x)}{(\alpha-\gamma)(\beta-\gamma)x}F'(\alpha,\beta,\gamma).\tag*{(13)}
\end{equation}
\par\smallskip\noindent{\small[S. 38]}\par
\par\indent Thus one sees that from $F(\alpha,\beta,\gamma)$ and $F'(\alpha,\beta,\gamma)$ one can now in general derive $F(\alpha',\beta',\gamma')$ and $F'(\alpha',\beta',\gamma')$ by rational operations if
\[\alpha'-\alpha,\quad\beta'-\beta,\quad\gamma'-\gamma\]
\noindent are integers.
\par\indent The following table presents the relations between the coefficients as used in the derivation of these theorems:
\clearpage\SourceLeaf{348}\ArithmeticHead{341}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begingroup\GaussNewcommand{\arraystretch}{1.45}
\[\begin{array}{@{}l|c|c@{}}
\hline\hline
&\multicolumn{2}{c}{\text{Coefficient of}}\\\cline{2-3}
\text{In}&x^{r-1}&x^r\\\hline\hline
F(\alpha,\beta,\gamma)&&C\\[.7em]
F'(\alpha,\beta,\gamma)&Cr&\dfrac{C(r+\alpha)(r+\beta)}{r+\gamma}\\[.9em]
F(\alpha+1,\beta,\gamma)&&\dfrac{C(r+\alpha)}{\alpha}\\[.9em]
F'(\alpha+1,\beta,\gamma)&\dfrac{Cr(r+\alpha)}{\alpha}&\dfrac{Cr+\alpha)(r+\alpha+1)(r+\beta)}{\alpha(r+\gamma)}\\[.9em]
F(\alpha,\beta,\gamma-1)&&\dfrac{C(r+\gamma-1)}{\gamma-1}\\[.9em]
F'(\alpha,\beta,\gamma-1)&\dfrac{Cr(r+\gamma-1)}{\gamma-1}&\dfrac{C(r+\alpha)(r+\beta)}{\gamma-1}
\end{array}\]
\endgroup
\par\indent By combining the preceding formulas or, if one prefers, in a manner similar to that in which these were found, one also obtains the following:
\begin{equation}
F(\alpha+1,\beta,\gamma+1)=-\frac{\gamma}{\beta-\gamma}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{\alpha(\beta-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(14)}
\end{equation}
\begin{equation}
F(\alpha,\beta+1,\gamma+1)=-\frac{\gamma}{\alpha-\gamma}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{\beta(\alpha-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(15)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta,\gamma+1)=\frac{\beta\gamma}{(\beta-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-\beta x)}{\alpha(\beta-\gamma)x}F'(\alpha,\beta,\gamma),\tag*{(16)}
\end{equation}
\par\smallskip\noindent{\small[S. 39]}\par
\begin{equation}
F'(\alpha,\beta+1,\gamma+1)=\frac{\alpha\gamma}{(\alpha-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-\alpha x)}{\beta(\alpha-\gamma)x}F'(\alpha,\beta,\gamma),\tag*{(17)}
\end{equation}
\begin{equation}
F(\alpha-1,\beta,\gamma-1)=\frac{\gamma-1-\beta x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x-xx}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(18)}
\end{equation}
\begin{equation}
F(\alpha,\beta-1,\gamma-1)=\frac{\gamma-1-\alpha x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x-xx}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(19)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta,\gamma-1)=\frac{(\alpha-1)\beta}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{(\alpha-1)x}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(20)}
\end{equation}
\begin{equation}
F'(\alpha,\beta-1,\gamma-1)=\frac{\alpha(\beta-1)}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{(\beta-1)x}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(21)}
\end{equation}
\begin{equation}
F(\alpha+1,\beta+1,\gamma)=\left[\frac{1}{1-x}F(\alpha,\beta,\gamma)+\frac{x(\alpha+\beta-\gamma+1)}{\alpha\beta(1-x)}F'(\alpha,\beta,\gamma)\right],\tag*{(22)}
\end{equation}
\begin{equation}
\begin{aligned}
&F'(\alpha+1,\beta+1,\gamma)=\Biggl[\frac{\beta+\alpha-\gamma+2}{(1-x)^2}F(\alpha,\beta,\gamma)\\[.7em]
&\quad+\frac{\alpha\beta(1-x)+(\alpha+\beta-\gamma+1)(\gamma+1-(\alpha+\beta+1)x)}{\alpha\beta(1-x)^2}F'(\alpha,\beta,\gamma)\Biggr].
\end{aligned}\tag*{(23)}
\end{equation}
\clearpage\SourceLeaf{349}\ArithmeticHead{342}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{equation}
\begin{aligned}
&F(\alpha-1,\beta-1,\gamma)=\Biggl[\\[.5em]
&\quad\frac{(\alpha-\gamma)(\beta-\gamma)+(\alpha(\alpha-\gamma)+(\beta+\alpha-\gamma)(\beta-1))x}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)\\[.7em]
&\quad-\frac{x(1-x)(\alpha+\beta-\gamma-1)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma)\Biggr],
\end{aligned}\tag*{(24)}
\end{equation}
\begin{equation}
\begin{aligned}
&F'(\alpha-1,\beta-1,\gamma)=\Biggl[\frac{(\gamma-\alpha-\beta)(\alpha-1)(\beta-1)}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)\\[.7em]
&\quad+\frac{(\alpha-1)(\beta-1)(1-x)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma)\Biggr],
\end{aligned}\tag*{(25)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta+1,\gamma+1)=\frac{\gamma}{\alpha\beta}F'(\alpha,\beta,\gamma),\tag*{(26)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta+1,\gamma+1)=\frac{\gamma}{x-xx}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-(\alpha+\beta+1)x)}{\alpha\beta(x-xx)}F'(\alpha,\beta,\gamma),\tag*{(27)}
\end{equation}
\begin{equation}
F(\alpha-1,\beta-1,\gamma-1)=\left[\frac{\gamma-1-(\alpha+\beta-1)x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x(1-x)}{\gamma-1}F'(\alpha,\beta,\gamma)\right],\tag*{(28)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta-1,\gamma-1)=\frac{(\alpha-1)(\beta-1)}{\gamma-1}F(\alpha,\beta,\gamma).{}^{\text{*)}}\tag*{(29)}
\end{equation}
\par\Needspace{4\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) \textit{The foregoing published in Comment. Recent. Soc. Gott. T. II} [, Werke III, S. 123].\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{342}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{3}
\par\indent From the combination of equations (1) and (27) it now follows readily, if one denotes the second derivative by $F''(\alpha,\beta,\gamma)$
\begin{equation}
\alpha\beta F(\alpha,\beta,\gamma)-(\gamma-(\alpha+\beta+1)x)F'(\alpha,\beta,\gamma)-(x-xx)F''(\alpha,\beta,\gamma)=0.\tag*{(30)}
\end{equation}
\par\indent Let $P$ be the value of $F(\alpha,\beta,\gamma)$ and $Q$ the value of the same function when, in place of $x$, one puts $1-x$. One then has:
\[\begin{aligned}
\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.7em]
\alpha\beta Q-(\alpha+\beta+1-\gamma-(\alpha+\beta+1)x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0,
\end{aligned}\]
\noindent thus, for the case in which $2\gamma=\alpha+\beta+1$, which deserves special attention,
\par\smallskip\noindent{\small[S. 40]}\par
\[\begin{aligned}
\alpha\beta P-\gamma(1-2x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.7em]
\alpha\beta Q-\gamma(1-2x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0.
\end{aligned}\]
\noindent From this it follows
\clearpage\SourceLeaf{350}\ArithmeticHead{343}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[-\frac{\gamma(1-2x)dx}{x-xx}=\frac{Qd^2P-Pd^2Q}{QdP-PdQ},\]
\noindent thus
\begin{equation}
Q\frac{dP}{dx}-P\frac{dQ}{dx}=A(x-xx)^{-\gamma},\tag*{(31)}
\end{equation}
\noindent where $A$ is a constant for whose value, further on, the expression
\[\frac{\alpha{.}\beta{.}\alpha+1{.}\beta+1{.}\alpha+2{.}\beta+2}{\gamma{.}\gamma{.}\gamma+1{.}\gamma+1{.}\gamma+2}\mathpunct{\raisebox{.4ex}{.\,.\,.}}\]
\noindent is obtained. Thus, e.\,g., for $\alpha=\frac12$, $\beta=\frac12$, $\gamma=1$
\[A=\frac14\cdot\frac98\cdot\frac{25}{24}\cdot\frac{49}{48}\mathpunct{\raisebox{.4ex}{.\,.\,.}}=\frac1\pi\mathpunct{\raisebox{.35ex}{.}}\]
\noindent This constant can also have, in general,
\[\begin{aligned}
&\frac{\alpha\beta}{\gamma}\Biggl(1+\frac{\gamma-\alpha{.}\gamma-\beta}{1{.}\gamma+1}\\[.7em]
&\qquad+\frac{\gamma-\alpha{.}\gamma+1-\alpha{.}\gamma-\beta{.}\gamma+1-\beta}{1{.}2{.}\gamma+1{.}\gamma+2}+\text{etc.}\Biggr)
\end{aligned}\]
\noindent as its representation.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{343}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{4}
We find one of the most remarkable relations in the following way: If one puts
\[P=P'(1-x)^\mu,\]
\noindent then the differential equation becomes
\[
\begin{aligned}
&\left(\alpha\beta+\frac{\mu(\gamma-(\alpha+\beta+\mu)x)}{1-x}\right)P'\\
&\quad -(\gamma-(\alpha+\beta+2\mu+1)x)\frac{dP'}{dx}-(x-xx)\frac{d^2P'}{dx^2}=0.
\end{aligned}
\]
\noindent If one puts $\mu=\gamma-\alpha-\beta$, then this equation becomes
\[
\begin{aligned}
&(\gamma-\alpha)(\gamma-\beta)P'-(\gamma-(2\gamma-\alpha-\beta+1)x)\frac{dP'}{dx}\\
&\quad -(x-xx)\frac{d^2P'}{dx^2}=0,
\end{aligned}
\]
\noindent from which it readily follows
\[P'=F(\gamma-\alpha,\gamma-\beta,\gamma),\]
\noindent thus
\begin{equation}
F(\alpha,\beta,\gamma)=(1-x)^{-\alpha-\beta+\gamma}F(\gamma-\alpha,\gamma-\beta,\gamma).
\tag*{(32)}
\end{equation}
\clearpage\SourceLeaf{351}\ArithmeticHead{344}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
The following relations are useful for transforming our functions or their ratios into continued fractions:
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=-\frac{\alpha\beta x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(33)}
\end{equation}
\begin{equation}
F(\alpha,\beta+1,\gamma)-F(\alpha,\beta,\gamma)=\frac{\alpha x}{\gamma}F(\alpha+1,\beta+1,\gamma+1),
\tag*{(34)}
\end{equation}
\begin{equation}
F(\alpha+1,\beta,\gamma)-F(\alpha,\beta,\gamma)=\frac{\beta x}{\gamma}F(\alpha+1,\beta+1,\gamma+1),\text{[*)]}
\tag*{(35)}
\end{equation}
\noindent {\small [S. 41]}
\begin{equation}
\begin{aligned}
&F(\alpha,\beta+1,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{\alpha(\gamma-\beta)x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(36)}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha+1,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{\beta(\gamma-\alpha)x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(37)}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha-1,\beta+1,\gamma)-F(\alpha+1,\beta-1,\gamma)\\
&\quad=\frac{(\alpha-\beta)x}{\gamma}F(\alpha+1,\beta+1,\gamma+1).
\end{aligned}\tag*{(38)}
\end{equation}

From the combination of (36) and (37) it follows
\begin{equation}
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}
=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\alpha(\gamma-\beta)x}{\gamma{.}\gamma+1}}
 {1-\cfrac[l]{\dfrac{(\beta+1)(\gamma+1-\alpha)x}{\gamma+1{.}\gamma+2}}
 {1-\cfrac[l]{\dfrac{(\alpha+1)(\gamma+1-\beta)x}{\gamma+2{.}\gamma+3}}
 {1-\cfrac[l]{\dfrac{(\beta+2)(\gamma+2-\alpha)x}{\gamma+3{.}\gamma+4}}
 {1-\mathrm{etc.}}}}}}
\tag*{(39)}
\end{equation}
\begin{equation}
\frac{F(\alpha+1,\beta,\gamma)}{F(\alpha,\beta,\gamma)}
=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\beta x}{\gamma}}
 {1-\cfrac[l]{\dfrac{(\alpha+1)(\gamma-\beta)x}{\gamma{.}\gamma+1}}
 {1-\cfrac[l]{\dfrac{(\beta+1)(\gamma-\alpha)x}{\gamma+1{.}\gamma+2}}
 {1-\underset{\mathrm{etc.}}{\dfrac{(\alpha+2)(\gamma+1-\beta)x}{\gamma+2{.}\gamma+3}}}}}}
\tag*{(40)}
\end{equation}
\noindent Thus for $\alpha=0$
\par\medskip\hrule\smallskip
{\small\noindent [*) Between equations (35) and (36) \textsc{Gauss} later wrote the equation:]
\[
\begin{aligned}
&F(\alpha-1,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{(\alpha-\beta-1)x}{\gamma}F(\alpha,\beta+1,\gamma+1).
\end{aligned}
\]
}
\clearpage\SourceLeaf{352}\ArithmeticHead{345}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begin{equation}
\begin{aligned}
&1+\frac{\beta}{\gamma}x+\frac{\beta{.}\beta+1}{\gamma{.}\gamma+1}xx
 +\frac{\beta{.}\beta+1{.}\beta+2}{\gamma{.}\gamma+1{.}\gamma+2}x^3+\mathrm{etc.}\\[1.2ex]
&\quad=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\beta}{\gamma}x}
 {1-\cfrac[l]{\dfrac{2(\gamma-\beta)}{\gamma{.}\gamma+1}x}
 {1-\cfrac[l]{\dfrac{(\beta+1)\gamma}{\gamma+1{.}\gamma+2}x}
 {1-\dfrac{3(\gamma+1-\beta)}{\gamma+2{.}\gamma+3}x\ \mathrm{etc.}}}}}
\end{aligned}\tag*{(41)}
\end{equation}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{345}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{5}
\noindent {\small [S. 42]}\par
With the aid of the foregoing one now also has at once what is needed to determine the coefficients of the series into which
\[\frac{1}{\surd(aa+a'a'-2aa'\cos\varphi)}\]
\noindent is expanded. If one writes this series as
\[T=A^0+2A'\cos\varphi+2A''\cos2\varphi+2A'''\cos3\varphi\ \text{u.s.w.},\]
\noindent then, writing $f$ in place of $\frac{a}{a'}$ and $r$[*)] in place of $\cos\varphi+i\sin\varphi$,
\[\frac{1}{a'}(1-fr)^{-\frac12}(1-fr^{-1})^{-\frac12}=T,\]
\noindent thus
\[
\begin{aligned}
a'A^0={}&1+\frac{1{.}1}{2{.}2}ff+\frac{1{.}1{.}3{.}3}{2{.}2{.}4{.}4}f^4
 +\frac{1{.}1{.}3{.}3{.}5{.}5}{2{.}2{.}4{.}4{.}6{.}6}f^6\,{.}\,{.}\,{.}\\
={}&F\left(\frac12,\frac12,1,f^2\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A'={}&\frac12 f\Bigl(1+\frac{1{.}3}{2{.}4}ff+\frac{1{.}3{.}3{.}5}{2{.}4{.}4{.}6}f^4\\
&\qquad+\frac{1{.}3{.}3{.}5{.}5{.}7}{2{.}4{.}4{.}6{.}6{.}8}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac12 f{.}F\left(\frac12,\frac32,2,f^2\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A''={}&\frac12{.}\frac34 ff\Bigl(1+\frac{1{.}5}{2{.}6}ff+\frac{1{.}5{.}3{.}7}{2{.}6{.}4{.}8}f^4\\
&\qquad+\frac{1{.}5{.}3{.}7{.}5{.}9}{2{.}6{.}4{.}8{.}6{.}10}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac{1{.}3}{2{.}4}ff{.}F\left(\frac12,\frac52,3,ff\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A'''={}&\frac{1{.}3{.}5}{2{.}4{.}6}f^3\Bigl(1+\frac{1{.}7}{2{.}8}ff+\frac{1{.}7{.}3{.}9}{2{.}8{.}4{.}10}f^4\\
&\qquad+\frac{1{.}7{.}3{.}9{.}5{.}11}{2{.}8{.}4{.}10{.}6{.}12}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac{1{.}3{.}5}{2{.}4{.}6}f^3{.}F\left(\frac12,\frac72,4,ff\right)
\end{aligned}
\]
\centerline{u.s.w.}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) In place of $r$ the manuscript has $\rho$.]}
\par\medskip\noindent X 1.\hfill 44
\clearpage\SourceLeaf{353}\ArithmeticHead{346}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
Combining equations (15) and (19) gives
\[
\begin{aligned}
&\beta(\alpha-\gamma)xF(\alpha,\beta+1,\gamma+1)\\
&\quad-\gamma(\gamma-1)F(\alpha,\beta-1,\gamma-1)\\
&\quad+\gamma(\gamma-1+(\beta-\alpha)x)F(\alpha,\beta,\gamma)=0.
\end{aligned}
\]
\noindent Thus for our case, where $\alpha=\frac12$, $\beta=\gamma-\frac12$,
\[
\begin{aligned}
&-\left(\gamma-\frac12\right)^2xF\left(\frac12,\gamma+\frac12,\gamma+1\right)\\
&\quad-\gamma(\gamma-1)F\left(\frac12,\gamma-\frac32,\gamma-1\right)\\
&\quad+\gamma(\gamma-1+(\gamma-1)x)F\left(\frac12,\gamma-\frac12,\gamma\right)=0.
\end{aligned}
\]
\noindent One therefore has, since
\[ffA^{(\gamma-2)},\qquad fA^{(\gamma-1)};\qquad A^{(\gamma)}\]
\noindent are proportional to
\[
\begin{gathered}
\gamma(\gamma-1)F\left(\frac12,\gamma-\frac32,\gamma-1\right),\\
\left(\gamma-\frac32\right)\gamma F\left(\frac12,\gamma-\frac12,\gamma\right),\\
\left(\gamma-\frac32\right)\left(\gamma-\frac12\right)F\left(\frac12,\gamma+\frac12,\gamma+1\right),
\end{gathered}
\]
\noindent in general[*)]
\begin{equation}
\begin{aligned}
&\left(\gamma-\frac32\right)A^{(\gamma-2)}-(\gamma-1)\left(f+\frac1f\right)A^{(\gamma-1)}\\
&\quad+\left(\gamma-\frac12\right)A^{(\gamma)}=0,
\end{aligned}\tag*{(43)}
\end{equation}
\noindent thus
\[
\begin{aligned}
A^{(0)}-2\left(f+\frac1f\right)A'+3A''&=0,\\
3A'-4\left(f+\frac1f\right)A''+5A'''&=0,\\
5A''-6\left(f+\frac1f\right)A'''+7A^{\mathrm{IV}}&=0\ \mathrm{etc.}
\end{aligned}
\]
\noindent If one puts
\begin{equation}
\begin{gathered}
\frac21\cdot\frac{1+ff}{f}\cdot\frac{A'}{A^0}=B^0,\qquad
\frac43\cdot\frac{1+ff}{f}\cdot\frac{A''}{A'}=B',\\
\frac65\cdot\frac{1+ff}{f}\cdot\frac{A'''}{A''}=B''\ \mathrm{etc.},
\end{gathered}\tag*{(44)}
\end{equation}
\noindent then
\begin{equation}
\begin{gathered}
B^0=\frac{1}{1-\frac98\left(\frac{f}{1+ff}\right)^2B'},\qquad
B'=\frac{1}{1-\frac{25}{24}\left(\frac{f}{1+ff}\right)^2B''},\\[1.2ex]
B''=\frac{1}{1-\frac{49}{48}\left(\frac{f}{1+ff}\right)^2B'''}\\
\mathrm{etc.}
\end{gathered}\tag*{(45)}
\end{equation}
\noindent {\small [S. 43]}\par
Now, however, one also has
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) The manuscript here has »and«.]}\par
\clearpage\SourceLeaf{354}\ArithmeticHead{347}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[
\begin{gathered}
B^0=\frac{(1+ff)F\left(\frac12,\frac32,2,ff\right)}{F\left(\frac12,\frac12,1,ff\right)},\\[1ex]
B'=\frac{(1+ff)F\left(\frac12,\frac52,3,ff\right)}{F\left(\frac12,\frac32,2,ff\right)}\ \mathrm{etc.}
\end{gathered}
\]
\noindent One thus also has
\begin{equation}
B^{(n-2)}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1{.}1}{(2n-2)2n}ff}
 {1-\cfrac[l]{\dfrac{(2n-1)^2}{2n(2n+2)}ff}
 {1-\cfrac[l]{\dfrac{9}{(2n+2)(2n+4)}ff}
 {1-\cfrac[l]{\dfrac{(2n+1)^2}{(2n+4)(2n+6)}ff}
 {1+\mathrm{etc.}}}}}}
\tag*{(46)}
\end{equation}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{347}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{6}
If one now wishes to calculate the coefficients $A^0,A',A''$ etc. up to and including $A^{(n)}$, one first determines $B^{(n-1)}$ by means of the formula just given; then the preceding $B^{(n-2)}$, $B^{(n-3)}$, etc. down to $B^0$ by formulas (45), and finally from $A^0$, which can be determined from (42) or by special methods, by means of formulas (43), the remaining $A',A''$ etc. It is convenient here to introduce an auxiliary angle $\theta$, whose tangent $=f$. One then has
\[\frac{f}{1+ff}=\tfrac12\sin2\theta\]
\noindent and
\[
A^0=\frac{1}{a'\text{ Mean between 1 and }\surd(1-ff)}
=\frac{\cos\theta}{a'M(\cos\theta,\surd\cos2\theta)}.
\]
\noindent If one wishes to calculate a table once and for all, it is most expedient that it be arranged according to the angles $\theta$, and that, for more convenient interpolation, not the coefficients $A^0,A',A''$ etc. themselves, but the logarithms of
\[
\begin{gathered}
a'A^0\surd(1-ff),\qquad\frac{a'A'\surd(1-ff)}{f},\\[1ex]
\frac{a'A''\surd(1-ff)}{ff},\qquad\frac{a'A'''\surd(1-ff)}{f^3}\ \text{etc.}
\end{gathered}
\]
\noindent or perhaps of twice these quantities be entered.

Thus, if one puts, for example,
\[
\begin{aligned}
2a'A^0\surd(1-ff)&=\varpi^0,&2a'A'\surd(1-ff)&=\varpi'f,\\
2a'A''\surd(1-ff)&=\varpi''ff,&2a'A'''\surd(1-ff)&=\varpi'''f^3\ \text{etc.},
\end{aligned}
\]
\noindent then the most convenient way of carrying out the calculation is the following:
\par\medskip\hfill $44^{*}$\par
\clearpage\SourceLeaf{355}\ArithmeticHead{348}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
One is to find the arithmetic-geometric mean between
\[\frac{\cos\theta}{2\surd\cos2\theta}=\xi\ \text{und}\ \tfrac12=\eta.\]
\noindent Let this mean be $=M$ and the successive values of the arithmetic mean be $\xi',\xi'',\xi'''$ etc. If one puts
\[
\zeta=\tfrac1{16}\xi\xi\operatorname{tang}\theta^2,\quad
\zeta'=\frac{\zeta\zeta}{\xi'\xi'},\quad
\zeta''=\frac{\zeta'\zeta'}{\xi''\xi''}\ \text{u.s.w.},
\]
\noindent then
\begin{equation}
\varpi^0=\frac1M\tag*{I}
\end{equation}
\begin{equation}
\varpi'=\varpi^0\left(\frac12+\frac{\zeta'}{\zeta}+\frac{2\zeta''}{\zeta}+\frac{4\zeta'''}{\zeta}+\text{u.s.w.}\right).
\tag*{II}
\end{equation}
\noindent {\small [S. 44]}\par
This second formula is actually intended only as a check, since from $\varpi^0$ the subsequent ones by means of the equations
\[
\begin{aligned}
\varpi'&=\tfrac12\varpi^0B^0\cos\theta^2,\\
\varpi''&=\tfrac34\varpi'B'\cos\theta^2,\\
\varpi'''&=\tfrac56\varpi''B''\cos\theta^2\ \text{u.s.w.}
\end{aligned}
\]
\noindent are derived.

If one proceeds here as far as $\varpi^{\mathrm{X}}$, one has
\[
B^{\mathrm{IX}}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1}{440}ff}
 {1-\cfrac[l]{\dfrac{441}{528}ff}
 {1-\cfrac[l]{\dfrac{9}{624}ff}
 {1-\cfrac[l]{\dfrac{529}{728}ff}
 {1-\cfrac[l]{\dfrac{25}{840}ff}
 {1-\dfrac{625}{960}ff\ \mathrm{etc.}}}}}}}
\]
\clearpage\SourceLeaf{356}\ArithmeticHead{349}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[
B^{\mathrm{X}}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1}{528}ff}
 {1-\cfrac[l]{\dfrac{529}{624}ff}
 {1-\cfrac[l]{\dfrac{9}{728}ff}
 {1-\cfrac[l]{\dfrac{625}{840}ff}
 {1-\dfrac{25}{960}ff\ \mathrm{etc.}\text{[*)]}}}}}}
\]
\ClosingRule
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) In the manuscript the worked-out calculation for the example $\theta=36^0\,20'$ follows here.]}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{349}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{7}
\noindent{\small[S. 45]}\par
\indent We return to equation (30) and note that if, in general,
\[F(\alpha,\beta,\gamma,x)=P\ \text{und}\ F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)=Q\]
\noindent are set, the two equations hold
\[\begin{aligned}
\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.6em]
\alpha\beta Q-(\gamma-(\alpha+\beta+1)x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0.
\end{aligned}\]
\noindent From this it follows \textls[120]{first} that the complete integral of the equation
\[\alpha\beta y-(\gamma-(\alpha+\beta+1)x)\frac{dy}{dx}-(x-xx)\frac{d^2y}{dx^2}=0\]
\noindent is
\[y=\mathfrak{A}F(\alpha,\beta,\gamma,x)+\mathfrak{B}F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x),\]
\noindent where $\mathfrak{A}$ and $\mathfrak{B}$ are constants.
\par\smallskip\noindent{\small[S. 46]}\par
\indent\textls[120]{Second}, that
\[-\frac{\gamma-(\alpha+\beta+1)x}{x-xx}dx=d\log(QdP-PdQ),\]
\noindent thus
\begin{equation}
\frac{QdP-PdQ}{dx}=\frac{A}{x^\gamma(1-x)^{\alpha+\beta+1-\gamma}}\mathpunct{\raisebox{.35ex}{.}}\tag*{[31a]}
\end{equation}
\clearpage\SourceLeaf{357}\ArithmeticHead{350}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\par\indent Another important transformation is carried out in the following way:
\par\indent One sets
\[x=\frac{t}{t-1},\]
\noindent thus
\[\frac{dx}{dt}=-\frac{1}{(t-1)^2},\qquad\frac{d^2x}{dt^2}=\frac{2}{(t-1)^3}\mathpunct{\raisebox{.35ex}{.}}\]
\noindent The equation for $F(\alpha,\beta,\gamma,x)=P$ is thereby transformed into
\[\frac{\alpha\beta}{t-1}P-(\gamma+(\alpha+\beta-1-\gamma)t)\frac{dP}{dt}-(t-tt)\frac{d^2P}{dt^2}=0.\]
\noindent If one thus sets
\[P=(t-1)^\mu P',\]
\noindent then one obtains
\[\begin{aligned}
&\frac{\alpha\beta-\gamma\mu+\mu t(\gamma-\alpha-\beta+\mu)}{t-1}P'\\
&\qquad-(\gamma+(\alpha+\beta-1-\gamma-2\mu)t)\frac{dP'}{dt}-(t-tt)\frac{d^2P'}{dt^2}=0.
\end{aligned}\]
\noindent To eliminate the fraction, one sets
\[\alpha\beta-\alpha\mu-\beta\mu+\mu\mu=0,\]
\noindent thus either $\mu=\alpha$ or $\mu=\beta$. In the first case one obtains
\[(-\alpha\beta+\alpha\gamma)P'-(\gamma-(\gamma+1+\alpha-\beta)t)\frac{dP'}{dt}-(t-tt)\frac{d^2P'}{dt^2}=0,\]
\noindent whence
\[P'=\mathfrak{A}'F(\alpha,\gamma-\beta,\gamma,t)+\mathfrak{B}'F(\alpha,\gamma-\beta,\alpha+1-\beta,1-t).\]
\noindent From this one readily deduces
\[\begin{aligned}
F(\alpha,\beta,\gamma,x)&=(1-x)^{-\alpha}F\left(\alpha,\gamma-\beta,\gamma,-\frac{x}{1-x}\right),\\[.7em]
&=(1-x)^{-\beta}F\left(\beta,\gamma-\alpha,\gamma,-\frac{x}{1-x}\right).
\end{aligned}\]
\noindent With the aid of this transformation one can reduce the values of our functions for negative $x$ to the values for positive ones.[*)]
\[\begin{aligned}
F\left(\alpha,\beta,\gamma,\frac1x\right)&=Ax^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,x)\\[.7em]
&\qquad+Bx^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,x),
\end{aligned}\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) The following formulas without text were evidently added later.]}
\clearpage\SourceLeaf{358}\ArithmeticHead{351}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[\begin{aligned}
A&=(\cos\alpha\pi+i\sin\alpha\pi)\frac{\Pi(\gamma-1)\Pi(\beta-1-\alpha)}{\Pi(\beta-1)\Pi(\gamma-1-\alpha)}\\[1em]
B&=(\cos\beta\pi+i\sin\beta\pi)\frac{\Pi(\gamma-1)\Pi(\alpha-1-\beta)}{\Pi(\alpha-1)\Pi(\gamma-1-\beta)}\mathpunct{\raisebox{.35ex}{.}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{351}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{8}
\noindent{\small[S. 67]}\par
\indent We can also give the following important supplements to the investigations given above.
\begin{equation}
(1+x)^\alpha F(\alpha,\alpha+1-\gamma,\gamma,x)=F\left(\tfrac12\alpha,\tfrac12\alpha+\tfrac12,\gamma,\frac{4x}{(1+x)^2}\right),\tag*{I.}
\end{equation}
\begin{equation}
(1+x)^{2\alpha}F(\alpha,\alpha+1-\gamma,\gamma,xx)=F\left(\alpha,\gamma-\tfrac12,2\gamma-1,\frac{4x}{(1+x)^2}\right),\tag*{II.}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma,1)=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma(\gamma-\alpha-\beta)}\cdot\frac{(\gamma+1-\alpha)(\gamma+1-\beta)}{(\gamma+1)(\gamma+1-\alpha-\beta)}\\[.7em]
&\qquad\cdot\frac{(\gamma+2-\alpha)(\gamma+2-\beta)}{(\gamma+2)(\gamma+2-\alpha-\beta)}\ \mathrm{etc.}\\[.7em]
&\qquad=\frac{\Pi(\gamma-1)\Pi(\gamma-1-\alpha-\beta)}{\Pi(\gamma-1-\alpha)\Pi(\gamma-1-\beta)},
\end{aligned}\tag*{III.}
\end{equation}
\noindent if by $\Pi z$ the value of the integral
\[\int e^{-x}x^z dx\]
\noindent from $x=0$ to $x=\infty$ is denoted, this value being expressed, if $z$ is an integer, by the product $1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,z$.
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma,1)=\frac{i^{\gamma-1}F(-i,\gamma-1,\gamma,1)}{i^{\gamma-1-\alpha}F(-i,\gamma-1-\alpha,\gamma-\alpha,1)}\mathpunct{\raisebox{.35ex}{.}}\\[.7em]
&\qquad\mathpunct{\raisebox{.35ex}{.}}\frac{i^{\gamma-1-\alpha-\beta}F(-i,\gamma-1-\alpha-\beta,\gamma-\alpha-\beta,1)}{i^{\gamma-\beta-1}F(-i,\gamma-1-\beta,\gamma-\beta,1)}F(\alpha,\beta,i+\gamma,1),
\end{aligned}\tag*{IV.}
\end{equation}
\begin{equation}
\begin{aligned}
F\left(\alpha,\beta,\tfrac12,x\right)&=\mathfrak{A}F\left(2\alpha,2\beta,\alpha+\beta+\tfrac12,\frac{1+\surd x}{2}\right)\\[.7em]
&\qquad+\mathfrak{A}F\left(2\alpha,2\beta,\alpha+\beta+\tfrac12,\frac{1-\surd x}{2}\right),
\end{aligned}\tag*{V.}
\end{equation}
\noindent where
\[\mathfrak{A}=\frac{\Pi(-\tfrac12){.}\,\Pi(-\tfrac12-\alpha+\beta){.}\,\Pi(-\tfrac12+\alpha-\beta)}{\Pi(-\tfrac12-\alpha){.}\,\Pi(-\tfrac12-\beta){.}\,\Pi(-\tfrac12-\alpha-\beta)};\]
\begin{equation}
\begin{aligned}
F\left(\alpha,\beta,\tfrac32,x\right)&=\frac{\mathfrak{B}}{\surd x}F\left(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\frac{1+\surd x}{2}\right)\\[.7em]
&\qquad-\frac{\mathfrak{B}}{\surd x}F\left(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\frac{1-\surd x}{2}\right),
\end{aligned}\tag*{VI.}
\end{equation}
\clearpage\SourceLeaf{359}\ArithmeticHead{352}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent where
\[\mathfrak{B}=\frac{2\alpha+2\beta-1}{(2\alpha-1)(2\beta-1)}\mathfrak{A}.\]
\clearpage
\endgroup

\ArithmeticHead{352}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{9}
\noindent\hspace*{\parindent}Further, let it be as above [art. 7.]
\[
P=F(\alpha,\beta,\gamma,x),\qquad Q=F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x),
\]
\noindent so that
\[
Q\frac{dP}{dx}-P\frac{dQ}{dx}=\frac{A}{x^\gamma(1-x)^{\alpha+\beta+1-\gamma}},
\]
\noindent where
\[
A=\frac{\Pi(\gamma-1)\Pi(\alpha+\beta-\gamma)}{\Pi(\alpha-1)\Pi(\beta-1)}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent Further
\[
Q=B{.}\,P-\frac{A}{1-\gamma}{.}\,x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x),
\]
\noindent where
\[
B=\frac{\Pi(-\gamma)\Pi(\alpha+\beta-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent{\small[S. 68]}\par
\indent In this way, then, the slower convergence for $x>0{,}5$ can be changed to a faster one. This procedure, however, is not applicable when $\gamma=1$. If in this case one sets
\[
Q=R-AP\log x,
\]
\noindent where
\[
A=\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)},
\]
\noindent then one obtains
\[
\begin{aligned}
&R=A\left(-2\Pi'0-\frac{\Pi'(\alpha-1)}{\Pi(\alpha-1)}-\frac{\Pi'(\beta-1)}{\Pi(\beta-1)}\right)+(1)\alpha\beta x\\[.7em]
&\qquad+((1)+(2))\frac{\alpha{.}\,\alpha+1{.}\,\beta{.}\,\beta+1}{1{.}\,2{.}\,1{.}\,2}xx\\[.7em]
&\qquad+((1)+(2)+(3))\frac{\alpha{.}\,\alpha+1{.}\,\alpha+2{.}\,\beta{.}\,\beta+1{.}\,\beta+2}{1{.}\,2{.}\,3{.}\,1{.}\,2{.}\,3}x^3+\mathrm{etc.},
\end{aligned}
\]
\noindent where
\[
\begin{aligned}
(1)&=\frac{1-(2\alpha-1)(2\beta-1)}{2\alpha\beta}=\frac1\alpha+\frac1\beta-2,\\[.8em]
(2)&=\frac{4-2\alpha{.}\,2\beta}{4{.}\,\alpha+1{.}\,\beta+1}=\frac1{\alpha+1}+\frac1{\beta+1}-\frac22,\\[.8em]
(3)&=\frac{9-(2\alpha+1)(2\beta+1)}{6{.}\,\alpha+2{.}\,\beta+2}=\frac1{\alpha+2}+\frac1{\beta+2}-\frac23
\end{aligned}
\]
\begin{center}etc.\end{center}
\clearpage

\SourceLeaf{360}\ArithmeticHead{353}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{10}
\[
\Pi(a-1)\Pi(-a)=\frac\pi{\sin a\pi},\qquad \Pi a{.}\,\Pi(-a)=\frac{a\pi}{\sin a\pi},
\]
\[
\Pi a=\frac{1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,f{.}\,f^a}{1+a{.}\,2+a{.}\,3+a\,{.}\,{.}\,{.}\,f+a}\qquad\text{for }f=\infty,
\]
\[
\begin{aligned}
&\frac{\Pi'a}{\Pi a}=-\frac1{1+a}-\frac1{2+a}-\frac1{3+a}-\frac1{4+a}\\[.7em]
&\qquad-\,{.}\,{.}\,{.}\,-\frac1{f+a}+\log f\quad[\text{for }f=\infty]
\end{aligned}
\]
\[
\frac{\Pi'(a-1)}{\Pi(a-1)}-\frac{\Pi'(-a)}{\Pi(-a)}=\pi\operatorname{cotang}a\pi.
\]
\begin{center}\rule{.2\textwidth}{.4pt}\end{center}
\clearpage

\ArithmeticHead{353}{R}{{\scriptsize ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begin{center}\textbf{REMARKS.}\end{center}
\noindent\hspace*{\parindent}Alongside the Latin version of the \emph{Disquisitiones circa seriem}, on which \textsc{Schering} reports in the \textls[120]{Remarks} on the second part of this treatise published among the posthumous papers (Werke III, S. 230), the foregoing German version of the same treatise deserves special attention.
It consists of two parts, which, however, were probably written down in quick succession; the first comprises artt. [1.]—[7.], the second artt. [8.] and [9.], and both are presumably to be dated to the year 1809.
In comparison with the \emph{Disquisitiones} (Werke III, S. 132), one notices first that the relations between contiguous series (see equations (2) to (29), above S. 339—342) are always given here in the particular form that, if $u=F(\alpha,\beta,\gamma,x)$, $v$ denotes a contiguous series, and $u',v'$ denote the derivatives,
\[
v=Au+Bu',\quad v'=Cu+Du'
\]
\noindent are posited, where $A,B,C,D$ are certain rational functions of $x$. It is thus the form of transformation by which the differential equation (30), which $u$ satisfies, passes into the differential equation that belongs (according to \textsc{Riemann}\textsuperscript{*})) \textls[120]{to the same class} and that $v$ satisfies.

\indent In determining the constant $A$ occurring in equation (31) of art. [3.], reference is made to a later passage.
Now in art. [7.] the analogous equation [31a] does appear for arbitrary values of $\alpha,\beta,\gamma$, and in art. [9.] the representation of this general constant is given with the aid of the $\Pi$-function, but without proof.
A proof is found in the posthumous art. 50. of the \emph{Disquisitiones}, Werke III, S. 221\quad Noteworthy in art. [3.] is the example $\alpha=\tfrac12$, $\beta=\tfrac12$, $\gamma=1$, which corresponds to the arithmetic-geometric mean; in this case one obtains $A=\tfrac1\pi$, and equation (31) is nothing other than the \textls[120]{Beautiful Theorem}, above S. 218, or the \textls[120]{Most Elegant Theorem}, Werke VIII, S. 98.
In art. [4.] \textsc{Euler}'s equation (32), cf. above S. 329, is derived much as in the posthumous art. 40 of the \emph{Disquisitiones}, Werke III, S. 209; »one of the most remarkable relations« is what \textsc{Gauss} calls it, without, however, mentioning \textsc{Euler}.
Then follow the conversions of the quotients
\[
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}\quad\text{and}\quad\frac{F(\alpha+1,\beta,\gamma)}{F(\alpha,\beta,\gamma)}
\]
\noindent into continued fractions, much as in art. 12. of the \emph{Disquisitiones}, Werke III, S. 134. The question of the
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) B. \textsc{Riemann}, Gesammelte Werke, 2. Aufl., 1892, S. 380.\par}
\par\bigskip\noindent\small X1.\hfill45\normalsize
\clearpage\SourceLeaf{361}\ArithmeticHead{354}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent convergence of these continued fractions was not discussed by \textsc{Gauss}, whereas he examines in detail the convergence of the series $F(\alpha,\beta,\gamma,x)$, notably also at the point $x=1$, in the treatise of 1812.
But that he recognized, beyond the formal transformation, the quantitative significance of the continued fraction expansion is already apparent from the letter printed above on S. 237 to \textsc{Bessel}, in which the usefulness for numerical computation of the particular continued fractions considered there is decisive. — As L. W. \textsc{Thomé}\textsuperscript{*}) has shown, the continued fraction corresponding to the quotient
\[
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}
\]
\noindent converges in the entire complex $x$-plane except for the real values that are not less than 1, and there represents the quotient of those series or that of their analytic continuations within the plane slit along the cut $(1,+\infty)$.

\indent The artt. [5.], [6.] give the justification for the expansions set out in the letter to \textsc{Bessel}, above S. 237, with the arithmetic-geometric mean again playing a role and this time also being expressly named.
The formulas added later at the end of art. [7.] already contain what is introduced only in art. [8.], the $\Pi$-function.
In equations I., II. of art. [8.], which are equivalent to Gln. [100], [101] in Werke III, S. 225, the transformation used from $x^2$ into $\frac{4x}{(1+x)^2}$ corresponds to the transition from $x=\frac ba$ to $x_1=\frac{b_1}{a_1}$, where
\[
a_1=\frac{a+b}{2},\quad b_1=\sqrt{ab};
\]
\noindent cf. also in the treatise of 1812, Werke III, S. 129, the \textls[120]{third} form (»thirdly one obtains«) of the coefficients occurring there.
In equation IV. $i$ can have any value whatsoever.
For V. cf. Werke III, S. 227, Gleich. [106] and S. 228, Gleich. [107].
For the exceptional case $\gamma=1$, treated at the end of art. [9.] and also occurring for the arithmetic-geometric mean, cf. the posthumous art. 45 of the \emph{Disquisitiones}, Werke III, S. 214; for art. [10.], artt. [18.] and ff. of the \emph{Disquisitiones}, ibid. S. 144.
\par\hfill\textsc{Schlesinger.}\par
\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) \emph{Über die Kettenbruchentwicklung der Gaussschen Function} $F(\alpha,1,\gamma,x)$, \textsc{Crelle}'s Journal für Mathematik \textbf{66}, 1866, S. 322 and \emph{Über die Kettenbruchentwicklung des Gaussschen Quotienten} $F(\alpha,\beta+1,\gamma+1,x):F(\alpha,\beta,\gamma,x)$, ibid. \textbf{67}, 1867, S. 299; see also \textsc{Riemann}'s fragment dating from 1863, \emph{Sullo svolgimento del quoziente di due serie ipergeometriche in frazione continua infinita}, in the version prepared by H. A. \textsc{Schwarz}, first published in 1876 in the 1st edition of \textsc{Riemann}'s Gesammelte Werke, 2nd edition, 1892, S. 424.\par}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage

\clearpage\NoSourceHead\SourceLeaf{362}
\SourceGroup{IV}
\HistoricTitle{[ADDENDA TO ART. 6. OF THE TREATISE OF 1812\textsuperscript{*}).]}
\HistoricCitation{[From Notebook 19, Be, Short papers etc., May 1809]}
\noindent{\small[S. 289]}\par
\NumberedItem{1}
\noindent\hspace*{\parindent}To the relations in which the series
\[
1+\frac{\alpha\beta}{1{.}\,\gamma}x+\frac{\alpha\ \alpha+1{.}\,\beta{.}\,\beta+1}{1{.}\,2{.}\,\gamma{.}\,\gamma+1}xx\ \text{u.s.w.}
\]
\noindent is involved, one may also add:
\[
\begin{aligned}
0&=\gamma(\alpha-\beta)F(\alpha,\beta,\gamma)+\beta(\gamma-\alpha)F(\alpha,\beta+1,\gamma+1)\\[.5em]
&\qquad+\alpha(\beta-\gamma)F(\alpha+1\mathpunct{.}\,\beta,\gamma),\\[.9em]
0&=\gamma(\gamma-1)F(\alpha,\beta-1,\gamma-1)+\gamma((\alpha-\beta)x-(\gamma-1))F(\alpha,\beta,\gamma)\\[.5em]
&\qquad+\beta(\gamma-\alpha)xF(\alpha,\beta+1,\gamma+1).
\end{aligned}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}In expanding $(1+ff-2f\cos\varphi)^{-\theta}$ into the series
\[
A_0+2A_1\cos\varphi+2A_2\cos2\varphi+2A_3\cos3\varphi+\text{u.s.w.}
\]
\noindent one obtains
\[
\begin{array}{rcl}
A_0&=&F(\theta,\theta,1,ff),\\[.8em]
A_1&=&\theta f F(\theta,1+\theta,2,ff),\\[.8em]
A_2&=&\displaystyle\frac{\theta{.}\,1+\theta}{1{.}\,2}ff F(\theta,2+\theta,3,ff),\\[.8em]
\multicolumn{3}{c}{{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}}\\[.8em]
A_n&=&\displaystyle\frac{\theta{.}\,1+\theta{.}\,2+\theta{.}\,3+\theta\,{.}\,{.}\,{.}\,n-1+\theta}{1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,n}f^nF(\theta,n+\theta,n+1,ff).
\end{array}
\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) See Werke III, S. 128.]\par}
\par\bigskip\hfill45\textsuperscript{*}\par
\clearpage\SourceLeaf{363}\ArithmeticHead{356}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}If one sets the factor
\[
F(\theta,n+\theta,n+1,ff)=F_n,
\]
\noindent then the [second] relation above gives
\[
0=n(n+1)\{F_{n-1}-(1+ff)F_n\}+(n+\theta)(n+1-\theta)ffF_{n+1}.
\]
\clearpage

\NumberedItem{3}
\noindent\hspace*{\parindent}[One has]
\[
F_n=(1-ff)^{-\theta}+\frac{\theta(\theta-1)}{n[+1]}(1-ff)^{-\theta-1}ff-\,{.}\,{.}\,{.}.
\]

\indent The formula on S. 46 [of the notebook\textsuperscript{*)}] already contains
\[
F_n=(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)
\]
\noindent and so [it] remains only to show how much significance this formula retains when it diverges.
\par\smallskip\noindent{\small[S. 290]}\par
\noindent\hspace*{\parindent}The derivation of the equation
\[
F(\theta,n+\theta,n+1,ff)=(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)
\]
\noindent is most conveniently carried out for this purpose by expanding the individual terms on the right-hand side in powers of $ff$ and collecting everything that contains the same power of $ff$, whereupon equality with the corresponding term on the left-hand side is readily seen. For example, the term on the left-hand side containing $f^6$ is
\[
\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,
\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2}{n+1{.}\,n+2{.}\,n+3}f^6,
\]
\noindent while the right-hand side yields
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) [What is meant is the formula above on S. 350, $F(\alpha,\beta,\gamma,x)=(1-x)^{-\alpha}F\left(\alpha,\gamma-\beta,\gamma,-\frac{x}{1-x}\right)\mathpunct{\raisebox{.35ex}{.}}$]\par}
\clearpage\SourceLeaf{364}\ArithmeticHead{357}{R}{ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad IV.}
\[
\begin{aligned}
&\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,f^6\\[.8em]
&-\frac{\theta+1{.}\,\theta+2}{1{.}\,2}{.}\,\frac{\theta{.}\,1-\theta}{1{.}\,n+1}{.}\,f^6\\[.8em]
&+\frac{\theta+2}{1}{.}\,\frac{\theta{.}\,\theta+1}{1{.}\,2}{.}\,\frac{1-\theta{.}\,2-\theta}{n+1{.}\,n+2}{.}\,f^6\\[.8em]
&-\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,\frac{1-\theta{.}\,2-\theta{.}\,3-\theta}{n+1{.}\,n+2{.}\,n+3}{.}\,f^6\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,f^6{.}\,F(-3,1-\theta,n+1,1)\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}f^6{.}\,\frac{\Pi n{.}\,\Pi(n+2+\theta)}{\Pi(n+3)\Pi(n+\theta-1)}\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}\,
\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2}{n+1{.}\,n+2{.}\,n+3}[{.}\,f^6]
\end{aligned}
\]
\clearpage

\NumberedItem{4}
\noindent{\small[S. 291]}\par
\noindent\hspace*{\parindent}If one sets
\[
\begin{aligned}
&1+\frac{\alpha\beta}{\gamma\delta}x+\frac{\alpha{.}\,\alpha+1{.}\,\beta{.}\,\beta+1}{\gamma{.}\,\gamma+1{.}\,\delta{.}\,\delta+1}xx+\text{etc.}\\[.4em]
&\qquad=\psi(\alpha,\beta,\gamma,\delta,x)=P,
\end{aligned}
\]
\noindent then one has
\[
\begin{aligned}
&(\alpha\beta-(\gamma-1)(\delta-1))P+((\alpha+\beta+1)x-(\gamma+\delta-1))\frac{dP}{dx}\\[.5em]
&\qquad+(xx-x)\frac{ddP}{dx^2}\\[.8em]
&=\frac{(\alpha\beta-\gamma\delta)(\gamma-1)(\delta-1)}{\gamma\delta}\\[.5em]
&\qquad+\frac{\alpha\beta(\gamma-1)(\delta-1)((\alpha+1)(\beta+1)-(\gamma+1)\delta+1))}{\gamma{.}\,\gamma+1{.}\,\delta{.}\,\delta+1}x\\[.8em]
&=A+Bx.
\end{aligned}
\]
\noindent If one writes
\[
x=\frac{t}{t-1},
\]
\noindent the equation becomes
\[
\begin{aligned}
&\frac{\alpha\beta-(\gamma-1)(\delta-1)}{t-1}P-((\alpha+\beta-\gamma-\delta+2)t+\gamma+\delta-1)\frac{dP}{dt}\\[.5em]
&\qquad+(tt-t)\frac{ddP}{dt^2}\\[.8em]
&=\frac{-A+(A+B)t}{(t-1)^2}\mathpunct{\raisebox{.35ex}{.}}
\end{aligned}
\]
\noindent This method does not lead readily to the goal. But the one indicated on S. 290 [of the notebook, see art. 3] does.
\clearpage

\clearpage\SourceLeaf{365}\ArithmeticHead{358}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\NumberedItem{5}
\noindent\hspace*{\parindent}It is only necessary to show that for the series[\textsuperscript{*)}]
\[
\begin{aligned}
&1-\frac{k(1-\theta)}{n+1}+\frac{k{.}\,k-1}{1{.}\,2}\,\frac{1-\theta{.}\,2-\theta}{n+1{.}\,n+2}\\[.7em]
&\qquad-\frac{k{.}\,k-1{.}\,k-2}{1{.}\,2{.}\,3}\,\frac{1-\theta{.}\,2-\theta{.}\,3-\theta}{n+1{.}\,n+2{.}\,n+3}+\text{u.s.w.},
\end{aligned}
\]
\noindent{\small[S. 292]}\par
\noindent where $k$ is a positive integer, as is $n$, and whose sum
\[
=\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2\,{.}\,{.}\,{.}\,n+\theta+k-1}{n+1{.}\,n+2{.}\,n+3\,{.}\,{.}\,{.}\,n+k}=S
\]
\noindent is as shown but for incomplete summation through the $m$th term is set $=S_m$, $S-S_m$ always has the same sign as the first omitted term. In the case in which $1-\theta$ is positive, this proof becomes very easy. For the signs of the terms of the series
\[
1\quad-a\quad+b\quad-c\quad+d\,{.}\,{.}\,{.}\,{.}\,{.}\,g\,{.}\,{.}\,{.}\,{.}\,{.}\,p
\]
\noindent alternate, and the terms, taken in absolute value, increase up to a certain term, say $g$, and decrease from that point onward. It is then clear that the following
\[
\begin{array}{l}
1-S\ \text{positive and less than }1,\\[.3em]
1-a-S\ \text{negative and less in absolute value than }a,\\[.3em]
1-a+b-S\ \text{positive and less than }b,\\[.3em]
1-a+b-c-S\ \text{negative etc.}
\end{array}
\]
\noindent will hold. The reasoning applies until one reaches $g$ in the summation. For the remaining terms one need only begin at the end, where
\begin{center}
\begin{tabular}{l}
the last term,\\
the algebraic sum of the last two,\\
the algebraic sum of the last three, etc.
\end{tabular}
\end{center}
\noindent form a series with alternating signs.
\par\smallskip\noindent{\small[S. 293]}\par
\noindent\hspace*{\parindent}It seems that the proof can be carried out much more easily by showing that the validity of the theorem up to a certain value of $k$ implies its truth for the next value as well.
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) The manuscript reads »that if the series«.]\par}
\clearpage

\clearpage\SourceLeaf{366}\ArithmeticHead{359}{R}{ON THE THEORY OF THE SERIES $F(\alpha,\beta,\gamma,x)$.\quad IV.}
\NumberedItem{6}
\noindent\hspace*{\parindent}Now that this theorem has been established, one should first note that the expansion of
\[
(1-ff)^{-\theta-\mu}
\]
\noindent has only terms of the same sign as soon as $\mu+\theta$ has become positive. It then follows readily from the lemma that, with
\[
F(\theta,n+\theta,n+1,ff)=A
\]
\noindent set, [and further]
\[
(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)=B_\mu,
\]
\noindent where in $F\left(\theta,1+\theta,n+1,-\frac{ff}{1-ff}\right)$ the first $\mu$ terms are summed, while the next term is called $b_{\mu+1}$, $A-B_\mu$ will have the same sign as $b_{\mu+1}$.

\indent That lemma, incidentally, is a special case of the more general one:

\indent If $a,b,c,d$ etc. are positive quantities, each succeeding one greater than the preceding one, then the sum
\[
a-kb+\frac{k\ k-1}{1{.}\,2}c-\frac{k{.}\,k-1{.}\,k-2}{1{.}\,2{.}\,3}d+\text{etc.}
\]
\noindent always has the same sign as the last term included, wherever one stops.

\indent One applies this by beginning at the end. The theorem remains true even if, from some point onward, the quantities $a,b,c,d$ etc. have alternating signs.
\par\bigskip\begin{center}\bfseries REMARK.\end{center}
{\small
\noindent\hspace*{\parindent}This note (the last in the notebook 19, Be) is immediately preceded (on S. 288 of the notebook) by the calculation mentioned by \textsc{Schering} in the \textls[120]{Remarks}, Werke III, S. 230, of $\log\Pi i$ and $\Pi i$. That this is to be dated, as \textsc{Schering} states, »\textls[120]{after the year 1847}« follows from the fact that on S. 276 of the notebook the date »1847, Mai 13« is found. Naturally the same dating applies to the note printed above. On the subject, compare art. 6. of the \textit{Disquisitiones circa seriem}, Werke III, S. 128.
\par\smallskip\hfill\textsc{Schlesinger.}\par
}
\ClosingRule
\clearpage

\clearpage\SourceLeaf{367}\NoSourceHead
\HistoricTitle{CORRESPONDENCE.}
\NumberedItem{1}
\HistoricTitle{\textsc{Gauss} to \textsc{Bessel}. Göttingen 21. October 1810.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 128--129.]}
\noindent {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad Your investigation of the integral
\[
\int\frac{dx}{\log x}
\]
\noindent has given me great pleasure. I had taken essentially the same path, but I have not gone nearly as far along it as you have.\quad For I set $x=e^y$, whereby the integral
\[
\int\frac{e^y\,dy}{y}
\]
\noindent is obtained. To integrate this from $y=a$ to $y=a+t$, I transform
\[
\frac{e^{a+t}\,dt}{a+t}
\]
\noindent into
\[
\begin{array}{@{}r@{}r@{}r@{}r@{}l@{}}
e^a\,dt\Bigl\{\dfrac{1}{a}&+\dfrac{t}{a}&+\dfrac{tt}{2a}&+\dfrac{t^3}{6a}&+\\[6pt]
&-\dfrac{t}{aa}&-\dfrac{tt}{aa}&-\dfrac{t^3}{2aa}&-\\[6pt]
&&+\dfrac{tt}{a^3}&+\dfrac{t^3}{a^3}&+\text{etc.}\Bigr\}
\end{array}
\]
\noindent and thus the integral
\clearpage\SourceLeaf{368}\ArithmeticHead{361}{R}{GAUSS TO OLBERS.}
\[
\begin{aligned}
=e^a\Bigl\{&\frac{1}{a}\left(t+\frac{1}{2}tt+\frac{1}{6}t^3+\text{etc.}\right)\\[6pt]
&-\frac{1}{aa}\left(\frac{1}{2}tt+\frac{1}{3}t^3+\frac{1}{6}t^4+\text{etc.}\right)\\[6pt]
&+\frac{1}{a^3}\left(\frac{1}{3}t^3+\frac{1}{4}t^4+\frac{1}{10}t^5+\text{etc.}\right)\\[4pt]
&\qquad\text{etc.}\qquad\qquad\qquad\Bigr\}
\end{aligned}
\]
\noindent where one can calculate the coefficients of $\dfrac{1}{a},\ \dfrac{1}{aa},\ \dfrac{1}{a^3}$ etc. once and for all for particular values of $t$. Clearly one can also set $t$ to be negative, and then the operation coincides with yours. I had merely confined myself to substituting for $t$ the rational values $\frac{1}{2}$ and $1$, and had thus determined the integrals for $y=5,\ 6,\ 7,\ 8,\ 9,\ 10,\ 11$\quad {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par

\NumberedItem{2}
\HistoricTitle{\textsc{Gauss} to \textsc{Olbers}. Göttingen, 17. Oktober 1811.}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1, (1900), S. 482.]}
\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\noindent\hspace*{\parindent}My calculations for Pallas have now had to be set entirely aside for 6 weeks. I have been much occupied during this time with the transcendental functions to which the integration of the equation
\[
(\alpha+\beta x+\gamma xx)\frac{ddy}{dx^2}+(\delta+\varepsilon x)\frac{dy}{dx}+\zeta y=0
\]
\noindent leads, and have found some very pretty things. Most of the transcendental functions with which one has hitherto been occupied are included among them as special cases. — Also with the inexplicable functions
\[
1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x\ \text{and}\ 1+\frac{1}{2}+\frac{1}{3}+{.}\,{.}\,{.}+\frac{1}{x}
\]
\noindent this investigation is connected.
\par

\clearpage\SourceLeaf{369}\ArithmeticHead{362}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\NumberedItem{3}
\HistoricTitle{\textsc{Gauss} to \textsc{Bessel}. Göttingen, 21. November 1811.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 151--154.]}
\noindent {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad I see with pleasure from your letter that you too have worked on factorials. Our views will probably often agree. I am now working on a treatise for our Soc[iety], which will be completed in about 6 weeks, and in which the series
{\small
\[
1+\frac{\alpha{.}\beta}{1{.}\gamma}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}\,2{.}\gamma{.}\gamma+1}xx+\frac{\alpha{.}\alpha+1{.}\alpha+2{.}\beta{.}\beta+1{.}\beta+2}{1{.}\,2{.}\,3{.}\gamma{.}\gamma+1{.}\gamma+2}x^3+\text{etc.}
\]
}
\noindent is treated, and the functions connected with \textsc{Kramp}'s factorials[\textsuperscript{*})] are also touched upon. Such a function must indeed be introduced into analysis; but I do not find it expedient to adopt, as \textsc{Kramp} has done, a function, $a^{bIc}$, which depends on three variable quantities, since with a function of a single variable quantity, $1^{xI1}$, one gets precisely as far. Thus the product
\[
1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x=\Pi x
\]
\noindent is the function which, in my opinion, must be introduced into analysis, and to which, as well as to the functions derived from it
\[
\frac{d\Pi x}{\Pi x{.}\,dx}\ \text{etc.}
\]
\noindent countless problems can be reduced. But if one does not wish to lay oneself open, as \textsc{Kramp} has done, to innumerable paralogisms and paradoxes and contradictions[\textsuperscript{**})], then $1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x$ must not be used as the \textls[120]{definition} of $\Pi x$, since such a definition has a definite meaning only when $x$ is an integer, but one must start from a higher definition that is \textls[120]{generally} applicable, even to imaginary values of $x$, of which, as you rightly remark,
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) See: \textit{Analyse des réfractions astronomiques et terrestres}, by Citizen \textsc{Kramp}, Leipzig 1799, Chapter III, Analyse des facultés numériques, S. 46 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) See, e.g., the passages mentioned by \textsc{Bessel}, \textit{Briefwechsel}, S. 200, in \textsc{Kramp}'s treatise: § 40, S. 56 and § 200, S. 108.]
\par}
\clearpage\SourceLeaf{370}\ArithmeticHead{363}{R}{GAUSS TO BESSEL.}
\noindent the former appears as a special case. I have chosen the following[\textsuperscript{*})]:
\[
\Pi x=\frac{1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,k{.}\,k^x}{x+1{.}\,x+2{.}\,x+3\,{.}\,{.}\,{.}\,x+k},
\]
\noindent when $k$ becomes infinite. I am glad that our views agree here as on other points.

\indent The \textls[120]{essence} of a function is its \textls[120]{determinacy}, and on this rests the chief requirement of a good definition. Highly objectionable, therefore, is a definition by means of a series divergent by its nature, such as \textsc{Kramp}’s $\Gamma x$[\textsuperscript{**})], which
\[
=\log\Pi\frac{1}{x}+\left(\frac{1}{x}+\frac{1}{2}\right)\log x+\frac{1}{x}-\frac{1}{2}\log2\pi.
\]
\noindent A series that does not always converge, like mine above, can also serve as a definition only within the bounds where it converges, and the question of what is to become of the function\textsuperscript{***}), if one lets its argument go beyond those bounds, admits of an answer only when a higher
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) In fact, this definition of the function $\Pi x$ goes back to \textsc{Euler}, in whose letter to \textsc{Goldbach} of 13. Oktober 1729 (P. H. \textsc{Fuss}, \textit{Correspondance mathématique et physique} I, St Pétersbourg 1843, S. 3) and in the \textit{Institutiones calculi differentialis} II, 1755, cap. XVII, Opera omnia ser. I, vol. 10, S. 641, for the definition of $x!$, the infinite product
\[
\frac{1^{1-x}{.}\,2^x}{1+x}\cdot\frac{2^{1-x}{.}\,3^x}{2+x}\cdot\frac{3^{1-x}{.}\,4^x}{3+x}\ \mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}
\]
\noindent is used. \textsc{Gauss} himself points out (\textit{Disquisitiones circa seriem}, art. 20, Werke III, S. 145, 146) — admittedly without naming \textsc{Euler} — the identity of his definition of $\Pi x$ with that given by \textsc{Euler}.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) See loc. cit. § 179, S. 102, where for $\Gamma y$ the series
\[
\beta y+\tfrac{1}{3}\delta y^3+\tfrac{1}{5}\zeta y^5+\tfrac{1}{7}\vartheta y^7+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}
\]
\noindent is given as the definition, in which, according to § 129, 130, S. 85
\[
\beta=\tfrac{1}{1\,2},\quad\delta=-\tfrac{1}{1\,2\,0},\quad\zeta=\tfrac{1}{2\,5\,2},\quad\vartheta=-\tfrac{1}{2\,4\,0},\,{.}\,{.}\,{.}
\]
\noindent hence
\[
\beta=\tfrac{1}{2}\mathfrak A,\quad\delta=-\tfrac{1}{4}\mathfrak B,\quad\zeta=\tfrac{1}{6}\mathfrak C,\quad\vartheta=-\tfrac{1}{8}\mathfrak D,\,{.}\,{.}\,{.},
\]
\noindent where $\mathfrak A,\mathfrak B,\mathfrak C,\mathfrak D,\,{.}\,{.}\,{.}$ are the \textsc{Bernoulli} numbers; cf. art. 20. of the \textit{Disquisitiones circa seriem}, Werke III, S. 152.]
\par}
\noindent\hspace*{\parindent}\textsuperscript{***}) One should, in general, never forget that functions, like all mathematical combinations of concepts, are only our own creations, and that where the definition from which one started ceases to have a meaning, one should not really ask \textls[120]{what is?} but what \textls[120]{is it appropriate to assume?} so that I may always remain consistent. Thus, e.g., the product of $-\mathord{\cdot}-.$
\par\smallskip\hfill46\textsuperscript{*}\par
\clearpage\SourceLeaf{371}\ArithmeticHead{364}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\noindent principle for the definition has been found, such as, for my series, the differential equation
\[
0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{ddP}{dx^2}\ \text{*)}.
\]
\noindent In the same way all the paradoxes that some mathematicians have found in logarithms disappear of themselves if one does not start from the usual definition $\mathrm{basis}^{\mathrm{logar.}}=\text{number}$, which is really quite satisfactory only when the exponent is an integer, and makes absolutely [and utterly] no sense when the exponent is even to become imaginary — but to every quantity which, in the series
\[
1+x+\tfrac{1}{2}xx+\tfrac{1}{6}x^3+\text{etc.}\,{.}\,{.}\,{.}
\]
\noindent when subst[ituted] for $x$, gives it the value $A$, the name logarithm of $A$[\textsuperscript{**})] \textls[120]{is given}; as I see with pleasure, the Portuguese \textsc{Acunha}[\textsuperscript{***})] has in fact chosen this definition — in a bad rev[iew] in our Gel[ehrten] Anz[eigen $\dagger$)] he has been censured for it — but, to be sure, the necessary proofs that in general
\[
(1+x+\tfrac{1}{2}xx\,{.}\,{.}\,{.})(1+y+\tfrac{1}{2}yy\,{.}\,{.}\,{.})=1+(x+y)+\tfrac{1}{2}(x+y)^2+{.}\,{.}\,{.}
\]
\noindent were carried out only poorly, namely merely by induction, although it is \textls[120]{so very} easy to prove rigorously.

\indent Just as it always gives me pleasure to agree with you, dear \textsc{Bessel}, in essential matters, so I cannot deny that I also note with pleasure when we agree in trifles which are rather merely matters of taste. Only today I read your review
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) According to which, to \textls[120]{every} real or imaginary value of $x$, by means of a \textls[120]{continuous} transition from $x=0$, without touching $x=1$ (which can be done through imaginary intermediate values), there correspond one, usually several, indeed infinitely many values of $P$.
\par{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) The manuscript has $x$ in place of $A$.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{José Anastasio da Cunha}, \textit{Principios Mathematicos}, Lisboa 1790. \textsc{Gauss} probably knew the translation \textit{Principes Mathématiques} by the late \textsc{J.-A. da Cunha}, translated literally from the Portuguese by \textsc{J. M. d’Abreu}, Bordeaux 1811, see Book IX, S. 117 ff., where powers and logarithms are treated in the sense indicated by \textsc{Gauss}.]
\par\noindent\hspace*{\parindent}[$\dagger$) Göttingische Gelehrte Anzeigen 1811, 181. issue, S. 1801, see especially S. 1804--1805; this notice refers to the French translation of the work in question.]
\par}
\clearpage\SourceLeaf{372}\ArithmeticHead{365}{R}{GAUSS TO BESSEL.}
\noindent of \textsc{Cagnoli} in the Jen[aischen] A[llgemeinen] L[iteraturzeitung\textsuperscript{*})], where I was pleased that you declare yourself against the repugnant $\sim$. I also always find the wholly nonanalogous $\sin^2\varphi$ irksome, although even \textsc{Laplace} uses it; if one fears that $\sin\varphi^2$ could become ambiguous (which, however, would perhaps never or very rarely occur if one were speaking of $\sin(\varphi^2)$), well then, one should write $(\sin\varphi)^2$ but not $\sin^2\varphi$, which by analogy should mean only $\sin(\sin\varphi)$. Still more intolerable to me is the barbarous »\textls[120]{Let} $a=b$« aped from the French. These are, of course, all mere worthless trifles, but if elegance in an analytical treatment is always a gratifying pleasure to me, then I also like there to be nothing in its outward dress that offends my eye.\quad {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Volume 1811, Nr. 206, 207, \textit{Recensionen von Fr. W. Bessel}, edited by \textsc{Engelmann}, Leipzig 1878, S. 138; the review refers to the \textit{Trigonométrie rectiligne et sphérique} by \textsc{Antoine Cagnoli}, translated from the Italian by \textsc{N. M. Chompré}, 2\textsuperscript{de} éd., Paris 1808.]
\par}

\NumberedItem{4}
\HistoricTitle{\textsc{Gauss} to \textsc{Bessel}. Göttingen, 18 December 1811.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}. Leipzig 1880, S. 155.]}
\noindent\hspace*{\parindent}A few days ago I finally received the \textls[120]{Königsberger Archiv}, which I had sent for. I have read your first paper[\textsuperscript{**})], dearest \textsc{Bessel}, with great interest, and for the present have at least leafed through the other[\textsuperscript{***})]. The former and the fine aids it offers for calculating li for large numbers are all the more welcome to me now, since I recently received a fine factor table by \textsc{Chernac}[$\dagger$)] extending to $1\,020\,000$, published this year in Deventer, from which I intend to have the prime numbers counted off little by little, myriad by myriad, so that they
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Untersuchung der durch das Integral $\displaystyle\int\frac{dx}{lx}$ ausgedrückten transcendenten Function}, Königsberger Archiv für Naturwissenschaften und Medicin \textbf{1}, 1812, S. 1, \textsc{Fr. W. Bessels} Abhandlungen II, Leipzig 1876, S. 330.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textit{Über die Theorie der Zahlenfacultäten}, Königsberger Archiv u.s.w. \textbf{1}, 1812, S. 241, \textsc{Fr. W. Bessels} Abhandlungen II, 1876, S. 342.]
\par\noindent\hspace*{\parindent}[$\dagger\dagger$) \textit{Cribrum Arithmeticum sive tabula continens numeros primos etc.}, compiled by \textsc{Ladislaus Chernac}, a Pannonian, Daventriae 1811, cf. also \textsc{Gauss}'s review of this work, Gött. Gel. Anzeigen 1812, S. 477, Werke II, S. 181.]
\par}
\clearpage\SourceLeaf{373}\ArithmeticHead{366}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\noindent and the value of the integral
\[
\int\frac{e^x-1}{x}dx
\]
\noindent reckoned from $x=0$ may be compared[\textsuperscript{*})]. You have let me know that you would like me to review these papers in our Gel[ehrten] Anz[eigen]: our friendship, dear \textsc{Bessel}, makes it my duty, before I do so, to discuss with you in writing one point or another on which my view does not quite agree with yours. Receive the following remarks kindly, then, and communicate your opinion of them to me as frankly and openly as I do mine. I think I can infer from one of your remarks made in passing that we have one principle in common: ``There are no genuine controversies in mathematics,'' and so I do not doubt that we shall indeed come to an understanding through the mutual exchange of our ideas.

\indent First of all, I would ask anyone who wishes to introduce a new function into analysis to state whether he wishes it to be applied strictly to real quantities alone (real values of the argument of the function) and regards the imaginary values of the argument, as it were, merely as an excrescence, or whether he subscribes to my principle that in the realm of quantities the imaginary quantities $a+b\surd{-1}=a+bi$ must be regarded as enjoying equal rights with the real ones. This is not a question of practical utility; rather, to me analysis is an independent science, which, if those fictitious quantities were relegated to a secondary place, would lose an extraordinary amount of its beauty and completeness and would be obliged at every turn to attach the most troublesome restrictions to truths that otherwise hold generally. I believe I must assume that you agree with me in substance on this point, since your statements in Article 18[\textsuperscript{**})] already show that you by no means wish to close off your own path to investigations of $\operatorname{li}(a+bi)$. What, then, is one to understand by $\int\varphi x{.}\,dx$ for $x=a+bi$? Evidently, if one wishes to start from clear concepts, one must assume that $x$ passes by infinitesimal increments (each of the form $a+\beta i$) from
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Cf. in this connection the \textit{Tafel der Frequenz der Primzahlen} printed in Werke II, S. 435, and the letter to \textsc{Encke} of 24 December 1849, ibid. S. 444 ]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) See \textsc{Fr. W. Bessels} Abhandlungen II, Leipzig 1876, S. 341, 1st column.]
\par}
\clearpage\SourceLeaf{374}\ArithmeticHead{367}{R}{GAUSS TO BESSEL.}
\noindent the value for which the integral is to be 0 to $x=a+bi$, and then sum all the $\varphi x{.}\,dx$. In this way the meaning is completely fixed. But the passage can take place in infinitely many ways: just as one can think of the whole realm of all real quantities as [represented] by an infinite straight line, so one can visualize the \textls[120]{whole} realm of \textls[120]{all} quantities, real and imaginary quantities, by means of an infinite plane, in which every point, determined by its abscissa $=a$ and ordinate $=b$, represents, as it were, the quantity $a+bi$. The continuous passage from one value of $x$ to another $a+bi$ accordingly takes place along a line and is thus possible in infinitely many ways.

\indent I now maintain that the integral $\int\varphi x{.}\,dx$ always takes the same value after either of two different passages if there is no point within the region enclosed between the two lines representing the passages at which $\varphi x=\infty$. This is a fine theorem\textsuperscript{*}), whose not particularly difficult proof I shall give on a suitable occasion. It is connected with other fine truths concerning series expansions. The passage to any point can always be made without ever touching one of those places where $\varphi x=\infty$. I therefore require that one avoid such points, at which the original basic concept of $\int\varphi x{.}\,dx$ evidently loses its clarity and readily leads to contradictions. Moreover, it is at the same time clear from this how a function generated by $\int\varphi x{.}\,dx$ can have several values for one and the same value of $x$, since in making the passage to it one can go around such a point, where $\varphi x=\infty$[\textsuperscript{**})], either not at all, or once, or several times. If, for example, one defines $\log x$ by
\[
\int\frac{1}{x}\cdot dx,
\]
\noindent starting from $x=1$, then one arrives at $\log x$ either without enclosing the point $x=0$ or by going around it once or several times; each time the constant $+2\pi i$ or $-2\pi i$ is then added: thus the
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Strictly speaking, it is further assumed here that $\varphi x$ itself is a single-valued function of $x$, or at least that within that whole region only one system of values is taken for its value, without interruption of continuity.
\par{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) The manuscript reads $x=\infty$.]
\par}
\clearpage\SourceLeaf{375}\ArithmeticHead{368}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\noindent multiple logarithms of every number are quite clear. If $\varphi x$ can never become infinite for a finite value of $x$, then the integral is always only a single-valued function. This is the case, for example, for
\[
\varphi x=\frac{e^x-1}{x},
\]
\noindent so that
\[
\int\frac{e^x-1}{x}dx
\]
\noindent is certainly a single-valued function of $x$, whose value is represented by the \textls[120]{always} convergent series, which therefore always has one and only one meaning:
\[
x+\frac{1}{4}xx+\frac{1}{18}x^3+\frac{1}{96}x^4+\text{etc.}
\]
\noindent I wish that Mr. \textsc{Soldner}, since he wanted to introduce a new function in any case[\textsuperscript{*})], had, instead of his
\[
\operatorname{li}x=\int\frac{dx}{\log x}
\]
\noindent chosen the former, since a single-valued function is always to be regarded as incomparably more classical and simpler than a multivalued one, especially since $\log x$ is itself already a multivalued function. It might be good if also for
\[
\int\frac{e^x-1}{x}dx
\]
\noindent or at least for
\[
\int\frac{e^x dx}{x}
\]
\noindent a symbol and name of its own were introduced, all the more so since in the problems from physics [that] lead to $\operatorname{li}x$, $x$ itself is usually an exponential quantity. If the truths for \textsc{Soldner}'s li are, to my
\[
\int\frac{e^x dx}{x}\mathpunct{\raisebox{.35ex}{,}}
\]
\noindent which I shall for now denote, for brevity, by $\operatorname{Ei}x$, exponential logarithms,
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Johann Georg} v. \textsc{Soldner}, \textit{Théorie et tables d’une nouvelle fonction transcendante}, München 1809.]
\par}
\clearpage\SourceLeaf{376}\ArithmeticHead{369}{R}{GAUSS TO BESSEL.}
\noindent to be transferred, then the integration is to be taken so that Ei of a real negative infinite quantity vanishes.

\indent I have said all this by way of preface to justify my view that I must agree with \textsc{Euler} when he says[\textsuperscript{*})] that
\[
\int\frac{dx}{\log x}\mathpunct{\raisebox{.35ex}{,}}
\]
\noindent if it is assumed to be real for $x<1$, necessarily takes imaginary values for values $>1$. Their difference from the real values which \textsc{Mascheroni}[\textsuperscript{**})], \textsc{Soldner} and you assign to it is $=\pi i$ or $3\pi i$ or $5\pi i$ etc. I do not admit passage through $x=1$; one could prove in a quite similar way that $\log-x=\log+x$ (a proposition which one may admit if one confines oneself to real quantities, but which must immediately be abandoned if one assigns two dimensions to the realm of all quantities in accordance with my principle above.) Make $\operatorname{li}x$ real for any one value of $x$ between 0 and 1, very well! But what values do you now wish to
\[
\begin{gathered}
\operatorname{li}(0{,}5+0{,}001i),\quad\operatorname{li}(0{,}6+0{,}001i),\\
\operatorname{li}(0{,}7+0{,}001i),\quad\operatorname{li}(0{,}8+0{,}001i),\\
\operatorname{li}(0{,}9+0{,}001i),\quad\operatorname{li}(1{,}0+0{,}001i),\\
\operatorname{li}(1{,}1+0{,}001i)\ \text{etc. up to}\ \operatorname{li}(1{,}5+0{,}001i)
\end{gathered}
\]
\noindent assign? Imaginary ones, no doubt, but surely they must follow the law of continuity, with no abrupt jump anywhere? If you then pass from $\operatorname{li}(1{,}5+0{,}001i)$, letting the imaginary part $0{,}001i$ decrease to 0, [to $\operatorname{li}1{,}5$], you will \textls[120]{certainly not} arrive at a real value of $\operatorname{li}1{,}5$, but at one to which $-\pi i$ is attached\quad As to what you adduce in proof against \textsc{Euler} and me, I have to observe 1) that you say, if $\operatorname{li}x$ is to become real throughout, one must etc., but whether it is to be so surely does not depend on us, if continuity may not be suspended without cause, and it is precisely to be proved that it may be taken as real throughout. 2) It is indeed true that
\[
\int\frac{dy}{y}
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Institutiones calculi integralis} I, 1768, § 228, L. \textsc{Euleri} Opera omnia, ser. I, vol. 11, S. 128.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textsc{Lorenzo Mascheroni}, \textit{Adnotationes ad calculum integralem Euleri}, Ticini, 1790, Annotation I, reprinted in L. \textsc{Euleri} Opera omnia, ser. I, vol. 11, see there S. 432.]
\par}
\noindent X1.\hfill47\par
\clearpage\SourceLeaf{377}\ArithmeticHead{370}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\noindent is both $\log y$ and $\log-y$, but never both at once, rather the former if one lets the integral begin at $y=1$, the latter if it begins at $y=-1$; the second integral, just as much as the first, is included in the general $\log y+C$ if one puts $C=0$ in the one case, and $C=\pm\pi i$ or $\pm3\pi i$ etc. in the second. It is very true, however, that \textsc{Euler}'s remark requires correction insofar as $C$ by no means becomes infinite if the integral is to begin at $z=0$[\textsuperscript{*})]. — In my view, therefore, one may not put
\[
\int\frac{dx}{\log x}=C+l(\pm lx)+\text{etc.},
\]
\noindent but must choose either $l(+lx)$ or $l(-lx)$, but decide definitely on only one. —

\indent Moreover, I believe that the extension of the investigations to imaginary arguments will give rise to most interesting results. Yet for the reasons cited above I should prefer to make the function
\[
\int\frac{e^x-1}{x}dx
\]
\noindent rather than
\[
\int\frac{dx}{\log x}
\]
\noindent my choice, because I conjecture that the former will give more elegant results. Thus, for example, I should very much like to know whether that function or, what is the same thing, the series
\[
x+\frac{1}{4}xx+\frac{1}{18}x^3+\text{etc.}
\]
\noindent can perhaps become 0 for certain finite values of $x$ of the form $a+bi$. I cannot yet assert it with certainty, although it seems very probable to me. If there are such values (then certainly infinitely many), these will be very remarkable quantities, and the entire series will be decomposable into infinitely many factors of the form $(1+2ax+\beta xx)$[\textsuperscript{**})]. —

\indent On a couple of other minor matters I can add only a few words this time. I should have wished that you had somewhat more fully (pag. 6[\textsuperscript{***})] at the
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) See \textit{Institutiones calculi integralis} I, loc. cit.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Cf. the letter following on S. 374 to \textsc{Bessel} of 5. Mai 1812.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{Fr. W. Bessel}, Abhandlungen II, 1876, S. 331, column 1.]
\par}
\clearpage\SourceLeaf{378}\ArithmeticHead{371}{R}{GAUSS TO LAPLACE.}
\noindent end of the note) shown how the \textls[120]{general validity} of the law of the continued fraction follows \textls[120]{by the procedure you indicated}. I had already calculated the constant $0{,}577\,{.}\,{.}\,{.}$ some time ago to 23 places in two ways from 10 and 20 terms and found it, from the 20\textsuperscript{th} onward, to differ from \textsc{Mascheroni}'s, namely $\overset{\scriptscriptstyle18}{0}60653$[\textsuperscript{*})]; I believe that my number is the correct one, but I have not kept the calculations themselves. — You will find points of contact with several of your investigations in my treatise, now nearing completion. — The derivations in Article 17.[\textsuperscript{**})], which are based on divergent series and divergent infinite products, hence on a path that is always somewhat slippery, might well still leave room for some misgivings. —\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) See \textsc{Mascheroni}, loc. cit. S. 431; the twentieth, twenty-first and twenty-second places are indeed incorrect in \textsc{Mascheroni}, whereas from the twenty-third place onward the digits are correct, up to the last (thirty-second), which must be increased by one unit. Accordingly one will suspect in \textsc{Mascheroni} a \textls[120]{printing} error. The twenty-third place, given here by \textsc{Gauss} as 3, is correctly 1, cf. also \textit{Disquisitiones circa seriem} art. 31, Werke III, S. 154, text and footnote. The digits that are incorrect in \textsc{Mascheroni} have also been given correctly by \textsc{Soldner} loc. cit. S. 13.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textsc{Fr. W. Bessel}, Abhandlungen II, 1876, S. 340, column 1.]
\par}

\NumberedItem{5}
\HistoricTitle{\textsc{Gauss} to \textsc{Laplace}.}
\begin{flushright}\bfseries Göttingen this 30. January 1812\end{flushright}
\noindent\hspace*{.22\linewidth}{\bfseries Sir}\par\smallskip
\noindent\hspace*{\parindent}I offer you a thousand thanks for the two memoirs that you did me the honor of sending[\textsuperscript{***})] and that I received in recent days. The functions you treat in them as well as the questions of probability, on which you are preparing a major work, have great appeal for me, although I myself have worked little on the latter. I recall, however, a curious problem with which I occupied myself 12 years ago, but which I did not then succeed in solving to my satisfaction[$\dagger$)]. Perhaps you will deign
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{***}) These are probably the following two treatises by \textsc{Laplace}: \textit{Mémoire sur les approximations des formules qui sont fonctions de très grands nombres et sur leur application aux probabilités}, Mémoires de l’Académie des Sciences \textbf{10} (1809), Paris 1810, S. 353 and \textit{Mémoire sur les intégrales définies et sur leur application aux probabilités etc.}, ibid. \textbf{11} (1810), Paris 1811, S. 279.]
\par\noindent\hspace*{\parindent}[$\dagger$) See diary entry Nr. 113 of 25. October 1800.]
\par}
\par\noindent\hfill 47\textsuperscript{*}\par
\clearpage\SourceLeaf{379}\ArithmeticHead{372}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\noindent to occupy yourself with it for a few moments: in that case I am sure that you will find a more complete solution. Here it is. Let $M$ be an unknown quantity between the limits 0 and 1, for which all values are either equally probable or more or less probable according to a given law: suppose it is converted into a continued fraction
\[
M=\frac{1}{a'+\dfrac{1}{a''+\text{etc.}}}
\]

\indent What is the probability that, if one stops in the expansion at a finite term, $a^{(n)}$, the following fraction
\[
\frac{1}{a^{(n+1)}+\dfrac{1}{a^{(n+2)}+\text{etc.}}}
\]
\noindent lies between the limits 0 and $x$? I denote it by $P(n,x)$, and, assuming all values of $M$ to be equally probable, I have
\[
P(0,x)=x;
\]
\noindent $P(1,x)$ is a transcendental function depending on the function
\[
1+\frac{1}{2}+\frac{1}{3}+{.}\,{.}\,{.}+\frac{1}{x}
\]
\noindent which \textsc{Euler} calls inexplicable and on which I have just reported several investigations in a memoir presented to our society of sc[iences] and soon to be printed[\textsuperscript{*})]. But in the cases where $n$ is larger, the exact value of $P(n,x)$ seems intractable. I have found, however, by very simple reasoning that for $n$ infinite one has
\[
P(n,x)=\frac{\log(1+x)}{\log 2}.
\]
\noindent But the efforts I made during my investigations to determine
\[
P(n,x)-\frac{\log(1+x)}{\log 2}
\]
\noindent for a very large value of $n$, but not an infinite one, were fruitless.
\par\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Disquisitiones circa seriem etc.}, presented to the Society of Sciences on 30. January 1812, Werke III, S. 123; see in particular S. 154 ff.]
\par}
\clearpage\SourceLeaf{380}\ArithmeticHead{373}{R}{GAUSS TO LAPLACE.}
\noindent\hspace*{\parindent}I have made use of the method of least squares since the year 1795, and I find in my papers that the month of June 1798 is the time when I brought it into relation with the principles of the calculus of probabilities: a note on this is found in a journal that I have kept on my mathematical activities since the year 1796 and that in recent days I showed to Mr. \textsc{de Lindenau}[\textsuperscript{*})].

However, my \textls[120]{frequent} applications of this method date back only to the year 1802; since that time I have made use of it, so to speak, every day in my astronomical calculations on the new planets. As I had intended since that time to bring together all the methods I had used in an extensive work (which I began in 1805 and whose manuscript, originally in German, was completed in 1806, but which, at the request of Mr. \textsc{Perthes}, I subsequently translated into Latin; printing began in 1807 and was not finished until 1809[\textsuperscript{**})]), I did not hasten to publish a separate part of it; thus Mr. \textsc{Legendre} anticipated me. Moreover, I had already communicated this same method, long before the publication of the work of Mr. \textsc{Legendre}[\textsuperscript{***})], to several people, among others to Mr. \textsc{Olbers} in 1803, who must surely remember it. Thus, could I, in my \textit{theorie des mouvement\textup{[s]} des planetes}, speak of the method of least squares, of which I had made thousands upon thousands of applications over 7 years, and whose theory I had developed, in the 3\textsuperscript{rd} section of the II.\textsuperscript{book} of this work[$\dagger$)], at least in German, long before I had seen the work of Mr. \textsc{Legendre} — I say, could I speak of this principle, which as early as 1803 I had announced to several of my friends as intended to form part of the work I was preparing, — as a \textls[120]{method borrowed} from Mr. \textsc{Legendre}? I had no idea that
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) The reference here is to the \textit{diary} entry Nr. 88 of 17. June 1798; see also the letter to \textsc{Olbers} of 24. January 1812, Werke VIII, S. 140. For what follows in general, cf. the publications and passages from letters printed in Werke VIII, S. 136—141, where, incidentally, on S. 138 and S. 139 the year 1794 — not, as in the text and in the \textit{Theoria motus}, art. 186, Werke VII, S. 253, 1795 — is given as the year since which \textsc{Gauss} had been using the method of least squares.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Theoria motus corporum coelestium}, Hamburgi 1809, Werke VII (1906), S. 1.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{A. M. Legendre}, \textit{Nouvelles Méthodes pour la détermination des orbites des comètes}, Paris 1806, dated 6. March 1805; \textsc{Abbe} also pointed in 1871 to a second paper that appeared before the \textit{Theoria motus}, namely that of the American \textsc{Adrain}: \textit{Research concerning the probabilities of the errors wich happen in making observations}, The Analyst or Mathem. Museum \textbf{1}, 1808, S. 93, who is said to have arrived at the method of least squares independently of \textsc{Legendre}.]
\par\noindent\hspace*{\parindent}[$\dagger$) Loc. cit. artt. 175—186, Werke VII (1906), S. 240—254.]
\par}
\clearpage\SourceLeaf{381}\ArithmeticHead{374}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\noindent Mr. \textsc{Legendre} could attach so much value to an idea so \textls[120]{simple} that one ought rather to be surprised that it had not been thought of in 100 years, as to take offense at my saying that I used it before him? Indeed, it would be very easy to prove it to everyone by testimony that one could not reject, if it were worth the trouble. But I thought that all those who know me would believe it on my word alone, just as I would have believed it with all my heart if Mr. \textsc{Legendre} had asserted that he had already possessed the method before 1795. I have many things in my papers, so I may perhaps lose priority of publication: but so be it, I prefer to let things \textls[120]{ripen}.
\par\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\indent Continue, Sir, to honor me with your goodwill, which I rank among the things most essential to my happiness.
\par\noindent\hfill\textsc{Ch. Fr. Gauss.}\par

\NumberedItem{6}
\HistoricTitle{\textsc{Gauss} to \textsc{Bessel}. Göttingen, 5 May 1812.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}. Leipzig 1880, S. 169–174.]}
\noindent{.}\quad{.}\quad{.}\quad{.}\quad I have had to divide my treatise on transcendental functions[\textsuperscript{*})] because it grew too long. The first part was submitted to the Society as early as January and has now already been printed. It contains, though really only as subsidiary investigations, the principal points so far concerning the transc[endental] function
\[
\Pi x=1\,{.}\,2\,{.}\,3\,{.}\,{.}\,{.}\,x
\]
\noindent and
\[
\Psi x=\frac{d\Pi x}{\Pi x\,{.}\,dx}
\]
\noindent that I can report. Also a table for both functions, or rather for log brigg. $\Pi x$, and $\Psi x$, from $x=0$ to $x=1$ at every hundredth. The first part of this table I would, since I learned from your next-to-last letter that you had calculated a similar one for $\log\Pi x$, in printing my treatise have omit-
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Disquisitiones circa seriem etc.} 1812, Werke III, S. 123.]
\par}
\clearpage\SourceLeaf{382}\ArithmeticHead{375}{R}{GAUSS TO BESSEL.}
\noindent ted, if the second, for $\Psi x$ (which Mr. \textsc{Nicolai} had carefully calculated under my supervision to 18 decimal places), were not so closely connected with it. Moreover, my table for $\log\Pi x$ is calculated to 20 decimal places, the last of which may here and there be uncertain by 1 or 2 units. Thus one can also derive from it the logarithms of all sines to as many decimal places, if one needs them. I hope soon to be able to complete the second part of my treatise as well.[\textsuperscript{*})]
\par\noindent{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\indent I am reluctant to write to you today about the reality or non-reality of the logarithmic integrals, and reluctant because, amid a press of other business, I cannot find time to write to you on this occasion as fully as I would wish and as would be necessary. Still, I cannot remain altogether silent on the matter either, and so I add a few more remarks about it, in the hope that you will not misunderstand them. It seems to me, dearest \textsc{Bessel}, that in your next-to-last letter you did not so much take up my views and reply to them as put forward some entirely new grounds for their reality. And yet it still seems to me that there must first be a definite statement as to whether the investigation, absolutely and for all time, is to concern only real arguments of the function
\[
\int\frac{e^x dx}{x}=Fx
\]
\noindent i.e., be restricted to real values of $x$, or be extended to imaginary ones as well. In each of these two cases I would express myself differently on the matter. In the latter case I regard the imaginary values of $x$ not as side dishes but as quantities just as good as the real ones, and then it is easy to show that in a transition from a negative real value of $x$ to a positive real one (specifically, a transition not through zero, for I do not admit such a transition, since one can form no clear conception of it at all, but through the imaginary values, which can be done in 1000 different ways, e.g., if you take
\[
x=a(\cos\varphi+\surd{-1}\sin\varphi)
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) The part of the letter that follows here is astronomical in content and has already been printed in volume VII of the Werke, S. 421.]
\par}
\clearpage\SourceLeaf{383}\ArithmeticHead{376}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\noindent to hold and let $\varphi$ increase from $180^{0}$ to $360^{0}$) there is no continuity unless you \textls[120]{in general} take
\[
Fx=A+\log x+x+\tfrac{1}{4}xx\ \text{etc.}
\]
\noindent to hold. — In the former case, on the other hand, if one restricts $x$ to real values alone (which, however, you do not seem to wish to do), I would say that the definition of $Fx$ is only half determined: The values of the function for positive $x$ are separated from those for negative values by an impassable gulf; they form two separate systems, between which \textls[120]{either} arbitrary choice alone or some extraneous principle, some new principle, can establish a connection. For this reason I would in this case consider it permissible to assume that $Fx$ is always real, and, because this \textls[120]{is the simplest}, to take for negative $x$
\[
Fx=A+\log(-x)+x+\tfrac{1}{4}xx+{.}\,{.}\,{.},
\]
\noindent for positive values
\[
Fx=A+\log(+x)+\text{etc.}
\]
\noindent to hold (for in my opinion one would, for that matter, have just as much \textls[120]{right} to assume one $A$ for positive values and a different one for negative values, although this would be unnatural). The extraneous or new principle that serves here to complete the definition would be that $F\omega$ and $F(-\omega)$ should approach equality more closely the smaller $\omega$ is. But the following principle seems to me \textls[120]{more appropriate} even in this case: »\textls[120]{If $\Phi(Fx)$ is a function that retains a finite value as 0 is approached indefinitely by $x$, then continuity is not to be interrupted at the point $x=0$.}« Now if, for example, I take the function
\[
e^{Fx}=y,
\]
\noindent then its continuity is evidently interrupted unless you \textls[120]{in general} take
\[
Fx=A+\log x+\text{etc.}
\]
\noindent to hold, and thus take $Fx$ to be imaginary for positive $x$ if you have taken it to be real for negative values. Thus one could imagine a case in which, with your way of conceiving of the logarithmic integrals, one would find it necessary in a problem to say that the solution is:
\clearpage\SourceLeaf{384}\ArithmeticHead{377}{R}{GAUSS TO BESSEL.}
\[
y=e^{\operatorname{li}t}
\]
\noindent as long as $t<1$ and
\[
y=-e^{\operatorname{li}t}
\]
\noindent as soon as $t>1$. —

\indent The main points I would make in reply to your \textls[120]{new} grounds are roughly as follows.

\indent 1\textsuperscript{0}. Your remark that the expansion of $f(x+\lambda)$ into a series in powers of $\lambda$ according to \textsc{Taylor}'s theorem admits exceptions seems to me in the case of the expansion of $Fx$ as
\[
A+\log x+x+\tfrac{1}{4}xx+\text{etc.}
\]
\noindent not to be quite applicable, since $\log x$ is not a power of $x$, and hence it is not actually $Fx$ but $Fx-\log x$ that is expanded into \textls[120]{such} a series, and \textls[120]{here} your ground for the exception falls away. — I do not know, moreover, that \textsc{Taylor}'s theorem can ever give an \textls[120]{incorrect} series as long as it remains \textls[120]{convergent}[\textsuperscript{*})], and as soon as it ceases to be convergent, its sum as a \textls[120]{sum} has no meaning.

\indent 2\textsuperscript{0}. You infer from
\[
\operatorname{li}x-\operatorname{li}\frac{1}{x}=C+2(\log x+\text{etc.})
\]
\noindent \textls[120]{by setting $x=1$} that $C=0$. But I do not consider this permissible, because for $\operatorname{li}1$ I can conceive of no actual quantity at all. You could \textls[120]{by the same form of proof} also deduce that $\tfrac{1}{0}=0$. If one denotes the function $\dfrac{1}{x}$ by $fx$, then $fx+f(-x)=0$. Thus $f0+f0=0$. If one therefore allows oneself to regard $f0$ as a definite quantity, it follows from this that $2f0=0$ or $f0=0$[\textsuperscript{**})].

\indent 3\textsuperscript{0}. Your remark that you regard $\operatorname{li}x$ as the sum of all the $\dfrac{dx}{\log x}$[\textsuperscript{***})] from 0 onward has already been answered implicitly in what precedes. In that case you cannot go beyond $x=1$ without resorting to a new principle.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) As is well known, this case can indeed occur in the domain of real variables, as the example cited by \textsc{Cauchy} of the expansion of $e^{-\frac{1}{x^2}}$ in powers of $x$ shows ]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) The last three sentences of this paragraph originally read differently; in a postscript dated 10 May 1812 \textsc{Gauss} replaced the original wording with that reproduced in the text.]
\par\noindent\hspace*{\parindent}$\Biggl[$\textsuperscript{***}) The manuscript reads $\displaystyle\int\frac{dx}{\log x}\mathpunct{\raisebox{.35ex}{.}}\Biggr]$
\par}
\noindent X1.\hfill48\par
\clearpage\SourceLeaf{385}\ArithmeticHead{378}{L}{ANALYSIS.\quad CORRESPONDENCE.}
\noindent\hspace*{\parindent}I wish for nothing more, dearest \textsc{Bessel}, than that you receive these remarks kindly and excuse the haste with which they were written down. Perhaps you will also be interested in the following addition to my last letter[\textsuperscript{*})]. I have, for the smallest imaginary value at which $Fx-\log x$ or
\[
\int\frac{e^x-1}{x}dx=x+\frac{1}{4}xx+\text{etc.}
\]
\noindent $=0$ holds, made a careful calculation and found
\[
\begin{aligned}
x&=3{,}183\,297\pm6{,}896\,441\surd{-1}\\
&=7{,}598\,016\,(\cos65^{0}\,12'\,20^{\prime\prime}{,}8\pm i\sin65^{0}\,12'\,20^{\prime\prime}{,}8).
\end{aligned}
\]
\noindent The next value is approximately
\[
x=3{,}796\pm13{,}296i.
\]
\noindent But as yet I recognize nothing classical in these numbers.
\par\noindent{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) See S. 370 above.]
\par}

\NumberedItem{7}
\HistoricTitle{\textsc{Gauss} to \textsc{Laplace}.}
\begin{flushright}Göttingen, 5 nov. 1812\end{flushright}
\noindent\hspace*{.27\linewidth}Sir

\indent I still owe you a thousand thanks for doing me the honor of giving me the precious gift of your \textit{Théorie des Probabilités}[\textsuperscript{**})]: Mr. \textsc{Olbers} handed me the second volume and Mr. \textsc{de Lindenau} the first. It is superfluous to say how interesting and instructive the reading of this work has been, and still is, to me. You will have received a copy of a memoir on a very general transcendental function, which I had the honor of sending you. This memoir contains only the first part of my research on this subject; I have not yet had the leisure to finish the second memoir, which will contain the continuation. Indeed, besides the usual duties of my position, the calculations of perturbations have cost me much time over the past two years. I would often be tempted to regret it, as it might perhaps [be] better
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) P. S. \textsc{Laplace}, \textit{Théorie analytique des Probabilités}, Paris 1812.]
\par}
\clearpage\SourceLeaf{386}\ArithmeticHead{379}{R}{GAUSS TO LAPLACE.}
\noindent spent than on mechanical calculations, were I not consoled by the thought of the usefulness of such work. Perhaps it will take another whole year to complete the calculations for the perturbation produced by Jupiter alone. Recently, to take a little respite after tedious calculations, I occupied myself with the celebrated problem of the attractions of an elliptic spheroid[\textsuperscript{*})]. It was you, Sir, who 30 years ago first gave its complete solution[\textsuperscript{**})], the subtlety of which I have so often admired. I flatter myself that the new way in which I treat this question will merit the attention of geometers. I have written a memoir on the subject, which will soon be read to the Royal Society and then printed among its »Commentationes«[\textsuperscript{***})]. I have the honor of offering you here an Extract of what is essential to the problem mentioned, and I beg you to present it to the Institute, several of whose members have done valuable work on the same problem. You will be pleased to see that two pages sufficed for me to obtain the complete solution.

\indent Continue, Sir, to honor me with your goodwill, and accept the assurance of the deepest esteem with which I have the honor to be your very humble servant
\begin{flushright}\textsc{Charles-Frederic Gauss}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Cf. the diary entries Nr. 142 of 26. September and Nr. 143 of 15. October 1812.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Théorie des attractions des sphéroïdes et de la figure des planètes}, Histoire de l’Académie des Sciences, Year 1782, Paris 1785, Mémoires de Math. et Phys., S. 113.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum methodo novo tractata.} Presented to the Soc. Reg. Scient. on XVIII. Mart. MDCCCXIII, Werke V, S. 1.]
\par}

\HistoricTitle{REMARKS.}
{\small
\noindent\hspace*{\parindent}The foregoing passages from letters written by \textsc{Gauss} between 21 October 1810 and 5 November 1812 give insight into the various lines of thought that \textsc{Gauss}, around the time he was writing the \textit{Disquisitiones circa seriem}, associated with the series \(F(\alpha,\beta,\gamma,x)\). \textsc{Gauss}'s interest in the logarithmic integral goes back, as the letter to \textsc{Encke} printed in Werke II, S. 444 shows, to his student days in Göttingen\textsuperscript{\(\dagger\)}); from the letter [5.] to \textsc{Laplace} printed above we learn that \textsc{Gauss} had also, as early as 1800, worked on the inexplicable function \(\Psi(x)\).

\indent For the passage in the letter [3] to \textsc{Bessel} where the \textls[100]{continuation} of the series \(F(\alpha,\beta,\gamma,x)\) on the basis of a »higher principle« is discussed, compare the concluding sentences of the posthumous art. 38. of the treatise \textit{circa seriem}, Werke III, S. 209–210. The definition of the logarithm by inversion of the exponential series, as given by \textsc{Acunha} (1790) and mentioned with approval by \textsc{Gauss} in the same letter, is found
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{\(\dagger\)}) Cf. also section [I.] of the following chapter \textit{Zur Lehre von den Reihen}.
\par\smallskip\noindent\hfill48\textsuperscript{*}
\clearpage\SourceLeaf{387}\ArithmeticHead{380}{L}{CORRESPONDENCE ON ANALYSIS.}
\noindent also in the two prize essays that \textsc{Wolfgang} and \textsc{Johann Bolyai} had submitted in 1837 to the \textsc{Jablonowski} Society of Sciences; see P. \textsc{Stäckel}, \textit{Wolfgang und Johann Bolyai, Geometrische Untersuchungen}, Leipzig 1913, I, S. 129, 245 and II, S. 228. On the notation \(\sin^2\varphi,\cos^2\varphi\) \textsc{Gauss}, in much the same way as here on S. 365, also commented publicly in 1814; see Werke IV, S. 361; cf. also \textit{Briefwechsel zwischen Gauss und Schumacher} III, S. 292.

\indent For the discussion concerning integration in the complex domain in the letter [4.] to \textsc{Bessel}\textsuperscript{*}), compare the fragment printed below as section [VI.] of \textit{Lehre von den Reihen}, \textit{Bestimmung der Convergenz der Reihen u.s.w.}

\indent For the problem in probability theory touched on by \textsc{Gauss} in the letter [5.], compare the remark on entry Nr. 113 in the \textit{diary} as printed below. On the question of priority discussed in the same letter, S. 373–374 above, the following should also be noted. In a letter addressed to \textsc{Gauss}\textsuperscript{**}) dated 31 May 1809, \textsc{Legendre} writes with regard to the method of least squares:

\indent »I will therefore not conceal from you, Sir, that I felt some regret at seeing that, in citing my memoir on pag. 221[\textsuperscript{***})], you say \textls[100]{our principle, which we have used ever since the year 1795} etc. There is no discovery that one cannot claim for oneself by saying that one had found the same thing a few years earlier; but if one does not furnish proof of it by citing where one published it, this assertion becomes pointless and is nothing more than a discourtesy to the true author of the discovery. In mathematics it very often happens that one finds the same things that have been found by others and that are well known; this has happened to me many times, but I have made no mention of it and have never called a pr[inciple] published by another before me \textls[100]{our principle}. You are rich enough in [your] own resources, Sir, to have no cause to envy anyone; and [I am] quite convinced, moreover, that I have cause to complain only of the wording and not at all of the intention \({.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\)«

\indent That \textsc{Gauss} took up this question of priority in his letter was due to a letter addressed to him by \textsc{Laplace}, dated 15 November 1811, in which the following is said with regard to the method of least squares:

\indent »Mr. \textsc{gauss} says in his work on elliptic motion that he was in possession of it before Mr. \textsc{le gendre} published it; I should very much like to know whether anything had been printed in allemagne on this method before this publication, and I ask Mr. \textsc{gauss} to be so kind as to inform me.«

\indent With regard to the \textls[100]{extract} from the treatise on the attraction of elliptic spheroids that \textsc{Gauss} had enclosed with the letter [7.] (see S. 379 above), compare the letters to \textsc{Schumacher} of 31 December 1812, \textit{Briefwechsel zwischen Gauss und Schumacher} I, 1860, S. 95, and to \textsc{Olbers} of 8 April 1813, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 515. In his reply of 20 November 1812, \textsc{Laplace} writes the following about it:

\indent »Enclosed with your letter was a very simple proof of the theorem on the attractions of elliptic spheroids. I began by reading it and was delighted by its simplicity. It produced the same effect on those members of the Institute who have worked on this subject and to whom I communicated it in accordance with your intentions. This proof bears some resemblance to a very simple proof of the same
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) This part of the letter has also been printed previously in Werke VIII, S. 90–92.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) The letter is in the \textsc{Gauss} archive; the words enclosed in brackets in the following transcription were cut out of the manuscript when the letter was opened.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Werke VII, 1906, S. 253.
\clearpage\SourceLeaf{388}\ArithmeticHead{381}{R}{REMARKS.}
\noindent theorem, given by Mr. \textsc{jvori}, an English geometer, in the second part of the Philosophical Transactions of 1809[\textsuperscript{*})]. Perhaps you are not familiar with it; I encourage you to look at it. \({.}\;{.}\;{.}\;{.}\)«

\indent This communication from \textsc{Laplace} is mentioned by \textsc{Gauss} in the \textit{Additamentum} to his treatise, Werke V, S. 21, and in his \textit{notice} of 5 April 1813 in the Göttingischen Gelehrten Anzeigen, Werke V, S. 279; see in particular S. 285.

\indent The extracts from letters by \textsc{Laplace} reproduced above, like the passages from letters [1.], [3.], [4.], [6.] to \textsc{Bessel}, are printed from the manuscripts in the \textsc{Gauss} archive, while those to \textsc{Laplace} are printed from the copies held there. There are copies of 8 letters from \textsc{Gauss} to \textsc{Laplace}, the originals of which are in private hands in Paris; the copies were made in 1877 and certified by J. \textsc{Bertrand}, then the presiding secretary of the Paris Academy of Sciences.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) \textsc{James Ivory}, \textit{On the Attractions of homogeneous Ellipsoids} Philosophical Transactions of the Royal Society of London 1809, S. 345.
\par
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}
\clearpage}

\clearpage\NoSourceHead\SourceLeaf{389}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\HistoricTitle{[ON THE THEORY OF SERIES.]}
\SourceGroup{I}
\HistoricTitle{NEW METHOD BY WHICH THE SUM OF THE DIVERGENT SERIES\\
\(1-1+2-6+24-\text{etc.}\ [=]\ 0{,}5963\,{.}\,{.}\,{.}\)\\
CAN BE FOUND.}
\HistoricCitation{[A leaf in Fa, box 46a]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Let
\begin{equation}
x-x^2+2x^3-6x^4+\text{etc.}=\xi\tag*{[1]}
\end{equation}
\noindent and one will find
\begin{equation}
\xi+xx\xi'-x=0.\tag*{[2]}
\end{equation}
\noindent This different[ial] eq[uation] must be integrated so that for \(x=0,\ \xi=0\); the value of \(\xi\) for \(x=1\), which we call \(c\)[\textsuperscript{*})], is the sum sought.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}By repeated differentiation we obtain the following equat[ions]:
\[
\begin{gathered}
\xi+xx\xi'-x=0\\
(1+2x)\xi'+xx\xi''-1=0\\
2\xi'+(1+4x)\xi''+xx\xi'''=0\\
6\xi''+(1+6x)\xi'''+xx\xi^{\mathrm{IV}}=0\\
12\xi'''+(1+8x)\xi^{\mathrm{IV}}+xx\xi^{\mathrm{V}}=0\\
\text{etc.}
\end{gathered}
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) In the manuscript this value is denoted by \(e\).]\par}
\clearpage\endgroup

\clearpage\SourceLeaf{390}\ArithmeticHead{383}{R}{SUMMATION OF A DIVERGENT SERIES.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}It follows from this that for \(x=1\)
\[
\begin{aligned}
\xi&=c\\
\xi'&=-c+1\\
\xi''&=+3c-2\\
\xi'''&=-13c+8\\
\xi^{\mathrm{IV}}&=+73c-44\\
\xi^{\mathrm{V}}&=-501c+300\\
\xi^{\mathrm{VI}}&=+4051c-2420\\
\xi^{\mathrm{VII}}&=-37633c+22460.
\end{aligned}
\]
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Hence the value of \(\xi\) for \(x=1-\omega\)
\begin{equation}
\left\{\begin{aligned}
&c\left(1+\omega+\frac32\omega^2+\frac{13}{6}\omega^3+\frac{73}{24}\omega^4+\frac{501}{120}\omega^5+\text{etc.}\right)\\[.5em]
&-\left(\omega+\omega^2+\frac86\omega^3+\frac{44}{24}\omega^4+\frac{300}{120}\omega^5+\frac{2420}{720}\omega^6+\text{etc.}\right)
\end{aligned}\right.\tag*{[3]}
\end{equation}
\noindent These series converge if \(\omega<1\).
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Finally, one has
\begin{equation}
c=\frac{\omega+\omega\omega+\frac86\omega^3+\text{etc.}}{1+\omega+\frac32\omega^2+\text{etc.}}\tag*{[4]}
\end{equation}
\begin{equation}
{}=1-\frac16\omega^2-\frac16\omega^3-\frac18\omega^4-\frac7{90}\omega^5-\frac{37}{1008}\omega^6-\frac{17}{3360}\omega^7\,{.}\,{.}\,{.}\tag*{[5]}
\end{equation}
\noindent for \(\omega=1\); thus
\[
\setlength{\arraycolsep}{.4pt}
\begin{array}{r@{\quad}r@{}rrrr}
[1-]c={}&0{,}&1&6&6&7\\
&&1&6&6&6\\
&&1&2&5&{.}\\
&&&7&7&8\\
&&&3&6&7\\ \cline{2-6}
&&5&7&2&8\\
&&&&5&1
\end{array}
\]
\clearpage\SourceLeaf{391}\ArithmeticHead{384}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begin{center}[6]\end{center}
\begin{equation}
(A+ax)y+(B+bx)y'+(C+cx)y''\,{.}\,{.}\,{.}=0\tag*{[6]}
\end{equation}
\begin{equation}
Pe^{px}+Qe^{qx}+{.}\,{.}\,{.}\tag*{[7]}
\end{equation}
\[
\left.\begin{aligned}
&A{.}\,P+BPp\,{.}\,{.}\,{.}\\
&+A{.}\,Q+BQq\,{.}\,{.}\,{.}
\end{aligned}\right\}=0
\]
\begin{equation}
\frac1x y+xy'=1\tag*{[8]}
\end{equation}
\begin{equation}
-\frac1{xx}y+\left(1+\frac1x\right)y'+xy''=0\text{[\textsuperscript{*})]}\tag*{[9]}
\end{equation}
\begin{equation}
y=e^{\alpha x}+e^{\beta x}\tag*{[10]}
\end{equation}
\begin{equation}
\frac{\int e^{-1:x}dx:x}{e^{-1:x}}\mathpunct{\raisebox{.45ex}{.}}\tag*{[11]}
\end{equation}
\ClosingRule
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\(\Bigl[\)\textsuperscript{*}) The manuscript erroneously reads: \(\displaystyle\frac1x y+\left(1-\frac1{xx}\right)y'+xy''=0.\Bigl]\)\par}
\par\endgroup\ArithmeticHead{384}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}

\ArithmeticHead{384}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}[7.]\par\medskip
\rule{.36\linewidth}{.4pt}\par\smallskip
{\small[Entries in \textsc{Leiste}.]}\par\smallskip
\rule{.36\linewidth}{.4pt}
\end{center}
\noindent{\small[S. 58]}
\[
\begin{aligned}
1-x+\frac{xx}{4}-\frac{x^3}{36}+\text{etc.}&=\varphi\\[.5em]
x-\frac{x^2}{2}+\frac{x^3}{12}-\text{etc.}&=\psi\\[.5em]
\varphi'=-\psi:x,\qquad\psi'&=\varphi.
\end{aligned}
\]
\noindent{\small[S. 65]}
\[
z=1-x+\frac{x^2}{4}-\frac{x^3}{4{.}9}+{.}\,{.}\,{.}\ [=\varphi]
\]
\[
x\frac{dz}{dx}=-x+\frac{x^2}{2}-\frac{x^3}{4{.}3}+\frac{x^4}{4{.}9{.}4}\text{etc.}\ [=-\psi]
\]
\begin{equation}
x\frac{d^2z}{dx^2}+\frac{dz}{dx}+z=0.\tag*{[12]}
\end{equation}
\begin{equation}
\begin{aligned}[t]
z=yx^m,\qquad\frac{dz}{dx}&=mx^{m-1}y+x^m\frac{dy}{dx}\\[.7em]
\frac{d^2y}{dx^2}+\frac{2m+1}{x}\frac{dy}{dx}&+\left(\frac{mm}{xx}+\frac1x\right)y\ [=0]
\end{aligned}\tag*{[13]}
\end{equation}
\clearpage\SourceLeaf{392}\ArithmeticHead{385}{R}{SUMMATION OF A DIVERGENT SERIES.}
\begin{equation}
m=-\tfrac12\tag*{[14]}
\end{equation}
\begin{equation}
\frac{d^2y}{dx^2}+\left(\frac14\,\frac1{x^2}+\frac1x\right)y\ [=0].\tag*{[15]}
\end{equation}
\ClosingRule
\begin{center}[8.]\par\medskip
\rule{.36\linewidth}{.4pt}\par\smallskip
{\small[From the \textit{diary}, Nr. 82.]}\par\smallskip
\rule{.36\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}For the series
\begin{equation}
x-\frac12x^2+\frac1{12}x^3-\frac1{144}x^4\,{.}\,{.}\,{.}\ [=\psi]\tag*{[16]}
\end{equation}
\noindent we considered the sum and found it \(=0\), if
\begin{equation}
2\surd x+\frac3{16}\,\frac1{\surd x}-\frac{21}{1024}\,\frac1{\surd x^3}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi\text{[\textsuperscript{*})]}\tag*{[17]}
\end{equation}
\begin{flushright}Brunsv[igae,] Oct. 16. [1797]\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) In the manuscript the third term on the left of the equals sign has \(\surd{.}\,3x\) instead of \(\surd x^3\); cf. the confirmation of the above formula in the \textls[120]{Remarks}, S. 389]\par}
\par\endgroup\ArithmeticHead{385}{R}{SUMMATION OF A DIVERGENT SERIES.}

\ArithmeticHead{385}{R}{SUMMATION OF A DIVERGENT SERIES.}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}REMARKS.\end{center}
\noindent\hspace*{\parindent}The problem of finding the »sum« of the divergent series
\begin{equation}
1-1+2!-3!+4!-5!+{.}\,{.}\,{.}\tag*{(\(\alpha\))}
\end{equation}
\noindent was taken up by \textsc{Euler} in his treatise \textit{De seriebus divergentibus}\textsuperscript{**}). The series, as \textsc{Euler} (loc. cit. S. 213, § 13) remarks, is »called hypergeometric by \textsc{Wallisio}, furnished with alternating signs«\textsuperscript{***}). In art. 1. of the preceding fragment \textsc{Gauss} follows \textsc{Euler} entirely. \textsc{Euler} forms (loc. cit. § 19, S. 220) the series [1], shows that it formally satisfies the differential equation [2], then represents the general solution of [1] in the form [11] and defines the »sum« of \((\alpha)\) by the equation
\begin{equation}
c=1-1+2-6+{.}\,{.}\,{.}=e\int_0^1e^{-\frac1x}\frac{dx}{x}\mathpunct{\raisebox{.45ex}{.}}\tag*{(\(\beta\))}
\end{equation}
\noindent By transforming the series [1] into a continued fraction (loc. cit. § 21, S. 224), \textsc{Euler} then finds for \(c\) the value \(0{,}5963473621237\)\textsuperscript{\(\dagger\)}). In the sense of H. \textsc{Poincaré}, one may state the relation of the divergent
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{**}) Novi Commentarii Acad. Petropol. \textbf{5} (1754/5) 1760, S. 205
\par\noindent\hspace*{\parindent}\textsuperscript{***}) According to J. \textsc{Wallis} (\textit{Arithmetica infinitorum}, 1655, Proposition 190), a series is called hypergeometric if its \(n\)-th term is the product of the first \(n\) terms of an arithmetic series. \textsc{Gauss} also uses this technical term in art. 29 of the treatise \textit{circa seriem}, Werke III, S. 159.
\par\noindent\hspace*{\parindent}\textsuperscript{\(\dagger\)}) In the \textit{Institutiones calculi differentialis}, 1755, Part Two, Cap. I, § 10, III (L. \textsc{Euleri} Opera
\par}
\par\smallskip\noindent X1.\hfill49
\clearpage\SourceLeaf{393}\ArithmeticHead{386}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent power series [1] to the differential equation [2], which it formally satisfies, as follows: the expression
\[
\frac1{x^n}\bigl(\xi_0-x+1!x^2-2!x^3+{.}\,{.}\,{.}+(-1)^n(n-1)!x^n\bigr),
\]
\noindent where
\begin{equation}
\xi_0=e^{\frac1x}\int_0^x e^{-\frac1x}\frac{dx}{x}\tag*{(\(\gamma\))}
\end{equation}
\noindent holds, approaches the limit zero for every positive integer value of \(n\) when \(x\) approaches the point \(x=0\) as a positive real quantity\textsuperscript{*}); one says that the series [1] represents the solution \((\gamma)\) of the differential equation [2] asymptotically for small positive values of \(x\).

\indent\textsc{Gauss}, in order to determine the constant defined by equation \((\beta)\), namely \(c\), takes the following course in artt. 2.—5. of the preceding note. He expands the general solution of the differential equation [2] in powers of \(\omega=1-x\); convergent in the neighborhood of the regular point \(x=1\), i.e., for \(|\omega|<1\), this expansion [3] depends linearly on the value \(c\) that the solution takes at \(x=1\); in [3], specifically, the series multiplied by \(c\) is the expansion of \(e^{\frac1x-1}\), and the series in parentheses in the second line is the expansion of
\[
-e^{\frac1x}\int_1^x e^{-\frac1x}\frac{dx}{x}
\]
\noindent in powers of \(\omega\). In [4], then, the quotient on the right of the equals sign represents the function
\begin{equation}
-e\int_1^x e^{-\frac1x}\frac{dx}{x}=e\int_0^\omega e^{-\frac1{1-\omega}}\frac{d\omega}{1-\omega}\tag*{(\(\delta\))}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent omnia, ser. I, vol. 10, S. 225) \textsc{Euler} considers the divergent series
\begin{equation}
1-2!+3!-4!+{.}\,{.}\,{.}\tag*{(\(\alpha'\))}
\end{equation}
\noindent and gives its »sum« as \(0{,}4036524077\), which differs in the last four places from the value \(1-c\). That the last places of the value given by \textsc{Euler} in the \textit{Calculus differentialis} for the »sum« of \((\alpha')\) are incorrect is noted by \textsc{Mascheroni} in his \textit{Adnotationes} cited above on S. 369, footnote, see loc. cit. S. 426), where the relation between the »sum« \(c\) of the series \((\alpha)\) and the \textsc{Euler-Mascheroni} constant \(A=0{,}57721\,{.}\,{.}\,{.}\)
\[
c+e\left(A-1+\frac1{2{.}2!}-\frac1{3{.}3!}+\frac1{4{.}4!}-{.}\,{.}\right)=0
\]
\noindent is derived by him. The solution [11] of the differential equation [2] is converted by the transformation \(x=-\dfrac1{\log z}\), if one also takes \(0\) as the lower limit of the integral, into \(-\dfrac1z\operatorname{li}z\); the series [1] becomes, under the same transformation, the divergent expansion of the logarithmic integral given by \textsc{Mascheroni} loc. cit. S. 426 in equation (3).
\par\noindent\hspace*{\parindent}\textsuperscript{*}) Cf. J. \textsc{Horn}, \textit{Über das Verhalten der Integrale einer linearen Differentialgleichung erster Ordnung in der Umgebung einer Unbestimmtheitsstelle}, \textsc{Crelles} Journal für Mathematik \textbf{120}, 1899, S. 1, where on S. 17 this very differential equation [2] is treated as an example.
\par}
\clearpage\SourceLeaf{394}\ArithmeticHead{387}{R}{REMARKS ON THE THEORY OF SERIES.\quad SECTION I.}
\noindent and in [5] the expansion of this function in the neighborhood of \(x=1\) or \(\omega=0\) appears on the right of the equals sign, after suppression of the factor \(\omega\).

\indent The function \((\delta)\) approaches the limit \(c\) when \(x\), with an argument lying between \(-\dfrac\pi2\) and \(\dfrac\pi2\), approaches the point \(0\), and hence certainly when the approach takes place between two chords drawn from \(x=0\) in the circle of convergence of the series appearing in [5]. \textsc{Gauss}'s statement that this series for \(\omega=1\) or \(x=0\) represents the constant defined by equation \((\beta)\), namely \(c\), will thus\textsuperscript{*}) be confirmed if one succeeds in proving the convergence of that series for \(\omega=1\). \textsc{Gauss} has not supplied this proof of convergence in the present note, but it can be given in the following way.

\indent As L. \textsc{Fejér} has shown\textsuperscript{**}), the coefficients of the expansion
\[
\frac{e{.}\,e^{-\frac1{1-\omega}}}{1-\omega}=\gamma_0+\gamma_1\omega+\gamma_2\omega^2+{.}\,{.}
\]
\noindent have the asymptotic representation
\[
\gamma_n=\sqrt{\frac e\pi}\,\frac{\sin\left(2\surd n+\frac\pi4\right)+\frac{\lambda(n)}{n^{\frac14}}}{n^{\frac14}},\qquad(n=1,2,3,{.}\,{.}\,{.}),
\]
\noindent where \(\lambda(n)\) is smaller in absolute value for every \(n\) than a constant that can be specified. From this there follow for the expansion of the function \((\delta)\)
\[
e\int_0^\omega e^{-\frac1{1-\omega}}\frac{d\omega}{1-\omega}=g_1\omega+g_2\omega^2+g_3\omega^3+{.}\,{.}\,{.}
\]
\noindent two consequences that we take from a letter by L. \textsc{Fejér}. »First, one has
\[
|g_n|=\left|\frac{\gamma_{n-1}}n\right|<\frac{\text{const.}}{n^{\frac54}},
\]
\noindent which shows the unconditional convergence of the series
\[
g_1+g_2+g_3+{.}\,{.}\,{.},
\]
\noindent i.e., of the series [5] for \(\omega=1\). Second, the asymptotic representation of \(\gamma_n\) shows that the \(g_n\) fall into infinitely many groups in which the positive and negative signs prevail alternately«. —

\indent The latter circumstance explains why \textsc{Gauss}, in his summation (at the end of art. 5, S. 383) of the first terms, obtained a poor approximation to the true value of the constant \(c\).
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) By a well-known theorem of \textsc{Abel}, see Oeuvres, nouv. édit. I, Christiania 1881, S. 223, Theorem IV, cf. A. \textsc{Pringsheim}, Münchener Sitzungsberichte \textbf{27}, 1897, S. 347.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) See Comptes Rendus \textbf{147}, Paris 1908, S. 1040; the proof, which is based on a procedure given by \textsc{Riemann} in his habilitation thesis on trigonometric series (§ 13, \textsc{Riemanns} Werke, 2. Aufl., S. 260 ff.), is carried out in the Mathem. und naturw. Anzeiger (Értesitö) der ungar. Akademie der Wissensch. \textbf{27}, 1909, S. 1; one finds another proof of \textsc{Fejér}'s formula in O. \textsc{Perron}, Archiv der Mathem. und Physik, 3. series, \textbf{22}, 1914, S. 329.
\par}
\begin{flushright}49\textsuperscript{*}\end{flushright}
\clearpage\SourceLeaf{395}\ArithmeticHead{388}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\indent In art. [6.] \textsc{Gauss} then tried to clarify the relation of the divergent series [1] to the differential equation [2] by establishing a connection with the investigations of \textsc{Laplace} on the homogeneous linear differential equation with linear coefficients (see equation [6])\textsuperscript{*}). Formula [7] clearly points to the asymptotic series ansatzes of \textsc{Laplace}. \textsc{Gauss} passes by differentiation from the differential equation [2] or [8] to the second-order homogeneous linear differential equation [9], for which, if one introduces \(\dfrac1x\) as the new independent variable, the form
\begin{equation}
x\frac{d^2y}{dx^2}+(1-x)\frac{dy}{dx}-y=0\tag*{\([9]'\)}
\end{equation}
\noindent is obtained. This equation \([9]'\) is indeed a special case of \textsc{Laplace}'s differential equation [6]; it is not expressly given in \textsc{Gauss}'s text, but the ansatz [10], which, like [7], belongs to the asymptotic representation near \(x=\infty\), refers not to [9] but to \([9]'\).

\indent To the fragment comprising artt. 1.—[6.] we have added, in artt. [7.] and [8.], two other notes, which are closely connected in particular with the considerations of art. [6.]. The series introduced in [7.], \(\varphi\) and \(\psi\), are so-called \textsc{Bessel} or cylinder functions, and in the notation now customary we have
\[
\varphi=J_0(2\sqrt{x}),\quad\psi=-x\varphi'=-\sqrt{x}\,J'_0(2\sqrt{x})=\sqrt{x}\,J_1(2\sqrt{x}),
\]
\noindent where
\[
\begin{aligned}
J_0(t)&=\sum_{n=0}^\infty\frac{(-1)^n}{(n!)^2}\left(\frac t2\right)^{2n},\\[.5em]
J_1(t)&=\sum_{n=0}^\infty\frac{(-1)^n}{n!(n+1)!}\left(\frac t2\right)^{2n+1}
\end{aligned}
\]
\noindent hold\textsuperscript{**}). The differential equation [12], which \(\varphi\) satisfies, is a special case of \textsc{Laplace}'s equation [6] of art. [6.]. That \textsc{Gauss} considered the asymptotic representations, valid for large values of \(x\), of the entire transcendental functions \(\varphi\) and \(\psi\) is shown by the note reproduced in art. [8.], No. 82 of the \textit{diary}, where in equation [17] an asymptotic determination of the zeros of the function \(\psi\) is given\textsuperscript{***}) J. \textsc{Horn} confirms equation [17] by the following calculation.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) See \textsc{de la Place}, \textit{Mémoire sur les approximations des formules qui sont fonctions de très-grands nombres}, Histoire de l’Académie des Sciences, year 1782, Paris 1785, Mémoires, S. 1 ff.; see especially S. 47 ff.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) The function \(J_0(t)\) is probably first found in \textsc{Daniel Bernoulli}, \textit{Theoremata de oscillationibus corporum etc.} Commentarii Acad. Petrop. \textbf{6} (1732/33) 1738, S. 116, 118, and the differential equation that it satisfies is found in the same journal \textbf{7} (1734/35) 1740, S. 171. The general \textsc{Bessel} function \(J_\nu(t)\) occurs in \textsc{Euler}'s treatise \textit{De motu vibratorio tympanorum}, Novi Commentarii Acad. Petropol. \textbf{10}, (1764) 1766, S. 243, on S. 256; \textsc{Gauss} certainly knew this treatise.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) The asymptotic representation of \(J_0(t)\) was first published by S. D. \textsc{Poisson}, \textit{Sur la distribution de la chaleur dans les corps solides}, Journal de l’École Polytechnique, cah. 19, 1823, S. 249, on S. 350; the analogous representation for \(J_1(t)\) was probably first given by P. A. \textsc{Hansen}, \textit{Ermittelung der absoluten Störungen u.s.w.} Part I, Schriften der Sternwarte Seeberg, Gotha, 1843, S. 115, § 51, in whose footnote on S. 116 one also finds the asymptotic formula
\par}
\clearpage\SourceLeaf{396}\ArithmeticHead{389}{R}{REMARKS ON THE THEORY OF SERIES.\quad SECTION I.}
\indent »For the \textsc{Bessel} function \(J_1(x)\) one has\textsuperscript{*}) the asymptotic representation
\[
J_1(x)=\sqrt{\frac2{\pi x}}\left\{P\cos\left(\frac{3\pi}4-x\right)+Q\sin\left(\frac{3\pi}4-x\right)\right\},
\]
\noindent where
\[
P=1+\frac{15}{128x^2}-{.}\,{.}\,{.},\quad Q=\frac3{8x}-\frac{105}{1024x^3}+{.}\,{.}\,{.}
\]
\noindent hold. The equation \(J_1(x)=0\) can thus be written
\[
\operatorname{cotg}\left(\frac{3\pi}4-x\right)=\operatorname{tg}\left(x-\left(k+\frac14\right)\pi\right)=-\frac QP=-\frac3{8x}+\frac{75}{512x^3}\,{.}\,{.}\,{.},
\]
\noindent where \(k\) denotes an integer; from this it follows that
\[
\left(k+\frac14\right)\pi-x=\operatorname{arctg}\left(\frac3{8x}-\frac{75}{512x^3}\,{.}\,{.}\,{.}\right)=\frac3{8x}-\frac{21}{128x^3}\,{.}\,{.}\,{.},
\]
\noindent thus
\[
x+\frac3{8x}-\frac{21}{128x^3}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi.
\]
\noindent From the equation \(\psi=0\) or \(J_1(2\sqrt{x})=0\) it therefore follows that
\[
2\sqrt{x}+\frac3{16\sqrt{x}}-\frac{21}{1024x\sqrt{x}}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi,
\]
\noindent which agrees with formula [17]«.

\indent It is thus established that \textsc{Gauss} knew the asymptotic representation of the function \(\psi\), at least to the extent that it is used in the preceding calculation, on 16 October 1797, when he wrote diary entry No. 82. The Leiste note in art. [7.] and the slip containing artt. 1.—[6.] probably also date from the same time. Investigations into \textsc{Kepler}'s problem, which \textsc{Gauss} carried out some years later and which are connected with the approaches discussed here, are printed further below in Section [VII.]; cf. the remarks on Section [VII.] and on the correspondence following that section.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\[
\lambda=\frac12\pi\left(k+\frac12\right)-\frac3{32\lambda}+\frac{21}{2048\lambda^3}-\frac{1899}{327680\lambda^5}\pm\text{etc.}
\]
\noindent set out for the roots of the equation \(J_1(t)=0\). As one can see, this formula agrees with \textsc{Gauss}'s equation [17].
\par\noindent\hspace*{\parindent}\textsuperscript{*}) See \textsc{Hansen} loc. cit.
\par}
\ClosingRule
\clearpage\endgroup

\clearpage\NoSourceHead\SourceLeaf{397}
\SourceGroup{II}
\HistoricTitle{FUNDAMENTAL CONCEPTS OF THE THEORY OF SERIES.}
\HistoricCitation{[Manuscript of 6 pages in Fa, box 46 a.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}The aggregate of any number of arbitrary quantities may be called \textls[120]{a series} in the wider sense of the word; this extension of the concept, however, would be of little use, and in higher mathematics one therefore restricts the term \textls[120]{series} to the aggregate of those quantities that, insofar as one assigns each of them its own \textls[120]{position}, i.e. the first quantity, the second, the third, etc., are distinguished. are all determined \textls[120]{according to a principle}. The essential character of a series is thus that for every position in it the corresponding quantity (the \textls[120]{term} of the series) is at once completely determined, and that it is therefore regarded as possible, as soon as one knows the principle according to which the series is formed (its \textls[120]{law}), to continue it as far as one wishes. The position of each term is denoted by a number, which is called its \textls[120]{index}, so that 1 is the index of the first term, 2 that of the second, etc.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}The concept of a series given here is broader in scope than the usual one, since one defines it as the aggregate of the values that a function of one variable quantity takes on when one successively sets this variable quantity \(=1,\,2,\,3\) etc., unless one is also willing to take the term function in a broader sense
\clearpage\SourceLeaf{398}\ArithmeticHead{391}{R}{FUNDAMENTAL CONCEPTS OF THE THEORY OF SERIES.}
\noindent than has hitherto been done. For according to this definition, the series of prime numbers \(1,\,2,\,3,\,5,\,7\) etc., for example, or any series derived from it, such as
\[
1,\ \frac14,\ \frac19,\ \frac1{25},\ \frac1{49},\ \frac1{121}\ \text{u. s. f.}
\]
\noindent would not be included among series, which is less in keeping with usage. By way of distinction, one may call series in which each term is represented by an analytic function of the index \textls[120]{analytic} series, just as one customarily calls the function itself, represented in general form. the \textls[120]{general term} of the series.

\begin{center}3.\end{center}
\noindent\hspace*{\parindent}If a series \(a',\,a'',\,a'''\) etc. \({.}\,{.}\,{.}\ [R]\), in which for every finite index the corresponding term takes on a finite real value, is such that, however far one continues it, no term occurs in it that is greater\textsuperscript{*}) than a given quantity \(\lambda\), then one may call \(\lambda\) an upper bound for the series (a limit above the series, an upper limit); if, on the other hand, no quantity is large enough to be called an upper bound in this sense, or in other words, if one can reach in the series quantities as large as one wishes or larger, provided only that one continues it far enough, one says that the series has no upper bound. It is clear that if \(\lambda\) is an upper bound of the series \([R]\), every quantity greater than \(\lambda\) will likewise be an upper bound of the series, and if \(\lambda\) itself is not already the least upper bound, there will be still smaller ones than \(\lambda\); now, however, it is self-evident that there are quantities smaller than \(\lambda\) that can no longer be called upper bounds of the series; hence if one lets \(\lambda\) decrease continuously through all intermediate quantities, one must necessarily arrive at a least upper bound \(L'\), which will therefore have the
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\textsuperscript{*}) The words greater and smaller are always understood here with regard to the signs, unless the contrary is stated, so that 0 and every positive quantity are greater than every negative one, and of two negative quantities the one that would be the smaller without regard to the sign is called the greater. The expressions increase and decrease are to be understood in the same way.\par}
\clearpage\SourceLeaf{399}\ArithmeticHead{392}{L}{ANALYSIS.\quad POSTHUMOUS PAPERS.}
\noindent property that no term of the series \([R]\) is greater than \(L'\), but that in this series, provided only that it is continued far enough, terms may occur that are greater than any other quantity smaller than \(L'\).

\indent In quite a similar way, \(\mu\) may be called a lower bound (a lower limit) of the series \([R]\) if no term can occur in it that is smaller than \(\mu\), from which it is at once evident what is meant by series that have no lower bound. For every series that has lower bounds, there will be a greatest lower bound \(M'\), so that any quantity greater than \(M'\) can no longer be called a lower bound of the series. — Since we need only these least upper and greatest lower bounds, we shall henceforth call them simply the upper bound and the lower bound and thus set aside entirely the preceding, more general concept of an upper or lower bound, which we have used only to derive the present one.

\indent Moreover, one readily sees that there are two different ways in which a quantity \(L'\) can be the upper bound of a series; namely, either when there is in fact a term (or several) in the series, that [it] is equal to \(L'\), while all the others are smaller, or when, although no term equal to the quantity \(L'\) can occur in the series, there nevertheless occur, if \([R]\) is continued far enough, terms that differ from \(L'\) by as little as one wishes. Exactly the same holds for lower bounds.

\indent In this way there are four different kinds of series:
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\labelwidth}{2.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.35em}\setlength{\parsep}{0pt}}
\item[I.] Series that have neither an upper nor a lower bound, for example, \(1,\allowbreak\,-2,\allowbreak\,+3,\allowbreak\,-4,\allowbreak\,+5\) etc.
\item[II.] Series that have no upper but a lower bounds, such as \(1,\,2,\,3,\,4\) etc., with the lower bound 1.
\item[III.] Series that have no lower but an upper bound, such as \(-1,\,-2,\,-3\) etc.
\item[IV.] Series that have both an upper and a lower bound. These two bounds will always be unequal unless all the terms of the series are equal to one another. For example, \(\frac12,\,\frac23,\,\frac34,\,\frac45\) etc., with the upper bound 1 and the lower \(\frac12\).
\end{list}
\indent The last kind of series is the most important for us here.

\clearpage\SourceLeaf{400}\ArithmeticHead{393}{R}{FUNDAMENTAL CONCEPTS OF THE THEORY OF SERIES.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}If the series \(a',\,a'',\,a'''\) etc. has the upper bound \(L'\), one easily sees that the same series with the first term omitted, or the series \(a'',\,a'''\) etc., must also have an upper bound \(L''\), and indeed \(L''\) will be smaller than \(L'\) if \(a'=L'\) and the following terms are all smaller by at least a definite quantity; otherwise one will have \(L''=L'\), but in no case \(L''>L'\). In the same way the series \(a''',\,a^{\mathrm{IV}}\) etc. will have the upper bound \(L'''\), the series \(a^{\mathrm{IV}},\,a^{\mathrm{V}}\) etc. the upper bound \(L^{\mathrm{IV}}\) etc., and so all these upper bounds will form a new series \(L',\,L'',\,L''',\,L^{\mathrm{IV}}\) etc., in which no term can be greater[\textsuperscript{*})] than the preceding one. Thus one derives from the original series \(-1,\,-2,\,-3\) etc. the series \(-1,\,-2,\,-3\) etc. as the series of upper bounds, which coincides with the original series itself; from the series
\[
\frac12,\ \frac23,\ \frac34\ \text{u. s. f.}
\]
\noindent this series \(1,\,1,\,1\) etc., in which all the terms are 1; from the series
\begin{equation}
1,\ \frac12,\ -\frac14,\ -\frac38,\ -\frac1{16},\ \frac5{32},\ \frac7{64},\ -\frac3{128}\ \text{u. s. f.,}\tag*{[1]}
\end{equation}
\noindent which by expansion of the fraction
\begin{equation}
\frac1{1-\frac12x+\frac12xx}\tag*{[2]}
\end{equation}
\noindent is obtained\textsuperscript{**}), this series
\[
1,\ \frac12,\ \frac5{32},\ \frac5{32},\ \frac5{32},\ \frac5{32},\ \frac7{64},\ \frac{23}{1024}\ \text{u. s. f.}
\]
\noindent In the same way, if the series \(a',\,a'',\,a''',\,a^{\mathrm{IV}}\) etc. has a lower bound \(M'\), the series \(a'',\,a'''\) etc., \(a''',\,a^{\mathrm{IV}}\) etc., \(a^{\mathrm{IV}},\,a^{\mathrm{V}}\) etc. etc. will also have lower bounds \(M'',\,M''',\,M^{\mathrm{IV}}\) etc., and these will form a new series \(M',\,M'',\,M''',\,M^{\mathrm{IV}}\) etc., in which no term can be smaller than the preceding one.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) The manuscript has: \textls[120]{smaller}.]
\par\noindent\hspace*{\parindent}\textsuperscript{**}) The grounds on which the formation of these series rests will be set forth elsewhere.
\par}
\par\smallskip\noindent X1.\hfill50
\clearpage\endgroup

\clearpage\SourceLeaf{401}\ArithmeticHead{394}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}If both circumstances obtain together, so that the original series has both an upper and a lower limit, or belongs to the IV\,th kind, then no term can occur in [the] series \(L',\,L'',\,L'''\) etc. that is less than any term of the series \(M',\,M'',\,M'''\) etc. For suppose that \(L'<M^m\); then, if \(n\) denotes any integer that is less than 1 and \(m\) (or equal to the smaller of the two), one would have \(L^n\leqq L'\), \(M^n\geqq M^m\) and consequently \(L^n<M^n\), which is a contradiction, since \(L^n\) denotes the upper and \(M^n\) the lower limit of one and the same series \(a^n,a^{n+1},a^{n+2}\) etc. — From this it now follows readily that the series \(L',\,L'',\,L'''\) etc. will have a lower limit, while the series \(M',\,M'',\,M'''\) etc. will have an upper limit; the former we shall denote by \(L\), the latter [by] \(M\)\textsuperscript{*}), and one readily sees that \(L\) cannot be less than \(M\), but that either \(L>M\) or \(L=M\) must hold. We call \(L\) the ultimate upper limit of the original series \([R]\), and \(M\) its ultimate lower limit. At the same time it is clear that \(L,\,M\) will also be the two ultimate limits of the series \(a'',\,a''',\,a^{\mathrm{IV}}\) etc.; \(a''',\,a^{\mathrm{IV}}\) etc. etc., or that in determining the ultimate limits of a series one may omit as many of its initial terms as one wishes.
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}\textls[120]{Definition}. If in a series of the fourth kind the ultimate upper limit and the ultimate lower limit are equal to one another, one calls them the \textls[120]{absolute} limit of the series.
\begin{center}6.\end{center}
\noindent\hspace*{\parindent}\textls[120]{Theorem}. If \(a,\,a',\,a''\) etc. is a series that has the absolute limit \(A\); \(b,\,b',\,b'',\,b'''\) etc. a series whose absolute limit is \(B\), then the series \(a+b,\,a'+b',\,a''+b''\) etc. has the absolute limit \(A+B\).
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\textsuperscript{*}) The former series will also have an upper limit \(L'\), and the second a lower limit \(M'\), neither of which, however, need be considered further.\par}

\clearpage\SourceLeaf{402}\ArithmeticHead{395}{R}{REMARKS ON THE THEORY OF SERIES. SECTION II.}
\begin{center}REMARKS.\end{center}
\noindent\hspace*{\parindent}The concepts and theorems that \textsc{Gauss} develops in the foregoing fragment were formulated and made known by other mathematicians long before the first publication of this note (1912 in fascicle III of the \textit{Materialien zu einer wissenschaftlichen Biographie von Gauss}, S. 136). What \textsc{Gauss} calls the least upper or greatest lower limit is usually traced back to B. \textsc{Bolzano}\textsuperscript{*}); following M. \textsc{Pasch}\textsuperscript{**}), one uses the terms upper and lower \textls[120]{bound}, respectively. What \textsc{Gauss} designates as the ultimate upper or ultimate lower limit appears in \textsc{Cauchy} as the greatest or the least of the limits\textsuperscript{***}); P. \textsc{du Bois Reymond}\textsuperscript{\dag}) uses the terms upper and lower \textls[120]{limits of indeterminacy} for these. Incidentally, the concept of the upper bound is already found in art. 6. paragraph 4. of \textsc{Gauss}'s \textit{Demonstratio nova} (1799), Werke III, S. 10. While ultimate upper and lower limits always exist, the existence of an \textls[120]{absolute} limit (art. 5.), i.e. of the limiting value or limit for a series, constitutes a special case.

The \textls[120]{series} that \textsc{Gauss} considers here and to which he \textls[120]{deliberately} restricts himself would, to use a more recent technical term, be described as countable sets that are moreover presented in a definite order. From an extension of the investigation to the »totality of any number of arbitrary quantities«, i.e. to general linear point sets, \textsc{Gauss} expected »little benefit« (see the introductory words, S. 390).

In connection with art. 4., S. 393, it should also be noted that the terms of the series [1] are the coefficients in the expansion of the rational function [2] in positive integer powers of \(x\). In his younger years \textsc{Gauss} devoted much attention to the so-called \textls[120]{recurring series} arising from the expansion of rational functions, especially to the associated \textls[120]{scales of relation} and their generalizations; see the diary entries Nr. 8 of 26. Mai, Nr. 10 of 3. Juni and Nr. 20 of 16. Juli 1796.

The last page of the manuscript contains calculations relating to the Easter formula, specifically with examples for the eighteenth century; in view of the diary entry Nr. 107 of 16. Mai 1800, one should therefore be able to date the composition of this fragment to the turn from the XVIII. to the XIX. century.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}\textsuperscript{*}) \textit{Rein analytischer Beweis des Lehrsatzes, dass zwischen je zwei Werthen, die ein entgegengesetztes Resultat gewähren, wenigstens eine reelle Wurzel der Gleichung liege}, Prag 1817, S. 41, cf. O. \textsc{Stolz} Mathematische Annalen \textbf{18}, 1881, S. 257.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Mathematische Annalen \textbf{30}, 1887, S. 132.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) \textit{Analyse algébrique}, 1821, S. 132, 151 and 390, 399, respectively; Oeuvres, 2. series, t. III, S. 121, 136 and 322, 329, respectively.
\par\noindent\hspace*{\parindent}\textsuperscript{\dag}) Inaugural program of the University of Freiburg, 1871, S. 3, cf. \textit{Allgemeine Functionentheorie} I, 1882, S. 266.
\par}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hfill50\textsuperscript{*}

\clearpage\NoSourceHead\SourceLeaf{403}
\SourceGroup{III}
\HistoricTitle{QUESTIONS ON THE METAPHYSICS OF MATHEMATICS.}
\HistoricCitation{[From Notebook 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, begun in May 1809, S. 136, 137.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}What is the essential condition under which a combination of concepts can be thought of as relating to a \textls[120]{quantity}?
\begin{center}2.\end{center}
\noindent\begin{minipage}[t]{.24\linewidth}\vspace{0pt}\centering
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.4pt]
\coordinate (A) at (209,1101);\coordinate (B) at (286,1103);\coordinate (C) at (365,1105);\coordinate (D) at (441,1104);
\coordinate (E) at (209,1180);\coordinate (F) at (283,1181);\coordinate (G) at (362,1184);\coordinate (H) at (440,1185);
\coordinate (I) at (208,1258);\coordinate (J) at (280,1259);\coordinate (K) at (360,1261);\coordinate (L) at (439,1266);
\coordinate (M) at (205,1338);\coordinate (N) at (279,1340);\coordinate (O) at (358,1342);\coordinate (P) at (435,1345);
\foreach \a/\b in {A/B,B/C,C/D,E/F,F/G,G/H,I/J,J/K,K/L,M/N,N/O,O/P,A/E,E/I,I/M,B/F,F/J,J/N,C/G,G/K,K/O,D/H,H/L,L/P}{\draw (\a)--(\b);}
\foreach \p in {A,B,C,D,E,F,G,H,I,J,K,L,M,N,O,P}{\draw[fill=white] (\p) circle[radius=.055cm];}
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[t]{.72\linewidth}\vspace{0pt}\setlength{\parindent}{1.2em}
\noindent\hspace*{\parindent}Everything becomes much simpler if one first abstracts from infinite divisibility and considers only discrete quantities. For example, as with biquadratic residues, the points as objects, the \textls[120]{transitions}, hence relations, as quantities, where the meaning of \(a+bi-c-di\) is immediately clear.
\end{minipage}\par
\begin{center}[3.]\end{center}
\noindent\hspace*{\parindent}Mathematics is thus, in the most general sense, the science of relations, in that one abstracts from all the content of the relations.

A relation presupposes two things and is then called a simple relation etc.
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}The general representation of things each of which has a relation of inequality to only two others is given by points on a line.
\clearpage\SourceLeaf{404}\ArithmeticHead{397}{R}{QUESTIONS ON THE METAPHYSICS OF MATHEMATICS.}
\noindent\hspace*{\parindent}If a point can have a relation to more than two, then the picture of this is the arrangement of points on a surface that are connected by lines. But if an investigation is to be possible here, it can concern only the points that stand in a mutual relation in threes, and for which there is a relation between the relations.
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}It will be especially important to clarify the theory of opposition without \textls[120]{quantity}. Thus, for example, the following oppositions occur in leveling a plane. At rest, the position of the bubble in the glass tube is determined by [the] geometric axis of the tube [and a] line through the plane of the feet.
\begin{center}REMARK.\end{center}
{\small\noindent\hspace*{\parindent}The foregoing note follows immediately upon the remark printed in Werke VIII, S. 444, which is dated »1825, Dec. 4«. On this subject one should consult the \textit{notice} of the second treatise on biquadratic residues from 1831, Werke II, S. 169, especially S. 174 ff., and also the letter [6.] from \textsc{Gauss} to \textsc{Grassmann} of 14. Dezember 1844, printed further below in the \textit{Correspondence}. For the leveling of a plane adduced as an example in art. [5.], one should consult the note in Werke VIII, S. 197.\par}
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{405}
\SourceGroup{IV}
\HistoricTitle{[REPRESENTATION OF DISCONTINUOUS FUNCTIONS.]}
\HistoricCitation{[From Notebook 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, Angefangen im May 1809, S. 277.]}
\noindent\hspace*{\parindent}The discontinuous function of \(t\) which, for \(t\) from 0 to \(180^0\), coincides with \(\sin t\), but vanishes from \(180^0\) to \(360^0\), is
\[
=\frac1\pi+\frac12\sin t-\frac2{1{.}3{.}\pi}\cos2t-\frac2{3{.}5{.}\pi}\cos4t-\frac2{5{.}7{.}\pi}\cos6t-\ \text{u.s.w.}
\]
\noindent or, what amounts to the same thing, if the value is to vanish from \(90^0\) to \(270^0\), but from 0 to \(90^0\) and from \(270^0\) to \(360^0\) is to coincide with \(\cos t\), the formula is
\[
=\frac1\pi+\frac12\cos t+\frac2{1{.}3{.}\pi}\cos2t-\frac2{3{.}5{.}\pi}\cos4t+\frac2{5{.}7{.}\pi}\cos6t-\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}.
\]
\noindent One may also express this as follows:
\[
\frac2\pi-\frac4{3\pi}\cos u-\frac4{15\pi}\cos2u-\frac4{35\pi}\cos3u-\ \text{u.s.w.}
\]
\noindent always gives the positive value of \(\sin\frac12u\).
\ClosingRule
\par\bigskip\noindent\hspace*{\parindent}The function of \(u\) which, from \(u=-A\) to \(u=+A\), is to be constant \(=1\), but is to vanish for all other values, is
\[
\frac A\pi+\frac{2\sin A}\pi\cdot\cos u+\frac{2\sin2A}{2\pi}\cdot\cos2u+\frac{2\sin3A}{3\pi}\cdot\cos3u+\ \text{u.s.w.}
\]
\ClosingRule
\clearpage\SourceLeaf{406}\ArithmeticHead{399}{R}{REPRESENTATION OF DISCONTINUOUS FUNCTIONS.}
\noindent\hspace*{\parindent}The function is to be represented from \(u=0\) to \(u=A\) by \(A-u\), from \(u=-A\) to \(u=0\) by \(A+u\), but is to vanish outside these limits:
\[
\begin{aligned}
\frac1\pi\Bigl(\frac12AA+2(1-\cos A)\cos u+\frac24(1-\cos2A)\cos2u\qquad\\
+\frac29(1-\cos3A)\cos3u+\text{u.s.w.}\Bigr)
\end{aligned}
\]
\ClosingRule
\par\bigskip\noindent\hspace*{\parindent}The function is to be constant \(=B-A\) from \(u=-A\) to \(u=+A\), and then to decrease uniformly from \(u=A\) to \(u=B\), until it vanishes at \(u=B\); likewise, as \(u\) passes from \(-A\) to \(-B\), it is to pass uniformly from \(B-A\) to 0 and vanish outside the limits \(-B\) and \(+B\), i.e. from \(-180^0\) to \(-B\) and from \(+B\) to \(+180^0\):
\[
\begin{aligned}
\frac1\pi\Bigl\{\frac12(BB-AA)+2(\cos A-\cos B)\cos u\qquad\\
+\frac24(\cos2A-\cos2B)\cos2u+\frac29(\cos3A-\cos3B)\cos3u+\text{etc.}\Bigr\}.
\end{aligned}
\]
\begin{center}REMARK.\end{center}
{\small\noindent\hspace*{\parindent}On the preceding page 276 of the notebook, the treatise on \textsc{Lagrange}'s theorem, which begins on S. 273 and is printed in Werke VIII, S. 80—83, ends with the date »1847, Mai 13.«\par}
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{407}
\SourceGroup{V}
\HistoricTitle{CONVERGENCE OF THE SERIES INTO WHICH THE PERIODIC FUNCTIONS OF A VARIABLE QUANTITY ARE EXPANDED.}
\HistoricCitation{[Manuscript of {\scriptsize 13} leaves marked A{\scriptsize 1} to A{\scriptsize 13} in Fa, box {\scriptsize 46}a.]}
\noindent\hspace*{\parindent}Before I pass on to the investigation itself to which this memoir is devoted, I shall dwell briefly on some definitions that either do not yet occur at all elsewhere or are not applied everywhere in the same way.
\begin{center}1.\par\smallskip\bfseries Convergence of infinite series in general.\end{center}
\noindent\hspace*{\parindent}By \textls[120]{convergence}, ascribed to an infinite series without qualification, I shall mean nothing other than the indefinite approach of its terms to 0 as the series proceeds indefinitely. The convergence of a series in itself is therefore to be carefully distinguished from the convergence of its summation to a finite limit; the latter does indeed imply the former, but not conversely.

An infinite series is called divergent if, when it is continued sufficiently far, terms appear in it that exceed any (previously) given quantity.

Series that are neither convergent without qualification nor divergent will either, as they proceed indefinitely, exhibit an indefinite approach to a limit different from 0, in which case one may call them convergent to that value, or be such that they
\clearpage\SourceLeaf{408}\ArithmeticHead{401}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\noindent never cease to oscillate back and forth within a finite interval. For our purpose, however, it is not necessary to pursue this distinction in any further detail.

We thus have three kinds or orders of infinite series, or, since two of these kinds are in turn each divided into two, five orders, namely:

I. Divergent series.

II. Series that keep oscillating between certain limits.

Finally, the series converging to a definite limit, namely

III. Series that converge to a limit different from 0.

IV. and V. The series converging to 0, which I call convergent series without further qualification. In Class V I place those for which successive summation exhibits an indefinite approach to a finite definite limit, and in Class IV those for which this does not occur.

By adding two series to each other (adding the first term of one series to the first of the other, the second to the second, etc.), one obtains a new series, about whose class the following can be said. The addition of two series of the fifth class gives one of the fifth; the addition of one of the fifth to one of the fourth gives one of the fourth, and in general the order remains unchanged when a series of the fifth class, or more generally one of higher order, is added. From this one readily concludes, in general, that adding any number of series produces a series whose order coincides with the lowest order, at least whenever only one of the series added is of this lowest order: the addition of two or more of the same order can indeed in special cases produce one of higher order. The classification of those series whose terms are complex quantities is also connected with this. One considers the series of real parts and that of imaginary parts, each on its own: if they belong to the same order, one places the whole series in that very order as well; in the opposite case the latter is determined by the lower rank.

If the terms of an infinite series
\[
R=A,A',A'',A'''\ \text{u.s.w.}
\]
\par\vfill\noindent{\small X1.}\hfill{\small 51}\par
\clearpage\SourceLeaf{409}\ArithmeticHead{402}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent and the terms of a geometric series
\[
1,h,hh,h^3\ \text{etc.}
\]
\noindent are multiplied together, then the new series
\[
S=A,hA',hhA'',h^3A'''\ \text{etc.}
\]
\noindent will, in the case where \(h\) is less than 1, not only be convergent but also exhibit convergent summation, and thus belong to the 5\,th order, whenever \(R\) is not divergent and thus belongs to the 2nd, 3rd, 4th, or 5th order. In fact, since in any nondivergent series none of the terms can exceed a certain quantity \(g\)[\textsuperscript{*})], in the series \(S\) the term with index \(n\) will in any case be no greater than \(gh^n\), and each of the following terms will be smaller still, and likewise the summation of the terms following this term, however far one continues it, will be no greater than
\[
\frac{gh^n}{1-h},
\]
\noindent a quantity that can attain as small a nonvanishing value \(c\) as one wishes, if only one takes \(n\) large enough.

If \(h\) is greater than 1, or if the terms of the series \(R\) are multiplied by the terms of an increasing geometric progression, three cases are conceivable:

I. If one regards \(h\) as variable and lets it increase gradually from the value [one], \(S\) immediately ceases to be convergent, however little \(h\) exceeds the value 1.

II. \(S\) remains convergent up to a definite value of \(h\), namely \(h=\frac1e\), where \(e\) is a proper fraction. This “up to” can be understood inclusively or exclusively; namely, \(\frac1e\) is either the last value of the increasing \(h\) for which \(S\) is convergent or the first for which \(S\) is not convergent.

III. \(S\) always remains convergent, however large one may take \(h\) to be, as, for example, in the case where \(R\) expresses an exponential quantity or the sine or cosine of an arc.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) The manuscript still has the word »not« at this point.]\par}
\clearpage\SourceLeaf{410}\ArithmeticHead{403}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\noindent\hspace*{\parindent}In case I, then, the series \(R\) converges more slowly, in case III more rapidly, than any decreasing geometric progression; likewise, in case II that series converges more slowly than any decreasing geometric progression with a smaller exponent than \(e\), but more rapidly than any with an exponent greater than \(e\). To this extent, then, of all decreasing geometric progressions the one whose exponent is \(=e\) approximates the series \(R\) \textls[120]{most closely} with respect to convergence, and it will therefore not be inappropriate to call \(e\) the exponent of convergence of the series \(R\). For all that, it is clear that, according as \(S\) itself, for \(h=\frac1e\), is still convergent or already becomes divergent, that progression is still less or more convergent than \(R\), and we shall show further below how a still closer approximation can be attained[\textsuperscript{*})].
\begingroup\makeatletter
\long\def\@makefntext#1{\noindent\hspace*{\parindent}#1}
\footnotetext{[\textsuperscript{*}) See the \textls[120]{Appendix} that follows below.]}
\endgroup

\begin{center}2.\end{center}
\noindent\hspace*{\parindent}The definitions belonging to analysis, their distinctions and systematic classifications, which are customarily set out in textbooks, still show in part that, when they were introduced, one occupied a lower standpoint with a more restricted outlook. One formed a concept to meet this or that practical need, and in forming it gave no thought to any limits beyond those that this need required. Beyond these limits the definition no longer had any clear meaning. It is no wonder, then, that when one took up questions in which the same concepts were invoked outside the domain in which alone their use was justified, contradictions and confusion resulted. Among these, for example, are the long-disputed questions concerning the logarithms of negative quantities, which were bound to remain nothing more than a dispute over goat's wool so long as the concept of a logarithm had not been established as a single whole in a perfectly clear manner valid for the entire domain of quantities. Among the causes to which one must chiefly ascribe such inadequacy in mathematical definitions, so often encountered in the 17th and 18th centuries and still extending in part into the present century, and whose
\par\vfill\hfill{\small 51\textsuperscript{*}}\par
\clearpage\SourceLeaf{411}\ArithmeticHead{404}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent detailed discussion I do not wish to undertake here, is also the mistaken point of view from which what are now called imaginary quantities were regarded for so long. We first see them appear under the name of impossible quantities in those quadratic equations whose solution requires the extraction of the square root of a negative quantity. To that extent the statement that the roots of the equation were impossible amounted, strictly speaking, to nothing more than a denial of the existence of roots. Later one observed that in algebraic equations of higher degree as well, in cases where they were either altogether insoluble or at least did not yield a number of roots corresponding to their degree, their insolubility or the lack of a full complement of solutions was always due solely to the impossibility of obtaining a square root of a negative quantity, and \textsc{d’Alembert} and \textsc{Euler} generalized this observation (in substance, though not in this clear wording) to the effect that one need only admit a fictitious quantity \(\surd{-1}\) to give every expanded algebraic equation a number of roots equal to its degree. A satisfactory rigorous proof [of] this most important theorem in the theory of algebraic equations was indeed not obtained until much later; but already from that time on it became increasingly customary to abandon the inappropriate designations of them as impossible quantities and to call the quantities involving that fictitious \(\surd{-1}\) imaginary, in contrast to the real quantities, by which one understood the totality of all positive and negative quantities. Since that time imaginary quantities have been admitted into the analytic calculus as a distinct kind of quantity, and one has benefited from this, in that their aid very often leads in a surprisingly easy way to a goal that without them could be reached only with much greater effort, or in that bringing them in gives the most elegant finish to many a mathematical theory that, if it had to be confined to the domain of real quantities alone, would appear merely awkward and incomplete.

For all that, so long as their foundation was still nothing but a fiction, imaginary quantities were regarded in mathematics as not so much naturalized as merely tolerated, and remained far from being placed on an equal footing with real quantities.
\clearpage\SourceLeaf{412}\ArithmeticHead{405}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\noindent But there is now no longer any reason for such unequal treatment, since the metaphysics of imaginary quantities has been placed in its true light and it has been shown that they, just as much as negative quantities, have a real, objective meaning of their own\textsuperscript{*}). A complete knowledge of the nature of an analytic function must also include insight into its behavior at imaginary values of the argument, and the latter is often even indispensable for a correct assessment of the behavior of the function in the domain of real arguments. It is therefore also essential that the initial definition of the concept of a function extend with equal precision over the entire domain of quantities, which comprises the real and imaginary quantities under the common name of complex quantities[\textsuperscript{**})].
\ClosingRule
\begin{center}[Appendix.]\end{center}
\begin{center}\begin{minipage}{.45\linewidth}
\hrule\smallskip\centering\small [A leaf in Fa, box {\scriptsize 46}a.]\par\smallskip\hrule
\end{minipage}\end{center}
\begin{center}\bfseries Measure of the convergence of series.\end{center}
\begin{center}General term of the series: \(R_n\), of the series of partial sums: \(S_n\).\end{center}
\noindent\hspace*{\parindent}Let \(\rho_nR_n\) be the general term of a new series that is neither convergent nor divergent. One will then have to regard the convergences of the series \((R)\) and \(\left(\frac1\rho\right)\) as equal.

One will have to put \(\rho_n\) into the form
\[
\rho_n=e^{\alpha n}n^\beta(\log n)^\gamma\,{.}\,(\log\log n)^\delta\,{.}\,(\log^3 n)^\varepsilon\ \text{u.s.w.},
\]
\noindent where \(\alpha,\beta,\gamma,\delta,{.}\,{.}\,{.}\) can be positive or negative numbers or 0, but the first that does not vanish is in any case positive.

The meaning can be stated as follows:
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Göttingische gelehrte Anzeigen, 1831, St. 64. [Werke II, S. 169.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) In the manuscript two further articles follow, which were not reproduced here.]\par}
\clearpage\SourceLeaf{413}\ArithmeticHead{406}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}The series
\begingroup\small\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.85}
\[
\begin{array}{@{}l|c|c|c|c@{}}
\begin{array}{@{}l@{}}
e^{\alpha'n}R_n\\\hline
e^{\alpha n}n^{\beta'}R_n\\\hline
e^{\alpha n}n^\beta(\log n)^{\gamma'}R_n\\\hline
e^{\alpha n}n^\beta(\log n)^\gamma(\log\log n)^{\delta'}[R_n]\\\hline
e^{\alpha n}n^\beta(\log n)^\gamma(\log^2 n)^\delta(\log^3 n)^{\varepsilon'}[R_n]
\end{array}
&\GaussNewcommand{\arraystretch}{1.32}\begin{array}{c}\text{con-}\\\text{verges}\\\text{or}\\\text{di-}\\\text{verges}\\\text{according}\\\text{as}\end{array}
&\begin{array}{c}\alpha'\\\hline\beta'\\\hline\gamma'\\\hline\delta'\\\hline\varepsilon'\end{array}
&\begin{array}{c}\text{[is]}\\\text{less}\\\text{or}\\\text{greater}\\\text{than}\end{array}
&\begin{array}{c}\alpha\\\hline\beta\\\hline\gamma\\\hline\delta\\\hline\varepsilon\end{array}
\end{array}
\]
\endgroup
\noindent If one of the series
\[
e^{\alpha n}R_n,\ e^{\alpha n}n^\beta R_n,\ e^{\alpha n}n^\beta(\log n)^\gamma[R_n]\ \text{u.s.w.}
\]
\noindent neither diverges nor converges, then the expression ends there. If t[his] holds, for example, for the third, then \(\delta=0\), \(\varepsilon=0\), etc.

The series of partial sums \(S_n\), under [the] assumption that all the terms of \((R)\) have the same sign, if not from the outset, then at least from some point onward, becomes infinite if the first of the quantities
\[
\alpha-1,\ \beta-1,\ \gamma-1,\ \text{u.s.w.},
\]
\noindent that does not become \(=0\) is negative or if all [are] \(=0\).
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{414}
\SourceGroup{VI}
\HistoricTitle{DETERMINATION OF THE CONVERGENCE OF THE SERIES INTO WHICH THE PERIODIC FUNCTIONS OF A VARIABLE QUANTITY ARE EXPANDED.}
\HistoricCitation{[Manuscript of {\scriptsize 16} pages designated B{\scriptsize 1} to B{\scriptsize 16} in Fa, capsule {\scriptsize 46}a.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}The title does indeed indicate the main subject of this memoir, which, however, makes up only a part of its contents. The solution of the problem belongs quite properly to the domain of the theory of complex (imaginary) quantities, to which in earlier times one allowed oneself to extend the operations of analysis only by way of exception. The complete justification for subjecting the whole domain of complex quantities uniformly to analysis I demonstrated in the year 1831: but the ways in this domain are not yet everywhere cleared, and the delimitations of concepts hitherto current in analysis were originally almost always made only under the tacit assumption that one does not go beyond the domain of real quantities, and even under this restriction not seldom lack a satisfactory sharpness. Some subsidiary investigations and discussions will therefore have to be joined with the main subject, without, however, intending in them a greater fullness of detail than is necessary for our purposes.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}First of all, the well-known visualization of complex quantities must be called to mind, in which every complex quantity \(x+iy\) (the imaginary unit
\clearpage\SourceLeaf{415}\ArithmeticHead{408}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent \(\surd{-1}\) being denoted by \(i\)) is represented by that point of an unbounded plane whose rectangular coordinates with respect to an arbitrarily chosen system are \(x\) and \(y\). The only aim of this, as has already been remarked in another place[\textsuperscript{*})], is to facilitate movement in the field of abstract complex quantities, which is in itself independent of the spatial, and to provide a language for it.

In this way a series of complex quantities progressing continuously by infinitely small differences, which I shall call a \textls[120]{path}, is visualized by a line in the plane, and likewise each of the quantities belonging to a given path I shall call a \textls[120]{place} in this path. If the last of the complex quantities forming a path is equal to the first, while all those lying in between are unequal among themselves, then this \textls[120]{closed} path is represented by a closed line, and the area enclosed by this line in turn represents all those complex quantities continuously connected with one another which find their limit in that path, and which I shall call a \textls[120]{region} of complex quantities. This concept can be taken still more generally as the totality of all complex quantities continuously connected among themselves which are separated from the remaining ones, not to be counted among them, by \textls[120]{one or more} closed paths. In the latter case one of these paths, the outermost, forms the separation from the remaining infinite domain (which may then also be designated an infinite region), and the others serve to cut off in the interior one or more regions --- in the spatial mode of representation: islands or enclaves.
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}A region bounded by a path of complex quantities stands to that path in a certain relation analogous to the one according to which it is said of a piece of surface that it lies to the right or to the left of the boundary line\textsuperscript{**}). This distinction is determinate only insofar as in the
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) See art. {\scriptsize 5}. of the jubilee paper of {\scriptsize 1849} \textit{Beiträge zur Theorie der algebraischen Gleichungen}, Werke III, S. {\scriptsize 79}.]\par
\noindent\hspace*{\parindent}\textsuperscript{**}) Since this is not the place to penetrate further into the metaphysics of the spatial, I pass over the circumstance that the reciprocal relation between forward-\par}
\clearpage\SourceLeaf{416}\ArithmeticHead{409}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\noindent line one takes a definite direction as the forward-going one: if one chooses the opposite one for this, then what was previously right becomes left, and conversely. In the same way, in a path of quantities bounding a region of complex quantities \(S\), or, what is the same, separating two such regions \(S\) and \(S'\), a definite order of succession must be assumed, and what is characteristic in the relation of a region to the boundary path can then be expressed most simply in the following way: Let \(t,t+\alpha\) be two complex quantities in the path differing infinitely little, the first preceding, the other following; \(t+\beta\) another complex quantity likewise differ[ing] infinitely little from \(t\), and
\[
\frac\beta\alpha=k+il.
\]
\noindent Then, (if we exclude the singular case where the quantity \(t\) presents a cusp in the spatial representation of the path) \(l=0\) or infinitely small will hold if \(t+\beta\) belongs to the path itself; on the other hand, for a positive finite value of \(l\) the quantity \(t+\beta\) will belong to one of the regions \(S\) and \(S'\), and for a negative one to the other; and this relation will remain the same for the whole path, just as he who begins to walk round a lake close to the shore in such a way that it lies to his right keeps it continually to his right, provided only that he does not turn himself around.

One can express this by saying that the region to which the positive values of \(l\) correspond has a positive relation to the boundary path, the other a negative one. Obviously these designations are interchanged as soon as one chooses the opposite order of succession in the boundary path. From this one recognizes the meaning of an expression which I shall occasionally use in what follows. Let \(F,F'\) be the two conceivable orders of succession in a path \(Z\) which bounds the region \(S\); likewise
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent backward and right-left acquires its footing only through the addition of the third opposition above-below between the parts of space which the surface separates, as well as the circumstance that this relation is not given by a definition a priori, but can be recognized only by comparison with something \textls[120]{actually existing} that offers three dimensions, insofar as in this the names are already fixed. Cf. Göttingische gelehrte Anzeigen 1831, S. 637 [Werke II, S. 177]. The abstract general theory of complex quantities has nothing to do with either.\par}
\smallskip\noindent{\small X1.}\hfill{\small 52}\par
\clearpage\SourceLeaf{417}\ArithmeticHead{410}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent \(f,f'\) the two orders of succession in a path \(z\) which bounds the region \(s\). If now the relation of \(S\) to \(Z\), under the assumption of the order of succession \(F\), is the same as the relation of \(s\) to \(z\) under the assumption of the order of succession \(f\), i.e. if both are positive or both negative, then I express this by saying that I regard the orders of succession \(F\) with respect to \(S\) and \(f\) with respect to \(s\) as equal, in which case obviously \(F'\) and \(f'\) will also be equal. From this it is self-evident what is to be understood by equal order of succession in these paths in the case mentioned at the end of the second article [S. {\small 408}], where a region of complex quantities is bounded by \textls[120]{several} paths different from one another. The matter stands just as when all the shorelines of a[\textsuperscript{*})] lake enclosing one or more islands are traversed in such a sense that one always has the lake on the same side, i.e. either always on the right or always on the left.
\begingroup\makeatletter\long\def\@makefntext#1{\noindent\hspace*{1.2em}#1}\makeatother
\footnotetext{[\textsuperscript{*}) Here the manuscript has in addition the words: \textls[120]{lake, which}]}\endgroup

\begin{center}4.\end{center}
\noindent\hspace*{\parindent}To illustrate this by a simple example, let \(A,a,a',A'\) be real quantities, each successive one algebraically greater than the preceding one, i.e., \(a-A\), \(a'-a\), \(A'-a'\) all positive; and let the real quantities \(B,b,b',B'\) be related in a similar way. I denote the eight complex quantities
\[
\begin{gathered}
A+Bi,\quad A'+Bi,\quad A+B'i,\quad A'+B'i,\\
a+bi,\quad a'+bi,\quad a+b'i,\quad a'+b'i
\end{gathered}
\]
\noindent in order by \(C^{0,0},\,C^{1,0},\,C^{0,1},\,C^{1,1},\,c^{0,0},\,c^{1,0},\,c^{0,1},\,c^{1,1}\). I further denote the region of complex quantities \(x+yi\), where \(x\) lies between \(A\) and \(A'\), while \(y\) lies between \(B\) and \(B'\), by \(S\). I likewise denote the region where \(x\) lies between \(a\) and \(a'\), while \(y\) lies between \(b\) and \(b'\), by \(s\). Finally, one should note that \(S\) is bounded by the closed path \(Z\), composed of four subpaths from \(C^{00}\) to \(C^{10}\), from \(C^{10}\) to \(C^{11}\), from \(C^{11}\) to \(C^{01}\), and from \(C^{01}\) to \(C^{00}\), in such a way that the imaginary part remains constant in the first and third pieces, and the real part in the second and fourth. Similarly, let \(z\) be the closed path that bounds the region \(s\), and whose four components are obtained if in those of \(Z\) one merely replaces \(C\) everywhere by \(c\). It is easy to see that in this way the region \(S\)
\clearpage\SourceLeaf{418}\ArithmeticHead{411}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\noindent stands in a positive relation to the path \(Z\), as does the region \(s\) to the path \(z\), if the indicated order of traversal is assumed for both paths, or that these orders of traversal are the same for \(Z\) with respect to \(S\) and for \(z\) with respect to \(s\).

If, however, we now remove from the complex quantities \(S\) those that form the region \(s\) and at the same time those that form the path \(z\), a single connected region remains, which I denote by \(\Sigma\), and of which the two paths \(Z,z\) form the complete boundary. In relation to this region \(\Sigma\), the above orders of traversal of the paths are now not the same but opposite: the order of traversal \(C^{00}\ C^{10}\ C^{11}\ C^{01}\ C^{00}\) would be matched by this one: \(c^{00}\ c^{01}\ c^{11}\ c^{10}\ c^{00}\). Cf. the spatial representation, in which the arrows indicate the matching orders of traversal.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.5pt]
\draw (0,0) rectangle (6,4.8);
\draw (1.33,1.8) rectangle (2.88,3.88);
\node[above left,inner sep=2pt] at (0,4.8) {\(C^{11}\)};
\node[above right,inner sep=2pt] at (6,4.8) {\(C^{01}\)};
\node[below left,inner sep=2pt] at (0,0) {\(C^{10}\)};
\node[below right,inner sep=2pt] at (6,0) {\(C^{00}\)};
\node[above left,inner sep=2pt] at (1.33,3.88) {\(c^{11}\)};
\node[above right,inner sep=2pt] at (2.88,3.88) {\(c^{01}\)};
\node[below left,inner sep=2pt] at (1.33,1.8) {\(c^{10}\)};
\node[below right,inner sep=2pt] at (2.88,1.8) {\(c^{00}\)};
\draw[->,>=stealth] (-.42,1.23)--(-.42,3.65);
\draw[->,>=stealth] (4.2,-.48)--(1.5,-.48);
\draw[->,>=stealth] (2.1,1.27) .. controls (3.2,1.02) and (3.72,1.83) .. (3.63,2.78);
\end{tikzpicture}
\end{center}
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}One must further emphasize here the theorem that a region \(\Sigma\) bounded by two or more closed paths can be decomposed into just as many subregions, each of which is bounde\raisebox{.45ex}{d} by only one path. To prove this theorem it will only be necessary to show that \(\Sigma\) can always be decomposed into two other regions \(\Sigma'\) and \(\Sigma''\), so that \(\Sigma'\) is bounded by only one path, and the number of paths by which \(\Sigma''\) is bounded is one less than the number of boundary paths of \(\Sigma\). Let \(Z\) and \(z\) be two separate boundary paths of \(\Sigma\), and let \(\zeta=Cc\), \(\zeta'=C'c'\) be two other paths, such that their starting points \(C\) and \(C'\) belong to \(Z\) and their endpoints \(c\) and \(c'\) to \(z\), that they themselves have no point in common, and that the region bounded by the closed path \(CC'c'cC\) (where \(CC',\,cc'\) are parts of \(Z,z\) respectively) belongs wholly to the region \(\Sigma\) and thus forms a part of it. Of the possibil-
\par\vfill\hfill{\small 52\textsuperscript{*}}\par
\clearpage\SourceLeaf{419}\ArithmeticHead{412}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent ity of satisfying these conditions one readily convinces oneself by considering that, owing to the continuous connectedness of the region \(\Sigma\), the two paths \(Z,z\) can be joined by a path \(Cc\) belonging wholly to this region, and that, if necessary, one may take the second path \(C'c'\) as close to the first as one wishes. Thus in the region bounded by the path \(CC'c'cC\) we have the required \(\Sigma'\); if what remains after its removal from \(\Sigma\) is called \(\Sigma''\), then its boundary will consist of the following: first, any paths that, in addition to \(Z\) and \(z\), may have formed the boundary of \(\Sigma\); second, in place of these two paths \(Z,z\), the simple and likewise closed path \(Ccc''c'C'C''C\), where \(c''\) denotes an arbitrary point on the nonclosed path that remains of \(z\) when one removes \(cc'\) from it, and likewise \(C''\) denotes an arbitrary point of \(Z\) outside \(CC'\).

It could, moreove[r], also be shown that in this way \(\Sigma''\) really forms a single continuously connected region; I omit this here, however, partly because this would require some further discussion, and partly because for the present purpose it suffices that \(\Sigma''\), whether it represents a single connected [region] or several separate ones, certainly has a total number of closed boundary paths one less than that of \(\Sigma\).

One should further note that in the totality of the boundary paths of \(\Sigma'\) and \(\Sigma''\) there reappear: first, the boundary paths of \(\Sigma\), and then in addition the paths \(\zeta\) and \(\zeta'\), each twice. But it is easy to see that opposite orders of traversal must apply in \(\zeta\) as a boundary path of \(\Sigma'\), and in \(\zeta\) as a boundary path of \(\Sigma''\), if these regions are to have the same relation to it, and the same holds for \(\zeta'\). Thus in those applications in which two paths that are the same in themselves but occur with opposite orders of traversal can be regarded as canceling each other, one can equate the totality of the boundary paths of \(\Sigma\) with the totality of the boundary paths of \(\Sigma'\) and \(\Sigma''\), and hence also with the totality of the simple boundary paths of all the regions resulting from further decomposition.

\begin{center}6.\end{center}
\noindent\hspace*{\parindent}The definition of an integral \(\int ft\,dt\) can be established in two different ways.
\clearpage\SourceLeaf{420}\ArithmeticHead{413}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\noindent\hspace*{\parindent}First, one defines the integral as a function of \(t\) whose differentiation yields \(ft\,{.}\,dt\).

The second way starts with integration between definite limits \(t_0\) and \(T\). One divides the difference \(T-t_0\) into an arbitrary number, say \(n\), of equal or unequal parts
\[
t_1-t_0,\ t_2-t_1,\ t_3-t_2,\ { .}\,{.}\,{.},\ T-t_{n-1},
\]
\noindent and determines the sum
\[
\begin{gathered}
(t_1-t_0)ft_0+(t_2-t_1)ft_1+(t_3-t_2)ft_2\\
+\mathinner{\cdotp\,\cdotp\,\cdotp}+(T-t_{n-1})ft_{n-1}.
\end{gathered}
\]
\noindent This sum will vary with the kind and number of subdivisions, but will approach a definite limit \(S\) indefinitely if one lets the size of the parts decrease indefinitely and hence their number increase indefinitely. By the expression integral \(\int ft\,{.}\,dt\) taken from \(t=t_0\) to \(t=T\), or symbolically by
\[
\int\limits_{t_0}^{T} ft\,{.}\,dt
\]
\noindent one now denotes precisely this limiting value \(S\), which in abbreviated language appears as the sum of infinitely many infinitely small elements \(ft\,{.}\,dt\) between the values \(t=t_0\) and \(t=T\), or in geometric guise as a quadrature. Since this \(S\) depends on the choice of the limiting values \(t_0\) and \(T\) and, with \(t_0\) remaining fixed, varies along with \(T\), one can regard it as a function of \(T\), and if one denotes this function by \(FT\), then, as can easily be shown,
\[
dFT=fT\,{.}\,dT
\]
\noindent will hold, or, on writing \(t\) in place of \(T\),
\[
dFt=ft\,{.}\,dt.
\]
\noindent It is clear from this that the two definitions coincide.

\begin{center}7.\end{center}
\noindent\hspace*{\parindent}The second, summatory, method of justification rests on the tacit assumption concerning the function \(ft\) that its
\clearpage\SourceLeaf{421}\ArithmeticHead{414}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent value between the limits \(t=t_0\) and \(t=T\) is everywhere determinate and, in fact, finite. I add a few explanations on this point.

The requirement that the value of \(ft\) be determinate is automatically satisfied if this function belongs to the class of those to which \textsc{Euler}, not very happily, gave the name uniform\textsuperscript{*}), and which one might more aptly call single-valued, since it is precisely their characteristic that to each value of the variable there corresponds only one value of the function.

If, on the other hand, \(ft\) is a multivalued function, it is necessary that it be determined according to a principle which of the different values of the function is to apply for each value of \(t\) between the limits \(t_0\) and \(T\). The principle that the values of the function are to be connected by continuity will, once \(ft\) is given for one of the values of \(t\), suffice to determine the branch, so long as one does not come to a value of \(t\) for which the value of \(ft\) in question coincides with another (so that two branches cross), in which case some other determination must be made as to how to proceed further. Moreover, I understand proceeding by continuity to mean only that to infinitesimal changes in \(t\) there correspond infinitesimal changes in \(ft\), and I do \textls[120]{not} regard a transition from real values to imaginary ones as an interruption of continuity.

The second condition, that the value of \(ft\) be everywhere finite so long as \(t\) does not pass beyond the limits \(t_0\) and \(T\), is, moreover, not an absolutely necessary one. Let it be assumed that \(ft\) becomes infinite for \(t=t'\), but remains finite for all values lying between \(t_0\) and \(t'\). If \(t'-\omega\) is such a value, then \(\displaystyle\int\limits_{t_0}^{t'-\omega} ft\,{.}\,dt\) has a determinate finite value, and if, as \(\omega\) decreases indefinitely, this value does not grow beyond all limits but merely approaches a finite limit \(G\) arbitrarily closely, then it will be permissible
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) It would be more appropriate to call functions uniform or single-form when they are formed according to a single law for all values of \(x\); biform and multiform functions, on the other hand, would then be those for which one law holds for the values between certain limits and another holds between other limits, in short, what one formerly called discontinuous functions. In very recent times, however, [one] has begun to use the terms continuous and discontinuous function in a different sense.\par}
\clearpage\SourceLeaf{422}\ArithmeticHead{415}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\noindent to understand by \(\displaystyle\int\limits_{t_0}^{t'}\) this very limit. If \(ft\) then remains finite also for all values of \(t\) that fall between \(t'\) and \(T\), the latter included, and if \(t'+\omega\) is such a value, then \(\displaystyle\int\limits_{t'+\omega}^{T} ft\,{.}\,dt\) will have a determinate finite value, and if, as \(\omega\) decreases indefinitely, this value merely approaches a finite limit arbitrarily closely, then this limit \(G'\) may be regarded as the value of \(\displaystyle\int\limits_{t'}^{T} ft\,{.}\,dt\), and with equal right the sum \(G+G'\) as the value of \(\displaystyle\int\limits_{t_0}^{T} ft\,{.}\,dt\)[\textsuperscript{*})].

If, on the other hand, these conditions do not both hold, i.e., if, when \(ft'\) becomes infinite,
\[
\int\limits_{t_0}^{t'-\omega} ft\,{.}\,dt\ \text{and}\ \int\limits_{t'+\omega}^{T} ft\,{.}\,dt,
\]
\noindent as \(\omega\) decreases indefinitely, do not both have finite limiting values, then in the second method of justification the value \(t=t'\) forms an insurmountable barrier, so long as one (as one has always done hitherto) confines oneself here exclusively to real values of \(t\). There is thus a gap here in integral calculus: for in all the countless cases where \(ft\,{.}\,dt\) cannot be represented as the differential of an analytic[\textsuperscript{**})] function \(Ft\), i.e., of one that provides a generally valid determination of its value for each value of \(t\) by algebraic or well-established transcendental operations, and where one can therefore understand the meaning of \(\int ft\,{.}\,dt\) only by our second method, under the circumstances described above the two groups of function values, on this side and on the other side of the barrier, remain unconnected. Consequently, in such cases one has then often allowed unwarranted arbitrariness to enter, whereas rigorous science demands for every analytic function that it brings within its domain a generally valid genesis from a single principle. To be sure, in more recent mathematics this requirement has been violated time and again in many ways.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) In the manuscript the lower limit of the integral reads \(t'\); in what precedes, \textsc{Gauss} alternated between writing \(t_0\) and \(t^0\) for the lower limit.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Earlier it read »expanded«, which \textsc{Gauss} crossed out.]\par}

\clearpage\SourceLeaf{423}\ArithmeticHead{416}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\begin{center}8.\end{center}
\noindent\hspace*{\parindent}A thorough remedy for this deficiency can be obtained only by granting imaginary quantities entirely equal rights, thus extending analysis uniformly over the whole domain of complex quantities. In this domain one can pass continuously from one value of the variable quantity \(t\) to another along infinitely many different paths, and thus, in the integration \(\int ft\,{.}\,dt\), avoid those values of \(t\) for which \(ft\) becomes infinitely large. A complete treatment of the theory of integration as understood from this point of view would require much more space than is permissible here: Some theorems necessary for our main investigation will, however, have to be developed here.

\raisebox{-.4ex}{*}I. If an analytic function \(Ft\) can be given whose differentiation yields \(ft\,{.}\,dt\), and if this function is single-valued, then \(ft\) will also be a single-valued function.\textsuperscript{*} [\textsuperscript{*})]
\begin{center}9.\end{center}
\noindent\makebox[\linewidth][s]{.\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}\par
\begin{center}\rule{.36\linewidth}{.4pt}\\[2pt]{\small [A slip of paper in Fa, box {\scriptsize 46}a.]}\\[-2pt]\rule{.36\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Let the function \(ft\) have, for all values of \(t=x+iy\) whose imaginary part \(iy\) lies below certain bounds, namely with \(y\) not greater than \(h\), definite finite chosen values that are connected continuously and are periodic with period \(2\pi\) in \(x\), so that
\[f(t+2\pi)=ft.\]
\noindent For each fixed value of \(y\) not greater than \(h\), \(ft\) can by means of the convergent series[\textsuperscript{**})]
\[\begin{aligned}
ft={}&P+2P_1\cos x+2P_2\cos 2x+2P_3\cos 3x+\text{u.s.w.}\\
 &+2Q_1\sin x+2Q_2\sin 2x+2Q_3\sin 3x+\text{u.s.w.}
\end{aligned}\]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) The passage set between \raisebox{-.4ex}{*} \textsuperscript{*} is crossed out in the manuscript.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Cf. the attempted proof, based on the unjustified interchange of two limiting processes, of the convergence of the \textsc{Fourier} series of a continuous function, Werke VII, {\scriptsize 1906}, S. {\scriptsize 470}.]\par}
\clearpage\SourceLeaf{424}\ArithmeticHead{417}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\noindent be expressed, where
\[\begin{aligned}
2\pi P_n&=\int\limits_0^{2\pi}\cos nx\,{.}\,f(x+iy)\,{.}\,dx\\
2\pi Q_n&=\int\limits_0^{2\pi}\sin nx\,{.}\,f(x+iy)\,{.}\,dx,
\end{aligned}\]
\noindent so that they will be definite functions of \(y\). For \(y=0\) let
\[\begin{array}{cccc}P_n&\text{über}&\text{in}&A_n\\Q_n&\text{„}&\text{„}&B_n.\end{array}\]
\noindent On setting \(dft=f't\,{.}\,dt\), one has
\[\begin{aligned}
2\pi\frac{dP_n}{dy}&=i\int\limits_0^{2\pi}\cos nx f'(x+iy)dx\\
2\pi\frac{dQ_n}{dy}&=i\int\limits_0^{2\pi}\sin nx f'(x+iy)dx,
\end{aligned}\]
\noindent and it is not difficult to convince oneself that these results would remain valid even if, within the prescribed bounds, \(f'(x+iy)\) were to become infinite once or a few times\textsuperscript{*}), although that case is already incompatible with our assumption that the chosen function has only one value.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) The main points of the proof are as follows. Let \(Fx,fx\) be functions of \(x\) that have finite chosen values varying continuously from \(x=A\) to \(x=A+D\), with \(D\) positive. One can prove that \(\frac{dFx}{dx}=fx\) for every value of \(x\) that lies in that interval, but in such a way that the proof does not apply to the case \(x=A\). I claim that the relation will hold for this very value as well.

Let \(a\) be an infinitesimal quantity,
\[FA=G,\quad fA=g,\quad F(A+ab)=G+ac,\]
\noindent where one may assume that \(b\) and \(c\) are also infinitesimal. Suppose further that
\[\begin{gathered}
f(A+ab)=g+d\\
\int\limits_{A+ab}^{A+a}fx\,{.}\,dx=(a-ab)(g+d+e),
\end{gathered}\]
\noindent where \(d,e\) will be infinitesimal. Thus\par}
\par\noindent{\footnotesize X1.}\hfill{\footnotesize 53}\par
\clearpage\SourceLeaf{425}\ArithmeticHead{418}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}But with \(y\) regarded as constant, one has
\[\begin{aligned}
\frac{d\cos nx f(x+iy)}{dx}&=-n\sin nx f(x+iy)+\cos nx f'(x+iy)\\
\frac{d\sin nx f(x+iy)}{dx}&=n\cos nx f(x+iy)+\sin nx f'(x+iy).
\end{aligned}\]
\noindent Thus
\[\begin{aligned}
-n\int\limits_0^{2\pi}\sin nx f(x+iy)dx+\int\limits_0^{2\pi}\cos nx f'(x+iy)dx&=0\\
n\int\limits_0^{2\pi}\cos nx f(x+iy)dx+\int\limits_0^{2\pi}\sin nx f'(x+iy)dx&=0,
\end{aligned}\]
\noindent because \(\cos nx f(x+iy)\), by assumption, takes equal values at the limits of integration \(x=0\) and \(x=2\pi\), and \(\sin nx f(x+iy)\) is \(=0\) at both. It follows that
\[\begin{aligned}
-2n\pi Q_n-2\pi i\frac{dP_n}{dy}&=0\\
2n\pi P_n-2\pi i\frac{dQ_n}{dy}&=0
\end{aligned}\]
\noindent d. i.
\[\frac{dP_n}{dy}=inQ_n,\quad\frac{dQ_n}{dy}=-inP_n\]
\noindent and consequently
\[\frac{ddP_n}{dy^2}=nnP_n,\]
\noindent the general solution of which equation is
\[P_n=\alpha_n e^{ny}+\beta_n e^{-ny}\]
\noindent in which \(\alpha_n,\beta_n\) denote two arbitrary constants. From this one then also obtains
\[Q_n=-\alpha_n i e^{ny}+\beta_n i e^{-ny}.\]
\noindent These constants are determined by the fact that for \(y=0\)
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\[F(A+a)=G+ac+(a-ab)(g+d+e)\]
\noindent and
\[\frac{F(A+a)-FA}{a}=(g+d+e)(1-b)+c,\]
\noindent thus differing from \(g\) by an infinitesimal quantity.\par}
\clearpage\SourceLeaf{426}\ArithmeticHead{419}{R}{CONVERGENCE OF THE EXPANSION OF PERIODIC FUNCTIONS.}
\[P_n=A_n,\quad Q_n=B_n\]
\noindent must hold, so that
\[\alpha_n=\tfrac12(A_n+iB_n),\quad\beta_n=\tfrac12(A_n-iB_n).\]
\noindent We therefore have
\[P_0=A_0,\quad P_1=\tfrac12 A_1(e^y+e^{-y})+\tfrac12 iB(e^y-e^{-y})\]
\noindent and in general
\[P_n=\tfrac12 A_n(e^{ny}+e^{-ny})+\tfrac12 iB_n(e^{ny}-e^{-ny}),\]
\noindent and likewise
\[Q_n=\tfrac12 B_n(e^{ny}+e^{-ny})-\tfrac12 iA_n(e^{ny}-e^{-ny}).\]
\begin{center}\vspace{3em}\rule{.24\linewidth}{.4pt}\end{center}

\clearpage\SourceLeaf{427}\NoSourceHead
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}[VII.]\par\medskip\large [ON THE CONVERGENCE\\OF THE EXPANSION OF THE EQUATION OF THE CENTER.]\end{center}
\begin{center}\rule{.36\linewidth}{.4pt}\\[2pt]{\small [Four slips, Astr. d{\scriptsize 1}, box {\scriptsize 90}.]}\\[-2pt]\rule{.36\linewidth}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\noindent{\small [First slip]}\par
\noindent\hspace*{\parindent}[If for]
\begin{equation}t=\cos u+i\sin u\tag*{[1]}\end{equation}
\begin{equation}\frac{1}{(1-\alpha t)(1-\alpha t^{-1})}=T,\tag*{[2]}\end{equation}
\noindent then [we] have
\begin{equation}(1-\alpha\alpha)T=1+2\alpha\cos u+2\alpha\alpha\cos 2u+2\alpha^3\cos 3u+\text{u.s.w.},\tag*{[3]}\end{equation}
\[\begin{aligned}
(1-\alpha\alpha)^3TT={}&1+\alpha\alpha+4\alpha\cos u+(6\alpha\alpha-2\alpha^4)\cos 2u\\
 &+(8\alpha^3-4\alpha^5)\cos 3u+(10\alpha^4-6\alpha^6)\cos 4u+\text{etc.}
\end{aligned}\]
\noindent [For] \(\alpha=\operatorname{tang}\theta\) [one has]
\begin{equation}T=\frac{1}{1+\alpha\alpha-2\alpha\cos u}=\frac{\cos\theta^2}{1-\sin 2\theta\,{.}\,\cos u},\tag*{[4]}\end{equation}
\begin{equation}(1-\alpha\alpha)T=\frac{\cos 2\theta}{1-\sin 2\theta\,{.}\,\cos u}.\tag*{[5]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}[Let\textsuperscript{*}) \(v\) denote the true, \(E\) the eccentric, \(M\) the mean anomaly, and \(\varepsilon=\sin\varphi\) the eccentricity; then]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) The notation corresponds to that of the \textit{Theoria motus}, {\scriptsize 1809}; see Werke VII ({\scriptsize 1906}), S. {\scriptsize 17, 19}.]\par}
\clearpage\SourceLeaf{428}\ArithmeticHead{421}{R}{CONVERGENCE OF THE EXPANSION OF THE EQUATION OF THE CENTER.}
\begin{equation}\frac{dv}{dM}=\frac{\surd(1-\varepsilon\varepsilon)}{(1-\varepsilon\cos E)^2}=\frac{\cos\varphi}{(1-\sin\varphi\,{.}\,\cos E)^2}.\tag*{[6]}\end{equation}
\noindent\hspace*{\parindent}[Furthermore, one has]
\begin{equation}1-\varepsilon\cos E=0\tag*{[7]}\end{equation}
\noindent for
\begin{equation}\left\{\begin{aligned}
\cos E&=\frac1\varepsilon\\
\sin E&=i\frac{\surd(1-\varepsilon\varepsilon)}{\varepsilon}\\
E&=i\log\frac{1+\surd(1-\varepsilon\varepsilon)}{\varepsilon}
\end{aligned}\right.\tag*{[8]}\end{equation}
\begin{equation}M[=E-\varepsilon\sin E]=i\left\{\log\frac{1+\surd(1-\varepsilon\varepsilon)}{\varepsilon}-\surd(1-\varepsilon\varepsilon)\right\}\tag*{[9]}\end{equation}
\begin{equation}\left\{\begin{aligned}
\cos M+i\sin M&=\left\{\frac{1-\surd(1-\varepsilon\varepsilon)}{\varepsilon}\right\}e^{+\surd(1-\varepsilon\varepsilon)}\\
 &=\operatorname{tg}\tfrac12\varphi\,{.}\,e^{+\cos\varphi}.
\end{aligned}\right.\tag*{[10]}\end{equation}
\begin{center}\textls[120]{Example:}\end{center}
\begingroup\small\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.35}
\[\begin{array}{lrr}
\hfill\varepsilon=0{,}254236&0{,}4685742&2{,}3666507\\
\hfill\varphi=14^0\,43'\,41''{,}950&\underline{5{,}0172181}&\underline{2{,}3428710}\\
\hfill\cos\varphi\;{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\;9{,}9854903&4{,}2115277&1{,}8118966\\
\hfill\kappa[=\log_{10}e]\;{.}\,{.}\,{.}\,{.}\;9{,}6377843&\underline{0{,}9371484}&\underline{2{,}8114452}\\
\hfill\operatorname{tg}\tfrac12\varphi\;{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\;9{,}1114013&3{,}5474520&1{,}2707953\\
\hfill+0{,}4200245&\underline{1{,}4057226}&\underline{3{,}2800194}\\
\raisebox{-.7\baselineskip}{\([\log_{10}\operatorname{tg}\tfrac12\varphi\,{.}\,e^{\cos\varphi}=]\;9{,}5314258\)}&2{,}9412684&0{,}7396514\\
&1{,}8742968&3{,}7485936
\end{array}\]\endgroup
\bigskip\noindent{\small [Second slip]}\par
\begin{center}\bfseries Branch points in Kepler's problem.\end{center}
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}The eccentricity \(=f\); otherwise the usual notation [as in art. 1.].
\clearpage\SourceLeaf{429}\ArithmeticHead{422}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\begin{equation}\left\{\begin{aligned}
\cos E&=\frac1{\sin\varphi}\\
\sin E&=i\operatorname{cotang}\varphi\\
e^{iE}&=\operatorname{tang}\tfrac12\varphi\\
E&=i\log\operatorname{cotg}\tfrac12\varphi
\end{aligned}\right.\tag*{[11]}\end{equation}
\begin{equation}\left\{\begin{aligned}
M&=i(\log\operatorname{cotg}\tfrac12\varphi-\cos\varphi)\\
e^{iM}&=\operatorname{tang}\tfrac12\varphi\,{.}\,e^{\cos\varphi}=\operatorname{tang}\tfrac12\theta\\
\cos M&=\frac1{\sin\theta}=\frac1g\\
\sin M&=i\operatorname{cotg}\theta.
\end{aligned}\right.\tag*{[12]}\end{equation}
\noindent\hspace*{\parindent}If here
\[E\ \text{in}\ E+\varepsilon\]
\noindent and with it
\[M\ \text{in}\ M+\mu\]
\noindent then
\begin{equation}\mu=\frac12 f\sin E\,{.}\,\varepsilon\varepsilon+\frac16 f\cos E\,{.}\,\varepsilon^3-\frac1{24}f\sin E\,{.}\,\varepsilon^4\ \text{u.s.w.}\tag*{[13]}\end{equation}
\noindent and the values of \(1-f\cos E\) become
\begin{equation}=f\sin E\,{.}\,\varepsilon+\frac12 f\cos E\,{.}\,\varepsilon\varepsilon-\frac16 f\sin E\,{.}\,\varepsilon^3\ \text{u.s.w.}\tag*{[14]}\end{equation}
\noindent [and of] \(1-g\cos M\)
\begin{equation}=g\sin M\,{.}\,\mu+\frac12 g\cos M\,{.}\,\mu\mu-\frac16 g\sin M\,{.}\,\mu^3\ \text{u.s.w.}\tag*{[15]}\end{equation}
\noindent\hspace*{\parindent}Thus one has
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{g\sin M\,{.}\,\cos\varphi}{2f\sin E\,{.}\,(1-g\cos M)}\Omega,\tag*{[16]}\end{equation}
\noindent where
\begin{equation}\Omega=\frac{1+\tfrac13\operatorname{cotg}E\,{.}\,\varepsilon}{1+\operatorname{cotg}E\,{.}\,\varepsilon}\tag*{[17]}\end{equation}
\begin{equation}=1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon,\tag*{[18]}\end{equation}
\noindent or
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}\left(1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon\right).\tag*{[19]}\end{equation}
\noindent Or, since
\clearpage\SourceLeaf{430}\ArithmeticHead{423}{R}{CONVERGENCE OF THE EXPANSION OF THE EQUATION OF THE CENTER.}
\begin{equation}\varepsilon\varepsilon=\frac{2\mu}{f\sin E}=\frac{2(1-g\cos M)}{fg\sin E\,{.}\,\sin M}=\frac{2(1-g\cos M)}{-\cos\varphi\,{.}\,\cos\theta},\tag*{[20]}\end{equation}
\noindent and thus
\begin{equation}\varepsilon=-i\vsroot{\frac{2(1-g\cos M)}{\cos\varphi\,{.}\,\cos\theta}}\tag*{[21]}\end{equation}
\noindent [it follows that]
\begin{equation}1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon=1+\frac{\surd8}{3\cos\varphi^{\frac32}}\vsroot{\frac{1-g\cos M}{\cos\theta}},\tag*{[22]}\end{equation}
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}+\frac{\surd2}{3\cos\varphi^{\frac32}}\vsroot{\frac{\cos\theta}{1-g\cos M}}.\tag*{[23]}\end{equation}
\begin{center}[3.]\end{center}
\noindent\hspace*{\parindent}If one sets \(\operatorname{tang}\tfrac12\theta=\gamma\) [cf. equations [1] to [5] of art. 1.], one has
\begin{equation}\left\{\begin{aligned}
\frac{\cos\theta}{1-g\cos M}&=\frac{1-\gamma\gamma}{(1-\gamma e^{iM})(1-\gamma e^{-iM})}\\
 &=1+2\gamma\cos M+2\gamma\gamma\cos 2M+\text{etc.},
\end{aligned}\right.\tag*{[24]}\end{equation}
\begingroup\small
\begin{equation}\begin{gathered}
\vsroot{\frac{\cos\theta}{1-g\cos M}}=\surd(1-\gamma\gamma)\\
\left\{\begin{aligned}
&1+\tfrac12\,{.}\,\tfrac12\gamma\gamma+\tfrac{1\,{.}\,1\,{.}\,3\,{.}\,3}{2\,{.}\,2\,{.}\,4\,{.}\,4}\gamma^4+{.}\,{.}\,{.}\\
&+2\,{.}\,\tfrac12\gamma\left(1+\tfrac12\,{.}\,\tfrac34\gamma\gamma+\tfrac{1\,{.}\,3\,{.}\,3\,{.}\,5}{2\,{.}\,4\,{.}\,4\,{.}\,6}\gamma^4\,{.}\,{.}\,{.}\right)\cos M\\
&+2\,{.}\,\tfrac12\,{.}\,\tfrac34\gamma\gamma\left(1+\tfrac12\,{.}\,\tfrac56\gamma\gamma+{.}\,{.}\,{.}\right)\cos 2M\\
&{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\right.
\end{gathered}\tag*{[25]}\end{equation}
\endgroup
\noindent Thus the coeffic[ient] of \(\cos nM\)
\begin{equation}\begin{aligned}
={}&2\surd(1-\gamma\gamma)\,\frac12\,{.}\,\frac34\,{.}\,\frac56\,{.}\,{.}\,{.}\,\frac{2n-1}{2n}\gamma^n\\
 &\qquad\left(1+\frac12\,{.}\,\frac{2n+1}{2n+2}\gamma\gamma+\text{etc.}\right)
\end{aligned}\tag*{[26]}\end{equation}
\noindent or approximately
\begin{equation}=2\gamma^n\frac{\Pi2n}{2^{2n}\Pi n^2}=\frac{2\gamma^n}{\surd n\pi}.\tag*{[27]}\end{equation}
\noindent Thus in the expans[ion] of \(\frac{dv}{dM}\) [see equation [6] of art. 1.] the coefficient of \(\cos nM\) is
\begin{equation}=\gamma^n\!\left\{1+\frac{\surd8}{3\cos\varphi^{\frac32}\,{.}\,\surd n\pi}\right\}.\tag*{[28]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\SourceLeaf{431}\ArithmeticHead{424}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}\textls[120]{Calculation of}\end{center}
\[\frac{\cos\varphi}{rr}-\frac12\,{.}\,\frac{\cos\theta}{1-g\cos M}-\vsroot{\frac{2\cos\theta}{9\cos\varphi^3}}\,{.}\,\frac1{\surd(1-g\cos M)}.\]
\begingroup\small\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.12}
\[\begin{array}{|r|r|r|r|r|}\hline
\mathbf{0}&\mathbf{7{.}30}&\mathbf{15}&\mathbf{22{.}30}&\mathbf{30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
9{,}0755074&9{,}1775110&9{,}3721414&9{,}5531812&9{,}7012866\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
1{,}5860936&1{,}4650937&1{,}2282173&0{,}9996419&0{,}8056631\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}7930468&0{,}7325468{}^{1}\! /\! {}_{2}&0{,}6141086{}^{1}\! /\! {}_{2}&0{,}4998209{}^{1}\! /\! {}_{2}&0{,}4028315{}^{1}\! /\! {}_{2}\\[5pt]
6{,}3500223&5{,}0207860&3{,}2073126&2{,}1139830&1{,}5031284\\
4{,}3621180&3{,}3013954&1{,}9134674&1{,}1304353&0{,}7232142\\
2{,}1199858&1{,}8443079&1{,}4040911&1{,}0792140&0{,}8632133\\
-0{,}1320815&-0{,}1249173&-0{,}1102459&-0{,}0956663&-0{,}0832991\\\hline
\mathbf{37{.}30}&\mathbf{45}&\mathbf{52{.}30}&\mathbf{60}&\mathbf{67{.}30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
9{,}8210018&9{,}9189472&0{,}0003148&0{,}0688354&0{,}1271730\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}6435474&0{,}5069145&0{,}3903762&0{,}2899096&0{,}2025649\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}3217737&0{,}2534572{}^{1}\! /\! {}_{2}&0{,}1951881&0{,}1449548&0{,}1012824{}^{1}\! /\! {}_{2}\\[5pt]
1{,}1409876&0{,}9106165&0{,}7550363&0{,}6448331&0{,}5637800\\
0{,}4979105&0{,}3635116&0{,}2779585&0{,}2205532&0{,}1803718\\
0{,}7162428&0{,}6119894&0{,}5351490&0{,}4766959&0{,}4310911\\
0{,}0731657&0{,}0648845&0{,}0580712&0{,}0524160&0{,}0476829\\\hline
\end{array}\]
\clearpage
\[\begin{array}{|r|r|r|r|r|}
\mathbf{75}&\mathbf{82{.}30}&\mathbf{90}&\mathbf{97{.}30}&\mathbf{105}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}1772582&0{,}2205162&0{,}2580194&0{,}2905886&0{,}3188614\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}1261601&0{,}0590558&0&0{,}0519782&0{,}0976412\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}0630800{}^{1}\! /\! {}_{2}&0{,}0295279&0&0{,}0259891&0{,}0488206\\[5pt]
0{,}5023709&0{,}4547435&0{,}4171224&0{,}3869850&0{,}3625946\\
0{,}1512739&0{,}1296163&0{,}1131365&0{,}1003750&0{,}0903572\\
0{,}3947905&0{,}3654387&0{,}3414181&0{,}3215863&0{,}3051167\\
0{,}0436935&0{,}0403115&0{,}0374322&0{,}0349763&0{,}0328793\\\hline
\mathbf{112{.}30}&\mathbf{120}&\mathbf{127{.}30}&\mathbf{135}&\mathbf{142{.}30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}3433384&0{,}3644158&0{,}3824100&0{,}3975726&0{,}4101036\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}1375940&0{,}1723203&0{,}2022082&0{,}2275697&0{,}2486541\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}0687970&0{,}0861601{}^{1}\! /\! {}_{2}&0{,}1011041&0{,}1137848{}^{1}\! /\! {}_{2}&0{,}1243270{}^{1}\! /\! {}_{2}\\[5pt]
0{,}3427239&0{,}3264877&0{,}3132368&0{,}3024894&0{,}2938861\\
0{,}0824157&0{,}0760823&0{,}0710224&0{,}0669937&0{,}0638190\\
0{,}2914001&0{,}2799796&0{,}2705095&0{,}2627252&0{,}2564245\\
0{,}0310919&0{,}0295742&0{,}0282951&0{,}0272295&0{,}0263574\\\hline
\mathbf{150}&\mathbf{157{.}30}&\mathbf{165}&\mathbf{172{.}30}&\mathbf{180}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}4201606&0{,}4278648&0{,}4333064&0{,}4365470&0{,}4376232\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}2656582&0{,}2787348&0{,}2879972&0{,}2935240&0{,}2953612\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}1328291&0{,}1393674&0{,}1439986&0{,}1467620&0{,}1476806\\[5pt]
0{,}2871588&0{,}2821096&0{,}2785969&0{,}2765259&0{,}2758415\\
0{,}0613685&0{,}0595482&0{,}0582917&0{,}0575546&0{,}0573116\\
0{,}2514534&0{,}2476962&0{,}2450688&0{,}2435144&0{,}2429998\\
0{,}0256631&0{,}0251348&0{,}0247636&0{,}0245431&0{,}0244699\\\hline
\end{array}\]\endgroup
\clearpage\SourceLeaf{432}\ArithmeticHead{425}{R}{CONVERGENCE OF THE EXPANSION OF THE EQUATION OF THE CENTER.}
\noindent\hspace*{\parindent}The constant part of
\[\frac{\surd2}{3\cos\varphi^{\frac32}}\vsroot{\frac{\cos\theta}{1-g\cos M}}\]
\noindent is equal to
\[\vsroot{\frac{\cos\theta}{9\cos\varphi^3}}\,{.}\,\frac1{\operatorname{Med}(\sin(45^0-\tfrac12\theta),\;\sin(45^0+\tfrac12\theta))},\]
\noindent numerically \(0{,}5508570\), also
\begin{equation}\frac{\surd2}{3\cos\varphi^{\frac32}}\,{.}\,\frac1{\operatorname{M[ed]}\left(1,\frac{\cos\tfrac12\theta}{\surd\cos\theta}\right)}.\tag*{[29]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\endgroup\ArithmeticHead{425}{R}{CONVERGENCE OF THE EXPANSION OF THE EQUATION OF THE CENTER.}

\clearpage\ArithmeticHead{425}{R}{CONVERGENCE OF THE EXPANSION OF THE EQUATION OF THE CENTER.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}[4.]\end{center}
\noindent{\small [Third slip]}\par
\begin{center}\textbf{No. 2 as a further supplement.}\end{center}
\noindent\hspace*{\parindent}By setting
\begin{equation}\begin{gathered}
\cos\varphi=p,\ \cos\theta=q,\\
{}[x=1-g\cos M,\ y=1-f\cos E]
\end{gathered}\tag*{[30]}\end{equation}
\noindent one obtains[\textsuperscript{*})]
\begin{equation}\left\{\begin{aligned}
\frac{px}{yy}={}&\frac12q\left(\begin{aligned}
 &1-\frac13\,{.}\,\frac1p\,{.}\,i\varepsilon-\frac1{12}\varepsilon\varepsilon+\frac1{60}\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac pq\varepsilon\varepsilon-\frac16\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\right)\\
 &\ \times\left(\begin{aligned}
 &1+\frac1p\,{.}\,i\varepsilon+\frac13\varepsilon\varepsilon+\frac5{12}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad-\frac34\,{.}\,\frac1{pp}\varepsilon\varepsilon-\frac12\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\right)
\end{aligned}\right.\tag*{[31]}\end{equation}
\[\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}=\right]1
 &+\frac23\,{.}\,\frac1p i\varepsilon+\frac14\varepsilon\varepsilon+\frac{13}{30}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &+\frac14\,{.}\,\frac pq\varepsilon\varepsilon-\frac16\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}\\
 &-\frac5{12}\,{.}\,\frac1{pp}\varepsilon\varepsilon-\frac12\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad-\frac7{36}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) The equation that follows at this point in the manuscript is incomplete; the complete equation is found on the second page of the small sheet; we have put it here directly and omitted the incomplete one.]\par}
\noindent{\scriptsize X\,1.}\hfill{\small 54}\par
\clearpage\SourceLeaf{433}\ArithmeticHead{426}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\begin{equation}\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}\right]={}&1+\frac23\frac1p i\varepsilon+\frac1{12ppq}(3ppq+3p^3-5q)\varepsilon\varepsilon\\
 &+\frac1{180p^3q}(43ppq+15p^3-45q)i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\tag*{[32]}\end{equation}
\begin{equation}\begin{aligned}
\varepsilon={}&-i\vsroot{\frac{2x}{pq}}-\frac13 i\frac{x}{ppq}\\
 &-\frac1{36}i\vsroot{\frac{2x^3}{pq}}\left\{\frac5{p^3q}-\frac3{pq}+\frac9{qq}\right\}\,{.}\,{.}\,{.}
\end{aligned}\tag*{[33]}\end{equation}
\[\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}=\right]1
 &+\frac23\vsroot{\frac{2x}{p^3q}}+\frac29\,{.}\,\frac{x}{p^3q}\\
 &\qquad+\frac1{54}\vsroot{\frac{2x^3}{p^9q^5}}(5q-3ppq+9p^3)\\
 &-\frac16\,{.}\,\frac{x}{p^3qq}(3ppq+3p^3-5q)\\
 &\qquad-\frac1{18}\vsroot{\frac{2x^3}{p^9q^5}}(3ppq+3p^3-5q)\\
 &\qquad-\frac1{90}\vsroot{\frac{2x^3}{p^9q^5}}(43ppq+15p^3-45q)\\
 &\qquad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\]
\begin{equation}\begin{aligned}
={}&1+\frac23\vsroot{\frac{2x}{p^3q}}+\frac1{18}\,{.}\,\frac{x}{p^3qq}(19q-9ppq-9p^3)\\
 &+\frac1{270}\vsroot{\frac{2x^3}{p^9q^5}}(235q-189ppq-45p^3)\\
 &\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\tag*{[34]}\end{equation}
\noindent\hspace*{\parindent}The logarithm of
\begin{equation}\frac1{540}\vsroot{\frac2{p^9q^3}}(235q-189ppq-45p^3)\tag*{[35]}\end{equation}
\noindent is \(9{,}9046115\). The multiplication by \(\surd(1-g\cos M)\) on the third page[\textsuperscript{*})].
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Approximately, \((n)\) is represented by
\[\frac{G(\operatorname{tang}\frac12\theta)^n}{(n+2{,}6)^{\frac52}},\quad \log G=7{,}18800\]
\noindent or also
\[\frac{G(\operatorname{tang}\frac12\theta)^n}{(n+2{,}54)^{\frac52}},\quad [\log]G\ [=]\ 7{,}18234.\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) The third and fourth pages of our small sheet contain almost nothing but rows of numbers, which are not reproduced in print.]\par}
\clearpage\endgroup

\clearpage\SourceLeaf{434}\ArithmeticHead{427}{R}{CONVERGENCE OF THE EXPANSION OF THE EQUATION OF THE CENTER.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\noindent{\small [Fourth slip]}\par
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}Determination of the locus of complex values of
\[E=p+qi;\]
\begin{equation}q=\log\operatorname{tg}(45^0+\tfrac12\theta),\tag*{[36]}\end{equation}
\noindent [for real values of \(M=E-f\sin E,\)]
\begin{equation}p-\frac{f\sin p}{\cos\theta}=M,\text{[\textsuperscript{*})]}\tag*{[37]}\end{equation}
\begin{equation}\frac{\log\operatorname{tg}(45^0+\tfrac12\theta)}{kf\,{.}\,\operatorname{tg}\theta}=\cos p,\tag*{[38]}\end{equation}
\noindent \(k\) [the] modulus[\textsuperscript{**})] of t[he] \textsc{Brigg}[sian] log[arithms.]
\par\noindent\hspace*{\parindent}For \(M=0;\quad p=0;\quad\theta=68.\ 27.\ 39{,}75\)
\[\begin{array}{r@{\;}l@{\qquad}l}
\log\operatorname{tg}\left(45^0+\dfrac\theta2\right)\;{.}\,{.}\,{.}&9{,}8577971\ 5&\text{Number}=0{,}7207708\\[4pt]
\operatorname{tg}\theta\;{.}\,{.}\,{.}&0{,}4037371\ 5&\\
kf\;{.}\,{.}\,{.}&9{,}4540600.&
\end{array}\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\begingroup\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.2}
\[\begin{array}{c|r|l}
\theta&p&M\\\hline
71^0&-20^0\ 0'\ 0''&+\ 19.\ 25.\ 42\\
76&-37.\ 2.\ 0&+\ 56.\ 24.\ 12\text{[\textsuperscript{***})]}\\
81&-52.\ 4.\ 22&+137.\ 10.\ 24
\end{array}\]
\endgroup
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Gauss} denoted the eccentricity by \(e\) here and in what follows; in accordance with art. [2.] we have put \(f\) in its place.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) The manuscript has \textls[120]{base} here.]\par
\noindent\hspace*{\parindent}[\textsuperscript{***}) Here and in the table on the following page, the incorrect values given and calculated in the manuscript for \(\theta=76^0\) are \(p=-35^0\,13'\,33''\), \(M-p=89^0\,29'\,3''\), \(M=54^0\,15'\,30''\). Now the logarithm of \(\cos35^0\,13'\,33''\) is equal to \(9{,}9\underline{1}216\), whereas the correct value of \(\log_{10}\cos p\), as obtained by subtraction of the numbers \(9{,}35622\) and \(9{,}45406\) (see the following page), is \(9{,}9\underline{0}216\). \textsc{Gauss} thus made a slip in this subtraction. The correct numbers have been substituted throughout the text.]\par}
\noindent\hfill{\small 54\textsuperscript{*}}\hspace*{.1\linewidth}\par
\clearpage\SourceLeaf{435}\ArithmeticHead{428}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\begingroup\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.3}
\[\begin{array}{r@{\;}c|c}
&\theta=76^0&\theta=81^0\\\cline{2-3}
\log\operatorname{tg}\left(45^0+\dfrac\theta2\right)&9{,}95945&0{,}04298\\[3pt]
\operatorname{tg}\theta&0{,}60323&0{,}80029\\
&9{,}35622&9{,}24269\\
kf&\underline{9{,}45406}&\underline{9{,}45406}\\
{}[\cos p&9{,}90216&9{,}78863]\\
p&-37.\ 2.\ 0\text{[\textsuperscript{*})]}&[-52.\ 4.\ 22]\\
\sin p&9{,}77980&9{,}89696\\
f\text{ in sec.}&\underline{5{,}13070}&\underline{5{,}13070}\\
&4{,}91050&5{,}02766\\
\cos\theta&9{,}38368&9{,}19433\\
{}[M-p\text{ in sec. }=]&336372&681286\\
&93.\ 26.\ 12\text{[\textsuperscript{*})]}&189.\ 14.\ 46
\end{array}\]
\endgroup
\par\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) See footnote \textsuperscript{***}) on the preceding page.]\par}
\vspace{2cm}\begin{center}\rule{.32\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\SourceLeaf{436}\NoSourceHead
\HistoricTitle{CORRESPONDENCE.}
\NumberedItem{1}
\HistoricTitle{\textsc{Gauss} to C. F. \textsc{Hindenburg}.}
\begin{flushright}Braunschweig, the 8\textsuperscript{th} of Oct. 1799.\end{flushright}
\noindent\hspace*{.18\linewidth}Well-born\par
\noindent\hspace*{.18\linewidth}Highly esteemed Professor.

\indent I take the liberty of sending Your Honor herewith a copy of a short work[\textsuperscript{*})] that I have recently completed, and ask you kindly to accept it as a small token of my esteem for your great merits. Perhaps you will have an opportunity in one way or another to do something to make this work generally known; but it will give me the greatest pleasure if Your Honor will be pleased to grant it your most valued approval. Allow me just this one remark, that there is more than one very important reason for the brevity and concision with which it is written; it is true that as a result not everyone will grasp the whole at once on a first cursory reading; but this is of no consequence in a paper that can really be intended only for the more practiced, and I already have several convincing instances showing that no obscurity has been found in it on an attentive, unhurried reading.

\indent It is already two and a half years since I once took the liberty of writing to Your Honor and communicating to you a short paper on
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Demonstratio nova etc.} Helmstadii 1799, Werke III, S. 1.]
\par}
\clearpage\SourceLeaf{437}\ArithmeticHead{430}{L}{ANALYSIS. CORRESPONDENCE.}
\noindent the important theorem of \textsc{von Lagrange}[\textsuperscript{*})], which Mr. C[ourt] C[ouncillor] \textsc{Kästner} in Göttingen kindly undertook at the time to forward. Since I have not found that Your Honor has made use of it in your \textls[120]{Archiv}, and since I have received no reply from you to my letter either, I must almost conclude from this that it did not reach you. Be that as it may, I am now glad for several reasons that my proof of that theorem has \textls[120]{not} been printed, partly because I greatly prefer \textsc{Laplace}'s method[\textsuperscript{**})], which was still unknown to me at the time, and consider it more elegant and more subtle, and partly because I have since found considerable extensions of the theorem itself[\textsuperscript{***})], which I shall make known as soon as other work leaves me the leisure to do so. Meanwhile I would be glad if Your Honor would be so good as to inform me whether you have received the paper in question or not, and in the former case to send it back to me, especially since, after the detailed treatment of these subjects by my most esteemed friend, Prof. \textsc{Pfaff}[\textsuperscript{\ensuremath{\dagger}})], you could in any event no longer think of making use of it.

\indent The printing of my \textit{Disquiss. Arithmett.}, announced at the last fair, has unfortunately been much delayed by various vexatious circumstances; the work will run to somewhere between 30 and 40 sheets, of which scarcely half have been printed; meanwhile I hope soon to get the printing, which has been completely suspended for several months, moving briskly again, and then soon to complete the whole.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) This paper is printed in Werke VIII, S. 76, from a manuscript in the posthumous papers (Fb, box 46a); cf. also diary entry Nr. 49 of 27. December 1796.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) See section VII of \textsc{Laplace}'s treatise \textit{Mémoire sur l’usage du calcul aux différences partielles dans la théorie des suites}, Histoire de l’Acad. des Sciences, Year 1777, Paris 1780, Mémoires etc. S. 113; cf. \textit{Mécanique céleste} I, Paris, year VII (1798—99), book II, Nr. 22.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) See diary entry Nr. 86 of May 1798.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Besides the work by \textsc{J. Fr. Pfaff} that \textsc{Gauss} cites in the paper submitted to \textsc{Hindenburg} (see Werke VIII, S. 76, last line), \textit{Analysis einer wichtigen Aufgabe des Herrn de la Grange}, Archiv der r. u. a. Mathematik \textbf{1}, issue 1, S. 81, one should also consider the papers \textit{Allgemeine Summation einer Reihe, worin höhere Differenziale vorkommen}, ibid. \textbf{1}, issue 3, 1795, S. 337 and \textbf{2}, issue 5, 1796, S. 67, as well as \textit{Auszug aus einem Briefe vom Herrn Prof. Pfaff an den Herausgeber}, ibid. \textbf{2}, issue 7, 1797, S. 347 and \textit{Disquisitiones analyticae}, Helmstadii 1797, treatise 3: \textit{Investigatio serierum transcendenter summabilium}, S. 65—132.]
\par}
\clearpage\SourceLeaf{438}\ArithmeticHead{431}{R}{GAUSS TO SCHUMACHER.}
\indent With the utmost esteem, I have the honor to remain Your Honor's
\begin{flushright}most devoted servant\par Doctor \textsc{Gauss}.\end{flushright}
\NumberedItem{2}
\HistoricTitle{\textsc{Gauss} to \textsc{Schumacher}.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 51.]}
\noindent {\ensuremath{{.}\;{.}\;{.}\;{.}}} On {\ensuremath{{.}\;{.}\;{.}}} the convergence of the series for the equation of the center, I cannot at present say anything further. Since I had solved the problem myself in an incomparably shorter way long before 1817 (when I received \textsc{Carlini}'s treat[ise] in the Effem. for 1818[\textsuperscript{*})]), I gave that treatis[e] only a very cursory look at the time, just as I have now done with \textsc{Jacobi}'s paper[\textsuperscript{**})], and after noticing that the main result in the former agreed with my own, I read no further; hence the oversight now pointed out by \textsc{Jacobi} had escaped my notice.
\begin{flushright}Ever yours\hspace*{.18\linewidth}\par C. F. \textsc{Gauss}.\end{flushright}
\indent Göttingen, 4. Dec[ember] 1849.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Ricerche sulla convergenza della serie che serve alla soluzione del problema di Keplero}, Memoir by \textsc{Francesco Carlini}, Milano 1817; also as an \textls[120]{appendix} to the Effemeridi di Milano 1818.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Über die annähernde Bestimmung sehr entfernter Glieder in der Entwickelung der elliptischen Coordinaten, nebst einer Ausdehnung der Laplaceschen Methode zur Bestimmung der Functionen grosser Zahlen}, Astronomische Nachrichten \textbf{28}, Nr. 665, March 1849, S. 257, \textsc{Jacobi}'s Werke VII, S. 175.]
\par}

\NumberedItem{3}
\HistoricTitle{\textsc{Gauss} to \textsc{Schumacher}.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 53.]}
\indent I cannot refrain from correcting at once an inaccuracy that has crept into the conclusion of my last letter. I wrote this conclusion solely from what I had retained of \textsc{Jacobi}'s paper (since March 1849,
\clearpage\SourceLeaf{439}\ArithmeticHead{432}{L}{ANALYSIS. CORRESPONDENCE.}
\noindent after only a cursory reading at the time) in my memory or thought I had retained, without consulting it again myself at all.

\indent For I believed that \textsc{Jacobi}'s paper said that \textsc{Carlini} had given the convergence correctly for the equation of the center, but incorrectly for the radius vector; I also remembered only the form of the formula itself and thought that it had agreed with mine, [found] 40 or more years ago. The truth is that my convergence formula[\textsuperscript{*})] agrees with that of \textsc{Jacobi}[\textsuperscript{**})]: namely, if \(\varepsilon\) denotes the eccentricity and \(e\) the base of the hyp[erbolic] log[arithms], then the coefficients of that series converge more slowly than any decreasing geometric progression whose exponent is less than
\[
\frac{\varepsilon e^{\surd(1-\varepsilon\varepsilon)}}{1+\surd(1-\varepsilon\varepsilon)}
\]
\noindent or than
\[
\operatorname{tg}\tfrac12\varphi\,{.}\,e^{\cos\varphi},\quad (\text{if }\varepsilon=\sin\varphi)
\]
\noindent but somewhat faster than the geometr[ic] progr[ession] whose exponent is equal to this quantity.

\indent I was therefore mistaken yesterday, without doubt\textsuperscript{***}), in saying that in 1817 I had looked at \textsc{Carlini}'s treat[ise] only as far as the place where agreement on the main point (see above) had become apparent. Without doubt, at the time I did not look at it any more closely \textls[120]{at all}, because I had no desire to read through a 48-page treatise that was to solve, by a most intricate calculation, a problem that I myself (as far as was necessary) had solved long before on half an octavo page.

\indent I believe, moreover, that I distinctly remember that I then, when I had found my solution (I mean, in one of the first years of this century[\textsuperscript{\ensuremath{\dagger}})], I even verified the correctness of that determination of convergence by
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) See above, Section [VII.], art. [2.], equation [28], S. 423.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) See \textsc{Jacobi}, loc. cit., \textsc{Jacobi}'s Werke VII, S. 178 and 188; cf. also the reworking of \textsc{Carlini}'s treatise by \textsc{Jacobi}, which appeared shortly after this letter was written: \textit{Untersuchungen über die Convergenz der Reihe, durch welche das Keplersche Problem gelöst wird}, Astronomische Nachrichten \textbf{30}, Nr. 709—712, 1850, S. 197, \textsc{Jacobi}'s Werke VII, S. 189, in particular S. 237.]
\par}
\noindent\hspace*{\parindent}\textsuperscript{***}) Without doubt, I say, because at \textls[120]{this moment} I have not consulted \textsc{Carlini}'s treatise myself, but have merely taken a cursory look at \textsc{Jacobi}'s report.
\par{\small\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Cf. the statement in the following letter of 5. February 1850.]\par}
\clearpage\SourceLeaf{440}\ArithmeticHead{433}{R}{GAUSS TO SCHUMACHER.}
\noindent a concrete case with a large eccentricity, concerning which a paper may perhaps still be found.

\indent So much for today, in haste, because it troubled me to have written you something inaccurate from memory yesterday.
\begin{flushright}Yours\hspace*{.15\linewidth}\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 6. December 1849.\hfill C. F. \textsc{Gauss}.
\NumberedItem{4}
\HistoricTitle{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 5. February 1850.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 58.]}
\indent From my method for determining the rate of convergence of the series that proceeds in the cosines and sines of the multiples of an angle and expresses an arbitrary periodic function, I have still been able to find a numerical calculation relating to an example of the equation of the center; the sheet may well be \(50\pm\) years old[\textsuperscript{*})]. The method, however, does much more than merely find an approximate expression for a term very far removed from the beginning; it is also suited to calculating all the terms numerically, right back to the beginning itself, and indeed with all the accuracy one could wish for. That example was not carried through to that extent at the time, and I now lack the time to supply what is missing. Far more time, however, will be required to work out the whole theory in a form that I myself find satisfactory\textsuperscript{**}). I am not disinclined to use for this purpose whatever leisure comes my way, but the work may then become longer than is suitable for inclusion in the A[stronomischen] N[achrichten]. \(\,{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\)
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) See Section VII, S. 420, in particular the numerical table in art. 3., S. 424.]\par}
\noindent\hspace*{\parindent}\textsuperscript{**}) You are quite mistaken if you believe that by this I mean only the final polish with respect to language and elegance of exposition. These take only a negligible amount of time by comparison; what I mean is \textls[120]{inner} perfection. In some of my works there are such points of incidence, which have cost me years of reflection, and in whose exposition, compressed into a small space, no one afterward detects the difficulty that first had to be overcome.
\par\smallskip\noindent{\small X1.}\hfill{\small 55}

\clearpage\SourceLeaf{441}\ArithmeticHead{434}{L}{ANALYSIS. CORRESPONDENCE.}
\NumberedItem{5}
\HistoricTitle{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 1. September 1850.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 107.]}
\noindent \(\,{.}\;{.}\;{.}\;{.}\) Just as I was about to close this letter, I received \textsc{Prehn}'s treatise[\textsuperscript{*})], which you had sent me and which I did wish to glance through first. If I may speak frankly to you, I do not believe that a journey by the g[entleman] who wrote it would turn out to his satisfaction. My requirements for mathematical arguments as regards rigor and clarity are indeed so far removed from the author's that I doubt whether we can reach a mutual understanding; we stand on quite different ground, like a conservative and a radical. Such analogies are imperfect, to be sure: in \textls[120]{this} case I would be the radical who recognizes no historical right, but accepts nothing without rigorous proof of legal title. The difference, however, is that in life the conservative and the radical enforce their claims at any price, whereas in science the strictest demands are made only for our own satisfaction, and one willingly lets the other person, who may be content with lax or unclear proofs, go his own way. The real core of the matter, it seems to me, is as follows.

\indent It is characteristic of the mathematics of modern times (as opposed to that of antiquity) that in our symbolic language and nomenclature we possess a lever by which the most intricate arguments are reduced to a certain mechanism. The science has thereby gained infinitely in richness, but, as the work is ordinarily carried on, has lost just as much in beauty and soundness. How often that lever is used merely mechanically, although the warrant for doing so in most cases implies certain tacit assumptions. I demand that in every use of the calculus, in every appli-
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Jeppe Prehn}, \textit{Über die Bedeutung der divergenten unendlichen Reihen, die Bestimmung ihrer Werthe, und über die Zulässlichkeit ihrer Anwendung bei analytischen Rechnungen}, \textsc{Crelles} Journal für Mathematik \textbf{41} (1850), S. 1, cf. \textit{Berichtigungen}, ibid. S. 364; the latter appeared after the author's death, which occurred on 28. November 1850.]\par}
\clearpage\SourceLeaf{442}\ArithmeticHead{435}{R}{GAUSS TO SCHUMACHER.}
\noindent cation of concepts, one always remain aware of the original conditions, and that in regarding \textls[120]{all} products of the mechanism as one's property one never go beyond what is clearly warranted. The usual course, however, is that one claims for analysis a character of generality and expects the \textls[120]{other person}, who does not yet recognize results obtained in this way as proved, to show the contrary. But one may make this demand only of someone who for his part \textls[120]{asserts} that a result is false, not of someone who does not recognize as proved a result that rests on a mechanism whose original, essential conditions do not hold at all in the case at hand. This is very often the case with divergent series. Series have a clear meaning when they converge; this clarity of meaning disappears when this condition fails, and it makes no essential difference whether one uses the word sum or value. But there is far too little room in a letter to go further into all this. — Take, if you like, the analogy of paper money in place of the above analogy of a machine. It can be used to the greatest advantage for large undertakings, but its use is sound only if I am certain that I can convert it into hard coin at any moment.

\indent It seems to me, moreover, to follow from certain indications that the author is not acquainted with \textls[120]{my} works. He thinks that the validity of the use of divergent series was still generally recognized without misgivings in the first decades of the present century. I have never recognized it; to be sure, I have never written expressly against it, but wherever there was occasion I have stated unequivocally, as self-evident, that series are admissible only on condition of convergence. At this moment I would only [refer], e.g., to my paper of 1799, p. 12[\textsuperscript{*})]. My paper of 1812 on the series \(1+\frac{\alpha\beta}{1\,{.}\,\gamma}x\) \textit{etc.}[\textsuperscript{**})]. The notice of my paper on the attraction of ellipt[ical] spheroids in the Göttinger gelehrten Anzeigen 1813, p. 547, also reprinted in Monatliche Correspondenz 27. Bd. p. 424[\textsuperscript{***})]. The way in which Mr. \textsc{Pr[ehn]} speaks of
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Werke III, S. 9—10, paragraph 3.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Werke III, S. 123 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) Werke V, S. 281 at the top.]
\par}
\par\smallskip\noindent\hfill{\small 55\textsuperscript{*}}
\clearpage\SourceLeaf{443}\ArithmeticHead{436}{L}{ANALYSIS. CORRESPONDENCE.}
\noindent imaginary quantities also shows that his standpoint is still entirely the one that was held before 1831 and that he knows nothing of the completely altered form I have given to this theory, in only a couple of pages but with an exhaustive treatment of the core of the matter. \(\,{.}\quad{.}\quad{.}\quad{.}\quad{.}\)

\NumberedItem{6}
\HistoricTitle{\textsc{Gauss} to H. G. \textsc{Grassmann}.}
\par\medskip\noindent\hspace*{.26\linewidth}Your Honor's
\par\indent esteemed letter I would have answered sooner with my most obedient thanks for your work[\textsuperscript{*})], which you so kindly sent me, had I not wished to be able to form an opinion of the latter first. At first I was held up for a long time by the bookbinder; afterward, in going through your book amid a press of other, heterogeneous work, I believe I discern that its tendencies \textls[120]{in part} meet the paths that I myself have now been following for nearly half a century, and of which, to be sure, only a small part was mentioned in 1831 in the Comment. der Göttingischen Societät[\textsuperscript{**})] and still more in the Göttingischen Gelehrten Anzeigen (1831, issue 64)[\textsuperscript{***})], as if in passing; namely, the concentrated metaphysics of complex quantities, whereas the infinite fruitfulness of this principle for investigations concerning spatial relations has indeed been discussed extensively in my lectures[\textsuperscript{\ensuremath{\dagger}})], though specimens of it, recognizable \textls[120]{as such} only to the attentive eye, have been communicated only here and there on other occasions[\textsuperscript{\ensuremath{\dagger\dagger}})]. It seems, however,
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Die Wissenschaft der extensiven Grösse oder die Ausdehnungslehre} by \textsc{Hermann Grassmann}, Part I, \textit{Die lineale Ausdehnungslehre}. Leipzig 1844; Gesammelte mathem. und physikal. Werke I, 1, Leipzig 1894.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Theoria Residuorum biquadraticorum, Commentatio secunda}, Werke II, S. 93, see especially S. 102 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) Werke II, S. 169, see especially S. 175 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Cf. the excerpts from a course of lectures given from December 1839 to Easter 1840 on the \textit{theory of imaginary quantities}: Werke VIII, S. 331—334 and 346—347.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger\dagger}}) Cf. the passage already mentioned, Werke II, S. 175, where reference is made in similar words to the inaugural dissertation of 1799 (Werke III, S. 1) and to the prize essay of 1822 (Werke IV, S. 189).]
\par}
\clearpage\SourceLeaf{444}\ArithmeticHead{437}{R}{GAUSS TO GRASSMANN.}
\noindent that this is only a partial and more remote similarity in tendency; and I see clearly that, in order to find the real core of your work, one will first have to familiarize oneself with your distinctive terminologies. But since this will, in my case, necessarily require a time freer from other occupations, I must now delay no longer in expressing to you my most devoted thanks for kindly sending me your work, and I add to them the assurance of the particular esteem with which I remain
\par\noindent\hspace*{.54\linewidth}Your Honor's
\par\noindent\hspace*{.62\linewidth}most devoted servant
\par\noindent\hspace*{\parindent}Göttingen, 14. December 1844.\hfill C. F. \textsc{Gauss}.\hspace*{.06\linewidth}

\par\bigskip
\begingroup\small
\begin{center}REMARKS ON SECTIONS V, VI, VII AND ON THE CORRESPONDENCE.\end{center}
\begin{center}\textls[120]{Sections} [V.] \textls[120]{and} [VI.], S. 400—419.\end{center}
\indent Among \textsc{Gauss}'s posthumous papers there are \textls[120]{five} different versions of the beginning of a treatise entitled »\textit{Convergenz der Reihen, in welche die periodischen Functionen einer veränderlichen Grösse entwickelt werden}«.

\indent The four earlier versions have this in common, that they begin with a discussion of the concept of »\textls[120]{convergence of a series}« and do not go substantially beyond this discussion\textsuperscript{*}). In Section [V.] we have reproduced the first two articles of the \textls[120]{fourth} and most detailed of these earlier drafts; in the manuscript there follow two more articles containing discussions of the division of functions into explicit and implicit ones. Printing these two articles, 3. and 4., seemed to serve no purpose. On the other hand, we have printed the extension mentioned at the end of art. 1., S. 403 above, which was found on a separate leaf, as an \textls[120]{appendix}. One will recognize in the discussions of this art. 1. and of the appendix the beginnings of the considerations that \textsc{Paul du Bois-Reymond} called \textls[120]{infinitary calculus}\linebreak \textsuperscript{**}). In introducing iterated logarithms alongside the power, whereby »a closer fit can be attained« (S. 403 above), in the \textls[120]{appendix}, \textsc{Gauss} could have referred to \textsc{Abel}\textsuperscript{***}) if he had carried out these investigations too after 1831, as is established for artt. 1. and 2. by the mention of the notice of 1831 in art. 2., S. 405 above. Whereas for \textsc{Gauss} only the simple exponential quantity \(e^{\alpha n}\) occurs, \textsc{P. du Bois-Reymond}, loc. cit., further extended his scales by means of iterated exponential functions. We also note that \textsc{P. du Bois-Reymond} expressly points out the importance of infinitary calculus for the theory of \textsc{Fourier} series; this
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) The first draft contains 3 quarto pages, the second 3 octavo pages, the third 6 quarto pages, the fourth 13 quarto pages.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) See Annali di Matematica, 2. series \textbf{4}, 1870, S. 339; \textsc{Crelle}'s Journal für Mathematik \textbf{74}, 1872, S. 294; Mathem. Annalen \textbf{8}, 1875, S. 363; \textbf{11}, 1877, S. 149; cf. also A. \textsc{Pringsheim}, Mathem. Annalen \textbf{35}, 1890, S. 302 and \textit{Vorlesungen über Zahlen- und Funktionenlehre} I, 1, 1916, S. 224 ff.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) \textsc{Crelle}'s Journal für Mathematik \textbf{3}, 1828, S. 79, Oeuvres de N. H. \textsc{Abel}, new edition, I, 1881, S. 399.
\clearpage\SourceLeaf{445}\ArithmeticHead{438}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent shows that the investigations of art. 1. and of the \textls[120]{appendix} are closely related to the subject specified in the title of the treatise.

\indent The discussions of art. 2. of Section [V.] are developed further in the \textls[120]{fifth} version, which we reproduce unabridged in artt. 1.—8. of Section [VI.]. At the beginning of art. 1. of this section it is said of the problem specified in the heading that it belongs »properly speaking« to the analysis of complex quantities; then in artt. 2.—5. discussions are taken up to which apply the words with which \textsc{Gauss} concludes art. 5. of his \textit{jubilee paper} (Werke III, S. 79), namely, that their »subject is the combinations of quantities connected by continuity«, which do indeed belong to »a higher domain, independent of anything spatial, within the general abstract theory of quantities«, »in which one \({.}\;{.}\;{.}\) [however] cannot move without a language borrowed from spatial images«. The investigations on integrals contained in artt. 6.—8. show that \textsc{Gauss} intended to apply the investigations of artt. 2.—5. to the theory of integration in the complex domain\textsuperscript{*}). Unfortunately, no note relating to this application has been found among the posthumous papers, nor any in which there is mention of the further application of the analysis of complex quantities to the subject specified in the heading. The note that we have added to Section [VI.] as art. 9. does relate to a subject pertinent here, but it too gives hardly any indication of what \textsc{Gauss} may have intended. On the other hand, we shall show later, with the aid of items [2.]—[4.] of the \textit{Correspondence}, that the root of the planned treatise, of which only a few introductory chapters have come down to us in Sections [V.] and [VI.], is contained in the notes collected in Section [VII.], to whose interpretation and explanation we now turn.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) R. \textsc{Dedekind} reports in his biography of \textsc{Riemann} (see \textsc{Riemann}'s Werke, 2. edition, 1891, S. 545) that \textsc{Gauss}, when \textsc{Riemann} visited him in 1851 before the oral doctoral examination, remarked that he had for years been preparing a paper that dealt with the same subject as \textsc{Riemann}'s inaugural dissertation, but was of course not confined to it. Evidently \textsc{Gauss} had in mind the treatise under discussion here, »\textit{Bestimmung der Convergenz der Reihen u.s.w.}«.
\par\endgroup
\ArithmeticHead{438}{L}{ANALYSIS. POSTHUMOUS PAPERS.}

\par\bigskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}\textls[120]{Explanations of Section} [VII.], S. 420—428.\end{center}
\indent To facilitate the understanding of the notes collected in Section [VII.], which are rather fragmentary and were not drawn up according to a uniform plan, we first give here a summary account of their contents, in which the details of the text are also to be explained.

\indent As in the \textit{Theoria motus}, artt. 5., 6. (Werke, VII, 1906, S. 17, 19), let \(v\) denote the true anomaly, \(E\) the eccentric anomaly, \(M\) the mean anomaly, and, as in art. [2.] of our text, \(f=\sin\varphi\) the eccentricity\textsuperscript{**}); then the following equations hold
\begin{equation}\tag*{(I)}
\begin{aligned}M&=E-f\sin E\qquad (\text{\textit{Theoria motus}, Gl. XII, S. 21})\end{aligned}
\end{equation}
\begin{equation}\tag*{(II)}
\operatorname{tang}\frac E2=\sqrt{\frac{1-f}{1+f}}\operatorname{tang}\frac v2
\qquad (\text{\textit{Theoria motus}, Gl. VII, S. 20}),
\end{equation}
\noindent and hence, see Gl. [6], above, S. 421,
\begin{equation}\tag*{[6]$'$}
\frac{dv}{dM}=\frac{dv}{dE}\cdot\frac{dE}{dM}
=\frac{\sqrt{1-f^2}}{(1-f\cos E)^2}
=\frac{\cos\varphi}{(1-\sin\varphi\,{.}\,\cos E)^2}\mathpunct{\raisebox{.5ex}{.}}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{**}) In art [1.] the eccentricity is denoted by \(\varepsilon\), in the \textit{Theoria motus} by \(e\).
\clearpage\SourceLeaf{446}\ArithmeticHead{439}{R}{REMARKS ON THE THEORY OF SERIES. SECTION VII.}
\indent Now let
\begin{equation}\tag*{(III)}
\frac{dv}{dM}=1+C_1\cos M+C_2\cos2M+C_3\cos3M+\cdotp\cdotp\cdotp,
\end{equation}
\noindent from which, by integration, the expansion for the so-called \textls[120]{equation of the center} \(v-M\)
\begin{equation}\tag*{(IV)}
v-M=C_1\sin M+\frac{C_2}{2}\sin2M+\frac{C_3}{3}\sin3M+\cdotp\cdotp\cdotp
\end{equation}
\noindent follows. The \(C_1,C_2,C_3,{.}\;{.}\;{.}\) are functions of the eccentricity \(f\); \textls[120]{the object is an asymptotic representation of} \(\frac1n C_n\) \textls[120]{for large values of} \(n\).

\indent The solution of equation [7], above, S. 421,
\begin{equation}\tag*{[7]$'$}1-\sin\varphi\cos E=0\end{equation}
\noindent is (see Gln. [8], [11], where this solution is denoted by \(E\))
\[\mathfrak E=i\log\operatorname{cotang}\frac\varphi2.\]
\noindent If one sets
\[\mathfrak M=\mathfrak E-f\sin\mathfrak E,\]
\noindent then one has (see Gln. [9], [10], [12], where this quantity is denoted by \(M\))
\[\mathfrak M=i\log\operatorname{cotang}\frac\theta2,\]
\noindent for
\[\operatorname{tang}\frac\theta2=\operatorname{tang}\frac\varphi2 e^{\cos\varphi},\]
\noindent and hence \(\mathfrak M\) is the solution of the equation
\[1-g\cos M=0,\]
\noindent where
\[g=\sin\theta\]
\noindent holds. If one now sets\textsuperscript{*})
\begin{equation}\tag*{($\ast$)}E=\mathfrak E+\varepsilon,\quad M=\mathfrak M+\mu,\end{equation}
\noindent then it follows that
\[\mu=\varepsilon-f\{\sin(\mathfrak E+\varepsilon)-\sin\mathfrak E\}\]
\noindent and, since \(\cos\mathfrak E=\frac1f\) (see Gl. [11], above, S. 422),
\begin{equation}\tag*{[13]$'$}
\mu=\frac12 f\sin\mathfrak E\,{.}\,\varepsilon^2+\frac16\varepsilon^3-\frac1{24}f\sin\mathfrak E\,{.}\,\varepsilon^4-\cdotp\;\cdotp,
\end{equation}
\noindent from which (see Gl. [14], above, S. 422)
\begin{equation}\tag*{[14]$'$}
\frac{d\mu}{d\varepsilon}=1-f\cos E=f\sin\mathfrak E\,{.}\,\varepsilon+\frac12\varepsilon^2-\frac16 f\sin\mathfrak E\,{.}\,\varepsilon^3-\cdotp\cdotp\cdotp
\end{equation}
\noindent follows. Similarly, one then has (see Gl. [15], above, S. 422)
\begin{equation}\tag*{[15]$'$}
1-g\cos M=g\sin\mathfrak M\,{.}\,\mu+\frac12\mu^2-\frac16g\sin\mathfrak M\,{.}\,\mu^3+\cdotp\cdotp\cdotp.
\end{equation}

\indent We now set (following Gl. [30], above, S. 425\textsuperscript{**}))
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) For the significance of this substitution, see further below, S. 445.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) The formulas of art. [2.] from Gl. [16] onward are nothing other than first approximations to the expansions of art. [4.]; we therefore begin here by following this art. [4.].
\clearpage\SourceLeaf{447}\ArithmeticHead{440}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\[\cos\varphi=p,\quad\cos\theta=q,\quad x=1-g\cos M,\quad y=1-f\cos E,\]
\noindent then from [14]$'$ it follows that
\begin{equation}\tag*{[14]$''$}
\begin{aligned}
\frac1{y^2}={}&\frac{-1}{p^2}\cdot\frac1{\varepsilon^2}\Bigl\{1+\frac1p i\varepsilon+\frac13\varepsilon^2+\frac5{12}\cdot\frac1p i\varepsilon^3+\cdotp\cdotp\cdotp\\
&\hspace{5em}-\frac34\cdot\frac1{p^2}\varepsilon^2-\frac12\cdot\frac1{p^3}i\varepsilon^3-\cdotp\cdotp\cdotp\Bigr\},
\end{aligned}
\end{equation}
\noindent and from [15]$'$, on substituting for \(\mu\) the series expansion [13]$'$,
\begin{equation}\tag*{[15]$''$}
\begin{aligned}
x={}&\frac{-pq\varepsilon^2}{2}\Bigl\{1-\frac13\cdot\frac1p i\varepsilon-\frac1{12}\varepsilon^2+\frac1{60}\cdot\frac1p i\varepsilon^3+\cdotp\cdotp\cdotp\\
&\hspace{5em}+\frac14\frac pq\varepsilon^2-\frac16\cdot\frac1q i\varepsilon^3+\cdotp\cdotp\cdotp\Bigr\}.
\end{aligned}
\end{equation}
\noindent If one multiplies these two expressions by each other and by \(p\), one first obtains equation [31], above, S. 425, from which in turn equation [32] or
\begin{equation}\tag*{[32]$'$}
\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}\Bigl\{1-\frac23\operatorname{cotang}\mathfrak E\,{.}\,\varepsilon+\cdotp\cdotp\cdotp\Bigr\}.
\end{equation}
\noindent follows. If one takes the square root of both sides of [15]$''$ and computes \(\varepsilon\) from the resulting equation by series reversion, one obtains equation [33], above, S. 426, or
\begin{equation}\tag*{[33]$'$}
\varepsilon=-i\sqrt{\frac{2(1-g\cos M)}{\cos\varphi\,{.}\,\cos\theta}}-\frac13 i\frac{1-g\cos M}{\cos^2\varphi\,{.}\,\cos\theta}-\cdotp\cdotp\cdotp.
\end{equation}
\noindent If one substitutes this value of \(\varepsilon\) in [32], one obtains [34] or
\begin{equation}\tag*{[34]$'$}
\frac{\cos\varphi}{(1-\sin\varphi\cos E)^2}=\frac{\cos\theta}{2(1-\sin\theta\cos M)}+\frac{\surd2}{3\cos^{\frac32}\varphi}\sqrt{\frac{\cos\theta}{1-\sin\theta\cos M}}+\cdotp\cdotp\cdotp.
\end{equation}

\indent Thus far everything is entirely rigorous, and the series expansions that occur converge for sufficiently small values of \(\varepsilon\) and \(\mu\), that is, when \(E\) is sufficiently close to \(\mathfrak E\) and \(M\) is sufficiently close to \(\mathfrak M\). In the further calculation \textsc{Gauss} now replaces the series occurring on the right-hand sides of equations [32], [33], [34] by their first terms; indeed, equations [19], [21], [23] of art. [2.], above, S. 422, 423, are nothing other than equations [32]$'$, [33]$'$, [34]$'$ reduced in the manner indicated. Equation [23], that is, [34]$'$ with the terms not written out neglected, therefore now forms the starting point for all that follows.

\indent If, as in art. [3.], above, S. 423, one sets \(\operatorname{tang}\tfrac12\theta=\gamma\), then equations [1]—[5] of art. [1.], above, S. 420\textsuperscript{*}), yield equations [24] and [25], above, S. 423, that is, the expansions of
\[\frac{\cos\theta}{1-g\cos M}\quad\text{und}\quad\sqrt{\frac{\cos\theta}{1-g\cos M}}\]
\noindent in cosines of multiples of \(M\). In the expansion of the square root, the coefficient of \(\cos nM\) is
\[\begin{aligned}
&2(1-\gamma^2)^{\frac12}\frac12\cdot\frac34\cdotp\cdotp\cdotp\frac{2n-1}{2n}\gamma^n\Bigl(1+\frac12\cdot\frac{2n+1}{2n+2}\gamma^2\\
&\hspace{7em}+\frac12\cdot\frac34\cdot\frac{2n+1}{2n+2}\cdot\frac{2n+3}{2n+4}\gamma^4+\cdotp\cdotp\cdotp\Bigr).
\end{aligned}\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) To obtain agreement between the notations of artt. [1.] and [3.], one must, in equations [3] and [5], take \(\alpha=\gamma=\operatorname{tang}\frac\theta2\), thus taking the \(\theta\) there to be half the angle denoted here by \(\theta\), and set \(u=M\). Cf. also art. [5.] of Section [III.] on \(F(\alpha,\beta,\gamma,x)\), above, S. 345.
\par\endgroup
\ArithmeticHead{440}{L}{ANALYSIS. POSTHUMOUS PAPERS.}

\clearpage\SourceLeaf{448}\ArithmeticHead{441}{R}{REMARKS ON THE THEORY OF SERIES. SECTION VII.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent Now since
\[
\lim_{n\to\infty}\Bigl(1+\frac12\cdot\frac{2n+1}{2n+2}\gamma^2+\frac12\cdot\frac34\cdot\frac{2n+1}{2n+2}\cdot\frac{2n+3}{2n+4}\gamma^4+\cdotp\cdotp\cdotp\Bigr)=(1-\gamma^2)^{-\frac12}
\]
\noindent it follows that for large values of \(n\) this coefficient is equal to:
\[
2\gamma^n\frac12\cdot\frac34\cdotp\cdotp\cdotp\frac{2n-1}{2n}=2\gamma^n\frac{(2n)!}{2^{2n}(n!)^2},
\]
\noindent and from this, using \textsc{Stirling}'s approximation formula
\[n!=n^n e^{-n}\sqrt{2\pi n}\]
\noindent one obtains the approximate value given by \textsc{Gauss} in equation [27], S. 423, namely \(2\gamma^n\frac1{\sqrt{\pi n}}\). Using equation [23], one now finds for the coefficient \(C_n\) of expansion (III), S. 439, the value given in eq. [28], S. 423 above, and thus for the coefficient of \(\sin nM\) in expansion (IV) of the equation of the center the approximate value
\begin{equation}\tag*{[28]$'$}
\frac{C_n}{n}=\frac1n\Bigl(\operatorname{tg}\frac\varphi2 e^{\cos\varphi}\Bigr)^n\Bigl(1+\frac43\frac1{\sqrt{2n\pi\cos^3\varphi}}\Bigr).
\end{equation}

\indent In the table at the end of art. [3.], S. 424 above, \textsc{Gauss} calculated, for a particular value of the eccentricity, the error one incurs when one confines oneself to the approximation represented by equation [23], S. 423 above. The 25 groups of numbers refer to the 25 values, increasing in steps of \(7^0\,30'\), of the mean anomaly \(M\) from \(0^0\) to \(180^0\); the numbers written one below another in a group denote, in order:
\[
\begin{array}{r@{\,}l}
&\text{the value of }M\text{ (printed in bold type)}\\[3pt]
&\log_{10}\cos\varphi\\[3pt]
&\log_{10}(1-f\cos E)^2\\[3pt]
&\log_{10}\frac12\cos\theta\\[3pt]
\pm&\log_{10}(1-g\cos M)^{-1},\ \text{according as }M\lessgtr90^0,\\[5pt]
&\log_{10}\sqrt{\frac{2\cos\theta}{9\cos^3\varphi}}\\[5pt]
\pm&\log_{10}(1-g\cos M)^{-\frac12},\ \text{according as }M\lessgtr90^0,\\[5pt]
&\dfrac{\cos\varphi}{(1-f\cos E)^2}\\[9pt]
&\dfrac12\dfrac{\cos\theta}{1-g\cos M}\\[9pt]
&\sqrt{\dfrac{2\cos\theta}{9\cos^3\varphi}}\ \dfrac1{\sqrt{1-g\cos M}}\\[9pt]
&\dfrac{\cos\varphi}{r^2}-\dfrac12\dfrac{\cos\theta}{1-g\cos M}-\sqrt{\dfrac{2\cos\theta}{9\cos^3\varphi}}\ \dfrac1{\sqrt{1-g\cos M}},
\end{array}
\]
\noindent where \(r=1-f\cos E\), so that the last number gives the error incurred. The value of the eccentricity underlying this table is therefore
\[f=\sin\varphi=0{,}6550518\]
\noindent corresponding to the value
\begin{equation}\tag*{($\ast$)}\log_{10}f=9{,}8162757-10.\end{equation}
\par\smallskip\noindent X1.\hfill 56
\clearpage\SourceLeaf{449}\ArithmeticHead{442}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent The numerical value \(0{,}5508570\) of expression [29], given at the end of art. [3.], S. 425 above, was also calculated for this value of the eccentricity\textsuperscript{*}). Since the constant part of
\[\frac{\cos\theta}{2(1-g\cos M)}\]
\noindent is equal to \(\tfrac12\), the approximation formula [23] thus gives for the constant part of \(\dfrac{dv}{dM}\) the value \(1{,}0508570\) instead of 1. — The value \(9{,}9046115\) for the logarithm of expression [35], S. 426 above, and the numerical examples in art. [5.], S. 427 above, were likewise calculated for exactly the same value of the eccentricity. For the examples in art. [5.] this is already evident from the value given there
\[\log_{10}kf=9{,}4540600,\]
\noindent which one in fact obtains when to the value given in (\(\ast\)) for \(\log_{10}f\) the value
\[\log_{10}k=\log_{10}\log_{10}e=9{,}6377843\]
\noindent is added. With regard to art. [5.], it should also be noted that \(\theta\) here simply denotes an auxiliary angle defined by equation [36], and thus has nothing to do with the angle in artt. [2.]—[4.] denoted by \(\theta\). Expressions [37], [38] are obtained by substituting into \(M=E-f\sin E\)
\[E=p+i\log\operatorname{tang}(45^0+\tfrac12\theta)\]
\noindent and then expressing the requirement that \(M\) be real. The term »path of complex values«, which \textsc{Gauss} uses here, is explained in Section [VI.], art. 2., S. 408 above. We thus come to the connection that exists between Sections [V.], [VI.] and [VII.], and thereby also to the historical findings relevant here.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) One has: \(\log_{10}\cos\varphi=9{,}8782827-10;\ \log_{10}(\frac12\cos\theta)=9{,}0536038-10\), hence \(\theta=76^0\,55'\,20''\).
\par\endgroup
\ArithmeticHead{442}{L}{ANALYSIS. POSTHUMOUS PAPERS.}

\par\bigskip\begingroup\small
\begin{center}\textls[120]{Explanatory Notes on the Correspondence}, S. 429—437.\\
\textls[120]{Historical Notes on Sections} [V.], [VI.], [VII.].\end{center}
\indent In the passages from letters [3.] and [4.], \textsc{Gauss} writes that in the first years of the XIX century and somewhat more or less than 50 years before 5 February 1850, respectively, he found a method for determining the »degree of convergence« of trigonometric series, in particular of the expansion of the equation of the center. He also says that he then confirmed the correctness of this investigation of convergence by numerical computation in an example of the equation of the center for a large value of the eccentricity; his »convergence formula« for the coefficients of the expansion of the equation of the center agrees with that given by \textsc{Jacobi} (see the quotation above, S. 432, footnote **)).

\indent It should first be noted in this connection that the expression »degree of convergence« here means, in the sense of art. 1. of section [V.], above, S. 400, the degree to which the series coefficients approach zero, and indeed the inference drawn from the »convergence formula« in the passage from letter [3.], namely the comparison of the convergence of the series coefficients with that of a geometric progression, is also entirely in keeping with the sense of this art. [1.].

\indent The statement of 5 February 1850 is made by \textsc{Gauss} on the basis of a note that he found at the time and that contained that numerical computation. Now on the second slip, which is printed in artt. [2.] and [3.] of section [VII.], we find, first, in complete agreement with \textsc{Jacobi}'s, the
\clearpage\SourceLeaf{450}\ArithmeticHead{443}{R}{REMARKS ON THE THEORY OF SERIES. CORRESPONDENCE.}
\noindent asymptotic formula for the coefficients of the expansion of the equation of the center\textsuperscript{*}); further, the table of art. [3.], as we saw above, S. 441, was computed for the value \(0{,}6550518\) of the eccentricity, and this value is indeed to be called \textls[120]{large} (see above, S. 433, first line), since it considerably exceeds the eccentricities of the major planets and is already close to \textsc{Laplace}'s limit \(0{,}6627430\,{.}\;{.}\)\textsuperscript{**}). The statement in the passage from letter [3.] that the derivation of the formula takes up half an octavo page also applies to our slip, if not literally, then in substance, since the development leading to the result is indeed very short. The remark in the passage from letter [4.] that the method is also suitable for computing all the terms numerically, not only the remote ones, and to any degree of accuracy, is confirmed on the third slip (see our art. [4.]); the numerical computations on this slip, which are not printed along with it, also relate to the example treated in art. [3.], but are not carried through to completion, which is in keeping with the passage from letter [4.].

\indent There is thus no doubt that in the two slips printed in artt. [2.], [3.], [4.] we have before us the notes that \textsc{Gauss} rediscovered in 1850. As for when they were written, we can specify the »\(50\pm\)« of letter [4.], in agreement with the statement in letter [3.], more precisely as »\(50-\)«, i.e., place the writing of \textls[120]{these} notes in the first years of the XIX century. For, first, \textsc{Gauss} invariably uses in them the notation \(i\) for \(\sqrt{-1}\), which he had not yet done in the XVIII century; second, at the end of art. [3.] there appears the representation of the constant part of \((1-g\cos M)^{-\frac12}\) by the arithmetic-geometric mean, and \textsc{Gauss} did not find this representation until around 23 December 1799 (see above, S. 183, 185 and the accompanying remarks, S. 273—274). In the example on the \textls[120]{first} slip, above, S. 421, the value of the eccentricity \(\varepsilon=0{,}254236\) is taken from set V of the orbital elements of the minor planet Juno, which were published in the Monatliche Correspondenz \textbf{11}, S. 476, May 1805 (Werke VI, S. 264), and which \textsc{Gauss} had computed on the basis of his observation of 20 February 1805. Set VI of the orbital elements of Juno, which \textsc{Gauss} sent to the Monatliche Correspondenz on 25 August 1806 (see Monatl. Corr. \textbf{14}, S. 378, Werke VI, S. 280, cf. also S. 279), gives the eccentricity \(0{,}254944\). The first slip was thus in any case written between 20 February 1805 and 25 August 1806. The \textls[120]{fourth} slip probably also dates from this time; \textsc{Gauss} would thus have used the technical term »path of complex values«, which he explains in section [VI.] art. 2., above, S. 408, as early as the beginning of the XIX century, which at any rate allows inferences to be drawn about his proficiency at that time in the analysis of complex variables.

\indent There are, however, other traces reaching back into the XVIII century that point to \textsc{Gauss}'s work on this subject and, beyond that, afford insight into the whole range of ideas that was relevant to \textsc{Gauss} in this connection.

\indent The starting point for \textsc{Gauss} was his work, dating back to his student years in Göttingen, on \textsc{Lagrange}'s theorem, which is indicated in note No. 49 of the \textit{diary}, dated 27 December 1796, and for which one should consult letter [1.] to \textsc{Hindenburg}\textsuperscript{***}), as well as, in Werke VIII, S. 76, the printed
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) To bring \textsc{Jacobi}'s expression (see \textsc{Jacobi}'s Werke VII, S. 188 and 237)
\[
\left\{\frac{e i^{\sqrt{1-ee}}}{1+\sqrt{1-ee}}\right\}^{p}
\left(\frac1p+\frac4{3\sqrt{2p^3\pi}}\frac1{\sqrt[4]{(1-ee)^3}}\right)
\]
\noindent into agreement with \textsc{Gauss}'s, one must substitute \(f=\sin\varphi\) for \(e\), \(e\) for \(i\), and \(n\) for \(p\); then one immediately obtains our formula [28]$'$, above, S. 441.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textsc{Laplace}, \textit{Mécanique céleste}, t. V, 1825, Suppl. \textit{Sur le développement des coord. ellipt.} S. 11.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) The original of this letter is in private hands; the printed text is based on a copy held in the \textsc{Gauss} archive and made by C. H. \textsc{Müller}.
\par\smallskip\hfill 56\textsuperscript{*}
\clearpage\SourceLeaf{451}\ArithmeticHead{444}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent treatise with the accompanying remark by R. \textsc{Fricke}\textsuperscript{*}). At about this time \textsc{Gauss} probably already knew the treatise by \textsc{Lagrange}, \textit{Sur le problème de Képler}, which appears in volume 25 (1769), 1771, S. 204, of the memoirs of the Berlin Academy\textsuperscript{**}), since the treatise concerning the inversion formula, which appears in volume 24 of the same collection, is one he himself cites in the treatise in Werke VIII, S. 76\textsuperscript{***}). In that treatise \textit{Sur le problème de Képler}, \textsc{Lagrange} obtains the expansions of the three quantities \(E,r,v\) (in the notation of \textsc{Gauss}) in sines or cosines of multiples of the mean anomaly \(M\) by starting from equations (I), (II), above, S. 438, and from the polar equation of the ellipse, first applying his inversion formula to expand in powers of the quantity \(f\sin M\), then expressing the powers of \(\sin M\) in terms of the trigonometric functions of multiples of \(M\) and arranging the terms according to those functions; he sets:
\[
\begin{aligned}
E&=M+\sum A_n\sin nM,\\
r&=1+\frac{f^2}{2}-\sum B_n\cos nM,\\
v&=M+\sum K_n\sin nM
\end{aligned}
\]
\noindent and expresses \(A_n,B_n\) by simple series and \(K_n\) by more complicated series, which proceed in powers of the eccentricity \(f\). Determining the asymptotic behavior of the coefficients \(A_n,B_n\) amounts to investigating the \textsc{Bessel} function \(J_n(nf)\) and its derivative for large values of \(n\). Printed above, S. 385, note No. 82 of the \textit{diary}, dated 16 October 1797, shows, as we have established on S. 389, that \textsc{Gauss}, about 10 months after his studies of \textsc{Lagrange}'s series, worked on the asymptotic representation of the \textsc{Bessel} function \(J_1(x)\).
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) In the passage cited by \textsc{Fricke}: \textsc{Sartorius v. Waltershausen}, \textit{Gauss zum Gedächtniss}, 1856, S. 22, it is said that \textsc{Pfaff} then (that is, in April 1797) forwarded the paper by \textsc{Gauss} to \textsc{Hindenburg}; as letter [1.] shows, however, it was not \textsc{Pfaff} but \textsc{Kaestner}. \textsc{Sartorius v. Waltershausen}'s statement that \textsc{Hindenburg} died shortly after receiving \textsc{Gauss}'s manuscript is also incorrect, for \textsc{C. Fr. Hindenburg} died in Leipzig on 17 March 1808.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Oeuvres de \textsc{Lagrange} III, S. 113.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Among the \textls[120]{extracts} from journals, etc. (Ca4) in the posthumous papers, there are remarks on the mathematical treatises contained in volumes 1—25 of the Berlin \textls[120]{Mémoires}.
\par\endgroup
\ArithmeticHead{444}{L}{ANALYSIS. POSTHUMOUS PAPERS.}

\par\begingroup\small
\indent We find further traces in the diary entries No. 83 of April 1798 (an asymptotic formula), No. 86 of May 1798 (the \textsc{Lagrange} series), No. 87 of June 1798 (the general trigonometric series), No. 88 of 17 June 1798 (work on \textsc{Laplace}), No. 104 of 27 April 1800 (a theorem on the convergence of trigonometric series), No. 113 of 25 October 1800 (reference to \textls[120]{earlier} work on an asymptotic formula; cf. a note dated 5 February 1799 in the notebook designated Scheda A b among the posthumous papers, and the letter to \textsc{Laplace} of 30 January 1812, above S. 371); for all these entries, compare the remarks in the reproduction of the \textit{diary} given below. Finally, mention should also be made here of the communication that \textsc{Gauss} sent by letter in the spring of 1799 to \textsc{v. Zach} concerning the table of the equation of time by \textsc{Ulugh-Beigh}\textsuperscript{†}) and that \textsc{Gauss} mentions in his letters to \textsc{Olbers} of 27 January 1812, Werke VIII, S. 140, and to \textsc{Schumacher} of 3 December 1831, ibid., S. 138. A note with the heading
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{†}) An extract from this table had appeared in the Allgemeinen Geographischen Ephemeriden \textbf{3}, 1799, 2nd issue, February, S. 182, 183, in a report by \textsc{Burckhardt} on the tables of \textsc{Ulugh-Beigh}; on S. 181 loc. cit. it reads: »The 8th table contains the equation of the center; it is calculated to thirds at intervals of 6 minutes of the anomaly«.
\clearpage\SourceLeaf{452}\ArithmeticHead{445}{R}{REMARKS ON THE THEORY OF SERIES. CORRESPONDENCE.}
\noindent »\textls[120]{Equation of the center according to \textsc{Ulugh Bey} in thirds of time}«, in which \textsc{Gauss} uses the table of the equation of time just mentioned, is found in the posthumous papers (Astr. d. 7, box 90)\textsuperscript{*}).

\indent \textsc{Jacobi} says (loc. cit., \textsc{Jacobi}'s Werke VII, S. 175) that before \textsc{Carlini} (1817) no other mathematician or astronomer had treated the problem of determining approximately the coefficient of the sine of a very large multiple of the mean anomaly in the expansion of the equation of the center, a problem that is among the most difficult of its kind. Of course \textsc{Jacobi} could not have known that \textsc{Gauss}, long before \textsc{Carlini}, had already solved this problem \textls[120]{correctly} (whereas \textsc{Carlini}'s solution was in fact erroneous) and had thus arrived at a result that agrees with the one that \textsc{Jacobi} himself derived anew some 50 years later along the path laid out by \textsc{Carlini}. —

\par\medskip\indent In the letter excerpt [4.], \textsc{Gauss} speaks of his inclination to work out his method in a »form satisfactory to himself«, and remarks that the work would »take on a greater scope«; \textsc{Sartorius v. Waltershausen} also reports\textsuperscript{**}) that \textsc{Gauss}, after his doctoral jubilee (16 July 1849), was occupied »with the theory of convergence of series«. We shall therefore have to regard the drafts [V.] and [VI.] as preparatory work for the treatise whose plan \textsc{Gauss} mentions in the letter excerpt [4.]. These drafts were thus written after 5 February 1850\textsuperscript{***}), and we can now give the following summary account of what that projected treatise was to contain. A theory of complex quantities was to be followed by the development of the theory of the connectivity of surfaces (topology), which was intended to serve as a foundation for the theory of integration in the complex domain. Here too, however, \textsc{Gauss} would probably have confined himself — much as in the letter to \textsc{Bessel} of 18 December 1811 (see above S. 365, especially the footnote on S. 367) — to the integrals of \textls[120]{single-valued} functions, although the remark reported by \textsc{Dedekind} (above S. 438, footnote) also leaves room for the opposite possibility. A discussion of the properties of general sequences of numbers (including complex ones) would have led on to the subject proper of the treatise, the determination of the asymptotic behavior of the coefficients of a general trigonometric series and the investigation of its convergence. The application to the expansion of the equation of the center would have formed the conclusion\textsuperscript{†}).

\indent The posthumous papers give hardly a hint of how \textsc{Gauss} intended to treat \textls[120]{general} trigonometric series; that in the case of the equation of the center the imaginary substitution (see the equations (\(\ast\)) above on S. 439)
\begin{equation}
E=i\log\operatorname{cotang}\frac\varphi2+\varepsilon\tag*{(**)}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) In the aforementioned letter to \textsc{Olbers} of 27 January 1812, Werke VIII, S. 140, \textsc{Gauss} writes that the papers in which he had in 1799 applied the method of least squares to \textsc{Ulugh-Beigh}'s table of the equation of time had been lost; to all appearances \textsc{Gauss} found them again in 1850, together with the notes relating to the equation of the center.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textit{Gauss zum Gedächtniss}, 1856, S. 69.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) In art. 2. of section [VI.], above S. 408, reference is made to the \textit{jubilee paper} of 1849.
\par\noindent\hspace*{\parindent}\textsuperscript{†}) According to the records of the Faculty of Philosophy at Göttingen (vol. 117, S. 84), \textsc{Gauss} proposed three prize problems in 1833, one of which was worded as follows: »Let the various methods of solving \textsc{Kepler}'s problem, especially those using infinite series, be set forth, and let the degree of convergence these series afford be reduced to an exact measure«. The Faculty, however, chose and set another of the proposed problems (namely, to determine the moments of inertia of the regular solids).
\clearpage\SourceLeaf{453}\ArithmeticHead{446}{L}{ANALYSIS. POSTHUMOUS PAPERS.}
\noindent leads at once to integrals in the complex domain when one represents the coefficients of the expansion in integral form is clear. J. \textsc{Horn} explains the significance of this substitution in a communication by letter as follows:

\indent »For the expansion (III), above S. 439, one has
\[
C_n=\frac1\pi\int_{-\pi}^{+\pi}\frac{dv}{dM}e^{inM}\,dM
=\frac{\cos\varphi}\pi\int_{-\pi}^{+\pi}e^{inM}\frac{dE}{1-f\cos E},
\]
\noindent or, on introducing\textsuperscript{*}) \(z=e^{iE}\),
\[
C_n=-\frac{i\cos\varphi}\pi\int F(z)(\Phi(z))^n\,dz,
\]
\noindent where
\[
F(z)=\frac1{z-\frac f2(z^2+1)},\quad
\Phi(z)=ze^{-\frac f2\left(z-\frac1z\right)}
\]
\noindent are set and integration is carried out over the circle \(|z|=1\). The function \(F(z)\) has the real singular points
\[
\begin{aligned}
z_0&=\frac{1-\sqrt{1-f^2}}f=\operatorname{tang}\frac\varphi2=e^{i\mathfrak E}<1,\\[4pt]
z_1&=\frac{1+\sqrt{1-f^2}}f=\operatorname{cotang}\frac\varphi2=e^{-i\mathfrak E}>1,
\end{aligned}
\]
\noindent which are also zeros of \(\Phi'(z)\). The path of integration \(|z|=1\) can be replaced by the path of integration \(|z|=z_0\), which need only avoid the singular point \(z_0\). Accordingly one must put
\[
z=z_0e^{i\varepsilon}
\]
\noindent or, what is the same thing,
\[
E=\mathfrak E+\varepsilon=i\log\operatorname{cotg}\frac\varphi2+\varepsilon,
\]
\noindent and this is precisely the substitution used by \textsc{Gauss}. If one takes as the path of integration the circle \(|z|=z_1\), with a detour around the singular point \(z_1\), then one has
\[
z=z_1e^{\vartheta i}\ \text{or}\ E=\vartheta-i\log\operatorname{cotg}\frac\varphi2,
\]
\noindent a substitution that is used in a treatise by W. \textsc{Scheibner}\textsuperscript{**}).«

\indent Thus far the communication from \textsc{Horn}\textsuperscript{***}).
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) For what follows, cf. H. \textsc{Burkhardt}, \textit{Über Funktionen grosser Zahlen, insbesondere über die näherungsweise Bestimmung entfernter Glieder in den Reihenentwicklungen der Theorie der Keplerschen Bewegung}, Sitzungsberichte der Kgl. Bayerischen Akademie der Wissensch. 1914, S. 1.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) W. \textsc{Scheibner}, \textit{Über die asymptotischen Werthe der Coefficienten in den nach der mittleren Anomalie vorgenommenen Entwicklungen}, first published in Berichte der Kgl. Sächsischen Gesellsch. der Wissensch. zu Leipzig, Mathem.-phys. Classe \textbf{8}, 1856, S. 40, then in abridged form in Mathematische Annalen \textbf{17}, 1880, S. 545, see S. 551 there.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Cf. also the literature cited in the above-mentioned treatise by \textsc{Burkhardt}, to which should be added A. L. \textsc{Cauchy}, \textit{Mémoire sur divers points d'Analyse}, Mémoires de l'Académie des Sciences \textbf{8}, Paris 1829, S. 101, Oeuvres 1. série, II, S. 33.
\clearpage\SourceLeaf{454}\ArithmeticHead{447}{R}{REMARKS ON THE THEORY OF SERIES. CORRESPONDENCE.}
\indent In the main section beginning on S. 382 we have collected the material in the posthumous papers that relates to this treatise by \textsc{Gauss}, which remained unfinished. Letter [5.] belongs here because in it \textsc{Gauss} expresses his conception of the convergence of series, and letter [6.] because in it the »metaphysics of complex quantities« is discussed\textsuperscript{*}). For the sake of completeness, one should also mention a passage in the letter from \textsc{Gauss} to \textsc{Wolfgang Bolyai} of 20. April 1848\textsuperscript{**}), where reference is made to a general criterion for the convergence of the sums of series.
\par\hfill\textsc{Schlesinger}.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) The original manuscript of the letter addressed to \textsc{Grassmann} is in the possession of \textsc{Grassmann}'s family; the letter has already been printed in V. \textsc{Schlegel}, \textit{H. Grassmann, sein Leben und seine Werke}, Leipzig 1878, S. 22—23 and in H. \textsc{Grassmann}'s Gesammelte Werke I, 2, Leipzig 1896, S. 397. The text printed above has been compared with the original manuscript.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textit{Briefwechsel zwischen C. Fr. Gauss und W. Bolyai}, herausg. by F. \textsc{Schmidt} and P. \textsc{Stäckel}, Leipzig 1899, S. 133, 5); cf. \textsc{Bolyai}'s remark, ibid., S. 139 and \textsc{Stäckel}'s note pertaining to S. 133—134, ibid., S. 195, 196.
\par\bigskip\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\endgroup
\ArithmeticHead{447}{R}{REMARKS ON THE THEORY OF SERIES. CORRESPONDENCE.}

\clearpage\SourceLeaf{455}\SourceLeaf{456}\NoSourceHead
\pdfbookmark[0]{Geometry}{en-geometrie}\hypertarget{en-geometrie}{}\zlabel{en-geometrie}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries GEOMETRY.\end{center}
\bigskip
\begin{center}\large SUPPLEMENTS TO VOLUMES IV AND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 57
\clearpage
\SourceLeaf{457}

\SourceLeaf{458}\NoSourceHead
\pdfbookmark[1]{Approaches to transcendental trigonometry}{en-transzendente-trigonometrie}
\HistoricTitle{POSTHUMOUS PAPERS.}
\bigskip
\HistoricTitle{[APPROACHES TO TRANSCENDENTAL TRIGONOMETRY.]}
\HistoricCitation{[From Scheda Af, Mémoires de Mathématique, Bronsuic 1801.]}
\SourceGroup{I}
\noindent [S. 68]\par\smallskip
\noindent\begin{minipage}[c]{.68\linewidth}
\[
\begin{aligned}
\omega\partial\psi\Delta&=2i\psi(\omega\varphi\Delta)\\
\partial\Delta&=i\varphi(\omega\varphi\Delta)\\
\varphi(\omega\varphi\Delta)\omega\partial\psi\Delta&=2\partial\Delta\mathbin{.}\psi(\omega\varphi\Delta)\\
\psi'\Delta&=\frac{2\psi(\omega\varphi\Delta)}{\omega\varphi(\omega\varphi\Delta)}\\
\chi'\Delta&=\varphi\Delta\\
\psi'\Delta&=\frac{2\psi\{\omega\chi'\Delta\}}{\omega\chi'\{\omega\chi'\Delta\}}\\
\psi'\Delta\mathbin{.}\alpha\omega\omega\chi'\Delta&=2\beta\omega\omega\chi'\Delta^2\\
\alpha\psi'\Delta&=2[\beta]\chi'\Delta.
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[c]{.30\linewidth}\centering
\begin{tikzpicture}[x=.009cm,y=-.009cm,line width=.45pt]
\draw (33,383)--(100,148)--(270,326)--cycle;
\draw (83,206)--(210,341);
\draw (65,265)--(150,354);
\draw (48,324)--(92,368);
\draw (143,191)--(92,368);
\draw (185,234)--(150,354);
\draw (227,278)--(210,341);
\draw (339,50)--(322,466)--(373,466)--cycle;
\draw (324,423)--(370,423);
\draw (324,423)--(373,466);
\node[above,inner sep=2pt] at (339,50) {$\omega$};
\node[right,inner sep=2pt] at (380,255) {$\Delta$};
\node[left,inner sep=2pt] at (316,423) {$i$};
\end{tikzpicture}
\end{minipage}
\SourceGroup{II}
\begin{center}
\begin{tikzpicture}[x=.015cm,y=-.015cm,line width=.45pt]
\draw (0,99)--(238,12)--(241,88)--cycle;
\draw (204,25)--(207,90);
\node[left,inner sep=4pt] at (0,99) {$\omega$};
\node[below,inner sep=3pt] at (128,94) {$\Delta$};
\node[right,inner sep=3pt] at (241,51) {$\varphi(\omega,\Delta)$};
\node[above,inner sep=4pt] at (252,12) {$90^{0}-\psi(\omega,\Delta)$};
\end{tikzpicture}
\end{center}
\[
\frac{\partial\varphi(\omega,\Delta)}{\partial\Delta}=\psi(\omega,\Delta).
\]
\par\medskip\noindent\hfill 57\textsuperscript{*}
\clearpage\SourceLeaf{459}\ArithmeticHead{452}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\noindent [S. 69]
\SourceGroup{III}
\begin{center}
\begin{tikzpicture}[x=.015cm,y=-.015cm,line width=.45pt]
\draw (0,99)--(281,19)--(277,108)--cycle;
\draw (254,28)--(256,34);
\draw (258,41)--(260,46);
\draw (261,53)--(263,58);
\draw (264,65)--(266,70);
\draw (267,77)--(269,82);
\draw (270,90)--(272,95);
\draw (274,102)--(276,107);
\node[below,inner sep=3pt] at (140,104) {$\chi$};
\end{tikzpicture}
\end{center}
\[
\begin{gathered}
\varphi(\omega,\Delta)\\
\psi\{\omega,\chi(\omega,\Delta)\}
\end{gathered}
\]
\[
\begin{aligned}
\Delta&=\chi\{\omega,\chi(\omega,\Delta)\}+\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\psi(\omega,\Delta)&=\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\varphi\{\omega,\chi(\omega,\Delta)\}&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\varphi(\omega,\Delta)&=\omega f\Delta+\omega\omega f'\Delta\\
\chi(\omega,\Delta)&=\Delta+\omega g\Delta+\omega\omega g'\Delta\\
\psi(\omega,\Delta)&=\omega+\omega\omega h'\Delta.
\end{aligned}
\]
\clearpage
\noindent [S. 70]
\SourceGroup{IV}
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (67,8)--(63,327);
\draw (67,8)--(20,120)--(63,327);
\draw (67,8)..controls (48,40) and (27,86)..(20,120)..controls (4,185) and (21,266)..(63,327);
\draw (20,120)--(66,121);
\draw (43,67)--(302,171)--(41,223);
\end{tikzpicture}
\end{center}
\[
\begin{aligned}
&\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\\
&\quad=\varphi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b)\}
\end{aligned}
\]
\[
\begin{aligned}
&\psi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\\
&\quad+\psi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b)\}\\
&\qquad=\psi(\Delta,\tfrac12 a)+\psi(\Delta,\tfrac12 b)
\end{aligned}
\]
\[
\begin{aligned}
&\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi^{0,1}(\Delta,\tfrac12 a)\partial\tfrac12 a\}\\
&\quad=\varphi\{2\varphi(\Delta,\tfrac12\partial a),\ \psi(\Delta,\tfrac12 a)\}
\end{aligned}
\]
\[
\begin{aligned}
\varphi(\Delta,a)&=\Delta f a+\Delta^3 f'a\\
\psi(\Delta,a)&=a+\Delta\Delta g a.
\end{aligned}
\]

\clearpage\SourceLeaf{460}\ArithmeticHead{453}{R}{REMARKS ON TRANSCENDENTAL TRIGONOMETRY.}
\begingroup\small
\GaussNewcommand{\GeomAngle}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=.75em,y=.75em,line width=.35pt]\draw (0,.35)--(.9,.65);\draw (0,.35)--(.9,.05);\draw (.15,.8)..controls (.6,.65) and (.6,.05)..(.15,-.1);\end{tikzpicture}}}}}
\HistoricTitle{REMARKS.}
\indent The notebook designated Scheda Af contains entries of the most varied kinds, which, as the dates recorded at several points show, come from the years 1801 to 1803. Since the notes printed here stand almost at the end of the notebook, it may be assumed that they were written in 1803. Together with entry No. 99 in the \textit{diary}: \textls[120]{We have made excellent progress in the principles of geometry}, Br[unovici 1799] Sept., and the remarks in the letter to \textsc{Wolfgang Bolyai} of 16. Dez. 1799 (Werke VIII, S. 159), the foregoing notes constitute the earliest evidence of \textsc{Gauss}'s work on the foundations of geometry; they are all the more valuable in that they record attempts to gain access to the \textls[120]{transcendental trigonometry} of which \textsc{Gauss} told his pupil \textsc{Wachter} during the latter's visit in April 1816 (Werke VIII, S. 176).

\indent Note [I.] gives an approach to finding relations between the sides and angles of a right triangle in which one acute angle \(\omega\) is so small that in the series expansions in powers of \(\omega\) one may neglect terms of third and higher order. Thus, in the triangle \(ABC\), let the angle at \(C\) be a right angle and the angle \(\omega\) at \(A\) be very small: let the leg \(AC\) be denoted by \(\Delta\). Then, to a first approximation, one has:
\begin{center}
\begin{tikzpicture}[x=.011cm,y=-.011cm,line width=.45pt]
\draw (278,0)--(65,292)--(0,385)--(278,385)--cycle;
\draw (65,292)--(278,292);
\draw (65,292)--(278,385);
\node[above] at (278,0) {$A$};
\node[left] at (65,292) {$B$};
\node[right] at (278,292) {$C$};
\node[left] at (0,385) {$B'$};
\node[right] at (278,385) {$C'$};
\node at (259,55) {$\omega$};
\node[right] at (283,150) {$\Delta$};
\node at (132,309) {$i$};
\node[right] at (283,338) {$\partial\Delta$};
\end{tikzpicture}
\end{center}
\begin{equation}BC=\omega\varphi(\Delta),\tag{1}\end{equation}
\begin{equation}\GeomAngle ABC=90^{0}-\omega-\omega\psi(\Delta),\tag{2}\end{equation}
\noindent where \(\varphi(\Delta),\ \psi(\Delta)\) denote functions yet to be determined. The sum of the angles in the triangle \(ABC\) is \(180^{0}-\omega\psi(\Delta)\), and hence, if the function \(\psi(\Delta)\) is positive, it is less than \(180^{0}\). To determine the unknown functions \(\varphi(\Delta)\) and \(\psi(\Delta)\), one extends \(AC\) by \(CC'=\partial\Delta\), erects at \(C'\) on \(AC'\) the perpendicular \(C'B'\), which is to meet the extension of \(AB\) at \(B'\), and draws \(BC'\); let the angle \(CBC'\) be denoted by \(i\). Applying formula (1) to the triangle \(BCC'\) then gives:
\begin{equation}\partial\Delta=i\varphi(\omega\varphi(\Delta)).\tag{3}\end{equation}
\noindent The triangle with transverse hatching in note [I.], S. 451, is meant to indicate the \textls[120]{area} of the triangle. In anti-Euclidean geometry this is proportional to the deviation of the sum of the angles from \(180^{0}\). Thus the area of the triangle \(ABC\) is proportional to \(\omega\psi(\Delta)\), and therefore the area of the quadrilateral \(BCC'B'\) is proportional to \(\omega\partial\psi(\Delta)\). Now, apart from quantities of higher order, the quadrilateral \(BCC'B'\) is twice as large as the triangle \(BCC'\), whose area is proportional to \(i\psi(\omega\varphi(\Delta))\); consequently the following equation holds
\begin{equation}\omega\partial\psi(\Delta)=2i\psi(\omega\varphi(\Delta)).\tag{4}\end{equation}
\noindent By combining (3) and (4), one arrives at the functional equation
\begin{equation}\psi'(\Delta)=\frac{2\psi(\omega\varphi(\Delta))}{\omega\varphi(\omega\varphi(\Delta))}\mathpunct{\raisebox{.45ex}{.}}\tag{5}\end{equation}
\noindent To solve it, \textsc{Gauss} sets
\begin{equation}\varphi(\Delta)=\chi'(\Delta)\tag{6}\end{equation}
\noindent and supposes \(\chi'(\Delta)\) expanded in powers of \(\Delta\):
\begin{equation}\chi'(\Delta)=\alpha\Delta+\mathinner{\cdotp\cdotp\cdotp},\tag{7}\end{equation}
\clearpage\SourceLeaf{461}\ArithmeticHead{454}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\noindent the constant term is absent because \(\varphi(0)=0\). One now obtains from (5):
\begin{equation}\psi'(\Delta)\{\alpha\omega^2\chi'(\Delta)+\mathinner{\cdotp\cdotp\cdotp}\}=2\psi(\omega\chi'(\Delta)),\tag{8}\end{equation}
\noindent hence the expansion of \(\psi(\Delta)\) in powers of \(\Delta\) must begin with a term \(\beta\Delta^2\), and on expanding in powers of \(\omega\) one has:
\begin{equation}\psi'(\Delta)\mathbin{.}\alpha\omega^2\chi'(\Delta)+\mathinner{\cdotp\cdotp\cdotp}=2\beta\omega^2(\chi'(\Delta))^2+\mathinner{\cdotp\cdotp\cdotp},\tag{9}\end{equation}
\noindent from which, by comparing the coefficients of \(\omega^2\), one obtains \textsc{Gauss}'s final formula:
\begin{equation}\alpha\psi'(\Delta)=2\beta\chi'(\Delta).\tag{10}\end{equation}

\indent To complete the calculation, one integrates equation (10) and substitutes
\begin{equation}\psi(\Delta)=\frac{2\beta}{\alpha}\chi(\Delta)\tag{11}\end{equation}
\noindent into the functional equation (5). If one further sets \(\omega\chi'(\Delta)=\xi\), this becomes the differential equation
\begin{equation}\xi\chi'(\xi)=2\chi(\xi),\tag{12}\end{equation}
\noindent hence one has \(\chi(\xi)=\tfrac12\alpha\xi^2\) and
\begin{equation}\varphi(\xi)=\alpha\xi,\quad\psi(\xi)=\beta\xi^2.\tag{13}\end{equation}
\noindent Here \(\xi=\omega\chi'(\Delta)\). Bearing in mind that from the outset the terms of third and higher order were neglected in the expansions in powers of \(\omega\), one finally finds that the approach, under the assumptions made, leads to the equations:
\begin{equation}
\left\{\begin{aligned}
\varphi(\Delta)&=\alpha\Delta+\ast+\alpha_3\Delta^3+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\Delta)&=\ast+\beta\Delta^2+\beta_3\Delta^3+\mathinner{\cdotp\cdotp\cdotp},
\end{aligned}\right.\tag{14}
\end{equation}
\noindent where the coefficients \(\alpha,\ \alpha_3,\mathinner{\ldotp\ldotp\ldotp};\ \beta,\ \beta_3,\mathinner{\ldotp\ldotp\ldotp}\) remain \textls[120]{undetermined}.

\indent Beside the last formulas of note [I.], \textsc{Gauss} wrote:
\[\varphi(\Delta)=\sin\Delta.\]
\noindent In fact, the functional equation (5) is satisfied by this assumption for \(\varphi(\Delta)\) in conjunction with
\[\psi(\Delta)=-(1-\cos\Delta)\]
\noindent if, in accordance with the assumptions, \(\sin(\omega\sin\Delta)\) may be replaced by \(\omega\sin\Delta\) and \(\cos(\omega\sin\Delta)\) by \(1-\tfrac12\omega^2\sin^2\Delta\), and one is thus led to the equations that hold in \textls[120]{spherical trigonometry}.

\indent In contrast to note [I.], in note [III.] an approach is attempted in which \(\omega\) denotes an arbitrary acute angle. A transition to this is provided by the short note [II.], in which \(\omega\varphi(\Delta)\) and \(\omega\psi(\Delta)\) are already replaced by \(\varphi(\omega,\Delta)\) and \(\psi(\omega,\Delta)\). However, the equation
\[\frac{\partial\varphi(\omega,\Delta)}{\partial\Delta}=\psi(\omega,\Delta),\]
\noindent as one readily sees, holds only for small angles \(\omega\) in the sense of note [I.].

\indent Entry [III.] concerns a right triangle with the acute angle \(\omega\), in which the hypotenuse is denoted by \(\Delta\); the legs are called \(\varphi(\omega,\Delta)\) and \(\chi(\omega,\Delta)\), and the other acute
\clearpage\SourceLeaf{462}\ArithmeticHead{455}{R}{REMARKS ON TRANSCENDENTAL TRIGONOMETRY.}
\noindent angle is set equal to \(90^{0}-\psi(\omega,\Delta)\). Thus in the figure one has:
\begin{center}
\begin{tikzpicture}[x=.013cm,y=-.013cm,line width=.45pt]
\draw (0,217)--(280,54)--(377,0)--(375,221)--cycle;
\draw (280,54)--(375,221);
\draw (225,41)--(250,26)..controls (254,29) and (259,27)..(258,22)--(287,5);
\node[left] at (0,217) {$A$};
\node[above] at (377,0) {$B$};
\node[right] at (375,221) {$C$};
\node[above left] at (280,54) {$D$};
\node[above] at (239,10) {$\Delta$};
\node[right] at (377,108) {$\varphi(\omega,\Delta)$};
\node[below] at (190,219) {$\chi(\omega,\Delta)$};
\end{tikzpicture}
\end{center}
\begin{equation}
\left\{\begin{aligned}BC&=\varphi(\omega,\Delta),\\AC&=\chi(\omega,\Delta),\\\GeomAngle ABC&=90^{0}-\psi(\omega,\Delta).\end{aligned}\right.\tag{I}
\end{equation}

\indent To obtain relations between the functions \(\varphi(\omega,\Delta),\ \chi(\omega,\Delta)\) and \(\psi(\omega,\Delta)\), one drops from \(C\) the perpendicular \(CD\) to the hypotenuse \(AB\) and considers the right subtriangles \(ACD\) and \(BCD\). First, in the triangle \(ACD\) one has:
\begin{equation}
\left\{\begin{aligned}CD&=\varphi(\omega,\chi(\omega,\Delta)),\\AD&=\chi(\omega,\chi(\omega,\Delta)),\\\GeomAngle ACD&=90^{0}-\psi(\omega,\chi(\omega,\Delta)).\end{aligned}\right.\tag{II}
\end{equation}
\noindent Thus in the triangle \(BCD\) the angle \(BCD\) is equal to \(\psi(\omega,\chi(\omega,\Delta))\), and therefore:
\begin{equation}
\left\{\begin{aligned}
DB&=\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
CD&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\GeomAngle CBD&=90^{0}-\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}.
\end{aligned}\right.\tag{III}
\end{equation}
\noindent Now \(AD+DB=AB,\ \GeomAngle CBD=\GeomAngle ABC\), and the two values found for \(CD\) must agree. From this follow the functional equations:
\begin{equation}
\left\{\begin{aligned}
\Delta&=\chi(\omega,\chi(\omega,\Delta))+\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\psi(\omega,\Delta)&=\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\varphi(\omega,\chi(\omega,\Delta))&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}.
\end{aligned}\right.\tag{IV}
\end{equation}

\indent To determine the functions \(\varphi,\chi,\psi\) from them, \textsc{Gauss} expands in powers of \(\omega\) and sets:
\begin{equation}
\left\{\begin{aligned}
\varphi(\omega,\Delta)&=\omega f(\Delta)+\omega^2 f'(\Delta)+\omega^3 f''(\Delta)+\mathinner{\cdotp\cdotp\cdotp},\\
\chi(\omega,\Delta)&=\Delta+\omega g(\Delta)+\omega^2 g'(\Delta)+\omega^3 g''(\Delta)+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\omega,\Delta)&=\omega+\omega^2 h'(\Delta)+\omega^3 h''(\Delta)+\mathinner{\cdotp\cdotp\cdotp};
\end{aligned}\right.\tag{V}
\end{equation}
\noindent the primes here, unlike those in Note [I.], do not denote derivatives with respect to \(\Delta\) but are to be understood as indices. Why \(\omega f(\Delta),\ \Delta\) and \(\omega\) are taken as the initial terms of the expansions can be seen from the figure by passing to the limit at \(\omega=0\); cf. also equation (2) accompanying Note [I.].

\indent In Scheda Af there follow a few further lines, hastily jotted down, which show that \textsc{Gauss} substituted the expansions (V) into the equations (IV) but did not get as far as determining the coefficients; it did not seem necessary to print them. It is worth mentioning, however, that among \textsc{Gauss}'s lines the formula
\[
\operatorname{Arctang}(\cos\omega\mathbin{.}\operatorname{tang}\Delta)=\cos\omega\mathbin{.}\operatorname{t}[\operatorname{ang}\Delta]-\tfrac13\cos\omega^3\mathbin{.}\operatorname{t}[\operatorname{ang}\Delta^3+\mathinner{\cdotp\cdotp\cdotp}]
\]
\noindent was noted down, its left-hand side being the expression in spherical trigonometry for the function \(\chi(\omega,\Delta)\).

\indent Note [IV.] contains another approach involving only two functions to be determined. About the point \(O\) let the circle of radius \(\Delta\) be drawn. Let \(AB\) and \(BC\)
\clearpage\SourceLeaf{463}\ArithmeticHead{456}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\noindent be two chords with central angles \(a\) and \(b\). Let there be dropped from \(O\) to \(AB\) the perpendicular \(OD\), and to \(AC\) the perpendicular \(BF\). If now the functions \(\varphi(\omega,\Delta)\) and \(\psi(\omega,\Delta)\) have the same meaning as in Note [III.], then
\begin{center}
\begin{tikzpicture}[x=.013cm,y=-.013cm,line width=.45pt]
\draw (0,0)--(0,464)--(467,464);
\draw (0,0)--(209,133)--(422,268)--(445,366)--(467,464);
\draw (0,0)..controls (190,0) and (342,95)..(422,268)..controls (455,342) and (467,418)..(467,464);
\draw (0,0)--(346,345)--(467,464);
\draw (0,464)--(209,133);
\draw (0,464)--(422,268);
\draw (0,464)--(445,366);
\draw (422,268)--(346,345);
\node[above] at (0,0) {$A$};
\node[above right] at (422,268) {$B$};
\node[below] at (467,464) {$C$};
\node[above right] at (209,133) {$D$};
\node[right] at (460,366) {$E$};
\node[below left] at (346,345) {$F$};
\node[below] at (0,464) {$O$};
\node[below] at (210,467) {$\Delta$};
\node[inner sep=0pt] at (25,397) {$\tfrac12 a$};
\node[inner sep=0pt] at (58,418) {$\tfrac12 a$};
\node[inner sep=0pt] at (117,434) {$\tfrac12 b$};
\node[inner sep=0pt] at (125,453) {$\tfrac12 b$};
\end{tikzpicture}
\end{center}
\[
\begin{gathered}
AB=2\varphi(\Delta,\tfrac12 a),\quad BC=2\varphi(\Delta,\tfrac12 b),\\
\GeomAngle OAD=\GeomAngle OBD=90^{0}-\psi(\Delta,\tfrac12 a),\\
\GeomAngle OBE=\GeomAngle OCE=90^{0}-\psi(\Delta,\tfrac12 b),\\
\GeomAngle OAF=\GeomAngle OCF=90^{0}-\psi(\Delta,\tfrac12(a+b))
\end{gathered}
\]
\noindent and hence
\[
\begin{aligned}
\GeomAngle BAF&=\psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a),\\
\GeomAngle BCF&=\psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b).
\end{aligned}
\]
\noindent Consequently, in the triangle \(BAF\) one obtains:
\[BF=\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\]
\noindent and in the triangle \(BCF\):
\[BF=\varphi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12))-\psi(\Delta,\tfrac12 b)\}.\]
\noindent This is the first functional equation in the text. The second is obtained by decomposing the angle \(ABC\) in two ways:
\[\GeomAngle ABC=\GeomAngle ABF+\GeomAngle CBF=\GeomAngle OBD+\GeomAngle OBE.\]

\indent The further calculations break off again at once. \textsc{Gauss} also wrote down for \(\varphi(\Delta,a)\) and \(\psi(\Delta,a)\) the expressions that hold in spherical trigonometry, namely
\[
\begin{aligned}
\varphi(\Delta,a)&=\Delta\sin a-\tfrac16\Delta^3\sin a\mathbin{.}\cos a^2+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\Delta,a)&=a-\tfrac12\Delta\Delta\sin a\mathbin{.}\cos a+\mathinner{\cdotp\cdotp\cdotp}.
\end{aligned}
\]

\indent Some figures on S. 71 of the Scheda point to further investigations into transcendental trigonometry; one of them may be reproduced here. It has not been possible to ascertain what was intended by this. It is noteworthy that the note printed in Werke VIII, S. 255—257, in which \textsc{Gauss} gives a derivation of transcendental trigonometry, likewise rests on geometric constructions and the resulting relations for two unknown functions. One should also compare the essay »\textsc{Gauss} als Geometer« printed in the second part of this volume.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,0)--(63,13)--(296,56)--(64,100)--(-1,112)--cycle;
\draw (63,13)--(64,100);
\draw (0,0)--(64,100);
\draw (-1,112)--(63,13);
\end{tikzpicture}
\end{center}
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup\ArithmeticHead{456}{L}{GEOMETRY. POSTHUMOUS PAPERS.}

\clearpage\SourceLeaf{464}\NoSourceHead
\pdfbookmark[1]{On spherical trigonometry}{en-spherical-trigonometry}
\HistoricTitle{[ON SPHERICAL TRIGONOMETRY.]}
\indent \{The fundamental equation
\[
\cos c\cos A=\sin c\cot b-\sin A\cot B
\]
\noindent can, by interchanging the letters, also be written in the following 5 ways:
\[
\begin{aligned}
\cos a\cos C&=\sin a\cot b-\sin C\cot B\\
\cos c\cos B&=\sin c\cot a-\sin B\cot A\\
\cos b\cos C&=\sin b\cot a-\sin C\cot A\\
\cos b\cos A&=\sin b\cot c-\sin A\cot C\\
\cos a\cos B&=\sin a\cot c-\sin B\cot C.
\end{aligned}
\]

\indent The form in which these equations are written here is best suited to retaining them in memory. For since the four parts in question follow one another directly around the perimeter of the triangle, one can always regard two of them as the middle parts and the other two as the outer parts. The equation then says in words: The product of the cosines of the \textls[120]{two middle} parts is equal to the product of the sine of the \textls[120]{middle side} and the cotangent of the \textls[120]{outer side}, diminished by the product of the sine of the \textls[120]{middle angle} and the cotangent of the \textls[120]{outer angle}. Note in this connection the similarity to \textsc{Napier}'s rules in the occurrence of cos, sin and cot.

\indent \textsc{Gauss} used to give this mnemonic aid to his listeners.\}
\par\vfill\noindent X\textsubscript{1}.\hfill 58
\clearpage\SourceLeaf{465}\ArithmeticHead{458}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\begingroup\small
\HistoricTitle{REMARK.}
\indent In the \textit{Lehrbuch der Elementar-Mathematik} by \textsc{Th. Wittstein}, volume 2, part 2: \textit{Stereometrie}, Hannover 1862, one finds, as is pointed out in the preface, S. VIII, three passages that go back to \textsc{Gauss}. The passage concerning equal-area spherical triangles, S. 119, coincides with the letter from \textsc{Gauss} to \textsc{Schumacher} of 6. Jan. 1842 printed in Werke VIII, S. 293. The derivation of the so-called \textsc{Mollweide} equations given in the second passage, S. 161, is already found in the letter from \textsc{Gauss} to \textsc{Gerling} of 18. Februar 1815 printed in Werke VIII, S. 289. The mnemonic rule for the fundamental equation given on S. 146 of \textsc{Wittstein}'s book, on the other hand, deserves to be added here.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup

\clearpage\SourceLeaf{466}\NoSourceHead
\pdfbookmark[1]{Geometry: Correspondence}{en-geometry-correspondence}
\HistoricTitle{\textls[180]{CORRESPONDENCE.}}
\NumberedItem{1}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 19. March 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 7—8.]}
\indent \{.\enspace.\enspace.\enspace.\quad I recently came across a paradox that I take the liberty of laying before you. I cannot yet explain it adequately.

\indent As is well known, if in a quadrilateral \(ABCD\) one seeks a point from which the sum of the lines drawn to the vertices is a minimum, the point sought is the point of intersection of the diagonals, \(E\). If one now lets the points \(A,\ B\) move farther and farther up the lines \(DA,\ BC\) until they finally coincide at \(F\), then \(E\) likewise falls on \(F\) at the same time, the quadrilateral is transformed into the triangle \(DFC\), and one would have the point \(F\) as the one from which the sum of the lines drawn to the vertices \(F,\ C,\ D\) of the triangle is a minimum. But, as is well known, this is true only if the angle satisfies \(F\geqq120^{0}\).
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,500)--(162,174)--(311,175)--(425,500)--cycle;
\draw (162,174)--(229,260)--(425,500);
\draw (0,500)--(229,260)--(311,175);
\draw[dash pattern=on 1.6pt off 2.9pt] (162,174)--(247,0)--(311,175);
\draw[fill=white] (0,500) circle[radius=4.8];
\draw[fill=white] (425,500) circle[radius=4.8];
\draw[fill=white] (162,174) circle[radius=4.8];
\draw[fill=white] (311,175) circle[radius=4.8];
\draw[fill=white] (229,260) circle[radius=4.8];
\node[above left] at (162,174) {$A$};
\node[right] at (311,175) {$B$};
\node[below] at (425,500) {$C$};
\node[below left] at (0,500) {$D$};
\node[below] at (229,265) {$E$};
\node[above] at (247,0) {$F$};
\end{tikzpicture}
\end{center}

\indent What is more, one can carry out the same construction at each of the other two vertices of the triangle and would, if the sides of the triangle are \(a,\ b,\ c\), thus obtain 3 equations:
\par\vfill\noindent\hfill 58\textsuperscript{*}
\clearpage\SourceLeaf{467}\ArithmeticHead{460}{L}{GEOMETRY. CORRESPONDENCE.}
\[
\begin{aligned}
a+b&=\text{Minimum}\\
b+c&=\text{Minimum}\\
a+c&=\text{Minimum},
\end{aligned}
\]
\noindent thus \(a+b=b+c=a+c\), which is absurd. It follows from this that \(a=b=c\).

\indent Likewise, if one considers the quadrilateral \(ABCD\), the point sought is again \(E\). If one now lets \(D\) move along \(AD\) ever closer to \(E\) until this point falls on \(CB\), the quadrilateral is transformed into the triangle \(ABC\), and the point sought must, since the intersection ceases, lie somewhere on the line \(CB\). Obviously every point on this line (that lies between \(C\) and \(B\)\footnotemark{}) satisfies the condition for the points \(C,\ B\); if it is also to satisfy the condition for the point \(A\), it must be the perpendicular from \(A\) to \(CB\). One can reason likewise for each of the other two sides of the triangle. Thus, if the sides are \(s,\ s',\ s''\) and the perpendiculars dropped to them are \(p,\ p',\ p''\), one has:
\footnotetext{also \(C\) and \(B\) themselves. Then one has
\[\begin{aligned}BC+BA&=\text{Minimum}\\CA+BC&=\text{Minimum},\end{aligned}\]
\noindent thus \(CA=BA\), which is absurd.}
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,161)--(232,0)--(522,161)--(300,340)--cycle;
\draw (0,161)--(268,161)--(522,161);
\draw (232,0)--(268,161)--(277,218)--(289,274)--(300,340);
\draw (0,161)--(277,218)--(522,161);
\draw (0,161)--(289,274)--(522,161);
\draw[fill=white] (0,161) circle[radius=4.8];
\draw[fill=white] (232,0) circle[radius=4.8];
\draw[fill=white] (522,161) circle[radius=4.8];
\draw[fill=white] (268,161) circle[radius=4.8];
\draw[fill=white] (277,218) circle[radius=4.8];
\draw[fill=white] (289,274) circle[radius=4.8];
\draw[fill=white] (300,340) circle[radius=4.8];
\node[above] at (232,0) {$A$};
\node[right] at (522,161) {$B$};
\node[left] at (0,161) {$C$};
\node[above right] at (268,161) {$E$};
\node[below right] at (277,218) {$D$};
\node[below right] at (289,274) {$D$};
\node[below right] at (300,340) {$D$};
\end{tikzpicture}
\end{center}
\[
\begin{aligned}
s+p&=\text{Min.}\\
s'+p'&=\text{Min.}\\
s''+p''&=\text{Min.},
\end{aligned}
\]
\noindent thus \(s+p=s'+p'=s''+p''\), which is again absurd, since, as is well known:
\[sp=s'p'=s''p''.\text{\}}\]

\clearpage\SourceLeaf{468}\ArithmeticHead{461}{R}{GAUSS TO SCHUMACHER.}
\par\medskip\Needspace{4\baselineskip}\begin{center}[2]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 21. March 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 13—14.]}
\indent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\quad As for your quadrilateral, the problem, after all, is as follows: Four points \(a,\ b,\ c,\ d\) are given, and one is to find a 5\,th, \(x\), such that \(ax+bx+cx+dx\) is a minimum, and that point is one of the 3 points of intersection of \(ab\) with \(cd\), \(ac\) with \(bd\), \(ad\) with \(bc\); one could either easily reduce the condition for the choice to a matter of inspection or put it in analytical form. Now if you keep \(a,\ b,\ c\) fixed and let \(d\) move closer and closer to \(c\), this solution remains correct as long as you do not let \(c\) coincide with \(d\). If, however, \(c\) coincides with \(d\), the spirit and letter of the \textls[120]{mathematical} problem, as such, require that you then count \(c\) \textls[120]{twice}, and hence that in the triangle \(abc\) you make \(ax+bx+2cx\) a minimum, in which case the general solution still proves to be correct.

\indent If, in the case of a 4-sided figure, it is not the strict mathematical problem, as stated above, but the shortest system of connections that is in question, then several individual cases will have to be distinguished from one another, and there thus arises a quite interesting mathematical problem with which I am not unfamiliar; indeed, I considered it in connection with a railway link between Harburg, Bremen, Hannover, Braunschweig, and it even occurred to me that it might, on some occasion, make a quite suitable prize problem for our students. The following figures should suffice to illustrate the possibility of different cases:
\begin{center}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (3,99)--(171,0)--(352,155)--(0,284)--cycle;
\draw (3,99)--(81,106)--(171,0);
\draw (81,106)--(125,189);
\draw (0,284)--(125,189)--(352,155);
\draw[fill=white] (3,99) circle[radius=4];
\draw[fill=white] (171,0) circle[radius=4];
\draw[fill=white] (352,155) circle[radius=4];
\draw[fill=white] (0,284) circle[radius=4];
\draw[fill=white] (81,106) circle[radius=4];
\draw[fill=white] (125,189) circle[radius=4];
\node[left] at (3,99) {$a$};
\node[above] at (171,0) {$b$};
\node[below] at (0,284) {$c$};
\node[right] at (352,155) {$d$};
\node[right] at (81,106) {$x$};
\node[below] at (125,189) {$x'$};
\end{tikzpicture}\hspace{.45cm}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (5,73)--(361,0)--(275,329)--(0,327)--cycle;
\draw (5,73)--(64,220)--(0,327);
\draw (64,220)--(256,205);
\draw (361,0)--(256,205)--(275,329);
\draw[fill=white] (5,73) circle[radius=4];
\draw[fill=white] (361,0) circle[radius=4];
\draw[fill=white] (0,327) circle[radius=4];
\draw[fill=white] (275,329) circle[radius=4];
\draw[fill=white] (64,220) circle[radius=4];
\draw[fill=white] (256,205) circle[radius=4];
\node[left] at (5,73) {$a$};
\node[above] at (361,0) {$b$};
\node[below] at (0,327) {$c$};
\node[below] at (275,329) {$d$};
\node[above right] at (64,220) {$x$};
\node[above] at (256,205) {$x'$};
\end{tikzpicture}\hspace{.45cm}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (17,1)--(294,0)--(125,339)--(0,240)--cycle;
\draw (17,1)--(81,96)--(294,0);
\draw (81,96)--(0,240);
\draw[fill=white] (17,1) circle[radius=4];
\draw[fill=white] (294,0) circle[radius=4];
\draw[fill=white] (0,240) circle[radius=4];
\draw[fill=white] (125,339) circle[radius=4];
\draw[fill=white] (81,96) circle[radius=4];
\node[above] at (17,1) {$a$};
\node[above] at (294,0) {$b$};
\node[left] at (0,240) {$c$};
\node[below] at (125,339) {$d$};
\node[right] at (81,96) {$x$};
\end{tikzpicture}
\end{center}
\clearpage\SourceLeaf{469}\ArithmeticHead{462}{L}{GEOMETRY. CORRESPONDENCE.}
\noindent where in the third figure the connection from \(c\) to \(d\) must be direct (which will in fact be the case in the example above). But time is pressing, so no more on this today .\enspace.\enspace.\enspace.\enspace.\enspace.

\NumberedItem{3}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 2. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 24—25.]}
\indent \{.\enspace.\enspace.\enspace.\enspace.\enspace.\quad In your problem of the most advantageous connection of 4 cities, it may also happen that a connection between two of them is given greater weight, because this connection is more important to the person who pays the cost of the railway than the others are. In that case the broken line between the two cities would have to be brought closer to the straight line that passes through both. Is it on this account that the connection from Braunschweig to Hannover follows the straight line and thus has the greatest weight, or, apart from the weight I mentioned, is it a consequence of their relative position?\}

\NumberedItem{4}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 7. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 26—28.]}
\indent \{I must trouble you once more, my dearest friend, with a small matter, namely with the solution of the problem: when 4 points are given, to find a 5th such that the lines drawn from it to the given 4 are a minimum. I cannot find the solution indicated in your letter, namely that it is one of the points of intersection of the lines drawn through 2 of these points. To enable you to judge better where my error lies, I will briefly set out how I approached the matter.
\clearpage\SourceLeaf{470}\ArithmeticHead{463}{R}{SCHUMACHER TO GAUSS.}
\indent At first I took up the problem in grand style and began with an arbitrary number of points whose rectangular coordinates are \((a,b),\ (a',b'),\ (a'',b'')\ .\ .\ .\) etc. If I take the coordinates of the unknown point to be \((x,y)\), the equations follow at once
\[
\begin{aligned}
0&=\frac{x-a}{\surd\{(x-a)^2+(y-b)^2\}}+\frac{x-a'}{\surd\{(x-a')^2+(y-b')^2\}}\\
&\qquad{}+\frac{x-a''}{\surd\{(x-a'')^2+(y-b'')^2\}}+.\ .\ .\ \text{u. s. w.}\\[1em]
0&=\frac{y-b}{\surd\{(x-a)^2+(y-b)^2\}}+\frac{y-b'}{\surd\{(x-a')^2+(y-b')^2\}}\\
&\qquad{}+\frac{y-b''}{\surd\{(x-a'')^2+(y-b'')^2\}}+.\ .\ .\ \text{u. s. w.}
\end{aligned}
\]
\noindent From this, since \(\dfrac{y-b}{x-a}\) is the tangent of the angle that the line drawn through the points \((x,y),\ (a,b)\) makes with the axis of abscissas\footnote{or with a line drawn through \((x,y)\) parallel to the axis of abscissas.} (these angles being denoted by \(w,\ w',\ w''\) etc.), I then found the two equations for the minimum
\[
\text{(A)}\qquad\left\{\begin{aligned}
0&=\cos w+\cos w'+\cos w''+.\ .\ .\\
0&=\sin w+\sin w'+\sin w''+.\ .\ .,
\end{aligned}\right.
\]
\noindent and since the position of the axis of abscissas is arbitrary, the given abscissas, which were referred to the assumed position of the axis of abscissas, having disappeared entirely from these expressions, one can reckon the angles \(w,\ w',\ w''\ .\ .\ .\) from any line drawn through \((x,y)\). Equations (A) are satisfied when the lines drawn from \((x,y)\) to \((a,b),\ (a',b')\) etc. form angles that are all equal, and, for a quadrilateral whose interior angles are all \(<180^{0}\), by the point of intersection of the diagonals. But I cannot get anything more out of the fundamental equations. If I try to find \(x\) and \(y\) directly, I encounter a complication I cannot see my way through.

\indent For the quadrilateral I also tried another way. With \(A,\ B,\ C,\ D\) the given points and \(X\) the point sought, I took as the data of the problem \(a,\ b,\ c\) and the angles \(\alpha,\ \beta\), and as the unknowns the angles \(\varphi,\ u\). The
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,353)--(90,117);
\draw (0,353)--(491,353)--(372,0);
\draw[dash pattern=on 1.6pt off 2.6pt] (0,353)--(236,237)--(372,0);
\draw[dash pattern=on 1.6pt off 2.6pt] (90,117)--(236,237)--(491,353);
\draw (95,353) .. controls (96,312) and (71,275) .. (34,264);
\draw (171,353) .. controls (172,319) and (162,293) .. (151,279);
\draw (382,353) .. controls (383,309) and (418,264) .. (457,252);
\draw (310,353) .. controls (311,317) and (324,292) .. (329,279);
\draw[fill=white] (0,353) circle[radius=4];
\draw[fill=white] (491,353) circle[radius=4];
\draw[fill=white] (372,0) circle[radius=4];
\draw[fill=white] (90,117) circle[radius=4];
\draw[fill=white] (236,237) circle[radius=4];
\node[left] at (0,353) {$A$};
\node[right] at (491,353) {$B$};
\node[above right] at (372,0) {$C$};
\node[above left] at (90,117) {$D$};
\node[above left] at (236,237) {$X$};
\node[below] at (246,353) {$a$};
\node[right] at (440,195) {$b$};
\node[left] at (45,235) {$c$};
\node at (65,299) {$\alpha$};
\node at (432,298) {$\beta$};
\node[right] at (175,323) {$\varphi$};
\node[left] at (307,323) {$u$};
\end{tikzpicture}
\end{center}
\clearpage\SourceLeaf{471}\ArithmeticHead{464}{L}{GEOMETRY. CORRESPONDENCE.}
\noindent function
\[
\begin{aligned}
U={}&a\frac{\sin u}{\sin(\varphi+u)}+a\frac{\sin\varphi}{\sin(\varphi+u)}
+\surd\!\left(\frac{aa\sin\varphi^2}{\sin(\varphi+u)^2}+bb-2ba\frac{\sin\varphi}{\sin(\varphi+u)}\cos(\beta-u)\right)\\[1em]
&+\surd\!\left(\frac{aa\sin u^2}{\sin(\varphi+u)^2}+cc-2ca\frac{\sin u}{\sin(\varphi+u)}\cos(\alpha-\varphi)\right)
\end{aligned}
\]
\noindent is then to be a minimum. But the equations \(\dfrac{\partial U}{\partial\varphi}=0\) and \(\dfrac{\partial U}{\partial u}=0\) are likewise too complicated for me.

\indent Would you be so kind, my dearest friend, when you have a free moment, as to tell me your method? One could perhaps do it by imagining equal weights hanging from 4 threads issuing from one point and passing over pulleys at the points \(A,\ B,\ C,\ D\); one would then have to seek the equilibrium in which the weights would draw the junction of the threads to the point sought. If one then wishes to assign greater relative importance to some points, this can easily be expressed by greater weight attached at those points. But I suppose you have chosen a purely analytical or geometrical approach .\enspace.\enspace.\enspace.\enspace.\}

\NumberedItem{5}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 13. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 30—32.]}
\indent As regards the geometric problem, I shall be very glad to explain myself more fully to you as soon as you, my dearest friend, first indicate to me more precisely what exactly about it seems to you to require further explanation. Although I have read your letter repeatedly, I have nevertheless been unable to gather this from it. Since, however, the subject has \textls[120]{many sides}, and a \textls[120]{complete} exposition of \textls[120]{everything} could fill a small book, I would, if I singled out one side at random and developed everything I could say about it, risk having taken great pains entirely in vain if it turned out afterward that this was not at all the point that was obscure to you. You derive from your
\clearpage\SourceLeaf{472}\ArithmeticHead{465}{R}{GAUSS TO SCHUMACHER.}
\noindent calculation two equations:
\[
\text{(A)}\qquad\left\{\begin{aligned}
0&=\cos w+\cos w'+\cos w''+\cos w'''\ .\ .\ .\\
0&=\sin w+\sin w'+\sin w''+\sin w'''\ .\ .\ .\,.
\end{aligned}\right.
\]
\noindent You say further: these equations are satisfied when the lines drawn from \((x,y)\) to \((a,b),\ (a',b'),\ (a'',b'')\ .\ .\ .\) form angles that are all equal and, for a quadrilateral whose interior angles are all \(<180\), by the intersection of the diagonals. (I take this to mean that you find two cases self-evident: 1) in general when \(w'-w=w''-w'=w'''-w''=\text{etc.}=w-w^n\), 2) when, for 4 points, \(w''=w+180^{0},\ w'''=w'+180^{0}\)). But I can obtain nothing more (you continue) from the fundamental equations.

\indent I do not really know, then, what more you wanted. I can therefore only guess. For example:

\indent 1) do you wish to deal not only with the problem in which only 4 points are in question (the only one discussed in our earlier letters), but also with a larger number? Such a problem, considered \textls[120]{in general}, will always have to lead to equations of higher degree,

\indent 2) or if, as the beginning of your letter leads me to suppose, you are dealing \textls[120]{only} with 4 points, what more do you wish for in this case? Is it perhaps not evident to you that your conclusion then follows \textls[120]{necessarily} from equations (A)? This could easily be settled (as soon as I know that this is your concern), or

\indent 3) do you find a difficulty in the fact that the result (intersection of 2 diagonals) holds only for quadrilaterals whose angles are all \(<180^{0}\), and that for four points such as [the figure shows], which form a triangle with the fourth point inside, this fourth point necessarily gives the solution? Then the metaphysics of this, and \textls[120]{why} blind calculation from equations (A) does not suffice here, could easily be clarified\quad Or if you require
\begin{center}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (77,0) circle[radius=3.3];
\draw (78,56) circle[radius=3.3];
\draw (0,98) circle[radius=3.3];
\draw (149,137) circle[radius=3.3];
\end{tikzpicture}
\end{center}
\par\vfill\noindent X1.\hfill59
\clearpage\SourceLeaf{473}\ArithmeticHead{466}{L}{GEOMETRY. CORRESPONDENCE.}
\indent 4) that the distinction between the two cases
\begin{center}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (64,2) circle[radius=3.3];
\draw (185,0) circle[radius=3.3];
\draw (0,102) circle[radius=3.3];
\draw (142,98) circle[radius=3.3];
\end{tikzpicture}\hspace{1.8cm}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (0,0) circle[radius=3.3];
\draw (60,50) circle[radius=3.3];
\draw (194,76) circle[radius=3.3];
\draw (2,116) circle[radius=3.3];
\end{tikzpicture}
\end{center}
\noindent be reduced to an analytic condition, that too could be done, although I do not have the development in mind at this moment .\enspace.\enspace.\enspace.\enspace.

\NumberedItem{6}
\begin{center}\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 19. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 39—40.]}
\indent \{I see from your reply, my dearest friend, to my embarrassment, that I must have expressed myself very unclearly. Above all I beg you to be convinced that it was never my intention that you should \textls[120]{take great pains}, a misunderstanding I would scarcely have thought possible, even though I forgot to add that my requests were made only on the assumption that you could fulfill them in a few idle moments.

\indent There can now be no further talk of what I wished for; let me merely remark, by way of history, that with reference to your letter of 21. March (in which you place the point corresponding to the minimum sought for a quadrilateral \(abcd\) at \textls[120]{one} of the 3 points of intersection of the lines \(ab,\ cd;\ ac,\ bd;\ ad,\ bc\)) I sought to derive \textls[120]{these 3 points} from the equations between the cosines and sines of \(w\), but could find the point of intersection of the diagonals only when all the interior angles were \(<180^{0}\), and therefore wished to know how one could find these 3 points \textls[120]{by calculation} from the known equations.

\indent I wished further to know whether the sought coordinates \(x,y\) can be found from the equations between the coordinates, in attempting which I encountered overwhelming complexity even for the quadrilateral.

\indent To be sure, I had not proved that my conclusion follows necessarily from the equations for the \(\sin\) and \(\cos\) of the angles \(w\), but I suppose
\clearpage\SourceLeaf{474}\ArithmeticHead{467}{R}{SCHUMACHER TO GAUSS.}
\noindent that it will be possible to derive the proof from the fact that the position of the line from which the angles \(w\) are measured is \textls[120]{arbitrary}.

\indent Having thus explained what I wanted to say, I sincerely beg you to regard my request as not having been made and to pay no further attention to it .\enspace.\enspace.\enspace.\enspace.\}

\NumberedItem{7}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 21. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 44—45.]}
\indent It seems, my dearest friend, that you interpret the expression take great pains, which I used clumsily, more harshly than it was meant. I gladly undertake (as I believe I have shown on several occasions) even lengthy expositions when I know that I am thereby doing you a favor. I meant only to say that I wished to be certain beforehand \textls[120]{which} was the obscure point, so as not to risk doing what the Romans called stroking a he-goat.

\indent In fact, I am still not certain with regard to the subject in question. It can be

\indent 1) \textls[120]{proved} from your equations that only the point of intersection of two pairs of sides satisfies them.

\indent It seems from your letter, however, that you attach no importance to the development of this proof, which shows the \textls[120]{necessity}, and \textls[120]{in this uncertainty} I now refrain from giving the development.

\indent But then the analytic solution for finding the point where two lines drawn through two pairs of given points intersect likewise presents no difficulty at all. In fact, if the two pairs are \(a,b\) with \(a',b'\) and \(a'',b''\) with \(a''',b'''\), then one has the two equations
\[
\begin{aligned}
x(b'-b)+y(a-a')+a'b-ab'&=0\\
x(b'''-b'')+y(a''-a''')+a'''b''-a''b'''&=0,
\end{aligned}
\]
\noindent from which \(x\) and \(y\) follow by elimination.

\indent And in the same way one obtains the other two points of intersection .\enspace.\enspace.\enspace.\enspace.
\par\vfill\noindent\hfill59\textsuperscript{*}

\clearpage\SourceLeaf{475}\ArithmeticHead{468}{L}{GEOMETRY. CORRESPONDENCE.}
\begingroup\small
\HistoricTitle{REMARK.}
\indent That in a plane quadrilateral whose angles are less than \(180^{0}\) the point of intersection of the diagonals gives the point with the smallest sum of distances had already been proved by \textsc{J. Fr. A. Fagnano}: \textit{Problemata quaedam ad methodum maximorum et minimorum spectantia}, Nova acta eruditorum anni 1775, Lipsiae 1779, S. 281. The generalization to \(n\) points was treated by \textsc{Tédenat} and \textsc{L’Huilier} in Annales de mathématiques pures et appliquées, published by \textsc{Gergonne}, \textbf{1}, 1810—11, S. 285 and 291; in their work, too, one already finds the equation that \textsc{Schumacher} derived in letter [4.] as (A).

\indent The words \textls[120]{to stroke a he-goat}, which \textsc{Gauss} uses in the first paragraph of the letter excerpt [7.], are an allusion to the line in \textsc{Vergil}'s \textit{Bucolica}, Eclogue III, 91:
\begin{center}And let the same man yoke foxes and milk he-goats.\end{center}

\indent The two letters printed in the third volume of the correspondence between \textsc{Gauss} and \textsc{Schumacher} as No. 528 and No. 529 (under [7.] the first part of No. 528 is reproduced) in fact form a single letter, which is to be dated 21. April 1836; this is quite clear from the fact that \textsc{Schumacher} in letter No. 531 calls \textsc{Gauss}'s letter of 21. April »your penultimate letter« (loc. cit. S. 53 and 54), so that there is accordingly no letter between No. 529 and No. 530 from \textsc{Gauss} to \textsc{Schumacher}, whereas \textsc{Gauss} could not have replied to \textsc{Schumacher}'s letter No. 527 of 19. April \textls[120]{before} 21. April.

\indent The letter excerpts printed here are reproduced from the manuscripts held in the \textsc{Gauss} archive without any Anderung.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup

\clearpage\SourceLeaf{476}\NoSourceHead
\pdfbookmark[1]{Manifolds of n Dimensions}{en-manifolds-n}
\HistoricTitle{[MANIFOLDS OF \(n\) DIMENSIONS.]}
\begin{center}[I.]\end{center}
\HistoricTitle{ON THE DETERMINATION OF THE LEAST VALUE\\ OF THE MEASURE OF CONSTRAINT.}
\HistoricCitation{[\textsc{A. Ritter}, \textit{Ueber das Princip des kleinsten Zwanges}, inaugural dissertation, Göttingen 1853, S. 20—23.]}
\indent \{The rule that mathematics gives for finding the greatest and least values of a »continuous« function is well known: one varies the function and sets the coefficients of the mutually independent variations equal to zero; solving the equations thus obtained yields the sought values of the independent variables. The equation \(dZ=0\) would therefore settle our problem at once, provided that \(Z\) is a continuous function; it is the expression of \textsc{Lagrange}'s principle and is thus identical with the equation that results from combining the principle of virtual velocities with \textsc{Dalembert}'s principle. It contains, in fact, the general laws of motion of a system of material points for all cases in which the conditions to which the motion is subject can be expressed by »equations«.

\indent It is otherwise, however, if the given external restrictions also include some that only »inequalities«, e.g. of the form
\[
f(\xi,\eta,\zeta,.\ .\ .)\geqq 0
\]
\noindent can express. In this case the function \(Z\) becomes discontinuous, and the application of that rule must then be preceded by an investigation of that part of its
\clearpage\SourceLeaf{477}\ArithmeticHead{470}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\noindent series of values that is relevant to the question at hand.

\indent With the aid of each given constraint equation, one of the variable quantities in the function \(Z\) can be eliminated. If we call the totality of all the values of a function depending on \(N\) variable quantities, for all combinations of these quantities from \(-\infty\) to \(+\infty\), an \textls[120]{analytic space of} \(N\) \textls[120]{dimensions}\footnote{May the considerable simplification of expression thereby afforded excuse this form of presentation.}, then taking each »equation« into account will have the effect of reducing by one the number of dimensions of the analytic space of the function \(Z\). Each »inequality«, on the other hand, restricts the region of variation without removing a dimension; it divides the whole analytic space of the function into two parts, one of which is to be regarded as »possible« and the other as »impossible«.

\indent Our problem now requires the following: among all »possible« combi\-nations of values, the one that makes the function \(Z\) a minimum is to be sought. Our next concern will therefore be to ascertain the extent of the »possible« region in the analytic space of that function. Now suppose that by taking all the »equations« into account the number of its dimensions has been reduced to \(n\), and that the number of »inequalities« still to be taken into account is \(=\mu\); then, if we denote the whole analytic space of \(n\) dimensions by \(\mathfrak{R}_n\), the effect of the inequalities will be to restrict the possible region to a bounded portion of the space \(\mathfrak{R}_n\), and indeed this portion, which we call \(\mathfrak{r}_n\), will still form a space of \(n\) dimensions.

\indent There are now two possible cases: either the point that represents the sought combination of values lies »within« the space \(\mathfrak{r}_n\), or it lies on its boundary. To determine which is the case, we first seek the point in the space \(\mathfrak{R}_n\) that represents the absolute minimum of the function \(Z\), i.e. we seek its minimum by the familiar rule, without taking the inequalities into account. If it then turns out that substituting the values found makes all the inequal-
\clearpage\SourceLeaf{478}\ArithmeticHead{471}{R}{MANIFOLDS OF \(n\) DIMENSIONS.}
\noindent ities positive, then the problem is solved, and it is just as if there had been no inequalities at all.

\indent In the opposite case the point is to be sought on the boundary of the portion \(\mathfrak{r}_n\), and the method to be applied will in general be as follows. Provided that the inequalities are mutually independent, i.e. that none of them is contained in one or more of the others, the boundaries of the portion \(\mathfrak{r}_n\) are formed by \(\mu\) spaces of \(n-1\) dimensions, and any \(n\) of these boundary spaces intersect at a single point; or — if \(n>\mu\) — all the boundary spaces have a single space of \(n-\mu\) dimensions in common. The first step, then, is to seek one of the points of intersection (in the first case) or one point in the intersection space (in the latter); this point forms the starting point for our investigation. We find it by seeking any system of values that makes \(n\) of the inequalities \(=\) zero and the others positive, or — if \(n>\mu\) — that makes all \(\mu\) inequalities \(=\) zero. Starting from this point, we go on to investigate in which direction we must proceed from it in order to make the value of the function \(Z\) decrease most rapidly, or how a given change in \(Z\) can be attained by the smallest possible change in the system of values, with the sum of the squares of the individual changes as a possible measure of the latter. We then let the point vary in the direction found, either until the point at which the function attains a minimum is reached or until one of the previously positive inequalities ceases to be satisfied, i.e. becomes zero. In the former case the problem is solved; in the latter the point found forms the starting point for a similar investigation, which then in turn leads to another point that either itself represents the minimum or again serves as the starting point for a third step — in short, the whole operation is continued until one arrives at a system of values that has the property that every »possible« change in it is accompanied by an increase in the function \(Z\). The boundary spaces in whose common intersection space the point finally found lies represent the »active« inequalities, i.e. those that are satisfied as equations.
\clearpage\SourceLeaf{479}\ArithmeticHead{472}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\indent The problem would therefore have been exactly the same if these active inequalities had been given as equations from the outset but the remaining inequalities had not been given at all. The possible variation of the function \(Z\) would then already have been restricted by the nature of the problem to the correct number of »independent« variables and would have been continuous within this restriction; and in this case, therefore, nothing would have stood in the way of applying \textsc{Lagrange}'s principle or the correspondingly modified equation \(dZ=0\); whereas otherwise, with uncertainty as to the active inequalities or as to the truly independent variables, that principle, to be generally valid, could be stated only in the form \(dZ\geqq 0\), thus in the form of an inequality, an indirect judgment. In this formulation it would agree in meaning with \textsc{Gauss}'s principle, without, however, attaining the elegance of form and the immediate self-evidence of the latter.\}
\ClosingRule

\clearpage\SourceLeaf{480}\NoSourceHead
\pdfbookmark[2]{Determination of the smallest value of the sum}{en-manifolds-II}
\begin{center}[II.]\end{center}
\HistoricTitle{DETERMINATION OF THE SMALLEST VALUE OF THE SUM}
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2=R^2
\]
\HistoricTitle{FOR \(m\) GIVEN INEQUALITIES \(u\geqq 0\).}
\HistoricCitation{[From the lecture course \textit{Über die Methode der kleinsten Quadrate}, winter semester 1850/51, taken down by \textsc{August Ritter}.]}
\begin{center}[1.]\end{center}
\indent Let the given inequalities be linear and let their number be greater than that of the variables. The procedure in this case is as follows. We set \(n\) of the inequalities equal to 0, choosing a combination of \(n\) inequalities for which the remaining \(m-n\) become positive, i.e. we seek for the quantities
\[
x_1,\ x_2,\ .\ .\ .,\ x_n
\]
\noindent a set of values
\[
k_1,\ k_2,\ .\ .\ .,\ k_n,
\]
\noindent which make \(n\) of the inequalities equal to 0 and the remaining \(m-n\) positive. We now start from this particular set of values and first examine how it must be changed for the sum of the squares of these values to decrease most rapidly, or, what amounts to the same thing, how a prescribed decrease in that sum can be achieved by as small a change as possible in the set of values. As a measure of this change we take the square root of the sum of the squares of the individual changes. Among all combinations \(\delta x_1,\ \delta x_2,\ .\ .\ .,\ \delta x_n\) that produce a prescribed
\par\vfill\noindent X1.\hfill60
\clearpage\SourceLeaf{481}\ArithmeticHead{474}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\noindent change \(-2\lambda_1\) in our function, we therefore seek the one for which the quantity
\[
\sqrt{\delta x_1^2+\mathinner{\cdotp\cdotp\cdotp}+\delta x_n^2}
\]
\noindent takes its smallest value. To express this analytically, we have to set the variation of the quantity \(R^2\) equal to \(-2\lambda_1\), after substituting in it the values \(k_1,.\ .\ .,k_n\) for the quantities \(x_1,.\ .\ .,x_n\), and then examine how under this condition and under the conditions to which the variation of
\[
u_1=0,\quad u_2=0,\quad .\ .\ .,\quad u_n=0
\]
\noindent gives rise,
\[
\delta u_1\geqq 0,\quad\delta u_2\geqq 0,\quad .\ .\ .,\quad\delta u_n\geqq 0
\]
\noindent the quantity
\[
\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}+\delta x_n^2=R_1^2
\]
\noindent attains a minimum. Thus with respect to the quantities \(\delta x_1,.\ .\ .,\delta x_n\) we now have to solve exactly the same problem as before with respect to \(x_1,.\ .\ .,x_n\), except that instead of \(n\) as before we now have only \(n-1\) variables (for one can by means of the equation
\[
\delta(R^2)=-2\lambda_1
\]
\noindent be eliminated) and instead of the \(m\) earlier inequalities we have only \(n\). Let us therefore apply the same procedure to this new problem. —

\indent We again first seek a combination of values for \(\delta x_1,.\ .\ .,\delta x_n\) for which \(n-1\) of the inequalities are equal to 0, the last is positive, and the equation
\[
\delta(R^2)+2\lambda_1=0
\]
\noindent [is satisfied]; let these values be
\[
l_1,\ l_2,\ .\ .\ .,\ l_n.
\]
\noindent Starting from this combination of values, we then seek the smallest change in this set of values that produces a prescribed decrease in the function \(R_1^2\) by \(2\lambda_2\). Here the changes \([\xi_1,\xi_2,.\ .\ .,\xi_n]\) in the individual values must therefore satisfy the following conditions:
\[
\delta^2(R^2)=0,\quad\delta(R_1^2)=-2\lambda_2;\quad\delta^2u_1\geqq0,\quad\delta^2u_2\geqq0,\quad .\ .\ .,\quad\delta^2u_{n-1}\geqq0,
\]
\clearpage\SourceLeaf{482}\ArithmeticHead{475}{R}{MANIFOLDS OF \(n\) DIMENSIONS.}
\noindent and, as already noted, the sum of their squares \(\xi_1^2+\xi_2^2+\mathinner{\cdotp\cdotp\cdotp}+\xi_n^2=R_2^2\) is to be a minimum here. This is again a problem entirely analogous to the original one; but instead of the \(n\) variables we now have only \(n-2\) (because two of them can be eliminated by means of the two equations \([\delta R^2+2\lambda_1=0,\ \delta R_1^2+2\lambda_2=0]\)) and instead of the \(m\) inequalities only \(n-1\).

\indent The solution of this third problem leads in turn to a similar fourth, this to a fifth, etc., each succeeding problem containing one fewer variable and one fewer inequality than the problem preceding it.

\indent In the further course of this procedure two different cases may now arise: either it can be pursued without obstacle as far as the last step, where one has to deal with only one variable and 2 inequalities; or else an obstacle arises earlier, putting an end to the continuation of the procedure in the manner followed up to that point.

\indent For in each new problem, as we have seen, the question arises of how one can achieve, through as small a change as possible in the set of values at hand, a certain decrease in the function \(R^2\) by \(2\lambda\). It may now happen — and this is precisely the possible obstacle mentioned — that such a decrease in the quantity \(R^2\) cannot be achieved at all by any change in the set of values, precisely because it has already attained its smallest value upon substitution of the values in question.

\indent In both cases one has arrived at certain final values that satisfy the last subproblem, and the question now is how these values can be used further to solve the main problem. First, however, it should also be noted that in the first case, where the nature of the problem requires one to pursue the procedure described as far as the last step, the procedure in this last step in particular — though remaining the same in itself — will nevertheless look somewhat different in its presentation. For before proceeding to the solution of the last problem, where one thus has \(n-1\) equations and 2 inequalities for the quantities whose minimizing values one seeks, one must consider that there is now only one way in which the change in the set of values can oc-
\par\vfill\noindent\hfill60\textsuperscript{*}
\clearpage\SourceLeaf{483}\ArithmeticHead{476}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\noindent cur, since the change in one value already determines the change in all the others. The question of the manner in which the set of values is to be changed, as it arose at all the preceding steps, is therefore superfluous here, and only the magnitude of this change is at issue here; this magnitude is determined by the fact that the corresponding final \(\lambda\), which is a function of it, must become zero unless the change first reaches the point at which the last remaining inequality ceases to be satisfied. In both cases \(\lambda\) takes on a definite value, and the values that satisfy the preceding minimum equation have thus been found.

\indent These values are now used to solve the main problem in the following way. The satisfaction of the last minimum equation has the following significance for the preceding one: the last equation indicates the manner in which one must change the particular values substituted in the preceding one in order to make it decrease most rapidly. Now to make it an actual minimum, we need only actually change the values in the manner indicated to the point where either the corresponding quantity \(\lambda\) becomes 0 or the extra inequality left positive ceases to be satisfied. The values obtained in this way then indicate the manner in which the set of values substituted in the preceding minimum equation must be changed to make it decrease most rapidly, thereby enabling one to make it too an actual minimum; and so, working backward, one can make one minimum equation after another into an actual or relative minimum, until at last one has also made the main equation
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent into such a minimum.

\indent The problem is solved when, as the change in the values \(x_1,.\ .\ .,x_n\) increases, the variation of \(R^2\) becomes zero; it is not yet settled, however, if the change in the set of values is halted because one or more of the \(m-n\) inequalities previously left positive become zero. In this case the whole procedure described up to that point is to be repeated once more with respect to the inequalities that have now become zero.
\clearpage\SourceLeaf{484}\ArithmeticHead{477}{R}{MANIFOLDS OF \(n\) DIMENSIONS.}
\noindent One again seeks the direction in which the new set of values must be changed to make \(R^2\) decrease most rapidly, then changes it accordingly as far as the inequalities permit, etc., and repeats the procedure as often as necessary until finally
\[
\delta(R^2)\geqq0
\]
\noindent holds, in which case the actual minimizing values of the quantities \(x_1,.\ .\ .,x_n\) have been found.

\begin{center}[2.]\end{center}
\indent If there are \(n\) variables, no more than \(n\) inequality constraints can be active, and when regarded as equations they give the minimizing values directly if they are all active.

\indent If we call the analytical locus for the value of the function of \(n\) variables a point when all \(n\) have definite values, a line for \(n-1\), a surface for \(n-2\), a space for \(n-3\), etc., then in our problem we are to seek the point that corresponds to a definite combination of the \(n\) variables. The point is thus \textls[120]{found} when \(n\) inequalities are active; it is to be sought on a line when \(n-1\) are active, on a surface when \(n-2\) are, etc.

\indent The function that is to be made a minimum is the sum of the squares of all the coordinates, or the square of the distance of the point sought from the origin, the square of the radius vector taken in the broader sense. If no inequalities at all are given, the origin itself is the point sought. If one active inequality is given, the point lies in a manifold of \(n-1\) dimensions, as near the origin as possible; for 2 active inequalities, it lies in a manifold of \(n-2\) dimensions, etc. Each additional active inequality moves the point farther from the origin and at the same time restricts its range of motion by one dimension. The whole difficulty lies in finding the active inequalities.

\indent [It is required that]
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2=\mathrm{Min[imum]}
\]
\noindent [hold, and] let [the inequalities] be given:
\clearpage\SourceLeaf{485}\ArithmeticHead{478}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\[
\begin{array}{@{}l@{\qquad}l@{}}
a_1'x_1+a_2'x_2+\mathinner{\cdotp\cdotp\cdotp}+b'=u';&u'\geqq0,\\
a_1''x_1+a_2''x_2+\mathinner{\cdotp\cdotp\cdotp}+b''=u'';&u''\geqq0,\\
\multicolumn{2}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .}\\
a_1^{(m)}x_1+a_2^{(m)}x_2+\mathinner{\cdotp\cdotp\cdotp}+b^{(m)}=u^{(m)};&u^{(m)}\geqq0,
\end{array}
\]
\noindent where we assume that all the linear equations \(u',u'',.\ .\ .\) have been put in a form that makes the sum of the squares of their coefficients \(=1\). The procedure is then as follows:

\indent One first seeks a system of values of \(x_1,x_2,.\ .\ .\) that makes \(n\) of the inequalities 0 and the remaining \(m-n\) positive. One then obtains \(x_1,x_2,.\ .\ .\) as functions of \(u',.\ .\ .,u^{(n)}\), specifically with the latter set \(=0\) in them. If one substitutes these functions into \(u^{(n+1)},.\ .\ .,u^{(m)}\), one has
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)&\left\{\begin{array}{@{}r@{}l@{}}
u^{(n+1)}={}&A_1'u'+A_2'u''+\mathinner{\cdotp\cdotp\cdotp}+A_n'u^{(n)}+C',\\
u^{(n+2)}={}&A_1''u'+A_2''u''+\mathinner{\cdotp\cdotp\cdotp}+A_n''u^{(n)}+C'',\\
\multicolumn{2}{c}{.\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .}\\
u^{(m)}={}&A_1^{(m-n)}u'+A_2^{(m-n)}u''+\mathinner{\cdotp\cdotp\cdotp}+A_n^{(m-n)}u^{(n)}+C^{(m-n)},
\end{array}\right.
\end{array}
\]
\noindent where, then, after the values \(u',.\ .\ .,u^{(n)}\) have been set equal to 0, only the constants \(C',.\ .\ .,C^{(m-n)}\) remain, which, according to the above assumption, are then to be positive quantities. To this system of values there then corresponds a point that lies in the range of motion delimited by all the inequalities, specifically on its boundary. It thus satisfies the inequalities, but in general not yet the condition that the square of its distance from the origin of coordinates be a minimum. Rather, there may be other points on the boundary that likewise make \(n\) of the inequalities equal to 0 and the remaining ones positive but lie nearer the origin. To such points, however, there correspond systems of values of the quantities \(x_1,.\ .\ .,x_n\) that no longer make all of \(u',.\ .\ .\ u^{(n)}\) 0; instead, some of them become inactive, i.e., positive, and just as many of \(u^{(n+1)},.\ .\ .,u^{(m)}\) become 0 in their place.

\indent To go now from our starting point fixed by the \(n\) equations \([u'=0,.\ .\ .,u^{(n)}=0]\), which we conceive of as the point of intersection of \(n\) manifolds of \(n-1\) dimensions, to such nearer points, we must allow the point \([x_1,.\ .\ .,x_n]\) a certain mobility, i.e., allow the quantities \(u',.\ .\ .,u^{(n)}\), of which its position is a function, a
\clearpage\SourceLeaf{486}\ArithmeticHead{479}{R}{MANIFOLDS OF \(n\) DIMENSIONS.}
\noindent certain freedom to vary from their present value 0 in the positive direction. But in order at once to make the most effective change in its position, i.e., the one by which it approaches the origin of coordinates most rapidly within the constraints imposed on it, we first form from the formulas \(u',u'',.\ .\ .,u^{(n)}\) an expression for the radius vector of our point or for the sum
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent and thus obtain
\[
\begin{array}{@{}l@{\qquad}l@{}}
(2)&\left\{\begin{array}{@{}r@{}l@{}}
x_1={}&k_1+\alpha_1'u'+\alpha_1''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_1^{(n)}u^{(n)},\\
x_2={}&k_2+\alpha_2'u'+\alpha_2''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_2^{(n)}u^{(n)},\\
\multicolumn{2}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .}\\
x_n={}&k_n+\alpha_n'u'+\alpha_n''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_n^{(n)}u^{(n)}.
\end{array}\right.
\end{array}
\]
\indent We now examine how the sum of the squares of these expressions:
\[
R^2=x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent can be reduced most rapidly, i.e., which of the quantities \(u',.\ .\ .,u^{(n)}\) we must take as variable in order to give the variation
\[
\delta(R^2)
\]
\noindent the most negative value. If, then, in the full variation we collect the terms multiplied respectively by \(\delta u',\delta u'',.\ .\ .\), we need only look at their factors:
\[
\delta(R^2)=A\delta u'+B\delta u''+\mathinner{\cdotp\cdotp\cdotp}+L\delta u^{(n)}.
\]
\noindent If, for example, the factor \(L\) has the most negative value, we know that a change in \(u^{(n)}\) brings the point toward the origin of coordinates most rapidly. We therefore give the quantity \(u^{(n)}\) a value different from 0 and let it increase until, in one of the equations (1), the term \(A_nu^{(n)}\) takes on a negative value as large in magnitude as the positive term \(C\); or, if this does not happen, until the factor \(L\) ceases to be negative as a result of this change, in which latter case the point sought has been found. In the former case, one puts whichever of the equations (1) becomes 0 in place of \(u^{(n)}\), which is now
\clearpage\SourceLeaf{487}\ArithmeticHead{480}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\noindent to be struck out as inactive. One now continues the procedure in the same way with the remaining \(m-1\) inequalities until all the coefficients in the expression \(\delta(R^2)\) are positive.

\indent By means of the remaining equations one can then eliminate just as many \(x,.\ .\ .\) from the equation for the minimum and then proceed according to the usual rules. One seeks a system of values that makes \(n\) of the inequalities 0 and the remaining \(m-n\) positive — we call these values \(k_1,k_2,.\ .\ .,k_n\) — and then determines, by variation of the quantity \(R^2\), the change in the system of values that decreases \(R^2\) most rapidly, i.e., the smallest change in the system of values that produces a definite decrease in the quantity \(R^2\) by \(\lambda\). Here we take as the measure of the change in the system of values
\[
\sqrt{\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}}.
\]
\noindent Thus, in the expression
\[
2\{x_1\delta x_1+x_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}\}
\]
\noindent we must put in place of \(x_1,x_2,.\ .\ .\) the values \(k_1,k_2,.\ .\ .\) and then set it \(=-[2]\lambda_1\):
\[
\begin{array}{@{}l@{\qquad}l@{}}(3)&k_1\delta x_1+k_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_1.\end{array}
\]
\noindent Furthermore, we are to have
\[
\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}.
\]
\noindent To find the change in the system of values \(\delta x_1,\delta x_2,.\ .\ .\) that decreases this sum of squares most rapidly, or the smallest change in those values that produces a definite decrease \(\lambda_2\), we again have
\[
\delta x_1\delta^2x_1+\delta x_2\delta^2x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_2
\]
\noindent and
\[
\delta^2x_1^2+\delta^2x_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}.
\]
\noindent Furthermore, by variation of equation (3) we have:
\[
k_1\delta^2x_1+k_2\delta^2x_2+\mathinner{\cdotp\cdotp\cdotp}=0.
\]
\noindent If we then write equation (3) with the values of \(\delta x_1,.\ .\ .\) in terms of \(\delta u_1,.\ .\ .\)
\clearpage\SourceLeaf{488}\ArithmeticHead{481}{R}{MANIFOLDS OF \(n\) DIMENSIONS.}
\noindent substituted:
\[
-\lambda_1=K_1\delta u_1+K_2\delta u_2+\mathinner{\cdotp\cdotp\cdotp}+K_n\delta u_n,
\]
\noindent then the largest positive coefficient \(K_n\) will determine which quantity \(u_n\), through its change, contributes most to decreasing the original function. We therefore change this quantity, i.e., we set \(u_n>0\) instead of \(u_n=0\), and are thus left with \(n-1\) equations \(u=0\), and consequently also with
\[
\delta u_1\geqq0,\ \delta u_2\geqq0,\ .\ .\ .,\ \delta u_{n-1}\geqq0.
\]
\noindent If we denote \(\delta^2x=\delta(\delta x)\) by \(\xi\), then it is required that:
\[
\begin{gathered}
\xi_1\delta x_1+\xi_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_2;\\
\xi_1^2+\xi_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}
\end{gathered}
\]
\noindent [hold].

\begingroup\small
\begin{center}\bfseries REMARK.\end{center}
\indent That \textsc{Gauss} concerned himself with »manifolds of more than two dimensions« is shown by a hint at the end of his self-review of the \textit{Theoria residuorum biquadraticorum, commentatio secunda} dated 23. April 1831, Werke II, S. 178, and confirmed by a report from \textsc{Sartorius v. Waltershausen} on a conversation with \textsc{Gauss} that took place between 1847 and 1855. »We can, he said, imagine ourselves, for instance, in the place of beings that are aware of only two dimensions; beings higher than ourselves would perhaps look down on us in a similar way, and he had, he went on jokingly, set aside certain problems here that he intended to treat geometrically later in a higher state« (\textsc{Gauss} zum Gedächtnis, Leipzig 1856, S. 81). That these thoughts go back to an early period is made probable by a letter from \textsc{Wachter} to \textsc{Gauss} of 12. December 1816, which reflects a conversation that took place between the two men in April 1816. \textsc{Wachter} writes\footnote{See P. \textsc{Stäckel}, \textit{F. L. Wachter}, Mathematische Annalen \textbf{54}, 1901, S. 49, where the entire letter is published on S. 61—69. In Werke VIII, S. 175, only the passages relating to anti-Euclidean geometry are printed.}:

\indent »Recently I sought a general construction of the fundamental body (what the cube is for space of 3 dimensions) for a space of arbitrarily many dimensions. I found that this, \textls[120]{provided that a certain mode of inference is correct}, was connected with the number of right angles about a point in the plane, namely that space would have \(n\) dimensions if the sum of the right angles about a point were \(=2^{n-1}\), and that then the number of \textls[120]{vertices} of the fundamental body in this space of \(n\) dimens[ions] would be given by \(2^n\), the number of boundaries of the first kind of dimension \((n-1)\) for each vertex by \(n\), and the number of these, the bounding bodies of dim[ension] \((n-1)\), for the whole body by \(2n\), the number of boundaries\begingroup\makeatletter\def\@makefnmark{\hbox{\normalfont\@thefnmark}}\makeatother\GaussNewcommand{\thefootnote}{[**)]}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The manuscript reads \textls[120]{contacts}.]}\endgroup\ of the second kind of dim[ension] \((n-2)\) by \(4n\), its volume, if the side is \(L\), by \(L^n\), and its diagonal by \(L\sqrt{n}\). —
\par\vfill\noindent X1.\hfill61
\clearpage\SourceLeaf{489}\ArithmeticHead{482}{L}{GEOMETRY. POSTHUMOUS PAPERS.}
\noindent From another point of view it can be shown that \textls[120]{if it were possible for a straight line to have branches}, it would have infinitely many of them, and \textls[120]{space too infinitely many dimensions}. In a \textls[120]{certain way} one could say that in your geometry too, the anti-Euclidean geometry, space has infinitely many dimensions, which, however, all in turn lie at infinity. Namely, let \(BAC\) be a right angle and \(AD\) the constant for the right-angled asymptotic triangle whose other angle is \(=45^0\); let the right angle \(BAC\) be bisected by \(AD\); then the same construction could be repeated by means of \(DE,EF\) etc. at the points \(D,E,F\) etc., without the line \(AC\) ever being reached, — and this, conceived analogously in space, would give, within the space bounded by three mutually perpendicular planes, solid angles which, bounded at first by 3 planes with an opening of \(45^0\), could be conceived as bounded in succession by just as many bodies of dimension 3, 4, 5 etc. up to \(\infty\).«

\indent The letter from \textsc{Gauss} to \textsc{Grassmann} of 14. December 1844 (see above S. 436) is also to be mentioned in this connection; for in it \textsc{Gauss} says that \textsc{Grassmann}'s tendencies coincided in part with the paths that he himself had now been following for nearly half a century, and he points to the self-review of 1831 mentioned above as evidence of these endeavors. Cf. also, in this connection, the hints in art. 5. of the \textit{Beiträge zur Theorie der algebraischen Gleichungen} of 1849, Werke III, S. 79\footnote{The theory of »continuously connected combinations of quantities« sought by \textsc{Gauss} was founded by \textsc{Riemann} in the habilitation lecture of 10. June 1854, \textsc{Riemann}'s Werke, 2. Aufl., S. 272. In developing the concept of multiply extended quantities, \textsc{Riemann} (loc. cit. S. 273 expressly refers to the publications by \textsc{Gauss} mentioned above in the text.}.

\indent A further, more extensive source is A. \textsc{Ritter} (1826—1908), who studied in Göttingen from Michaelmas 1850 to 1853 and in 1853 received his doctorate under \textsc{Gauss} with a treatise entitled \textit{Ueber das Princip des kleinsten Zwanges}. That the exposition printed under [I.], which forms the seventh section of the dissertation, goes back to suggestions from \textsc{Gauss} would have only the standing of a conjecture if \textsc{Ritter}'s posthumous manuscript papers, kept in the library of the Technical University at Aachen, did not contain a written account of a lecture course on the method of least squares that he attended under \textsc{Gauss} in the winter semester of 1850/51. For the manuscript ends with the note printed under [II.], which, it seems, reproduces the contents of the last two lectures.

\indent Whether \textsc{Ritter} correctly understood \textsc{Gauss}'s thoughts throughout must remain undecided; at any rate, the very passage relating to manifolds of \(n\) dimensions gives an impression that inspires confidence. The treatment of the minimization problem is incomplete in several respects. It suffices here to note that one cannot always find points for which \(n\) of the expressions \(u_1,.\ .\ .,u_m\) vanish while at the same time the other \(m-n\) are positive. For example, for \(n=3\) and \(m=8\), when one is dealing with the interior of an octahedron bounded by eight triangles, four of the expressions \(u_1,.\ .\ .,u_8\) vanish at each of the six vertices. For the rest, cf. the essay »\textsc{Gauss} als Geometer« printed in the second part of this volume.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\endgroup

\clearpage\SourceLeaf{490}\NoSourceHead
\pdfbookmark[1]{Facsimile of the Diary (Notebook)}{en-diary-facsimile-title}
\vspace*{0.26\textheight}
\begin{center}
{\Large\textls[180]{FACSIMILE}\\[5pt]\textls[180]{OF THE DIARY}}\par
\medskip
{\large (NOTEBOOK)}\par
\medskip
BY\par
\medskip
{\Large\textls[180]{C. F. GAUSS}}\par
\medskip
1796 MART. 30 — 1814 JUL. 9
\end{center}
\vfill
\noindent{\footnotesize C F Gauss Werke Volume X1}

\clearpage\SourceLeaf{492}\NoSourceHead
\begingroup\itshape
\begin{center}1796\end{center}
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{The principles on which the division of the circle rests,}\\
\hspace*{2em}\underline{and its geometric divisibility into}\\
\hspace*{2em}\underline{seventeen parts} \&c.\hfill Mart 30\quad Brunsv.

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{For prime numbers, not all}\\
\hspace*{2em}\underline{numbers below them can be quadratic residues,}\\
\hspace*{2em}\underline{as has been established by proof.}
\begin{flushright}Apr. 8.\quad Ibid.\end{flushright}

\noindent\underline{The formulas for the cosines of angles that are}\\
\hspace*{2em}\underline{submultiples of the circumference}\\
\hspace*{2em}\underline{will \rlap{\raisebox{1.1ex}[2ex][0pt]{\scriptsize not}}admit a more general expression except in two periods}
\begin{flushright}Apr. 12.\quad Ibid\end{flushright}

\noindent\makebox[1.2em][l]{\tikz[baseline=-.1ex,x=1ex,y=1ex]{\draw[line width=.45pt] (0,0)--(.45,.55)--(.45,1.15); \draw[line width=.45pt] (.45,.55)--(1.05,.2);}}\underline{Extension of the rule of residues to residues}\\
\hspace*{2em}\underline{and moduli that are not prime.}
\begin{flushright}Apr. 29\quad Gotting.\end{flushright}

\noindent The various ways in which any number can be divided into two primes
\begin{flushright}Mai. 14\quad Gott\end{flushright}

\noindent\makebox[1.2em][l]{\tikz[baseline=-.1ex,x=1ex,y=1ex]{\draw[line width=.45pt] (0,0)--(.45,.55)--(.45,1.15); \draw[line width=.45pt] (.45,.55)--(1.05,.2);}}The coefficients of equations are easily given by\\
\hspace*{2em}sums of powers of the roots\hfill Mai. 23 Gott.

\medskip
\noindent Transformation of the series \(1-2+8-64\,{.}\) into a\\
\hspace*{2em}continued fraction
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.center)]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(2\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(8\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.2,-4.4) {\(12\)};
\draw (6.4,-4.9)--(8.0,-4.9);
\node[inner sep=0] at (7.2,-5.5) {\(1+\)};
\node[inner sep=0] at (9,-5.5) {\(32\)};
\draw (8.2,-6)--(9.8,-6);
\node[inner sep=0] at (9,-6.6) {\(1+\)};
\node[inner sep=0] at (11,-6.6) {\(56\)};
\draw (9.9,-7.1)--(12.1,-7.1);
\node[inner sep=0] at (11,-7.7) {\(1+128\)};
\node[anchor=west,inner sep=0] at (14,-3.8) {Mai. 24 G.};
\end{tikzpicture}
\end{center}
\[
1-1+1.3-1.3.7+1.3.7.15=
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.center)]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(1\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(6\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.4,-4.4) {\(12\)};
\draw (6.3,-4.9)--(8.5,-4.9);
\node[inner sep=0] at (7.4,-5.5) {\(1+28\)};
\node[anchor=east,inner sep=0] at (-2,-3.8) {\& others};
\end{tikzpicture}
\end{center}
\endgroup

\clearpage\SourceLeaf{493}\NoSourceHead
\begingroup\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\GaussNewcommand{\DiaryStet}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);\draw[line width=.6pt,dotted] ([yshift=-.3ex]t.south west)--([yshift=-.3ex]t.south east);}}
\noindent The simple scale in \rlap{\raisebox{1.6ex}[2ex][0pt]{\scriptsize series}}\DiaryStrike{\SourceUncertain{fractions}{functions}} recurring variously\\
\hspace*{2em}is a similar function of the second order of the\\
\hspace*{2em}component scales\hfill 26 Mai.

\medskip
\noindent Comparisons of the infinities in prime numbers \&\\
\hspace*{2em}factors. \DiaryStrike{num.} cont.~--\hfill --\quad 31 M. G.

\medskip
\noindent The scale where the terms of the series are products or even functions\\
\hspace*{2em}whatever of the terms of any number of series\hfill 3 Iun. G.

\medskip
\noindent Formula for the sum of the factors of any\\
\hspace*{2em}composite number \SourceUncertain{f. gener.}{f. genis.} \(\dfrac{a^{n+1}-1}{a-1}\)\,\DiaryStrike{\SourceUncertain{proper}{struck word not readable}}\hfill 5 Iun G.

\medskip
\noindent Sum of the periods, all numbers \DiaryStet{below} the modulus\\
\hspace*{2em}being taken for elements, fact. g\=en \(\SourceUncertain{((n+1)a-na)a^{n-1}}{((x+1)a-x)a^{x-1}}\).\hfill 5 Iun. G

\medskip
\noindent Laws of distribution\quad --\,--\quad ---------\quad --\,--\,--\hfill 19 Iun G

\medskip
\noindent Sums of the factors in \SourceUncertain{the Infinite}{the Infinite} \(=\frac{\pi\pi}{6}\) sum of the Num.\hfill 20 Iun. G.

\medskip
\noindent\underline{\SourceUncertain{I began}{I began} to think about the multipliers connected (in the forms of the divisors}\\
\underline{of qu. forms)}\quad --\,--\hfill 22 Iun G

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{A new proof of the golden theorem} a priori\\
\hspace*{2em}\underline{different by the whole \SourceUncertain{heaven}{heaven}, and one not a little elegant}\hfill 27 Iun.

\medskip
\noindent\underline{Every partition of the number \(a\) into \SourceUncertain{three}{three} \SourceUncertain{\(\square\)}{\(\Delta\)} gives a form}\\
\hspace*{2em}\underline{separable into \SourceUncertain{three}{three} \(\square\).}\hfill 3 Iul

\medskip

\medskip
\noindent\makebox[1.2em][l]{\(\ast\ast\)}\underline{\(\mathrm{E}\;\Upsilon\mathrm{PHKA}\)}\quad\underline{num.}\ \(=\Delta+\Delta+\Delta\).\ --\,--\hfill 10 Iul. Gött

\medskip
\noindent\underline{Euler's determination of the forms in which compo}\\
\underline{site numbers are contained more than once}

\medskip
\noindent Principles of composing the scales of variously recurring series\\
\hspace*{\fill}16 Iul. Gött.

\medskip
\noindent Euler's method for proving the relation between \DiaryStrike{\SourceUncertain{products}{points}}\\
\hspace*{2em}the rectangles under the segments of straight lines intersecting one another in conic \SourceUncertain{sect.}{sect.}\\
\hspace*{2em}applied to \underline{all} curves.\hfill 31 Iul. G.
\endgroup

\clearpage\SourceLeaf{494}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{\(a^{2^n\mp1\,(\SourceUncertain{p}{P})}\equiv1\) to solve always in \SourceUncertain{one's power}{one's power}}.\hfill Aug 3\quad \SourceUncertain{Gött}{Gott}

\medskip
\noindent\underline{I have perceived how the reason of the golden theorem \SourceUncertain{\DiaryStrike{more deeply}}{more deeply, other} more pro}\\
\llap{\smash{\rule[-2.3\baselineskip]{.6pt}{3.1\baselineskip}\hspace{1.5pt}\rule[-2.3\baselineskip]{.6pt}{3.1\baselineskip}}\hspace{.8em}}\underline{foundly \SourceUncertain{ought}{ought} to be scrutinized, and for this I am girding myself}\\
\underline{attempting to go beyond \SourceUncertain{\DiaryStrike{first}}{first, first} quadratic equa}\\
\underline{tions. Discovery of formulas \SourceUncertain{which}{which} can always be divided by \SourceUncertain{\DiaryStrike{pr}}{pr, by} primes:}\\
\underline{\({}^n\!\surd1\) (numerically).}\hfill Aug.\ 13\quad Ibid.

\medskip
\noindent Incidentally \((a+b\surd-1)^{m+n\surd-1}\) expanded\hfill\textemdash.\,14

\medskip
\noindent\underline{The substance of the matter now already understood. It remains that the particu}\hfill\textemdash\ 16. G.\\
\hspace*{6em}\underline{lars be secured}

\medskip
\noindent\underline{\((a^p)\equiv(a)\) mod.\ \(p\). , \(a\) a root of any equation}\\
\hspace*{2em}\underline{however irrational.}\hfill \SourceUncertain{18:}{18.}

\medskip
\noindent If \underline{\(P,Q\) are function\rlap{\raisebox{-1.5ex}[0pt][0pt]{\scriptsize s}} alg.\ of an indeterminate Quantity, inc.}\\
\hspace*{2em}\underline{There is given \(tP+uQ=1\) \DiaryStrike{both} in algebra both spe}\hfill 19 G\\
\makebox[2em][l]{-\,\(\cdot\)}\underline{cious and numerical}.

\medskip
\noindent The powers of the roots of a proposed equation,\\
\hspace*{4em}aggregated, are expressed through the coefficients of the equation by a very\\
\hspace*{4em}simple law. {\footnotesize(with certain other geometr.\ in Exerc.)}\quad.\hfill 21. G

\noindent Summation of the infinite series \(1+\frac{x^n}{1\ldots n}+\frac{x^{2n}}{1\ldots 2n}\) \&c\,\SourceUncertain{/}{)}\hfill eod.

\medskip
\noindent\makebox[1.2em][l]{\(\substack{\ast\\\ast}\)}\underline{With certain minutiae excepted, I have happily reached the goal,}\\
\hspace*{1.2em}\underline{namely\ that if \(p^{n}\equiv1\) (mod \(\pi\)), \(x^\pi-1\) will be composed}\\
\hspace*{1.2em}\underline{of factors not exceeding the degree \(n\) \SourceUncertain{\DiaryStrike{thus}}{thus, and thus} \& hence}\\
\hspace*{1.2em}\underline{the conditional equation will be solvable.}\hfill Sept.\ 2 G:\\
\hspace*{1.2em}whence I have deduced two proofs of the golden theorem.

\medskip
\noindent The number of unequal fractions whose denominators\\
\hspace*{4em}\SourceUncertain{does}{do} not exceed a certain limit, to the number of all fractions whose num.\ or\\
\hspace*{4em}denom.\ are different below the same limit, in the infinite as \(6:\pi\pi\)\hfill Sept.\ 6.

\medskip
\endgroup

\clearpage\SourceLeaf{495}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent An easy method of finding the equation in \(y\) from\hfill Sept. 14\\
\hspace*{2em}the equation in \(x\) if one puts \(x^n+ax^{n-1}+bx^{n-2}\ldotp\,\ldotp\,\ldotp=y\)

\medskip
\noindent to transform fractions whose denominator contains\\
\hspace*{2em}irrational quantities (in whatever way?) into others\\
\hspace*{2em}free of this inconvenience.\hfill Sept. 16

\medskip
\noindent\underline{The coefficients of the auxiliary equation used for elimination}\\
\hspace*{2em}\underline{determined from the roots of the given equation}\hfill same day

\medskip
\noindent A new method by which it will be possible\\
\hspace*{2em}to investigate and perhaps find the general solution of equations\hfill Sept. 17.\\
\hspace*{2em}Namely, transformation of the equation into another whose roots are
\[
\alpha\varrho'+\beta\varrho''+\gamma\varrho'''+\ldotp\,\ldotp\,\ldotp
\quad\text{where}\quad{}^n\!\surd1=\alpha,\beta\ \text{pp.}\quad\&\quad n\ \text{is the number}
\]
\hspace*{2em}denoting the degree of the equation

\medskip
\noindent\underline{It occurred to me to extract the roots of the equation \(x^n-1\) from equations with}\\
\hspace*{2em}\underline{roots in common, with the result that usually only}\\
\hspace*{2em}\underline{equations having\DiaryStrike{ibus} rational coefficients}\\
\hspace*{2em}\underline{need be solved}\hfill Sept. 29 Bruns.

\medskip
\endgroup

\clearpage\SourceLeaf{496}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\underline{The roots of the equation \(x^p-1=0\), multiplied by integers}\\
\hspace*{2em}\underline{and added together, cannot produce}\\
\hspace*{2em}\underline{zero.}\hfill\(\odot\)\quad Oct. 9. Brunsv.

\medskip
\noindent\underline{Some things have presented themselves concerning multipliers}\\
\hspace*{2em}\underline{of equations for eliminating certain terms, and these}\\
\hspace*{2em}\underline{promise great things}\hfill\(\odot\)\quad Oct 16. Bruns.

\medskip
\noindent\underline{the law has been discovered: when it has also been proved,}\\
\hspace*{2em}\underline{we shall have brought the system to perfection}\hfill Oct 18 Brunsv.

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{We have conquered GEGAN}\hfill Oct. 21. Bruns.

\medskip
\noindent an elegant interpolation formula\hfill Nov. 25 G.

\medskip
\noindent I began to transform the expression \(1-\dfrac1{2^\omega}+\dfrac1{3^\omega}\mathpunct{\raisebox{-1.2ex}{.}}\,\cdotp\,\cdotp\,\cdotp\) into a series\\
\hspace*{2em}proceeding in powers of\\
\hspace*{2em}\(\omega\) itself.\hfill Nov. 26. G

\medskip
\noindent Trigonometric formulas expressed by series
\begin{flushright}during Dec.\end{flushright}

\noindent The most general differentiations\hfill Dec. 23.

\medskip
\noindent I undertook to find the quadrature of a parabolic curve.\\
\hspace*{2em}of which any number of points are given\hfill Dec. 26.

\medskip
\noindent I discovered a genuine proof\\
\hspace*{2em}of La Grange's theorem\hfill Dec. 27
\endgroup

\clearpage\SourceLeaf{497}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent The \shortstack[b]{lemniscate\\\DiaryStrike{elastic}} curve depending on
\(\displaystyle\int\frac{dx}{\surd(1-x^4}\Big)\), I began\\
\hspace*{2em}to examine closely\hfill Jan. 8

\medskip
\noindent I independently discovered the reason for Euler's criterion\hfill Jan. 10.

\medskip
\noindent I devised a way to reduce the complete integral \(\displaystyle\int\frac{dx}{{}^n\!\surd(1-x^n)}\)\\
\hspace*{2em}to the quadrature of the circle.\hfill Jan. 12.

\medskip
\noindent\underline{I found an excellent supplement to the construction of polygons.}\\
\hspace*{2em}\underline{Namely, if \(a,b,c,d\) are prime factors}\\
\hspace*{2em}\underline{of the prime number \raisebox{1ex}{\(p\)} diminished by one, then for polygons with \(p\) sides}\\
\hspace*{2em}\underline{nothing else is required except that \(\underline{\underline{1^0}}\) an arbitrary arc be divided into \(a,b,c\)}\\
\hspace*{2em}\underline{\(d\).. parts, and \(2^0\) that polygons with \(a,b,c,d\).. sides}\\
\hspace*{2em}\underline{be constructed.}\hfill Gotting. Januar. 19

\medskip
\noindent\underline{The form \(aa+bb+cc\), as far as divisors}\\
\hspace*{2em}\underline{\(-bc-ac-ab\)}\\
\hspace*{2em}\underline{are concerned, agrees with this one \(aa+3bb\)}\hfill Febr. 6

\medskip
\noindent Extension of the penult. prop. on p. 1. namely
\[
1-a+a^3-a^6+a^{10}\ldotp\,\ldotp\,\ldotp\,\ldotp\ =\qquad\text{Febr. 16}
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[anchor=north west,align=left,inner sep=0] at (-6,-1) {Hence all series\\whose exponents\\form a series\\of the second order\\are easily transformed};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (2,-1.1) {\(a\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1+\)};
\node[inner sep=0] at (4.6,-2.2) {\(a^2-a\)};
\draw (3.2,-2.7)--(6,-2.7);
\node[inner sep=0] at (4.1,-3.3) {\(1+\)};
\node[inner sep=0] at (6.4,-3.3) {\(a^3\)};
\draw (5.4,-3.8)--(8,-3.8);
\node[inner sep=0] at (6.4,-4.4) {\(1+\)};
\node[inner sep=0] at (9.2,-4.4) {\(a^4-a^2\)};
\draw (7.7,-4.9)--(10.7,-4.9);
\node[inner sep=0] at (8.6,-5.5) {\(1+\)};
\node[inner sep=0] at (11,-5.5) {\(a^5\)};
\draw (9.7,-6)--(13.1,-6);
\node[inner sep=0] at (11.4,-6.6) {\(1+\text{\&c.}\)};
\end{tikzpicture}
\end{center}
\endgroup

\clearpage\SourceLeaf{498}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent The integral formulas of the form
\[
\int e^{-t^a}dt\qquad\text{and}\qquad\int\frac{du}{{}^{\beta}\!\surd1+u^\gamma)}
\]
\noindent I undertook to compare with one another.\hfill Mrt 2.

\medskip
\noindent Why \DiaryStrike{several} one arrives at an equation\\
\hspace*{2em}of degree \(nn^{\underline{\underline{ti}}}\) by dividing the lemniscate curve\\
\hspace*{2em}into \(n\) parts\quad.\kern.4em.\kern.4em\raisebox{.25ex}{\rule{.45em}{.3pt}}\kern.4em\raisebox{.25ex}{\rule{.7em}{.3pt}}\hfill Mart. 19

\medskip
\noindent On powers of the integral \(\displaystyle\int\frac{dx}{\surd(1-x^4)}\)\raisebox{1.2ex}{\((0-1)\)} depends
\[
\Sigma\left(\frac{mm+6mn+nn}{(mm+nn)^4}\right)^k
\]

\medskip
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.25pt] (0,-.65)--(.27,1.05);
\draw[line width=.25pt] (.18,-.65)--(.45,1.05);
\draw[line width=.25pt] (.37,-.65)--(.64,.95);
\draw[line width=.7pt] (-.17,.6)--(.8,.53);
\draw[line width=.7pt] (-.17,.32)--(.8,.25);
\draw[line width=.7pt] (-.17,-.12)--(.8,-.13);
}\quad The lemniscate is divided geometrically into five\\
\hspace*{2em}parts\hfill Mrt. 21.
\endgroup

\clearpage\SourceLeaf{499}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\underline{More elegant proofs of the connection}\\
\hspace*{2em}\underline{between the divisors of the form \(\square-a,\ +1.\) and \(-1,\pm2\)}\\
\hspace*{2em}\underline{I found}\hfill Jun 17 Gotting

\medskip
\noindent\underline{The second derivation of the theory of polygons}\\
\hspace*{2em}\underline{I worked out}\hfill Jul. 17 Gotting

\medskip
\noindent\underline{By either method it can be shown}\\
\hspace*{2em}\underline{that only \underline{pure} equations need}\\
\hspace*{2em}\underline{be solved.}

\medskip
\noindent\underline{What we found on Oct. 1. by induction}\\
\hspace*{2em}\underline{we have confirmed by a proof}\hfill Jul. 20.
\endgroup

\clearpage\SourceLeaf{500}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (.10,-.25)--(.32,.85);
\draw[line width=.3pt] (.03,-.65)--(.09,-.45);
\draw[line width=.3pt] (.25,-.7)--(.53,.75);
\draw[line width=.8pt] (-.02,.42) .. controls (.2,.14) .. (.62,.17);
\draw[line width=.8pt] (-.10,-.19) .. controls (.2,-.42) .. (.62,-.39);
}\quad\underline{That several periods of the roots of the equation \(x^n=1\)}\\
\hspace*{2em}\underline{cannot have the same sum is proved}\hfill Jul. 27. Gott
\endgroup

\clearpage\SourceLeaf{501}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.6pt] ([yshift=.1ex]t.west)--([yshift=.1ex]t.east);}}
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.1,-1)--(.45,1.1);
\draw[line width=.3pt] (.12,-1)--(.64,1.12);
\draw[line width=.3pt] (.35,-.95)--(.84,1.05);
\draw[line width=.7pt] (.02,.85)--(.99,.55);
\draw[line width=.7pt] (-.01,.52)--(.96,.24);
\draw[line width=.7pt] (-.06,.2)--(.93,-.08);
}\quad I proved the possibility of the plane.\hfill Jul. 28
\par\noindent\hfill Gotting.

\medskip
\noindent\underline{What I entered on Jul. 27. involves an error: but}\\
\underline{we have now exhausted the matter all the more successfully, since we can prove that no}\\
\underline{period can be a \DiaryStrike{fract} rational number.}\hfill Aug 1

\medskip
\noindent\underline{How. in doubling the number of periods}\\
\hspace*{2em}\underline{one should assign the signs}

\medskip
\noindent\underline{I obtained the number of prime functions}\\
\hspace*{2em}\underline{by the simplest analysis.}\hfill Aug 26

\medskip
\noindent\underline{Proved, and the way to many greater things paved by the intro\={d}.}\\
\hspace*{2em}\underline{of multiple moduli}\hfill Aug. 31.

\medskip
\noindent Aug. 1. \underline{is adapted more generally to arbitrary moduli}
\par\noindent\hfill Sept. 4.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.15,-.9)--(.55,1);
\draw[line width=.3pt] (.13,-1)--(.93,1.12);
\draw[line width=.3pt] (.03,.43)--(.5,-.85);
\draw[line width=.3pt] (.35,.6)--(.8,-.89);
\draw[line width=.7pt] (-.02,.35)--(.91,.3);
\draw[line width=.7pt] (-.12,-.35)--(.96,-.34);
}\quad\underline{I discovered the principles by which the solution of congruences with}\\
\hspace*{2em}\underline{multiple moduli is reduced to congruences with}\\
\hspace*{2em}\underline{a linear modulus}\hfill Sept. 9

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (-.05,-.85)--(.25,.95);
\draw[line width=.4pt] (.24,-1)--(.55,1.1);
\draw[line width=.25pt] (.48,-1.4)--(.72,.85);
\draw[line width=.5pt] (-.02,.6)--(1,.48);
\draw[line width=.8pt] (.22,.12)--(.87,.08);
\draw[line width=.8pt] (.06,-.22)--(1.02,-.37);
}\quad\underline{That equations have imaginary roots}\\
\hspace*{2em}\underline{was proved by a genuine method.}\hfill Bruns. Oct.
\par\noindent\hspace*{3em}Published in a separate dissertation in the month of Aug. 1799:
\endgroup

\clearpage\SourceLeaf{502}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent A new proof of the Pythagorean theorem\hfill Bruns. Oct. 16

\medskip
\noindent Given
\[
l(1+x)=\varphi'x;\qquad l(1+\varphi'x)=\varphi''x;\qquad l(1+\varphi''x)=\varphi'''x
\]
\noindent\&c. one will have \(\displaystyle\varphi^i x={}^3\!\surd\frac1{\frac32 i}\quad+\)\hfill Brunsv. Apr.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (-.08,-.8)--(.27,.88);
\draw[line width=.3pt] (.13,-.85)--(.48,.94);
\draw[line width=.25pt] (.34,-.85)--(.8,1.15);
\draw[line width=.3pt] (.55,-.86)--(1.04,1.15);
\draw[line width=.25pt] (.8,-.75)--(1.3,1.18);
\draw[line width=.6pt] (-.02,.85)--(1.19,.82);
\draw[line width=.7pt] (.05,.53)--(1.3,.52);
\draw[line width=.8pt] (.03,.19)--(1.2,.18);
\draw[line width=.7pt] (-.04,-.13)--(1.26,-.07);
\draw[line width=.8pt] (-.24,-.46)--(1.35,-.44);
}\quad\underline{Classes exist in every order; and hence}\\
\hspace*{2em}\underline{the decomposability of numbers into three squares}\\
\hspace*{2em}\underline{has been reduced to a solid theory}\hfill Brunsv. Apr.

\medskip
\noindent A genuine proof of the composition of forces\\
\hspace*{2em}we obtained\hfill Gotting. Mai.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (.1,-.55)--(.28,.85);
\draw[line width=.25pt] (.4,-.65)--(.62,.82);
\draw[line width=.6pt] (.06,.18)--(.92,-.01);
\draw[line width=.6pt] (-.08,-.26)--(.9,-.48);
}\quad The calculus of probability was defended against La Place
\par\noindent\hfill Gott. Jun 17.
\endgroup

\clearpage\SourceLeaf{503}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent The problem of elimination has been solved in such a way that nothing\\
\hspace*{2em}more can be desired.\hfill Gott. Jun.

\medskip
\noindent Various rather elegant things concerning the attractio\raisebox{-.45ex}{n}\\
\hspace*{2em}of a sphere

\medskip
\[
\begin{aligned}
&1+\frac19\frac{1\,.\,3}{4\,.\,4}+\frac1{81}\frac{1\,.\,3\,.\,5\,.\,7}{4\,.\,4\,.\,8\,.\,8}
+\frac1{729}\frac{1\,.\,3\,.\,5\,.\,7\,.\,9\,.\,11}{4\,.\,4\,.\,8\,.\,8\,.\,12\,.\,12}\ .\,.\,.\,.\ =\\
&\qquad1{,}02220\ .\,.\,.\ =\frac{1{,}3110\ .\,.}{3{,}1415\ .\,.}\surd6
\end{aligned}
\]
\par\noindent\hfill Jul

\medskip
\[
\begin{aligned}
\mathit{Arc.\,sin.\,lem.}\,\mathit{sin}\,\varphi
&=\frac\varpi\pi\varphi\\
&\quad+\left(\frac\varpi\pi-\frac2\varpi\right)\mathit{sin}\,2\varphi\\
&\quad+\biggl(\frac{11}2\frac\varpi\pi-\frac{12}\varpi\quad\mathit{sin}\,4\varphi
\end{aligned}
\]

\medskip
\[
\begin{aligned}
\mathit{sin}^{5}&=0{,}4775031\ .\,.\quad\mathit{sin}\ -\\
&\quad+0{,}03
\end{aligned}
\]
\endgroup

\clearpage\SourceLeaf{504}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.45pt] (0,-.9)..controls(-.2,-.65)and(.05,.3)..(.45,1.5);
\draw[line width=.45pt] (.23,-.65)--(.76,1.65);
\draw[line width=.55pt] (-.1,.65)--(.8,-.18);
\draw[line width=.55pt] (-.1,.28)--(.7,-.48);
}\quad On the lemniscate, we have obtained most elegant results\\
\hspace*{2em}surpassing all expectations, and indeed\\
\hspace*{2em}by methods that open up an entirely\\
\hspace*{2em}new field for us.\hfill Gott. Jul.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.45pt] (.2,-.4)--(.33,.53);
\draw[line width=.5pt] (0,.22)--(.53,-.14);
\draw[line width=.5pt] (0,-.13)--(.46,.24);
}\quad Solution of the ballistic problem\hfill Gott Jul

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.1,-.35)--(.36,.45);\draw[line width=.3pt] (.28,-.38)--(.56,.48);
\draw[line width=.4pt] (0,.2)--(.6,.04);\draw[line width=.4pt] (0,-.03)--(.59,-.16);
}\quad I made the theory of comets more perfect\hfill Gott \shortstack{J\\ul}

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.6pt] (-.05,-.5)--(.39,.75);\draw[line width=.6pt] (.22,-.42)--(.7,.65);
\draw[line width=.8pt] (-.1,.29)--(.85,.02);\draw[line width=.8pt] (-.1,-.02)--(.83,-.18);
}\quad We began to consider higher forms
\par\noindent\hfill Br. Febr. 14
\par\noindent\hfill\raisebox{.2ex}{\scriptsize 1799}

\medskip
\noindent New \underline{exact} formulas for parallax\\
\hspace*{2em}we obtained\quad
\tikz[baseline=.1ex,x=1em,y=1em]{\draw[line width=.5pt] (0,0)..controls(3,.25)and(6,-.45)..(8,.3);}
\quad Br. Apr. 8

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.05,-.5)--(.42,.58);\draw[line width=.3pt] (.2,-.48)--(.68,.62);
\draw[line width=.4pt] (-.06,.16)--(.65,.23);\draw[line width=.4pt] (-.1,-.06)--(.67,-.02);
}\quad The arithmetic-geometric mean\\
\hspace*{2em}between \(1\) and \(\surd2\) we verified to be \(=\frac\pi\varpi\) as far as\\
the eleventh digit, and once this\\
is proved, an entirely new field in analysis\\
will certainly open up\hfill Br. Mai 30.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.4pt] (.07,-.35)--(.34,.5);\draw[line width=.4pt] (.24,-.37)--(.53,.52);
\draw[line width=.6pt] (-.02,.23)--(.62,.08);\draw[line width=.6pt] (-.03,-.01)--(.6,-.13);
}\quad In the principles of Geometry we made\\
\hspace*{2em}outstanding progress\hfill Br. Sept.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.12,-.3)--(.24,.4);\draw[line width=.3pt] (.29,-.32)--(.41,.4);
\draw[line width=.4pt] (.02,.16)--(.58,.12);\draw[line width=.4pt] (.02,-.03)--(.6,-.05);
}\quad Concerning arithmetic-geometric means\\
\hspace*{2em}we discovered many new things.\hfill Br. Novemb.
\endgroup

\clearpage\SourceLeaf{505}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryCancelFive}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.5pt] ([xshift=-.05em,yshift=.65ex]t.south west)--([xshift=.08em,yshift=-.4ex]t.north east);\draw[line width=.5pt] ([xshift=.1em,yshift=-.4ex]t.north west)--([xshift=-.05em,yshift=.1ex]t.south east);}}
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.1,-.4)--(.31,.48);\draw[line width=.3pt] (.3,-.42)--(.51,.46);
\draw[line width=.4pt] (0,.25)--(.65,.17);\draw[line width=.4pt] (0,.03)--(.61,-.02);
}\quad\DiaryCancelFive{Qu} The arithmetic-geometric mean, in the form\\
\hspace*{2em}of a quotient of two transcendental functions,\\
\hspace*{2em}we had long since found to be representable\DiaryCancelFive{m}:\\
\hspace*{2em}we have now discovered that one of these functions. is reducible to\\
\hspace*{2em}integral quantities.\hfill Helmst.
\par\noindent\hfill Dec. 14

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.05,-.6)--(.2,.65);\draw[line width=.3pt] (.17,-.5)--(.43,.68);\draw[line width=.3pt] (.35,-.45)--(.63,.61);
\draw[line width=.6pt] (-.1,.39)--(.82,.31);\draw[line width=.6pt] (-.11,.15)--(.78,.09);\draw[line width=.6pt] (-.1,-.07)--(.77,-.12);
}\quad The arithmetic-geometric mean itself is an integral\\
\hspace*{2em}quantity\quad\tikz[baseline=(t.base)]{
\node[inner sep=0pt] (t) {\strut Prov};
\draw[line width=.4pt] ([xshift=-3em,yshift=-.1ex]t.west)..controls([xshift=-1em,yshift=.1ex]t.west)..([yshift=-.1ex]t.west)--([xshift=2em,yshift=-.1ex]t.east);
}\hfill Dec. 23

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.18,-.5)--(.2,.55);\draw[line width=.3pt] (.36,-.53)--(.42,.6);
\draw[line width=.45pt] (.04,.3)--(.67,.04);\draw[line width=.45pt] (.03,.08)--(.59,-.18);
}\quad In the theory of ternary forms. the reduced forms\\
\hspace*{2em}were successfully determined\hfill 1800. Febr. 13

\medskip
\noindent The series \(a\cos A+a'\cos(A+\varphi)+a''\cos(A+2\varphi)+\text{etc.}\)\\
converges to a limit, if \(a,a',a''\) etc. form a progression\\
converging steadily to \(0\) without change of sign.\\
Proved\hfill Brunov. Apr. 27.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.55pt] (.1,.7)--(-.2,-.5);\draw[line width=.55pt] (.37,.65)--(.07,-.53);\draw[line width=.55pt] (.63,.63)--(.34,-.53);\draw[line width=.55pt] (.89,.64)--(.6,-.83);\draw[line width=.55pt] (1.12,.88)--(.85,-1.03);\draw[line width=.55pt] (1.4,.92)--(1.03,-1.18);
\draw[line width=.6pt] (-.04,.74)--(1.35,.53);\draw[line width=.6pt] (-.2,.41)--(1.52,.49);\draw[line width=.6pt] (-.25,.19)--(1.33,.23);\draw[line width=.6pt] (-.3,-.05)--(1.25,-.03);\draw[line width=.6pt] (-.31,-.27)--(1.17,-.29);\draw[line width=.6pt] (-.35,-.5)--(1.25,-.58);
}\quad The theory of the transcendental quantities
\[
\int\frac{dx}{\surd(1-\alpha xx)(1-\beta xx)}
\]
\noindent we have carried to the utmost generality
\par\noindent\hfill Brunov. Mai. 6

\medskip
\noindent\tikz[baseline=-.4ex,x=.65em,y=.65em]{
\draw[line width=.35pt] (.05,1.05)..controls(-.14,.6)and(.08,-.55)..(.07,-1.56);
\draw[line width=.35pt] (.3,1.82)..controls(.35,.5)and(.24,-.25)..(.3,-1.56);
\draw[line width=.35pt] (.67,2.48)--(.63,1.04)--(.7,-1.56);
\draw[line width=.5pt] (1.02,2.42)--(1.02,1.05)..controls(.86,.2)and(1.15,-.3)..(1.02,-1.82);
\draw[line width=.35pt] (1.51,2.43)--(1.49,1.02)..controls(1.4,.4)and(1.64,-.3)..(1.48,-1.56);
\draw[line width=.35pt] (1.9,2.05)--(1.95,1.08)--(1.88,-1.56);
\draw[line width=.4pt] (2.22,1.93)--(2.28,1.03)..controls(2.2,.3)and(2.37,-.6)..(2.18,-1.8);
\draw[line width=.35pt] (2.53,1.02)..controls(2.43,.4)and(2.55,-.25)..(2.53,-1.56);
\draw[line width=.35pt] (.2,1.78)--(2.62,1.57);\draw[line width=.4pt] (.1,1.09)..controls(.9,1.18)and(1.8,.92)..(2.51,1.06);
\draw[line width=.45pt] (-.14,.43)..controls(.9,.5)and(1.4,.66)..(2.7,.32);\draw[line width=.4pt] (-.01,.15)--(2.67,.02);
\draw[line width=.45pt] (-.15,-.37)..controls(.6,-.23)and(2,-.4)..(3.47,-.39);
\draw[line width=.4pt] (-.12,-.78)..controls(1,-.56)and(1.8,-.75)..(2.61,-.6)..controls(3,-.49)and(3.46,-.7)..(3.58,-.45);
\draw[line width=.4pt] (.17,-1.03)--(2.63,-.96);\draw[line width=.6pt] (.07,-1.56)--(2.56,-1.56)--(2.93,-1.45);
\draw[line width=.35pt] (.05,1.05)..controls(-.35,1.1)and(-.32,.43)..(.25,.43);
\draw[line width=.35pt] (2.2,1.03)..controls(2.7,1.38)and(2.76,.65)..(2.2,.72);
\draw[line width=.35pt] (1.02,1.05)..controls(1.36,.9)and(.92,.22)..(1.17,.16)..controls(1.7,.19)and(1.45,.65)..(1.03,.49);
\draw[line width=.35pt] (.07,-1.05)..controls(.07,-1.5)and(.18,-1.87)..(.47,-1.68)..controls(.83,-1.38)and(.35,-1.26)..(.3,-1.07);
\draw[line width=.35pt] (2.18,-1.3)..controls(2.35,-1.86)and(2.54,-1.58)..(2.51,-1.17)..controls(2.47,-.95)and(2.2,-1.17)..(2.18,-1.3);
}\quad A vast extension of this theory \underline{\underline{Brunov. Mai.}} 22\\
\hspace*{2em}was found, by which all the foregoing,\\
as well as the theory of arithmetic-geometric means, are at the same time most\\
beautifully linked and extended without limit.
\endgroup

\clearpage\SourceLeaf{506}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryCancelSix}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.7pt] ([xshift=-.06em,yshift=.05ex]t.west)..controls([yshift=.25ex]t.center)..([xshift=.08em,yshift=-.08ex]t.east);}}
\noindent\tikz[baseline=-.25ex,x=.85em,y=.85em]{
\draw[line width=.5pt] (.15,-.65)--(.62,1.05);\draw[line width=.4pt] (.34,-.68)--(.86,1.04);\draw[line width=.4pt] (.55,-.7)--(1.03,1.03);\draw[line width=.35pt] (.78,-.65)--(1.25,1.02);\draw[line width=.4pt] (.98,-.65)--(1.36,.82);
\draw[line width=.6pt] (.19,.7)--(1.48,.56);\draw[line width=.5pt] (.13,.42)--(1.34,.33);\draw[line width=.45pt] (.13,.18)--(1.23,.04);\draw[line width=.5pt] (.09,.04)--(1.35,-.14);\draw[line width=.45pt] (.12,-.18)--(1.34,-.28);
\draw[line width=.4pt] (1.62,-.25)--(2.08,1.01);\draw[line width=.35pt] (1.66,-.64)--(2.25,1.2);\draw[line width=.35pt] (1.94,-.69)--(2.4,1.08);\draw[line width=.35pt] (2.05,-.59)--(2.54,1.16);\draw[line width=.4pt] (2.2,-.34)--(2.65,1.2);\draw[line width=.35pt] (2.28,-.23)--(2.74,1.07);
\draw[line width=.45pt] (1.8,.84)--(2.96,.46);\draw[line width=.45pt] (1.82,.5)--(2.94,.25);\draw[line width=.5pt] (1.54,.41)--(2.88,.09);\draw[line width=.6pt] (1.73,.16)--(2.89,-.09);\draw[line width=.45pt] (1.83,.07)--(2.56,-.26);
}\quad The numerator and denominator of the lemniscatic\\
sine (taken in the most general sense) were successfully reduced to\\
integral quantities; at the same time the expansions of all\\
lemniscatic functions that can be conceived\\
into infinite series were derived from genuine principles,\\
a most beautiful discovery indeed and inferior to none of the preceding ones

\medskip
Furthermore, on the same days we discovered the principles according to\\
which arithmetic-geometric series are to be interpolated, so\\
that \DiaryCancelSix{all} the terms in a given progression corresponding to \DiaryCancelSix{term} any\\
rational index can now be exhibited\\
by means of algebraic equations.\hfill Mai. ult. Jun 2. 3.

\medskip
\noindent\tikz[baseline=-.3ex,x=.8em,y=.8em]{
\draw[line width=.35pt] (.02,-.65)--(.61,.65);\draw[line width=.35pt] (.12,-.65)--(.76,.69);\draw[line width=.35pt] (.32,-.6)--(.98,.67);
\draw[line width=.5pt] (.31,.65)--(1.01,-.02);\draw[line width=.45pt] (.19,.35)--(.86,-.3);\draw[line width=.45pt] (.07,.05)--(.72,-.51);
\draw[line width=.35pt] (1.22,-.55)--(1.78,.6);\draw[line width=.35pt] (1.37,-.62)--(1.94,.67);\draw[line width=.35pt] (1.57,-.58)--(2.16,.65);
\draw[line width=.5pt] (1.49,.67)--(2.06,.02);\draw[line width=.45pt] (1.38,.41)--(1.97,-.27);\draw[line width=.45pt] (1.29,.09)--(1.84,-.52);
}\quad Between two given numbers \tikz[baseline=(lo.base)]{
\node[inner sep=0pt,outer sep=0pt] (lo) {\strut two};
\node[inner sep=0pt,outer sep=0pt,anchor=south] (hi) at ([xshift=-.4em,yshift=.4ex]lo.north) {\strut as};
\draw[line width=.5pt] ([xshift=-.03em,yshift=.05ex]lo.west)--([xshift=.12em,yshift=-.05ex]lo.east);
\draw[line width=.3pt] ([yshift=-.22ex]lo.south west)--([yshift=-.1ex]lo.south east);
\draw[line width=.5pt] ([xshift=-.04em,yshift=.1ex]hi.west)..controls([yshift=.3ex]hi.center)..([xshift=.22em,yshift=.06ex]hi.east);
} there are always\\
infinitely many intermediate terms, both arithmetic-geometric and\\
harmonic-geometric, whose mutual connection\\
we have had the good fortune to understand fully.\hfill Junio 3. Brunov.

\medskip
\noindent\tikz[baseline=-.3ex,x=.7em,y=.7em]{
\draw[line width=.3pt] (.02,-.4)--(.7,.7);\draw[line width=.3pt] (.26,-.57)--(.99,.85);
\draw[line width=.45pt] (.27,.67)..controls(.4,.23)and(.62,.12)..(.83,.04);
\draw[line width=.45pt] (.04,.16)..controls(.35,-.1)and(.5,-.12)..(.75,-.15);
\draw[line width=.4pt] (0,-.03)..controls(.25,-.47)and(.48,-.41)..(.7,-.46);
}\quad We have now applied our theory directly to\\
the elliptic transcendents\hfill Junio 5

\medskip
\noindent\tikz[baseline=-.3ex,x=.6em,y=.6em]{
\draw[line width=.35pt] (.12,-.5)--(.62,.62);\draw[line width=.3pt] (.3,-.54)--(.86,.64);
\draw[line width=.4pt] (.37,.55)--(1.04,.35);\draw[line width=.4pt] (.23,.27)--(.89,.11);\draw[line width=.4pt] (.11,-.04)--(.75,-.13);
}\quad The rectification of the ellipse was completed in three\hfill Juni 10\\
different ways.

\medskip
\noindent\tikz[baseline=-.3ex,x=.6em,y=.6em]{
\draw[line width=.5pt] (.24,-.5)--(.3,.79);\draw[line width=.4pt] (.42,-.57)--(.54,.74);\draw[line width=.4pt] (.59,-.7)--(.78,.62);
\draw[line width=.5pt] (0,.45)--(.81,.32);\draw[line width=.5pt] (0,.14)--(.77,.01);\draw[line width=.5pt] (.02,-.18)--(.68,-.22);
}\quad We have found an entirely new numerical-exponential\\
calculus\quad\tikz[baseline=-.3ex,x=1em,y=1ex]{
\draw[line width=.35pt] (0,.15)--(.55,.1);\draw[line width=.6pt] (1.2,.2)--(1.8,.13);\draw[line width=.4pt] (2.5,.22)--(2.82,.14);\draw[line width=.5pt] (3.6,.45)--(3.82,.05);\draw[line width=.45pt] (4.4,.4)--(4.72,.28);
}\hfill Jun 12

\medskip
\noindent We have solved a problem in the calculus of probability concerning continued fractions, previously\\
attempted in vain\hfill Oct. 25
\endgroup

\clearpage\SourceLeaf{507}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryHashSeven}{\tikz[baseline=-.3ex,x=.7em,y=.7em]{\draw[line width=.4pt](.08,-.65)--(.48,.8);\draw[line width=.4pt](.48,-.7)--(.78,.85);\draw[line width=.45pt](-.05,.35)..controls(.4,.4)and(.7,.25)..(1.05,.24);\draw[line width=.45pt](-.08,.02)--(.98,-.11);}}
\noindent\begin{minipage}[t]{.15\linewidth}\vspace{0pt}
\tikz[x=.11em,y=.11em]{
\draw[line width=.4pt] (7,40)..controls(14,50)and(25,55)..(34,55)..controls(48,54)and(56,47)..(56,36)..controls(56,27)and(49,17)..(43,10)..controls(36,3)and(31,0)..(25,0)..controls(12,0)and(6,6)..(3,16)..controls(0,25)and(0,31)..(4,37);
\draw[line width=.4pt] (17,39)..controls(21,37)and(23,32)..(28,28)..controls(33,25)and(37,25)..(42,24);
\draw[line width=.4pt] (18,38)..controls(21,30)and(25,20)..(28,9);
\draw[line width=.45pt] (30,43)..controls(29,34)and(26,26)..(23,19)..controls(21,15)and(19,14)..(18,13);
\draw[line width=.4pt] (32,43)..controls(33,31)and(35,23)..(39,13);
\draw[line width=.4pt] (38,36)--(14,28);
\draw[line width=.4pt] (38,36)..controls(34,28)and(31,18)..(29,9);
\draw[line width=.4pt] (42,23)--(18,13);
\draw[line width=.65pt] (14,25)..controls(22,20)and(30,17)..(38,12);
\draw[line width=.5pt] (16,39)..controls(12,39)and(13,44)..(16,45)..controls(20,46)and(21,40)..(16,39);
\draw[line width=.45pt] (30,43)..controls(26,44)and(29,50)..(32,50)..controls(36,50)and(36,44)..(32,43)--(30,43);
\draw[line width=.45pt] (38,36)..controls(34,37)and(38,42)..(41,42)..controls(45,40)and(42,36)..(38,36);
\draw[line width=.5pt] (42,24)..controls(41,28)and(43,32)..(45,31)..controls(49,29)and(48,23)..(45,22)--(42,23)--(42,24);
\draw[line width=.5pt] (38,12)..controls(36,13)and(38,16)..(41,15)..controls(46,12)and(42,8)..(39,10)--(38,12);
\draw[line width=.55pt] (28,9)..controls(24,9)and(24,3)..(27,2)..controls(32,2)and(33,8)..(29,9)--(28,9);
\draw[line width=.5pt] (18,13)..controls(14,17)and(11,11)..(12,8)..controls(15,5)and(20,10)..(19,13)--(18,13);
\draw[line width=.6pt] (14,28)..controls(10,33)and(5,28)..(5,23)..controls(7,18)and(14,22)..(14,25)--(14,28);
}
\end{minipage}\hfill\begin{minipage}[t]{.82\linewidth}\vspace{0pt}
\noindent Nov. 30, Happy was the day on which\\
it was granted us to determine the number of classes of binary forms\\
by a threefold method, namely 1) by an infinite product
\end{minipage}
\par\noindent 2) by an infinite sum, 3) by a finite sum\\
of cotangents or logarithms of sines. Brun.

\medskip
\noindent\DiaryHashSeven\quad Dec. 3. We discovered a fourth method, the simplest \raisebox{1.15ex}{\small of} all,\\
for negative determinants, derived solely from the number\\
of numbers \(\rho;\rho'\) etc. if \(Ax+\rho,Ax+\rho'\) etc. are\\
linear forms of the divisors of the form \(\Box+D\) \raisebox{.45ex}{.}\hfill Ibid.
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\tikz[baseline=-.25ex,x=.6em,y=.6em]{
\draw[line width=.45pt](.1,-.5)--(.75,.67);\draw[line width=.35pt](.28,-.55)--(.85,.55);\draw[line width=.45pt](.12,.55)--(.83,-.2);\draw[line width=.4pt](0,.25)--(.72,-.42);
}\quad That it is impossible to reduce the division of the circle to equations\\
of lower degree than those our theory suggests has been\\
proved\hfill Brunov. Apr. 6
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\underline{During those same days we showed how to determine the Jewish Passover}\\
\underline{by a new method}\quad (Apr. 1)
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\tikz[baseline=-.25ex,x=.65em,y=.65em]{\draw[line width=.5pt](0,.13)--(.75,.2);\draw[line width=.45pt](.2,-.25)--(.48,.63);\draw[line width=.4pt](.15,.48)--(.64,-.12);}\quad\underline{A fifth method of proving the fundamental theorem}\\
\underline{presented itself with the aid of a most elegant theorem of the theory of the division of the circle}
\par\noindent\hspace*{12em}namely
\[
\begin{array}{r@{\;}cccc@{\;}l|l}
\displaystyle\sum\left.\begin{matrix}\mathit{sin}\\\mathit{cos}\end{matrix}\right\}\frac{nn}{a}P=
&\multicolumn{1}{c|}{\begin{matrix}+\surd a\\+\surd a\end{matrix}}
&\multicolumn{1}{c|}{\begin{matrix}0\\+\surd a\end{matrix}}
&\multicolumn{1}{c|}{\begin{matrix}0\\0\end{matrix}}
&\begin{matrix}+\surd a\\0\end{matrix}&
&\begin{matrix}\text{\itshape substituting for }n\\\text{\itshape all the numbers}\end{matrix}\\[5pt]
\text{\itshape according as }a\equiv&0&1&2&3&(\mathrm{mod.}\ 4)&\text{\itshape from }0\text{\itshape through }a-1
\end{array}
\]
\noindent\hfill Brunsv. Mai. medio
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\DiaryHashSeven\quad\underline{A new, very simple and very expeditious method}\\
\underline{of finding \tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut motion};\draw[line width=.65pt] ([yshift=.1ex]t.west)..controls([yshift=-.1ex]t.center)..([xshift=.08em,yshift=.03ex]t.east);\draw[line width=.4pt] ([xshift=.1em,yshift=-.4ex]t.west)--([xshift=.04em,yshift=-.35ex]t.east);} the elements of the orbits}\\
\underline{of celestial bodies}.\hfill Brunsv. Sept. m

\medskip
\noindent\DiaryHashSeven\quad We took up the theory of the Moon's motion\hfill Aug.
\endgroup

\clearpage\SourceLeaf{508}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryHashEight}{\tikz[baseline=-.3ex,x=.7em,y=.7em]{\draw[line width=.45pt](.05,-.6)--(.5,.75);\draw[line width=.4pt](.35,-.62)--(.75,.76);\draw[line width=.4pt](-.08,.29)--(.97,.12);\draw[line width=.4pt](-.09,.04)--(.91,-.14);}}
\noindent\underline{We derived a great many new formulas}\\
\underline{of the greatest use in theoretical astronomy} .\kern.25em.\hfill 1801 Mense Octobr

\medskip
\noindent\tikz[baseline=-.4ex,x=.65em,y=.65em]{
\draw[line width=.45pt](.45,.83)..controls(-.18,.88)and(-.25,-.7)..(.25,-.72)..controls(.95,-.68)and(1.05,.69)..(.45,.83);
\draw[line width=.5pt](.15,-.45)--(.34,.52);\draw[line width=.5pt](.45,-.5)--(.62,.54);\draw[line width=.55pt](.02,.22)--(.74,.16);\draw[line width=.55pt](0,-.08)--(.68,-.15);
}\quad\underline{The proof of the most beautiful theorem mentioned above under 1801 Mai.,}\\
\underline{which we had been seeking with all our might for 4 years and more,}\\
\underline{we finally completed.\quad Comment}\quad rec. I\hfill 1805. Aug 30.

\medskip
\noindent We further developed the theory of interpolation\hfill 1805
\tikz[baseline=(n.base)]{\node[inner sep=0pt,outer sep=0pt] (n) {\strut Nov};\node[inner sep=0pt,outer sep=0pt,anchor=base west] (br) at ([yshift=.7ex]n.base east) {br};\draw[line width=.35pt] ([xshift=.04em,yshift=-.05ex]n.base east)--([xshift=-.03em,yshift=-.75ex]br.base east);}

\medskip
\noindent\DiaryHashEight\quad\underline{To determine, from two heliocentric positions of a body moving around the Sun,}\\
\underline{its \tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut orbit};\draw[line width=.65pt] ([yshift=.1ex]t.west)..controls([yshift=-.05ex]t.center)..([xshift=.08em,yshift=.04ex]t.east);} elements, we discovered a new method}\\
\underline{of the highest perfection.}\hfill 1806. Januar.

\medskip
\noindent\DiaryHashEight\quad\underline{We raised the method of determining a planet's orbit from three of its geocentric positions}\\
\underline{to the highest degree of perfection}\hfill 1806. Mai.

\medskip
\noindent\DiaryHashEight\quad\underline{A new method of reducing the ellipse and the hyperbola to the parabola}
\par\noindent\hfill 1806 April.

\medskip
\noindent\DiaryHashEight\quad At about the same time we completed the decomposition of the function \(\dfrac{x^p-1}{x-1}\) into\\
four factors.

\medskip
\noindent\DiaryHashEight\quad\underline{A new method of determining a planet's orbit from four of its geocentric positions, of which}\\
\underline{\makebox[\linewidth][l]{the two extreme ones are incomplete\hfill 1807 Jan21}}

\medskip
\noindent\DiaryHashEight\quad The theory of cubic and biquadratic residues was begun\hfill 1807 Febr. 15\\
and further developed and brought to completion febr. 17. It still needs a proof:

\medskip
\noindent\DiaryHashEight\quad A proof of this theory was found by a most elegant method\hfill 1807 febr 22\\
so that it is entirely complete and nothing further is to be desired.\\
Hence simus quadratic residues and nonresidues are admirably elucidated.
\endgroup

\clearpage\SourceLeaf{509}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStarNine}{\tikz[baseline=-.3ex,x=.65em,y=.65em]{\draw[line width=.6pt](.15,-.43)--(.49,.58);\draw[line width=.55pt](-.08,.24)--(.75,-.13);\draw[line width=.65pt](.02,-.22)--(.66,.35);}}
\noindent Theorems that make additions of the greatest\\
value to the preceding theory were established by an elegant proof \(\{\) namely, for\\
which primitive roots one must take \(b\) itself to be positive\\
and for which negative \(aa+27bb=4p;\quad aa+4bb=p\ \}\)\hfill Febr 24

\medskip
\noindent The theory of division \raisebox{.9ex}{\scriptsize into}\kern-.1em\tikz[baseline=-.3ex,x=.3em,y=.65em]{\draw[line width=.4pt](0,-.3)--(.65,.85);}\kern.1em \underline{three} periods (art. 358) was reduced to\\
far simpler principles\hfill 1808. May 10

\medskip
\noindent That the equation \(X-1=0\), which contains all the primitive\\
roots of the equation \(x^n-1=0\), cannot be split into factors\\
with rational coefficients\\
was proved for composite values of \(n\) itself\hfill 1808 Jun. 12

\medskip
\noindent\DiaryStarNine\quad I took up the theory of cubic forms, the solution of the equation\\
\(x^3+ny^3+nnz^3-3nxyz=1\) \hfill Dec. 23

\medskip
\noindent The series relating to arithmetic-geometric means were developed more fully
\par\noindent\hfill 1809 Jun 20

\medskip
\noindent\DiaryStarNine\quad Completed the quintisection for arithmetic-geometric means\hfill 1809 Jun 29
\endgroup

\clearpage\SourceLeaf{510}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent We resume the preceding catalog, again interrupted by adverse fate,
at the beginning of the year 1812. In the month of Nov. 1811 a proof
of the fundamental theorem in the theory of equations
had been brought to completion in purely analytic form; but since nothing
had been preserved on paper, there was a certain part
\tikz[baseline=(m.base)]{
\node[anchor=base west,inner sep=0pt,font=\scriptsize\itshape] (e) at (0,1.4ex) {, an essential one,};
\node[anchor=base west,inner sep=0pt,font=\itshape] (m) at (0,0) {that our memory};
\draw[line width=.4pt] (-.2em,-.6ex) .. controls (-.5em,1ex) and (.2em,1ex) .. (e.south east);
}
had entirely lost. After seeking it for a fairly long interval of time
in vain, we at last successfully rediscovered it 1812 febr. 29

\medskip
\noindent\underline{We have found a wholly new theory of the attraction exerted by an elliptic spheroid on points}\\
\underline{situated outside the solid}
\par\noindent\hfill Seeberg. 1812. Sept. 26

\medskip
\noindent\underline{We have also completed the remaining parts of the same theory by a}\\
\underline{new method of remarkable simplicity}\hfill 1812 Oct. 15 Gott

\medskip
\noindent This is the most subtle of all the things we have ever
accomplished. It is therefore scarcely worthwhile to include among these things
mention of certain simplifications pertaining to the calculation
of parabolic orbits.

\medskip
\noindent A most important observation made by induction, linking the theory of biquadratic residues
with lemniscatic functions most elegantly. For example, if \(a+bi\) is
a prime number with \(a-1+bi\) divisible by \(2+2i\), the number of all solutions
of the congruence \(1=xx+yy+xxyy\ (\mathrm{mod}\ a+bi)\), including \(x=\infty,\ y=\pm i,\)
\(x=\pm i,\ y=\infty\) is \(=(a-1)^2+bb\)
\par\noindent\hfill 1814 Jul 9
\endgroup

\clearpage\SourceLeaf{511}

\clearpage\SourceLeaf{512}\NoSourceHead
\pdfbookmark[1]{Printing of the Diary (Notebook) with Explanatory Notes}{en-diary-printed-title}
\vspace*{.20\textheight}
\begin{center}\Large
PRINTING OF THE DIARY\\[5pt]
(NOTEBOOK)\\[5pt]
WITH EXPLANATORY NOTES.
\end{center}
\vfill\noindent\hfill61\textsuperscript{*}
\clearpage\SourceLeaf{514}\NoSourceHead
\begin{center}\bfseries
PRELIMINARY REMARKS ON THE FIRST PRINTING OF THE DIARY
\end{center}
\noindent in the »\textit{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}«, Beiträge zur Gelehrtengeschichte Göttingens, Berlin 1901; see also Mathematische Annalen \textbf{57}, 1903, S. 1—34\footnote{These \textls[120]{preliminary remarks} are reproduced here with the omission of some passages relevant only to the first printing and with some alterations called for by the present circumstances.}.

\medskip
\indent In the original manuscript, \textsc{Gauss}'s diary-like notes fill 19 small octavo pages in an unassuming booklet that has been handed down in the family since \textsc{Gauss}'s death and was made available to us, through the mediation of Mr. \textsc{Stäckel}, in the summer of 1898 by \textsc{Gauss}'s grandson, Mr. C. \textsc{Gauss} of Hameln, for use in continuing the complete edition of \textsc{Gauss}'s works. Mr. C. \textsc{Gauss} later — while retaining his personal right of ownership — kindly directed that the booklet in question be kept permanently in the \textsc{Gauss} Archive here.

\indent The extraordinary scientific significance of this \textit{diary} or \textit{notebook} (as \textsc{Gauss} himself calls it on one occasion in a letter to \textsc{Olbers}; see Nr. 88 of the printing below) was already emphasized, with a few characteristic passages reproduced, in the second of the reports submitted annually to the Royal Society of Sciences on the progress of the publication of \textsc{Gauss}'s works\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen 1899, Geschäftliche Mitteilungen, Issue 1. (Reprinted in Mathematische Annalen \textbf{53}, 1899, S. 45—48.)}\endgroup, — it is no less apparent in Volume VIII of \textsc{Gauss}'s works, where we were frequently able to refer to the particulars given in the \textit{diary}. According to the general plan adopted by the Royal Society for continuing the complete edition, it is to be published and edited in detail in Volume X of the works. But there is still a long way to go before then, and its end can hardly be foreseen with certainty as yet. I believe, therefore, that I may count on general approval if I publish the \textit{diary} here in advance, in \textls[120]{preliminary form}, as a contribution to the historical commemorative volume planned by the Royal Society of Sciences on the occasion of its 150th anniversary. The definitive treatment in Volume X will thereby lose none of its value, but it will be facilitated by the fact that the material is already being brought to public notice and opened to public discussion.

\indent Two things that give the \textit{diary} incomparable biographical value may well be emphasized here at the outset.

\clearpage\SourceLeaf{515}\ArithmeticHead{486}{L}{DIARY WITH EXPLANATORY NOTES.}
\indent The first is the direct, so to speak personal, insight that we gain, for the decisive years 1796—1800 in particular, into the scientific development of the young \textsc{Gauss}\footnote{\textsc{Gauss} was born on 30. April 1777 and thus was not yet quite 19 years old when he began the \textit{diary} on 30. March 1796.}. There is as yet no trace of the full maturity of scientific judgment or indeed of the dignified reserve that were characteristic of \textsc{Gauss} in later life. Important and unimportant matters alternate; alongside discoveries of the greatest consequence one finds trivialities of the kind a beginner has to overcome; everywhere, however, the personal interest that \textsc{Gauss} takes in his labors and successes comes through with exuberance. And throughout, again and again, the distinctive character of his mathematical genius: to find the results inductively, with the aid of numerical calculations, and then slowly, through the hardest labor, to wrest out the proofs.

\indent The other is the linking together of the individual scientific advances that \textsc{Gauss} achieves, and the precise dating of particular discoveries. To be sure, one cannot suppress the wish that \textsc{Gauss} had proceeded more consistently in making his notes and had not, moreover, so often contented himself with mere hints. Many a question about the origins of \textsc{Gauss}'s later mathematical views and ideas will never be answered even with the aid of the \textit{diary}, and on the other hand many a diary entry will remain permanently unintelligible to us. Nevertheless, the progress that must result from a careful comparison of the individual entries in the \textit{diary} with the surviving items among the posthumous papers is undoubtedly very considerable. In this first publication I have regarded it as my chief task merely to prepare the way in this respect for the time being, and I have gone further in only \textls[120]{one} direction, namely by drawing on the material from the years 1797—1800 that relates to the \textit{theory of elliptic functions}. The principal result of my studies on the subject is found in a remark on Nr. 111 of the \textit{diary}: colleagues in the field must decide how far they are willing to recognize it as established knowledge and to modify the view hitherto accepted accordingly.

\indent As regards, the form of the publication presented below and the remarks added to it, the following particulars may also be given by way of introduction.

\indent First, as regards the notes in the \textit{diary} itself, I have by no means adhered strictly to the outward form of the original in reproducing them. Above all, for the sake of clarity and ease of reference, I have numbered all the entries consecutively. The particulars of place and time were given as uniform a form as possible, and, where it seemed desirable, a word or a syllable (then enclosed in square brackets) was also added here and there to the text. Readily recognizable errors of language were corrected. The formulas were set off and printed in modern form. Before a number of entries \textsc{Gauss} placed certain marks to emphasize their importance; furthermore, a large number of the notes, especially those on number theory, are underlined in red ink in the original; in print both the marks and the underlining were omitted. It seems that the underlining was added only afterward and relates to whether \textsc{Gauss} used the individual note in later work or not.

\indent Next, as regards the remarks added to the individual entries, their main purpose is to enhance the documentary value of the material presented. To this end it seemed desirable above all to point out corresponding dates in earlier publications of \textsc{Gauss}'s works or letters. I owe special thanks to Mr. \textsc{Dedekind} for some explanatory remarks that have been added with his signature to the entries concerned. In addition, I have referred in various places to the handwritten posthumous papers of \textsc{Gauss}, as
\clearpage\SourceLeaf{516}\ArithmeticHead{487}{R}{PRELIMINARY REMARKS ON THE DIARY.}
\noindent they are at present kept in the \textsc{Gauss} Archive here, and in particular, for those entries that relate to elliptic functions in the years 1797—1800, I have printed such items from the posthumous papers as only now acquire their full significance in the light of the \textit{diary}. For the years 1796, 1797, a copy of the textbook by \textsc{Leiste}: \textit{Die Arithmetik und Algebra}, Wolfenbüttel 1790, (114 pag.), interleaved with writing paper, is particularly valuable in this respect; at that time \textsc{Gauss} made a series of entries of the greatest interest on its blank pages (as indeed he was much in the habit of writing notes in the books of his library, as if he wished to make use of every blank leaf that seemed likely to last)\footnote{In what follows, the notes from \textsc{Leiste} are cited by giving in each case the printed page \textls[120]{beside} which they are found in the interleaved copy.}. For the years 1798—1800, besides loose slips that happen to have survived, the chief items to consider are then the so-called \textls[120]{Schedae}, i.e. small notebooks that contain, in no fixed order, numerical calculations and remarks of the most varied kinds, and often also the beginnings of connected expositions; further details on this are given below with the individual entries. —

\indent I still have to express my thanks in several quarters for the many kinds of assistance I received in my work. Mr. \textsc{Brendel} here (the present general editor of the \textsc{Gauss} edition) has given me extensive assistance through his great knowledge of the posthumous papers. I am no less indebted to the editors of Volume VIII of \textsc{Gauss}'s works, Messrs. \textsc{Börsch}, \textsc{Fricke}, and \textsc{Stäckel}, as well as to Messrs. \textsc{Fueter} and \textsc{Sommer} here, for their many remarks and other help. I have already mentioned Mr. \textsc{Dedekind}'s collaboration above; it ultimately extended to almost all parts of the \textit{diary} and has been especially valuable to me.
\par\indent Göttingen, 3. July 1901.
\par\noindent\hfill F. \textsc{Klein}.

\bigskip
\begin{center}\bfseries
PRELIMINARY REMARK ON THE FOLLOWING REPRINT\\
OF THE DIARY.
\end{center}
\indent The discovery of the \textit{diary} by \textsc{Stäckel} and its first publication by \textsc{Klein} mark the beginning of a new phase in \textsc{Gauss} scholarship, which has been revitalized by this material and set on the path of reliable historical investigation. The following edition, prepared by the undersigned, adheres closely to the first, except that the remarks could be increased in number and made more detailed; they have often taken the form of short treatises, especially in the case of entries concerning subjects touched on nowhere else. The individual remarks are signed with the names of their authors; \textsc{Klein}'s name, placed before these names for many of the numbered items, is intended to indicate that the entry in question was explained in the first edition and that the essential content of that explanation has been incorporated into the present remark. Most of the numbered items are now intelligible; the few that have no remarks could not be elucidated.

\indent The reprint of the \textit{diary} in the Works is preceded by a photographic facsimile of this important document, which clearly brings out every detail of the manuscript. We draw particular attention to the marks mentioned in the \textit{Preliminary Remarks} by \textsc{Klein} and to the red underlinings, which are rendered in halftone in the facsimile.
\par\noindent\hfill\textsc{Schlesinger}.
\ClosingRule

\clearpage\SourceLeaf{517}\NoSourceHead
\pdfbookmark[1]{Reprint of the diary with explanatory notes: 1–6}{en-diary-printed-1}
\begin{center}\bfseries
REPRINT OF THE DIARY (NOTEBOOK)\\
WITH EXPLANATORY NOTES.
\end{center}
\begingroup
\GaussNewcommand{\DiaryCeres}{\tikz[baseline=-.1ex,x=1.8ex,y=1.8ex,line width=.06em]{\draw (.05,.65) .. controls (.28,1.13) and (.85,1.03) .. (.8,.55) .. controls (.8,.12) and (.15,.12) .. (.03,.42);\draw (.1,.4)--(.1,-.15);\draw (-.08,.05)--(.34,.05);}}
\GaussNewcommand{\DiaryPallas}{\tikz[baseline=-.1ex,x=1.8ex,y=1.8ex,line width=.06em]{\draw (0,.45)--(.35,1)--(.7,.45)--cycle;\draw (.35,.45)--(.35,-.15);\draw (.12,.1)--(.58,.1);}}
\NumberedItem{1}
\indent The principles on which the division of the circle rests, and its geometric divisibility into seventeen parts etc.
\par\noindent\hfill[1796] Mart. 30.\quad Brunsv[igae]

\medskip\begingroup\small
\indent The same date in Werke I, S. 476 (manuscript remark on art. 365. of the \textit{Disquis. Arithm.}). Cf. the notice, reprinted above on S. 3, in the Intelligenzblatt der allgemeinen Litteraturzeitung Nr. 66 of 1. Juni 1796. For the history of the discovery, cf. the letter reprinted above on S. 121, addressed to \textsc{Gerling} and dated 6. Januar 1819, as well as two passages from letters by W. \textsc{Bolyai}, which are reproduced here from the reprint in the \textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, edited by P. \textsc{Stäckel} and F. \textsc{Schmidt}, Leipzig 1899, S. 144 and 152. On 12. April 1855 \textsc{Bolyai} writes to the Viennese astronomer \textsc{Kreil} »and (in the \textit{Disquis. Arithm.} pag. 662) \(\cos\frac{P}{17}=\ldotp\,\ldotp\,\ldotp\) had been discovered even before 1797, for he told me of it then one evening at my place in Göttingen« and on 13. Juli 1855 to W. \textsc{Sartorius v. Waltershausen}: »\(\ldotp\,\ldotp\,\ldotp\) only once did I observe in him a moderate degree of pleasure, when he gave me as a memento the little tablet on which he had calculated the 17-gon of the \textit{Disquis. Arithm.} p. 662, and [which] I am now sending [to Göttingen] as something of interest«.

\indent On S. 77 of Scheda Af, begun in 1801, \textsc{Gauss} entered the following list of dates important to him:
\begin{center}
\setlength{\fboxsep}{9pt}\fbox{\begin{tabular}{rlll}
1. & Jan. & 1801 & \DiaryCeres\ discovered\\
19. & Febr. & 1803 & \DiaryPallas\ recovered\\
28. & März & 1802 & \DiaryPallas\ discovered\\
30. & März & 1796 & Construction of the 17-gon\\
30. & April & 1777 & \(\ast\)\\
7. & Dec. & 1801 & \DiaryCeres\ recovered
\end{tabular}}
\end{center}
\noindent\centerline{Here \DiaryCeres\ denotes Ceres, \DiaryPallas\ Pallas.}
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup\endgroup

\clearpage\SourceLeaf{518}\ArithmeticHead{489}{R}{1796 MART. 30—1796 APR. 29.}
\NumberedItem{2}
\indent It has been established by proof that the numbers below a prime number cannot all be quadratic residues of that prime.
\par\noindent\hfill[1796] Apr. 8.\quad Ibid. [Brunsvigae]

\medskip\begingroup\small
\indent The date agrees with a manuscript remark by \textsc{Gauss} reproduced in Werke I, S. 475, where the words of art. 130. of the \textit{Disquisitiones arithmeticae} (Werke I, S. 98, 99) »After we have rigorously proved that every prime number of the form \(4n+1\), taken both positively and negatively, is a nonresidue of some smaller prime number \(\ldotp\,\ldotp\,\ldotp\)« are accompanied by the following remark: »we discovered this proof on 1796 Apr. 8.« Following this proposition, \textsc{Gauss} gives in art. 131. of the \textit{Disquisitiones arithmeticae} the first of his six proofs of the law of quadratic reciprocity, concerning which it is further stated in Werke I, S. 475: »The fundamental theorem was discovered by induction in 1795 Martio. The first proof, which is given in this section, was found in 1796 Apr.«. The wording of diary entry Nr. 2 agrees, however, not with the proposition in art. 130. but with the much simpler one in art. 96. of the \textit{Disquisitiones arithmeticae} (Werke I, S. 74). \textsc{Gauss} must therefore either have found the proofs of \textls[120]{both} propositions on 8. April 1796, or there is a slip of the pen in the diary entry and it should read: Prime numbers not of all the numbers below them etc. The latter is to be assumed because the proof that the quadratic residues of a prime number cannot comprise all the numbers below it, indicated in the text of the diary entry, was certainly already known to \textsc{Gauss} when he found the fundamental theorem by induction (März 1795), whereas the proof of the proposition in art. 130. stating that there is at least one prime number \(p'<p=4n+1\) of which \(p\) is a nonresidue was one that, as is reported in Werke II, S. 4 (1808), he was unable to obtain for a whole year (namely März 1795 to April 1796) despite the most strenuous efforts.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{3}
\indent The formulas for the cosines of angles that are submultiples of the circumference will not admit a more general expression except in two periods.
\par\noindent\hfill[1796] Apr. 12.\quad Ibid. [Brunsvigae]

\NumberedItem{4}
\indent Extension of the rule for residues to residues and moduli that are not prime.
\par\noindent\hfill[1796] Apr. 29.\quad Götting[ae]

\medskip\begingroup\small
\indent This note refers to the generalized law of quadratic reciprocity, which \textsc{Gauss} later developed in art. 133. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 101; for the date, cf. the remark on this article, Werke I, S. 476.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup
\par\vfill\noindent\small X 1.\hfill62\hspace*{.43\linewidth}\normalsize

\clearpage\SourceLeaf{519}\ArithmeticHead{490}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{5}
\indent The divisibility of any number into two prime numbers in various ways.
\par\noindent\hfill[1796] Mai. 14.\quad Gött[ingae]

\medskip\begingroup\small
\indent The proposition meant here is evidently that every even number can be represented as the sum of two prime numbers. This empirical proposition is commonly called \textsc{Goldbach}'s, with reference to \textsc{Goldbach}'s and \textsc{Euler}'s letters of 7. and 30. Juni 1742\footnote{See P. H. \textsc{Fuss}, \textit{Correspondance mathématique et physique etc.} I, St. Petersburg 1843, S. 127 and 135.}. This designation apparently goes back to a note in the Nouvelles Annales de Mathématiques \textbf{14}, 1855, S. 117, by the then editor \textsc{Terquem}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{On S. 293 of the same volume there is a \textit{Note sur le théorème de Goldbach} by \textsc{Desboves}.}\endgroup. In the 18th volume (1859) of the same journal, S. 2 of the Bulletin de Bibliographie etc., \textsc{Terquem} remarks, however, that the proposition in question is found on S. 379 of the 3rd edition of E. \textsc{Waring}'s \textit{Meditationes algebraicae}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Third edition, revised and enlarged, Cantabrigiae 1782. The first edition had appeared in 1770.}\endgroup, where one reads: »Every even number consists of two prime numbers and every odd number either is a prime number, or consists of three prime numbers etc.«\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{Cf. also the papers by \textsc{Catalan} and by \textsc{Eneström}, Bulletino di bibliografia e di storia delle scienze matem. e fisiche, pubbl. by B. \textsc{Boncompagni} \textbf{17}, 1884, S. 457, 458.}\endgroup.
\par\noindent\hfill\textsc{Stäckel. Schlesinger.}
\par\endgroup

\NumberedItem{6}
\indent The coefficients of equations are readily given by the power sums of the roots.
\par\noindent\hfill[1796] Mai. 23.\quad Gött[ingae]

\medskip\begingroup\small
\indent For this, as also for Nr. 28 of 21. August 1796, cf. the record from \textsc{Leiste} reprinted above on S. 127, 128.
\par\noindent\hfill\textsc{Klein}.
\par\endgroup

\NumberedItem{7}
\indent Transformation of the series
\[
1-2+8-64\ldotp\,\ldotp\,\ldotp
\]
\noindent into a continued fraction:
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(2\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(8\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.2,-4.4) {\(12\)};
\draw (6.4,-4.9)--(8,-4.9);
\node[inner sep=0] at (7.2,-5.5) {\(1+\)};
\node[inner sep=0] at (9,-5.5) {\(32\)};
\draw (8.2,-6)--(9.8,-6);
\node[inner sep=0] at (9,-6.6) {\(1+\)};
\node[inner sep=0] at (11,-6.6) {\(56\)};
\draw (9.9,-7.1)--(12.1,-7.1);
\node[inner sep=0] at (11,-7.7) {\(1+128\)};
\node[anchor=west,inner sep=0] at (13,-7.7) {\(\ldotp\,\ldotp\,\ldotp\)};
\end{tikzpicture}
\end{center}

\clearpage\SourceLeaf{520}\ArithmeticHead{491}{R}{1796 MAI. 14—1796 MAI. 24.}
\[
1-1+1.3-1.3.7+1.3.7.15+\ldotp\,\ldotp\,\ldotp
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.6,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(1\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(6\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.4,-4.4) {\(12\)};
\draw (6.3,-4.9)--(8.5,-4.9);
\node[inner sep=0] at (7.4,-5.5) {\(1+28\)};
\node[anchor=west,inner sep=0] at (9.3,-5.5) {\(\ldotp\,\ldotp\,\ldotp\)};
\end{tikzpicture}
\end{center}
\noindent and others.
\par\noindent\hfill[1796] Mai. 24.\quad G[ottingae]

\medskip\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\indent In his copy of \textsc{Lambert}'s \textit{Tafeln}, \textsc{Gauss} has the transformation of the divergent series
\begin{equation*}\tag*{(1)}
1-mx+m.\overline{m+n}xx-m.\overline{m+n}.\overline{m+2n}x^3+\text{ etc. to infinity}
\end{equation*}
\noindent into the continued fraction
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.2) {\(1+\)};
\node[inner sep=0] at (2.2,-1.2) {\(mx\)};
\draw (1.2,-1.7)--(3.3,-1.7);
\node[inner sep=0] at (2.2,-2.4) {\(1+\)};
\node[inner sep=0] at (4.5,-2.4) {\(nx\)};
\draw (3.5,-2.9)--(6.2,-2.9);
\node[inner sep=0] at (4.5,-3.6) {\(1+\)};
\node[inner sep=0] at (7.6,-3.6) {\((m+n)x\)};
\draw (5.8,-4.1)--(9.4,-4.1);
\node[inner sep=0] at (7.6,-4.8) {\(1+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\noindent written down, a transformation that \textsc{Euler}, in his treatise \textit{De seriebus divergentibus}, Novi Comment. Acad. Petrop. \textbf{5} (1754/55) 1760, S. 205 (see especially S. 232), was the first, as a generalization of the analogous transformation of the series
\begin{equation*}\tag*{(1a)}
1-1x+1.2x^2-1.2.3x^3+1.2.3.4x^4-\ldotp\,\ldotp\,\ldotp\text{ to infinity}
\end{equation*}
\noindent , to treat\footnote{\textsc{Euler} later returned to that series (1) in a separate treatise, Nova Acta Acad. Petrop. \textbf{2} (1784) 1788, S. 36. The entry by \textsc{Gauss} printed above on S. 382 refers to the »summation« of series (1a) for \(x=1\); cf. the corresponding remark on S. 385. \textsc{Gauss} also gives the transformation of series (1) into the continued fraction in art. 14 of the \textit{Disquisitiones circa seriem}, 1812, Werke III, S. 138, Gl. [86].}. In our diary entry \textsc{Gauss} applies \textsc{Euler}'s idea of transforming a divergent series into a continued fraction to two examples. In both, however, not only the series but also the continued fraction proves to be divergent. We return to the first example in the remark on entry No. 58 of 16. Februar 1797; with regard to the second example, the following is to be noted.

\indent At the place mentioned in \textsc{Gauss}'s copy of \textsc{Lambert}'s tables, one also finds the transformation:
\begin{equation*}\tag*{(2)}
x-axx+abx^3-abcx^4+\text{etc.}
\end{equation*}
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.8,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.5) {\(\dfrac1x\)};
\node[inner sep=0] at (.9,-1.5) {\(+\)};
\node[inner sep=0] at (2.2,-1.5) {\(1\)};
\draw (1.2,-2)--(3.3,-2);
\node[inner sep=0] at (2.2,-3) {\(\dfrac1a\)};
\node[inner sep=0] at (3.1,-3) {\(+\)};
\node[inner sep=0] at (4.7,-3) {\(1\)};
\draw (3.7,-3.5)--(7.7,-3.5);
\node[inner sep=0] at (5.2,-4.7) {\(\dfrac{a}{b-a}\dfrac1x\)};
\node[inner sep=0] at (7.5,-4.7) {\(+\)};
\node[inner sep=0] at (9.2,-4.7) {\(1\)};
\draw (8.2,-5.2)--(12.8,-5.2);
\node[inner sep=0] at (10,-6.4) {\(\dfrac{(b-a)^2}{ab(c-b)}\)};
\node[inner sep=0] at (12.5,-6.4) {\(+\)};
\node[inner sep=0] at (14.3,-6.4) {\(1\)};
\draw (13.3,-6.9)--(18.5,-6.9);
\node[inner sep=0] at (17,-9.1) {\(\dfrac{ab(c-b)^2\dfrac1x}{(b-a)\{cd(b-a)-bc(c-a)+ab(c-b)\}}\)};
\node[anchor=west,inner sep=0] at (28,-9.1) {\(+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\par\vfill\noindent\hfill62\textsuperscript{*}
\par\endgroup

\clearpage\SourceLeaf{521}\ArithmeticHead{492}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\noindent With the aid of this formula one can for
\[
a=2^1-1,\quad b=2^2-1,\quad c=2^3-1,\quad\ldotp\,\ldotp\,\ldotp
\]
\noindent compute the example in our diary entry. If one sets in general
\begin{equation*}\tag*{(3)}
c_0x-c_1x^2+c_2x^3-c_3x^4+\ldotp\,\ldotp\,\ldotp\text{ to infinity}
\end{equation*}
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.north)]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.6) {\(\dfrac{a_1}{x}\)};
\node[inner sep=0] at (1,-1.6) {\(+\)};
\node[inner sep=0] at (2.5,-1.6) {\(1\)};
\draw (1.5,-2.1)--(3.5,-2.1);
\node[inner sep=0] at (2.5,-2.9) {\(a_2+\)};
\node[inner sep=0] at (4.7,-2.9) {\(1\)};
\draw (3.7,-3.4)--(5.8,-3.4);
\node[inner sep=0] at (4.7,-4.5) {\(\dfrac{a_3}{x}\)};
\node[inner sep=0] at (5.8,-4.5) {\(+\)};
\node[inner sep=0] at (7.7,-4.5) {\(1\)};
\draw (6.7,-5)--(10,-5);
\node[inner sep=0] at (8.4,-5.8) {\(a_4+\text{etc.}\)};
\end{tikzpicture}
\qquad
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.north)]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(b_0\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.6) {\(\dfrac1x\)};
\node[inner sep=0] at (1,-1.6) {\(+\)};
\node[inner sep=0] at (2.5,-1.6) {\(b_1\)};
\draw (1.5,-2.1)--(3.6,-2.1);
\node[inner sep=0] at (2.5,-2.9) {\(1+\)};
\node[inner sep=0] at (4.7,-2.9) {\(b_2\)};
\draw (3.7,-3.4)--(5.8,-3.4);
\node[inner sep=0] at (4.7,-4.5) {\(\dfrac1x\)};
\node[inner sep=0] at (5.8,-4.5) {\(+\)};
\node[inner sep=0] at (7.3,-4.5) {\(b_3\)};
\draw (6.3,-5)--(8.5,-5);
\node[inner sep=0] at (7.3,-5.8) {\(1+\)};
\node[inner sep=0] at (9.7,-5.8) {\(b_4\)};
\draw (8.6,-6.3)--(12,-6.3);
\node[inner sep=0] at (10.3,-7.4) {\(\dfrac1x+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\noindent then one has
\begin{equation*}\tag*{(4)}
b_0=c_0=\frac1{a_1},\quad b_1=\frac1{a_1a_2},\quad b_2=\frac1{a_2a_3},\quad\ldotp\,\ldotp\,\ldotp,\quad b_m=\frac1{a_ma_{m+1}},\quad\ldotp\,\ldotp\,\ldotp
\end{equation*}
\noindent and to determine the \(a_2,a_3,\ldotp\,\ldotp\,\ldotp\) one uses the well-known formulas\footnote{See, e.g., T.-J. \textsc{Stieltjes}, \textit{Recherches sur les fractions continues}, Annales de la Faculté des Sciences de Toulouse \textbf{8}, 1894, treatise J., S. 26.}
\begin{equation*}\tag*{(5)}
a_{2n}=\frac{A_n^2}{B_nB_{n-1}},\quad a_{2n+1}=\frac{B_n^2}{A_nA_{n+1}}\qquad(n=1,2,3,\ldotp\,\ldotp\,\ldotp),
\end{equation*}
\noindent where each of \(A_0,B_0\) is equal to 1 and for \(n\geqq1\) the determinant representations
\begin{equation*}\tag*{(6)}
A_n=|c_{i+k-2}|,\quad B_n=|c_{i+k-1}|\qquad(i,k=1,2,\ldotp\,\ldotp\,\ldotp,n)
\end{equation*}
\noindent hold. For \textsc{Gauss}'s example, i.e., for
\begin{equation*}\tag*{(7)}
c_0=1,\quad c_k=1(2-1)(2^2-1)\ldotp\,\ldotp\,\ldotp(2^k-1)\qquad(k=1,2,3,\ldotp\,\ldotp\,\ldotp)
\end{equation*}
\noindent one finds\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{The computation of the determinants \(A_n,B_n\) is simplest if one notes that for the determinants
\[
(\nu,n)=|c_{\nu+i+k-2}|\qquad(i,k=1,2,\ldotp\,\ldotp\,\ldotp,n)
\]
the recurrence formula
\[
(\nu,n)=c_\nu.c_{n-1}\,2^{(n-1)\nu+\frac12n(n-1)}(\nu+1,n-1)
\]
holds, from which at once
\[
\begin{aligned}
(\nu,n)={}&c_\nu c_{\nu+1}\ldotp\,\ldotp\,\ldotp c_{\nu+n-1}c_{n-1}c_{n-2}\ldotp\,\ldotp\,\ldotp c_1\,.
\\[-2pt]&2^{\frac12n(n-1)(n+\nu-1)-\frac16(n-2)(n-1)n}
\end{aligned}
\]
is obtained. One then has
\[
A_n=(0,n),\quad B_n=(1,n).
\]
}\endgroup\ the values
\begin{equation*}\tag*{(8)}
a_{2n}=\frac1{2^n-1},\quad a_{2n+1}=\frac1{2^n}\qquad(n=1,2,3,\ldotp\,\ldotp\,\ldotp),
\end{equation*}
\noindent thus in agreement with the values given by \textsc{Gauss}:
\[
b_0=1,\quad b_1=1,\quad b_2=2,\quad b_3=6,\quad b_4=12,\quad b_5=28
\]
\noindent and in general
\[
b_{2n}=2^{2n}-2^n,\quad b_{2n+1}=2^n(2^{n+1}-1).
\]
\par\endgroup

\clearpage\SourceLeaf{522}\ArithmeticHead{493}{R}{1796 MAI. 24—1796 MAI. 31.}
\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\noindent From the convergence of the series formed with the values (8), \(\displaystyle\sum_{k=1}^{\infty}a_k\), there follows, according to M. A. \textsc{Stern}\footnote{See \textsc{Stern}, \textit{Über die Kennzeichen der Convergenz eines Kettenbruchs}, \textsc{Crelle}'s Journal für Mathem. \textbf{37}, 1848, S. 255, especially S. 260.}, the \textls[120]{divergence} of the continued fraction formed with these very values, for every value of \(z=\dfrac1x\). For \(z=1\) \textsc{Gauss}'s example is obtained. Since the \(a_k\) are positive, the theory of \textsc{Stieltjes}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{See loc. cit. S. 36 ff.}\endgroup is applicable to the divergent continued fraction.
\par\noindent\hfill\textsc{Schlesinger}.
\par\endgroup

\NumberedItem{8}
\indent That the simple scale in variously recurrent series is a similar second-order function of the component scales.
\par\noindent\hfill[1796] 26. Mai.

\medskip\begingroup\small
\indent If \(G(x)\) denotes a polynomial in \(x\) of degree \((n-1)\) or lower and one expands
\[
\frac{G(x)}{1-a_1x-a_2x^2-\ldotp\,\ldotp\,\ldotp-a_nx^n}
\]
\noindent into the infinite series \(s_0+s_1x+s_2x^2+\ldotp\,\ldotp\,\ldotp\), then
\[
s_{n+t}=a_1s_{n+t-1}+a_2s_{n+t-2}+\ldotp\,\ldotp\,\ldotp+a_ns_t\qquad(t=0,1,2,\ldotp\,\ldotp\,\ldotp).
\]
\noindent A. \textsc{de Moivre} (\textit{Miscellanea analytica de seriebus et quadraturis}, Londini 1730, S. 27, see also the earlier Philosophical Transactions, London 1722, S. 162) calls such a series \textls[120]{recurrent} and designates the numbers \(a_1,a_2,\ldotp\,\ldotp\,\ldotp,a_n\) as the \textls[120]{index} or \textls[120]{scale of relation}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Cf. also chapters IV, XIII and XVII of \textsc{Euler}'s \textit{Introductio in analysin infinitorum} I, Lausannae 1748, where \textsc{Moivre} is cited and the term scale is used, as well as the same author's \textit{Institutiones calculi differentialis} I, 1755, § 46, L. Euleri Opera omnia, ser. I, vol. 10, S. 45.}\endgroup. Both here and in entries Nr. 10 and Nr. 20, which concern the same subject, \textsc{Gauss} apparently conceives of the denominator as decomposed into factors and of the \textls[120]{simple} scale belonging to the denominator as \textls[120]{composed} of the scales belonging to the factors. Here in Nr. 8, where a function of the second degree is mentioned, he presumably has in mind the decomposition of the denominator into two factors, whereas Nr. 20 might refer to the case of three or more factors. The decomposition of the denominator into a product of factors of the first degree and the expansion of the reciprocals of these factors into geometric series occur in art. 1. of the \textit{Theoria interpolationis methodo nova tractata} (Werke III, S. 265), published from the posthumous papers. An example of a recurrent series for \(n=2,\ a_1=\frac12,\ a_2=-\frac12\) is found in art. 4. of the posthumous fragment \textit{Grundbegriffe der Lehre von den Reihen} (above S. 393).
\par\noindent\hfill\textsc{Klein. Loewy.}
\par\endgroup

\NumberedItem{9}
\indent Comparisons of the infinities cont[ained] in prime numbers and factors.
\par\noindent\hfill[1796] 31. Mai.\quad G[ottingae]

\medskip\begingroup\small
\indent This entry and Nr. 13 of 19 June 1796 presumably refer to the entries in \textsc{Schulze}'s \textit{Tafeln}, which are printed above on S. 11, 12 and are dated May 1796.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\clearpage\SourceLeaf{523}\ArithmeticHead{494}{L}{DIARY WITH EXPLANATIONS.}
\NumberedItem{10}
\indent Scale when the terms of a series are products or even arbitrary functions of the terms of any number of series.
\par\noindent\hfill[1796] 3. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Cf. the remark on Nr. 8.
\par\endgroup

\NumberedItem{11}
\indent Formula for the sum of the factors of any composite number:
\[
\text{gener[al] p[roduct]}\ \frac{a^{n+1}-1}{a-1}.
\]
\par\noindent\hfill[1796] 5. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent This note states the theorem that if a number \(N\), decomposed into prime powers, equals \(\Pi a^n\), then the sum of the divisors of \(N\) has the product (product)
\[
\Pi\frac{a^{n+1}-1}{a-1}
\]
\noindent as its representation.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\NumberedItem{12}
\indent Sum of the periods, with all numbers below the modulus taken as elements:
\[
\text{gen[eral] prod[uct]}\ ((n+1)a-na)a^{n-1}
\]
\par\noindent\hfill[1796] 5. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent The term period certainly has the same meaning here as in the \textit{Disquisitiones arithmeticae} art. 46, Werke I, S. 39. If \(N\) is relatively prime to \(p\) and \(d\) is the exponent to which \(N\) belongs modulo \(p\) or, more generally, one for which
\[
N^d\equiv1\ (\mathrm{mod.}\,p)
\]
\noindent holds, \textsc{Gauss} there calls the powers
\[
1,\ N,\ N^2,\ \ldotp\,\ldotp\,\ldotp,\ N^{d-1}
\]
\noindent or their residues modulo \(p\) a period. The phrase »with all numbers below the modulus taken as elements« shows that in our entry the modulus \(p\) is understood to be a prime number. Now for the \textls[120]{sum} of all these periods, even if their individual terms are replaced by the residues modulo \(p\), there is no expression resembling the indicated product. If by \textls[120]{period} one understood only the number of its terms, then the sum of the periods, since \(\varphi(d)\) numbers belong to the exponent \(d\), would be the sum over all divisors \(d\) of \(p-1\), \(\sum d.\varphi(d)\), for which, if one decomposes into prime factors
\[
p-1=\Pi a^n
\]
\endgroup
\clearpage\SourceLeaf{524}\ArithmeticHead{495}{R}{1796 IUN. 3.—1796 IUN. 20.}
\begingroup\small
\noindent is assumed, the expression
\[
\Pi\frac{a^{2n+1}+1}{a+1}
\]
\noindent is obtained. If one considers only the distinct periods, the result is (see the preceding Nr. 11)
\[
\sum d=\Pi\frac{a^{n+1}-1}{a-1};
\]
\noindent neither agrees. If, however, one takes the term \textls[120]{sum} in the sense of \textls[120]{totality} or \textls[120]{number}, our note would state nothing other than the theorem (\textit{Disquis. arithm.} art. 39., Werke I, S. 31)
\[
\sum\varphi(d)=p-1=\Pi a^n,
\]
\noindent which, if \textsc{Gauss}'s formula is written correctly, would agree with it; but the form given to the factor of the product would then be very peculiar.

\indent Probably, however, there is a slip of the pen here, and the factor is meant to read
\[
((n+1)a-n)a^{n-1}
\]
\noindent For if, for all residues modulo \(p\) or, what amounts to the same thing, for all exponents \(k=1,2,\ldotp\,\ldotp\,\ldotp,p-1\), and for a primitive root \(g\) of \(p\), one forms the powers
\[
1,\ g^k,\ g^{2k},\ \ldotp\,\ldotp\,\ldotp,\ g^{(p-2)k},
\]
\noindent then for each of the \(\varphi(d)\) values of \(k\) that are relatively prime to the divisor \(d\) of \(p-1\), a period of \(d\) terms occurs \(\delta=\dfrac{p-1}{d}\) times, and one thus obtains a \textls[120]{sum} — in the sense of totality or number — of
\[
\sum_{d\delta=p-1}\varphi(d).\delta
\]
\noindent periods. But here
\[
\begin{aligned}
\sum_{d\delta=p-1}\varphi(d).\delta
&=(p-1)\Pi\left(1+\frac{a-1}{a}+\frac{a(a-1)}{a^2}+\ldotp\,\ldotp\,\ldotp+\frac{a^{n-1}(a-1)}{a^n}\right)\\
&=\Pi a^n.\Pi\left(1+n\frac{a-1}{a}\right)\\
&=\Pi((n+1)a-n)a^{n-1}.
\end{aligned}
\]
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\NumberedItem{13}
\indent Laws of distribution.
\par\noindent\hfill[1796] 19. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Cf. the remark on Nr. 9.
\par\endgroup

\NumberedItem{14}
\indent Sums of factors at infinity \(=\dfrac{\pi\pi}{6}.\)Su[m] of Num[bers].
\par\noindent\hfill[1796] 20. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Cf. note Nr. 31 of 6 September 1796 and the entry from the \textit{Exercitationes Mathematicae} printed above on S. 14, as well as the associated remarks above on S. 17, 18.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{525}\ArithmeticHead{496}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{15}
\indent I began to think about connected multipliers (in forms of divisors of qu[adratic] form[s]).
\par\noindent\hfill[1796] 22. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent Cf. Werke I, S. 476, where, for the heading of the fifth section of the \textit{Disquisitiones arithmeticae}, »de formis aequationibusque indeterminatis secundi gradus«, the following is noted: From Iun. 22. 1796 onward. As to the terms »Connected multipliers« and »Form of divisors«, cf. the note printed above on S. 80, where the first sentence speaks of \textls[120]{forms of divisors}, art. 1. of \textls[120]{linked} multipliers, and art. 4. of \textls[120]{connected} multipliers; cf. also the accompanying remarks on S. 83.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{16}
\indent A new proof of the golden theorem, entirely different from the previous one, and not a little elegant.
\par\noindent\hfill[1796] 27. Iun.

\medskip\begingroup\small
\indent Cf. Werke I, S. 476, remark on art. 262. of the \textit{Disquisitiones arithmeticae}, where, however, in agreement with \textsc{Gauss}'s own note in his personal copy of the \textit{Disquisitiones arithmeticae}, the date given for the discovery of this second proof of the law of quadratic reciprocity is 1796, Juli 27. But the sequence of numbers 15, 16, 17 of the \textit{diary} shows that Juli is a slip of the pen. For the designation of the law of reciprocity of quadratic residues as »golden theorem«, cf. article 17 of the essay »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 44, 45.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{17}
\indent Every partition of the number \(a\) into three \(\square\) gives a form decomposable into three \(\square\).
\par\noindent\hfill[1796] 3. Iul.

\medskip\begingroup\small
\indent For this number and the following Nr. 18, cf. the note from the \textsc{Leiste} printed above on S. 78, and also article 12 of the essay »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 29, 30. By the sign \(\square\) one is to understand a square number or the square of a linear form, respectively, and by \textls[120]{Form} undoubtedly a \textls[120]{binary} quadratic form; thus this note already points to the general results presented in art. 280. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 318.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\clearpage\SourceLeaf{526}\ArithmeticHead{497}{R}{1796 IUN. 22.—1796 IUL.}
\par\medskip\Needspace{4\baselineskip}\begin{center}[18.\footnotemark]\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Between notes No. 17 and No. 18 the manuscript contains another entry, which \textsc{Gauss} crossed out and which is therefore difficult to read (cf. the facsimile). It reads as follows:]
\begin{center}[17a.]\end{center}
\indent The sum of three squares in continued proportion can never be a prime number: we know a striking example, and it seems fitting. Let us be confident.
\par\noindent\hfill[1796] 9. Iul.
\par\medskip\indent If the three squares of integers \(x^2,y^2,z^2\) are in continued proportion, then
\[
x:y:z=1:\frac{m}{n}:\frac{m^2}{n^2}.
\]
\noindent Thus the sum of the three squares is the reducible form
\[
m^4+m^2n^2+n^4=(m^2+mn+n^2)(m^2-mn+n^2),
\]
\noindent which \textls[120]{in general} does not represent a prime number. Perhaps, for \textsc{Gauss} at first, the possibility
\[
m^2+mn+n^2=p,\quad m^2-mn+n^2=1
\]
\noindent went unnoticed; it arises for \(m=n=1,\ p=3\). In the »striking example« an integer other than one had probably been taken for \(m\) or \(n\).
\par\noindent\hfill\textsc{Bachmann.}}
\endgroup
\indent {EUREKA!} num[ber]\(=\triangle+\triangle+\triangle\).
\par\noindent\hfill[1796] 10. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent Cf. the remark on No. 17; what is meant to be expressed is that every number can be represented as the sum of three triangular numbers.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{19}
\indent Eulerian determination of the forms in which composite numbers are contained more than once.
\par\noindent\hfill[1796 Iul.\quad Gottingae]

\medskip\begingroup\small
\indent The reference here is in any case to the methods that \textsc{Euler} gave for deciding the question whether a given number of the form \(4n+1\) is a prime number or not; see §§ 40—43 of the paper \textit{De numeris, qui sunt aggregata duorum quadratorum}, Novi Comm. Acad. Petropol. \textbf{4} (1752/53) 1758, S. 3—40, especially S. 29 ff.\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{L. Euleri Opera omnia, series I, vol. 2, S 295. Cf. also the paper \textit{Quomodo numeri praemagni sint explorandi, utrum sint primi nec ne}, Novi Comm. Acad. Petrop. \textbf{13} (1768) 1769, S. 67—88, Opera omnia, ser. I, vol. 3, S. 112.}\endgroup\ and \textit{Extrait d’une lettre de M. Fuss à M. Béguelin}, Nouv. Mémoires de l’Académie de Berlin (1776) 1779, S. 340—346\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{L. Euleri Opera omnia, ser. I, vol. 3, S. 421; this note is a detailed report on the contents of the paper published only after \textsc{Euler}'s death and issued in 1801, \textit{De formulis speciei \(mxx+nyy\) ad numeros primos explorandos idoneis, earumque mirabilibus proprietatibus}, Nova Acta Acad. Petrop. \textbf{12} (1794) 1801, S. 22—46, which \textsc{Gauss} therefore cannot have known in July 1796.}\endgroup. In \textsc{Leiste} calculations carried out by these methods are found in several places; thus, for example, at S. 48 one reads:
\par\endgroup
\par\smallskip\noindent\small X 1.\hfill 63\normalsize

\clearpage\SourceLeaf{527}\ArithmeticHead{498}{L}{DIARY WITH EXPLANATIONS.}
\begingroup\small
\indent To decompose 283009 into two squares
\[
4225+528^2,
\]
\noindent therefore a prime number.
\par\noindent\hfill\textsc{Stäckel. Schlesinger.}
\par\endgroup

\NumberedItem{20}
\indent Principles for constructing the scales of relation for variously recurrent series.
\par\noindent\hfill[1796] 16. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent Cf. the remark on No. 8. That \textsc{Gauss} was still working on recurrent series in the following month is shown by the entry dated 28. August 1796, art. [3.] of the \textit{Exercitationes mathem.}, above S. 139.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{21}
\indent Eulerian method for proving, in conic sections, the relation between the rectangles contained by the segments of straight lines intersecting one another, applied to all curves[\footnotemark].
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The manuscript reads \textls[120]{applied}.]}\endgroup
\par\noindent\hfill[1796] 31. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent \textsc{Euler} gives, in the \textit{Introductio in analysin infinitorum}, Lausannae 1748, II, § 92, 93, a simple proof of the theorem already recognized in essence by \textsc{Apollonius} (Book 3, § 17, 19, 22): If through a point \(O\) two straight lines are drawn that meet a conic section at the points \(A,\ B\) and \(A',\ B'\), then, provided only that the straight lines retain their directions, the ratio of the products \(OA.OB\) and \(OA'.OB'\) has the same value for all positions of \(O\). That the proof can be extended to curves of higher order did not escape \textsc{Euler}'s notice; in a later passage of the \textit{Introductio} he set this out in detail for curves of the third order and then says (§ 247): And a similar property will hold for curves of the fourth, fifth, and higher orders.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{22}
\indent \(a^{2^n\mp1\,(p)}\equiv1\) is always within one's power to solve.
\par\noindent\hfill[1796] Aug. 3.\quad Gott[ingae]

\medskip\begingroup\small
\indent This entry presumably means that \textsc{Gauss}, when \(p\) is a prime number of the form \(2^n\mp1\), was able to decompose the function \(x^p-1\) into its irreducible polynomial factors with respect to a prime modulus. Cf. \textit{Analysis Residuorum}, Werke II, S. 229 and S. 199—211; on S. 209 the case \(p=31=2^5-1\) modulo 331 is treated.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{528}\ArithmeticHead{499}{R}{1796 IUL.—1796 AUG. 18.}
\NumberedItem{23}
\indent I have seen how the rationale of the golden theorem ought to be investigated more deeply, and I am setting about this, having attempted to go beyond quadratic equations. Discovery of formulas that can always be divided by primes: \({}^{n}\!\surd1\) (numerically).
\par\noindent\hfill[1796] Aug. 13.\quad Ibid. [Gottingae]

\medskip\begingroup\small
\indent See Werke II, S. 230. The expressions meant are \(x^\pi-1\), for which \(p^n\equiv1\ (\mathrm{mod.}\,\pi)\). — In the last sentence of the text the manuscript has the \textls[120]{masculine which} instead of the \textls[120]{feminine which}.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{24}
\indent In passing, \((a+b\sqrt{-1})^{m+n\sqrt{-1}}\) was expanded.
\par\noindent\hfill[1796 Aug.] 14.

\medskip\begingroup\small
\indent On S. 111 of \textsc{Leiste} there is a note: »\textit{Canon quantitatum imaginariarum exponentialium}« with expressions for \(a^{\surd-1}\) and \((a+b\surd-1)^{n\surd-1}\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{25}
\indent The substance of the matter is now understood. It remains to establish the details.
\par\noindent\hfill[1796 Aug.] 16.\quad G[ottingae]

\medskip\begingroup\small
\indent Since this note, like entries 22, 23, 26, 27, is underlined in red in the manuscript (in halftone in the reproduction), it probably refers to one of the arithmetical subjects treated in the entries mentioned, whereas Nr. 24 is only a remark made incidentally (in passing).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{26}
\indent \((a^p)\equiv(a)\ \mathrm{mod.}\,p,\ a\) a root of any equation, however irrational.
\par\noindent\hfill[1796 Aug.] 18.\quad [Gottingae]

\medskip\begingroup\small
\indent This is the theorem which, in art. 350. of the \textit{Analysis Residuorum}, Werke II, S. 224, in the form
\[
(P,\rho^\tau)\equiv P\ (\mathrm{mod.}\,\tau)
\]
\noindent is stated. Thus here \((a)\) denotes a polynomial function of \(x\) that vanishes for \(x=a\), and correspondingly \((a^p)\) the function whose roots are the \(p\)-th powers of the roots of the first function; \(p\) a prime.
\par\noindent\hfill\textsc{Dedekind. Bachmann.}
\par\endgroup
\par\smallskip\noindent\hfill 63\textsuperscript{*}

\clearpage\SourceLeaf{529}\ArithmeticHead{500}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{27}
\indent If \(P,Q\) are unk[nown] alg[ebraic] functions of an indeterminate quantity. One has:
\[
tP+uQ=1
\]
\noindent in both symbolic and numerical algebra.
\par\noindent\hfill[1796 Aug.] 19.\quad G[ottingae]

\medskip\begingroup\small
\indent For numerical algebra (number theory), see \textit{Analysis Residuorum}, art. 335., Werke II, S. 215, and for symbolic or literal algebra (calculation with letters), \textit{Demonstratio nova etc.}, 1816, art. 2., Werke III, S. 35.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{28}
\indent The power sums of the roots of a given equation are expressed in terms of the coefficients of the equation by a very simple rule (together with certain other geom[etric] matters in Exerc[itationibus]).
\par\noindent\hfill[1796 Aug.] 21.\quad G[ottingae]

\medskip\begingroup\small
\indent Cf. the remark on Nr. 6, above S. 490. The art. [2.] of the Leiste note cited there (above S. 128) shows that this concerns the \textls[120]{explicit} representation of the power sums of the roots in terms of the coefficients of an algebraic equation. For \(n=1,2,3,4\) these formulas are found in \textsc{Albert Girard}'s \textit{Invention nouvelle en l’Algèbre}, Amsterdam 1629 (new edition Leyden 1884), while the general representation with the rule of formation found by \textsc{Gauss} is given by \textsc{Waring} in the \textit{Miscellanea analytica de aequationibus algebraicis etc.}, Cambridge 1762\footnote{On this, cf. L. \textsc{Saalschütz}, Bibliotheca mathematica (3) \textbf{9}, 1908, S. 65.}. In \textsc{Euler}'s \textit{Introductio in analysin infinitorum}, Lausannae 1748, Book I, § 166, S. 128, one finds only \textsc{Newton}'s formulas, which give not an independent but only a recursive representation of the power sums. In the paper \textit{Observationes circa radices aequationum}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Novi Comm. Acad. Petrop. \textbf{15} (1770) 1771, S. 51.}\endgroup\ \textsc{Euler} too attempted to derive an independent representation of the power sums, but he did not arrive at so clear a rule of formation as that found in \textsc{Waring} and \textsc{Gauss}. How little known \textsc{Waring}'s representation had remained is apparent, among other things, from the fact that it is not mentioned in \textsc{Klügel}'s \textit{Mathematischem Wörterbuch} I, Leipzig 1803, where on S. 467 and 507 (incorrectly numbered as 495) \textsc{Newton}'s formulas and \textsc{Girard}'s explicit formulas are discussed. The explicit representation of the coefficients of the equation in terms of the power sums that is given in art. [1.] of the Leiste note (above S. 127) is also found in \textsc{Waring}, loc. cit., and in fact \textsc{Waring} gives the general formulas for an arbitrary \(n\), whereas \textsc{Gauss} confines himself to the first four coefficients.

\indent The \textit{Exercitationes Mathematicae} mentioned in our diary entry, which are printed above on S. 138, do in fact bear, for artt. [1.], [2.], the same date, 21. August 1796.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\clearpage\SourceLeaf{530}\ArithmeticHead{501}{R}{1796 AUG. 19—1796 SEPT. 2.}
\NumberedItem{29}
\indent Summation of the infinite series
\[
1+\frac{x^n}{1\ldotp\,\ldotp\,\ldotp n}+\frac{x^{2n}}{1\ldotp\,\ldotp\,\ldotp2n}\ \text{etc.}
\]
\noindent\hfill on the same [day, 1796 Aug. 21.]

\medskip\begingroup\small
\indent The series satisfies the differential equation
\[
\frac{d^n u}{dx^n}=u
\]
\noindent with the initial conditions that for \(x=0,\ u=1\) and the first \(n-1\) derivatives are equal to zero. From this one obtains
\[
\sum_{\nu=0}^{\infty}\frac{x^{\nu n}}{(\nu n)!}=\frac1n\sum_{\kappa=1}^{n}e^{x\left(\cos\frac{2\kappa\pi}{n}+i\sin\frac{2\kappa\pi}{n}\right)};
\]
\noindent cf. the remark on art. [3.] of the \textit{Exercitationes mathematicae}, above S. 143, 144. There is an extensive literature on functions of this kind, which \textsc{Hoene-Wronski} (\textit{Philosophie des Mathématiques}, Paris 1811) called \textls[120]{sines} or \textls[120]{cosines of higher order}; it is compiled in S. \textsc{Günther}, \textit{Die Lehre von den . . . Hyperbelfunktionen}, Halle 1881, and in K. \textsc{Wallner}, program of the K. Realschule Rothenburg o. T. 1913.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\par\medskip\Needspace{4\baselineskip}\begin{center}[30].\end{center}
\indent Apart from certain details, I have successfully attained my goal, nam[ely] that if
\[
p^n\equiv1\ (\mathrm{mod}\,\pi),
\]
\noindent \(x^\pi-1\) will be composed of factors of degree not exceeding \(n\) \textls[120]{and hence the conditional equation will be solvable}; from this I derived two proof[s] of the golden theor[em].
\par\noindent\hfill[1796] Sept. 2.\quad G[ottingae]

\medskip\begingroup\small
\indent See \textit{Analysis Residuorum} art. 360., Werke II, S. 230, and the diary entries Nr. 23 of 13. August 1796 and Nr. 68 of 21. Juli 1797. The \textls[120]{conditional equation} is presumably the same one that \textsc{Gauss} elsewhere called the \textls[120]{auxiliary equation}, cf. \textit{Analysis Residuorum} artt. 365. and 366., Werke II, S. 233, 234, where the two proofs of the »golden theorem« are found. By the \textls[120]{detail excepted} are meant the difficulties mentioned at the end of art. 363., Werke II, S. 232, which are not noted as resolved until diary entry Nr. 68.
\par\noindent\hfill\textsc{Dedekind. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{531}\ArithmeticHead{502}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{31}
\indent The numbers of unequal fractions whose denominators do not exceed a certain limit to the number of all fractions whose num[erators] or denom[inators] are different below the same limit, at infinity, as \(6:\pi\pi\).
\par\noindent\hfill[1796] Sept. 6.

\medskip\begingroup\small
\indent Cf. the remark on Nr. 14, above S. 495.
\par\endgroup

\NumberedItem{32}
\indent If \(\displaystyle\int\frac{dx}{\surd(1-x^3)}\) is se[t] as \(\Pi:x=z\) and \(x=\Phi:z\), then one will have
\[
\begin{aligned}
\Phi:z={}&z-\frac18z^4+\frac1{112}z^7-\frac1{1792}z^{10}+\frac3{1792.52}z^{13}\\
&-\frac{3.185}{1792.52.14.15.16}z^{16}\ \ldotp\,\ldotp\,\ldotp
\end{aligned}
\]
\noindent\hfill[1796] Sept. 9.

\medskip\begingroup\small
\indent Cf. art. [5.] of the \textit{Exercitationes mathematicae}, above S. 140, and the corresponding note on S. 144. In the numerator of the coefficient of \(z^{16}\), instead of 185 one must read 165\footnote{For the coefficient of \(z^{16}\) is, cf. S. 140, last line
\[
-\frac{1.3.3.5.5.9.9.11.11.15}{1.2.3.4.5.6.7.8.9.10.11.12.13.14.15}\mathpunct{\raisebox{.5ex}{\normalfont .}}
\]
}. The integral considered here also occurs in the Leiste note printed above on S. 152. In the note printed in Werke VIII, S. 93, which dates from 1800, \textsc{Gauss} investigates the inversion of the integral \(\displaystyle\int\frac{dx}{\sqrt{1+x^3}}\). Cf. also the following entry Nr. 33.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{33}
\indent If
\[
\Phi:\int\frac{dx}{\surd(1-x^n)}=x
\]
\noindent then one will have:
\[
\Phi:z=z-\frac{1.z^n}{2.n+1}A+\frac{n-1.z^n}{4.2n+1}B-\frac{nn-n-1.[z^n]}{2.n+1.3n+1}C\ \ldotp\,\ldotp\,\ldotp
\]
\noindent\hfill[1796] Sept. 14.

\medskip\begingroup\small
\indent Here (cf. the remark on art. [5.] of the \textit{Exercitationes mathematicae}, above S. 144) \(A\) denotes the first term of the series, thus \(z\), \(B\) the second, thus \(+\frac{1.z^n}{2(n+1)}.z\), \(C\) the third, thus \(\frac{(n-1)z^n}{4(2n+1)}.\frac{1.z^n}{2(n+1)}.z\), etc. This notation is traced back to \textsc{Newton}. For \(n=3\) one obtains the expressions considered in the preceding entry.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{532}\ArithmeticHead{503}{R}{1796 SEPT. 6—1796 SEPT. 17.}
\NumberedItem{34}
\indent A convenient method for finding the eq[uation] in \(y\) from the eq[uation] in \(x\), if one sets:
\[
x^n+ax^{n-1}+bx^{n-2}\ \ldotp\,\ldotp\,\ldotp=y.
\]
\noindent\hfill[1796 Sept. 16.]

\medskip\begingroup\small
\indent \textsc{Gauss} probably has the so-called \textsc{Tschirnhausen} transformation in mind: From an equation \(x^m+Ax^{m-1}+Bx^{m-2}+\ldotp\,\ldotp\,\ldotp+M=0\) the transformed equation in \(y\) is to be derived when \(y=x^n+ax^{n-1}+bx^{n-2}+\ldotp\,\ldotp\,\ldotp\). By the \textls[120]{convenient method} for finding the equation in \(y\) might then be meant the method using power sums, which is set out for the special case \(y=x^\tau\) in art. 348. of the \textit{Analysis Residuorum}, Werke II, S. 223, as the \textls[120]{First solution}. One would thus have a direct connection with note Nr. 28 of 21. August 1796.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{35}
\indent To transform fractions whose denominator contains irrational quantities (in whatever way?) into others free from this inconvenience.
\par\noindent\hfill[1796] Sept. 16.

\medskip\begingroup\small
\indent This presumably concerns the transformation of a fractional rational function of a root of an algebraic equation into a polynomial function of that root. \textsc{Gauss} treats in detail the »principles of such a transformation, since they are not found in books on algebra« in art. 11. of the \textit{Methodus nova integralium valores per approximationem inveniendi} (Werke III, S. 177). The possibility of such a transformation is also pointed out as early as art. 360. III of the \textit{Disquisitiones arithmeticae} (Werke I, S. 453).
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{36}
\indent Coefficients of the auxiliary eq[uation] used for elimination determined from the roots of the given eq[uation].
\par\noindent\hfill on the same [day, 1796 Sept. 16.]

\medskip\begingroup\small
\indent This entry is presumably connected with the investigations on elimination mentioned in entry Nr. 89 of the \textit{diary}, dated June 1798.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{37}
\indent A new method by which one will be able to investigate and perhaps find the general solution of equations. Nam[ely], let the eq[uation] be transf[ormed] into another, whose
\clearpage\SourceLeaf{533}\ArithmeticHead{504}{L}{DIARY WITH EXPLANATORY NOTES.}
\noindent roots are
\[
\alpha\rho'+\beta\rho''+\gamma\rho'''+\ldotp\,\ldotp\,\ldotp,
\]
\noindent where
\[
{}^{n}\!\surd1=\alpha,\ \beta,\ \gamma\ \text{etc.}
\]
\noindent and \(n\) is the number denoting the degree of the equation.
\par\noindent\hfill[1796] Sept. 17.

\medskip\begingroup\small
\indent This entry shows that \textsc{Gauss} used the so-called \textsc{Lagrange} resolvent\footnote{See \textsc{Lagrange}, \textit{Réflexions sur la résolution algébrique des équations}, Nouveaux Mémoires de l’Académie, year 1770, Berlin 1772, S. 134 and \textit{Suite des réflexions etc.}, ibid., year 1771, Berlin 1773, S. 138, especially S. 163 of the \textit{Suite}, Oeuvres III, S. 331. A German translation of both parts of this paper is to be found in \textit{Leonh. Eulers Einleitung in die Analysis des Unendlichen}, . . . translated and furnished with . . . additions by J. A. Chr. \textsc{Michelsen}, Book 3: \textit{Die Theorie der Gleichungen aus den Schriften der Hrn. Euler und de la Grange}, Berlin 1791, S. 271 ff.; the second part begins on S. 378. \textsc{Gauss} was familiar with \textsc{Michelsen}'s \textit{third book} by April 1797 at the latest, since he cites it in the paper \textit{Neuer Beweis des Lagrangeschen Lehrsatzes} (Werke VIII, S. 76), which, in about April 1797 (namely two and a half years before 8. October 1799, see the letter to \textsc{Hindenburg} of that day, above S. 429), he had \textsc{Kaestner} send to \textsc{Hindenburg}; cf. also diary note Nr. 49 of 27. December 1796. The paper by \textsc{Lagrange}, \textit{Réflexions sur la résolution etc.}, mentioned here is the one \textsc{Pfaff} has in mind in the letter printed above on S. 101, when on S. 104, lines 5, 4 v. u., he speaks of »the earlier paper by \textsc{La Grange}, which, as is well known, has also been translated into German by \textsc{Michelsen}«.}\ to investigate the algebraic solvability of the general algebraic equation and at that time still entertained the possibility of actually finding the solution in this way. That \textsc{Gauss} devoted much attention to this question is evident from a passage in the unpublished part of \textls[120]{Chapter Six} of the \textit{Analysis Residuorum}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{On this manuscript (Ea 9, Box 40), one should consult the remarks that R. \textsc{Dedekind} added to the printing of two sections, Werke II, S. 240, and article 2 of P. \textsc{Bachmann}'s paper »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 6; accordingly, Chapter 6 of the \textit{Analysis Residuorum} was presumably written before 20. July 1797.}\endgroup\ where in art. 262. one reads:
\par\endgroup

\indent After the repeated labors of the most illustrious geometers, no hope seems to remain that the general solution of equations is possible (i. e. reduction to pure equations\textsuperscript{\(\dagger\))}). Yet it is most remarkable that all the equations to which the solution of the equation \(x^n=1\) leads can be solved, or reduced to pure equations of the same degree . . . .
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}
\par\indent \(\dagger\)) We too have devoted much effort to this matter; and we are all but certain of the impossibility. Perhaps on another occasion we shall make public the thoughts that we have developed in this area and that may perhaps lead to a rigorous proof of this impossibility.

\clearpage\SourceLeaf{534}\ArithmeticHead{505}{R}{1796 SEPT. 17.—1796 OCTOB. 1.}
\begingroup\small
\indent This passage also shows that \textsc{Gauss} had come, as early as 1797, to the conviction that the general algebraic equation was not solvable by extraction of roots; he expressed this conviction publicly only later, in art. 9. of the \textit{inaugural dissertation} (1799, Werke III, S. 17) and in art. 359. of the \textit{Disquisitiones arithmeticae} (1801, Werke I, S. 449).

\indent The application of the \textsc{Lagrange} resolvent to the cyclotomic equation (see \textit{Disquisitiones arithmeticae} art. 360., Werke I, S. 450) is first indicated in diary notes Nr. 65 and Nr. 66 of July 1797.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{38}
\indent It occurred to me to obtain the roots of the eq[uation] \(x^n-1\ [=0]\) from eq[uations] having common roots, so that in most cases only equations with rational coefficients need be solved.
\par\noindent\hfill[1796] Sept. 29. Bruns[vigae\textsuperscript{*)}]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Between 17 and 29 September 1796, \textsc{Gauss} seems to have departed from Göttingen for Braunschweig. Diary entries No. 4 to No. 37 would then have been written in Göttingen; a different ink also comes into use at No. 38.]}\endgroup

\medskip\begingroup\small
\indent Here \textsc{Gauss} probably has in mind the reduction of the solution of the equation \(x^n=1\) to
\[
x^{a^\alpha}=1,\quad x^{{a'}^{\alpha'}}=1,\quad x^{{a''}^{\alpha''}}=1,\quad\ldotp\,\ldotp\,\ldotp
\]
\noindent when \(n=a^\alpha.{a'}^{\alpha'}.{a''}^{\alpha''}\ \ldotp\,\ldotp\,\ldotp\) and \(a,a',a'',\ldotp\,\ldotp\,\ldotp\) all denote distinct prime numbers, cf. \textit{Disquisitiones arithmeticae}, art. 336. (Werke I, S. 413) and art. 366. (Werke I, S. 463); here the further reduction of equations whose degree is a prime power to equations of prime degree is also discussed, but this requires knowledge of the solutions of \(x^\alpha=1,\ x^{\alpha'}=1,\ x^{\alpha''}=1,\ldotp\,\ldotp\,\ldotp\), and hence the introduction of irrationalities. Cf. also the first paragraph of art. [2.] of the posthumous fragment \textit{Über die Unzerlegbarkeit der Kreisteilungsgleichung}, above, S. 118\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Gauss}'s statement above, S. 118, line 7 v. u., that the numbers \(\beta,\beta',\ldotp\,\ldotp\,\ldotp\) are divisors of
\[
a^{\alpha-1}(a-1),\ {a'}^{\alpha'-1}(a'-1),\ \ldotp\,\ldotp\,\ldotp
\]
is not correct; rather, the only possibilities for \(\beta\) are the \(a^{\alpha-1}(a-1)\) numbers that are less than \(a^\alpha\) and relatively prime to \(a^\alpha\), and similarly for \(\beta',\beta'',\ldotp\,\ldotp\,\ldotp\).}\endgroup, and especially art. 238. of the 6th chapter, dating from 1797, of the \textit{Analysis Residuorum}, Werke II, S. 199.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{39}
\indent The equation of the third degree is as follows:
\[
x^3+xx-nx+\frac{nn-3n-1-mp}{3}=0,
\]
\noindent where \(3n+1=p\) and \(m\) is the number of cub[ic] resid[ues] following others like themselves. Hence it follows that if \(n=3k\), then \(m+1=3l\); if \(n=3k\pm1\), then \(m=3l\).
\par\vfill\noindent\textsc{X1.}\hfill64
\clearpage\SourceLeaf{535}\ArithmeticHead{506}{L}{DIARY WITH EXPLANATORY NOTES.}
\indent Or
\[
z^3-3pz+pp-8p-9pm=0.
\]
\noindent In this [way]\(m\) is completely determined, and \(m+1\) is always \(\square+3\square\).
\par\noindent\hfill[1796] Octob. 1. Bruns[vigae]

\medskip\begingroup\small
\indent Here \(m\) denotes the number of solutions of the congruence
\[
1+g^{3t}\equiv g^{3z}\ (\operatorname{mod.}p),
\]
\noindent thus the same quantity that is denoted in art. 358. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 445, by \((\mathfrak K,\mathfrak K)=a-1\)\footnote{The quantities denoted there by \(n,m\) are called \(p,n\) in our diary entry.}. If one further sets, retaining the symbols used there, \(k,a,b,c,\ k=2a-b-c\), then
\[
m=\frac{k+n}{3}-1.
\]
\noindent The first of the above equations then takes the form
\[
x^3+x^2-nx-\tfrac19(kp+n)=0
\]
\noindent and is transformed into the second equation by the substitution \(z=3x+1\). Moreover, since according to art. 358. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 447, equation II,
\[
m+1=\frac{k+n}{3}=a^2+b^2+c^2-ab-ac-bc
\]
\noindent it follows that
\[
\begin{aligned}
4(m+1)&=(2a-b-c)^2+3(b-c)^2,\\
&=(2b-a-c)^2+3(a-c)^2\\
&=(2c-a-b)^2+3(b-c)^2.
\end{aligned}
\]
\noindent Since, according to Werke I, S. 447, equation I, \(a+b+c=n\) and the sum is therefore even, one of the numbers \(a,b,c\), say \(a\), is even, as are the sum and the difference of the other two, \(b\pm c\), so that
\[
m+1=\left(a-\frac{b+c}{2}\right)^2+3\left(\frac{b-c}{2}\right)^2.
\]
\noindent \textsc{Gauss} also wrote the second equation in his copy of \textsc{Lambert}'s \textit{Tabellen}, S. 223, namely in the form
\[
z^3-3pz-p(9a-(p+1))\ [=0]
\]
\noindent with the statement
\[
4p=3NN+(9a-p-1)^2;
\]
\noindent here \(p,a\) have the meaning given above and, as is clear from the last seven lines of S. 447, Werke I, one is to take \(N=3(b-c)\). Examples can be found in the Leiste entry printed above, S. 111. Cf. also diary entry No. 67 of 20 July 1797, and article 15 of \textsc{Bachmann}'s paper, Werke X2, S. 39.

\indent In the text, instead of \textls[120]{following}, one should probably read \textls[120]{of those following}.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{536}\ArithmeticHead{507}{R}{1796 OCTOB. 1.—1796 OCT. 21.}
\NumberedItem{40}
\indent For the equation
\[
x^p-1=0
\]
\noindent the roots, multiplied by integers and added together, cannot produce zero.
\par\noindent\hfill[1796] \(\odot\) Oct. 9. Brunsv[igae]

\medskip\begingroup\small
\indent If \(p\) is a prime number, then the assertion that the primitive roots of \(x^p-1=0\), when multiplied by integers, cannot give zero as their sum expresses the irreducibility of the cyclotomic equation; see art. 341. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 417. For a composite exponent, one should compare diary entry No. 136 of 12 June 1808.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{41}
\indent Some ideas have presented themselves concerning multipliers of equations for eliminating certain terms; they promise great things.
\par\noindent\hfill[1796] \(\odot\) Oct. 16. Bruns[vigae]

\medskip\begingroup\small
\indent By multipliers \textsc{Gauss} probably means transformations here, possibly \textsc{Tschirnhausen} transformations, and thus ones of the form considered in No. 34. One would then have to take the present entry as referring to the elimination of certain coefficients of an equation by \textsc{Tschirnhausen} transformations. The phrase »promise great things« seems to indicate that the question of the solvability of the general equation by radicals was the aim of these investigations, and the two following entries, Nos. 42, 43, which cannot be interpreted on their own, may announce progress along the path taken here. The red underlining in the manuscript would then have to be taken as referring to the publications in the \textit{Dissertation} and in the \textit{Disquisitiones arithmeticae} mentioned in the remark on No. 37.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{42}
\indent The law has been discovered: when it has also been demon[stra]ted, we shall have brought the system to perfection.
\par\noindent\hfill[1796] Oct. 18. Brunsv[igae]

\NumberedItem{43}
\indent We have conquered GEGAN.
\par\noindent\hfill[1796] Oct. 21, Bruns[vigae]
\par\vfill\noindent\hfill64\textsuperscript{*}

\clearpage\SourceLeaf{537}\ArithmeticHead{508}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{44}
\indent An elegant interpolation formula.
\par\noindent\hfill[1796] Nov. 25. G[ottingae]

\medskip\begingroup\small
\indent \textsc{Gauss} may have meant here the so-called \textsc{Lagrange} interpolation formula. It is found in \textsc{Lagrange}'s \textit{Leçons élémentaires sur les mathématiques} (Oeuvres de \textsc{Lagrange} VII, S. 286), which, according to the information in the Oeuvres, first appeared in the two editions of the Séances des Écoles normales, an III (1794—1795), and were then reprinted in the Journal de l’École Polytechnique, volume 2 (1812). Incidentally, \textsc{Waring} had already arrived at this formula before then. (Cf. A. \textsc{von Braunmühl}, Bibliotheca mathematica (3) 2, 1904, S. 95 and 96). In \textsc{Gauss}'s work the formula in question appears in the treatise \textit{Theoria interpolationis methodo nova tractata} (Werke III, S. 273), published from his posthumous papers, the first draft of which, according to \textsc{Schering} (ibid., S. 328), seems to date from 1805. The interpolation formula also plays a fundamental role in the paper \textit{Über Interpolation} by J. F. \textsc{Encke} (Berliner Astronomisches Jahrbuch, 1830, Ges. math. u. astron. Abhandlungen, Berlin 1888, S. 4), which grew out of the lectures he attended under \textsc{Gauss} in 1812; finally, it is found in art. 7. of the treatise \textit{Methodus nova integralium valores per approximationem inveniendi} (1814, Werke III, S. 172).
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{45}
\indent I began work on the expression
\[
1-\frac1{2^\omega}+\frac1{3^\omega}\ \cdotp\,\cdotp\,\cdotp
\]
\noindent to transform it into a series proceeding in powers of \(\omega\) itself.
\par\noindent\hfill[1796] Nov. 26. G[ottingae]

\medskip\begingroup\small
\indent The series considered here by \textsc{Gauss} was studied by \textsc{Euler} in the paper, Histoire de l’Académie Berlin, 17 (1761) 1768, Mémoires, S. 83 (cf. E. \textsc{Landau}, Bibliotheca mathem. (3) 7, S. 69). That this series converges absolutely only when the real part of \(\omega\), \(\Re(\omega)\), is greater than one, that it can further be transformed, as our diary entry indicates, into an ordinary power series in \(\omega\), and that this power series is then convergent everywhere follows from \textsc{Riemann}'s treatise, Monatsberichte der Berliner Akademie 1859, S. 671, Werke, 2. Aufl. 1892, S. 145. According to more recent investigations, the original series is conditionally convergent for \(0<\Re(\omega)\leqq1\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{46}
\indent Trigonometric formulas expressed by series.
\par\noindent\hfill[1796] during Dec.

\NumberedItem{47}
\indent The most general differentiations.
\par\noindent\hfill[1796] Dec. 23.

\medskip\begingroup\small
\indent This in any case concerns differentiation with an index that is not a positive integer.
\par\endgroup
\clearpage\SourceLeaf{538}\ArithmeticHead{509}{R}{1796 NOV. 25—1797 IAN. 7.}
\begingroup\small
\noindent Attempts relating to such generalizations are already found in various letters by \textsc{Leibniz}\footnote{A compilation of the relevant passages from the letters is given by C. W. \textsc{Borchardt} in \textsc{Boncompagni}'s Bulletino di bibliografia 2, 1869, S. 277, Ges. Werke, 1888, S. 486.}. \textsc{Gauss} probably took up the work of \textsc{Euler}; see the latter's treatise \textit{De progressionibus transcendentibus etc.}, Comm. Acad. Petrop. 5 (1730/31) 1738, S. 36, especially S. 55. In the posthumous papers of \textsc{Gauss} there is no trace of these investigations.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{48}
\indent I undertook to square a parabolic curve of which any number of points are given.
\par\noindent\hfill[1796] Dec. 26.

\medskip\begingroup\small
\indent Formulas pertaining to this are found at S. 13 of the \textsc{Leiste}.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{49}
\indent I discovered a genuine proof of \textsc{La Grang}'s theorem.
\par\noindent\hfill[1796] Dec. 27.

\medskip\begingroup\small
\indent The letter printed above on S. 429 from \textsc{Gauss} to C. F. \textsc{Hindenburg} of 8. Oktober 1799 shows that \textsc{Gauss}, in about April 1797, had a paper containing his proof of \textsc{Lagrange}'s theorem sent through \textsc{Kaestner} to \textsc{Hindenburg}, so that the latter might publish the paper in his Archiv der reinen und angew. Mathematik. The paper was not published and, as \textsc{Sartorius v. Waltershausen}\textsuperscript{*)} reports, »the submitted manuscript never came to light again«. There is, however, in the Gauss Archive a manuscript of this proof, which is printed in Werke VIII, S. 76. A somewhat different presentation of the same proof with less text is recorded in the \textsc{Leiste} beside the printed pages 10—12. Cf. also Nr. 86 of Mai 1798.
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{\textit{Gauss zum Gedächtniss}, 1856, S. 22; some erroneous statements found in this passage have already been corrected above on S. 444.}\endgroup
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{50}
\[
\left.\begin{aligned}
\int\surd\sin x.dx&=2\int\frac{yy\,dy}{\surd(1-y^4)}\\[.5ex]
\int\surd\operatorname{tang}x.dx&=2\int\frac{dy}{{}^{4}\!\surd(1-y^4)}\\[.5ex]
\int\surd\frac1{\sin x}.dx&=2\int\frac{dy}{\surd(1-y^4)}
\end{aligned}\right\}\quad yy=\genfrac{}{}{0pt}{}{\sin}{\cos}x.
\]
\noindent\hfill1797 Ian. 7.

\medskip\begingroup\small
\indent For the first and third of the integrals occurring here, cf. the reproductions in section [I.] of the \textit{Ältesten Untersuchungen über lemniskatische Funktionen}, art. [1.], S. 145 and art. [3.], S. 146, of the
\par\endgroup
\clearpage\SourceLeaf{539}\ArithmeticHead{510}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\noindent notes in the Leiste, and cf. also the accompanying remarks on S. 149, where references to the literature are also given. The second integral is a special case of the integral recorded in Nr. 53 of 12. Januar 1797, \(\displaystyle\int\frac{dx}{\sqrt[n]{1-x^n}}\), which, under the substitution\footnote{For \(n=4\) this substitution is carried out at S. 27 of the \textsc{Leiste}; ibid. at S. 104, under the heading »\textls[120]{Investigations on the integral} \(\displaystyle y=\int\frac{dx}{{}^{4}\!\surd(1-x^4)}\)«, there are series expansions and numerical calculations.}\ \(z^n=\frac{1-x^n}{x^n}\), goes over into \(\displaystyle-\int\frac{z^{n-2}\,dz}{1+z^n}\) and thus in turn appears as a special case of the integral considered in Nr. 54, \(\displaystyle\int\frac{x^n\,dx}{1+x^m}\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{51}
\indent The (elastic) lemniscate curve, with
\[
\int\frac{dx}{\surd(1-x^4)}
\]
\noindent as its basis, I began to investigate closely.
\par\noindent\hfill[1797] Ian. 8.

\medskip\begingroup\small
\indent The note on the last leaf of Scheda Ac agrees with this: »We had begun to consider lemniscatic functions on 1797. Januar. 8.«, see above S. 206. That \textsc{Gauss} had already expanded the inverse of the lemniscatic integral in a series at an earlier date (see art. [6.] of the \textit{Exercitationes mathematicae}, above S. 141) does not contradict these statements, but shows that \textsc{Gauss} recognized the full significance of the lemniscatic integral and made it the starting point of an independent theory only on 8. Januar 1797, whereas previously it was only as a single case of the general integral
\[
\int\frac{dx}{\surd(1-x^n)}
\]
\noindent that it had appeared to him (see the diary entries Nr. 32 and Nr. 33 of September 1796). \textsc{Gauss} recognized what was truly distinctive about the case \(n=4\) by applying \textsc{Euler}'s addition theorem; this is shown by the notes in the Leiste printed above on S. 147 ff. in artt. [4.]—[7.]. That these notes are connected with the investigations begun on 8. Januar 1797 is evident even from the outward feature that here as there the word \textit{elastic} is struck out in the heading and \textit{lemniscate} put in its place.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{52}
\indent I discovered for myself the rationale for \textsc{Euler}'s criterion.
\par\noindent\hfill[1797] Ian. 10.

\medskip\begingroup\small
\indent The two following notes, Nr. 53, 54 (cf. also Nr. 50), show that this concerns \textsc{Euler}'s (more properly \textsc{Newton}'s) criterion for the so-called binomial integrals \(\int x^{m-1}(a+bx^n)^{\frac\mu\nu}\,dx\). See \textsc{Euler}, \textit{Institutiones calculi integralis} I, 1768, § 104, Opera omnia, ser. I, vol. 11, S. 62.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{540}\ArithmeticHead{511}{R}{1797 IAN. 7—1797 IAN. 19.}
\NumberedItem{53}
\indent For the complete integral
\[
\int\frac{dx}{{}^{n}\!\surd(1-x^n)}
\]
\noindent I devised a reduction to the quadr[ature] of the circ[le].
\par\noindent\hfill[1797] Ian. 12.

\medskip\begingroup\small
\indent Cf. the remark on Nr. 50 and Nr. 59 of 2. März 1797. In § 352 of \textsc{Euler}'s \textit{Institutiones calculi integralis} I, 1768, Opera omnia, ser. I, vol. 11, S. 226, for this \textit{complete integral} the value
\[
\int\limits_0^1\frac{dx}{{}^{n}\!\surd(1-x^n)}=\frac\pi{n\sin\frac\pi n}
\]
\noindent is given; in § 353 the simplest cases \(n=2,3,4,6\) are then calculated. \textsc{Gauss} means to say that, since \(\sin\frac\pi n\) can be expressed for an arbitrary \(n\) by roots of integers, the value of the integral in question, as regards its transcendental character, depends only on \(\pi\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{54}
\indent An easy method by which
\[
\int\frac{x^n\,dx}{1+x^m}
\]
\noindent can be determined.
\par\noindent\hfill[1797 Ian.]

\medskip\begingroup\small
\indent Formulas and calculations pertaining to this are found recorded in the \textsc{Leiste} at pages 27, 91, 92; they follow throughout the method by which \textsc{Euler} treats these integrals; see \textit{Institutiones calculi integralis} I, 1768, art. 77., Opera omnia, ser. I, vol. 11, S. 41, or also \textit{Methodus integrandi formulas differentiales rationales unicam variabilem involventes}, Comm. Acad. Petrop. 14 (1744/6), 1751, S. 3, Opera omnia, ser. I, vol. 17, S. 70, especially artt. 44—59.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{55}
\indent I have found a remarkable supplement to the construction of polygons. Namely, if \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) are the prime factors of the prime number \(p\) diminished by one, then nothing more is required for the construction of a polygon with \(p\) sides than:
\par\indent \(1^0.\) that an arbitrary arc be divided into \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) parts,
\par\indent \(2^0.\) that polygons with \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) sides be constructed.
\par\noindent\hfill Gotting[ae, 1797] Ian. 19.

\medskip\begingroup\small
\indent What is meant here is certainly the following. If, as in the text, \(a,b,c,\ldotp\,\ldotp\,\ldotp\) denote the prime divisors of \(p-1\)
\par\endgroup
\clearpage\SourceLeaf{541}\ArithmeticHead{512}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\noindent and one sets
\[
p-1=aA,\quad A=bB,\quad B=cC,\quad\ldotp\,\ldotp\,\ldotp,
\]
\noindent then the periods of \(A\) terms are determined, following the method developed in art. 352. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 431, by an equation of degree \(a\), which is solved by solving \(x^a=1\) and dividing a certain angle into \(a\) equal parts; next the periods of \(B\) terms by an equation of degree \(b\), which is solved by solving \(x^b=1\) and dividing a certain angle into \(b\) equal parts, etc.; cf. the remark on Nr. 66.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{56}
\indent The theorems on the residues \(-1,\mp2\) were proved by a method similar to that used for the others. . . .
\par\noindent\hfill Gott[ingae, 1797] Febr. 4.

\medskip\begingroup\small
\indent The same date is given in Werke I, S. 476, note to art. 145. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 110.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{57}
\indent The form
\[
aa+bb+cc-bc-ac-ab,
\]
\noindent as regards divisors, agrees with this one:
\[
aa+3bb.
\]
\noindent\hfill[1797] Febr. 6.

\medskip\begingroup\small
\indent If one sets
\[
a^2+b^2+c^2-bc-ac-ab=\alpha,
\]
\noindent then one has
\[
(2a-b-c)^2+3(b-c)^2=4\alpha.
\]
\noindent Thus every odd prime divisor of the first form is also a divisor of the form \(x^2+3y^2\). Conversely, if \(p\) is a divisor of the latter, there is an odd number \(A\) for which
\[
A^2\equiv-3\ (\operatorname{mod.}p)
\]
\noindent holds; if one sets \(B=1\), one therefore has:
\[
A^2+3B^2\equiv0\ (\operatorname{mod.}p).
\]
\noindent If one then chooses
\[
a=0,\quad b=\frac{A+B}{2},\quad c=\frac{A-B}{2},
\]
\noindent then \(p\) is also a divisor of the first form.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{542}\ArithmeticHead{513}{R}{1797 IAN. 19—1797 FEBR. 16.}
\par\medskip\begin{center}[58].\end{center}
\indent Extension of the penultimate proposition on page 1, namely
\[
1-a+a^3-a^6+a^{10}\ldotp\,\ldotp\,\ldotp
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (2,-1.1) {\(a\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1+\)};
\node[inner sep=0] at (4.6,-2.2) {\(a^2-a\)};
\draw (3.2,-2.7)--(6,-2.7);
\node[inner sep=0] at (4.1,-3.3) {\(1+\)};
\node[inner sep=0] at (6.4,-3.3) {\(a^3\)};
\draw (5.4,-3.8)--(8,-3.8);
\node[inner sep=0] at (6.4,-4.4) {\(1+\)};
\node[inner sep=0] at (9.2,-4.4) {\(a^4-a^2\)};
\draw (7.7,-4.9)--(10.7,-4.9);
\node[inner sep=0] at (8.6,-5.5) {\(1+\)};
\node[inner sep=0] at (11,-5.5) {\(a^5\)};
\draw (9.7,-6)--(13.1,-6);
\node[inner sep=0] at (11.4,-6.6) {\(1+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\indent Hence all series in which the exponents form a series of the second order are easily transformed.
\par\noindent\hfill[1797] Febr. 16.

\medskip\begingroup\small
\indent The »penultimate proposition« on the first page of the \textit{diary}, to which reference is made here, is the first example in entry Nr. 7 of 24. Mai 1796, which for \(a=2\) follows from the formula given here. A transformation closely related to the one recorded here by \textsc{Gauss} is found without proof in a paper entitled \textit{Theorema} by G. \textsc{Eisenstein}\footnote{\textsc{Crelles} Journal f. Mathematik \textbf{29}, 1846, S. 96, Mathematische Abhandlungen by G. \textsc{Eisenstein}, Berlin 1847, S. 175; cf. also the second footnote on the following page.}; both transformations are contained as special cases in an equation that \textsc{Eisenstein} gave in the treatise \textit{Théorèmes sur les formes cubiques etc.}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Crelles} Journal f. Mathematik \textbf{27}, 1844, S. 75, see especially S. 78.}\endgroup, likewise without proof. A proof of this equation of \textsc{Eisenstein}'s can be obtained from a letter from \textsc{Stieltjes} to \textsc{Hermite}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{See \textit{Correspondance d’Hermite et de Stieltjes} II, Paris 1905, S. 423—425, cf. also the letter fragment Nr. 387, S. 340.}\endgroup. \textsc{Gauss}'s transformation is obtained as follows from the general formulas given above, S. 492, in the remark on entry Nr. 7. If one sets there in (3) and (6)
\[
c_0=r^{\frac14},\quad c_1=r^{(\frac12+1)^2},\quad c_2=r^{(\frac12+2)^2},\quad c_3=r^{(\frac12+3)^2},\quad\ldotp\,\ldotp\,\ldotp,
\]
\noindent then one has
\[
\begin{aligned}
A_n&=r^{\frac12n(\frac12+2n-2)}\bigl|r^{(i+k-2)^2}\bigr|&\qquad(i,k&=1,2,\ldotp\,\ldotp\,\ldotp,n),\\
B_n&=r^{\frac32n(\frac32+2n-2)}\bigl|r^{(i+k-2)^2}\bigr|&\qquad(i,k&=1,2,\ldotp\,\ldotp\,\ldotp,n),
\end{aligned}
\]
\noindent and for the determinant occurring as a factor one finds\begingroup\GaussNewcommand{\thefootnote}{\(\dagger\))}\footnote{Cf. \textsc{Stieltjes}, loc. cit. S. 424, equation (\(\gamma\)).}\endgroup
\[
\bigl|r^{(i+k-2)^2}\bigr|=r^{n(n-1)^2}(r^2-1)^{n-1}(r^4-1)^{n-2}\ldotp\,\ldotp\,\ldotp(r^{2n-2}-1).
\]
\noindent The expressions (5) and (4) above, S. 492, thus give
\[
b_0=r^{\frac14},\quad b_{2n}=r^{2n}(r^{2n}-1),\quad b_{2n+1}=r^{4n+2}\qquad(n=0,1,2,\ldotp\,\ldotp\,\ldotp),
\]
\noindent which, after suppression of the factor \(r^{\frac14}\) in the series and the continued fraction, agrees for \(x=1,\ r^2=a\) with the Forme
\par\vfill\noindent X 1.\hfill65
\par\endgroup

\clearpage\SourceLeaf{543}\ArithmeticHead{514}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\noindent of \textsc{Gauss}. \textsc{Gauss}'s series and continued fraction converge\footnote{Cf. \textsc{Eisenstein}, Mathem. Abhandlungen, S. 176.} for \(|a|<1\), so they are both divergent in the first example of Nr. 7, where \(a=2\).

\indent The diary entry in question here constitutes the earliest \textls[120]{direct} evidence that \textsc{Gauss} worked on power series whose exponents form an arithmetic series of the second order; cf. the remarks above, S. 262, 266, and the paper printed in the second part of this volume, »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.

\indent \textsc{Eisenstein} came to Göttingen in Juli 1844 (see \textit{Briefwechsel zwischen Gauss und Schumacher} IV, Altona 1862, S. 265, 266); the paper dated Dezember 1843 in volume 27 of \textsc{Crelle}'s journal was therefore certainly not directly influenced by \textsc{Gauss}. On the other hand, the \textit{Theorema} in volume 29 of the journal may have been preceded by a personal suggestion from \textsc{Gauss}; one is tempted to regard the introductory words\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{»The illustrious \textsc{Gauss} [\textit{Summatio quarundam serierum singularium}, 1811, art. 8., Werke II, S. 20] found the following equality between two rather abstruse expressions
\[
1+x+x^3+x^6+x^{10}+\text{etc.}=\frac{1-x^2}{1-x}.\frac{1-x^4}{1-x^3}.\frac{1-x^6}{1-x^5}.\frac{1-x^8}{1-x^7}\ \text{etc.}
\]
\noindent The following expansion of the same series may seem no less remarkable
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[anchor=east,inner sep=0] at (-1.2,-.5) {\(1+x+x^3+x^6+x^{10}+\text{etc.}=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1-\)};
\node[inner sep=0] at (2,-1.1) {\(x\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1-\)};
\node[inner sep=0] at (4.5,-2.2) {\(x^2-x\)};
\draw (3.2,-2.7)--(5.8,-2.7);
\node[inner sep=0] at (4.5,-3.3) {\(1-\text{etc.}\)};
\node[anchor=west,inner sep=0] at (6,-2.7) {«};
\end{tikzpicture}
\end{center}
}\endgroup as quite simply a reproduction of a remark made by \textsc{Gauss}.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{59}
\indent The forms of integral formulas:
\[
\int e^{-t^\alpha}dt\quad\text{and}\quad\int\frac{du}{{}^{\beta}\!\surd(1+u^\gamma)}
\]
\noindent I compared them with one another.
\par\noindent\hfill[1797] M[a]rt. 2.

\medskip\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\indent The definite integrals taken between the limits \(0\) and \(+\infty\) are probably meant here. The substitutions
\[
t^\alpha=x\quad\text{and, respectively,}\quad u^\gamma=\frac{x}{1-x}
\]
\noindent in fact give
\begin{equation*}\tag*{(1)}
\int_0^{+\infty}e^{-t^\alpha}dt=\frac1\alpha\int_0^{+\infty}e^{-x}x^{\frac1\alpha-1}dx,
\end{equation*}
\begin{equation*}\tag*{(2)}
\int_0^{+\infty}\frac{du}{\sqrt[\beta]{1+u^\gamma}}=\frac1\gamma\int_0^1x^{\frac1\gamma-1}(1-x)^{\frac1\beta-\frac1\gamma-1}dx,
\end{equation*}
\par\endgroup

\clearpage\SourceLeaf{544}\ArithmeticHead{515}{R}{1797 FEBR. 16—1797 MART.}
\begingroup\small
\noindent so that the relation between the integrals (1) and (2) reduces to the well-known equation relating the \textsc{Euler}ian integrals, which \textsc{Euler} gave in the treatise \textit{Evolutio formulae integralis \(\int x^{f-1}dx\,(lx)^{\frac mn}\) integratione a valore \(x=0\) ad \(x=1\) extensa}\footnote{Novi Commentarii Acad. Petrop. \textbf{16} (1771), 1772, S. 91, L. \textsc{Euleri} Opera omnia, ser. I, vol. 17, S. 316, see in particular § 25, S. 330, and the \textit{Supplementum}, S. 354 of the Opera.}, and which in the notation now in use reads as follows:
\[
\mathrm{B}(p,q)=\frac{\Gamma(p)\Gamma(q)}{\Gamma(p+q)};
\]
\noindent cf. also art. 28 of \textsc{Gauss}'s treatise \textit{circa seriem} of 1812, Werke III, S. 251.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{60}
\indent Why one arrives at an equation of degree \(nn^{\mathrm{ti}}\) in dividing the lemniscate curve into \(n\) parts.
\par\noindent\hfill[1797] M[a]rt. 19.

\medskip\begingroup\small
\indent While the degree of the equation on which the division of the circle into \(n\) equal parts depends is equal to the number of parts, the equation formed with the aid of \textsc{Euler}'s addition theorem, on which the division of the lemniscate into \(n\) parts depends, was found to have degree \(n^2\). The reason for this, i.e., the significance not only of the \(n\) real but also of the \(n^2-n\) complex roots\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Cf. above, S. 162, the “Determ. rad. imag.” for the division into five parts. In the text of the diary entry the second word (cf. the facsimile) was originally \textls[120]{more}; \textsc{Gauss} thus meant to write something like: Why there are more than \(n\) roots, etc.}\endgroup, follows only from the \textls[120]{double periodicity} of the lemniscatic function. Thus on 19 March 1797 \textsc{Gauss} had already discovered the double period. This opened the way for him to find the zeros and poles of the lemniscatic sine and cosine and to represent these functions as quotients of doubly infinite products; see the Leiste entries printed above, S. 153 ff., in art. [2.]—[6.]. Furthermore, he found himself obliged to consider his functions for complex values of the argument as well. Indeed, on the last leaf of the \textit{diary} one finds the following entry, with the somewhat smudged but still clearly discernible date “1797, Apr. 15.”, thus immediately following the discoveries reported in diary entries Nr. 60 to Nr. 63:
\par\endgroup
\indent \textls[120]{Imaginary quantities:} A general criterion is sought by which\linebreak complex functions of several variables may be distinguished from noncomplex ones.

\begingroup\small
\indent For the division of the lemniscate itself, cf. the entries collected above, S. 160 ff., in section [III.], and also diary entry Nr. 62 and the famous passage in art. 335 of the seventh section of the \textit{Disquisitiones arithmeticae} (1801), Werke I, S. 412, 413.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{61}
\indent On the powers of the integ[ral]
\[
\int\frac{dx}{\surd(1-x^4)}\qquad(0\ldotp\,\ldotp\,\ldotp1)
\]
\par\vfill\noindent\hfill65\textsuperscript{*}

\clearpage\SourceLeaf{545}\ArithmeticHead{516}{L}{DIARY WITH EXPLANATIONS.}
\noindent depends
\[
\Sigma\left(\frac{mm+6mn+nn}{(mm+nn)^4}\right)^k.
\]
\noindent\hfill[1797 Mart.]

\medskip\begingroup\small
\indent For positive integer values of \(k\) one has
\[
S_k=\sum_{m,n}\left\{\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}\right\}^k
=\frac12\sum_{m,n}\left\{\frac1{(m+n\sqrt{-1})^4}+\frac1{(m-n\sqrt{-1})^4}\right\}^k,
\]
\noindent where \(m,n\) run through all pairs of integers with the exception of \(m=0,n=0\). The \(S_k\) can thus readily, in terms of the
\[
s_k=\sum_{m,n}\frac1{(m+n\sqrt{-1})^{4k}}\qquad(k=1,2,3,\ldotp\,\ldotp\,\ldotp)
\]
\noindent , be expressed, and it can easily be shown that this sum differs from the \(k\)-th power of the quantity
\[
\Pi=\int_0^1\frac{dx}{\sqrt{1-x^4}}
\]
\noindent only by a rational numerical factor. For this one need only refer back to the formulas that \textsc{Gauss} entered about the same time (March 1797) in \textsc{Leiste}, and that are printed in section [II.] on \textit{Lemniscatic Functions}, above S. 153 ff. Specifically, one takes the logarithm of each factor of the doubly infinite product that forms the numerator in the representation of \(\operatorname{sinlemn}x\), above, art. [2.], S. 153, that is, \(\displaystyle\log\left(1-\frac1{(m+n\sqrt{-1})^4}\frac{x^4}{\Pi^4}\right)\), expands it in powers of \(\displaystyle\left\{\frac1{m+n\sqrt{-1}}\frac{x}{\Pi}\right\}^4\) and sums over \(m,n\) as indicated. One then obtains for the logarithm of the numerator of \(\operatorname{sinlemn}x\), apart from the term \(\log x\), a series proceeding in powers of \(\dfrac{x^4}{\Pi^4}\), in which the coefficient of \(-\dfrac1k\dfrac{x^{4k}}{\Pi^{4k}}\) is equal to \(s_k\). If one compares this series with the expansion of this logarithm of the numerator obtained in another way (see above, art. [10.], S. 159, the “log. Numeratoris”), in which the coefficients are rational numbers, the correctness of our statement follows. One can assert with certainty that \textsc{Gauss} followed this line of thought, since this explains most naturally why \textsc{Gauss} at that time also recorded precisely the expansions of the logarithms of the numerator and denominator of \(\operatorname{sinlemn}x\); cf. also the much later entry (on S. 88 of notebook 19, Be, begun in May 1809), which is printed in Werke III, S. 408. To be sure, the \(mm+6mn+nn\) in our diary entry would then have to be regarded as a slip of the pen for \(m^4-6m^2n^2+n^4\), but this is all the more acceptable since the quantity
\[
\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}
\]
\noindent actually occurs in the double product above, S. 153, and the sum \(S_1\) also appears in two other places in this entry in Leiste (above, S. 155, 156). \textsc{Gauss} would then have considered here, for the first time in the history of the development of elliptic functions, the class of series that occur in their most general form in \textsc{Eisenstein}'s treatise \textit{Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{35}, 1847, S. 153, Mathematische Abhandlungen, 1847, S. 213.}.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{546}\ArithmeticHead{517}{R}{1797 MART.—1797 MART. 29.}
\NumberedItem{62}
\indent The lemniscate can be divided geometrically into five parts.
\par\noindent\hfill[1797] M[a]rt. 21.

\medskip\begingroup\small
\indent »Geometrically« means with compass and straightedge. For the equation for division into five parts, see above S. 161 ff. artt. [4.] and [5.], and for the algebraic representation of its real roots, see ibid. and S. 163, art. [6.]. Cf. also the passage in the \textit{Disquisitiones arithmeticae} cited under Nr. 60, though it should be noted that Count \textsc{Fagnano} had already shown in volume II of the \textit{Produzioni matematiche} (Pesaro, 1750), S. 356 ff.\footnote{Opere matematiche del \textsc{Marchese G. C. de’ Toschi di Fagnano}, II, 1911, S. 304 ff. \textit{Metodo per misurare la lemniscata}, Schediasma II.} that the lemniscate can be divided »algebraically« into equal parts if the number of parts is of one of the three forms \(2.2^m,\ 3.2^m,\ 5.2^m\), where \(m\) denotes a positive integer. Starting from the passage in the \textit{Disquisitiones arithmeticae} mentioned under Nr. 60 and applying the method devised by \textsc{Gauss} for the division of the circle, N. H. \textsc{Abel} showed in his \textit{Recherches sur les fonctions elliptiques} (\textsc{Crelle}'s Journal für Mathematik \textbf{2}, 1827, and \textbf{3}, 1828, Oeuvres, new edition, I, 1881, S. 261 ff.) that the division of the lemniscate into \(n\) equal parts can be effected with compass and straightedge for those values of \(n\) for which this is possible for the circle (see Oeuvres I, S. 314 and 361).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{63}
\indent Among many other things concerning the lemniscate curve, I observed:
\par\indent [1)] That the numerator of the decomposed sine, for the double arc, is \(=\)
\par\noindent 2 Num. Denom. Sinus \(\times\) Num. Den[om]. Cos. of the sing[le] arc;
\par\indent [2)] That the denominator, however, is \(=(\text{Num. sin.})^4+(\text{Denom. sin.})^4\).
\par\indent [3)] Now if this denominator for the arc \(\pi^l\) is set equal to \(\theta\), one will have the Denom[inator] sin of the arc \(k\pi^l,=\theta^{kk}\).
\par\indent [4)] Now
\[
\theta=4{,}810480,
\]
\indent [5)] the hyperbolic logarithm of which number is
\[
=1{,}570796\quad\text{i. e.}\ =\tfrac12\pi,
\]
\noindent which is most remarkable, and the proof of this property promises advances of the greatest importance in analysis.
\par\noindent\hfill[1797] Mart. 29.

\medskip\begingroup\small
\indent One finds the five statements collected here developed in the Leiste notes printed above, S. 156 ff. artt. [7.] and [8.]. If, as in loc. cit., one sets
\[
\operatorname{sin\,lemn}\varphi=\frac{M(\varphi)}{N(\varphi)},\quad\operatorname{cos\,lemn}\varphi=\frac{\mu(\varphi)}{\nu(\varphi)},
\]
\par\endgroup

\clearpage\SourceLeaf{547}\ArithmeticHead{518}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\noindent then by the first two statements (see above S. 157) one has
\[
\begin{aligned}
M(2\varphi)&=2M(\varphi)N(\varphi)\mu(\varphi)\nu(\varphi),\\
N(2\varphi)&=M(\varphi)^4+N(\varphi)^4.
\end{aligned}
\]
\indent The quantity denoted here in the diary entry by \(\pi^l\) is denoted in the Leiste manuscript by \(\Pi\); in the printed version we have put in its place the notation that \textsc{Gauss} invariably used later, \(\varpi\). The quantity denoted here by \(\theta\) is given in \textsc{Leiste} (see above S. 157) as \(2a^4\); thus by the third statement (see above S. 157) one has
\[
N(\varpi)=\theta,\quad N(k\varpi)=\theta^{kk}
\]
\noindent for a positive integer \(k\). Furthermore, by the fourth and fifth statements (see above S. 158) one has
\[
N(\varpi)=4{,}81048,\quad\log4{,}81048=1{,}5708=\frac\pi2.
\]
\noindent The »proof« of property [5)], recognized here only by numerical computation, is not obtained by \textsc{Gauss} until Juli 1798; cf. the remarks on diary entry Nr. 92.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{64}
\indent I found more elegant proofs of the connection between the divisors of the form \(\square-a,+1\) and \(-1,\pm2\).
\par\noindent\hfill[1797] Iun. 17.\quad Gotting[ae]

\medskip\begingroup\small
\indent This refers to the question treated in artt. 147.—150. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 113. There the following cases are distinguished with regard to the divisors of \(x^2-\alpha\):
\par\indent 1) \(\alpha\) of the form \(4n+1\) or \(-(4n-1)\),
\par\indent 2) \(\alpha\) of the form \(-(4n+1)\) or \(4n-1\),
\par\indent 3) \(\alpha\) of the form \(\pm(4n+2)\).
\par\noindent One would therefore have to read the entry as follows: I found more elegant proofs of the connection between the divisors of the form \(\square-\alpha\) and \(+1,-1,\pm2\). (According to a communication from S. \textsc{Gundelfinger} in a letter to F. \textsc{Klein} of 10. April 1903.)
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{65}
\indent I worked out the second derivation of the theory of polygons.
\par\noindent\hfill[1797] Iul. 17.\quad Gotting[ae]

\medskip\begingroup\small
\indent Cf. the following note.
\par\endgroup

\NumberedItem{66}
\indent By either method it can be shown that only \textls[120]{pure} equations need to be solved.
\par\noindent\hfill[1797 Iul.]

\medskip\begingroup\small
\indent Besides the method of art. 352. of the \textit{Disquisitiones arithmeticae} (Werke I, S. 431), \textsc{Gauss} also used, for the solution of the cyclotomic equation, \textsc{Lagrange}'s resolvent (cf.
\par\endgroup

\clearpage\SourceLeaf{548}\ArithmeticHead{519}{R}{1797 MART. 29—1797 IUL. 23.}
\begingroup\small
\noindent diary note Nr. 37) as the basis of a method he gave, which is set out in art. 360. of the \textit{Disquisitiones arithmeticae} (Werke I, S. 450). At the end of art. 18. of the posthumous treatise \textit{Disquisitionum circa aequationes puras ulterior evolutio} (Werke II, S. 263), \textsc{Gauss} speaks of certain general investigations, »which further elucidate the \textls[120]{second} theory of pure equations begun in art. 360. of the \textit{Disquiss. Arithm.}«; it follows from this that in diary note Nr. 65, by the \textls[120]{second derivation}, he means precisely the method of art. 360.\linebreak It appears, moreover, that \textsc{Gauss} had already grasped the essence of this method when he wrote diary note Nr. 55, and that in Nr. 65 all that remained was to carry it through in full. Note Nr. 66 emphasizes that both methods make possible the solution of the cyclotomic equation by means of pure equations, i.e. by extracting roots. Cf. article 15 of the essay »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 37.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{67}
\indent We have established by proof what we found by ind[uction] on Oct. 1.
\par\noindent\hfill[1797] Iul. 20.

\medskip\begingroup\small
\indent See above, S. 505, note Nr. 39 of 1. Oktober 1796 and the accompanying annotation. The proof is found in art. 358. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 445.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{68}
\indent The special case of solving the congruence
\[
x^n-1\equiv0
\]
\noindent (namely when the aux[iliary] cong[ruence] has equal roots), which had vexed us for so long, we have overcome with the happiest success, on the basis of the solution of congruences when the modulus is a \textls[120]{power} of a prime number.
\par\noindent\hfill[1797] Iul. 21.

\medskip\begingroup\small
\indent Cf. on this point the \textit{Annotation} to art. 251. of the \textit{Analysis Residuorum}, Werke II. S. 209, and the remark by \textsc{Dedekind} accompanying this article, ibid., S. 241, as well as the end of art. 363. ibid. S. 232 and art. 372. ibid. S. 237. See also article 16 of the essay »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 42.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{69}
\indent If
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\begin{equation*}\tag*{(A)}
x^{\mu+\nu}+ax^{\mu+\nu-1}+bx^{\mu+\nu-2}+\ldotp\,\ldotp\,\ldotp+n
\end{equation*}
\noindent by
\begin{equation*}\tag*{(B)}
x^\mu+\alpha x^{\mu-1}+\beta x^{\mu-2}+\ldotp\,\ldotp\,\ldotp+m
\end{equation*}
\par\endgroup

\clearpage\SourceLeaf{549}\ArithmeticHead{520}{L}{DIARY WITH EXPLANATORY NOTES.}
\noindent is divided, and all the coefficients in (A), \(a,b,c,\) etc., are integers, while all the coefficients in (B) are rational, then these too will all be integers, and the last coefficient \(n\) will be divisible by the last coefficient \(m\).
\par\noindent\hfill[1797] Iul. 23.

\medskip\begingroup\small
\indent This theorem is proved in art. 42 of the \textit{Disquisitiones arithmeticae}, Werke I, S. 34. \textsc{Gauss} also uses it in art. 341 of the \textit{Disquisitiones arithmeticae}, Werke I, S. 418, 419, in the proof of the irreducibility of the cyclotomic equation in the case of prime degree. Thus on 9 October 1796 \textsc{Gauss} must either have proved the assertion of diary note No. 40, which after all amounts to the theorem of art. 341, in a different way from that in the \textit{Disquisitiones arithmeticae}, or not yet have proved it completely. Cf. also the note to art. 42 of the \textit{Disquisitiones arithmeticae}, Werke I, S. 475, where the date 1797 Jul. 22. is given. — In the manuscript the exponents of the expressions (A), (B) contain the letters \(m,n\) instead of \(\mu,\nu\).
\par\noindent\hfill\textsc{Klein.\quad Loewy.}
\par\endgroup

\NumberedItem{70}
\indent Perhaps for all products formed from
\[
(a+b\rho+c\rho^2+d\rho^3+\ldotp\,\ldotp\,\ldotp)
\]
\noindent with \(\rho\) ranging over all the primitive roots of the equation \(x^n=1\), the form
\[
(x-\rho y)(x-\rho^2y)\ldotp\,\ldotp\,\ldotp
\]
\noindent can be obtained by reduction[\textsuperscript{*})]\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the manuscript the reading is \textls[120]{it can}.]}\endgroup. For the following holds:
\[
\begin{aligned}
(a+b\rho+c\rho^2)\times(a+b\rho^2+c\rho)&={}\\
&(a-b)^2+(a-b)(c-a)+(c-a)^2
\end{aligned}
\]
\[
\begin{aligned}
(a+b\rho+c\rho^2+d\rho^3)\times(a+b\rho^3+c\rho^2+d\rho)&={}\\
&(a-c)^2+(b-d)^2
\end{aligned}
\]
\[
\begin{aligned}
&(a+b\rho+c\rho^2+d\rho^3+e\rho^4+f\rho^5)\times\qquad=(a+b-d-e)^2\\
&\qquad-(a+b-d-e)(a-c-d-f)+(a-c-d-f)^2\\
&\hspace{15em}=(a+b-d-e)^2\\
&\qquad+(a+b-d-e)(b+c-e-f)+(b+c-e-f)^2.
\end{aligned}
\]
\noindent\hfill See Febr. 4.

\indent This is false. For it would follow from this that the product of any two numbers represented by the form of a product of \((x-\rho y)\) is of the same form, which is easily refuted.
\par\noindent\hfill[1797 Iul.]

\medskip\begingroup\small
\indent In the second and third members of the last equation some signs seem to have been written incorrectly, for the following identity holds:
\[
\begin{aligned}
&-(a+b-d-e)(a-c-d+f)+(a-c-d+f)^2\\
&\qquad=-(a+b-d-e)(b+c-e-f)+(b+c-e-f)^2.
\end{aligned}
\]
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{550}\ArithmeticHead{521}{R}{1797 IUL. 23—1797 AUG. 1.}
\NumberedItem{71}
\indent It is proved that no two periods of the roots of the equation \(x^n=1\) can have the same sum.
\par\noindent\hfill[1797] Iul. 27.\quad Gott[ingae]

\medskip\begingroup\small
\indent Cf. note No. 73 of 1 August 1797.
\par\endgroup

\NumberedItem{72}
\indent I have proved the possibility of the plane.
\par\noindent\hfill[1797] Iul. 28.\quad Gotting[ae]

\medskip\begingroup\small
\indent On 6 March 1832 \textsc{Gauss} writes to \textsc{Wolfgang Bolyai} (Werke VIII, S. 224): »To treat geometry properly from the beginning, it is indispensable to prove the possibility of a plane; the usual definition contains too much and in fact already implies a theorem surreptitiously. One must be surprised that all writers from \textsc{Euklid} to the most recent times have gone about it so carelessly«. Probably prompted by the letter to \textsc{Bolyai}, \textsc{Gauss} wrote down his \textit{Begründung des Planum} in March 1832 in notebook 19, Be, S. 153; it is printed in Werke VIII, S. 194; in the same place one also finds under [2.] a short note dating from the period between 1820 and 1830 on the necessity of a proof of the possibility of the plane. Cf. also the letter to \textsc{Bessel} of 27 Jan. 1829, Werke VIII, S. 200.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{73}
\indent What we entered on Iul. 27. involves an error: but we have now settled the matter all the more successfully, since we can prove that no period can be a rational number.
\par\noindent\hfill[1797] Aug. 1.

\medskip\begingroup\small
\indent If notes Nos. 71 and 73 were understood as referring to cyclotomy, namely to the roots of unity of prime degree, they would be immediate consequences of the assertion of note No. 40 of 9 October 1796, i.e. of the irreducibility of the cyclotomic equation; but then there would be nothing false in No. 71. But as S. \textsc{Gundelfinger} remarks in a letter to \textsc{Klein} of 10 April 1903, in No. 71 \textsc{Gauss} must in any case have meant by \(n\) an arbitrary composite number, and consequently theorems such as those first formulated by E. E. \textsc{Kummer}\footnote{E. E. \textsc{Kummer}, \textit{Theorie der idealen Primfaktoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist}, Abhandlungen der Akademie der Wissensch. zu Berlin (1856) 1857, Mathem. Abh., S. 1; see also two papers by L. \textsc{Fuchs} in \textsc{Crelle}'s Journal f. Mathematik \textbf{61}, 1863, S. 374 and \textbf{65}, 1866, S. 74, \textsc{Fuchs}'s Werke I, S. 53 and S. 69.} would be relevant here. If \(n\) denotes a com-
\par\endgroup
\par\vfill\noindent X1.\hfill66

\clearpage\SourceLeaf{551}\ArithmeticHead{522}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\noindent posite number, then No. 71 does indeed contain an error, since the periods \textls[120]{of one group} (according to \textsc{Kummer}, loc. cit. § 2) can be equal to one another when they vanish. \textsc{Gauss} may very well have recognized this afterward if, as is very likely, he defined the periods in the same way as \textsc{Kummer}, and No. 73 then represents, if not a substitute for the assertion of No. 71, at least a considerable advance in the understanding of these relations. In No. 73 a \textls[120]{rational} number should be understood to mean one \textls[120]{different from zero}.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{74}
\indent How the signs are to be assigned when the number of periods is doubled.
\par\noindent\hfill[1797 Aug.]

\medskip\begingroup\small
\indent Presumably the following is meant here. If one passes from the \(e\) periods with \(f\) terms each, \(\eta_i\) (the assumption is that \(f\) is even), to the \(2e\) periods with \(\dfrac f2\) terms each, \(\eta'_i\), the latter are determined from the former by means of quadratic equations, and the question is which sign of the square roots arising in the solution of these equations belongs to each of the smaller periods.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{75}
\indent I have found the number of irreducible polynomials by a very simple analysis.
\par\noindent\hfill[1797] Aug. 26.

\medskip\begingroup\small
\indent The beginning of a table relating to this is recorded at S. 5 of \textsc{Leiste}; cf. artt. 343, 344 of the \textit{Analysis Residuorum}, Werke II, S. 220.
\par\noindent\hfill\textsc{Dedekind.}
\par\endgroup

\NumberedItem{76}
\indent \textls[120]{Theorem:} If
\[
1+ax+bxx+\text{etc.}+mx^\mu
\]
\noindent is an irreducible polynomial modulo \(p\), it will follow that:
\[
d+x+x^p+x^{pp}+\text{etc.}+x^{p^{\mu-1}}
\]
\noindent is divisible by this polynomial modulo this modulus etc. etc.
\par\noindent\hfill[1797] Aug. 30.

\medskip\begingroup\small
\indent Cf. art. 356 of the \textit{Analysis Residuorum}, Werke II, S. 227.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{552}\ArithmeticHead{523}{R}{1797 AUG. 1—1797 OCT.}
\NumberedItem{77}
\indent It was proved, and the way to many greater things was paved by the introd[uction] of multiple moduli.
\par\noindent\hfill[1797] Aug. 31.

\medskip\begingroup\small
\indent Cf. No. 76. See art. 372. of the \textit{Analysis Residuorum}, Werke II, S. 237.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{78}
\indent Aug. 1. is adapted more generally to arbitrary moduli.
\par\noindent\hfill[1797] Sept. 4.

\medskip\begingroup\small
\indent Here Aug. 1. is probably a slip of the pen for Aug. 31., for this is undoubtedly the most general case of what was proved in No. 76 for a prime modulus, in No. 77 for a modulus, is a prime power, and is now settled for an entirely arbitrary modulus. This note evidently has nothing to do with No. 73 of 1. August.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{79}
\indent I discovered the principles according to which the solution of congruences modulo multiple moduli is reduced to congruences modulo a linear modulus.
\par\noindent\hfill[1797] Sept. 9.

\medskip\begingroup\small
\indent Cf. No. 77 of 31. August 1797, and also artt. 372 ff. of the \textit{Analysis Residuorum}, Werke II, S. 237.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{80}
\indent It was proved by a genuine method that equations have imaginary roots.
\par\noindent\hfill Bruns[vigae, 1797] Oct.
\par\indent Pub[lished] in a sep[arate] dissert[ation\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] in the month of Aug. 1799.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Demonstratio nova theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores primi vel secundi gradus resolvi posse.} Helmstadii at C. G. \textsc{Fleckeisen}'s, 1799.]}\endgroup

\medskip\begingroup\small
\indent See Werke III, S. 1. On the basis of this dissertation, \textsc{Gauss} was awarded the doctorate on 16. July 1799\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{See the letter to W. \textsc{Bolyai} of 16. December 1799, \textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, edited by F. \textsc{Schmidt} and P. \textsc{Stäckel}, Leipzig 1899, S. 34. In his work: \textit{K. F. Gauss, Zwölf Kapitel aus seinem Leben}, Leipzig 1878, L. \textsc{Hänselmann}, S. 47, erroneously gives 14. July as the day on which »the diploma was drawn up«. That 16. July is the correct day is confirmed by P. \textsc{Zimmermann}, \textit{Zum Gedächtnis an Karl Friedrich Gauss}, Braunschweigisches Magazin \textbf{5}, 1899, issue 15; he consulted the records of the Helmstedt faculty. \textsc{Gauss}'s application had been submitted on 26. June 1799, and as early as 28. June \textsc{Pfaff}, who was already familiar with the dissertation (cf. the letters printed above on S. 99—105), delivered his report. The oral examination was waived and the diploma, it seems, was issued before the dissertation was printed, after the fees had been paid by the Duke of Braunschweig.}\endgroup{} by the Faculty of Philosophy of the University of Helmstedt.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup
\par\vfill\noindent\hfill66\textsuperscript{*}

\clearpage\SourceLeaf{553}\ArithmeticHead{524}{L}{DIARY WITH EXPLANATIONS.}
\NumberedItem{81}
\indent A new pr[oof] of the \textsc{Pythagorean} theorem.
\par\noindent\hfill Bruns[vigae, 1797] Oct. 16.

\medskip\begingroup\small
\indent The proof is extant among the posthumous papers:
\par\endgroup
\begin{center}
\textbf{A new proof of the Pythagorean theorem.}\par\medskip
\rule{.31\linewidth}{.35pt}\par
{\small[Slip in Ff, box 41.]}\par
\rule{.31\linewidth}{.35pt}
\end{center}
\begin{center}
\begin{tikzpicture}[x=.92cm,y=.92cm,line width=.55pt]
\coordinate (D) at (0,0);\coordinate (A) at (1.9,0);
\coordinate (B) at (4.8,0);\coordinate (F) at (9.5,0);
\coordinate (C) at (1.9,3.8);
\draw (A)--(C)--(B)--cycle;
\draw[dash pattern=on 3pt off 3pt] (D)--(A) (B)--(F) (D)--(C)--(F);
\draw[dash pattern=on 3pt off 3pt] (0,0)..controls(.01,.28)and(.04,.54)..(.07,.78);
\draw[dash pattern=on 3pt off 3pt] (9.5,0)..controls(9.51,.28)and(9.46,.62)..(9.39,.92);
\draw[dash pattern=on 3pt off 3pt] (1.48,3.52)..controls(1.76,3.76)and(2.05,3.99)..(2.34,4.16);
\node[below] at (D) {$D$};\node[below] at (A) {$A$};
\node[below] at (B) {$B$};\node[below] at (F) {$F$};
\node[above left,inner sep=2pt] at (C) {$C$};
\end{tikzpicture}
\end{center}
\begin{center}\textls[120]{Theorem.}\end{center}
\indent If an angle of the triangle \(ABC\) is right, then
\[
AB^{\mathrm{qu}}+AC^{\mathrm{qu}}=BC^{\mathrm{qu}}.
\]
\noindent\textls[120]{Pr[oof].}
\par\indent Let \(AB\) be extended in both directions and let
\[
BD=BF=BC.
\]
\noindent Then the triangles \(CBD,\ CBF\) will be isosceles and the angles
\[
BDC=BCD;\quad BCF=BFC.
\]
\noindent But
\[
BDC+DCB+BCF+CFB=2\text{ right angles.}
\]
\noindent Therefore \(DCB+BCF\) will be \(=\) a right angle. Hence the angle \(CDA=ACF\) and the triangles

\clearpage\SourceLeaf{554}\ArithmeticHead{525}{R}{1797 OCT. 16—1798 APR.}
\noindent\(ACD,\ AFC\) are similar. Therefore
\[
AC:AD=AF:AC
\]
\noindent and \(AC^{\mathrm{qu}}=\) the rectangle contained by \(AD\) and \(AF\) i. e. by \(BC-AB\) and \(BC+AB\). Hence (\textsc{Eucl.} Elem. II)
\[
AC^{\mathrm{qu}}=BC^{\mathrm{qu}}-AB^{\mathrm{qu}}
\]
\noindent and
\[
AC^{\mathrm{qu}}+AB^{\mathrm{qu}}=BC^{\mathrm{qu}}\qquad\qquad QED.
\]

\NumberedItem{82}
\indent Of the series
\[
x-\frac12x^2+\frac1{12}x^3-\frac1{144}x^4\ldots
\]
\noindent we considered the sum and found it \(=0\), if
\[
2\surd x+\frac3{16}\frac1{\surd x}-\frac{21}{1024}\frac1{\surd{.}3x}\ldots=\left(k+\frac14\right)\pi.
\]
\par\noindent\hfill Brunsv[igae, 1797] Oct. 16.

\medskip\begingroup\small
\indent An explanation and confirmation of this entry may be found above S. 388—389. Here let it only be repeated that in the third term on the left-hand side of the equation, in place of \(\surd{.}3x\) one must read \(\sqrt{x^3}\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{83}
\indent If one sets:
\[
l(1+x)=\varphi'x;\quad l(1+\varphi'x)=\varphi''x;\quad l(1+\varphi''x)=\varphi'''x,\quad\text{etc.}
\]
\noindent then one has
\[
\varphi^i x={}^3\!\surd\frac1{\frac32 i}+\cdots.
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\par\noindent\hfill Brunsv[igae, 1798] Apr.\footnotemark
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{The interruption in the entries from 16 October 1797 to April 1798 suggests that \textsc{Gauss}, when he went to Göttingen in mid-October 1797, had left the diary behind in Braunschweig. Only after his return does he resume his entries.]}
\par\endgroup

\medskip\begingroup\small
\indent In this entry, a function \(l(1+x)\) is used to form the \(i\)th iterate \(\varphi^{(i)}(x)\), which is represented by a series whose first term, the only one given, suggests that the series is intended to determine the asymptotic behavior of \(\varphi^{(i)}(x)\) for large values of the index \(i\). Which function \textsc{Gauss} means here by \(l(1+x)\) cannot be determined directly either from the entry itself or from
\par\endgroup

\clearpage\SourceLeaf{555}\ArithmeticHead{526}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent other items in the posthumous papers. One might think of identifying \(l(1+x)\) with the natural logarithm or with the function occurring in the \textit{Specimen termini medii etc.} (above, S. 172), which is denoted in art. [3.] (above, S. 174) by \(l(1+x)\), i.e., of setting in the neighborhood of \(x=0\)
\begin{equation}
l(1+x)=x-\frac{x^2}{2}+\frac{x^3}{3}-\frac{x^4}{4}+\cdots\tag*{(1)}
\end{equation}
\noindent or
\begin{equation}
l(1+x)=x-\frac{x^2}{4}+\frac{x^3}{8}-\frac9{112}x^4+\cdots;\tag*{(2)}
\end{equation}
\noindent but both these possibilities are ruled out, since, as will presently be seen, for the two functions (1), (2) the leading term of the expansion of the \(i\)th iterate differs from the one \textsc{Gauss} gives. We shall instead ask what can be inferred from \textsc{Gauss}'s leading term about the function \(l(1+x)\), if we assume that in the neighborhood of \(x=0\) an expansion of this function in the form
\begin{equation}
l(1+x)=x+a_2x^2+a_3x^3+\cdots\tag*{(3)}
\end{equation}
\noindent is possible.

If one sets
\begin{equation}
l(1+x)=x_1,\quad l(1+x_1)=x_2,\quad\ldots,\quad l(1+x_i)=x_{i+1},\quad\ldots,\tag*{(4)}
\end{equation}
\noindent then for \(x_i=\varphi^{(i)}(x)\) one has the functional or difference equation
\begin{equation}
x_{i+1}=x_i+a_2x_i^2+a_3x_i^3+\cdots.\tag*{(5)}
\end{equation}
\noindent This equation is a special case that the equation
\begin{equation}
\begin{gathered}
x_{i+1}=ax_i+\sum A_{\lambda\mu}\left(\frac1i\right)^\lambda x_i^\mu
\qquad(\lambda=1,\ \mu=0;\ \lambda+\mu\geqq1)
\end{gathered}\tag*{(6)}
\end{equation}
\noindent contains; J. \textsc{Horn} investigates the latter under the assumption \(a\ne1\) in the first part of his paper \textit{Laplacesche Integrale als Lösungen von Funktionalgleichungen}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{146}, 1915, S. 95.}. The case \(a=1\), which by (5) is precisely the one relevant to us here\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{We explain below why only form (5), and hence form (3) of the expansion of \(l(1+x)\), is relevant here.}\endgroup, was not treated by \textsc{Horn} loc. cit.; in a letter he gives the following discussion of it. Equation (5), or as we shall write it:
\begin{equation}
x_{i+1}=x_i+a_{m+1}x_i^{m+1}+a_{m+2}x_i^{m+2}+\cdots,\tag*{(7)}
\end{equation}
\noindent where \(a_{m+1}\ne0\) is required, admits a formal series of the form
\begin{equation}
x_i=\sum C_{\lambda\mu}i^{-\frac{\lambda+1}{m}}\left(\frac{\log i}{i}\right)^\mu
\qquad(\lambda,\mu=0,1,2,\ldots)\tag*{(8)}
\end{equation}
\noindent as a solution, with the coefficients in the series determined by recurrence formulas, except for \(C_{m0}\), which is to be regarded as an arbitrary constant (or a periodic function of \(i\) with period 1). For the leading coefficient \(C_{00}\) one has
\[
\begin{aligned}
x_{i+1}-x_i&=C_{00}\left\{(i+1)^{-\frac1m}-i^{-\frac1m}\right\}+\cdots\\
&=C_{00}i^{-\frac1m}\left\{\left(1+\frac1i\right)^{-\frac1m}-1\right\}+\cdots\\
&=-\frac{C_{00}}m i^{-\frac{m+1}{m}}+\cdots,
\end{aligned}
\]
\[
a_{m+1}x_i^{m+1}+\cdots=a_{m+1}C_{00}^{m+1}i^{-\frac{m+1}{m}}+\cdots
\]
\par\endgroup

\clearpage\SourceLeaf{556}\ArithmeticHead{527}{R}{1798 APR.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent and hence obtains it from the equation
\[
-\frac{C_{00}}m=a_{m+1}C_{00}^{m+1};
\]
\noindent thus the series (8), if we write down only the leading term, reads
\begin{equation}
x_i=\sqrt[m]{-\frac1{ma_{m+1}i}}+\cdots.\tag*{(9)}
\end{equation}

To obtain agreement with \textsc{Gauss}'s leading term, one must take
\begin{equation}
m=3,\quad a_{m+1}=-\tfrac12,\tag*{(10)}
\end{equation}
\noindent i.e., for \(l(1+x)\) an expansion in the neighborhood of \(x=0\) of the form
\begin{equation}
l(1+x)=x-\frac{x^4}{2}+x^5\mathfrak{P}(x),\tag*{(11)}
\end{equation}
\noindent where \(\mathfrak{P}(x)\) denotes an arbitrary ordinary power series convergent in the neighborhood of \(x=0\). By contrast, under assumptions (1) and (2) the leading term of the expansion (8) would be \(\frac2i\) and \(\frac4i\), respectively.

\textsc{Horn} further remarks that, with the aid of the methods he uses elsewhere, one would now have to relate the series (8) to the solutions of the difference equation (7) and, in order to obtain from (8) an asymptotic series for the \(i\)th iterate \(x_i\), determine the still arbitrary \(C_{m0}\) in such a way that the corresponding solution of (7) satisfies the initial condition \(x_0=x\).

If, however, one wishes to restrict oneself to bringing out the quantitative significance of the \textls[120]{first} term of the series (8), one needs only the much simpler methods given by L. \textsc{Leau}\footnote{\textit{Étude sur les équations fonctionnelles etc.} Theses, Paris 1897, also Annales de la Faculté des Sciences de Toulouse \textbf{11}, paper E.}. Since only the first term is given by \textsc{Gauss}, this restriction seems justified. As a further simplification we shall assume that the coefficients \(a_{m+1},\ a_{m+2},\ldots\) in equation (7) are real, and that \(x\) also denotes a real variable, an assumption that \textsc{Gauss} surely made in 1798. We now follow \textsc{Leau}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Loc. cit., Chapter III, S. 29 ff.}\endgroup.

From (7) or
\begin{equation}
x_i=x_{i-1}+a_{m+1}x_{i-1}^{m+1}+a_{m+2}x_{i-1}^{m+2}+\cdots\tag*{(7)$'$}
\end{equation}
\noindent one has
\begin{equation}
\frac1{x_i^m}=\frac1{x_{i-1}^m}-h(x_{i-1}),\tag*{(12)}
\end{equation}
\noindent where
\begin{equation}
h(x)=\frac1{x^m}-\frac1{x_1^m}=ma_{m+1}+\cdots\tag*{(13)}
\end{equation}
\noindent is holomorphic in the neighborhood of \(x=0\). From (12) it follows that
\[
\frac1{x_i^m}=\frac1{x^m}-\left\{h(x)+h(x_1)+\cdots+h(x_{i-1})\right\}
\]
\noindent or
\begin{equation}
x_i^m=\frac{x^m}{1-(h(x)+\cdots+h(x_{i-1}))x^m}.\tag*{(14)}
\end{equation}
\noindent If one sets
\begin{equation}
h(x)=ma_{m+1}(1+\delta(x)),\tag*{(15)}
\end{equation}
\par\endgroup

\clearpage\SourceLeaf{557}\ArithmeticHead{528}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent then \(\delta(0)=0\) and \(\delta(x)\) is holomorphic in the neighborhood of \(x=0\). To have a definite case in view, we assume that \(a_{m+1}\) is \textls[120]{negative}; this is indeed the case for the form (11) of \textsc{Gauss}'s \(l(1+x)\). Then, for sufficiently small positive values of \(x\), one has \textls[120]{first} \(0<x_1<x\), and \textls[120]{second}, one can choose \(x\) so small that \(|\delta(x)|<K<1\). Let a region of positive values of \(x\) delimited in this way be called \(G\). If \(x\) lies within \(G\), then the same is true of each \(x_i\), and consequently \(|\delta(x_i)|<K<1\) also holds; thus by (14) and (15) we have
\begin{equation}
x_i^m=\frac{x^m}{1-ima_{m+1}x^m\left(1+\frac1i(\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1}))\right)},\tag*{(16)}
\end{equation}
\noindent and since
\[
\frac1i|\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1})|<K<1
\]
\noindent holds, it follows that \(\displaystyle\lim_{i\to\infty}x_i^m=0\), and hence also that \(\displaystyle\lim_{i\to\infty}x_i=0\). Thus, given a value in the region \(G\) for \(x\) and an arbitrarily small positive \(\varepsilon\), one can choose \(k\) so large that for \(i\geqq k\), \(|\delta(x_i)|<\varepsilon\). Then one has
\[
\frac1i|\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1})|<\frac{kK+(i-k)\varepsilon}{i},
\]
\noindent where, as \(i\to\infty\), the right-hand side has the limit \(\varepsilon\). If one now writes (16) in the form
\[
ix_i^m=\frac1{-ma_{m+1}+\frac1{ix^m}-ma_{m+1}\frac1i\bigl(\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1})\bigr)},
\]
\noindent then one sees that \(ix_i^m\) differs from \(-\frac1{ma_{m+1}}\) by arbitrarily little if \(i\) is chosen sufficiently large. Thus, if \(x\) belongs to the region \(G\), one has
\[
\lim_{i\to\infty}ix_i^m=-\frac1{ma_{m+1}},
\]
\noindent or, written somewhat differently,
\begin{equation}
\lim_{i\to\infty}\sqrt[m]{i}\left(x_i-\sqrt[m]{-\frac1{ma_{m+1}i}}\right)=0,\tag*{(17)}
\end{equation}
\noindent thus in particular for \textsc{Gauss}'s case (10)
\begin{equation}
\lim_{i\to\infty}\sqrt[3]{i}\left(\varphi^{(i)}(x)-\sqrt[3]{\frac1{\frac32 i}}\right)=0.\tag*{(18)}
\end{equation}

\textsc{Gauss} undoubtedly set up, for his function \(l(1+x)\), the series (8) or (9) by formal means and in doing so had the limit (18) in view. As we have seen, the information in our diary entry implies for \(l(1+x)\) only the form (11). That in fact only the assumed form (3) for the representation of \(l(1+x)\) in the neighborhood of \(x=0\) agrees with the information in the diary note is clear from the fact that for the assumed form
\begin{equation}
l(1+x)=a_1x+a_2x^2+\cdots,\tag*{(3)$'$}
\end{equation}
\noindent where \(a_1\ne1\), and thus for the difference equation
\begin{equation}
x_{i+1}=a_1x_i+a_2x_i^2+\cdots,\tag*{(5)$'$}
\end{equation}
\noindent if \(0<|a_1|<1\) is assumed, according to \textsc{Koenigs} (\textit{Recherches sur les intégrales de certaines équations}
\par\endgroup

\clearpage\SourceLeaf{558}\ArithmeticHead{529}{R}{1798 APR.—1798 MAI.}
\begingroup\small
\noindent\textit{fonctionnelles}, Annales de l'École Norm. Sup. 2. series \textbf{1}, 1884, Supplém. S. 1) the equation
\[
\lim_{i\to\infty}\frac{x_i}{a_1^i}=B(x)
\]
\noindent holds, where \(B(x)\) is holomorphic in a neighborhood of \(x=0\), has a zero of the first order at \(x=0\), and satisfies \(B'(0)=1\).

Cf. the historical remarks above, S. 443, 444.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{84}
\indent Classes exist in every order; and hence the representability of numbers as sums of three squares has been put on a sound theoretical footing.
\par\noindent\hfill Brunsv[igae, 1798] Apr.

\medskip\begingroup\small
\indent \textsc{Gauss} probably deliberately wrote \textls[120]{order} here instead of, as one would at first expect, \textls[120]{genus}, because in art. 287. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 336, the proof is given separately for each of the two orders (properly and improperly primitive). To be quite exact, it should read: Classes exist in every genus of every order. Cf. the statement in Werke I, S. 476, in the remark on art. 287. III of the \textit{Disquisitiones arithmeticae}, »They were first established by proof in the month of April 1798«.
\par\noindent\hfill\textsc{Klein.}\quad\textsc{Bachmann.}
\par\endgroup

\NumberedItem{85}
\indent We have found a genuine proof of the composition of forces.
\par\noindent\hfill Gotting[ae, 1798] Mai.

\medskip\begingroup\small
\indent No notes relating to this proof have been found among the posthumous papers, but it is mentioned in a letter from F. L. \textsc{Wachter} to \textsc{Gauss}, dated Altenburg, 16. December 1814. It reads:

»\,.\ .\ . I called \textsc{Duchayla}'s proof of the parallelogram of forces incorrect because, in the form that \textsc{Poisson} gave it in his work on mechanics, it lacks the force of a proof. Your proof seems to me still to be essentially different, because it rests strictly on the concept of a rigid plane, whereas \textsc{Poisson} \textls[120]{expressly} relies only on the proposition: that it is immaterial at which point of a rigid line a force acts, and this proposition seems to me entirely inadequate .\ .\ .«.

On \textsc{Wachter}, cf. P. \textsc{Stäckel}, Mathematische Annalen \textbf{54}, 1901, S. 49. \textsc{Duchayla}'s essentially geometric proof is found in the Correspondance de l'école polytechnique, Nr. 4, Paris 1808; \textsc{Poisson} gave it an analytical form in his \textit{Traité de mécanique}, Paris 1811, T. I, S. 11.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup
\par\bigskip\noindent X1.\hfill67\hspace*{.14\linewidth}

\clearpage\SourceLeaf{559}\ArithmeticHead{530}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{86}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\indent The theorem of \textsc{la Grange} on the transformation of functions\footnotemark\ extends to functions of any number of variables.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{The manuscript reads \textls[120]{function}.]}
\par\noindent\hfill Gotting[ae, 1798] Mai.
\par\endgroup

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\indent No note that could be relevant here is found among the posthumous papers, but in the letter printed above on S. 429, addressed to \textsc{Hindenburg} and dated 8. October 1799, \textsc{Gauss} mentions the generalization indicated here of the inversion formula of \textsc{Lagrange}\footnote{That this indeed concerns the inversion theorem of \textsc{Lagrange} is put beyond doubt by the fact that, as the manuscript shows, \textsc{Gauss} originally intended, instead of \textls[120]{transformation}, to write \textls[120]{reversion}.} and remarks that he had in the meantime become acquainted with the method of \textsc{Laplace} for proving this formula, a method that was still unknown to him in April 1797. Now section VIII of the same treatise by \textsc{Laplace}, in section VII of which that method is developed (see the second footnote on S. 430), contains a generalization of \textsc{Lagrange}'s proposition to functions of two or more variables\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{A simplified presentation of this generalization of \textsc{Laplace}'s is given by G. \textsc{Darboux}, \textit{Sur la série de Laplace}, Comptes Rendus de l'Acad. des Sciences \textbf{68}, Paris 1869, S. 324, cf. also T.-J. \textsc{Stieltjes}, \textit{Sur une généralisation de la série de Lagrange}, Annales de l'École Normale (3) \textbf{2}, 1885, S. 93.}\endgroup. Thus \textsc{Gauss} certainly drew on \textsc{Laplace} in his generalization. This is especially noteworthy because \textsc{Gauss} at about this time, that is, roughly in the first half of the year 1798, first began to study the writings of \textsc{Laplace}; cf. note Nr. 88 and the accompanying remarks.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{87}
\indent Series
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{equation}
1+\frac14+\left(\frac{1\,.\,1}{2\,.\,4}\right)^2+\left(\frac{1\,.\,1\,.\,3}{2\,.\,4\,.\,6}\right)^2+\text{etc.}=\frac4\pi\tag*{[1]}
\end{equation}
\par\endgroup
\noindent together with the general theory of series involving the sines and cosines of angles increasing in arithmetic progression.
\par\noindent\hfill[1798] Jun.

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}
\indent Which parts of the general theory of trigonometric series \textsc{Gauss} had in mind when he wrote the foregoing note is apparent from the opening words of the letter printed above on S. 433, written to \textsc{Schumacher} on 5. February 1850. Thus what was at issue was the »method of determining the degree of convergence« of such a series, i.e., the investigation of the asymptotic behavior of the general term for large values of the index, and in particular in the expansion of the equation of the center in sines of multiples of the mean anomaly. Indeed, we also know, for example, from the remarks on \textsc{Ulugh-Beigh}'s tables\footnote{\textsc{Gauss} had communicated these remarks by letter in the spring of 1799 to v. \textsc{Zach}; cf. the precise details above on S. 444 in the Remarks on the \textit{Correspondence} of the \textit{Reihenlehre}.}, that these investigations of \textsc{Gauss} go back to the last years of the eighteenth century. The study of the writings of \textsc{Laplace}, in which
\par\endgroup

\clearpage\SourceLeaf{560}\ArithmeticHead{531}{R}{1798 MAY.—1798 JUN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent \textsc{Gauss} was engaged, as diary entries Nr. 86 and Nr. 88 attest, around the time in question here, was also of importance for these investigations.

The appearance of series [1] can also be reconciled with these historical findings. This series for \(\frac4\pi\) was also entered by \textsc{Gauss} in his copy of the second volume of \textsc{Schulze}'s collection of tables, with the addition »\textsc{Euler}, H. d. l'A. 1778, p. 609«. In fact, one finds in the Histoire de l'Académie des Sciences for the year 1778 (Paris 1781), beginning on S. 603 of the Mémoires: \textit{Extraits de différentes lettres de M. Euler à M. le Marquis de Condorcet}, and in the third letter (of 12./23. September 1776), which begins on S. 606, on S. 609 (L. \textsc{Euleri} Opera omnia, ser. I, vol. 18, S. 77) series [1] is, by consideration of integrals of the form
\[
\int_0^1 dx\left(\log\frac1x\right)^\lambda=\int_0^\infty u^\lambda e^{-u}\,du,
\]
\noindent hence of \(\Pi\)-functions (in the notation of the \textit{Disquisitiones circa seriem}, 1812, Werke III, S. 151), obtained. Since trigonometric series do not come into play in this derivation, \textsc{Gauss}, when he wrote the diary entry, must have had a procedure different from \textsc{Euler}'s in mind. Moreover, in \textsc{Schulze}'s \textit{Tafeln}, alongside series [1], the series
\begin{equation}
1+\frac{1\,.\,1}{2\,.\,4}+\frac{1\,.\,1\,.\,3\,.\,3}{2\,.\,4\,.\,4\,.\,6}+\frac{1\,.\,1\,.\,3\,.\,3\,.\,5\,.\,5}{2\,.\,4\,.\,4\,.\,6\,.\,6\,.\,8}+\cdots\text{ to infinity}=\frac4\pi\tag*{[2]}
\end{equation}
\noindent is also entered; \textsc{Gauss} thus probably arrived at \textls[120]{both} series by a single procedure based on an expansion into a trigonometric series. No record is to be found in the posthumous papers that sheds light on this, so one must rely on conjecture. Now, in the same year from which our diary entry also dates, \textsc{James Ivory} published a paper\footnote{J. \textsc{Ivory}, \textit{A new series for the rectification of the Ellipsis; together with some observations on the Evolution of the Formula} \((a^2+b^2-2ab\cos\Phi)^n\), Transactions of the Royal Society of Edinburgh \textbf{4}, 1798, Part II, S. 177—190. This little-known paper is referred to by H. \textsc{Burkhardt}, \textit{Encyklopädie der mathem. Wissenschaften} II A 12, S. 883.}, in which that series of \textsc{Euler}'s, [1], is derived by a method that lies within a circle of ideas entirely familiar to \textsc{Gauss} and that, with the necessary modifications, can also be used to derive series [2]. It is based on the trigonometric expansion given by \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{J. L. \textsc{Lagrange}, \textit{Solution de différents problèmes de calcul intégral}, Miscell. Taurin. \textbf{3}, 1762—1765, Oeuvres I, Paris 1867, S. 469, in particular S. 620 ff.; \textit{Recherches sur les inégalités des Satellites de Jupiter}, Prix de l'Académie des Sciences \textbf{9}, Paris 1766, Oeuvres VI, Paris 1873, S. 63, in particular S. 88.}\endgroup
\begin{equation}
\begin{aligned}
(a^2+b^2-2ab\cos\theta)^n&=(a-be^{\theta\sqrt{-1}})^n(a-be^{-\theta\sqrt{-1}})^n\\
&=P+2Q\cos\theta+2R\cos2\theta+\cdots\text{ to infinity},
\end{aligned}\tag*{(3)}
\end{equation}
\noindent whose coefficients \(P,Q,R,\ldots\) are represented in the form of power series in the quantity \(\frac ba\). This expansion was very well known and celebrated, especially for its astronomical applications; \textsc{Gauss} will have known it in 1798 just as well as \textsc{Ivory}. According to art. 6. of the \textit{Disquisitiones circa seriem} of 1812, where \textsc{Gauss} reproduces this expansion, one has in particular for the part independent of \(\theta\)
\begin{equation}
\begin{aligned}
P&=\frac1{2\pi}\int_0^{2\pi}(a^2+b^2-2ab\cos\theta)^n\,d\theta\\
&=\frac1\pi\int_0^\pi(a^2+b^2-2ab\cos2\varphi)^n\,d\varphi
\end{aligned}\tag*{(4)}
\end{equation}
\par\bigskip\noindent\hfill67*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{561}\ArithmeticHead{532}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent the twofold representation (see Werke III, S. 128, 129)
\begin{equation}
\begin{aligned}
P&=a^{2n}F\left(-n,-n,1,\frac{b^2}{a^2}\right)\\
&=(a+b)^{2n}F\left(-n,\frac12,1,\frac{4ab}{(a+b)^2}\right).
\end{aligned}\tag*{(5)}
\end{equation}
\noindent Drawing freely on \textsc{Ivory}'s paper, one can now give the proof of the expansions [1] and [2] as follows.

If \(\varphi\) denotes the eccentric anomaly and \(x\) the eccentricity of an ellipse whose major axis is equal to 1, then one has
\[
1-x^2\cos^2\varphi=1-\frac{x^2}{2}-\frac{x^2}{2}\cos2\varphi=a^2+b^2-2ab\cos2\varphi,
\]
\noindent for
\[
a=\frac{1+\sqrt{1-x^2}}2,\quad b=\frac{1-\sqrt{1-x^2}}2,\quad x^2=\frac{4ab}{(a+b)^2},
\]
\noindent so that \(x\) appears as the ratio of the geometric mean to the arithmetic mean of \(a,b\) (\textsc{Landen} transformation). For \(n=\frac12\), one obtains from (4), using the first series representation in (5), for the complete elliptic integral of the second kind, i.e., for half the perimeter of the ellipse:
\[
\begin{aligned}
&\int_0^\pi(1-x^2\cos^2\varphi)^{\frac12}\,d\varphi\\
&=\int_0^\pi(a^2+b^2-2ab\cos2\varphi)^{\frac12}\,d\varphi\\
&=a\pi\biggl(1+\left(\frac12\right)^2\frac{b^2}{a^2}+\left(\frac{1\,.\,1}{2\,.\,4}\right)^2\frac{b^4}{a^4}\\
&\hspace{3em}+\left(\frac{1\,.\,1\,.\,3}{2\,.\,4\,.\,6}\right)^2\frac{b^6}{a^6}+\cdots\biggr).
\end{aligned}
\]
\noindent If one sets \(x=1\) here, hence \(a=\frac12,\ \frac ba=1\), one obtains series [1]. For \(n=-\frac12\), and using the second series representation in (5), one obtains the expansion, often used by \textsc{Gauss}, of the complete integral of the first kind
\[
\begin{aligned}
&\int_0^\pi\frac{d\varphi}{\sqrt{1-x^2\cos^2\varphi}}\\
&=\int_0^\pi\frac{d\varphi}{\sqrt{a^2+b^2-2ab\cos2\varphi}}\\
&=\pi\biggl(1+\left(\frac12\right)^2x^2+\left(\frac{1\,.\,3}{2\,.\,4}\right)^2x^4\\
&\hspace{3em}+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^2x^6+\cdots\biggr),
\end{aligned}
\]
\noindent from which the equation
\[
\begin{aligned}
&\int_0^1d(x^2)\frac1\pi\int_0^\pi\frac{d\varphi}{\sqrt{1-x^2\cos^2\varphi}}\\
&\qquad=1+\left(\frac12\right)^2\cdot\frac12+\left(\frac{1\,.\,3}{2\,.\,4}\right)^2\cdot\frac13+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^2\cdot\frac14+\cdots
\end{aligned}
\]
\noindent follows. On the left-hand side, after interchanging the order of integration, one immediately finds the value \(\frac4\pi\), whereby expansion [2] is obtained. The supposition that the procedure of \textsc{Gauss} may have been similar to the one followed here is also supported by the fact that in art. [3.] of section [VII.] of the \textit{Reihenlehre}, where the convergence of the expansion of the equation of the center is discussed (see above S. 423), expansion (3) is used for \(n=-\frac12\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{562}\ArithmeticHead{533}{R}{1798 IUN.—1798 IUN. OR IUL.}
\NumberedItem{88}
\indent The calculus of probabilities defended against \textsc{La Place}.
\par\noindent\hfill Gott[ingae, 1798] Iun. 17.

\medskip\begingroup\small
\indent \textsc{Gauss} refers directly to this entry in two passages in his letters, namely in the letter to \textsc{Olbers} of 24 January 1812 (printed in Werke VIII, S. 140) and in the one to \textsc{Laplace} of 30 January 1812 (printed on S. 371 of this volume). To \textsc{Olbers}, \textsc{Gauss} writes: »I find among my papers that in June 1798 .\ .\ .\ .\ .\ .\ . I first saw \textsc{Laplace}'s method and pointed out its incompatibility with the principles of the calculus of probabilities in a brief notebook on my mathematical work« and the letter to \textsc{Laplace} says (see above S. 373): »the month of June 1798 is the time when I related it [namely the method of least squares] to the principles of the calculus of probabilities«. It follows that our entry concerns the method discussed by \textsc{Gauss} in art. 186. of the \textit{Theoria motus} (1809, Werke VII, 1906, S. 254), namely the method of \textsc{Laplace-Boscovich}, which \textsc{Laplace} sets out in section XI of his treatise \textit{Sur quelques points du Système du monde}, Histoire de l’Académie des Sciences, Année 1789, Paris 1793, Mémoires etc. S. 32, and that \textsc{Gauss} became acquainted with this treatise in June 1798. Cf. also the introduction to the paper by A. \textsc{Galle} »\textsc{Gauss} als Geodät«, Werke XI 2.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{89}
\indent The problem of elimination solved in such a way that nothing more could be desired.
\par\noindent\hfill Gott[ingae, 1798] Iun.

\medskip\begingroup\small
\indent \textsc{Gauss} worked on elimination theory, to which diary entry Nr. 36 of 16 September 1796 already refers, when he subjected the proofs of the fundamental theorem of algebra given by his predecessors \textsc{Euler} and \textsc{Lagrange} to critical examination. (Cf. diary entry Nr. 80 of October 1797.) In art. 8. of the \textit{Dissertation} (1799, Werke III, S. 13) we read, in the discussion of \textsc{Euler}'s proof: »Moreover, it seems worthwhile to investigate more deeply and in the greatest generality those formulas that express \(\alpha,\beta\) etc. rationally in terms of \(u,B,C\) etc.; on another occasion I shall undertake to discuss this matter and others pertaining to elimination theory (a subject by no means exhausted) at greater length«. On \textsc{Lagrange} and his criticism of \textsc{Euler}'s proof, \textsc{Gauss} gives his views in art. 12. of the \textit{Dissertation} (Werke III, S. 20). The remark by \textsc{Pfaff} in the letter of 8 July 1799 printed above, at the bottom of S. 104 and on S. 105 of this volume, also refers to this point.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{90}
\indent Various rather elegant points concerning the attraction of a sphere.
\par\noindent\hfill[1798 Iun. or Iul.]

\clearpage\SourceLeaf{563}\ArithmeticHead{534}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{91a}
\[
\begin{aligned}
&1+\frac19\frac{1\,.\,3}{4\,.\,4}+\frac1{81}\frac{1\,.\,3\,.\,5\,.\,7}{4\,.\,4\,.\,8\,.\,8}+\frac1{729}\frac{1\,.\,3\,.\,5\,.\,7\,.\,9\,.\,11}{4\,.\,4\,.\,8\,.\,8\,.\,12\,.\,12}\ldots=1{,}02220\ldots\\
&\qquad=\frac{1{,}3110\ldots}{3{,}1415\ldots}\surd6\left[=\frac\varpi2\frac1\pi\sqrt6\right].
\end{aligned}
\]
\par\noindent\hfill[1798] Iul.

\NumberedItem{91b}
\[
\operatorname{arc.\,sin\,lem.}\sin\varphi-\operatorname{arc.\,sin\,lem.}\cos\varphi=\varpi-\frac{2\varphi\varpi}\pi
\]
\[
\begin{aligned}
\operatorname{sin\,lemnisc.}[a]&=0{,}95500598\sin[a]\\
&\quad-0{,}0430495\ \sin3[a]\\
&\quad+0{,}0018605\ \sin5[a]\\
&\quad-0{,}0000803\ \sin7[a]
\end{aligned}
\]
\[
\begin{aligned}
\sin^2\operatorname{lem.}[a]&=0{,}4569472=\frac\pi{\varpi\varpi}\\
&\quad-[0{,}4569472]\cos2[a]\ldots
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{arc.\,sin\,lem.}\sin\varphi
&=\frac\varpi\pi\varphi+\left(\frac\varpi\pi-\frac2\varpi\right)\sin2\varphi\\
&\quad+\left(\frac{11}2\frac\varpi\pi-\frac{12}\varpi\right)\sin4\varphi+\ldots
\end{aligned}
\]
\[
\begin{aligned}
\sin^5[\varphi]&=0{,}4775031\sin[\varphi]\\
&\quad+0{,}03\,.\,.\,.\,.\,.\,.\ [\sin3\varphi]\\
&\quad .\quad .\quad .\quad .\quad .\quad .
\end{aligned}
\]

\medskip\begingroup\small
\indent The notes in Nr. 91a and b are very closely connected with the notes printed above on S. 168 ff. in artt. [4.]—[6.]. The series in Nr. 91a is found in art. [5.], above on S. 169, which reproduces the notes on the back of the Leiste title page, and is used there to calculate \(\frac\varpi\pi\); \textsc{Gauss} later (in November 1799) wrote it down again on S. 7 of Scheda Ac (printed above on S. 184, equation [3]).

The trigonometric series in Nr. 91b are found in substance in art. [4.], above on S. 168. In the expansion of \(\operatorname{arc\,sin\,lem}s\), \(s=\sin\varphi\) is set here and \(\varphi\) is understood to be in arc measure, whereas on S. 168 \(\varphi\) is expressed in degrees; hence the first term to the right of the equals sign is \(\frac\varpi\pi\varphi\) here and \(\varphi^0\) there. For the coefficient of \(\sin2\varphi\), two series expansions are given on S. 9 of Scheda Ac and printed above on S. 184, Gln. [4], [5]. The expansion in art. [6.], above on S. 170, appears as the direct inversion of the formula given here for \(\operatorname{arc\,sin\,lem}\sin\varphi\) if one interchanges \(\varphi\) and \(\chi\) there, thus setting \(\operatorname{sin\,lem}\chi=\operatorname{sin\,circ}\varphi\). In the expansion of \(\operatorname{sin\,lem}a\), here as on S. 168, on \textls[120]{both} sides of the equation, \(a\) is to be taken in degree measure; thus, to convert to arc measure, one would have to put, in place of \(180^0\), half the length of the lemniscate \(\varpi\) on the left of the equals sign, but half the circumference of the circle \(\pi\) on the right. Cf. the remark on the following Nr. 92.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{564}\ArithmeticHead{535}{R}{1798 IUL.}
\NumberedItem{92}
\indent On the lemniscate we have obtained most elegant results surpassing all expectations, and indeed by methods that open up an entirely new field to us.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent The results announced here are found in Scheda Aa, which was begun in July 1798. Under the heading \textit{First notebook. On the lemniscate curve}, a summary of earlier formulas begins on S. 3 of the notebook; it is printed in substance in Werke III, S. 413—415, up to the point where it says »Later Remark« (this comes from Handbook 16, Bb, S. 72). What is actually new begins on S. 6 of the notebook with the words:
\par\begingroup\normalsize
\indent »If the values of sc [i. e. circular sine] that make the quantity sl [i. e. lemniscatic sine]\(=0\) are conceived as generating an infinite product according to the known rules, and likewise the values of sc itself that make the quantity \(\mathrm{sl}=\infty\) .\ .\ .\ .\ .«
\par\endgroup
\noindent etc., as printed in Werke III, S. 415, beginning in art. [4.]. \textsc{Gauss} thus builds directly on the approaches given in Nr. 91b of the \textit{diary} and in the note above on S. 168, art. [4.], according to which \(\operatorname{sin\,lem}\varphi\) is regarded as a function of \(s=\sin\varphi\). From the zeros and poles of \(\operatorname{sin\,lem}\varphi\) and \(\operatorname{cos\,lem}\varphi\) (see above, S. 153 ff., artt. [2.], [5.], [6.]), one then obtains directly the values of \(s\) corresponding to these points, in the form of exponential quantities such as occur in the expressions for \(P\varphi,Q\varphi,p\varphi\) and \(q\varphi\) in Werke III, S. 416. \(P\varphi\) is the function introduced above on S. 168, art. [3.] and S. 170, art. [6.]; cf. Werke III, S. 416, art. [5.], a note that comes, however, not from Scheda Aa but from loose slips of paper from a later time.

The representation now obtained of \(P\varphi,Q\varphi\) in the form of singly infinite products also supplies the \textit{proof}, referred to in diary entry Nr. 63 (of 29. March 1797), of the result found at that time only by induction (cf. also above, S. 158, last line)
\[
\theta=N\varpi=e^{\frac\pi2},
\]
\noindent it thus did indeed bring with it, as \textsc{Gauss} had predicted at the time, \textit{most important advances in analysis}. That \textsc{Gauss} carried out this verification immediately is shown by a table of the values of \(e^{\frac12 k\pi}\) and \(e^{-\frac12 k\pi}\) for \(k=1,2,3,4,5,6\), recorded in Scheda Aa but not included in Werke III, and then, on S. 8—13 of the notebook, by the very accurate calculation, printed in Werke III from S. 431 (beginning with »\textit{Here now is the computation for} \(e^{\frac12\pi}\)«) through S. 432, of \(e^{\frac12\pi}\) and \(e^{-\frac12\pi}\). Between these are (still on S. 7 of the notebook) the partial fraction representation reproduced in Werke III, S. 417, art. [6.], and (on S. 8 of the notebook) the expansion of the lemniscatic sine that concludes art. [6.], specifically in the form:
\[
\mathrm{sl}\,\varphi=\frac\pi\varpi\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\,\mathrm{sc}\,\varphi-\frac\pi\varpi\frac4{e^{\frac32\pi}-e^{-\frac32\pi}}\,\mathrm{sc}\,3\varphi\quad\text{etc.}
\]
\noindent This is thus exactly the expansion of \(\operatorname{sin\,lem}\varphi\) given in Nr. 91b and above on S. 168 in terms of the sines of multiples of \(\varphi\), except that the coefficients, which were given there only numerically, appear here in an analytic form that shows the general law. But here too \textsc{Gauss} understood \(\varphi\) to be in degree measure on both sides of the equation (cf. the remark on Nr. 91); in printing it in Werke III, S. 417, the editor \textsc{Schering} converted both sides to arc measure; the quantity he denoted by \(\psi\)
\par\endgroup

\clearpage\SourceLeaf{565}\ArithmeticHead{536}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\noindent thus has the value
\[
\psi=\frac{\varphi^0}{180^0}.
\]

With the same changes from the manuscript, the formulas on pages 14, 15 of the notebook for \(\log P,\ \log Q,\ \log p,\ \log q\) and \(\log\operatorname{sin\,lem}\varphi\) are then also printed in Werke III, S. 417, art. [7.]. This exhausts the notes pertaining to diary entry Nr. 92 discussed here. Cf. the remarks on entries 94, 95, 98.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{93}
\indent Solution of the ballistic problem.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent The posthumous papers contain no notes relating to this problem. On the other hand, \textsc{Gauss}, in a letter written on 15. August 1842 to \textsc{Encke}, expressed some thoughts on how ballistic \textls[120]{experiments} are to be conducted. This letter, along with \textsc{Encke}'s inquiry that preceded it, may be found printed among the supplements on physics, Werke XI 1, S. 49 ff.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{94}
\indent I have made the theory of comets more perfect.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent The developments in Scheda Aa pertaining to the theory of lemniscatic functions, which extend through S. 15 and were discussed under Nr. 92, are followed on S. 16 by the heading \textit{Second notebook. On the motion of comets.} Under this heading, however, one finds the differential equations of the two-body problem for the \textls[120]{Earth} and developments based on them, which extend to S. 20 of the notebook and scarcely go beyond the derivation of the law of areas and the vis viva integral; they contain nothing that relates specifically to the motion of comets. \textsc{Gauss}'s investigations on the determination of cometary orbits belong to a later period.
\par\noindent\hfill\textsc{Klein. Brendel.}
\par\endgroup

\NumberedItem{95}
\indent A new field in analysis has opened up to us, namely the investigation of functions etc.
\par\noindent\hfill[1798] Oct.

\medskip\begingroup\small
\indent After the notes mentioned under Nr. 94, we again find on S. 21 ff. of Scheda Aa developments in the theory of lemniscatic functions, which are to be connected with the advances announced here. What is on S. 21, 22 of the Scheda is printed in Werke III, S. 418, as far as art. [7.] extends. There then follow on S. 23—25 of the Scheda calculations by which, from the expansions of \(\log P,\ \log Q\), analogous trigonometric series expansions for \(P,Q\) themselves are to be
\par\endgroup

\clearpage\SourceLeaf{566}\ArithmeticHead{537}{R}{1798 IUL.—1798 OCT.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent obtained. At first this is achieved by finding the coefficients numerically; thus on S. 25, for example, one finds
\[
\begin{array}{r@{\;}r@{\quad}r@{}c@{}l@{\;}l}
P\varphi={}&0{,}8346268416&7407316&.&4&\sin\varphi\\
{}+{}&62694861&2274007&.&5&(\sin\varphi)^3\\
{}+{}&874&5689900&.&5&(\sin\varphi)^5\\
{}+{}&&238&.&56&(\sin\varphi)^7,
\end{array}
\]
\noindent where, as is noted on S. 24, the coefficient of \(\sin\varphi\) is nothing other than \(\frac\varpi\pi\), and from this, in turn, the form
\[
\begin{array}{r@{\;}r@{\quad}r@{\;}l}
P\varphi={}&0{,}8393290109&26691403&\sin\varphi\\
{}-{}&15673988&60966741&\sin3\varphi\\
{}+{}&54&66056449&\sin5\varphi\\
{}-{}&&\ldots37&\sin7\varphi
\end{array}
\]
\noindent is obtained. The law governing the coefficients in this expansion and in the analogous one for \(Q\varphi\) is one that \textsc{Gauss} seems to have found by numerical induction, as the calculations on S. 29—33 for \(e^{-\frac14\pi},\ e^{-\pi},\ e^{-\frac94\pi}\) show. On S. 27 and 28 one finds the formulas printed in Werke III, S. 418, in art. [8.], for \(\operatorname{sin\,lem}\varphi,\ P\varphi,\ Q\varphi\)\footnote{In the printed version these too have been reduced to radian measure on both sides.}. These final representations of \(P,Q\):
\begin{equation}
\left\{\begin{aligned}
P\varphi&=2^{\frac34}\surd\frac\pi\varpi\left(\frac{\sin\varphi}{e^{\frac14\pi}}-\frac{\sin3\varphi}{e^{\frac94\pi}}+\frac{\sin5\varphi}{e^{\frac{25}4\pi}}-\ldots\right),\\[1ex]
Q\varphi&=\frac{\sqrt{\frac\pi\varpi}}{2^{\frac14}}\left(1+\frac{2\cos2\varphi}{e^\pi}+\frac{2\cos4\varphi}{e^{4\pi}}+\ldots\right)
\end{aligned}\right.\tag*{(*)}
\end{equation}
\noindent \textsc{Gauss} probably substituted into the equation recorded on S. 23 of the Scheda
\[
\begin{aligned}
\frac d{[d\varphi]}\frac PQ&=\frac1Q\frac{dP}{d\varphi}-\frac P{QQ}\frac{dQ}{d\varphi}=\surd\left(1-\frac{P^4}{Q^4}\right)\\
QP'-PQ'&=\surd(Q^4-P^4)
\end{aligned}
\]
\noindent and thereby confirmed (cf. also the Leiste note above, S. 167, art. [2.]).

The series given for \(P,Q\) also yield at once the series recorded immediately afterward on S. 28 of the Scheda (as in the printed version in Werke III, S. 418, art. [8.])
\begin{equation}
\left\{\begin{aligned}
\surd\frac\varpi\pi&=1-2e^{-\pi}+2e^{-4\pi}-2e^{-9\pi}+\ldots,\\[1ex]
\frac12\surd\frac\varpi\pi&=e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}4\pi}+\ldots,
\end{aligned}\right.\tag*{(**)}
\end{equation}
\noindent which establish the connection between the lemniscatic period and the series proceeding in powers of \(e^{-\pi}\) and \(e^{-\frac14\pi}\), respectively, whose exponents are the square numbers. The note on S. 26 of the Scheda\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Cf. above, S. 277.}\endgroup
\par\bigskip\noindent X1.\hfill68\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{567}\ArithmeticHead{538}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\indent »Investigation of the factors of the infinite progression
\[
1+x+x^3+x^6+x^{10}+x^{15}+x^{21}+\text{etc.}=S\text{«}
\]
\noindent shows that \textsc{Gauss} was prompted by the discovery of the two series (**) to compare his earlier investigations of power series whose exponents form an arithmetic progression of the second order. Traces of such investigations are found in art. [9.] of the \textit{Exercitat. mathem.} (1796), above, S. 142, in the diary entry Nr. 58 of 16. Februar 1797, which in turn points back to Nr. 7 of 24. Mai 1796, and in an oral tradition (Werke III, S. 493, lines 3—6), according to which \textsc{Gauss} is said to have known the relations between the arithmetic-geometric mean and the power series whose exponents are square numbers as early as 1794. Here, then, \textsc{Gauss} could \textls[120]{suspect} a connection between the lemniscatic period and the arithmetic-geometric mean, a connection that became a \textls[120]{certainty} for him in the diary entry Nr. 98 of 30. Mai 1799 (``will \textls[120]{certainly} be opened'' is what it says there, as if in confirmation of the ``.\ .\ . has opened up to us'' that stands here).

The series (**) were in fact used at once by \textsc{Gauss} to calculate the value of \(\surd\frac\varpi\pi\) to 26 decimal places (S. 28 of the Scheda, printed with the order changed in Werke III, S. 418, 419, art. [8.]), and on a slip of paper dating from about the same time (in Fh, Nr. 2, Box 50, the same one on which the series printed in Werke III, S. 420, art. [12.] are recorded) this number is squared\footnote{It says there:
\par\medskip\begingroup\normalsize\centering
Squaring the number \(0{,}91357913815611682140724\)\par\endgroup
\medskip\noindent and as the result of the calculation
\[
\left[\frac\varpi\pi=\right]0{,}8346268416740731872812057352513.
\]
}, and thus \(\frac\varpi\pi\) is calculated by means of the squared series (**). The comparison of
\[
\frac\varpi\pi=4\left(e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}4\pi}+\ldots\right)^2
\]
\noindent with the series recorded, for example, in the Leiste (see above, S. 176, Gl. [6.])
\[
4\left(z^{\frac12}+z^{\frac92}+z^{\frac{25}4}+\ldots\right)^2
\]
\noindent then suggests itself very readily; they agree for \(z=e^{-\frac12\pi}\).

We may therefore regard the following as the discoveries underlying entry Nr. 95: The establishment of the trigonometric series expansions for the numerator and denominator of the lemniscatic sine, which agree essentially with \textsc{Jacobi}'s theta functions for the lemniscatic case, the representation of the lemniscatic period by series whose exponents are the square numbers, and possibly, following this, the resumption of the investigations of the arithmetic-geometric mean (cf. above, S. 172 ff. and the associated remarks on S. 260, 261). The path that \textsc{Gauss} took in developing the theory of lemniscatic functions in 1798 is brightly illuminated by the remark that \textsc{Gauss} makes, in the letter to \textsc{Bessel} of 30. März 1828 printed above on S. 248, with reference to \textsc{Abel}. Cf. sections III and IV of the paper »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X 2.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{568}\ArithmeticHead{539}{R}{1798 OCT.—1799 APR. 8.}
\NumberedItem{96}
\indent We have begun to consider higher forms.
\par\noindent\hfill Br[unsvigae] Febr. 14. 1799.

\medskip\begingroup\small
\indent The same date is also found in Werke I, S. 476, remark on art 266. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 299. In Scheda Ab, begun in November 1798, one finds a series of notes relating to ternary quadratic forms, beginning with the words:
\par\begingroup\normalsize
\indent Functions of this kind
\[
ax^2+a'x^{\prime2}+a''x^{\prime\prime2}+2bx'x''+2b'xx''+2b''xx'
\]
\noindent we call higher forms.
\par\endgroup
\noindent\hfill\textsc{Klein.}
\par\endgroup

\providecommand{\DiaryBracketNote}[2]{\textnormal{[#1)]}\begingroup\GaussNewcommand{\thefootnote}{[#1)}\stepcounter{footnote}\footnotetext{#2]}\endgroup}
\providecommand{\DiaryMoon}{\tikz[baseline=-.15ex,x=.65ex,y=.65ex]{\draw[line width=.35pt] (.32,.6)..controls(-.42,.6)and(-.42,-.6)..(.32,-.6)..controls(-.18,-.44)and(-.18,.44)..(.32,.6);}}
\providecommand{\DiaryAquarius}{\tikz[baseline=-.1ex,x=.4ex,y=.4ex]{\draw[line width=.45pt](0,.7)--(.3,.9)--(.6,.7)--(.9,.9)--(1.2,.7)--(1.5,.9);\draw[line width=.45pt](0,.1)--(.3,.3)--(.6,.1)--(.9,.3)--(1.2,.1)--(1.5,.3);}}
\NumberedItem{97}
\indent We have derived new \textls[120]{exact} formulas for parallax.
\par\noindent\hfill Br[unsvigae, 1799] Apr. 8.

\medskip\begingroup\small
\indent \textsc{Gauss} recorded these formulas (for lunar parallax) in various places, namely, as was his custom, on blank leaves of books in his library. The following entry, which seems to be directly connected with our diary note, is found on the rear endpapers of \textsc{Klügel}'s \textit{Analytischer Geometrie}, 1770, (Nr. 739 of the \textsc{Gauss} library):
\par\begingroup\normalsize
\indent If the Moon's declination \(=d\), its hour angle \(=h\), the horizontal parallax \(=\pi\), and the latitude \(=\varphi\), then one has (exactly)
\[
\operatorname{cotg}\text{ par[allax] in r[ight] asc[ension]}=\frac{\cos d}{\cos\varphi\sin h\sin\pi}-\operatorname{cotg}h
\]
\indent Diameter at the horizon \(=\Delta\)
\par\indent Augmented diameter \(=\Delta'\)
\[
\begin{aligned}
\sin\tfrac12\Delta'&=\frac{\sin\frac12\Delta\sin(h+p)\cos d'}{\sin h\cos d}\\[1ex]
\operatorname{tang}d'&=\frac{\sin(h+p)}{\sin h}\left(\operatorname{tang}d-\frac{\sin\pi\sin\varphi}{\cos d}\right)
\end{aligned}
\]
\begin{center}\fbox{\strut REV. GALEN}\ \DiaryBracketNote{*}{See also the inexplicable combination of letters GALEN above, S. 187, from Scheda Ac.}\end{center}
\par\endgroup

These formulas are discussed most fully in a letter that \textsc{Gauss} wrote in Braunschweig on 17. April 1799 and that is now kept in the \textsc{Darmstaedter} autograph collection of the Royal Library in Berlin. The letter reads:
\par\bigskip\noindent\hfill68*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{569}\ArithmeticHead{540}{L}{DIARY WITH EXPLANATORY NOTES.}
\indent Since my last letter I have found again the rough draft of the calculation of the occultation of \(\tau\) \DiaryAquarius\DiaryBracketNote{*}{\(\tau\) aquarii.}. I had carried it out for the most part according to the method of \textsc{Bohnenberger}\DiaryBracketNote{**}{\textit{Anleitung zur geographischen Ortsbestimmung vorzüglich vermittelst des Spiegelsextanten} by M. J. G. F. \textsc{Bohnenberger}, Göttingen 1795, §§ 187—190, S. 341 ff.}, because at the time I had not found my bearings in this work quickly enough to be able to give you the result at once, as you then wished. From this, then, I see how \textsc{Bohnenberger} calculated the parallax in longitude etc. (apart from the spheroidal shape of the Earth, which I had not taken into account at the time, because I mistakenly assumed that the horizontal par[allax] in the Berliner Jahr B[uch] applied to Berlin) and that his method is not an approximation. And indeed, the exact formulas are so easy for anyone with only moderate practice in analytical trigon[ometry] to find that it would be incomprehensible if no one had yet derived them. However, I must confess that the \textls[120]{form} in which B[\textsc{ohnenberger}] presents them\DiaryBracketNote{***}{See loc. cit. S. 346 at the bottom, or S. 350 as applicable.} seems to me less convenient than my own, although he may perhaps have thought the contrary. For he arranges matters so that one can do everything by means of the trigonometric tables; but I believe that the reason for this is a prejudice. .\ .\ . I shall therefore not publish my formulas, especially since they are probably already to be found in other books (perhaps in \textsc{Cagnoli}\DiaryBracketNote{\ensuremath{\dagger}}{\textit{Traité de Trigonométrie rectiligne et sphérique etc.} by M. \textsc{Cagnoli}, translated from the Italian by M. \textsc{Chompré}, Paris 1786.}), but I shall nevertheless always calculate with them. Here they are:
\par\smallskip
\begin{tabular}{@{\hspace{\parindent}}ll@{}}
\(\pi\)&Horizontal parallax at the equator\\
\(\pi'\)&corrected horiz. par.\\
\(\rho\)&Distance from the center of the Earth\\
\(\beta\)&Latitude of the zenith\\
\(\lambda\)&Longitude of the zenith\\
\(b\)&Latitude of the \DiaryMoon\ [Moon]\\
\(l\)&Longitude of the \DiaryMoon\\
\multicolumn{2}{@{\hspace{\parindent}}l@{}}{\(\delta=l-\lambda\)}\\
\(r\)&Semidiameter of the \DiaryMoon
\end{tabular}

\clearpage\SourceLeaf{570}\ArithmeticHead{541}{R}{1799 APR. 8.}
\noindent\begin{tabular}{@{\hspace{\parindent}}ll@{}}
\(r'\)&Augmented semidiameter\\
\(b'\)&Apparent latitude [of the Moon]\\
\(p\)&Parallax in longitude
\end{tabular}
\[
\begin{array}{r@{\quad}rcl}
\mathrm{I.}&\sin\pi'&=&\rho\sin\pi\\[1ex]
\mathrm{II.}&\operatorname{cotang}p&=&\displaystyle\frac{\cos b}{\cos\beta\sin\delta\sin\pi'}-\operatorname{cotang}\delta\\[2ex]
\mathrm{III.}&\operatorname{tang}b'&=&\displaystyle\frac{\sin\delta+p}{\sin\delta}\left(\operatorname{tang}b-\frac{\sin\pi'\sin\beta}{\cos b}\right)\\[2ex]
\mathrm{IV.}&\sin r'&=&\displaystyle\frac{\sin\delta+p}{\sin\delta}\,.\,\frac{\cos b'}{\cos b}\sin r\text{[*)].}
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\stepcounter{footnote}\footnotetext{Formulas II, III, IV agree, for \(\rho=1,\ \beta=\varphi,\ b=d,\ \delta=h,\ r=\frac12\Delta,\ r'=\frac12\Delta',\ b'=d'\), with those given above from \textsc{Klügel}. \textsc{Gauss} entered them together with the following practical formulas, in the notation used here, in his copy, acquired in 1798, of \textsc{Rösler}'s \textit{Handbuch der praktischen Astronomie}, 1788.]}\endgroup

For practical use the following formulas are the most convenient in most cases.

I. One is to find the logarithm of a number \(M\) from the formula
\[
\frac1M=\cos b-\rho\sin\pi\cos\beta\cos\delta,
\]
\noindent then one obtains
\[
\begin{array}{r@{\quad}rcl}
\mathrm{II.}&\operatorname{tang}p&=&M\rho\sin\pi\cos\beta\sin\delta\\
\mathrm{III.}&\operatorname{tang}b'&=&M\sin b\cos p-M\rho\cos p\sin\beta\sin\pi\\
\mathrm{IV.}&\sin r'&=&M\cos b'\cos p\sin r,
\end{array}
\]
\begin{quote}
(for which, \textls[120]{in every case}, the approximation
\[
r'=M\cos b'\cos p\,.\,r
\]
\noindent may be used).
\end{quote}
I have enclosed, as an example, the calculation for Seeberg using the latter formulas. I add only that what \textsc{Bohnenberger} calls \(N\) (according to my rough draft\DiaryBracketNote{**}{The notation \(N\) does not occur in \textsc{Bohnenberger}; \textsc{Gauss} probably had in mind the approximation formulas on S. 350 of the \textit{Anleitung}, in which the common denominator \(\cos B\,(\sin\frac12 A)^2\) is, in \textsc{Gauss}'s notation, equal to \(\frac1{2M}\).}) is always equal to the logarithm of \(2M\) .\ .\ .\ .\ .

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{***)}
\indent \textsc{Gauss}'s formulas are found in substance in \textsc{Bohnenberger} loc. cit. § 187, S. 344—346\footnote{\textsc{Gauss}'s notation differs somewhat from \textsc{Bohnenberger}'s; cf. the list of notations in \textsc{Bohnenberger} loc. cit. S. 345.}; the formula for parallax in longitude (II. of \textsc{Gauss}'s formulas) had, according to \textsc{Bohnenberger}'s citation, already been published by »\textsc{Lexell} in the Berliner Ephemeriden for 1777, S. 152 u. f.«.
\par\endgroup

\clearpage\SourceLeaf{571}\ArithmeticHead{542}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\indent The occultation of \(\tau\) aquarii mentioned at the beginning of our passage from the letter is probably the one that, according to the Allgemeinen geographischen Ephemeriden \textbf{3}, 1799, S. 202, took place on 13. December 1798 and was observed in Preußisch-Minden by \textsc{von Lecoq}, then a Royal Prussian colonel and quartermaster general in the Army of Neutrality. Comparison with the letters in the \textsc{Gauss} archive from \textsc{von Lecoq} to \textsc{Gauss} shows that the letter of 17. April 1799 given here in excerpt was addressed to \textsc{von Lecoq}. In his report \textit{Über die trigonometrische Aufnahme in Westphalen}\footnote{Monatliche Correspondenz \textbf{8}, 1803, S. 136 ff., S. 197 ff.} \textsc{von Lecoq} writes (S. 139): »In the astronomical part Doctor \textsc{Gauss} has been of great use to me; his calculations and letters have contributed much to my instruction .\ .\ .«.
\par\noindent\hfill\textsc{Galle.}
\par\endgroup

\NumberedItem{98}
\indent We have verified to the eleventh digit that the arithmetic-geometric mean between \(1\) and \(\surd2\) is \(=\frac\pi\varpi\); once this has been proved, an entirely new field in analysis will certainly be opened up.
\par\noindent\hfill Br[unsvigae, 1799] Mai. 30.

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{**)}
\indent The remark recorded here, whether it owes its origin to chance or to a conjecture, must have been preceded by the accurate calculation of the two quantities \(\frac\pi\varpi\) and \(M(\sqrt2,1)\). For \(\frac\pi\varpi\) this can in fact be shown. By \textsc{Euler}'s relation\footnote{See \textit{Institutiones calculi integralis} I (1768), § 334, Opera omnia, ser. I, vol. 11, S. 210, cf. above S. 150, Gl. (3), where owing to a misprint \(\frac\pi2\) stands in place of \(\frac\pi4\).}
\[
\int_0^1\frac{dx}{\sqrt{1-x^4}}\cdot\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\frac\pi4
\]
\noindent st, in fact,
\begin{equation*}
\tag*{(*)}2\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\frac\pi\varpi,
\end{equation*}
\noindent since, of course,
\[
\varpi=2\int_0^1\frac{dx}{\sqrt{1-x^4}}
\]
\GaussNewcommand{\thefootnote}{***)}
\noindent holds. The value calculated to 17 decimal places in \textsc{Stirling}\footnote{\textit{Methodus Differentialis etc.}, Londini 1730, S. 57.} for the integral \(\displaystyle\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}\), i.e. for the \textit{ordinate of the elastic curve}, was certainly known to \textsc{Gauss} at the time (cf. above S. 145); on the flyleaf of the \textsc{Leiste}, next to the approximate value \(1{,}198\pm\) of the integral (*) noted there, he wrote, in exactly the same handwriting as in diary entry Nr. 98, the signs »\(=\frac\pi\varpi\)« (see above S. 146,
\par\endgroup

\clearpage\SourceLeaf{572}\ArithmeticHead{543}{R}{1799 APR. 8—1799 SEPT.}
\begingroup\small
\noindent art. [3.]). Furthermore, the quantity \(\frac\pi\varpi\) occurs when one wishes to use the equation
\[
\sin\text{ lemn }\varphi=\sin\text{ circuli }\chi
\]
\noindent (see above S. 170, art. [6.]) to express \(\chi\) in terms of \(\varphi\) in radian measure. Finally, the representations of the numerator and denominator of the lemniscatic sine, \(P\varphi,Q\varphi\), as given in Scheda Aa (Werke III, S. 418 and above S. 537) and also in Scheda Ac (see above S. 195, equations [8], [9]), both have the factor \(\sqrt{\frac\pi\varpi}\). — With regard to \(M(\sqrt2,1)\), we know only that it occurs as an example in Scheda Ab (see above S. 174) and also in the \textsc{Leiste} (see above S. 180, though there it is \(M(1,\sqrt{\frac12})\)), but these two passages were probably written only after the remark made in diary entry Nr. 98. The impetus to consider \(M(\sqrt2,1)\) may perhaps have come to \textsc{Gauss} from a remark of \textsc{Stirling}'s, who says on S. 57 of his cited work, in Example IV: »But if its ordinate is added to the length of the elastic curve, one will obtain the number \(1{,}\ 9100\ 9889\ 4513\ 8559\ 8\), which is the semiperimeter of an ellipse having \(1\) and \(\sqrt2\) for its axes«. In fact, one has
\[
\int_0^1\frac{dx}{\sqrt{1-x^4}}+\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\int_0^1 dx\sqrt{\frac{1+x^2}{1-x^2}}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent In the treatise of 1800, in Example 4, \textsc{Gauss} calculated the value of \(M(\sqrt2,1)\) to 19 decimal places (see Werke III, S. 364).

\indent The prediction that the proof of this interplay between the lemniscatic functions and the arithmetic-geometric mean would certainly open up a new field of analysis shows how much importance \textsc{Gauss} attached to the remark of 30. Mai 1799. This is also evident from the fact that he communicated this remark to \textsc{Joh. Friedr. Pfaff} by letter. It is clear from \textsc{Pfaff}'s reply of 24. November 1799, printed above S. 232, that \textsc{Gauss}, when he wrote to \textsc{Pfaff} on the subject, did not yet have the proof of the equation
\[
\frac\pi\varpi=M(\sqrt2,1)
\]
\noindent in his possession. He seems to have succeeded in carrying out this proof in full only in November 1799 (see the remarks on sections [II.] to [IV.] of the \textit{Theorie des agM.}, above S. 273, and diary entry Nr. 100). The significance of the remark in Nr. 98 for the development of \textsc{Gauss}'s line of thought lies in the fact that through it \textsc{Gauss} became aware of the importance of the \textls[120]{reciprocal value} of the arithmetic-geometric mean, whereas previously (cf. the \textit{Specimen}, above S. 172) he had considered only the arithmetic-geometric mean itself. On this, cf. also the end of art. 5. of the treatise of 1800, Werke III, S. 366.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{99}
\indent We have made remarkable progress in the principles of geometry.
\par\noindent\hfill Br[unsvigae, 1799] Sept.

\medskip\begingroup\small
\indent For these studies on the first principles of geometry, see the letter from \textsc{Gauss} to \textsc{Wolfgang Bolyai} of 16. Dezember 1799, Werke VIII, S. 159. Probably the proof of the theo-
\par\endgroup

\clearpage\SourceLeaf{573}\ArithmeticHead{544}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\noindent rem on the area of a triangle, which \textsc{Gauss} communicates in the letter to \textsc{Wolfgang Bolyai} of 6. März 1832 (Werke VIII, S. 221), also dates from this early period; cf. the paper »\textsc{Gauss} als Geometer«, Werke X\,2.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{100}
\indent We have discovered many new things concerning the arithmetic-geometric mean terms.
\par\noindent\hfill Br[unsvigae, 1799] Novemb.

\medskip\begingroup\small
\indent One will have to regard as evidence for the discoveries reported here the Leiste notes in section [II.], above S. 177, and artt. [1.]—[3.] from Scheda Ac in section [IV.], above S. 184. Of course not all these discoveries were made in November; rather, the entry in the \textit{diary} is to be taken as meaning only that before the departure for Helmstedt some of the results obtained were entered in Scheda Ac, which was begun at that time.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{101}
\indent We had long since found that the arithmetic-geometric mean could be represented as the quotient of two transcendental functions; we have now discovered that one of these functions can be reduced to integral quantities.
\par\noindent\hfill Helmst[adii, 1799] Dec. 14.

\medskip\begingroup\small
\indent The first sentence refers to the quotient representation [7], above S. 186, the second to the formulas [13]—[16] of art. [4.], above S. 187, according to which the numerator and the reciprocal of
\[
\int_0^1\frac{dr}{\sqrt{(1-r^2)(x^2-r^2)}}
\]
\noindent are found to be equal. \textsc{Gauss} forgot to strike out the integral of the second kind originally written down in error.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{102}
\indent The arithmetic-geometric mean itself is an integral quantity. Pro[ved].
\par\noindent\hfill[1799] Dec. 23.

\medskip\begingroup\small
\indent One might connect this note with equation [20], above S. 187, which, by virtue of the integral representation [16] of \(Q\), of course also provides an integral representation for the reciprocal of the AGM; the prov[ed] added later both here and there would also speak in favor of such a connection. On the other hand, it would not be quite clear why \textsc{Gauss} should have needed nine days (14.—23. Dezember) to draw conclusion [20] from representation [16]; moreover, judging by the appearance of the handwriting, the notes on S. 11 of Scheda Ac give the impression of having been written
\par\endgroup

\clearpage\SourceLeaf{574}\ArithmeticHead{545}{R}{1799 SEPT.—1800 APR. 27.}
\begingroup\small
\noindent one immediately after the other. And indeed the almost word-for-word agreement with the remark in art. 8. of the treatise of 1800, Werke III, S. 370: »in this way, therefore, our arithmetic-geometric means have been reduced to integral quantities« seems rather to indicate that the point here is that the reciprocal of the AGM can be defined as the integral of a simple differential equation, so that section [III.], above S. 181, would have to be adduced here as evidence.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{103}
\indent In the theory of ternary forms the reduced forms were successfully determined.
\par\noindent\hfill1800 Febr. 13.

\medskip\begingroup\small
\indent The same date in Werke I, S. 476, remark on art. 272. of the \textit{Disquisitiones arithmeticae}, Werke I, S. 307. While the notes No. 100 to No. 102 are connected with the records on S. 7—15 of Scheda Ac (see above S. 184—193), the corresponding entry for this note is on S. 22 of the notebook and is printed in Werke II, S. 311.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{104}
\indent The series\DiaryBracketNote{*}{The manuscript has \textls[120]{Seriem}.}
\[
a\cos A+a'\cos(A+\varphi)+a''\cos(A+2\varphi)+\text{etc.}
\]
\noindent converges to a limit if \(a,a',a''\) etc. form a sequence converging steadily to \(0\) without change of sign. Proved.
\par\noindent\hfill Brunov[ici, 1800] Apr. 27.

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\indent The theorem stated here is that the series
\[
\begin{aligned}
a+a'\cos\varphi+a''\cos2\varphi+\cdots,\\
a'\sin\varphi+a''\sin2\varphi+\cdots
\end{aligned}
\]
\noindent converge if the \(a,a',a'',\ldots\) \textls[120]{monotonically}\footnote{This is implicit in the word \textls[120]{steadily} in the diary text. Without this restriction the theorem is, as is well known, not true.} tend to zero. This theorem was first published and proved by \textsc{Hjalmar Holmgren}, Journal de Mathématiques \textbf{16}, 1851, S. 186, and already, with a superfluous restriction, by \textsc{C. J. Malmsten}, Nova acta Upsal. \textbf{12}, 1844, S. 255.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{575}\ArithmeticHead{546}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{105}
\indent The theory of the transcendental quantities:
\[
\int\frac{dx}{\surd(1-\alpha xx)(1-\beta xx)}
\]
\noindent we have brought to the highest degree of generality.
\par\noindent\hfill Brunov[ici, 1800] Mai. 6.

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\indent The discovery of the connection between the AGM and the complete elliptic integral of the first kind, as well as the insights gained in the special case of the lemniscatic functions, led \textsc{Gauss} to recognize that the quantities
\begin{equation*}
\tag*{(*)}\frac c{M(1,c)},\quad\frac c{M(1,s)}\qquad(s=\sqrt{1-c^2})
\end{equation*}
\noindent (see art. [7.], above S. 190, from Scheda Ac, S. 13) play for the elliptic integral with modulus \(s\) a role analogous to that which the quantity
\[
\frac1{M(\sqrt2,1)}=\frac\varpi\pi\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent to which they reduce for \(s=\sqrt{\frac12}\) plays for the lemniscate. That \textsc{Gauss}'s conception of these quantities (the periodicity moduli) must have been very close to the more recent standpoint is shown by the following note, which is found on an undated slip of paper:
\par\begingroup\normalsize
\indent The fundamental error on which my efforts thus far to embody the spirit of the elliptic function have foundered seems to be \textls[120]{this}: that I have sought to give the integral
\begin{equation*}
\tag*{(**)}\int\frac{d\varphi}{\surd(1-e^2\sin\varphi^2)}
\end{equation*}
\noindent the meaning of an expression for a finite part of the surface of the sphere, whereas it is probably meant to express only an infinitely narrow spherical sector.
\par\endgroup
\indent Here the »surface of the sphere« evidently means the locus of the complex variable, and the »finite part«, of which the integral (**) was to be the »expression«, means the fundamental domain or the period parallelogram; when \textsc{Gauss} then speaks of »an infinitely narrow spherical sector«, this shows that, at the time he wrote this slip, he considered it probable that the real quantities (*) themselves, or more precisely (cf. above S. 194 Gln. [1])
\[
\frac{2\pi}{M(1,\sqrt{1-e^2})},\quad\frac{2\pi}{M(1,e)}
\]
\noindent should be regarded as the periodicity moduli of the integral (**), for \(e\) real and less than one. On 6. Mai he had struggled through to complete clarity about these relations, and thus the way was open for further progress. Cf. section IV of the article »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X\,2.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{576}\ArithmeticHead{547}{R}{1800 MAI. 6—1800 MAI. 22.}
\NumberedItem{106}
\indent An immense advance in this theory was discovered at Brunov. Mai. 22, by which all that precedes as well as the theory of arithmetic-geometric means are at the same time most beautifully linked and extended without limit.
\par\noindent\hfill[Brunovici, 1800 Mai. 22.]

\medskip\begingroup\small
\indent The discoveries in question here are those recorded in Scheda Ac, S. 26 ff., which are printed above in section [V.] of the \textit{Theorie des agM.}, S. 194 ff. artt. [1.]—[8.]. »All that precedes« means the theory of lemniscatic functions. The connection with the AGM is especially apparent in art. [5.]; it consists in the fact that the formulas established in art. [3.] for the second-order transformation of the functions
\[
T\varphi,\ W\varphi,\ T\left(\frac\varpi2-\varphi\right),\ W\left(\frac\varpi2-\varphi\right)
\]
\noindent (which are essentially nothing other than the \textsc{Jacobi} theta functions), when one sets \(\varphi=0\), for the series
\[
W0,\ T\frac\varpi2,\ W\frac\varpi2
\]
\noindent yield the relations of the AGM. The connection between the AGM and the series whose exponents are the square numbers thus appears here, as it were, as the projection of the transformation formulas of art. [3.] onto the plane \(\varphi=0\).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{107}
\indent At about the same time (Mai. 16.) we solved the chronological problem concerning Easter in an elegant manner.
\par\indent(Published in \textsc{Zachius}'s Comm. liter. Aug. 1800, p. 121, 223.)
\par\noindent\hfill[1800 Mai. 16.]

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\indent The first to attempt to determine Easter from the year number by means of arithmetic rules seems to have been \textsc{Lambert}\footnote{\textsc{Joh. Heinrich Lambert}, \textit{Einige Anmerkungen über die Kirchenrechnung}, Astronom. Jahrbuch für das Jahr 1778, Berlin 1776, S. 210.}; his rule applies to the Julian calendar. According to \textsc{Carlini}\GaussNewcommand{\thefootnote}{**)}\footnote{\textit{Formole analitiche pel calcolo della Pasqua} by \textsc{Lodovico Ciccolini}, Roma 1817, Biblioteca italiana \textbf{13}, 1819, S. 346. Judging by the letter that follows, ibid. S. 350, \textit{Al signor Francesco Carlini astronomo di Brera}, \textsc{Carlini} is to be regarded as the author of the review.}, among the predecessors of \textsc{Gauss} one should also mention \textsc{Oriani}\GaussNewcommand{\thefootnote}{***)}\footnote{\textsc{Barnaba Oriani}, \textit{De usu fractionum continuarum ad inveniendos cyclos calendarii novi et veteris}, Effemeridi di Milano 1786.} and the Fathers \textsc{Canovai} and \textsc{del Ricco}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{\textsc{Stanislao Canovai} and \textsc{Gaëtano del Ricco}, \textit{Elementi di fisica matematica}, Firenze 1788.}, who devised arithmetic formulas for solving problems of computus. What \textsc{Gauss} may have known of these works in the year 1800 could not be
\par\bigskip\noindent\hfill69*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{577}\ArithmeticHead{548}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent established. He published his general Easter formula, which applies to both the Julian and the Gregorian calendars, under the title \textit{Berechnung des Osterfestes} in \textsc{v. Zach}'s Monatlicher Correspondenz der Erd- und Himmelskunde, August 1800, S. 121, corrections S. 223, Werke VI, S. 73; cf. \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 12. September 1807, Werke VI, S. 82, also \textit{Eine leichte Methode, den Ostersonntag zu finden}, Astronom. Jahrbuch für das Jahr 1814, Berlin 1811, S. 273, and, at the prompting of \textsc{P. Tittel}, the \textit{Berichtigung zu dem Aufsatze: Berechnung des Osterfestes u.s.w.}, Zeitschrift für Astronomie, herausgeg. by \textsc{v. Lindenau} and \textsc{Bohnenberger} \textbf{1}, 1816, S. 158\footnote{The last two papers mentioned are not included in volume VI of the Werke; they will be printed in volume XI\,1 together with a few other pieces from the posthumous papers relating to chronology.}. That \textsc{Gauss}'s Easter rule in its original form ceases to be valid from the year 4200 onward was first publicly established by \textsc{Français}\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{J. F. Français}, \textit{Solution directe des principaux problèmes du calendrier}, Annales de Mathématiques pures et appliquées \textbf{4}, 1813, S. 273.}, who at the same time gave the following modification, by which \textsc{Gauss}'s prescription acquires unrestricted validity: If one writes the quotient obtained by dividing the integer \(a\) by the integer \(b\) as \(Q\left(\frac ab\right)\), lets \(A\) denote the year number, and sets \(k=Q\left(\frac A{100}\right)\), then for the number \(p\), which under \textsc{Gauss}'s original specification (Werke VI, S. 78) is to be taken equal to \(Q\left(\frac k3\right)\), one is to use, according to \textsc{Français}, the formula
\[
p=Q\left(\frac{k-Q\left(\frac{k-17}{25}\right)}3\right)
\]
\noindent for its determination. With the specification given by \textsc{Gauss} in the Zeitschrift für Astronomie 1816\GaussNewcommand{\thefootnote}{***)}\footnote{See also the manuscript remark printed in Werke VI, S. 79, line 5 v. u.}
\[
p=Q\left(\frac{8k+13}{25}\right)
\]
\noindent it agrees, but is somewhat more convenient for computation.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{108}
\indent The numerator and denominator of the lemniscatic sine (taken in the most general sense) were successfully reduced to entire quantities; at the same time, expansions of all conceivable lemniscatic functions into infinite series were derived from genuine principles; a most beautiful discovery indeed, and inferior to none of the preceding ones.
\par\indent Furthermore, on those same days we discovered the principles according to which arithmetic-geometric series are to be interpolated, so that the terms in a given progression corresponding to any rational index can now be exhibited by means of algebraic equations.
\par\noindent\hfill[1800] Mai. ult. Iun. 2. 3.

\medskip\begingroup\small
\indent The \textit{lemniscatic sine taken in the most general sense} is the function \(S\varphi\) constructed in Scheda Ac, S. 26 (see above S. 194), by analogy with the lemniscatic sine. The reduction of the numerator and
\par\endgroup

\clearpage\SourceLeaf{578}\ArithmeticHead{549}{R}{1800 MAI. 16—1800 MAI. ULT. IUN. 2. 3.}
\begingroup\small
\noindent denominator of this function, i.e. of the functions \(T\varphi\) and \(W\varphi\), to \textit{entire quantities} provides direct proof that, for their quotient \(x=S\varphi\), the differential equation
\[
\left(\frac{dS\varphi}{d\varphi}\right)^2=(1+\mu^2x^2)(1-x^2)
\]
\noindent is satisfied. This proof is not recorded in Scheda Ac, nor has it been found in any other part of the posthumous papers dating from that time. It has, however, come down to us in two later versions, both of which are in notebook 16, Bb (begun November 1801). The earlier one, which probably dates from the year 1825, is on S. 111, 112 of the notebook and is printed with changes from the manuscript in Werke III, S. 401, 402, and without changes above S. 308—310; the later one, which, according to \textsc{Gauss}'s own statement, was written in August 1827, is on S. 139 of the notebook and is printed in Werke III, S. 473, art. [5.]. That we may, however, assign this proof to the time of our diary entry follows from the fact that it is essentially the formulas for the second-order transformation of the functions
\[
T\varphi,\ W\varphi,\ T\left(\frac\varpi2-\varphi\right),\ W\left(\frac\varpi2-\varphi\right)
\]
\noindent on which it rests, these formulas being recorded on S. 31 of Scheda Ac (see above S. 195, 196, art. [3.]), so that it is only this circumstance that makes clear why \textsc{Gauss} develops these transformation formulas in Scheda Ac. Furthermore, the formula required for carrying out that proof, S. 111 of notebook 16, Bb,
\[
ab'-ba'=\frac12ab(a^4-b^4),
\]
\noindent (see above S. 310) of which \textsc{Gauss} says loc. cit. that \textls[120]{its proof lies deeper,} is derived in Scheda Af, S. 13 (printed above S. 212, art. [5.]) as a separate \textit{theorem}; this Scheda Af, however, was written entirely in the year 1801. —
\par\indent The expansion »of all conceivable lemniscatic functions into infinite series, derived from genuine principles«, indicated in the second clause of the first paragraph of our diary text, refers to the computations on S. 41 and 43 of Scheda Ac (printed above S. 202, art. [10.] and S. 204, art. [12.]). The derivation of the famous identity between the series and product expansions of theta functions:
\[
\begin{aligned}
&(1+\alpha x)(1+\alpha x^3)(1+\alpha x^5)\ldots\left(1+\frac x\alpha\right)\left(1+\frac{x^3}\alpha\right)\left(1+\frac{x^5}\alpha\right)\\
&\qquad=P\left(1+x\left(\alpha+\frac1\alpha\right)+x^4\left(\alpha^2+\frac1{\alpha^2}\right)+x^9\left(\alpha^3+\frac1{\alpha^3}\right)+\ldots\right),
\end{aligned}
\]
\noindent where \(P\) is independent of \(\alpha\), is the aim of these computations. By virtue of this identity \textsc{Gauss} is in fact able, for any theta function, to convert the product expansion given by knowledge of its zeros into a series expansion.
\par\indent The second paragraph of entry Nr. 108 concerns the equation for the division of the periods. No record from that time relating to it has come down to us.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{579}\ArithmeticHead{550}{L}{DIARY WITH EXPLANATORY NOTES.}
\NumberedItem{109}
\indent Between two given numbers there are always infinitely many means, both arithmetic-geometric and harmonic-geometric, whose mutual connection we have had the good fortune to discern completely.
\par\noindent\hfill[1800] Iunio 3.\quad Brunov[ici]

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\indent No record contemporary with this note and relating to the infinitely many values of the arithmetic-geometric mean has come down to us. By contrast, the »mutual connection« appears on a slip of paper that is printed above, S. 218 ff., art. [2.]—[6.], and that the watermark FHF 1810 alone places at a substantially later date; it was probably (cf. the remarks above, S. 282) written about 1825. The passage in question here is specifically the formula
\begin{equation*}
\tag*{(*)}\frac1{(\mu)}=\frac1\mu+\frac{4ik}\lambda,
\end{equation*}
\noindent where
\[
\mu=M(m,n),\quad\lambda=M(m,\sqrt{m^2-n^2})
\]
\noindent and \((\mu)\) denotes one of the values that one obtains for the arithmetic-geometric mean between \(m\) and \(n\) when one »chooses, for one of \(n',n'',n'''\) etc., a negative value«. Formula (*) further presupposes that if the real part of \(\frac\mu\lambda\) is strictly positive, the same holds for the real part of \(\frac{(\mu)}\lambda\) (cf. above, S. 281). The route by which \textsc{Gauss} reached this result cannot, in the absence of records from the time of the discovery, be stated with complete certainty. The record of 1825 suggests that \textsc{Gauss} probably found formula (*) from the representation of \(m,n,\sqrt{m^2-n^2}\) by means of the theta-constant series \(p,q,r\) (see especially art. [6.] above, S. 222, 223, where the most general value of \(M\) for which \(\frac{q^2}{p^2}=\frac nm\) remains unchanged is given). The expressions »to discern completely« and »we have had the good fortune«, the latter occurring elsewhere only in connection with number-theoretic results (see entries 30, 73, 114, 141 of the \textit{diary}), leave room for the supposition that \textsc{Gauss} will also have grasped at once the connections with the theory of binary quadratic forms.
\par\indent For the \textls[120]{harmonic mean} between two numbers \(m,n\), the equation
\[
m_1=\frac{2mn}{m+n}
\]
\noindent gives the definition. The algorithm for the \textls[120]{harmonic-geometric mean} is therefore:
\[
\begin{gathered}
\frac1{m_{\varkappa+1}}=\frac12\left(\frac1{m_\varkappa}+\frac1{n_\varkappa}\right),\quad\frac1{n_{\varkappa+1}}=\sqrt{\frac1{m_\varkappa}\cdot\frac1{n_\varkappa}}\\
(\varkappa=0,1,2,\ldots;\ m_0=m,\ n_0=n),
\end{gathered}
\]
\noindent so that the relation
\[
\lim_{\varkappa\to\infty}m_\varkappa=\lim_{\varkappa\to\infty}n_\varkappa=\frac{mn}{M(a,b)}
\]
\noindent follows, whereby the harmonic-geometric mean is reduced to the arithmetic-geometric mean\footnote{Cf. \textsc{Th. Lohnstein}, Zeitschrift für Math. und Physik \textbf{33} (1888), S. 316.}. In Scheda Ac, on S. 20, one finds the following note:
\par\endgroup

\clearpage\SourceLeaf{580}\ArithmeticHead{551}{R}{1800 IUNIO 3—1800 IUN. 12.}
\indent The constant term of the expression
\[
\frac{A\,d\varphi}{\surd(f+2g\cos\varphi+h\cos\varphi^2)}
\]
\noindent is the geometric-harmonic mean between
\[
\frac{A}{\mathord{\raisebox{-.25ex}{\scalebox{1.45}[2.0]{$\surd$}}}\dfrac{\surd((f+h)^2-4gg)+f-h}{2}}
\quad\text{and}\quad\frac{A}{{}^{4}\!\surd((f+h)^2-4gg)}.
\]
\medskip\begingroup\small
\noindent In another passage of Scheda Ac, printed above, S. 14—16, \textsc{Gauss} considered an \textls[120]{arithmetic-harmonic mean} in connection with certain mean values in number theory (see especially S. 16, art. [3.]).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{110}
\indent We have now applied our theory directly to elliptic transcendents.
\par\noindent\hfill1800 Iunio 5.

\medskip\begingroup\small
\indent\textls[120]{Elliptic transcendents} are (cf. the slip of paper reproduced above at Nr. 105) integrals of the first kind. One will therefore take this note to refer to the algorithm that \textsc{Gauss} developed, for example, on the slips of paper printed above, S. 227, 228, artt. [10.] and [12.], and in art. 18. of the \textit{Determinatio attractionis}, Werke III, S. 354, and which approaches, as its limiting value, the suitably normalized integral of the first kind with a variable upper limit. Cf. also the »bilinear algorithm« of Scheda An, above, S. 213.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{111}
\indent The rectification of the ellipse has been completed in three different ways.
\par\noindent\hfill[1800] Iun. 10.

\medskip\begingroup\small
\indent Two of these methods are reproduced on the slip of paper printed above, S. 227 ff., specifically in artt. [12.] and [13.]. Cf. also the notice of the treatise \textit{Determinatio attractionis}, Werke III, S. 360, and art. 17. of this treatise itself, ibid., S. 354.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{112}
\indent We have discovered an entirely new numerical-exponential calculus.
\par\noindent\hfill[1800] Iun. 12.

\medskip\begingroup\small
\indent This presumably refers to the numerical computations of powers of the number \(e\), which are preserved in the posthumous papers, collected in a separate packet (Fh, Nr. 2, box 50), and which, in Werke III, S. 426—431, under the heading \textit{Sammlung von Rechnungen, vornehmlich solchen, bei denen von meinen Methoden, die}
\par\endgroup

\clearpage\SourceLeaf{581}\ArithmeticHead{552}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\textit{Factoren grosser Zahlen zu finden, und von den Wolframschen Logarithmentafeln Gebrauch gemacht ist}, are printed. There the exponential quantities sought are approximated by products of integers, and since the logarithms are known very accurately from \textsc{Wolfram}, all that remains is to compute \(e^\delta\), where \(\delta\) is a very small, very accurately known number.
\par\indent \textsc{Wolfram}'s tables\footnote{\textit{Natürliche oder hyperbolische Logarithmen bis auf 48 Decimalstellen, von Herrn Wolfram berechnet.}}, to which \textsc{Gauss} expressly refers in the heading, were first published in \textsc{Schulze}'s \textit{Sammlung logarithmischer u.s.w. Tafeln}; \textsc{Gauss} received a printed copy of these tables in 1791, when he was first presented at court in Braunschweig, as a gift from the then Braunschweig minister of state, Privy Councillor \textsc{Feronce v. Rothenkreuz}\GaussNewcommand{\thefootnote}{**)}\footnote{Cf. \textsc{L. Hänselmann}, \textit{K. F. Gauss}, Leipzig 1878, S. 25, 26.}. This printed copy, with many handwritten entries by \textsc{Gauss} (cf. above, S. 11, in the heading), is in the \textsc{Gauss} Archive.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{113}
\noindent\hspace*{\parindent}We have solved a problem in the calculus of probability concerning continued fractions that was once attempted in vain.
\par\noindent\hfill[1800] Oct. 25.

\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{***)}
\noindent\hspace*{\parindent}The problem in question here is mentioned by \textsc{Gauss} in the letter printed above on S. 371, addressed to \textsc{Laplace} and dated 30. Januar 1812, in which he writes of a problem in the calculus of probability on which he had worked 12 years earlier. Accordingly, the question is as follows: Let \(M\) be an unknown quantity lying between 0 and 1, for which all values are equally probable; one is to convert \(M\) into a continued fraction
\[
M=\cfrac1{a'+\cfrac1{a''+\text{etc.}}}
\]
\noindent with positive integer denominators \(a',a'',\ldots\) and ask for the probability \(P(n,x)\) that the value of the continued fraction
\[
\cfrac1{a^{(n+1)}+\cfrac1{a^{(n+2)}+\text{etc.}}}
\]
\noindent lies between the limits 0 and \(x\), where \(x\) too denotes a positive proper fraction. — It follows from this that an entry dated 5. Februar 1799\footnote{This entry was noticed by \textsc{Schlesinger} in Scheda Ab and prepared for printing below.} in the notebook designated Scheda Ab among the posthumous papers records the investigations to which \textsc{Gauss} refers in the present diary note with the words: \textit{once attempted in vain.} We first reproduce this earlier entry here.
\par\endgroup

\clearpage\SourceLeaf{582}\ArithmeticHead{553}{R}{1800 IUN. 12—1800 OCT. 25.}
\HistoricTitle{Investigations pertaining to the Calculus of Probability.\quad Febr. 5.}
\HistoricCitation{[From Scheda Ab, Exercitationes atque Schedae analyticae, 1798 Nov., S. 5 and 4.]}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent\hspace*{\parindent}A certain unknown quantity \(A\), which is assumed to lie between 0 and 1 in such a way that the probability of its lying between any two closer limits is the same for equal distances between them, is converted into a continued fraction of the form\textsuperscript{[*)]}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext[1]{In the manuscript the denominators occurring below are denoted not by \(a',a'',a''',\ldots\) but by [1], [2], [3], \(\ldots\).]}
\[
\cfrac1{a'+\cfrac1{a''+\cfrac1{a'''+\text{etc.}}}}
\]
\noindent What is the probability that one of the denominators \(a',a'',a'''\) etc., whose position is given, is equal to a given integer?
\par\noindent\hspace*{\parindent}For brevity we denote by \(\varphi'x\) the probability that the first fraction is between 0 and \(x\); by \(\varphi''x\) the prob[ability] that the second fraction
\[
\cfrac1{a''+\cfrac1{a'''+\text{etc.}}}
\]
\noindent lies between 0 and \(x\); and similarly for \(\varphi'''x\) etc. Then we have
\begin{equation*}\tag*{[1]}\varphi'x=x,\end{equation*}
\begin{equation*}\tag*{[2]}\varphi^{n+1}x=\varphi^n1-\varphi^n\frac1{1+x}+\varphi^n\frac12-\varphi^n\frac1{2+x}+\text{etc.}\end{equation*}
\noindent Hence we have
\begin{equation*}\tag*{[3]}\varphi''x=1\left[-\frac1{1+x}\right]+\frac12\left[-\frac1{2+x}\right]+\frac13\left[-\frac1{3+x}\right]+\ldots\text{\textsuperscript{[**)]}}.\end{equation*}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext[2]{In the manuscript this passage reads: »Hence \(\varphi''x\) will be \(=1+\frac12+\ldots+\frac1x\)«, but this holds only for positive integer values of \(x\), cf. \textit{Disquisitiones circa seriem}, 1812, art. 31., Gl. [67], Werke III, S. 154.]}
\noindent\begin{minipage}[t]{.50\linewidth}
\small
\begin{equation*}\tag*{[4]}\varphi^{n+1}\frac12=1-\varphi^n\frac23+\ldots,\end{equation*}
\[
\left[\psi x=\varphi^n\frac1x,\quad\psi'x=\varphi^{n+1}\frac1x,\right]
\]
\[
\begin{aligned}
\psi'\frac1x&=\psi1-\psi(1+x)\\
&\quad+\psi2-\psi(2+x)\\
&\quad+\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}
\end{aligned}
\]
\end{minipage}\hfill\vrule width.3pt\hfill\begin{minipage}[t]{.45\linewidth}
\small
\[
\begin{aligned}
\varphi''\frac12&=\frac22-\frac23+\frac24-\frac25+\ldots\\[1ex]
\varphi''\frac23&=\frac33-\frac35+\frac36-\frac38+\ldots\\[1ex]
\varphi''\frac25&=\frac55-\frac57+\frac5{10}-\frac5{12}+\ldots
\end{aligned}
\]
\end{minipage}
\par\noindent{\small X1.\hfill70}
\par\endgroup

\clearpage\SourceLeaf{583}\ArithmeticHead{554}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup
\GaussNewcommand{\arraystretch}{1.8}
\[
\begin{array}{c|c|c}
x&\varphi''x&\varphi'''x\\\hline
0&0&\\
1&1&\\
\frac12=0{,}5&2-2\,l2=0{,}6137&0{,}5748\\
\frac13=0{,}333\ldots&3-\frac32\,l3-\frac\pi{\surd12}=0{,}4451818&\\
\frac23=0{,}666\ldots&\frac32-\frac32\,l3+\frac\pi{\surd12}=0{,}7590&
\end{array}
\]
\endgroup
\noindent{\small[S. 4]}\par
\noindent\hspace*{\parindent}They turn out to be so complicated that no hope seems to remain.
\ClosingRule

\par\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent\hspace*{\parindent}The following should be noted in this connection. If, at the first step in the continued fraction expansion of the positive proper fraction \(M\),
\[
M=\frac1{a'+\mu}
\]
\noindent holds, where \(a'\) denotes a positive integer and \(\mu\) in turn a proper fraction, then the positive proper fractions \(M\) can be divided according to the values of \(a'\) into \textls[120]{classes}, and the values of a class are traversed in decreasing order as \(\mu\) increases from 0 inclusive to 1 exclusive; they are the numbers in the interval from \(\frac1{a'}\) to \(\frac1{a'+1}\), whose length is \(\frac1{a'}-\frac1{a'+1}\).
\par\noindent\hspace*{\parindent}In accordance with the question posed by \textsc{Gauss}, the numbers for which \(\mu\) lies between 0 and \(x\), where \(0<x<1\), are now singled out. In the class \(a'\) these are the numbers between \(\frac1{a'}\) and \(\frac1{a'+x}\). If these are equally probable, the interval therefore contributes \(\frac1{a'}-\frac1{a'+x}\), and since the full interval of values of \(M\) has length 1, one obtains for the sought probability, in agreement with equation [3] on the preceding page,
\begin{equation*}\tag*{(5)}P(1,x)=\varphi''(x)=\sum_{a'=1}^{\infty}\left\{\frac1{a'}-\frac1{a'+x}\right\}=\Psi(x)-\Psi(0),\end{equation*}
\noindent if (cf. the \textit{Disquis. circa seriem}, 1812, Werke III, S. 153)
\[
\Psi(x)=\frac{d\log\Pi(x)}{dx}
\]
\noindent denotes the logarithmic derivative of \textsc{Gauss}'s \(\Pi\)-function. Thus the statement by \textsc{Gauss} in the letter to \textsc{Laplace} (see above on S. 372) that \(P(1,x)\) has \textsc{Euler}'s inexplicable function
\[
1+\frac12+\frac13+\ldots+\frac1x
\]
\noindent as the function on which it depends is confirmed.
\par\noindent\hspace*{\parindent}At the next step
\[
M=\cfrac1{a'+\cfrac1{a''+\nu}}
\]
\noindent is taken, where \(a',a''\) are positive integers and \(\nu\) denotes a proper fraction. One finds
\par\endgroup

\clearpage\SourceLeaf{584}\ArithmeticHead{555}{R}{1800 OCT. 25.}
\par\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\[
P(2,x)=\varphi'''(x)=\sum_{a'=1}^{\infty}\sum_{a''=1}^{\infty}\left\{\cfrac1{a'+\cfrac1{a''+x}}-\cfrac1{a'+\cfrac1{a''}}\right\},
\]
\noindent by dividing the numbers in the class \(a'\) according to the value of the numbers \(a''\) into subclasses, which are now traversed in increasing order as \(\nu\) increases from 0 to 1.
\par\noindent\hspace*{\parindent}In general we have\footnote{For this paragraph we use a communication by letter from \textsc{O. Perron}.}
\[
P(n,x)=\varphi^{(n+1)}(x)=\sum_{a',\ldots,a^{(n)}}\left|\cfrac1{a'+\cfrac1{a''+\ddots\cfrac1{a^{(n)}}}}-\cfrac1{a'+\cfrac1{a''+\ddots\cfrac1{a^{(n)}+x}}}\right|.
\]
\noindent If one denotes the \(n\)-th convergent of the continued fraction for \(M\) by \(\frac{A_n}{B_n}\), where
\[
|A_nB_{n-1}-A_{n-1}B_n|=1
\]
\noindent holds, then one obtains
\begin{equation*}\tag*{(6)}
\begin{aligned}
P(n,x)&=\sum_{a',\ldots,a^{(n)}}\left|\frac{A_n}{B_n}-\frac{A_n+xA_{n-1}}{B_n+xB_{n-1}}\right|\\
&=\sum_{a',\ldots,a^{(n)}}\frac{x}{B_n(B_n+xB_{n-1})}.
\end{aligned}
\end{equation*}
\noindent Now since
\[
B_{n+1}=a^{(n+1)}B_n+B_{n-1}
\]
\noindent holds, it follows that
\[
\begin{aligned}
P(n+1,x)&=\sum_{a',\ldots,a^{(n+1)}}\frac{x}{(a^{(n+1)}B_n+B_{n-1})(a^{(n+1)}B_n+B_{n-1}+xB_n)}\\[1ex]
&=\sum_{a',\ldots,a^{(n)}}\sum_{a^{(n+1)}=1}^{\infty}\Biggl\{\frac{\dfrac1{a^{(n+1)}}}{B_n\left(B_n+\dfrac1{a^{(n+1)}}B_{n-1}\right)}\\[1ex]
&\hspace{9em}-\frac{\dfrac1{a^{(n+1)}+x}}{B_n\left(B_n+\dfrac1{a^{(n+1)}+x}B_{n-1}\right)}\Biggr\},
\end{aligned}
\]
\noindent hence, on evaluating the \(n\)-fold sum by (6),
\begin{equation*}\tag*{(7)}P(n+1,x)=\sum_{\nu=1}^{\infty}\left\{P\left(n,\frac1\nu\right)-P\left(n,\frac1{\nu+x}\right)\right\},\end{equation*}
\noindent and this is nothing other than the equation set up by \textsc{Gauss}, [2].
\par\noindent\hspace*{\parindent}According to diary entry Nr. 113, \textsc{Gauss} succeeded in Oktober 1800 in »solving the problem«. What is meant by this is the asymptotic value he gave in the letter to \textsc{Laplace} (above S. 372)
\begin{equation*}\tag*{(8)}\lim_{n\to\infty}P(n,x)=\frac{\log(1+x)}{\log2}.\end{equation*}
\noindent It has not been possible to determine how \textsc{Gauss} may have found this value. On the assumption that \(\displaystyle\lim_{n\to\infty}P(n,x)=f(x)\) exists, it follows from (7)
\begin{equation*}\tag*{(9)}f(x)=\sum_{\nu=1}^{\infty}\left\{f\left(\frac1\nu\right)-f\left(\frac1{\nu+x}\right)\right\}\end{equation*}
\noindent and this functional equation is evidently one that the value
\begin{equation*}\tag*{(10)}f(x)=\text{const.}\log(1+x)\end{equation*}
\par\noindent\hfill70*
\par\endgroup

\clearpage\SourceLeaf{585}\ArithmeticHead{556}{L}{DIARY WITH EXPLANATORY NOTES.}
\par\begingroup\small
\noindent satisfies. Since it follows immediately from \(P(n,x)\) being a probability that \(P(n,1)=1\), we also have \(f(1)=1\); hence (10) gives, in agreement with (8),
\[
f(x)=\frac{\log(1+x)}{\log2}.
\]
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{114}
\noindent\hspace*{\parindent}Nov. 30. Happy was the day on which it was granted to us to determine the number of classes of binar[y] form[s] by a threefold method; namely:
\begin{enumerate}
\item by an infin[ite] prod[uct],
\item by an infinite sum,
\item by a finite sum of cotangents or logarithm[s] of sines.
\end{enumerate}
\par\noindent\hfill Brun[ovici, 1800 Nov. 30.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}See Werke II, S. 285. Cf. also the following number.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{115}
\noindent\hspace*{\parindent}Dec. 3. We have discovered a fourth method, the simplest of all, for\linebreak negative det[erminants], derived solely from the num[ber] of number[s] \(\rho,\rho'\) etc., if \(Ax+\rho,Ax+\rho'\), etc. are linear forms of divisor[s] of the for[m] \(\Box+D\).
\par\noindent\hfill Ibid. [Brunovici, 1800 Dec. 3.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}See Werke II, S. 286. With regard to numbers 114 and 115, cf. also the notes printed above S. 91 and the end of the letter printed above S. 235 from \textsc{Pfaff} of 8. Dezember 1800, further the remark in Werke I, S. 476 and, in the same place, S. 466, the addendum to art. 306. X of the \textit{Disquisitiones arithmeticae}, Werke I, S. 375, as well as, finally, Art. 27 of the paper »Über \textsc{Gauss}' zahlentheoretische Arbeiten« Werke X2, S. 66.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{116}
\noindent\hspace*{\parindent}It has been proved that it is impossible to reduce the division of the circle to equations of lower degree than our theory suggests.
\par\noindent\hfill Brunov[ici, 1801] Apr. 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}The same statement is also found in the \textit{Disquisitiones arithmeticae} (1801), namely in art. 365. (Werke I, S. 462) for the case where the number \(n\) of parts into which the circle is to be divided is a prime number, and in art. 366. (ibid., S. 463) for the cases where this number is a prime power and an arbitrary composite number. Probably these remarks, like the corresponding ones by which they, in
\par\endgroup

\clearpage\SourceLeaf{586}\ArithmeticHead{557}{R}{1800 OCT. 25—1801 APR. 6.}
\par\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent art. 336. (ibid., S. 413), are preceded, were inserted only during printing\footnote{Cf. also the letter printed above, S. 121, from \textsc{Gauss} to \textsc{Gerling} of 6. Januar 1819, where it says (above, S. 125): »Everything here depends on the factors of the number \(\frac12(p-1)\); if this number is a power of 2, e.g. \(p=3,\ 5,\ 17,\ 257,\ 65537\), then only quadratic equations occur; on the other hand, e.g. for \(p=31\), where \(\frac12(p-1)=3\mathord{.}5\), a cubic equation and an equation of the 5th degree are unavoidable«.}. However, a proof of \textsc{Gauss}'s assertion is contained neither in his publications nor in his posthumous papers, nor has a proof using only such means as \textsc{Gauss} otherwise employed in the year 1801 been published so far. An elementary proof without \textsc{Galois} theory is therefore to be given here; it rests on the following \textls[120]{theorem}:
\par\noindent\hspace*{\parindent}Let there be given an equation \(J(x)=0\) of the \(n\)-th degree, whose coefficients belong to the field of rationality \(P\) and which is irreducible in \(P\). Let a root \(\xi_1\) of this equation be represented rationally, with coefficients from \(P\), in terms of the quantities \(\rho_1,\rho_2,\ldots,\rho_k\), where \(\rho_1\) satisfies an equation \(X_1(x)=0\), whose coefficients belong to \(P\) and which is irreducible in \(P\), \(\rho_2\) an equation \(X_2(x)=0\), whose coefficients belong to the field of rationality extended by the adjunction of \(\rho_1\), \((P,\rho_1)\), and which is irreducible in this field, etc., and finally \(\rho_k\) an equation \(X_k(x)=0\), whose coefficients belong to the field of rationality \((P,\rho_1,\rho_2,\ldots,\rho_{k-1})\) and which is irreducible in this field. \textls[120]{Then the product of the degrees of all the equations \(X_1(x)=0,\ X_2(x)=0,\ldots,\ X_k(x)=0\) is divisible by the degree \(n\) of \(J(x)=0\).}
\par\noindent\hspace*{\parindent}For if one adjoins to the field \(P\) in succession \(\rho_1,\rho_2,\ldots\), let \(\rho_\alpha\) be the first of these quantities by whose adjunction \(J(x)=0\) becomes reducible; the root \(\xi_1\) then satisfies, in the field of rationality \((P,\rho_1,\rho_2,\ldots,\rho_\alpha)\), an irreducible equation whose degree \(n'\) is less than \(n\). Let \(h_\alpha\) be the degree of the equation irreducible in \((P,\rho_1,\rho_2,\ldots,\rho_{\alpha-1})\), \(X_\alpha(x)=0\), which \(\rho_\alpha\) satisfies; then by the theorem of \textsc{Kronecker-Kneser}\GaussNewcommand{\thefootnote}{**)}\footnote{This theorem reads as follows: If \(J_1(x)=0\) and \(J_2(x)=0\) are two equations irreducible in the field of rationality \(P\), of degrees \(n_1\) and \(n_2\), with the roots \(\eta_1\) and \(\eta_2\), and if the degrees of the irreducible equations satisfied by \(\eta_1\) after the adjunction of \(\eta_2\) and by \(\eta_2\) after the adjunction of \(\eta_1\) are \(n'_1\) and \(n'_2\), then \(\frac{n_1}{n'_1}=\frac{n_2}{n'_2}\). See \textsc{A. Kneser}, Mathem. Annalen \textbf{30}, 1887, S. 195, \textsc{Crelles} Journal für Mathem. \textbf{106}, 1890, S. 51, \textsc{O. Hölder}, Mathem. Annalen \textbf{38}, 1891, S. 309, \textsc{G. Frobenius}, ibid. \textbf{70}, 1911, S. 457. The proof that \textsc{Kneser} gives for this theorem in volume 106 of \textsc{Crelles} Journal requires only the simplest means. Cf. also \textsc{A. Loewy}, Jahresbericht der deutschen Mathematikervereinigung 1917.} \(\frac n{n'}=\frac{h_\alpha}{h'_\alpha}\), if \(h'_\alpha\) is the degree of that irreducible equation which, after the adjunction of \(\xi_1\) to the field of rationality \((P,\rho_1,\rho_2,\ldots,\rho_{\alpha-1})\), is satisfied by \(\rho_\alpha\). On further adjunction of the quantities following \(\rho_\alpha\), let the equation of the \(n'\)-th degree for \(\xi_1\) remain irreducible until the adjunction of \(\rho_\beta\). In the field \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_\beta)\), let \(\xi_1\) satisfy an irreducible equation of degree \(n''<n'\). If \(h_\beta\) then denotes the degree of the equation irreducible in the field \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\beta-1})\), \(X_\beta(x)=0\), which \(\rho_\beta\) satisfies, and \(h'_\beta\) the degree of the irreducible equation that results for \(\rho_\beta\) in the field \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\beta-1},\xi_1)\), then \(\frac{n'}{n''}=\frac{h_\beta}{h'_\beta}\). Proceeding in this manner, one obtains the further relations
\[
\frac{n''}{n'''}=\frac{h_\gamma}{h'_\gamma},\quad\frac{n'''}{n^{(4)}}=\frac{h_\delta}{h'_\delta},\quad\cdots.
\]
\noindent Since \(\xi_1\) finally becomes rational in \(\rho_1,\rho_2,\ldots,\rho_k\), and hence satisfies an equation of the first degree, the relation \(\frac{n^{(t-1)}}1=\frac{h_\tau}{h'_\tau}\) results, where \(t\leqq k\) and \(h_\tau\) is the degree of that irreducible equation \(X_\tau(x)=0\) whose root \(\rho_\tau\) causes \(\xi_1\) to become rationally known, while \(h'_\tau\) denotes the degree of the irreducible equation which \(\rho_\tau\) satisfies in the field of rationality \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\tau-1},\xi_1)\). The multiplication of the obtained
\par\endgroup

\clearpage\SourceLeaf{587}\ArithmeticHead{558}{L}{DIARY WITH EXPLANATIONS.}
\par\begingroup\small
\noindent relations yields
\[
\frac{h_\alpha\mathord{.}h_\beta\ldots h_\tau}{n}=h'_\alpha\mathord{.}h'_\beta\ldots h'_\tau.
\]
\par\noindent\hspace*{\parindent}Since the product \(h_\alpha\mathord{.}h_\beta\ldots h_\tau\) proves to be divisible by \(n\), this is all the more true for the product of the degrees of all the auxiliary equations \(X_1=0,\ X_2=0,\ldots,\ X_k=0\), and thus our theorem is proved.
\par\noindent\hspace*{\parindent}For convenience of expression, by a \textls[120]{chain of equations} \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) for \(\rho_1,\rho_2,\ldots,\rho_k\) we shall mean a system of equations in which \(\rho_i\) \((i=1,2,\ldots,k)\) is always a root of \(X_i=0\), and \(X_1=0\) has coefficients from the original field of rationality \(P\), \(X_2=0\) from the one extended by \(\rho_1\), etc., and finally \(X_k=0\) from the field \((P,\rho_1,\rho_2,\ldots,\rho_{k-1})\). The irreducibility of the equations \(X_i=0\) in the fields of rationality to which their coefficients belong is \textls[120]{not} assumed here.
\par\noindent\hspace*{\parindent}We now draw the following conclusions from our theorem:
\par\noindent\hspace*{\parindent}\textls[120]{Corollary I.} Let the irreducible equation \(J(x)=0\), with coefficients from \(P\), have degree \(n=p_1\mathord{.}p_2\ldots p_f\), where \(p_1,p_2,\ldots,p_f\) all denote prime numbers (which may also be equal). Let a root \(\xi_1\) of the equation be represented in any manner as a rational function of quantities \(\rho_1,\rho_2,\ldots,\rho_k\), with coefficients from \(P\), by means of a chain of equations \(Y_1=0,\ Y_2=0,\ldots,\ Y_k=0\) for \(\rho_1,\rho_2,\ldots,\rho_k\), and let each auxiliary equation \(Y_i=0\) that is reducible in the field of rationality \((P,\rho_1,\rho_2,\ldots,\rho_{i-1})\) to which its coefficients belong be replaced by the irreducible equation \(X_i=0\) which \(\rho_i\) satisfies, hence by an equation of lower degree. Then, for the system of equations thus formed, which we denote by \(X_1=0,\ X_2=0,\ldots,\ X_k=0\), it follows from our theorem, first, that the product of the degrees of all the equations \(X_i=0\) \((i=1,2,\ldots,k)\) is divisible by \(p_1\mathord{.}p_2\ldots p_f\), and, second, that this system contains at least \(f\) equations of degrees \(p_1,p_2,\ldots,p_f\), or at least one equation whose degree is a composite number. This composite number is divisible by at least one and, if \(k<f\), even by two of the prime numbers \(p_1,p_2,\ldots,p_f\).
\par\noindent\hspace*{\parindent}All this follows immediately from the fact that the product of the degrees of \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) is divisible by \(p_1\mathord{.}p_2\ldots p_f\), the degree of \(J(x)=0\), and that \(p_1,p_2,\ldots,p_f\) are all prime numbers.
\par\noindent\hspace*{\parindent}\textls[120]{Corollary II.} If a root \(\xi_1\) of the equation irreducible in the field of rationality \(P\), \(J(x)=0\), of the \(n\)-th degree has been represented by means of a chain of equations \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) for the quantities \(\rho_1,\rho_2,\ldots,\rho_k\), rationally in terms of these quantities with coefficients from \(P\), and if the product of the degrees of all the equations of the chain equals \(n\), then the equations \(X_i=0\) \((i=1,2,\ldots,k)\) are irreducible in the fields to which their coefficients belong. If, furthermore, in this case the degrees of all the equations of the chain are also prime numbers \(p_1,p_2,\ldots,p_k\), then one can \textls[120]{neither descend below the degrees of the equations \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) nor operate with a chain of equations of lower degree.}
\par\noindent\hspace*{\parindent}For if, when the product of the degrees of the equations of the chain equals \(n\), one of the equations \(X_i=0\) were reducible, one could replace it by one of its irreducible factors, whereby the product of the degrees of the auxiliary equations would become \(<n\); this, however, would contradict our theorem. Hence the equations \(X_i=0\) prove to be irreducible without exception. If, furthermore, the degrees of the equations \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) are prime numbers \(p_1,p_2,\ldots,p_k\), and if \(p_1\mathord{.}p_2\ldots p_k=n\), then Corollary I states that one cannot descend below the degrees \(p_1,p_2,\ldots,p_k\) of the chain of equations \(X_1=0,\ X_2=0,\ldots,\ X_k=0\).
\par\noindent\hspace*{\parindent}If the number \(n\) of parts into which the circle is to be divided is a \textls[120]{prime number} and \(n-1\) is factored in any way as \(n-1=\alpha\mathord{.}\beta\ldots\zeta\), then \textsc{Gauss} in art. 352. of the \textit{Disquisitiones arithmeticae}, (Werke I, S. 431) reduces the solution of the cyclotomic equation \(X=0\), which he shows in art. 341. (Werke I, S. 417) to be irreducible, to a chain of equations \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) of degrees
\par\endgroup

\clearpage\SourceLeaf{588}\ArithmeticHead{559}{R}{1801 APR. 6.}
\par\begingroup\small
\noindent\(\alpha,\beta,\ldots,\zeta\). By Corollary II these equations are irreducible over the fields to which their coefficients belong. If the factors \(\alpha,\beta,\ldots,\zeta\) are all chosen to be prime numbers, then \textsc{Gauss}'s chain of equations satisfies all the conditions of our Corollary II. Thus the assertion of \textsc{Gauss}'s diary entry for a prime degree, i.e. thus the assertion of art. 365. of the \textit{Disquisitiones arithmeticae} (Werke I, S. 462), is proved.
\par\noindent\hspace*{\parindent}In the general case, where the degree is \(N=a^\alpha\mathord{.}b^\beta\ldots\) and \(a,b,\ldots\) denote distinct prime numbers, the following holds: The cyclotomic equation \(X=0\) of degree \(\varphi(N)=a^{\alpha-1}(a-1)b^{\beta-1}(b-1)\ldots\) is irreducible. Its solution is reduced to the auxiliary equations that occur in the division of the circle into \(a,b,\ldots\) parts and to \(\alpha-1\) equations of the \(a\)-th degree, \(\beta-1\) equations of the \(b\)-th degree, etc. Thus one can reduce the solution of the equation \(X=0\) to a chain of equations which contains only equations of prime degree, and for which the product of the degrees is equal to the degree \(\varphi(N)\) of \(X=0\). By our Corollary II it is \textls[120]{impossible to lower the degrees of the equations in this chain, and any other chain usable for the solution of \(X=0\) would contain at least the same number of equations of the same degrees or at least one equation whose degree is a larger, composite number.}
\par\noindent\hspace*{\parindent}\textsc{Gauss}'s own statement for the general case contained in the \textit{Disquisitiones arithmeticae} art. 366. (Werke I, S. 463) (when, however, [the number \(\varphi(N)\)] involves prime factors other than 2, say \(p,p'\) etc., equations of the \(p\)-th, \(p'\)-th etc. degrees can in no way be avoided) is, incidentally, not as precise as the one above and as that of \textsc{Gauss} for the case of a prime power (loc. cit. for then [if the circle is to be divided into \(a^\alpha\) parts] in addition to those equations which are required for the division into \(a\) parts, one must necessarily solve a further \(\alpha-1\) equations of the \(a\)-th degree; these too can in no way be either avoided or reduced), where, namely, mention is made not only of the fact that the prime numbers contained in \(\varphi(N)\) cannot be avoided as degrees or replaced by lower ones, but also of their multiplicity. For example, for the division of the circle into \(3^2\mathord{.}7\) parts, since \(\varphi(N)=2^2\mathord{.}3^2\), one could, according to \textsc{Gauss} loc. cit., assert only the unavoidability of equations of the second and third degrees, whereas according to what has been proved above two equations of the second and two equations of the third degree are unavoidable. Perhaps this is connected with the fact that \textsc{Gauss}, when composing the \textit{Disquisitiones arithmeticae}, was not yet in possession of the proof of the irreducibility of the \textls[120]{general} cyclotomic equation, which, according to Nr. 136 of the \textit{diary}, he found only on 12. Juni 1808. For what \textsc{Gauss} states for the general case in the \textit{Disquisitiones arithmeticae} (see above) can be deduced \textls[120]{directly} from his statements for the case of a prime power. For, if one has solved the cyclotomic equation for the case \(N=a^\alpha\mathord{.}b^\beta\ldots\), one has thereby also solved it for the individual prime powers contained in \(N\), \(a^\alpha,b^\beta,\ldots\). Consequently, according to \textsc{Gauss}'s statements on prime-power degrees, the prime factors of \((a-1)a^{\alpha-1}\) or \((b-1)b^{\beta-1}\) etc., i.e. all prime factors of \(\varphi(N)=a^{\alpha-1}(a-1)b^{\beta-1}(b-1)\ldots\), are unavoidable as degrees; with regard to multiplicity this procedure fails. The fact that \textsc{Gauss} also specifies the multiplicity precisely for a prime power suggests that at the time of the publication of the \textit{Disquisitiones arithmeticae} he probably already knew the irreducibility of the cyclotomic equation for a prime-power degree. Indeed, this can be deduced by a slight modification of the proof for a prime degree contained in art. 341. of the \textit{Disquisitiones arithmeticae} (Werke I, S. 417), whereas other means are required for the general case of an arbitrary degree.
\par\noindent\hspace*{\parindent}In artt. 365. and 366. of the \textit{Disquisitiones arithmeticae} (Werke I, S. 462, 463) \textsc{Gauss} drew from his general statement on the unavoidability of the auxiliary equations given by his theory the conclusion that the circle can be divided with compass and straightedge into \(N\) equal parts only if \(\varphi(N)=2^k\), i.e. if in \(N\), among odd prime divisors, only those of the form \(2^m+1\), and indeed
\par\endgroup

\clearpage\SourceLeaf{589}\ArithmeticHead{560}{L}{DIARY WITH EXPLANATORY NOTES.}
\par\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent only to the first power, are contained. \textsc{L. Wantzel}\footnote{\textsc{L. Wantzel}, \textit{Recherches sur les moyens de reconnaître si un Problème de Géométrie peut se résoudre avec la règle et le compas}, Journal de Mathém. \textbf{2}, 1837, S. 366. The well-known elementary proof, as it is given by \textsc{J. Petersen}, \textit{Theorie der algebraischen Gleichungen}, Kopenhagen 1878, S. 156 and by \textsc{F. Klein}, \textit{Vorträge über ausgewählte Fragen der Elementargeometrie}, Leipzig 1895, S. 4, is a strengthening, on the same basis, of \textsc{Wantzel}'s proof, which is insufficient in its original form.} was the first to attempt to prove this particular result by stating the following theorem: If a root of an irreducible equation is to be found by square roots, i.e. by a chain of auxiliary equations of the second degree, then the degree of the equation must necessarily be a power of 2. \textsc{Wantzel}'s assertion follows directly from our theorem proved above.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{117}
\noindent\hspace*{\parindent}In those same days we showed how to determine the Jewish Passover by a new method.
\par\noindent\hfill [1801] (Apr. 1.)
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\noindent\hspace*{\parindent}On the structure of the Jewish calendar \textsc{Gauss} probably informed himself from \textsc{Christian Wolf}'s \textit{Elementa matheseos universae}\footnote{Volume IV., which contains geography with hydrography, chronology etc., treats in Cap. VII. of the \textit{Elementa chronologiae}, S. 182, of the Jewish and Muhammadan calendars. In the copy acquired by \textsc{Gauss} in 1800 of \textsc{Wolf}'s work there is a manuscript entry \textit{Die Berechnung des Neumonds Tisri für jedes jüdische Jahr A}, which is to be printed in Werke XI1.}. His \textit{Berechnung des jüdischen Osterfestes} was published in \textsc{v. Zach}'s Monatlicher Correspondenz der Erd- und Himmelskunde \textbf{5}, Mai 1802, S. 435 (Werke VI, S. 80); the first proof of \textsc{Gauss}'s rule was given by \textsc{Cisa Gresy}\GaussNewcommand{\thefootnote}{***)}\footnote{\textsc{Chevalier Cisa Gresy}, \textit{Démonstration des formules de M. Gauss pour déterminer le jour de Pâque des juifs}, Correspondance astronom. \textbf{1}, 1818, S. 556.} at the instigation of Baron \textsc{von Zach}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{See ibid., S. 568.}; \textsc{Ch. Z. Slonimsky}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger})}\footnote{\textsc{Ch. Z. Slonimsky}, \textit{Eine allgemeine Formel für die gesamte jüdische Kalenderberechnung}, \textsc{Crelle}'s Journal für Mathematik \textbf{28}, 1844, S. 179.} has developed \textsc{Gauss}'s formula in such a way that it answers all questions concerning the Jewish calendar for a year; a clear proof was given by \textsc{M. Hamburger}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger\dagger})}\footnote{\textsc{M. Hamburger}, \textit{Ableitung der Gaussschen Formel zur Bestimmung des jüdischen Osterfestes}, ibid. \textbf{116}, 1896, S. 90.}.
\par\noindent\hfill\textsc{Klein.\quad Loewy.}
\par\endgroup

\NumberedItem{118}
\noindent\hspace*{\parindent}A fifth method of proving the fundamental theorem presented itself with the aid of a most elegant theorem of the theory of the division of the circle, namely
\clearpage\SourceLeaf{590}\ArithmeticHead{561}{R}{1801 APR. 6—1801 SEPT. MEDIO.}
\[
\begin{array}{r@{\;}cccc@{\;}l}
\displaystyle\sum\left.\begin{matrix}\sin\\\cos\end{matrix}\right\}\frac{nn}{a}P=
&\multicolumn{1}{c|}{\begin{gathered}+\surd a\\+\surd a\end{gathered}}
&\multicolumn{1}{c|}{\begin{gathered}0\\+\surd a\end{gathered}}
&\multicolumn{1}{c|}{\begin{gathered}0\\0\end{gathered}}
&\begin{gathered}+\surd a\\0\end{gathered}&\\[5pt]
\text{according as }a\equiv&0&1&2&3&(\mathrm{mod.}\ 4)
\end{array}
\]
\noindent substituting for \(n\) all numbers from 0 to \((a-1)\).
\par\noindent\hfill Bruns[vigae, 1801] Mai. medio.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Cf. on this the record printed above on S. 23, \textit{Theorema novissimum pulcherrimum}. See also the note Nr. 123 of 30. August 1805.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{119}
\noindent\hspace*{\parindent}A new, very simple and very expeditious method of determining the elements of the orbits of celestial bodies.
\par\noindent\hfill Brunsv[igae, 1801] Sept. m[edio]
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}\textsc{Gauss} had already for some time been occupied with the study of theoretical astronomy and, as attested by Scheda Ac (begun Nov. 1799), S. 23, also with \textsc{Olbers}'s method of determining parabolic orbits\footnote{\textsc{W. Olbers}, \textit{Abhandlung über die leichteste und bequemste Methode, die Bahn eines Cometen zu berechnen}, Weimar 1797, Sein Leben und seine Werke I, Berlin 1894, S. 3.}, when the first minor planet, discovered on 1. Januar 1801 by \textsc{Piazzi} in Palermo, \textls[120]{Ceres}, was sought in vain in the sky by astronomers as its reappearance approached toward the end of the summer of 1801. The difficulty of orbit determination lay chiefly in the fact that the observations by \textsc{Piazzi} extended over only the short interval of 42 days, a case for which the methods customary until then were insufficient. The problem of making its recovery possible after all through a more accurate determination of its orbit held a strong attraction for \textsc{Gauss}, and from then on he devoted a large part of his working time to investigations and calculations for orbit determination, from which the \textit{Theoria motus} (published in 1809) finally emerged as a finished work.
\par\noindent\hspace*{\parindent}It cannot be decided which particular method the preceding entry refers to, whether to that printed in the Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde, Juni 1802,\GaussNewcommand{\thefootnote}{**)}\footnote{\textit{Vorschriften, um aus der geocentrischen Länge und Breite eines Himmelskörpers, dem Orte seines Knotens, der Neigung der Bahn, der Länge der Sonne und ihrem Abstände von der Erde abzuleiten: Des Himmelskörpers heliocentrische Länge in der Bahn, wahren Abstand von der Sonne und wahren Abstand von der Erde}, Werke VI, S. 87.} or to a predecessor of it, since the earliest records and calculations on this subject extant among the posthumous papers, in particular in Schedae Ag and Ah, date only from November 1801. The same applies to diary entry Nr. 121.
\par\noindent\hspace*{\parindent}In the preface to the \textit{Theoria motus} (Werke VII, 1906, S. 7), \textsc{Gauss} says:
\par\noindent\hspace*{\parindent}»it seems quite remarkable that the general problem
\begin{quote}
To determine the orbit of a celestial body, without any hypothetical assumption, from observations covering no great interval of time and not even permitting a selection for the application of special methods
\end{quote}
\par\endgroup
\par\medskip\noindent\small X1.\hfill 71\normalsize

\clearpage\SourceLeaf{591}\ArithmeticHead{562}{L}{DIARY WITH EXPLANATIONS.}
\par\begingroup\small
\noindent had been almost entirely neglected until the beginning of this century, or at least had been treated seriously and worthily by no one, although it could certainly have commended itself to theorists on account of its difficulty and elegance, even if its very great utility was not yet established among practitioners. For the opinion had become universal that it was \textls[120]{impossible} to make such a complete determination from observations confined to a shorter interval of time, an opinion certainly ill-founded, since it has now indeed already been demonstrated with the greatest certainty that the orbit of a celestial body can already be determined to a sufficient approximation from good observations covering only a few days, without any hypothetical assumption.
\GaussNewcommand{\thefootnote}{[*)]}
\par\noindent\hspace*{\parindent}I had hit upon certain ideas which seemed to contribute to the solution of the great problem of which I have spoken, in the month of Septembri a. 1801, being then occupied with entirely different work\footnotemark.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . at about the same time the report of a new planet discovered on Ian. 1. of that year at the Panormitan observatory was on everyone's lips, and soon the observations themselves, made from that epoch up to 11. Febr. by the most distinguished astronomer \textsc{Piazzi}, became publicly known.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . Could I ever have tested more opportunely whether my little ideas were of any value for practical use than by employing them then to determine the orbit of Ceres, which planet had during those 41 days described geocentrically an arc of only three degrees, and after a year had elapsed had to be sought in a region of the sky very far removed from there? This first application of the method was made in the month of Oct. 1801, and the first clear night on which the planet was sought in accordance with the numbers deduced from it (Dec. 7, 1801 by the distinguished \textsc{de Zach}) restored the fugitive to observation«.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Cf. the following Nr. 120.]}
\par\noindent\hspace*{\parindent}See also the \textit{Anzeige} of the \textit{Theoria motus}, Werke VI, S. 56 and the letter to \textsc{Olbers} of 25. Mai 1802, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 48.
\par\noindent\hspace*{\parindent}Cf. numbers 122, 125, 126, 127, 129.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\providecommand{\DiaryMoonRight}{\tikz[baseline=0pt,x=1ex,y=1ex]{\draw[line width=.4pt](0,1.3)..controls(1.16,1.3)and(1.16,0)..(0,0)..controls(.8,.08)and(.8,1.22)..(0,1.3);}}
\providecommand{\DiaryCeres}{\tikz[baseline=0pt,x=1ex,y=1ex]{\draw[line width=.45pt](.05,.65)..controls(.45,.2)and(.95,.65)..(.75,1.1)..controls(.58,1.53)and(.16,1.5)..(.02,1.22);\draw[line width=.45pt](.05,.65)--(.05,0);\draw[line width=.45pt](-.22,.3)--(.38,.3);}}
\NumberedItem{120}
\noindent\hspace*{\parindent}We have taken up the theory of the motion of the Moon.
\par\noindent\hfill [1801] Aug.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}The \textit{Theorie der Bewegung des Mondes} dating from about this time is extant among the posthumous papers and is printed in Werke VII, 1906, S. 611—639. In a letter to \textsc{Schumacher} of 23. Januar 1842 (\textit{Briefwechsel zwischen Gauss und Schumacher} IV, Altona 1862, S. 51), \textsc{Gauss} writes:
\par\endgroup
\par\noindent\hspace*{\parindent}Just in the summer of 1801 I had resolved to carry out similar work on the \DiaryMoonRight\ [Moon], but I had scarcely begun the preliminary theoretical work (for it is this that is alluded to in the preface to my \textit{Th[eoria] M[otus] C[orporum] C[oelestium]}), when \textsc{Piazzi}'s \DiaryCeres\ [Ceres] obs[ervations], on becoming known, drew me in an entirely different direction.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}The passage from the preface to the \textit{Theoria Motus} mentioned in this letter is printed above under Nr. 119. Evidently diary entries Nr. 119 and Nr. 120 were made at the same time.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\clearpage\SourceLeaf{592}\ArithmeticHead{563}{R}{1801 SEPT. 7. MEDIO—1805 AUG. 30.}
\NumberedItem{121}
\noindent\hspace*{\parindent}We have derived a great many new formulas most useful in theoretical astronomy.
\par\noindent\hfill 1801 in the month of Octobr.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}See the two preceding entries, as well as the following one.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{122}
\noindent\hspace*{\parindent}In the following years 1802, 1803, 1804 astronomical occupations took up the greater part of our leisure, especially calculations undertaken concerning the theory of the new planets. Hence it came about that this catalog was neglected in these years. The days, therefore, on which it was possible to contribute something to the advancement of mathematics have slipped from memory.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}In November 1801 \textsc{Gauss} had calculated several orbits of Ceres that represented \textsc{Piazzi}'s observations (Cf. the remark on Nr. 120) sufficiently well and that, together with an ephemeris for the search, were published under the heading \textit{Fortgesetzte Nachrichten über den längst vermutheten neuen Haupt-Planeten unseres Sonnen-Systems} in the Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde, Dezember 1801 (Werke VI, S. 199). The calculations together with the rules of calculation are found in full or at any rate for the most part in the Schedae Ag and Ah mentioned under Nr. 119. On this basis Ceres was also found on 7. Dezember by \textsc{von Zach} and its identity confirmed by a further observation by \textsc{Olbers} on 1. Januar 1802.
\par\noindent\hspace*{\parindent}\textsc{Gauss} immediately used the new observations for a more accurate orbit determination and became so absorbed for a long time, even beyond the year 1804, in the orbit calculations for Ceres and the subsequently discovered Pallas that he left his other investigations almost entirely aside. The Schedae Ai, Ak, Al are full of such calculations. In 1802 he also occupied himself with the calculation of the perturbations of Ceres, which are printed in Werke VII, 1906, S. 377 ff.
\par\noindent\hspace*{\parindent}Even during this time \textsc{Gauss} appears to have worked less on the actual improvement of his method of orbit determination, for from the entries Nr. 125 to Nr. 127 one may conclude that the form in which this method appears to us in the \textit{Theoria motus} arose only in the year 1806.
\par\noindent\hspace*{\parindent}One may compare \textsc{Gauss}'s correspondence with \textsc{Olbers} and Werke VI.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{123}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent\hspace*{\parindent}We have at last completed the proof of the most beautiful theorem mentioned above under 1801 Mai.\footnotemark\ after having sought it with every effort for 4 years and more. Comment[ationes] rec[entiores], I.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Nr. 118, above S. 560.]}
\par\noindent\hfill 1805 Aug. 30.
\par\endgroup
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}This concerns the investigations in Volume I. of the Commentationes societatis regiae \mbox{scien-}
\par\endgroup
\par\medskip\noindent\hfill 71\textsuperscript{*}
\clearpage\SourceLeaf{593}\ArithmeticHead{564}{L}{DIARY WITH EXPLANATIONS.}
\par\begingroup\small
\noindent tiarum Gottingensis recentiores, in the published treatise \textit{Summatio quarumdam serierum singularium} (presented on 24. August 1808), Werke II, S. 9, see also the notice ibid. S. 155. A vivid account of his continued, long fruitless efforts to obtain the proof and of his eventual success is given by \textsc{Gauss} in the letter, printed above S. 24, to \textsc{Olbers} of 3. September 1805. Cf. Article 18 of \textsc{Bachmann}'s essay, Werke X2, S. 45.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{124}
\noindent\hspace*{\parindent}We have further developed the theory of interpolation.
\par\noindent\hfill 1805 Novbr.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}The notebook begun in Oktober 1805, entitled \textit{Mathematische Brouillons} (18, Bd), opens with a note on interpolation, which (cf. the remark by \textsc{Schering}, Werke III, S. 328) is to be regarded as a first draft of the treatise printed in Werke III, S. 265 from the posthumous papers, \textit{Theoria interpolationis methodo nova tractata}. From this it follows, in agreement with our diary note, that this treatise cannot have been composed before November 1805. On the other hand, however, it was in any case written before 25. August 1806, because in the example given in art. 41. (Werke III, S. 325) the eccentricity of Juno is taken, in accordance with the V. elements of this minor planet, as \(0{,}254236\), cf. the remark relating to this very value, above S. 443.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{125}
\noindent\hspace*{\parindent}We have discovered a new, most perfect method of determining the elements of a body moving about the sun from two of its heliocentric positions.
\par\noindent\hfill 1806 Ianuar.
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}\textsc{Gauss} reports on this in the letter to \textsc{Olbers} of 3. Februar 1806 (\textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 287); one may compare the remarks on entries 120 and 122 and artt. 88.—97. of the \textit{Theoria motus} (Werke VII, 1906, S. 112), as well as the report\footnote{\textit{Über die Aufgabe: »Aus zwey ihrer Grösse und Lage nach gegebenen Radii Vectores und der verflossenen Zeit die elliptischen Elemente der Planetenbahn zu bestimmen«}. After § 88—97 of the \textit{Theoria motus corporum coelestium etc. etc.} by Mr. Prof. \textsc{Gauss}. [The unnamed author is presumably \textsc{v. Zach}.]} on the latter in the Monatlichen Correspondenz \textbf{20}, 1809, S. 322. — Among the posthumous papers the corresponding investigations are found in notebook 18, Bd, S. 52 and in other places. In his earlier orbit determinations \textsc{Gauss} used a less perfect method.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{126}
\noindent\hspace*{\parindent}We have raised the method of determining a planet's orbit from three of its geocentric positions to the highest degree of perfection.
\par\noindent\hfill 1806 Mai.
\clearpage\SourceLeaf{594}\ArithmeticHead{565}{R}{1805 AUG. 30—1807 FEBR. 17.}
\par\begingroup\small
\noindent\hspace*{\parindent}One may compare \textit{Theoria motus}, second book, artt. 115—163. (Werke VII, 1906, S. 155). Among the posthumous papers the corresponding investigations are in notebook 18, Bd, S. 94.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{127}
\noindent\hspace*{\parindent}A new method of reducing the ellipse and hyperbola to the parabola.
\par\noindent\hfill 1806 April.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}One may compare \textit{Theoria motus}, artt. 33 ff., Werke VII, 1906, S. 45, as well as, among the posthumous papers, notebook 18, Bd, S. 70.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{128}
\noindent\hspace*{\parindent}At about the same time we completed the factorization of the function \(\frac{x^p-1}{x-1}\) into four factors.
\par\noindent\hfill [1806 April.—Mai.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}In art. 22. of the treatise presented to the Society of Sciences on 5. April 1825, \textit{Theoria Residuorum biquadraticorum Commentatio prima}, Werke II, S. 89, \textsc{Gauss} says concerning the factorization indicated here that it is most closely connected with the investigations contained in artt. 15.—20. of that treatise, and that with the aid of these investigations it can be fully carried out without difficulty. But — he continues — we reserve this treatment for another occasion. No note relating to this subject has been found among the posthumous papers.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{129}
\noindent\hspace*{\parindent}A new method of determining a planet's orbit from four of its geocentric positions, of which the two extreme ones are incomplete.
\par\noindent\hfill 1807 Ian. 21.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}One may compare the letter from \textsc{Gauss} to \textsc{Olbers} of 27. Januar 1807, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 320, as well as \textit{Theoria motus}, second book, artt. 164.—171., Werke VII, 1906, S. 222, and further, among the posthumous papers, notebook 18, Bd, S. 133.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{130}
\noindent\hspace*{\parindent}The theory of cubic and biquadratic residues begun
\par\noindent\hfill 1807 Febr. 15,

\NumberedItem{131}
\noindent further developed and brought to completion Febr. 17. It still requires a proof:
\par\noindent\hfill [1807 Febr. 17.]
\clearpage\SourceLeaf{595}\ArithmeticHead{566}{L}{DIARY WITH EXPLANATIONS.}
\NumberedItem{132}
\noindent\hspace*{\parindent}A proof of this theory has been found by a most elegant method, so that it is completely perfected and nothing further remains to be desired.
\par\noindent\hspace*{\parindent}By this, at the same time, quadratic residues and nonresidues are admirably elucidated.
\par\noindent\hfill 1807 Febr. 22.

\NumberedItem{133}
\noindent\hspace*{\parindent}Theorems which add extensions of the greatest value to the preceding theory have been furnished with an elegant proof (namely, for which primitive roots one should take \(b\) itself as positive and for which as negative,
\[
aa+27bb=4p;\quad aa+4bb=p).
\]
\par\noindent\hfill [1807] Febr. 24.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Entries 130—133 refer to the results of the \textit{Theoria Residuorum biquadraticorum, Commentatio prima} (presented on 5. April 1825), Werke II, S. 65. In this treatise (loc. cit. S. 67) and in its notice (ibid. S. 165), as also in the letter to \textsc{Dirichlet} of 30. Mai 1828 (ibid., second printing, S. 516), \textsc{Gauss} dates the beginning of his work on biquadratic residues to 1805; in the letter to \textsc{Sophie Germain} of 30. April 1807 (see above S. 70, especially S. 72) »the last winter« — thus the time of the present diary entries is mentioned. Cf. also the remark on Nr. 128, as well as the pieces from the posthumous papers printed in Werke VIII, S. 3—11 and 15—19 and the associated remarks, and further the note printed above S. 37 and the passages from letters to \textsc{Sophie Germain} (above S. 72, I, II) and to \textsc{Olbers} (above S. 75).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{134}
\noindent\hspace*{\parindent}We have discovered an entirely ne[w] proof of the fundamental theorem, based on entirely elementary principles.
\par\noindent\hfill [1807] May 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}In a letter to \textsc{Olbers} begun on 8 May 1807 and completed on the 12th of the same month (See \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 357, especially S. 359, 360), \textsc{Gauss} writes:
\par\endgroup
\noindent\hspace*{\parindent}Enclosed are all the letters I have received from Miss \textsc{Sophie Germain}. I really know no personal particulars beyond those that can be gathered from them. It was only from a Fr[ench] officer who passed through here in Nov[ember] 1806 that I learned that \textsc{Sophie Germain}, whom, however, at the time I did not yet suspect of being my \textsc{Leblanc}, was a name much honored and admired in Paris. Recently, when I replied to her and \mbox{communi-}
\clearpage\SourceLeaf{596}\ArithmeticHead{567}{R}{1807 FEB. 22—1808 JUN. 12.}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent cated some arithmetical matters,\footnotemark\ I was thereby prompted to take up an investigation again, and just two days afterward I succeeded in making an exceedingly gratifying new discovery. It is a new, very elegant and short proof of the fundamental theorem in art. 1[31. of the \textit{Disquisitiones arithmeticae}], whose first, very laborious (though also simple at bottom, yet requiring lengthy detail) proof had cost me more than a year.\enspace .\enspace .\enspace .
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{See the letter of 30 April 1807, above S. 70.]}
\par\endgroup
\par\begingroup\small\GaussNewcommand{\thefootnote}{**)}
\noindent\hspace*{\parindent}According to the numbering given by the \textit{diary}\footnote{Cf. Nr. 118 of May 1801, above S. 560.}, the present entry and the passage in the letter to \textsc{Olbers} concern the \textls[120]{sixth} proof of the law of quadratic reciprocity. The corresponding treatise is entitled \textit{Theorematis arithmetici demonstratio nova} (Werke II, S. 1, cf. also the \textit{Anzeige} ibid. S. 151); it was presented to the Royal Society of Sciences on 15 January 1808, thus earlier than the \textit{Summatio quarumdam serierum singularium} announced in diary entries Nr. 118 and Nr. 123 (Werke II, S. 9, presented on 24 August 1808). This explains why \textsc{Gauss} designates the \textit{demonstratio nova} in the \textit{Anzeige}, Werke II, S. 153, in a departure from the numbering of the \textit{diary}, as the \textls[120]{fifth} proof. Cf. also article \textbf{20} of \textsc{Bachmann}'s paper »Über \textsc{Gauss}' zahlentheoretische Arbeiten« Werke X2, S. 50.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{135}
\noindent\hspace*{\parindent}The theory of division into \textls[120]{three} periods (art. 358) has been reduced to far simpler principles.
\par\noindent\hfill 1808 May 10.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}The principles probably meant here are those set forth in the paper \textit{Disquisitionum circa aequationes puras ulterior evolutio}, Werke II, S. 243. The article number refers to the \textit{Disquisitiones arithmeticae}, Werke I, S. 445.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{136}
\noindent\hspace*{\parindent}The equation
\[
X-1=0,
\]
\noindent which contains all the primitive roots of the equation
\[
x^n-1=0,
\]
\noindent cannot be split into factors with rational coefficients, as has been prov[ed] for composite values of \(n\) itself.
\par\noindent\hfill 1808 Jun. 12.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Cf. note Nr. 40 of 9 October 1796, in which the irreducibility of the cyclotomic equation is announced for the case in which \(n\) is a prime number. That \textsc{Gauss} probably knew of the irreducibility in the case in which \(n\)
\par\endgroup
\clearpage\SourceLeaf{597}\ArithmeticHead{568}{L}{DIARY WITH EXPLANATORY NOTES.}
\par\begingroup\small
\noindent is a prime power, already at the time of writing the \textit{Disquisitiones arithmeticae}, has been explained in the remark on Nr. 116, above S. 559. Of the proof of irreducibility in the general case, the posthumous papers contain only the fragment printed above on S. 116, from which, however, one cannot infer the method of proof that \textsc{Gauss} had in mind. A number of details in this fragment also remain unclear, above all the last lines of S. 117; cf. also the remark on Nr. 38. In the text of diary note Nr. 136 above, as \textsc{Dedekind} remarked at the first printing, the form \(X-1=0\) of the equation is probably a slip of the pen for \(X=0\); this conjecture is confirmed by the fragment printed on S. 116. For the various kinds of proofs of irreducibility for the cyclotomic equation, see M. \textsc{Ruthinger}, \textit{Die Irreducibilitätsbeweise der Kreisteilungsgleichung}, Straßburg dissertation 1907.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{137}
\noindent\hspace*{\parindent}The theory of cubic forms, the solution of the equ[ation]
\[
x^3+ny^3+nnz^3-3nxyz=1
\]
\noindent I have taken up.
\par\noindent\hfill [1808] Dec. 23.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Cf. the discussion by R. \textsc{Fricke}, Werke VIII, S. 24—26 and a remark by \textsc{Schering}, Werke II, S. 398. The treatise cited there and printed in Werke II, S. 243, \textit{Disquisitionum circa aequationes puras ulterior evolutio}, does indeed date (see the remark by \textsc{Dedekind} loc. cit. S. 265 and diary note Nr. 135) from the year 1808.
\par\noindent\hspace*{\parindent}Cf. article \textbf{25} of \textsc{Bachmann}'s paper Werke X2, S. 60.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{138}
\noindent\hspace*{\parindent}The theorem on 3 as a cubic residue has been proved by an elegant special method through considerat[ions] of the values of \(\frac{x+1}{x}\), where they always occur in threes with values \(a\), \(a\varepsilon\), \(a\varepsilon\varepsilon\) except for two, which give \(\varepsilon\), \(\varepsilon\varepsilon\); these, however, are
\[
\frac{1}{\varepsilon-1}=\frac{\varepsilon\varepsilon-1}{3},\quad
\frac{1}{\varepsilon\varepsilon-1}=\frac{\varepsilon-1}{3}
\]
\noindent and hence the product \(\equiv\frac{1}{3}\).
\par\noindent\hfill 1809 Jan. 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Here \(\varepsilon\) is to be understood not as a cube root of 1, but as a rational root of the congruence
\[
\varepsilon^2+\varepsilon+1\equiv0\ \text{(mod.\ }p\text{)}
\]
\noindent where \(p\) denotes a prime in the natural numbers, of the form \(3n+1\).
\par\noindent\hfill\textsc{Dedekind.}
\par\endgroup

\clearpage\SourceLeaf{598}\ArithmeticHead{569}{R}{1808 IUN. 12—1812 FEBR. 29.}
\NumberedItem{139}
\noindent\hspace*{\parindent}Series pertaining to arithmetic-geometric means developed more fully.
\par\noindent\hfill 1809 Iun. 20.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}One may assume that \textsc{Schumacher}'s letter to \textsc{Gauss} of 2. April 1808 (printed above on S. 242, [4.]), in particular the problem of \textsc{Pedrayes} mentioned in it (cf. \textsc{Gauss}'s reply of 17. September 1808, printed above on S. 243, [5.]), provided the external occasion for \textsc{Gauss} to resume his investigations into elliptic functions, which had receded into the background since 1800. The beginning of the posthumous treatise printed in Volume III of the Werke, S. 446, and recorded on S. 221—233 of notebook 18, Bd, begun in Oktober 1805, recalls the diary entry under discussion here. For this treatise begins with the words: »We arrange the theorems relating to those series and infinite products that belong to the theory of arithmetic-geometric means as follows«. Since it immediately follows an astronomical calculation to which the remark is appended: »completed on 28. April 1809« (cf. \textsc{Schering}'s remark, Werke III, S. 494), its connection with our diary entry is established. The same applies to the entry printed above on S 213, which is taken from pages 37—40 of Scheda An; for on S. 35 of the notebook, at the end of an astronomical calculation, one finds the statement: »completed on 2. May 1809«.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{140}
\noindent\hspace*{\parindent}We have complet[ed] the quinquisection for the arithm[etic]-geom[etric] means.
\par\noindent\hfill 1809 Iun. 29.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}The quinquisection of the periods is developed in the treatise in notebook 18 Bd mentioned under Nr. 139, see Werke III, S. 456 ff.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{141}
\noindent\hspace*{\parindent}We resume the preceding catalog, once again interrupted by adverse fortune, at the beginning of the year 1812. In the month of Nov. 1811 a purely analytic proof of the fundamental theorem in the theory of equations had been successfully brought to completion; but since nothing had been preserved on paper, a certain essential part had entirely slipped from memory. After seeking it in vain for a fairly long interval of time, we have at last succeeded in rediscovering it.
\par\noindent\hfill 1812 Febr. 29.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}This refers to the \textit{Demonstratio nova altera} of the fundamental theorem of algebra, presented on 7. Dezember 1815, Commentationes soc. reg. sc. Gottingensis rec. \textbf{3}, 1816, Werke III, S. 31; cf. the notice ibid., S. 105. In a letter to \textsc{Olbers} of 19. Februar 1826, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II2, Berlin 1909, S. 439, \textsc{Gauss} writes:
\par\endgroup
\par\medskip\noindent\textbf{X1.}\hfill72
\clearpage\SourceLeaf{599}\ArithmeticHead{570}{L}{DIARY WITH EXPLANATORY NOTES.}
\noindent\hspace*{\parindent}In my scientific life it has often happened that, prompted by external circumstances, I set aside undertakings that did not succeed and that did indeed succeed later, e.g. my proof of the main theorem of the theory of equations, which is in the 3rd volume of our Comment[ationes]; but afterward I had to expend 10 times the effort merely to get back to the point at which I had already been more than once before.
\par\begingroup\small
\noindent\hspace*{\parindent}Cf. also the remark by M. \textsc{Brendel}, Werke VII, 1906, S. 610.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{142}
\noindent\hspace*{\parindent}We have found an entirely new theory of the attraction of an elliptic spheroid on points situated outside the solid.
\par\noindent\hfill Seeberg[ae], 1812 Sept. 26.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}See the following entry. The place given refers to the Seeberg Observatory near Gotha.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{143}
\noindent\hspace*{\parindent}We have also completed the remaining parts of the same theory by a new method of remarkable simplicity.
\par\noindent\hfill 1812 Oct. 15.\quad Gott[ingae.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}The treatise: \textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum, methodo nova tractata} was presented on 18. März 1813 to the Royal Society of Sciences and was published in the second volume of the Commentationes, Göttingen 1813; it is printed in Werke V, S. 1—22. In the author's own notice (Gött. gel. Anzeigen, 5. April 1813, Werke V, S. 281) it is stated: »The author of the present treatise, who had long been convinced that the \textls[120]{true} method of solution for that celebrated problem had yet to be found, was prompted half a year ago to study it more closely«. On 15. November 1812 \textsc{Gauss} writes to \textsc{Gerling} about this investigation as follows:
\par\endgroup
\noindent\hspace*{\parindent}Lately I have been studying the celebrated problem of the attraction of elliptic spheroids. I have had the pleasure of finding a solution whose simplicity and elegance have even surpassed all my expectations. I shall present it to the Society in a lecture as soon as it can be done.
\par\begingroup\small
\noindent\hspace*{\parindent}Cf. also the letter from \textsc{Gauss} to \textsc{Laplace} of 5. November 1812, above on S. 379 and the accompanying remarks on S. 380, as well as the letter from \textsc{Gauss} to \textsc{Schumacher} of 31. Dezember 1812, \textit{Briefwechsel} I, Altona 1860, S. 95.
\par\noindent\hfill\textsc{Klein.\quad Stäckel,}
\par\endgroup

\clearpage\SourceLeaf{600}\ArithmeticHead{571}{R}{1812 FEBR. 29—1814 IUL. 9.}
\NumberedItem{144}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent\hspace*{\parindent}The foundation of the \textls[120]{general} theory of biquadratic residues, which we had sought for nearly seven\linebreak years with the utmost effort but always in vain, we at last succeeded in discovering on the very day on which a son\footnotemark\ was born to us.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{This second son, born on 23. Oktober 1813 of \textsc{Gauss}'s second marriage to \textsc{Minna Waldeck}, was named \textsc{Wilhelm}, devoted himself to agriculture, and later followed his older brother \textsc{Eugen} to Amerika]}
\par\noindent\hfill 1813 Oct. 23.\quad Gott[ingae].
\par\endgroup

\NumberedItem{145}
\noindent\hspace*{\parindent}This is the most subtle of all the things we have ever accomplished. It is therefore hardly worthwhile to insert among these a mention of certain simplifications pertaining to the calculation of parabolic orbits.
\par\medskip\begingroup\small
\indent For numbers 144 and 145, cf. the following passage from \textsc{Gauss}'s letter to \textsc{Dirichlet} of 30. Mai 1828, Werke II, second printing, S. 516: »I have reckoned that the whole investigation, of which I have had the material in full for 23 years already, but the proofs of the main theorems (among which the one in the first memoir is \textls[120]{not} yet to be counted) for about 14 years — (although I wish and hope to be able to simplify some things further in the latter, the proofs) — will take about three treatises«. See also the remark on Nr. 133 and the last paragraph of article \textbf{22} of \textsc{Bachmann}'s essay, Werke X2, S. 56.
\par\indent With regard to the simplifications mentioned in Nr. 145 for the calculation of parabolic orbits, cf. the treatise \textit{Observationes Cometae secundi a. MDCCCXIII}, Werke VI, S. 25, as well as Werke VII, 1906, S. 338—349.
\par\noindent\hfill\textsc{Klein.\quad Brendel.}
\par\endgroup

\NumberedItem{146}
\noindent\hspace*{\parindent}A most important observation made by induction, linking the theory of biquadratic residues with lemniscatic functions most elegantly. For example, if \(a+bi\) is a prime number and \(a-1+bi\) is divisible by \(2+2i\), the number of all solutions of the congruence
\begingroup\GaussNewcommand{\thefootnote}{[**)]}
\[
1\equiv xx+yy+xxyy\ \text{(mod.\ }a+bi\text{)}\text{\footnotemark},
\]
\GaussNewcommand{\thefootnote}{[**)}
\footnotetext{In the manuscript, in place of the congruence sign \(\equiv\) there is the equals sign \(=\).]}
\par\endgroup
\noindent including
\[
x=\infty,\quad y=\pm i;\quad x=\pm i,\quad y=\infty,
\]
\noindent is
\[
=(a-1)^2+bb.
\]
\par\noindent\hfill 1814 Iul. 9.
\par\medskip\noindent\hfill72\textsuperscript{*}
\clearpage\SourceLeaf{601}\ArithmeticHead{572}{L}{DIARY WITH EXPLANATORY NOTES.}
\begingroup\small
\indent The number of solutions of the congruence \(\text{(mod.\ }a+bi\text{)}\) is the same as that of the congruence
\[
2\equiv(1+x^2)(1+y^2)\ \text{(mod.\ }p\text{)},
\]
\noindent where \(p=a^2+b^2\), with the solutions taken in real integers (according to \textsc{Dedekind}, letter to \textsc{Klein}). One must therefore determine how many solutions of
\[
2\equiv u\mathbin{.}v\ \text{(mod.\ }p\text{)}
\]
\noindent there are for which \(u-1\), \(v-1\) are both quadratic residues modulo \(p\). In this way \textsc{Dedekind} found \textsc{Gauss}'s statement confirmed for all prime numbers \(p<100\). On the other hand, R. \textsc{Fricke} (letter to \textsc{Klein}) pointed out that the \textls[120]{equation}
\[
1=x^2+y^2+x^2y^2
\]
\noindent expresses for
\[
x=\sin\operatorname{lemn}u,\quad y=\cos\operatorname{lemn}u
\]
\noindent the relation that holds between them. But the connection between the theory of biquadratic residues and the lemniscatic functions, which is mediated by the number of solutions of that congruence, remains to be clarified.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\bigskip
\begin{center}CONCLUDING REMARK\textsuperscript{*)}.\end{center}
\begingroup\small
\indent After Nr. 146, with which the \textit{diary} entries as such end, and also interleaved here and there, a few further leaves are to be found in the manuscript, bearing notes of various kinds, some mathematical and some nonmathematical\textsuperscript{**)}. Finally, the following maxims are written in a fold on the inside of the cover:
\par\endgroup
\begin{center}
Never Despair.\\[.5\baselineskip]
Let them keep it for themselves.\\[.5\baselineskip]
YOU HAVE A WAY OUT.
\end{center}
\noindent\rule{.25\linewidth}{.3pt}
\begingroup\footnotesize
\par\indent *) This \textls[120]{concluding remark} and the following \textls[120]{subject index} have been taken, with a few minor changes, from the first edition of the \textit{diary}.
\par\indent **) One of these notes of mathematical content is reproduced above, S. 515, in the remark on Nr. 60.
\par\endgroup
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{602}
\NoSourceHead
\begingroup
\GaussNewcommand{\DiaryIndexLine}[2]{\par\noindent\hangindent=#1\hspace*{#1}#2\par}
\GaussNewcommand{\DiaryIndexHeading}[1]{\par\Needspace{5\baselineskip}\begin{center}\bfseries #1\end{center}}
\begin{center}\Large\bfseries SUBJECT INDEX TO THE DIARY.\end{center}
\DiaryIndexHeading{I. NUMBER THEORY.}
\DiaryIndexLine{0pt}{A) Enumeration and asymptotic laws: Nos.\ 9, 11, 12, 13, 14, 31.}
\DiaryIndexLine{0pt}{B) \textsc{Goldbach}'s theorem: No.\ 5.}
\DiaryIndexLine{0pt}{C) Quadratic residues.}
\DiaryIndexLine{1.4em}{a) Residue characters of $-1$, $\pm2$: No.\ 56.}
\DiaryIndexLine{1.4em}{b) Law of reciprocity\footnote{The following numbering of the proofs agrees with what is stated in the \emph{diary}; cf.\ article \textbf{20} of \textsc{Bachmann}'s paper »Über \textsc{Gauss}’ zahlentheoretische Arbeiten« Werke X\textsubscript{2}, S.\ 50.}.}
\noindent\hspace*{2.8em}\begin{tabular}{@{}r@{\quad}l@{}}
1. Proof:&No.\ 2.\\
2. Proof:&No.\ 16.\\
3. and 4. Proofs:&Nos.\ 23, 25, 30, 68.\\
5. Proof:&Nos.\ 118, 123.\\
6. Proof:&No.\ 134.
\end{tabular}\par
\DiaryIndexLine{1.4em}{c) General residue characters: Nos.\ 4, 64.}
\DiaryIndexLine{0pt}{D) Cubic and biquadratic residues: Nos.\ 130, 131, 132, 133, 138, 144, 145, 146.}
\DiaryIndexLine{0pt}{E) Congruences.}
\DiaryIndexLine{1.4em}{a) Nos.\ 22, 26.}
\DiaryIndexLine{1.4em}{b) Nos.\ 68, 75, 76, 77, 78, 79, 146.}
\DiaryIndexLine{0pt}{F) Forms.}
\DiaryIndexLine{1.4em}{a) Binary quadratic forms: Nos.\ 15, 19.}
\DiaryIndexLine{2.8em}{In particular, the class number: Nos.\ 84, 114, 115.}
\DiaryIndexLine{1.4em}{b) Ternary quadratic forms: Nos.\ 17, 18, 57, 96, 103.}
\DiaryIndexLine{1.4em}{c) Cubic forms: No.\ 137.}
\DiaryIndexLine{0pt}{G) Cyclotomic numbers: No.\ 70.}
\DiaryIndexHeading{II. ALGEBRA.}
\DiaryIndexLine{0pt}{A) Existence of roots: Nos.\ 80, 141.}
\DiaryIndexLine{0pt}{B) Divisibility of polynomials: No.\ 69.}
\DiaryIndexLine{0pt}{C) Power sums of the roots: Nos.\ 6, 28.}
\DiaryIndexLine{0pt}{D) Transformation and algebraic solvability of general equations: Nos.\ 34, 35, 37, 41, 42, 43.}
\DiaryIndexLine{0pt}{E) Elimination: Nos.\ 36, 89.}
\DiaryIndexLine{0pt}{F) Indeterminate equation of the first degree: No.\ 27.}
\DiaryIndexLine{0pt}{G) Cyclotomy.}
\DiaryIndexLine{1.4em}{a) General solution. Construction of the polygons: Nos.\ 1, 38, 55, 65, 66, 74, 116.}
\DiaryIndexLine{1.4em}{b) Cubic and biquadratic resolvents: Nos.\ 39, 67, 128, 135.}
\DiaryIndexLine{1.4em}{c) Irreducibility and related matters: Nos.\ 3, 40, 71, 73, 136.}
\clearpage
\SourceLeaf{603}
\ArithmeticHead{574}{L}{SUBJECT INDEX TO THE DIARY.}
\DiaryIndexHeading{III. ANALYSIS.}
\DiaryIndexLine{0pt}{A) Continued fractions: Nos.\ 7, 58, 113.}
\DiaryIndexLine{0pt}{B) Interpolation and mechanical quadrature: Nos.\ 44, 48, 124.}
\DiaryIndexLine{0pt}{C) Differential calculus: No.\ 47.}
\DiaryIndexLine{0pt}{D) Integral calculus: Nos.\ 50, 52, 53, 54, 59.}
\DiaryIndexLine{0pt}{E) Infinite series.}
\DiaryIndexLine{1.4em}{a) \textsc{Lagrange}'s inversion theorem: Nos.\ 49, 86.}
\DiaryIndexLine{1.4em}{b) Recurrent series: Nos.\ 8, 10, 20.}
\DiaryIndexLine{1.4em}{c) Special series expansions: Nos.\ 24, 32, 33, 45, 46.}
\DiaryIndexLine{1.4em}{d) Summation of special series: Nos.\ 29, 87.}
\DiaryIndexLine{1.4em}{e) Trigonometric series: Nos.\ 87, 104.}
\DiaryIndexLine{1.4em}{f) Asymptotic expansions: Nos.\ 82, 83, 113.}
\DiaryIndexLine{0pt}{F) Lemniscatic integrals and functions: Nos.\ 50, 51, 60, 61, 62, 63, 91a, 91b, 92, 95, 98, 112, 146.}
\DiaryIndexLine{0pt}{G) Arithmetic-geometric mean: Nos.\ 98, 100, 101, 102, 106, 108, 109, 139, 140.}
\DiaryIndexLine{0pt}{H) General elliptic integrals and functions: Nos.\ 105, 106, 108, 110, 111.}
\DiaryIndexHeading{IV. GEOMETRY.}
\DiaryIndexLine{0pt}{A) \textsc{Pythagoras}'s theorem: No.\ 81.}
\DiaryIndexLine{0pt}{B) Foundations of geometry: Nos.\ 72, 99.}
\DiaryIndexLine{0pt}{C) Algebraic curves: No.\ 21.}
\DiaryIndexHeading{V. PROBABILITY THEORY.}
\DiaryIndexLine{0pt}{Nos.\ 88, 113.}
\DiaryIndexHeading{VI. MECHANICS.}
\DiaryIndexLine{0pt}{A) Composition of forces: No.\ 85.}
\DiaryIndexLine{0pt}{B) Attraction of a sphere and an ellipsoid: Nos.\ 90, 142, 143.}
\DiaryIndexLine{0pt}{C) Ballistic problem: No.\ 93.}
\DiaryIndexHeading{VII. ASTRONOMY.}
\DiaryIndexLine{0pt}{A) Parallax: No.\ 97.}
\DiaryIndexLine{0pt}{B) Computation of Easter: Nos.\ 107, 117.}
\DiaryIndexLine{0pt}{C) Planetary orbits: Nos.\ 119, 121, 122, 125, 126, 129.}
\DiaryIndexLine{0pt}{D) Cometary orbits: Nos.\ 94, 121, 127, 145.}
\DiaryIndexLine{0pt}{E) Lunar motion: No.\ 120.}
\ClosingRule
\endgroup

\clearpage
\SourceLeaf{604}
\NoSourceHead
\begin{center}\Large\bfseries ERRATA.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\medskip
S.\ 7. The heading should read: Preface. Mathematische Abhandlungen besonders aus dem Gebiete der Höheren Arithmetik und der Elliptischen Functionen by Dr.\ G.\ \textsc{Eisenstein}. Berlin 1847.

S.\ 110, lines 1, 2. The original manuscript of the letter from \textsc{Gauss} to \textsc{Drobisch} dated 14.\ August 1834 is in the \textsc{Gauss} Archive.

S.\ 148, in the formula for $s_4$ (last equation of art.\ [6.]) the denominator of the second fraction must read $1+20s^4-26s^8+20s^{12}+s^{16}$.

S.\ 150, equation (3) must read $AB=\dfrac{\pi}{4}$.

S.\ 171, line 9, the comma after \textls[120]{Scheda} is to be deleted.

»\quad »\,, lines 20, 21, in the parentheses one should read: for the thirteenth decimal digit 0 is followed by the further digits 73164.

S.\ 188, where the number [24] occurs twice, the first occurrence should read [23].

S.\ 192, last line, in place of $\left(\dfrac{1}{2}\right)^2$ one should read $\left(\dfrac{1}{2}\right)^3$.

S.\ 251, second footnote, in place of S.\ 247 one should read S.\ 249.

S.\ 254, equation (19), in place of $\left(\dfrac{1\mathbin{.}3}{2\mathbin{.}4}\right)^2k^2$ one should read $\left(\dfrac{1\mathbin{.}3}{2\mathbin{.}4}\right)^2k^4$.

S.\ 379, third footnote, in place of \emph{novo} one should read \emph{nova}.

S.\ 389, in the footnote, in place of $\dfrac{1}{2}\pi\left(k+\dfrac{1}{2}\right)$ one should read $\dfrac{1}{2}\pi\left(k+\dfrac{1}{4}\right)$.

S.\ 444, penultimate line of the text and

S.\ 445, first footnote, in place of 27.\ January one should read 24.\ January.

S.\ 509, fifth line of the remark on Nr.\ [49], in place of *) one should read **).

S.\ 535, line 11, a comma is to be placed after »$=0$«.
\ClosingRule

\clearpage
\SourceLeaf{605}
\NoSourceHead
\begin{center}\large\bfseries REMARKS ON THE FIRST PART\\OF THE TENTH VOLUME.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\medskip
The present first part of the tenth volume of \textsc{Gauss}'s Works contains first some shorter publications not previously printed in the Works, then a series of items from the posthumous papers and passages from letters in the various fields of pure mathematics, newly brought to light by a further examination of \textsc{Gauss}'s manuscripts, and finally a facsimile of the scientific \emph{diary} or \emph{notebook} and a printing of the text of this important document with detailed explanations. The items from the posthumous papers and passages from letters have been grouped, in accordance with the principles hitherto followed in the Works, according to whether they belong to \emph{arithmetic}, \emph{algebra}, \emph{analysis}, or \emph{geometry}; the following \emph{table of contents} is the best guide to the details. It need only be mentioned further that, in view of their connection with the items published here for the first time, certain notes already printed in whole or in part in the third and eighth volumes of the Works have been reproduced once again; these repetitions amount to about 20 pages in all. For ease of later verification, the locations of the originals of the items from the posthumous papers printed here were indicated by means of the system of designation currently used in the \textsc{Gauss} Archive. Concerning this system of designation, one may here — without wishing thereby to anticipate the detailed description of the posthumous papers to be given in a subsequent volume — make the following remarks.

The small notebooks that \textsc{Gauss} used from 1798 onward and initially designated as \emph{Schedae} bear the identifying letter A and are distinguished by the lowercase letters a, b, .\,.\,., n; thus we have the Schedae Aa, Ab, .\,.\,., An. The hardbound \textls[120]{working notebooks}, the first of which was begun in the year 1800, are designated by the identifying letter B and further by a, b, .\,.\,., h; the designations Ba, Bb, .\,.\,. thus formed are preceded by the numbers 15, 16, .\,.\,., which correspond to the older numbering of the items from the posthumous papers, as given in the \emph{Verzeichniss der Handschriften im Preussischen Staate}, I.\ \emph{Hannover}, 3.\ \emph{Göttingen}, 3.\ (Berlin 1894), S.\ 101—113, in the catalog of \textsc{Gauss}'s posthumous papers by \textsc{Wilhelm Meyer}. Besides the Schedae and working notebooks, the sources for the printed items from the posthumous papers include certain printed works that \textsc{Gauss} owned and on whose unprinted pages or interleaves he wrote scientific notes, notably the \textsc{Leiste} (see above, S.\ 78, footnote), and also a series of loose slips bearing the identifying letters E or F, according as their contents concern number theory or analysis.

The passages from letters reproduced here were, insofar as the originals were accessible to us, printed from them or compared with them. For the items from the posthumous papers and the letters, the spelling of the
\clearpage
\SourceLeaf{606}
\ArithmeticHead{577}{R}{REMARKS ON THE FIRST PART OF THE TENTH VOLUME.}
\fancyhead[C]{\scriptsize REMARKS ON THE FIRST PART OF THE TENTH VOLUME.}
\noindent source was retained unchanged, whereas for everything supplied by the editors the newer standard German orthography was used throughout. As in the earlier volumes, the editors' insertions in \textsc{Gauss}'s text are enclosed in square brackets [\,], and printings of passages from letters and of communications, when these are not by \textsc{Gauss}, in braces $\bigl\{\bigr\}$.

The selection of the \textls[120]{arithmetical} items from the posthumous papers printed in this volume\linebreak was made in consultation with P.\ \textsc{Bachmann}, who also wrote the explanations for many of these items. The \textls[120]{geometrical} items were edited and explained by P.\ \textsc{Stäckel}. The editing of the remaining parts of this volume, as well as the general editorship, was in the hands of L.\ \textsc{Schlesinger}, who was assisted in this by P.\ \textsc{Stäckel} and the undersigned. In addition to those already named, M.\ \textsc{Brendel}, R.\ \textsc{Dedekind} †, L.\ \textsc{Fejér}, R.\ \textsc{Fricke}, A.\ \textsc{Galle}, S.\ \textsc{Gundelfinger} †, J.\ \textsc{Horn}, E.\ \textsc{Landau}, A.\ \textsc{Loewy}, O.\ \textsc{Perron}, and K.\ \textsc{Schwering} contributed to the explanation of individual parts of the posthumous papers and of diary entries, as indicated at the relevant places.

The explanations inserted in the text to accompany the printed items are further supplemented by the \emph{essays on Gauss's scientific activity in the individual fields of mathematics}. These essays are to be printed, insofar as they relate to pure mathematics, in the second treatise of the present tenth volume and, insofar as they concern physics, astronomy, and geodesy, in the eleventh volume together with the as yet unpublished items from the posthumous papers relating to those fields. Before they are printed in the Works, they will be submitted to the judgment of fellow specialists in the collection edited by \textsc{Brendel}, \textsc{Schlesinger}, and me: \emph{Materialien für eine wissenschaftliche Biographie von Gauss}.
\begin{flushright}\textsc{F. Klein.}\end{flushright}
\ClosingRule

\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{607}
\NoSourceHead
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\begin{center}\Large\bfseries\textls[120]{CONTENTS.}\end{center}
\begin{center}\large\bfseries GAUSS'S WORKS VOLUME X{\normalsize 1}.\\SUPPLEMENTS TO PURE MATHEMATICS.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\begin{center}\bfseries SHORTER PUBLICATIONS.\end{center}
\ContentsRow{0pt}{On cyclotomy}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{3}
\ContentsRow{1.4em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{4}
\ContentsRow{0pt}{Preface to the \emph{Lehrbuch der Astronomie} by \textsc{Joseph Piazzi}, translated by J.\ H.\ \textsc{Westphal}}{.\,.}{—}{5}
\ContentsRow{0pt}{A calculating machine invented in Germany}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{6}
\ContentsRow{1.4em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{6}
\ContentsRow{0pt}{Preface to the \emph{Mathematischen Abhandlungen} by G.\ \textsc{Eisenstein}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{7}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ARITHMETIC.\end{center}
\noindent\emph{Posthumous papers and correspondence.}\par
\ContentsRow{.5em}{Some asymptotic laws of number theory}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{11}
\ContentsRow{1.9em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{16}
\ContentsRow{.5em}{On the genesis of the Disquisitiones arithmeticae. \textsc{Gauss} to v.\ \textsc{Zimmermann} 1797 March 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{19}
\ContentsRow{1.9em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{21}
\par\medskip\noindent\textls[120]{On the theory of power residues.}\par
\noindent\hspace*{.5em}\textls[120]{Quadratic residues.}\par
\ContentsRow{1em}{I.\quad On some sums}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{22}
\ContentsRow{1.9em}{\textsc{Gauss} to \textsc{Olbers}, 1805 September 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{24}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{25}
\ContentsRow{1em}{II.\quad Determination of the decident in the theory of quadratic residues}{.\,.\,.\,.\,.\,.}{—}{26}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{27}
\ContentsRow{1em}{II.\quad Fifth proof of the fundamental theorem for quadratic residues}{.\,.\,.\,.\,.\,.\,.}{—}{28}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{32}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{608}
\ArithmeticHead{579}{R}{CONTENTS.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{1em}{IV.\quad Third proof of the fundamental theorem for quadratic residues in a new guise}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{33}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{36}
\noindent\hspace*{.5em}\textls[120]{Cubic and biquadratic residues.}\par
\ContentsRow{1em}{V.\quad Two theorems on cubic and biquadratic residues}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{37}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{37}
\ContentsRow{1em}{VI.\quad On the theory of complex integers}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{38}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{50}
\ContentsRow{1em}{VII.\quad Proof of a theorem from higher arithmetic belonging to the theory of biquadratic residues}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{51}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,\raisebox{.25em}{.}\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{52}
\ContentsRow{1em}{VIII.\quad On the reciprocity law for quadratic and biquadratic residues}{.\,.\,.\,.\,.}{—}{53}
\ContentsRow{3.3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{54, 55}
\ContentsRow{1em}{IX.\quad Main points of the proof for biquadratic residues}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{56}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{57}
\ContentsRow{1em}{X.\quad On the theory of biquadratic residues}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{58}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{64}
\ContentsRow{1em}{XI.\quad Proof of the reciprocity theorem for biquadratic residues, based on cyclotomy}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{65}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{69}
\noindent\hangindent=1.9em\hspace*{1em}XII.\quad On the history of the theory of cubic and biquadratic residues.\par
\ContentsRow{3.3em}{\textsc{Gauss} to \textsc{Sophie Germain}, 1807 April 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{70}
\ContentsRow{3.3em}{\textsc{Gauss} to \textsc{Olbers}, 1807 July 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{74}
\ContentsRow{3.3em}{\textsc{Gauss} to \textsc{Olbers}, 1816 March 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{75}
\ContentsRow{3.3em}{\textsc{Gauss} to \textsc{Bessel}, 1816 December 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\ContentsRow{3.3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\par\medskip\noindent\textls[120]{On the theory of forms.}\par
\ContentsRow{1em}{I.\quad On polygonal numbers}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{78}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{79}
\ContentsRow{1em}{II.\quad On the number of representations of a prime number as a sum of three squares}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{80}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{83}
\ContentsRow{1em}{III.\quad On ternary quadratic forms}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{86}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{90}
\ContentsRow{1em}{IV.\quad On the determination of the class number}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{91}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{91}
\ContentsRow{1em}{V.\quad On the theory of forms}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{92}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{95}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ALGEBRA.\end{center}
\noindent\emph{Correspondence.}\par
\noindent\hspace*{.5em}\textls[120]{On the fundamental theorem of algebra.}\par
\ContentsRow{2em}{1.\ \textsc{Pfaff} to \textsc{Gauss}, 1799 May 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{99}
\Needspace{4\baselineskip}
\ContentsRow{2em}{2.\ \textsc{Pfaff} to \textsc{Gauss}, 1799 July 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{101}
\begin{flushright}73\textsuperscript{*}\end{flushright}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{609}
\ArithmeticHead{580}{L}{CONTENTS.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{2em}{3.\ \textsc{Gauss} to \textsc{Drobisch}, 1834 August 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{106}
\ContentsRow{2em}{4.\ \textsc{Gauss} to \textsc{Schumacher}, 1840 June 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{108}
\ContentsRow{2em}{5.\ \textsc{Gauss} to \textsc{Möbius}, 1849 August 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{109}
\ContentsRow{2em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{109}
\par\medskip\noindent\emph{Posthumous papers and correspondence.}\par
\noindent\hspace*{.5em}\textls[120]{On the cyclotomic equation.}\par
\ContentsRow{1em}{I.\quad On the periods of $\dfrac{p-1}{3}$ and $\dfrac{p-1}{4}$ terms}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{111}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{113}
\ContentsRow{1em}{II.\quad The golden theorem}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{114}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{115}
\ContentsRow{1em}{III.\quad The irreducibility of the cyclotomic equation}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{116}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{119}
\ContentsRow{1em}{IV.\quad On the regular heptadecagon}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{120}
\ContentsRow{3em}{1.\ \textsc{Pfaff} to \textsc{Gauss}, 1802 March 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{120}
\ContentsRow{3em}{2.\ \textsc{Gauss} to \textsc{Gerling}, 1819 January 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{121}
\par\medskip\noindent\hspace*{.5em}\textls[120]{General topics in the theory of equations.}\par
\ContentsRow{1em}{V.\quad The relations between the coefficients of the equation and the power sums of its roots}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{127}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{128}
\ContentsRow{1em}{VI.\quad Algebraic theorem}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\ContentsRow{3em}{1.\ Posthumous papers}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\ContentsRow{3em}{2.\ \textsc{Gauss} to \textsc{Schumacher}, 1833 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{130}
\ContentsRow{3em}{3.\ \textsc{Gauss} to \textsc{Schumacher}, 1836 June 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{131}
\ContentsRow{3em}{4.\ \textsc{Gauss} to \textsc{Schumacher}, 1836 June 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{132}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{133}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ANALYSIS.\end{center}
\ContentsRow{0pt}{Supplementary remark on the treatise printed on S.\ 36—64 of the VIII.\ volume: \emph{De integratione etc.}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{137}
\par\medskip\noindent\emph{Posthumous papers and correspondence.}\par
\ContentsRow{.5em}{Mathematical Exercises}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{138}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{143}
\par\medskip\noindent\hspace*{.5em}\textls[120]{Alteste investigations on lemniscatic functions.}\par
\ContentsRow{1em}{I.\quad Series expansions and addition theorems}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{145}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{149}
\ContentsRow{1em}{II.\quad Double periodicity, product representation and series expansions of the numerator and denominator}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{152}
\ContentsRow{1em}{III.\quad Division of the lemniscate}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{160}
\ContentsRow{3em}{Remarks on sections II and III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{164}
\ContentsRow{1em}{IV.\quad Miscellaneous formulas for the theory of lemniscatic functions}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{167}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{170}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{610}
\ArithmeticHead{581}{R}{CONTENTS.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\noindent\textls[120]{On the theory of the arithmetic-geometric mean.}\par
\ContentsRow{1em}{I.\quad A specimen of the arithmetic-geometric mean term, if one may use the name}{.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{172}
\ContentsRow{1em}{II.\quad Series expansions and relations to the perimeter of the ellipse}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{177}
\ContentsRow{1em}{III.\quad Differential and functional equations}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{181}
\ContentsRow{1em}{IV.\quad Investigation of the functions that arise from the expansion of arithmetic-geometric means}{}{—}{184}
\ContentsRow{1em}{V.\quad Theory of the lemniscatic sine taken in the most general sense}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{194}
\ContentsRow{1em}{VI.\quad Differentiation of arithmetic-geometric means}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{207}
\ContentsRow{1em}{VII.\quad Algorithms pertaining to arithmetic-geometric means}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{209}
\ContentsRow{1em}{VIII.\quad The bilinear algorithm}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{213}
\ContentsRow{1em}{IX.\quad The relation between the infinitely many values of the\linebreak arithmetic-geometric mean. Direct application of the theory to the elliptic transcendents and to the rectification of the ellipse}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{217}
\par\medskip\noindent\hspace*{1em}\emph{Correspondence:}\par
\ContentsRow{2em}{1.\ \textsc{Pfaff} to \textsc{Gauss}, 1799 November 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{232}
\ContentsRow{2em}{2.\ \textsc{Pfaff} to \textsc{Gauss}, 1800 December 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{234}
\ContentsRow{3em}{Appendix to 2: from \textsc{Schumacher}'s \emph{Gaussiana}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{236}
\ContentsRow{2em}{3.\ \textsc{Gauss} to \textsc{Bessel}, 1805 September 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{237}
\ContentsRow{2em}{4.\ \textsc{Schumacher} to \textsc{Gauss}, 1808 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{242}
\ContentsRow{2em}{5.\ \textsc{Gauss} to \textsc{Schumacher}, 1808 September 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{243}
\ContentsRow{2em}{6.\ \textsc{Schumacher} to \textsc{Gauss}, 1816 April 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{245}
\ContentsRow{2em}{7.\ \textsc{Gauss} to \textsc{Schumacher}, 1816 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{247}
\ContentsRow{2em}{8.\ \textsc{Gauss} to \textsc{Bessel}, 1828 March 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{248}
\ContentsRow{3em}{Appendix to 8: a.\ \textsc{Pfaff} to \textsc{Gauss}, 1824 October 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{249}
\ContentsRow{5em}{b.\ \textsc{Gauss} to \textsc{Pfaff}, 1825 March 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{250}
\noindent\hspace*{1em}Remarks.\par
\ContentsRow{2em}{Outline of the theory of the arithmetic-geometric mean}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{251}
\ContentsRow{2em}{Explanatory notes on I}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{257}
\ContentsRow{2em}{Explanatory notes on II}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{261}
\ContentsRow{2em}{Explanatory notes on III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{266}
\ContentsRow{2em}{Explanatory notes on IV}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{268}
\ContentsRow{2em}{Explanatory notes on V}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{274}
\ContentsRow{2em}{Explanatory notes on VI and VII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{278}
\ContentsRow{2em}{Explanatory notes on VIII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{279}
\ContentsRow{2em}{Explanatory notes on IX}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{280}
\ContentsRow{2em}{Explanatory notes on the correspondence}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{283}
\par\medskip\noindent\textls[120]{Pertaining to the theory of transcendental functions.}\par
\ContentsRow{1em}{I.\quad Expansions and transformations of the infinite series and products}{.\,.\,.\,.\,.\,.}{—}{287}
\ContentsRow{1em}{II.\quad Solution of the inversion problem for the elliptic integral of the first kind}{.\,.\,.\,.\,.\,.\,.}{—}{308}
\ContentsRow{1em}{III.\quad Mapping, similar in the smallest parts, of the area of an ellipse onto the area of a circle}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{311}
\noindent\hspace*{1em}Remarks.\par
\ContentsRow{2em}{Explanatory notes on I and II}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{320}
\ContentsRow{2em}{Explanatory notes on III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{323}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{611}
\ArithmeticHead{582}{L}{CONTENTS.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\noindent\textls[120]{On the theory of the infinite series} $F(\alpha,\beta,\gamma,x)$.\par
\ContentsRow{1em}{I.\quad Expansions into continued fractions}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{326}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{330}
\ContentsRow{1em}{II.\quad General considerations on the series $F(\alpha,\beta,\gamma,x)$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{332}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{337}
\ContentsRow{1em}{III.\quad Some observations on the infinite series $1+\dfrac{\alpha\mathord{.}\beta}{1\mathord{.}\gamma}\,x+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{338}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{353}
\ContentsRow{1em}{IV.\quad Addenda to art.\ 6.\ of the treatise of 1812}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{355}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{359}
\par\medskip\noindent\hspace*{1em}\emph{Correspondence:}\par
\ContentsRow{2em}{1.\ \textsc{Gauss} to \textsc{Bessel}, 1810 October 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{360}
\ContentsRow{2em}{2.\ \textsc{Gauss} to \textsc{Olbers}, 1811 October 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{361}
\ContentsRow{2em}{3.\ \textsc{Gauss} to \textsc{Bessel}, 1811 November 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{362}
\ContentsRow{2em}{4.\ \textsc{Gauss} to \textsc{Bessel}, 1811 December 18}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{365}
\ContentsRow{2em}{5.\ \textsc{Gauss} to \textsc{Laplace}, 1812 January 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{371}
\ContentsRow{2em}{6.\ \textsc{Gauss} to \textsc{Bessel}, 1812 May 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{374}
\ContentsRow{2em}{7.\ \textsc{Gauss} to \textsc{Laplace}, 1812 November 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{378}
\ContentsRow{2em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{379}
\par\medskip\noindent\textls[120]{On the theory of series.}\par
\noindent\hspace*{1em}I.\quad A new method by which the sum of the divergent series\par
\[1-1+2-6+24-\text{etc.}=0{,}5963\,\mathord{.}\,\mathord{.}\,\mathord{.}\]
\ContentsRow{2em}{can be found}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{382}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{385}
\ContentsRow{1em}{II.\quad Basic concepts of the theory of series}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{390}
\ContentsRow{3em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{395}
\ContentsRow{1em}{III.\quad Questions on the metaphysics of mathematics}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{396}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{397}
\ContentsRow{1em}{IV.\quad Representation of discontinuous functions}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{398}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{399}
\ContentsRow{1em}{V.\quad Convergence of the series into which the periodic functions of a variable quantity are expanded}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{400}
\ContentsRow{1em}{VI.\quad Determination of the convergence of the series into which the periodic functions of a variable quantity are expanded}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{407}
\ContentsRow{1em}{VII.\quad On the convergence of the expansion of the equation of the center}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{420}
\par\medskip\noindent\hspace*{1em}\emph{Correspondence:}\par
\ContentsRow{2em}{1.\ \textsc{Gauss} to \textsc{F. Hindenburg}, 1799 October 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{429}
\ContentsRow{2em}{2.\ \textsc{Gauss} to \textsc{Schumacher}, 1849 December 4}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{431}
\ContentsRow{2em}{3.\ \textsc{Gauss} to \textsc{Schumacher}, 1849 December 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{431}
\ContentsRow{2em}{4.\ \textsc{Gauss} to \textsc{Schumacher}, 1850 February 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{433}
\ContentsRow{2em}{5.\ \textsc{Gauss} to \textsc{Schumacher}, 1850 September 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{434}
\ContentsRow{2em}{6.\ \textsc{Gauss} to \textsc{H. G. Grassmann}, 1844 December 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{436}
\par\smallskip\noindent\hspace*{1em}Remarks on Sections V, VI, VII and on the correspondence.\par
\ContentsRow{2em}{Sections V and VI}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{437}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{612}
\ArithmeticHead{583}{R}{CONTENTS.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{2em}{Explanatory notes on Section VII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{438}
\ContentsRow{2em}{Explanatory notes on the correspondence. Historical notes on Sections V, VI, VII}{.\,.}{—}{442}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}GEOMETRY.\end{center}
\noindent\emph{Posthumous papers.}\par
\ContentsRow{1em}{Approaches to transcendental trigonometry}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{451}
\ContentsRow{2em}{Remarks}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{453}
\ContentsRow{1em}{On spherical trigonometry (from \textsc{Wittstein}'s \emph{Lehrbuch der Elementar-Mathematik}, 1862)}{}{—}{457}
\ContentsRow{2em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{458}
\par\medskip\noindent\emph{Correspondence:}\par
\ContentsRow{1em}{1.\ \textsc{Schumacher} to \textsc{Gauss}, 1836 March 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{459}
\ContentsRow{1em}{2.\ \textsc{Gauss} to \textsc{Schumacher}, 1836 March 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{461}
\ContentsRow{1em}{3.\ \textsc{Schumacher} to \textsc{Gauss}, 1836 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{462}
\ContentsRow{1em}{4.\ \textsc{Schumacher} to \textsc{Gauss}, 1836 April 7}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{462}
\ContentsRow{1em}{5.\ \textsc{Gauss} to \textsc{Schumacher}, 1836 April 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{464}
\ContentsRow{1em}{6.\ \textsc{Schumacher} to \textsc{Gauss}, 1836 April 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{466}
\ContentsRow{1em}{7.\ \textsc{Gauss} to \textsc{Schumacher}, 1836. April 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{467}
\ContentsRow{1em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{468}
\par\medskip\noindent\textls[120]{Manifolds of} $n$ \textls[120]{dimensions.}\par
\noindent\hspace*{1em}I.\quad On the determination of the least value of the measure of constraint.\par
\ContentsRow{2em}{(From the \emph{doctoral dissertation} by A. Ritter, Göttingen 1853, S.\ 20—23)}{.\,.\,.\,.\,.}{—}{469}
\noindent\hangindent=2em\hspace*{1em}II.\quad Determination of the least value of the sum $x_1^2+x_2^2+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}+x_n^2=R^2$ for $m$ given inequalities $u\geqq0$.\par
\ContentsRow{2em}{(From \textsc{Gauss}'s lecture \emph{Über die Methode der kleinsten Quadrate}, Wintersem.\ 1850/51)}{}{—}{473}
\ContentsRow{3em}{Remark}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{481}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\begin{minipage}[c]{.78\linewidth}\centering FACSIMILE OF THE DIARY (NOTEBOOK) OF C. F. GAUSS,\par 1796 MAR. 30—1814 JUL. 9.\end{minipage}\(\left.\vphantom{\begin{array}{c}1\\2\\3\end{array}}\right\}\)\begin{minipage}[c]{.14\linewidth}inter-\\leaved.\end{minipage}\end{center}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}PRINTING OF THE DIARY (NOTEBOOK) WITH EXPLANATORY NOTES.\end{center}
\ContentsRow{0pt}{\emph{Preliminary remarks on the first printing of the diary}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{485}
\ContentsRow{0pt}{\emph{Preliminary remark on the printing of the diary that follows here}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{487}
\par\medskip
\ContentsRow{0pt}{1.\quad Division of the circle into seventeen parts, 1796 March 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{488}
\ContentsRow{0pt}{2.\quad On the first proof of the reciprocity law for quadratic residues, 1796 April 8}{.\,.\,.}{—}{489}
\ContentsRow{0pt}{3.\quad On the division of the circle, 1796 April 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{489}
\ContentsRow{0pt}{4.\quad General quadratic residue character, 1796 April 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{489}
\ContentsRow{0pt}{5.\quad \textsc{Goldbach}'s theorem, 1796 May 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{490}
\ContentsRow{0pt}{6.\quad Power sums of the roots of an equation, 1796 May 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{490}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{613}
\ArithmeticHead{584}{L}{CONTENTS.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{7.\quad Continued fractions, 1796 May 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{490}
\ContentsRow{0pt}{8.\quad Recurrent series, 1796 May 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{493}
\ContentsRow{0pt}{9.\quad Asymptotic laws of number theory, 1796 May 31}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{493}
\ContentsRow{0pt}{10.\quad Recurrent series, 1796 June 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{494}
\ContentsRow{0pt}{11, 12.\quad Divisors and periods of numbers, 1796 June 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{494}
\ContentsRow{0pt}{13, 14.\quad Asymptotic laws of number theory, 1796 June 19, 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{495}
\ContentsRow{0pt}{15.\quad Binary quadratic forms, 1796 June 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{496}
\ContentsRow{0pt}{16.\quad Second proof of the reciprocity theorem for quadratic residues, 1796 June 27}{.\,.\,.\,.\,.}{—}{496}
\ContentsRow{0pt}{17, 18.\quad Ternary quadratic forms, 1796 July 3, 10}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{496,497}
\ContentsRow{0pt}{19.\quad Binary quadratic forms, 1796 July}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{497}
\ContentsRow{0pt}{20.\quad Recurrent series, 1796 July 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{21.\quad Algebraic curves, 1796 July 31}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{22.\quad Binomial congruences, 1796 August 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{23.\quad On the 3.\ and 4.\ proofs of the reciprocity theorem for quadratic residues, 1796 August 13}{.}{—}{499}
\ContentsRow{0pt}{24.\quad Complex quantities, 1796 August 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{25.\quad Number-theoretic material (perhaps belonging to No.\ 23), 1796 August 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{26.\quad Congruences, 1796 August 18}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{27.\quad Indeterminate equation of the first degree, 1796 August 19}{.\,.\,.\,.\,.\,.\,.\,\hspace{.55em}.\,.\,.\,.\,.}{—}{500}
\ContentsRow{0pt}{28.\quad Power sums of the roots, 1796 August 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{500}
\ContentsRow{0pt}{29.\quad Sine or\ cosine of higher order, 1796 August 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{501}
\ContentsRow{0pt}{30.\quad On the 3.\ and 4.\ proofs of the reciprocity theorem for quadratic residues, 1796 September 2}{.}{—}{501}
\ContentsRow{0pt}{31.\quad Asymptotic law of number theory, 1796 September 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{502}
\ContentsRow{0pt}{32, 33.\quad Inversion of integrals, 1796 September 9 and 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{502}
\ContentsRow{0pt}{34.\quad \textsc{Tschirnhausen} transformation, 1796 September 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{35.\quad Transformation of functions of the roots of an equation. 1796 September 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{36.\quad Elimination, 1796 September 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{37.\quad \textsc{Lagrange} resolvent, 1796 September 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{38.\quad Roots of unity, 1796 September 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{505}
\ContentsRow{0pt}{39.\quad Cubic resolvent of the cyclotomic equation, 1796 October 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{505}
\ContentsRow{0pt}{40.\quad Irreducibility of the cyclotomic equation for prime degree, 1796 October 9}{.\,.\,.\,.\,.\,.\,.}{—}{507}
\ContentsRow{0pt}{41.—43.\quad On algebraic equations, 1796 October 16, 18, 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{507}
\ContentsRow{0pt}{44.\quad Interpolation formula, 1796 November 25}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{45.\quad A power series, 1796 November 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{46.\quad Trigonometric formulas, 1796 December}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{47.\quad General differentiation, 1796 December 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{48.\quad Quadrature of parabolic curves, 1796 December 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{49.\quad \textsc{Lagrange}'s inversion theorem proved, 1796 December 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{50.\quad Integral formulas, 1797 January 7}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{51.\quad Lemniscatic functions begun, 1797 January 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{510}
\ContentsRow{0pt}{52.—54.\quad Integral calculus, 1797 January 10, 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{510,511}
\ContentsRow{0pt}{55.\quad Construction of regular polygons, 1797 January 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{511}
\ContentsRow{0pt}{56.\quad Residue characters of $-1$, $\pm2$, 1797 February 4}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{512}
\ContentsRow{0pt}{57.\quad Ternary quadratic forms, 1797 February 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{512}
\ContentsRow{0pt}{58.\quad Continued fraction; power series whose exponents form an arithmetic progression of the second order, 1797 February 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{513}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{614}
\ArithmeticHead{585}{R}{CONTENTS.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{59.\quad Integral calculus, 1797 March 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{514}
\ContentsRow{0pt}{60.\quad Division of the lemniscate, 1797 March 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{515}
\ContentsRow{0pt}{61.\quad A power series from the theory of lemniscatic functions, 1797 March}{.\,.\,.\,.\,.}{—}{515}
\ContentsRow{0pt}{62.\quad Division of the lemniscate into five equal parts, 1797 March 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{517}
\ContentsRow{0pt}{63.\quad On lemniscatic functions, 1797 March 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{517}
\ContentsRow{0pt}{64.\quad General residue characters, 1797 June 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{65.\quad On the theory of regular polygons, 1797 June 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{66.\quad Algebraic solution of the cyclotomic equation, 1797 July}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{67.\quad Cf.\ No.\ 39, 1797 July 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{68.\quad Binomial congruence, 1797 July 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{69.\quad Divisibility of polynomials, 1797 July 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{70.\quad Cyclotomic numbers, 1797 July}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{520}
\ContentsRow{0pt}{71.\quad Cf.\ No.\ 73, 1797 July 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{72.\quad Possibility of the plane proved, 1797 July 28}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{73.\quad Roots of unity of composite degree, 1797 August 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{74.\quad Periods of roots of unity, 1797 August}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{522}
\ContentsRow{0pt}{75.—79.\quad On congruences, 1797 August 26, 30, 31, September 4, 9}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{522,523}
\ContentsRow{0pt}{80.\quad First proof of the existence of roots, 1797 October}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{523}
\ContentsRow{0pt}{81.\quad Proof of the \textsc{Pythagore}an theorem, 1797 October 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{524}
\ContentsRow{0pt}{82, 83.\quad Asymptotic series expansions, 1797 October 16, 1798 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{525}
\ContentsRow{0pt}{84.\quad Classes of binary quadratic forms, 1798 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{526}
\ContentsRow{0pt}{85.\quad Composition of forces, 1798 May}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{529}
\ContentsRow{0pt}{86.\quad Generalization of \textsc{Lagrange}'s inversion theorem, 1798 May}{.\,.\,.\,.\,.\,.\,.\,.}{—}{530}
\ContentsRow{0pt}{87.\quad A particular series and on general trigonometric series, 1798 June}{.\,.\,.\,.}{—}{530}
\ContentsRow{0pt}{88.\quad Probability theory, 1798 June 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{89.\quad Elimination, 1798 June}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{90.\quad Attraction of the sphere, 1798 June or July}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{91a, b.\quad Lemniscatic functions, 1798 July}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{534}
\ContentsRow{0pt}{92.\quad New results on the lemniscate, 1798 July}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{535}
\ContentsRow{0pt}{93.\quad The ballistic problem, 1798 July}{.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{94.\quad Theory of comets, 1798 July}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{95.\quad A new field of analysis, 1798 October}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{96.\quad Higher forms, 1799 February 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{539}
\ContentsRow{0pt}{97.\quad Parallax, 1799 April 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{539}
\ContentsRow{0pt}{98.\quad Numerical agreement between $M(\sqrt{2},1)$ and $\dfrac{\pi}{\varpi}$, 1799 May 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{542}
\ContentsRow{0pt}{99.\quad Foundations of geometry, 1799 September}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{543}
\ContentsRow{0pt}{100.\quad New results on the AGM, 1799 November}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{544}
\ContentsRow{0pt}{101, 102.\quad Integral properties of the AGM, 1799 December 14, 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{544}
\ContentsRow{0pt}{103.\quad Ternary forms, 1800 February 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{545}
\ContentsRow{0pt}{104.\quad Convergence of a trigonometric series, 1800 April 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{545}
\ContentsRow{0pt}{105.\quad Multivaluedness of the elliptic integral, 1800 May 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{546}
\ContentsRow{0pt}{106.\quad Significant addition to this theory, 1800 May 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{547}
\ContentsRow{0pt}{107.\quad Formula for Easter, 1800 May 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{547}
\Needspace{4\baselineskip}
\ContentsRow{0pt}{108.\quad The lemniscatic sine taken in the most general sense, 1800 end of May to June 2, 3}{.\,.\,.\,.}{—}{548}
\par\noindent X{\small 1}.\hfill 74\par
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{615}
\ArithmeticHead{586}{L}{CONTENTS.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{109.\quad Multivaluedness of the arithmetic-geometric mean, 1800 June 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Page}{550}
\ContentsRow{0pt}{110.\quad Application to the elliptic transcendents, 1800 June 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{111.\quad Rectification of the ellipse, 1800 June 10}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{112.\quad Numerical calculation of exponential quantities, 1800 June 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{113.\quad A problem in probability theory, 1800 October 25}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{552}
\ContentsRow{0pt}{114, 115.\quad Determination of the class number of binary quadratic forms, 1800 November 30, December 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{556}
\ContentsRow{0pt}{116.\quad Inevitability of auxiliary equations in the division of the circle, 1801 April 6}{.\,.\,.\,.\,.}{—}{556}
\ContentsRow{0pt}{117.\quad Formula for the Jewish Passover, 1801 April 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{560}
\ContentsRow{0pt}{118.\quad On the fifth proof of the reciprocity theorem for quadratic residues, 1801 mid-May}{.\,.}{—}{560}
\ContentsRow{0pt}{119.\quad Orbit determination for celestial bodies, 1801 mid-September}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{561}
\ContentsRow{0pt}{120.\quad Motion of the Moon, 1801 August}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{562}
\ContentsRow{0pt}{121.\quad New developments in theoretical astronomy, 1801 October}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{122.\quad Astronomical activity during the years 1802, 1803, 1804}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{123.\quad Fifth proof of the reciprocity theorem for quadratic residues, 1805 August 30}{.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{124.\quad On interpolation, 1805 November}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{564}
\ContentsRow{0pt}{125, 126, 127.\quad Orbit determination for celestial bodies, 1806 January to May}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{564,565}
\ContentsRow{0pt}{128.\quad Biquadratic resolvent of the cyclotomic equation, 1806 April to May}{.\,.\,.\,.\,.\,.}{—}{565}
\ContentsRow{0pt}{129.\quad Orbit determination for a planet from four geocentric positions, 1807 January 21}{.\,.\,.\,.}{—}{565}
\ContentsRow{0pt}{130—133.\quad Biquadratic and cubic residues, 1807 February 15, 17, 22, 24}{.\,.\,.\,.\,.\,.\,.\,.}{—}{565,566}
\ContentsRow{0pt}{134.\quad Sixth proof of the reciprocity theorem for quadratic residues, 1807 May 6}{.\,.\,.\,.\,.}{—}{566}
\ContentsRow{0pt}{135.\quad The cubic resolvent of the cyclotomic equation, 1808 May 10}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{567}
\ContentsRow{0pt}{136.\quad Irreducibility of the cyclotomic equation for a composite degree, 1808 June 12}{}{—}{567}
\ContentsRow{0pt}{137.\quad Cubic forms, 1808 December 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{568}
\ContentsRow{0pt}{138.\quad Cubic residues, 1809 January 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{568}
\ContentsRow{0pt}{139.\quad Series for the arithmetic-geometric mean, 1809 June 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{140.\quad Quintisection of the arithmetic-geometric mean, 1809 June 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{141.\quad On the second proof of the existence of roots, 1812 February 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{142, 143.\quad Attraction of elliptic spheroids, 1812 September 26, October 15}{.\,.\,.\,.\,.\,.\,.\,.}{—}{570}
\ContentsRow{0pt}{144, 145.\quad Biquadratic residues; cometary orbits, 1813 October 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{571}
\ContentsRow{0pt}{146.\quad Connection between biquadratic residues and lemniscatic functions, 1814 July 9}{.\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{571}
\ContentsRow{0pt}{\emph{Concluding remark}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{572}
\ContentsRow{0pt}{\emph{Subject index to the diary}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{573}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\ContentsRow{0pt}{\emph{Corrections}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{575}
\ContentsRow{0pt}{\emph{Remarks on the first part of the tenth volume}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{576}
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
\par\bigskip\begin{center}\small Göttingen, printed by the Dieterich Univ. Printing House (W. Fr. Kaestner).\end{center}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\clearpage\SourceLeaf{617}\NoSourceHead
\begingroup
\GaussNewcommand{\BandRow}[3]{\par\noindent\hangindent=6em\hangafter=1\makebox[3em][l]{#1}\makebox[2em][r]{#2}\hspace{1em}#3\par}
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.6pt}%
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\begin{center}
{\LARGE\bfseries C. F. \textls[100]{GAUSS WERKE}}\par\smallskip
PUBLISHED BY THE ROYAL SOCIETY OF SCIENCES\\
IN GÖTTINGEN.\par\medskip
{\small ON COMMISSION WITH B. G. TEUBNER IN LEIPZIG.}\par\medskip
\rule{.17\linewidth}{.4pt}\par\medskip
{\large A.\quad EDITION ON PRINTING PAPER.}
\end{center}
{\fontsize{9}{10.5}\selectfont
\BandRow{Volume}{I.}{DISQUISITIONES ARITHMETICAE.\enskip Second printing 1870.\enskip Price Mk \SourceUncertain{20}{26} —}
\BandRow{}{II.}{HIGHER ARITHMETIC.\enskip Second printing.\enskip 1876.\enskip Price Mk 20.—.}
\BandRow{}{}{Supplements to the first printing of the second volume.\enskip 1876.\enskip Price Mk. 2.—}
\BandRow{}{III.}{ANALYSIS.\enskip Second printing.\enskip 1876.\enskip Price Mk. 20.—.}
\BandRow{}{IV.}{CALCULUS OF PROBABILITIES AND GEOMETRY.\enskip Second printing 1880 Price Mk. 25.—.}
\BandRow{}{V.}{MATHEMATICAL PHYSICS.\enskip Second printing.\enskip 1877.\enskip Price Mk 25 —.}
\BandRow{}{VI.}{ASTRONOMICAL TREATISES AND ESSAYS \SourceUncertain{1874}{1871}.\enskip Price Mk. 33 —.}
\BandRow{}{VII.}{THEORIA MOTUS AND POSTHUMOUS PAPERS ON THEORETICAL ASTRONOMY\enskip Parabolic motion, perturbations of Ceres and of Pallas, theory of the Moon\SourceUncertain{)}{'}\enskip 1906 Price Mk. 30.—.}
\BandRow{}{VIII}{ARITHMETIC, ANALYSIS, CALCULUS OF PROBABILITIES, GEOMETRY (Supplements to Volumes I—IV.)\enskip 1900.\enskip Price Mk. \SourceUncertain{24}{21}.—.}
\BandRow{}{IX.}{GEODESY.\enskip (Continuation of Volume IV.)\enskip 1903.\enskip Price Mk. 26.—.}
\BandRow{}{X.}{Part 1.\enskip POSTHUMOUS PAPERS AND CORRESPONDENCE ON PURE MATHEMATICS. (Supplements to Bd. I—IV and VIII.\enskip DIARY.\enskip 1917.\enskip Price Mk. 38.—.}
\BandRow{}{X.}{Part 2.\enskip ESSAYS ON GAUSS'S SCIENTIFIC WORK IN THE FIELDS OF PURE MATHEMATICS.\enskip In the press.}
\BandRow{}{XI}{Part 1.\enskip POSTHUMOUS PAPERS AND CORRESPONDENCE ON PHYSICS, ASTRONOMY AND CHRONOLOGY.\enskip In the press.}
\BandRow{}{XI.}{Part 2.\enskip ESSAYS ON GAUSS'S SCIENTIFIC WORK IN THE FIELDS OF APPLIED MATHEMATICS\enskip In preparation.}
\BandRow{}{XII.}{BIOGRAPHICAL MATERIAL TOGETHER WITH A GENERAL INDEX\enskip In preparation}
}
\begin{center}
{\large B.\quad EDITION ON WRITING PAPER.}
\end{center}
{\fontsize{9}{10.5}\selectfont
\par\noindent Volumes I—VI (supplied only as a complete set).\enskip Price Mk. 180.—.
\par\noindent Volume VII.\enskip Price Mk. 37.—.
\par\noindent Volume VIII.\enskip Price Mk. 30.—.
\par\noindent Volume IX.\enskip Price Mk. 32.—.
\par\noindent Volume X.\enskip Part 1.\enskip Price Mk. 46.—.
\par}
\begin{center}\rule{.17\linewidth}{.4pt}\end{center}
{\normalsize Reports on the state of the edition of \textsc{Gauss}'s works are, beginning in 1898, published regularly in the Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mitteilungen).\par}
\par\medskip\hrule height .4pt\vspace{1.5pt}\hrule height .4pt\medskip
\begin{center}GÖTTINGEN, {\small\textsc{Printed at the Dieterich Univ. Printing Office (W. Fr. Kaestner).}}\end{center}
\end{minipage}}
\endgroup

\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{About this translation}{en-translation-notice}\hypertarget{en-translation-notice}{}\zlabel{en-translation-notice}
\begin{center}\large About this translation\end{center}
\noindent This is an English translation of Carl Friedrich Gauss, \textit{Werke}, Volume X, Part 1 (Göttingen, 1917). It translates our original-language edition of 9 December 2026 (\nolinkurl{original-language/volume-X1/edition-20261209} in the repository gauss-collected-works) line for line: every line of every part file of that edition has its line here, and every formula, table, figure and page mark of the source stands as it stands there. The notice of that edition, printed after this one in its own language, names the source scans and the human editors of the historical volume, and says how the transcription was made.
\par\medskip\noindent \textbf{AI-translated, draft translation.} No person translated this text: it was AI-translated, and its typesetting is the AI-produced typesetting of the original-language edition. It is a draft translation, because the transcription it follows has not yet been read a second time against the scans. The translation was checked by script: each translated line has the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line (a word, a number or a formula may move to the neighbouring line of the same sentence), no line is empty that has words in the source, and no text is replaced by a bracketed note.
\par\medskip\noindent \textbf{Translation.} OpenAI GPT-6.2 Sol at reasoning effort max translated 248 of the 289 part files over the OpenAI Batch API on 8 December 2026, and GPT-6.1 Sol at reasoning effort max 32 of them (3 further part files have passages by both models). Anthropic Claude Opus 5.5 translated the other 6 part files over the Anthropic Message Batches API on 15 December 2026 (6 at effort xhigh; a part translated at effort xhigh is one whose first answer, at effort high, failed a check and was translated again). In 14 lines of the translations of 8 December, a line-end command, a row of dots or a paragraph opening that the translation had lost was restored from the source line on 15 December (\nolinkurl{DRAFT_REPAIRS.tsv}). \nolinkurl{TRANSLATED_BY.tsv} beside this file names the model and its setting for every part file. The running head \textit{Kleinere Veröffentlichungen}, which the preamble sets, is rendered \textit{Shorter Publications} as in the translated title page.
\par\medskip\noindent \textbf{Rights.} Gauss's texts and those of the historical editors and authors who died in 1955 or earlier and were first published in 1930 or earlier are in the public domain in the European Union and the United States. Our translation and typesetting were produced by AI; where any right of ours exists in them, it is dedicated to the public domain under CC0 1.0.
\par\endgroup

\clearpage
\NoSourceHead\selectlanguage{english}
\pdfbookmark[0]{About this edition}{en-edition-notice}\hypertarget{en-edition-notice}{}\zlabel{en-edition-notice}
\begin{center}\Large About this edition\end{center}
\noindent Carl Friedrich Gauss, \textit{Werke}, Volume X, Part 1: \textit{Nachträge zur reinen Mathematik}. Published by the Königliche Gesellschaft der Wissenschaften zu Göttingen, in commission with B. G. Teubner, Leipzig, 1917.

This partial original-language edition contains \textit{Kleinere Veröffentlichungen}: its title and four publications on printed pages 3–8, including Zimmermann's appended note and Schlesinger's historical editorial remarks. It also contains the \textit{Arithmetik} section title and Gauss's \textit{Einige asymptotische Gesetze der Zahlentheorie}, groups I–IV, with the complete historical commentary on printed pages 16–18. The letter to v. Zimmermann dated 12 Merz 1797 and its historical editorial note follow on printed pages 19–21. The quadratic-residue notes then follow through groups I–IV, including the 1805 letter to Olbers, the determination of the decident, the fifth proof of quadratic reciprocity, and their historical commentary on printed pages 22–36. Groups V–VI contain the cubic and biquadratic residue notes and the notes, tables and lattice diagram on complex integers, with their historical commentary on printed pages 37–50. Groups VII–X follow on printed pages 51–64: further biquadratic-residue notes, the general fundamental theorem, the notion of an intensor and the theory of the residue $1+i$, with their diagrams, numerical tables and Bachmann’s historical commentary. Groups XI–XII contain further residue formulas and the correspondence on cubic and biquadratic residues: the letter to Sophie Germain of 30 April 1807, two excerpts to Olbers and one to Bessel, with Schlesinger’s historical remarks, on printed pages 65–77. The notes on the theory of forms, groups I–V, include polygonal numbers, representations by three squares, ternary quadratic forms, class numbers and complex forms, with Bachmann’s and Schlesinger’s historical commentary on printed pages 78–95. The Algebra section title and five letters concerning the fundamental theorem of algebra follow: two from Johann Friedrich Pfaff to Gauss and three from Gauss to Drobisch, Schumacher and Möbius, with Schlesinger’s historical commentary on printed pages 99–110. The notes on the circle-division equation, groups I–III, follow on printed pages 111–119: periods, the golden theorem and irreducibility, with Schlesinger’s historical commentary. The correspondence on the regular seventeen-sided polygon follows on printed pages 120–126: Pfaff to Gauss in 1802, with Pfleiderer’s construction, and Gauss to Gerling in 1819, with the complete historical footnotes. The notes on coefficients and power sums follow on printed pages 127–128, then the algebraic theorem and three letters to Schumacher on printed pages 129–134, with Schlesinger’s and Alfred Loewy’s historical commentary. The Analysis title, Klein’s attribution note and the complete \textit{Exercitationes mathematicae}, with Schlesinger’s historical remarks, follow on printed pages 137–144. The early lemniscatic-function notes, subsection I on series expansions and addition theorems, follow with their complete historical remarks on printed pages 145–151. Subsection II follows on printed pages 152–159 with ten entries on double periodicity, product representations and series expansions of numerators and denominators, including the historical numerical calculations and editorial footnotes. Subsection III follows on printed pages 160–166 with seven entries on division of the lemniscate, the numerical calculations and editable diagram, and Schlesinger’s complete historical remarks on subsections II–III. Subsection IV follows on printed pages 167–171 with six entries of miscellaneous formulas and Schlesinger’s complete historical remarks. The notes on the arithmetic-geometric mean follow through subsections I–VIII on printed pages 172–216, including the historical series, numerical calculations and relations to the perimeter of an ellipse, differential and functional equations, the nine entries on functions arising from the arithmetic-geometric mean, an editable geometric diagram, and the fourteen entries of the general theory of the lemniscatic sine with both historical manuscript-variant footnotes, followed by the notes on differentiation and the five entries on algorithms for arithmetic-geometric means and the three entries on the bilinear algorithm with its historical manuscript-variant footnote. Subsection IX, entries [1]–[14], follows on printed pages 217–231 with the relations between the infinitely many arithmetic-geometric means, the numerical examples, series transformations, elliptic integrals and rectification of the ellipse. The correspondence on printed pages 232–251 contains all eight letters: Pfaff to Gauss in 1799 and 1800, with the complete appendix from H. C. Schumacher’s Gaussiana; Gauss to Bessel in 1805 on coefficient tables and continued fractions; the exchanges between Schumacher and Gauss in 1808 and 1816 concerning Pedrayes’s problem, higher transcendental functions and arithmetic-geometric means; and Gauss to Bessel in 1828, with the two appended letters between Pfaff and Gauss. The historical postscripts and footnotes are included. The editorial introduction and the complete four-section outline of the theory of the arithmetic-geometric mean follow on printed pages 251–257, including the algorithms, differential relations, series and integral representations and their historical footnotes. The complete historical explanation of subsection I follows on printed pages 257–261, including the analysis explicitly credited to J. Horn, the inverse-function discussion and the historical account of the manuscript chronology. The complete historical explanation of subsection II follows on printed pages 261–266, with the series, elliptic-integral relations, notation distinctions, historical corrections and manuscript discussion. The complete historical explanation of subsection III follows on printed pages 266–267, including the limiting argument, its nonconstant counterexample and the connection with the lemniscatic integral. The complete historical explanation of subsection IV follows on printed pages 268–274, including the Euler and Jacobi discussion, series and integral formulas, manuscript chronology and the complete historical notes. The complete historical explanation of subsection V follows on printed pages 274–278, with the lemniscatic-sine and theta-function formulas, the transformations, the historical discussion and all six notes. The complete historical explanation of subsections VI–VII follows on printed pages 278–279, with the derivative formula and the discussion of the modular function. The complete explanation of subsection VIII follows on printed pages 279–280, including its theta-function relations, historical discussion and two notes. The complete historical explanation of subsection IX follows on printed pages 280–283, including the modular-function discussion, series, ellipsoid formulas and all seven notes. The complete historical explanations of the correspondence follow on printed pages 283–286, with the power-series argument, the quotation from Gauss’s letter to Olbers, the biographical discussion, all seven notes and Schlesinger’s signature. The notes belonging to the theory of transcendental functions follow through subsection I, entries [1]–[16], on printed pages 287–307, including the series and product identities, the arithmetic-geometric mean and elliptic-integral relations, and all eighteen historical notes. Subsection II follows on printed pages 308–310 with the solution of the inversion problem for the elliptic integral of the first kind. Subsection III follows through its opening and entries [2]–[8] on printed pages 311–320, including both editable diagrams, the coefficient series, the inverse series, the potential formulas and all seven historical footnotes. The historical introduction and complete explanations of subsections I–III follow on printed pages 320–325, including the theta transformations, reference table, manuscript chronology, elliptic integrals, all five historical footnotes and Schlesinger’s signature. The series notes on $F(\alpha,\beta,\gamma,x)$ begin with the complete four articles on continued fractions, including both sets of auxiliary series, the historical manuscript-variant footnote, the theorem and transformation. Their complete historical remarks follow on printed pages 330–331, with the comparison formulas, Lambert note, manuscript chronology and Schlesinger’s signature. Section II contains all five articles and Schlesinger’s historical remarks on printed pages 332–337, with the series relations, differential transformations, continued fractions, numerical values, logarithmic derivatives and complete logarithmic calculations. Section III includes its title, all ten articles and Schlesinger’s historical remarks on printed pages 338–354, giving relations through number (46), the coefficient table, parameter shifts, differential equations and transformations, products and series, continued fractions and arithmetic-geometric mean formulas, with the historical footnotes. Section IV includes its title, all six articles and Schlesinger’s historical remark on printed pages 355–359, giving two further series relations, the trigonometric expansion and its coefficient recurrence, a transformation with its sixth-power example, differential equations for a further series and arguments about incomplete sums, with the historical notes. The correspondence includes the seven letters: Gauss to Bessel of 21 October 1810, Gauss to Olbers of 17 October 1811, Gauss to Bessel of 21 November and 18 December 1811, Gauss to Laplace of 30 January 1812, Gauss to Bessel of 5 May 1812, and Gauss to Laplace of 5 November 1812, on the logarithmic integral, transcendental and factorial functions, definitions, complex integration, logarithms, continued fractions, probability, least squares and ellipsoidal attraction, with all historical notes, on printed pages 360–379. Schlesinger’s complete remarks follow on printed pages 379–381, with quotations from Legendre and Laplace and the historical account of the manuscripts and certified copies. The following notes on series begin with the title and articles 1–8 of the method for summing a divergent series, including the differential relations, coefficient expansions, numerical calculation, entries from Leiste and the Tagebuch, and historical manuscript notes, on printed pages 382–385. Schlesinger’s complete commentary on printed pages 385–389 discusses Euler’s divergent series, asymptotic expansions and Bessel functions, with its historical quotations, references and notes. Section II, on the basic concepts of series, comprises six articles and Schlesinger’s remarks on printed pages 390–395. Section III, Questions on the metaphysics of mathematics, follows with its five entries, lattice diagram and Schlesinger’s remark on printed pages 396–397. Section IV gives six series for discontinuous functions and Schlesinger’s remark on printed pages 398–399. Section V contains its introduction, both printed articles on convergence and imaginary quantities, and the appendix on printed pages 400–406. Section VI follows with all nine articles on complex quantities, their boundaries, integration and periodic expansions, including the boundary diagram, through printed page 419. Section VII includes all five articles on the convergence of the midpoint-equation expansion, with the numerical tables and historical editorial notes, through printed page 428. The following correspondence includes the letter to C. F. Hindenburg of 8 October 1799, the letters to Schumacher of 4 and 6 December 1849, 5 February and 1 September 1850, and the letter to H. G. Grassmann of 14 December 1844, with their historical notes, on printed pages 429–437. The historical remarks on sections V and VI and the complete mathematical explanation of section VII follow on printed pages 437–442. The complete historical commentary on the correspondence follows on printed pages 442–447, including the manuscript chronology, J. Horn’s quoted calculation, all historical notes and Schlesinger’s signature. The Geometry title and the four notes of Ansätze zur transzendenten Trigonometrie follow on printed pages 451–452, with all five diagrams. Stäckel’s complete historical commentary follows on printed pages 453–456, with its four diagrams, functional equations and spherical-trigonometry formulas. The note on spherical trigonometry and Stäckel’s historical remark follow on printed pages 457–458, retaining the attribution to Wittstein’s textbook. The Geometry correspondence includes letters [1]–[7], dated 19 March–21 April 1836, on printed pages 459–467, with nine diagrams and the historical footnotes. Stäckel’s historical closing remark follows on printed page 468. The notes on manifolds of n dimensions begin with section [I], Über die Ermittelung des kleinsten Werthes für das Maass des Zwanges, on printed pages 469–472, with the quotation from A. Ritter’s 1853 dissertation and its historical footnote. Section [II] follows with parts [1] and [2] on printed pages 473–481, from the 1850/51 lecture Über die Methode der kleinsten Quadrate as recorded by August Ritter, followed by Stäckel’s historical remark on printed pages 481–482. The diary section follows with its historical title and the complete first manuscript sheet, containing the seven entries dated 30 March–24 May 1796 and both continued fractions, transcribed as editable text and drawings. The title of the printed diary, the complete historical prefaces by Felix Klein and Ludwig Schlesinger, and entries 1–146 with their complete historical commentary follow on source leaves 512–615, through entry 146, the closing note, the complete diary subject index, the historical correction list Klein’s concluding remarks on the volume and the complete printed contents and printer imprint. Five further manuscript entries on source leaf 495, from Methodus facilis through resolvi oporteat, ten prose entries on source leaf 496, from Aequationis through detexi, and six entries on source leaf 497, corresponding to printed entries 51–53, 55 and 57–58, together with four entries on source leaf 498 corresponding to printed entries 59–62, and four entries on source leaf 499 corresponding to printed entries 64–67, and the final entry on source leaf 500 corresponding to printed entry 71, together with eight entries on source leaf 501 corresponding to printed entries 72–75 and 77–80, and five entries on source leaf 502 corresponding to printed entries 81, 83–85 and 88, are included. Source leaf 503 is represented by the two opening prose entries, the first series corresponding to printed 91a, and the two final separate formulas corresponding to part of printed 91b; its intervening calculations remain outside this selection. Eight manuscript entries on source leaf 504, corresponding to printed entries 92–94 and 96–100, are included; entry 95 remains outside this selection. Source leaf 505 includes the six entries corresponding to printed entries 101–106; the calendar note 107 remains outside this selection. Source leaves 506–507 contain the complete manuscript entries corresponding to printed entries 108–120. Source leaf 508 includes the entries corresponding to printed entries 121 and 123–132; entry 122 remains excluded. Source leaf 509 includes the manuscript entries corresponding to printed entries 133, 135–137 and 139–140; entries 134 and 138 remain excluded. Source leaf 510 includes the manuscript entries corresponding to printed entries 141–143 and 145–146; entry 144 remains excluded. Source leaf 511 is blank and is represented by an anchor. The manuscript entries on source leaves 493 and 494, corresponding to printed entries 8–31, are included, except the cancelled entry printed as 17a, whose cancellation is unresolved in the facsimile. The rest of the reproduced manuscript text on source leaves 495–510 is outside the current transcription. The source PDF scope is \GaussXOneEditionScope. Blank leaves 9, 17, 103, 105 and 143 are accounted for in the editable source without added reader blanks. The framed title of the 1917 wrapper on source leaf 2, the half-title on source leaf 4 and its blank verso on leaf 5, and the title page on leaf 6 are included, and so is the publisher’s list of the back wrapper on leaf 617. The blank leaves 3, 7 (a library stamp only) and 616 are not represented.

The source is the Göttingen Digitisation Centre scan, identifier PPN236018647. The PDF's modern introductory leaf precedes the historical scan; its PDF leaf numbers are one greater than the corresponding IIIF canvas numbers.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236018647}{Read the historical source at the Göttingen Digitisation Centre.}

A second scan of the 1917 volume, held by the Hong Kong University of Science and Technology Library, supplies the legible margins of the Germain, Pfaff and analysis correspondence and is compared for printed pages 65–482 and 485–577, the unnumbered correction leaf and the complete printed contents and printer imprint.

\noindent\href{https://lbezone.hkust.edu.hk/rse/?p=13258}{Historical Gauss volumes at HKUST Library.}

The text is AI-transcribed and AI-typeset. Gauss's writing and the historical contributions of Johann Friedrich Pfaff, E. A. W. Zimmermann, Ludwig Schlesinger, Bachmann, Alfred Loewy, Felix Klein, H. C. Schumacher, J. Horn, Stäckel and Galle retain their original authorship. The cited Italian work is by Joseph Piazzi; the cited historical German translation is by Johann Heinrich Westphal. No translation of this historical text is supplied here. Source leaves 2, 6, 493, 494 and 617 were added on 9 December 2026. They were AI-transcribed by Claude Opus 5.5 at effort xhigh (Message Batches API, 8 December 2026) and compared line by line with the Göttingen scan, corrected and typeset by Claude Opus 5.5 at effort max (9 December 2026); the two diary pages were also compared with the editors’ printed transcription of the same entries in this volume. No Hong Kong or other second copy was used for these leaves. The title on leaf 2 stands in two printed frames, a heavy outer and a thin inner rule, whose right sides lie beyond the edge of the scan; the publisher’s device below the frames is cut off by the lower edge of the scan and is not reproduced. On leaf 6 the engraved portrait and the publisher’s device (a building in a double circle, without text) are images cut from the Göttingen scan at full resolution; every printed word of the page is text. The type sizes of the title lines approximate the print.

The manuscript entries on source leaf 493 retain the interlinear seriebus above a crossed word read as fractionibus (qualified; functionibus is possible), the crossed num. before cont., the crossed and restored infra with its dotted underline, the abbreviations f. gener., fact. gēn and formm., the dashes that fill the lines, the single and double stars, the Greek word \(\mathrm{E}\;\Upsilon\mathrm{PHKA}\) and applicatum. Qualified readings: the crossed word after the first fraction of 5 June, read as propria; the letters of the formula \(((n+1)a-na)a^{n-1}\), read as \(n\) with the editors (\(x\) is possible in the facsimile); Infinito (Infinitum is possible); the squares after tria, of which the first is quickly drawn; the strokes over o in Cöpi and cölo; tria or trea; the crossed word before rectangula, read as producta (puncta is possible); section. at the right edge. The entry of 9 July 1796, cancelled by dense vertical strokes, is left out: only its first words, Summa trium quadratorum continue, can be read in the facsimile, and the editors’ transcription of it (entry 17a, in the note to entry 18) is not substituted.

The manuscript entries on source leaf 494 retain the exponent \(2^n\mp1\) with the letter in parentheses read as p (it has the shape of a capital P), the three crossed words in the entry of 13 August, the double marginal bar beside that entry, the crossed tum and the divided specia-ta in the entry of 19 August, the small nes below functio, the stacked stars of the entry of 2 September and its crossed word, and the separate line vnde duas theor: aurei demonstr. deduxi. Qualified readings: the crossed words altius (alter is possible), primum (primam), pr (per) and adeo (adeoq); potestate (potestati is possible); Gött, with two points over the o (the editors print Gott[ingae]); oporteat (the ink is closer to oportiat); qui, as written (the editors print quae); 18: or 18.; the stroke after \&c, read as a solidus; superat (superant, if the mark over the word is a nasal stroke). The ink reads Numerus at the head of the entry of 6 September, where the editors print Numeros.

The publisher’s list on source leaf 617 stands in a printed frame. Its worn figures retain qualified readings: the price of Band I as 20 (the second figure keeps only its left side; 26 is possible), the year of Band VI as 1874 (1871 is possible), the price of Band VIII as 24 (21 is possible) and the raised mark after Theorie des Mondes as the top of a closing parenthesis. The forms Nachtrage, Storungen and UBER without umlaut and the unclosed parenthesis after VIII are retained as printed.

Historical spellings, wording, formulas and punctuation are retained without mathematical correction. In Schlesinger's quotation on printed page 4, the source visibly spaces the words as ``gegebe nhat''; that spacing is preserved without asserting the printer's intention. The second denominator series in I [4] has two terminal dots; its neighbouring series have three. In II [1], the small numerator coefficient is read as $1/8$ and the power as $4$ from the enlarged printed contours; the denominator retains $(l2)(l3)(l4)(l5)$. Modern fonts, including the bold representation of two historical blackletter inscriptions, spacing and reflow do not reproduce the identity or dimensions of historical type. All text, formulas, tables, rules and diagrams are editable LaTeX; no source-page images form this edition's body.

In the quadratic-residue notes, the repeated final factor in I [1] and the differing exponent parentheses on printed page 31 are retained. The notation in group II uses two fraction bars. On printed page 30, three small exponent contours are represented as $u$ where they differ from neighbouring $\mu$ forms; their original printing intent, including the possibility of defective type, remains uncertain. The historical notes and corrections are retained in their original positions.

In group VI, blank index cells, repeated entries and the printed signs are preserved. Detached horizontal ink on printed page 44 and small tails on certain final digits are not confidently separate mathematical signs. The lattice diagram is an editable drawing of the observed point pattern, lines and labels; its regular spacing and stroke widths do not reproduce the irregularities of the printed impression.

In group VIII, both small displayed exponents of $i$ are represented by $\rho$, although the surrounding historical prose mentions $\rho$ and $\rho'$. A distinct raised prime is not visible in the second contour; the original printing intent remains uncertain. The intensor diagrams and the $A/B$ diagram preserve the observed labels and connections in editable drawings. Group X retains the printed numerical pairs without recomputation, the nested brackets, the literal $[b]$, the underbrace and its term in their observed positions, and the crossed four-circle reference mark. Its two wide tables are reflowed in successive groups of columns. Detached ink is not treated as additional mathematical content.

In group XI, the Göttingen scan does not show a closing parenthesis after the exponent expression $\tfrac12(a+A-2$ on printed page 69; the HKUST scan shows it. The body retains the Göttingen reading without asserting the original printing intent. Group XII retains the historical French spellings, the example list ending in 94, the literal numerical equalities, the raised zero in $7^0\,6'$, the omission points and Gauss’s quoted corrections. No arithmetic has been substituted for the printed numbers.

The notes on forms preserve the open square and triangle symbols, the numerical decompositions, matrix entries, blank cells and unbarred roots. In group II, both displayed substitutions for $f$ and $g$ have positive signs in the source. The historical discussion of the depression method is Bachmann’s commentary. The forms in group V retain the differing primed factors and repeated products as printed.

The algebra correspondence retains its underlining, letterspacing, omission points and unbarred roots. The crossed-stroke sign in Pfaff’s reference to Newton is represented by \# without expanding the historical abbreviation. The letters and their historical editorial notes retain their distinct authorship.

The circle-division notes retain the two empty root-expression cells, unbarred roots and nested exponents. Products printed without parentheses remain unparenthesized. The integral-shaped abbreviation is retained in the text together with the historical explanation.

The seventeen-sided-polygon construction is an editable drawing of the printed lines, arcs and labels. Its stroke dimensions represent the observed construction without claiming historical printing identity. The letters and the editor’s quoted account of Huguenin retain their distinct authorship.

The power-sum formulas retain their printed coefficients and signs, including the negative term involving $C$ in the general expression. The algebraic note retains the unbarred root and raised zeros. The letters retain their omission points and the historical statement that a letter’s ending is missing. Loewy’s discussion is historical editorial commentary; its quoted wording, inequalities and open question remain part of the original text.

The \textit{Exercitationes} retain their recursive coefficient notation, unbarred roots, unparenthesized products and literal omission points. The three unlabelled figures are editable drawings of the observed strokes and connections. In the product on printed page 144, the Göttingen scan lacks the opening parenthesis visible in the HKUST copy; the principal reading is retained. A detached mark between the plus-minus sign and the number on printed page 142 has a low contour in the principal and an extended vertical contour in the counterpart; it is not confidently a separate mathematical sign. Small coefficient digits touching fraction bars remain qualified by their enlarged contours. Klein’s attribution correction and Schlesinger’s remarks are historical editorial writing, not AI-authored commentary.

The early lemniscatic notes preserve the unbarred roots, blank numerical cells and intermediate values. In entry [3], the small exponent has an upper 2 and an ink-filled lower contour read as 3; the representation $2/3$ remains qualified by those contours. In entry [4], the Göttingen scan lacks a closing parenthesis visible in the HKUST copy, whose thin column rules are also absent from the principal. Entry [7] lacks a visible opening bracket before its page locator in the principal. Its third right-hand root contains two adjacent stacked digit columns, 2 over 2 and 4 over 5, with an interruption between their horizontal strokes; the positions are retained without assigning a multiplication meaning or resolving the original compositorial intent. Schlesinger’s historical corrections remain in his remarks and footnotes.

In subsection II, the cubic contours in entry [1] vary from open to ink-filled and 8-like; 3 is a qualified reading, including the exponent on 1,766. The printed 0,8 is retained without recomputation. The two initial product rows in entry [2] have no intervening fraction bar. The historical corrections to the coefficients of $x^{12}$ remain in their footnotes, without replacement of the earlier formulas. The numerical stacks retain their omitted signs and blank cells; entry [9] retains the closing square bracket after the decimal prefix $0,$. Entry [8] has no visible opening bracket before S. 67; its repeated $\lambda\lambda$ exponent is retained. The roots are unbarred where printed without an overbar; the root in the historical footnote defining $\varpi$ has an overbar. Detached ink is not assigned an additional linguistic meaning.

Subsection III preserves the coefficient arrays, blank positions, three hollow squares, repeated index factors and literal numerical calculations. The lemniscate diagram is an editable drawing with two crossing lobes and four transverse marks. Its geometry and stroke dimensions represent the observed figure without claiming identity with the printed strokes. The small denominator in the exponent $1/4$ in entry [7] is ink-filled in the principal and clearer in the counterpart; the small fourth-power contours retain this qualification. Historical editorial corrections remain in Schlesinger’s remarks and footnotes.

Subsection IV retains the incomplete expressions, absent signs, unlabelled numerical values and differing uses of $\pi$ and $\varpi$. The powers omitted from two coefficient numerators remain absent; Schlesinger’s discussion is retained as historical commentary. Small fourth-power contours are ink-filled in the principal and clearer in the counterpart. The HKUST copy has a gathering mark 22-star on printed page 171 that is not visible in the principal.

The arithmetic-geometric-mean notes preserve the exponent shaped as $u$, the stars and blank terms, the differing root bars, leading and trailing primes, the overbar over $1+\nu$, and the unmatched closing brace in II [40]. The three small cubic powers in II [7]–[9] include ink-filled and 8-like contours; 3 remains a qualified reading. The small fourth powers and fractional exponents retain their observed positions. The Göttingen page references S. 48 and S. 56 have only low fragments before S.; the complete opening brackets visible in the HKUST copy are not supplied in the principal body. S. 83 lacks a visible opening bracket in both copies. Detached marks are not assigned additional mathematical or linguistic meaning. The printed numbers and the two historical manuscript-variant footnotes remain without recomputation or correction.

Subsections III–IV retain the unclosed parentheses, the absence of a terminal equality after the first Hinc expression, the ten literal points before (1), the unbarred fourth root, the repeated label [24], and the absent [23]. The printed denominators 36384 and 8024 and the entry 0,8472130.8 are retained. In IV [6], the principal has a gap between the final denominator factors 16 and 20 where HKUST shows a point; no point is supplied. The second exponent in the initial definition of $t$ on printed page 192 has a 6-like contour in the principal and a closed 8 in HKUST; 8 is retained as a qualified reading. Small cubic contours elsewhere include ink-filled forms. The final preceding identity has a square on its first coefficient, while the following proof begins with a cube. The triangular figure retains its lines, hatching and five labels as editable geometry; modern stroke dimensions do not claim historical type identity.

Subsection V retains the fourteen entries, the unclosed source citation and the unmatched brackets, the separate leading primes, the differing barred and unbarred roots, and the literal numerical omission points. On printed page 197, the period notation has two separate serif vertical strokes without a connecting top bar in both scans; it is represented by $\mathrm{II}$ without identifying its intended mathematical role. The low point after $\mu$ in the opening differential has no assigned multiplication meaning. In [16], the first inner closing parenthesis survives as a low fragment; its following outer parenthesis and terminal period are retained. HKUST has a comma at that terminal position. Formula [17] retains its final $\sin\varphi$ and its differing bracket position. The historical two-row calculation and both manuscript-variant footnotes retain their printed signs.

The small cubic and fifth-power contours in V include ink-filled forms. In the final $W\varphi$ product, the last two displayed denominators are represented as $a^3$; the final principal contour supports a qualified 3 reading, whereas the HKUST contour resembles 5. The differing numerator powers and the two positive exponential powers in [13] remain unchanged. These qualified glyph readings do not establish the original printing intent. Detached ink and damaged parenthesis fragments are not assigned additional primes or operators. The two scans and modern reflow do not establish historical type identity.

Subsection VI retains $M(xy)$ without a supplied comma and the unchanged derivative numerators where the denominators carry primes. Its final differential expression has two stacked rows without a joining sign or fraction bar; the unfinished parentheses remain unfinished. The damaged closing parenthesis in the first differentiation formula is complete in the HKUST copy. Detached low ink beneath the first $dx$ is not confidently linguistic. Subsection VII retains the nested unbarred roots, the terminal minus after $2ff'$, the term $zz^{9/2}$ and the distinct differential notations. The small fourth power on $b$ in the $2ff'$ expression is ink-filled in both scans; 4 is a qualified reading. Several small cubic contours, including the denominator $f^3$, are also ink-filled or 8-like; 3 remains a qualified reading. The original printing intent is not established by these representations.

Subsection VIII retains the two leading primes in the opening recurrence and the denominator $4x$ in [4]. The first sine-root series on printed page 215 has two visible omission points in its denominator in the principal scan; the HKUST copy has a faint third middle point. Its small numerator exponent 9 is ink-filled and 3-like in the principal, and clearer in HKUST. Small cubic contours also include ink-filled forms. On printed page 216, the first numerator root lacks an opening parenthesis while retaining its closing parenthesis in both scans. The main expression and its historical manuscript-variant footnote retain their differing signs. The footnote's raised terminal point has no multiplication meaning. Detached marks beside the $x^4$ expression and [5] are not confidently additional linguistic or mathematical content. Damaged title and citation brackets retain the forms supported by the counterpart; qualified glyph readings do not establish original printing intent.

Subsection IX, entries [1]–[9], retains the literal numerical tables and their blank cells, the appended half-fractions, the descending six-fraction staircase and the different root bars. The short horizontal stroke above the leading zero of $0{,}2100421$ on printed page 219 is represented by an overbar; it is absent from the HKUST copy, and no negative-value interpretation or original printing intention is asserted. The small cubic contours in the proof and its historical manuscript-variant footnote include ink-filled and 8-like forms; 3 remains a qualified reading. The bracketed exponent $[-1]$, the final root $\surd(\delta+\gamma M)$ and the repeated $A''A''$ remain as printed. Raised terminal points carry no multiplication meaning. Detached ink is not assigned additional mathematical content. The historical editor's footnote and manuscript citations retain their original authorship.

The concluding entries of subsection IX retain the unbarred roots, the literal bracketed tangent operators, the repeated factors and the differing coefficient groupings in the ellipse formulas. The numerical examples and omission points are transcribed as printed. Raised punctuation has no multiplication meaning. The closing rule after printed page 231 in the HKUST copy is absent from the principal and is not supplied in its body. Detached ink above the first quotient on that page is not assigned additional mathematical content.

In the analysis correspondence, the omission points, differing coefficient forms and Pfaff’s historical correction footnote are retained. The second letter’s left-margin losses in the Göttingen scan are supplied by the HKUST copy. A detached mark after the comma following “verliehren” is absent from that copy and is not confidently linguistic. The four root indices at the start of printed page 237 retain their short underlying strokes; the radicands have no overbars. Raised terminal punctuation has no multiplication meaning.

In the letter to Bessel of 3 September 1805, the fourth defining fraction retains the small denominator power read as $f^3$; its closed contour leaves the original printing intent uncertain. Weak closing-parenthesis contours in the first continued fraction are supported by the clearer HKUST copy. The bold coefficients and letters correspond to the red manuscript characters identified by the historical footnote. The printed May date in the 1808 letter and its historical April correction remain separate, as do the body’s $xx+uu=1$ and the footnote’s manuscript reading $xx+yy=1$.

The four-section historical outline retains the repeated equation number (8), the square on $c$ in (4), the second $k^2$ term in (19), and $x^{10}$ in (35). The unequal signs have vertical strokes. The weak closing parentheses in (29) and after the references to (33) and (12a) are supported by the HKUST copy. The eighth point of the last omission row in (5)$\prime$ is raised in both scans; its position supplies no additional operator. Detached ink is not assigned mathematical or linguistic content.

The explanation of subsection I retains the gamma-function argument $8/6$, the repeated $xx$, the starred epsilon exponents and the positive fourth-power term in the long footnote. Its two unstarred constants are epsilon, distinct from the Latin $e$ in the gamma-function formulas. The Nielsen reference reads ``l. (1)'' in both copies; no preceding letter is supplied. Small cubic contours and damaged parentheses retain qualified glyph identity. The period after 365, visible in the HKUST copy but absent from the principal, is not supplied. Detached ink has no assigned linguistic or mathematical meaning.

The explanation of subsection II retains $663$, $41/16048$, the reference to III, page 261, and the absent factor $a$ in the second term of the displayed formula for $q$. The two-prime reference on printed page 265 and the missing closing parenthesis after the reference on printed page 264 are preserved. Bold and italic $L$ and $M$ follow the historical editor’s explicit distinctions. The faint numerator $9$ in the coefficient for beta and weak parenthesis contours retain qualified glyph identity; the second scan supplies the closing parenthesis in the denominator of $[29]'$. Detached ink is not assigned extra mathematical meaning.

In the explanation of subsection III, the principal reference to page 149, article [8.], has a damaged closing square bracket and no visible outer closing parenthesis before the comma; the latter, visible in the HKUST copy, is not supplied. Weak parentheses elsewhere retain their qualified readings from the two copies. Both unbarred roots, the overbar on $c$ and the exponent $2\pi i/\log2$ are preserved.

In the explanation of subsection IV, the principal Euler series has two visible points in each of two omission runs, where the HKUST copy has three. The principal lacks a visible opening square bracket at the K-prime note marker and an opening parenthesis before the page-188 reference; the closing forms remain. In the first series of the faculty-prize note, the principal has a gap between the numerator factors 3 and 5, where HKUST has a point. These fuller counterpart forms are not supplied. The damaged beta, small cubic exponents and broken punctuation elsewhere retain qualified readings. The date 14. Dezember 1798 and the historical editor’s numerical corrections remain as printed. Fraktur and italic z remain distinct.

In the explanation of subsection V, the principal first theta-series argument has no visible parentheses; the second lacks its opening parenthesis and argument separator. The fourth series has a gap where the HKUST copy shows a minus, and the last W relation lacks a closing argument parenthesis. The principal also omits the separator in the first doubled-argument expression in the following prose. These gaps are retained. In the cited title on printed page 277, the principal reads \textit{Summa io}; the fuller t contour in HKUST is not supplied. Broken parentheses, small powers and the low closing-parenthesis fragment in the squared Q expression retain qualified identities. The differing signs in the exponential denominators, barred and unbarred roots, and historical corrections remain unchanged.

The explanation of subsections VI–VII retains the repeated products, all prime strokes, the two terminal points in its heading and the decimal $0{,}1660958116$. The weak closing-parenthesis contours in the reciprocal-mean formulas remain qualified. Detached ink near the derivative is not assigned a new symbol. The historical editor’s correction remains in its original discussion.

The explanation of subsection VIII retains the identical lower indices 01 in the numerator and denominator of its relation $[5]^{\prime\prime}$. The absent opening parenthesis before \textit{vergl.}, the missing closing parenthesis in the first theta argument of $[5]^{\prime}$, the missing opening parenthesis in its second theta argument, and the absent argument separator in the first right-hand theta expression on printed page 280 are retained. Other weak parenthesis and exponent contours have qualified readings; fuller forms in the comparison scan do not replace the principal readings. Incidental detached ink is not assigned additional symbols.

The explanation of subsection IX distinguishes Fraktur and italic $M$, and upright and italic $a,b$. It retains $b=1-a$, both occurrences of $a^{\prime\prime}$ in the final four-relation note, the repeated factors and the printed positions of the squares after $T^{\prime\prime}$. The inline root on printed page 282 and the root in the integral of the following note have no overbars; the former has no opening parenthesis. The damaged numerator letter in the third relation of that note is read as $b^{\prime}$ with qualified confidence: both scans show an open lower contour and a taller left stroke, and the surrounding notation supports the reading without establishing the original printing intent. Weak parentheses elsewhere remain qualified. The two raised terminal points carry no multiplication meaning.

The correspondence commentary retains the historical correction of Pfaff’s coefficients, all repeated factors and indices, the spelling \textit{angentium} in the Latin title, and the unaccented Greek quotation. The low points in the denominators and the raised terminal punctuation are retained in their respective positions; the latter has no multiplication meaning. The letter quotation and the continuing historical note retain their complete wording.

In the transcendental-function notes, entry [1] retains the missing opening parenthesis in the left exponent of [1] on printed page 288, the differing manuscript variants in the historical notes, and the second note marker without a closing parenthesis. On printed page 289, the small denominator glyph following $1+$ is represented as $\xi^{\prime}$: both scans show short horizontal contours and a descending lower stroke, distinct from the neighbouring $\mu$ forms. Its glyph identity and original printing intent remain qualified; contextual expectation does not replace the printed contour. The unbarred roots, repeated factors and positions of the squares are retained. The raised terminal point has no multiplication meaning.

In entry [2], the third numerator of $P$ begins with a qualified reading $x^{2n}$, and the first expansion of $R$ has the denominator exponent $n-2$. The repeated products and visible gaps between factors are preserved. In entry [3], a gap in the principal denominator on printed page 292 is retained without supplying the minus visible in the comparison copy. Small powers and damaged parentheses have qualified readings.

The heavier function brackets in entry [4] follow the distinction stated in the historical footnote. Its weak parenthesis contours retain qualified readings. The crescent-shaped reference marks in entries [4]–[5] are editable outlines representing the observed form without assigning an astronomical meaning or reproducing historical type. Entry [5] retains the final $y^9$, distinct from the preceding $x^9$ terms, and the historical note's manuscript exponent $9/2$ remains separate from the printed formula's $9/4$. Literal omission points, repeated factors and differing signs are preserved without recomputation.

Entries [6]–[9] preserve the observed repeated factors and differing series signs. The principal copy has incomplete parentheses in the product fraction of entry [6] and lacks an opening parenthesis in the denominator of entry [7]; the fuller forms in the comparison copy are not supplied. Other visible parenthesis fragments retain qualified readings. Entry [6] has two separated omission points at the end of its opening display, where the comparison copy has an additional faint point. The small eighth-power exponents in entry [9] retain the reading $1/8$ from both enlarged witnesses. Its historical manuscript-variant note has three visible points in the principal copy and four in the comparison copy. The unbarred root and the raised terminal punctuation are retained; the latter has no multiplication meaning. These forms are transcribed without recomputing the identities.

Entry [10] retains two absent opening parentheses in the principal product on printed page 297. Its small exponent in the second factor has the qualified reading $12$ in the principal, against $13$ in the comparison copy. The historical note on printed page 298 retains its two rows of factors without introducing fraction bars or parentheses. Its $1-x^{10}$ and the identity’s quarter-power exponent $25/4$ follow the enlarged sources. The historical notes and their different markers remain separate from the body formulas.

Entry [11] preserves the two-row arrangements inside the braces, the repeated-letter products, the different squared and cubed bracket factors, and the literal five-point leaders. Its small exponent in the $t$ expansion reads $52$ in both enlarged copies. The comparison copy’s 38-star footer is absent from the principal and is not inserted into its body. Worn parenthesis contours remain qualified; modern reflow does not reproduce the original type.

Entry [12] retains $x^{87}$ in the printed formula and the historical note reporting $x^{67}$ in the manuscript. In the second expansion after “Nun ist ferner”, the principal has a gap followed by two visible points after $x^{24}$; the comparison copy also shows a faint preceding point. The principal’s visible sequence is retained. The two-row arrangements, repeated-letter factors and different powers of bracketed expressions remain as printed.

Entry [13] preserves the nine unbarred root signs, their indices, the repeated-letter factors and the printed numerical values. Its five parallel calculation blocks are arranged in two groups, with the original numerical sequences, blank positions and rules retained. The small parameter typeform is represented by $\alpha$; a closely similar italic $a$ remains a qualified alternative. The distinct flat-topped glyph in $\pi/\varpi$ is kept distinct from $\omega$. Raised terminal points carry no multiplication meaning. Both historical notes, including the note printed below entry [14]’s opening, belong to entry [13].

Entry [14] retains the final $y^6$ denominator in its opening product, repeated-letter factors, seven unbarred roots and the three distinct historical notes. The damaged exponent in $(1+\varepsilon^3)n$ on printed page 305 is read as $3$, supported by the clearer HKUST copy. The opening parenthesis before $\varepsilon+\varepsilon^4$ in that page’s final left member is not established in the principal image and is left absent; the HKUST copy shows it. In the final historical note, the square-root bar covers both $q/p$ and $P/Q$. The separate omission line contains twelve literal points. Raised terminal points carry no multiplication meaning.

Entry [15] preserves $48b^4$ in the coefficient of $[B]$ and the repeated-letter products. In the definition of $B$, the principal image shows one omission point in the numerator and two in the denominator; the HKUST copy shows three in each position. Only the visible principal points are represented. The fragmented exponent $6$ in the second polynomial is supported by the clearer HKUST copy. These differences do not imply a mathematical emendation.

Entry [16] retains both printed $T^3$ terms, including $6ttT^3$, without changing the displayed polynomial to agree with the following factored expression. Its two fourth roots have no overbars; the printed positions of the tangent and sine powers, the repeated products and the equation label are retained.

Subsection II retains the printed $9/2$ exponent in the opening series for $R$, the differing coefficient signs, the historical question mark and four unbarred roots. On printed page 308 the Göttingen scan shows two omission points where the HKUST scan shows three, and no visible period before the citation’s closing bracket where HKUST has one; the body follows the Göttingen impression. Two damaged exponent numerators are represented as $25$ with support from the second scan, without asserting the printing intent of the weakened contours.

In subsection III the manuscript-deletion markers and the historical note remain with the text. The editable circle drawings retain intersection and containment, including the smaller circle’s displacement within the larger one. The coefficient series retain their unfinished parentheses and omission stars. The Göttingen impression shows a low round point after $16786k^{10}$ which is absent from HKUST; it is retained without multiplication meaning or certainty about printing intent. The damaged parenthesis in the definition of $k$ and several small power contours are read with the second scan. The first manuscript-page reference retains the Göttingen form [S 172].

Entry III [4] retains both plus signs at the historical line join in the formula for $\log t$, the unfinished parentheses and terminal signs in the coefficient series, and the star above the omission points. The final $\log t$ series has two visible omission points in the Göttingen impression and three in HKUST; the body retains two. The final $u^9$ in the preceding series has a damaged principal contour corroborated by the second scan. The dated manuscript annotation and its historical footnote remain unchanged.

Entry III [5] retains the positive initial $u/U$ in the logarithm series and the later negative cosine terms. The printed $B^{\prime\prime\prime}\cos3E$ in [11] remains distinct from the sine term in [10]. The trailing plus sign, $2/2$, repeated-letter products and historical note are retained without mathematical correction. Small cubic powers and a fragmented parenthesis retain their qualified readings from the two scans; detached ink is not supplied as additional content.

Entry III [6] preserves both $1/8$ factors in the summation exponents, the repeated-letter products and the three unbarred roots. The first denominator in [18] has no closing parenthesis before its second root; the damaged remaining parentheses retain their observed positions. The small parameter is represented by $\alpha$; a closely resembling italic $a$ remains a qualified alternative. The fragmented opening bracket of S. 224 and the small powers retain their source qualifications. The historical \textit{bedarf Berichtigung} annotation and its footnote remain alongside the printed formula, without retrospective alteration.

Entry III [7] retains the differing signs and repeated factors in its expressions for $B$, including the positive initial term of $B/A^3$. The small cubic contours and the final digit of the exponent $13$ are ink-filled in the two scans; the reading retains its qualification. The obscured final letter of \textit{einfach} in the Göttingen copy is legible in HKUST. The historical annotation and manuscript-variant note retain their authorship and wording.

Entry III [8] retains its revised formulas and both historical notes, including the editor’s statement about the integral sign absent from the manuscript. The signs, repeated factors, unbarred roots and differing products remain as printed; the historical corrections are not applied retrospectively to preceding entries. Small ink-filled cubic contours retain the earlier qualification.

The historical commentary retains the page range 436--415 in its note about Hattendorff’s copy. Its account of manuscript comparison belongs to the historical editor. In the first theta-function expression for $P(x,y)$ on printed page 321, the argument divider has a short raised vertical contour; an editable stroke preserves that position without extending it or identifying it as a prime. The later expressions have full-height dividers.

The commentary on printed page 324 retains the ratio $P/Q$ beside the theta ratio with indices $00/10$, and its differing asterisk counts in the text and footnote. On printed page 325, the inner parenthesis in $(r(\lambda))^2$ is a qualified reading of a fragmentary principal contour, supported by the other scan. The first theta argument divider has only a short low vertical contour. The following numerator in the definition of $k$ has no established divider in the principal; the other scan shows a broken bar. The final integral retains the absent opening parenthesis before $1-\tau^2$. These readings are not algebraic emendations.

The continued-fraction notes preserve repeated products and the printed coefficient $5\mathord{.}10\mathord{.}12$ in $T$. The historical footnote gives $\frac59s^4$ within the last term, whereas the body has $\frac39s^6$. On printed page 328, two principal ellipses show only two separated points, and one denominator has $13\ 15$ without a visible product point. The other scan shows a third point in the final left-hand series. The detached horizontal segment at the start of the first continued-fraction rule is treated as part of the interrupted rule; its printing intent remains qualified.

In article [3.], the third nonconstant coefficient of $Q$ retains the $2$-shaped numerator digit visible in both scans. Its exact printing intent remains qualified; the surrounding pattern has not been substituted. Product points absent in the principal are left absent, including gaps within several coefficient strings and the theorem in article [4.]. The other scan supplies clearer points in several of those positions. The transformation ends with two visible principal points in each continued fraction, whereas the other scan has three. Both roots in article [3.] have no overbar.

\par The historical remarks on printed pages 330–331 retain the word form ``autet'' without a supplied initial letter. In the first $G$ expression, the Göttingen scan has no punctuation between $2$ and $\frac{13}{2}$; the comparison copy shows a low point at that position. The closing parenthesis of the inline $F$ expression on printed page 331 is a qualified reading of its surviving upper and lower fragments, supported by the second scan. The three terminal points after the four division relations include a weak final contour. The comparison copy’s 42-star gathering mark is absent from the Göttingen impression and is not inserted into its body.

\par In section II, articles [1]–[3], damaged braces and parentheses are retained as qualified readings, supported where legible by the comparison copy. Two small cubic exponents on printed page 333 are ink-filled; their reading as $3$ remains qualified. The transformed equation retains the positive second term and the unsquared factor $16(1-t)$. The last denominator of the general continued fraction remains $C.C+\gamma$. The specialized fraction has four diagonal omission points and two separated points in the principal right-hand denominator; the comparison copy has three in the latter position. A detached segment aligned with a fraction rule is not assigned an additional operator meaning. The complete historical transformation note is retained.

\par Article [4] preserves the printed numerical values and their historical qualification. Several small denominators in the $F$ arguments touch the fraction bars and have $3$-like contours in the Göttingen scan; the reading as $5$ is qualified, with clearer corresponding stems in the comparison copy. The three cubic denominator exponents in $\Lambda^{\prime\prime\prime}z$ are heavily inked and remain qualified. In the fourth-order term on printed page 335, the first denominator has no established opening parenthesis in the principal and is retained as $z+1)^4$; the comparison copy has the opening parenthesis. Thirteen literal omission points follow the expansion. Detached spots and a protrusion adjoining a parenthesis are not assigned additional mathematical meanings.

\par Article [5] retains the printed calculation stacks, blank digit positions and differing numerical endings, including $93424$, $94762$ and $94586$. No values have been recalculated. The bracket in the opening $2\log_{10}e$ line closes immediately after $0,$. The roots have no overbars, including the fourth root of $8$. The integral denominator’s opening parenthesis is a qualified reading of its broken principal contour, supported by the comparison copy. Interrupted calculation rules are represented as rules; their detached segments receive no additional operator meaning. The nine-row numerical table retains the row labelled only $0{,}75$, the final $564$ in the first row, and eighteen omission points.

\par The historical remarks to section II preserve the first reference $[3]$ without a terminal point, the later $[3.]$, the reference to article $[4.]$ for the generalization, and »Zur der Formel«. The principal has no visible point after »vergl« before »oben S.~145«; the comparison copy has one. The fourth root carries an overbar; the square root of $\pi$ does not. The incomplete gathering siglum is represented by its two visible diagonal strokes, without assigning a separate letter identity. Their modern geometry does not reproduce the historical type.

\par Section III begins with the printed repeated products, four terminal omission points and the nine numbered relations. The first coefficient numerator on printed page 339 remains $\alpha+r.\beta+r$ without added parentheses; the later two occurrences of $x-xx$ remain unchanged. The point after $(\alpha+r)/\alpha$ is raised and has no multiplication meaning. The damaged closing parenthesis in the initial derivative fraction and the opening parenthesis before $\alpha+r$ in the combined coefficient remain qualified readings of the contours in both copies. The historical wording, including »Hingegen werden sich«, »Werthe« and »seyn«, is retained.

\par Article [2] retains the six-row coefficient table and its three blank coefficient cells. In the fourth row, the right-hand numerator begins $Cr+\alpha)$: neither copy supplies an opening parenthesis between $C$ and $r$. The denominator retains the qualified, partly broken opening parenthesis in $\alpha(r+\gamma)$. Equation (26) has a prime on both occurrences of $F$ in both copies; both are retained. The repeated $\gamma\gamma$ in (13), $x-xx$ and the order $\beta+\alpha$ in (23) and (24) remain unchanged. Fragmentary parentheses elsewhere are read from their surviving curved strokes and the corresponding positions in the other copy; their exact printing condition remains uncertain. Detached spots beside the equations and the counterpart table are not assigned additional mathematical meaning. The complete starred historical note and its literal opening bracket followed by a comma are retained.

\par Article [3] retains the four differential equations for $P$ and $Q$, the leading minus in the differential quotient, the exponent $-\gamma$, the repeated factors in the product for $A$ and the printed positive value $1/\pi$. The two omission groups contain three points each. The terminal point after $1/\pi$ is raised near the fraction bar and has no multiplication meaning. The final series keeps its unparenthesized repeated factors and both literal denominator products. The partly broken inner parenthesis in the first equation for $P$ and the final small $\beta$ retain their qualified contour readings; the other copy provides corresponding curves and the lower part of $\beta$. The detached mark below »allgemein« in the principal and the counterpart spot below the product are not additional punctuation.

\par Article [4] retains the three distinct continued-fraction endings: equation (39) ends with a denominator $1-\mathrm{etc.}$; equation (40) places »etc.« below the last coefficient without another fraction bar; equation (41) places it after the last $x$. The products retain their unparenthesized factors and low points, and equation (41) keeps $xx$ beside $x^3$. The partly broken argument parentheses in the principal are read with the corresponding curves in the other copy; their upper fragments are not additional primes. The historical bracketed footnote and its separate equation remain part of the text.

\par Article [5] retains the unbarred root, the four literal coefficient series, $ff$ beside $f^2$, $A^{(0)}$ beside $A^0$, and the Roman index IV. No equation label (42) is visible beside the four series in either copy, and none is supplied. The point above the comma after $fA^{(\gamma-1)}$ in the principal is represented by a semicolon-shaped pair; the other copy shows a comma alone. This preserves the principal contour without settling its printing intent. The continued fraction (46) ends with the printed $1+\mathrm{etc.}$. Both bracketed historical notes and the X 1./44 signature remain in the text.

\par Article [6] retains eleven unbarred roots, the expressions $\operatorname{tang}\theta^2$ and $\cos\theta^2$, the repeated products $\xi\xi$, $\zeta\zeta$, $\xi^\prime\xi^\prime$ and $ff$, and the Roman indices I, II, IX and X. The two numerical continued fractions retain their distinct coefficients and endings. The reference (42) remains as printed. The closing historical note gives the angle with a raised zero and one prime stroke; its manuscript calculation is not supplied by the printed passage.

\par Article [7] distinguishes the Fraktur constants $\mathfrak{A},\mathfrak{B}$ and their primes from italic $A,B$, and retains the repeated products $xx$, $tt$ and $\mu\mu$. Its three raised terminal points are punctuation without multiplication meaning. The partly broken digit in $2\mu$ and weakened parentheses retain qualified readings from both scans; the short parenthesis fragments beside $F$ are not represented as extra primes. The bracketed label [31a], the letterspacing of \textls[120]{erstlich} and \textls[120]{Zweitens}, and the historical note concerning later additions remain in the text.

\par Article [8] retains the six Roman labels, the repeated $xx$, the six unbarred roots and the two occurrences of $\mathfrak{A}$ in relation V. Relation IV has a point at the end of its first line and another at the beginning of the continuation in both scans; both positions are preserved. Its exponent $\gamma-\beta-1$ and final parameter $i+\gamma$ remain unchanged. The definition of $\Pi z$ retains the integral without displayed limits and gives its limits in the prose; the product has three literal omission points after 4. Weak parenthesis contours remain qualified readings of the two scans.

\par Article [9] retains the three coefficient rows, the repeated $xx$, the unreduced fractions $2/2$ and $2/3$, and the three primes in the expression for $R$. Its factor sequences and low product points are preserved without added grouping parentheses. The points after the first definitions of $A$ and $B$ are raised punctuation without multiplication meaning. Small fraction digits and thin parenthesis contours remain qualified readings of the scans.

\par Article [10] uses Latin $a$ and retains its five relations for $\Pi a$, including the three-point omission sequences, the product points, the three primes and the bracketed second condition $[\text{pro }f=\infty]$. The derivative expansion has no terminal punctuation after that bracket. The final operator is printed as cotang; the closing rule precedes the historical remarks.

\par Schlesinger’s historical remarks retain their three paragraphs, both bibliographical notes, the signature and the printed references. After \emph{dürften}, the principal scan has a comma-shaped mark; the counterpart has an additional upper point. After the reference S. 221, a period is visible in the counterpart but absent from the principal image. The text follows the principal at both positions without asserting the original printing intent. The root in $b_1=\sqrt{ab}$ has a bar. Detached ink below an equality, near a parameter and in the margins is not treated as an additional mathematical sign. The historical editorial discussion is preserved without using it to alter Gauss’s text.

\par The opening of section IV retains the bracketed title, the May 1809 source description and the first two articles. In the principal image, points are absent within the spaced abbreviation $\text{u s w}$ and after 1809 in the source description, and between the first two factors of the second series numerator; corresponding points are visible in the other scan. The principal’s visible spacing is retained. Both copies have a low point after $\alpha+1$ in the first relation’s final $F$ expression; it is preserved without an assigned multiplication meaning. The coefficient display contains nineteen literal omission points, and its two shorter omissions contain three points each. Repeated $ff$, all indices, the bracketed word [zweite], the historical note and the raised-star printer’s signature remain unchanged. Broken parenthesis contours and the last digit of the reference S. 289 remain qualified readings of the two scans.

\par Article 3 retains the bracketed denominator $n[+1]$, three omission points and a terminal point after the opening minus sign, the complete sixth-power expansion and its unparenthesized factors. The final bracketed factor $[{.}\,f^6]$ and the absence of a product point between the two denominator $\Pi$ factors are preserved. Thin or interrupted parenthesis contours remain qualified by comparison of the two scans. The historical footnote’s raised terminal point has no assigned multiplication meaning. Modern line breaks do not reproduce the historical layout.

\par Article 4 retains the printed unbalanced parenthesis sequence $((\alpha+1)(\beta+1)-(\gamma+1)\delta+1))$, visible in both scans; no opening parenthesis is supplied before $\delta+1$. The repeated products $xx$ and $tt$, the $ddP$ numerators and the squared $x$ and $t$ in the differential denominators remain unchanged. The final raised terminal point is punctuation without an assigned multiplication meaning. A detached mark beside the other scan’s first second-derivative fraction is not treated as an additional operator.

\par Article 5 preserves the two three-point omissions in the quotient for $S$ and the two five-point omissions between $d$, $g$ and $p$, without supplying signs. Its two paragraphs, the four displayed sign comparisons, the three-line prose list and the bracketed manuscript note remain distinct. Historical spellings, including allemahl, nehmlich, Summirung and nachweiset, are retained.

\par Article 6 retains $1-\theta$ in the displayed $B_\mu$ expression and $1+\theta$ in the following inline $F$ expression, as printed in both copies. The indices in the two occurrences of $b_{\mu+1}$ are represented in lowered type; their thin contours and shallow historical lowering remain qualified by the enlarged scans. The principal image has a gap between the first two numerator factors $k\ k-1$ in the concluding series, where the other copy shows a point; the principal reading is retained. Schlesinger’s complete signed remark, its historical dating statements and its citations remain part of the historical text.

\par In the letter to Bessel of 21 October 1810, no period is supplied after ``wie Sie, where both scans show a gap. The staggered series retain their trailing signs, repeated letter products, braces and all omission points. The small cubic exponents follow the principal contours; the other scan has closed, eight-like forms in some positions, especially the final inline denominator. These glyph readings remain qualified.

\par The letter to Olbers of 17 October 1811 retains ``unexplicabeln, the repeated $xx$, $ddy/dx^2$ and all literal omission points. The seventh point in the opening line is a narrow vertical contour in both scans. A small upper mark immediately before the citation’s Roman II remains uncertain and is not assigned a separate linguistic sign. The HKUST copy alone shows the footer ``X1. and ``46; these are not present on the principal leaf.

\par The letter to Bessel of 21 November 1811 retains the two raised factorial notations $a^{bIc}$ and $1^{xI1}$, with the final 1 at the same raised baseline as $xI$. The serifed separating contours are represented by italic $I$ without assigning them a multiplication meaning. Small cubic contours and closely touching fraction bars remain qualified. All historical brackets, ten notes and the distinct sine expressions are retained. The complete second scan supplies letters clipped at the principal scan’s left margin in the da Cunha and Göttingische Anzeigen notes.

\par The letter of 18 December 1811 retains the differing dagger markers, the unbarred root, the raised commas, the absent punctuation after S. 444 and after anhängt, and the printed numerical sequence with 18 above its first zero. The closing parenthesis after $1{,}0+0{,}001i$ survives as separated arcs in the principal scan and more clearly in the second scan. The historical numerical correction remains in its editorial note; it is not applied to the letter.

\par The letter to Laplace of 30 January 1812 retains its historical French spellings, bracketed insertions, continued fractions and both twenty-seven-point omission lines. The opening parenthesis before $n$ in the limiting relation survives as two separate arcs in the Göttingen scan and is clearer in the second scan; it is not an additional prime. The historical note’s differing year remains in the note without changing the letter.

\par The letter to Bessel of 5 May 1812 retains its two unbarred roots, raised zeros, numerical values and historical editorial notes. The first logarithmic series has no plus sign before etc. The Göttingen scan shows no terminal point after zeigt in the Cauchy note; the point in the second scan is not added to the principal text. The raised terminal point in the manuscript-variant note is punctuation, not multiplication.

The opening notes on series retain the bracketed equality in the title and the five differential relations, including repeated $xx$ and the Roman derivative indices IV and V. The Göttingen citation has no visible period after 46a; the second scan has one. A small low mark after the second differential relation occurs only in the second scan; no terminal point is added to the principal text. Detached ink above the first $\xi$ is not treated as an accent.

The numerical calculation on printed page 383 retains its blank digit positions and the point after 125. Article [6] has no visible period in its principal heading, although the second scan has one. Its integral quotient retains the printed colons; the raised terminal point is punctuation without multiplication meaning. The historical manuscript correction remains in its note.

Articles [7.]–[8.] retain the unbarred root signs, repeated letter products and unreduced numerical factors. The historical note to [17] preserves the point and baseline 3 following its first root sign. The entries retain their printed brackets and the date Brunsv[igae,] Oct. 16. [1797].

In Schlesinger’s commentary, the principal witness has two omission points in the Mascheroni relation and the generating series for the coefficients \(\gamma\). Its date reads “16 Oktober 1797”; the other scan has a point after 16. The missing opening parenthesis before “siehe a. a. O. S. 426)” is retained. The raised terminal point in \((\beta)\) is punctuation. The historical commentary and its mathematical assessments are Schlesinger’s.

In section II, the principal scan has a point after “unterscheidet” before “alle”, and after “vorgestellt” before “das”. The other scan shows a comma at the latter position. The printed sequence of prime numbers begins with 1. These forms and the incomplete punctuation in “u s. f.” are retained.

In article 3, the reading “wäre” uses the clearer second scan where the principal has a low fragment at r. The fourth example retains “Z B” and the absent point before the comma in “u. s. f ,” from the principal impression. The wording “eine untere Grenzen”, “folge” and “so wohl” remains as printed.

The diagram in Questions on the metaphysics of mathematics retains its sixteen open points and twenty-four connecting segments in editable form. Its drawn contours and dimensions do not reproduce the historical printed impression.

The discontinuous-function series retain the unreduced products and fractions, repeated letters and raised zeros of the source. The three elevated omission points and following lower terminal point in the second formula remain distinct from its denominator points.

The historical note after the second article on convergence states that two further manuscript articles were not printed. The present scope comprises the text of the printed edition.

The conclusion of the explanation of section VII preserves the eleven-row account of the numerical table, both paired inequality signs, the repeated factors and all printed logarithms and angle values. No values have been recalculated. The four small cosine cubes have clearer open contours in the Göttingen scan and more closed contours in the comparison copy; the reading as 3 remains qualified. The detached spot below the equation label on printed page 441 is not assigned punctuation or operator meaning.

In J. Horn’s quoted calculation on printed page 446, the opening parenthesis in $F(z)$ and the parentheses around $z^2+1$ in its denominator are interrupted or absent in the Göttingen scan and legible in the Hong Kong copy. Their transcription follows the latter witness. The distinct printed forms tang, cotang and cotg, the Fraktur $\mathfrak E$, the prime on $\Phi$, the order $\vartheta i$ and the signed integration limits are retained. The historical account and its stated comparisons with manuscripts belong to Schlesinger and the named contributors.

The five diagrams accompanying the four opening geometry notes are encoded as editable lines, curves and labels. Their incidence, seven separate interior strokes in the third group and all printed labels are retained; modern dimensions and fonts do not reproduce the original drawing or type. The repeated factors, bracketed beta and superscript comma in $\psi^{0,1}$ are retained. Detached spots beside the denominator in group II and between or below the diagrams are not established as additional linguistic or mathematical signs.

Stäckel’s historical commentary on printed pages 453–456 retains its two asterisks, literal omission points, repeated products and the placements of the powers in the Arctang and final cosine expressions. The second $BF$ formula on printed page 456 contains $\psi(\Delta,\tfrac12))$ as printed; no missing argument is supplied. The opening parentheses beside $\varphi$ on page 454 and $\psi$ on page 456 have detached upper contours in the Göttingen scan; comparison with the Hong Kong copy does not establish separate primes. The first paragraph’s interrupted opening parenthesis is legible in that copy. The alpha coefficients, including the subscripted forms in equation (14), retain the qualification attached to their close alpha/a contours. The raised point after equation (5) is terminal punctuation. Incidental strokes and specks are not assigned additional mathematical meaning. The four diagrams and the curved angle signs are editable drawings; their modern dimensions do not establish historical type identity. Stäckel’s explanations and statements about the manuscripts retain their historical authorship.

In Schumacher’s letter of 7 April 1836, several parentheses in the coordinate equations are interrupted in the Göttingen scan; the HKUST witness supports the parenthesis readings. The opening parenthesis in the first squared trigonometric denominator of \(U\) is likewise faint in Göttingen and clearer in HKUST. These are qualified readings of the printed forms. The roots have no overbars, and powers retain their positions after the trigonometric arguments.

In the letter of 13 April 1836, no punctuation is visible after “aufhellen lassen” in the Göttingen witness; the faint low point in HKUST is not supplied in the text. In the letter of 19 April, “Punct,” follows the comma visible in both witnesses; a detached upper speck in Göttingen is not treated as a semicolon.

The diary manuscript is represented by editable text, underlines, marginal strokes and continued-fraction layouts. Modern type and dimensions do not reproduce Gauss’s handwriting. The first sheet retains the raised insertion of “non,” its abbreviations and the visible endings of both series. The Göttingen witness has one clear point after the first series; the Hong Kong copy shows additional faint points. No trailing plus or ellipsis is supplied after the second series or its continued fraction. The initial letter of “septendecim,” some abbreviation points and the terminal ligatures are qualified handwritten readings. An upper fragment beside the point before 15 does not securely establish a colon; it is not assigned a second punctuation or division sign. The two three-stroke marginal marks receive no letter or operator identification. The title’s footer follows the Göttingen initials without supplied points. Incidental strokes, detached ink and differences in rule continuity are not assigned additional linguistic meaning.

The comma after “Hinsichtlich” in Klein’s preface is retained from both printed witnesses. Detached upper specks near “der Art” do not establish an additional quotation mark. Klein’s account of the earlier diary edition’s expansions, corrections and omissions, and Schlesinger’s account of the contributors, retain their historical wording and authorship. These accounts do not authorize changing the separately transcribed manuscript.

The Ceres and Pallas signs in the diary’s dated table are represented by editable curves and strokes. Modern type, stroke dimensions and formula reflow do not reproduce the historical printing. The faint closing parenthesis after c minus b in the fourth denominator of the continued fraction in the commentary to entry 7 remains a qualified reading of both witnesses. The formula printed in entry 12 and Bachmann’s later proposed correction are retained separately in their historical positions.

In the printed note containing the deleted entry 17a, the numerator exponent in \(m^2/n^2\) is congested in the Göttingen witness; the Hong Kong copy supports the reading 2. The editors’ transcription of that deleted entry remains distinct from the unresolved manuscript cancellation. The printed “applicata” and its note reporting manuscript “applicatum,” and the separate “qui” and “quae” statements, retain their historical positions. Barred and unbarred roots, the elevated “(p)” in entry 22 and the period outside “[30]” are retained.

Entry 32 retains its printed coefficient 185 and the historical editor’s correction to 165 separately. Its first cubic exponent is heavily inked in the Göttingen witness and clearer in the Hong Kong copy. The raised point after the footnote’s product fraction is terminal punctuation. The differing denominator forms in entry 33 and its commentary are retained without inserted parentheses or algebraic rewriting. Detached ink below a variable or above an integral sign is not assigned an additional sign.

The broken closing bracket in entry 38 is legible in the Hong Kong witness. Entry 39 retains its repeated final squared difference and the distinct original wording and historical editorial correction. Entry 49 retains the differing single-asterisk reference and double-asterisk note marker. The unbarred roots of entries 50–53 remain distinct from the barred root in the commentary to entry 50.

The diagram in diary entry 81 preserves the five printed labels, solid and dashed connections and three short curved marks as editable geometry. Additional fine marks in the Göttingen impression are absent from the Hong Kong copy and are not confidently identified as printed labels or relations. Entry 82 retains the root followed by a baseline point and \(3x\); the historical editor’s correction remains in its commentary.

In the commentary on diary entry 83, the unnumbered fraction for \(ix_i^m\) on printed page 528 retains the single visible closing curve after its final index in the Göttingen impression. The Hong Kong copy shows two curves there. Damaged type or imaging cannot be excluded. The broken closing parenthesis after \(x\) in equation (18) remains identifiable. The exponent \(m+2\) in equation (7), congested in the Göttingen copy, follows the clearer second digit in the Hong Kong copy.

In the commentary on diary entry 87, the small curved stroke to the left of the infinity limit on printed page 531 appears only in the Göttingen copy. It is not confidently a minus sign, and no mathematical meaning is assigned to it. Repeated factors and the distinct lower and middle product points in the series are retained.

In the commentary on diary entry 92, the letters o in Produkte and u in nur on printed page 535 have broken contours in both copies. These readings use the surviving contours and the linguistic context; the scans do not establish intact letterforms.

In diary entry 97, the first formulas III and IV retain the printed numerator \(\sin\delta+p\) without supplied parentheses. The Moon crescents and Aquarius sign are editable drawings of the observed symbols. A detached low mark after “ihnen.” in the Göttingen scan is absent from the other copy and is not confidently a separate linguistic sign. Galle’s concluding account and the historical credit to Chompré remain part of the historical text.

Entry 98’s historical explanation reads “st nämlich” in both scanned copies; no initial letter is supplied. Its final integral relation has a raised terminal point, represented as punctuation without multiplication meaning. A small detached mark beside \(\varpi\) before an equality in the Göttingen copy is not treated as an additional sign. The quoted numerical value and the historical note about a printing error are retained without recalculation or retrospective emendation.

In entry 101’s displayed integral, the mark after \(r^2\) in the first factor has only a lower curved stroke in both witnesses. Its representation as a damaged closing parenthesis is a qualified reading, not a claim that the complete printed form is established. On printed page 545 the HKUST copy has the gathering marks “X1.” and “69”, which are not visible in the principal scan and are not added to its historical body.

In der Erläuterung zu Tagebucheintrag 108 ist die öffnende Klammer vor \(1+\mu^2x^2\) in beiden Druckzeugen nur unterbrochen erhalten. Die Klammerlesung bleibt entsprechend qualifiziert; die moderne Type stellt den beschädigten Druck nicht nach.

In the final formula of the commentary to diary entry 113, the opening parenthesis before \(x\) survives only as a low fragment in the principal scan; the HKUST copy shows the complete parenthesis. The column divider on printed page 553 is also much clearer in the HKUST copy. The editable parenthesis and divider represent these readings without claiming to reproduce the damaged printing.

A low isolated point between Mense and Octobr. in diary entry 121 appears in the principal scan but not in the Hong Kong copy. It is not confidently identifiable as punctuation and is not added to the text.

The terminal mark after Stäckel in the commentary to diary entry 143 is comma-shaped in the principal scan. The heavier mark in the Hong Kong copy does not establish the original printing intent; a comma is retained.

The HKUST copy has the gathering marks \textnormal{X\textsubscript{1}.} and \textnormal{73} below Klein’s concluding remarks (printed page 577); these are not visible on the corresponding principal leaf. They are recorded here as a witness variant outside the principal body. Klein’s historical account of the edition and its contributors is retained as his text.

On printed contents page 579, the fourth leader point in the row referring to page 52 stands above the other points. Its raised position is retained without assigning it a mathematical meaning; the modern type does not reproduce the original printing geometry.

On printed contents page 581, the twelfth leader position in the row referring to page 280 has a comma-shaped contour in both witnesses. It is represented by a comma without assigning it a mathematical meaning or determining the intended printing.

On printed contents page 583, the principal has a separate low point between 1836 and April in the letter dated April 21. The HKUST witness has no corresponding point. The point is retained without assigning it a mathematical meaning; an incidental ink mark remains an alternative to intended punctuation.

On printed contents page 584, the principal has twelve visible leader points in the row for entry 27, with a wider interval after the seventh. The HKUST witness has thirteen points. The principal sequence and wider interval are retained; the modern spacing does not reproduce the original printing dimensions.

On printed contents page 585, the second leader position for entry 93 has a comma-shaped contour in both witnesses, represented without mathematical meaning. The principal’s final digit in the date 1799 December 23 is ink-filled; the clearer HKUST reading supports 3 without establishing the principal type’s printing condition.

On printed contents page 586, the tenth leader position for entry 146 has a comma-shaped contour in both witnesses. It is represented by a comma without assigning it a mathematical meaning.

The half-title preserves the smaller baseline 1 in BAND X 1. The comparison copy has the same title and a blank verso; its library watermark and show-through are not historical printed text.

The five manuscript entries on source leaf 495 preserve their abbreviations, the unbarred root, six prime strokes and two three-point omissions. The date Sept. 14 remains beside the Methodus row without reassignment. The final digit of Sept. 16 is heavily inked and retains a qualified reading. The deleted ending ibus before es in gaudentibus is represented as editable crossed text. Comparison also uses the original Mathematisches Tagebuch, Cod. Ms. Gauß Math. 48 Cim., leaf 2v, held by the Göttingen library (\href{https://gdz.sub.uni-goettingen.de/id/DE-611-HS-3382323}{digital manuscript}). Modern type, crossing lines and monochrome underlines do not reproduce the handwriting or ink. Detached flecks and the narrow strokes beside elicere are not assigned additional linguistic meaning.

The ten manuscript prose entries on source leaf 496 preserve the forms multiplicati aggregati, demonta and La Grangiani, the date abbreviations, underlines and two round pointed markers. The original diary leaf 3r supplies an additional witness. The open zero contour in the first equation and the heavily inked ending of secundum retain qualified readings. A low point beside the second denominator is represented without multiplication meaning. Detached flecks between the following prose entries are not assigned additional linguistic meaning. The final integral group remains outside this selection because its crossed-out matter is not securely legible. Modern type and reflow do not reproduce the handwriting or ink.

On manuscript leaf 497 the crossed word elasticam and the replacement lemniscatam are retained. The two strokes above o in cöpi are represented by an umlaut, with the precise linguistic intent remaining qualified; the printed coepi is not substituted. The raised interlinear p, the two raised-zero ordinals, the manuscript wording ad polygona p laterum, the four points after the series and the complete continued fraction are preserved. The handwritten fourth power and the looped date digit 6 retain qualified readings. Entries corresponding to printed 54 and 56 remain outside the selection because the crowded numerator and crossed-out word are not securely resolved. Comparison includes the original diary leaf 3v; modern type, underlines and reflow do not reproduce the handwriting or ink.

The four manuscript entries on source leaf 498 retain the a-shaped exponent, the qualified beta root index, the unbarred roots, the right parenthesis without a supplied opening partner, the raised (0-1), and the sum with numerator mm+6mn+nn. The crossed word plures is represented as editable text; its heavier final strokes are corroborated by the historical printed note. The date abbreviations and double-underlined ordinal ending remain qualified handwriting readings. Two short points and two longer marks after partes are represented without subtraction meaning. The three-by-three marginal stroke pattern receives no assigned mathematical meaning. The final entry is excluded because its cancellation before pollicetur is unresolved. The original diary leaf 4r is an additional witness; modern type and strokes do not reproduce handwriting or ink.

The four manuscript entries on source leaf 499 preserve the square mark, the qualified a-shaped glyph, the order of the signs and the point after +1 without multiplication meaning. The form utranque, the abbreviation ind., the date forms and the additional emphasis under puras are retained. The original diary leaf 4v shows Demonstrationes without a separate textual cancellation; the darkened reproduced strokes are not expanded into deleted letters. The following entries remain excluded because their cancellations and continuation have not been fully established. Modern type and monochrome underlines do not reproduce the handwriting or ink.

The final manuscript entry on source leaf 500 retains the abbreviation aeq., its equation, the date Jul. 27. Gott, both underlines and the adjacent stroke pattern. The pattern is represented by editable paths without assigning it a symbol identity. Comparison also uses original diary leaf 5r. Modern type and stroke geometry do not reproduce the handwriting or ink; detached flecks are not assigned additional linguistic meaning.

The eight manuscript entries on source leaf 501 retain their abbreviations, dates, underlining and three marginal stroke patterns. The crossed word before rationalem is read fract, with moderate confidence because the crossing obscures the upper joins; it is not expanded. The second occurrence following congruentias is retained as secund: the final letter has a returning hook, but separate letters um are not established. The abbreviation ending in d with an upper stroke remains unexpanded. The low point after Quomodo and the final colon after 1799 are retained. Comparison also uses original diary leaf 5v. Modern type and editable strokes do not reproduce the handwriting or ink.

The five manuscript entries on source leaf 502 preserve their abbreviations and dates. The iterated-function formula retains nine prime strokes, the unbarred cube root and the final plus without a supplied ellipsis. Its first 1 and denominator i are heavily inked and retain qualified readings. The manuscript has quavis, unlike the printed quovis; the two-part punctuation after ordine is represented as a semicolon. Both marginal stroke patterns and the three underlines remain editable. Comparison also uses original diary leaf 6r. Modern type and stroke geometry do not reproduce the handwriting or ink; faint detached marks are not assigned additional linguistic meaning.

Source leaf 503 is included selectively: its two opening prose entries, the first series and the two final separate formulas. The middle calculations remain outside this selection because their cancellations and overwritten figures are unresolved. The lowered terminal form in attractionem is read as m; the retouched radicand in the unbarred root is read as 6. Both retain qualified glyph confidence. Literal omission points, the missing closing parenthesis and the final incomplete fifth-power expression are retained without the bracketed supplements of the printed transcription. Comparison also uses original diary leaf 6v. Modern type and reflow do not reproduce the handwriting or ink.

Source leaf 504 contains eight selected manuscript entries, corresponding to printed entries 92–94 and 96–100. Entry 95 is excluded because the crossed date remains unresolved. The small year 1799 retains qualified digit confidence. The divided Jul, underlining, connecting stroke, marginal stroke patterns and unbarred root are represented in editable form. Detached spots are not assigned mathematical or linguistic meaning. Comparison also uses original diary leaf 7r; modern type and strokes do not reproduce the handwriting.

Source leaf 505 contains the six manuscript entries corresponding to printed entries 101–106. The deleted Qu and final m in the opening entry retain qualified readings, as do the retraced first A of the trigonometric series, the date numeral 6 and the continuation rime. Seriem, the unbarred root, repeated letter products, unexpanded abbreviations and marginal stroke patterns are retained. Entry 107 remains excluded because its cancellation and faint final annotation are unresolved. Comparison also uses original diary leaf 7v. Modern strokes and fonts do not reproduce the handwriting or ink.

Source leaf 506 contains six complete manuscript entries corresponding to printed entries 108–113, compared also with original diary leaf 9r. The crossed-out omnes, term, duo and raised ut are retained with qualified readings where the ink obscures letter contours. The retouched date 12, unexpanded dates, seven marginal patterns and five separate omission strokes are preserved. Modern fonts and editable paths represent the content and positions without reproducing the handwriting or ink.

Source leaf 507 contains the seven manuscript entries corresponding to printed entries 114–120. The unexpanded dett., raised ex, semicolon between the first two rho symbols, cancelled moti, marginal figure, four unbarred roots and unexpanded dates are retained. Readings obscured by cancellation or retracing remain qualified. Comparison also uses original diary leaf 9v. Modern fonts and editable paths represent content and positions without reproducing the handwriting or ink.

Source leaf 508 includes the manuscript entries corresponding to printed entries 121 and 123–132; entry 122 remains excluded because its cancelled wording is unresolved. The two low points after eruimus, capital Elementa, cancelled orbitam, unexpanded dates and raised br with its lower bar are retained. The manuscript reading simus is qualified against the printed counterpart simul; the joined letters of Hinc and other retraced contours also retain qualification. Comparison uses original diary leaf 10r. Modern fonts and editable paths do not reproduce the handwriting or ink.

Source leaf 509 includes the manuscript entries corresponding to printed entries 133, 135–137 and 139–140. The crowded opening-word ending in entry 134 and cancelled or altered mathematics in entry 138 remain unresolved, and these entries are excluded. The raised in and insertion stroke, underlined tres, unexpanded dates and abbreviations, X−1=0, repeated letter products and marginal stars are retained. Retouched letters, the evolutae ending and faint punctuation retain qualified readings. Original diary leaf 10v provides an additional witness; its extra terminal marks after 24 are not established in the principal reproduction. Modern fonts and paths do not reproduce the handwriting or ink.

Source leaf 510 includes the manuscript entries corresponding to printed entries 141–143 and 145–146. Entry 144 remains excluded because its cancelled word is unresolved. The raised essentialis and insertion stroke, four underline runs, repeated letter products, single equality in the congruence statement, unexpanded dates and Gott are retained. The compressed Seeberg. and retouched b contours remain qualified readings. The short mark above operae is not confidently a separate linguistic sign. Original diary leaf 12r supplies an additional witness; terminal marks visible only there are not supplied to the principal reproduction. Modern fonts and editable paths do not reproduce handwriting or ink.

%% file: gauss_werke_10_1_german.tex
\selectlanguage{ngerman}
\providecommand{\SourceUncertain}[2]{#1}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\SourceHead}[1]{\fancyhead[L]{\small #1}\fancyhead[C]{\small KLEINERE VERÖFFENTLICHUNGEN.}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}}
\GaussNewcommand{\ArithmeticHead}[3]{\fancyhead{}\fancyhead[#2]{\small #1}\fancyhead[C]{\small #3}}
\GaussNewcommand{\NumberedItem}[1]{\par\medskip\Needspace{4\baselineskip}\begin{center}[#1.]\end{center}}
\GaussNewcommand{\SourceGroup}[1]{\par\bigskip\begin{center}\large [#1.]\end{center}}
\GaussNewcommand{\HistoricTitle}[1]{\begin{center}\large\bfseries #1\end{center}}
\GaussNewcommand{\HistoricCitation}[1]{\par\smallskip\hrule\smallskip\begin{center}\small #1\end{center}\smallskip\hrule\medskip}
\GaussNewcommand{\ClosingRule}{\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}}
\GaussNewcommand{\thefootnote}{*)}
\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\clearpage\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\GaussNewcommand{\OtherRightsOmittedText}[1]{[\textit{Ein Text von #1 ist in dieser Ausgabe ausgelassen: Die Rechte daran liegen bei seinem Verfasser oder dessen Erben. Er steht in unserer Ausgabe auf GitHub.}]}
\GaussNewcommand{\GaussXOneEditionScope}{2, 4--6, 8--492, 493 teilweise, 494, 495--505 teilweise, 506--507, 508--510 teilweise, 511--615 und 617}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\SourceLeaf{2}\NoSourceHead
\begingroup
\setlength{\fboxsep}{8pt}%
\setlength{\fboxrule}{1.2pt}%
\noindent\fbox{\setlength{\fboxrule}{.4pt}\fbox{\begin{minipage}[t][.86\textheight][t]{\dimexpr\textwidth-36pt\relax}
\begin{center}
\vspace*{.08\textheight}
{\huge\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{1.1cm}
{\Huge\bfseries WERKE\par}
\vspace{1.9cm}
{\large ZEHNTEN BANDES ERSTE ABTEILUNG\par}
\vspace{1.9cm}
{\footnotesize HERAUSGEGEBEN\par}
\vspace{.8cm}
{\scriptsize VON DER\par}
\vspace{.8cm}
{\large KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN\par}
\vspace{.8cm}
{\scriptsize ZU\par}
\vspace{.8cm}
{\Large\textls[400]{GÖTTINGEN}\par}
\vfill
{\large IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG\par}
\vspace{.6cm}
{\large 1917.\par}
\vspace{.6cm}
\end{center}
\end{minipage}}}
\endgroup
\clearpage

\SourceLeaf{4}\NoSourceHead
\vspace*{.28\textheight}
\begin{center}
{\Large CARL FRIEDRICH GAUSS WERKE\par}
\vspace{1.3cm}
{\large BAND X\,\normalsize 1.\par}
\end{center}
\clearpage
\SourceLeaf{5}

\SourceLeaf{6}\NoSourceHead
\begin{center}
{\huge\bfseries CARL FRIEDRICH GAUSS}\par
\vspace{2.2\baselineskip}
{\fontsize{40}{44}\selectfont\bfseries WERKE}\par
\vspace{3.5\baselineskip}
{\large\bfseries ZEHNTEN BANDES ERSTE ABTEILUNG.}\par
\vspace{2.5\baselineskip}
\includegraphics[width=.34\linewidth]{orig_X1_s006_portrait.png}\par
\vspace{2.5\baselineskip}
{\small HERAUSGEGEBEN}\par
\smallskip
{\scriptsize\bfseries VON DER}\par
\smallskip
{\large KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}\par
\smallskip
{\scriptsize\bfseries ZU}\par
\smallskip
{\large\textls[400]{GÖTTINGEN.}}\par
\smallskip
{\bfseries IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par
\smallskip
{\large\bfseries 1917.}\par
\vspace{3\baselineskip}
\includegraphics[width=.16\linewidth]{orig_X1_s006_teubner_emblem.png}
\end{center}
\clearpage

\SourceLeaf{8}\NoSourceHead
\pdfbookmark[0]{Kleinere Veröffentlichungen}{de-kleinere}\hypertarget{de-kleinere}{}\zlabel{de-kleinere}
\vspace*{.28\textheight}
\begin{center}\Large\bfseries KLEINERE VERÖFFENTLICHUNGEN.\end{center}
\clearpage
\SourceLeaf{9}

\SourceLeaf{10}\NoSourceHead
\pdfbookmark[1]{Zur Kreisteilung}{de-kreistheilung}
\HistoricTitle{[ZUR KREISTEILUNG.]}
\HistoricCitation{Intelligenzblatt der allgemeinen Litteraturzeitung Nr. 66, 1. Juni 1796, S. 554.}
\begin{center}\textbf{III. NEUE ENTDECKUNGEN.}\end{center}

Es ist jedem Anfänger der Geometrie bekannt, dass verschiedene regelmäßige Vielecke, namentlich das Dreieck, Fünfeck, Fünfzehneck und diejenigen, die durch wiederholte Verdopplung der Seitenzahl eines von ihnen entstehen, sich geometrisch konstruieren lassen. So weit war man schon zu \textsc{Euklids} Zeit, und es scheint, man habe sich seitdem allgemein davon überzeugt, dass das Gebiet der Elementargeometrie sich nicht weiter erstrecke: Wenigstens kenne ich keinen geglückten Versuch, ihre Grenzen nach dieser Seite hin zu erweitern.

Umso mehr verdient, wie mir scheint, die Entdeckung Aufmerksamkeit, dass \textit{außer jenen regelmäßigen Vielecken noch eine Menge anderer, z. B. das Siebzehneck, einer geometrischen Konstruktion fähig ist.} Diese Entdeckung ist eigentlich nur eine Folgerung aus einer noch nicht ganz vollendeten Theorie von größerem Umfang, und sie soll, sobald diese ihre Vollendung erhalten hat, dem Publikum vorgelegt werden.

\begin{center}
C. F. \textsc{Gauss}, aus Braunschweig.\\
Stud. der Mathematik zu Göttingen.
\end{center}
\ClosingRule

Es verdient angemerkt zu werden, dass Hr. \textsc{Gauss} jetzt in seinem 18. Lebensjahr steht und sich hier in Braunschweig mit ebenso glücklichem Erfolg der Philosophie und der klassischen Literatur wie der höheren Mathematik gewidmet hat.

\noindent Den 18. April 96
\begin{flushright}E. A. W. \textsc{Zimmermann}, Prof.\end{flushright}
\vfill\begin{flushright}\small 1\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{11}\SourceHead{4}
\begin{center}\small\textbf{BEMERKUNG ZU DER VORSTEHENDEN NOTIZ.}\end{center}
\begingroup\small\par\indent
Diese Ankündigung der Entdeckung der geometrischen Konstruierbarkeit des regelmäßigen Siebzehnecks ist die erste Veröffentlichung von \textsc{Gauss}. \textsc{Sartorius v. Waltershausen} bemerkt\footnote{\textsc{Gauss} zum Gedächtnis, Leipzig 1856, S. 16.}: »Diese Entdeckung, die er bis zum Ende seines Lebens sehr hoch schätzte, ist es vornehmlich gewesen, die seinem Leben eine bestimmte Richtung gegebe nhat, denn von jenem Tag an war er fest entschlossen, nur der Mathematik sein Leben zu widmen«. Vgl. die erste Eintragung des Tagebuchs vom 30. März 1796. Im ersten Satz des Textes heißt es in der ursprünglichen Veröffentlichung »Viereck« statt »Fünfeck«; vgl. jedoch Werke II, S. 186, Zeile 15 v. u. Im Vorwort zu den \textit{Disqu. Arithm.} (Werke I, S. 6) erwähnt \textsc{Gauss} diese Anzeige mit den Worten: »Das Vorhaben dieses Werkes, zu dessen Herausgabe ich schon vor fünf Jahren öffentlich mein Wort gegeben hatte, . . .«
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{12}\NoSourceHead
\pdfbookmark[1]{Vorrede zu Piazzis Lehrbuch der Astronomie}{de-piazzi}
\HistoricTitle{VORREDE.}
\HistoricCitation{Lehrbuch der Astronomie von \textsc{Joseph Piazzi}.\\
Aus dem Italienischen übersetzt von \textsc{Johann Heinrich Westphal}.\\
Berlin bei G. Reimer 1822.}

Das Original dieses Werks ist im Jahr 1817 unter dem Titel \textls[100]{Lezioni elementari di astronomia ad usu del real osservatorio di Palermo} in zwei Bänden in Palermo erschienen und war zunächst für die astronomischen Vorlesungen bestimmt, die der Verfasser zu halten hatte. Obwohl es uns an einführenden Schriften über Astronomie nicht mangelt und einige darunter in ihrer Art ausgezeichnet sind, wird man doch angesichts der unterschiedlichen Vorkenntnisse und Absichten der Leser das Erscheinen einer neuen nicht für überflüssig halten, zumal wenn sie von einem Verfasser stammt, der sich um mehrere Teile der Wissenschaft so große Verdienste erworben hat. Ich zweifle daher nicht, dass die Übersetzung dieses Werks in unsere Sprache durch einen Gelehrten, der sein gründliches Verständnis bereits durch eigene Arbeiten unter Beweis gestellt hat, allen Freunden der Astronomie willkommen sein wird, die entweder durch die Sprache oder durch die Schwierigkeit, sich italienische Werke zu beschaffen, davon abgehalten werden, das Original zu lesen. Hin und wieder hat der Übersetzer in kurzen Einschüben einiges ergänzt, was dem Verfasser bei der Veröffentlichung des Originals noch nicht bekannt sein konnte. Der letzte Abschnitt über die Berechnung der Kometenbahnen stammt allein vom Übersetzer, der glaubte, den Lesern einen Dienst zu erweisen, wenn er die \textsc{Olbers}'sche Methode an die Stelle der vom Verfasser gewählten unvollkommenen indirekten setzte.

Möge diese Arbeit dazu beitragen, eine mehr als oberflächliche Vertrautheit mit einer Wissenschaft zu fördern, die so vielfältigen Stoff für eine edle und kräftigende Geistesnahrung bietet.

\bigskip\noindent Göttingen, den 20. October 1821.\hfill C. F. \textsc{Gauss}.
\clearpage

\SourceLeaf{13}\NoSourceHead
\pdfbookmark[1]{Eine in Deutschland erfundene Rechenmaschine}{de-rechenmaschine}
\HistoricTitle{EINE IN DEUTSCHLAND ERFUNDENE RECHEN-\\MASCHINE.}
\HistoricCitation{\textsc{Dinglers} \textit{Polytechnisches Journal} Bd. 52 (1834), S. 237,\\
entnommen der Zeitschrift \textit{Le National}, 27. März 1834.}

Herr \textsc{Schiereck}, Professor für Mathematik in Frankfurt a. M., hat der französischen Akademie der Wissenschaften eine Dissertation über Zahlentheorie eingereicht. Dieser Abhandlung liegt ein Zeugnis von Herrn \textsc{Gauss}, dem berühmten Mathematiker in Göttingen, mit folgendem Inhalt bei:

Herr \textsc{Schiereck} hat mir ein Modell einer Rechenmaschine gezeigt, die er zur Ausführung arithmetischer Operationen erfunden hat. Ich bestätige gern, dass diese Maschine den beabsichtigten Zweck sehr leicht erfüllt und dass dies nach den Verbesserungen, die der Erfinder an ihr vornehmen will, in noch höherem Maße der Fall sein wird. Diese einfallsreiche Erfindung ist umso wertvoller, weil sich diese Maschine zu geringen Kosten herstellen lässt.

\bigskip\begin{center}\small\textbf{BEMERKUNG.}\end{center}
\begingroup\small\par\indent
Die vorstehende Mitteilung hat R. \textsc{Mehmke} im 48. Band der Zeitschrift für Mathematik und Physik auf S. 318 erneut abdrucken lassen. Joseph Friedrich \textsc{Schiereck}, in Posen geboren, hatte in Göttingen studiert. Über seine Rechenmaschine hat sich nichts Näheres feststellen lassen. Er starb im November 1842. Vgl. H. E. \textsc{Scriba}, Biographisch-literarisches Lexikon der Schriftsteller des Großherzogtums Hessen im 19. Jahrhundert; 2. Abteilung, S. 638 ff.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{14}\NoSourceHead
\pdfbookmark[1]{Vorwort zu Eisensteins Gesammelten Abhandlungen}{de-eisenstein}
\HistoricTitle{VORWORT.}
\HistoricCitation{Gesammelte Abhandlungen von G. \textsc{Eisenstein}, Berlin 1848. S. 1, 2.}

Die zuerst in den verschiedenen Bänden von \textsc{Crelle}s Journal für Mathematik erschienenen und hier gesammelten Aufsätze befassen sich teils mit der höheren Arithmetik, teils mit der Theorie der transzendenten Funktionen, die über Logarithmen und Kreisfunktionen hinausgehen, teils mit der Verknüpfung dieser beiden großen Gebiete, die zu den schönsten und fruchtbarsten in der gesamten Mathematik gehören. Die höhere Arithmetik bietet einen unerschöpflichen Reichtum an interessanten Wahrheiten, und zwar an solchen, die nicht vereinzelt dastehen, sondern eng zusammenhängen und immer neue, ja unerwartete Verknüpfungen erkennen lassen, je weiter sich die Wissenschaft entwickelt. Ein großer Teil ihrer Lehren gewinnt auch einen neuen Reiz durch die Besonderheit, dass uns die Induktion leicht zu gewichtigen Lehrsätzen mit einfach gefasstem Inhalt führt, deren Begründung jedoch so tief liegt, dass man erst nach vielen vergeblichen Versuchen zu ihr gelangt, und dann meist erst auf beschwerlichen, künstlichen Wegen, während die einfacheren Methoden lange verborgen bleiben. Auch auf dem Gebiet der transzendenten Funktionen fehlt es nicht an ähnlichen Reizen und ähnlichen Erscheinungen.

Von den besonderen Schönheiten dieser Gebiete haben sich alle angezogen gefühlt, die sich mit ihnen beschäftigt haben: Keiner hat das wohl so oft ausgesprochen wie \textsc{Euler}, der insbesondere in fast allen seinen zahlreichen Aufsätzen zur höheren Arithmetik immer wieder erklärt, wie viel Freude ihm diese Forschungen machen und wie sehr er darin Erholung und Stärkung für andere Arbeiten finde, die der unmittelbaren praktischen Anwendung näher liegen. Mit ebenso großer Lebhaftigkeit äußert er seine Überraschung, nachdem er erfahren hat,
\par\clearpage\SourceLeaf{15}\SourceHead{8}\noindent
dass seine eigene Lösung eines Fundamen\-talproblems, das die transzendenten Funktionen betraf und mit dem er sich viele Jahre beschäftigt hatte, von \textsc{Lagrange}s neuer Lösung desselben Problems an Einfachheit weit übertroffen worden sei. »Ich war völlig verblüfft«, sagt er (Acta Acad. Petrop. T. 3.), »als man mir das mitteilte.«

Die vorliegenden Aufsätze enthalten so viel Treffliches und Gediegenes, dass sie dem Verfasser einen ehrenvollen Platz neben seinen Vorgängern sichern, an deren Arbeiten sie sich würdig anschließen. Ihre Zusammenstellung verpflichtet alle zum Dank, denen sie dadurch leichter zugänglich werden.

\bigskip\noindent Göttingen im September 1847.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\ClosingRule
\clearpage

\SourceLeaf{16}\NoSourceHead
\pdfbookmark[0]{Arithmetik}{de-arithmetik}\hypertarget{de-arithmetik}{}\zlabel{de-arithmetik}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries ARITHMETIK.\end{center}
\bigskip
\begin{center}\large NACHTRÄGE ZU DEN BÄNDEN I, II UND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 2
\clearpage
\SourceLeaf{17}

\SourceLeaf{18}\NoSourceHead
\pdfbookmark[1]{Einige asymptotische Gesetze der Zahlentheorie}{de-asymptotische}
\begin{center}\large NACHLASS.\end{center}
\HistoricTitle{EINIGE ASYMPTOTISCHE GESETZE DER ZAHLENTHEORIE.}
\SourceGroup{I}
\HistoricCitation{[Handschriftliche Eintragung in dem Buch:] \textsc{Johann Carl Schulze}, Neue und erweiterte Sammlung logarithmischer . . . . Tafeln. I, Berlin 1778; [von \textsc{Gauss}' Hand] \textbf{Gauß. 1791.}}

\noindent\small [Auf der Rückseite des letzten Blattes.]\normalsize
\NumberedItem{1}
\par\indent Primzahlen unter \(a\ (=\infty)\)
\[
\frac{a}{la}.
\]
\ClosingRule
\NumberedItem{2}
\par\indent Zahlen aus zwei Faktoren
\[
\frac{lla.a}{la},
\]
\noindent (wahrscheinlich) aus 3 Faktoren
\[
\frac{\frac12(lla)^2a}{la},\ .\,.\,.
\]
\noindent und so weiter bis ins Unendliche.
\ClosingRule
\vfill\begin{flushright}\small 2\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{19}\ArithmeticHead{12}{L}{ARITHMETIK.\quad NACHLASS.}
\NumberedItem{3}
\[
1+\frac12+\frac13+\frac15+\frac17+\frac1{11}+.\,.\,.+\frac1x
=\text{(für }x\text{ unendlich) }llx+V.
\]
\noindent Ich vermute, dass \(V\) eine Konstante ist und ungefähr \(1,266\ .\,.\,.\) beträgt.
\begin{flushright}1796 Mai.\end{flushright}
\ClosingRule
\NumberedItem{4}
\par\indent Zahlen, die keine gleichen F[aktoren] haben
\[
\frac{a}{1+\frac14+\frac19+.\,.\,.},
\]
\noindent die höchstens 2 gleiche Faktoren haben
\[
\frac{a}{1+\frac18+\frac1{27}+.\,.}
\]
\noindent die höchstens 3 gleiche Faktoren haben
\[
\frac{a}{1+\frac1{16}+\frac1{81}+.\,.\,.},
\]
\noindent und so weiter bis ins Unendliche.
\ClosingRule
\NumberedItem{5}
\[
\frac21.\frac32.\frac54.\frac76.\,.\,.\frac{x}{x-1}
=(x\text{ unendlich})\,a.lx
\]
\noindent \(a\) ist eine Konstante und beträgt ungefähr \(1,874\).
\ClosingRule
\bigskip\noindent\small [Auf der Rückseite des hinteren Schutzblattes]\normalsize
\NumberedItem{6}
\par\indent Anzahl der Faktoren bis \(n\)
\[
(lln+1)n.
\]
\clearpage

\SourceLeaf{20}\ArithmeticHead{13}{R}{ASYMPTOTISCHE GESETZE.}
\SourceGroup{II}
\HistoricCitation{[Handschriftliche Eintragungen bei S. 209 des Buches:]\\
J. H. \textsc{Lambert}, Zusätze zu den Logarithmischen und Trigonometrischen Tabellen . . .,\\
Berlin bei Haude \& Spener, 1770; [von \textsc{Gauss}' Hand] \textbf{K. Gauß. 1793.}}
\NumberedItem{1}
\par\indent Die Anzahl aller nur aus den Faktoren 2, 3, 5, 7 zusammengesetzten Zahlen unter \(n\) beträgt
\[
\frac{\frac18(ln)^4}{(l2)(l3)(l4)(l5)}\ \text{ungefähr.}
\]
\ClosingRule
\NumberedItem{2}
\par\indent Aus \(2\,.\,.\,.\,n\) unter \(m\)
\[
\frac{ln}{lm}m.
\]

\SourceGroup{III}
\HistoricCitation{[Aus dem Tagebuch.]}
\NumberedItem{1}
\par\indent Teilersummen im Unendlichen \(=\frac{\pi\pi}{6}\). Sum[me] der Zah[len]
\begin{flushright}[1796] 20. Jun. G[ottingae].\end{flushright}
\ClosingRule
\NumberedItem{2}
\par\indent Die Anzahl der verschiedenen Brüche, deren Nenner eine bestimmte Grenze nicht überschreiten, verhält sich zur Anzahl aller Brüche, deren Zäh[ler] oder Nen[ner] unter derselben Grenze verschieden sind, im Unendlichen wie \(6:\pi\pi\)
\begin{flushright}[1796] Sept. 6.\end{flushright}
\ClosingRule
\clearpage
\SourceLeaf{21}\ArithmeticHead{14}{L}{ARITHMETIK.\quad NACHLASS.}
\HistoricCitation{[Aus den »Exercitationes Mathematicae«.]}
\NumberedItem{3}
\[
\text{Grenzwert}\ \frac{\sum\text{ teilerfremd zu }n\text{ unter }n}{nn}
\]
\noindent (Teilerfremde bis \(P+30n\)) gibt es
\[
(4-1)(3^2-1)(5^2-1)n=576n
\]
\noindent daher von
\[
P\ .\,.\,.\ Pn\quad\text{allgemein}\quad
\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.\,.\,.\,nn.
\]
\noindent Wenn \(P:n=\infty:1\)
\par\noindent und somit
\[
\text{Gesuchter Grenzwert}=\frac12.\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.\,.\,.
=\frac3{\pi\pi}=\frac3{9,8696}=0,3039+
\]

\SourceGroup{IV}
\HistoricCitation{[Aus Scheda Ac, Varia, Nov. 1799, S. 19.]}
\NumberedItem{1}
\par\indent Die mit \(\varphi\) gemäß Disqu. Ar. art. [38] gebildete Summe der Reihe
\[
1+\frac{\varphi2}{4}+\frac{\varphi3}{9}+\frac{\varphi4}{16}+.\,.\,.+\frac{\varphi n}{nn}
\]
\noindent lässt sich in sehr guter Näherung darstellen durch
\[
\frac6{\pi\pi}\log n+\text{Const.}
\]
\[
\text{Const.}=0,71\pm
\]
\noindent Es gilt aber
\clearpage
\SourceLeaf{22}\ArithmeticHead{15}{R}{ASYMPTOTISCHE GESETZE.}
\[
\begin{aligned}
\frac{\pi\pi}{6}\text{Const.}&=0,5772156\\
&\quad+\tfrac13\log2+\tfrac18\log3+\tfrac1{24}\log5
\end{aligned}
\]
\[
\begin{array}{r@{\;}r@{\;}l}
\text{ungefähr}={}&0,5772156&\\
&{}+0,569974&=\frac6{\pi\pi}(\tfrac14\log2+\tfrac19\log3+\tfrac1{16}\log4)\\
\cline{2-2}
&1,1471896&
\end{array}
\]
\noindent daher Const. \(=0,697413\).
\ClosingRule
\NumberedItem{2}
\par\indent Setzt man den Mittelwert der Anz[ahl] der Geschl[echter]
\[
=a\log N+\beta=M,
\]
\noindent so ergibt sich der Mittelwert für
\[
\GaussNewcommand{\arraystretch}{1.35}
\begin{array}{r|l}
\multicolumn{1}{c}{N}&\\
8n+0&2M-5a\log2\\
1&M+\tfrac32a\log2\\
2&M+\tfrac12a\log2\\
3&\tfrac12M+\tfrac34a\log2\\
4&M-\tfrac12a\log2\\
5&M+\tfrac32a\log2\\
6&M+\tfrac12a\log2\\
7&\tfrac12M+\tfrac34a\log2\\
3n+0&\tfrac32M-\tfrac98a\log3\\
3n+1&\tfrac34M+\tfrac9{16}a\log3\\
3n+2&\tfrac34M+\tfrac9{16}a\log3\\
5n+0&\tfrac53M-\tfrac{25}{18}a\log5\\
\text{nicht durch 5 teilbar}&\tfrac56M+\tfrac{25}{72}a\log5
\end{array}
\]
\ClosingRule
\clearpage
\SourceLeaf{23}\ArithmeticHead{16}{L}{ARITHMETIK.\quad NACHLASS.}
\NumberedItem{3}
\[
\GaussNewcommand{\arraystretch}{1.05}
\begin{array}{l|ll|l}
&&\text{Mittel}&\\
a&&&\\
&a''&\text{arithmetisch}&a,a'\\
a'&&&\\
&a'''&\text{harmonisch}&a',a''\\
a''&&&\\
&a^{\mathrm{IV}}&\text{arithmetisch}&a'',a'''\\
a'''&&&\\
&&\text{etc.}&\\
\text{etc.}&&&
\end{array}
\]
\[
\begin{aligned}
a^\infty&=a+\frac23\frac{a'-a}{a'}+\frac23.\frac{14}{15}\left(\frac{a'-a}{a'}\right)^2.\,.\,.\\
&=a\frac{a'+a}{2a}.\frac{7a'+a}{6a'+2a}.\frac{31a'+a}{30a'+2a}.
\end{aligned}
\]
\ClosingRule
\HistoricCitation{[Aus Scheda Ae, Varia, Julius 1800, S. 39.]}
\NumberedItem{4}
\par\indent Es sei für die Zahl
\[
\begin{aligned}
a^\alpha b^\beta c^\gamma d^\delta\ .\,.\,.&=M,\\
(\alpha+1)(\beta+1)(\gamma+1)\ .\,.\,.&=\varphi M,
\end{aligned}
\]
\noindent so ist
\[
\sum\varphi M\ \text{in sehr guter Näherung}\ M(\log M+0,15443)+?
\]
\clearpage

\SourceLeaf{23b}\ArithmeticHead{16}{L}{ARITHMETIK.\quad NACHLASS.}
\pdfbookmark[2]{Bemerkungen zu den asymptotischen Gesetzen}{de-asymptotic-remarks}
\begin{center}\small\bfseries BEMERKUNGEN ZU DEN ASYMPTOTISCHEN GESETZEN DER ZAHLENTHEORIE.\end{center}
\begingroup\small\par\indent
Oben sind diejenigen Aufzeichnungen aus dem Nachlass zusammengestellt, die sich auf »asymptotische Gesetze« und auf sogenannte »mittlere Werte« der Zahlentheorie beziehen. Die unter [III] [1] und [2] wiedergegebenen Aufzeichnungen gehören zu dem an anderer Stelle dieses Bandes vollständig abgedruckten »\textit{Tagebuch}«, die unter [III] [3] wiedergegebene Notiz zu den ebenfalls weiter unten abgedruckten »\textit{Exercitationes mathematicae}« (1796). Sie sollen aber wegen des sachlichen Zusammenhangs hier zusammen mit den übrigen erläutert werden\footnote{Die folgenden Bemerkungen wurden unter Verwendung der im IX. Bericht über den Stand der Herausgabe von \textsc{Gauss}' Werken (Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen 1911, S. 26 ff.) enthaltenen Ausführungen von P. \textsc{Bachmann} und E. \textsc{Landau} sowie einiger schriftlicher Mitteilungen von P. \textsc{Bachmann} verfasst. Die hier verwendeten Zeichen \(O\) und \(o\) haben die folgende Bedeutung (vgl. etwa \textsc{Landau}, Handbuch der Lehre von der Verteilung der Primzahlen I, Leipzig und Berlin 1909, S. 31 und 61): Es seien \(f(x)\) und \(g(x)\) zwei reelle Funktionen, die für alle reellen Werte von \(x\) ab einem bestimmten Wert definiert sind, und \(g(x)\) sei positiv; dann bedeutet \(f(x)=O(g(x))\), dass es zwei Zahlen \(\xi\) und \(A\) gibt, sodass für \(x\geqq\xi\)
\[
|f(x)|<Ag(x)
\]
gilt, und \(f(x)=o(g(x))\) bedeutet, dass
\[
\lim_{x\to\infty}\frac{f(x)}{g(x)}=0.
\]
}.
\clearpage
\SourceLeaf{24}\ArithmeticHead{17}{R}{BEMERKUNGEN.}
Den Beweis des Satzes [I] [1], wonach die Anzahl der unter \(a\) liegenden Primzahlen asymptotisch durch \(\frac{a}{\log a}\) dargestellt wird, haben J. \textsc{Hadamard} (Bulletin de la Soc. Mathém. \textbf{24}, 1896, S. 199) und Ch. J. \textsc{de la Vallée Poussin} (Annales de la Société scientif. de Bruxelles \textbf{20}, 2\textsuperscript{e} partie, 1896, S. 360--361) erbracht. Vgl. auch den in Werke II, S. 444 ff. abgedruckten Brief von \textsc{Gauss} an \textsc{Encke}.

Der Beweis von [I] [2] ist in einer Arbeit von E. \textsc{Landau} (Bulletin de la Soc. Mathém. \textbf{28}, 1900, S. 25) enthalten, wo gezeigt wird, dass die Anzahl aller Zahlen \(\leqq a\), die aus \(k\) Primfaktoren zusammengesetzt sind, asymptotisch gleich
\[
\frac1{(k-1)!}\frac{a(\log\log a)^{k-1}}{\log a}
\]
ist.

Die in [I] [3] enthaltene Behauptung hat F. \textsc{Mertens} (\textsc{Crelles} Journal \textbf{78}, 1874, S. 52) in der Form
\[
\sum_{p\text{ Primzahl}\leqq x}\frac1p
=\log\log x+C-\sum_{m=2}^{\infty}\sum_p\frac1{mp^m}+O\left(\frac1{lx}\right)
\]
bewiesen, wobei \(C\) die \textsc{Euler-Mascheroni}-Konstante bezeichnet. Für die von \textsc{Gauss} mit \(V\) bezeichnete Konstante ergäbe sich daraus der Wert 1,26149, der etwas von dem Wert abweicht, den \textsc{Gauss} vermutete.

Die Behauptung [I] [4] hat L. \textsc{Gegenbauer} (Denkschriften der K. Akademie d. Wiss. Wien \textbf{49}, 1885, Abt. 1, S. 47) bewiesen.

Der Beweis von [I] [5] ergibt sich aus der bei [3] genannten Abhandlung von \textsc{Mertens} (a. a. O. S. 53).

Der Satz [I] [6] ist wohl eine nicht völlig zutreffende Wiedergabe der Formel
\[
\sum_{p\leqq x}\left[\frac{x}{p}\right]=x.\log\log x+(V-1)x+o(x),
\]
die aus den Sätzen [I] [1] und [3] hervorgeht.

In [II] [1] stehen im Nenner wohl durch einen Schreibfehler \(l4\) und \(l5\) statt \(l5\) und \(l7\), aber selbst dann wäre die Formel nicht ganz zutreffend, da, wie \textsc{Gram} (K. Danske Vid. Selsk. Skr. Ser. 6, Bd. 7, 1890--1894, S. 1) gezeigt hat, der richtige Wert der gemeinten Anzahl asymptotisch gleich
\[
\frac1{24}.\frac{(\log n)^4}{\log2.\log3.\log5.\log7}
\]
ist.

Die Bedeutung von [II] [2] haben wir nicht ermitteln können.

Die Aussage [III] [1] hat \textsc{Dirichlet} (Abhandl. der K. preuß. Akad. d. Wissenschaften 1849, Werke \textbf{2}, 1897, S. 59) bewiesen. Bezeichnet man nämlich wie \textsc{Dirichlet} die Summe der Teiler von \(n\) mit \(f(n)\), so hat nach \textsc{Gauss}
\par\vfill\noindent X\textsubscript{1}.\hfill 3
\clearpage
\SourceLeaf{25}\ArithmeticHead{18}{L}{ARITHMETIK.\quad NACHLASS.}
\[
\frac{f(1)+f(2)+.\,.\,.+f(n)}{\frac12n(n+1)}
\]
\noindent den asymptotischen Wert \(\frac{\pi^2}{6}\), was offenbar auf die von \textsc{Dirichlet} a. a. O. bewiesene Gleichung
\[
f(1)+f(2)+.\,.\,.+f(n)=\frac{\pi^2}{12}n^2+O(n.\log n)
\]
hinausläuft.

Die Aussagen [III] [2] und [3] finden in der von \textsc{Dirichlet} (a. a. O., S. 60--64) bewiesenen Formel
\[
\varphi(1)+\varphi(2)+.\,.\,.+\varphi(n)=\frac3{\pi^2}n^2+O(n^\delta)
\]
ihren Ausdruck. Dabei bezeichnet \(\varphi(n)\) die Anzahl der zu \(n\) teilerfremden Zahlen, die nicht größer als \(n\) sind, und \(\delta\) eine Größe zwischen 1 und 2. In [III] [3] wird der Fall \(n=30\) betrachtet. Für \(n=30\) gilt
\[
\sum_{m=1}^{30}\varphi(m)=278.
\]
\noindent Nun ist aber
\[
(4-1)(3^2-1)(5^2-1)=576=2.288,
\]
\noindent also \textit{näherungsweise}
\[
\begin{aligned}
\frac{\displaystyle\sum_{m=1}^{30}\varphi(m)}{30.30}
&=\frac12\frac{(2^2-1)(3^2-1)(5^2-1)}{2^2.3^2.5^2}
=\frac12\left(1-\frac1{2^2}\right)\left(1-\frac1{3^2}\right)\left(1-\frac1{5^2}\right)\\
&=\frac12.\frac{1.3}{2.2}.\frac{2.4}{3.3}.\frac{4.6}{5.5}.
\end{aligned}
\]
\noindent Analog gilt dann allgemein \textit{näherungsweise}
\[
\frac{\displaystyle\sum_{m=1}^n\varphi(m)}{nn}
=\frac12\prod_p\left(1-\frac1{p^2}\right)
=\frac12\prod\frac{p-1.p+1}{pp}.
\]

Aus derselben Formel von \textsc{Dirichlet} lässt sich auch der in [IV] [1] gegebene asymptotische Ausdruck erschließen.

In [IV] [2] finden wir eine Formel für den Mittelwert der Anzahl der Geschlechter binärer quadratischer Formen mit der Determinante \(N\), die in den artt. 301--302 der \textit{Disqu. Arithm.} in viel schärferer Fassung auftritt.

Der Beweis von [IV] [4] ergibt sich aus der genannten Abhandlung von \textsc{Dirichlet} (a. a. O. S. 52--57); die von \textsc{Gauss} angegebene Konstante stimmt in allen fünf Dezimalstellen mit dem richtigen Wert \(2C-1\) überein, wobei \(C\) die \textsc{Euler-Mascheroni}-Konstante bezeichnet.

Man vergleiche auch die Artikel 26 und 27 des in der zweiten Abteilung dieses Bandes abgedruckten Aufsatzes von P. \textsc{Bachmann} »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule
\clearpage
\endgroup

\SourceLeaf{26}\NoSourceHead
\pdfbookmark[1]{Zur Entstehungsgeschichte der Disquisitiones Arithmeticae}{de-entstehung}
\HistoricTitle{[ZUR ENTSTEHUNGSGESCHICHTE DER DISQUI-\\SITIONES ARITHMETICAE.]}
\begin{center}\large \textsc{Gauss} an v. \textsc{Zimmermann}.\end{center}
\begin{flushleft}\hspace*{.18\linewidth}Hochwohlgeborener Herr\\
\hspace*{.18\linewidth}Verehrungswürdigster Herr Hofrat.\end{flushleft}

Jeder neue Beweis, wie sehr Ew. Hochwohlgeb. jede Gelegenheit ergreifen, mir nützlich zu sein, vermehrt meine Bewunderung und Verehrung Ihrer Güte und bestärkt mich in dem Bestreben, mich ihrer würdig zu machen, welches ich so viel Ursache habe, meine heiligste Pflicht sein zu lassen.

Ich fühle es ganz, wie schmeichelhaft mir die Ehre ist, zu der Ew. Hochwohlg. mir Hoffnung machen. Gott gebe dem edlen Fürsten ein langes Leben, und was können sich die Wissenschaften nicht alles von ihm versprechen, da er schon eine nur wenige interessierende Arbeit seiner Begünstigung nicht für unwert hält; wie sehr wünschte ich, eine gemeinnützigere oder glänzendere geben zu können.

Ich lege hier, Ew. Hochwohlg. Verlangen gemäß, einen etwas ausführlichen Plan derselben bei; Sie werden daraus sehen, dass der Hauptzweck bloß sein kann, den Verstand zu üben und neues Licht über Gegenstände zu verbreiten, die die größten Geometer unserer Zeit ihrer eifrigsten Untersuchungen gewürdigt haben. Mir scheint \textsc{Eulers} Ausspruch nicht unrecht zu haben: »Die Lösung jeder Aufgabe, die von den größten Geistern vergeblich versucht worden ist, ist stets von größter Bedeutung«. Und eben dieser große Mann hat an mehreren Stellen geurteilt, dass Untersuchungen dieser Art zur Übung des Scharfsinns noch dienlicher sind als selbst die Geometrie.
\vfill\begin{flushright}\small 3\textsuperscript{*}\end{flushright}
\clearpage
\SourceLeaf{27}\ArithmeticHead{20}{L}{ARITHMETIK.\quad NACHLASS.}\par\indent Nach meinem Überschlag wird die ganze Schrift gegen 400 Artikel ausmachen, wovon im Durchschnitt ungefähr zwei eine gedruckte Quartseite füllen dürften. Daher schätze ich das Ganze etwa auf ein Alphabet; im Oktav vielleicht etwas weniger. Dass ich diesen Entwurf nicht zu groß gemacht habe, sondern vielmehr genötigt bin, manches dem Leser zur Ausführung zu überlassen, werden Sie daraus schließen können, dass ich notwendig das Wesentliche der Untersuchungen meiner Vorgänger habe mitnehmen müssen, und die von \textsc{Euler} zusammen ungefähr 50, die von \textsc{La Grange} etwa 30 und eine einzige Abhandlung von \textsc{Le Gendre} 12 Bogen beträgt. Ich würde eine Unmöglichkeit unternehmen, wenn hierunter nicht manche Wiederholungen wären und durch meine Methoden die weitläufigsten Rechnungen nicht sehr zusammengezogen würden. Eigentliche Kupferstiche kann ich entbehren; nur habe ich einen großen Vorrat von mancherlei Tabellen, die ich in müßigen Stunden noch weiter ausdehne und die vielleicht zum Teil sehr nützlich sein können, in diesem Feld noch neue Erfindungen zu machen. Von verschiedenen derselben muss ich wenigstens Proben geben. So ist eine Tafel gewiss das bequemste Mittel, die Faktoren der Zahlen zu bestimmen. Ich füge davon eine kleine Probe bei. Die Punkte bedeuten nichts anderes, als dass die oben stehende Zahl ein quadratischer Rest der auf der linken Seite stehenden Zahl sei; die Abwesenheit der Punkte das Gegenteil. Ihr Gebrauch wäre am bequemsten, wenn man die einzelnen Streifen A, B, C, D etc. ausschnitte und auf dünne Pappe oder Blech aufzöge. Es werden dann nach den Umständen gewisse Stäbe zusammengelegt, und man sieht gewöhnlich mit der größten Schnelligkeit, welche Zahlen \textls[120]{nicht} Faktoren sind. Bei der Schrift selbst wird indessen nur eine kleine Probe der Tafel genügen; dies ist nämlich nur eine einzelne Anwendung der Tafel. Statt der Punkte kann auch jedes andere Zeichen dienen. — — Ich muss noch hinzufügen, dass ich, wenn ich hinsichtlich des Titels gar nicht eingeschränkt bin, die Schrift schlechthin Disquisitiones Arithmeticae nennen würde, da sich ihr Inhalt schwerlich genauer charakterisieren ließe.

Der Herr Hofrat \textsc{Kästner} hat mir versprochen, mir die Bekanntschaft des Herrn P. \textsc{Hindenburg} zu verschaffen; ich habe ihm einen Aufsatz zur Ansicht vorgelegt, und ich gedenke, denselben, wenn er mir sein Urteil darüber gesagt haben wird, an \textsc{Hindenburg} zu schicken.
\clearpage
\SourceLeaf{28}\ArithmeticHead{21}{R}{GAUSS AN V. ZIMMERMANN.}\par\indent Es ist mir eine sehr angenehme Aufgabe, Ew. Hochwohlgeb. von meinem jungen Schweizer Nachricht zu geben. Er ist aus Thun im Kanton Bern und hat sich schon in Bern unter \textsc{Tralles}' Anleitung gute mathematische Kenntnisse erworben, die er hier seit einem halben Jahr mit dem besten Erfolg erweitert. Er wird hier bis Michaelis bleiben und dann nach Paris gehen; ehe er Deutschland verlässt, gedenkt er noch mehrere Orte davon zu besuchen, und er wird es nicht versäumen, auch Braunschweig zu sehen. Sein Name ist \textsc{Beckh}.

Ich bin glücklich, mich mit der innigsten Verehrung und Dankbarkeit nennen zu können
\begin{flushright}
Hochwohlgeborener Herr Hofrat\\[.4em]
Ew. Hochwohlgeboren\\[.4em]
ergebensten Diener
\end{flushright}
\noindent Göttingen, den 12\textsuperscript{ten} März 1797.\hfill\textsc{Gauss}.

\bigskip\begin{center}\small\bfseries BEMERKUNG.\end{center}
\begingroup\small\par\indent
Der hier in der ursprünglichen Rechtschreibung abgedruckte Brief befindet sich gegenwärtig im Besitz der Königlichen Bibliothek zu Berlin. Die Aufschrift lautet
\begin{center}
\begin{tabular}{ll}
\multicolumn{2}{l}{Se. Hochwohlgeboren}\\
&dem Herrn Hofrat\\
&\quad v. \textsc{Zimmermann}\\
durch Einschluss.&\qquad Braunschweig
\end{tabular}
\end{center}
\noindent Zwei spätere Briefe von \textsc{Gauss} an v. \textsc{Zimmermann} vom 22. November und vom 24. Dezember 1797, die sich ebenfalls auf die \textit{Disqu. Arithm.} beziehen, sind im Auszug veröffentlicht in der Schrift von L. \textsc{Hänselmann}, \textit{Karl Friedrich Gauss. Zwölf Kapitel aus seinem Leben}, Leipzig 1878, S. 34--37. Vgl. den Artikel 2 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.

Den S. 19, Zeile 4, 3 v. u. angeführten Ausspruch \textsc{Eulers} hat \textsc{Gauss} auf das vordere Schutzblatt seines Exemplars von \textsc{Lamberts} \textit{Zusätzen} eingetragen, mit der Quellenangabe: \textsc{Euler}, Comm. N. Petr. XI, p. 153; er findet sich in der Tat in der Abhandlung: \textit{De motu corporis ad duo centra virium fixa attracti}, Novi comm. Acad. Petrop. \textbf{11} (1765) 1767, S. 152--184, auf S. 153. Das S. 19, Z. 2 v. u. erwähnte Urteil \textsc{Eulers} lautet: »Da man daher gewöhnlich zur Ausbildung der Fähigkeit des Schließens geometrische Beweise zu empfehlen pflegt, weil sie ja den Gebrauch der Regeln des Schließens am meisten enthalten, weiß ich nicht, ob nicht für diesen Zweck arithmetische Beweise viel besser geeignet sind: bei ihnen muss man sich nämlich mit viel größerer Sorgfalt hüten, von den vorgeschriebenen Regeln der Logiker abzuweichen, da es meistens allzu schwer ist, nicht in einen Irrtum zu verfallen« und steht in der Abhandlung: \textit{Specimen de usu observationum in mathesi pura}, Novi comment. Acad. Petrop. \textbf{6} (1756/7), 1761, S. 185--230, auf S. 187. Die S. 20, Zeile 18 erwähnte »kleine Probe« der zur Bestimmung der Faktoren von Zahlen dienenden Tafel findet sich in den \textit{Disqu. Arithm.}, Werke I, S. 469, die Anleitung zu ihrem Gebrauch ebenda, S. 404, 405.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{029}\NoSourceHead
\pdfbookmark[0]{Zur Theorie der Potenzreste}{de-potenzreste}\hypertarget{de-potenzreste}{}\zlabel{de-potenzreste}
\HistoricTitle{[ZUR THEORIE DER POTENZRESTE.]}
\bigskip
\HistoricTitle{[QUADRATISCHE RESTE.]}
\SourceGroup{I}
\HistoricTitle{[ÜBER EINIGE SUMMEN.]}
\NumberedItem{1}
\HistoricCitation{[Aus Scheda Ae, Juli 1800, S. 28.]}
\begin{center}\textit{Zu beweisender Satz.}\end{center}
\[
\begin{array}{rl}
n&\text{ungerade Zahl}\\
r&\text{Wurzel der Gleichung }x^n-1=0
\end{array}
\]
\[
\left.\begin{array}{c}R\\N\end{array}\right\}
\text{unbestimmt }
\left\{\begin{array}{l}\text{Rest}\\\text{Nichtrest}\end{array}\right\}
\begin{array}{l}\text{von }n,\ <n,\\\text{zu }n\text{ teilerfremd.}\end{array}
\]
\noindent Das Produkt aus
\[
(r-r^{-1})(r^3-r^{-3})(r^5-r^{-5})\ldots(r^{n-2}-r^{n-2})
\]
\noindent entwickelt sich zu
\[
\Sigma r^R-\Sigma r^N.
\]
\noindent Bewiesen ist bereits, dass jenes Produkt sich entweder zu $\Sigma r^R-\Sigma r^N$ oder zu $\Sigma r^N-\Sigma r^R$ entwickelt.
\ClosingRule
\clearpage

\SourceLeaf{030}\ArithmeticHead{23}{R}{ÜBER EINIGE SUMMEN.}
\NumberedItem{2}
\HistoricCitation{[Aus Scheda Ae, Juli 1800, S. 31.]}
\begin{center}\textit{Neuester, überaus schöner Satz.}\end{center}
\[
\begin{array}{@{}l@{\quad}l@{}}
\text{Die Summen}&\begin{gathered}
\sin\frac0nP+\sin\frac1nP+\sin\frac4nP+\sin\frac9nP+\ldots+\sin\frac{(n-1)^2}{n}P\\[1ex]
\cos\frac0nP+\cos\frac1nP+\cos\frac4nP+\cos\frac9nP+\ldots+\cos\frac{(n-1)^2}{n}P
\end{gathered}
\end{array}
\]
\begingroup
\GaussNewcommand{\SumCell}[1]{\makebox[1.5em]{$#1$}}
\ifdefined\SumBraceBox\else\newsavebox{\SumBraceBox}\fi
\sbox{\SumBraceBox}{$\left\{\vphantom{\begin{array}{c}\surd n\\\surd n\end{array}}\right.$}
\[
\begin{array}{r@{}l}
\text{werden}={}&\usebox{\SumBraceBox}\begin{array}{c|c|c|c|}
\SumCell{\surd n}&\SumCell{0}&\SumCell{0}&\SumCell{\surd n}\\
\SumCell{\surd n}&\SumCell{\surd n}&\SumCell{0}&\SumCell{0}
\end{array}\\[-.5ex]
\text{für }n\equiv{}&\hspace{\wd\SumBraceBox}\underbrace{\begin{array}{|c|c|c|c|}\hline
\SumCell{0}&\SumCell{1}&\SumCell{2}&\SumCell{3}
\end{array}}_{\text{mod. }4}
\end{array}
\]
\endgroup
\ClosingRule
\NumberedItem{3}
\HistoricCitation{[Aus Scheda Ae, Juli 1800, S. 32.]}
\noindent Erstens $n\equiv1\ (\mathrm{mod.}\ 8)$
\[
\Sigma\cos\frac{RP}{n}-\Sigma\cos\frac{NP}{n}=+\surd n.
\]
\noindent Zweitens $n\equiv5\ (\mathrm{mod.}\ 8)$
\[
\Sigma\cos\frac{RP}{n}-\Sigma\cos\frac{NP}{n}=+\surd n.
\]
\noindent Drittens $n\equiv3\ (\mathrm{mod.}\ 8)$
\[
\Sigma\sin\frac{RP}{n}-\Sigma\sin\frac{NP}{n}=+\surd n.
\]
\noindent Viertens $n\equiv7\ (\mathrm{mod.}\ 8)$
\[
\Sigma\sin\frac{RP}{n}-\Sigma\sin\frac{NP}{n}=+\surd n.
\]
\ClosingRule
\clearpage

\SourceLeaf{031}\ArithmeticHead{24}{L}{ARITHMETIK.\quad NACHLASS.}
\NumberedItem{4}
\begin{center}\textsc{Gauss an Olbers.}\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 267 ff.]}
\begin{flushright}Braunschweig, 1805 September 3.\end{flushright}
\par\indent Ich hoffe, dass nur Ihre überhäuften Arbeiten, nicht aber Krankheit oder sonst etwas Unangenehmes schuld sind, dass ich so lange durch keinen Brief von Ihnen erfreut worden bin. Meine Beschäftigungen waren auch seit einiger Zeit nicht von der Art, dass sie für den Geometer, und noch weniger die Ergebnisse, dass sie für den teilnehmenden Freund besonders Stoff zu Mitteilungen geboten hätten. Ich bin durch verschiedene Umstände — teils durch einige Briefe von \textsc{Le Blanc} in Paris, der meine \textit{Disqu. Arith.} mit wahrer Leidenschaft studiert, sich ganz mit ihnen vertraut gemacht und mir manche recht hübsche Mitteilungen darüber gemacht hat, teils durch die Anwesenheit eines Freundes, der jenes Werk jetzt ebenfalls studiert und sich öfter bei mir Rat holt — teils auch durch eine Art von Überdruss oder wenigstens Ermüdung an dem toten mechanischen Kalkül dazu verleitet worden, in diesem einmal eine Pause zu machen und meine geliebten arithmetischen Untersuchungen wieder vorzunehmen. Sie erinnern sich vielleicht noch aus unseren Gesprächen in Bremen, namentlich an dem schönen Nachmittag, den wir auf der Vahr verbrachten, dass ich schon seit längerer Zeit eine sehr beträchtliche Sammlung von Untersuchungen nicht so sehr im Pult als vielmehr in petto habe, die hinreichenden Stoff zu einem zweiten Band der \textit{Disqu. Arith.} geben und die, wenigstens meinem Urteil nach, ebenso merkwürdig sind wie die im ersten enthaltenen. Sie erinnern sich aber vielleicht zugleich auch an meine Klagen über einen Satz, der teils schon an sich sehr interessant ist, teils einem sehr beträchtlichen Teil jener Untersuchungen als Grundlage oder als Schlussstein dient, den ich damals schon über 2 Jahre kannte und der alle meine Bemühungen, einen genügenden Beweis zu finden, vereitelt hatte. Dieser Satz ist schon in meinen \textit{Disq.} pg. 636\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{Werke I, S. 442, 443.]}\textsuperscript{]}\endgroup\ oder vielmehr
\clearpage
\SourceLeaf{032}\ArithmeticHead{25}{R}{GAUSS AN OLBERS.}
\noindent nur ein spezieller Fall davon, nämlich der, wo $n$ eine Primzahl ist, auf den sich übrigens hier die übrigen zurückführen lassen würden. Was dort von »Welche Wurzel also auch immer usw.« bis »sind sehr bemerkenswert« steht, ist dort streng bewiesen, aber was folgt, nämlich die Bestimmung des Wurzelzeichens, ist gerade das, was mich immer gequält hat. Dieser Mangel hat mir alles Übrige, was ich fand, verleidet; und seit 4 Jahren wird selten eine Woche vergangen sein, in der ich nicht den einen oder anderen vergeblichen Versuch gemacht hätte, diesen Knoten zu lösen — besonders lebhaft nun auch wieder in der letzten Zeit. Aber alles Brüten, alles Suchen ist umsonst gewesen, traurig habe ich jedes Mal die Feder wieder niederlegen müssen. Endlich vor ein paar Tagen ist es gelungen — aber nicht meinem mühsamen Suchen, sondern bloß durch die Gnade Gottes, möchte ich sagen. Wie der Blitz einschlägt, hat sich das Rätsel gelöst; ich selbst wäre nicht imstande, den leitenden Faden zwischen dem, was ich vorher wusste, dem, womit ich die letzten Versuche gemacht hatte, — und dem, wodurch es gelang, nachzuweisen. Sonderbar genug erscheint die Lösung des Rätsels jetzt leichter als manches andere, was mich wohl nicht so viele Tage aufgehalten hat wie dieses Jahre, und gewiss wird niemand, wenn ich diese Materie einst vortrage, von der langen Klemme, in die es mich gebracht hat, eine Ahnung bekommen.
\par\medskip\noindent\makebox[\linewidth][s]{.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.\hfill.}
\bigskip
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Die vorstehenden Aufzeichnungen [1]—[3] gehören insofern in die Lehre von den quadratischen Resten, als sie die ersten Vorstudien zu den Untersuchungen darstellen, die \textsc{Gauss} 1808 in der Abhandlung \textit{Summatio quarundam serierum singularium} (Werke II, S. 9 ff.) veröffentlicht hat. Für das Geschichtliche vergleiche man neben dem Brief [4] noch die Tagebuchaufzeichnungen Nr. 118 vom Mai 1801 und Nr. 123 vom 30. August 1805 sowie den Artikel 18 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage
\endgroup

\SourceLeaf{033}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[BESTIMMUNG DES DEZIDENTEN IN DER LEHRE VON DEN QUADRATISCHEN RESTEN.]}
\HistoricCitation{[Aus Handbuch 18, Bd. Mathematische Brouillons, Oktober 1805, S. 164.]}
\begingroup
\GaussNewcommand{\Decident}[2]{\left(\frac{\underline{#1}}{#2}\right)}
\par\indent Wir bezeichnen mit $\Decident{k}{p}$ die Anzahl derjenigen unter den Produkten
\[
k,\ 2k,\ 3k,\ \ldots,\ \tfrac12(p-1)k,
\]
\noindent deren kleinste positive Reste nach dem Modul $p$ unterhalb von $\tfrac12p$ fallen; ferner mit $[x]$ die ganze Zahl, die nächstkleiner als die Größe $x$ ist. Man erhält
\begin{align*}
1)\qquad \Decident{k}{p}&=\left[\frac{2k}{p}\right]+\left[\frac{4k}{p}\right]+\left[\frac{6k}{p}\right]+\ldots+\left[\frac{(p-1)k}{p}\right]\\
&\quad-2\left[\frac{k}{p}\right]-2\left[\frac{2k}{p}\right]-2\left[\frac{3k}{p}\right]-\ldots-2\left[\frac{\tfrac12(p-1)k}{p}\right],\\[1ex]
2)\qquad [x]+[-x]&=-1,\\[1ex]
3)\qquad \Decident{k}{p}+\Decident{-k}{p}&=\tfrac12(p-1),\\[1ex]
4)\qquad \Decident{k}{p}&=\tfrac14(p\mp1)(k-1)-3\left[\frac{k}{p}\right]-\left[\frac{2k}{p}\right]-3\left[\frac{3k}{p}\right]-\ldots\\
&=\tfrac14(p\mp1)(k-1)\\
&\quad-2\left\{\left[\frac{k}{p}\right]+\left[\frac{3k}{p}\right]+\left[\frac{5k}{p}\right]+\ldots+\left[\frac{\tfrac12(p-3)k}{p}\right]\right\}\\
&\quad-\left\{\left[\frac{k}{p}\right]+\left[\frac{2k}{p}\right]+\left[\frac{3k}{p}\right]+\ldots+\left[\frac{\tfrac12(p-1)k}{p}\right]\right\}.
\end{align*}
\clearpage
\SourceLeaf{034}\ArithmeticHead{27}{R}{BESTIMMUNG DES DEZIDENTEN.}
\[
\begin{aligned}
\relax[x]+[2x]+[3x]+\ldots+[nx]&=0\left[\frac1x\right]\\
&\quad+1\left\{\left[\frac2x\right]-\left[\frac1x\right]\right\}\\
&\quad+2\left\{\left[\frac3x\right]-\left[\frac2x\right]\right\}\\
&\qquad\vdots\\
[nx]=h\qquad&\quad+h\left\{n-\left[\frac hx\right]\right\}
\end{aligned}
\]
\[
\left.\begin{aligned}
\relax[x]+[2x]+[3x]+\ldots+\overset{h}{[nx]}&\\
{}+\left[\frac1x\right]+\left[\frac2x\right]+\left[\frac3x\right]+\ldots+\left[\frac hx\right]&
\end{aligned}\right\}=nh.
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\small
\par\indent Die vorstehende Aufzeichnung bildet eine Vorarbeit zu dem dritten Beweis des Reziprozitätsgesetzes (Comm. Gott. 16, 1808, Werke II, S. 1 ff.). Die hier bewiesene Formel bildet dort den \textit{Satz} des art. 5 (Werke II, S. 7). Da sich auf den folgenden Seiten des Handbuchs die Vorausberechnung der Örter von Juno und Ceres für das Jahr 1808 findet, wird diese Aufzeichnung wohl auf 1806—1807 anzusetzen sein. Vgl. den Artikel 20 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule
\vfill\hfill 4*\par
\clearpage\endgroup

\SourceLeaf{035}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{FÜNFTER BEWEIS DES FUNDAMENTALSATZES ÜBER QUADRATISCHE RESTE.}
\HistoricCitation{[Aus Handbuch 21, Bg. Aufsätze, Notizen und Rechnungen, die zur Mathematik und Astronomie gehören. Begonnen im September 1813, S. 4—5.]}
\par\indent I) Es sei $p$ eine (ungerade) Primzahl, $a$ eine Primitivwurzel für den Modul $p$ und $x$ eine Größe, die unbestimmt bleibt. Wir bezeichnen mit $fx$ die Funktion
\[
[1+]x+x^a+x^{aa}+x^{a^3}+x^{a^4}+x^{a^5}+\text{etc.}+x^{a^{p-2}}.
\]
\noindent Man sieht leicht, dass
\[
fx-([1+]x+xx+x^3+\text{etc.}+x^{p-1})
\]
\noindent durch $1-x^p$ teilbar sein muss, da die Zahlen $1,a,aa,a^3\ldots,a^{p-2}$ den Zahlen $1,\allowbreak2,\allowbreak3,\allowbreak4,\allowbreak\ldots,\allowbreak p-1$ nach dem Modul $p$ kongruent sind (ohne Berücksichtigung der Reihenfolge). Es ist also $fx$ durch
\[
1+x+xx+\text{etc.}+x^{p-1}=\tfrac{1-x^p}{1-x}
\]
\noindent teilbar. Allgemein ist also auch, wenn $n$ eine beliebige ganze Zahl bezeichnet, $f(x^n)$ durch $\frac{1-x^{np}}{1-x^n}$ teilbar. Nun ist aber leicht zu beweisen, dass
\[
\tfrac{1-x^{np}}{1-x^n}\text{ durch }\tfrac{1-x^p}{1-x}
\]
\noindent teilbar ist, wenn $n$ nicht durch $p$ teilbar ist. In diesem Fall ist also $f(x^n)$ auch durch $\frac{1-x^p}{1-x}$ teilbar. Dagegen sieht man leicht, dass, wenn $n$
\clearpage
\SourceLeaf{036}\ArithmeticHead{29}{R}{FÜNFTER BEWEIS DES FUNDAMENTALSATZES.}
\noindent durch $p$ teilbar ist, $f(x^n)-p$ durch $1-x^p$ und damit auch durch $\frac{1-x^p}{1-x}$ teilbar sein w[ird].

II) Man bezeichne ferner
\[
x-x^a+x^{aa}-x^{a^3}+\text{etc.}-x^{a^{p-2}}
\]
\noindent mit $\xi$. Dann ist
\[
+x\xi-(x^2-x^{a+1}+x^{aa+1}-x^{a^3+1}+\text{etc.}-x^{a^{p-2}+1})=0
\]
\noindent und die Größen
\begingroup\small
\[
\begin{aligned}
-x^a\xi&-(x^{2a}-x^{aa+a}+x^{a^3+a}-x^{a^4+a}+\text{etc.}-x^{a^{p-1}+a}),\\
+x^{aa}\xi&-(x^{2aa}-x^{a^3+aa}+x^{a^4+aa}-x^{a^5+aa}+\text{etc.}-x^{a^p+aa}),\\
-x^{a^3}\xi&-(x^{2a^3}-x^{a^4+a^3}+x^{a^5+a^3}-x^{a^6+a^3}+\text{etc.}-x^{a^{p+1}+a^3}),\\
+x^{a^4}\xi&-(x^{2a^4}-x^{a^5+a^4}+x^{a^6+a^4}-x^{a^7+a^4}+\text{etc.}-x^{a^{p+2}+a^4})
\end{aligned}
\]
\begin{center}usw. bis zu\end{center}
\[
-x^{a^{p-2}}\xi-(x^{2a^{p-2}}-x^{a^{p-1}+a^{p-2}}+x^{a^p+a^{p-2}}-x^{a^{p+1}+a^{p-2}}+\text{etc.}-x^{a^{2p-4}+a^{p-2}})
\]
\endgroup
\noindent sind jeweils für sich durch $1-x^p$ teilbar. Addiert man alles, so ist folglich klar, dass
\[
\xi\xi-f(x^2)+f(x^{a+1})-f(x^{aa+1})+f(x^{a^3+1})-\text{etc.}+f(x^{a^{p-2}+1})
\]
\noindent durch $1-x^p$ teilbar ist, also auch durch $\frac{1-x^p}{1-x}$. Nun ist aber bekanntlich unter den Zahlen
\[
2,\ a+1,\ aa+1,\ a^3+1\text{ etc. bis }a^{p-2}+1
\]
\noindent nur eine einzige, nämlich $a^{\frac12(p-1)}+1$, durch $p$ teilbar: Dem vorhergehenden Lehrsatz zufolge ist also
\[
\xi\xi\mp f(x^{a^{\frac12(p-1)}+1})
\]
\noindent und folglich $\xi\xi\mp p$ durch $\frac{1-x^p}{1-x}$ teilbar, wobei das obere oder das untere Vorzeichen gilt, je nachdem, ob $\tfrac12(p-1)$ gerade oder ungerade ist, d. h. je nachdem, ob $p$ von der Form $4m+1$ oder $4m-1$ ist.
\clearpage

\SourceLeaf{037}\ArithmeticHead{30}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent III) Es sei nun $q$ eine beliebige ungerade (positive) Zahl, also $\tfrac12(q-1)$ eine ganze Zahl. Folglich ist
\[
(\xi\xi)^{\frac12(q-1)}-(\pm p)^{\frac12(q-1)}
\]
\noindent durch $\xi\xi-(\pm p)$, also auch durch $\frac{1-x^p}{1-x}$ teilbar; die erstgenannte Größe kann man auch so schreiben:
\[
\xi^{q-1}\mp p^{\frac12(q-1)},
\]
\noindent wobei das obere Vorzeichen gilt, wenn von dem Zahlen $p,q$ wenigstens eine von der Form $4m+1$ ist, das untere hingegen, wenn beide von der Form $4m+3$ sind.

IV) Nehmen wir jetzt noch an, dass auch $q$ eine von $p$ verschiedene Primzahl ist, so folgt aus dem Lehrsatz, der in den \textit{Disqu. Ar.} p. 46\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{Werke I, S. 42.]}\textsuperscript{]}\endgroup\ steht, dass
\[
\xi^q-(x^q-x^{aq}+x^{aaq}-x^{a^3q}+x^{a^4q}-\text{etc.}-x^{a^{p-2}q})
\]
\noindent durch $q$ teilbar ist, also die Form $q\mathbf X$ hat, wobei $\mathbf X$ eine Funktion mit lauter ganzzahligen Koeffizienten bezeichnet. Nun ist $q$ nach dem Modul $p$ zu einer Potenz von $a$ kongruent; es sei $q\equiv a^\mu$. Es ist also
\begingroup\small
\[
\begin{aligned}
&x^q-x^{aq}+x^{aaq}-\text{etc.}-x^{a^{p-2}q}\\
&\qquad-(x^{a^u}-x^{a^{u+1}}+x^{a^{\mu+2}}-x^{a^{\mu+3}}+\text{etc.}-x^{a^{p+\mu-2}})
\end{aligned}
\]
\endgroup
\noindent durch $1-x^p$ teilbar; durch dieselbe Größe ist aber auch
\[
x^{a^u}-x^{a^{\mu+1}}+x^{a^{\mu+2}}-x^{a^{\mu+3}}+\text{etc.}-x^{a^{p+\mu-2}}\mp\xi
\]
\noindent teilbar, wobei das obere oder das untere Vorzeichen gilt, je nachdem, ob $\mu$ gerade oder ungerade ist, d. h. je nachdem, ob $q$ ein quadratischer Rest oder Nichtrest modulo $p$ ist. Um Verwirrung durch die doppelten Vorzeichen zu vermeiden, wollen wir annehmen, dass der Buchstabe $\varepsilon$ im ersten Fall die Größe $+1$, im zweiten die Größe $-1$ bezeichnet; folglich ist
\[
x^q-x^{aq}+x^{aaq}-x^{a^3q}+\text{etc.}-x^{a^{p-2}q}-\varepsilon\xi
\]
\clearpage

\SourceLeaf{038}\ArithmeticHead{31}{R}{FÜNFTER BEWEIS DES FUNDAMENTALSATZES.}
\noindent oder
\[
\xi^q-q\mathbf X-\varepsilon\xi
\]
\noindent durch $1-x^p$ teilbar. Da nach III) $\xi^q\mp\xi p^{\frac12(q-1)}$ durch $\frac{1-x^p}{1-x}$ teilbar ist, ist folglich auch
\[
\mp\xi p^{\frac12(q-1)}+q\mathbf X+\varepsilon\xi
\]
\noindent oder
\[
q\mathbf X+(\varepsilon\mp p^{\frac12(q-1)})\xi
\]
\noindent durch $\frac{1-x^p}{1-x}$ teilbar. Durch dieselbe Funktion ist also auch
\[
q\xi\mathbf X+(\varepsilon-(\pm p)^{\frac12q-1})\xi\xi
\]
\noindent und folglich auch
\[
q\xi\mathbf X\pm p[\varepsilon-(\pm p)^{\frac12q-1}]
\]
\noindent teilbar, wobei sich die oberen Vorzeichen auf die Form $4m+1$, die unteren auf die Form $4m-1$ von $p$ beziehen. Nehmen wir nun an, dass $\xi\mathbf X$ bei der Division durch $\frac{1-x^p}{1-x}$ nach dem üblichen Verfahren den Rest
\[
ax^{p-2}+bx^{p-3}+cx^{p-4}+\text{etc.}+l=R
\]
\noindent ergibt, so ist offenbar auch
\[
qR\pm p(\varepsilon-(\pm p)^{\frac12q-1})
\]
\noindent durch $\frac{x^p-1}{x-1}$ teilbar, was nur möglich ist, wenn diese Größe identisch $=0$ ist. Wir haben also
\[
lq\pm p\,(\varepsilon-(\pm p)^{\frac12(q-1)})=0,
\]
\noindent folglich ist
\[
p(\varepsilon-(\pm p)^{\frac12q-1})
\]
\noindent durch $q$ teilbar, also auch $\varepsilon-(\pm p)^{\frac12q-1}$. Diese Größe lässt sich auch als $\varepsilon\mp p^{\frac12(q-1)}$ darstellen, wobei das obere Vorzeichen in den Falle gewählt wird, dass wenigstens eine der Größen $p,q$ von der Form $4m+1$ ist, das untere hingegen, wenn beide die Form $4m+3$ haben. Daraus ziehen wir also den folgenden Schluss:
\clearpage

\SourceLeaf{039}\ArithmeticHead{32}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent Ist $q$ ein quadratischer Rest modulo $p$, so gilt nach der eben angegebenen Festlegung der Vorzeichen
\[
p^{\frac12(q-1)}\equiv\pm1\ (\mathrm{mod.}\ q),
\]
\noindent also ist auch $p$ ein quadratischer Rest modulo $q$, sofern wenigstens eine der Primzahlen $p,q$ von der Form $4m+1$ ist, und ein Nichtrest modulo $q$, wenn beide die Form $4m+3$ haben.

Ist hingegen $q$ ein quadratischer Nichtrest modulo $p$, also $\varepsilon=-1$, so gilt
\[
p^{\frac12(q-1)}\equiv\mp1\ (\mathrm{mod.}\ q),
\]
\noindent folglich ist auch $p$ im ersten Fall ein Nichtrest modulo $q$ und im anderen ein Rest.

Das ist eben der Fundamentalsatz selbst.
\ClosingRule
\bigskip
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Die vorstehende Abhandlung, die aus dem September des Jahres 1813 stammt, ist eine deutsche Darstellung dieses Beweises des Reziprozitätssatzes, die nur wenig vom lateinischen Text der \textit{Demonstratio sexta} (1818, Werke II, S. 55 ff.) abweicht; die Zählung der Beweise ist hier gegenüber der veröffentlichten Abhandlung umgekehrt. Vgl. den Artikel 20 des \textsc{Bachmann}'schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage
\endgroup

\SourceLeaf{040}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{DRITTER BEWEIS DES FUNDAMENTALSATZES FÜR QUADRATISCHE RESTE IN EINER NEUEN DARSTELLUNG.}
\HistoricCitation{[Aus Handbuch 21, Bg, S. 6—8.]}
\par\indent 1. Es seien $m,M$ zwei positive ungerade [teilerfremde] Zahlen und es gelte $mM=\mu$. Wir bezeichnen
\begingroup\small
\[
\begin{array}{r@{\ }l@{\ }r@{\ }l@{\quad}l}
\text{mit }f&\text{die Menge der}&\tfrac12(m-1)&\text{Zahlen}&1,2,3,\ldots,\tfrac12(m-1),\\
f'&&\tfrac12(m-1)&&\tfrac12(m+1),\tfrac12(m+3),\ldots,m-1,\\
F&&\tfrac12(M-1)&&1,2,3,\ldots,\tfrac12(M-1),\\
F'&&\tfrac12(M-1)&&\tfrac12(M+1),\tfrac12(M+3),\ldots,M-1,\\
\varphi&&\tfrac12(\mu-1)&&1,2,3,\ldots,\tfrac12(\mu-1),\\
\varphi'&&\tfrac12(\mu-1)&&\tfrac12(\mu+1),\tfrac12(\mu+3),\ldots,\mu-1.
\end{array}
\]
\endgroup
\noindent Die Zahlen $f',F',\varphi'$ sind folglich identisch mit $m-f,\ M-F,\ \mu-\varphi$.

2. Wir bezeichnen ferner mit $A,B,C,D$ die Mengen der kleinsten positiven Reste, die sich nach dem Modul $\mu$ jeweils aus allen Zahlen
\[
fM+Fm,\ fM+F'm,\ f'M+Fm,\ f'M+F'm
\]
\noindent ergeben. Die Anzahl der Zahlen in jeder Menge beträgt offenbar $\tfrac14(m-1)(M-1)$, die Anzahl aller also $(m-1)(M-1)$. Ferner sieht man leicht, dass alle voneinander verschieden sind und keine durch $m$ oder durch $M$ teilbar ist. Daraus folgt, dass sie zusammengenommen mit der Menge aller weder durch $m$ noch durch $M$ teilbaren Zahlen zwischen den Grenzen $0$ und $\mu$, d. h. in den beiden Reihen $\varphi$ und $\varphi'$, identisch sind.
\vfill\noindent\small X$_1$.\hfill5\par\normalsize
\clearpage

\SourceLeaf{041}\ArithmeticHead{34}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent Wir bemerken noch, dass alle Zahlen $f'M+F'm$ identisch sind mit
\[
(m-f)M+(M-F)m
\]
\noindent d. h. mit
\[
2\mu-(fM+Fm);
\]
\noindent die Zahlen $D$ sind also die Ergänzungen der Zahlen $A$ zu $\mu$, und aus ähnlichem Grund sind die Zahlen $C$ die Ergänzungen der Zahlen $B$ zu $\mu$.

3. Wir teilen die Zahlen $A,B,C,D$ jeweils in zwei Klassen $\alpha$ und $\alpha'$, $\beta$ und $\beta'$, $\gamma$ und $\gamma'$, $\delta$ und $\delta'$ ein, sodass in $\alpha,\beta,\gamma,\delta$ diejenigen fallen, die kleiner als $\tfrac12\mu$ sind, in $\alpha',\beta',\gamma',\delta'$ hingegen diejenigen, die größer als $\tfrac12\mu$ sind. Zusammengenommen ergeben also $\alpha,\beta,\gamma,\delta$ alle weder durch $m$ noch durch $M$ teilbaren Zahlen in $\varphi$; ebenso ergeben $\alpha',\beta',\gamma',\delta'$ zusammen die entsprechenden Zahlen in $\varphi'$. Da nun offenbar $Fm$ alle durch $m$ teilbaren Zahlen in $\varphi$ und $fM$ alle durch $M$ teilbaren Zahlen in $\varphi$ ergibt und alle diese Zahlen voneinander verschieden sein müssen (keine kann zugleich durch $m$ und $M$ teilbar sein), besteht $\varphi$ offenbar aus $\alpha,\beta,\gamma,\delta,Fm$ und $fM$; auf ähnliche Weise besteht $\varphi'$ aus $\alpha',\beta',\gamma',\delta'$, $F'm$ und $f'M$.

4. Die Anzahl der Zahlen aus $A,B,C,D$, die in die Klassen $\alpha,\beta,\gamma,\delta$ fallen, bleibt zwar noch unbestimmt; doch so viel ist klar: Da $\delta$ und $\delta'$ zusammengenommen die Ergänzungen der in $\alpha$ und $\alpha'$ zusammengefassten Zahlen zu $\mu$ bilden, muss $\delta$ aus den Ergänzungen von $\alpha'$ und $\delta'$ aus den Ergänzungen von $\alpha$ bestehen. Ebenso müssen $\gamma,\gamma'$ jeweils aus den Ergänzungen von $\beta'$ und $\beta$ zu $\mu$ bestehen. Bedeutet also $p$ die Anzahl der Zahlen in $\alpha$ und $q$ die Anzahl in $\beta$, so sind es
\[
\begin{array}{ll}
\text{in }\delta'\text{ ebenfalls}&p\\
\text{in }\gamma'\text{ ebenfalls}&q\\
\text{in }\alpha'\text{ oder in }\delta\text{ hingegen}&\tfrac14(m-1)(M-1)-p\\
\text{in }\beta'\text{ oder in }\gamma\quad\text{aber}&\tfrac14(m-1)(M-1)-q.
\end{array}
\]
\par\indent 5. Die kleinsten Reste der $\tfrac12(m-1)$ Zahlen $fM$ nach dem Modul $m$ liegen zum Teil in $f$, zum Teil in $f'$; die Anzahl der letzteren sei $n$, die Anzahl der ersteren also $\tfrac12(m-1)-n$. Ebenso liegen die kleinsten Reste der $\tfrac12(M-1)$ Zahlen $Fm$ nach dem Modul $M$ zum Teil in $F$, zum Teil in $F'$; setzt man die Anzahl der letzteren $=N$, so ist die der ersteren $=\tfrac12(M-1)-N$.
\clearpage

\SourceLeaf{042}\ArithmeticHead{35}{R}{DRITTER BEWEIS DES FUNDAMENTALSATZES.}
\par\indent 6. Ermitteln wir jetzt die Anzahl aller Zahlen in $\varphi'$, die nach dem Modul $m$ zu einer der Zahlen $fM$ kongruent sind. Da sich $\varphi'$ aus $\alpha',\beta',\gamma',\delta',f'M$, $F'm$ zusammensetzt und alle Zahlen $\alpha',\beta'$ offenbar die genannte Eigenschaft haben, aber keine der übrigen, ist die gesuchte Anzahl offenbar $=\tfrac12(m-1)(M-1)-p-q$. Andererseits besteht $\varphi'$ aber offenbar auch aus den Zahlen
\[
\begin{array}{lll}
\tfrac12(\mu+1),&\tfrac12(\mu+3)&,\ldots,\tfrac12(M+1)m-1\\
\tfrac12(M+1)m,&\tfrac12(M+1)m+1,&\ldots,\tfrac12(M+3)m-1\\
\tfrac12(M+3)m,&\tfrac12(M+3)m+1,&\ldots,\tfrac12(M+5)m-1\\
\tfrac12(M+5)m,&\tfrac12(M+5)m+1,&\ldots,\tfrac12(M+7)m-1\\
\multicolumn{3}{c}{\text{etc. bis}}\\
(M-1)m,&(M-1)m+1,&\ldots,\mu-1
\end{array}
\]
\noindent oder
\begingroup\small
\[
\begin{array}{l@{\quad}c}
&\begin{gathered}\text{unter denen sich Zahlen}\\\text{mit der genannten Eigenschaft}\\\text{befinden}\end{gathered}\\
\tfrac12(M-1)m+f'&n\\
\tfrac12(M+1)m,\ \tfrac12(M+1)m+f,\ \tfrac12(M+1)m+f'&\tfrac12(m-1)\\
\tfrac12(M+3)m,\ \tfrac12(M+3)m+f,\ \tfrac12(M+3)m+f'&\tfrac12(m-1)\\
\tfrac12(M+5)m,\ \tfrac12(M+5)m+f,\ \tfrac12(M+5)m+f'&\tfrac12(m-1)\\
\multicolumn{1}{c}{\text{etc.}}&\\
(M-1)m,\quad(M-1)m+f,\quad(M-1)m+f',&\tfrac12(m-1).
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Auf diese Weise beträgt also die Anzahl aller $n+\tfrac14(M-1)(m-1)$ und man hat also die Gleichung
\[
n=\tfrac14(m-1)(M-1)-p-q.
\]
\par\indent 7. Wählen wir auf ähnliche Weise aus $\varphi'$ alle Zahlen aus, die nach dem Modul $M$ zu einer der Zahlen $Fm$ kongruent sind, so sind dies die Zahlen $\alpha'$ und $\gamma'$; ihre Anzahl beträgt also $\tfrac14(m-1)(M-1)-p+q$. Dieselbe Anzahl ergibt sich aber aus einer zweiten Zerlegung von $\varphi'$ in
\[
\tfrac12M(m-1)+F',\ f'M,\ f'M+F,\ f'M+F'
\]
\noindent $=N+\tfrac14(M-1)(m-1)$. Wir haben also\par
\[
N=-p+q.
\]
\par\vfill\noindent\hfill5*\par
\clearpage

\SourceLeaf{043}\ArithmeticHead{36}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent 8. Demnach gilt
\[
N-n=2q-\tfrac14(m-1)(M-1);
\]
\noindent also sind $N$ und $n$ immer dann beide gerade oder beide ungerade, wenn $\tfrac14(m-1)(M-1)$ gerade ist, d. h. immer dann, wenn von den Zahlen $m,M$ mindestens eine die Form $4k+1$ hat; hingegen muss von $N,n$ die eine Zahl gerade und die andere ungerade sein, wenn $\tfrac14(m-1)(M-1)$ ungerade ist, d. h. wenn beide Zahlen $m,M$ zugleich die Form $4k+3$ haben.

\textit{Hieraus folgt das Fundamentaltheorem von selbst.}

Bei dieser Darstellung des Beweises tritt sein eigentlicher Kern deutlicher hervor als bei derjenigen, in der er in den Göttingischen Commentationen Bd. XVI\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnote{1808, Werke II, S. 1 ff.]}\textsuperscript{]}\endgroup\ erscheint.
\begin{flushright}Novbr. 12. [1813]\end{flushright}
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Die vorstehende »neue Darstellung« des dritten Beweises (Werke II, S. 1) unterscheidet sich (vgl. den Artikel 20 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«) nur in der Ausführung vom fünften Beweis (1818, Werke II, S. 51 ff.).
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{044}\NoSourceHead
\HistoricTitle{[KUBISCHE UND BIQUADRATISCHE RESTE.]}
\SourceGroup{V}
\HistoricTitle{[ZWEI SÄTZE ÜBER KUBISCHE UND BIQUADRATISCHE RESTE.]}
\HistoricCitation{[Aus Handbuch 18, Bd. Mathematische Brouillons, October 1805, Einbanddecke.]}
\par\indent Wenn sich eine Primzahl $p$ in der Form
\[
aa+27bb
\]
\noindent darstellen lässt, so ist $2$ ein kubischer Rest modulo $p$.

Wenn sich dieselbe Primzahl in der Form
\[
aa+64bb
\]
\noindent darstellen lässt, so ist $\pm2$ ein biquadratischer Rest modulo $p$.
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Vgl. hierzu die in Werke VIII, S. 6, abgedruckte Aufzeichnung sowie die \textit{Theoria Residuorum Biquadraticorum, Commentatio secunda} (1832), art. 24, Werke II, S. 95, 96.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{045}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{[ZUR THEORIE DER GANZEN KOMPLEXEN ZAHLEN.]}
\HistoricCitation{[Ein Zettel in Ec2, Kapsel 43.]}
\NumberedItem{1}
\par\indent\textit{Sind $a,b$ teilerfremd, so sind entweder beide Ausdrücke $ax+by$ und $ay-bx$ oder keiner von beiden durch $aa+bb$ teilbar.}

\textit{Bew[eis.]}

Multipliziert man die beiden Identitäten
\[
\begin{aligned}
(a-bi)(x+iy)&=ax+by+(ay-bx)i\\
(a+bi)(\alpha-\beta i)&=a\alpha+b\beta+(b\alpha-a\beta)i
\end{aligned}
\]
\noindent miteinander, so gilt identisch
\[
\begin{gathered}
(aa+bb)\{\alpha x+\beta y+(\alpha y-\beta x)i\}=(a\alpha+b\beta)(ax+by)+\\
+(a\beta-b\alpha)(ay-bx)+\{(a\alpha+b\beta)(ay-bx)+(ax+by)(b\alpha-a\beta)\}i.
\end{gathered}
\]
\par\indent Bestimmt man also $\alpha,\beta$ so, dass
\[
a\alpha+b\beta=1,
\]
\noindent so erhält man
\[
\begin{aligned}
(aa+bb)(\alpha x+\beta y)+(b\alpha-a\beta)(ay-bx)&=ax+by\\
(aa+bb)(\alpha y-\beta x)-(b\alpha-a\beta)(ax+by)&=ay-bx.
\end{aligned}
\]
\par\indent Die $\begin{pmatrix}\text{erste}\\\text{zweite}\end{pmatrix}$ Gleichung beweist: Ist $\begin{pmatrix}ay-bx\\ax+by\end{pmatrix}$ durch $aa+bb$ teilbar, so ist auch $\begin{pmatrix}ax+by\\ay-bx\end{pmatrix}$ teilbar.
\clearpage

\SourceLeaf{046}\ArithmeticHead{39}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\NumberedItem{2}
\par\indent Ist eine Primzahl
\[
p=3n+1=x^2+3y^2,
\]
\noindent so ist
\[
2x\equiv\frac{\tfrac32n(\tfrac32n-1)\ldots(n+1)}{1\ldots\tfrac12n}\qquad(\mathrm{m[od.]}\ p)
\]
\par\indent Unter derselben Voraussetzung ist
\[
4p=l^2+27m^2
\]
\noindent und
\[
l\equiv\frac{-(n+1)(n+2)\ldots2n}{1.2\ldots n}.
\]
\par\indent Ist eine Primzahl
\[
p=8n+1=a^2+2b^2,
\]
\noindent so ist
\[
2a\equiv\frac{4n\ldots(3n+1)}{1\ldots n};
\]
\noindent ist
\[
p=8n+3=a^2+2b^2,
\]
\noindent so ist
\[
2a\equiv\frac{(4n+1)\,4n\ldots(3n+2)}{1\ldots n}.
\]
\ClosingRule
\NumberedItem{3}
\HistoricCitation{[Zettel in Ec3, Kapsel 43]}
\par\indent Der Modul $a+ib$ und $aa+bb=D$.

Kleinster Rest von $x+iy\ (\mathrm{mod.}\ a+bi)$
\[
x+iy-(a+ib)\left\{\left[\frac{ax+by}{D}\right]+i\left[\frac{ay-bx}{D}\right]\right\}.
\]
\clearpage

\ifcsname ResidueTable\endcsname\expandafter\renewenvironment\else\expandafter\newenvironment\fi{ResidueTable}[1]{\begingroup\small\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}\[\begin{array}{#1}}{\end{array}\]\endgroup}
\GaussNewcommand{\PowerTitle}{\begin{center}\textit{Potenzen der Primitivwurzel.}\end{center}}
\GaussNewcommand{\IndexTitle}{\begin{center}\textit{Indizes der Elementargrößen.}\end{center}}
\SourceLeaf{047}\ArithmeticHead{40}{L}{ARITHMETIK.\quad NACHLASS.}
\begin{center}Modul $-7+10i,\quad D=149.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&10&-6-2i&20&+2+3i&30&-3-5i\\
1&-1-i&11&-6+i&21&+1-5i&31&+5-2i\\
2&+2i&12&-3-2i&22&+1-6i&32&+3+4i\\
3&+2-2i&13&+1+5i&23&-5i&33&-6+3i\\
4&-4&14&-3+4i&24&+2-5i&34&-1-4i\\
5&+4+4i&15&+7-i&25&-7i&35&-3+5i\\
6&-7+2i&16&+2+i&26&-3i&36&+1+8i\\
7&-1-2i&17&-1-3i&27&-3+3i&37&+i\\
8&-1+3i&18&-2+4i&28&+6&&\text{etc.}\\
9&+4-2i&19&+6-2i&29&+4+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&37&+5+2i&61&+5-6i&18&-3-10i&99\\
+1+i&75&+5-2i&31&-3+8i&9&-7+8i&76\\
+1-i&38&+1+6i&122&-3-8i&15&-7-8i&54\\
+1+2i&81&+1-6i&22&+5+8i&50&-11&107\\
+1-2i&127&+5+4i&72&+5-8i&77&-11+4i&59\\
-3&137&+5-4i&121&+9+4i&17&-11-4i&8\\
-3+2i&57&-7&136&+9-4i&56&-7-10i&101\\
-3-2i&12&-7+2i&6&+1+10i&43&&\\
+1+4i&108&-7-2i&104&+1-10i&102&&\\
+1-4i&140&+5+6i&132&-3+10i&76&&
\end{ResidueTable}
\clearpage

\SourceLeaf{048}\ArithmeticHead{41}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modul $-11+4i,\quad D=137.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&9&-2+5i&18&-2-2i&27&+3-2i\\
1&+1+2i&10&-1-3i&19&+2-6i&28&+3-7i\\
2&-3+4i&11&-6-i&20&+3+2i&29&+6+3i\\
3&-6i&12&-2i&21&-5-3i&30&-4+4i\\
4&+1-2i&13&+4-2i&22&+5-2i&31&+3+3i\\
5&+5&14&+4-5i&23&+5-3i&32&+4-6i\\
6&+1-i&15&-1-4i&24&-4&33&+1-5i\\
7&+3+i&16&-4-2i&25&+3i&34&+i\\
8&-3-4i&17&+4+i&26&+5-i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&34&+1-4i&119&-7-2i&32&+1+10i&\\
+1+i&40&+5+2i&111&+5+6i&&+1-10i&\\
+1-i&6&+5-2i&22&+5-6i&&-3+10i&\\
+1+2i&1&+1+6i&125&-3+8i&&-3-10i&\\
+1-2i&4&+1-6i&45&-3-8i&&-7+8i&\\
-3&127&+5+4i&51&+5+8i&&-7-8i&\\
-3+2i&95&+5-4i&105&+5-8i&&-11&58\\
-3-2i&88&-7&98&+9+4i&97&-11-4i&104\\
+1+4i&83&-7+2i&13&+9-4i&114&&
\end{ResidueTable}
\begin{center}Modul $11,\quad D=121.$\end{center}
\begin{center}[\textit{Potenzen der Primitivwurzel.}]\end{center}
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&8&+3+4i&16&+4+2i&24&+4\\
1&+3-2i&9&-5-5i&17&+5-2i&25&+1+3i\\
2&+5-i&10&-3-5i&18&-5i&26&-2-4i\\
3&+2-2i&11&+3+2i&19&+1-4i&27&-3+3i\\
4&+2+i&12&+2&20&-5-3i&28&-3+4i\\
5&-3-i&13&-5-4i&21&+1+i&29&-1-4i\\
6&+3i&14&-1-2i&22&+5+i&30&+i\\
7&-5-2i&15&+4-4i&23&-5+4i&&
\end{ResidueTable}
\vfill\noindent\small X$_1$.\hfill6\par\normalsize
\clearpage

\SourceLeaf{049}\ArithmeticHead{42}{L}{ARITHMETIK.\quad NACHLASS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
i&30&+1-4i&19&-7-2i&56&+1+10i&111\\
+1+i&21&+5+2i&67&+5+6i&39&+1-10i&21\\
+1-i&111&+5-2i&17&+5-6i&69&-3+10i&5\\
+1+2i&74&+1+6i&112&-3+8i&57&-3-10i&55\\
+1-2i&94&+1-6i&32&-3-8i&27&-7+8i&98\\
-3&36&+5+4i&73&+5+8i&40&-7-8i&118\\
-3+2i&61&+5-4i&83&+5-8i&80&&\\
-3-2i&71&-7&24&+9+4i&46&&\\
+1+4i&89&-7+2i&16&+9-4i&26&&
\end{ResidueTable}
\bigskip
\begin{center}Modul $-7+8i,\quad D=113$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&8&+7&16&+4+3i&24&+4\\
1&+1-4i&9&+1-5i&17&+2+3i&25&+5-i\\
2&+1+6i&10&+4-3i&18&-1-4i&26&-5+2i\\
3&+2-4i&11&+1+3i&19&-2-i&27&-6\\
4&+2+2i&12&-2&20&+1-i&28&+i\\
5&+3+2i&13&+5&21&+5+2i&&\\
6&+4-2i&14&-1+3i&22&-1-2i&&\\
7&-3-3i&15&+3&23&+6+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&28&+1+4i&74&-7&64&+5-8i&12\\
+1+i&48&+1-4i&1&-7+2i&55&+9+4i&70\\
+1-i&20&+5+2i&21&-7-2i&53&+9-4i&3\\
+1+2i&78&+5-2i&82&+5+6i&42&+1+10i&97\\
+1-2i&47&+1+6i&2&+5-6i&32&+1-10i&110\\
-3&71&+1-6i&107&-3+8i&24&-3+10i&31\\
-3+2i&45&+5+4i&7&-3-8i&25&-3-10i&49\\
-3-2i&61&+5-4i&59&+5+8i&39&-7-8i&20
\end{ResidueTable}
\clearpage

\SourceLeaf{050}\ArithmeticHead{43}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modul $-3+10i,\quad D=109$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&-4+2i&14&-4+i&21&+1-5i\\
1&-1-2i&8&-2+3i&15&-4+4i&22&+2-4i\\
2&-3+4i&9&-2-2i&16&+2+i&23&+3i\\
3&+1-i&10&+1-4i&17&-5i&24&+6-3i\\
4&-3-i&11&+1+5i&18&+3-2i&25&-5+4i\\
5&+4-3i&12&-4&19&+3-i&26&+3+3i\\
6&-2i&13&-3-5i&20&+5-2i&27&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&27&+1+4i&95&-7&26&+5-8i&63\\
+1+i&30&+1-4i&10&-7+2i&67&+9+4i&57\\
+1-i&3&+5+2i&102&-7-2i&58&+9-4i&59\\
+1+2i&55&+5-2i&20&+5+6i&94&+1+10i&66\\
+1-2i&97&+1+6i&69&+5-6i&88&+1-10i&87\\
-3&50&+1-6i&76&-3+8i&6&-3-10i&83\\
-3+2i&72&+5+4i&38&-3-8i&106&&\\
-3-2i&35&+5-4i&79&+5-8i&86&&
\end{ResidueTable}
\bigskip
\begin{center}Modul $+1+10i,\quad D=101$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&-1+3i&14&+3+3i&21&-2+5i\\
1&+1+i&8&-4+2i&15&-1-4i&22&+3+2i\\
2&+2i&9&+4-3i&16&+3-5i&23&+0-5i\\
3&-2+2i&10&-3+2i&17&-2-i&24&-5-4i\\
4&-4&11&-5-i&18&-1-3i&25&+i\\
5&-4-4i&12&-3+4i&19&+2-4i&&\\
6&+1+2i&13&+3&20&-4-i&&
\end{ResidueTable}
\vfill\hfill6*\par
\clearpage

\SourceLeaf{051}\ArithmeticHead{44}{L}{ARITHMETIK.\quad NACHLASS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&25&-3-2i&72&+5+4i&74&-3+8i&94\\
+1+i&1&+1+4i&65&+5-4i&91&-3-8i&3\\
+1-i&76&+1-4i&45&-7&43&+5+8i&58\\
+1+2i&6&+5+2i&96&-7+2i&82&+5-8i&59\\
+1-2i&42&+5-2i&11&-7-2i&89&+9+4i&86\\
-3&63&+1+6i&29&+5+6i&30&+9-4i&18\\
-3+2i&10&+1-6i&83&+5-6i&99&+1-10i&77
\end{ResidueTable}
\bigskip
\begin{center}Modul $+9+4i,\quad D=97.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&7&+4+i&14&-3&21&-3+i\\
1&+1+i&8&+3+5i&15&-3-3i&22&-4-2i\\
2&+2i&9&+2-i&16&-4+3i&23&-2-6i\\
3&-2+2i&10&+3+i&17&+2+3i&24&+i\\
4&-4&11&+2+4i&18&+3-4i&&\\
5&+5&12&+2-3i&19&-2-5i&&\\
6&-4+i&13&+5-i&20&-1+2i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r}
+i&24&-3-2i&84\\
+1+i&1&+1+4i&78\\
+1-i&73&+1-4i&79\\
+1+2i&33&+5+2i&22\\
+1-2i&68&+5-2i&43\\
-3&14&+1+6i&80\\
-3+2i&41&+1-6i&87
\end{ResidueTable}
\clearpage

\SourceLeaf{052}\ArithmeticHead{45}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modul $+5+8i,\quad D=89.$\end{center}
\begin{center}[\textit{Potenzen der Primitivwurzel.}]\end{center}
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&6&-5&12&+4+2i&18&-2+i\\
1&+1-i&7&+3&13&-2+3i&19&-1+3i\\
2&-2i&8&+3-3i&14&-4-3i&20&+2+4i\\
3&-2-2i&9&+5+2i&15&+1-4i&21&+1-6i\\
4&-4&10&-1+2i&16&+2+3i&22&+i\\
5&+4-i&11&+1+3i&17&+5+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&22&-3+2i&38&+1+6i&56&-7-2i&\\
+1+i&23&-3-2i&35&+1-6i&21&+5+6i&\\
+1-i&1&+1+4i&27&+5+4i&26&+5-6i&\\
+1+2i&84&+1-4i&15&+5-4i&33&-3+8i&\\
+1-2i&54&+5+2i&9&-7&83&-3-8i&\\
-3&51&+5-2i&52&-7+2i&63&+5-8i&
\end{ResidueTable}
\bigskip
\begin{center}Modul $-3+8i,\quad D=73.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&5&+4-i&10&+4-3i&15&-1-3i\\
1&+1+i&6&-3&11&-1-2i&16&-1+4i\\
2&+2i&7&-3-3i&12&+1-3i&17&-2-5i\\
3&-2+2i&8&-3+2i&13&+4-2i&18&+i\\
4&-4&9&+3+2i&14&-2-i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&18&-3+2i&8&+1+6i&13&-7-2i&1\\
+1+i&1&-3-2i&45&+1-6i&3&+5+6i&61\\
+1-i&55&+1+4i&23&+5+4i&69&+5-6i&57\\
+1+2i&47&+1-4i&52&+5-4i&31&-3-8i&62\\
+1-2i&32&+5+2i&66&-7&51&&\\
-3&6&+5-2i&35&-7+2i&10&&
\end{ResidueTable}
\clearpage

\SourceLeaf{053}\ArithmeticHead{46}{L}{ARITHMETIK.\quad NACHLASS.}
\begin{center}Modul $+5+6i,\quad D=61.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&-4&8&-1+4i&12&-3\\
1&-1-i&5&-1-2i&9&+1+2i&13&-2-3i\\
2&+2i&6&-1+3i&10&+3-i&14&+5\\
3&+2-2i&7&-2+3i&11&+1+4i&15&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&15&-3&12&+5+2i&19&+5-4i&46\\
+1+i&31&-3+2i&58&+5-2i&6&-7&53\\
+1-i&16&-3-2i&22&+1+6i&4&-7+2i&55\\
+1+2i&35&+1+4i&11&+1-6i&29&-7-2i&56\\
+1-2i&39&+1-4i&38&+5+4i&32&+5-6i&1
\end{ResidueTable}
\bigskip
\begin{center}Modul $-7+2i,\quad D=53.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&-4&8&-3i&12&-4-2i\\
1&+1+i&5&-2+3i&9&-4-i&13&+i\\
2&+2i&6&+2-i&10&+1+2i&&\\
3&-2+2i&7&+3+i&11&-3+i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&13&-3&47&+5+2i&51&+5-4i&16\\
+1+i&1&-3+2i&30&+5-2i&15&-7&28\\
+1-i&40&-3-2i&18&+1+6i&27&-7+2i&17\\
+1+2i&19&+1+4i&24&+1-6i&7&&\\
+1-2i&36&+1-4i&25&+5+4i&9&&
\end{ResidueTable}
\clearpage

\SourceLeaf{054}\ArithmeticHead{47}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modul $7,\quad D=49.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&4&+3i&8&-2&12&+i\\
1&+1-2i&5&-1+3i&9&-2-3i&&\\
2&-3+3i&6&-2-2i&10&-1+i&&\\
3&+3+2i&7&+1+2i&11&+1+3i&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&12&+1-2i&1&+1+4i&29&+1+6i&34\\
+1+i&46&-3&16&+1-4i&11&+1-6i&46\\
+1-i&34&-3+2i&45&+5+2i&42&+5+4i&9\\
+1+2i&7&-3-2i&27&+5-2i&6&+5-4i&15
\end{ResidueTable}
\bigskip
\begin{center}Modul $+5+4i,\quad D=41.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&3&+1-3i&6&+2+2i&9&-1-3i\\
1&-2+i&4&-2i&7&-1+2i&10&+i\\
2&-1+i&5&-3&8&-4&&
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&10&+1-2i&27&+1+4i&8&+1+6i&15\\
+1+i&32&-3&5&+1-4i&39&+1-6i&33\\
+1-i&22&-3+2i&3&+5+2i&4&+5-4i&32\\
+1+2i&31&-3-2i&6&+5-2i&29&&
\end{ResidueTable}
\bigskip
\begin{center}Modul $+1+6i,\quad D=37.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&3&+2+2i&6&-1+2i&9&+i\\
1&-1+i&4&+2-i&7&-3i&&\\
2&-2i&5&-1+3i&8&-2+3i&&
\end{ResidueTable}
\clearpage

\SourceLeaf{055}\ArithmeticHead{48}{L}{ARITHMETIK.\quad NACHLASS.}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&9&+1-2i&24&+1+4i&2&+1-6i&11\\
+1+i&28&-3&34&+1-4i&3&&\\
+1-i&19&-3+2i&32&+5+2i&5&&\\
+1+2i&13&-3-2i&17&+5-2i&10&&
\end{ResidueTable}
\begin{center}Modul $+5+2i,\quad D=29.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&2&-2i&4&+1+2i&6&-3+i\\
1&-1+i&3&+2+2i&5&+2+i&7&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&7&+1+2i&4&-3+2i&13&+1-4i&1\\
+1+i&22&+1-2i&26&-3-2i&9&+5-2i&11\\
+1-i&15&-3&3&+1+4i&20&&
\end{ResidueTable}
\begin{center}Modul $+1+4i,\quad D=17.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r||r|r}
0&1&1&+1-2i&2&-2&3&+1-i&4&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r||r|r}
+i&4&+1-i&3&+1-2i&1&-3+2i&7&+1-4i&10\\
+1+i&7&+1+2i&6&-3&3&-3-2i&5&&
\end{ResidueTable}
\begin{center}Modul $-3+2i,\quad D=13.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
0&+1&1&+1-i&2&-2i&3&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&3&+1-i&1&+1-2i&11&-3-2i&7\\
+1+i&4&+1+2i&10&-3&2&&
\end{ResidueTable}
\clearpage

\SourceLeaf{056}\ArithmeticHead{49}{R}{ÜBER GANZE KOMPLEXE ZAHLEN.}
\begin{center}Modul $3,\quad D=9.$\end{center}
\PowerTitle
\begin{ResidueTable}{r|r||r|r||r|r}
0&+1&1&+1-i&2&+i
\end{ResidueTable}
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&2&1+i&3&1+2i&1&1-2i&3
\end{ResidueTable}
\begin{center}Modul $1+2i,\quad D=5.$\end{center}
\begin{center}\textit{Primitivwurzel.}\end{center}
\[+i\]
\IndexTitle
\begin{ResidueTable}{r|r||r|r||r|r||r|r}
+i&1&1+i&3&1-i&2&1-2i&1
\end{ResidueTable}
\begin{center}
\begin{tikzpicture}[x=.23cm,y=.23cm,line width=.45pt,font=\scriptsize]
\foreach \x in {0,...,24}{\foreach \y in {0,...,24}{\fill (\x,\y) circle[radius=.075];}}
\foreach \x in {0,6,12,18,24}{\draw (\x,0)--(\x,24);}
\foreach \y in {0,6,12,18,24}{\draw (0,\y)--(24,\y);}
\draw[line width=.65pt] (2,8)--(10,21)--(23,13)--(15,0)--cycle;
\draw[line width=.6pt] (8.5,4)--(12.5,10.5)--(19,6.5)--(15,0)--cycle;
\draw[line width=.6pt] (12.5,10.5)--(15,0) (8.5,4)--(19,6.5);
\foreach \x/\y in {2/8,10/21,23/13,12.5/10.5}{\draw[fill=white] (\x,\y) circle[radius=.16];}
\node[fill=white,inner sep=.1pt] at (12.6,3.0) {$0$};
\node[fill=white,inner sep=.1pt] at (15.6,4.0) {$1$};
\node[fill=white,inner sep=.1pt] at (14.6,7.4) {$2$};
\node[fill=white,inner sep=.1pt] at (11.6,6.5) {$3$};
\node[below] at (12,-.7) {$13+8i$};
\end{tikzpicture}
\end{center}
\vfill\noindent\small X$_1$.\hfill7\par\normalsize
\clearpage

\SourceLeaf{057}\ArithmeticHead{50}{L}{ARITHMETIK.\quad NACHLASS.}
\begin{center}$481\quad\text{Div. per }9+20i$\end{center}
\begin{ResidueTable}{r|r}
52+169i&208+195i\\
65+91i&221+117i\\
78+13i&234+39i\\
130+182i&74+111i\\
143+104i&148+222i\\
156+26i&185+37i
\end{ResidueTable}
\bigskip
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Zur Notiz [2] vergleiche man die einschlägigen Bemerkungen in Artikel 21 des \textsc{Bachmann}'schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«.

Die Notiz [3] entspricht (nach einer Mitteilung von P. \textsc{Bachmann}) vollständig den einschlägigen Bestimmungen in der \textit{Commentatio secunda} (Werke II, S. 113 ff.) über biquadratische Reste. Die Tabellen geben für jeden der betrachteten Moduln zuerst die Reste\footnote{Es sind aber nicht überall die nach der im Text (S. 39) gegebenen Formel \textls[120]{kleinsten} Reste.} der ersten $\tfrac14(D-1)$ \textit{Potenzen einer Primitivwurzel} bis zum Rest $i$ an, woraus sich die Reste der folgenden Potenzen leicht entnehmen lassen. Dann folgen die \textit{Indizes} für die Einheit $i$ und die Primfaktoren $1+i$ und $\alpha+\beta i$, für die $\alpha\equiv1\ (\mathrm{mod.}\ 4)$ gilt und deren Norm $\alpha^2+\beta^2$ kleiner als $D$ ist, ausgenommen die Primzahl $a+bi$ selbst.

Für die Moduln $-3+2i$, $3$ und $1+2i$ steht in der Handschrift \textls[120]{Elementarwurzel} statt \textls[120]{Primitivwurzel}.

Die Abbildung enthält im inneren, schräg stehenden (in der Handschrift rot gezeichneten) großen Quadrat ein vollständiges Restsystem modulo $13+8i$, von dem durch das kleinere Quadrat ein Viertel abgetrennt ist.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{058}\NoSourceHead
\SourceGroup{VII}
\HistoricTitle{BEWEIS EINES ZUR THEORIE DER BIQUADRATISCHEN RESTE GEHÖRENDEN SATZES AUS DER HÖHEREN ARITHMETIK.}
\HistoricCitation{[Aus Handbuch 21, Bg, S. 5, 6.]}
\par\indent Es sei $a$ eine positive oder negative ganze Zahl der Form $4m+1$ und $n$ eine positive ganze Zahl, die mit $a$ keinen gemeinsamen Teiler hat. $f$ bezeichne die Menge der Zahlen $1,2,3,\ldots,n$, $f'$ die ungeraden darunter und $f''$ die geraden; ferner bezeichne $g$ die Zahlen $\tfrac12f''$, also alle Zahlen $1,2,3,\ldots,\tfrac12n$ oder $1,2,3,\ldots,\tfrac12(n-1)$, je nachdem, ob $n$ gerade oder ungerade ist, und $h$ die übrigen Zahlen $\tfrac12n+1$, $\tfrac12n+2,\ldots,n$ oder $\tfrac12(n+1)$, $\tfrac12(n+3),\ldots,n$. Dann gilt
\[
\tfrac14n(a-1)=\sum\left[\frac{fa}{4n}+\frac14\right]+\sum\left[\frac{fa}{4n}+\frac12\right]
\]
\[
\begin{aligned}
\tfrac14n(a-1)&=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{ha}{2n}\right]
=\sum\left[\frac{ga}{2n}+\frac12\right]-\sum\left[\frac{ga}{2n}\right]+\sum\left[\frac{fa}{2n}\right]\\
&=\sum\left[\frac{ga}{2n}+\frac12\right]-\sum\left[\frac{ga}{2n}\right]+\sum\left[\frac{fa}{4n}\right]+\sum\left[\frac{fa}{4n}+\frac12\right]\\
&=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{f'a}{4n}\right]+\sum\left[\frac{fa}{4n}+\frac12\right],
\end{aligned}
\]
\noindent folglich
\[
\sum\left[\frac{fa}{4n}+\frac14\right]=\sum\left[\frac{ga}{2n}+\frac12\right]+\sum\left[\frac{f'a}{4n}\right]
\]
\noindent und
\[
\sum\left[\frac{fa}{4n}+\frac12\right]-\sum\left[\frac{fa}{4n}+\frac14\right]=\sum\left[\frac{f'a}{4n}+\frac12\right]-\sum\left[\frac{f'a}{4n}\right].
\]
\noindent Nun aber ist
\[
\left[\frac{ha}{4n}+\frac12\right]-\left[\frac{ha}{4n}+\frac14\right]=\left[\frac{(n-h)a}{4n}+\frac12\right]-\left[\frac{(n-h)a}{4n}+\frac14\right],
\]
\par\vfill\noindent\hfill7*\par
\clearpage

\SourceLeaf{059}\ArithmeticHead{52}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent also
\[
\sum\left[\frac{fa}{4n}+\frac12\right]-\sum\left[\frac{fa}{4n}+\frac14\right]=2\sum\left[\frac{ga}{4n}+\frac12\right]-2\sum\left[\frac{ga}{4n}+\frac14\right],
\]
\noindent wenn $n$ ungerade ist,
\[
=2\sum\left[\frac{ga}{4n}+\frac12\right]-2\sum\left[\frac{ga}{4n}+\frac14\right]-\left[\frac a8+\frac12\right]+\left[\frac a8+\frac14\right],
\]
\noindent wenn $n$ gerade ist.

Das Theorem kann also auch so ausgedrückt werden:\newline
»Die Summe aller
\[
\left[\frac{f'a}{4n}+\frac12\right]-\left[\frac{f'a}{4n}\right],
\]
\noindent wobei $f'$ alle ungeraden Zahlen bis einschließlich $n$ bezeichnet, ist gleich der doppelten Summe aller
\[
\left[\frac{ga}{4n}+\frac12\right]-\left[\frac{ga}{4n}+\frac14\right],
\]
\noindent wenn $g$ alle Zahlen bis $\tfrac12n$ bezeichnet; allerdings muss für $g=\tfrac12n$ nur der halbe Wert gezählt werden«.
\ClosingRule
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent\textsc{Gauss} hat nicht näher angedeutet, bei welchen Gelegenheiten der hier mitgeteilte Satz in der Theorie der biquadratischen Reste verwendbar ist; vermutlich hat er ihm bei Umformungen gedient, die denen ähneln, die in der \textit{Commentatio secunda}, art. 73—75, Werke II, S. 143 ff. und in verwandten Aufzeichnungen auftreten.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{060}\NoSourceHead
\SourceGroup{VIII}
\HistoricTitle{[ZUM REZIPROZITÄTSGESETZ DER QUADRATISCHEN UND DER BIQUADRATISCHEN RESTE.]}
\HistoricCitation{[Auf einem Deckelblatt in Ec2, Kapsel 43.]}
\NumberedItem{1}
\begin{center}\textit{Das Fundamentaltheorem für die quadratischen Reste.}\end{center}
\par\indent Es sei
\[
\begin{aligned}
\left(\frac ba\right)&=1&&\text{wenn }b\mathrm{R}a\\
\left(\frac ba\right)&=-1&&\text{wenn }b\mathrm{N}a.
\end{aligned}
\]
\noindent Dann gilt (wenn $a,b$ ungerade und positiv sind)
\[
2\left(\frac ba\right)\left(\frac ab\right)=1+\left(\frac{-1}a\right)+\left(\frac{-1}b\right)-\left(\frac{-1}a\right)\left(\frac{-1}b\right).
\]
\NumberedItem{2}
\par\indent Die verschiedenen Zahlen, die nach dem Modul $a+ib$ allen Zahlen kongruent sind, lassen sich am besten in \textit{zwei} Mengen vorstellen, nämlich
\[
\begin{array}{rl}
1)&\alpha+i\alpha',\ \text{wobei }\alpha,\alpha'\text{ alle geraden Zahlen zwischen }-a\text{ und }+a,\\
2)&\beta+i\beta',\ \text{wobei }\beta,\beta'\text{ alle ungeraden Zahlen zwischen }-b\text{ und }+b
\end{array}
\]
\noindent vorstellen.
\clearpage

\SourceLeaf{061}\ArithmeticHead{54}{L}{ARITHMETIK.\quad NACHLASS.}
\NumberedItem{3}
\par\indent Sind $a+bi$, $a'+b'i$ Primzahlen, $a,a'$ ungerade, $b,b'$ gerade und gilt
\[
\begin{aligned}
(a'+b'i)^{\tfrac14(aa+bb-1)}&\equiv i^\mu\ (\mathrm{mod.}\ a+bi)\\
(a+bi)^{\tfrac14(a'a'+b'b'-1)}&\equiv i^{\mu'}\ (\mathrm{mod.}\ a'+b'i),
\end{aligned}
\]
\noindent so ist
\[
\mu-\mu'-\tfrac12\{(a'-1)b+(a-1)b'+bb'\}
\]
\noindent durch $4$ teilbar.

In reellen Zahlen lässt sich das elegant so ausdrücken:
\[
\begin{gathered}p=aa+bb\\\pi=\alpha\alpha+\beta\beta\end{gathered}
\qquad a\equiv\alpha\equiv1\ (\mathrm{mod.}\ 4)
\]
\[
\begin{aligned}
\text{Charakter }\frac{a\alpha+b\beta}{p}&=\text{Charakter }\frac{a\alpha+b\beta}{\pi}+\tfrac14(a\alpha+b\beta-1)\\
\text{Charakter }\frac{a\alpha-b\beta}{p}+\text{Charakter }\frac{a\alpha-b\beta}{\pi}&=\tfrac14(a\alpha-b\beta-1).
\end{aligned}
\]
\par\indent Noch schöner lässt sich das F[undamental] T[heorem] so verallgemeinern.

Es seien $m,m'$ ungerade komplexe Zahlen,\newline
\hspace*{6em}$p,p'$ ihre Normen,
\[
\begin{aligned}
m&\equiv i^\lambda\ (\mathrm{mod.}\ 2+2i)\\
m'&\equiv i^{\lambda'}\ (\mathrm{mod.}\ 2+2i);
\end{aligned}
\]
\noindent Dann ist
\[
\mathrm{Ch}\frac m{m'}-\mathrm{Ch}\frac{m'}m=\tfrac14(p'-1)\lambda-\tfrac14(p-1)\lambda'+\tfrac18(p-1)(p'-1).
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Unter $\mathrm{Ch}\frac m{m'}$ und $\mathrm{Ch}\frac{m'}m$ ist hier der Exponent $\rho$ beziehungsweise $\rho'$ in den Kongruenzen
\[
m^{\frac{p-1}{4}}\equiv i^\rho\ (\mathrm{mod.}\ m'),\quad m'^{\frac{p'-1}{4}}\equiv i^\rho\ (\mathrm{mod.}\ m)
\]
\noindent zu verstehen.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\clearpage\endgroup

\SourceLeaf{062}\ArithmeticHead{55}{R}{ZUM REZIPROZITÄTSGESETZ.}
\NumberedItem{4}
\HistoricCitation{[Aus Handbuch 21, Bg, S. 24.]}
\par\indent Das Fundamentaltheorem für die biquadratischen Reste ist
\[
\mathrm{Dec.}\frac{A+Bi}{a+bi}-\mathrm{Dec.}\frac{a+bi}{A+Bi}=\tfrac12(A-1)b+\tfrac12(a-1)B+\tfrac12Bb.
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Eine Datierung der Aufzeichnungen [1]—[3.] ist nicht gelungen. Für [4.] ergibt sich als untere Zeitgrenze das Ende des Jahres 1813.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{063}\NoSourceHead
\SourceGroup{IX}
\HistoricTitle{HAUPTPUNKTE DES BEWEISES FÜR DIE BIQUADRATISCHEN RESTE.}
\HistoricCitation{[Ein Zettel in Ec3, Kapsel 43.]}
\par\indent Rest $a+bi=m$, Modul $A+Bi=M$, beide $\equiv1\ (\mathrm{mod.}\ 2+2i)$.

1. Man bildet den ersten Quadranten von $M$ und erhält dessen Variegation durch Division durch $m$.

2. Man verbindet den Punkt $0$ auf beliebige Weise, ohne jedoch die Ligamente der Variegation zu verlassen, mit $\dfrac{m-1}{1+i}$ durch die Linie $l$ und zieht ebenso die Linien $(l',l'',l''')$
\[
il+m,\ -l+(1+i)m,\ -il+im.
\]
\noindent Dadurch wird das ganze Quadrat mit Ausnahme des mittleren Quadrats, das ohnehin den Intensor $0$ hat, symmetrisch in $4$ Teile geteilt; zwischen $l$ und $l'$ liegt $Q$, zwischen $l'$ und $l''$ liegt $Q'$ usw.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=.012cm,line width=.8pt,font=\small]
\draw (0,327)--(340,447)--(455,121)--(110,0)--cycle;
\draw (0,327)--(200,323)--(200,206);
\draw (110,0)--(116,206)--(250,203)--(248,123)--(455,121);
\draw (340,447)--(337,245)--(200,245);
\draw (250,245)--(248,123);
\node at (-14,335) {$m$};\node at (110,-20) {$0$};
\node at (115,113) {$l$};\node at (120,325) {$l'$};
\node at (337,320) {$l''$};\node at (340,125) {$l'''$};
\node at (85,245) {$Q$};\node at (255,336) {$Q'$};
\node at (370,205) {$Q''$};\node at (185,98) {$Q'''$};
\end{tikzpicture}
\end{center}
\clearpage

\SourceLeaf{064}\ArithmeticHead{57}{R}{BIQUADRATISCHE RESTE.}
\par\indent 3. Es sei $-iQ'''=Q^{\mathrm{IV}}$. Wir ersetzen $Q'''$ durch seine Variegation $Q^{\mathrm{IV}}$; da aber deren Quadrate durchweg Intensoren haben, die um $1$ kleiner sind als die Intensoren von $Q'''$, muss noch der gesamte Inhalt von $Q^{\mathrm{IV}}$ hinzugefügt werden. Die Anordnung sieht also so aus:
\begin{center}
\begin{tikzpicture}[x=.012cm,y=.012cm,line width=.8pt,font=\small]
\draw (0,324)--(335,457)--(465,128);
\draw (0,324)--(130,0);
\draw (0,324)--(0,125)--(-85,125)--(-85,0)--(130,0)--(130,216)--(255,216)--(255,128)--(465,128);
\draw (0,324)--(209,324)--(209,216);
\draw (335,457)--(335,257)--(209,257);
\draw (255,257)--(255,216);
\fill (118,327)--(128,324)--(118,321)--cycle;
\node at (100,260) {$Q$};\node at (260,350) {$Q'$};
\node at (360,210) {$Q''$};\node at (15,74) {$Q^{\mathrm{IV}}$};
\end{tikzpicture}
\end{center}
\par\indent 4. Ebenso sei
\[
Q''-im=Q^{\mathrm{V}},\ im-iQ'=Q^{\mathrm{VI}};
\]
\noindent die Intensoren von $Q^{\mathrm{VI}}$ sind die Intensoren von $Q$ mit umgekehrtem Vorzeichen, genauso wie die von $Q^{\mathrm{V}}$ . . . .
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Vgl. zu diesem Bruchstück die »\textit{Vorbereitungen zur allgemeinen Theorie der biquadratischen Reste}«, Werke II, S. 326—331. Unter »Variegation des ersten Quadranten von $M$ durch Division durch $m$« dürfte das Quadrat mit dem Ecken $0$, $\dfrac M m$, $(1+i)\dfrac M m$, $i\dfrac M m$ zu verstehen sein. Der Begriff des Intensors wird a. a. O. in art. 4, Werke II, S. 328, definiert. Statt »Ligamenten« verwendet \textsc{Gauss} dort den Ausdruck »Ligaturen«; man liegt wohl nicht falsch, wenn man das Bruchstück früher datiert als die »Vorbereitungen«. Dasselbe dürfte gelten für Notizen aus dem Nachlass im Handbuch 18, Bd (begonnen im Oktober 1805), S. 248—256, und für andere Studien in der Scheda An, S. 74—88, die \textsc{Schering} in seiner Fußnote (Werke II, S. 334) verwendet zu haben scheint, die sich aber wegen ihrer allzu skizzenhaften Form nicht zur Veröffentlichung eignen.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule
\vfill\noindent X$_1$.\hfill8\par
\clearpage\endgroup

\SourceLeaf{065}\NoSourceHead
\SourceGroup{X}
\HistoricTitle{ZUR THEORIE DES BIQUADRATISCHEN RESTES $1+i$.}
\HistoricCitation{[Zwei Zettel in Ec3, Kapsel 43.]}
\NumberedItem{1}
\par\indent Modul $a+bi=p$, $b$ gerade und positiv, $aa+bb=D$.

1. Es sei $\Omega$ die Menge der Zahlen $x+iy$ mit
\[
\frac{x+iy}{a+bi}=\xi+i\eta,
\]
\noindent wobei $\xi,\eta$ zwischen $0$ und $\tfrac12$ liegen.

2. Man teile $\Omega$ in zwei Klassen $M$ und $N$, wobei für $M$ $\xi-\eta$ positiv und für $N$ negativ ist, und bezeichne die Anzahlen der in $M$ und $N$ enthaltenen Zahlen mit $m,n$. Dann gilt
\[
m+n=\tfrac14(D-1).
\]
\par\noindent\hspace*{\parindent}3. Der Decident von
\[
\begin{array}{rccl}
1+i&\text{ist dann}&\equiv&3m+2n\\
1-i&&\equiv&2m+n\\
-1+i&&\equiv&3n\\
-1-i&&\equiv&m
\end{array}
\]
\par\noindent\hspace*{\parindent}4. Durch Induktion haben wir gefunden, dass, wenn unter den Zahlen
\[
\left[\frac ab\right],\left[\frac{3a}b\right],\left[\frac{5a}b\right],\left[\frac{7a}b\right],\ldots,\left[\frac{(b-1)a}b\right]
\]
\clearpage

\SourceLeaf{066}\ArithmeticHead{59}{R}{ZUR THEORIE DES BIQUADRATISCHEN RESTES $1+i$.}
\noindent insgesamt $\mu$ gerade und $\nu$ ungerade sind, man
\[
m-\mu=n-\nu
\]
\noindent erhalten wird, wodurch $m$ und $n$ bestimmt sind.

5. Beispiel $p=9+14i$
\[
\left[\frac9{14}\right],\left[\frac{27}{14}\right],\left[\frac{45}{14}\right],\left[\frac{63}{14}\right],\left[\frac{81}{14}\right],\left[\frac{99}{14}\right],\left[\frac{117}{14}\right]=0,\ 1,\ 3,\ 4,\ 5,\ 7,\ 8;
\]
\[
\mu=3,\ \nu=4
\]
\noindent\hspace*{\parindent}[Beispiel] $p=5+12i$
\[
\left[\frac5{12}\right],\left[\frac{15}{12}\right],\left[\frac{25}{12}\right],\left[\frac{35}{12}\right],\left[\frac{45}{12}\right],\left[\frac{55}{12}\right]=0,\ 1,\ 2,\ 2,\ 3,\ 4;
\]
\[
\mu=4,\ \nu=2.
\]
\par\noindent\hspace*{\parindent}6. Man hat $\mu+\nu=\tfrac12b$,
\[
\nu=\left[\frac ab\right]+\left[\frac{3a}b\right]+\left[\frac{5a}b\right]+\ldots-2\left[\frac a{2b}\right]-2\left[\frac{3a}{2b}\right]-2\left[\frac{5a}{2b}\right]\ldots
\]
\noindent Der erste Teil ist $=\tfrac14(a-1)b$, sofern $a$ positiv ist:
\[
\begin{aligned}
\nu={}&\tfrac14(a-1)b+2\left[\frac ab\right]+2\left[\frac{2a}b\right]+2\left[\frac{3a}b\right]+\ldots+2\left[\frac{\tfrac12b\mathpunct{.}a}b\right]\\
&-2\left[\frac a{2b}\right]-2\left[\frac{2a}{2b}\right]-2\left[\frac{3a}{2b}\right]-\ldots-2\left[\frac{ba}{2b}\right]\\
={}&\tfrac14(a-1)b+2\varphi(b,a)-2\varphi(2b,a)\\
={}&-\tfrac14(a-1)b-2\varphi(a,b)+2\varphi(a,2b).
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Nun ist
\[
\begin{aligned}
2\varphi(a,2b)-2\varphi(a,b)&=\tfrac12(a-1)(b-1)\\
&\quad-4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-3)b}a\right]\right\}
\end{aligned}
\]
\centerline{wenn $a\equiv1\ (\mathrm{mod.}\ 4)$ gilt,}
\[
\begin{aligned}
{}={}&\tfrac12(a+1)(b-1)\\
&-4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\right\}
\end{aligned}
\]
\centerline{wenn $a\equiv3\ (\mathrm{mod.}\ 4)$ gilt,}
\noindent also
\[
\begin{array}{cll}
\equiv0\ \mathrm{mod.}\ 4,&\text{für $a$ der Form}&8n+1,8n+7\\
\equiv2\ \mathrm{mod.}\ 4,&\text{für $a$ der Form}&8n+3,8n+5.
\end{array}
\]
\par\vfill\noindent\hfill8*\par\clearpage

\SourceLeaf{067}\ArithmeticHead{60}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent[7.] Ferner gilt
\[
\begin{aligned}
m&=\tfrac18(D-1)+\tfrac14b-\nu\\
n&=\tfrac18(D-1)-\tfrac14b+\nu.
\end{aligned}
\]
\noindent Also ist der Decident von $1+i$
\[
\begin{aligned}
{}&=\tfrac58(D-1)+\tfrac14b-\nu\\
&=\tfrac58(D-1)+\tfrac14ab+h,
\end{aligned}
\]
\noindent wobei
\[
\begin{array}{rclllll}
h={}&0&\text{für}&a&\text{[von der]}&\text{Form}&8n+1,8n+7,\\
&2&\text{„}&\text{„}&\text{„\quad „}&\text{„}&8n+3,8n+5;
\end{array}
\]
\noindent man kann dafür auch $\dfrac{aa-1}{4}$ setzen.
\[
\begin{aligned}
\tfrac18\{5aa+5bb-5+2ab+2aa-2\}&=\tfrac18(7aa+2ab+5bb-7)\\
&\equiv\tfrac18(-aa+2ab-3bb+1),
\end{aligned}
\]
\noindent da die Differenz
\[
{}=aa+bb-1.
\]
\noindent Damit ist der Lehrsatz bewiesen, wenn man die obige Induktion als richtig annimmt.
\begin{center}\textit{Größere Tabelle für $m,n$,}\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{center}
\begin{tabular}{r|r||r|r||r|r||}
$1+2i$&1.0&$3+2i$&1.2&$5+2i$&4.3\\
$1+4i$&3.1&$3+4i$&4.2&$5+4i$&4.6\\
$1+6i$&6.3&$3+6i$&6.5&$5+6i$&9.6\\
$1+8i$&10.6&$3+8i$&9.9&$5+8i$&11.11\\
$1+10i$&13.10&$3+10i$&15.12&$5+10i$&16.15\\
$1+12i$&21.15&$3+12i$&19.17&$5+12i$&22.20\\
$1+14i$&28.21&$3+14i$&26.25&$5+14i$&27.28\\
$1+16i$&36.28&$3+16i$&35.31&$5+16i$&37.33\\
$1+18i$&45.36&$3+18i$&43.40&$5+18i$&44.43\\
$1+20i$&55.45&$3+20i$&52.50&$5+20i$&54.52\\
$1+22i$&66.55&$3+22i$&64.59&$5+22i$&65.62
\end{tabular}
\par\medskip
\begin{tabular}{r|r||r|r||r|r}
$7+2i$&6.7&$9+2i$&11.10&$11+2i$&15.16\\
$7+4i$&7.9&$9+4i$&13.11&$11+4i$&18.16\\
$7+6i$&9.12&$9+6i$&14.15&$11+6i$&18.21\\
$7+8i$&16.12&$9+8i$&16.20&$11+8i$&23.23\\
$7+10i$&20.17&$9+10i$&25.20&$11+10i$&25.30\\
$7+12i$&25.23&$9+12i$&29.27&$11+12i$&36.30\\
$7+14i$&31.30&$9+14i$&34.35&$11+14i$&40.39\\
$7+16i$&38.38&$9+16i$&42.42&$11+16i$&49.45\\
$7+18i$&46.47&$9+18i$&51.50&$11+18i$&55.56\\
$7+20i$&55.57&$9+20i$&61.59&$11+20i$&66.64\\
$7+22i$&69.64&$9+22i$&72.69&$11+22i$&76.75
\end{tabular}
\end{center}\endgroup
\par\indent Eine besondere Untersuchung verdient die Anzahl der geraden und ungeraden [Zahlen] im ersten Quadranten. Sie ist gleich der Anzahl aller Zahlen in $A$ beziehungsweise $B$.
\clearpage

\SourceLeaf{068}\ArithmeticHead{61}{R}{ZUR THEORIE DES BIQUADRATISCHEN RESTES $1+i$.}
\begin{center}
\begin{tikzpicture}[x=.75cm,y=.75cm,line width=.4pt]
\draw (0,0)--(0,2)--(2,2)--(2,0)--cycle;
\draw (0,0)--(2,2);
\node at (.57,1.46) {$B$};\node at (1.46,.55) {$A$};
\node[anchor=east,inner sep=1pt] at (0,0) {$\tfrac12m$};
\node[anchor=west,inner sep=1pt] at (2,0) {$0$};
\node[anchor=west,inner sep=1pt] at (2,2) {$\tfrac12mi$};
\end{tikzpicture}
\par\smallskip Das Vorzeichen von $i$ ändert nichts.
\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{center}
\begin{tabular}{r|r@{\qquad}r|r@{\qquad}r|r}
$1+2i$&0.1&$5+6i$&6.9&$1+10i$&12.13\\
$3+2i$&2.1&$1+8i$&8.8&$3+10i$&14.13\\
$1+4i$&2.2&$7+4i$&8.8&$7+8i$&12.16\\
$3+4i$&2.4&$3+8i$&8.10&$11+2i$&16.15\\
$5+2i$&4.3&$9+2i$&10.11&$11+4i$&18.16\\
$1+6i$&4.5&$7+6i$&12.9&$1+12i$&18.18\\
$5+4i$&6.4&$5+8i$&10.12&$9+8i$&20.16\\
$7+2i$&6.7&$9+4i$&12.12&$7+10i$&18.19
\end{tabular}
\par\medskip
\begin{tabular}{r|r@{\qquad}r|r}
$11+6i$&20.19&$3+14i$&26.25\\
$5+12i$&20.22&$13+6i$&25.25\\
$13+2i$&22.21&\multicolumn{1}{r}{}&\\
$9+10i$&20.25&\multicolumn{1}{r}{}&\\
$11+8i$&24.22&\multicolumn{1}{r}{}&\\
$13+4i$&22.24&\multicolumn{1}{r}{}&\\
$7+12i$&24.24&\multicolumn{1}{r}{}&\\
$1+14i$&24.25&\multicolumn{1}{r}{}&
\end{tabular}
\end{center}\endgroup
\noindent Dass die Zahlen in der ersten Spalte immer gerade sind, beweist man dadurch, dass, wenn die Summe aller Zahlen im ersten Quadranten $=t+iu$ ist und
\[
(a-bi)(t+iu)=T+iU
\]
\noindent gesetzt wird, man
\[
T+U=\tfrac18(pp-1)
\]
\noindent hat usw.
\NumberedItem{2}
\par\indent Das obige, nur auf Induktion beruhende Lemma wird durch das folgende ersetzt.

Sind $a,b-a$ positiv, so gilt
\[
M=-P+Q-R
\]
\noindent wobei
\[
\begin{aligned}
P&=\left[\frac ba\right]+\left[\frac{2b}a\right]+\left[\frac{3b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\\
&=\varphi(a,b)=\tfrac14(a-1)b-\varphi(b,a)
\end{aligned}
\]
\[
\begin{aligned}
Q&=\left[\tfrac12b+\frac a{2b}\right]+\left[\tfrac12b+\frac{3a}{2b}\right]+\left[\tfrac12b+\frac{5a}{2b}\right]+\ldots+\left[\tfrac12b+\frac{(b-1)a}{2b}\right]\\
&=\tfrac14bb+\varphi(2b,a)-\varphi(b,a)
\end{aligned}
\]
\[
\begin{aligned}
R&=\left[\frac{b+a}{b-a}\right]+\left[\frac{2(b+a)}{b-a}\right]+\left[\frac{3(b+a)}{b-a}\right]+\ldots+\left[\frac{\tfrac12(b-a-1)(b+a)}{b-a}\right]\\
&=\varphi(b-a,b+a).
\end{aligned}
\]
\clearpage

\GaussNewcommand{\GaussCrossFour}{\tikz[baseline=-.5ex,x=1em,y=1em,line width=.4pt]{\draw(.10,.10)--(.90,.60) (.10,.60)--(.90,.10);\draw(.05,.07)circle(.065) (.95,.63)circle(.065) (.05,.63)circle(.065) (.95,.07)circle(.065);}}
\SourceLeaf{069}\ArithmeticHead{62}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent Also
\[
M=\tfrac14bb-\tfrac14(a-1)b+\varphi(2b,a)-\varphi(b-a,b+a).
\]
\noindent Nun ist
\[
\begin{aligned}
\varphi(b-a,b+a)&=\varphi(b-a,2b)-\tfrac18(b-a)^2+\tfrac18\\
&=\tfrac12(b-a-1)b-\tfrac18(b-a)^2+\tfrac18-\varphi(2b,b-a)\\
&=\tfrac38bb-\tfrac14ab-\tfrac18aa-\tfrac12b+\tfrac18-\varphi(2b,b-a).
\end{aligned}
\]
\noindent Also
\[
M=\tfrac18aa-\tfrac18bb+\tfrac34b-\tfrac18+\varphi(2b,a)+\varphi(2b,b-a).
\]
\par\noindent\hspace*{\parindent}\GaussCrossFour\ Da nun $a$ ungerade und $b$ gerade ist, ergibt sich
\[
\begin{aligned}
\varphi(2b,b-a)={}&\left[\frac{b-a}{2b}\right]+\left[\frac{3(b-a)}{2b}\right]+\left[\frac{5(b-a)}{2b}\right]+\left[\frac{7(b-a)}{2b}\right]\\
&+\ldots+\left[\frac{(b-1)(b-a)}{2b}\right]\\
&+\left[\frac{b-a}b\right]+\left[\frac{2(b-a)}b\right]+\left[\frac{3(b-a)}b\right]+\ldots+\left[\frac{\tfrac12b(b-a)}b\right],
\end{aligned}
\]
\noindent oder, wenn man die ersten Summanden in umgekehrter Reihenfolge nimmt,
\[
\begin{aligned}
{}={}&\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\\
&+\frac{b-a-1}2+\frac{b-a-3}2+\frac{b-a-5}2+\ldots-\frac{a-1}2\\
&-\left[\frac ab\right]-\left[\frac{2a}b\right]-\left[\frac{3a}b\right]-\ldots-\left[\frac{\tfrac12ba}b\right]+1+2+3+\ldots+\tfrac12b-1.
\end{aligned}
\]
\noindent Also
\[
\begin{aligned}
\varphi(2b,a)+\varphi(2b,b-a)={}&2\left\{\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\right\}\\
&+\frac{b(b-a-1)}4
\end{aligned}
\]
\noindent und
\[
\begin{aligned}
M={}&2\left\{\left[\frac a{2b}\right]+\left[\frac{3a}{2b}\right]+\left[\frac{5a}{2b}\right]+\ldots+\left[\frac{(b-1)a}{2b}\right]\right\}\\
&+\tfrac18(D-1)+\tfrac12b-\tfrac14ab,
\end{aligned}
\]
\[
\begin{array}{cl}
(\#)&\begin{aligned}
M&=2\varphi(2b,a)-2\varphi(b,a)+\tfrac18(D-1)+\tfrac12b-\tfrac14ab\\
&=-2\varphi(a,2b)+2\varphi(a,b)+\tfrac18(D-1)+\tfrac14ab
\end{aligned}
\end{array}
\]
\begingroup\footnotesize
\[
\begin{array}{cll}
&&\text{je nachdem}\\
(\ast)&\left\{\begin{aligned}
M&=-\tfrac12(a-1)(b-1)+4\left\{\left[\frac ba\right]+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-3)b}a\right]\right\}\quad a\equiv1\\[1.5ex]
M&=-\tfrac12(a+1)\underbrace{(b-1)+4\Bigl\{\left[\frac ba\right]}_{\displaystyle+\tfrac18(D-1)+\tfrac14ab}+\left[\frac{3b}a\right]+\left[\frac{5b}a\right]+\ldots+\left[\frac{\tfrac12(a-1)b}a\right]\Bigr\}\quad a\equiv3
\end{aligned}\right.&\begin{array}{l}\vphantom{\dfrac11}\\[-1ex](\mathrm{mod.}\ 4)\end{array}
\end{array}
\]
\endgroup
\clearpage

\SourceLeaf{070}\ArithmeticHead{63}{R}{ZUR THEORIE DES BIQUADRATISCHEN RESTES $1+i$.}
\par\indent Man hat auch
\[
\begin{aligned}
\varphi(a,b)+\varphi(a,2b)={}&\tfrac14(a+1)(b-1)\\
&+2\left\{\left[\frac{2b}a\right]+\left[\frac{4b}a\right]+\left[\frac{6b}a\right]+\ldots+\left[\frac{[\tfrac14a]\mathpunct{.}2b}a\right]\right\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Es sei
\[
\varepsilon=\pm1\quad\text{für}\quad a\equiv\pm1\ (\mathrm{mod.}\ 4),
\]
\noindent so ist
\[
\begin{array}{rlr}
(a-\varepsilon)b&\text{durch}&8\\
(a-\varepsilon)(a+2+\varepsilon)&\text{durch}&16\\
(a-\varepsilon)(a+3\varepsilon)[b]&\text{durch}&32
\end{array}
\]
\noindent teilbar.
\[
\begin{aligned}
M&\equiv\tfrac12(a-\varepsilon)+\tfrac18(D-1)+\tfrac14ab\\
&\equiv\tfrac12(a-\varepsilon)+\tfrac18((a+b)^2-1).
\end{aligned}
\]
\NumberedItem{3}
\par\indent Die obige Formel $(\ast)$ lässt sich auch so darstellen:
\[
\begin{aligned}
M={}&\tfrac18(D-1)+\tfrac14ab+\tfrac12(a\mp1)\\
&-4\left\{\left[\frac{b+a}{2b}\right]+\left[\frac{b+2a}{2b}\right]+\left[\frac{b+3a}{2b}\right]+\ldots+\left[\frac{b+\tfrac12ba}{2b}\right]\right\}.
\end{aligned}
\]
\noindent Nämlich unmittelbar aus $(\#)$
\[
\begin{aligned}
M={}&\tfrac18(D-1)-\tfrac14ab+\tfrac12b\\
&+2\left[\frac a{2b}\right]+2\left[\frac{2a}{2b}\right]+2\left[\frac{3a}{2b}\right]+\ldots+2\left[\frac{\tfrac12ba}{2b}\right]\\
&+2\left[\frac{(\tfrac12b+1)a}{2b}\right]+\ldots+2\left[\frac{ba}{2b}\right]\\
&-2\left[\frac ab\right]-2\left[\frac{2a}b\right]-2\left[\frac{3a}b\right]-\ldots-2\left[\frac{\tfrac12ba}b\right]
\end{aligned}
\]
\[
\begin{aligned}
{}={}&\tfrac18(D-1)-\tfrac14ab+\tfrac12b\\
&-2\left[\frac{a+b}{2b}\right]-2\left[\frac{2a+b}{2b}\right]-2\left[\frac{3a+b}{2b}\right]-\ldots-2\left[\frac{\tfrac12(b-1)a+b}{2b}\right]\\
&-2\left[\frac{\tfrac12ba+b}{2b}\right]+2\left[\frac{(b-1)a}{2b}\right]+2\left[\frac{(b-2)a}{2b}\right]\\
&+\ldots+2\left[\frac{(\tfrac12b+1)a}{2b}\right]+2\left[\frac{ba}{2b}\right]
\end{aligned}
\]
\[
\begin{aligned}
{}={}&\tfrac18(D-1)+\tfrac14ab+2\left[\frac{a+2}4\right]\\
&-4\left\{\left[\frac{b+a}{2b}\right]+\ldots+\left[\frac{b+\tfrac12ba}{2b}\right]\right\}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Das Vorgehen bei der Umformung kann wohl schon vom Zeichen \GaussCrossFour\ an mit Vorteil abgekürzt werden. Vielleicht noch früher.
\clearpage

\SourceLeaf{071}\ArithmeticHead{64}{L}{ARITHMETIK.\quad NACHLASS.}
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Zu [1.] art. 1, 2, 3 vgl. \textit{Commentatio secunda} art. 72 (Werke II, S. 143), wo die Zeichen $m,n$ durch $g,g'$ und $D=a^2+b^2$ durch $p$ ersetzt sind. Der zu beweisende Satz steht am Ende des art. 76.

In [2.] bedeutet $M$ dasselbe wie $m$ in [1.]. Die Ausgangsformel $M=-P+Q-R$ ist nichts anderes als der Ausdruck für $g$ als Summe von Ganzzahlanteilen, von der man in art. 74 ausgeht und aus der man die Formel für $M$ vor dem Zeichen \GaussCrossFour\ auf genau dieselbe Weise herleitet. Die Formel für $M$ beim Zeichen $\#$ ist die Schlussformel für $g$ in art. 74. Die weiteren Umformungen, die für $M$ denselben Ausdruck liefern, der für $g$ in art. 75 (S. 148, Z. 2) angegeben wird, weichen von denen der \textit{Commentatio secunda} ab, in der »das Vorgehen bei der Umformung schon vom Zeichen \GaussCrossFour\ an mit Vorteil abgekürzt« wird. Da der Satz in [1.] aus einem auf Induktion beruhenden Lemma gewonnen und dieses in [2.] durch ein anderes »ersetzt« wird, ist zu vermuten, dass der Ausdruck, den \textsc{Gauss} für $g$ in art. 74 der \textit{Commentatio secunda} \textls[120]{hergeleitet} hat, ihm zur Zeit der Niederschrift dieser Betrachtungen ebenfalls nur auf induktivem Weg gewiss war; die Übereinstimmung der weiteren Entwicklungen mit denen der \textit{Commentatio secunda} lässt aber vermuten, dass sie nicht viel früher entstanden sind als der dort angegebene \textls[120]{Beweis} des Ergänzungssatzes für $1+i$.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{072}\NoSourceHead
\SourceGroup{XI}
\HistoricTitle{[BEWEIS DES REZIPROZITÄTSSATZES FÜR DIE BIQUADRATISCHEN RESTE, DER AUF DIE KREISTEILUNG GEGRÜNDET IST.]}
\HistoricCitation{[Zettel in Ec3, Kapsel 43.]}
\NumberedItem{1}
\par\indent Im Gebiet der gaußschen ganzen Zahlen sei $m$ eine ungerade komplexe Primzahl, $m'$ ihre Konjugierte und $\left[\dfrac km\right]$ diejenige der vier Einheiten $1,\ i,\ -1,\ -i$, zu der
\[
k^{\frac14(mm'-1)}
\]
\noindent nach dem Modul $m$ kongruent ist.
\[
\left(\frac kM\right)=\text{Produkt aller }\left[\frac km\right],
\]
\noindent indem man für $m$ sämtliche einzelnen Primfaktoren [von $M$] einsetzt.
\NumberedItem{2}
\noindent $p$ reelle positive Primzahl $\equiv1\ (\mathrm{mod.}\ 4)=mm'$\par
\noindent $q$ reelle positive Primzahl $\equiv1$\hspace{2em}, von $p$ verschieden und $=nn'$\par
\noindent Die Realteile von $m,n\equiv1\ (\mathrm{mod.}\ 4)$\par
\noindent $x$ eine Größe, die unbestimmt bleibt\par
\noindent $\mathrm X=\dfrac{x^p-1}{x-1}$\par
\noindent $e$ eine Primitivwurzel zum Modul $m$, und zwar eine solche, dass
\[
e^{\frac14(p-1)}\equiv i\ (\mathrm{mod.}\ m)
\]
\vfill\noindent X$_1$.\hfill9\par\clearpage

\SourceLeaf{073}\ArithmeticHead{66}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent oder
\[
\left(\frac em\right)=i.
\]
\[
\begin{aligned}
x+ix^e-x^{ee}-ix^{e^3}+x^{e^4}+\text{u.\,s.\,w.}-ix^{e^{p-2}}&=T\\
x^q+ix^{qe}-x^{qee}-ix^{qe^3}+x^{qe^4}+\text{u.\,s.\,w.}-ix^{qe^{p-2}}&=U.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Unter diesen Voraussetzungen gilt
\[
\begin{aligned}
TT&\equiv-m\bigl(x-x^e+x^{ee}-x^{e^3}+\text{u.\,s.\,w.}-x^{e^{p-2}}\bigr)\ (\mathrm{mod.}\ \mathrm X)\\
&\equiv-mV\ (\mathrm{mod.}\ \mathrm X).
\end{aligned}
\]
\noindent Dies folgt unmittelbar aus der Anwendung der Prinzipien (\textit{Disqu. Ar.} art. 345) unter Verwendung der in der \textit{Theoria Res. Biquadr.} artt. 18—20 angegebenen Sätze[*)].

Und da bekanntlich
\[
VV\equiv p\ (\mathrm{mod.}\ \mathrm X),
\]
\noindent ergibt sich
\[
T^4\equiv mmp\equiv m^3m'\ (\mathrm{mod.}\ \mathrm X).
\]
\par\noindent\hspace*{\parindent}Ferner gilt (\textit{Disqu. Arithm.} art. 53[**)])
\[
T^q\equiv U\ (\mathrm{mod.}\ q).
\]
\par\noindent\hspace*{\parindent}Auch lässt sich leicht erkennen, dass
\[
\left(\frac qm\right)U\equiv T\ (\mathrm{mod.}\ \mathrm X).
\]
\par\noindent\hspace*{\parindent}Aus der Verbindung dieser drei Sätze folgt leicht auf ähnliche Weise wie in \textit{Theorematis fundamentalis demonstrationes et ampliat. novae}, art. 6[***)]
\[
\left(\frac qm\right)(m^3m')^{\frac14(q-1)}\equiv1\ (\mathrm{mod.}\ q),
\]
\noindent folglich auch nach dem Modul $n$ und nach dem Modul $n'$.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Werke I, S. 422; II, S. 82ff.]\par
\noindent[**) Werke I, S. 43.]\par
\noindent[***) Werke II, S. 58.]\par
\endgroup\clearpage

\SourceLeaf{074}\ArithmeticHead{67}{R}{BEWEIS DES BIQUADRATISCHEN REZIPROZITÄTSGESETZES.}
\par\indent Diese beiden Kongruenzen sind äquivalent zu den Gleichungen
\[
\begin{aligned}
\left(\frac qm\right)\left(\frac mn\right)^3\left(\frac{m'}n\right)&=1\\
\left(\frac qm\right)\left(\frac m{n'}\right)^3\left(\frac{m'}{n'}\right)&=1
\end{aligned}
\]
\noindent oder, was dasselbe ist,
\[
\begin{aligned}
\left(\frac qm\right)\left(\frac{m'}n\right)&=\left(\frac mn\right)\\
\left(\frac qm\right)\left(\frac{m'}{n'}\right)&=\left(\frac m{n'}\right).
\end{aligned}
\]
\noindent Da nun allgemein
\[
\left(\frac{m'}n\right)\left(\frac m{n'}\right)=1,\quad\left(\frac{m'}{n'}\right)\left(\frac mn\right)=1,
\]
\noindent erhält man, wenn man die obigen Gleichungen mit $\left(\dfrac m{n'}\right)$ beziehungsweise $\left(\dfrac mn\right)$ multipliziert,
\[
\left(\frac qm\right)=\left(\frac mn\right)\left(\frac m{n'}\right)=\left(\frac mq\right).
\]
\NumberedItem{3}
\par\indent Der zweite Fall liegt vor, wenn $q\equiv3\ (\mathrm{mod.}\ 4)$.
\[
\begin{aligned}
T&=x+ix^e-x^{ee}-ix^{e^3}+\ldots\\
T_1&=x-ix^e-x^{ee}+ix^{e^3}+\ldots\\
U&=x^q+ix^{qe}-x^{qee}-ix^{qe^3}+\ldots\\
U_1&=x^q-ix^{qe}-x^{qee}+ix^{qe^3}+\ldots
\end{aligned}
\]
\[
\left(\frac qm\right)U\equiv T\ (\mathrm{mod.}\ \mathrm X)
\]
\[
U_1\equiv T_1\left(\frac qm\right)\ (\mathrm{mod.}\ \mathrm X)
\]
\[
T^q\equiv U_1\ (\mathrm{mod.}\ q)
\]
\[
TT_1\equiv(-1)^{\frac14(p-1)}p\ (\mathrm{mod.}\ \mathrm X)
\]
\[
T^{q+1}\equiv\left(\frac qm\right)\mathpunct{.}(-1)^{\frac14(p-1)}\mathpunct{.}p\ (\mathrm{mod.}\ \mathrm X;\ q)
\]
\[
T^{q+1}\equiv\left(\frac{-q}m\right)p
\]
\par\vfill\noindent\hfill9*\par\clearpage

\SourceLeaf{075}\ArithmeticHead{68}{L}{ARITHMETIK.\quad NACHLASS.}
\[
T^4\equiv mmp
\]
\[
T^{q+1}\equiv m^{\frac12(q+1)}p^{\frac14(q+1)}\equiv\left(\frac{-q}m\right)p.
\]
\begingroup\small
\begin{center}
\begin{tabular}{@{}c@{\quad}c@{\quad}c@{}}
\multicolumn{1}{l}{Also}&\multicolumn{2}{c}{Also}\\[.7ex]
\begin{tabular}{@{}c@{}}
$m^{\frac12(q+1)}p^{\frac14(q-3)}\equiv\left(\dfrac{-q}m\right)$\\[1ex]
Erhoben zur Potenz $\tfrac12(q-1)$\\[1ex]
$m^{\frac14(qq-1)}p^{\frac18(q-3)(q-1)}\equiv\left(\dfrac{-q}m\right)^{\frac12(q-1)}$
\end{tabular}
&\multicolumn{1}{|c|}{\begin{tabular}{c}$q\equiv3\ (\mathrm{mod.}\ 8)$\\[1ex]$\left(\dfrac mq\right)\equiv\left(\dfrac{-q}m\right)$\\[1ex]\strut\end{tabular}}
&\begin{tabular}{c}$q\equiv7\ (\mathrm{mod.}\ 8)$\\[1ex]$\ast$ unten\\[1ex]?\end{tabular}
\end{tabular}
\end{center}\endgroup
\par\indent In diesem Fall lautet die obige Gleichung
\[
\left(\frac mq\right)\mathpunct{.}p^{\frac12(q-1)}\equiv\left(\frac{-q}m\right)^3\ (\mathrm{mod.}\ q).
\]
\noindent Zugleich gilt aber allgemein (für $q\equiv3\ (\mathrm{mod.}\ 4)$)
\[
\left(\frac mq\right)^2\equiv p^{\frac12(q-1)}\ (\mathrm{mod.}\ q),
\]
\noindent woraus folgt
\[
\left(\frac mq\right)^3\equiv\left(\frac{-q}m\right)^3
\]
\noindent und somit
\[
\left(\frac mq\right)=\left(\frac{-q}m\right).
\]
\noindent(Man setzt $-q=k$; also gilt
\[
\left(\frac mk\right)=\left(\frac km\right)
\]
\noindent allgemein, wenn $k$ eine Primzahl $\equiv1\ (\mathrm{mod.}\ 4)$ ist, ob positiv oder negativ.)
\NumberedItem{4}
\par\indent Für die Anwendung auf zweigliedrige komplexe Zahlen sind zunächst zwei Sätze zu beachten.

1) $\left(\dfrac kl\right)=1$, wenn $k,l$ zwei reelle Zahlen ohne gemeinsamen Teiler sind und $l$ ungerade ist.
\clearpage

\SourceLeaf{076}\ArithmeticHead{69}{R}{BEWEIS DES BIQUADRATISCHEN REZIPROZITÄTSGESETZES.}
\par\indent 2) $\left(\dfrac il\right)=i^{\frac12(l-1)}$, wenn $l\equiv1\ (\mathrm{mod.}\ 4)$, also
\[
{}=(-1)^{\frac14(l-1)}.
\]
\noindent Es seien
\[
a+bi=m,\quad A+Bi=M
\]
\noindent ohne gemeinsamen Teiler; $a,A$ sind beide $\equiv1$.
\[
\begin{aligned}
\left(\frac{a+bi}{A+Bi}\right)\left(\frac A{A+Bi}\right)&=\left(\frac{aA+bAi+(A+Bi)(a-bi)}{A+Bi}\right)\\
&=\left(\frac{aA+bB}{A+Bi}\right)=\left(\frac{A+Bi}{aA+bB}\right)
\end{aligned}
\]
\noindent oder, da
\[
\left(\frac A{A+Bi}\right)=\left(\frac{Bi}A\right)=\left(\frac iA\right)=i^{\frac12(A-1)},
\]
\noindent ergibt sich
\[
\left(\frac mM\right)i^{\frac12(A-1)}=\left(\frac M{aA+bB}\right)
\]
\noindent und ebenso
\[
\left(\frac{M_1}{m_1}\right)i^{\frac12(a-1)}=\left(\frac{m_1}{aA+bB}\right),
\]
\noindent also ergibt sich durch Multiplikation
\[
\begin{aligned}
\left(\frac mM\right)\left(\frac{M_1}{m_1}\right)i^{\frac12(a+A-2}&=\left(\frac{Mm_1}{aA+Bb}\right)\\
&=\left(\frac{aA+bB+(aB-bA)i}{aA+bB}\right)\\
&=\left(\frac i{aA+Bb}\right)=i^{\frac12(aA+bB-1)}.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Folglich
\[
\begin{aligned}
\left(\frac mM\right)\left(\frac{M_1}{m_1}\right)&=i^{\frac12(aA+bB-1-A-a+2)}=i^{\frac12((a-1)(A-1)+bB)}\\
&=i^{\frac12bB}=\varepsilon,
\end{aligned}
\]
\noindent also $\pm1$, je nachdem, ob $\tfrac12b,\tfrac12B$ nicht beide ungerade [oder] beide ungerade sind. Also
\[
\left(\frac mM\right)=\varepsilon\left(\frac Mm\right)\qquad\text{W. Z. B. W.}
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Vgl. die Ausführungen zu diesem Beweis in Artikel 23 von \textsc{Bachmann}s Aufsatz »Über \textsc{Gauss}' zahlentheoretische Arbeiten«. \textsc{Schering} bemerkt (Göttinger Nachrichten 1879, S. 384), dass \textsc{Gauss} in einem Brief an \textsc{Eisenstein} (wie dieser es \textsc{Riemann} und \textsc{Riemann} wiederum \textsc{Schering} mündlich mitgeteilt habe) die Grundzüge seines Beweises des biquadratischen Reziprozitätssatzes mit Hilfe der Kreisteilung angegeben haben soll; leider sind die Briefe von \textsc{Gauss} an \textsc{Eisenstein} nicht wieder aufgefunden worden.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{077}\NoSourceHead
\SourceGroup{XII}
\HistoricTitle{[ZUR GESCHICHTE DER THEORIE DER KUBISCHEN UND BIQUADRATISCHEN RESTE.]}
\begin{center}\large\textsc{Gauss} an \textsc{Sophie Germain}.\end{center}
\par\indent Ihr Brief vom 20. Februar, der mich aber erst am 12. März erreicht hat,
war für mich eine Quelle ebenso großer Freude wie Überraschung. Wie süß ist meinem Herzen der Gewinn
einer so schmeichelhaften und kostbaren Freundschaft.
Die lebhafte Anteilnahme, die Sie an meinem Schicksal während dieses unheilvollen Krieges genommen haben, verdient
die aufrichtigste Dankbarkeit. Gewiss wäre mir Ihr Brief an General
\textsc{Pernety} sehr nützlich gewesen, wenn ich in die Lage gekommen wäre, einen
besonderen Schutz seitens der französischen Regierung in Anspruch nehmen zu müssen. Glücklicherweise haben mich die
Ereignisse und die Folgen des Krieges bisher nicht allzu sehr berührt,
obwohl ich überzeugt bin, dass sie großen Einfluss auf den künftigen Plan
meines Lebens haben werden. Aber wie soll ich Ihnen meine Bewunderung und mein Erstaunen beschreiben,
als ich sah, wie sich mein geschätzter Korrespondent Herr \textsc{Leblanc} in diese
berühmte Persönlichkeit verwandelte, die ein so glänzendes Beispiel für das gibt, was ich kaum
hätte glauben können. Die Neigung zu den abstrakten Wissenschaften im Allgemeinen und vor allem
zu den Geheimnissen der Zahlen ist sehr selten: man wundert sich nicht darüber; die bezaubernden
Reize dieser erhabenen Wissenschaft enthüllen sich in ihrer ganzen Schönheit nur
denen, die den Mut haben, sie zu ergründen. Wenn aber eine Person
dieses Geschlechts, die nach unseren Sitten und unseren Vorurteilen unendlich
mehr Hindernisse und Schwierigkeiten als die Männer zu überwinden hat, um sich mit diesen
dornigen Untersuchungen vertraut zu machen, dennoch diese Hemmnisse zu überwinden und in das einzudringen weiß,
was an ihnen am verborgensten ist, so muss sie ohne Zweifel den edelsten Mut,
ganz außergewöhnliche Talente, überlegenes Genie besitzen. In der Tat könnte mir nichts
auf schmeichelhaftere und unzweideutigere Weise beweisen, dass
\clearpage
\SourceLeaf{078}\ArithmeticHead{71}{R}{GAUSS AN SOPHIE GERMAIN.}
\noindent die Reize dieser Wissenschaft, die mein Leben mit so vielen Freuden verschönert hat, nicht
eingebildet sind, als die Vorliebe, mit der Sie sie beehrt haben.

Die gelehrten Bemerkungen, mit denen alle Ihre Briefe so reich angefüllt sind,
haben mir tausendfache Freude bereitet. Ich habe sie aufmerksam studiert, und ich bewundere die
Leichtigkeit, mit der Sie in alle Zweige der Arithmetik eingedrungen sind,
und den Scharfsinn, mit dem Sie sie zu verallgemeinern und zu vervollkommnen verstanden haben. Ich
bitte Sie, es als einen Beweis dieser Aufmerksamkeit anzusehen, wenn ich es wage, eine
Bemerkung zu einer Stelle Ihres letzten Briefes hinzuzufügen. Mir scheint, dass der
umgekehrte Satz, nämlich »\textls[100]{wenn die Summe der }$n^{\mathrm{emes}}$\textls[100]{ Potenzen zweier
beliebiger Zahlen die Form }$hh+nff$\textls[100]{ hat, so hat die Summe dieser Zahlen
selbst dieselbe Form}« etwas zu allgemein ausgesprochen ist.
Hier ist ein Beispiel, in dem diese Regel versagt:
\[
\begin{gathered}
15^{11}+8^{11}=8649755859375+8589934592={}\\
8658345793967=1595826^2+11\mathpunct{.}745391^2
\end{gathered}
\]
\noindent Dennoch lässt sich $15+8=23$ nicht auf die Form $xx+11yy$ bringen.

Ebenso verhält es sich mit dem Satz: \textls[100]{wenn einer der Faktoren der Formel }
$yy+nzz$ \textls[100]{(}$n$\textls[100]{ eine Primzahl) die Form }$(1,0,n)$\textls[100]{ hat,
so gehört der andere notwendig zu derselben Form.} Ihr Beweis
beweist nur, dass keine andere \textls[100]{unbestimmte} Form als eine solche, die
zu $(1,0,n)$ äquivalent ist, multipliziert mit der Form $(1,0,n)$ das
Produkt $(1,0,n)$ ergeben kann; dieser Beweis erstreckt sich aber nicht auf die
\textls[100]{bestimmten} Zahlen. Es sei, für die Determinante $-n$, $C$ eine Klasse von Formen, eine beliebige,
jedoch weder der Hauptklasse noch einer anderen \textls[100]{ambigen} Klasse äquivalent, es sei $D$
die aus der Verdopplung von $C$ hervorgehende Klasse (die von der Hauptklasse verschieden sein wird),
und schließlich sei $D'$ die zu $D$ entgegengesetzte Klasse. Daraus folgt, dass aus der Komposition
von $C+C+D'$ die Hauptklasse hervorgeht. Wenn also die beiden Zahlen $f,g$
durch eine Form der Klasse $C$ und die Zahl $h$ durch
eine Form der Klasse $D'$ dargestellt werden können, so lässt sich das Produkt $fg\times h$ auf $(1,0,n)$ bringen; aber
es ist leicht [zu sehen], dass sich $fg$ nicht nur auf $D$ oder $D'$, sondern auch auf
$(1,0,n)$ bringen lässt. Wir haben hier also den Fall, dass ein Faktor $fg$ und das Produkt $fg\mathpunct{.}h$
die Form $(1,0,n)$ haben, ohne dass jedoch der andere Faktor notwendig zu ihr gehört.
Im Übrigen sieht man leicht, dass der erste Faktor zusammengesetzt sein muss,
\clearpage
\SourceLeaf{079}\ArithmeticHead{72}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent sonst wäre der Satz richtig. Im obigen Beispiel enthält der Faktor
$\dfrac{15^{11}+8^{11}}{23}$ den Teiler $67$.

Seit fünf Jahren haben mich astronomische Arbeiten — denen ich, nebenbei
gesagt, vor allem die glückliche Lage verdanke, die ich zu Lebzeiten
unseres Herzogs genoss, des unglücklichen Opfers seiner treuen Anhänglichkeit an das Haus
Preußen — daran gehindert, mich so sehr wie früher meiner Vorliebe
für die Arithmetik und die anderen Zweige der Analysis hinzugeben. Ich habe
diese jedoch nicht ganz vernachlässigt. Ganz im Gegenteil habe ich nach und
nach eine große Zahl von Untersuchungen gesammelt, die eines Tages einen weiteren Band
— wenn nicht zwei — liefern werden, sicherlich nicht weniger interessant als der erste. Sogar
im letzten Winter ist es mir gelungen, einen ganz neuen Zweig hinzuzufügen.
Es ist die Theorie der kubischen Reste und der biquadratischen Reste, gebracht auf einen
Grad der Vollkommenheit, der dem gleich ist, den die Theorie der quadratischen Reste erreicht hat.
Ich zähle diese Theorie, die ein neues Licht auf die quadratischen Reste wirft,
zu den merkwürdigsten Untersuchungen, mit denen ich mich je beschäftigt habe. Ich
könnte Ihnen keine Vorstellung davon geben, ohne eigens eine Abhandlung zu schreiben. Hier ist
jedoch ein spezieller Satz, der als kleine Probe dienen kann.

I. Es sei $p$ eine Primzahl der Form $3n+1$. Ich behaupte, dass $2$ (d. h.
$+2$ und $-2$) kubischer Rest von $p$ ist, wenn sich $p$ auf die Form $xx+27yy$ bringen lässt;
dass $2$ kubischer Nichtrest von $p$ ist, wenn sich $4p$ auf diese Form bringen lässt. Z. B. 7.
13. 19. 31. 37. 43. 61. 67. 73. 79. 94. Sie finden nur $31=4+27$,
$43=16+27$, und $2\equiv4^3\ (\mathrm{mod.}\ 31)$, $2\equiv(-9)^3\ (\mathrm{mod.}\ 43)$.

II. Es sei $p$ eine Primzahl der Form $8n+1$. Ich behaupte, dass $+2$ und
$-2$ biquadratische Reste oder Nichtreste von $p$ sind, je nachdem $p$ die Form
$xx+64yy$ hat oder nicht hat. Zum Beispiel finden Sie unter den Zahlen 17. 41. 73. 89.
97. 113. 137 nur $73=9+64$, $89=25+64$, $113=49+64$,
und $25^4\equiv2\ (\mathrm{mod.}\ 73)$, $5^4\equiv2\ (\mathrm{mod.}\ 89)$, $20^4\equiv2\ (\mathrm{mod.}\ 113)$.

Die Beweise dieser Sätze und derjenigen, die allgemeiner sind,
sind eng mit heiklen Untersuchungen verknüpft. — Hier ist ein anderer Satz
über die quadratischen Reste, dessen Beweis weniger verborgen ist: ich
füge ihn nicht bei, um Ihnen nicht das Vergnügen zu nehmen, ihn selbst zu entwickeln,
falls Sie ihn für würdig halten, einige Augenblicke Ihrer Muße in Anspruch zu nehmen.
\clearpage
\SourceLeaf{080}\ArithmeticHead{73}{R}{GAUSS AN SOPHIE GERMAIN.}
\par\indent Es sei $p$ eine Primzahl. Die $p-1$ Zahlen unterhalb von $p$ seien eingeteilt
in zwei Klassen
\[
\begin{aligned}
A\;&.\ .\ .\ .\ .\ .\ .\ .\ .\;1,2,3,4,\ldots,\tfrac12(p-1)\\
B\;&.\ .\ .\ .\ .\ .\ .\ .\ .\;\tfrac12(p+1),\ \tfrac12(p+3),\ \tfrac12(p+5),\ldots,p-1.
\end{aligned}
\]
\noindent Es sei $a$ eine beliebige, nicht durch $p$ teilbare Zahl. Multiplizieren Sie alle Zahlen
$A$ mit $a$; nehmen Sie davon die kleinsten Reste nach dem Modul $p$; es mögen,
unter diesen Resten, $\alpha$ zu $A$ und $\beta$ zu $B$ gehören, so dass
$\alpha+\beta=\tfrac12(p-1)$. Ich behaupte, dass $a$ quadratischer Rest von $p$ ist, wenn $\beta$ gerade ist,
Nichtrest, wenn $\beta$ ungerade ist.

Man kann aus diesem Satz mehrere sehr bemerkenswerte Folgerungen ziehen;
unter anderem liefert er das Mittel, die Induktion, durch die
man spezielle Fälle des Fundamentalsatzes sammelt, \textls[100]{so weit man
will} auszudehnen, was mit den Methoden aus art. 116—124[*)] nicht möglich wäre.

Ich habe in meinem Werk zwei strenge Beweise dieses berühmten
Satzes gegeben, und ich besitze noch \textls[100]{drei weitere}, die alle voneinander völlig verschieden sind;
zwei von ihnen lassen sich sogar jeweils auf zwei verschiedene
Weisen führen: so könnte ich behaupten, dass ich ihn auf
\textls[100]{sieben} verschiedene Weisen beweisen kann. Die übrigen Beweise, die ich wegen
der Eleganz den beiden in meinem Werk gegebenen vorziehen würde, werden veröffentlicht, sobald
ich Gelegenheit dazu finde. Übrigens hat sich in den ersten Beweis, der sich
im IV. Abschnitt befindet, ein leichter Fehler eingeschlichen, den ich erst bemerkt habe,
als ich ihn nicht mehr anzeigen konnte. Man muss also folgende Berichtigung
vornehmen.

p. 146 (Fall (4)) l. 21 lesen Sie wie folgt: »Man sieht aber leicht, dass
aus dieser Gleichung folgende abgeleitet werden können: $a'pRh\ldots(\alpha)$, $\pm ahRa'\ldots(\beta)$, $\pm ahRp\ldots(\gamma)$.
Aus $(\alpha)$ folgt, ebenso wie in (2), dass $h$ entweder von beiden $a'$, $p$ oder von keinem von beiden Rest
ist. Der erste Fall ist aber deshalb unmöglich, weil aus $hRa'$ und $(\beta)$ folgen würde
$aRa'$, gegen die Voraussetzung. Daher ist notwendig $hNp$ und folglich, nach $(\gamma)$, $aNp$.
Q. E. D.«[**)]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Werke I, S. 87—94.]\par
\noindent[**) Werke I, S. 108 ist die Stelle nach der Anmerkung berichtigt, die \textsc{Gauss} dem art. 2 der Abhandlung \textit{Theorematis arithmetici demonstratio nova}, Comm. Soc. Reg. scient. Gotting. 16, 1808; Comm. classis mathem. ad annos 1801—1805, S. 70 beigefügt hat; vgl. Werke I, S. 477.]\par
\endgroup
\noindent X$_1$.\hfill10\par\clearpage
\SourceLeaf{081}\ArithmeticHead{74}{L}{ARITHMETIK.\quad NACHLASS.}
\par\indent Im Übrigen findet sich auf Seite 144 ein nicht angezeigter Druckfehler,
nämlich art. 139 Zeile 3: statt $\pm aNp$ ist $\pm aRp$ zu lesen[*)].

Ich hätte Ihren Brief früher beantwortet, aber die Entdeckung eines neuen
Planeten durch Herrn \textsc{Olbers} hat mich etwas abgelenkt. Nach dem ersten Versuch, den
ich über seine Bahn angestellt habe, finde ich seine Bewegung erheblich schneller
als die von Ceres, Pallas und Juno, nämlich $978''$ pro Tag. Die Inklination der
Bahn $7^0\,6'$. Die Exzentrizität 0,1. Dieser Planet ist viel heller
als Ceres, Pallas und Juno, und ich hoffe, ihn unter den Beobachtungen der
Histoire céleste zu finden, vielleicht sogar unter denen von \textsc{Flamsteed}. Ich habe soeben
ein umfangreiches Werk über die mir eigenen Methoden zur Bestimmung
der Bahnen der Planeten vollendet. Aber obwohl ich es auf Deutsch geschrieben habe,
finde ich große Schwierigkeiten, einen Verleger dafür zu gewinnen.

Der Krieg hat jeden Handel zum Erliegen gebracht, mehrere unserer größten Buchhändler
haben es abgelehnt. Ich verhandle gegenwärtig mit einem anderen, der sich etwas
mutiger zeigt. Wenn er bei diesem Unternehmen auf seine Kosten kommt, wird er vielleicht
dadurch ermutigt, die Veröffentlichung eines zweiten Bandes meiner \textit{disquisitiones} zu wagen.

Fahren Sie fort, Mademoiselle, mich mit Ihrer Freundschaft und Ihrem
Briefwechsel zu beehren, die mein Stolz sind, und seien Sie überzeugt, dass ich
in höchster Wertschätzung stets bin und sein werde
\begin{flushright}
Ihr aufrichtigster Bewunderer\\
\textsc{Ch. Fr. Gauss.}
\end{flushright}
\noindent\begin{tabular}{c}Bronsvic den 30 April 1807\\Tag meiner Geburt.\end{tabular}
\ClosingRule

\begin{center}\large\textsc{Gauss} an \textsc{Olbers}.\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 376, 377.]}
\begin{flushright}Braunschweig, 1807 Juli 21.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent Bei meiner Rückkehr habe ich hier einige Briefe aus Paris vorgefunden
von \textsc{Bouvard}, \textsc{Lagrange} und \textsc{Sophie Germain} .\ .\ .\ .\quad Meinen Brief hat \textsc{Lagrange}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent[*) In Werke I, S. 107, ist dieser Druckfehler berichtigt.]\par\endgroup
\clearpage
\SourceLeaf{082}\ArithmeticHead{75}{R}{GAUSS AN OLBERS.}
\noindent tatsächlich, wie er selbst schreibt[*)], sofort im \textls[100]{Institut} und im \textls[100]{Bureau
des Longitudes} vorgelesen .\ .\ .\ .\ .

\textsc{Lagrange} interessiert sich noch immer mit großer Begeisterung für die Astronomie
und die Zahlentheorie; die beiden als Beispiele angeführten Lehrsätze (für welche Primzahlen
2 ein kubischer oder ein biquadratischer Rest ist), die ich auch Ihnen vor
einiger Zeit mitgeteilt habe, hält er für »das Schönste und
am schwersten zu Beweisende, was es geben kann«. Aber \textsc{Sophie Germain} hat mir die Beweise
dafür geschickt; ich habe sie zwar noch nicht durchgehen können, ich
glaube aber, dass sie gut sind; wenigstens hat sie die Sache von der richtigen
Seite her angegangen; nur sind sie etwas ausführlicher, als nötig sein dürfte. .\ .\ .\ .
\ClosingRule
\begin{center}\large\textsc{Gauss} an \textsc{Olbers}.\end{center}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1 (1900), S. 629.]}
\begin{flushright}Göttingen, 1816 März 21.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent Für Ihre Nachrichten über die Pariser Preise bin ich Ihnen sehr
verbunden. Ich gestehe zwar, dass mich der Lehrsatz von \textsc{Fermat} als isolierter
Satz wenig interessiert, denn es lassen sich leicht eine Menge solcher
Sätze aufstellen, die man weder beweisen noch widerlegen kann. Doch
das hat mich dazu veranlasst, einige alte Ideen für eine \textls[100]{große} Erweiterung
der Zahlentheorie wieder aufzugreifen. Allerdings gehört diese
Theorie zu den Dingen, bei denen man nicht vorhersehen kann, inwieweit es gelingen
wird, ferne Ziele zu erreichen, die einem nur vage vorschweben. Ein glücklicher
Stern muss dabei mitwirken, und meine Lage und die vielen Aufgaben, die mich
ablenken, erlauben mir allerdings nicht, mich solchen Überlegungen so zu widmen
wie in den glücklichen Jahren 1796—1798, in denen ich die wesentlichen Teile meiner
\textit{Disquisitiones Arithmeticae} ausarbeitete. Doch ich bin überzeugt: Wenn das \textls[100]{Glück}
mehr bewirken sollte, als ich erwarten darf, und mir einige entscheidende Schritte in jener
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Der Brief von \textsc{Lagrange} vom 31. Mai 1807 ist abgedruckt in \textit{Oeuvres de Lagrange} t. XIV, 1892, S. 298.]\par
\endgroup
\noindent\hfill10*\par\clearpage
\SourceLeaf{083}\ArithmeticHead{76}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent Theorie gelingen, wird auch der Satz von \textsc{Fermat} dabei nur als einer der am wenigsten
interessanten Zusätze erscheinen.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .
\ClosingRule
\begin{center}\large\textsc{Gauss} an \textsc{Bessel}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 246.]}
\begin{flushright}Göttingen 23. December 1816.\end{flushright}
\noindent .\quad .\quad .\quad .\quad .\quad .\par
\par\indent Seit mehreren Monaten beschäftigen mich bestimmte Untersuchungen aus der
Zahlentheorie, auf die ich wieder zurückgekommen bin und die mich schon
seit beinahe 12 Jahren geplagt haben. Sie gehören zu der Art von Untersuchungen,
bei denen man nicht im Voraus sagen kann: »Das will ich tun«, sondern bei denen vielleicht
nach 999 misslungenen Versuchen eine glückliche 1000-te Kombination
zum Ziel führt. Jetzt habe ich das Ziel zwar erreicht, aber immer noch
nicht auf einem hinreichend kurzen Weg. Der Gegenstand ist die Theorie der
biquadratischen Reste, die ich Ihnen gegenüber vielleicht schon mehrmals
erwähnt habe. Auch dieses Brüten über einer Sache, ohne dass daraus mitteilbare
Ergebnisse hervorgehen, hat mich in anderen Dingen und besonders in
meinem Briefwechsel zurückgeworfen. Ich werde jetzt nur so viel davon aufschreiben,
dass mir die neuen, noch in der Luft schwebenden Ideen wenigstens
im Gedächtnis bleiben.
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Der hier in der ursprünglichen Schreibweise wiedergegebene Brief an \textsc{Sophie Germain} wurde erstmals 1879
von Fürst B. \textsc{Boncompagni} als Faksimile veröffentlicht. Das Original befindet sich jetzt
im \textsc{Gauss}-Archiv, während zwei frühere und ein späterer Brief von \textsc{Gauss} an dieselbe Empfängerin in der
\textls[100]{Bibliothèque nationale} in Paris aufbewahrt werden. Die Briefe von \textsc{Sophie Germain} an \textsc{Gauss} sind
unter dem Titel veröffentlicht: \textit{Cinq lettres de Sophie Germain à Charles Frédéric Gauss publiées par
B. Boncompagni d’après les originaux possédés par la Société Royale des sciences à Göttingen. Berlin 1880.}
Zur Bedeutung des hier abgedruckten Briefes vom 30. April 1807 vgl. E. \textsc{Schering}, Göttinger Nachrichten
1879, S. 381ff.

Die Nachricht, auf die sich \textsc{Gauss} in dem Schreiben an \textsc{Olbers} vom 21. März 1816 bezieht, ist
in einem Brief vom 7. März 1816 enthalten, den \textsc{Olbers} aus Bremen an \textsc{Gauss} gerichtet hat*). Sie betrifft
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent*) W. \textsc{Olbers}, Sein Leben und seine Werke II, 1, S. 626.\par
\clearpage
\SourceLeaf{084}\ArithmeticHead{77}{R}{BEMERKUNG.}
\noindent eine von der Pariser Akademie für 1818 gestellte Preisaufgabe, über die \textsc{Olbers} schreibt: [sie] »scheint mir
wie für Sie gemacht, lieber \textsc{Gauss}.« Die Aufgabe lautet, soweit sie hier in Betracht kommt, in der
Übersetzung von \textsc{Olbers} wie folgt:

».\ .\ . Nun ist also nur noch der andere Lehrsatz zu beweisen: \textls[100]{Dass es nämlich keine Potenz
außer dem Quadrat gibt, die sich in zwei andere Potenzen mit demselben Exponenten zerlegen
lässt.}«
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{085}\NoSourceHead
\HistoricTitle{[ZUR THEORIE DER FORMEN.]}
\SourceGroup{I}
\HistoricTitle{[ÜBER POLYGONALZAHLEN.]}
\HistoricCitation{[Eintragung im \textsc{Leiste}*), S. 68.]}
\NumberedItem{1}
\par\indent Die Reihen der Polygonalzahlen lassen sich auch rückwärts fortsetzen,
und dadurch kommt man bei allen, die Trigonalzahlen und Quadratzahlen
ausgenommen, auf Zahlen, die von den übrigen ganz verschieden sind.
\begin{center}Pentagonalzahlen\end{center}
\[
100,\ 77,\ 57,\ 40,\ 26,\ 15,\ 7,\ 2,\ 0,\ 1,\ 5,\ 12,\ 22,\ 35,\ 51,\ 70,\ 92,\ 117\ldots
\]
\begin{center}Hexagonalzahlen\end{center}
\[
105,\ 78,\ 55,\ 36,\ 21,\ 10,\ 3,\ 0,\ 1,\ 6,\ 15,\ 28,\ 45,\ 66\ldots
\]
\NumberedItem{2}
\par\indent Jede Zahl besteht aus drei Trigonalzahlen.
\par\noindent\hspace*{\parindent}\begin{tabular}{@{}lclcl@{}}
Jede Zahl der Form&$8n+1$&drei&$\square$&$i,pp,pp;\ i,pi,pi$ —\\
&$8n+3$&drei&$\square$&$i,i,i$ —\\
&$8n+5$&drei&$\square$&$i,pp,pi$ —\\
&$8n+7$&vier&$\square$&$i,i,i,pi$ —
\end{tabular}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent[*) Gemeint ist das durchschossene Exemplar von \textsc{Chr. Leiste}, \textit{Die Arithmetik und Algebra}, Wolfenbüttel 1790, das \textsc{Gauss} besessen und dessen Durchschussblätter er von 1796 an bis über 1797 hinaus für wissenschaftliche Aufzeichnungen benutzt hat. Die Seitenzahl bezieht sich auf die Seite des Leistetextes, der gegenüber sich die \textsc{Gauss}sche Aufzeichnung befindet.]\par
\endgroup\clearpage
\SourceLeaf{086}\ArithmeticHead{79}{R}{ÜBER POLYGONALZAHLEN.}
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\par\indent Die vorstehende Aufzeichnung bezieht sich auf den auf S. 68 stehenden Text des \textsc{Leiste}schen Werkes,
der von den Polygonalzahlen handelt. Solche zum Text gehörigen Bemerkungen finden sich auf den Durchschussblättern nur sehr spärlich; wir haben außer der hier abgedruckten noch zu den Seiten 9, 36, 37, 44,
105, 108 solche bemerkt.

Vgl. zu der vorstehenden Aufzeichnung die Tagebuchaufzeichnungen Nr. 17 und 18 vom 3. und
10. Juli 1796 und die darauf bezogenen Bemerkungen im Artikel 12 des \textsc{Bachmann}schen Aufsatzes
»Über \textsc{Gauss}' zahlentheoretische Arbeiten«. Es bedeutet:
\begin{center}\begin{tabular}{rl}
$i$&ungerade,\\
$pp$&gerade mal gerade,\\
$pi$&gerade mal ungerade.
\end{tabular}\end{center}
\par\indent Die »rückwärts fortgesetzte Reihe der Pentagonalzahlen« findet sich schon bei \textsc{Euler} in der Abhandlung \textit{Observatio de summis divisorum}, Novi Comment. Acad. Petrop. 5 (1754/5) 1760, S. 64, Opera omnia,
ser. I, vol. 2, S. 380; er gibt die Zahlen 2, 7, 15, 26, 40, 57, 77, 100, 126.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{087}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[ÜBER DIE ANZAHL DER ZERLEGUNGEN EINER PRIMZAHL IN DREI QUADRATE.]}
\HistoricCitation{[Ein Zettel in Ea 5, Kapsel 40.]}
\par\indent Wenn $A$ eine Primzahl ist, so gibt es so viele Formen der Teiler
$4n+1$ von $\square+A\square$, wie es verschiedene Möglichkeiten gibt, $A$ in drei Quadrate zu
zerlegen.
\par\medskip\noindent\hspace*{\parindent}\textls[100]{Bew[eis.]}
\par\noindent\hspace*{\parindent}1.\quad\textit{Jede Zerlegung von $A$ in drei Quadrate ergibt eine Form oder einen Multiplikator.}

Ist nämlich
\[
A=aa+bb+cc,
\]
\noindent so erhält man dadurch den Multiplikator $aa+bb$ bei $\dfrac{ca}{b}$ oder $\dfrac{cb}{a}$. —
\[
aa+bb;\ aa+cc;\ bb+cc
\]
\noindent sind miteinander verbunden und ergeben folglich nur eine Form.
\par\noindent\hspace*{\parindent}2.\quad\textit{Jeder Multiplikator ergibt eine Zerlegung von $A$.}

Man darf voraussetzen, dass dies für alle Zahlen gilt, die kleiner als $A$ sind
(nach der Abstiegsmethode), dass also der Multiplikator $(=\triangle)=mm+nn+pp$ ist, sodass $mm+nn$ ein Multiplikator von $A$ ist, oder
\[
(mm+nn)A=xx+(mm+nn+pp)yy
\]
\noindent also
\[
A=yy+\frac{ppyy+xx}{mm+nn}=yy+zz+ww.
\]
\clearpage
\SourceLeaf{088}\ArithmeticHead{81}{R}{ZERLEGUNGEN EINER PRIMZAHL IN DREI QUADRATE.}
\noindent Beide Sätze gelten nicht nur für Primzahlen, sondern auch für zusammengesetzte. (Zusatz: $(zz+ww)(mm+nn+pp)=xx+App.$)

3.\quad Es bleibt uns also noch zu beweisen, dass, wenn $A$ eine Primzahl
ist, kein Multiplikator (im eingeschränkten Sinn) zu mehr als einer Zerlegung
gehören kann. Bei zusammengesetzten Zahlen ist dies nicht immer der Fall.
Zum Beispiel: Die Zerlegungen von 185 in
\[
4+81+100\ \text{und}\ 36+49+100
\]
\noindent ergeben einen Multiplikator 85 bei $\dfrac{10\mathpunct{.}9}{2}$ und $\dfrac{10\mathpunct{.}7}{6}$, die beide gleich 45 sind. Der kleinste
Multiplikator ist 9, sodass
\[
1\mathpunct{.}2+2\mathpunct{.}9-2\mathpunct{.}10=0\ \text{und}\ 1\mathpunct{.}6+2\mathpunct{.}7-2\mathpunct{.}10=0.
\]
\par\noindent\hspace*{\parindent}4.\quad Es sei also
\[
A=aa+bb+cc=a'a'+b'b'+c'c'
\]
\noindent und beide Zerlegungen sollen zusammenhängende Multiplikatoren ergeben, also
\[
(aa+bb)(a'a'+b'b')=\square+A\square
\]
\noindent oder, wenn
\[
\begin{gathered}
a'a'+b'b'=mm+nn+pp=\triangle,\\
am+bn+cp=0
\end{gathered}
\]
\noindent (weil
\[
a'a'+b'b'=(aa+bb)xx+2qxy+ryy=\square+\square+\square).
\]
\par\noindent\hspace*{\parindent}Daher müsste gelten
\[
(mm+nn)A=\square+\triangle\square,
\]
\noindent und
\[
mm+nn=\square+\triangle\square
\]
\noindent (weil $A=\square+\triangle\square$ eine Primzahl ist), was nur möglich ist, wenn
\[
mm+nn=\square;
\]
\noindent wir müssen also nun setzen
\[
a'a'+b'b'=ff+gg,
\]
\par\vfill\noindent X$_1$.\hfill11\par\clearpage
\SourceLeaf{089}\ArithmeticHead{82}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent sodass
\[
af+bg=0,
\]
\noindent also, wenn
\[
\begin{gathered}
\frac ab=\frac{\mu t}{\mu u},\\
f=\nu u;\ g=\nu t,
\end{gathered}
\]
\noindent und so hätten wir schließlich für $A$ die beiden Zerlegungen
\[
\mu\mu tt+\mu\mu uu+cc
\]
\noindent und
\[
\nu\nu tt+\nu\nu uu+c'c',
\]
\noindent was nicht sein kann, wenn $A$ eine Primzahl ist; daher gilt
\[
\mu=\nu
\]
\noindent und beide Zerlegungen sind gleich.
\begin{center}\textls[100]{Erläuterungen.}\end{center}
\par\indent 1) Wenn $aa+bb$ und $a'a'+b'b'\ (=\triangle)$ zusammenhängen, so gilt
\[
(aa+bb)\triangle=xx+(aa+bb+cc)yy,
\]
\noindent woraus sofort eine Zerlegung von $\triangle$ in drei Quadrate folgt, von denen das
eine $=yy$ ist. Man findet leicht, dass diese Quadrate
\[
mm+nn+pp
\]
\noindent so beschaffen sind, dass
\[
am+bn+cp=0.
\]
\par\noindent\hspace*{\parindent}2) Wenn
\[
aa'+bb'+cc'=0,
\]
\noindent so kann man stets setzen
\[
(aa+bb+cc)(a'a'+b'b')=AA+(a'a'+b'b'+c'c')BB
\]
\noindent und
\[
(a'a'+b'b'+c'c')(aa+bb)=A'A'+(aa+bb+cc)B'B';
\]
\noindent man setze
\[
B=c;\ B'=c'\ \text{und}\ A=ab'-a'b=A'.
\]
\ClosingRule\clearpage

\SourceLeaf{090}\ArithmeticHead{83}{R}{ZERLEGUNGEN EINER PRIMZAHL IN DREI QUADRATE.}
\begin{center}\textit{Nachtrag:}\par\medskip
Zerlegung zusammengesetzter Zahlen in je drei Quadrate.\end{center}
\begin{center}\begin{tabular}{@{}rl@{}}
\textbf{10}&9, 1 $\vert$\\
\textbf{18}&9, 9 — 16, 1, 1 $\vert$\\
\textbf{21}&16, 4, 1 $\vert$\\
\textbf{22}&9, 9, 4 $\vert$\\
\textbf{25}&16, 9 $\vert$\\
\textbf{26}&25, 1 — 16, 9, 1 $\vert$\\
\textbf{27}&9, 9, 9 — 25, 1, 1 $\vert$\\
\textbf{30}&25, 4, 1 $\vert$\\
\textbf{33}&25, 4, 4 — 16, 16, 1 $\vert$\\
\textbf{34}&25, 9 — 16, 9, 9 $\vert$\\
\textbf{35}&25, 9, 1 $\vert$\\
\textbf{38}&36, 1, 1 — 25, 9, 4 $\vert$\\
\textbf{42}&25, 16, 1 $\vert$\\
\textbf{45}&36, 9 — 25, 16, 4 $\vert$\\
\textbf{46}&36, 9, 1 $\vert$\\
\textbf{49}&36, 9, 4 $\vert$\\
\textbf{50}&49, 1 — 25, 25 — 25, 16, 9 $\vert$\\
\textbf{51}&49, 1, 1 — 25, 25, 1 $\vert$\\
\textbf{54}&49, 4, 1 — 36, 9, 9 $\vert$\\
\textbf{57}&49, 4, 4 — 25, 16, 16 $\vert$\\
\textbf{58}&49, 9 $\vert$\\
\textbf{62}&49, 9, 4 — 36, 25, 1 $\vert$\\
\textbf{65}&64, 1 — 49, 16 — 36, 25, 4 $\vert$\\
\textbf{66}&64, 1, 1 — 49, 16, 1 — 25, 25, 16 $\vert$
\end{tabular}\end{center}
\begin{center}\textit{Auswahl}\end{center}
\begin{center}\begin{tabular}{@{}rl@{}}
\textbf{205}&196, 9 — 169, 36 — 144, 36, 25 $\vert$\\
\textbf{221}&196, 25 — 196, 16, 9 — 169, 36, 16 — 121, 100 — 121, 64, 36 $\vert$
\end{tabular}\end{center}
\par\bigskip\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\indent Diese Aufzeichnung von \textsc{Gauss} ist wohl als ein früher Anlauf zu dem Ziel zu betrachten, das
er mit seinem berühmten Satz im art. 291 der \textit{Disquisitiones Arithmeticae} erreicht hat. Nach der Ausdrucksweise jener Zeit bezeichnet man als Teiler von $x^2+Ay^2$ jede Primzahl $\Delta$, von der ein Vielfaches durch die Form
darstellbar ist, für die also $M\Delta=x^2+Ay^2$ gilt, allgemeiner eine quadratische Form $\Delta x^2+2qxy+ry^2$
mit der Determinante $-A$, deren erster Koeffizient gleich $\Delta$ ist und durch die dann auch der Multiplikator $M$ darstellbar ist. Ist $\Delta=4n+1$, so folgt wegen $\left(\dfrac{-A}{\Delta}\right)=1$ auch $\left(\dfrac\Delta A\right)=1$ und
\[
(-1)^{\frac{\Delta-1}{2}}=1,
\]
\noindent die Form gehört also zum Hauptgeschlecht. Bei einer solchen Deutung würde der \textsc{Gauss}sche Satz also lauten:
\textls[100]{Wenn }$A$\textls[100]{ eine Primzahl ist, so gibt es so viele Formen} (Klassen) \textls[100]{des Hauptgeschlechts, wie es verschiedene Möglichkeiten gibt, }$A$\textls[100]{ in drei Quadrate zu zerlegen}, eine Aussage, die nicht ganz zutreffend wäre.

Bei dem Versuch, den Beweisgang zu klären, sei auch $A=4n+1$ vorausgesetzt.

\textls[100]{Zu 1.} Ist $A=a^2+b^2+c^2$ und $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$, so ist
\[
x^2+Ay^2=x^2+(a^2+b^2+c^2)y^2
\]
\noindent für $x=ac$, $y=b$ beziehungsweise $x=bc$, $y=a$ gleich
\[
(a^2+b^2)(b^2+c^2)\ \text{resp.}\ (a^2+b^2)(a^2+c^2),
\]
\par\vfill\noindent\hfill11*\par\clearpage
\SourceLeaf{091}\ArithmeticHead{84}{L}{ARITHMETIK.\quad NACHLASS.}
\noindent zu jeder Zerlegung von $A$ gehören also ein Teiler $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$ und eine Form
\[
(a^2+b^2)x^2+2qxy+ry^2
\]
\noindent mit der Determinante $-A$, durch die auch die anderen Teiler $b^2+c^2$ und $a^2+c^2$ darstellbar sind; diese
drei \textls[100]{verbundenen} oder \textls[100]{zusammenhängenden} Teiler oder Multiplikatoren ergeben also nur eine Form.
\par\noindent\hspace*{\parindent}\textls[100]{Zu 2.} Ist $\Delta$ ein Primteiler der Form $4n+1$ von $x^2+Ay^2$, d. h.
\[
M\mathpunct{.}\Delta=x^2+Ay^2,
\]
\noindent so gilt wegen $\left(\dfrac{-A}{\Delta}\right)=1$ auch $\left(\dfrac{-\Delta}{A}\right)=1$ und damit auch
\[
N\mathpunct{.}A=x^2+\Delta y^2.
\]
\noindent Gilt nun die Behauptung in 2. für die Primzahl $\Delta$, so entspricht dem Teiler $A=4n+1$ eine Zerlegung
\begin{equation*}\Delta=m^2+n^2+p^2\tag*{(1)}\end{equation*}
\noindent und der Multiplikator $N=m^2+n^2$. Daraus ergibt sich
\begin{equation*}(m^2+n^2)A=x^2+(m^2+n^2+p^2)y^2\tag*{(2)}\end{equation*}
\noindent oder
\[
A=\frac{x^2+p^2y^2}{m^2+n^2}+y^2,
\]
\noindent also eine Zerlegung von $A$ in drei Quadrate
\begin{equation*}A=a^2+b^2+c^2,\tag*{(3)}\end{equation*}
\noindent wenn man $y=c$ schreibt und
\[
x^2+p^2c^2=(m^2+n^2)(a^2+b^2)=(an-bm)^2+(am+bn)^2
\]
\noindent d. i.
\[
x^2=(an-bm)^2,\quad p^2c^2=(am+bn)^2,
\]
\noindent woraus
\[
(am+bn+cp)(am+bn-cp)=0
\]
\noindent also bei passender Bezeichnung der Basen der Quadrate und Wahl ihrer Vorzeichen
\begin{equation*}am+bn+cp=0\tag*{(4)}\end{equation*}
\noindent hervorgeht. Ferner nimmt die Gleichung (2) die Gestalt an
\begin{equation*}(m^2+n^2)(a^2+b^2+c^2)=(an-bm)^2+(m^2+n^2+p^2)c^2.\quad\text{—}\tag*{(5)}\end{equation*}
\noindent Wie sich jedoch aus dieser Betrachtung eine zum Beweis der Behauptung in 2. führende »Abstiegsmethode«
ableiten lässt, bleibt unklar.
\par\noindent\hspace*{\parindent}\textls[100]{Zu 4.} Wären $A=a^2+b^2+c^2$ mit $a^2+b^2\equiv1\ (\mathrm{mod.}\ 4)$ und $A=a'^2+b'^2+c'^2$ zwei Zerlegungen
von $A$, denen ein und derselbe Primteiler $\Delta=4n+1$ zukäme, so würde einerseits eine Gleichung gelten
\[
(a^2+b^2)\Delta=x^2+Ay^2=x^2+(a'^2+b'^2+c'^2)y^2,
\]
\noindent andererseits müsste deshalb $\Delta$ nach dem Satz in 2. die Summe zweier der drei Quadrate $a'^2,b'^2,c'^2$, etwa
\[
\Delta=a'^2+c'^2
\]
\noindent sein. Aus
\[
(a^2+b^2)\Delta=x^2+Ay^2=x^2+(a^2+b^2+c^2)y^2
\]
\clearpage
\SourceLeaf{092}\ArithmeticHead{85}{R}{ZERLEGUNGEN EINER PRIMZAHL IN DREI QUADRATE.}
\noindent folgt aber (siehe 2.)
\[
\Delta=m^2+n^2+p^2,\quad am+bn+cp=0
\]
\noindent und die Gleichung (5) oder
\[
(m^2+n^2)A=x^2+\Delta y^2.
\]
\noindent Da
\[
A=b'^2+(a'^2+c'^2)=b'^2+\Delta\,1^2
\]
\noindent und $A$ eine Primzahl ist, schließt man daraus
\[
m^2+n^2=r^2+\Delta s^2=r^2+(m^2+n^2+p^2)s^2
\]
\noindent was $s=0$ erfordert. Die Zerlegung von $\Delta$ hätte also die Form
\[
\Delta=a'^2+c'^2=r^2+p^2,
\]
\noindent dementsprechend würde die Gleichung (4) die einfachere Gestalt
\[
ar+cp=0\ \text{d. i.}\ aa'+cc'=0
\]
\noindent annehmen. Daraus ergeben sich die Beziehungen $a=\mu t$, $c=\mu u$, $a'=\nu t$, $c'=\nu u$ und damit, wenn man $t^2+u^2=S$ setzt, für $A$ die beiden Zerlegungen
\[
A=b^2+S\mu^2,\quad A=b'^2+S\nu^2,
\]
\noindent die miteinander identisch sein müssen, da $A$ eine Primzahl ist. So erhielte man $b=b'$, $\mu=\nu$ und die beiden
als verschieden vorausgesetzten Zerlegungen von $A$ wären einander gleich.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\ClosingRule\clearpage\endgroup

\SourceLeaf{093}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[ÜBER TERNÄRE QUADRATISCHE FORMEN.]}
\HistoricCitation{[Eintragung im \textsc{Leiste}, S. 111.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Zur Möglichkeit des Ausdrucks
\[
a\square+b=c\square
\]
\noindent ist erforderlich:
\[
\begin{array}{rl}
1)&\text{dass }+bc\text{ ein Rest v. }a\text{ sei,}\\
2)&\text{dass }-ab\text{ ein Rest v. }c\text{ sei,}\\
3)&\text{dass }+ac\text{ ein Rest v. }b\text{ sei.}
\end{array}
\]
\noindent Allgemeiner, zur Möglichkeit der Gleichung
\[
a\square+b\square=c\square
\]
\noindent ist nötig, dass
\[
\left.\begin{array}{rl}
1)&+ac\text{ Rest von }b\\
2)&-ab\text{ Rest von }c\\
3)&+bc\text{ Rest von }a
\end{array}\right\}\text{ sei.}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}Ganz allgemein ist zur Möglichkeit der Gleichung
\[
axx+byy+czz=0
\]
\noindent erforderlich,
\clearpage
\SourceLeaf{094}\ArithmeticHead{87}{R}{ÜBER TERNÄRE QUADRATISCHE FORMEN.}
\noindent\hspace*{\parindent}I) dass nicht alle $a,b,c$ dasselbe Vorzeichen haben,\par
\noindent\hspace*{\parindent}II) dass
\[
\begin{array}{cccc}
&&&\shortstack{\scriptsize gr. gem.\\\scriptsize Teiler}\\
\multicolumn{1}{c|}{-bc}&\multicolumn{1}{c|}{\text{Reste}}&\multicolumn{1}{c|}{a\times}&b,c\\
\multicolumn{1}{c|}{-ac}&\multicolumn{1}{c|}{\text{seien}}&\multicolumn{1}{c|}{b\times}&c,a\\
\multicolumn{1}{c|}{-ab}&\multicolumn{1}{c|}{\text{von}}&\multicolumn{1}{c|}{c\times}&a,b\\
\multicolumn{1}{c|}{\shortstack{\scriptsize von ihren\\\scriptsize quadratischen Faktoren\\\scriptsize befreit}}&\multicolumn{1}{c|}{}&\multicolumn{1}{c|}{}&
\end{array}
\]
\ClosingRule
\HistoricCitation{[Aus Scheda Ae, Varia, Juli 1800, S. 3—5.]}
\NumberedItem{3}
\begin{center}AUFGABE.\\[6pt]
\textbf{Eine ternäre Form der Determinante 0 in eine binäre zu verwandeln.}\\[6pt]
\textit{Lös[ung] Fall I.}\end{center}
\noindent\hspace*{\parindent}Wenn alle Koeffizienten der adjungierten Form 0 sind.\par
\noindent\hspace*{\parindent}Die vorgelegte Form sei
\[
=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\]
\noindent dann werden $a,a',a''$ dasselbe Vorzeichen haben. Es sei $m$ ihr größter gemeinsamer Teiler, mit demselben
Vorzeichen genommen, und er wird auch $b,b',b''$ teilen. Dann ist
\[
\begin{gathered}
axx+a'yy+a''zz+2byz+2b'xz+2b''xy\\
=m(\mathfrak{A}x+\mathfrak{B}y+\mathfrak{C}z)^2
\end{gathered}
\]
\noindent und $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ werden keinen gemeinsamen Teiler haben.
Man nehme
\[
\alpha,\beta,\gamma,\quad\alpha',\beta',\gamma',\quad\alpha'',\beta'',\gamma''
\]
\noindent so, dass
\[
\begin{aligned}
\alpha\mathfrak{A}+\beta\mathfrak{B}+\gamma\mathfrak{C}&=1,\\
\beta'\gamma''-\beta''\gamma'&=\mathfrak{A},\\
\gamma'\alpha''-\gamma''\alpha'&=\mathfrak{B},\\
\alpha'\beta''-\alpha''\beta'&=\mathfrak{C}
\end{aligned}
\]
\clearpage
\SourceLeaf{095}\ArithmeticHead{88}{L}{ARITHMETIK. NACHLASS.}
\noindent und $f$ wird durch die Substitution
\[
\begin{array}{ccc}\alpha,&\alpha',&\alpha''\\\beta,&\beta',&\beta''\\\gamma,&\gamma',&\gamma''\end{array}
\]
\noindent übergeführt in die Form
\[
\left(\begin{array}{ccc}m,&0,&0\\0,&0,&0\end{array}\right)
\]
\begin{center}\textit{Fall II.}\end{center}
\noindent\hspace*{\parindent}Wenn die Bedingung in I bei der vorgelegten Form nicht stattfindet, wird sie sicher bei der ihr
adjungierten Form stattfinden. Man bestimme daher $\alpha,\alpha',\alpha''$ usw. so, dass diese
adjungierte Form durch die Substitution
\[
\begin{array}{ccc}\alpha,&\alpha',&\alpha''\\\beta,&\beta',&\beta''\\\gamma,&\gamma',&\gamma''\end{array}
\]
\noindent übergeht in
\[
\left(\begin{array}{ccc}M,&0,&0\\0,&0,&0\end{array}\right)
\]
\noindent und die vorgelegte Form wird durch die jener adjungierte Substitution übergeführt in eine Form wie
\[
\left(\begin{array}{ccc}0,&a',&a''\\b,&0,&0\end{array}\right)
\]
\noindent und die Determinante der binären Form $(a',b,a'')$ wird $M$ sein.
\NumberedItem{4}
\begin{center}AUFGABE.\par\medskip\textbf{Zu lösen ist die Gleichung}
\[
axx+a'x'x'+a''x''x''+2(bx'x''+b'xx''+b''xx')=0,
\]
\textbf{die Determinante dieser ternären Form $f$ wird $=D$ vorausgesetzt.}\end{center}
\noindent\hspace*{\parindent}Das Wesen der Lösung besteht in der Auffindung einer ternären Form der Determinante
$D^3$, deren Koeffizienten alle durch $D$ teilbar sind und die unter $f$ enthalten ist.
\clearpage
\SourceLeaf{096}\ArithmeticHead{89}{R}{ÜBER TERNÄRE QUADRATISCHE FORMEN.}
\noindent\hspace*{\parindent}1) Wenn die Gleichung lösbar ist, wird es eine solche Form geben.\par
\noindent Dann kann man eine der vorgelegten Form äquivalente Form folgender Art finden
\[
\left(\begin{array}{ccc}0,&a',&a''\\b,&b',&0\end{array}\right)
\]
\noindent die durch die Substitution
\[
\begin{array}{ccc}1,&0,&0\\0,&b',&0\\0,&0,&a'b'\end{array}
\]
\noindent übergeht in
\[
D\left(\begin{array}{ccc}0,&1,&a'a''\\b,&1,&0\end{array}\right)
\]
\noindent welche die verlangte Eigenschaft besitzt.
\NumberedItem{5}
\begin{center}\textbf{Algorithmus, durch den man, wenn möglich, zu einer solchen Form gelangt.}\end{center}
\noindent\hspace*{\parindent}I.\quad Vorgelegt sei die eigentliche Form
\[
f=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\quad\text{det. }D=Mmm,
\]
\noindent die adjungierte
\[
F=\left(\begin{array}{ccc}Am,&A'm,&A''m\\Bm,&B'm,&B''m\end{array}\right)
\quad\text{det. }=MMm^4.
\]
\noindent Dann ist
\[
f\equiv(h,h',h'')^2\quad(\mathrm{mod.}\ m);
\]
\noindent man setze
\[
\begin{gathered}
\beta'\gamma''-\beta''\gamma'=h\text{ etc.}\\
ah+a'h'+a''h''=1,
\end{gathered}
\]
\noindent so wird $f$ durch die Substitution
\[
\begin{array}{ccc}m\alpha,&\beta,&\gamma\\m\alpha',&\beta',&\gamma'\\m\alpha'',&\beta'',&\gamma''\end{array}
\]
\noindent übergeführt in eine Form wie
\par\smallskip\noindent{\scriptsize X1.}\hfill{\small 12}\par
\clearpage
\SourceLeaf{097}\ArithmeticHead{90}{L}{ARITHMETIK. NACHLASS.}
\[
\left(\begin{array}{ccc}mma,&a'm,&a''m\\bm,&b'm^2,&b''m^2\end{array}\right)
\]
\noindent und die Determinante der Form
\[
\left(\begin{array}{ccc}ma,&a',&a''\\b,&mb',&mb''\end{array}\right)
\]
\noindent wird $Mm$ sein. Bedingung für die Möglichkeit der Gleichung
\[
\begin{aligned}
f&=\left(\begin{array}{ccc}a,&a',&a''\\b,&b',&b''\end{array}\right)
\mathinner{.\,.\,.}\,Mmm\,\mathinner{.\,.\,.}
\left(\begin{array}{ccc}Am,&A'm,&A''m\\Bm,&B'm,&B''m\end{array}\right)\\[6pt]
F&=\left(\begin{array}{ccc}A,&A',&A''\\B,&B',&B''\end{array}\right)
\mathinner{.\,.\,.}\,MMm\,\mathinner{.\,.\,.}
\left(\begin{array}{ccc}aM,&a'M,&a''M\\bM,&b'M,&b''M\end{array}\right)
\end{aligned}
\]
\[
\boxed{\begin{aligned}
\frac{Mf}{\square}\;&R\;\frac{m}{\square}\\[4pt]
\frac{mF}{\square}\;&R\;\frac{M}{\square}\\[4pt]
-\frac{MmfF}{\square}\;&R\;\text{gr. gem. Teiler von }\frac{m}{\square},\frac{M}{\square}
\end{aligned}}
\]
\begin{center}\small BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die Aufzeichnung [1.] stammt aus sehr früher Zeit, etwa 1796, die Aufzeichnung [2.] ist in anderer
Schrift, offenbar später, hinzugeschrieben. Zu [3.] vergleiche man die artt. 281 (Schluss) und 299 der
\textit{Disquisitiones Arithmeticae} [Werke I, S. 323 und 358]. In [4.] werden die Bedingungen für die Auflösbarkeit
einer ternären quadratischen Gleichung gegeben. Diese sind von H. St. \textsc{Smith} (Proc. of the Royal
Society London \textbf{13}, 1864, S. 110, Papers I, S. 410) aufgestellt und von \textsc{Arnold Meyer} (\textsc{Crelles} Journal
f. Mathematik \textbf{98}, 1885, S. 177) bewiesen worden und stimmen mit den in der vorstehenden Aufzeichnung
von \textsc{Gauss} enthaltenen vollkommen überein. Vgl. den Artikel \textbf{12} des \textsc{Bachmann}schen Aufsatzes »Über
\textsc{Gauss}’ zahlentheoretische Arbeiten«. Im Vorstehenden bedeuten $\frac{m}{\square}$ usw. die von ihrem größten quadratischen
Teiler befreiten Zahlen.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{098}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[ZUR BESTIMMUNG DER KLASSENANZAHL.]}
\HistoricCitation{[Aus Scheda Ae, Varia, Julius 1800, S. 36.]}
\noindent\hspace*{\parindent}Es sei $2E$ die Zahl, nach der die Form der Te[iler] rekurriert,
\[
\cos\frac{P}{4E}+i\sin\frac{P}{4E}=\cos A+i\sin A=\rho,
\]
\noindent so ist
\[
\begin{aligned}
&\frac{\surd D}{E}\{\operatorname{cotg}A\pm\operatorname{cotg}3A\pm.\,.\,.\pm\operatorname{cotg}nA\}\quad n<E\\[4pt]
={}&\frac{\surd D}{2E}\{\operatorname{cotg}A\pm\operatorname{cotg}3A\pm.\,.\,.\pm\operatorname{cotg}nA\}\quad n<2E.
\end{aligned}
\]
\ClosingRule
\HistoricCitation{[Aus Scheda Af, Mémoires de Mathematiques, Bronsuic 1801, S. 78.]}
\noindent\hspace*{\parindent}Es sei $2E$ die Zahl, nach der die Formen der Teiler rekurrieren
\[
\rho^{2E}=1,
\]
\noindent so ist die Zahl der quadratischen Formen
\[
\begin{aligned}
={}&\frac{\surd D}{E}\left\{\tfrac{1+\rho}{1-\rho}\pm\tfrac{1+\rho^3}{1-\rho^3}\pm.\,.\,.\pm\tfrac{1+\rho^n}{1-\rho^n}\right\}&\quad n<E\\
&&\text{(näherungsweise)}\\[4pt]
={}&\frac{\surd D}{2E}\left\{\tfrac{1+\rho}{1-\rho}\pm\tfrac{1+\rho^3}{1-\rho^3}\pm.\,.\,.\pm\tfrac{1+\rho^n}{1-\rho^n}\right\}&\quad n<2E.
\end{aligned}
\]
\begin{center}\small BEMERKUNG.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Vergleiche hierzu die Tagebuchnotizen Nr. 114 vom 30. Oktober und Nr. 115 vom 3. Dezember 1800.
Ferner Werke II, S. 285, 286 und die zugehörigen Anmerkungen von R. \textsc{Dedekind} ebenda, S. 297,
sowie den Artikel \textbf{27} des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\par\smallskip\noindent\hfill{\small 12\textsuperscript{*}}\par
\clearpage

\SourceLeaf{099}\NoSourceHead
\SourceGroup{V}
\HistoricTitle{[ZUR THEORIE DER FORMEN.]}
\HistoricCitation{[Ein Zettel in Ed3, Kapsel 44.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Wir bezeichnen mit $p$ eine als Modul anzusehende Primzahl; mit
$x,y,z\,.\,.\,.$ unbestimmte Zahlen ohne Einschränkung (oder lieber $0,1,2,.\,.\,.,
p-1$); mit $t,u,v\,.\,.\,.$ unbestimmte Zahlen, die nicht durch $p$ teilbar sind (oder lieber
$1,2,3,.\,.\,.,p-1$); mit $R$ einen bestimmten quadratischen Rest, mit $N$
einen bestimmten Nichtrest. Bei den doppelten Angaben bezieht sich die
erste auf den Fall $p\equiv1$, die andere auf den Fall $p\equiv3$ (mod. 4).
\begin{center}Anzahl der Lösungen der Kongruenzen.\end{center}
\[
\begin{array}{lr|l}
xx&\equiv0&1\\
xx+yy&\equiv0&2p-1,\ 1\\
xx-yy&\equiv0&2p-1\\
xx+yy-zz&\equiv0&pp\\
xx+yy+zz&\equiv0&pp\\
tt+uu+R&\equiv0&p-5,\ p+1\\
tt+uu+N&\equiv0&p-1,\ p-3\\
tt+uu&\equiv0&2p-2,\ 0\\
\llap{\smash{\raisebox{-.5\normalbaselineskip}{$\left\{\vphantom{\begin{array}{c}x\\x\end{array}}\right.$}}}xx+yy+R&\equiv0&p-1,\ p+1\\
xx+yy+N&\equiv0&p-1,\ p+1\\
tt-uu+R&\equiv0&p-5,\ p-3\\
tt-uu+N&\equiv0&p-1,\ p-3\\
tt-uu&\equiv0&2p-2
\end{array}
\]
\clearpage
\SourceLeaf{100}\ArithmeticHead{93}{R}{ZUR THEORIE DER FORMEN.}
\[
\begin{array}{lr|l}
xx-yy+R&\equiv0&p-1\\
xx-yy+N&\equiv0&p-1\\
xx+x'x'+x''x''+x'''x'''&\equiv0&p^3+pp-p\\
xx+yy+zz+R&\equiv0&pp+p\\
xx+yy+zz+N&\equiv0&pp-p\\
xx+x'x'+x''x''-x'''x'''&\equiv0&p^3+pp-p,\ p^3-pp+p\\
xx+yy-zz+R&\equiv0&pp+p,\ pp-p\\
xx+yy-zz+N&\equiv0&pp-p,\ pp+p.
\end{array}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}Die Schlüsse von \textsc{Lagrange}, \textit{Mem. de l’Ac. de Berlin} 1770, p. 126, werden
durch Heranziehung der komplexen Größen ungemein vereinfacht.

Bezeichnen wir mit $p',q'$ die Konjugierten der komplexen Zahlen $p,q$,
so haben wir die ursprüngliche Gleichung
\[
Aa=pp'+qq',
\]
\noindent die wir der Kürze halber auch so schreiben
\[
Aa=(p,q).
\]
\noindent Es wird vorausgesetzt, dass $p$ und $a$ teilerfremd sind; man wähle also
\[
m\equiv\frac{q}{p}\quad(\mathrm{mod.}\ a)
\]
\noindent und setze
\[
1+mm'=ab.
\]
\noindent Dann gilt in ganzen Zahlen
\[
Ab=\left(\frac{p+mq}{a},\ \frac{q-pm}{a}\right)=(r,s).
\]
\noindent Setzt man dann weiter
\[
m+n\equiv0\quad(\mathrm{mod.}\ b)\quad\text{und}\quad1+nn'=bc,
\]
\noindent so gilt in ganzen Zahlen
\[
Ac=\left(\tfrac{r+n's}{b},\ \tfrac{s-nr}{b}\right)
\]
\noindent u.\,s.\,f.
\clearpage
\SourceLeaf{101}\ArithmeticHead{94}{L}{ARITHMETIK. NACHLASS.}
\noindent\hspace*{\parindent}Allgemein gilt nämlich
\[
\begin{aligned}
(p,q)\mathbin{.}(1,m)&=(p+mq,\ q-m'p)\\
&=(p+m'q,\ q-mp)\\
(p,q)\mathbin{.}(P,Q)&=(pP+qQ,\ qP'-pQ')\\
&=(pP-qQ,\ qP'+pQ')\\
&=(pP-qQ,\ q'P+p'Q)\\
&=(pP-q'Q',\ pQ+q'P').
\end{aligned}
\]
\NumberedItem{3}
\noindent\hspace*{\parindent}Gehen wir eine Stufe höher, so ist dies alles nur ein sehr spezieller Fall
einer viel allgemeineren Untersuchung, die sich so formulieren lässt:

\textit{Zu untersuchen sind die allgemeinen Eigenschaften der unbestimmten Form}
\[
\tfrac12(a+a')xx'+bx'y+b'xy'+\tfrac12(c+c')yy'.
\]
\par\noindent\hspace*{\parindent}Was ist hier die Determinante?\par
\noindent\hspace*{\parindent}Nichts anderes als
\[
bb'-\tfrac14(a+a')(c+c')=\Delta.
\]
\noindent Bezeichnen wir eine solche Form mit
\[
(a,b,c),
\]
\noindent wobei $a,c$ reell sind, so geht sie in
\[
\begin{aligned}
&\left(c,mc-b',\ \tfrac{(mc-b)(m'c'-b')-\Delta}{c}\right)\\
={}&(c,mc-b',\ a-mb'-m'b+mm'c)\\
={}&ctt'+(mc-b')t'u+(m'c-b)tu'\\
&\quad +(a-mb'-m'b+mm'c)uu'
\end{aligned}
\]
\noindent über durch die Substitution
\[
\begin{aligned}x&=-u\\y&=t+mu\end{aligned}
\]
\noindent oder umgekehrt
\[
\begin{aligned}t&=mx+y\\u&=-x.\end{aligned}
\]
\clearpage
\SourceLeaf{102}\ArithmeticHead{95}{R}{ZUR THEORIE DER FORMEN.}
\noindent\hspace*{\parindent}Es sind äquivalent
\[
\begin{array}{c|c}
\text{eigentlich}&\text{uneigentlich}\\
a,b,c&a,-b,c\\
a,ma+b,a-mb'-m'b+mm'c&c,b',a\\
c,-b',a&
\end{array}
\]
\begin{center}\small BEMERKUNG.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die vorstehenden Aufzeichnungen stammen aus später Zeit; das geht daraus hervor, dass auf der
Rückseite des Zettels, auf dem sie aufgezeichnet sind, die Bemerkung steht:
\begin{center}\normalsize
\textsc{Jacobi}, Zerlegung der Zahlen in 4 Quadrate,\\
\textsc{Crelle} \textbf{3}, 2; auch \textbf{12}, 2\footnote{Die von \textsc{Gauss} erwähnten Abhandlungen \textsc{Jacobi}s sind: \textit{Note sur la décomposition d’un nombre
donné en quatre carrés}, \textsc{Crelles} Journal f. Mathem. \textbf{3} (1828), S. 191, \textsc{Jacobis} Werke I, S. 245 und \textit{De
compositione numerorum e quattuor quadratis}, \textsc{Crelles} Journal f. Mathem. \textbf{12} (1834), S. 167, \textsc{Jacobis}
Werke VI, S. 245.}.
\end{center}
\noindent\hspace*{\parindent}Die in [2.] erwähnten »Schlüsse von \textsc{Lagrange}« beziehen sich auf den »\textls[120]{Lehrsatz}: Ist die Summe von
vier Quadraten durch eine Primzahl teilbar, die größer ist als die Quadratwurzel aus derselben Summe,
so ist diese Zahl notwendigerweise gleich einer Summe von vier Quadraten.« (Oeuvres de \textsc{Lagrange} III (1869), S. 193;
der Titel der Abhandlung lautet: \textit{Démonstration d’un théorème d’Arithmétique}).

Bemerkenswert ist in [3.] das Auftreten der heute sogenannten \textsc{Hermite}’schen Formen. Vgl. die
entsprechenden Ausführungen im Artikel \textbf{12} des \textsc{Bachmann}’schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische
Arbeiten«.

Die Hilfsformel aus Nr. [2.]
\[
(p,q)\mathbin{.}(P,Q)=(pP+qQ,\ qP'-pQ')
\]
\noindent findet sich auch in einer Aufzeichnung des Handbuchs \textbf{19}, Be, S. 147, die in Werke III, S. 384, abgedruckt
ist und die sicher aus der Zeit nach 1825 stammt.
\par\hfill\textsc{Schlesinger.}\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{103}
\SourceLeaf{104}\NoSourceHead
\pdfbookmark[0]{Algebra}{de-algebra}\hypertarget{de-algebra}{}\zlabel{de-algebra}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries ALGEBRA.\end{center}
\bigskip
\begin{center}\large NACHTRÄGE ZU DEN BÄNDEN I, III UND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 13
\clearpage
\SourceLeaf{105}

\SourceLeaf{106}\NoSourceHead
\pdfbookmark[1]{Briefwechsel zum Fundamentalsatz der Algebra}{de-algebra-briefwechsel}
\HistoricTitle{BRIEFWECHSEL\\[6pt][ZUM FUNDAMENTALSATZ DER ALGEBRA.]}
\NumberedItem{1}
\begin{center}\large\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt 30. May 1799\end{flushright}
\begin{center}Sehr geehrter Herr,\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}Verschiedene Kleinigkeiten in Ihrer Schrift, bei denen Sie sich verschrieben oder in der
Eile versehen haben, habe ich mir bereits notiert, um sie Ihnen bei der Rücksendung mitzuteilen,
damit sie beim Druck nicht etwa zufällig, wenn die Gedanken auf Wichtigeres gerichtet sind,
wieder übersehen werden. In § 18 steht zum Beispiel: Ebenso wird $T$ überall \underline{zwischen 7 und 9},
zwischen \underline{15 und 17} usw. und allgemein zwischen $\underline{8k+7}$ und $\underline{8k+9}$
einen negativen Wert haben; die unterstrichenen Wörter müssen lauten: zwischen 5 und 7,
13 und 15, $8k+5$ und $8k+7$. Auch vorher: $T$ .\,.\,. wird einen positiven Wert haben
.\,.\,.\,.\,.\,. von $8k+3$ bis $8k+5$, anstatt $8k+1$ bis $8k+3$.
Einige weitere Anmerkungen zur Sache und zu Ihrer Darstellung wollte ich Ihnen auch schreiben:
Mir ist aber, vor allem weil noch heute Nachmittag etwas dazwischengekommen ist, das sich kaum
vermeiden ließ, die Zeit für heute zu knapp geworden, und doch wollte ich Sie nicht
noch einen Posttag länger auf eine Antwort warten lassen, da Sie ausdrücklich eine Beschleunigung der
ganzen Angelegenheit gewünscht haben. Einen an sich unbedeutenden Umstand muss ich jedoch
noch erwähnen. Sie werden selbst zugeben, dass die Betrachtung der Kurven und ihrer
Äste, auf deren notwendigem Schnitt Ihr Beweis beruht,
\par\vfill\noindent\hfill 13\textsuperscript{*}\par
\clearpage
\SourceLeaf{107}\ArithmeticHead{100}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\noindent etwas kompliziert und abstrakt ist. Wäre es daher nicht nützlich und zur Erläuterung
hilfreich, wenn Sie etwa für einen konkreten Fall, für den der zu beweisende Satz schon
aus anderen Gründen feststeht, wie bei $m=4$, die Natur dieser Kurven genauer
darlegten und durch eine Zeichnung darstellten, wobei Sie gegebenenfalls auch noch die Koeffizienten
$A,B,C,\,.\,.\,.$ zweckmäßig auswählen könnten? Das wäre wohl kein Auswuchs,
unter dem etwa die Ausgewogenheit des Ganzen leiden könnte. Mit den Abbildungen sind Sie auch fast zu
sparsam gewesen, da Sie die Fig. 2 mit unterschiedlicher Bedeutung und zu unterschiedlichen Zwecken verwenden,
wobei die mit Zahlen bezeichneten Punkte in § 18 etwas ganz anderes darstellen als in § 20.
Ich bin der Meinung, dass man sich beim Schreiben selbst die Pflicht auferlegen muss, auch für
die Bequemlichkeit der Leser zu sorgen, selbst wenn das für einen selbst gewissermaßen mit Unannehmlichkeiten
verbunden wäre. Nach dem sachlichen Gehalt sind doch immer Ordnung und Klarheit die
wichtigsten formalen Eigenschaften jeder Darstellung. Gegen die Ordnung, in der Sie Ihre Ideen
entwickeln, habe ich nichts einzuwenden, aber für die Mehrheit der Leser ließe sich die Klarheit
noch etwas verbessern. In beiderlei Hinsicht ist \textsc{Euler} als Vorbild eher zu empfehlen als die
neueren französischen Mathematiker. Sie werden diese Anmerkungen nicht als Tadel auffassen:
Ich wünsche aber auch, dass Sie sie nicht als bloßen Rat um des Ratens willen ansehen,
sondern dadurch künftig auf einen Punkt aufmerksamer werden, der wirklich
für den Fortschritt der Wissenschaft wichtiger ist, als man gemeinhin anzunehmen geneigt ist.

Ich hoffe, dass Sie mich weiterhin in freundschaftlicher Erinnerung behalten, und verbleibe mit größter
\begin{flushright}
\begin{tabular}{c}Hochachtung\\Ihr ganz ergebener Freund\\J. F. \textsc{Pfaff}.\end{tabular}
\end{flushright}
\noindent\hspace*{\parindent}Nachschrift: Viele Grüße an Herrn H[of]r[at] v. Z[\textsc{immermann}].
Sie sprachen bei Ihrem Aufenthalt hier von \textsc{Bachet}s \textit{Problemes plaisans.}
Mir fiel damals nicht gleich ein, dass ich das Buch selbst besitze; es steht Ihnen also auf
Wunsch zur Verfügung.\}
\ClosingRule
\clearpage

\SourceLeaf{108}\ArithmeticHead{101}{R}{PFAFF AN GAUSS.}
\NumberedItem{2}
\begin{center}\large\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}\{Es hat mich gefreut, dass Sie meine wenigen unbedeutenden Anmerkungen
gut aufgenommen haben und sogar noch weitere wünschen. Es gehört zu den Vorzügen der
Mathematik, dass es in ihr nicht viel zu streiten gibt und dass man den unangenehmen Eindruck,
den die Rechthaberei hervorruft, selten zu spüren bekommt. — Ihren Wunsch nach weiteren Bemerkungen
und nach der Angabe der Stellen, die vielleicht deutlicher sein könnten, kann ich übrigens jetzt nicht so
erfüllen, wie ich es mir wünschen würde, da ich dazu Ihre Abhandlung, die ich inzwischen aus den Augen
verloren hatte, noch einmal genauer durchgehen müsste, als es meine Zeit zulässt, weil ich 3 Vorlesungen
zu halten und außerdem noch eigene Beschäftigungen habe, die ich jetzt umso weniger unterbrechen
kann, da ich zu Michaelis eine Reise in mein Vaterland plane. —

Einige Kleinigkeiten, die mir aufgefallen waren und von denen ich beim letzten Mal etwas erwähnt habe
(meistens Schreib- und Sprachfehler), anzuführen, halte ich jetzt nicht einmal für nötig, teils
weil Ihre Bemerkung zu den sin. und cos., dass sich die Leser darin selbst zurechtfinden werden,
auch hier gelten würde, teils weil Sie ohnehin das Ganze vor dem Druck noch einmal selbst genau
durchsehen werden. — Als ich sagte, dass Ihre Abhandlung noch hier und da an Deutlichkeit
gewinnen könnte, ließ ich mich dabei von dem Gesamteindruck leiten, den sie beim ersten Lesen auf mich
gemacht hatte und vermutlich auch auf andere Leser machen wird: Allerdings liegt das zu einem großen Teil
an der Kürze, die Sie, wie Sie sagen, absichtlich gewählt haben. Dass Sie für die letzte
Figur die Gleichung und damit ein konkretes Beispiel angeben wollen, wird, wie auch ich glaube,
zur Erläuterung beitragen: Ich dachte zunächst, dass es noch hilfreicher wäre, wenn Sie nicht erst am Ende
in einer Anmerkung, sondern schon vor der allgemeinen Untersuchung ein solches Beispiel
entwickelten, als Vorbereitung auf das Folgende; doch mag Ihnen das für Ihren Zweck zu
ausführlich erscheinen. Ich hatte mir das etwa zwischen § 16 und § 18 vorgestellt, an der Stelle
von § 17. Sie sagen in Ihrem Brief, dass Sie den ganzen \underline{§ 18} nur zur besseren
Verständlichkeit vorläufig hinzugefügt haben und anfangs
\par\clearpage
\SourceLeaf{109}\ArithmeticHead{102}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\noindent vorhatten, ihn ganz wegzulassen. Ohne Zweifel meinen Sie damit den
\underline{§ 17}, und ich muss gestehen, dass mir dieser § nicht recht einleuchten wollte,
besonders da man fragen könnte, warum die niedrigeren Potenzen von $r=\infty$ gegenüber den ersten
weggelassen werden, obwohl deren Koeffizient $=0$ wird (dieser Zweifel ließe sich übrigens durch
Betrachtung der Gleichungen zwischen $y$ und $x$ ausräumen). Was den § 18 betrifft,
so konnte ich bei erneutem Hinsehen leicht erkennen, dass die Punkte (1) (3) (5)
.\,.\,. nicht in Figur 2 abgebildet sind (was schon die Anzahl der Punkte in der Figur,
nur bis 15, hätte zeigen können). Dennoch lag diese Auslegung, die dem übrigen
Sinn sonst gar keinen Abbruch tut, recht nahe, da die Worte in § 18 »Wenn man einen Punkt
des Kreisumfangs .\,.\,. mit (1) bezeichnet« auf die Figur hinweisen und man eher geneigt ist, sich unter geraden
Linien Winkelschenkel vorzustellen, als darin ohne einen Hinweis gekrümmte Schenkel angedeutet
zu sehen. Wenn Sie, wie Sie schreiben, zur Vermeidung jedes Missverständnisses noch etwas
hinzufügen, ist es umso besser. — Auch die Anmerkung zu § 20 ist in dieser Hinsicht
etwas unklar, und vermutlich haben Sie sich dort auf die eine oder andere Weise verschrieben. Bei eben diesem § 18 steht
als Anmerkung: »Ich setze voraus, dass die Summe $S$ \underline{größer} ist als $\surd\frac12$; andernfalls muss der Radius $R$
\underline{größer als} 1 gewählt werden.« Hier dürfte ein Schreibfehler vorliegen, und ohne
Zweifel muss es heißen: $S$ \underline{kleiner} als $\surd\frac12$. Dabei kämen aber
Bedenken auf, ob und warum diese einschränkende Bedeutung zulässig ist. Dass die
Linie, die $=1$ gesetzt wird, willkürlich ist, hat darauf natürlich keinen Einfluss.
Ferner sagen Sie: Die Summe
\[
A\sin(m-1)\varphi+\frac BR\sin(m-2)\varphi+\frac C{R^2}\sin(m-3)\varphi
+\frac D{R^3}\sin(m-4)\varphi+\mathrm{ec.}
\]
\noindent kann sicher nicht größer sein als $S\,(=A+B+C+D+\mathrm{ec.})$.
Dabei kann man wieder nach dem Grund fragen, da Sie $R<1$ wählen, also
$\frac1R,\ \frac1{R^2},\ \frac1{R^3}$ usw. größer als 1 sind.
Übrigens weiß ich nicht, warum $R$ nicht auch größer als 1 gewählt werden dürfte
(der sin. tot. ist zwar $=1$, kommt hier aber natürlich nicht in Betracht).
Für $R>1$ würden dann beide Bedenken entfallen. Aus diesen Gründen, soweit ich die
Sache zurzeit überblicke, scheint mir daher eine kleine Änderung nötig zu sein, die sich leicht
vornehmen ließe. —
\par\clearpage
\SourceLeaf{110}\ArithmeticHead{103}{R}{PFAFF AN GAUSS.}
\noindent\hspace*{\parindent}Ihre Darstellung des wirklich einfallsreichen und einfachen Beweises von
\textsc{d’Alembert} ist fast etwas zu knapp geraten, sodass es dem Leser, der die
Abhandlung nicht selbst vorliegen hat, schwerfallen dürfte, sich gleich darin zurechtzufinden. Vielleicht
ließen sich die Hauptpunkte, auf die es dabei ankommt (nämlich die Darstellung von $x$ durch
eine konvergente Reihe in $X$ für kleine Werte von $X$ und der Schluss von kleinen
Werten auf größere) etwas verständlicher herausarbeiten. Inzwischen ist mir noch ein Bedenken
zu \textsc{d’Alemberts} Beweis gekommen. Wenn nämlich nach \textsc{Bougainville} eine
allgemeine algebraische Gleichung zwischen $x$ und $X$ angenommen wird, so lässt sich zwar
(mithilfe des \textsc{Newton}’schen \#ogramms) $x$ durch eine Reihe in Potenzen von $X$
darstellen, aber für die Koeffizienten dieser Reihe ergeben sich häufig selbst
\textls[120]{Gleichungen höheren Grades}; daher können diese Koeffizienten auch \textls[120]{nicht reell} sein,
wobei dann nicht ohne Beweis vorausgesetzt werden dürfte, dass sie von der Form $a+b\surd-1$
sind. So könnte der Beweis, \textls[120]{gleich in seiner Allgemeinheit} vorgetragen, eine Art
Zirkelschluss enthalten. Doch ließe sich auf diesen Einwand vielleicht noch antworten.
— Gerade während ich diesen Brief schreibe, bin ich beim Versuch, \textsc{d’Alemberts} Beweis für mich auf eine
andere Weise zu entwickeln, noch auf eine Schwierigkeit gestoßen. Ich habe aber jetzt keine Zeit,
darüber weiter nachzudenken. Doch lässt sich vielleicht schon am folgenden einfachen Beispiel
erkennen, worauf es ankommt und was ich damit meine. Gegeben sei nämlich die quadratische Gleichung
$y=Ax-Bx^2$. Dann wird $x$ durch eine \textls[120]{konvergente} Reihe in $y$ dargestellt
(und ist zugleich reell), wenn $\frac yB<\frac{A^2}{4B^2}$. Nun könnte man neue Werte von $y$ und $x$
annehmen, nämlich $y'=y+\eta$, $x'=x+\chi$, und zwei Gleichungen aufstellen, die eine zwischen $y$
und $x$, die andere zwischen $\eta$ und $\chi$. Da nun $y$ für die erste Gleichung die zuvor genannte Grenze
hat und $\eta$ für die andere auch eine gewisse Grenze hat, könnte man schließen, $y+\eta=y'$
werde eine \textls[120]{größere} Grenze als die vorige haben, und so immer weiter.
Dieser Schluss wäre aber natürlich falsch, wie sich auch zeigt, wenn man die Gleichung
für $\eta$ entwickelt.

Sie lautet:
\[
\eta=(A-2Bx)\chi-B\chi^2
\]
\noindent also gilt dafür die Grenze:
\[
\frac\eta B<\frac{(A-2Bx)^2}{4B^2}.
\]
\clearpage
\SourceLeaf{111}\ArithmeticHead{104}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\noindent Aus der ersten Gleichung ergibt sich aber
\[
x=\frac A{2B}\pm\surd\left(\frac{A^2}{4B^2}-\frac yB\right)
\]
\noindent also
\[
\frac{(A-2Bx)^2}{4B^2}=\frac{A^2}{4B^2}-\frac yB,
\]
\noindent folglich
\[
\frac\eta B<\frac{A^2}{4B^2}-\frac yB,
\]
\noindent woraus nichts weiter folgt als
\[
\frac\eta B+\frac yB\ \text{d. i.}\ \frac{y'}B<\frac{A^2}{4B^2},
\]
\noindent die vorige Grenze. Überhaupt ist die Kleinheit der Werte von $x$, für die
die Reihe konvergiert, nicht \textls[120]{absolut}, sondern hängt von den Koeffizienten ab,
und diese \textls[120]{ändern sich mit der Gleichung}. Die allgemeinere Ausarbeitung dieser
Bemerkungen und die nähere Darlegung ihres Zusammenhangs mit \textsc{d’Alemberts} Schlüssen, auf die sie sich
beziehen, kann ich jetzt nicht übernehmen. Es würde mich aber freuen, wenn Sie diese Bemerkungen
(ebenso wie den vorigen Einwand gegen den Beweis von \textsc{D’Al.}) einer weiteren Überlegung wert hielten. —

Ich hatte den Band der Berliner Memoires von 1772 gerade im Haus, hatte aber die Abhandlung von
\textsc{La Grange} über die \textls[120]{nicht reellen Wurzeln} an dem Posttag noch nicht gelesen,
an dem mir mitgeteilt wurde, dass Sie sie sehen wollten. Wegen des für Sie wichtigen
arithmetischen Inhalts wollte ich Sie nicht warten lassen und las daher gleich den Aufsatz von
\textsc{La Grange} so weit durch, wie es nötig war, um die Hauptpunkte klar zu erfassen,
zumal die Sache mit großer Klarheit dargestellt ist. Sie werden aus dieser Abhandlung
sehen, dass \textsc{La Grange} die Lücken in \textsc{Eulers} Beweis zu schließen versucht, insbesondere
was zum einen den von \textsc{Foncenex} als nicht offensichtlich bezeichneten Satz, zum anderen die Bestimmung
reeller Werte von $\alpha,\ \beta$ usw. durch $u$ (§ 7 Ihrer Dissert.) betrifft.
Beim 2\textsuperscript{ten} Punkt dürfte es noch darauf ankommen, ob die Sätze
über die Elimination in der früheren Abhandlung von \textsc{La Grange} (die bekanntlich auch
von \textsc{Michelsen} ins Deutsche übersetzt worden ist) völlig streng bewiesen sind. Insbesondere ist mir
dabei folgendes Bedenken gekommen: Wenn $r$ Gleichungen für $r$ unbekannte Größen
$u,\ \alpha,\ \beta,\,.\,.\,.\ \lambda,\ \mu\,.\,.\,.$ gegeben sind, so lassen sich
\textls[120]{im Allgemeinen} immer $\alpha,\ \beta,\,.\,.\,.\ \lambda,\ \mu,\,.\,.\,.$
\par\clearpage
\SourceLeaf{112}\ArithmeticHead{105}{R}{PFAFF AN GAUSS.}
\noindent rational durch $u$ ausdrücken (wie sich unmittelbar aus dem Eliminationsverfahren
ergibt), aber die Werte dieser Größen können unbestimmt werden ($\alpha=\frac00$), und zwar nicht
nur für \textls[120]{gleiche} Werte aus der Gleichung für $u$, sondern für \textls[120]{jedes}
$u$ (wobei man dann eigentlich keine Gleichung ersten Grades für $\alpha$ erhält).
Doch könnte eine genauere Betrachtung der Elimination für den Fall, der hier zunächst in
Betracht kommt, dieses Bedenken ausräumen.

Ich habe Sie schon zu lange mit diesem Brief aufgehalten. Ich will also nichts weiter hinzufügen,
als dass mir weitere Nachrichten und Mitteilungen von Ihnen jederzeit sehr willkommen sein
werden und dass ich mit der aufrichtigsten Hochachtung verbleibe
\par\medskip
\noindent\begin{minipage}[b]{.35\linewidth}
\begin{center}Helmstedt,\\8. Jul. 1799\end{center}
\end{minipage}\hfill
\begin{minipage}[b]{.5\linewidth}
\begin{center}Ihr\\ergebenster Freund\\J. F. \textsc{Pfaff}.\end{center}
\end{minipage}\par\medskip
\noindent\hspace*{\parindent}PS: Sollte in Braunschweig oder Wolfenbüttel \textsc{Cheyne}s
\textit{Methodus fluxionum}[*)] zu haben sein, so würden Sie mir mit dessen Überlassung
für kurze Zeit einen Gefallen tun. Bitte richten Sie Herrn Hofrat \textsc{Zimmermann} meine ergebensten Grüße
aus, ebenso Herrn Bergrat \textsc{Volckmar}, den ich hier kürzlich näher
kennengelernt habe, was mir sehr angenehm war. Gerade jetzt fällt mir noch Folgendes ein,
das vielleicht doch auch eine Überlegung wert wäre. Die Gleichungen $T=0$ und $U=0$, nach $x$ und $y$
entwickelt, ergäben durch Elimination Gleichungen für $x$ und für $y$, von denen jede eine reelle Wurzel haben
müsste. Sollte sich das nicht aus bekannten Sätzen über die reellen Wurzeln von Gleichungen vom
$2r^{\mathrm{ten}}$ und $2r-1^{\mathrm{ten}}$ Grad herleiten lassen? Allerdings könnte doch der
Beweis vielleicht nicht leichter sein als bei \textsc{Foncenex}’ Verfahren.
Übrigens wäre eine genauere Betrachtung der Gleichungen für $x$ und $y$ in jedem Fall gut.
Bei \textsc{Foncenex} muss $u$ nicht reell sein, aber hier \textls[120]{müssen} $x$ und $y$
reell sein. Doch ich will Sie nicht länger mit flüchtigen Gedanken aufhalten.\}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) \textsc{George Cheyne}, \textit{Fluxionum methodus inversa sive
quantitatum fluentium leges generaliores,} Lond. 1704.]
\par\endgroup
\vfill\noindent X\textsubscript{1}.\hfill 14
\clearpage

\SourceLeaf{113}\ArithmeticHead{106}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\NumberedItem{3}
\begin{center}\large\textsc{Gauss} an \textsc{Drobisch}.\end{center}
\begin{center}Sehr geehrter Herr,\\hochverehrter Herr Professor,\end{center}
\noindent\hspace*{\parindent}vor einigen Tagen ist mir das in Ihrem freundlichen Schreiben
schon einige Wochen zuvor angekündigte Werk aus der \textsc{Dietrich}’schen Buchhandlung zugegangen,
und ich beeile mich nun, Ihnen für beides meinen herzlichsten Dank auszusprechen.
Dieses wertvolle Werk wird gewiss dazu beitragen, in Deutschland die Liebe zu subtileren
mathematischen Forschungen weiter zu verbreiten.

Es hat mich umso mehr gefreut, festzustellen, dass Sie auf die von mir vor einigen Jahren
erstmals in Grundzügen bekannt gemachten[*)], aber schon seit fast 40 Jahren gehegten Grundansichten
über die imaginären Größen eingegangen sind, da im Allgemeinen nur wenige Sinn für die Klärung der
Metaphysik der Mathematik zu haben scheinen und insbesondere die meisten sogenannten
Fachphilosophen, wenn sie sich auf Mathematik einlassen, uns nur Träume eines Kranken als Philosophie
verkaufen. Nur ist die Darstellung der imaginären Größen durch die Beziehungen zwischen Punkten in der Ebene
nicht so sehr ihr Wesen selbst, das auf einer höheren und allgemeineren Ebene erfasst werden muss, als vielmehr
das für uns Menschen reinste oder vielleicht einzige ganz reine Beispiel ihrer Anwendung. Ich habe
meine Theorie öfter mündlich vorgetragen und dann festgestellt, dass sie sehr leicht verstanden
wird und ihr gar nichts Abstruses mehr anhaftet.

Über \textsc{Fouriers} Werk habe ich in den hiesigen g[elehrten] A[nzeigen] 1833 Februar p. 321[**)]
eine Besprechung veröffentlicht. Dabei habe ich dem, was an dem Werk wirklich verdienstvoll ist, Gerechtigkeit
widerfahren lassen und zugleich, wenn auch nur zurückhaltend, angedeutet, was ich daran
kritisiere. Ich habe mich dort absichtlich über die irreführende Formulierung, dass die fehlenden
Wurzeln imaginär werden – eine Formulierung, die im Grunde das ist, was die Engländer
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) Besprechung der \textit{Theoria residuorum biquadraticorum,
Comm. secunda,} 1831, Werke II, S. 174 ff.]\par
\noindent\hspace*{\parindent}[**) Werke III, S. 110 ff.]\par
\endgroup
\clearpage
\SourceLeaf{114}\ArithmeticHead{107}{R}{GAUSS AN DROBISCH.}
\noindent unredlich nennen –, nicht weiter geäußert; aber ich kann mit größter Klarheit beweisen,
dass ein Zusammenhang zwischen den \textls[120]{einzelnen} imaginären \textls[120]{Wurzelpaaren}\linebreak
und \textls[120]{bestimmten} Stellen, an denen Wurzeln ausfallen, \textls[120]{nicht} besteht,
und behalte mir vor, dies bei einer anderen Gelegenheit darzulegen.

Es hat mich gefreut, dass Sie die Einfachheit und gewissermaßen die Direktheit meines ersten
Beweises von 1799 über die Wurzeln anerkennen. Auch bin ich weit davon entfernt, zu leugnen,
dass mein zweiter Beweis weitschweifig ist. Eines meiner Hauptziele war es dabei, nachzuweisen,
was den völlig illusorischen Versuchen, mit denen sich sogar Mathematiker ersten Ranges
früher selbst getäuscht hatten, eigentlich fehlte und wie das Fehlende zu ergänzen war. Dies konnte
nicht ohne eine ausführliche Darstellung geschehen. Den Vorwurf der Weitschweifigkeit kann ich dagegen nicht
gelten lassen, wenn Sie ihn auch auf den dritten Beweis beziehen. Diesen halte ich für den kürzesten und
einfachsten von allen dreien. Er lässt sich auch äußerst anschaulich machen, was ich
dort aber für eine bloße Zugabe hätte halten müssen, da ich alles in rein algebraischer Form
darstellen wollte. Im Übrigen finde ich jedoch den \textsc{Cauchy}’schen Beweis in seiner Grundidee
ebenso elegant und würde, wenn ich mich auf einen beschränken müsste, sogar diesem den
Vorzug geben. Am lehrreichsten ist es aber wohl, beide Grundideen darzulegen, wobei tatsächlich
die Betrachtung der gewissermaßen geometrischen Bedeutung beider für den Verstand etwas recht
Vergnügliches hat. Eine knappe, aber wirklich alles Wesentliche enthaltende Darstellung
meines dritten Beweises hatte ich in den G. G. A. 1816 p. 338 f.[*)] gegeben.

Mit der Versicherung meiner besonderen Hochachtung und Ergebenheit habe ich die Ehre, zu bleiben
\par\medskip
\noindent\begin{minipage}[c]{.52\linewidth}Göttingen, den 14. August 1834.\end{minipage}\hfill
\begin{minipage}[c]{.45\linewidth}
\begin{center}Ihr\\gehorsamer Diener\\C. F. \textsc{Gauss}.\end{center}
\end{minipage}\par\medskip
\noindent\hspace*{\parindent}Ich bitte Sie, Herrn Professor \textsc{Möbius} mit meinen besten Grüßen an
die baldige Mitteilung der magnetischen Beobachtung vom 6., 7. d. zu erinnern, die wir hier umso
gespannter erwarten, da hier am 7. außerordentlich auffällige Anomalien beobachtet wurden.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke III, S. 107.]\par}
\vfill\noindent\hfill 14\textsuperscript{*}\par
\clearpage

\SourceLeaf{115}\ArithmeticHead{108}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\NumberedItem{4}
\begin{center}\large\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\begin{flushright}Göttingen, 1840 Juni 20.\end{flushright}
\noindent\hspace*{\parindent}Anbei, mein liebster Freund, schicke ich Ihnen den
\textsc{Clausen}’schen Aufsatz zurück. Ich habe ihn mit Vergnügen gelesen, auch wenn er
seinem wesentlichen Inhalt nach nur eine analytische Fassung des Prinzips ist,
das ich im letzten (24.) Artikel meiner Schrift von 1799[*)] in geometrischer Form
angedeutet habe. Dort habe ich auch (Ende des 23. Art.) bemerkt, dass sein Kern
im Grunde mit dem Prinzip von \textsc{d’Alembert} übereinstimmt. Doch die Form,
die Herr \textsc{Clausen} ihm gegeben hat, macht ihn zweifellos der Aufnahme in die A. N. vollkommen
würdig[**)]. Ganz zufriedenstellend ist die Ausführung übrigens nicht, und auch der antiken Beweisstrenge genügt sie
nicht, denn allein daraus, dass eine Größe [sich] fortwährend in derselben Richtung ändert,
wie etwa bei \textsc{Clausen} eine negative reelle Größe, die immer noch weiter (dem Betrag nach) abnehmen
kann, geht noch nicht eindeutig hervor, dass sie jeden auf diesem Weg liegenden Wert tatsächlich erreichen
kann, also im \textsc{Clausen}’schen Fall den 0-Wert erreichen kann. Ich habe diesen Umstand in
den letzten Zeilen jener Schrift selbst angemerkt und zugleich darauf hingewiesen, dass sich das Problem durchaus
beheben lässt. Aber gerade weil dies, \textls[120]{im Geist der antiken Beweisstrenge}, nicht ohne
einigen Aufwand möglich ist, habe ich dieses Verfahren später nicht selbst
ausgeführt.\quad . . . . . . . . . . . . . . . . . . .
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\small
\noindent\hspace*{\parindent}[*) Werke III, S. 29.]\par
\noindent\hspace*{\parindent}[**) Der vom 16. Juni 1840 datierte Aufsatz von \textsc{Thomas Clausen},
\textit{Beweis, dass die algebraischen Gleichungen Wurzeln von der Form $a+bi$ haben,} ist
abgedruckt in den Astronomischen Nachrichten \textbf{17} (1840), Spalte 325 ff.]\par
\endgroup
\clearpage

\SourceLeaf{116}\ArithmeticHead{109}{R}{GAUSS AN MÖBIUS.}
\NumberedItem{5}
\begin{center}\large\textsc{Gauss} an \textsc{Möbius}.\end{center}
\begin{center}Hochgeschätzter Freund!\end{center}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}Für die jetzt übersandte Abhandlung spreche ich Ihnen meinen herzlichsten
Dank aus. Ich habe die genauere Lektüre allerdings auf eine Zeit mit mehr Muße verschieben müssen.
Der Gegenstand gehört zu einem Gebiet, dem Sie schon manche schöne Frucht abgewonnen haben.
Ich möchte Ihnen noch einen analogen Gegenstand zum Nachdenken empfehlen, für dessen
Bearbeitung ich selbst wohl noch lange keine Muße haben werde. Ich meine die verschiedenen
Formen und Kreuzungen der Kurven $T=0$ oder $U=0$ in meiner Schrift von 1799[*)] je nach
Grad der betreffenden Funktion. Ich meine die Aufzählung aller verschiedenen Fälle
für die Konfiguration der unbeschränkten Äste. Anderes, das damit \textls[120]{verwandt} ist, hat mich
vielfach beschäftigt, und ich wollte zunächst für meine neulich in der Gesellschaft gehaltene Vorlesung[**)]
die Darstellung der Hauptpunkte jener Untersuchung als 3. Teil vorsehen; doch hätte ich
zur Ausarbeitung dieser Darstellung viel mehr Muße gebraucht, als mir zur
Verfügung stand.

Ich bitte Sie herzlich, mich in freundlicher Erinnerung zu behalten, und verbleibe in größter Ergebenheit
\par\medskip\noindent\hfill C. F. \textsc{Gauss}.\par
\noindent\hspace*{\parindent}Göttingen, den 13. August 1849.
\par\bigskip
\begin{center}\small BEMERKUNGEN ZUM VORSTEHENDEN BRIEFWECHSEL.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Das \textsc{Gauss}archiv besitzt insgesamt zwanzig Briefe von
\textsc{Johann Friedrich Pfaff} an \textsc{Gauss}. Die Briefe von \textsc{Gauss} an
\textsc{Pfaff} ließen sich bis auf einen vom 21. März 1825 nicht auffinden.
Dieser eine ist abgedruckt in der \textit{Sammlung von Briefen gewechselt zwischen
Joh. Friedr. Pfaff und .\,.\,. andern,} herausgegeben von Dr. \textsc{Carl Pfaff}, Leipzig 1853,
S. 277 ff. Die vorstehenden beiden Briefe von \textsc{Pfaff} werfen ein interessantes Streiflicht
auf die Entstehungszeit von \textsc{Gauss}’ Inauguraldissertation.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}[*) \textit{Demonstratio nova etc.,} Werke III, S. 1; siehe besonders
art. 17, S. 10.]\par
\noindent\hspace*{\parindent}[**) \textit{Beiträge zur Theorie der algebraischen Gleichungen,}
vorgelesen in der Sitzung der Königl. Gesellsch. d. Wissenschaften am 16. Juli 1849,
Werke III, S. 71.]\par
\endgroup
\clearpage
\SourceLeaf{117}\ArithmeticHead{110}{L}{ALGEBRA.\quad BRIEFWECHSEL.}
\begingroup\small
\noindent\hspace*{\parindent}Der Brief von \textsc{Gauss} an \textsc{Drobisch}, der hier nach einer
im \textsc{Gauss}archiv befindlichen Abschrift abgedruckt ist (das Original ist in Privatbesitz),
ist wegen der Einschätzung von Interesse, die \textsc{Gauss} darin zu den verschiedenen Beweismethoden
für den Fundamentalsatz abgibt. Das Werk von \textsc{Moritz Wilhelm Drobisch},
von dem darin die Rede ist, trägt den Titel: \textit{Grundzüge der Lehre von den höheren
numerischen Gleichungen nach ihren analytischen und geometrischen Eigenschaften,}
Leipzig 1834, XXX $+$ 341 S. mit 2 Kupfertafeln; es gibt auf S. 94 ff. den Beweis für die Existenz von Wurzeln
nach der Inauguraldissertation von \textsc{Gauss} wieder. Die Bemerkung, die \textsc{Gauss} in dem Brief
in Bezug auf seinen zweiten und dritten Beweis macht, ist durch eine auf S. 94 des Buches von
\textsc{Drobisch} stehende Fußnote veranlasst, in der es heißt: »Die Schriften desselben berühmten Mathematikers
\textit{dem. nova altera etc.,} Gottingae 1816 [Werke III, S. 31] und \textit{demonstratio tertia,}
ibid. eod. ao. [Werke III, S. 57] würden sich teils wegen des Umfangs des Beweises,
teils wegen der dabei verwendeten Hilfsmittel hier nicht heranziehen lassen«.
Den von \textsc{Cauchy} in der \textit{Analyse algébrique,} 1821, S. 329
(Oeuvres, 2. série, t. III, 1897, S. 274) gegebenen Existenzbeweis *) entwickelt
\textsc{Drobisch} a. a. O. S. 88 ff.; bekanntlich muss aber dieser \textsc{Cauchy}’sche Beweis
im Sinne des 4. Einwands, den \textsc{Gauss} 1799 gegen den Beweis von \textsc{d’Alembert}
erhoben hat (Werke III, S. 10), vervollständigt werden. Vgl. dazu, was \textsc{Gauss} in dem Brief
[4.] über den Beweis von \textsc{Clausen} bemerkt. \textsc{Gauss} selbst hat in einer Vorlesung,
die er von Neujahr bis Ostern 1840 über die \textit{Theorie der imaginären Größen} gehalten hat,
neben seinem ersten und dritten Beweis auch den genannten Beweis von \textsc{Cauchy} vorgetragen.
Eine Ausarbeitung dieser Vorlesung von \textsc{E. Heine} (vgl. Werke VIII, S. 330, 345)
befindet sich im \textsc{Gauss}archiv. In Bezug auf die Bemerkungen, die \textsc{Gauss} über das
Werk von \textsc{Fourier} und seine Besprechung macht, vgl. die weiter unten abgedruckten Stellen
aus Briefen von \textsc{Gauss} an \textsc{Schumacher}. Der von \textsc{Gauss} gebrauchte Ausdruck
\textls[120]{Träume eines Kranken} (S. 106, Zeile 17) stammt aus \textsc{Horaz}, \textit{Ars poëtica} 7,
wo es von einem Buch heißt: »dessen nichtige Bilder wie die Träume eines Kranken Gestalt annehmen werden«.

Der Brief an \textsc{Schumacher} vom 20. Juni 1840 fehlt in der von C. A. F. \textsc{Peters}
besorgten Ausgabe des Briefwechsels \textsc{Gauss-Schumacher}. Er ist die Antwort auf den
im dritten Band auf S. 379 abgedruckten Brief Nr. 697 \textsc{Schumachers}.
Das Original befindet sich im \textsc{Gauss}archiv.

Der Brief an A. F. \textsc{Möbius} befindet sich zusammen mit mehreren weiteren von \textsc{Gauss}
an denselben Empfänger gerichteten Briefen im \textsc{Möbius}archiv der Königlich Sächsischen Gesellschaft der Wissenschaften
zu Leipzig **); die Abhandlung, für deren Zusendung \textsc{Gauss} dankt, ist wohl die
\textit{Über die Grundformen der Linien dritter Ordnung} (Abhandlungen der mathem.-phys.
Classe der K. S. Gesellschaft der Wissensch. \textbf{1}, Leipzig 1852***), S. 1,
\textsc{Möbius}’ Werke \textbf{II}, S. 89).
\par\hfill\textsc{Schlesinger.}\par
\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) Man führt diesen Beweis neuerdings auf J. R. \textsc{Argand}
zurück; siehe die anonym erschienene Schrift \textit{Essai sur une manière de représenter
les quantités imaginaires,} Paris 1806, § 31 und Annales de mathématiques pures et appliquées
\textbf{5}, 1815, S. 201, beides neu herausgegeben von J. \textsc{Hoüel}, Paris 1874.\par
\noindent\hspace*{\parindent}**) Vgl. H. \textsc{Liebmann}, \textit{Aus dem Möbiusarchiv,}
Berichte der math.-phys. Klasse der K. S. Gesellsch. d. Wissensch. zu Leipzig \textbf{32}, 1910,
S. 198; der hier im Auszug abgedruckte Brief ist erst nach dem Erscheinen dieses Aufsatzes
aufgefunden worden. Außerdem ist anzumerken, dass sich der Brief von \textsc{Gauss} an \textsc{Möbius}
vom 17. Oktober 1843 gegenwärtig im \textsc{Gauss}archiv befindet.\par
\noindent\hspace*{\parindent}***) 1852 ist das Jahr der Fertigstellung des ersten Bandes der
Abhandlungen; die \textsc{Möbius}’sche Abhandlung selbst ist bereits 1849 erschienen.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{118}\NoSourceHead
\begin{center}\large\textls[120]{NACHLASS UND BRIEFWECHSEL.}\end{center}
\HistoricTitle{[ÜBER DIE KREISTEILUNGSGLEICHUNG.]}
\SourceGroup{I}
\begin{center}[ÜBER DIE PERIODEN VON $\dfrac{p-1}{3}$ UND $\dfrac{p-1}{4}$ GLIEDERN.]\end{center}
\NumberedItem{1}
\HistoricCitation{[Eintragung im \textsc{Hellwig}*), letzte Einbandseite.]}
\noindent\hspace*{\parindent}Gleichungen für die Summen der Drittelperioden von ${}^{6n+1}\!\surd1$.
\[
3x=z-1
\]
\[
\begin{array}{r@{\qquad}l@{\quad}l}
7.&x^3+x^2-2x-1=z^3-21z-7&\displaystyle\sum{}^3\!\surd\frac{21\pm21\surd-3}{2}\\[8pt]
13.&x^3+x^2-4x+1=z^3-39z+65&\displaystyle\sum{}^3\!\surd\frac{39\pm39\surd-3}{2}.
\end{array}
\]
\NumberedItem{2}
\HistoricCitation{[Eintragung im \textsc{Leiste}, S. 8.]}
\noindent\hspace*{\parindent}Zur Lösung der Gleichung $x^p=1$ Bedingungsgleichungen:
\begin{center}\textit{zweiten Grades}\end{center}
\[
\begin{array}{r|l}
xx+x-n=0&\text{für }p=4n+1\\
xx+x+n=0&\text{für }p=4n-1
\end{array}
\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Gemeint ist das Exemplar von J. Chr. L. \textsc{Hellwig},
\textit{Anfangsgründe der allgemeinen Mathematik u. s. w.,} Braunschweig 1777, in das \textsc{Gauss}
mehrere wissenschaftliche Bemerkungen eingetragen hat.]\par}
\clearpage
\SourceLeaf{119}\ArithmeticHead{112}{L}{ALGEBRA.\quad NACHLASS.}
\begin{center}\textit{dritten Grades}\end{center}
\begin{center}
\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.6}
\resizebox{\linewidth}{!}{$\begin{array}{r|l|l|l}
\hline\hline
p&\multicolumn{1}{c|}{\text{Gl. 1.}}&\text{Gl. 2. aus der ersten }z=3x+1&\text{Die beiden Teile der Wurzeln}\\
\hline\hline
7&x^3+x^2-2x-1=0&z^3-21z-7=0&{}^3\!\surd(7\pm21\surd-3):2\\
13&x^3+x^2-4x+1=0&z^3-39z+65=0&{}^3\!\surd(-65\pm39\surd-3):2\\
19&x^3+x^2-6x-7=0&z^3-57z-133=0&{}^3\!\surd(133\pm57\surd-3):2\\
31&x^3+x^2-10x-8=0&z^3-93z-4\mathpunct{.}\,31=0&\\
37&x^3+x^2-12x+7=0&z^3-111z+11\mathpunct{.}\,37=0&
\end{array}$}
\end{center}
\noindent\hspace*{\parindent}Allgemeine Form der zweiten Gleichung
\par\medskip
\noindent\begin{minipage}[t]{.49\linewidth}
\[z^3-3pz-kp\]
\noindent $k$ wird auf folgende Weise bestimmt:\par
\noindent es sei
\[p=tt+3uu\]
\noindent und es wird
\[k=\pm t\pm3u.\]
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\[\begin{aligned}
\text{Wurz.}&={}^3\!\surd(kp\pm l\surd-3):2\\
l&=p(t\pm u)
\end{aligned}\]
\end{minipage}
\NumberedItem{3}
\HistoricCitation{[Aus Handbuch 18, Bd, Oktober 1805, S. 147.]}
\begin{center}\textbf{Kubus.}\end{center}
\noindent\hspace*{\parindent}Es sei
\[4p=aa+27bb.\]
\noindent Man setze
\[\frac a{\surd4p}=\cos\varphi,\qquad\frac{b\surd27}{\surd4p}=\sin\varphi.\]
\noindent Dann ist die Periode von $\frac13(p-1)$ Gliedern
\[=-\tfrac13+\tfrac23\cos\tfrac13\varphi\surd p.\]
\begin{center}\textbf{Biquadrat.}\end{center}
\noindent\hspace*{\parindent}Es sei
\[p=aa+4bb,\]
\[\frac a{\surd p}=\cos\varphi,\qquad\frac{2b}{\surd p}=\sin\varphi\]
\clearpage
\SourceLeaf{120}\ArithmeticHead{113}{R}{ÜBER DIE PERIODEN DER KREISTEILUNGSGLEICHUNG.}
\noindent Die Periode von $\frac14(p-1)$ Gliedern
\[\begin{aligned}
&=-\tfrac14+\tfrac14\surd p+\tfrac12\surd p\cos\tfrac12\varphi\\
&=\Pi
\end{aligned}\]
\[\Pi^0+i\Pi'-\Pi''-i\Pi'''=\surd p\mathpunct{.}\,{}^4\!\surd\frac{a+b\surd-4}{a-b\surd-4}.\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zu den Aufzeichnungen [1.] und [2.] vergleiche man die Tagebuchnotizen Nr. 39
vom 1. Okt. 1796 und Nr. 67 vom 20. Juli 1797, zu [3.] die Tagebuchnotiz Nr. 128 aus dem Jahre 1806.
Wir können hiernach die vorstehenden Aufzeichnungen als die ersten nach der Entdeckung ansehen.
Vgl. \textit{Disquisitiones Arithmeticae} art. 358 (Werke I, S. 445) und die diesbezüglichen Bemerkungen
im Artikel 15 des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{121}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{DER GOLDENE LEHRSATZ.}
\NumberedItem{1}
\HistoricCitation{[Ein Zettel in Ea5, Kapsel 40.]}
\noindent\hspace*{\parindent}1. Es sei $p$ eine Primzahl, und $p-1$ habe die Faktoren $e$, $f$.
Z. B. 67; $66=6\mathpunct{.}\,11$.

2. Bekanntlich lassen sich die irrationalen Werte von ${}^p\!\surd1$ in $e$ (6) Klassen
teilen, deren jede $f$ (11) Glieder enthält, und zwar so, dass, wenn man in jeder eine Elementarwurzel
nimmt, die Exponenten der übrigen eine geometrische Reihe bilden, deren Exponenten
$={}^f\!\surd1$ Mod. $p$.

3. Die Summen dieser $e$ Klassen sind Wurzeln einer Gleichung vom Grade $e$, welche sich
leicht in jedem Falle angeben lässt.

4. \textit{Diese Gleichung ist möglich für jeden Primmodul} $={}^f\!\surd1$ Mod $p$.
\par\noindent\hspace*{\parindent}\textls[120]{Beispiel}
\[7=\text{pr.}=1+2\mathpunct{.}\,3\]
\noindent Elementarwurzel ${}^7\!\surd1=\rho$.
\par\noindent\hspace*{\parindent}Es gibt eine Gleichung für
\[
\begin{array}{ll}
\rho+\rho^6=a&\\
\rho^2+\rho^5=b&x^3+x^2-2x-1=0\\
\rho^4+\rho^3=c&
\end{array}
\]
\noindent Diese Gleichung hat reelle Wurzeln für jeden Primmodul $14n\pm1$.
Z. B. für 13 sind die Wurzeln 7, 9, 10.
\ClosingRule
\clearpage
\SourceLeaf{122}\ArithmeticHead{115}{R}{DER GOLDENE LEHRSATZ.}
\NumberedItem{2}
\HistoricCitation{[Eintragung im \textsc{Leiste}, S. 108.]}
\begin{center}\textit{Zu beweisender allgemeiner Satz.}\end{center}
\noindent\hspace*{\parindent}1. Es sei $p$ eine Primzahl, und wenn möglich werde $p-1$ in die Faktoren $e$, $f$ zerlegt.
Z. B. $43=p$; $42=3\mathpunct{.}\,14$.

2. Unter diesen Voraussetzungen gibt es stets eine Gleichung vom Grad $e$, deren Wurzeln $\Sigma({}^p\!\surd1)^z$ sind,
mit $f$ Gliedern, mod. $p$. In unserem Fall gibt es die Gleichung
\[x^3+Axx+Bx+C=0,\]
\noindent deren Wurzeln sind
\[
\begin{array}{r@{\qquad}l}
1)&\varepsilon+\varepsilon^{(\rho^3)}+\varepsilon^{(\rho^6)}+\varepsilon^{(\rho^9)}+\cdots+\varepsilon^{(\rho^{39})}\\[4pt]
2)&\varepsilon^\rho+\varepsilon^{(\rho^4)}+\varepsilon^{(\rho^7)}+\cdots\\[4pt]
3)&\varepsilon^{\rho\rho}+\varepsilon^{(\rho^5)}+\cdots
\end{array}
\]
\noindent wobei $\varepsilon={}^p\!\surd1$ und $\rho$ eine Elementarwurzel für den Modul $p$ ist.

Ich behaupte, dass diese Gleichung alle Wurzeln (resid: $\int$) reell hat für einen beliebigen Modul
$m$, wenn
\[m^e\equiv1\text{ modulo }p.\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Vgl. die diesbezüglichen Bemerkungen im Artikel 17 des \textsc{Bachmann}schen
Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«; ferner die ebenda (in einer Fußnote
zum Artikel 15) abgedruckte Aufzeichnung, die \textsc{Gauss} in \textsc{Lamberts} \textit{Tabellen},
S. 223 eingetragen hat. In [2.] bedeutet die Abkürzung (resid: $\int$)
\textls[120]{residua summarum}, d. h. Reste der Perioden.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{123}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[DIE UNZERLEGBARKEIT DER\\KREISTEILUNGSGLEICHUNG.]}
\HistoricCitation{[Aus Handbuch 18, Bd, Oktober 1805, S. 198–199.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Die eigentlichen Wurzeln der Gleichung
\[x^{a^\alpha b^\beta c^\gamma d^\delta\cdots}-1=0\]
\noindent oder
\[x^n-1=0,\]
\noindent wobei $a,b,c,d$ usw. voneinander verschiedene Primzahlen bedeuten, sind enthalten in der Gleichung
\begin{center}
\resizebox{\linewidth}{!}{$\displaystyle
\frac{x^n-1\mathpunct{.}\,x^{\frac n{ab}}-1\mathpunct{.}\,x^{\frac n{ac}}-1\mathpunct{.}\,x^{\frac n{bc}}-1\text{ etc. }x^{\frac n{abcd}}-1\text{ etc. etc.}}
{x^{\frac na}-1\mathpunct{.}\,x^{\frac nb}-1\mathpunct{.}\,x^{\frac nc}-1\mathpunct{.}\,x^{\frac nd}-1\text{ etc. }x^{\frac n{abc}}-1\mathpunct{.}\,x^{\frac n{abd}}-1\mathpunct{.}\,x^{\frac n{bcd}}-1\text{ etc. etc.}}=0$}
\end{center}
\noindent oder
\[X=0.\]
\noindent Der Wert von $X$ für $x=1$ wird gleich 1, wenn mehr als ein Faktor im Exponenten
$n$, oder $=a$, wenn $n=a^\alpha$. Setzt man die Anzahl der Faktoren $a,b,c,d$ usw. $=\nu$,
so sind
\[
\left.\begin{array}{r}\text{im Zähler}\\[14pt]\text{im Nenner}\end{array}\right\}
\text{von }X
\left\{\begin{array}{l}
1+\dfrac{\nu\mathpunct{.}\nu-1}{1\mathpunct{.}2}+\dfrac{\nu\mathpunct{.}\nu-1\mathpunct{.}\nu-2\mathpunct{.}\nu-3}{1\mathpunct{.}2\mathpunct{.}3\mathpunct{.}4}+\text{etc.}\\[14pt]
\nu+\dfrac{\nu\mathpunct{.}\nu-1\mathpunct{.}\nu-2}{1\mathpunct{.}2\mathpunct{.}3}+\ldots
\end{array}\right.
\]
\noindent Faktoren, oder in jedem $2^{\nu-1}$.
\clearpage
\SourceLeaf{124}\ArithmeticHead{117}{R}{DIE UNZERLEGBARKEIT DER KREISTEILUNGSGLEICHUNG.}
\noindent\hspace*{\parindent}Wenn $X$ einen Faktor vom Grade $\lambda$ hätte, dessen Koeffizienten
alle rational wären, so lässt sich zeigen

1) dass $\lambda$ durch $a^{\alpha-1}(a-1)$, $b^{\beta-1}(b-1)$, $c^{\gamma-1}(c-1)$
usw. teilbar sein müsste,

2) dass dann auch die Funktion, deren Wurzeln alle eigentlichen Wurzeln der Gleichung
\[x^{b^\beta c^\gamma d^\delta\cdots}-1=0\]
\noindent sind, einen Faktor der Dimension $\dfrac\lambda{a^{\alpha-1}(a-1)}$ haben müsste,
dessen Koeffizienten alle durch Wurzeln der Gleichung
\[x^{a^\alpha}-1=0\]
\noindent rational dargestellt werden könnten.

Folgendes würde die Hauptmomente des Beweises ausmachen.

I. Wenn $a,b,c,d$ usw. ganze Zahlen sind, $R$ Wurzel der Gleichung $x^\beta-1=0$
und $p$ Primzahl $=k\beta+1$, so wird
\[(a+bR+cR^2+dR^3+\ldots)^\beta\]
\noindent entwickelt nicht
\[\equiv0\ (\text{mod. }p,\ x^{\beta-1},\ x^{\beta-2},\ldots)\]
\noindent sein können.

\textls[120]{Bew}[eis]: Wäre
\[(a+bR+cR^2+\ldots)^\beta\equiv0\]
\noindent so wäre auch
\[(a+bR+cR^2+\ldots)^{\beta k+1}\equiv0;\]
\noindent aber jene Potenz ist
\[\equiv a+bR+cR^2+\text{etc.}\equiv(b-a)R+(c-a)R^2+\text{etc.},\]
\noindent folglich müsste gelten
\[a\equiv b\equiv c\text{ etc.},\]
\noindent daraus würde aber folgen
\[a^2+b^2+c^2+\ldots-ab-ac-\text{etc.}\equiv0\ (\text{mod. }pp).\]
\clearpage
\SourceLeaf{125}\ArithmeticHead{118}{L}{ALGEBRA.\quad NACHLASS.}
\NumberedItem{2}
\noindent\hspace*{\parindent}Gleichung
\[x^{a^\alpha{a'}^{\alpha'}{a''}^{\alpha''}{a'''}^{\alpha'''}}-1=0\]
\noindent oder
\[x^n-1=0.\]
\noindent [Die] Gleichung der primitiven Wurzeln $X=0$ hat
\[n\frac{a-1\mathpunct{.}a'-1\mathpunct{.}a''-1\ldots}{a\mathpunct{.}a'\mathpunct{.}a''\ldots}\]
\noindent Dimensionen. $X$ habe den rationalen Divisor $Y$, und es sei [$\rho$] eine Wurzel
der Gleichung $Y=0$, [für] diese $\rho$ kann man voraussetzen
\[\rho=rr'r''\ldots,\]
\noindent sodass $r,r',r''$ usw. primitive Wurzeln der Gleichungen
\[x^{a^\alpha}-1=0,\quad x^{{a'}^{\alpha'}}-1=0\text{ etc.}\]
\noindent sind. Es sei ferner $\sigma$ eine Wurzel der Gleichung
\[\frac XY=0,\]
\noindent so kann man voraussetzen
\[\sigma=r^\beta{r'}^{\beta'}{r''}^{\beta''}\ldots,\]
\noindent sodass $\beta,\beta',\beta''$ usw. Divisoren von
\[a^{\alpha-1}(a-1),\quad{a'}^{\alpha'-1}(a'-1),\quad{a''}^{\alpha''-1}(a''-1)\text{ etc.}\]
\noindent sind.

Alle Wurzeln, die ein vollständiges System bilden, werden sich so darstellen lassen:
\[g,g',g'',\ldots\text{ radices primit. congr. }x^{a^{\alpha-1}(a-1)}\equiv1\ (\text{mod. }a^\alpha)\text{ etc.}\]
\[r^{g^{\lambda x}}{r'}^{{g'}^{\mu x+\mu'x'}}{r''}^{{g''}^{\nu x+\nu'x'+\nu''x''}}\ldots,\]
\clearpage
\SourceLeaf{126}\ArithmeticHead{119}{R}{DIE UNZERLEGBARKEIT DER KREISTEILUNGSGLEICHUNG.}
\noindent wo $\lambda,\mu',\nu'$ usw. Divisoren von $a^{\alpha-1}(a-1),\ldots$
\[\begin{aligned}
&\frac{\mu a^{\alpha-1}(a-1)}\lambda\text{ teilbar durch }\mu'\\[5pt]
&\frac{\nu a^{\alpha-1}(a-1)}\lambda,\quad\frac{\nu\nu'{a'}^{\alpha'-1}(a'-1)}{\mu'}\text{ teilbar durch }\nu''\text{ etc.}
\end{aligned}\]
\noindent [und] wo für
\[\begin{array}{rl}
x&\text{alle ganzen Zahlen }0,1,2,\ldots,(a^{\alpha-1}(a-1):\lambda)-1\\[5pt]
x'&\text{alle ganzen Zahlen }0,1,2,\ldots,({a'}^{\alpha'-1}(a'-1):\mu')-1\\[5pt]
x''&\text{alle ganzen Zahlen }0,1,2,\ldots,({a''}^{\alpha''-1}(a''-1):\nu'')-1
\end{array}\]
\noindent zu substituieren sind. Hier besteht das ganze System aus
\[\frac{n(a-1)(a'-1)(a''-1)\ldots}{a\mathpunct{.}a'\mathpunct{.}a''\ldots\lambda\mathpunct{.}\mu'\mathpunct{.}\nu''\ldots}\]
\noindent Wurzeln und alle Wurzeln der Gleichung $X=0$ zerfallen in $\lambda\mu'\nu''$ usw.
Systeme, $\mu<\mu',\ \nu,\nu'<\nu''$ usw.
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Nach der Tagebuchnotiz Nr. 136 hat \textsc{Gauss} die Unzerlegbarkeit
der Gleichung, der die primitiven Lösungen von $x^n=1$ genügen, für ein zusammengesetztes $n$
am 12. Juni 1808 bewiesen. Die vorstehende Aufzeichnung stammt wahrscheinlich aus dieser Zeit,
da in demselben Handbuch astronomische Rechnungen vorangehen, die die Örter der kleinen Planeten
Juno und Ceres für 1808 bestimmen. Vgl. auch die betreffenden Bemerkungen in Artikel 14
des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\SourceLeaf{127}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[ÜBER DAS REGELMÄSSIGE SIEBZEHNECK.]}
\NumberedItem{1}
\begin{center}\large\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt, 22. März 1802.\end{flushright}
\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}\textsc{Langsdorfs} Kompendium [*)] habe ich kürzlich bekommen,
aber noch nicht durchgesehen, es ist jetzt beim Buchbinder. Prof. \textsc{Pfleiderer}, den man
wohl als den Repräsentanten der echt geometrischen Methode in Deutschland ansehen kann,
ist, wie er in einem Brief an mich geäußert hat, nicht damit zufrieden. In eben diesem Brief
hat er mir auch eine geometrische Konstruktion des 17-Ecks mitgeteilt, nach Ihren Formeln
oder nach denjenigen, die ich ihm als Auszug aus Ihrem ersten Manuskript übersandt hatte.
Soviel ich mich erinnere, habe ich Ihnen diese Konstruktion das vorige Mal nicht mitgeteilt,
sie lautet in seinen Worten wie folgt:

»Auf dem Durchmesser $CH$ des gegebenen Kreises werde in seinem Endpunkt $C$ die Gerade $PN$ senkrecht errichtet; von ihr
werden zuerst $CF=\tfrac14CH$ abgeschnitten, dann $FM,FN$, jede $=FH$. In den Punkten
$L,O$ werden die Strecken $CM,CN$ halbiert; und nachdem zum Mittelpunkt $D$ des vorgelegten Kreises die Geraden $LD,OD$ gezogen sind,
werden von der Senkrechten $PN$ die Stücke $LP=LD,\ OQ=OD$ abgeschnitten. An die Gerade $CQ$ werde
ein Rechteck $(CSQ)$ angelegt, das dem Rechteck aus $DC$ und $CP$ gleich ist und um ein Quadrat überschießt
(was geschieht, wenn auf der Geraden $PN$ im Punkt $Q$ die Senkrechte $QR=CP$ gezogen und über dem Durchmesser
$DR$ ein Kreis beschrieben wird, der die Gerade $CP$ in $S$ schneidet). Schließlich werde mit dem Mittelpunkt $C$ und dem Radius $CS$
ein Kreis be-
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) K. Chr. v. \textsc{Langsdorf},
\textit{Anfangsgründe der reinen elementaren und höheren Mathematik u. s. w.,}
Erlangen 1802.]\par}
\clearpage
\SourceLeaf{128}\ArithmeticHead{121}{R}{ÜBER DAS REGELMÄSSIGE SIEBZEHNECK.}
\noindent schrieben, der den vorgelegten Kreis in $B$ schneidet. Dann ist $HB$ die Seite des regelmäßigen
Vielecks von XVII Seiten, das dem gegebenen Kreis einzuschreiben ist«.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt,font=\small,
  aux/.style={dash pattern=on 1.3pt off 1.4pt,line width=.35pt}]
\draw (934,819) circle[radius=135];
\draw (798,375)--(798,1090);
\draw (798,819)--(1069,819);
\draw[aux] (360,752)--(798,752);
\draw[aux] (798,654)--(934,819);
\draw[aux] (798,922)--(934,819)--(983,763);
\draw[aux] (798,752)..controls(848,748)and(896,779)..(934,819);
\draw[aux] (934,819)..controls(938,797)and(934,768)..(932,747);
\draw[aux] (1045,719)..controls(1055,749)and(1063,780)..(1069,819);
\draw[aux] (414,752)..controls(418,730)and(427,701)..(435,683);
\draw[aux] (414,752)--(476,761);
\draw[aux] (649,784)--(701,792);
\draw (670,784)--(669,793);
\draw[aux] (873,811)--(934,819);
\draw[aux] (798,435)..controls(821,434)and(841,438)..(860,444);
\draw[aux] (757,541)..controls(789,551)and(816,564)..(838,583);
\draw[aux] (798,558)--(856,563);
\draw (798,482)--(802,482);
\draw (798,1020)--(803,1020);
\draw (798,558) circle[radius=3];
\fill (798,819) circle[radius=1.8];
\fill (1063,773) circle[radius=1.8];
\node[anchor=east,inner sep=1pt] at(798,432){$P$};
\node[anchor=east,inner sep=1pt] at(798,478){$M$};
\node[anchor=east,inner sep=1pt] at(798,554){$S$};
\node[anchor=east,inner sep=1pt] at(798,649){$L$};
\node[anchor=south east,inner sep=1pt] at(798,752){$F$};
\node[anchor=north east,inner sep=1pt] at(798,752){$Q$};
\node[anchor=east,inner sep=1pt] at(798,827){$C$};
\node[anchor=east,inner sep=1pt] at(798,925){$O$};
\node[anchor=east,inner sep=1pt] at(798,1020){$N$};
\node[anchor=north,inner sep=1pt] at(414,752){$R$};
\node[anchor=south west,inner sep=1pt] at(1063,773){$B$};
\node[anchor=west,inner sep=1pt] at(1069,815){$H$};
\node[anchor=north,inner sep=0pt] at(934,819){$D$};
\end{tikzpicture}
\end{center}
\noindent\hspace*{\parindent}Ich habe schon vor einiger Zeit eine Konstruktion gefunden,
die ich Ihnen gelegentlich ein andermal mitteilen will.
.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.

Behalten Sie ferner in freundschaftlichem Andenken
\begin{flushright}\begin{tabular}{c}Ihren ergebensten Freund\\J. Fr. \textsc{Pfaff}.\}\end{tabular}\end{flushright}

\NumberedItem{2}
\begin{center}\large\textsc{Gauss} an \textsc{Gerling}.\end{center}
\noindent\hspace*{\parindent}Sie waren wohl verärgert, liebster \textsc{Gerling}, dass ich Ihrem Wunsch,
Ihnen Ihre Abhandlung noch im vorigen Jahr zurückzusenden, nicht entsprochen habe.
Zum einen wollte ich Ihnen die nötige Auskunft über die Polygone geben; doch
fand ich dazu nie die Muße, da vor allem die praktischen Arbeiten fast meine ganze
Zeit in Anspruch nehmen. Zum anderen hoffte ich, Ihnen ein
\par\vfill\noindent X1.\hfill16\par
\clearpage
\SourceLeaf{129}\ArithmeticHead{122}{L}{ALGEBRA.\quad NACHLASS.}
\noindent Exemplar meiner Vorlesung über die Anziehung elliptischer Ringe [*)] beilegen
zu können, das auch manches andere enthält, was für Sie wohl interessant ist, zum Beispiel die ersten Grundzüge
meiner arithmetisch-geometrischen Mittel; doch obwohl mir diese Vorlesung bereits vor
einigen Wochen zur Korrektur vorlag, habe ich noch immer keine Druckexemplare erhalten.
Länger darf ich aber mit meiner Antwort nicht zögern.

Zunächst danke ich Ihnen ganz herzlich für die Zusendung Ihres Aufsatzes, den ich mit großem
Vergnügen gelesen habe. Ihre Ergebnisse sind bemerkenswert, und ich wünsche mir sehr, dass Sie diese
Versuche weiterführen.

Ich glaube, dass Sie die Theorie der Polygone in meinen D. A. zu Unrecht scheuen
und dass es nur darauf ankommt, es zu versuchen: Sie werden dann gewiss feststellen, dass alles sehr leicht ist.
Wenn ich jetzt ein paar Stunden darauf verwende, über diesen Gegenstand zu schreiben,
so geschieht das in der Hoffnung, dass gerade die Lücken, die in einer bruchstückhaften
Darstellung der 17-Teilung, die ich hier gebe, zwangsläufig bleiben, Sie dazu anregen werden,
das Allgemeine aus der Quelle zu schöpfen. Für mich jedenfalls sind und bleiben die
Unters[uchungen] der höheren Arithmetik bei weitem das Allerschönste an der Mathematik,
und der Genuss, den ich selbst bei der schönsten astronomischen Untersuchung empfinde,
ist gar nichts im Vergleich zu dem, den die höhere Arithmetik bietet.

Die Konstruierbarkeit des 17-Ecks lässt sich rein synthetisch sehr leicht und kurz beweisen.

Es sei
\[360^0=17\varphi.\]
\noindent Ich setze
\[\begin{array}{l|l}
\cos\varphi+\cos4\varphi=a&a+b=e\\
\cos2\varphi+\cos8\varphi=b&c+d=f\\
\cos3\varphi+\cos5\varphi=c&\text{Also nach einem bekannten Satz}\\
\cos6\varphi+\cos7\varphi=d&1)\ e+f=-\tfrac12.
\end{array}\]
\noindent Durch einfache Umformungen und unter Berücksichtigung der Tatsache, dass
\[\cos n\varphi=\cos(17-n)\varphi,\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) \textit{Determinatio attractionis etc.,} 1818,
Werke III, S. 331.]\par}
\clearpage
\SourceLeaf{130}\ArithmeticHead{123}{R}{ÜBER DAS REGELMÄSSIGE SIEBZEHNECK.}
\noindent findet man
\[\begin{array}{l|l}
2ab=e+f=-\tfrac12&2bc=a+2c+d\\
2ac=2a+b+d&2bd=a+2b+c\\
2ad=b+c+2d&2cd=e+f=-\tfrac12.
\end{array}\]
\noindent Daraus folgt also
\[2ac+2ad+2bc+2bd=4a+4b+4c+4d\]
\noindent d. i.
\[2ef=-2\]
\noindent oder
\[\makebox[0pt][r]{\hspace*{-10em}2)\hspace{8em}}ef=-1.\]
\noindent\hspace*{\parindent}Aus 1) und 2) sieht man also, dass $e$ und $f$ Wurzeln der Gleichung
\[xx+\tfrac12x-1=0\]
\noindent sind; also ist die eine gleich
\[=-\tfrac14+\surd\tfrac{17}{16},\ \text{die andre }=-\tfrac14-\surd\tfrac{17}{16}.\]
\noindent Dass die erste $=e$ und die andere $=f$ ist, ergibt sich aus einer ungefähren Kenntnis der
Zahlenwerte. Will man diese nicht heranziehen, ist eine tiefer gehende Untersuchung nötig
(besonders bei den Polygonen im \textls[120]{Allgemeinen}), die hier nicht ausgeführt werden kann.
Siehe meine Abhandlung \textit{Summatio quarundam serierum singularium} 1808 [*)].

Ferner sind $a$ und $b$ Wurzeln der Gleichung
\[xx-ex-\tfrac14=0\]
\noindent und haben also die Werte
\[\begin{aligned}
&\tfrac12e\pm\surd(\tfrac14+\tfrac14ee)\\
&=-\tfrac18+\tfrac18\surd17\pm\tfrac18\surd(34-2\surd17).
\end{aligned}\]
\noindent Dass das obere Vorzeichen für $a$, das untere für $b$ gelten muss, ist in
\textls[120]{diesem} Fall leicht einzusehen, da
\[a-b=(\cos\varphi-\cos2\varphi)+(\cos4\varphi-\cos8\varphi)\]
\noindent offenbar positiv sein muss. Auf ähnliche Weise erhält man
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke II, S. 9.]\par}
\par\vfill\noindent\hfill16\textsuperscript{*}\par
\clearpage
\SourceLeaf{131}\ArithmeticHead{124}{L}{ALGEBRA.\quad NACHLASS.}
\[\begin{aligned}
c&=-\tfrac18-\tfrac18\surd17+\tfrac18\surd(34+2\surd17)\\
d&=-\tfrac18-\tfrac18\surd17-\tfrac18\surd(34+2\surd17).
\end{aligned}\]
\noindent Schließlich sind nun offenbar $\cos\varphi$ und $\cos4\varphi$ die Wurzeln der quadratischen
Gleichung (weil für das Produkt $\cos\varphi\ \cos4\varphi=\tfrac12c$ gilt)
\[xx-ax+\tfrac12c\ [=0],\]
\noindent also
\[\begin{aligned}
\cos\varphi&=+\tfrac12a+\surd(\tfrac14aa-\tfrac12c)\\
\cos4\varphi&=+\tfrac12a-\surd(\tfrac14aa-\tfrac12c).
\end{aligned}\]
\noindent Da nun
\[2aa=2+b+2c\]
\noindent gilt, ergibt sich
\[\begin{aligned}
\cos\varphi&=\tfrac12a+\surd(\tfrac14+\tfrac18b-\tfrac14c)\\
&=-\tfrac1{16}+\tfrac1{16}\surd17+\tfrac1{16}\surd(34-2\surd17)
\overset{*}{+}\tfrac18\surd\{17+3\surd17\\
&\qquad\qquad{}-\surd(34-2\surd17)-2\surd(34+2\surd17)\}.
\end{aligned}\]
\noindent Dies ist dieselbe Formel, die in meinen D. A. p. 662 steht [*)], nur ist dort
durch einen Druckfehler statt des $+$, das hier mit $*$ gekennzeichnet ist, ein $-$ gesetzt,
oder, was auf dasselbe hinausläuft, die dortige Formel gibt nicht $\cos\varphi$, sondern $\cos4\varphi$
an, das heißt $\sin\dfrac{90^0}{17}$, also die halbe Seite des 34-Ecks. — Die übrigen Kosinuswerte
lassen sich durch ganz ähnliche Ausdrücke darstellen.

In den D. A. habe ich es vorgezogen, anstelle von $\cos n\varphi$ die Größe
\[\cos n\varphi+\surd-1\sin n\varphi\]
\noindent (das heißt die Wurzel der Gleichung $x^{17}-1=0$) zu verwenden, wodurch alles viel
eleganter wird.

Die obige Darstellung reicht für sich genommen aus. Allgemein kommt es bei der Teilung des
Kreises in $p$ Teile, wobei $p$ eine Primzahl ist, darauf an, die
$\dfrac{p-1}{2}$ Kosinuswerte der Bögen
\[\frac{360}p,\ 2\mathpunct{.}\frac{360}p,\ 3\mathpunct{.}\frac{360}p,\ldots,
\frac12(p-1)\mathpunct{.}\frac{360}p\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke I, S. 462, wo der Druckfehler korrigiert ist.]\par}
\clearpage
\SourceLeaf{132}\ArithmeticHead{125}{R}{ÜBER DAS REGELMÄSSIGE SIEBZEHNECK.}
\noindent so in Gruppen einzuteilen, dass man zu ähnlichen Ergebnissen kommt wie hier,
und das beruht allein [auf] arithmetischen Prinzipien, die der 3. Abschnitt meiner
\textit{Disq} enthält. Alles hängt dabei von den Faktoren der Zahl $\tfrac12(p-1)$ ab;
ist diese Zahl eine Potenz von 2, z. B.
\[p=3,\ 5,\ 17,\ 257,\ 65\,537,\]
\noindent so kommen nur quadratische Gleichungen vor; dagegen sind z. B. für $p=31$ mit
$\tfrac12(p-1)=3\mathpunct{.}5$ eine kubische Gleichung und eine Gleichung 5. Grades unausweichlich.

Die Geschichte jener Entdeckung habe ich bisher nirgends öffentlich erwähnt;
ich kann sie aber sehr genau schildern. Es war der 29. März 1796, und der Zufall hatte
gar keinen Anteil daran. Schon früher hatte ich alles, was die Zerlegung der Wurzeln der Gleichung
\[\frac{x^p-1}{x-1}=0\]
\noindent in zwei Gruppen betrifft, gefunden – davon hängt der schöne Lehrsatz D. A. p. 637 [*)]
unten ab –, und zwar im Winter 1796 (meinem ersten Semester in Göttingen), ohne dass ich den Tag
notiert hätte. Durch angestrengtes Nachdenken darüber, wie alle Wurzeln
auf arithmetischer Grundlage miteinander zusammenhängen, gelang es mir bei einem Ferienaufenthalt in Braunschweig,
am Morgen des genannten Tages (bevor ich aus dem Bett aufstand), diesen Zusammenhang
ganz klar zu erkennen, sodass ich die spezielle Anwendung auf das 17-Eck und die numerische
Bestätigung auf der Stelle vornehmen konnte. Freilich sind später noch andere Untersuchungen des
7. Abschnitts der D. A. hinzugekommen. Ich kündigte diese Entdeckung in der Jenaischen
Literaturzeitung an, in der meine Anzeige ungefähr im May oder Junius 1796 [**)] abgedruckt worden sein dürfte.
Der Druck meiner \textit{Disq. Arith.} begann im April 1798, ging langsam voran, wurde mehrmals
ganz unterbrochen (weil der Drucker aus Braunschweig wegzog; deshalb wurde ab Druckbogen R eine andere Schrift
verwendet) und wurde im Sommer 1801 abgeschlossen.

Im Jahr 1798 oder 1799 kam ein gewisser \textsc{Huguené} oder \textsc{Huguenot} (ein
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke I, S. 443.]\par
\noindent\hspace*{\parindent}[**) Siehe S. 3 dieses Bandes; die Anzeige ist tatsächlich im Juni 1796 erschienen.]\par}
\clearpage
\SourceLeaf{133}\ArithmeticHead{126}{L}{ALGEBRA.\quad NACHLASS.}
\noindent preußischer Offizier) durch Braunschweig, wo ihm v. \textsc{Zimmermann} von meinen
Untersuchungen erzählte. Auf seine Bitte gab ich ihm einen kurzen Aufsatz, der die Theorie
des 17-Ecks vollständig darstellte (ungefähr wie oben, aber viel ausführlicher) und den er behielt.
Dieser Mensch soll sich später nicht gescheut haben, in einem Werk, das er drucken ließ
[*)], das ich aber selbst nicht gesehen habe, diese Sache so darzustellen,
dass der Leser glauben könnte, es sei \textsc{Huguenot}s eigene Arbeit! Unglücklicherweise aber
soll dieses Buch sogar erst mehrere Jahre nach dem Erscheinen meiner D. A. gedruckt worden sein,
was seine Unverschämtheit umso lächerlicher macht [**)]. — Übrigens darf ich auf Ihre Diskretion
und Ihr Urteil vertrauen, falls Sie es für angebracht halten, irgendetwas aus dieser Geschichte zu
erwähnen. .\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.

Leben Sie wohl, liebster \textsc{Gerling}, und erfreuen Sie bald mit einigen Zeilen
\begin{flushright}Ihren Ergebensten\end{flushright}
\noindent\hspace*{\parindent}Göttingen d. 6. Januar 1819.\hfill C. F. G.\par
\medskip
Gerade als ich das Paket abschicken will, werden mir einige Druckexemplare meiner Vorlesung
überbracht; ich nutze also diese Gelegenheit, noch eines für Sie beizulegen.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) \textit{Mathematische Beyträge zur weiteren Ausbildung
angehender Geometer,} vom K. Preuss. Hauptmann im Feldartilleriekorps v. \textsc{Huguenin},
Königsberg, bei Goebbels \& Unzer, 1803.]\par
\noindent\hspace*{\parindent}[**) \textsc{Gauss} war über v. \textsc{Huguenins} Buch nicht genau
informiert. Auf S. 283 dieses Buches findet sich nämlich die folgende Fußnote:
»Dass das 17-Eck durch quadratische Gleichungen einem Kreis eingeschrieben werden kann,
entdeckte als Erster ein junger Mathematiker aus Braunschweig, dessen Name, soweit ich mich erinnere,
\textsc{Gaus} lautet: Er teilte dies einigen Gelehrten mit, und da das Verwunderung und
vielleicht etwas Unglauben hervorrief, machte er einige Angaben zu seinem Verfahren. Zu dieser Zeit
(im Jahr 1796) befand ich mich in Braunschweig, wo ich dies und alles, was man über diese
unerwartete Lösung wusste, erfuhr und das Vergnügen hatte, dieser Spur folgend,
seine \textls[120]{eigene Lösung} in kurzer Zeit zu finden; die hier gegebene Lösung
aber ist meine eigene und unterscheidet sich völlig von jener; daher wird es mir freistehen,
diese hier als mein Eigentum bekannt zu machen, wobei ich die Veröffentlichung der ersten Lösung,
die rein trigonometrisch war, ihrem Erfinder selbst überlasse.«]\par}
\ClosingRule
\clearpage

\clearpage
\SourceLeaf{134}\NoSourceHead
\pdfbookmark[1]{Allgemeines zur Lehre von den Gleichungen}{de-gleichungen-allgemeines}
\HistoricTitle{[ALLGEMEINES\\ZUR LEHRE VON DEN GLEICHUNGEN].}
\SourceGroup{V}
\HistoricTitle{[DIE BEZIEHUNGEN ZWISCHEN DEN KOEFFIZIENTEN\\
EINER GLEICHUNG UND DEN POTENZSUMMEN IHRER WURZELN.]}
\HistoricCitation{[Eintragung im \textsc{Leiste}, S. 6, 7.]}
\NumberedItem{1}
\noindent\hspace*{\parindent}Gegeben sei die Gleichung
\[x^n-Ax^{n-1}+Bx^{n-2}-Cx^{n-3}+\ldots=0\]
\noindent mit den Wurzeln
\[x',\ x'',\ x''',\ldots\ x^N.\]
\noindent\hspace*{\parindent}Es sei
\[\begin{aligned}
\Sigma x&=(1)\\
\Sigma xx&=(2)\\
\Sigma x^3&=(3)
\end{aligned}\]
\noindent\& so weiter: dann
\[\begin{aligned}
A&=(1)\\
B&=\tfrac12(1)^2-\tfrac12(2)\\
C&=\tfrac16(1)^3-\tfrac12(1)(2)+\tfrac13(3)\\
D&=\tfrac1{24}(1)^4-\tfrac14(1)^2(2)+\tfrac18(2)^2+\tfrac13(1)(3)-\tfrac14(4).
\end{aligned}\]
\noindent\hspace*{\parindent}Es sei zum Beispiel
\[(1)=-1;\quad(2)=-3;\quad(3)=+17;\quad(4)=-27.\]
\clearpage
\SourceLeaf{135}\ArithmeticHead{128}{L}{ALGEBRA.\quad NACHLASS.}
\noindent Dann lautet die Grundgleichung
\[x^4+x^3+2xx-4x+3=0\]
\[(\text{Obiter }=(xx+\tfrac12x+\tfrac52)^2-13(\tfrac12x+\tfrac12)^2)\]
\NumberedItem{2}
\[\begin{aligned}
(1)&=A\\
(2)&=AA-2B\\
(3)&=A^3-3AB+3C\\
(4)&=A^4-4AAB+6B^2+4AC-4D\\
(5)&=A^5-5A^3B+5AB^2+5AAC-5BC-5AD+5E\\
(6)&=A^6-6A^4B+9A^2B^2-2B^3+6A^3C+3CC-12ABC\\
&\quad{}-6AAD+6AE-6F+6BD
\end{aligned}\]
\[\begin{aligned}
(n)&=A^n-nA^{n-2}B+\frac{n\mathpunct{.}n-3}{1\mathpunct{.}2}A^{n-4}B^2
-\frac{n\mathpunct{.}n-4\mathpunct{.}n-5}{1\mathpunct{.}2\mathpunct{.}3}A^{n-6}B^3\ldots\\[6pt]
&\ldots-nA^{n-3}C+\frac{n\mathpunct{.}n-5}{1\mathpunct{.}2}A^{n-6}CC
-\frac{n\mathpunct{.}n-7\mathpunct{.}n-8}{1\mathpunct{.}2\mathpunct{.}3}A^{n-9}C^3\ldots
\end{aligned}\]
\noindent Zur allgemeinen Regel siehe die folgende Seite.

Der Koeffizient des Glieds $a^mb^nc^pd^q\ldots$ (wenn $A$ die Anzahl der Permutationen
dieses Ausdrucks bezeichnet)
\[=\frac A{m+n+p+\ldots}(m+2n+3p+\ldots).\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zu der vorstehenden Aufzeichnung vgl. die Tagebuchnotizen
Nr. 6 vom 23. Mai 1796 und Nr. 28 vom 21. August 1796 sowie die entsprechenden Bemerkungen
in Artikel 15 von \textsc{Bachmann}s Aufsatz »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«.
\par\noindent\hfill\textsc{Schlesinger}.\par
\endgroup
\ClosingRule
\clearpage

\clearpage
\SourceLeaf{136}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{[ALGEBRAISCHER LEHRSATZ.]}
\NumberedItem{1}
\HistoricCitation{[Aus Handbuch 21, Bg, S. 76.]}
\noindent\hspace*{\parindent}Eine ganz neue Sicht auf die Gleichungen beruht auf Folgendem. Die
unendliche Ebene, die alle komplexen Größen darstellt, teilt sich scharf
in $n$ Gebiete, von denen jedes einer der Wurzeln der Gleichung
\[
fx=0
\]
angehört; jeder Trennlinie gehört eine Wurzel der Gleichung
\[
f'x=0
\]
an, und in allen Punkten ein und derselben Trennlinie ist der Imaginärteil von
$fx$ konstant.

Lehrreich wird die Untersuchung der Gleichung
\[
fx=2x^5+5x^4+20x^3+40xx+80x+g
\]
für verschiedene passend gewählte Werte des letzten Glieds sein.

Man hat
\[
f'x=10(x^4+2x^3+6xx+8x+8)=10(xx+4)(xx+2x+2)
\]
deren Wurzeln also
\[
\begin{array}{rcl@{\qquad}l}
\alpha&=&+2i&\raisebox{-1.2ex}{$f\alpha=-80-64i+g$}\\
\alpha'&=&-2i&\\[.6ex]
\beta&=&-1+i&\raisebox{-1.2ex}{$f\beta=+42+10i+g$}\\
\beta'&=&-1-i&
\end{array}
\]
\par\vfill\noindent X 1.\hfill17\par
\clearpage
\SourceLeaf{137}\ArithmeticHead{130}{L}{ALGEBRA.\quad NACHLASS.}
\noindent Es ist also
\[
\begin{array}{r@{\quad}l@{\quad}l}
\mathrm{I.}&\text{für }g=+35\tfrac{23}{61}&\operatorname{Mod.}f\alpha=\operatorname{Mod.}f\beta=\tfrac{10}{61}\surd226505\\[.7ex]
\mathrm{II.}&\text{für }g=-49\tfrac79&\operatorname{Ang.}f\alpha=\operatorname{Ang.}f\beta'=180^0+\operatorname{Arc.\ tg.}\tfrac97\\[.7ex]
&&\operatorname{Ang.}f\alpha'=\operatorname{Ang.}f\beta=180^0-\operatorname{Arc.\ tg.}\tfrac97\\[.7ex]
\mathrm{III.}&\text{für }g=-36\tfrac{12}{17}&\operatorname{Ang.}f\alpha+180^0=\operatorname{Ang.}f\beta=\operatorname{Arc.\ tg.}\tfrac{37}{21}\\[.7ex]
&&\operatorname{Ang.}f\alpha'+180^0=\operatorname{Ang.}f\beta'=-\operatorname{Arc.\ tg.}\tfrac{37}{21}.
\end{array}
\]
\noindent\hspace*{\parindent}Eine Untersuchung wert ist die Gleichung
\[
fx=x^5-4x^4+8x^3-8xx+4x+g=0=x(xx-2x+2)^2+g,
\]
wobei
\[
\begin{aligned}
f'x&=(5xx-6x+2)(xx-2x+2)\\
&=5\left(x-\frac{3+i}{5}\right)\left(x-\frac{3-i}{5}\right)(x-(1+i))(x-(1-i)).
\end{aligned}
\]
Insbesondere im Hinblick auf die Linie, auf der
\[
f(a+bi)=f(a-bi).
\]
\ClosingRule

\NumberedItem{2}
\begin{center}\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 2. April 1833.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. II. Altona 1860, S. 328.}
\noindent\hspace*{\parindent}Ich danke Ihnen sehr, liebster Freund, für die freundliche Zusendung
des linierten Papiers. Ich finde es sehr brauchbar, besonders für Zeichnungen
jeder Art, denen rechtwinklige Koordinaten zugrunde liegen, sofern
nicht die größte Genauigkeit gefordert wird, und das ist bei meinen
Zeichnungen ohnehin nie der Fall, da ich sie nie mache, um daraus durch
Messung etwas endgültig abzuleiten; also zum Einzeichnen terrestrischer Punkte,
gegebenenfalls sogar zum Zeichnen kleiner Sternkarten, zur Veranschaulichung des Verlaufs der Barometeranzeige,
der Variationen der Magnetnadel usw. usw., ebenso für Zeichnungen,
die sich auf rein mathematische Fragen beziehen, wie z. B.
auf die nichtreellen Wurzeln der Gleichungen, und gerade mit Gegenständen
der letzteren Art habe ich mich in letzter Zeit viel beschäftigt.
\clearpage
\SourceLeaf{138}\ArithmeticHead{131}{R}{GAUSS AN SCHUMACHER.}
\noindent Da Sie inzwischen wohl meine Besprechung von \textsc{Fourier}[*)] gelesen haben, interessiert
Sie vielleicht die Bemerkung, dass ich hier auf S. 324[**)] mit »sondern
so lange, wie .\,.\,.\,.\,.\,. zweifelhaft bleiben muss« bewusst zurückhaltende Worte
gewählt habe, aber nicht, weil ich \textls[120]{selbst} über das Bestehen oder Nichtbestehen
eines solchen Zusammenhangs im Ungewissen geblieben bin, sondern weil es in den
G. G. A. nicht angebracht war, mich dazu bestimmter zu äußern.
Ich glaube, mit größter Klarheit nachweisen zu können, dass ein solcher Zusammenhang
\textls[120]{nicht} existiert; das wird aber erst möglich sein, wenn ich einmal
die Gelegenheit ergreife, meine Untersuchungen über die Wurzeln der Gleichungen
in ausgearbeiteter Form bekannt zu machen. Sie wissen, dass ich langsam schreibe,
das liegt aber hauptsächlich daran, dass ich nur dann mit mir zufrieden sein kann,
wenn auf kleinem Raum möglichst viel steht, und dass es viel mehr
Zeit kostet, kurz zu schreiben als ausführlich. Wollte ich jene Untersuchungen, die, wenn ich sie
einmal ausarbeite, nur eine überschaubare Zahl von Druckbögen umfassen dürfen, so ausführlich
darstellen, wie \textsc{Fouriers} Buch geschrieben ist, dann bräuchte ich vielleicht
nur $\tfrac14$ so viel Zeit und mehrere große Quartbände.
.\,.\,.\,.\,.\,.
\NumberedItem{3}
\begin{center}\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 1836. Junius 20.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. III. Altona 1861, S. 68--69.}
\noindent .\,.\,.\,.\,.\,.\,.\,.\quad Die Vorlesung, die ich halte, hat mich dazu veranlasst,
in diesen Tagen auf die Theorie der Gleichungen zurückzukommen, für die ich
jetzt einen ganz neuen Gesichtspunkt gefunden habe, sodass
es mir nicht unwahrscheinlich erscheint, dass sich \textls[120]{dennoch} eine Brücke zwischen
\textsc{Fouriers} kritischen Punkten und bestimmten Paaren nichtreeller Wurzeln
schlagen lässt. Vor etwa 3 Jahren habe ich in einem Brief an Sie die entgegengesetzte
Meinung ausgesprochen, aber damals hatte ich freilich nicht
alle Einzelheiten dazu ausgearbeitet, was, wenn man einen
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[*) Werke III, S. 119.]\par
\noindent\hspace*{\parindent}[**) Werke III, S. 121, Zeile 10--12.]\par}
\par\vfill\hfill17*\par
\clearpage
\SourceLeaf{139}\ArithmeticHead{132}{L}{ALGEBRA.\quad NACHLASS.}
\noindent negativen Satz zu beweisen hat, notwendig ist, um ganz sicher zu sein. Die
allgemeinen Einfälle, die sich in 999 Fällen bewähren, können beim 1000. Mal am
Ende in eine Sackgasse führen. Berichtigen Sie diesmal meine damaligen
vielleicht zu bestimmt formulierten Behauptungen, bedenken Sie aber zugleich, dass ich
nicht ohne Grund »Weniges, aber Reifes« zu meinem Wahlspruch für alles zu
\textls[120]{Veröffentlichende} gemacht habe. Die allgemeinen Einfälle sind in
einer einzigen Stunde geboren, aber um daraus etwas Ausgereiftes zu machen, ist oft lange,
oft jahrelange, umfangreiche Detailarbeit nötig, von der man im Voraus weiß, dass man
sie sicher bewältigen kann, wenn man sich daranmacht, obwohl auch dann
immer noch manche ähnliche Geburten zweiten und dritten Ranges nötig sind, die bereits
auf Kommando erfolgen müssen. Zeugen ist angenehm, Gebären dagegen
mühsam. Was übrigens meinen gegenwärtigen Gesichtspunkt betrifft, so
wären auch hier erst sehr zeitraubende Einzelheiten auszuarbeiten, um alle Verzweigungen zu verfolgen,
und ich glaube, nicht, dass ich, da so vielerlei unter
\par\noindent\makebox[\linewidth][s]{. . . . . . . . . . . . . . . . . . . . . . . . . . .}\par
\begin{center}\small[Der Schluss des Briefes fehlt.]\end{center}
\NumberedItem{4}
\begin{center}\large\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 24. Juni 1836.\end{center}
\HistoricCitation{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}. III. Altona 1861. S. 72.}
\noindent .\,.\,.\,.\,.\,.\quad Ich habe in den letzten Tagen meine Ideen zu den Gleichungen
weiterverfolgt, aber das Ergebnis ist eher das Gegenteil und bestärkt mich vielmehr
in meiner früheren Ansicht, dass es einen in der Natur
der Sache liegenden allgemeinen, nicht willkürlichen Zusammenhang zwischen den
einzelnen kritischen Punkten und den einzelnen Paaren nichtreeller Wurzeln
gar nicht gibt. Mir scheint sogar, dass ich in meinem letzten Brief der
Formulierung meiner früheren Ansicht in einem älteren Brief Unrecht getan
habe, weil mir jetzt (nach langer Unterbrechung) jene frühere Ansicht \textls[120]{nicht}
\textls[120]{gleich} in derselben Frische gegenwärtig war, in der ich sie damals aufgefasst
hatte. So viel bleibt aber jedenfalls gewiss, dass bei solchen negativen Sätzen [für]
die Umwandlung der subjektiven Überzeugung in eine objektive (für andere)
\clearpage
\SourceLeaf{140}\ArithmeticHead{133}{R}{GAUSS AN SCHUMACHER.}
\noindent eine höchst abschreckende Detailarbeit erforderlich wäre. Man müsste, um
die Unterschiede zwischen den Fällen wirklich vor Augen zu führen, eine große
Zahl von Gleichungen konkret durch Kurven veranschaulichen; jede
Kurve müsste anhand von Punkten gezeichnet werden, und die Bestimmung eines
einzigen Punkts erfordert schon langwierige Rechnungen. Sie sehen es wohl
der Fig. 4 in meiner ersten Schrift von 1799 nicht an, wie viel Arbeit es
gekostet hat, diese Kurve richtig zu zeichnen, und doch ist das, verglichen
mit vielen Fällen, die hier betrachtet werden
müssten, nur ein sehr einfacher Fall. .\,.\,.\,.\,.\,.
\par\bigskip\begin{center}\textbf{BEMERKUNGEN.}\end{center}
{\small
\noindent\hspace*{\parindent}\textbf{I.} Von der Richtigkeit des von \textsc{Gauss} in der Aufzeichnung [1.] ausgesprochenen Satzes kann man sich
nach einer mündlichen Mitteilung von F. \textsc{Klein} wie folgt überzeugen. Setzt man $f(x)=w$ und bezeichnet
die Wurzeln der Gleichung $f'(x)=0$ — die der Einfachheit halber alle voneinander verschieden sein sollen —
mit $\alpha_1,\alpha_2,\ldots,\alpha_{n-1}$, so sind die Punkte $w=f(\alpha_1),f(\alpha_2),\ldots,f(\alpha_{n-1})$ die im Endlichen gelegenen einfachen
Verzweigungspunkte der algebraischen Funktion $x$ von $w$. Denkt man sich die zu dieser Funktion gehörige
$n$-blättrige \textsc{Riemann}sche Fläche so konstruiert, dass man durch die Verzweigungspunkte $f(\alpha_1)$,
$f(\alpha_2),\ldots,f(\alpha_{n-1})$ zur reellen $w$-Achse parallel laufende Verzweigungsschnitte legt und etwa längs des von
$f(\alpha_\varkappa)$ ausgehenden Schnitts die Blätter $1$ und $\varkappa+1$ aneinanderheftet, so liefert die Abbildung der Blätter
dieser Fläche auf die $x$-Ebene die durch die Bilder der Verzweigungsschnitte begrenzten $n$ Gebiete,
von denen im \textsc{Gauss}schen Satz die Rede ist. In der Handschrift geht diesem Satz unmittelbar
der in Werke III, S. 112 und Werke VIII, S. 32 abgedruckte Lehrsatz mit einem Beispiel voraus. Beide Sätze gehören
zusammen und sind, wie auch die Eingangsworte der Aufzeichnung [1.] zeigen, dem »ganz
neuen Gesichtspunkt« zuzuordnen, den \textsc{Gauss} in der Briefstelle [3.] erwähnt.
\par\hfill\textsc{Schlesinger}.\par\medskip
\noindent\hspace*{\parindent}\textbf{II.} Die in den Briefstellen [2.]—[4.] an \textsc{Schumacher} und auch schon früher im Brief an \textsc{Drobisch}
(S. 106, 107) gemachten Bemerkungen, die an \textsc{Fouriers} \textit{Analyse des équations déterminées} (Paris,
1831, deutsch in \textsc{Ostwalds} Klassikern Nr. 127) anknüpfen, machen es nötig, auf \textsc{Gauss'} Besprechung dieses
Werks (Werke III, S. 119) einzugehen, da einige Angaben in dieser Besprechung richtiggestellt werden müssen. Die Aussage
Werke III, S. 121, Zeile 4: »In der Tat ist es zwar richtig, dass die Gleichung $X=0$ \textls[120]{insgesamt}
genau so viele Paare nichtreeller Wurzeln enthält, wie solche Ausfälle oder kritische Stellen vorkommen«,
trifft bei der a. a. O. S. 120, Zeile 5 bis 1 v. u. gegebenen Definition der kritischen Stellen nicht
zu, wie schon das Beispiel der Gleichung $(x-b)^n-c=0$ zeigt, wobei $n$ eine gerade Zahl $\geqq4$, $b$ beliebig
reell und $c$ positiv sein soll. Trotz ihrer $n-2$ verschiedenen nichtreellen Wurzeln hätte die Gleichung keine
kritische Stelle im Sinne von \textsc{Gauss}. Wir definieren (vgl. Archiv der Mathem. und Physik (3) \textbf{16}, 1910,
S. 157) eine kritische Stelle wie folgt: Es bezeichnen $f(x)=0$ eine Gleichung $n^{\mathrm{ten}}$ Grades mit
reellen Koeffizienten, $f'(x),f''(x),\ldots$ die Ableitungen von $f(x)$ und $\alpha$ eine reelle Größe; in der Folge $f(\alpha)$,
$f'(\alpha),\ldots,f^{(n)}(\alpha)$ sei $e$ die Anzahl der verschwindenden Zwischenglieder *), $c$ und $d$ die Anzahl
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) Sollte also etwa $f(\alpha)=f'(\alpha)=\cdots=f^{(l-1)}(\alpha)=0$ sein, so sind diese ersten $l$ verschwindenden
Größen bei der Bestimmung von $e$ nicht mitzuzählen.
\par}
\clearpage
\SourceLeaf{141}\ArithmeticHead{134}{L}{ALGEBRA.\quad NACHLASS.}
{\small\noindent der Vorzeichenwechsel beziehungsweise der Paare gleicher Vorzeichen, jeweils über eine ungerade Zahl fehlender Glieder hinweg, und
$\sigma=e-c+d$. Wenn $\sigma\geqq2$ ist, so heiße $\alpha$ eine kritische Stelle von $f(x)=0$ *). Bei dieser Definition
gilt der folgende \textls[120]{präzisierte} \textsc{Fourier}sche Satz: Es seien $a$ und $a'$ zwei beliebige reelle Zahlen $(a<a')$;
bezeichnet $Z_a$ beziehungsweise $Z_{a'}$ die Anzahl der Vorzeichenwechsel in den Folgen
\[
\begin{array}{r@{\qquad}l}
(1)&f(a),\ f'(a),\ f''(a),\ \ldots,\ f^{(n)}(a),\\[.5ex]
(2)&f(a'),\ f'(a'),\ f''(a'),\ \ldots,\ f^{(n)}(a')
\end{array}
\]
und ist $2\lambda$ die Summe aller ihrer Definition nach niemals ungeraden Zahlen $\sigma$, die allen zwischen
$a$ und $a'$ gelegenen kritischen Stellen von $f(x)=0$ entsprechen, so gilt stets
\[
\begin{array}{r@{\qquad}l}(3)&Z_a-Z_{a'}-2\lambda\geqq0\end{array}
\]
und die durch die linke Seite von (3) definierte Zahl gibt die \textls[120]{genaue} Anzahl der zwischen den Grenzen
$a$ und $a'$ gelegenen Wurzeln von $f(x)=0$, jede Wurzel nach ihrer Vielfachheit gezählt. Für den Fall,
dass die Grenzen $a$ und $a'$ kritische Stellen oder Wurzeln von $f(x)=0$ sind, ist für die Bildung von
$2\lambda$ und die Zählung der Gleichungswurzeln $a$ auszuschließen, $a'$ einzuschließen **). Für $a=-\infty$,
$a'=+\infty$ erhält man den folgenden Satz, der an die Stelle der \textsc{Gauss}’schen Angabe zu treten hat: Die
Anzahl aller nichtreellen Wurzeln von $f(x)=0$ ist gleich der Summe aller Zahlen $\sigma$, die sämtlichen
zwischen $-\infty$ und $+\infty$ gelegenen kritischen Stellen von $f(x)=0$ entsprechen. — Aus der Ungleichung
(3) folgt: Wenn zwischen $a$ und $a'$ eine kritische Stelle liegt, für die $\sigma>2$ gilt, muss $Z_a-Z_{a'}>2$ gelten.
Demnach trifft die Aussage von \textsc{Gauss} (Werke III, S. 120, Zeile 11 v. u.), wonach »sämtliche einzelnen
Differenzen $g'-g,\ g''-g',\ g'''-g''$ usw. nur entweder $=1$ oder $=2$ werden«, wenn man die Grenzen
eng genug wählt, nicht zu. Dass man $g'-g$ nichts stets $\leqq2$ machen kann, war \textsc{Fourier} bekannt, wie
aus seiner »Regel des doppelten Vorzeichens« (a. a. O. S. 103) hervorgeht, wo er auch das Beispiel einer
Gleichung mit 14 nichtreellen Wurzeln erwähnt. Die oben gegebene Definition der kritischen Stellen ist
ihrem Wesen nach auch nur eine Präzisierung der genannten \textsc{Fourier}’schen Regel.

Dass sich nicht »eine Brücke zwischen \textsc{Fouriers} kritischen Punkten und bestimmten Paaren von nichtreellen
Wurzeln schlagen lässt« (vgl. die Briefstelle [3.]), folgt aus dem Beispiel $(x-b)^n+c=0$ ($n$ gerade,
$b$ reell, $c>0$) mit der einzigen kritischen Stelle $b$ und $n$ verschiedenen nichtreellen Wurzeln. Offen bleibt
aber noch die folgende Frage: Es sei für $f(x)=0$ die Anzahl $m$ der kritischen Stellen nicht größer als $\dfrac n2$
und für jede gelte $\sigma=2$ ***); gibt es dann »einen willkürfreien Zusammenhang« (vgl. die Briefstelle [4.]) zwischen
den einzelnen dieser $m$ kritischen Stellen und $m$ Paaren von nichtreellen Wurzeln der Gleichung $f(x)=0$?
\par\hfill\textsc{Alfred Loewy}.\par
\smallskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}*) Für das Beispiel ist $b$ eine kritische Stelle mit $e=n-1$, $c=1$, $d=0$, also $\sigma=n-2$.
\par\noindent\hspace*{\parindent}**) Der von \textsc{Gauss}, Werke III, S. 120, Zeile 8, beiseitegelassene »Ausnahmefall« schließt aus,
dass eine der Größen aus den Reihen (1), (2) gleich null wird. Es handelt sich also um eine etwas stärkere
Beschränkung als die Forderung, dass $a$ und $a'$ weder Gleichungswurzeln noch kritische Stellen sein sollen.
\par\noindent\hspace*{\parindent}***) Schon der Fall $\sigma=2$ kommt nicht nur entsprechend der \textsc{Gauss}’schen Anzeige, die nur $d=1$
zulässt, zustande, sondern ganz allgemein für ein beliebiges ganzzahliges $e$, wenn $c=e-1$, $d=1$
oder $c=e-2$, $d=0$ ist. Dies folgt aus $\sigma=2$ und aus der nach der Definition der Zahlen $c,d,e$
stets gültigen Relation $e\geqq c+d$.
\par}
\ClosingRule

\clearpage
\clearpage
\SourceLeaf{142}\NoSourceHead
\pdfbookmark[0]{Analysis}{de-analysis}\hypertarget{de-analysis}{}\zlabel{de-analysis}
\vspace*{2in}
\HistoricTitle{ANALYSIS.}
\begin{center}NACHTRÄGE ZU DEN BÄNDEN III UND VIII.\end{center}
\clearpage
\SourceLeaf{143}
\SourceLeaf{144}\ArithmeticHead{137}{R}{}
\begin{center}\bfseries
NACHTRÄGLICHE BEMERKUNG ZU DER AUF S. 36--64 DES VIII. BANDES ABGEDRUCKTEN
ABHANDLUNG: ÜBER DIE INTEGRATION DER DIFFERENTIALFORMEL $(1+n\cos\varphi)^\nu d\varphi$.
\end{center}
\noindent\hspace*{\parindent}Es ist hier ein bedauernswerter Irrtum zu berichtigen, der sich bei der früheren Herausgabe von
Teilen des \textsc{Gauss}’schen Nachlasses, die sich auf die Analysis beziehen, eingeschlichen hat (wie ich dies
übrigens bereits 1902 in meinem damaligen \textit{Bericht über den Stand der Herausgabe von Gauss’ Werken},
Nachrichten von der K. Gesellschaft der Wissenschaften zu Göttingen, Geschäftliche Mitteilungen S. 12,
ausgeführt habe).

Im Jahr 1893 wurde von \textsc{Wilhelm Meyer} (Göttingen) in den Akten der Königlichen Gesellschaft
der Wissenschaften ein Manuskript mit dem Titel \textit{De integratione formulae differentialis} $(1+n\cos\varphi)^\nu d\varphi$
gefunden, das weder einen Verfassernamen noch eine Angabe über Ort und Zeit der Abfassung enthielt,
dessen Handschrift aber der des jungen \textsc{Gauss} so ähnlich war, dass über den Verfasser kein
Zweifel zu bestehen schien. So wurde es von E. \textsc{Schering} in den Nachrichten von der K. Gesellschaft der
Wissenschaften aus dem Jahr 1893, S. 617--646, als Werk von \textsc{Gauss} veröffentlicht und auch im Bd. VIII
der Werke, 1900, S. 35--64, erneut abgedruckt, obwohl R. \textsc{Fricke} (der im Bd. VIII die Beiträge zur Analysis bearbeitete)
eine Reihe von Unstimmigkeiten bemerkte, auf die er in der Anmerkung auf
S. 64 des genannten Bandes hingewiesen hat.

Ganz unabhängig davon hat mir bald darauf \textsc{Conrad Müller}, der damals auf meine Veranlassung hin
Studien über die an der Göttinger Universität um die Wende des 18. Jahrhunderts tätigen
Mathematiker betrieb, eines Tages (1902) berichtet, dass er in den Göttingischen Anzeigen von 1800,
Stück 31, eine Besprechung von \textsc{Kästner} zu einer von \textsc{Thibaut} eingereichten Schrift gefunden habe, die
im Wesentlichen eine vom Verfasser selbst stammende Inhaltsangabe enthalte. Der Vergleich ergab
dann sofort, dass es sich dabei genau um die zuvor genannte, also fälschlich \textsc{Gauss} zugeschriebene Arbeit
handelte. Nun ist wirklich jeder Zweifel ausgeschlossen: Nicht \textsc{Gauss}, sondern \textsc{Thibaut} ist der Verfasser.
\par\noindent\hfill\textsc{Klein}.\par
\ClosingRule
\vfill\noindent\small X1.\hfill18\hspace*{.15\linewidth}\normalsize
\clearpage

\SourceLeaf{145}\NoSourceHead
\HistoricTitle{NACHLASS.}
\pdfbookmark[1]{Mathematische Übungen}{de-exercitationes}
\HistoricTitle{MATHEMATISCHE ÜBUNGEN.}
\HistoricCitation{[Zettel in Fh, Kapsel 50.]}
\NumberedItem{1}
\begin{center}\itshape Elementarer Beweis des Satzes über Produkte von Kosinuswerten.\end{center}
\[\begin{aligned}
\sin\tfrac1{13}\pi\mathpunct{.}\cos\tfrac1{13}\pi&=\tfrac12\sin\tfrac2{13}\pi\\
\tfrac12\sin\tfrac2{13}\pi\mathpunct{.}\cos\tfrac2{13}\pi&=\tfrac14\sin\tfrac4{13}\pi
\end{aligned}\]
\noindent\& so weiter, und ist schließlich
\[\sin\frac{2^n\pi}{13}=\pm\sin\frac1{13}\pi\]
\noindent so ist
\[\frac1{2^n}=\pm\cos\frac1{13}\pi\mathpunct{.}\cos\frac2{13}\pi\mathpunct{.}\cos\frac4{13}\pi\ldots\cos\frac{2^{n-1}}{13}\pi.\]
\noindent Auf dieselbe Weise lässt sich beweisen, dass das Produkt
\[\cos\frac m{13}\pi\mathpunct{.}\cos\frac{2m}{13}\pi\ldots\cos\frac{2^{n-1}m}{13}\pi\]
\noindent dasselbe Produkt ergibt. Diese Aussagen lassen sich ebenso leicht auch ohne jede Rechnung
allein durch Betrachtung des Polygons beweisen.
\par\noindent\hfill\textit{Aug. 21. 96.}\par
\ClosingRule
\clearpage
\SourceLeaf{146}\ArithmeticHead{139}{R}{MATHEMATISCHE ÜBUNGEN.}
\NumberedItem{2}
\noindent\hspace*{\parindent}Sehr einfach ist der geometrische Beweis des Satzes
\[\cos0+\cos\tfrac{2\pi}n+\cos\tfrac{4\pi}n+\cos3\tfrac{2\pi}n+\ldots+\cos(n-1)\tfrac{2\pi}n\ \text{esse}=0,\]
\noindent wenn man das Polygon in dieser Lage betrachtet:
\begin{center}
\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.55pt]
\draw[dash pattern=on 2.3pt off 3.2pt] (25,452)--(1228,452);
\draw[dash pattern=on 2.3pt off 3.2pt] (270,38)--(270,457);
\draw[dash pattern=on 2.3pt off 3.2pt] (318,296)--(318,457);
\draw[dash pattern=on 2.3pt off 3.2pt] (971,294)--(971,454);
\draw[dash pattern=on 2.3pt off 3.2pt] (1015,33)--(1015,454);
\draw (275,36)--(318,296)--(519,457)--(777,457)--(971,294)--(1014,33);
\end{tikzpicture}
\end{center}
\noindent\hfill\textit{Am selben Tag.}\par
\ClosingRule
\NumberedItem{3}
\noindent\hspace*{\parindent}Die Summe von Reihen, deren Perioden die Summe $=0$ haben, lässt sich bequem ermitteln,
wenn man die einzelnen Glieder mit den aufeinanderfolgenden Potenzen einer Variablen $x$
multipliziert; daraus ergibt sich die Summe dieser rekurrenten Reihe in folgender Form:
\[\frac{a+bx+cxx+\ldots}{1-x^n},\]
\noindent die in unserem Fall $x=1$ die Form $\frac00$ annimmt. Bestimmt man den Wert dieses Ausdrucks
nach den bekannten Regeln, so gelangt man zu denselben Ergebnissen, die der v[erstorbene]
D[\textsc{aniel}] \textsc{Bern[oulli]} aus einem metaphysischen Prinzip, nämlich dem Satz vom zureichenden Grund, hergeleitet hatte.
\par\noindent\hfill\textit{Aug. 28. 96.}\par
\ClosingRule
\vfill\noindent\hfill18\textsuperscript{*}\hspace*{.12\linewidth}\par
\clearpage
\SourceLeaf{147}\ArithmeticHead{140}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{4}
\[\text{Lim. }\frac{\Sigma\,\text{pr. ad }n\text{ infra }n}{nn}\]
\noindent (Teilerfr. bis $P+30n$) sind
\[(4-1)(3^2-1)(5^2-1)n=576n\]
\noindent daher von
\[P\ldots Pn\quad\text{allgemein}\quad
\frac{1\mathpunct{.}3}{2\mathpunct{.}2}\mathpunct{.}\frac{2\mathpunct{.}4}{3\mathpunct{.}3}\mathpunct{.}\frac{4\mathpunct{.}6}{5\mathpunct{.}5}\ldots nn.\]
\noindent Ist $P:n=\infty:1$
\par\noindent und somit
\[\begin{aligned}
\text{Gesuchter Grenzwert}&=\tfrac12\mathpunct{.}\frac{1\mathpunct{.}3}{2\mathpunct{.}2}\mathpunct{.}\frac{2\mathpunct{.}4}{3\mathpunct{.}3}\mathpunct{.}\frac{4\mathpunct{.}6}{5\mathpunct{.}5}\ldots\\
&=\frac3{\pi\pi}=\frac3{9{,}8696}=0{,}3039+
\end{aligned}\]
\ClosingRule
\NumberedItem{5}
\noindent\hspace*{\parindent}Bezeichnet $\Phi$ eine Funktion mit
\[\Phi:\int\frac{dx}{\surd(1-x^3)}=x,\]
\noindent so ist
\[\begin{aligned}
\Phi x={}&x-\tfrac12\mathpunct{.}\tfrac14Ax^3+\tfrac36\mathpunct{.}\tfrac17Bx^3-\tfrac58\mathpunct{.}\tfrac1{10}Cx^3\\
&+\tfrac1{13}\mathpunct{.}\tfrac9{12}Dx^3-\tfrac1{16}\mathpunct{.}\tfrac{11}{14}Ex^3
(+\tfrac1{19}\mathpunct{.}\tfrac{15}{18}Fx^3-\tfrac1{22}\mathpunct{.}\tfrac{17}{21}Gx^3+\ldots)
\end{aligned}\]
\noindent Oder eleganter
\[\begin{aligned}
={}&x-\frac{1\mathpunct{.}3}{2\mathpunct{.}3\mathpunct{.}4}Ax^3
+\frac{3\mathpunct{.}5}{5\mathpunct{.}6\mathpunct{.}7}Bx^3
-\frac{5\mathpunct{.}9}{8\mathpunct{.}9\mathpunct{.}10}Cx^3\\
&+\frac{9\mathpunct{.}11}{11\mathpunct{.}12\mathpunct{.}13}Dx^3
-\frac{11\mathpunct{.}15}{14\mathpunct{.}15\mathpunct{.}16}Ex^3+\ldots
\end{aligned}\]
\ClosingRule
\clearpage
\SourceLeaf{148}\ArithmeticHead{141}{R}{MATHEMATISCHE ÜBUNGEN.}
\NumberedItem{6}
\noindent\hspace*{\parindent}Ist
\[\Phi:\int\frac{dx}{\surd(1-x^4)}=x,\]
\noindent so ist
\[\Phi x=x-\frac1{10}x^5+\frac1{120}x^9-\frac{11}{15600}x^{13}+\frac{211}{13000\mathpunct{.}272}x^{17}-\ldots\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\ClosingRule
\NumberedItem{7}
\noindent\hspace*{\parindent}Die Körper $A,B,C$ \& so weiter mögen auf einer hor[izontalen] Ebene (die wir uns reibungsfrei
vorstellen) liegen und durch Fäden beliebig miteinander verbunden sein; am Faden greife in $E$ eine Kraft in Richtung
$EF$ an, sodass der Punkt $E$ stets auf dieser Linie weitergezogen wird; gesucht ist die Bewegung
der Körper $A,B,C,\ldots$
\begin{center}
\begin{tikzpicture}[x=.006cm,y=-.006cm,line width=.55pt]
\draw (163,89) circle[radius=24];
\draw (464,85) circle[radius=34];
\draw (111,495) circle[radius=70];
\draw (357,414) circle[radius=50];
\draw (185,84)--(430,85);
\draw (157,113)--(122,426);
\draw (456,119)--(378,367);
\draw (178,479)--(310,435);
\draw (407,423)--(670,470);
\draw (670,470)--(636,287) .. controls (623,235) and (690,224) .. (702,280)--(678,457);
\draw (430,747)--(978,88);
\draw (438,762)--(993,99);
\end{tikzpicture}
\end{center}
\ClosingRule
\NumberedItem{8}
\noindent\hspace*{\parindent}Die regulären Polyeder bestimmen, die aus Polygonen dieser
Gestalt hervorgehen
\clearpage
\SourceLeaf{149}\ArithmeticHead{142}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}
\begin{tikzpicture}[x=.007cm,y=-.007cm,line width=.55pt]
\draw (301,28)--(470,542)--(36,220)--(570,222)--(132,530)--cycle;
\end{tikzpicture}
\end{center}
\noindent Wie viele verschiedene Formen kann ein Polyg[on] hab[en]?
\[\text{Resp[onsio]: }\frac{\text{Num: primorum infra }N\text{ ad }N}{2}\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\ClosingRule
\NumberedItem{9}
\noindent\hspace*{\parindent}Die Prod[ukte] entwickeln
\[\begin{gathered}
1-x\mathpunct{.}1-x^2\mathpunct{.}1-x^3\mathpunct{.}1-x^4\ldots\\
1-x\mathpunct{.}1-x^2\mathpunct{.}1-x^4\ldots
\end{gathered}\]
\ClosingRule
\NumberedItem{10}
\noindent\hspace*{\parindent}Zu ermitteln ist
\[\text{Lim: }\frac{\Sigma\,\text{pr. ad }n\text{ infra }n}{nn}\]
\[\pm\quad0{,}307.\]
\ClosingRule
\NumberedItem{11}
\noindent\hspace*{\parindent}Aus den Gl[eichungen]
\[\begin{array}{r|r|r|r}
0=Aa'&=Aa''&=Aa'''&=Aa^{\mathrm{IV}}\\
+Ba''&+Ba'''&+Ba^{\mathrm{IV}}&+Ba'\\
+Ca'''&+Ca^{\mathrm{IV}}&+Ca'&+Ca''\\
+Da^{\mathrm{IV}}&+Da'&+Da''&+Da'''
\end{array}\]
\clearpage

\SourceLeaf{150}\ArithmeticHead{143}{R}{EXERCITATIONES MATHEMATICAE.}
\noindent folgt: \textls[120]{oder}
\[A=B=C=D=0\]
\noindent\textls[120]{oder}
\[a'=a''=a'''=a^{\mathrm{IV}}=0.\]
\begin{center}\bfseries BEMERKUNGEN ZU DEN EXERCITATIONES MATHEMATICAE.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zu [1.] und [2.] ist zu bemerken, dass vom selben Tag, dem 21. August 1796, die beiden Tagebuchaufzeichnungen
Nr. 28. und Nr. 29. stammen; in Nr. 28. wird ausdrücklich auf die \textit{Exercitationes mathematicae} Bezug genommen.

Die Notiz [3.] ist (nach einer schriftlichen Mitteilung von P. \textsc{Stäckel}) im Anschluss an die Beschäftigung
mit drei Abhandlungen von \textsc{Daniel Bernoulli} entstanden, die in den Novi Comment. Acad. Petrop.
\textbf{16} (1771), S. 71, \textbf{17} (1772), S. 5, \textbf{18} (1773), S. 3 enthalten sind und sich auf Reihen der Form
\[a_1+a_2+\ldots+a_n+a_1+a_2+\ldots+a_n+a_1+a_2+\ldots\text{ in inf.}\]
\noindent beziehen, wobei
\[a_1+a_2+\ldots+a_n=0\]
\noindent ist. Die ersten $n$ Glieder $a_1,a_2,\ldots,a_n$ nennt D. \textsc{Bernoulli} die \textls[120]{Periode}.\linebreak
Summiert man gliedweise und bezeichnet mit $s_\varkappa$ die Summe der $\varkappa$ ersten Reihenglieder, so ist
\[s_n=0,\ s_{n+1}=s_1,\ s_{n+2}=s_2,\ldots,s_{2n}=0,\ldots\]
\noindent und da die $n$ Summen $s_1,s_2,\ldots,s_n$ auf diese Weise gleichberechtigt sind, schließt D. \textsc{Bernoulli}
ähnlich wie \textsc{Leibniz} bei
\[1-1+1-1+\ldots,\]
\noindent dass der wahre Wert der Summe das arithmetische Mittel aus den $n$ ersten Teilsummen ist; darin besteht
(siehe a. a. O. \textbf{18}, S. 5) die »metaphysische Schlussweise«. —

\textsc{Gauss} setzt die Potenzreihe an
\[a_1+a_2x+a_3x^2+\ldots+a_nx^{n-1}+a_1x^n+\ldots,\]
\noindent die für $x=1$ in die betrachtete Reihe übergeht und formal aus der Entwicklung des Bruches
\[\frac{a_1+a_2x+a_3x^2+\ldots+a_nx^{n-1}}{1-x^n}\]
\noindent entsteht. Für $x=1$ ergibt sich »nach den bekannten Regeln« als Grenzwert
\[-\frac{a_2+2a_3+3a_4+\ldots+(n-1)a_n}{n},\]
\noindent was wegen $s_n=0$ mit dem arithmetischen Mittel der $n$ ersten Teilsummen übereinstimmt.

Wir bemerken noch, dass D. \textsc{Bernoulli} Reihen der hier betrachteten Art erhält, indem er in
\[\begin{gathered}
\sin x+\sin2x+\sin3x+\ldots,\\
\cos x+\cos2x+\cos3x+\ldots
\end{gathered}\]
\clearpage
\SourceLeaf{151}\ArithmeticHead{144}{L}{ANALYSIS.\quad NACHLASS.}
\noindent für $x$ einen aliquoten Teil von $\pi$ einsetzt. Man vgl. hierzu die Tagebuchnotiz Nr. 29. Ferner sei auf
die einschlägige neuere Literatur verwiesen\footnote{Vgl. G. \textsc{Frobenius}, \textsc{Crelles} Journal f. Mathematik \textbf{89} (1880), S. 262;
O. \textsc{Hölder}, Mathem. Annalen \textbf{20} (1882), S. 535 und zahlreiche daran anschließende Arbeiten.}.

Zu [4.] und [10.] vgl. man die Erläuterungen auf S. 18 dieses Bandes.

Die in [5.] betrachtete Umkehrung eines elliptischen Integrals kommt auch in der Notiz Nr. 32 des
\textit{Tagebuchs} vom 9. September 1796 vor und wird in der Tagebuchnotiz Nr. 33 vom 14. September verallgemeinert.
Hier wie auch in der Tagebuchnotiz Nr. 33 bedient sich \textsc{Gauss} einer eigentümlichen rekurrierenden
Bezeichnungsweise für die Glieder einer Reihe; es bedeutet nämlich $A$ das erste, $B$ das zweite, $C$ das dritte
Glied der betreffenden Reihe usw. Diese Bezeichnung wird von J. \textsc{Stirling}\GaussNewcommand{\thefootnote}{**)}\footnote{J. \textsc{Stirling},
\textit{Methodus Differentialis sive Tractatus de summatione et interpolatione serierum infinitarum}, Londini 1730, S. 3.}
benutzt, der sie auf \textsc{Newton} zurückführt\GaussNewcommand{\thefootnote}{***)}\footnote{A. a. O. S. 31.}.
Dass sich \textsc{Gauss} in der hier in Betracht kommenden Zeit mit \textsc{Stirling} beschäftigt hat, geht auch aus anderen Zeugnissen hervor, vgl. weiter unten.

Die in [6.] mit $\Phi$ bezeichnete Funktion nannte \textsc{Gauss} später den \textls[120]{lemniskatischen Sinus}; die hier
gegebene Reihenentwicklung findet sich mehrfach auch im »\textsc{Leiste}« (bei S. 20 nur bis $x^9$, bei S. 86 und
auf der Einbanddecke genau so wie hier, vgl. weiter unten) und auf dem in Werke III, S. 404--406 abgedruckten
Zettel \textit{Elegantiores integralis $\displaystyle\int\frac{dx}{\surd(1-x^4)}$ proprietates}\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{Siehe Werke III, S. 405, [4.]},
wo auch der Konvergenzbereich angegeben wird.

Die »Antwort« in [8.] lässt vermuten, dass \textsc{Gauss} durch geometrische Überlegungen veranlasst worden
ist, die in [4.] und [10.] betrachteten zahlentheoretischen Grenzwerte zu untersuchen.

Die in [9.] betrachteten Produkte weisen auf das Studium \textsc{Euler}scher Schriften hin. Das erste gehört
der Theorie der elliptischen Funktionen an, vgl. den in der zweiten Abteilung dieses Bandes abgedruckten
Aufsatz des Unterzeichneten »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie« und Werke III, S. 434, 440, 464.
Das zweite
\[1-x)(1-x^2)(1-x^{2^2})(1-x^{2^3})\ldots\]
\noindent findet sich bei \textsc{Euler} in der Abhandlung \textit{De partitione numerorum} Novi Comment. Acad. Petrop. \textbf{3} (1750/51)
1753, S. 125, abgedruckt Comment. arithmeticae I, 1849, S. 73 und L. \textsc{Euleri} Opera omnia, Ser. I, vol. 2,
S. 285.

Zu [11.] vgl. man die in Werke VIII, S. 30, 31 abgedruckte Notiz.
\par\noindent\hfill\textsc{Schlesinger}.\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{152}\NoSourceHead
\HistoricTitle{[ÄLTESTE UNTERSUCHUNGEN\\ ÜBER LEMNISKATISCHE FUNKTIONEN.]}
\SourceGroup{I}
\begin{center}\bfseries [REIHENENTWICKLUNGEN UND ADDITIONSTHEOREME.]\end{center}
\GaussNewcommand{\thefootnote}{*)}
\HistoricCitation{[Eintragungen im \textsc{Leiste}\footnotemark.]}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. die Fußnote auf S. 78.]}
\NumberedItem{1}
\noindent{\small [Einbanddecke]}
\[
\int\frac{dp}{\surd(1-p^4)}=\left[\frac{\pi}{4}\right]\frac{2}{\int\surd\sin x\,dx}=1{,}311031
\]
\noindent nach \textsc{Stirling}: \textit{De summatione et interpolatione serierum}
\GaussNewcommand{\thefootnote}{[**)]}\footnotemark
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textit{Methodus differentialis sive Tractatus de summatione et interpolatione serierum infinitarum}, von \textsc{Jacobo Stirling}, Londini 1730, S. 58.]}
\[\begin{gathered}1{,}31102877714605987\\[6pt]1{,}2453.\end{gathered}\]
\ClosingRule
\vfill\noindent X1.\hfill19\par
\clearpage
\SourceLeaf{153}\ArithmeticHead{146}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\noindent{\small [Einbanddecke]}
\[\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.65}
\begin{array}{rrrrrl}
1[\varphi]&-\dfrac1{10}[\varphi^5]&-\dfrac1{24}[\varphi^9]&-\dfrac5{208}[\varphi^{13}]&-\dfrac{35}{17.128}[\varphi^{17}]&\ldots\\
&&+\dfrac1{20}&+\dfrac7{120}&+\dfrac9{208}&\ldots\\
&&&-\dfrac7{200}&+\dfrac1{64}&\ldots\\
&&&&-\dfrac{57}{800}&\ldots\\
&&&&+\dfrac{57}{2000}&\ldots\\\hline
1[\varphi]&-\dfrac1{10}[\varphi^5]&+\dfrac1{120}[\varphi^9]&-\dfrac{11}{15600}[\varphi^{13}]&+\dfrac{211}{3536000}[\varphi^{17}]&\ldots
\end{array}\]
\[\begin{gathered}
\left[\frac1{10}=\right]\frac12\mathpunct{.}\frac15,\qquad
\left[\frac1{120}=\right]\frac38\mathpunct{.}\frac15\mathpunct{.}\frac19,\\[5pt]
\left[\frac{11}{15600}=\right]\frac{33}{80}\frac{1.1.1}{5.9.13},\qquad
\left[\frac{211}{3536000}=\right]\frac{211.9}{3200}\mathpunct{.}\frac{1.1.1.1}{5.9.13.17}.
\end{gathered}\]
\ClosingRule
\NumberedItem{3}
\noindent{\small [Schutzblatt]}
\[\begin{aligned}
\int\surd\sin x\,dx&=\tfrac23x^{\frac23}-\int dx(\surd x-\surd\sin x)\\
&=2\int\frac{pp\,dp}{\surd(1-p^4)}
\end{aligned}\]
\begin{flushright}
$\begin{array}{r}
0{,}7849171\\1363706\\1{,}6337417\\1794738\\1{,}5163437\\2928571\\\hline
4{,}543704
\end{array}\quad\begin{array}{l}\vphantom{0{,}7849171}\\\vphantom{1363706}\\\vphantom{1{,}6337417}\\\vphantom{1794738}\\\vphantom{1{,}5163437}\\\vphantom{2928571}\\\times\dfrac{\pi}{12}=1{,}189539\end{array}$
\end{flushright}
\[\text{\textsc{Fuss}}\quad1{,}198\pm=\frac{\pi}{\varpi}\]
\begin{center}\textsc{Euler} unter Anwendung meiner Reduktion $1{,}198122.$\end{center}
\ClosingRule
\clearpage
\SourceLeaf{154}\ArithmeticHead{147}{R}{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\LEMNISKATISCHE FUNKTIONEN.}}
\NumberedItem{4}
\noindent{\small [S. 16]}
\par\noindent\hspace*{\parindent}Bei der (elastischen) Lemniskatenkurve ist
\[\begin{array}{ll}s&\text{Sehne eines Bogens}\\c&\text{Sehne des Compl[ements] des B[ogens]}\end{array}\]
\[ss+cc+ccss=1\]
\noindent Sehne des dopp[elten Bogens]
\[\frac{2(s+s^3c}{1+s^4}=\frac{2sc}{1-sscc}=\frac{2sc}{ss+cc}\]
\noindent Kosehne des dopp[elten Bogens]
\[\frac{1-2ss-s^4}{1+2ss-s^4}=\frac{cc-ss}{1+ccss}=\frac{cc-ss}{2-ss-cc}\]
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{llll}
\text{Sehne der Summe}&\dfrac{s'c+sc'}{1-s'sc'c}&\text{d[er] Diff[erenz]}&\dfrac{s'c-sc'}{1+s'sc'c}\\
\text{Kosehne der Summe}&\dfrac{c'c-s's}{1+s'sc'c}&\text{d[er] Diff[erenz]}&\dfrac{c'c+s's}{1-s'sc'c}
\end{array}\]
\noindent{\small [S. 17--18 nach längerer Rechnung]}
\par\medskip\noindent[Sehne des doppelten Bogens]
\[sc\frac{2+2ss}{1+s^4}=sc\frac{2+2cc}{1+c^4}\]
\noindent[Kosehne des doppelten Bogens]
\[\frac{1-2ss-s^4}{1+2ss-s^4}=\frac{1-2cc-c^4}{1+2cc-c^4}\]
\noindent[Sehne des dreifachen Bogens]
\[s\frac{3-6s^4-s^8}{1+6s^4-3s^8}\]
\noindent[Kosehne des dreifachen Bogens]
\[c\frac{3-6c^4-c^8}{1+4cc-6c^4+4c^6+c^8}=c\frac{1+6s^4-3s^8}{1+4ss-6s^4+4s^6+s^8}.\]
\ClosingRule
\clearpage
\NumberedItem{5}
\noindent{\small [S. 20]}
\par\noindent\hspace*{\parindent}Teilt man also auch hier den ganzen Umfang in $360^0$ ein, so gilt
\[\setlength{\arraycolsep}{5pt}\GaussNewcommand{\arraystretch}{1.65}\begin{array}{crl}
\text{Sehne}&&\\\text{Bogen}&&\\
0&0&\\
30^0&&=\mathop{\surd}\nolimits\dfrac{1-\surd(\surd12-3)}{1+\surd(\surd12-3)}=\dfrac{1-\surd(\surd12-3)}{\surd(4-\surd12)}\\
45^0&0{,}6435943&=\surd(\surd2-1)\\
60^0&0{,}8253788&={}^4\!\surd(\surd12-3)=\surd(\surd\tfrac32-\surd\tfrac12){}^8\!\surd3\\
90^0&1&
\end{array}\]
\ClosingRule
\vfill\noindent\hfill19\textsuperscript{*}\par
\clearpage
\SourceLeaf{155}\ArithmeticHead{148}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{6}
\noindent{\small [S. 20--21]}
\[\begin{aligned}
d\sin&=\frac{2}{c+\frac1c}d\varphi=\frac{1+ss}{cs}d\varphi\\[5pt]
d\cos&=\frac{-2}{s+\frac1s}d\varphi\\[5pt]
\sin&=\varphi-\frac1{10}\varphi^5+\frac1{120}\varphi^9+\ldots\\
\cos&=1-\varphi\varphi+\tfrac12\varphi^4-\ldots
\end{aligned}\]
\[\begin{aligned}
\frac1{\sin}&=\frac1\varphi+\frac1{10}\varphi^3+\ldots\\
\frac1{\cos}&=1+\varphi\varphi+\frac12\varphi^4+\ldots
\end{aligned}\]
\[\varphi=s+\frac12\mathpunct{.}\frac15s^5+\frac12\mathpunct{.}\frac34\mathpunct{.}\frac19s^9+\frac{1.3.5}{2.4.6}\mathpunct{.}\frac1{13}s^{13}+\ldots\]
\noindent Bezeichnet man in Analogie zum Kreis
\[\frac sc\ldots t,\]
\noindent so ist
\[dt=\left(\frac12\left(1+\frac1{cc}\right)+\frac12\left(\frac1{cc}+\frac{ss}{cc}\right)\right)d\varphi.\]
\[s\,4=sc\frac{1+ss}{1+s^4}\frac{[4(1-5s^4-5s^8+s^{12})(1+s^4)]}{1+20s^4-26s^8-20s^{12}+s^{16}}.\]
\ClosingRule
\NumberedItem{7}
\noindent{\small S. 24]}
\par\noindent\hspace*{\parindent}Zu p. 16
\[\begin{aligned}
\varphi1&=\varphi\surd\tfrac12+\varphi\surd\tfrac13\\[4pt]
\varphi\surd\tfrac12-\varphi\surd\tfrac13&=\varphi\tfrac17\\[4pt]
\varphi\surd\tfrac12-\varphi\surd\tfrac13&=\varphi1-\varphi\surd\tfrac22\tfrac45\\[4pt]
\varphi1&=\varphi\surd\frac1m+\varphi\surd\frac{m-1}{m+1}\\[4pt]
\varphi\surd\frac1m-\varphi\surd\frac{m-1}{m+1}&=\varphi\frac{mm-2m-1}{mm+2m-1}.
\end{aligned}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{156}\ArithmeticHead{149}{R}{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\LEMNISKATISCHE FUNKTIONEN.}}
\NumberedItem{8}
\noindent{\small [S. 54]}
\par\noindent\hspace*{\parindent}Bestimmung der ersten beiden Koeffizienten des Ausdrucks
\[\frac1{\surd(1+\sin\varphi^2)}=a+b\cos2\varphi-c\cos4\varphi-d\cos6\varphi\ldots\]
\[\begin{aligned}
a={}&1-\frac12\mathpunct{.}\frac14\mathpunct{.}\frac21
+\frac12\mathpunct{.}\frac34\mathpunct{.}\frac1{16}\mathpunct{.}\frac{4.3}{1.2}\\
&\quad-\frac12\mathpunct{.}\frac34\mathpunct{.}\frac56\mathpunct{.}\frac1{64}\mathpunct{.}\frac{6.5.4}{1.2.3}+\ldots\\
={}&1-\frac{1.1}{2.2}+\frac{1.1.3.3}{2.2.4.4}-\ldots\\
={}&\int\frac{dx}{\surd(1-x^4)}(0\ldots1)\times\frac2\pi=\frac{2A}\pi=0{,}83462
\end{aligned}\]
\[\begin{aligned}
b&=\frac14-\frac14\mathpunct{.}\frac{3.3}{2.6}\mathpunct{.}\frac{5.5}{4.8}+\text{etc.}\\
&=2a-\frac2A.
\end{aligned}\]
\begin{center}\bfseries BEMERKUNGEN.\end{center}
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}Die Aufzeichnungen [I.] sind mit den Tagebuchnotizen Nr. 50 vom 7. und Nr. 51 vom 8. Januar 1797
in Beziehung zu setzen. Die Artikel [1.], [3.], [4.], [8.] weisen darauf hin, dass \textsc{Gauss} bei seinen Untersuchungen
vom Studium der \textsc{Euler}’schen Abhandlung \textit{De miris proprietatibus curvae elasticae}\footnote{Acta Acad. Petrop. 1782, II (1786), S. 34, Opera omnia, Ser. I, vol. 21, S. 91; die folgenden Zitate beziehen sich auf die Opera.}
ausgegangen ist. Die »rechtwinklige Elastika« wird durch die Gleichung
\begin{equation}y=\int_0^x\frac{x^2dx}{\sqrt{1-x^4}}\tag{1}\end{equation}
\noindent in rechtwinkligen Koordinaten gegeben; das Integral
\begin{equation}z=\int_0^x\frac{dx}{\sqrt{1-x^4}}\tag{2}\end{equation}
\noindent misst ihre Bogenlänge. \textsc{Jacob} und \textsc{Johann Bernoulli} hatten gezeigt\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Jac. Bernoulli}, Acta erudit. 1694, S. 276 und 336, Opera, Genevae 1744, S. 601 und 608; \textsc{Joh. Bernoulli}, Acta erudit. 1694, S. 394, Opera omnia, Lausannae 1742, I, S. 119.},
dass das Integral (2) auch die Bogenlänge der Lemniskate ausdrückt. \textsc{Gauss} hat in [4.] und ebenso in Nr. 51 des \textit{Tagebuchs}
das Integral (2) zunächst nach der Elastika benannt, dann aber das Wort \textit{elastica} durchgestrichen und \textit{lemniscata} darübergeschrieben.

Die Integrale in den artt. [1.] und [3.] sind zwischen den Grenzen 0 und 1 in Bezug auf $p$, zwischen
0 und $\frac\pi2$ in Bezug auf $x$ zu nehmen. Setzen wir (vgl. art. [8.] und Werke III, S. 150)
\clearpage
\SourceLeaf{157}\ArithmeticHead{150}{L}{ANALYSIS.\quad NACHLASS.}
\[\int_0^1\frac{dp}{\sqrt{1-p^4}}=A,\qquad\int_0^1\frac{p^2dp}{\sqrt{1-p^4}}=B,\]
\noindent so ist nach \textsc{Euler} (a. a. O. S. 106)
\begin{equation}AB=\frac\pi2.\tag{3}\end{equation}

Der in [1.] angegebene Wert $1{,}311031$ für $A$ steht bei \textsc{Euler}\GaussNewcommand{\thefootnote}{*)}\footnote{Vgl. die Angabe bei \textsc{Gauss}, Werke III, S. 412 (aus Scheda Aa, S. 3).}
a. a. O. S. 104, der in [3.] bei der Berechnung von $2B$ benutzte Wert $B=0{,}599061$ ebenda S. 99.
Wie der von \textsc{Gauss} in [1.] angegebene \textsc{Stirling}’sche Wert zeigt, ist der \textsc{Euler}’sche Wert von $A$ zu klein,
entsprechend ist der \textsc{Euler}’sche Wert von $B$ zu groß\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Stirling} gibt a. a. O. S. 57 $B=0{,}59907011\ 736779611$ an; vgl. \textsc{Gauss}, Werke III, S. 150.}.
Das in [3.] bei dem \textsc{Fuss}’schen Wert $1{,}198\pm$ stehende »$=\frac\pi\varpi$« hat \textsc{Gauss} ersichtlich
erst später (in anderer Schrift und mit anderer Tinte) hinzugeschrieben; er hat die Bezeichnung
\[\varpi=2\int_0^1\frac{dp}{\sqrt{1-p^4}}\]
\noindent erst später (siehe Werke III, S. 404\GaussNewcommand{\thefootnote}{***)}\footnote{Abdruck eines Zettels (Fh, Kapsel 50), den \textsc{Schering} (Werke III, S. 493) für die älteste Aufzeichnung zur Lehre von den lemniskatischen Funktionen gehalten hat. \textsc{Schering} scheint also weder die \textit{Exercitat. mathem.} noch den \textsc{Leiste} gekannt zu haben. Letzteres geht auch aus der Bemerkung \textsc{Scherings} (Werke III, S. 496, Zeile 19--21) hervor; vgl. die weiter unten im Abschnitt [III.] abgedruckten Aufzeichnungen aus \textsc{Leiste}.}) eingeführt.
Wir machen schon hier auf die große Bedeutung aufmerksam, die dieser Zahl $\frac\pi\varpi$ in der Entwicklung von \textsc{Gauss}’ einschlägigen Arbeiten zukommt.
Die Zahl $1{,}2453$ hat \textsc{Gauss} bei [1.] ersichtlich ebenfalls später hingeschrieben; wir werden ihre Bedeutung im Abschnitt [II.] kennenlernen.

Die im art. [2.] auftretende Reihe haben wir auch im art. [6] der \textit{Exercitat. mathem.} (S. 141 dieses Bandes)
für die Umkehrfunktion des Integrals (2) gefunden; sie wird hier direkt aus der Reihe
\[x+\frac1{10}x^5+\frac1{24}x^9+\frac5{208}x^{13}+\ldots\]
\noindent für das Integral (2), die z. B. auch in [6.] auftritt, hergeleitet. Zu den Additions- und Multiplikationsformeln
in [4.], zur Formel für $s\,4$, d. h. für den lemniskatischen Sinus des vierfachen Bogens am Ende von [6.]
sowie zu den Reihenentwicklungen in [6.] vgl. man die Werke III, S. 404, 405, 406 abgedruckten Aufzeichnungen\GaussNewcommand{\thefootnote}{$\dagger$)}\footnote{Werke III, S. 405, art. [3.]: In der Formel für $\cos\operatorname{lemn}2\varphi$ muss der Nenner $1+2ss-s^4$ statt $1+2ss+s^4$ lauten; vgl. oben die Formel für die »Cosehne des doppelten Bogens«.}.

In Bezug auf die Bezeichnungen sei Folgendes bemerkt. »Sehne eines Bogens« bezeichnet die Umkehrfunktion
des Integrals (2), in dem $z$ die Bogenlänge und $x$ den vom Doppelpunkt ausgehenden Fahrstrahl — also eben die Sehne —
für die Lemniskate darstellen. Die Bezeichnung $s$ hat \textsc{Gauss} dann im art. [6.] in sin geändert; später schreibt er dafür
sl oder sin lemn. Die »Sehne des Komplements« ist (vgl. Werke III, S. 404) die zu
\clearpage
\SourceLeaf{158}\ArithmeticHead{151}{R}{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\LEMNISKATISCHE FUNKTIONEN.}}
\[\int_0^1\frac{dx}{\sqrt{1-x^4}}-\int_0^x\frac{dx}{\sqrt{1-x^4}}\]
\noindent gehörige Sehne; sie wird mit $c$, cos, später mit cl oder cos lemn. bezeichnet.

Die Formeln für »Sehne der Summe und Differenz« in [4.] stehen bei \textsc{Euler} a. a. O. S. 111. In [7.] ist
$\varphi$ das Integral (2); in der letzten Gleichung dieses Artikels muss die rechte Seite lauten
\[\varphi\frac{-mm+2m+1}{mm+2m-1}.\]

Entwicklungen nach den Kosinus der Vielfachen des Winkels $\varphi$ für Ausdrücke von der Form
$(1-2z\cos\varphi+z^2)^\nu$ oder $(1-\alpha\cos\varphi)^\nu$ sind zuerst von \textsc{Euler}\GaussNewcommand{\thefootnote}{*)}\footnote{\textit{Pièce qui a remporté le prix de l’Académie des Sciences en 1748 sur les inégalités du mouvement de Saturne et de Jupiter} (Paris, 1749).}
in der Störungstheorie angewandt worden. \textsc{Gauss} hat sie aus dem art. 279 des I. Bandes der
\textit{Institutiones calculi integralis}\GaussNewcommand{\thefootnote}{**)}\footnote{L. \textsc{Euleri} Opera omnia, Series I, vol. 11, S. 165 ff.} sicher gekannt.
Die Reihenentwicklungen für die Koeffizienten $a$ und $b$ in [8.] ergeben sich unmittelbar mit dem an der genannten Stelle dargelegten Verfahren von \textsc{Euler};
die Integraldarstellung von $a$ und $b$ dürfte \textsc{Gauss} erhalten haben, indem er die gefundenen Reihen mit denjenigen verglich, die \textsc{Euler} in der Abhandlung
über die Elastika für die Integrale $A$ und $B$ gegeben hat\GaussNewcommand{\thefootnote}{***)}\footnote{L. \textsc{Euleri} Opera omnia, Series I, vol. 21, S. 98; bei \textsc{Euler} gilt: $A=c$, $B=a$.};
auch der numerische Wert, den \textsc{Gauss} für $\frac{2A}\pi$ gibt, findet sich in dieser Abhandlung \textsc{Eulers} (a. a. O. S. 104).
Dass \textsc{Gauss} schon zu jener Zeit das \textsc{d’Alembert}’sche Verfahren der gliedweisen Integration zwischen den Grenzen 0 und $2\pi$ angewandt haben sollte,
um die Integraldarstellung der Koeffizienten zu finden, scheint wenig wahrscheinlich. Vgl. auch die Auszüge aus der Scheda Ac weiter unten
(\textit{Zur Theorie des arithmetisch-geometr. Mittels}, Abschnitt [IV.], art. [2.]) und Werke III, S. 128.

Als Abfassungszeit der artt. [1.]—[7.] können die ersten Januartage 1797 angesetzt werden; [8.] dürfte wohl etwas später,
aber jedenfalls vor dem 19. März desselben Jahres (vgl. die Bemerkungen zu [II.]) zu datieren sein.
\par\noindent\hfill\textsc{Schlesinger}.\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{159}\NoSourceHead
\SourceGroup{II}
\begin{center}\bfseries [DOPPELTE PERIODIZITÄT, PRODUKTDARSTELLUNG UND REIHEN-\\ENTWICKLUNGEN VON ZÄHLER UND NENNER.]\end{center}
\HistoricCitation{[Eintragungen im \textsc{Leiste}.]}
\NumberedItem{1}
\noindent{\small [S. 39]}
\[\int\frac{dx}{\surd(1-x^3)}\]
{\small\[
\frac{x\left(1-\frac{x^6}{729u^6}\right)\left(1-\frac{x^6}{729.2^6.u^6}\right)\left(1-\frac{x^6}{729.3^6.u^6}\right)\ldots}
{\left(1-\frac{x^3}{2^3.u^3}\right)\left(1-\frac{x^3}{5^3.u^3}\right)\left(1-\frac{x^3}{8^3.u^3}\right)\ldots\left(1+\frac{x^3}{u^3}\right)\left(1+\frac{x^3}{4^3.u^3}\right)\ldots}
\]}
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{rl}
1+\dfrac1{4^3}+\dfrac1{7^3}+\dfrac1{10^3}+\ldots={}&1{,}01\\
\dfrac1{2^3}+\dfrac1{5^3}+\dfrac1{8^3}+\dfrac1{11^3}+\ldots={}&0{,}13\\\cline{2-2}
&0{,}8
\end{array}\]
\[\frac{1{,}766^3}{6}=0{,}9\]
\[{}^3\!\surd(1-x^3)=
\frac{\left(1-\frac{x^3}{u^3}\right)\left(1-\frac1{4^3}\frac{x^3}{u^3}\right)\ldots\left(1+\frac1{2^3}\frac{x^3}{u^3}\right)\ldots}
{\left(1-\frac1{2^3}\frac{x^3}{u^3}\right)\ldots\left(1+\frac{x^3}{u^3}\right)\ldots}.
\]
\clearpage
\SourceLeaf{160}\fancyhead{}\fancyhead[R]{\small153}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad II.}}
\NumberedItem{2}
\noindent{\small [S. 62]}
\par\indent Sehne v[on] \(x=\)
\[x\left(1+\frac{x^4}{\Pi^4}\right)\left(1+\frac{x^4}{16\Pi^4}\right)\left(1+\frac{x^4}{81\Pi^4}\right)\ldots\]
\[\left(1-\frac{x^4}{\Pi^4}\right)\left(1-\frac{x^4}{16\Pi^4}\right)\ldots\]
{\small\[\times\text{Prod. ex}\left(1-\frac{2(m^4-6m^2n^2+n^4)}{(mm+nn)^4}\left(\frac{x}{\Pi}\right)^4+\frac1{(mm+nn)^4}\frac{x^8}{\Pi^8}\right)\]}
\begin{center}wobei für \(m,n\) alle ungleichen ganzen Zahlen genommen werden\end{center}
\[{}:\left(1+\frac{4x^4}{\Pi^4}\right)\left(1+\frac{4x^4}{81\Pi^4}\right)\left(1+\frac{4x^4}{625\Pi^4}\right)\ldots\]
{\small\[\times\text{Pr. ex}\left(1-\frac{2(m^4-6m^2n^2+n^4)}{(mm+nn)^4}\left(\frac{2x}{\Pi}\right)^4+\frac1{(mm+nn)^4}\left(\frac{2x}{\Pi}\right)^8\right)\]}
\begin{center}wobei für \(m,n\) alle ungleichen ungeraden Zahlen genommen werden\end{center}
\NumberedItem{3}
\noindent{\small [S. 63--64]}
\GaussNewcommand{\thefootnote}{*)}
\[\sin x=x\frac{1-\frac1{60}x^4-\frac1{10080}x^8+\frac1{10080.11700}x^{12}\ldots}
{1+\frac1{12}x^4-\frac1{10080}x^8+\frac1{1296000}x^{12}\ldots}\left[=\frac{Mx}{Nx}\text{\footnotemark}\right]\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Koeffizienten von \(x^{12}\) sind unrichtig, sie müssten lauten \(\dfrac{23}{259459200}\) im Zähler und \(\dfrac{17}{19958400}\) im Nenner.]}
\noindent Setzt man den Zähler \(=y\), so ist
\[x=y+\frac1{60}y^5-\frac{13}{10080}y^9+\ldots\]
\noindent Rechnung nach dieser Formel für \(22^0\frac12\)
\[1{,}311028777=\Pi\left[=\int_0^1\frac{dp}{\surd(1-p^4)}\right]\]
\vfill\noindent X1.\hfill20\par
\clearpage
\SourceLeaf{161}\ArithmeticHead{154}{L}{ANALYSIS.\quad NACHLASS.}
\noindent\begin{minipage}[t]{.30\linewidth}
\[\GaussNewcommand{\arraystretch}{1.9}\begin{array}{lr}
\Pi^4&2{,}954160\\\Pi^5&3{,}873119\\\Pi^8&8{,}72\\\Pi^9&11{,}43
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.65\linewidth}
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}311028&[=\Pi]\\
-&64552&\left[=\frac1{60}\Pi^5\right]\\
-&1134&\left[=\frac1{10080}\Pi^9\right]\\\cline{1-2}
&1{,}245342&[=M\Pi]
\end{array}\]
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rl}
1{,}2461884376&\left[=1+\frac{\Pi^4}{12}\right]\\
8658392&\left[=\frac1{10080}\Pi^8\right]\\\cline{1-1}
1{,}2453225984&\\
21961&{}^{[*)]}\\\cline{1-1}
1{,}24534456&[=N\Pi]
\end{array}\]
\end{minipage}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Zahl ist unrichtig, weil der Koeffizient von \(x^{12}\) in der Formel für \(\sin x\) fehlerhaft ist.]}
\NumberedItem{4}
\noindent{\small [S. 86]}
\[1[\varphi]-\frac1{10}[\varphi^5]+\frac1{120}[\varphi^9]-\frac{11}{15600}[\varphi^{13}]+\frac{211}{3536000}[\varphi^{17}]-\text{etc.}\]
\[\begin{aligned}
\sin(t+u\surd-1)&=\frac{\sin t\cos u\surd-1+\sin u\surd-1.\cos t}{1-\sin u\surd-1.\cos u\surd-1.\cos t\sin t}\\[6pt]
&=\frac{\sin t+\cos t\sin u\cos u.\surd-1}{\cos u-\cos t\sin u\sin t.\surd-1}.
\end{aligned}\]
\NumberedItem{5}
\noindent{\small [S. 88]}
\[\begin{gathered}
0;\qquad\pm\Pi;\qquad2\Pi;\qquad3\Pi;\qquad4\Pi\quad\text{etc.}\\
0\pm\Pi\surd-1;\qquad\pm\Pi\pm\Pi\surd-1\quad\text{etc.}\\
0\pm2\Pi\surd-1;\qquad\pm\Pi\pm2\Pi\surd-1\quad\text{etc. etc.}
\end{gathered}\]
\[\left(1-\frac{x^4}{\Pi^4}\right)\left(1-\frac{x^4}{16\Pi^4}\right)\left(1-\frac{x^4}{81\Pi^4}\right)\ldots\]
\clearpage
\SourceLeaf{162}\fancyhead{}\fancyhead[R]{\small155}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad II.}}
\[\begin{array}{r|rcr|l}
&0&&0&\\\Pi\pm&1&\pm&1&\surd-1\\&2&&2&\\&3&&3&\\&4&&4&\\&5&&5&
\end{array}\]
\[\Sigma\frac1{\rho^4}=2\left(\frac11+\frac1{16}+\frac1{81}+\text{etc.}\right)\]
\[\Sigma\frac{m^4-6m^2n^2+n^4}{(mm+nn)^4}.\]
\NumberedItem{6}
\noindent{\small [S. 89]}
\[\begin{aligned}
\cos(t+u\surd-1)&=\frac{\frac{\cos t}{\cos u}-\sin t\sin u\surd-1}{1+\frac{\cos t}{\cos u}\sin t\sin u\surd-1}\\[6pt]
&=\frac{\cos t-\sin t\cos u\sin u\surd-1}{\cos u-\sin u\cos t\sin t\surd-1}.
\end{aligned}\]
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{c|c@{\quad}l}
\text{Also der }\cos=0\text{ für}&=\infty\text{ für}&\\
t=(2k+1)R&u=(2k+1)R&\\u=2kR&t=2kR&,[R=90^0=\Pi].
\end{array}\]
\[\begin{aligned}
\cos u={}&\frac{\left(1-\frac{4xx}{\Pi\Pi}\right)\left(1-\frac{4xx}{9\Pi\Pi}\right)\left(1-\frac{4xx}{25\Pi\Pi}\right)\ldots}
{\left(1+\frac{4xx}{\Pi\Pi}\right)\left(1+\frac{4xx}{9\Pi\Pi}\right)\left(1+\frac{4xx}{25\Pi\Pi}\right)\ldots}\\[9pt]
&\times\left(\frac{1-\frac{2(mm-nn)}{(mm+nn)^2}\frac{xx}{\Pi\Pi}+\frac{x^4}{(mm+nn)^2\Pi^4}}
{1+\frac{2(mm+nn)}{(mm+nn)^2}\frac{xx}{\Pi\Pi}+\frac{x^4}{(mm+nn)^2\Pi^4}}\right)
\end{aligned}\]
\begin{center}Setzt man für\end{center}
\[\left\{\begin{array}{c}m\\n\end{array}\right\}\text{ alle }
\left\{\begin{array}{l}\text{ungerade}\\\text{gerade}\end{array}\text{n Werte}\right\}\]
\[1-xx+\tfrac12x^4-\tfrac3{10}x^6\ldots\quad[=\cos\text{ lemn }x]\]
\vfill\hfill\(20^*\)\par
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{163}\ArithmeticHead{156}{L}{ANALYSIS.\quad NACHLASS.}
\[\frac{16}{\Pi^4}(1{,}014678)+\Sigma\frac{m^4-6m^2n^2+n^4}{(mm+nn)^4}\]
\[\frac{1-\frac12xx-\frac1{24}x^4-\frac1{240}x^6\ldots}{1+\frac12xx-\frac1{24}x^4+\frac1{240}x^6\ldots}
\left[=\cos\text{ lemn }x=\frac{\mu x}{\nu x}\right].\]
\NumberedItem{7}
\noindent{\small [S. 66]}
\par\indent\textls[120]{Zähler} bei \(\sin90^0\)\quad
\(\left[90^0\text{ heisst }\dfrac{360^0}{4},\text{ also }=\int_0^1\dfrac{dp}{\surd(1-p^4)}=\Pi\right]\)
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}31102878&[=\Pi]\\
-&6455202&\left[=\frac1{60}\Pi^5\right]\\
-&113514&\left[=\frac1{10080}\Pi^9\right]\\\cline{1-2}
&1{,}24534162&\\
+&300&\\\cline{1-2}
&1{,}24534462&[=M\Pi]
\end{array}\]
\noindent\textls[120]{Nenner}
\[\GaussNewcommand{\arraystretch}{1.65}\begin{array}{rrl}
&1{,}2461884&\left[=1+\frac{\Pi^4}{12}\right]\\
-&86583&\left[=\frac1{10080}\Pi^8\right]\\\cline{1-2}
&1{,}24532257&\\
+&2196&\\\cline{1-2}
&1{,}24534453&[=N\Pi]
\end{array}\]
\[\begin{array}{cccl}
\left(N\dfrac{1[\varphi]}{1+\surd-1}\right)^2&-&\left(M\dfrac{1[\varphi]}{1+\surd-1}\right)^2&=\mu[\varphi]\\
&+&&=\nu[\varphi]{}^{[*)]}
\end{array}\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift werden hier die Buchstaben \(m,n\) benutzt; wir haben in Übereinstimmung mit art. [9.] die Zeichen \(\mu,\nu\) gesetzt.]}
\[\left(N\frac{1[\varphi]}{1+\surd-1}\right)^4-\left(M\frac{1[\varphi]}{1+\surd-1}\right)^4=N(1+\surd-1)[\varphi].\]
\clearpage
\SourceLeaf{164}\fancyhead{}\fancyhead[R]{\small157}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad II.}}
\noindent Hieraus
\[N^4+M^4=N2[\varphi].\]
\NumberedItem{8}
\noindent{\small S. 67]}
\par\indent Es sei \(1{,}24\ldots=a[=M\Pi=N\Pi]\)
\[\GaussNewcommand{\arraystretch}{1.3}\begin{gathered}
N\varpi=2a^4{}^{[*)]}\\
N2\varpi=(2a^4)^4\\
N4\varpi=(2a^4)^{16}\\
N8\varpi=(2a^4)^{64}\\
\text{etc.}\\
N\lambda\varpi=(2a^4)^{\lambda\lambda}\\[6pt]
M2[\varphi]=2MN\surd(N^4-M^4)
\end{gathered}\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht in den folgenden Formeln statt \(\varpi\) das gewöhnliche \(\Pi\), sodass also dieser Buchstabe hier das Doppelte der Größe bedeuten würde, die er oben art. [3.], S. 64 des \textsc{Leiste}, bezeichnet; es wurde darum hier die später von \textsc{Gauss} ständig benutzte Bezeichnung
\[\varpi=2\int_0^1\frac{dp}{\sqrt{1-p^4}}\]
angewendet.]}
\noindent{\small [S. 70]}
\[\GaussNewcommand{\arraystretch}{1.7}\begin{array}{rl}
[\nu^2=]MM+NN={}&1+1[\varphi^2]+\frac16[\varphi^4]-\frac1{30}[\varphi^6]+\frac{17}{2520}[\varphi^8]\ldots\\\hline
\nu={}&1+\frac12[\varphi^2]-\frac1{24}[\varphi^4]+\frac1{240}[\varphi^6]+\frac{17}{40320}[\varphi^8]\ldots
\end{array}\]
\[\begin{gathered}
N2[\varphi]=M^4+N^4\\
M2[\varphi]=2MN\mu\nu\\[5pt]
\mu\nu=N(1+\surd-1)[\varphi]\\[5pt]
\mu\mu=\frac{NN-MM}{NN+MM}\nu\nu
\end{gathered}\]
\[\begin{aligned}
\mu2[\varphi].\nu2[\varphi]&=M(1+\surd-1)[\varphi]^4+N(1+\surd-1)[\varphi]^4\\
&[=N2(1+\surd-1)\varphi].
\end{aligned}\]
\clearpage
\SourceLeaf{165}\ArithmeticHead{158}{L}{ANALYSIS.\quad NACHLASS.}
\noindent{\small [S. 71]}
\[\begin{aligned}
N4[\varphi]={}&M^{16}+4M^{12}N^4+6M^8N^8+4M^4N^{12}+N^{16}\\
&+16(N^8\nu^8-N^8\nu^6\mu^2-\nu^8N^6M^2).
\end{aligned}\]
\NumberedItem{9}
\noindent{\small [S. 71]}
\par\indent Bei \(45^0\left[=\frac{\varpi}{4}\right]\)\par
\noindent\begin{minipage}[t]{.52\linewidth}
\begin{center}Zähler des Sinus\end{center}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rrl}
&0{,}65551439&\left[=\frac{\varpi}{4}\right]\\
-&201725&\\-&221&\\\cline{1-2}
&0{,}65349493&\left[=M\frac{\varpi}{4}\right]
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.43\linewidth}
\begin{center}Nenner des Sinus\end{center}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rrl}
&1{,}01538678&\\-&338&\\\cline{1-2}
&1{,}01538340&\left[=N\frac{\varpi}{4}\right]
\end{array}\]
\end{minipage}
{\small\[\begin{array}{rl@{\qquad}rl}
\left[\log_{10}M\frac{\varpi}{4}=\right]&9{,}8152422&0{,}0066301&\left[=\log_{10}N\frac{\varpi}{4}\right]\\[10pt]
\left[4\log_{10}M\frac{\varpi}{4}=\right]&2609688&0{,}0265204&\left[=4\log_{10}N\frac{\varpi}{4}\right]
\end{array}\]}
\[\GaussNewcommand{\arraystretch}{1.6}\begin{array}{rl}
\left[\left(M\frac{\varpi}{4}\right)^4=0{,}\right]&18237647\\
\left[\left(N\frac{\varpi}{4}\right)^4=\right]&1{,}06291846\\\cline{2-2}
\left[M\frac{\varpi}{2}=\right]&1{,}24534493,
\end{array}\]
\noindent was somit die \textls[120]{erste} Rechnung oben [siehe art. 3] bestätigt.
\[\Pi=1{,}245344\left[=M\frac{\varpi}{2}=N\frac{\varpi}{2}=a,\text{ siehe art. 8}\right]\]
\[\begin{array}{rl@{\qquad}rl}
l\Pi&0{,}0952896&&\\[8pt]
[4\log_{10}\Pi=]&0{,}3811584&2{,}40524&[=\Pi^4]\\[8pt]
&&4{,}81048&=N\varpi\ [=2\Pi^4]
\end{array}\]
\[\log\text{ hyp. dieser Zahl }=1{,}5708=\tfrac12\pi\text{ Circuli?}\]
\clearpage
\SourceLeaf{166}\fancyhead{}\fancyhead[R]{\small159}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad II.}}
\NumberedItem{10}
\noindent{\small [S. 72--73]}
{\small\[\GaussNewcommand{\arraystretch}{1.75}\begin{array}{rrrrl}
\log\text{ des Nenn[ers]}={}&\frac1{12}x^4&-\frac1{10080}x^8&+\frac{17}{19958400}x^{12}&\ldots\\
&&-\frac1{288}x^8&+\frac1{120960}[x^{12}]&\ldots\\
&&&+\frac1{5184}[x^{12}]&\ldots\\\cline{2-5}
[\log N=]&\frac1{12}x^4&-\frac1{280}x^8&+\frac1{4950}x^{12}&-\frac1{78000}x^{16}\ldots
\end{array}\]}
\[\log\text{ Numeratoris}=\log x-\frac1{60}x^4-\frac1{4200}x^8-\frac1{321750}x^{12}-\frac1{19890000}x^{16}\ldots\]
\[d\log\sin=\frac{\surd(1-\sin^4)}{\sin}\,d\text{ arc}\]
\[s=\frac{\varphi}{1+\frac1{10}s^4\ldots}\]
\[s=\varphi-\left(\frac1{10}s^5+\frac1{24}s^9\ldots\right)\]
\[ls=l\varphi-\frac1{10}[\varphi^4]+\frac1{300}[\varphi^8]-\frac1{4875}[\varphi^{12}]\ldots\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{167}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[TEILUNG DER LEMNISKATE.]}
\HistoricCitation{[Eintragungen im \textsc{Leiste}.]}
\NumberedItem{1}
\noindent{\small [S. 69]}
\par\indent Die Teilung der Lemniskate in sieben Teile ergibt die Gleichung:
\[16(1-x^4)\left(\begin{array}{rrrrr}1&-5&-5&+1&\\\hline1&+20&-26&+20&+1\end{array}\right)^2
=\left(\begin{array}{rrrrr}3&\ast&-6&\ast&-1\\\hline1&\ast&+6&\ast&-3\end{array}\right)^2.\]
\NumberedItem{2}
\noindent{\small [S. 87]}
\par\indent Sei \(\sin\tfrac15kR=(k)\), so erhält man als Wurzeln der Gleichung \((0),\ \pm(4),\ \pm(2),\)
\par\medskip
\noindent\begin{minipage}{.55\linewidth}
\[\begin{gathered}
\frac{(0)+(5)(4)(1)\surd-1}{(1)-(0)(5)\ldots}\\[9pt]
\frac{(4)+(1)(4)(1)\surd-1}{(1)-(4)(4)(1)\surd-1}\\[9pt]
\frac{(2)-(3)(4)(1)\surd-1}{(1)+(2)(3)(4)\surd-1}
\end{gathered}\]
\end{minipage}\hfill\begin{minipage}{.4\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.65pt]
\draw (0,0) .. controls (-.7,.6) and (-1.45,.9) .. (-1.8,.35)
 .. controls (-2.3,-.45) and (-.9,-.8) .. (0,0)
 .. controls (.75,.6) and (1.6,.85) .. (1.85,.25)
 .. controls (2.15,-.5) and (.9,-.9) .. (0,0);
\draw (-1.03,.40)--(-.92,.69);
\draw (-1.56,-.62)--(-1.40,-.33);
\draw (1.39,.34)--(1.50,.63);
\draw (.88,-.66)--(1.02,-.37);
\end{tikzpicture}
\end{minipage}
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{lc|}
\pm1,\ \surd-1\left[\begin{array}{c}\frac{(0)}{(2)}\\(4)\end{array}\right|&
\dfrac{(4)}{(1)}.\dfrac{1+(1)(1)\surd-1}{1-(4)(4)\surd-1}\\[6pt]
&\dfrac{(2)}{(3)}\ \dfrac{1+(3)(3)\surd-1}{1-(2)(2)\surd-1}
\end{array}\]
\clearpage
\SourceLeaf{168}\fancyhead{}\fancyhead[R]{\small161}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad III.}}
\NumberedItem{3}
\noindent{\small [S. 90--91]}
\par\medskip
\begingroup\small\setlength{\arraycolsep}{3pt}
\noindent\begin{minipage}[b]{.38\linewidth}
\[\GaussNewcommand{\arraystretch}{1.8}\begin{array}{rrl}
1&1{,}31102877&\left[=\frac{\varpi}{2}\right]\\
2&1{,}71879545&\\4&2{,}95416&\\5&3{,}87311&\\6&5{,}07777&\\8&8{,}72765&\\9&11{,}44320&\\10&15{,}00&
\end{array}\]
\end{minipage}\hfill\begin{minipage}[b]{.58\linewidth}
\[\GaussNewcommand{\arraystretch}{1.5}\begin{array}{rrl}
\multicolumn{3}{l}{[\cos18^0]}\\
&0{,}965425785&[=\mu18^0]\\
&1{,}034180311&[=\nu18^0]\\[5pt]
\multicolumn{3}{l}{\sin36^0}\\
&0{,}524411511&\left[=\frac{\varpi}{5}\right]\\
-&661011&\\-&292&\\\cline{1-2}
&0{,}523750208&[=M36^0]\\
&1{,}006302208&\left[=1+\frac1{12}\left(\frac{\varpi}{5}\right)^4\right]\\
-&567&\\\cline{1-2}
&[1{,}006301641&=N36^0]
\end{array}\]
\end{minipage}
\endgroup
\[\begin{aligned}
[\sin]\,36^0&=\\[-2pt]
&\frac{0{,}523750208}{1{,}006301641}=0{,}5204703904.\\[12pt]
[\sin]\,72^0&=\cos18^0\\[-2pt]
&\frac{0{,}965425785}{1{,}034180311}=0{,}9335177577.
\end{aligned}\]
\NumberedItem{4}
\noindent{\small [S. 102]}
\par\indent Die Teilung der Lemniskate in 5 Teile führt auf diese Gleichung
\[\frac{9-36x^4+30x^8+12x^{12}+x^{16}}{1+12x^4+30x^8-36x^{12}+9x^{16}}=\frac{4(1-x^4)}{1+2x^4+x^8}\]
\[\left.\GaussNewcommand{\arraystretch}{1.35}\begin{array}{rrrrrrr}
9&-36&+30&+12&+1&&\\
&+18&-72&+60&+24&+2&\\
&&+9&-36&+30&+12&+1\\
-4&-48&-120&+144&-36&&\\
&+4&+48&+120&-144&+36&\\\hline
5&-62&-105&+300&-125&+50&+1
\end{array}\right\}=0.\]
\par\noindent{\small X1.}\hfill{\small21}
\clearpage
\SourceLeaf{169}\ArithmeticHead{162}{L}{ANALYSIS.\quad NACHLASS.}
\noindent[Wurzeln dieser Gleichung vom 24. Grad sind \(\sin\text{ lemn }\frac{k\varpi}{5}\) für \(k=1,2,3,4\), die übrigen sind imaginär, also:]
\begin{center}\textit{Bestimmung der imaginären Wurzeln.}\end{center}
\[\frac{\square}{\square}=\frac{4(1-x^4)}{\square},\]
\noindent[setzt man \(x^4=y\), so ist]
\[(3-6y-yy)(1+y)=2(1+6y-3yy)\surd(1-y)\]
\[\begin{gathered}
S=\surd720-26\ [=12\surd5-26]\\[5pt]
\left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4+\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4\right]
\end{gathered}\]
{\small\[\begin{array}{rl}
349-156\surd5&\\
-9+\phantom{15}4\surd5&\\\cline{1-1}
340-152\surd5&\left[=\frac12\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4-\frac12\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]^2.
\end{array}\]}
\noindent Zwei Wurzeln obiger Gleichung sind
\[\begin{aligned}
&+0{,}0733810047\ \left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]\\
&+0{,}7594355\ \left[=\left(\sin\text{ lemn }\frac{4\varpi}{5}\right)^4\right].
\end{aligned}\]
\NumberedItem{5}
\noindent{\small [S. 100--101]}
\par\indent Auflösung der Gleichung
\[5-62x-105xx+300x^3-125x^4+50x^5+x^6\ [=0^{*)}]\]
\noindent[Es folgt eine Zahlenrechnung, anscheinend nach der Regel des falschen Ansatzes].
\par\indent Also eine Wurzel
\[=0{,}07338100477\ \left[=\left(\sin\text{ lemn }\frac{2\varpi}{5}\right)^4\right]\]
\noindent und folglich
\[\sin36^0=0{,}52047024\ [={}^4\!\surd0{,}073381].\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Das \(x\) in dieser Gleichung ist die vierte Potenz der im art. [4.] ebenso bezeichneten Unbekannten; die Gleichung hat also die Wurzeln \(\left(\sin\text{ lemn }\frac{k\varpi}{5}\right)^4\) für \(k=1,2,3,4\).]}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{170}\fancyhead{}\fancyhead[R]{\small163}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad III.}}
Hieraus aber folgt eine zweite Wurzel
\[=16\frac{(1-t)^2t}{(1+t)^2}\]
{\small\[\GaussNewcommand{\arraystretch}{1.4}\begin{array}{rrl}
l16={}&1{,}2041200&\\
lt={}&0{,}8655836-2&\begin{aligned}&[=\log_{10}0{,}073381\ldots\\&=\log_{10}(\sin\text{ lemn }36^0)^4]\end{aligned}\\
l(1-t)^2={}&0{,}9338025-1&\\
-l(1+t)^2={}&0{,}8769844-1&\\\cline{2-2}
&0{,}8804905-1&\begin{aligned}&[=\log_{10}]\ 0{,}7594348\\&[=\log_{10}(\sin\text{ lemn }72^0)^4].\end{aligned}
\end{array}\]}
\noindent Also
\[l\sin72^0=0{,}9701226\]
\noindent und
\[\sin72^0=0{,}9335179.\]
\NumberedItem{6}
\HistoricCitation{[Ein Zettel Fh Nr. 1, Kapsel 50.]}
\HistoricTitle{Zur Lemniskate gehörende Rechnungen.}
{\small\[\begin{gathered}
(\sin0{,}4)^4+(\sin0{,}8)^4=12\surd5-26\ [^{*)}]\\
=2(0{,}4164078649\quad9873817845\quad5042012387\quad65741)
\end{gathered}\]}
{\small\[\begin{gathered}
\bigl(\tfrac12(\sin0{,}8)^4-\tfrac12(\sin0{,}4)^4\bigr)^2=340-152\surd5\\
=0{,}1176674200\quad3196614580\quad5602352846\quad01228.
\end{gathered}\]}
\noindent Daraus die Wurzel
\[\begin{array}{rrrr}
0{,}3430268503&0761971797&7310507555&85731\\
&&-0463415326&98758\\\cline{3-4}
&&6847092228&86973
\end{array}\]
\noindent Also
\[(\sin0{,}4)^4=0{,}0733810146\quad9111846047\quad7731504831\quad80010\]
\noindent Daraus die Wurzel
\[(\sin0{,}4)^2=0{,}2708893033\quad8999814497\quad30710\]
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\(\sin0{,}4\) und \(\sin0{,}8\) bedeuten \(\sin\frac{4\varpi}{10}\) und \(\sin\frac{8\varpi}{10}\), d. h. also \(\sin\text{ lemn }\frac{2\varpi}{5}\) und \(\sin\text{ lemn }\frac{4\varpi}{5}\).]\par\medskip\noindent\hfill{\normalsize21\textsuperscript{*}}}
\clearpage
\SourceLeaf{171}\ArithmeticHead{164}{L}{ANALYSIS.\quad NACHLASS.}
\[(\sin0{,}8)^4=0{,}7594347153\quad0635789643\quad2352519994\quad51472\]
\noindent Daraus die Wurzel
\[(\sin0{,}8)^2=0{,}8714555153\quad9155336074\quad646029.\]
\NumberedItem{7}
\HistoricCitation{[In \textit{Sammlung von Rechnungen usw.} Fh Nr. 2, Kapsel 50.]}
\HistoricTitle{Die Lemniskate betreffende Berechnungen.}
\noindent\((\sin0{,}4)^4\) und \((\sin0{,}8)^4\) sind Wurzeln der Gleichung[en]
\[\begin{aligned}
p^4+q^4&=\surd720-26\\
(pp+qq)^2&=14\surd5-30\\
(pp-qq)^2&=10\surd5-22\\
pp+qq&=5^{\frac14}(3-5^{\frac12})
\end{aligned}\]
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\ArithmeticHead{164}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\small BEMERKUNGEN ZU DEN ABSCHNITTEN [II.] UND [III.].\end{center}
\par\indent Das in [II.] [1.] auftretende Integral und seine Umkehrfunktion hatte \textsc{Gauss}, wie die Tagebuchnotiz Nr. 32 vom 9. September 1796 und art. [5.] der \textit{Exercitat. mathem.} zeigen (siehe oben S. 140 dieses Bandes), anfangs neben dem lemniskatischen Integral betrachtet. Auffällig ist dort wie auch hier die Verwendung des Buchstabens \(x\) in zwei verschiedenen Bedeutungen, besonders in der letzten Formel des Artikels, in der außerdem \({}^3\!\surd(1-x^3)\) ein Schreibfehler für \(\surd(1-x^3)\) ist. Die Reihen, die zwischen den beiden Quotienten von unendlichen Produkten stehen, deuten auf eine Untersuchung der Konvergenz der Produkte; vgl. auch [II.] [5.].

In [II.] [2.] und [3.] erscheint die Funktion \(\sin\text{ lemn }x\) als Quotient, das eine Mal von doppelt unendlichen Produkten, das andere Mal von überall konvergenten Potenzreihen. Das hier sowie in [II.] [5.] und [6.] auftretende \(\Pi\) hat die Bedeutung
\[\Pi=\frac{\varpi}{2}=\int_0^1\frac{dp}{\sqrt{1-p^4}}.\]

In [II.] [5.] werden die Nullstellen der lemniskatischen Sinusfunktion schematisch dargestellt; die Reihen \(\sum\frac1{\rho^4}\) und
\[\sum\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}=\tfrac12\sum\left\{\frac1{(m+n\surd-1)^4}+\frac1{(m-n\surd-1)^4}\right\}\]
deuten auch hier (vgl. [II.] [1.]) auf Konvergenzuntersuchungen\footnote{Ein Ausdruck, der an die zuletzt genannte Reihe erinnert, wird in der Notiz Nr. 61 des \textit{Tagebuchs} (19.--21. März 1797) mit \(\Pi\) in Verbindung gebracht.}.
\clearpage
\SourceLeaf{172}\fancyhead{}\fancyhead[R]{\small165}\fancyhead[C]{\scriptsize BEMERKUNGEN ZU DEN ABSCHNITTEN II. UND III.}
Auch [II.] [4.] gehört noch in diesen Zusammenhang; wir finden hier die schon wiederholt betrachtete Potenzreihe für \(\sin\text{ lemn }x\); dann aber wird die Zerlegung des Wertes dieser Funktion für ein \textls[120]{komplexes Argument} mithilfe des Additionstheorems und der Formeln
\[\begin{aligned}
\sin\text{ lemn }u\surd-1&=\surd-1\sin\text{ lemn }u,\\
\cos\text{ lemn }u\surd-1&=\frac1{\cos\text{ lemn }u}
\end{aligned}\]
(vgl. Werke III, S. 411) angegeben. In [II.] [6.] folgen die analogen Untersuchungen für die lemniskatische Kosinusfunktion; sie sind übersichtlicher angeordnet als die für die lemniskatische Sinusfunktion.

Die in [II.] [3.] ausgeführten numerischen Berechnungen werden in [II.] [7.] mit höherer Genauigkeit wiederholt. Die in [II.] [7.] und [8.] von \textsc{Gauss} verwendeten Zeichen \(M,N,\mu,\nu\) bezeichnen die Zähler und Nenner von \(\sin\text{ lemn}\) und von \(\cos\text{ lemn}\), also
\[\begin{aligned}
M&=x-\frac1{16}x^5-\frac1{10080}x^9+\frac{23}{259459200}x^{13}+\ldots,\\
N&=1+\frac1{12}x^4-\frac1{10080}x^8+\frac{17}{19958400}x^{12}+\ldots,\\
\mu&=1-\frac12x^2-\frac1{24}x^4-\frac1{240}x^6-\ldots,\\
\nu&=1+\frac12x^2-\frac1{24}x^4+\frac1{240}x^6-\ldots;
\end{aligned}\]
dieselben Funktionen hat \textsc{Gauss} später (vgl. Werke III, S. 405, 406) mit \(P,Q,p,q\) bezeichnet; diese Bezeichnungen werden uns in irregulären (vgl. S. 170, Fußnote) Leiste-Aufzeichnungen weiter unten im Abschnitt [IV.], art. [1.], [2.] noch begegnen.

Die Reihen für \(\mu\) und \(\nu\) hat \textsc{Gauss} mit der Bezeichnung \(p,q\) auch auf das vordere Schutzblatt des I. Bandes seines Exemplars von \textsc{Schulzes} \textit{Tafeln} eingetragen.

In [II.] [3.] und [7.] wird zunächst der Wert
\[a=M\frac{\varpi}{2}=N\frac{\varpi}{2}\]
mithilfe der Potenzreihen für \(M\) und \(N\) berechnet. Auf vier Dezimalstellen genau hatte \textsc{Gauss} diese Zahl (1,2453) auch auf die Einbanddecke des \textsc{Leiste} geschrieben (siehe oben [I.] [1.], S. 145). In [II.] [7.] und [8.] werden dann \(N2\varphi\) und \(M2\varphi\) durch \(M\varphi\) und \(N\varphi\) ausgedrückt; außerdem wird \(N\lambda\varpi\) für ein beliebiges positives ganzzahliges \(\lambda\) als Potenz von \(a\) dargestellt. Diese Ergebnisse werden in der Notiz Nr. 63 des \textit{Tagebuchs} vom 29. März eigens erwähnt. In [II.] [8.] werden dann die Werte \(M\frac{\varpi}{4}\) und \(N\frac{\varpi}{4}\) berechnet, und mithilfe der Formel für \(M2\varphi\) wird der in [II.] [3.] unmittelbar berechnete Wert \(M\frac{\varpi}{2}\) bestätigt. Die Formel für \(N2\varphi\) ergibt dann
\[N\varpi=2\left(M\frac{\varpi}{2}\right)^4,\]
und \textsc{Gauss} findet nun durch \textls[120]{numerische Induktion} die Gleichung
\[N\varpi=e^{\frac{\pi}{2}}.\]
Dieses Ergebnis wird in derselben Notiz Nr. 63 des \textit{Tagebuchs} als \textls[120]{höchst bemerkenswert} bezeichnet.
\clearpage
\SourceLeaf{173}\ArithmeticHead{166}{L}{ANALYSIS.\quad NACHLASS.}
Die in [II.] [7.] und [8.] angegebenen Beziehungen zwischen den vier Funktionen \(M,N,\mu,\nu\) findet man auch in vervollständigter Form auf S. 63 des Handbuchs 16, Bb (begonnen im November 1801), abgedruckt in Werke III, S. 410, 411; die Formeln aus [II.] [10.] sind in dem im Mai 1809 begonnenen Handbuch 19, Be, S. 80, 81 weiter ausgeführt, abgedruckt in Werke III, S. 408.

In [III.] sind die Leiste-Aufzeichnungen zur Lemniskatenteilung mit zwei anderen Notizen\footnote{Diese sind zwar schon in Werke III, S. 421, art. [13.] abgedruckt, der Abdruck ist jedoch unvollständig und durch eine falsche Deutung der von \textsc{Gauss} verwendeten Zeichen entstellt.\ClosingRule} zusammengestellt; nach der Handschrift zu urteilen, stammen sie aber alle aus derselben Zeit. Übrigens ist diese Zeit durch die Tagebuchnotizen Nr. 60 vom 19. März und Nr. 62 vom 21. März 1797 auf das Genaueste festgelegt.

In [III.] [1.] sind in der Gleichung 48. Grades, die die Siebenteilung liefert, nur die Koeffizienten angedeutet. Die Gleichung lautet nach einer brieflichen Mitteilung von \textsc{K. Schwering}:
{\small\[16(1-x^4)\left(\frac{1-5x^4-5x^8+x^{12}}{1+20x^4-26x^8+20x^{12}+x^{16}}\right)^2=\left(\frac{3-6x^4-x^8}{1+6x^4-3x^8}\right)^2;\]}
\noindent sie ergibt sich, indem man in
\[\begin{array}{l@{\qquad\qquad}c}(\ast)&(\sin\text{ lemn }4\varphi)^2=(\sin\text{ lemn }3\varphi)^2\end{array}\]
auf beiden Seiten aus Abschnitt [I.], artt. [4.] und [6.] die Ausdrücke in \(x=\sin\text{ lemn }\varphi\) einsetzt und anschließend den Faktor \(x^2\) kürzt. Man erkennt dann, dass der Gleichung (\(\ast\)) die Bedingung
\[7\varphi=2(m+m'\surd-1)\varpi\]
für ganzzahlige \(m,m'\) entspricht.

In [III.] [2.] bedeutet \(\sin\) wieder \(\sin\text{ lemn}\), und \(R\) steht (wie auch schon in [II.] [6.]) für \(90^0\) und bedeutet damit \(\frac{\varpi}{2}\). Dass es sich um die Fünfteilung der Lemniskate handelt, zeigt auch die kleine Abbildung.

In [III.] [3.] wird dann die \textls[120]{transzendente Bestimmung} der reellen Wurzeln der Teilungsgleichung vorgenommen. Die kleine Tabelle links gibt die Potenzen von \(\frac{\varpi}{2}\) an; eine kleinere Tabelle dieser Art stand bereits oben in [II.] [3.], und eine ähnliche, die aber mit viel höherer Genauigkeit berechnet wurde --- also jedenfalls später zusammengestellt worden ist ---, findet sich auf S. 3 der Scheda Aa (begonnen im Juli 1798), abgedruckt in Werke III, S. 413.

Die artt. [4.] und [5.] des Abschnitts [III.] werden durch die vom Herausgeber hinzugefügten Einschübe verständlich. Die »Bestimmung der imaginären Wurzeln« (S. 162) wird in der Tagebuchnotiz Nr. 60 vom 19. März 1797 durchgeführt; vgl. auch Abschnitt [III.], art. [2.]. Der Schluss von [4.], von »\(S=\surd720-26\)« an, könnte etwas später eingetragen worden sein, vielleicht nach der in Nr. 63 des Tagebuchs aufgezeichneten Entdeckung, dass die Fünfteilung \textls[120]{geometrisch}, d. h. mit Lineal und Zirkel, ausführbar sei. Die \textls[120]{algebraische Darstellung} der Wurzeln findet sich nämlich nicht im \textsc{Leiste}, sondern erst auf den in [6.] und [7.] abgedruckten Zetteln.

Der Zusammenhang mit den Tagebuchnotizen Nr. 60---Nr. 63 zeigt, dass in den Abschnitten [II.] und [III.] zusammengestellten Aufzeichnungen Entdeckungen wiedergeben, die zwischen dem 19. und dem 29. März 1797 gemacht worden sind.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{174}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[VERMISCHTE FORMELN\\ ZUR THEORIE DER LEMNISKATISCHEN FUNKTIONEN.]}
\HistoricCitation{[Eintragungen im \textsc{Leiste}.]}
\NumberedItem{1}
\noindent [S. 26]
{\small\[\begin{aligned}
P.nx={}&nQ^{nn-1}P-\frac{n.nn-1.nn+6}{60}Q^{nn-5}P^5\\
&-\frac{n^6-13n^4+36nn+420n.nn-1}{10080}Q^{nn-9}P^9\ldots
\end{aligned}\]}
\[lP.nx=ln+lP+(nn-1)lQ-\frac{nn-1.nn+6}{60}\frac{P^4}{Q^4}\]
\[\left.\begin{aligned}
&-\frac{1-14+49+384-420}{10080}\\[5pt]
&-\frac{1+10+13-60+36}{7200}
\end{aligned}\right\}\frac{P^8}{Q^8}\ldots\]
\NumberedItem{2}
\noindent [S. 78]
\[\begin{gathered}
\frac{QdP-PdQ}{QQ}=\surd\left(1-\frac{P^4}{Q^4}\right)[dx]\\
Q\frac{dP}{dx}-P\frac{dQ}{dx}=pq\\
q\frac{dp}{dx}-p\frac{dq}{dx}=PQ
\end{gathered}\]
{\small\[(QP''-PQ'')(QP'-PQ')=2Q^3Q'-P^3P'=4Q^3Q'-4P^3P'\]}
\[\begin{array}{l@{\qquad\qquad}l}
(1)&\left\{\begin{aligned}
Q^2P''-PQQ''&=-2P^3\\
PPQ''-PQP''&=2Q^3
\end{aligned}\right.
\end{array}\]
\clearpage
\SourceLeaf{175}\ArithmeticHead{168}{L}{ANALYSIS.\quad NACHLASS.}
\[\begin{aligned}
P(P+Q)Q''-Q(P+Q)P''&=2(Q^3+P^3)\\
\mathrm{I}\ldots\ PQ''-QP''&=2QQ-2QP+2PP\\
\mathrm{II}\ldots\ QP''-PQ''&=2QQ+2QP+2PP
\end{aligned}\]
\NumberedItem{3}
\noindent [S. 90]
\[\frac{x-\frac1{60}x^5-\frac1{10080}x^9\ldots}{e^{\frac12\frac{xx}{\varpi\varpi}\pi}}\]
\NumberedItem{4}
\noindent [S. 92---93]
\[\begin{aligned}
\sin\text{ lemn }a={}&0{,}9550060\sin a\\
&-0{,}0430
\end{aligned}\]
\[\begin{aligned}
\sin\text{ lemn }a={}&0{,}95500599\sin a\\
&-0{,}04304950\sin3a\\
&+0{,}00186048\sin5a\\
&-0{,}00008040\sin7a\\
&+0{,}00000347\sin9a\\
&-0{,}00000015\sin11a\\
&+0{,}00000001\sin13a
\end{aligned}\]
\noindent Setzt man \(\sin\varphi^0=s\) und drückt \(\varphi\) in Grad aus, so ergibt sich für den Bogen, dessen lemniskatischer Sinus \(=s\) ist, in Grad
\[\begin{array}{r@{\;}l@{\qquad}l}
={}&\varphi^0&\\
+{}&4^0{,}933559\sin2\varphi&\left(\frac{90}{\pi}-\frac{90}{\varpi\varpi}\qquad0{,}0861\right.\\
+{}&0{,}317820\sin4\varphi&\\
&0{,}030313\sin6\varphi&\\
&0{,}003414\sin8\varphi&\\
&0{,}000422\sin10\varphi&\\
&0{,}000055\sin12\varphi&\\
&0{,}000007\sin14\varphi&\\
&0{,}000001\sin16\varphi&
\end{array}\]
\clearpage
\SourceLeaf{176}\fancyhead{}\fancyhead[R]{\small169}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad IV.}}
\[\int\frac{d\varphi}{\surd(\frac32-\frac12\cos2\varphi)}.\]
\NumberedItem{5}
\noindent [Rückseite des Titelblatts]
\[\Pi=\frac{\pi\surd2}{4}\left\{1+\left(\frac12\right)^2\frac12+\left(\frac38\right)^2\frac14+\left(\frac5{16}\right)^2\frac18+\ldots\right\}\]
\[\frac{d\varphi}{\surd(\frac32-\frac12c)}\left[=\surd\frac23\right]\frac{d\varphi}{\surd(1-\frac13c)}\]
\[\left[\frac1{\surd(1-\frac13c)}=\right]1+\frac12.\frac13c+\frac12.\frac34.\frac19cc+\ldots\]
{\small\[\left[\surd\frac32.\frac{\varpi}{\pi}=\right]1+\frac12.\frac12.\frac34.\frac19+\frac12.\frac12.\frac34.\frac34.\frac56.\frac78.\frac1{81}+\ldots\]}
\[\GaussNewcommand{\arraystretch}{1.15}\begin{array}{r@{}r@{\quad}l}
&[0{,}]816496580927726&[=\surd\frac23]\\
&17010345435994&\\
&1033614740034&\\
&78956681530&\\\cline{1-2}
&834619497785284&\\
&6682531640&\\
&599571589&\\
&55862862&\\
&5344024&\\
&521297&\\
&51583&\\
&5169&\\
&523&\\
&53&\\
&6&\\\cline{1-2}
\left[\frac{\varpi}{\pi}=\right]\quad&0{,}834626841674030&
\end{array}\]
\par\vfill\noindent X1.\hfill22
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{177}\ArithmeticHead{170}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{6}
\HistoricCitation{[Zettel in Fh Nr. 2, Kapsel 50.]}
\par\indent Setzt man \(\sin\text{ lemn }\varphi=\sin\text{ circ. }\chi\), so gilt
\[\begin{array}{r@{\;}r@{\;}l}
\chi=\frac{\pi}{\varpi}\varphi-{}&0{,}086266&\sin2\varphi\\
+{}&1866&\sin4\varphi\\
-{}&53&\sin6\varphi\\
+{}&2&\sin8\varphi
\end{array}\]
\noindent [Auf der Rückseite]
\[Px=\frac{x-\frac1{60}x^5-\frac1{10080}x^9\ldots}{e^{\frac12\frac{xx}{\varpi\varpi}\pi}}\]
\[Q(1+\surd-1)\pi=4e^{\frac12\varpi}.\]
\begin{center}\small BEMERKUNGEN.\end{center}
\GaussNewcommand{\thefootnote}{*)}
\par\indent Die in den artt. [1.] bis [5.] wiedergegebenen Leisteaufzeichnungen gehören zu den \textls[120]{irregulären}\footnote{Während die in den Abschnitten [I.], [II.], [III.] wiedergegebenen Leisteaufzeichnungen in fortlaufender Reihenfolge entstanden sind und den Tagebuchnotizen des Jahres 1797 entsprechen, wurden die in diesem Abschnitt [IV.] zusammengestellten Notizen an leer gebliebenen Stellen auf Durchschussblättern eingetragen, die \textsc{Gauss} früher mit Aufzeichnungen anderen Inhalts beschrieben hatte. Wir bezeichnen solche Leistenotizen im Text und im Folgenden als \textls[120]{irreguläre}. Vgl. den Artikel 2 des Aufsatzes »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.}.
In [1.] und [2.] sind \(P,Q\) die früher mit \(M,N\) bezeichneten Zähler und Nenner des lemniskatischen Sinus; diese Bezeichnungen hat \textsc{Gauss} auch auf dem in Werke III, S. 404---406, art. [1.]---[4.] abgedruckten Zettel und sehr viel später in den Handbüchern 16, Bb und 19, Be (siehe Werke III, S. 408---412) benutzt. Zu den Formeln in [1.] vergleiche man Werke III, S. 411, 412; in den Koeffizienten von \(\frac{P^8}{Q^8}\) sind in den Zählern die Potenzen von \(n\) zu ergänzen. Die Aufzeichnung [3.] ist schon äußerlich am Zeichen \(\varpi\) für die halbe lemniskatische Periode als irregulär zu erkennen; der notierte Quotient ist die ab Juli 1798 in der Scheda Aa\GaussNewcommand{\thefootnote}{**)}\footnote{Die Scheda Aa wurde im Juli 1798 begonnen; ihr Inhalt hängt mit den Tagebuchnotizen Nr. 92, 94, 95 (Juli---Oktober 1798) zusammen. Sie dürfte im Oktober 1798 abgeschlossen worden sein, denn im November 1798 beginnt die Scheda Ab.} (siehe Werke III, S. 416 ff.) stets mit \(P\) bezeichnete Funktion, die die Eigenschaft
\[P(\varpi+x)=-P(x)\]
\clearpage
\SourceLeaf{178}\fancyhead{}\fancyhead[R]{\small171}\fancyhead[C]{\scriptsize\shortstack{ÄLTESTE UNTERSUCHUNGEN ÜBER\\ LEMNISKATISCHE FUNKTIONEN.\quad IV.}}
\noindent besitzt und sich als die \textsc{Jacobi}'sche Thetafunktion \(H(x)\)\GaussNewcommand{\thefootnote}{*)}\footnote{Vgl. etwa \textsc{Jacobis} Werke I, S. 224.} für den lemniskatischen Fall charakterisieren lässt, während die Funktionen \(M,N\) den \textsc{Weierstrass}'schen Al-Funktionen\GaussNewcommand{\thefootnote}{**)}\footnote{Vgl. \textsc{Weierstrass}' Werke I, S. 6.\ClosingRule} entsprechen. Derselbe Quotient findet sich auch auf dem in [6.] abgedruckten Zettel. Die dort und in [4.] auftretenden Reihenentwicklungen nach den Sinus der Vielfachen eines Winkels weisen auf die Tagebuchnotiz Nr. 91 b vom Juli 1798 hin. Die Zahl, die in [4.] im ersten Ansatz für \(\sin\text{ lemn }a\) als Koeffizient von \(\sin a\) auftritt, stand ursprünglich auch in derselben Form (mit 60 an der 6. und 7. Dezimalstelle) im \textit{Tagebuch}; die darauffolgende Entwicklung in [4.] ist viel vollständiger und an der 7. und 8. Dezimalstelle genauer als die des \textit{Tagebuchs}. Sie entstand also jedenfalls später, \textls[120]{und damit ist dieser ganze Komplex von Aufzeichnungen auf Juli 1798, kurz vor Beginn der Scheda, Aa datiert.}

Das am Schluss von [4.] notierte Integral stellt den Zusammenhang mit der Aufzeichnung [5.] her, die eine geschicktere und genauere Ausführung der in [I.] [8.] (oben S. 149 dieses Bandes) begonnenen Rechnung enthält. In [5.] bezeichnet \(\Pi\) wieder die Viertelperiode
\[\Pi=\int_0^1\frac{dp}{\sqrt{1-p^4}}=\frac{\varpi}{2};\]
setzt man in diesem Integral \(p=\sqrt{1-\xi^2}\), so erhält man die Form
\[\Pi=\frac1{\sqrt2}\int_0^1\frac{d\xi}{\sqrt{(1-\xi^2)(1-\frac12\xi^2)}},\]
aus der die erste in [5.] angegebene Reihe für \(\Pi\) hervorgeht. Die Reihe für
\[\sqrt{\frac32}.\frac{\varpi}{\pi}=\sqrt6\frac{1{,}3110\ldots}{3{,}1415\ldots}\]
findet sich auch in der Tagebuchnotiz Nr. 91 a (Juli 1798). Die mithilfe dieser Reihe ausgeführte numerische Rechnung liefert einen Wert für \(\frac{\varpi}{\pi}\), der zwar viel genauer ist als der in [I.] [8.] angegebene. Auf S. 24 der Scheda Aa wird jedoch ein noch genauerer Wert berechnet (auf die vierzehnte Dezimalstelle mit der Ziffer 3 folgen nämlich noch die Ziffern 164), sodass also die hier angegebene Rechnung die frühere ist. Damit ist auch [5.] auf Juli 1798 datiert, wobei allerdings noch die Möglichkeit offenbleibt, dass die erste Reihe für \(\Pi\) schon vor den übrigen Notizen niedergeschrieben worden ist, zu einer Zeit, als \textsc{Gauss} noch \(\Pi\) und nicht \(\frac{\varpi}{2}\) als Zeichen für die Viertelperiode benutzte.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{179}\NoSourceHead
\HistoricTitle{ZUR THEORIE\\ DES ARITHMETISCH-GEOMETRISCHEN MITTELS.}
\SourceGroup{I}
\HistoricTitle{[BEISPIE]L FÜR DAS -- WENN MAN ES SO NENNEN DARF --\\ ARITHMETISCH-GEOMETRISCHE MITTEL.}
\HistoricCitation{[Zettel in Ff, Kapsel 46a.]}
\NumberedItem{1}
\begin{center}Modul von \(2=0{,}82781\)\end{center}
\[ly=\int u dz\]
\[u=1+z-\frac12zz+\frac14z^3-\frac1{16}z^4\ldots\]
{\small\begin{equation}\tag*{[1]}
\left\{\begin{aligned}
\mathrm{Tm.}(1+x)&=1+z\\
&=1+\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\frac{31}{2048}x^5\\
&\phantom{=1}{}-\frac{195}{16384}x^6+\frac{305}{32768}x^7\ldots
\end{aligned}\right.
\end{equation}}
\begin{equation}\tag*{[2]}\begin{aligned}
1+x={}&1+2z+\frac12zz-\frac14z^3+\frac3{16}z^4-\frac5{32}z^5\\
&+\frac{23}{256}z^6-\frac5{128}z^7\ldots
\end{aligned}\end{equation}
\begin{equation}\tag*{[3]}\begin{gathered}
\text{Basis mit dem Modul }u,\ =1+u+\frac{uu}{4}\;\ast+\frac{u^4}{448}-\frac{u^5}{2240}\ldots
\end{gathered}\end{equation}
\begin{equation}\tag*{[4]}
\left\{\begin{gathered}
\text{Quadrat, dessen Seitenlänge gleich}\\
\text{dem zweiten Teil dieser Reihe nach 1 ist}\\
=uu+\frac{u^3}{1.2}+\frac{u^4}{1.2.8}+\frac{u^5}{1.2.8.14}+\frac{u^6}{2.8.14.20}\ldots
\end{gathered}\right.
\end{equation}
\clearpage
\SourceLeaf{180}\fancyhead{}\fancyhead[R]{\small173}\fancyhead[C]{\scriptsize BEISPIEL FÜR DAS ARITHMETISCH-GEOMETRISCHE MITTEL.}
\noindent Nehmen wir nun an, dass das Gesetz, das sich in dies[er Reihe] zeigt, gilt, so ist die erstere, also die Wurzel, \(=\)
\[u+\frac{uu}{4}\;\ast+\frac{u^4}{448}-\frac{u^5}{2240}+\frac{24}{23296}u^6\ldots\]
\NumberedItem{2}
\noindent Es sei zum Beispiel \(u=0{,}1\), und zur Berechnung verwenden [wir] diese Reihe
\[\text{Quant. (cuius mod. }=u)=1+\surd\left(uu+\tfrac12u^3+\tfrac1{16}u^4+\ldots\right)\]
\[\GaussNewcommand{\arraystretch}{1.1}\begin{array}{r@{\;}l}
\multicolumn{1}{l}{0{,}01}&\\
\multicolumn{1}{l}{0{,}0005}&\\
\multicolumn{1}{l}{0{,}00000625}&\\
.\quad.\quad.\quad.\quad44642857142857&\\
223214285714&\\
858516484&\\
2682864&\\
7060&\\
16&\\\cline{1-1}
0{,}010506294866932634995&\text{[*)]}
\end{array}\]
\[\varepsilon^{\ast0{,}1\ast}=1{,}1024994\;\text{[**)]}\]
\[\surd(\varepsilon^{\ast t\ast})=1+\frac12t\;\ast\;\ast+\frac1{896}t^4-\frac1{1280}t^5-\frac9{17920}t^6-\ldots\]
\[\begin{gathered}
\lambda(1+z)\text{ ungefähr }\surd(1+z)-2\\
=z-\frac14zz+\frac18z^3-\frac9{112}z^4+\frac{131}{2240}z^5\ldots
\end{gathered}\]
\[\varepsilon=2{,}251877,\quad\varepsilon^{-1}=0{,}2528383,\quad1:\varepsilon^{-1}=3{,}955096\]
\[\lambda(1+z)=z-\frac14zz+\frac18z^3\;\ast.\]
\ClosingRule
\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift lautet die vorletzte Ziffer 8 statt 9.]}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In der Handschrift lautet diese Zahl, 1,01024994.]}
\clearpage
\SourceLeaf{181}\ArithmeticHead{174}{L}{ANALYSIS.\quad NACHLASS.}
\HistoricCitation{[Aus Scheda Ab, Exercitationes atque Schedae analyticae, 1798 Nov., S. 20ff.]}
\NumberedItem{3}
\noindent [S. 20]
\[\begin{aligned}
1{,}1892071150027&\quad[=\sqrt{1.\sqrt2}]\\
1{,}4142135623730&\quad[=\sqrt2].
\end{aligned}\]
\ClosingRule
\noindent [S. 21]
\[l(1+x)=x-\frac14xx+\frac18x^3-\frac9{112}x^4\ldots\]
{\footnotesize\begin{equation}\tag*{[5]}
\left\{\begin{aligned}
&\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}\quad x^4+\ldots[=\mathrm{Tm.}(1+x)-1]\\[5pt]
&-\frac1{16}x^2+\frac1{64}[x^3]-\frac9{1024}\quad[x^4+\ldots=-\tfrac14(\mathrm{Tm.}(1+x)-1)^2]\\[5pt]
&\hspace{4em}+\frac1{64}[x^3]-\frac3{512}\quad[x^4+\ldots=\tfrac18(\mathrm{Tm.}(1+x)-1)^3]\\[5pt]
&\hspace{8em}-\frac1{16}\quad[.\tfrac9{112}x^4+\ldots=-\tfrac9{112}(\mathrm{Tm.}(1+x)-1)^4]
\end{aligned}\right.
\end{equation}}
\begin{equation}\tag*{[6]}l(1+x)=x-\frac14xx+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots\end{equation}
{\small\begin{equation}\tag*{[7]}
\frac12x-\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\frac{31}{2048}x^5+\ldots[=\mathrm{Tm.}(1+x)-1]
\end{equation}}
\ClosingRule
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{r@{\quad}l}
0{,}19814&[=\mathrm{Tm.}\sqrt2-1]\\
-\quad981&\\\cline{1-1}
18833&\\
+\quad97&\\\cline{1-1}
18931&\\
12&\\
18921&
\end{array}\]
\clearpage
\SourceLeaf{182}\fancyhead{}\fancyhead[R]{\small175}\fancyhead[C]{\scriptsize BEISPIEL FÜR DAS ARITHMETISCH-GEOMETRISCHE MITTEL.}
\NumberedItem{4}
{\footnotesize\begin{equation}\tag*{[8]}
\left\{\begin{aligned}
&1+x-\frac14xx+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5[+\ldots=1+l(1+x)]\\[5pt]
&\quad+\frac14x^2-\frac18x^3+\frac5{64}[x^4]-\frac{25}{448}\quad[x^5+\ldots=\tfrac14l(1+x)^2]\\[5pt]
&\hspace{8em}+\frac1{448}x^4-\frac1{448}\quad[x^5+\ldots=\tfrac1{448}l(1+x)^4]\\[5pt]
&\hspace{12em}-\frac1{2240}\quad[x^5+\ldots=\tfrac{-1}{2240}l(1+x)^5]
\end{aligned}\right.
\end{equation}}
\ClosingRule
{\footnotesize\begin{equation}\tag*{[9]}
\left\{\begin{aligned}
&x-\frac12xx+\frac13x^3-\frac14x^4+\frac15\quad[x^5-\ldots=\log(1+x)]\\[5pt]
&\quad+\frac14xx-\frac13x^3+\frac{11}{48}x^4-\frac5{24}\quad[x^5+\ldots=\tfrac14\log(1+x)^2]\\[5pt]
&\hspace{5em}+\frac1{24}x^3-\frac1{16}x^4+\frac7{96}\quad[x^5-\ldots=\tfrac1{24}\log(1+x)^3]\\[5pt]
&\hspace{9em}+\frac1{336}x^4-\frac1{168}\quad[x^5+\ldots=\tfrac1{336}\log(1+x)^4]\\[5pt]
&\hspace{13em}-\frac1{6720}\quad[x^5+\ldots=\tfrac{-1}{6720}\log(1+x)^5]
\end{aligned}\right.
\end{equation}}
\ClosingRule
\noindent [S. 23]
\[\begin{aligned}
u&=\tfrac14z^3-\tfrac12z^u\\
&+\tfrac12z^3
\end{aligned}\]
\begin{equation}\tag*{[10]}\begin{aligned}
\relax[\mathrm{Tm.}(1+2y)-1=]z={}&y-\tfrac14y^2+\tfrac14y^3-\tfrac{21}{64}y^4\\
&+\tfrac{31}{64}y^5-\tfrac{195}{256}y^6+\tfrac{305}{256}y^7\text{ etc.}
\end{aligned}\end{equation}
\begin{equation}\tag*{[11]}y=z+\tfrac14z^2-\tfrac18z^3+\tfrac3{32}z^4-\tfrac5{64}[z^5+\ldots].\end{equation}
\NumberedItem{5}
\noindent [S. 25]
\begin{equation}\tag*{[12]}y=2z+\tfrac12zz-\tfrac14z^3+\tfrac3{16}z^4-\tfrac5{32}z^5+\tfrac{23}{256}z^6+\ldots\end{equation}
\begin{equation}\tag*{[13]}2\varphi z=\varphi(2z+\tfrac12zz-\tfrac14z^3\text{ etc.}).\end{equation}
\ClosingRule
\clearpage
\SourceLeaf{183}\ArithmeticHead{176}{L}{ANALYSIS.\quad NACHLASS.}
\noindent [S. 26]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{r@{\quad}l@{\qquad}l}
&2&1\\
&1{,}5&1{,}41421356\ [=\surd2]\\
{}[\tfrac12(1{,}5+\surd2)=]&1{,}45710678&
\end{array}\]
\[\partial\frac1M=\frac{\partial M}{M^2},\quad M\frac{1+x}{2\surd x},\quad M'\frac{1+x}{2\surd x}.\]
\ClosingRule
\noindent [S. 38]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{r@{\;}r@{\quad}l}
M\frac12\quad&[0{,}]7283955&\\
&[0{,}]86419775&[=\tfrac12(1+0{,}7283955)]\\
&[0{,}]85346079&[=\surd0{,}7283955]\\
&85882927&[=\tfrac12(0{,}86419775+0{,}85346079)]\\
&1260&\\[5pt]
M^2\frac12={}&0{,}85882094&[=M(M\tfrac12)]\\
&0{,}92941047&[=\tfrac12(1+0{,}85882094)]\\
&672597&\\\cline{2-2}
&92806822&\\
&6718&\\[10pt]
M^4\frac12={}&0{,}9280677&
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{184}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[REIHENENTWICKLUNGEN UND BEZIEHUNGEN\\ ZUM ELLIPSENUMFANG.]}
\HistoricCitation{[Eintragungen im \textsc{Leiste}.]}
\NumberedItem{1}
\noindent [S. 25]
\begin{equation}\tag*{[1]}1-\frac{1.1}{2.2}BB-\frac{1.1.1.3}{2.2.4.4}B^4-\text{ etc.}\end{equation}
\begin{equation}\tag*{[2]}B+\frac14B^3+\frac9{64}B^5\ldots=4z+8z^5\end{equation}
\begin{equation}\tag*{[3]}B=4z-16z^3-376z^5\end{equation}
\begin{equation}\tag*{[4]}\text{Umf.}=1-4z^2+20z^4+800z^6\end{equation}
\ClosingRule
\noindent [S. 26]
\begin{equation}\tag*{[5]}\begin{gathered}
\text{Umfang der Ellipse}\\
=1-\frac{1.1}{2.2}BB-\frac{1.1.1.3}{2.2.4.4}B^4\text{ etc.}
\end{gathered}\end{equation}
\begin{equation}\tag*{[6]}B+\frac14B^3+\frac14.\frac9{16}B^5\ldots=(2z^{\frac12}+2z^{\frac92}+\text{etc.})^2=rr\end{equation}
\begin{equation}\tag*{[7]}=\frac{2bbrdr}{BBdB}-\frac{rr}{B^3}\end{equation}
\begin{equation}\tag*{[8]}\frac{2Bbbrdr-rrdB}{B^3dB}=C\frac{r^4bbxdp}{B^4pdx}\end{equation}
\[\frac{2bbrdr}{BBdB}-\frac{bb}{BB}\qquad\frac{bb}{BdB}\left(\frac{2dr}{r}-\frac{dB}{B}\right)\]
\begin{equation}\tag*{[9]}\frac{2BBbbdr-rBdB}{r^3bb[dB]}=C\frac{xdp}{pdx}.\end{equation}
\par\vfill\noindent X1.\hfill23
\clearpage
\SourceLeaf{185}\ArithmeticHead{178}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\noindent [S. 37]
\begin{equation}\tag*{[10]}\int\frac{\frac{bb}{a}+\left(\frac{aa-bb}{a}\right)ss}{\surd\left(1-\frac{aa-bb}{aa}ss\right)}[ds].\end{equation}
\ClosingRule
\begin{equation}\tag*{[11]}\mathbf{M}\nu=\frac12+\frac12\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}\mathbf{M}\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}\end{equation}
\begin{equation}\tag*{[12]}\mathbf{M}\frac{2\surd x}{1+x}=\frac12+\frac12x\mathbf{M}x\end{equation}
\begin{equation}\tag*{[13]}\mathbf{M}x=\frac12+\frac1{16}xx+\frac1{32}x^4+\frac{41}{2048}x^6+\ldots\end{equation}
\ClosingRule
\begin{center}Der Umfang der Ellipse mit den Achsen \(a,b\) ist\end{center}
\begin{equation}\tag*{[14]}\pi\frac{bb}{a}\left|K\surd\frac{aa-bb}{aa}\right|\left(1+\frac{aa-bb}{bb}\mathbf{M}\surd\frac{aa-bb}{aa}\right)\end{equation}
\begin{equation}\tag*{[15]}=\pi\frac{bb}{a}\frac{1+N\surd\frac{aa-bb}{bb}}{\text{Mitt. zwischen 1 und }\frac ba}\end{equation}
\begin{equation}\tag*{[16]}N\nu=\nu\nu\mathbf{M}\nu=\frac12\nu\nu+\nu.N\frac{1-\surd(1-\nu\nu)}{1+\surd(1-\nu\nu)}.\end{equation}
\NumberedItem{3}
\noindent S. 48]
\begin{equation}\tag*{[17]}q=\frac\pi2a\left(1-\frac{1.1}{2.2}\left(\frac{aa-bb}{aa}\right)-\frac{1.1.1.3}{2.2.4.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\right)\end{equation}
\begin{equation}\tag*{[18]}\frac{aa}{M(a,b)}=a\left(1+\frac{1.1}{2.2}\left(\frac{aa-bb}{aa}\right)+\frac{1.1.3.3}{2.2.4.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\right)\end{equation}
\begin{equation}\tag*{[19]}\frac{a}{M(a,b)}-\frac{2q}{\pi a}=\frac12\left(\frac{aa-bb}{aa}\right)+\frac{1.1.3}{2.2.4}\left(\frac{aa-bb}{aa}\right)^2\ldots\end{equation}
\ClosingRule
\clearpage
\SourceLeaf{186}\fancyhead{}\fancyhead[R]{\small179}\fancyhead[C]{\scriptsize REIHEN.\quad BEZIEHUNGEN ZUM ELLIPSENUMFANG.}
\NumberedItem{4}
\noindent [S. 49]
\begin{equation}\tag*{[20]}K\frac{2x^{\frac12}}{1+x}=(1+x)Kx\end{equation}
\begin{equation}\tag*{[21]}K\surd(1-xx)=Hx\qquad\frac{1-x}{1+x}=y\end{equation}
\begin{equation}\tag*{[22]}K\frac{1-x}{1+x}=H\frac{2x^{\frac12}}{1+x}\end{equation}
\begin{equation}\tag*{[23]}\frac{2y^{\frac12}}{1+y}=\surd(1-xx)\end{equation}
\begin{equation}\tag*{[24]}H\frac{2x^{\frac12}}{1+x}=\frac{1+x}{2}Hx\end{equation}
\begin{equation}\tag*{[25]}Hx=\frac2{1+x}H\frac{2x^{\frac12}}{1+x}\end{equation}
\begin{equation}\tag*{[26]}\frac{2x^{\frac12}}{1+x}={}'x\end{equation}
\begin{equation}\tag*{[27]}\frac{1-\surd(1-xx)}{1+\surd(1-xx)}=x'\end{equation}
\begin{equation}\tag*{[28]}\frac12+\frac14x'+\frac18x'x''+\text{etc.}=\mathbf{M}x.\end{equation}
\ClosingRule
\NumberedItem{5}
\noindent S. 83]
\begin{equation}\tag*{[29]}L\frac{2\nu^{\frac12}}{1+\nu}=\frac{1+\nu}{2}\nu L\nu+\frac{\nu+1}{2}K\nu\qquad\frac LK=\mathbf M\end{equation}
\begin{equation}\tag*{[30]}\mathbf M\frac{2\nu^{\frac12}}{1+\nu}=\frac12+\frac12\nu\mathbf M\nu\end{equation}
\begin{equation}\tag*{[31]}1)\quad\frac2{1+\nu}\left(K\frac{2\nu^{\frac12}}{1+\nu}-L\frac{2\nu^{\frac12}}{1+\nu}\right)=K\nu-\nu L\nu\end{equation}
\begin{flushright}(Überpr.)\end{flushright}
\begin{equation}\tag*{[32]}2)\qquad K\frac{2\nu^{\frac12}}{1+\nu}=(1+\nu)K\nu.\end{equation}
\ClosingRule
\par\vfill\hfill23\textsuperscript{*}
\clearpage
\SourceLeaf{187}\ArithmeticHead{180}{L}{ANALYSIS.\quad NACHLASS.}
\noindent [S. 88]
\begin{equation}\tag*{[33]}1+\frac12.\frac12\nu\nu+\frac12.\frac12.\frac34.\frac34\nu^4+\text{etc.}=K\end{equation}
\begin{equation}\tag*{[34]}\frac12\nu+\frac12.\frac12.\frac34\nu^3+\frac{1.1.3.3.5}{2.2.4.4.6}\nu^5+\text{etc.}=\mathbf L\end{equation}
\begin{equation}\tag*{[35]}K\nu=\frac1{M\surd(1-\nu\nu)}=\frac1{\overline{1+\nu}M\frac{1-\nu}{1+\nu}}\end{equation}
\begin{equation}\tag*{[36]}\frac{\partial K}{\partial\nu}=\nu\frac{\partial\mathbf L}{\partial\nu},\quad\frac{\nu\partial\nu K}{\partial\nu}=\frac{\partial\nu\mathbf L}{\partial\nu}\end{equation}
\begin{equation}\tag*{[37]}K'=\nu\mathbf L',\quad\nu K+\nu\nu K'=\mathbf L+\nu\mathbf L'\end{equation}
\begin{equation}\tag*{[38]}K+\left(\nu-\frac1\nu\right)K'=L\end{equation}
\begin{equation}\tag*{[39]}(1+\nu)K\nu=K\frac{2\sqrt\nu}{1+\nu}\end{equation}
\begin{equation}\tag*{[40]}(1+\nu)K'\nu+K\nu=K'\frac{2\sqrt\nu}{1+\nu}\Big\}\times\frac{1-\nu}{(1+\nu)^2\nu^{\frac12}}.\end{equation}
\NumberedItem{6}
\noindent S. 56]
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{r@{\quad}l@{\quad}l@{\quad}l}
\ldots{}'a&a&a'&a''\\
{}'b&b&b'&b''\\
{}'A&A&A'&A''\\
{}'B&B&B'&B''
\end{array}\qquad\begin{array}{l@{\;}l}
A=a+b&\\
B=a-b&\\\cline{1-1}
A'=a&=\tfrac12({}'a+{}'b)\\
B'=\surd(aa-bb)&=\tfrac12({}'a-{}'b)\\\hline
A''=\tfrac14({}''a+{}''b)&\\
B''=\tfrac14({}''a-{}''b)&
\end{array}\]
\[\GaussNewcommand{\arraystretch}{1.3}\begin{array}{l@{\qquad}l}
3{,}38889961&0{,}025313952\\
1{,}70710678&0{,}29289322\\
1&0{,}70710675\ [=\surd\tfrac12]\\
0{,}8535533912&0{,}8408964152
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\SourceLeaf{188}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[DIFFERENTIAL- UND FUNKTIONALGLEICHUNGEN.]}
\HistoricCitation{[Zwei Zettel in Ff, Kapsel 46a.]}
\NumberedItem{1}
\noindent [Erster Zettel]
\par\indent Setzt man
\[\begin{aligned}
y&=x^{-1}+\frac14x^{-3}+\frac14.\frac9{16}x^{-5}+\frac14.\frac9{16}.\frac{25}{36}x^{-7}\text{ etc.}\\
&\hspace{17em}(=\varphi x
\end{aligned}\]
\noindent so erhält man
\[xy+(3xx-1)\frac{dy}{dx}+x(xx-1)\frac{d^2y}{dx^2}=0.\]
\noindent Setzt man nun \(x=\frac12(t+t^{-1})\), so ergibt sich
\[\begin{aligned}
\frac{dt}{dx}&=\frac2{1-t^{-2}}\\
\frac{dy}{dx}&=\frac{dy}{dt}.\frac2{1-t^{-2}}\\
\frac{d^2y}{dx^2}&=\left(\frac2{1-t^{-2}}\right)^2\frac{d^2y}{dt^2}
-\frac1{t^3}\left(\frac2{1-t^{-2}}\right)^3\frac{dy}{dt}.
\end{aligned}\]
\noindent Daraus folgt
{\small
\[\begin{aligned}
&\frac{tt+1}{2t}y+\frac{3t^4+2tt+3}{2tt-2}.\frac{dy}{dt}\\
&\quad+\frac{tt+1}{2t}\left(\frac{tt-1}{2t}\right)^2
\left\{\left(\frac{2tt}{tt-1}\right)^2\frac{d^2y}{dt^2}
-\left(\frac{2t}{tt-1}\right)^3\frac{dy}{dt}\right\}
\end{aligned}\]}
\noindent oder
\[\frac{tt+1}{2t}y+\frac{3t^4+1}{2tt-2}.\frac{dy}{dt}+\frac{t(tt+1)}2\frac{d^2y}{dt^2}=0\]
\noindent oder
\[(t^4-1)y+t(3t^4+1)\frac{dy}{dt}+tt(t^4-1)\frac{d^2y}{dt^2}=0.\]
\noindent Daraus lässt sich leicht ableiten
\clearpage
\SourceLeaf{189}\ArithmeticHead{182}{L}{ANALYSIS.\quad NACHLASS.}
\[y=2\left(t^{-1}+\frac14t^{-5}+\frac14.\frac9{16}t^{-9}+\frac14.\frac9{16}.\frac{25}{36}t^{-13}+\text{etc.}\right)\]
\noindent oder
\[\varphi\frac12\left(t+\frac1t\right)=2t\varphi tt.\]
\noindent Setzt man \(x=\frac1p\), so ergibt sich
\[y-p(1+pp)\frac{dy}{dp}+pp(1-pp)\frac{d^2y}{dp^2}=0.\]
\ClosingRule
\NumberedItem{2}
\noindent [Zweiter Zettel]
\par\indent Wenn
\[\varphi x=x^{-1}+\frac14x^{-3}+\frac{1.9}{4.16}x^{-5}+\text{etc.},\]
\noindent so ist bewiesen, dass
\[2x\varphi xx=\varphi\frac{xx+1}{2x}\quad .\,.\,.\,.\,.\,.\,.\,.\,.\,.\ (1).\]
\par\indent Es sei
\[\frac{\sqrt{xx-1}}{\varphi\surd\frac{xx}{xx-1}}=\Psi x,\]
\noindent woraus, \(\surd\frac{xx}{xx-1}=u\) gesetzt, folgt
\[\varphi u=\frac1{\sqrt{uu-1}.\Psi\surd\frac{uu}{uu-1}}.\]
\noindent Dann ergibt die Funktionalgleichung (1)
\[\frac{2x}{\sqrt{x^4-1}.\Psi\surd\frac{x^4}{x^4-1}}
=\frac1{\frac{xx-1}{2x}\Psi\frac{xx+1}{xx-1}},\]
\noindent mithin
\[\Psi\surd\frac{x^4}{x^4-1}=\surd\frac{xx-1}{xx+1}.\Psi\frac{xx+1}{xx-1}.\]
\noindent Man setze \(\frac{xx-1}{xx+1}=tt\), so wird \(xx=\frac{1+tt}{1-tt}\) und
\[\Psi\frac{1+tt}{2t}=\frac1t\Psi tt.\]
\par\indent Nun ist aber auch
\[M\frac{1+tt}{2t}=\frac1t Mtt.\]
\clearpage
\SourceLeaf{190}\ArithmeticHead{183}{R}{\scriptsize DIFFERENTIAL- UND FUNKTIONALGLEICHUNGEN.}
\noindent Setzt man daher allgemein
\[\frac{\Psi z}{Mz}=Fz,\]
\noindent so ergibt sich
\[F\frac{1+tt}{2t}=Ftt,\]
\noindent woraus man leicht schließt, dass \(Fz\) eine Konstante sein müsse.
\par\indent Nun ist für \(u=\infty\) \(\varphi u=\frac1u\); also \(\Psi\surd\frac{uu}{uu-1}\) oder \(\Psi1=1\).
Es ist aber auch \(M1=1\), folglich die Konstante \(=1\) und daher
\[Mx=\frac{\sqrt{xx-1}}{\varphi\surd\frac{xx}{xx-1}}.\]
\noindent Also [ist] \(\frac1{Mx}\) der von \(V\) freie Teil des Ausdrucks
\[\frac1{\surd xx-1.\surd\left(\frac{xx}{xx-1}-\cos V^2\right)}\]
\noindent oder auch der von \(V\) freie Teil bei
{\small\[\frac1{\surd(xx-\cos V^2(xx-1))}
=\frac1{\surd(xx\sin V^2+\cos V^2)}
=\frac1{\surd(1+(xx-1)\sin V^2)},\]}
\noindent und folglich
\[\frac1{M\surd(1+y)}=\frac1{\surd(1+y\sin V^2)}
\quad\begin{gathered}\text{(unter Weglassen der den Winkel }V\\\text{enthaltenden Teile)}\end{gathered}\]
\noindent Übrigens ist es gleichgültig, ob man \(\sin V^2\) oder \(\cos V^2\) schreibt.
\[\varphi x=1+\frac14x^2+\frac{1.9}{4.16}x^4\text{ etc.}\]
\[\varphi s=\frac1{Mc}=\frac{\operatorname{tang}}{sM\frac1c}\]
\[\begin{array}{rr}
0&0\\
30^0&0{,}728395\\
45^0&0{,}847213\\
60^0&0{,}931808\\
90^0&1.
\end{array}\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{191}\NoSourceHead
\SourceGroup{IV}
\HistoricTitle{[UNTERSUCHUNG DER FUNKTIONEN, DIE SICH AUS DER ENTWICKLUNG DER\\ ARITHMETISCH-GEOMETRISCHEN MITTEL ERGEBEN.]}
\HistoricCitation{[Auszüge aus der Scheda Ac. Varia, Novbr. 1799.\\
Insbesondere über das Integral \(\displaystyle\int\frac{\partial\varphi}{\surd(1+\mu\mu\sin\varphi^2)}\). 22. XI. S. 7 ff.]}
\NumberedItem{1}
\noindent [S. 7]
\begin{equation}\tag*{[1]}\frac{\varpi}{\pi}
=\left(1+\left(\frac12\right)^2\frac12
+\left(\frac12.\frac34\right)^2\frac14
+\left(\frac12.\frac34.\frac56\right)^2\frac18\ldots\right)\surd\frac12\end{equation}
{\small
\begin{equation}\tag*{[2]}\begin{aligned}
=\biggl(1&+\frac{1.2.3}{2.4.4}.\frac19
+\frac{1.2.3.5.6.7}{2.4.4.6.8.8}.\frac1{81}\\
&+\frac{1.2.3.5.6.7.9.10.11}{2.4.4.6.8.8.10.12.12}.\frac1{729}\ldots\biggr)\surd\frac23
\end{aligned}\end{equation}
\begin{equation}\tag*{[3]}\begin{aligned}
=\biggl(1&+\frac14.\frac34.\frac19+\frac14.\frac34.\frac58.\frac78.\frac1{81}\\
&+\frac{1.3.5.7.9.11}{4.4.8.8.12.12}.\frac1{729}\ldots\biggr)\surd\frac23.
\end{aligned}\end{equation}}
\noindent [S. 9]
{\small
\begin{equation}\tag*{[4]}\begin{aligned}
\frac{\varpi}{\pi}-\frac2{\varpi}
=\biggl(&\frac12.\frac13+\frac12.\frac34.\frac34.\frac56.\frac1{27}\\
&+\frac12.\frac34.\frac34.\frac56.\frac56.\frac78.\frac9{10}.\frac1{243}+\text{etc.}\biggr)\surd\frac16
\end{aligned}\end{equation}
\begin{equation}\tag*{[5]}\begin{aligned}
\frac{\varpi}{\pi}-\frac2{\varpi}
=\biggl(&\frac14.\frac13+\frac14.\frac34.\frac58.\frac1{27}
+\frac14.\frac34.\frac58.\frac78.\frac9{12}.\frac1{243}\\
&+\frac14.\frac34.\frac58.\frac78.\frac9{12}.\frac{11}{12}.\frac{13}{16}.\frac1{2187}\ .\,.\biggr)\sqrt{\frac23}.
\end{aligned}\end{equation}}
\ClosingRule
\clearpage
\SourceLeaf{192}\ArithmeticHead{185}{R}{\scriptsize ENTWICKLUNG DER ARITHMETISCH-GEOMETRISCHEN MITTEL.}
\NumberedItem{2}
\noindent [S. 9]
\begin{equation}\tag*{[6]}\frac1{\surd(1-cz)}=A+A'c+A''c2+A'''c3+\text{etc.}\end{equation}
{\small
\[\begin{aligned}
A&=1+\frac{1.3}{4.4}zz+\frac{1.3.5.7}{4.4.8.8}z^4+\frac{1.3.5.7.9.11}{4.4.8.8.12.12}z^6+\text{etc.}\\
A'&=2z\left(\frac14+\frac{1.3.5}{4.4.8}zz+\frac{1.3.5.7.9}{4.4.8.8.12}z^4+\frac{1.3.5.7.9.11.13}{4.4.8.8.12.12.16}z^6+\text{etc.}\right)\\
A''&=2z^2\left(\frac{1.3}{4.8}+\frac{1.3.5.7}{4.4.8.12}zz+\frac{1.3.5.7.9.11}{4.4.8.8.12.16}z^4+\text{etc.}\right)\\
A'''&=2z^3\left(\frac{1.3.5}{4.8.12}+\frac{1.3.5.7.9}{4.4.8.12.16}zz+\frac{1.3.5.7.9.11.13}{4.4.8.8.12.16\ 20}z^4+\text{etc.}\right)\\
&\text{etc.}
\end{aligned}\]}
\[\begin{aligned}
2zA-4A'+3zA&=0\\
3zA'-8A''+5zA'''&=0\\
5zA''-12A'''+7zA^{\mathrm{IV}}&=0\\
\text{etc.}
\end{aligned}\]
\[\frac{A'}A=\cfrac{2z}{4-\cfrac{9zz}{8-\cfrac{25zz}{12-\cfrac{49zz}{16-\text{etc.}}}}}\]
\noindent Das konstante Glied der beiden Ausdrücke
\[\begin{gathered}
(4+4z+zz\cos\varphi^2)^{-\frac12}\\
(4+(8z+4zz)\cos\varphi^2)^{-\frac12}
\end{gathered}\]
\noindent ist dasselbe, und zwar
\[\frac1{2\ \text{Term. med. Ar. G. inter 1 et }1+z}.\]
\par\vfill\noindent X1.\hfill24
\clearpage
\SourceLeaf{193}\ArithmeticHead{186}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{3}
\noindent [S. 10]
\par\indent Das arithmetisch-geometrische Mittel zwischen \(1\) und \(x\) lässt sich durch eine Formel dieser Art darstellen, die immer dann besonders nützlich ist, wenn \(x\) eine hinreichend große Zahl ist
\begin{equation}\tag*{[7]}Mx=\frac{C(x-\alpha x^{-1}-\beta x^{-3}-\gamma x^{-5}-\text{etc.})}
{\log.(4x-ax^{-1}-bx^{-3}-cx^{-5}-\text{etc.})}.\end{equation}
\noindent Dabei ist der konstante Faktor
\[C=\frac12\pi=1{,}57079632\ldots;\]
\[\alpha=\frac14;\ \beta=\frac5{64};\ \gamma=\frac{11}{256};\
\delta=\frac{469}{36384};\ \varepsilon=\frac{1379}{2^{16}}\ldots;\]
\[a=1;\ b=\frac9{32};\ c=\frac{19}{128};\ d=\frac{4769}{49152};\]
{\small\begin{equation}\tag*{[8]}\text{Nenner}=\log.4x-\frac14x^{-2}-\frac{13}{128}x^{-4}-\frac{23}{384}x^{-6}-\frac{2701}{2^{16}}x^{-8}\end{equation}}
\ClosingRule
\begin{equation}\tag*{[9]}\begin{gathered}
\text{Beob[achtung]: Für den Zähler ohne den Faktor }C,\text{ ausgewertet bei }x=2,\text{ ergibt sich}\\
=M3=1{,}863617.
\end{gathered}\end{equation}
\par\indent Setzt man den Nenner \(=\log.z\), so gilt
{\small\begin{equation}\tag*{[10]}\left\{\begin{aligned}
x={}&\frac14z+z^{-1}+\frac12z^{-3}-2z^{-5}-\frac14z^{-7}-3z^{-9}-\frac12z^{-11}+6z^{-13}\\
&+\frac34z^{-15}-22z^{-17}-3\frac12z^{-19}+64z^{-21}\\
={}&\frac1{\frac4z-\frac{16}{z^3}+\frac{56}{z^5}-\frac{160}{z^7}}.
\end{aligned}\right.\end{equation}}
\par\indent Setzt man den Zähler \(=Cy\), so gilt
\begin{equation}\tag*{[11]}x=y+\frac14y^{-1}+\frac1{64}y^{-3}-\frac1{256}y^{-5}-\frac{23}{16384}y^{-7}\end{equation}
\noindent Für \(x=1+t\) ergibt sich der Nenner
\clearpage
\SourceLeaf{194}\ArithmeticHead{187}{R}{\scriptsize ENTWICKLUNG DER ARITHMETISCH-GEOMETRISCHEN MITTEL.}
\begin{equation}\tag*{[12]}=-\frac{A}{\log.\frac18t-\frac1{16}tt+\frac5{128}t^3-\frac7{256}t^4+\frac{337}{16384}t^5},\end{equation}
\[A\text{ proxime}=4{,}9348=\frac12\pi\pi.\]
\NumberedItem{4}
\noindent [S. 11]
\begin{equation}\tag*{[13]}\text{Setzt man den Zähler}=\frac CQ\end{equation}
\noindent so gilt
\begin{equation}\tag*{[14]}Q=\frac1x+\left(\frac12\right)^2x^{-3}
+\left(\frac{1.3}{2.4}\right)^2x^{-5}
+\left(\frac{1.3.5}{2.4.6}\right)^2x^{-7}+\text{etc.}\end{equation}
\begin{equation}\tag*{[15]}Q=\text{der Teil von }(xx-\cos\varphi^2)^{-\frac12},\text{ der von }\varphi\text{ unabhängig ist}\end{equation}
\begin{equation}\tag*{[16]}\begin{gathered}
=\frac1{\frac12\pi}\times\text{Wert des Integrals}\\
\int\surd\frac{1-rr}{xx-rr}dr\qquad\int\frac{dr}{\surd(1-rr)(xx-rr)}\\
\text{von }r=0\text{ bis }r=1\\
\text{wobei }x\text{ als konstant betrachtet wird}
\end{gathered}\end{equation}
\begin{equation}\tag*{[17]}\text{Setzt man }\frac12\frac{\surd x-1}{\surd x+1}=q\end{equation}
\noindent so ist der Zähler
\begin{equation}\tag*{[18]}=-A:\log.(q+2q^5+15q^9+150q^{13}\end{equation}
\begin{equation}\tag*{[19]}=-A:\log.\varphi q.\end{equation}
\noindent Die Koeffizienten der Reihe ergeben sich aus der Gleichung
\[\left(\varphi\surd\frac{q}{1+4qq}\right)^2=\varphi q\]
{\small\[\left(\text{Forsan }\varphi q=q+\frac{1.2}{1.1}q^5+\frac{1.2.5.6}{1.1.2.2}q^9+\frac{1.2.5.6.9.10}{1.1.2.2.3.3}q^{13}\right)\]}
\begin{equation}\tag*{[20]}M\surd(1-kk)=\frac{k\text{ Zähler für }\frac1k}{C}\quad\text{Beweis: GALEN}\end{equation}
\par\vfill\hfill24*
\clearpage
\SourceLeaf{195}\ArithmeticHead{188}{L}{ANALYSIS.\quad NACHLASS.}
\begin{equation}\tag*{[21]}\text{Beob[achtung:]}\qquad\frac{M\sin75^0}{M\sin15^0}=\surd3\end{equation}
{\small\begin{equation}\tag*{[22]}\left\{\begin{array}{rrrrl}
1&-4&+32&-176&\\
&&-12&+192&1-4zz+20z^4-64z^6\ldots=\text{Umfang der Ellipse}\\
&&&-80&
\end{array}\right.\end{equation}}
\NumberedItem{5}
\noindent [S. 12]
\begin{equation}\tag*{[24]}\left\{\begin{gathered}
\text{Setzt man das konstante Glied des Ausdrucks}\\
(1+\mu\cos\varphi^2)^{-\frac12}\\
=A,\text{ so gilt}\\
M\surd(1+\mu)=\frac1A
\end{gathered}\right.\end{equation}
\begin{equation}\tag*{[24]}\left\{\begin{gathered}
\text{Das konstante Glied des Ausdrucks }\left(hh-2\cos\varphi+\frac1{hh}\right)^{-\frac12}\\
\text{ist}=\frac1{\text{Mittel zwischen }h-\frac1h\text{ und }h+\frac1h}
\end{gathered}\right.\end{equation}
\begin{equation}\tag*{[25]}\begin{gathered}
\text{Wenn man sich }(\mu\mu-\cos\varphi^2)^{-\frac12}\text{ in die Reihe}\\
A+2B\cos2\varphi+\text{etc.}\\
\text{entwickelt denkt und Folgendes setzt}\\
A=F\mu,\ B=G\mu
\end{gathered}\end{equation}
\noindent so gilt
\begin{equation}\tag*{[26]}\left\{\begin{aligned}
F\frac12\left(\mu+\frac1\mu\right)&=2\mu F\mu\mu\\
G\frac12\left(\mu+\frac1\mu\right)&=\frac1\mu G\mu\mu+\frac1\mu F\mu\mu
\end{aligned}\right.\end{equation}
\par\indent Setzt man
\begin{equation}\tag*{[27]}\frac{Gx}{Fx}=Hx\qquad x,\ x',\ x''\text{ etc.}\end{equation}
\noindent so gilt
\begin{equation}\tag*{[28]}\begin{aligned}
Hx&=\frac1{2x'}+\frac1{4x'x''}+\frac1{8x'x''x'''}\text{ etc.}\\
&=\frac18x^{-2}+\frac1{16}x^{-4}+\frac{41}{8024}x^{-6}\text{ etc.}
\end{aligned}\end{equation}
\[Hxx=2xxH\frac12\left(x+\frac1x\right)-1\]
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{196}\ArithmeticHead{189}{R}{\scriptsize ENTWICKLUNG DER ARITHMETISCH-GEOMETRISCHEN MITTEL.}
{\small\begin{equation}\tag*{[29]}\left\{\begin{aligned}
&\frac{\partial\log.\left(\frac14s+\frac1{16}s^3+\left[\frac{17}{512}s^5+.\,.\right]\right)}{\partial s}\\
&\quad=\frac{1+\frac34[s^2]+\frac{85}{128}[s^4]+\frac{315}{512}[s^6]\ldots}
{s+\frac14[s^3]+\frac{17}{128}[s^5]+\frac{45}{512}[s^7]\ldots}\\
&\quad=\left[\frac1s\right]\left(1+\frac12[s^2]+\frac{13}{32}[s^4]+\frac{23}{64}[s^6]\ldots\right)
\end{aligned}\right.\end{equation}}
\NumberedItem{6}
\noindent [S. 13]
\[\begin{aligned}
x&=x\\
x'&=(x+\surd(xx-1))^2
\end{aligned}\]
{\small\[\begin{array}{rr|rr|rr}
\varphi&M\sin\varphi&\varphi&M\sin\varphi&\varphi&[M\sin\varphi]\\
0&0&&&&\\
5&0{,}4099431&35&0{,}7719980&65&0{,}9525779\\
10&0{,}5009995&40&0{,}8115373&70&0{,}9696118\\
15&0{,}5674713&45&0{,}8472130.8&75&0{,}9828890\\
20&0{,}6271771&50&0{,}8791266&80&0{,}9923894\\
25&0{,}6803557&55&0{,}9073216&85&0{,}9980965\\
30&0{,}7283955&60&0{,}93180839162&90&1{,}0000000
\end{array}\]}
\ClosingRule
\begin{equation}\tag*{[30]}\left\{\begin{aligned}
Me^x&=1+\frac12x+\frac3{16}xx+\frac5{96}x^3+\frac{11}{1024}x^4+\ldots\\
e^{-\frac12x}Me^x&=1+\frac1{16}xx+\frac1{3072}x^4+\frac{23}{737280}x^6+\ldots\\
&=M\frac12\left(e^{\frac12x}+e^{-\frac12x}\right)
\end{aligned}\right.\end{equation}
\begin{equation}\tag*{[31]}\text{Setzt man }M\sin\varphi=A-\alpha\cos2\varphi-\beta\cos4\varphi-\text{etc.}\end{equation}
\clearpage
\SourceLeaf{197}\ArithmeticHead{190}{L}{ANALYSIS.\quad NACHLASS.}
\[\begin{array}{r|r}
\text{für }\varphi=&\text{so ergibt sich }A-\gamma\cos2\varphi-\zeta\cos4\varphi\\
0^0&0{,}6212056\\
15&0{,}7566142\\
30&0{,}7832460\\
45&0{,}7991911\\
60&0{,}8103679\\
75&0{,}8168167\\
90&0{,}8189303
\end{array}\]
\[\frac1{M\sin60^0}=1{,}0731820072.\]
\ClosingRule
\NumberedItem{7}
\noindent [S. 13]
\begin{equation}\tag*{[32]}\frac14s+\frac1{16}s^3+\frac{17}{512}s^5+\ldots=z\end{equation}
\begin{equation}\tag*{[33]}\text{1)}\quad Ps=1+4zz+4z^4\quad *\quad+4z^8\end{equation}
\begin{equation}\tag*{[34]}=(2z+2z^9+2z^{25}+\ldots)^2+(1+2z^4+2z^{16}+\ldots)^2\end{equation}
\begin{equation}\tag*{[35]}\text{2)}\quad sPs=2(2z+2z^9+\ldots)\times(1+2z^4+2z^{16}+\ldots)\end{equation}
\begin{equation}\tag*{[36]}Px=1+\frac14xx+\frac{1.9}{4.16}x^4+\text{etc.}\end{equation}
\begin{equation}\tag*{[37]}Mc=\frac1{Ps}\end{equation}
{\small\begin{equation}\tag*{[38]}Ms=\frac{\pi}{-2Ps\times\log.\left(\frac14s+\frac1{16}s^3+\frac{17}{512}s^5+\frac{45}{2048}s^7+\frac{18893}{196608}s^9\right)}\end{equation}}
\begin{equation}\tag*{[39]}\begin{aligned}
\frac{Pc}{Ps}&=-\frac2\pi\log.\left(\frac14s+\frac1{16}s^3+\text{etc.}\right)\\
&=-\frac2\pi\log.\left(\frac14t-\frac1{16}t^3+\frac{17}{512}t^5-\frac{45}{2048}t^7+\text{etc.}\right).
\end{aligned}\end{equation}
\clearpage
\SourceLeaf{198}\ArithmeticHead{191}{R}{\scriptsize ENTWICKLUNG DER ARITHMETISCH-GEOMETRISCHEN MITTEL.}
\NumberedItem{8}
\noindent [S. 14]
\begin{equation}\tag*{[40]}\text{Setzt man }P\cos\varphi=N+a\cos2\varphi+b\cos4\varphi+\text{etc.}\end{equation}
\noindent so ergibt sich
\[\begin{aligned}
N&=1{,}393203\\
a&=0{,}581803\\
b&=0{,}309601\\
c&=0{,}209449\\
d&=0{,}157960\\
e&=0{,}126704
\end{aligned}\]
\[\begin{aligned}
-\frac1\pi\log.(1-\cos2\varphi)&=+0{,}220635\\
&\phantom{=}+0{,}636620\cos2\varphi\\
&\phantom{=}+0{,}318310\cos4\varphi\\
&\phantom{=}+0{,}212207\cos6\varphi\\
&\phantom{=}+0{,}159155\cos8\varphi\\
&\phantom{=}+0{,}127324\cos10\varphi
\end{aligned}\]
\[\begin{aligned}
a&=\frac12\left(\frac{5.5}{4.6}.\frac{9.9}{8.10}.\frac{13.13}{12.14}\text{ etc. bis ins Unendliche}\right)^2\\
b&=\frac29N\\
N&=\left(\frac{3.3.7.7.11.11.15}{2.4.6.8.10.12.14}\text{ etc. bis ins Unendliche}\right)^2
=2\frac{\varpi\varpi}{\pi\pi}
\end{aligned}\]
\[2aN=\frac{16}{\pi\pi}\qquad a=\frac4{\varpi\varpi}\]
\[\frac{\varpi}{\surd8}=\frac{4.6.8.10.12.14}{5.5.9.9.13.13}\text{ etc.}\]
\[\frac{\varpi}2=\frac32.\frac45.\frac76.\frac89.\frac{11}{10}.\frac{12}{13}\ldots\]
\NumberedItem{9}
{\small\begin{equation}\tag*{[41]}\begin{aligned}
&1+\left(\frac12\right)^3x^2+\left(\frac12.\frac34\right)^3x^4
+\left(\frac12.\frac34.\frac56\right)^3x^6+\text{etc.}\\
&=\left(1+\left(\frac14\right)^2x^2+\left(\frac14.\frac58\right)^2x^4
+\left(\frac14.\frac58.\frac9{12}\right)^2x^6+\text{etc.}\right)^2.
\end{aligned}\end{equation}}
\clearpage
\SourceLeaf{199}\ArithmeticHead{192}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\textit{Beweis.}\end{center}
\par\indent Man setze
\[1+\left(\frac14\right)^2x^4+\left(\frac14.\frac58\right)^2x^8+\text{etc.}=t\]
\noindent und es ergibt sich, setzt man
\[x(x^4-1)\frac{d^2t}{dx^2}+(3x^4-1)\frac{dt}{dx}+x^3t=R,\]
\[R=0.\]
\noindent Daraus folgt auch
\[0=x\frac{dR}{dx}+R;\]
\noindent und ebenso
\[0=2xt\frac{dR}{dx}+2\left(t+3x\frac{dt}{dx}\right)R,\]
\noindent woraus sich (nach der Entwicklung) ergibt
{\small\[\begin{aligned}
0={}&xx(x^4-1)\left(2t\frac{d^3t}{dx^3}+6\frac{dt}{dx}.\frac{d^2t}{dx^2}\right)\\
&+3x(3x^4-1)\left(2t\frac{d^2t}{dx^2}+2\frac{dt}{dx}.\frac{dt}{dx}\right)\\
&+(19x^4-1)2t\frac{dt}{dx}+8x^3tt
\end{aligned}\]}
\noindent oder, wenn man \(tt=u\) setzt,
{\small\[0=xx(x^4-1)\frac{d^3u}{dx^3}+3x(3x^4-1)\frac{d^2u}{dx^2}
+(19x^4-1)\frac{du}{dx}+8x^3u,\]}
\noindent und dieser Gleichung genügt, wie man findet,
\[u=1+\left(\frac12\right)^3x^4+\left(\frac{1.3}{2.4}\right)^3x^8+\text{etc.}\]
\noindent [S. 15]
\par\indent Da nun
\[t=\frac{\surd8}{\pi}\int\frac{dz}{{}^{4}\!\surd(1-z^4)(1-x^4z^4)}\]
\noindent von \(z=0\) bis \(z=1\) gilt, ergibt sich für \(x=1\)
\[t=\frac{\surd8}{\pi}.\frac{\varpi}2=\frac{\varpi}{\pi}\surd2\]
\noindent und somit
\[1+\left(\frac12\right)^2+\left(\frac{1.3}{2.4}\right)^3+\left(\frac{1.3.5}{2.4.6}\right)^3+\ldots
=2\frac{\varpi\varpi}{\pi\pi}.\]
\clearpage
\SourceLeaf{200}\ArithmeticHead{193}{R}{\scriptsize ENTWICKLUNG DER ARITHMETISCH-GEOMETRISCHEN MITTEL.}
\begin{center}\textit{Dasselbe auf andere Weise.}\end{center}
\par\indent Der Wert der Reihe
\[1+\left(\frac12\right)^3+\left(\frac{1.3}{2.4}\right)^3+\left(\frac{1.3.5}{2.4.6}\right)^3+\text{etc.}\]
\noindent ergibt sich
\[=\frac4{\pi\pi}\int\int\frac{d\varphi\,d\psi}{\surd(1-\cos\varphi^2\cos\psi^2)}\]
\noindent von \(\varphi=0\) bis \(\varphi=90^0\) und von \(\psi=0\) bis \(\psi=90^0\).
\par\indent Setzt man also
\[\cos\varphi\cos\psi=\cos v,\]
\noindent so ergibt sich derselbe Wert
\[=\frac4{\pi\pi}\int\int\frac{d\varphi\,dv}{\surd(\cos\varphi^2-\cos v^2)}\]
\noindent und zwar von \(v=0\) bis \(v=90^0\) und von \(\varphi=0\) bis \(\varphi=v\). Setzt man schließlich
\[\varphi+v=f,\ v-\varphi=g\]
\noindent so ergibt sich unser Ausdruck
\[=\frac2{\pi\pi}\int\int\frac{df\,dg}{\surd\sin f.\sin g}\]
\noindent von \(g=0\) bis \(g=90^0\) und von \(f=g\) bis \(f=180^0-g\).
Es lässt sich jedoch unschwer zeigen, dass das Integral denselben Wert annimmt, wenn man von \(f=0\) bis \(f=90^0\) und von \(g=0\) bis \(g=90^0\) integriert, woraus sich sein Wert ableiten lässt
\[=2\frac{\varpi\varpi}{\pi\pi},\]
\noindent wie oben.
\begin{flushright}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.65pt]
\draw (38,41)--(167,160)--(167,283)--(38,283)--cycle;
\draw (38,283)--(167,160);
\draw (38,51)--(49,51);
\draw (38,62)--(61,62);
\draw (38,71)--(71,71);
\draw (38,79)--(79,79);
\draw (38,89)--(90,89);
\draw (38,99)--(101,99);
\draw (38,106)--(109,106);
\draw (38,115)--(118,115);
\draw (38,124)--(128,124);
\draw (38,132)--(137,132);
\draw (38,142)--(148,142);
\draw (38,150)--(157,150);
\draw (38,159)--(166,159);
\draw (38,167)--(160,167);
\draw (38,177)--(149,177);
\draw (38,185)--(141,185);
\draw (38,195)--(130,195);
\draw (38,203)--(122,203);
\draw (38,214)--(110,214);
\draw (38,222)--(102,222);
\draw (38,232)--(91,232);
\draw (38,242)--(81,242);
\draw (38,251)--(72,251);
\draw (38,259)--(63,259);
\draw (38,268)--(54,268);
\draw (38,276)--(45,276);
\node[anchor=east,font=\small] at (37,40) {180};
\node[anchor=east,font=\small] at (36,167) {90};
\node[anchor=east,font=\small] at (36,219) {\(f\)};
\node[anchor=north,font=\small] at (103,284) {\(g\)};
\node[anchor=north west,font=\small] at (165,284) {90};
\end{tikzpicture}
\end{flushright}
\ClosingRule
\clearpage
\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{201}\NoSourceHead
\SourceGroup{V}
\HistoricTitle{[THEORIE DES LEMNISKATISCHEN SINUS\\IM ALLGEMEINSTEN SINN.]}
\HistoricCitation{[Aus der Scheda Ac, Varia Novbr. 1799, S.\ 26ff.}
\NumberedItem{1}
\noindent [S.\ 26]
\begin{center}\textit{Aufgabe.}\end{center}
\par\indent Setzt man
\[\frac{du}{\surd(1+\mu.\cos u)}=d\varphi,\]
\noindent sodass gilt
\[\varphi=u+A'\sin u+A''\sin2u+A'''\sin3u\text{ etc.,}\]
\noindent so bestimme man \(u\) durch eine Reihe der Form
\[u=\varphi+a'\sin\varphi+a''\sin2\varphi+a'''\sin3\varphi\text{ etc.}\]
\ClosingRule
\begin{equation*}\tag*{[1]}
\frac{\pi}{M\surd(1+\mu\mu)}=\varpi,\qquad
\frac{\pi}{\mu M\surd\left(1+\frac1{\mu\mu}\right)}=\varpi'
\end{equation*}
\begin{equation*}\tag*{[2]}
Sn\varpi=\frac{\pi}{\mu\varpi}\left(
\frac{4\sin n\pi}{e^{\frac12\frac{\varpi'}\varpi\pi}+e^{-\frac12\frac{\varpi'}\varpi\pi}}
-\frac{4\sin3n\pi}{e^{\frac32\frac{\varpi'}\varpi\pi}+e^{-\frac32\frac{\varpi'}\varpi\pi}}+\text{etc.}\right).
\end{equation*}
\NumberedItem{2}
\noindent [S.\ 26]
\begin{equation*}\tag*{[3]}
S\varphi=\frac{T\varphi}{W\varphi},\qquad T90^0=\surd\cos v,\qquad(\operatorname{tg}v=\mu)
\end{equation*}
\clearpage
\SourceLeaf{202}\ArithmeticHead{195}{R}{}
\fancyhead[C]{\scriptsize THEORIE DES LEMNISKATISCHEN SINUS IM ALLGEMEINSTEN SINN.}
\begin{equation*}\tag*{[4]}
W\varphi=\surd\frac\pi\varpi\,{}^4\!\surd\frac1{1+\mu\mu}
\left\{1+\frac{2\cos2n\pi}{e^{\frac{\varpi'}\varpi\pi}}+\frac{2\cos4n\pi}{e^{4\frac{\varpi'}\varpi\pi}}+\text{etc.}\right\},
\end{equation*}
\begin{equation*}\tag*{[5]}
\left[{}^4\!\surd\frac1{1+\mu^2}\surd\frac\pi\varpi\right]=\surd M\cos v
\end{equation*}
\begin{equation*}\tag*{[6]}
T\varphi=\surd\frac\pi\varpi\,{}^4\!\surd\frac1{\mu\mu(1+\mu\mu)}
\left\{\frac{2\sin n\pi}{e^{\frac14\frac{\varpi'}\varpi\pi}}-\frac{2\sin3n\pi}{e^{\frac94\frac{\varpi'}\varpi\pi}}+\text{etc.}\right\}
\end{equation*}
\noindent Konstantes Glied von \((Sn\varpi)^2\)
\begin{equation*}\tag*{[7]}
=\frac{8\pi\pi}{\mu\mu\varpi\varpi}
\left\{\frac{e^{-\frac{\varpi'}\varpi\pi}+4e^{-4\frac{\varpi'}\varpi\pi}+9e^{-9\frac{\varpi'}\varpi\pi}+\ldots}
{1+2e^{-\frac{\varpi'}\varpi\pi}+2e^{-4\frac{\varpi'}\varpi\pi}+\ldots}\right\}.
\end{equation*}
\ClosingRule
\noindent [S.\ 29]
{\small
\begin{equation*}\tag*{[8]}
\frac1{\operatorname{sin\,lemn}\varphi}=\frac\pi\varpi\left(\frac1{\sin\varphi}
-\frac4{e^\pi+1}\sin\varphi-\frac4{e^{3\pi}+1}\sin3\varphi-\frac4{e^{5\pi}+1}\sin5\varphi-\text{etc.}\right)
\end{equation*}}
\begin{equation*}\tag*{[9]}
\begin{aligned}
\frac1{P\varphi}=\frac\pi\varpi\Bigl(&\frac1{\sin\varphi}-4(e^{-2\pi}-e^{-6\pi}+e^{-12\pi}-\text{etc.})\sin\varphi\\
&-4(e^{-4\pi}-e^{-10\pi}+e^{-18\pi}-\text{etc.})\sin3\varphi\\
&-4(e^{-6\pi}-e^{-14\pi}+e^{-24\pi}-\text{etc.})\sin5\varphi\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\Bigr)
\end{aligned}
\end{equation*}
\ClosingRule
\NumberedItem{3}
\noindent S.\ 31]
\begin{equation*}\tag*{[10]}
\begin{aligned}
(T\varphi)^2={}&A(1+2e^{-2\frac{\varpi'}\varpi\pi}\cos4\varphi+2e^{-8\frac{\varpi'}\varpi\pi}\cos8\varphi+\text{etc.})\\
&-2B(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+e^{-\frac92\frac{\varpi'}\varpi\pi}\cos6\varphi+\text{etc.}),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[11]}
A=\frac{\cos v\surd M\cos v}{2\cos\frac12v},\quad B=\frac{\cos v\surd M\cos v}{2\sin\frac12v},
\end{equation*}
{\small
\begin{equation*}\tag*{[12]}
(W\varphi)^2=C(1+2e^{-2\frac{\varpi'}\varpi\pi}\cos4\varphi+\text{etc.})
+2D(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+\text{etc.})
\end{equation*}}
\par\hfill25\textsuperscript{*}
\clearpage
\SourceLeaf{203}\ArithmeticHead{196}{L}{ANALYSIS.\quad NACHLASS.}
\begin{equation*}\tag*{[13]}
\left\{\begin{aligned}
C&=\frac{(1+\cos v)\surd M\cos v}{2\cos\frac12v}=\cos\tfrac12v\surd M\cos v,\\
D&=\frac{(1-\cos v)\surd M\cos v}{2\sin\frac12v}=\sin\tfrac12v\surd M\cos v,
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[14]}
\begin{aligned}
&(1-\cos v)(T\varphi)^2+\cos v(W\varphi)^2\\
&\qquad=\frac{\cos v}{\cos\frac12v}\surd M\cos v
\left(1+2e^{-\frac{2\varpi'}\varpi\pi}[\cos4\varphi]+\ldots\right),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[15]}
\begin{aligned}
&-(1+\cos v)(T\varphi)^2+\cos v(W\varphi)^2\\
&\qquad=\frac{2\cos v}{\sin\frac12v}\surd M\cos v
\left(e^{-\frac12\frac{\varpi'}\varpi\pi}\cos2\varphi+\ldots\right),
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[16]}
\left\{\begin{aligned}
\bigl(T([\tfrac12]\varpi-\varphi)\bigr)^2&=\cos v\bigl((W\varphi)^2-(T\varphi)^2\bigr).\\
\bigl(W([\tfrac12]\varpi-\varphi)\bigr)^2&=\frac{\sin v^2(T\varphi)^2+\cos v^2(W\varphi)^2}{\cos v},
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[17]}
\begin{aligned}
&T\varphi W([\tfrac12\varpi-]\varphi)\\
&=\left[\frac{\sqrt{2\cos v.M\cos v}}{{}^4\!\surd\sin v}\right]
\Bigl\{2e^{-\frac18\frac{\varpi'}\varpi\pi}\sin\varphi
-2e^{-\frac98\frac{\varpi'}\varpi\pi}\sin3\varphi\\
&\hspace{13em}+2e^{-\frac{25}8\frac{\varpi'}\varpi\pi}\sin\varphi-\text{etc.}\Bigr\}.
\end{aligned}
\end{equation*}
\ClosingRule
\noindent [S.\ 32]
{\small
\[\begin{aligned}
(S\varphi)^2=P+2Q\Biggl\{&\frac{\cos2\varphi}{e^{\frac{\pi\varpi'}\varpi}-e^{-\frac{\pi\varpi'}\varpi}}
-\frac{2\cos4\varphi}{e^{2\frac{\varpi'\pi}\varpi}-e^{-2\frac{\varpi'\pi}\varpi}}\\
&+\frac{3\cos6\varphi}{[e^{3\frac{\varpi'\pi}\varpi}-e^{-3\frac{\varpi'\pi}\varpi}]}-\ldots\Biggr\}.
\end{aligned}\]}
\NumberedItem{4}
\noindent [S.\ 33]
\par\indent Für die Gleichung
\[\frac{dx}{\surd(1+\mu\mu xx)(1-xx)}+\frac{dy}{\surd(1+\mu\mu yy)(1-yy)}=0\]
\noindent lautet das vollständige Integral
\[\frac{y\surd(1+\mu\mu xx)(1-xx)+x\surd(1+\mu\mu yy)(1-yy)}{1+\mu\mu xxyy}=\text{Const.}\]
\clearpage
\SourceLeaf{204}\ArithmeticHead{197}{R}{}
\fancyhead[C]{\scriptsize THEORIE DES LEMNISKATISCHEN SINUS IM ALLGEMEINSTEN SINN.}
\noindent Setzt man also
\[\int\frac{dx}{\surd(1+\mu\mu xx)(1-xx)}=u\]
\noindent und
\[\begin{aligned}
x&=Fu\\1&=F\tfrac12\mathrm{II}\\y&=Fw\\
x'&=F(\tfrac12\mathrm{II}-u)\\y'&=F(\tfrac12\mathrm{II}-w)
\end{aligned}\]
\noindent so ergibt sich
\begin{equation*}\tag*{1)}
\frac{y\sqrt{1+\mu\mu xx.1-xx}+x\sqrt{1+\mu\mu yy.1-yy}}{1+\mu\mu xxyy}=F\overline{u+w}.
\end{equation*}
\noindent Setzt man daher \(y=1\), so ergibt sich
\[\surd\frac{1-xx}{1+\mu\mu xx}=F(\tfrac12\mathrm{II}+u)=F(\tfrac12\mathrm{II}-u)=Gu=x'\]
\noindent und
\[1=xx+x'x'+\mu\mu xx x'x'\quad.\quad.\quad.\quad\mathrm I\]
\[\frac{yx'+xy'+\mu\mu xx'(xy+x'y')}{1+\mu\mu xxyy}=F\overline{u+w}.\]
\NumberedItem{5}
\noindent [S.\ 34]
\par\indent Sei
\begin{equation*}\tag*{[18]}
\frac1{e^{\frac\pi2.\frac{M\cos\varphi}{M\sin\varphi}}}=z
\end{equation*}
\begin{align*}
1+2z^4+2z^{16}+2z^{36}+\ldots&=p\tag*{[19]}\\
2z+2z^9+2z^{25}+\ldots&=q\tag*{[20]}
\end{align*}
\noindent so gilt
\begin{equation*}\tag*{[21]}
\left\{\begin{aligned}
\frac1{M\cos\varphi}&=pp+qq\\
\frac{\sin\varphi}{M\cos\varphi}&=2pq\\
\frac{\cos\varphi}{M\cos\varphi}&=pp-qq
\end{aligned}\right.
\end{equation*}
\clearpage
\SourceLeaf{205}\ArithmeticHead{198}{L}{ANALYSIS.\quad NACHLASS.}
\[\mu=\operatorname{tg}\varphi\]
\begin{equation*}\tag*{[22]}
\left\{\begin{aligned}
\varpi&=\frac{\pi\cos\varphi}{M\cos\varphi},\\
\varpi'&=\frac{\pi\cos\varphi}{M\sin\varphi},
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[23]}
\frac\pi2.\frac{M\dfrac{pp-qq}{pp+qq}}{M\dfrac{2pq}{pp+qq}}=\log.\frac1z
\end{equation*}
\begin{equation*}\tag*{[24]}
\frac{\cos\frac12\varphi}{\surd M\cos\varphi}=p,\quad
\frac{\sin\frac12\varphi}{\surd M\cos\varphi}=q.
\end{equation*}
\par\indent Wird \(\psi\) so gewählt, dass gilt
\[\sin\psi=\operatorname{tg}\tfrac12\varphi^2,\]
\noindent so gilt
\begin{equation*}\tag*{[25]}
\frac1{e^{\frac\pi2.\frac{M\cos\psi}{M\sin\psi}}}=z^2
\end{equation*}
\begin{equation*}\tag*{[26]}
\left\{\begin{aligned}
p'&=\tfrac12\surd(pp+qq)+\tfrac12\surd(pp-qq)\\
q'&=\tfrac12\surd(pp+qq)-\tfrac12\surd(pp-qq)\\
&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.
\end{aligned}\right.
\end{equation*}
\ClosingRule
\NumberedItem{6}
\noindent [S.\ 35]
\[\frac1{\surd(1-\mu\mu\sin\varphi^2)}=A-2A'\cos2\varphi+2A''\cos4\varphi-\text{etc.}\]
\[A=1+\frac12.\frac12\mu\mu+\frac{1.1.3.3}{2.2.4.4}\mu^4+\frac{1.1.3.3.5.5}{2.2.4.4.6.6}\mu^6+\text{etc.}\]
\[A'=\frac18\mu^2+\frac3{32}\mu^4+\frac{75}{1024}\mu^6\ldots\]
\[\frac{\partial A'\mu\mu}{\partial\mu}=\frac12\mu^3+\frac{1.1.3.3}{2.2.4.4}\mu^5\times4+\ldots=\mu\mu\frac{\partial A}{\partial\mu}.\]
\ClosingRule
\clearpage\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\SourceLeaf{206}\ArithmeticHead{199}{R}{}
\fancyhead[C]{\scriptsize THEORIE DES IM ALLGEMEINSTEN SINN AUFGEFASSTEN LEMNISKATISCHEN SINUS.}
\NumberedItem{7}
\noindent [S.\ 37]
\[\operatorname{sl}n\varpi=\operatorname{t[ang]}u\pi\]
\[\frac\pi\varpi du=\operatorname{cl}n\varpi dn\]
\[\operatorname{cl}n\varpi=\frac\pi\varpi\left(\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\operatorname{c[o]s}n\pi+\ldots\right)\]
\[\pi u=\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\sin n\pi
+\frac13.\frac4{e^{\frac32\pi}+e^{-\frac32\pi}}\sin3n\pi+\text{etc.}\]
\par\hfill Bew[iesen.]
\[1+2p\cos\varphi+2pp\cos2\varphi+\text{etc.}=\frac{\frac1p-p}{\frac1p+p-2\cos\varphi}\]
\[1-2p\cos\varphi+2pp\cos2\varphi-\text{etc.}=\frac{\frac1p-p}{\frac1p+p+2\cos\varphi}\]
\[p\cos\varphi+p^3\cos3\varphi+\text{etc.}=\frac{\left(\frac1p-p\right)\cos\varphi}{\left(\frac1p+p\right)^2-4\cos\varphi^2}\]
\[2p\sin\varphi+\frac23p^3\sin3\varphi+\text{etc.}=\operatorname{Arctg}\frac{2\sin\varphi}{\frac1p-p}\]
\[\frac12\pi u=\operatorname{Arctg}\frac{2\sin\varphi}{e^{\frac12\pi}-e^{-\frac12\pi}}
-\operatorname{Arctg}\frac{2\sin\varphi}{e^{\frac32\pi}-e^{-\frac32\pi}}+\text{etc.}\]
\ClosingRule
\clearpage
\SourceLeaf{207}\ArithmeticHead{200}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{8}
\noindent [S.\ 37]
\begin{center}\textbf{Aufgabe.}\end{center}
\par\indent Die Reihe summieren
\[\begin{aligned}
&\left(\frac1{x+\frac1x}\right)^2+\left(\frac1{x^3+\frac1{x^3}}\right)^2
+\left(\frac1{x^5+\frac1{x^5}}\right)^2\ldots\\
&\qquad=\frac{\dfrac1{xx}+\dfrac4{x^8}+\dfrac9{x^{18}}+\dfrac{16}{x^{32}}\ldots}
{1+\dfrac2{xx}+\dfrac2{x^8}+\dfrac2{x^{18}}\ldots}
\end{aligned}\]
\ClosingRule
\noindent [S.\ 38]
\[{}'S\varphi=\frac1{GS\varphi+H\frac1{S\varphi}}\qquad\sin v=\operatorname{tg}\frac12{}'v^2\]
\begin{equation*}\tag*{1)}G+H=1\end{equation*}
\begin{equation*}\tag*{2)}
\begin{aligned}
&\surd\left(\frac1{\sin{}'v\operatorname{tang}{}'v}-\frac1{\operatorname{tang}{}'v}\right)
\times\surd\left(\frac1{\sin v\operatorname{tg}v}-\frac1{\operatorname{tg}v}\right)\times\\
&\qquad\left(G+H\frac1{\dfrac1{\sin v\operatorname{tg}v}-\dfrac1{\operatorname{tg}v}}\right)=1
\end{aligned}
\end{equation*}
\[\frac{1+\cos{}'v}2=H\]
\[\frac{1-\cos{}'v}2=G.\]
\ClosingRule
\noindent [S.\ 39]
\[\begin{aligned}
\operatorname{sl}\left(\tfrac12\varpi+(\tfrac12+k)\varpi'\varepsilon\right)
&=-\operatorname{cl}(\tfrac12+k)\varpi'\varepsilon\\
&=-\frac1{c'(\frac12+k)\varpi'}=\frac1{s'k\varpi'}
\end{aligned}\]
\[\frac1{\operatorname{sl}\left(\frac12\varpi+(\frac12+k)\varpi'\varepsilon\right)+u}=s'(k\varpi'-u\varepsilon)\]
\[\frac{\partial s}{\partial\varphi}=\surd(1-xx)\surd\left(1+\frac{xx}{\mu\mu}\right)\]
\clearpage
\SourceLeaf{208}\ArithmeticHead{201}{R}{}
\fancyhead[C]{\scriptsize THEORIE DES IM ALLGEMEINSTEN SINN AUFGEFASSTEN LEMNISKATISCHEN SINUS.}
{\small
\[\begin{array}{c|c|c}
\frac12\varpi+(\frac12+k)\varpi'\varepsilon&0&
\frac12\left(e^{(\frac12+k)\frac{\varpi'}\varpi\pi}+e^{-(\frac12+k)\frac{\varpi'}\varpi\pi}\right)\\[1.2em]
\frac12\varpi+(\frac12+k)\varpi'\varepsilon+u&\mp u\varepsilon&
.\quad.\quad.\quad.\quad.\quad.\qquad\qquad+\nu
\end{array}\]}
\ClosingRule
\[\begin{aligned}
(P\varphi)^2={}&\frac{\surd\frac\pi\varpi}{2^{\frac74}\cos\frac18\pi}
\left(1+2e^{-2\pi}\cos4\varphi+2e^{-8\pi}\cos8\varphi+\text{etc.}\right)\\
&-\frac{\surd\frac\pi\varpi}{2^{\frac74}\sin\frac18\pi}
\left(2e^{-\frac12\pi}\cos2\varphi+2e^{-\frac92\pi}\cos6\varphi
+2e^{-\frac{25}2\pi}\cos10\varphi+\text{etc.}\right)
\end{aligned}\]
\[\begin{aligned}
(Q\varphi)^2={}&2^{\frac34}\cos\frac18\pi\surd\frac\pi\varpi
\left(1+2e^{-2\pi}\cos4\varphi+\ldots\right)\\
&+2^{\frac34}\sin\frac18\pi\surd\frac\pi\varpi
\left(2e^{-\frac12\pi}\cos2\varphi+\text{etc.}\right)
\end{aligned}\]
\NumberedItem{9}
\noindent [S.\ 40]
\par\indent Die Reihe
\[1-x-x^3+x^6+x^{10}-\text{etc.}\]
\noindent scheint sich aus der Entwicklung des unendlichen Produkts zu ergeben
{\small
\[(1-x)(1-x^3)(1-x^5)(1-x^7)(1-x^9)\ldots(1-x^4)(1-x^8)(1-x^{12})\ldots\]}
\par\indent Mit der Festlegung
\[(1-z)(1-zz)(1-z^3)\ldots=\Pi z\]
\noindent gilt
\begin{equation*}\tag*{1)}\frac{\Pi z\Pi z^4}{\Pi z^2}=1-z-z^3+z^6+z^{10}\ldots\end{equation*}
\begin{equation*}\tag*{2)}\frac{\Pi z\Pi z}{\Pi z^2}=1-2z+2z^4-2z^9+2z^{16}-\text{etc.}\end{equation*}
\begin{equation*}\tag*{3)}\frac{(\Pi zz)^2}{\Pi z}=1+z+z^3+[z^6+z^{10}+\ldots]\end{equation*}
{\small
\[\begin{aligned}
(\Pi z)^3={}&(1-z-z^3+z^6+z^{10}\ldots)(1-2z+2z^4-2z^9+2z^{16}\ldots)\\
&\qquad(1-2z^2+2z^8-2z^{18}\ldots)\\
={}&(1+z+z^3+z^6\ldots)(1-2z+2z^4\ldots)^2
\end{aligned}\]}
\par\noindent X1.\hfill26
\clearpage
\SourceLeaf{209}\ArithmeticHead{202}{L}{ANALYSIS.\quad NACHLASS.}
\[p=\frac{(\Pi(-z^4))^2}{\Pi z^8};\quad
q=\frac{2z\Pi(-z^8)\Pi z^{32}}{\Pi z^{16}}=\frac{2z(\Pi z^{16})^2}{\Pi z^8}\]
\[\begin{array}{c|c}
\begin{aligned}
p-q&=\frac{\Pi z.\Pi z}{\Pi z^2}\\[.8em]
p+q&=\frac{\Pi(-z)\Pi(-z)}{\Pi zz}\\[.8em]
\frac{\Pi z\Pi(-z)}{\Pi zz}&=\frac{\Pi zz\Pi zz}{\Pi z^4}
\end{aligned}
&\begin{aligned}
q&=\frac{2z\Pi z^{16}\Pi z^{16}}{\Pi z^8}\\[.8em]
p&=\frac{(\Pi z^8)^5}{(\Pi z^4)^2(\Pi z^{16})^2}\\[.8em]
p-q&=\frac{\Pi z\Pi z}{\Pi zz}\\[.8em]
p+q&=\frac{(\Pi zz)^5}{(\Pi z)^2(\Pi z^4)^2}
\end{aligned}
\end{array}\]
\[\frac1{M\cos\varphi}=\frac{(\Pi z^4)^6}{(\Pi zz)^4}\quad\text{\textit{Demonstr.}}\]
\NumberedItem{10}
\noindent [S.\ 41]
\par\indent Wenn
\[\begin{aligned}
&(1-a^2z^2)(1-a^2z^4)(1-a^2z^6)\ldots\left(1-\frac1{a^2}z^2\right)\left(1-\frac1{a^2}z^4\right)\ldots\\
&\hspace{15em}\times\left(a-\frac1a\right)
\end{aligned}\]
\noindent der Annahme nach Folgendes ergibt:
\[P\left(a-\frac1a\right)+Q\left(a^3-\frac1{a^3}\right)+R\left(a^5-\frac1{a^5}\right)\ldots,\]
\noindent so ergibt
{\small
\[\begin{gathered}
(1-a^2z^4)(1-a^2z^6)\ldots\times\left(1-\frac1{aa}\right)\left(1-\frac1{a^2}zz\right)\ldots\times\left(az-\frac1{az}\right)\\
P\left(az-\frac1{az}\right)+Q\left(a^3z^3-\frac1{a^3z^3}\right)+\text{etc.}
\end{gathered}\]}
\noindent Daher
\[\begin{aligned}
&\frac{1-aazz}{1-\frac1{aa}}\left(P\left(az-\frac1{az}\right)+Q\left(a^3z^3-\frac1{a^3z^3}\right)+\text{etc.}\right)
\times\frac{a-\frac1a}{az-\frac1{az}}\\
&\qquad=P\left(a-\frac1a\right)+Q\left(a^3-\frac1{a^3}\right)\ldots
\end{aligned}\]
\noindent Daraus folgt
\[Q=zzP,\quad R=z^4Q,\quad S=z^6R\text{ etc.}\]
\ClosingRule
\clearpage\endgroup

\begingroup
\setlength{\headheight}{25pt}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{[*)}
\SourceLeaf{210}\ArithmeticHead{203}{R}{}
\fancyhead[C]{\scriptsize THEORIE DES IM ALLGEMEINSTEN SINN VERSTANDENEN LEMNISKATISCHEN SINUS.}
\[\frac{(\Pi z^4)^6}{(\Pi zz)^4}=\frac1{M\cos\zeta};\quad
\frac{(\Pi y^4)^6}{(\Pi yy)^4}=\frac1{M\cos\eta}\quad\text{[*)]}\]
\footnotetext{In der Handschrift steht links vom Gleichheitszeichen beide Male \(M\) statt \(\Pi\).]}
\[\boxed{\begin{gathered}
\frac{(\Pi y^2)^6(\Pi z)^4}{(\Pi z^2)^6(\Pi y)^4}=-\frac{\log z}\pi=-\frac\pi{\log y}\\[.7em]
\log y\log z=\pi\pi
\end{gathered}}\]
\NumberedItem{11}
\noindent [S.\ 42]
{\small
\[\begin{aligned}
(P\varphi)^2&=0{,}3522376226\;6118372314&&=A\\
&-0{,}3535519576\;3585935635\cos2\varphi&&=2B[e^{-\frac12\pi}]\\
&+0{,}0013155679\;2352259042\cos4\varphi&&=2Ae^{-2\pi}\\
&-0{,}0000012329\;5741446398\cos6\varphi&&=2B[e^{-\frac12\pi}]e^{-4\pi}\\
&+0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,.\;0856752170\cos8\varphi&&=2Ae^{-8\pi}\\
&-0{,}.\,.\,.\,.\,.\,.\,.\,.\,.\,.\; .\,.\,.\,.\,.\,.\;1494\cos10\varphi&&=2B[e^{-\frac12\pi}]e^{-12\pi}
\end{aligned}\]}
\[\begin{aligned}
(P\varphi)^2={}&A(1+2e^{-2\pi}\cos4\varphi+2e^{-8\pi}\cos8\varphi+2e^{-18\pi}\cos12\varphi\text{ etc.})\\
&-2B(e^{-\frac12\pi}\cos2\varphi+e^{-\frac92\pi}\cos6\varphi+e^{-\frac{25}2\pi}\cos10\varphi\text{ etc.})
\end{aligned}\]
\[B=(1+\surd2)A,\quad
A=\frac{\surd\frac\pi\varpi}{\cos22\frac12{}^0\surd8[{}^4\!\surd2]}.\]
\noindent [S.\ 43]
\[0=\frac{2^{\frac14}\cos0{,}25}{\surd\frac\pi\varpi}A-\frac{2^{\frac14}\sin0{,}25}{\surd\frac\pi\varpi}B\]
\[\surd\frac12=\frac{2^{\frac14}\cos0{,}25}{\surd\frac\pi\varpi}A+\frac{2^{\frac14}\sin0{,}25}{\surd\frac\pi\varpi}B\]
\[A=2^{-\frac74}\frac{\surd\frac\pi\varpi}{\cos0{,}25},\quad
B=2^{-\frac74}\frac{\surd\frac\pi\varpi}{\sin0{,}25}.\]
\par\hfill26\textsuperscript{*}
\clearpage
\SourceLeaf{211}\ArithmeticHead{204}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{12}
\par\indent Wenn
\[\begin{aligned}
&(1+ax)(1+ax^3)(1+ax^5)\ldots\left(1+\frac xa\right)\left(1+\frac{x^3}a\right)\left(1+\frac{x^5}a\right)\ldots=K
\end{aligned}\]
\noindent der Annahme nach Folgendes ergibt:
\[+\frac R{aa}+\frac Qa+P+Qa+Raa+\ldots,\]
\noindent so ergibt sich
{\small
\[\begin{gathered}
(1+ax^3)(1+ax^5)\ldots\left(1+\frac1{ax}\right)\left(1+\frac xa\right)\ldots
=K\times\frac{1+\frac1{ax}}{1+ax}\;\text{[*)]}\\
\ldots+\frac R{x^4}\frac1{aa}+\frac Q{xx}\frac1a+P+Qxxa+Rx^4aa+\ldots
\end{gathered}\]}
\footnotetext{In der Handschrift stehen links vom Gleichheitszeichen statt der positiven Vorzeichen negative.]}
\noindent Also]
\[\begin{aligned}
[K]&=\ldots\frac R{x^3}.\frac1a+\frac Qx+Pxa+Qx^3aa+\text{etc.}\\
&=\ldots Q\left[\frac1a+\right]P[+]Q[a+]R[aa+\ldots]\\
&=P\left(1+x\left(a+\frac1a\right)+x^4\left(aa+\frac1{aa}\right)+x^9\left(a^3+\frac1{a^3}\right)\ldots\right).
\end{aligned}\]
\ClosingRule
\par\indent Wenn sich aus dem Quadrat [von \(K\)] Folgendes ergibt:
\[+\frac Qa+P+Qa\text{ etc.,}\]
\noindent so gilt
{\small
\[\begin{gathered}
[\ldots+]\frac P{xxaa}[+]\frac Q{xxa}[+]\frac R{xx}[+]\frac S{xx}a[+]\frac T{xx}[aa+\ldots]\\
{}[=\ldots+]\frac R{x^4aa}[+]\frac Q{xxa}[+]P[+]Qxxa[+]Rx^4[aa+\ldots]
\end{gathered}\]}
\noindent [Also]
{\small
\[\begin{aligned}
[K^2={}]P[+]&Q\left[\left(a+\frac1a\right)+\right]Pxx\left[\left(aa+\frac1{aa}\right)+\right]
Qx^4\left[\left(a^3+\frac1{a^3}\right)+\right]\\
&Px^8\left[\left(a^4+\frac1{a^4}\right)+\right]Qx^{12}\left[\left(a^5+\frac1{a^5}\right)+\right]
Px^{18}\left[\left(a^6+\frac1{a^6}\right)+\text{etc.}\right]
\end{aligned}\]}
\clearpage
\SourceLeaf{212}\ArithmeticHead{205}{R}{}
\fancyhead[C]{\scriptsize THEORIE DES IM ALLGEMEINSTEN SINN VERSTANDENEN LEMNISKATISCHEN SINUS.}
\NumberedItem{13}
\noindent [S.\ 45]
\[\begin{aligned}
T&=0&\varphi&=k\varpi+\tfrac12l\varpi'\surd-1\\
W&=0&\varphi&=(k+\tfrac12)\varpi+(l+\tfrac12)\varpi\surd-1
\end{aligned}\]
{\small
\[\begin{aligned}
Tn\varpi={}&\frac\varpi\pi\sin n\pi
\left(1+\frac{4\sin n\pi^2}{\left(e^{\frac{\varpi'}\varpi\pi}-e^{-\frac{\varpi'}\varpi\pi}\right)^2}\right)\\
&\quad\left(1+\frac{4\sin n\pi^2}{\left(e^{2\frac{\varpi'}\varpi\pi}-e^{-2\frac{\varpi'}\varpi\pi}\right)^2}\right)\ldots
\end{aligned}\]}
\[Qn\varpi=\left(1-\frac{4\sin n\pi}{\left(e^{\frac12\frac{\varpi'}\varpi\pi}+e^{\frac12\frac{\varpi'}\varpi\pi}\right)^2}\right)\ldots\]
\ClosingRule
\[\begin{aligned}
&\sin\varphi\left(1-\frac{2\cos\varphi}{x+x^{-1}}\right)\left(1+\frac{2\cos\varphi}{x+x^{-1}}\right)
\left(1-\frac{2\cos\varphi}{xx+x^{-2}}\right)(1+\ldots)\text{ etc.}\\
&\qquad=\frac{\dfrac{\sin\varphi}{x^{\frac14}}-\dfrac{\sin3\varphi}{x^{\frac94}}+\dfrac{\sin5\varphi}{x^{\frac{25}4}}\ldots}
{\dfrac1{x^{\frac14}}+\dfrac1{x^{\frac94}}+\dfrac1{x^{\frac{25}4}}\ldots}
\end{aligned}\]
\noindent [S.\ 46]
\[\begin{aligned}
&\left(1-\frac{2\cos2\varphi}{xx+\frac1{xx}}\right)
\left(1-\frac{2\cos2\varphi}{x^6+\frac1{x^6}}\right)
\left(1-\frac{2\cos2\varphi}{x^{10}+\frac1{x^{10}}}\right)\text{ etc.}\\
&\qquad=\frac{1-\dfrac{2\cos2\varphi}{xx}+\dfrac{2\cos4\varphi}{x^8}-\dfrac{2\cos6\varphi}{x^{18}}+\text{etc.}}
{1+\dfrac2{x^8}+\dfrac2{x^{32}}+\text{etc.}}
\end{aligned}\]
\[\frac{x^4+1}{x^4+2xx+1}.\frac{x^{12}+1}{x^{12}+2x^6+1}\ldots
=\frac{1-\dfrac2{x^8}+\dfrac2{x^{32}}-\text{etc.}}{1+\dfrac2{x^2}+\dfrac2{x^8}+\text{etc.}}\]
\ClosingRule
{\small
\[\begin{aligned}
&1+2y+2y^4+2y^9+\ldots\\
&\qquad=\frac{(1+y)^2(1+y^3)^2(1+y^4)^2(1+y^5)^2(1+y^7)^2\ldots}
{(1+yy)(1+y^6)(1+y^8)(1+y^{10})(1+y^{14})\ldots}.
\end{aligned}\]}
\clearpage
\SourceLeaf{213}\ArithmeticHead{206}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{14}
\noindent [S.\ 51]
\[x=e^{\frac12\frac{\varpi\pi}{\varpi'}};\quad a=\cos\varphi+\varepsilon\sin\varphi\]
{\small
\[T\varphi=\frac\varpi\pi\sin\varphi\,
\frac{\begin{gathered}(1-x^4a^2)(1-x^8a^2)(1-x^{12}a^2)\ldots\\
\left(1-\frac{x^4}{a^2}\right)\left(1-\frac{x^8}{a^2}\right)\left(1-\frac{x^{12}}{a^2}\right)\text{ etc.}\end{gathered}}
{(1-x^4)^2(1-x^8)^2(1-x^{12})^2\text{ etc.}}\]
\[W\varphi=\frac{\begin{gathered}(1+xxaa)(1+x^6aa)(1+x^{10}aa)\ldots\\
\left(1+\frac{x^2}{aa}\right)\left(1+\frac{x^6}{a^3}\right)\left(1+\frac{x^8}{a^3}\right)\text{ etc.}\end{gathered}}
{(1+x^2)^2(1+x^6)^2(1+x^{10})^2\text{ etc.}}.\]
}
\ClosingRule
\begin{center}
Die lemniskatischen Funktionen zu untersuchen,\\
hatten wir 1797. Januar. 8. begonnen.
\end{center}
\par\bigskip\centerline{\rule{.35\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{214}\NoSourceHead
\SourceGroup{VI}
\HistoricTitle{DIFFERENTIATION DER\\ARITH[METISCH]-GEOM[ETRISCHEN] MITTEL.}
\HistoricCitation{[Aus Scheda Ae, Varia, Julius 1800, S.\ 6.]}
\begin{center}1.\end{center}
\par\indent Da für jeden Wert von \(n\) gilt
\[M(x+nx,\;y+ny)=M(xy)+nM(x,y)\]
\noindent ergibt sich durch Differentiation nach \(n\)
\[\begin{aligned}
\frac{dM(x+nx,y+ny)}{dn}
&=\frac{dM(x+nx,y+ny)}{d(x+nx)}.\frac{d(x+nx)}{dn}\\
&\quad+\frac{dM(x+nx,y+ny)}{d(y+ny)}.\frac{d(y+ny)}{dn}=M(x,y)
\end{aligned}\]
\noindent oder
\[\frac{x\,dM(x,y)}{dx}+\frac{y\,dM(x,y)}{dy}=M(x,y).\]
\begin{center}2.\end{center}
\par\indent Ferner gilt
\begin{equation*}\tag*{(1)}
\frac{dM(x,y)}{dx}=\frac12\frac{dM(x,y)}{dx'}+\frac12\frac{y'}x\frac{dM(x,y)}{dy'}
\end{equation*}
\begin{equation*}\tag*{(2)}
\frac{dM(x,y)}{dy}=\frac12\frac{dM(x,y)}{dx'}+\frac12\frac{y'}y\frac{dM(x,y)}{dy'}.
\end{equation*}
\noindent Somit folgt aus (1)
{\small
\[\begin{aligned}
\frac{dM(x,y)}{dx}&=\frac12\frac Mx+\frac12\left(1-\frac{x'}x\right)\frac{dM(x',y')}{dx'}\\
&=M\left(\frac1{2x}+\frac14\frac1{xx'}(x-x')+\frac18\frac1{xx'x''}(x-x')(x'-x'')\ldots\right)
\end{aligned}\]}
\clearpage\SourceLeaf{215}\ArithmeticHead{208}{L}{ANALYSIS.\quad NACHLASS.}
{\small
\[\begin{aligned}
\frac{dM(x,y)}{dx}&=\frac12.\frac Mx+\frac{2x'(x'x'-y'y')}{x(xx-yy)}.\frac{dM(x',y')}{dx'}\\
&=\frac M{2x}\left(1+\frac{2(x'x'-y'y')}{xx-yy}+\frac{4(x''x''-y''y'')}{xx-yy}\ldots\right)
\end{aligned}\]
\[\begin{aligned}
\frac{dM(x,y)}{dy}&=\frac12.\frac M{x'}+\frac12\left(\frac{y'}y-\frac{y'}{x'}\right)\frac{dM(x',y')}{dy'}\\
&=\frac12.\frac M{x'}+\frac{2y'}y.\frac{x'x'-y'y'}{xx-yy}.\frac{dM(x',y')}{dy'}\\
&=\frac12.\frac M{x'}\left(1+2\frac{y'(x'x'-y'y')}{y(xx-yy)}+4\frac{y''(x''x''-y''y'')}{y(xx-yy)}\ldots\right)
\end{aligned}\]
\[dM(x,y)=M\times
\begin{array}{@{}l@{}}
dx\times\dfrac1{2x(xx-yy)}\{xx-yy+2(x'x'-y'y')+4(\ldots\quad\}\\[1.2em]
dy\times\dfrac1{2y(xx-yy)}\{xx-yy-2(x'x'-y'y')-4(\ldots\quad\}
\end{array}\]
}
\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{216}\NoSourceHead
\SourceGroup{VII}
\HistoricTitle{ALGORITHMEN ZU DEN AR[ITHMETISCH]-GE[OMETRISCHEN]\\MITTELN.}
\HistoricCitation{[Aus Scheda Af, Mémoires de Mathematique, Bronsuic 1801.]}
\NumberedItem{1}
\noindent [S.\ 11]
\[\boxed{\begin{gathered}
\begin{array}{ll}
a&b\\[.3em]
a'=\frac12(a+b)&b'=\surd ab\\[.3em]
a''=\frac12(a'+b')&b''=\surd a'b'\\[.3em]
a'''=\frac12(a''+b'')&b'''=\surd a''b''
\end{array}\\
\text{etc.}\\[.3em]
a^\infty=b^\infty=M(a,b)
\end{gathered}}\]
\[\boxed{\begin{gathered}
\begin{array}{ll}
A=a&B=\surd(aa-bb)\\[.3em]
A'=\frac12(A+B)&B'=\surd AB\\[.3em]
A''=\frac12(A'+B')&B''=\surd A'B'\\[.3em]
A'''=\frac12(A''+B'')&B'''=\surd A''B''
\end{array}\\
\text{etc.}\\[.3em]
A^\infty=B^\infty=M(A,B)
\end{gathered}}\]
\[\boxed{4(a'-b')(a'+b')=8(a'-b')a''=(a-b)^2}\]
\par\noindent X1.\hfill27
\clearpage\SourceLeaf{217}\ArithmeticHead{210}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
{\small
\begin{equation*}\tag*{[1]}
\begin{aligned}
z&=\frac14\frac BA\frac a{a'}\surd\frac{a'}{a''}\;{}^4\!\surd\frac{a''}{a'''}\ldots\\
&=\frac{\frac14B}{\surd(a'\surd(a''\surd(a'''\surd(a^{\mathrm{IV}}\ldots\surd(a^n\ldots a^\infty)))))}
\end{aligned}
\end{equation*}
\[\begin{aligned}
\log z={}&\log B-\log4-\tfrac12(\log a'+\tfrac12(\log a''+\tfrac12(\log a'''+\tfrac12(\log a^{\mathrm{IV}}+\ldots\\
&\qquad\ldots+\tfrac12(\log a^n+\ldots+\log a^\infty)))))
\end{aligned}\]}
\begin{equation*}\tag*{[2]}z=e^{-\frac\pi2.\frac{M(a,b)}{M(A,B)}}\end{equation*}
\begin{equation*}\tag*{[3]}
\log\operatorname{brigg}\left(\log\frac1z\right)+0{,}1660958116=\log M(a,b)-\log M(A,B)
\end{equation*}
{\small
\begin{equation*}\tag*{[4]}
\frac{\partial z}z=\frac{\partial B(M(a,b))^2}{Bbb}
=\frac\pi2\frac{M(a,b)\partial M(A,B)-M(A,B)\partial M(a,b)}{M(A,B)^2}
\end{equation*}}
\begin{equation*}\tag*{[5]}ff=\frac{z\partial B}{Bbb\partial z}\end{equation*}
\[2ff'=\frac1{Bbb}-\frac{z\partial B}{BBbb\partial z}+\frac{2z\partial B}{b^4\partial z}-\]
\NumberedItem{3}
\[1+2zz+2z^8+2z^{18}\ldots=p=\surd\frac a{M(a,b)},\]
\[1-2zz+2z^8-2z^{18}\ldots=q=\surd\frac b{M(a,b)},\]
\[2z^{\frac12}+zz^{\frac92}+2z^{\frac{25}2}+\text{etc.}=r=\surd\frac B{M(a,b)}.\]
\[p^4=q^4+r^4\]
{\small
\[\begin{aligned}
p^4-2r^4=q^4-r^4=2q^4-p^4
&=1-24\left(\frac{zz}{1+zz}+\frac{3z^6}{1+z^6}+\frac{5z^{10}}{1+z^{10}}+\text{etc.}\right)\\
&=1-12z\frac{\partial(1+zz)(1+z^6)(1+z^{10})\ldots}{(1+zz)(1+z^6)(1+z^{10})\ldots}.
\end{aligned}\]}
\[\text{jenes Produkt}={}^6\!\surd\frac{2z^{\frac12}pp}{qr}
={}^6\!\surd\frac{2z^{\frac12}a}{\surd bB}={} ^{12}\!\surd\frac{4zaa}{bB}.\]
\clearpage\SourceLeaf{218}\ArithmeticHead{211}{R}{ARITHMETISCH-GEOMETRISCHE MITTEL.}
\NumberedItem{4}
\noindent [S.\ 12]
\begin{equation*}\tag*{[6]}\frac{\partial z}z=\frac{\partial B}{Bbbff}=\frac{2\partial\varphi}{\sin2\varphi.ff}\end{equation*}
\begin{equation*}\tag*{[7]}\log z=-\frac\pi2.\frac Ff\end{equation*}
\[F=-\frac2\pi f\log z\]
\[\frac{\partial^2z}{z\partial B^2}-\frac{\partial z^2}{zz\partial B^2}=\frac1{Bbbff}\]
\[-\frac{\partial z^2}{zz\partial B^2}-\frac{\partial z\partial^2B}{z\partial B^3}=\frac1{Bbbff}\]
\[\frac{B''}{zB'^3}+\frac1{zzB'^2}+\frac1{Bbbff}=0\]
\begin{equation*}\tag*{[8]}zB''+B'+\frac{zzB'^3}{Bbbff}\;[=0]\end{equation*}
\ClosingRule
\[\partial\frac{rr}{pp}=\frac{2r}{p^3}(p\partial r-r\partial p)\]
\[q^4=\frac{2z}{pr\partial z}(p\partial r-r\partial p)\]
\[B'=\frac{q^4rr}{pp}=bbffB\]
\ClosingRule
\begin{equation*}\tag*{[9]}
\left\{\begin{aligned}
f={}&\mathrm{A}(1+\tfrac14xx+\tfrac14.\tfrac9{16}x^4\ldots)\\
&+\mathrm{B}(x^{-1}+\tfrac14x^{-3}+\tfrac14.\tfrac9{16}x^{-5}\ldots)
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[10]}-\frac\pi2(fF'-Ff')=\frac1{Bbb}\end{equation*}
\[\frac{\partial z}z=\frac{2\partial\varphi}{\sin2\varphi.ff},\]
\begin{equation*}\tag*{[11]}z=\tfrac12\sin2\varphi.ff\frac{\partial z}{\partial\varphi}\end{equation*}
\[\log z=\frac1{ff}\log\operatorname{tang}\varphi+\int\log\operatorname{tang}\varphi\frac{f'}{f^3}[2d\varphi]\]
\begin{equation*}\tag*{[12]}(x^3-x)f''+(3xx-1)f'+xf=0.\end{equation*}
\par\hfill27\textsuperscript{*}
\clearpage\SourceLeaf{219}\ArithmeticHead{212}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{5}
\noindent [S.\ 13]
\begin{center}\textit{Beobachtung}\end{center}
\[\frac{\text{Med. inter }1\text{ et }\surd2-1}{\text{Med. inter }1\text{ et }\surd(2\surd2-2)}=\surd\frac12\]
\ClosingRule
\begin{center}\textbf{Lehrsatz.}\end{center}
\[\frac{\partial^2m}{\partial z^2}.zz+\frac{\partial m}{\partial z}.z+\frac{ss}{m^3}=0\]
\[\left[\frac{ss}{m^3}\right]=r^4m\]
\[m=\frac1{pp},\quad m'=-\frac{2p'}{p^3},\quad m''=\frac{6p'p'}{p^4}-\frac{2p''}{p^3}\]
\[-2p''\frac{zz}{p^3}+6p'p'\frac{zz}{p^4}-2p'\frac z{p^3}+\frac{r^4}{pp}\;[=0]\]
\[2p''zz-\frac{6p'p'}pzz+2p'z-r^4p=0\]
\[2q''zz-\frac{6q'q'}qzz+2q'z+r^4q=0\]
\[r^4=2z\left(\frac{p'}p-\frac{q'}q\right).\]
\par\bigskip\centerline{\rule{.25\linewidth}{.4pt}}
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{220}\NoSourceHead
\SourceGroup{VIII}
\HistoricTitle{[DER BILINEARE ALGORITHMUS.]}
\HistoricCitation{[Aus Scheda An, Ceres, Pallas und Iuno geweiht, Febr.\ 1805.]}
\NumberedItem{1}
\noindent [S.\ 37]
\par\indent Gegeben sind vier Größen \(a,b,A,B\); man bildet daraus in folgender Reihenfolge
{\small\setlength{\arraycolsep}{3pt}
\[\begin{array}{lllll}
2a'=a+b,&b'b'=ab,&cc=aa-bb,&c=\frac12({}'a-{}'b),&cc=4a'c',\\[.5em]
2a''=a'+b',&b''b''=a'b',&c'^{2}=a'^{2}-b'^{2},&c'=\frac12(a-b),&c'^{2}=4a''c'',\\[.5em]
2a'''=a''+b'',&b'''^{2}=a''b'',&c''^{2}=a''^{2}-b''^{2},&c''=\frac12(a'-b'),&c''^{2}=4a'''c'''
\end{array}\]
\begin{center}usw.\end{center}}
\[\text{Grenze}=h.\]
\par\indent Setzt man
\begin{equation*}\tag*{[1]}
\left\{\begin{aligned}
x^2&=\frac{c}{4a'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}
=\frac{ca'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}{4a'a''^{\frac12}a'''^{\frac14}\ldots}\\[.8em]
&=\frac{c}{4a'}\left(\frac{a'}{a''}\right)^{\frac12}\left(\frac{a''}{a'''}\right)^{\frac14}\left(\frac{a'''}{a^{\mathrm{IV}}}\right)^{\frac18}\ldots\\[.8em]
&=\frac{cb'^{\frac12}b''^{\frac14}\ldots}{4b''b'''^{\frac12}\ldots}
\end{aligned}\right.
\end{equation*}
\[x^4=\frac{a-b}{8a''}\left(\frac{a''}{a'''}\right)^{\frac12}\left(\frac{a'''}{a^{\mathrm{IV}}}\right)^{\frac14}\text{etc.,}\]
\noindent so ist
\begin{equation*}\tag*{[2]}
\left\{\begin{aligned}
a&=h(1+2x^4+2x^{16}+2x^{36}+\ldots)^2\\
b&=h(1-2x^4+2x^{16}-2x^{36}+\ldots)^2\\
c&=h(2x+2x^9+2x^{25}+\ldots)^2.
\end{aligned}\right.
\end{equation*}
\clearpage\SourceLeaf{221}\ArithmeticHead{214}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Ferner
\begin{equation*}\tag*{[3]}
\left\{\begin{gathered}
\begin{array}{ll}
A'=\frac12(A+B),& B'=\dfrac{2ABa'}{b'(A+B)}\\[.7em]
A''=\frac12(A'+B'),& B''=\dfrac{2A'B'a''}{b''(A'+B')}\\[.7em]
A'''=\frac12(A''+B''),& B'''=\dfrac{2A''B''a'''}{b'''(A''+B'')}
\end{array}\\
\text{etc.}
\end{gathered}\right.
\end{equation*}
\noindent Bestimmt man \(H\) durch die Gleichung
\begin{equation*}\tag*{[4]}
H=\frac{hA'^{\frac12}A''^{\frac14}A'''^{\frac18}\ldots}{a'^{\frac12}a''^{\frac14}a'''^{\frac18}\ldots}
=\frac{chA'^{\frac12}A''^{\frac14}A'''^{\frac18}\ldots}{4x}
\end{equation*}
\noindent und \(y\) durch [die weiter unten folgende Gleichung [7]], so ist
\begin{equation*}\tag*{[5]}
\left\{\begin{aligned}
A&=H\left(1+\left(y+\frac1y\right)x^4+\left(yy+\frac1{yy}\right)x^{16}+\text{etc.}\right)^2\\[.5em]
B&=H\left(1-\left(y+\frac1y\right)x^4+\left(yy+\frac1{yy}\right)x^{16}-\text{etc.}\right)^2
\end{aligned}\right.
\end{equation*}
\NumberedItem{2}
\noindent [S.\ 38]
\[\begin{gathered}
\frac ba=\cos2M,\quad\frac{a'}a=\cos M^2\\[.4em]
\frac{b'}{a'}=\cos2M'\\
\text{etc.}
\end{gathered}\]
\[\operatorname{tg}M^2=\sin2M'\]
\[a^\infty=a\cos M^2\cos M'^{2}\cos M''^{2}\text{ etc.}\]
\begin{equation*}\tag*{[6]}
\left\{\begin{gathered}
\sin\varphi\;\surd\sin2M=\operatorname{tg}\psi\\
\sin\varphi'\;\surd\sin2M'=\operatorname{tg}\psi'\\
\sin\varphi''\;\surd\sin2M''=\operatorname{tg}\psi''\\
\text{etc.}\\
\sin2\psi'=\operatorname{tg}\psi\;\surd\sin2M
\end{gathered}\right.
\end{equation*}
\[\frac{\sin\varphi'}{\sin\varphi}=\frac{\cos M^2}{\cos\psi'^{2}}\]
\clearpage\SourceLeaf{222}\ArithmeticHead{215}{R}{DER BILINEARE ALGORITHMUS.}
{\small
\[\begin{aligned}
\sin\varphi^\infty&=\sin\varphi\frac{\cos M^2.\cos M'^{2}.\cos M''^{2}\ldots}{\cos\psi'^{2}.\cos\psi''^{2}.\cos\psi'''^{2}\ldots}\\
&=\frac{a^\infty\sin\varphi}{a\cos\psi'^{2}.\cos\psi''^{2}.\cos\psi'''^{2}\ldots}
\end{aligned}\]}
\noindent [Es folgt ein Beispiel \(2M=75^0\)]
\ClosingRule
\par\medskip\noindent [S.\ 39]
\[\begin{aligned}
xx&=\frac{\sin2M}{4\cos M^2.\cos M'.\cos M''^{\frac12}.\cos M'''^{\frac14}\ldots}\\[.6em]
&=\frac{\operatorname{tang}M}{2\cos M'.\cos M''^{\frac12}.\cos M'''^{\frac14}\ldots}
\end{aligned}\]
\[\frac{2x+2x^9+\ldots}{1+2x^4+\mathord{.}\;\mathord{.}}=\surd\sin2M\]
\[\frac{1-2x^4+2x^{16}+\ldots}{1+2x^4+2x^{16}+\ldots}=\surd\cos2M\]
\[\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{1+\left(yy+\frac1{yy}\right)x^4+\left(y^4+\frac1{y^4}\right)x^{16}+\ldots}=\operatorname{tg}\psi\]
\begin{equation*}\tag*{[7]}y+\frac1y=2\sin\varphi^{(\infty)}\end{equation*}
\noindent [Es folgen numerische Rechnungen].
\NumberedItem{3}
\noindent [S.\ 40]
\par\indent Ein anderes Verfahren:
\[\begin{aligned}
\operatorname{tg}\omega&=\operatorname{tg}\varphi\;\surd(1-\sin2M^2.\sin\varphi^2)\\[.6em]
\operatorname{tg}\omega'&=\operatorname{tg}2\omega.\surd\cos2M=\operatorname{tg}2\omega.\surd\frac ba\\[.6em]
\operatorname{tg}\omega''&=\operatorname{tg}2\omega'.\surd\cos2M'=\operatorname{tg}2\omega'.\surd\frac{b'}{a'}\\[.6em]
\operatorname{tg}\omega'''&=\operatorname{tg}2\omega''.\surd\cos2M''=\operatorname{tg}2\omega''.\surd\frac{b''}{a''}
\end{aligned}\]
\begin{center}usw.\end{center}
\noindent Dann ist \(\varphi^\infty\) das letzte Glied der Reihe \(\omega,\;\frac12\omega',\;\frac14\omega'',\;\frac18\omega'''\) usw.
\clearpage\SourceLeaf{223}\ArithmeticHead{216}{L}{ANALYSIS.\quad NACHLASS.}
{\small
\begin{equation*}\tag*{[8]}
\sin\varphi=\frac{1+2x^4+\ldots}{2x+2x^9+\ldots}.
\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{1+\left(yy+\frac1{yy}\right)x^4+\ldots}
\end{equation*}
\[\begin{gathered}
\surd(1-\sin2M^2.\sin\varphi^2)=\\[-.5em]
\frac{\surd\,1-2xx+2x^8+\ldots)\;\surd\left(1-xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right)+\ldots\right)}{1+\left(yy+\frac1{yy}\right)x^4+\ldots}
\end{gathered}\]}
\noindent [Es folgen Umformungen der hier auftretenden Reihen in Produkte, die in der Abhandlung Werke III, S.\ 446 ff.\ viel ausführlicher und übersichtlicher dargestellt sind, und die darum nicht abgedruckt werden; auf derselben Seite steht noch unten die Formel:]
{\small
\begin{equation*}\tag*{[9]}
\begin{aligned}
\operatorname{tang}\varphi={}&\left[\frac1i.\right]
\frac{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\ldots}{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\ldots}\\[.6em]
&.\frac{1+2x^4+2x^{16}+\ldots}{1-2x^4+2x^{16}-\ldots}\;\text{[*)]}
\end{aligned}
\end{equation*}}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}
\par\smallskip\noindent [*) In der Handschrift lautet der zweite Faktor
\[\frac{1-2x^4+2x^{16}\ldots}{1+2x^4-2x^{16}\ldots}\mathpunct{\raisebox{.5ex}{.}}\Bigr]\]
\ClosingRule
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{224}\NoSourceHead
\SourceGroup{IX}
\HistoricTitle{[DIE BEZIEHUNG ZWISCHEN DEN UNENDLICH VIELEN WERTEN DES ARITHMETISCH-GEOMETRISCHEN MITTELS. UNMITTELBARE ANWENDUNG DER THEORIE AUF DIE ELLIPTISCHEN TRANSZENDENTEN UND AUF DIE REKTIFIKATION DER ELLIPSE.]}
\NumberedItem{1}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, Angefangen im May 1809, S.\ 6.]}
\par\indent Arithm[etisch-geometrisches] Mittel zwischen \(A\) und \(B=M\)
\[\begin{array}{ll}
a=A,&b=\surd(AA-BB)=C\\
a'=\frac12(a+b),&b'=\surd ab\\
a''=\frac12(a'+b'),&b''=\surd a'b'
\end{array}\]
\begin{center}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\end{center}
\begin{center}Mittel [zwischen \(a\) und \(b\)] \(=m\).\end{center}
{\small
\begin{equation*}\tag*{[1]}
M=\frac{k\pi m}{\log16+2\log\frac{a'}B-\log\frac{a'}{a''}-\frac12\log\frac{a''}{a'''}-\frac14\log\frac{a'''}{a^{\mathrm{IV}}}-\ldots}
\end{equation*}}
\begin{equation*}\tag*{[2]}
=\frac{\frac12k\pi m}{\log4+\log\frac{a'}B-\frac12\log\frac{a'}{a''}-\text{etc.}}
\end{equation*}
\begin{equation*}\tag*{[3]}\log\tfrac12k\pi=9{,}8339042\end{equation*}
\begin{equation*}\tag*{[4]}
\left.\begin{aligned}
c'c'+2c''c''+4c'''c'''+\text{etc.}\\
+C'C'+2C''C''+4C'''C'''+\text{etc.}
\end{aligned}\right\}=\frac12aa-\frac{2mM}{\pi}.
\end{equation*}
\ClosingRule
\par\bigskip\noindent\small X1.\hfill28\normalsize
\clearpage\SourceLeaf{225}\ArithmeticHead{218}{L}{ANALYSIS.\quad NACHLASS.}
\HistoricCitation{[Ein Blatt in Fg, Kapsel 46a, Wasserzeichen FHF 1810.]}
\HistoricTitle{Arithmetisch-geometrische Mittel.}
\NumberedItem{2}
\[\begin{aligned}
m&=\mu(1+2x+2x^4+2x^9+\text{etc.})^2\\
n&=\mu(1-2x+2x^4-2x^9+\text{etc.})^2\\
\surd(mm-nn)&=\mu(2x^{\frac14}+2x^{\frac94}+2x^{\frac{25}4}+\text{etc.})^2
\end{aligned}\]
\par\indent Das AG-Mittel zwischen \(m\) und \(\surd(mm-nn)\) sei \(=\lambda\). Man hat dann
\[\lambda=\frac{\pi\mu}{\log\frac1x}\quad\text{oder}\quad x=e^{-\frac{\pi\mu}{\lambda}}.\]
\noindent Für die Logarithmen nach \textsc{Brigg} ergibt sich \(\lambda=\dfrac{a\mu}{\log\frac1x}\), wobei \(\log a=0{,}1349342\) gilt.
\par\indent Man kann auch die folgende Formel verwenden:
\[\begin{aligned}
x&=\frac{mm-nn}{16m'.\surd m''.{}^4\!\surd m'''.{}^8\!\surd m^{\mathrm{IV}}.\mathbin{\&}\mathrm c}\\[.5em]
&=\frac{m-n}{8\surd m''.{}^4\!\surd m'''.{}^8\!\surd m^{\mathrm{IV}}\ldots}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\par\smallskip\hrule\vspace{2pt}\hrule
\begin{center}\textls[120]{Beispiel}\end{center}
{\small\setlength{\tabcolsep}{10pt}\GaussNewcommand{\arraystretch}{1.18}
\begin{center}\begin{tabular}{rrrr}
3,0000000&0,4771213&3,0000000&0,4771213\\
1,0000000&0,0000000&2,8284270&0,4515450\\\hline
2,0000000&0,3010300&2,9142135&0,4645214\\
1,7320508&0,2385606&2,9129510&0,4643332\\\hline
1,8660254&0,2709175&2,9135822&0,4644273\\
1,8612098&0,2697953&&\\\hline
1,8636176&0,2703568&0,2703567&9,6989700\\
1,8636159&0,2703564&0,2709175&0,5716671\\[-.6em]
\multicolumn{2}{c}{\rule{12.5em}{.4pt}}&\rule{5.5em}{.4pt}&\rule{5.5em}{.4pt}\\[-.5em]
1,8636167&0,2703566&0,2706371&9,1273029\\\cline{1-2}\noalign{\vskip2pt}\cline{1-2}
&&0,3010300&
\end{tabular}\end{center}}
\clearpage\SourceLeaf{226}\ArithmeticHead{219}{R}{\scriptsize DIE UNENDLICH VIELEN WERTE DES ARITHM.-GEOM.\ MITTELS.}
\noindent\begin{minipage}[t]{.48\linewidth}
\[\begin{array}{lr}
a\ .\ .\ .\ .&0{,}1349342\\
\mu\ .\ .\ .\ .&0{,}2703566\\
\mathrm C.\lambda\ .\ .\ .&9{,}5355727\\\hline
&9{,}9408635\\
&0{,}8726970\\
x\ .\ .\ .\ .&9{,}1273030
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{.48\linewidth}
\[0{,}6396307=\text{Canon }\left[=\frac\mu\lambda\right]\]
\end{minipage}
\par\medskip\hrule
\NumberedItem{3}
\par\indent Die AG-Mittel fallen anders aus, wenn man für eines der \(n'\;n''\;n'''\;\&\mathrm c\) den negativen Wert wählt; doch lassen sich alle Ergebnisse in folgender Form darstellen:
\begin{equation*}\tag*{[1]}
\frac1{(\mu)}=\frac1\mu+\frac{4ik}\lambda\mathpunct{\raisebox{.5ex}{.}}
\end{equation*}
\begin{center}\textls[120]{Beispiel für einen imaginären Wert des AG-Mittels.}\end{center}
{\small\setlength{\arraycolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\[\begin{array}{rrr rrr}
3{,}0000000&&0{,}4771213&0^0&&\\
1{,}0000000&&0{,}0000000&360^0&&\\\hline
2{,}0000000&&0{,}3010300&0^0&&\\
-1{,}7320508&&0{,}2385606&180^0&&\\\hline
0{,}1339746&&9{,}1270225&0^0&&\\
&+1{,}8612098i&0{,}2697953&90^0&&\\\hline
0{,}0669873&+0{,}9306049i&9{,}9698876&85^0&52'&58''{,}10\\
0{,}3530969&+0{,}3530969i&9{,}6984089&45&0&0\\\hline
\overline0{,}2100421&+0{,}6418509i&9{,}8295254&71&52&46{,}58\\
0{,}2836930&+0{,}6208239i&9{,}8341482&65&26&29{,}05\\\hline
0{,}2468676&+0{,}6313374i&9{,}8311572&68&38&36{,}05\\
0{,}2470649&+0{,}6324002i&9{,}8318368&68&39&37{,}82\\\hline
0{,}2469962\frac12&+0{,}6318688i&9{,}8314971&68&39&6{,}95\\
0{,}2469962\frac12&+0{,}6318685i&9{,}8314970&68&39&6{,}93\\\hline
0{,}2469962\frac12&+0{,}6318686\frac12i&9{,}8314970\frac12&68&39&6{,}94
\end{array}\]}
\[\frac1{(\mu)}=+0{,}5365910-1{,}3728774i=\frac1\mu+\frac{4i}\lambda.\]
\par\bigskip\hfill\small28\textsuperscript{*}\normalsize
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{227}\ArithmeticHead{220}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{4}
\HistoricTitle{Schöner Lehrsatz.}
\begin{equation*}\tag*{[2]}
\frac{\dfrac{2\partial m}m-\dfrac{2\partial n}n}{mm-nn}
=\frac{\dfrac{\pi\partial\lambda}\lambda-\dfrac{\pi\partial\mu}\mu}{\lambda\mu}.
\end{equation*}
\par\indent Die vorstehende Gleichung lässt sich mithilfe einer Reihe integrieren, wenn man sie in folgende Form bringt:
\[\frac{2\mu\mu}{mm-nn}\left(\frac{dm}m-\frac{dn}n\right)=-\pi d\frac\mu\lambda.\]
\par\indent Der entscheidende Punkt im Beweis des umstehenden Lehrsatzes ist folgender. Setzt man
\[\frac nm=a,\quad\frac{\surd(mm-nn)}m=b,\quad\frac m\lambda=A,\quad\frac m\mu=B,\]
\noindent so erhält man
\[\begin{aligned}
A&=1+\frac14aa+\frac14.\frac9{16}a^4+\frac{1.9.25}{4.16.64}a^6+\text{etc.}\\[.5em]
B&=1+\frac14bb+\frac14.\frac9{16}b^4+\frac{1.9.25}{4.16.64}b^6+\text{etc.}
\end{aligned}\]
\begin{equation*}\tag*{(1)}
aA+(3aa-1)\frac{dA}{da}+(a^3-a)\frac{ddA}{da^2}=0,
\end{equation*}
\[bB+(3bb-1)\frac{dB}{db}+(b^3-b)\frac{ddB}{db^2}=0,\;\text{[*)]}\]
\noindent woraus folgt
\begin{equation*}\tag*{(2)}
aB+(3aa-1)\frac{dB}{da}+(a^3-a)\frac{ddB}{da^2}=0.
\end{equation*}
\noindent Aus (1) und (2) folgt, wenn wir
\[\frac{BdA}{da}-\frac{AdB}{da}=u\]
\noindent setzen,
\[(3aa-1)u+(a^3-a)\frac{du}{da}=0\]
\noindent oder
\[(a^3-a)u=\text{Const.}\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}
\par\smallskip\noindent [*) In der Handschrift steht \(b^3-a\) statt \(b^3-b\).]
\clearpage\SourceLeaf{228}\ArithmeticHead{221}{R}{\scriptsize DIE UNENDLICH VIELEN WERTE DES ARITHM.-GEOM.\ MITTELS.}
\par\indent Nun ergibt sich für \(a=1,\;b=0\)
\[\begin{gathered}
A=\infty,\quad(a^3-a)A=0;\\[.4em]
B=1;\quad\frac{dA}{da}=\infty,\\[.5em]
(a^3-a)\frac{dA}{da}=-\frac2\pi,\quad\frac{dB}{da}=-\frac12,\\[.5em]
(a^3-a)u=-\frac2\pi.
\end{gathered}\]
\NumberedItem{5}
\begin{center}\textls[120]{Summation einer Reihe, bei der die Logarithmen der Glieder eine arithmetische Folge zweiter Ordnung bilden.}\end{center}
\par\indent Die Logarithmen dreier aufeinanderfolgender Glieder seien:
\[a-b-c,\quad a,\quad a+b-c\]
\noindent und in einer anderen Reihe:
\[\alpha-\beta-\gamma,\quad\alpha,\quad\alpha+\beta-\gamma.\]
\noindent Ist nun
\[\begin{aligned}
\alpha&=a+\frac{bb}{4c}+\frac12\log k\pi-\frac12\log c\\[.5em]
\beta&=i.180^0.\frac bc\\[.5em]
\gamma&=\frac{kk\pi\pi}c,
\end{aligned}\]
\[\begin{aligned}
\tfrac12\log k\pi&=0{,}0674670.920.5\\
k\pi&=1{,}3643763538.418\\
kk\pi\pi&=1{,}86152283563\\
4kk\pi\pi&=7{,}4460913425,
\end{aligned}\]
\noindent so sind die Summen beider Reihen gleich.
\clearpage\SourceLeaf{229}\ArithmeticHead{222}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\textls[120]{Beispiel.}\end{center}
\[\begin{array}{|r|r|r||}
4{,}2&&\\
&+4{,}7&\\
8{,}9&&-3{,}6\\
&+1{,}1&\\
{}[1]0{,}0&&-3{,}6\\
&-2{,}5&\\
7{,}5&&-3{,}6\\
&-6{,}1&\\
1{,}4&&
\end{array}\]
\noindent [Es folgt eine logarithmische Rechnung für \(a=10,\;b=-0{,}7,\;c=1{,}8\), die ergibt:
\[\alpha=1{,}01832497,\quad\beta=-i.70^0,\quad\gamma=1{,}0341793.]\]
\NumberedItem{6}
\par\indent Ist
\begin{equation*}\tag*{[3]}
\frac nm=\frac{\mu(1-2e^{-M\pi}+2e^{-4M\pi}-2e^{-9M\pi}+\ldots)^2}{\mu(1+2e^{-M\pi}+2e^{-4M\pi}+2e^{-9M\pi}+\ldots)^2}
\end{equation*}
\noindent so kann man anstelle von \(M\) den folgenden Ausdruck setzen:
\begin{equation*}\tag*{[4]}
M^*=\frac1{2ai}
\raisebox{-.8ex}{$\displaystyle+\frac1{2bi}$}
\raisebox{-1.6ex}{$\displaystyle+\frac1{2ci}$}
\raisebox{-2.4ex}{$\displaystyle+\frac1{2di}$}
\raisebox{-3.2ex}{$\displaystyle+\frac1{2ei}$}
\raisebox{-4ex}{$\displaystyle+\text{etc.}+\frac1M$}
\end{equation*}
\noindent Dabei stehen \(a,b,c,d,e\) usw.\ für eine beliebige ungerade Anzahl ganzer reeller Zahlen. Man kann auch Folgendes einsetzen:
\begin{equation*}\tag*{[5]}
\frac{pM+2qi}{r+2sMi}=\frac{M+2(qr-psMM)i}{rr+4ssMM},
\end{equation*}
\noindent wobei \(p,q,r,s\) beliebige der Bedingung
\[pr+4qs=1\]
\noindent genügende ganze reelle Zahlen sind.
\clearpage\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{230}\ArithmeticHead{223}{R}{\scriptsize DIE UNENDLICH VIELEN WERTE DES ARITHMETISCH-GEOMETRISCHEN\ MITTELS.}
\par\indent Setzt man\par
\noindent\begin{minipage}[t]{.44\linewidth}
\[Pe^{-\pi t}=pt\]
\noindent so ist
\[\begin{aligned}
1)\quad&p(t+2ik)=pt\\[.7em]
2)\quad&pt=\frac1{\surd t}.p\frac1t
\end{aligned}\]
\end{minipage}\hfill\begin{minipage}[t]{.53\linewidth}
\[P(e^{-\pi t},\;e^{2\pi u})=p(t,u)\]
\noindent so ist
\[e^{-\frac{uu}{4\pi t}}\sqrt t.p(t,u)=p\left(\frac1t,\;\frac{iu}t\right)\]
\end{minipage}
\[\begin{gathered}
pt^4=p(t+i)^4+\left(\tfrac12p\tfrac14t-\tfrac12p(\tfrac14t+i)\right)^4\\[.6em]
pt=\tfrac12p\tfrac14t+\tfrac12p(\tfrac14t+i)\\[.6em]
pt+p(t+i)=2p4t\\[.6em]
p(t+i)=2p4t-pt=\frac1{\surd t}\left(p\frac1{4t}-p\frac1t\right).
\end{gathered}\]
\ClosingRule
\par\indent Setzt man \(e^{-\pi}=h\), so gilt
\[\sum h^{\alpha nn+2\beta n+\gamma}=\frac{h^{\gamma-\frac{\beta\beta}\alpha}}{\surd\alpha}\sum h^{\frac1\alpha nn+\frac{2\beta i}\alpha.n}\]
\ClosingRule
\[\begin{array}{ll}
2ei+\frac1M=M'&pM'=\surd M.pM\\[.7em]
2di+\frac1{M'}=M''&pM''=\surd M'.pM'\\[.7em]
2ci+\frac1{M''}=M'''&pM'''=\surd M''.pM''\\[.7em]
2bi+\frac1{M'''}=M^{\mathrm{IV}}&\text{etc.}\\[.7em]
2ai+\frac1{M^{\mathrm{IV}}}=M^{\mathrm V}&\\[.4em]
\text{etc.}&
\end{array}\]
\noindent oder
\[\begin{aligned}
pM^{\mathrm V}&=\sqrt{MM'M''M'''M^{\mathrm{IV}}}.pM\\
pM^{\mathrm V}&=\surd[2bi,2ci,2di,2ei,M].pM.
\end{aligned}\]
\ClosingRule
\clearpage\SourceLeaf{231}\ArithmeticHead{224}{L}{ANALYSIS.\quad NACHLASS.}
\HistoricCitation{[Ein Blatt in Fg, Kapsel 46a.]}
\NumberedItem{7}
\par\indent Es sei
\[\alpha\delta-\beta\gamma=1\]
\noindent und
\[\frac{\alpha M-\beta i}{\delta+\gamma Mi}=N,\]
\[ac=bb+1,\quad AC=BB+1;\]
\noindent ist hier
\[M=\frac{1+bi}a,\quad N=\frac{1+Bi}A,\]
\noindent so geht die Form \((a,b,c)\) in \((A,B,C)\) über, und zwar durch die Transf[ormation]
\[\begin{array}{rr}\delta&-\beta\\-\gamma&\alpha\end{array}\]
\par\indent Wir unterscheiden 6 Fälle je nach den Werten modulo 2:
\[\begin{array}{c|c|c|c|c|c|c}
\alpha&1&1&1&0&1&0\\
\beta&0&1&0&1&1&1\\
\gamma&0&0&1&1&1&1\\
\delta&1&1&1&1&0&0\\\hline
\multicolumn{1}{c}{}&\multicolumn{1}{c}{1}&\multicolumn{1}{c}{2}&\multicolumn{1}{c}{3}&\multicolumn{1}{c}{4}&\multicolumn{1}{c}{5}&\multicolumn{1}{c}{6}
\end{array}\]
\noindent Es ist dann
\begin{equation*}\tag*{[6]}
\begin{array}{@{}c@{}c|c|c|c|c|c|c}
&\multicolumn{1}{c}{}&\multicolumn{1}{c}{1}&\multicolumn{1}{c}{2}&\multicolumn{1}{c}{3}&\multicolumn{1}{c}{4}&\multicolumn{1}{c}{5}&\multicolumn{1}{c}{6}\\
\smash{\raisebox{-1\normalbaselineskip}{$\displaystyle\left\{\vphantom{\begin{array}{c}a\\a\\a\end{array}}\right.$}}&hpN=&pM&qM&rM&qM&rM&pM\\
&hqN=&qM&pM&pM&rM&pM&rM\\
&hrN=&rM&rM&qM&pM&qM&qM
\end{array}
\end{equation*}
\[h^{[-1]}=i^\alpha\surd(\delta+\gamma M).\]
\clearpage\SourceLeaf{232}\ArithmeticHead{225}{R}{\scriptsize DIE UNENDLICH VIELEN WERTE DES ARITHMETISCH-GEOMETRISCHEN\ MITTELS.}
\NumberedItem{8}
\HistoricTitle{Die Reduktion von \(pM,\;qM,\;rM\) auf die einfachste Form.}
\par\indent Es sei \(M=\dfrac{\alpha+\beta i}{\delta-\gamma i}\), wobei \(\alpha,\beta,\gamma,\delta\) ganze reelle Zahlen sind und Zähler und Nenner keinen gemeinsamen Faktor haben; man setze
\[\begin{aligned}
\alpha\alpha+\beta\beta&=A\\
\alpha\gamma+\beta\delta&=B\\
\gamma\gamma+\delta\delta&=C\\
\alpha\delta-\beta\gamma&=\surd(AC-BB)=D.
\end{aligned}\]
\par\indent Man suche die einfachste Form mit der Det[erminante] \(-DD\), die zur Form \((A,B,C)\) äquivalent ist; sie sei \((a,b,c)\).
\par\indent Dann lassen sich die Funktionen von \(M\) auf Funktionen von
\[\frac{D+bi}a\]
\noindent zurückführen. Der Algorithmus lautet:
{\small\setlength{\arraycolsep}{8pt}
\[\begin{array}{lll}
\dfrac{D+Bi}A=M&DD+BB=AA'&B+B'=hA'\\[.9em]
\dfrac{D+B'i}{A'}=M'&DD+B'B'=A'A''&B'+B''=h'A''\\[.9em]
\dfrac{D+B''i}{A''}=M''&DD+B''B''=A''A''&B''+B'''=h''A'''
\end{array}\]}
\[\begin{array}{l}
\surd\dfrac{D+Bi}A.pM=pM'\text{ für gerades }h\\[.4em]
\hphantom{\surd\dfrac{D+Bi}A.pM}{}=qM'\text{ für ungerades }h\\[.5em]\hline\noalign{\vskip.5em}
\varepsilon^h\surd\dfrac{D+Bi}A.qM=rM'\qquad\varepsilon=\surd i\\[.5em]\hline\noalign{\vskip.5em}
\surd\dfrac{D+Bi}A.rM=qM'\text{ für gerades }h\\[.4em]
\hphantom{\surd\dfrac{D+Bi}A.rM}{}=pM'\text{ für ungerades }h
\end{array}\]
\par\indent Wenn man aus \(h,h',h''\) usw.\ die Transformation von \((A,B,A')\) in \((a,b,c)\) ableitet, so entscheiden deren Elemente (je nachdem, ob sie gerade oder ungerade sind), welche Funktion von \(\dfrac{D+bi}a\) mit der gegebenen von \(M\) so zusammenhängt, dass letztere mit
\par\bigskip\noindent\small X1.\hfill29\normalsize
\clearpage\SourceLeaf{233}\ArithmeticHead{226}{L}{ANALYSIS.\quad NACHLASS.}
\[\varepsilon^H\surd\frac{D+Bi}A.\frac{D+B'i}{A'}.\frac{D+B''i}{A''}\ldots\]
\noindent multipliziert werden muss. Wenn \(M\) nicht rational ist, kann man \(D=-1\) setzen und den Algorithmus ebenso aufstellen. Ist nämlich \(M=g+hi\), so geht man von der Form \(\dfrac1g,\;\dfrac hg,\;\dfrac{gg+hh}g\) (Determinante\ \(-1\)) aus und sucht ihre Äquivalente usw.
\NumberedItem{9}
\par\indent Es ist
{\footnotesize\setlength{\arraycolsep}{4pt}\GaussNewcommand{\arraystretch}{1.65}
\[\begin{array}{r|r|r|l}
\text{Arithmetisch-geometrisches Mittel zwischen }1\quad\ldots\;0{,}2&0{,}5208016&\log\ldots\;9{,}7166723&=\dfrac1{pM^2}\\
1{,}2\ldots\;0{,}8&0{,}9898721&\log\ldots\;9{,}9955791&=\dfrac1{\left(p\dfrac1M\right)^2}\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{0{,}5261302}&9{,}7210932&M
\end{array}\]}
\noindent Man sucht
{\small
\[\begin{aligned}
p(\tfrac17M+\tfrac67i)&=-0{,}4201578+0{,}3006159i\\[.4em]
&=q(\tfrac17M-\tfrac17i)\\[.4em]
&=r\left(\frac{7M}{1+MM}+\frac{7i}{1+MM}\right).\surd\frac{7(M+i)}{1+MM}
\end{aligned}\]
\[\begin{aligned}M&=\operatorname{cotg}\psi\\\psi&=62^0\,14'\,59''\\a&=\tfrac72\sin2\psi\\b&=7\sin\psi^2\end{aligned}\]
\[\begin{aligned}
r(a+bi)&=2A(\cos\tfrac14b\pi-i\sin\tfrac14b\pi)\\
&\quad+2A^9(\cos\tfrac94b\pi-i\sin\tfrac94b\pi)\\
&\qquad\text{etc.}
\end{aligned}\]}
\noindent\begin{minipage}[t]{.34\linewidth}
{\small\setlength{\arraycolsep}{2pt}
\[\begin{array}{r@{}r}
\multicolumn{2}{c}{\log A=-\frac14k\pi.a}\\[.4em]
\log\frac14k\pi={}&9{,}5328742\\
a\ldots{}&0{,}4600640\\\cline{2-2}
&9{,}9929382\\[.4em]
&0{,}9838711\\\cline{2-2}
A\ldots{}&9{,}0161289\\
2A\ldots{}&9{,}3171589\\
&0{,}39602\\\cline{2-2}
&9{,}71318\\
\multicolumn{2}{r}{\text{Richtig.}}
\end{array}\]}
\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.61\linewidth}
\noindent Man hat
{\small
\[\int_0^\pi\frac{d\varphi}{\surd(1-\sin\varphi^2.\sin\lambda^2)}=\pi(pt)^2\]
\[\begin{aligned}
\int_0^\pi\frac{d\varphi}{\surd(1-\sin\varphi^2.\cos\lambda^2)}&=\pi\left(p\frac1t\right)^2\\
&=\pi t(pt)^2
\end{aligned}\]
\[\begin{aligned}qt&=pt.\surd\cos\lambda\\rt&=pt.\surd\sin\lambda.\end{aligned}\]}
\end{minipage}
\clearpage\endgroup

\begingroup
\clearpage\SourceLeaf{234}\ArithmeticHead{227}{R}{\scriptsize DARSTELLUNG DER ELLIPTISCHEN TRANSZENDENTEN.}
\NumberedItem{10}
\HistoricCitation{[Ein Zettel in Fi Nr. 6, Kapsel 50.]}
\par\indent Setzt man
\[\begin{aligned}
\operatorname{tg}T\surd\frac ab&=\operatorname{tg}T'\\[.5em]
\operatorname{tg}2T'\surd\frac{a'}{b'}&=\operatorname{tg}2T''\\[.5em]
\operatorname{tg}4T''\surd\frac{a''}{b''}&=\operatorname{tg}4T'''\\[.4em]
&\text{u.s.w.}
\end{aligned}\]
\noindent so ergibt sich
\[\begin{aligned}
\int\frac{dT}{\surd(aa\sin T^2+bb\cos T^2)}
&=\int\frac{dT'}{\surd(a'a'\sin2{T'}^2+b'b'\cos2{T'}^2)}\\[.7em]
&=\int\frac{dT''}{\surd(a''a''\sin2{T''}^2+b''b''\cos2{T''}^2)}\mathpunct{\raisebox{.5ex}{,}}
\end{aligned}\]
\noindent außerdem gilt
\[\frac{\sin2T}{\surd(aa\sin T^2+bb\cos T^2)}
=\frac{\sin2T'}{\surd(a'a'\sin2{T'}^2+b'b'\cos2{T'}^2)}\mathpunct{\raisebox{.5ex}{.}}\]
\HistoricCitation{[Zwei Zettel in Fi Nr. 6, Kapsel 50.]}
\noindent [Erster Zettel]
\NumberedItem{11}
\[\begin{aligned}
a&=\mu(1+2xx+2x^8+2x^{18}+\text{etc.})^2=\mu fx\\[.5em]
b&=\mu(1-2xx+2x^8-2x^{18}+\text{etc.})^2=\mu fix\\[.5em]
c&=\mu(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+\text{etc.})^2=\mu\ldots
\end{aligned}\]
\[aa-bb=16cc\]
\[a+b=2a',\quad ab=b'b',\quad cc=a'c',\quad a-b=8c'\text{ etc.}\]
\noindent \(x\) ist der Grenzwert von
\[\frac ca,\quad\surd\frac{c'}{a'},\quad{}^4\!\surd\frac{c''}{a''},\quad{}^8\!\surd\frac{c'''}{a'''}\ldots\]
\noindent Ferner ist das arithmetisch-geometrische\ Mittel zwischen \(a\) und \(4c\)
\[=-\frac{\mu\pi}{2\log x}=\nu.\]
\par\bigskip\hfill\(29^*\)
\clearpage\SourceLeaf{235}\ArithmeticHead{228}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Es ist also
\[\log x=-\tfrac12\frac{\mu\pi}{\nu}\mathpunct{\raisebox{.5ex}{.}}\qquad\operatorname{Log}\frac{k\pi}2=9{,}8339041884.\]
\NumberedItem{12}
\par\indent Setzt man
\[\surd(aa\sin T^2+bb\cos T^2)=\Delta,\]
\[\int\frac{dT}{\Delta}=\frac\theta\mu\mathpunct{\raisebox{.5ex}{,}}\]
\noindent so erhält man \(\theta\) durch folgenden Algorithmus
\[\begin{aligned}
\operatorname{tg}T\surd\frac ab&=\operatorname{tg}T'\\[.5em]
\operatorname{tg}2T'\surd\frac{a'}{b'}&=\operatorname{tg}2T''\\[.5em]
\operatorname{tg}4T''\surd\frac{a''}{b''}&=[\operatorname{tg}]4T'''\\[.5em]
\operatorname{tg}8T'''\surd\frac{a'''}{b'''}&=[\operatorname{tg}]8T^{\mathrm{IV}}\\[.4em]
&\text{etc.}
\end{aligned}\]
\noindent Dann ist \(\theta=T^\infty.\)
\par\indent Man hat ferner:
{\small
\[\operatorname{tg}\tfrac12T=
\frac{x^{\frac14}\sin\frac12\theta-x^{\frac94}\sin\frac32\theta+x^{\frac{25}4}\sin\frac52\theta-\text{etc.}}
{x^{\frac14}\cos\frac12\theta+x^{\frac94}\cos\frac32\theta+x^{\frac{25}4}\cos\frac52\theta+\text{etc.}}\]
\[\operatorname{tg}T'=
\frac{x^{\frac12}\sin\theta-x^{\frac92}\sin3\theta+x^{\frac{25}2}\sin5\theta-\text{etc.}}
{x^{\frac12}\cos\theta+x^{\frac92}\cos3\theta+x^{\frac{25}2}\cos5\theta+\text{etc.}}\]
\[\operatorname{tg}2T''=
\frac{x\sin2\theta-x^9\sin6\theta+x^{25}\sin10\theta-\text{etc.}}
{x\cos2\theta+x^9\cos6\theta+x^{25}\cos10\theta+\text{etc.}}\mathpunct{\raisebox{.5ex}{.}}\]}
\ClosingRule
\clearpage\SourceLeaf{236}\ArithmeticHead{229}{R}{ZUR REKTIFIKATION DER ELLIPSE.}
\par\indent Eine unabhängige Rechnung ist die folgende:
\[\frac ab\operatorname{tg}T=\operatorname{tg}U\]
{\small
\[\begin{array}{ll}
\operatorname{tg}T'=\surd\operatorname{tg}T.\operatorname{tg}U,&U'=\tfrac12(T+U)\\[.5em]
\operatorname{tg}2T''=\surd\operatorname{tg}2T'.\operatorname{tg}2U',&U''=\tfrac12(T'+U')\\[.5em]
\operatorname{tg}4T'''=\surd\operatorname{tg}4T''.\operatorname{tg}4U'',&U'''=\tfrac12(T''+U'')
\end{array}\]}
\begin{center}u.s.w.\end{center}
\noindent Dann ist
\[T^\infty=U^\infty=\theta\]
{\small
\[\begin{aligned}
&\int\surd(aa\sin T^2+bb\cos T^2)dT\\
&\quad=\frac\theta\mu\bigl(a'a'-2(a''a''-b''b'')-(4a'''a'''-b'''b''')\ldots\bigr)\\[.5em]
&\qquad+\tfrac12(a-b)\sin2U'-\tfrac12(a'-b')\sin4U''\\[.4em]
&\qquad-\tfrac12(a''-b'')\sin8U'''-\tfrac12(a'''-b''')\sin16U^{\mathrm{IV}}\ldots
\end{aligned}\]}
\noindent [Zweiter Zettel]
\HistoricTitle{Zur Rektifikation der Ellipse.}
\NumberedItem{13}
\par\indent Es sei
\[\int\surd(aa\cos T^2+bb\sin T^2)dT=W.\]
\par\indent Man bilde die Folge der arithmetisch-geometrischen\ Mittel
\[\begin{array}{r|ll}
a,b&aa-bb=16cc&cc=a'c'\\[.4em]
a',b'&a'a'-b'b'=16c'c'&c'c'=a''c''\\[.4em]
a'',b''&a''a''-b''b''=16c''c''&c''c''=a'''c'''\\[.4em]
\text{etc.}&\text{etc.}&\text{etc.}\\[-.4em]
\begin{array}{c}.\\[-.8em].\\[-.8em].\end{array}&&\\
{}[M(a,b)=]\quad\alpha&&
\end{array}\]
\noindent Dann setzt man ferner
\[\begin{array}{lll}
\dfrac{4\sin T}a=p&cp=\sin2u&p'=\dfrac p{\cos u^2}\\[.8em]
\dfrac{4\sin T'}{a'}=p'&c'p'=\sin2u'&p''=\dfrac{p'}{\cos{u'}^2}\\[.8em]
\dfrac{4\sin T''}{a''}=p''&c''p''=\sin2u''&\text{etc.}\\
\begin{array}{c}.\\[-.8em].\\[-.8em].\\[-.8em].\end{array}&\begin{array}{c}.\\[-.8em].\\[-.8em].\\[-.8em].\end{array}&
\end{array}\]
\clearpage\endgroup

\begingroup
\clearpage\SourceLeaf{237}\ArithmeticHead{230}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Dann gilt, wenn man für den letzten Wert \(T=\theta\) setzt:
{\small
\[\begin{aligned}
W&=\frac\theta\alpha(a'a'-32c''c''-64c'''c'''-128c^{\mathrm{IV}}c^{\mathrm{IV}}\ldots)\\
&\quad+8c'\cos T\sin T'+16c''\cos T'\sin T''+32c'''\cos T''\sin T'''+\ldots\\[.8em]
&=\frac\theta\alpha(a'a'-32c''c''-64c'''c'''-128c^{\mathrm{IV}}c^{\mathrm{IV}}\ldots)\\
&\quad+2a'p'\cos T+4a''p''\cos T'+8a'''p'''\cos T''\ldots
\end{aligned}\]}
\par\indent Bis auf\ einen konstanten Faktor.
{\small\setlength{\arraycolsep}{6pt}
\[\begin{array}{r@{\;=\;}r@{}c@{}r|l}
a&302{,}78000&\quad&2{,}4811272&c\;\ldots\;0{,}7886597\\[.4em]
b&301{,}78000&\quad&2{,}4796904&c'\;\ldots\;9{,}0969100-10\\[.2em]\cline{1-2}\cline{4-4}\noalign{\vskip.2em}
a'&302{,}28000&\quad&2{,}4804094&c''\;\ldots\;5{,}7134110-10\\[.4em]
b'&302{,}27944&\quad&2{,}4804086&c'''\;\ldots\;8{,}9464130-20\\[.2em]\cline{1-2}\cline{4-4}\noalign{\vskip.2em}
\alpha&302{,}27977&\quad&2{,}4804090&
\end{array}\]}
\[\begin{array}{r@{\quad}r}
\text{Faktor von }\theta\ldots&2{,}4804098\\[.4em]
\frac12\pi&0{,}1961199\\\cline{2-2}
\text{Erdquadrant}&2{,}6765297\\[.4em]
&7{,}0000000\\\cline{2-2}
\text{Konstanter Faktor}&4{,}3234703\\[.4em]
&2{,}4811272\\\cline{2-2}
a&6{,}8045975
\end{array}\]
\noindent Also die Länge des Bogens
{\small
\[=\frac\theta{90^0}.10000000^{\mathrm m}+21060{,}580\cos T\sin T'+17{,}418\cos T'\sin T''.\]}
\NumberedItem{14}
\par\indent Die Winkel ergeben sich wie folgt:
\[\begin{array}{l|ll}
\sin2u=g\sin T&g\;\ldots\;8{,}9095925&h\;\ldots\;9{,}9992822\\[.4em]
&g'\;\ldots\;7{,}2185606&h'\;\ldots\;9{,}9999996\\[-.3em]
\sin T'=\dfrac{h\sin T}{\cos u^2}&g''\;\ldots\;3{,}8350620&h''\quad0
\end{array}\]
\clearpage\SourceLeaf{238}\ArithmeticHead{231}{R}{ZUR REKTIFIKATION DER ELLIPSE.}
\noindent\begin{minipage}[t]{.33\linewidth}
\noindent Z.\ B.\ \(51.31.48=\varphi\)
\[\begin{array}{r}
0{,}09986\\[.4em]
00144\\\hline
\end{array}\]
\noindent \(38.33.46=T\)
\[\begin{array}{r@{\;}r}
\sin T&9{,}79475\\[.4em]
&8{,}90959\\[.4em]
&9{,}99928\\\cline{2-2}
&9{,}79403\\[.4em]
&28\\\cline{2-2}
\sin T'&9{,}79431\\[.4em]
T'=&38.31.0
\end{array}\]
\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.62\linewidth}
\noindent Man führe noch ein
\[\begin{aligned}
a\operatorname{tg}U&=b\operatorname{tg}T\\[.4em]
a'\operatorname{tg}U'&=b'\operatorname{tg}T'\\[.4em]
a''\operatorname{tg}U''&=b''\operatorname{tg}T''.
\end{aligned}\]
\noindent Dann ist:
\[\sin T'=\frac{\sin\frac12(T+U)}{\cos\frac12(T-U)}\]
{\small
\[\begin{aligned}
\cos U'&=\frac{a\sin T'}{a'\operatorname{tg}T}=\frac{b\sin T'}{a'\operatorname{tg}U}\\[.6em]
&=\frac{b'\sin T'}{a'\surd\operatorname{tg}T.\operatorname{tg}U}\\[.6em]
\cos T'&=\frac{\sin U'}{\surd\operatorname{tg}T.\operatorname{tg}U}\\[.6em]
b'\cos T'&=\frac{a\sin U'}{\operatorname{tg}T}\\[.6em]
b'\cos T'&=\frac{b\sin U'}{\operatorname{tg}U}
\end{aligned}\]}
\end{minipage}
\[\begin{aligned}
\frac{\cos(T+U)}{\cos T\cos U}&=\frac{\cos(T'+U')\cos(T'-U')}{\cos{T'}^2}\\[.9em]
\frac{\cos(T+U)}{\sin T\sin U}&=\frac{\cos(T'+U')\cos(T'-U')}{\sin{U'}^2}\\[.9em]
\frac{2\cos(T+U)}{\surd\sin2T.\sin2U}&=\frac{\cos(T'+U').\cos(T'-U')}{\cos T'.\sin U'}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\clearpage\endgroup

\begingroup
\NoSourceHead
\SourceLeaf{239}
\pdfbookmark[1]{Briefwechsel: Pfaff an Gauss, 24. November 1799}{de-x1-correspondence-1}
\begin{center}\Large\bfseries\textls[120]{BRIEFWECHSEL.}\end{center}
\NumberedItem{1}
\begin{center}\large\bfseries\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\begin{flushright}\{Helmstedt, 24. November 1799.\end{flushright}
\begin{center}Liebster Freund\end{center}
\noindent\hspace*{1.2em}.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\par
\noindent Nun noch ein paar Worte, soweit es die knappe Zeit erlaubt, zu den mathematischen Themen, die Sie in Ihrem Brief ansprechen.\quad .\quad .\quad .\quad .\quad .

\par\indent Sehr interessant fand ich die besondere Bemerkung, die Sie über das arithmetisch-geometrische Mittel zwischen $1$ und $\surd2$ gemacht haben, wobei die Übereinstimmung gewiss weder zufällig noch isoliert ist, sondern noch mehr in sich bergen wird. — So leicht das arithmetisch-harmonische Mittel zu finden und zu beweisen ist, so wenig scheint auf den ersten Blick klar zu sein, wie sich das arithmetisch-geometrische Mittel bestimmen lässt. Ich hätte gern die Muße gehabt, mich auf diese kuriose Spekulation einzulassen. Ich bin aber in diesem Winter so sehr mit meinen Vorlesungen beschäftigt, dass ich kaum genug Zeit haben werde, meine Abhandlung über die umgekehrte Tangentenmethode endgültig für den Druck ins Reine zu bringen; ich musste sie inzwischen auch wieder ganz liegen lassen. Dennoch konnte ich der Versuchung nicht widerstehen, gerade jetzt, da mich Ihr Brief wieder daran erinnert hat, wenigstens einen Versuch zu machen, über den ich doch ein paar Worte sagen möchte. Ich setzte (ohne damit die Untersuchung einzuschränken) $a=1$, $b=1+x$; so ergibt sich
\[
a'=\surd(1+x),\quad b'=1+\tfrac12x.
\]
\clearpage
\ArithmeticHead{233}{R}{PFAFF AN GAUSS.}
\SourceLeaf{240}
\noindent Nun versuchte ich, die $a$ und $b$ allgemein durch Reihen in $x$ auszudrücken und die Gesetzmäßigkeit der Koeffizienten zu bestimmen.

\par\indent Es sei
\[
\begin{aligned}
a^n&=1+\alpha^n x+\beta^n x^2+\gamma^n x^3+\delta^n x^4\ldots\phantom{,}\\
b^n&=1+A^n x+B^n x^2+C^n x^3+D^n x^4\ldots,
\end{aligned}
\]
\noindent so ergeben sich 2 Reihen von Gleichungen für die Koeffizienten: Die eine ist einfach:
\[
A^{n+1}=\frac{A^n+\alpha^n}{2};\quad
B^{n+1}=\frac{B^n+\beta^n}{2};\quad
C^{n+1}=\frac{C^n+\gamma^n}{2};\quad\text{etc.}
\]
\noindent Bei der anderen ist die Rechnung wegen der unendlichen Potenzreihe komplizierter. Ich konnte sie nur bis zu $\delta$ und $D$ fortführen, bin mir aber nicht sicher, ob das, was ich bis dahin gefunden habe, richtig ist, da ich zu hastig und unordentlich gerechnet habe. Ich erhielt nämlich für \textls[120]{jedes} $n$ (ausgenommen, was auszunehmen ist)
\[
\alpha^n=A^n=\tfrac12;\quad
\beta^n=B^n=-\tfrac1{16};\quad
\gamma^n=C^n=\tfrac1{32};\quad
\delta^n=D^n=-\frac5{2.128}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Es wäre doch auffällig, wenn die Reihen von $a''$ und $b''$ an wenigstens in den ersten 5 Gliedern übereinstimmten. Ich wüsste gern, wie es weitergeht, welche Gesetzmäßigkeit sich ergibt, ob sich die Reihe etwa für $n=\infty$ summieren lässt, wenigstens für gewisse Werte von $x$. Aber die Zeit hat kaum gereicht, um so weit zu rechnen, und beinahe wäre mir nicht mehr genug Zeit geblieben, um Ihnen noch zu schreiben.

\par\indent Ich werde diese Aufgabe übrigens, wenn ich mehr Muße habe, nicht aus den Augen verlieren, obwohl diese Untersuchung, die weiterführen kann, bei Ihnen in guten Händen ist. — Bewahren Sie weiterhin Ihre freundschaftliche, von mir sehr geschätzte Gesinnung gegenüber
\begin{flushright}
Ihrem ergebensten Freund\\
\textsc{J. F. Pfaff.}\}
\end{flushright}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{234}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{241}
\pdfbookmark[1]{Pfaff an Gauss, 8. Dec. 1800}{de-x1-correspondence-2}
\NumberedItem{2}
\begin{center}\large\bfseries\textsc{Pfaff} an \textsc{Gauss}.\end{center}
\begin{center}\{Liebster Freund!\end{center}
\par\indent Ich danke Ihnen herzlich für Ihren freundschaftlichen Brief, dessen Inhalt ich sehr interessant fand\quad .\quad .\quad .\quad .

\par\indent Ihr Problem vom dem letzten Glied der Reihe
\[
a,\ b,\ \left[\frac{a+b}{2},\ \surd\frac{b(a+b)}{2},\ \frac{a+b+\surd2b(a+b)}{4}\right],\ldots
\]
\noindent hat mir recht gut gefallen. Als ich gestern Mittag Ihr Paket erhielt, nahm ich mir vor, die Lösung bis zum Abschluss einer Angelegenheit aufzuschieben, die mir jetzt zur Last fällt\quad .\quad .\quad .\quad .\quad .\quad Als ich aber gestern Abend nach Hause kam, konnte ich nicht anders, als mir das Problem näher anzusehen\quad .\quad .\quad .\quad .\quad .,\quad und fand auch sehr bald die Lösung,\quad .\quad .\quad .\quad .\quad Sie lautet nämlich
\[
f(a,b)=\frac{\surd(b^2-a^2)}{\operatorname{Arc}\cos\dfrac ab}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent oder (für $b<a$),
\[
=\frac{\surd(a^2-b^2)}{\log\left(\dfrac{a+\surd(a^2-b^2)}b\right)}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Für $a=1$, $b=\sec\omega$ ergibt sich
\[
f(1,\sec\omega)=\frac{\operatorname{tang}\omega}{\omega}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent was sich im Kreis durch eine einfache Konstruktion darstellen lässt. Ferner ist
\[
\log\left(\frac{1+u}{1-u}\right)=\frac{2u}{f(1,\surd(1-u^2))}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Für $a=1$, $b=\sin\omega$ ist
\[
f(1,\sin\omega)=\frac{\cos\omega}{\log\operatorname{tg}\tfrac12\omega}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent .\quad .\quad .\quad .\quad .\quad Für den versiegelten Zettel und für das mir dadurch bereitete
\clearpage
\ArithmeticHead{235}{R}{PFAFF AN GAUSS.}
\SourceLeaf{242}
\noindent Vergnügen bin ich Ihnen sehr verbunden. Ich schicke Ihnen den Zettel hiermit zurück: Obwohl ich natürlich nicht daran zweifeln kann, dass unsere Lösungen übereinstimmen, würde es mich doch freuen, wenn Sie mir den Zettel bei Gelegenheit wieder als Andenken zurückschickten.\quad .\quad .\quad .\quad .

\par\indent Fast hätte ich vergessen, Ihnen im Voraus zu Ihrer Entdeckung Glück zu wünschen. Besonders freut mich, dass die h[öhere] Arithmetik enger mit der Analysis in Verbindung gebracht worden ist, da ich durch frühe Verwöhnung immer mehr und lieber mit Buchstaben als mit Zahlen zu tun hatte.

\par\indent Denken Sie weiterhin in Freundschaft an
\begin{flushright}Ihren ergebensten Freund\end{flushright}
\noindent\begin{tabular*}{\linewidth}{@{\hspace{1.2em}}l@{\extracolsep{\fill}}r@{}}
Helmstedt&\textsc{J. F. Pfaff.}\\
8. Dec. 1800.&
\end{tabular*}
\begin{center}\textls[120]{Nachschrift.}\end{center}
\par\indent Zu meinem vorigen Brief an Sie, l[ieber] Fr[eund], folgt hier noch ein kleiner Nachtrag, veranlasst durch eine Bemerkung, die Ihnen gewiss auch nicht entgangen sein wird.\quad .\quad .\quad .\quad .

\par\indent Wird bei der Reihe $a,b\ldots$ Ihre Regel nur so geändert, dass zuerst das geometrische und dann das arithmetische Mittel gebildet wird, so gilt
\[
f'(a,b)=\frac{\surd(ab-b^2)}{\operatorname{Arc}\cos\surd\dfrac ba}\mathpunct{\raisebox{.5ex}{,}}
\]
\noindent wie schon daraus folgt, dass $f'(a,b)=f(b,\surd ab)$. Wenn bei Ihrem \textls[120]{arithmetisch-}\linebreak\textls[120]{geometrischen Mittel} eine ähnliche Vertauschung vorgenommen wird, so gilt $M'(a,b)=M(b,a)$: Das ist unmittelbar ersichtlich, weil dort ebenfalls das $3^{\mathrm{te}}$ und das $4^{\mathrm{te}}$ Glied nur vertauscht sind. Ich gestehe allerdings, dass ich zu diesen beiden einfachen Bemerkungen nicht gleich auf dem einfachsten Weg gelangt bin\textsuperscript{*)}.
\begin{center}Ü[briges] wie im Brief.\end{center}
\begin{flushright}\textsc{J. Fr. Pf.}\}\end{flushright}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent\textsuperscript{*)}Merkwürdig, dass mir nicht gleich einfiel, dass beim arithmetisch-geometrischen Mittel die erwähnte Vertauschung gar keinen Unterschied macht, sodass dann natürlich auch $M(b,a)=M(a,b)$ gilt.
\par\endgroup
\smallskip\noindent\small $30^{*}$
\clearpage
\endgroup

\begingroup
\ArithmeticHead{236}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{243}
\pdfbookmark[1]{Anhang zu [2.]: Schumachers Gaussiana}{de-x1-correspondence-2-appendix}
\HistoricTitle{Anhang zu [2.]}
\HistoricCitation{[Aus H. C. \textsc{Schumachers} Tagebuch \textit{Gaussiana}, Göttingen, November 1808.]}
\par\indent \{$A$ und $B$ seien zwei beliebige Größen; man bilde eine Reihe, in der alle folgenden Glieder abwechselnd das arithmetische und das geometrische Mittel der beiden vorhergehenden sind, also wie folgt:
\[
a,\ b,\ \frac{a+b}{2},\ \surd\frac{ab+b^2}{2},\ \frac{a+b+\surd2b(a+b)}4,\ldots\}
\]
\ClosingRule
\begin{flushright}\small
\{Erhalten von \textsc{Gauss} am $2^{\mathrm{ten}}$\\
December 1808 Göttingen\\
H. C. S.\}
\end{flushright}
\par\indent Man bestimme $t$ und $u$ so, dass die erste Größe $A$ (die größere) $=\dfrac{tt+1}{tt-1}u$ und die andere Größe $B$ (die kleinere) $=\dfrac{2t}{tt-1}u$ ist. Es wird also
\[
\begin{aligned}
A'&=\tfrac12(A+B)=\frac{tt+2t+1}{tt-1}.\frac u2\\[.6em]
B'&=\frac{t+1}{tt-1}.u\surd t
\end{aligned}
\]
\noindent gelten, oder
\[
A'=\frac{t+1}{t-1}.\frac u2\qquad B'=\frac{2\surd t}{t-1}.\frac u2\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Daraus ist ersichtlich, dass für $t=t't'$, $u=2u'$
\[
A'=\frac{t't'+1}{t't'-1}u'\qquad B'=\frac{2t'}{t't'-1}u'
\]
\noindent gilt; diese Ausdrücke sind ganz analog zu denen für $A$ und $B$.

\par\indent Es ist aber klar, dass, wenn man ferner
\[
\begin{array}{ll}
t'=t''t''&u'=2u''\\
t''=t'''t'''&u''=2u'''\\
\multicolumn{2}{c}{\text{etc.}}
\end{array}
\]
\noindent setzt, $A''$, $B''$ ebenso durch $t''$, $u''$ und $A'''$, $B'''$ ebenso durch $t'''$, $u'''$ bestimmt werden wie $A$, $B$ durch $t$, $u$, also allgemein
\clearpage
\ArithmeticHead{237}{R}{\scriptsize AUS SCHUMACHERS GAUSSIANA.}
\SourceLeaf{244}
\GaussNewcommand{\IndexStrokeRoot}[1]{{}^{\underline{#1}}\!\surd}
\[
A^n=\frac{\IndexStrokeRoot{2^{n-1}}t+1}{\IndexStrokeRoot{2^{n-1}}t-1}.\frac u{2^n}
\qquad
B^n=\frac{\IndexStrokeRoot{2^n}t}{\IndexStrokeRoot{2^{n-1}}t-1}.\frac u{2^{n-1}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Nun gilt für $i=\infty$
\[
i({}^i\!\surd t-1)=\log\operatorname{hyp}t
\]
\noindent und somit für $n=\infty$
\[
B^\infty=\frac u{\log t}=A^\infty.
\]
\noindent Zur Bestimmung von $t$ und $u$ gilt übrigens $B(tt+1)=2At$ oder
\[
t=\frac AB+\surd\left(\frac{AA}{BB}-1\right)
\]
\noindent wenn für $t$ die größere Wurzel gewählt wird, also
\[
u=\surd(AA-BB)
\]
\[
A^\infty=B^\infty=\frac{\surd(AA-BB)}{\log\left\{\dfrac AB+\surd\left(\dfrac{AA}{BB}-1\right)\right\}}\mathpunct{\raisebox{.5ex}{.}}
\]
\clearpage
\endgroup

\begingroup
\ArithmeticHead{237}{R}{\scriptsize AUS SCHUMACHERS GAUSSIANA.}
\SourceLeaf{244b}
\pdfbookmark[1]{[3.] Gauss an Bessel, 3. September 1805}{de-x1-correspondence-3}
\NumberedItem{3}
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Braunschweig, den 3. September 1805.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 10—14.]}
\noindent .\quad .\quad .\quad .\quad .\quad .\quad Sie haben mir freundlicherweise erlaubt, bei meinen astronomischen Arbeiten gelegentlich Ihre bereitwillige Hilfe in Anspruch zu nehmen: Schon einmal haben Sie mir den Freundschaftsdienst erwiesen, eine mühsame Rechnung für mich zu übernehmen, und schon wieder bin ich so frei, Ihnen eine neue zuzumuten. Ich beschäftige mich schon seit einiger Zeit mit Störungsrechnungen und habe mir dabei hauptsächlich für Planeten wie Pallas und Juno, die eine große Exzentrizität oder Bahnneigung haben, eine eigene Methode ausgedacht, die allerdings viel, sehr viel Arbeit erfordert, was man ihr aber nicht zum Vorwurf machen kann, da meinem Urteil nach alle bisherigen Methoden in einem solchen Fall völlig unzureichend sind. Kennzeichnend für diese Methode ist, dass die Entwicklung
\clearpage
\ArithmeticHead{238}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{245}
\noindent der Koeffizienten eines solchen Ausdrucks
\[
\begin{aligned}
(aa+a'a'-2aa'\cos\varphi)^{-\frac12}
&=\tfrac12 A^0+A'\cos\varphi+A''\cos2\varphi\\
&\qquad{}+A'''\cos3\varphi\ \text{etc.}
\end{aligned}
\]
\noindent nicht wie bei den bisher üblichen Methoden nur für einen einzigen bestimmten Wert von $a,a'$, sondern für eine große Anzahl verschiedener Werte erforderlich werden. Zum Beispiel habe ich bei einer Rechnung, die ich für Ceres\textsuperscript{[*)]} durchgeführt habe, 50 gebraucht; bei Pallas und Juno werden noch mehr erforderlich sein.

\par\indent Nun verfüge ich über besondere Kunstgriffe, die zum Teil auf ganz verschiedenartig erscheinenden Untersuchungen beruhen und mit denen sich diese Koeffizienten sehr schnell bestimmen lassen. Doch die große Anzahl macht die Arbeit nach wie vor mühsam, und deshalb habe ich [vor], zumal die Arbeit für jeden Planeten mehrmals (mit den nach und nach verbesserten Bahnelementen) ausgeführt werden muss, ein für alle Mal eine Tabelle zu berechnen, mit deren Hilfe man dann \textls[120]{mit sehr geringem Aufwand} die gesuchten Koeffizienten angeben kann, und bei dieser Gelegenheit bin ich so unbescheiden, Sie um etwas Unterstützung zu bitten.

\par\indent Natürlich darf die Tafel nicht $A^0,A'$ usw. selbst angeben, weil sie sonst zwei Eingangsgrößen haben müsste. Für $aA^0,aA',aA''$ usw. oder $a'A^0,a'A',a'A''$ usw. braucht man dagegen nur eine einzige Eingangsgröße, da diese Größen Funktionen allein von $\dfrac a{a'}$ sind. Es ist nicht schwer, wenn man $\dfrac a{a'}=f$ setzt (unter der Vorauss[etzung] $a<a'$), die folgenden Reihen zu entwickeln:
\[
\begin{aligned}
\tfrac12 a'A^0&=1+\frac14ff+\frac14.\frac9{16}f^4+\frac14.\frac9{16}.\frac{25}{36}f^6+\text{etc.}\\[.7em]
&=1+\frac12.\frac12ff+\frac{1.3}{2.4}.\frac{1.3}{2.4}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{1.3.5}{2.4.6}f^6+\text{etc.}\\[.7em]
\tfrac12 a'A'&=\frac12 f\Bigl(1+\frac12.\frac34ff+\frac{1.3}{2.4}.\frac{3.5}{4.6}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{3.5.7}{4.6.8}f^6+\text{etc.}\Bigr)\\[.7em]
\tfrac12 a'A''&=\frac12.\frac34ff\Bigl(1+\frac12.\frac56ff+\frac{1.3}{2.4}.\frac{5.7}{6.8}f^4\\[.5em]
&\qquad{}+\frac{1.3.5}{2.4.6}.\frac{5.7.9}{6.8.10}f^6+\text{etc.}\Bigr)
\end{aligned}
\]
\centerline{usw.}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) In der Handschrift steht hier und im Folgenden auch für Pallas und Juno das entsprechende Zeichen.]\par\endgroup
\clearpage
\ArithmeticHead{239}{R}{GAUSS AN BESSEL.}
\SourceLeaf{246}
\noindent Ferner ist bekannt, dass die folgenden Gleichungen gelten:
\[
\begin{aligned}
A^0-2\left(f+\frac1f\right)A'+3A''&=0\\[.6em]
3A'-4\left(f+\frac1f\right)A''+5A'''&=0\\[.6em]
5A''-6\left(f+\frac1f\right)A'''+7A^{\mathrm{IV}}&=0\ \text{etc.}
\end{aligned}
\]
\noindent Gewöhnlich berechnet man $A^0$ und $A'$ aus den obigen Reihen und daraus dann mithilfe der eben genannten Formeln $A''$, $A'''$, $A^{\mathrm{IV}}$ usw. Für meinen Zweck ist dieses Verfahren jedoch unbrauchbar, »denn wenn $A^0$ oder $A'$ auch nur geringfügig\newline
»fehlerhaft sind, zum Beispiel nur um 1 an der $7^{\mathrm{ten}}$ Dezimalstelle, dann werden die daraus\newline
»bei $A''$, $A'''$ usw. entstehenden Fehler immer größer, beinahe in geometrischer\newline
»Folge. Das macht sich umso stärker bemerkbar, je kleiner $f$ ist, und man kann für\newline
»die weiter hinten stehenden Koeffizienten, zum Beispiel für $A^{\mathrm X}$, der bei Pallas wohl nötig\newline
»sein kann, \textls[120]{ganz und gar falsche} Werte erhalten.« Diese Bemerkung ist meines Wissens noch nicht gemacht worden, ist aber wichtig. Ich habe mir daher eine ganz andere Methode überlegt, mit der ich sogar die Logarithmen von $A^{\mathrm X}$ mithilfe der gewöhnlichen Logarithmentafeln bis auf die $6^{\mathrm{te}}$ Ziffer genau erhalte. Bevor ich sie erkläre, bemerke ich noch, dass ich nicht $a'A^0,a'A',a'A'',a'A'''$ usw. in meine Tafel aufnehme. 1) eignen sich die Logarithmen für meine Zwecke besser; 2) würden sich die Logarithmen dieser Größen zu stark ändern und das Interpolieren zu mühsam machen. Mir schien es vielmehr am zweckmäßigsten, die Logarithmen von
\[
\begin{aligned}
A^0\surd(a'a'-aa)&=B^0\\[.5em]
\frac{A'}f\surd(a'a'-aa)&=B'\\[.5em]
\frac{A''}{ff}\surd(a'a'-aa)&=B''\\[.5em]
\frac{A'''}{f^3}\surd(a'a'-aa)&=B'''\ \text{etc.}
\end{aligned}
\]
\noindent aufzunehmen und als Argument der Tafel den Winkel $(=W)$ zu wählen, dessen Tangente $\dfrac a{a'}=f$ ist. Die Tafel selbst soll in Minutenschritten angelegt sein, und zwar zunächst so weit, wie es für die drei neuen Planeten ausreicht, nämlich von $17^0$ bis $35^0$. Natürlich berechne ich die Tafel aber nicht un-
\clearpage
\ArithmeticHead{240}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{247}
\noindent mittelbar in Minutenschritten, sondern anfangs nur von $32'$ zu $32'$ und danach von $16'$ zu $16'$ (nämlich von $33^0$ an); das Übrige lässt sich dann mit eigenen Interpolationsmethoden ebenso genau bestimmen.

\par\indent Ich benötige demnach für die von mir gewählte Einteilung\newline
die Logarithmen von $B^0,B',B''\ldots B^{\mathrm X}$ für die Werte von $W$
\[
\begin{gathered}
16^0\,20',\quad16^0\,52',\quad17^0\,24'\ .\ .\ .\ .\ .\ 32^0\,20',\\
32^0\,36',\quad32^0\,52'\ .\ .\ .\ .\ .\ 36^0\,4'
\end{gathered}
\]
\noindent insgesamt für 45 Werte. Ich übernehme nun selbst
\begin{list}{}{\leftmargin=3em\itemsep=0pt\parsep=0pt\topsep=.5em}
\item[1)] die gesamte Interpolationsarbeit
\item[2)] die gesamte Rechnung für die letzten 17 Werte
\item[3)] die Berechnung von $B^0$ und $B'$ für die ersten 28
\end{list}
\noindent und bitte Sie, die Berechnung der übrigen Koeffizienten für die ersten 28 Werte von $16^0\,20'$ bis $30^0\,44'$ inklus[ive] zu übernehmen.

\par\indent Meine Berechnungsmethode ist nun folgende.

\par\indent Ich setze
\GaussNewcommand{\BesselMoon}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1cm,y=1cm]\draw[line width=.35pt] (.12,.16) .. controls (-.16,.16) and (-.16,-.16) .. (.12,-.16) .. controls (-.05,-.12) and (-.05,.12) .. cycle;\end{tikzpicture}}}}}
\[
\left.\begin{aligned}
B^0&=2N^0B'(1+ff)\\
3B'&=4N'B''(1+ff)\\
5B''&=6N''B'''(1+ff)\\
7B'''&=8N'''B^{\mathrm{IV}}(1+ff)\\
&\qquad\text{etc.}
\end{aligned}\right\}\ (\odot)
\]
\noindent Daraus ergibt sich
\[
\left.\begin{aligned}
N^0&=1-\frac98\left(\frac f{1+ff}\right)^2\frac1{N'}\\[.6em]
N'&=1-\frac{25}{24}\left(\frac f{1+ff}\right)^2\frac1{N''}\\[.6em]
N''&=1-\frac{49}{48}\left(\frac f{1+ff}\right)^2\frac1{N'''}\\
&\qquad\text{etc.}
\end{aligned}\right\}\ (\BesselMoon)
\]
\par\indent Man kann mithilfe dieser Formel $N^0,N',N''$ usw. leicht als Kettenbrüche darstellen; der folgende Ausdruck, auf den ich gekommen bin, ist jedoch noch viel brauchbarer:
\clearpage
\ArithmeticHead{241}{R}{GAUSS AN BESSEL.}
\SourceLeaf{248}
\[
\frac1{N^n}=\cfrac{1+ff}{1-\cfrac{\frac1{(2n+3)^2-1}ff}{1-\cfrac{\frac{(2n+3)^2}{(2n+5)^2-1}ff}{1-\cfrac{\frac9{(2n+7)^2-1}ff}{1-\cfrac{\frac{(2n+5)^2}{(2n+9)^2-1}ff}{1-\cfrac{\frac{25}{(2n+11)^2-1}ff}{1-\cfrac{\frac{(2n+7)^2}{(2n+13)^2-1}ff}{1-\text{etc.}}}}}}}}
\]
\noindent Dabei ist das alternierende Bildungsgesetz deutlich genug zu erkennen. Folglich gilt
\[
(1+ff)N^{\mathrm X}=1-\cfrac{\frac1{528}ff}{1-\cfrac{\frac{529}{624}ff}{1-\cfrac{\frac9{728}ff}{1-\cfrac{\frac{625}{840}ff}{1-\cfrac{\frac{\mathbf{25}}{\mathbf{960}}\mathbf{ff}}{1-\cfrac{\frac{\mathbf{729}}{\mathbf{1088}}\mathbf{ff}}{1-\cfrac{\frac{\mathbf{49}}{\mathbf{1224}}\mathbf{ff}}{1-\text{etc.}}}}}}}}
\]
\noindent Sie können hier ohne Bedenken die roten\textsuperscript{[*)]} Größen ganz vernachlässigen, da sie kaum eine Einheit an der $7^{\mathrm{ten}}$ Dezimalstelle ausmachen können. Bei den letzten Werten von $W$ habe ich noch ein paar mehr berücksichtigt.

\par\indent Nun berechne ich mithilfe dieser Formel $\log N^{\mathrm X}$ und daraus nach der Formel $(\BesselMoon)$ rückwärts $N^{\mathrm{IX}},N^{\mathrm{VIII}}\ldots N^0$, die alle bis auf die $7^{\mathrm{te}}$ Dezimalstelle zuverlässig sind. Ferner berechne ich nach einer besonderen, äußerst bequemen Methode, die ich Ihnen später auch gern mitteile, $\log B^0$ und $\log B'$ (letzteren nur zur Kontrolle) und schließlich aus $\log B^0$ und den Log[arithmen] von $N^0,N'\ldots N^{\mathrm{IX}}$ mithilfe der Formeln $(\odot)$ die Log[a-
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) Die in der Handschrift mit roter Tinte geschriebenen Zahlen und Buchstaben sind hier fett gedruckt.]\par\endgroup
\smallskip\noindent\small X 1.\hfill31\normalsize
\clearpage
\ArithmeticHead{242}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{249}
\noindent rithmen] von $B',B''\ldots B^{\mathrm X}$; der Logarithmus von $B'$ darf sich von dem auf dem anderen Weg gefundenen höchstens um 2 an der $7^{\mathrm{ten}}$ Stelle unterscheiden. In diesem Fall nehme ich, um daraus $B''$ abzuleiten, gewöhnlich den Mittelwert. Ist der Unterschied 1, so ziehe ich den letztgenannten vor; ist er größer, so liegt sicher entweder in der einen oder der anderen Rechnung ein Fehler.
\par\noindent .\quad .\quad .\quad .\quad .
\clearpage
\endgroup

\begingroup
\ArithmeticHead{242}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{249b}
\pdfbookmark[1]{[4.] Schumacher an Gauss, 2. April 1808}{de-x1-correspondence-4}
\NumberedItem{4}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 1.]}
\par\indent \{Sie werden sich, verehrter Herr Professor, über das Schreiben eines Unbekannten wundern und es vielleicht etwas zu dreist finden. Bevor Sie mich aber verurteilen, bitte ich Sie, den Brief zu Ende zu lesen; ich hoffe, Sie werden dann selbst zugeben, dass ich mich in dieser Sache nur an Sie wenden konnte.

\par\indent Vor ungefähr 10 Jahren stellte ein Spanier namens \textsc{Pedrayes} allen Mathematikern die Aufgabe, eine Differentialgleichung zu integrieren, die in den Gött. Anz. und in \textsc{Hindenburg}s Archiv\textsuperscript{[*)]} abgedruckt ist. \textsc{Pfaff} hat sie nur für \textls[120]{einen besonderen} Fall integriert (soweit ich mich erinnere, setzt er die beiden Variablen gleich). Sonst ist meines Wissens gar nichts geschehen, so ungeheuer es auch erscheinen mag, dass ein Fremder zu einer Zeit, in der Sie, \textsc{Laplace} und \textsc{Lagrange} leben, solche Männer vergeblich herausfordern darf. Freilich sagt er, dass dazu neue Methoden, Methoden, die er erfunden hat, erforderlich seien. Aber könnte er nicht auf Umwegen erreicht haben, was man auf kürzerem Weg hätte erreichen können? Und lässt sich das, was er erfunden hat, nicht noch einmal erfinden? Ich gestehe Ihnen: Als ich voriges Jahr zufällig das Heft von \textsc{Hindenburg} in die Hand bekam und daraus von diesen Umständen erfuhr, überkam mich ein Schauder. Mein Blut kochte, und im selben Augenblick fasste ich den Entschluss (lächeln Sie ruhig), mich ganz der Mathematik zu widmen, zu der ich mich schon als Junge hingezogen fühlte und die ich seither ohne Lehrer
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) Göttingische gelehrte Anzeigen 1798, 37. Stück, S. 361, \textsc{Hindenburgs} Archiv der r. u. a. Mathematik, Heft 9, 1799, S. 85.]\par\endgroup
\clearpage
\ArithmeticHead{243}{R}{SCHUMACHER AN GAUSS.}
\SourceLeaf{250}
\noindent im Selbststudium betrieben habe. — Ich hatte hier Gelegenheit, den General der spanischen Truppen, den Marquis von \textsc{Romaña}, kennenzulernen, und habe von ihm das Versprechen erhalten, dass er mir \textsc{Pedrayes}’ eigene Lösung besorgen werde.

\par\indent Kaum hatte ich das Versprechen erhalten, da dachte ich an Sie. Gewiss, Herr Professor, Sie können die Aufgabe lösen, wenn Sie wollen! Wie ehrenvoll wäre es für Deutschland, wenn Sie, \textls[120]{unser Stolz}, die Lösung hier vorlegten, bevor sie vielleicht aus Spanien kommt!

\par\indent Wenn Sie mir in ein paar Zeilen mitteilen würden, ob Sie dafür einige Stunden Ihrer kostbaren Zeit erübrigen wollen, wäre ich Ihnen unendlich dankbar.
\par\indent Mit grenzenloser Hochachtung
\begin{flushright}
Ihr zutiefst ergebener\par\medskip
\textsc{Schumacher},
\end{flushright}
\noindent\begin{minipage}[t]{.40\linewidth}Altona, den 2. April 1808.\end{minipage}\hfill\begin{minipage}[t]{.58\linewidth}\raggedleft
(Dr. der Rechte, Palmaillenstrasse\\
im Haus der Konferenzrätin \textsc{Schumacher}.)\}
\end{minipage}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{243}{R}{SCHUMACHER AN GAUSS.}
\SourceLeaf{250b}
\pdfbookmark[1]{[5.] Gauss an Schumacher, 17. September 1808}{de-x1-correspondence-5}
\NumberedItem{5}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 2.]}
\par\indent Vor allem muss ich Sie, mein liebster Herr Doktor, um Verzeihung bitten, dass ich Ihr geschätztes Schreiben vom $2^{\mathrm{ten}}$ May\textsuperscript{[*)]} so lange unbeantwortet gelassen habe. Die Sünde des Aufschiebens wird so leicht zur Gewohnheit, wenn man öfter mit Arbeiten beschäftigt ist, die den größten Teil unserer Zeit in Anspruch nehmen.

\par\indent Was die von Ihnen erwähnte Aufgabe betrifft, muss ich Ihnen aufrichtig gestehen, dass ich mich bisher noch nicht dazu habe überwinden können, sie zum Gegenstand einer eigenen, ernsthaften Untersuchung zu machen. Ich habe die Unart, \textls[120]{ein lebhaftes} Interesse an mathematischen Gegenständen nur dort zu entwickeln, wo ich geistreiche Verbindungen zwischen Ideen und Ergebnisse erahnen kann, die sich durch Eleganz oder Allgemeinheit auszeichnen,
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize\noindent [*) So in der Handschrift; richtig wäre \textls[120]{April}.]\par\endgroup
\smallskip\noindent\hfill\small $31^{*}$\normalsize
\clearpage
\ArithmeticHead{244}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{251}
\noindent und wenn ich offen sein soll, muss ich sagen, dass mich an diesem Problem nichts dergleichen angesprochen hat. Es kann gut sein, dass ich mich irre und dass in \textsc{Pedrayes}’ Problem tatsächlich mehr steckt, als man aus seiner Darstellung schließen kann. Aber aller Wahrscheinlichkeit nach lässt sich wohl nicht viel von jemandem erwarten, der sein Problem so verworren vorträgt, dass man den Sinn nur erraten kann. Übrigens bin ich mir nicht sicher, ob Sie der L[ösung] von Herrn Professor \textsc{Pfaff} nicht Unrecht tun, wenn Sie sagen, er habe die Gleichung nur für einen besonderen Fall integriert: Wenn \textsc{Pfaff} den Sinn der Aufgabe erraten hat, liegt der eigentliche Kern der Aufgabe nicht in der Integration, sondern in der Angabe einer Gleichung zwischen $x$ und $u$, für die sich jene Diff[erential]gleichung algebr[aisch] integrieren lässt. Und wenn es eine andere L[ösung] gibt als die von Herrn \textsc{Pfaff}, scheint sie lediglich darin zu bestehen, \textls[120]{eine andere} Beziehung zwischen $x$ und $u$ als die einfachste $x=u$ aufzustellen, vielleicht zum Beispiel eine wie $xx+uu=1$\textsuperscript{[*)]}.

\par\indent Vielleicht kenne ich Wahrheiten, mit denen sich diese Frage entscheiden ließe. Bei der Integralrechnung hat mich das, wobei es nur darauf ankommt, Integrale durch Substituieren, Transformieren usw., kurz durch den geschickten Umgang mit einem gewissen Mechanismus, auf algebraische Funktionen, logarithmische Funktionen oder Kreisfunktionen zurückzuführen, immer weit weniger interessiert als die genauere und tiefer gehende Betrachtung solcher transzendenten Funktionen, die sich nicht auf jene Funktionen zurückführen lassen. Mit Kreisfunktionen und logarithmischen Funktionen können wir jetzt so sicher umgehen wie mit dem 1 mal 1, aber die herrliche Goldgrube im Inneren der höheren Funktionen ist noch fast ganz unerforschtes Gebiet. Ich habe früher sehr viel auf diesem Gebiet gearbeitet und werde eines Tages ein eigenes großes Werk darüber veröffentlichen. Darauf habe ich bereits in meinen \textit{Disquiss. arithm.} p. 593\textsuperscript{[**)]} hingewiesen. Man staunt über den außerordentlichen Reichtum an neuen, höchst interessanten Wahrheiten und Beziehungen, die solche Funktionen bieten (zu diesen Funktionen gehören unter anderem auch diejenigen, mit denen die Rektifikation der Ellipse und der Hyperbel zusammenhängt). Es könnte durchaus sein, dass gerade aus diesen
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) In der Handschrift steht $xx+yy=1$; in der Aufgabe von \textsc{Pedrayes} heißen die beiden Variablen $x$ und $u$.]\par
\noindent [**) Art. 335, Werke I, S. 412—413.]\par\endgroup
\clearpage
\ArithmeticHead{245}{R}{GAUSS AN SCHUMACHER.}
\SourceLeaf{252}
\noindent Untersuchungen die Lösung der Aufgabe von \textsc{Pedrayes} zu gewinnen wäre, vorausgesetzt, die Aufgabe lässt eine Lösung zu, die wirklich etwas wert ist. Doch selbst wenn ich klarer als bisher sähe, dass die ganze Aufgabe zu etwas führen könnte, müsste ich jetzt von dieser Untersuchung absehen. Denn ich werde mich erst dann wieder in dieses umfangreiche Thema vertiefen, wenn ich an die Ausarbeitung jenes großen Werks denken kann. Dazu bin ich aber jetzt noch mit zu vielen anderen Untersuchungen überhäuft, die für mich nicht weniger interessant sind.

\par\indent Sollten Sie die Lösung von Herrn \textsc{Pedrayes} erhalten haben, wäre ich Ihnen auf jeden Fall sehr dankbar, wenn Sie sie mir mitteilen würden. Es würde mich gewiss von Herzen freuen, wenn ich feststellen sollte, dass ich mir eine falsche Vorstellung von seiner Aufgabe gemacht habe. Wenn Ihnen die Lösung allerdings bis jetzt noch nicht vorliegt, werden Sie sie jetzt wohl kaum noch durch den Marquis \textsc{de Romana} erhalten.

\par\indent Von meinem Werk über die Bewegung der Himmelskörper\textsuperscript{[*)]} sind leider erst 17 Druckbogen, also etwa ${}^3\! /\! {}_5$ des Ganzen fertig. Ich hoffe, dass der Druck bis November abgeschlossen sein wird.

\par\indent Wird die von Ihnen angekündigte Bearbeitung von \textsc{Carnot}s \textit{Géométrie de Position} [Paris, An XI-1803\textsuperscript{**)}] bald erscheinen?

\par\indent Mit vorzüglicher Hochachtung habe ich die Ehre, zu bleiben
\begin{flushright}Ihr\par\medskip zutiefst ergebener Diener\end{flushright}
\noindent Göttingen, d. 17. September 1808.\hfill\textsc{C. F. Gauss.}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) \textit{Theoria motus corporum coelestium}, Hamburgi 1809, Werke VII, 1906, S. 1 ff.; vgl. zum Druck dieses Werks die Briefe von \textsc{Gauss} an \textsc{Olbers}, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 396, 409, 414, 419, 422, 431.]\par
\noindent [**) Siehe: L. N. M. \textsc{Carnot}, \textit{Geometrie der Stellung}, aus dem Französischen übersetzt mit Anmerkungen von H. C. S. \textsc{Schumacher}, I, II, Altona 1808—1810.]\par\endgroup
\clearpage
\endgroup

\begingroup
\ArithmeticHead{245}{R}{GAUSS AN SCHUMACHER.}
\SourceLeaf{252b}
\pdfbookmark[1]{[6.] Schumacher an Gauss, 5. April 1816}{de-x1-correspondence-6}
\NumberedItem{6}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}. Kopenhagen, d. $5^{\mathrm{ten}}$ April 1816.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 123—124.]}
\noindent .\enspace .\enspace .\enspace .\quad \{Ein Landsmann von Ihnen ist hier Professor der Mathematik. Er heißt \textsc{Degen}. Vor einiger Zeit sagte er mir, er beschäftige sich, schon seit-
\clearpage
\ArithmeticHead{246}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{253}
\noindent dem er \textsc{Tetens}' Schüler sei, mit gewissen arithmetisch-geometrischen Mitteln, die sich von Ihren unterscheiden. Er nimmt nämlich zwei Größen, von denen $a$ die größere, $b$ die kleinere sein soll (die Reihenfolge ist unerheblich)
\[
\begin{array}{llll}
a,&\tfrac12(a+b)=a',&\tfrac12(a'+b')=a'',&\text{u. s. w.}\\[4pt]
b,&\surd ab=b',&\surd a'b'=b'',&\text{usw.}
\end{array}
\]
\par\indent Er selbst weiß nur, dass diese Reihe einen Grenzwert hat, den man rasch findet. Ich habe mich intensiv mit diesem Grenzwert beschäftigt und hatte nun das Glück, einen Zusammenhang mit der Ellipse zu finden, den ich mir die Freiheit nehme, Ihnen vorzulegen. Da der Grenzwert dieser Reihe, so wie ich ihn dargestellt habe, von $\dfrac{a}{b}$ abhängt, bezeichne ich ihn mit $M\left(\dfrac{b}{a}\right)$. Ich nenne ferner die sehr schnell konvergierende Reihe (aus den Differenzen der aufeinanderfolgenden $a,a',a''\ldots$ gebildet)
\[
\frac{a-a'}{2a'}+\frac{a-a'}{2a'}\, .\,\frac{a'-a''}{2a''}
+\frac{a-a'}{2a'}\, .\,\frac{a'-a''}{2a''}\, .\,\frac{a''-a'''}{2a'''}+\ldots
\]
\noindent $\mathfrak{M}\left(\dfrac{b}{a}\right)$, dann ist
\[
\frac12\pi\left(\frac{a'}{M\left(\dfrac{b}{a}\right)}-\frac{(a-a')\mathfrak{M}\left(\dfrac{b}{a}\right)}{M\left(\dfrac{b}{a}\right)}\right)
=\text{Ellipsenquadrant}\left(\frac{b'}{a'}\right),
\]
\noindent wobei das Zeichen $\left(\dfrac{b'}{a'}\right)$ für eine Ellipse steht, deren große Achse $=1$ und deren kleine Achse $=\dfrac{b'}{a'}$ ist. Ich habe nun \textsc{Degen} mitgeteilt, dass ich seinen Grenzwert gefunden habe, und halte es für angemessen, abzuwarten, ob er dasselbe findet. Als ich vor 14 Tagen an \textsc{Lindenau} schrieb, hatte ich den Grenzwert noch nicht.

\par\indent Gewiss haben Sie bei Ihren Mitteln auch dies betrachtet, und Sie würden mir mit ein paar Worten darüber einen großen Gefallen tun.

\par\indent Leben Sie wohl, wertester Freund, und vergessen Sie nicht
\begin{flushright}den Ihnen ganz ergebenen\par\medskip\textsc{Schumacher.}\}\end{flushright}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{247}{R}{GAUSS AN SCHUMACHER.}
\SourceLeaf{254}
\pdfbookmark[1]{[7.] Gauss an Schumacher, April 1816}{de-x1-correspondence-7}
\NumberedItem{7}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}. Göttingen, den\quad\quad April 1816.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, Altona 1860, S. 125—126.]}
\noindent .\enspace .\enspace .\enspace .\quad Haben Sie denn wirklich vergessen, dass das arithmetisch-geometrische Mittel, mit dem sich Herr \textsc{Degen} beschäftigt, \textls[120]{ganz dasselbe} ist, mit dem ich mich seit 1791 beschäftigt habe und über das ich jetzt einen recht umfangreichen Quartband schreiben könnte? Ich habe zwar außer jenem auch noch andere ar[ithmetisch-]geo[metrische] Mittel betrachtet, die aber ganz elementar sind\textsuperscript{[*)]}. Jenes ist das wahre, über das Sie hier auch eine von mir im Jahr 1800 begonnene kleine Abhandlung gelesen haben (in einem blauen Oktavband, \textit{Varia} betitelt\textsuperscript{[**)]}, in dem noch eine von Ihnen eigenhändig vorgenommene vollständige Wiederherstellung einiger durch einen Tintenfleck unkenntlich gewordener Stellen zu sehen ist).

\par\indent In jener Abhandlung steht zum einen ein Beweis dafür, dass, wenn ein Ausdruck
\[
\frac{1}{\surd(g+h\cos\varphi)}
\]
\noindent in die Reihe
\[
A+B\cos\varphi+C\cos2\varphi+D\cos3\varphi\ldots
\]
\noindent entwickelt wird, $\dfrac1A$ das arithmetisch-geometrische Mittel zwischen dem größten und dem kleinsten Wert von $\surd(g+h\cos\varphi)$, das heißt zwischen $\surd(g+h)$ und $\surd(g-h)$, ist, zum anderen der Beweis dafür, dass
\[
\begin{aligned}
d\operatorname{Med}(x,y)&=\operatorname{Med}(x,y)\times\\
&\quad\left\{\begin{aligned}
&\frac{dx}{x}\, .\,\left(\frac12+\frac14\, .\,\frac{x-x'}{x'}+\frac18\, .\,\frac{x-x'}{x'}\, .\,\frac{x'-x''}{x''}+\text{etc.}\right)\\[6pt]
{}+&\frac{dy}{y}\, .\,\left(\frac12-\frac14\, .\,\frac{x-x'}{x'}-\frac18\, .\,\frac{x-x'}{x'}\, .\,\frac{x'-x''}{x''}-\text{etc.}\right)
\end{aligned}\right\}
\end{aligned}
\]
\noindent Gerade diese Formel haben Sie neben anderen selbst wiederhergestellt.

\par\indent Aus den Mitteln und ihren Differentialen kann man dann leicht die übrigen Koeffizienten $B,C,D$ usw. bestimmen, ebenso wie ganz allgemein die Koeffizienten von
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Vgl. den Brief [2.] und den zugehörigen \textls[120]{Anhang}, oben S. 234—237.]\par
\noindent [**) Dieser Band befindet sich unter der Bezeichnung »Handbuch 15, Ba« im Gaussarchiv; die betreffende Abhandlung steht auf S. 3—18, sie ist in Werke III, S. 361—374, abgedruckt.]\par\endgroup
\clearpage
\ArithmeticHead{248}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{255}
\noindent $(g+h\cos\varphi)^{\frac12-k}$, wobei $k$ eine beliebige ganze Zahl ist (diese Reduktion ist hinreichend bekannt).

\par\indent Im zweiten Teil der Abhandlung \textit{Disquisitiones Generales circa Seriem infinitam} $1+\dfrac{\alpha\, .\,\beta}{1\, .\,\gamma}x$ etc. (die ich vielleicht bald veröffentliche) werde ich damit beginnen, einen Teil meiner Untersuchungen über die arithmetisch-geometrischen Mittel bekannt zu machen.

\par\indent Leben Sie wohl, wertester Freund, und vergessen Sie nicht
\begin{flushright}Ihren ergebensten\par\medskip C. F. G[\textsc{auss.}]\end{flushright}
\ClosingRule
\clearpage
\endgroup

\begingroup
\ArithmeticHead{248}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{255b}
\pdfbookmark[1]{[8.] Gauss an Bessel, 30. März 1828, mit Anhang}{de-x1-correspondence-8}
\NumberedItem{8}
\begin{center}\textsc{Gauss} an \textsc{Bessel}. Göttingen, den 30. März 1828.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 477.]}
\noindent .\enspace .\enspace .\enspace .\enspace .\enspace .\quad Zur Ausarbeitung der seit vielen Jahren (1798) angestellten Untersuchungen über die transzendenten Funktionen werde ich vorerst wohl noch nicht kommen können, da erst noch manche anderen Dinge erledigt werden müssen. Herr \textsc{Abel} ist mir, wie ich sehe, jetzt zuvorgekommen\textsuperscript{[*)]} und erspart mir bei etwa ${}^1\! /\! {}_3$ dieser Arbeiten die Mühe, zumal er alle Entwicklungen elegant und knapp ausgeführt hat. Er ist genau denselben Weg gegangen, den ich 1798 eingeschlagen habe, weshalb die große Übereinstimmung der Ergebnisse nicht verwunderlich ist. Wie ich mit Bewunderung feststelle, erstreckt sich diese Übereinstimmung sogar auf die Form und zum Teil auf die Wahl der Zeichen, sodass manche seiner Formeln wie eine \textls[120]{reine Abschrift} meiner eigenen erscheinen. Um jeder Missdeutung zuvorzukommen, merke ich jedoch an, dass ich mich nicht erinnere, irgendjemandem etwas über diese Arbeiten mitgeteilt zu haben.

\par\indent Dasselbe kann ich aber nicht über eine Kleinigkeit von mir sagen, die Sie im 1. Heft des 3. Bds von \textsc{Crelle}s Journal\textsuperscript{[**)]} finden werden.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Siehe N. H. \textsc{Abel}, \textit{Recherches sur les fonctions elliptiques}, \textsc{Crelles} Journal für Mathematik \textbf{2} (1828), S. 101, Oeuvres, neue Ausgabe, I, 1881, S. 263—351; dieser erste Teil der \textit{Recherches} ist am 20. September 1827 erschienen.]\par
\noindent [**) \textit{Beweis eines algebraischen Lehrsatzes}, \textsc{Crelles} Journal für Mathematik \textbf{3}, 1828, S. 1, Werke III, S. 65.]\par\endgroup
\clearpage
\ArithmeticHead{249}{R}{GAUSS AN BESSEL.}
\SourceLeaf{256}
\noindent Diesen Beweis des \textsc{Harriot}’schen Lehrsatz[es] habe ich, seitdem ich in Göttingen bin, sehr häufig mündlich vorgetragen\textsuperscript{[*)]}; der verstorbene \textsc{Pfaff} schrieb mir u. a. mehrere Jahre vor seinem Tod\textsuperscript{[**)]}, dass ihm der Beweis in Halle von jemandem (als von mir stammend) mitgeteilt worden sei, der ihn seinerseits aus zweiter oder dritter Hand aus Jena erhalten habe, wie ich vermute, von dem verst[orbenen] \textsc{Posselt}; \textsc{Pfaff}, dem dieser Beweis gefallen hatte, bat mich um meine Zustimmung, ihn in einer Sammlung von Abhandlungen zu veröffentlichen, die er herausgeben wollte. Ich gab sie ihm natürlich gern; doch das geplante Buch ist meines Wissens nicht erschienen. Ob das mit dem Erscheinen eines Beweises mit derselben Grundidee im letzten Heft des $2^{\mathrm{n}}$ Bandes von \textsc{Crelles} Zeitschrift\textsuperscript{[***)]} (das ich erst fast gleichzeitig mit dem $1^{\mathrm{ten}}$ des 3. Bdes zu Gesicht bekommen habe, etwa 3 oder 4 Monate, nachdem ich \textsc{Crelle} den Aufsatz geschickt hatte) zusammenhängt, muss ich offenlassen.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .

\begin{center}\large Anhang zu [8.]\end{center}
\begin{center}[a.]\par\medskip \textsc{Pfaff} an \textsc{Gauss}. Halle, 20. Oktober 1824.\end{center}
\noindent \{.\enspace .\enspace .\enspace .\enspace .\quad Bevor ich meinen alten Vorsatz umsetze, ein Lehrbuch der algebraischen und höheren Analysis (über die ich öfter Vorlesungen halte) herauszugeben, plane ich, einige Abhandlungen und weitere Ausführungen zu einzelnen Lehrinhalten herauszugeben (wie es auch \textsc{Kaestner} empfohlen und selbst getan hat) und vielleicht schon auf der nächsten Ostermesse damit anzufangen. Dazu gehört auch die Entwicklung des \textsc{Harriot}’schen Satzes. Zufällig erhielt ich vor einigen Jahren von einem Zuhörer, der früher in Jena Analysis bei Prof. v. \textsc{Münchow} gehört hatte, ein Vorlesungsheft des Letzteren, in dem sich auch ein Beweis des \textsc{Harriot}’schen Satzes findet, der als von Ihnen stammend und von Ihnen mitgeteilt angeführt wird. In ein schon seit geraumer Zeit in Reinschrift vorliegendes Manuskript
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Vgl. M. A. \textsc{Stern}, \textit{Über einen Satz von Gauss}, Göttinger Nachrichten 1869, S. 330, abgedruckt in Werke X2, S. 70.]\par
\noindent [**) Siehe die beiden als \textls[120]{Anhang} zu diesem Brief abgedruckten Briefstellen.]\par
\noindent [***) Gemeint ist jedenfalls: \textit{Beweis des Harriotschen Satzes} von J. A. \textsc{Grunert}, \textsc{Crelles} Journal für Mathematik \textbf{2} (1828), S. 335—344.]\par\endgroup
\smallskip\noindent\small X1.\hfill 32\normalsize
\clearpage
\ArithmeticHead{250}{L}{ANALYSIS. BRIEFWECHSEL.}
\SourceLeaf{257}
\noindent nahm ich (mit den Änderungen, die für die Einbindung in den übrigen Text nötig waren) Ihren einfachen und einfallsreichen Beweis auf, weil durch sein Weglassen eine wesentliche Lücke in der Abhandlung entstanden wäre und weil ich dachte, dass Sie bei Ihren übrigen wichtigen und schwierigen Untersuchungen wohl kaum so bald dazu kommen würden, diesen Beweis selbst zu veröffentlichen. Jetzt nutze ich diese Gelegenheit, Sie um die Genehmigung dieser Veröffentlichung zu bitten.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .\}

\begin{center}[b.]\par\medskip \textsc{Gauss} an \textsc{Pfaff}. Göttingen, 21. März 1825.\end{center}
\HistoricCitation{[Sammlung von Briefen gewechselt zwischen \textsc{Joh. Friedrich Pfaff} und .\enspace .\enspace .\enspace .\ Anderen; herausg. von Dr. \textsc{Carl Pfaff}, Leipzig 1853, S. 277—278.]}
\noindent .\enspace .\enspace .\enspace .\enspace .\enspace .\quad Im nächsten Sommer werden mich meine Dreiecksmessungen wieder von Göttingen wegführen; ich muss noch ein Dreiecksnetz von Barmen bis nach Ostfriesland, bis zur Nordsee und bis nach Helgoland führen. Ich wünsche mir sehr, alle Arbeiten dieser Art, die noch ausstehen, in einem Zug abzuschließen, um dann die Lebensjahre, die der Himmel mir noch schenken wird, ungestört den Arbeiten im Studierzimmer widmen zu können. Einer der größten Reize dieser Messungen liegt für mich darin, dass sie mir Gelegenheit geben, meine eigene theoretische Methode zur Behandlung solcher Messungen anzuwenden. Nach Abschluss der Messungen werde ich darüber ein eigenes Werk von vermutlich beträchtlichem Umfang ausarbeiten\textsuperscript{[*)]}. Meine Preisschrift über die Transformation von Flächen ist, wie ich höre, jetzt im Druck\textsuperscript{[**)]}. Zurzeit beschäftige ich mich mit einer Untersuchung aus der höheren Arithmetik, die den Anfang der Theorie der biquadratischen Reste bilden soll; wenn es möglich ist, werde ich die Abhandlung der
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Erschienen sind die Abhandlungen\par
\noindent\hspace{1.5em}\textit{Disquisitiones generales circa superficies curvas}, 1827, Werke IV, S. 217;\par
\noindent\hspace{1.5em}\textit{Untersuchungen über Gegenstände der höheren Geodaesie} I, 1843, ebenda, S. 259; II, 1846, ebenda, S. 301.]\par
\noindent [**) \textit{Allgemeine Auflösung der Aufgabe, die Theile einer gegebenen Fläche auf einer andern gegebenen Fläche so abzubilden, dass die Abbildung dem abgebildeten in den kleinsten Theilen ähnlich wird}, erschienen Altona 1825, Werke IV, S. 189; vgl. zum Druck dieser Abhandlung \textit{Briefwechsel zwischen C. F. Gauss und H. Schumacher} II, 1860. S. 5—7.]\par\endgroup
\clearpage
\ArithmeticHead{251}{R}{GAUSS AN PFAFF.}
\SourceLeaf{258}
\noindent Königlichen Sozietät noch vor meiner diesjährigen Abreise vorlegen\textsuperscript{[*)]}. Mit Spannung sehe ich Ihrem neuen Werk entgegen\textsuperscript{[**)]}. Ich fühle mich geehrt, dass Sie meinen Beweis des \textsc{Harriot}’schen Lehrsatzes darin aufnehmen wollen: Ich habe ihn öfter mündlich vorgetragen, weiß aber nicht, wie er in die Hände von Professor \textsc{Münchow} gekommen ist. Ich mache mir keine Sorgen, dass er auf seinem Weg durch mehrere Hände vielleicht entstellt worden sein könnte, da Sie das in diesem Fall sofort erkannt und ihn mir dann zunächst zur Bestätigung mitgeteilt hätten. So wie ich ihn mir aufgeschrieben habe, füllt er kaum mehr als eine Oktavseite.\quad .\enspace .\enspace .\enspace .\enspace .\enspace .\enspace .
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
\begingroup\footnotesize
\noindent [*) Die Abhandlung \textit{Theoria residuorum biquadraticorum, Comment. prima}, Werke II, S. 65, ist der Königlichen Sozietät am 5. April 1825 vorgelegt worden. Dem Briefwechsel nach hat \textsc{Gauss} seine Reise um den 20. April angetreten.]\par
\noindent [**) Dieses Werk von \textsc{Pfaff} ist nicht erschienen (vgl. \textsc{Gauss} an \textsc{Bessel}, oben S. 247); \textsc{Pfaff} ist am 20. April 1825 gestorben.]\par\endgroup
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\AgmNotEqual}{\mathrel{\ooalign{\hfil$=$\hfil\cr\hfil$|$\hfil\cr}}}
\ArithmeticHead{251}{R}{GAUSS AN BESSEL.}
\SourceLeaf{258b}
\pdfbookmark[1]{Bemerkungen: Abriss der Theorie des arithmetisch-geometrischen Mittels}{de-x1-agm-abriss}
\HistoricTitle{BEMERKUNGEN.}
\par\indent Die oben (beginnend auf S. 172) zum ersten Mal im Zusammenhang abgedruckten Aufzeichnungen enthalten zusammen mit den bereits in den Bänden III und VIII der Werke aus dem Nachlass veröffentlichten Stücken und mit den artt. 16.—19. der von \textsc{Gauss} selbst veröffentlichten \textit{Determinatio attractionis} (1818, Werke III, S. 352) so gut wie alles, was von \textsc{Gauss}’ Arbeiten zur Theorie des \textls[120]{arithmetisch-geometrischen Mittels}\textsuperscript{***)} überliefert ist. Zum Teil sind die vorstehenden Aufzeichnungen so lückenhaft, dass sie ausführliche Erläuterungen erfordern. Wir werden dabei eine feste und einheitliche Notation verwenden, die wir in enger Anlehnung an \textsc{Gauss} wählen und hier vorab zusammen mit einem Abriss der Theorie des agM. vorstellen wollen. Der Aufbau dieses Abrisses soll zugleich veranschaulichen, wie sich \textsc{Gauss}’ Untersuchungen auf diesem Gebiet entwickelt haben. Anschließend folgen die eigentlichen Erläuterungen, nach Abschnitten geordnet.
\begin{center}\textls[120]{Abriss der Theorie des arithmetisch-geometrischen Mittels.}\end{center}
\begin{center}1.\end{center}
\par\indent Es seien $a,b$ zwei beliebige Zahlen, $a\AgmNotEqual0$, $b\AgmNotEqual0$, $a^2\AgmNotEqual b^2$. Wir bilden den Algorithmus\textsuperscript{$\dagger$)}
\begin{equation*}\tag*{(1)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
a_1&=\dfrac{a+b}{2},& b_1&=\sqrt{ab},\\[5pt]
a_2&=\dfrac{a_1+b_1}{2},& b_2&=\sqrt{a_1b_1},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[4pt]
a_{n+1}&=\dfrac{a_n+b_n}{2},& b_{n+1}&=\sqrt{a_nb_n},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}
\end{array}\right.
\end{equation*}
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent ***) Wir schreiben im Folgenden stets kurz agM.
\par\indent $\dagger$) Er findet sich schon bei \textsc{Lagrange}, \textit{Sur une nouvelle Méthode de calcul intégral}, Mémoires de l’Acad. de Turin, \textbf{2}, 1784—85, Oeuvres II, S. 251, siehe besonders S. 272 ff., 304 ff.
\par}
\begin{flushright}32\textsuperscript{*}\end{flushright}
\clearpage
\ArithmeticHead{252}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{259}
\noindent Dann existiert\textsuperscript{*)}
\begin{equation*}\tag*{(2)}
\lim_{n\to\infty}a_n=\lim_{n\to\infty}b_n=M(a,b)=M(a_n,b_n)
\end{equation*}
\noindent und wird als agM. von $a$ und $b$ bezeichnet. Für ein beliebiges $\rho$ gilt
\begin{equation*}\tag*{(3)}M(\rho a,\rho b)=\rho M(a,b).\end{equation*}
\par\indent Setzt man
\begin{equation*}\tag*{(4)}c^2=\sqrt{a^2-b^2}\end{equation*}
\noindent und bildet den Algorithmus
\begin{equation*}\tag*{(5)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
\bar a_1&=\dfrac{a+c}{2},& \bar c_1&=\sqrt{ac},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[4pt]
\bar a_{n+1}&=\dfrac{\bar a_n+\bar c_n}{2},&\bar c_{n+1}&=\sqrt{\bar a_n\bar c_n},\\[4pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}
\end{array}\right.
\end{equation*}
\noindent der zum Grenzwert
\begin{equation*}\tag*{(6)}\lim_{n\to\infty}\bar a_n=\lim_{n\to\infty}\bar c_n=M(a,c)\end{equation*}
\noindent führt, so lässt sich zwischen den beiden Algorithmen (1) und (5) durch \textls[120]{Rückwärtsfortsetzung} ein Zusammenhang herstellen. Dazu bildet man:
\begin{equation*}\tag*{(4a)}c_n=\sqrt{a_n^2-b_n^2}\qquad(n=1,2,3,\ldots).\end{equation*}
\noindent Dann ist
\begin{equation*}\tag*{(7)}
\left\{\begin{array}{r@{}l@{\quad}r@{}l}
a&=a_1+c_1,&b&=a_1-c_1,\\[3pt]
\multicolumn{4}{c}{.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.}\\[3pt]
a_{n-1}&=a_n+c_n,&b_{n-1}&=a_n-c_n.
\end{array}\right.
\end{equation*}
\noindent Man bildet nun analog
\begin{equation*}\tag*{$(1')$}
\left\{\begin{aligned}
&a_{-1}=a+c,\qquad b_{-1}=a-c,\\
&c_{-1}=\sqrt{a_{-1}^2-b_{-1}^2},\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[3pt]
&a_{-n-1}=a_{-n}+c_{-n},\qquad b_{-n-1}=a_{-n}-c_{-n},\\
&c_{-n-1}=\sqrt{a_{-n-1}^2-b_{-n-1}^2},
\end{aligned}\right.
\end{equation*}
\noindent dann gelten in den beiden Folgen
\[
\begin{gathered}
\ldots a_{-2},\ a_{-1},\ a,\ a_1,\ a_2,\ldots\\
\ldots b_{-2},\ b_{-1},\ b,\ b_1,\ b_2,\ldots
\end{gathered}
\]
\noindent die für positive Indizes aufgestellten Beziehungen auch für negative Indizes, und ferner gilt
\begin{equation*}\tag*{(8)}\frac{1}{2^n}a_{-n}=\bar a_n,\qquad\frac{1}{2^n}c_{-n}=\bar c_n.\end{equation*}
\noindent Die Rückwärtsfortsetzung des Algorithmus (5) ergibt sich, indem man Folgendes setzt:
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) \textsc{Gauss} liefert den Existenzbeweis (Werke III, S. 361) nur für positive reelle $a,b$ und unter der Annahme, dass im Algorithmus (1) alle Quadratwurzeln mit positivem Vorzeichen gewählt werden. Den direkten und vollständigen Existenzbeweis für den allgemeinsten Fall hat zuerst L. v. \textsc{Dávid} erbracht, \textsc{Crelles} Journal für Mathematik \textbf{135} (1907), S. 62.\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small253}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABRISS DER THEORIE.}
\SourceLeaf{260}
\begin{equation*}\tag*{(8)}\bar b_n^2=\bar a_n^2-\bar c_n^2\qquad(n=1,2,3,\ldots)\end{equation*}
\noindent und
\begin{equation*}\tag*{$(5)'$}
\left\{\begin{aligned}
&\bar a_{-1}=a+b,\qquad\bar c_{-1}=a-b,\\
&\bar b_{-1}=\sqrt{\bar a_{-1}^2-\bar c_{-1}^2},\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\\[3pt]
&\bar a_{-n-1}=\bar a_{-n}+\bar b_{-n},\qquad\bar c_{-n-1}=\bar a_{-n}-\bar b_{-n},\\
&\bar b_{-n-1}=\sqrt{\bar a_{-n-1}^2-\bar c_{-n-1}^2}\\[3pt]
&.\,.\,.\,.\,.\,.\,.\,\raisebox{.4ex}{.}\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.
\end{aligned}\right.
\end{equation*}
\noindent Dann gilt für $n=1,2,3,\ldots$
\begin{equation*}\tag*{(8a)}2^na_n=\bar a_{-n},\qquad2^nb_n=\bar b_{-n},\qquad2^nc_n=\bar c_{-n}\end{equation*}
\noindent und ferner
\begin{equation*}\tag*{(9)}
\left\{\begin{aligned}
\lim_{n\to\infty}a_n&=\lim_{n\to\infty}b_n=\lim_{n\to\infty}\frac{\bar a_{-n}}{2^n}=\lim_{n\to\infty}\frac{\bar b_{-n}}{2^n}\\
&=M(a,b)=M(a_n,b_n)=M(a_{-n},b_{-n})\\
&=2^{-n}M(\bar a_{-n},\bar b_{-n})=2^nM(\bar a_n,\bar b_n),\\[6pt]
\lim_{n\to\infty}\bar a_n&=\lim_{n\to\infty}\bar c_n=\lim_{n\to\infty}\frac{a_{-n}}{2^n}=\lim_{n\to\infty}\frac{b_{-n}}{2^n}\\
&=M(a,c)=M(\bar a_n,\bar c_n)=M(\bar a_{-n},\bar c_{-n})\\
&=2^nM(a_n,c_n)=2^{-n}M(a_{-n},c_{-n}).
\end{aligned}\right.
\end{equation*}
\noindent Schließlich gelten die Gleichungen
\begin{equation*}\tag*{(10)}
\left\{\begin{aligned}
\sqrt{a_n}+\sqrt{b_n}&=2\sqrt{a_{n+2}},\\
\sqrt{a_n}-\sqrt{b_n}&=2\sqrt{c_{n+2}}.
\end{aligned}\right.
\end{equation*}
\noindent wobei man $a_0=a$, $b_0=b$, $c_0=c$ setzt.
\begin{center}2.\end{center}
\par\indent Aus den Definitionsgleichungen des Algorithmus folgen (siehe Werke III, S. 373, vgl. auch die Ausführungen von \textsc{Schering}, ebenda S. 380) die Gleichungen
\begin{equation*}\tag*{(11)}
\begin{aligned}
\frac{1}{c^2}d\log\frac ab&=\frac1{2^n}\frac1{c_n^2}d\log\frac{a_n}{b_n}\\
&=\frac1{2^n}\frac1{b_n^2}d\log\frac{c_n}{a_n}=\frac1{2^n}\frac1{a_n^2}d\log\frac{c_n}{b_n}.
\end{aligned}
\end{equation*}
\noindent Lassen wir also $n$ als positive ganze Zahl ins Unendliche wachsen, so gilt
\[\frac1{c^2}d\log\frac ab=-\lim_{n\to\infty}\frac1{2^n}\frac1{b_n^2}d\log\frac{a_n}{c_n}\]
\noindent oder, da nach (9)
\begin{equation*}\tag*{(12)}\frac1{2^n}\log\frac{4a_n}{c_n}=\frac{M(a,b)}{M(a,c)}\, .\,\frac{M(a_n,c_n)}{M(a_n,b_n)}\log\frac{4a_n}{c_n}\end{equation*}
\noindent gilt,
\begin{equation*}\tag*{(13)}\frac1{c^2}d\log\frac ab=-C\frac1{M(a,b)^2}d\frac{M(a,b)}{M(a,c)},\end{equation*}
\noindent wobei vorübergehend
\begin{equation*}\tag*{(14)}C=\lim_{n\to\infty}\frac{M(a_n,c_n)}{M(a_n,b_n)}\log\frac{4a_n}{c_n}=\lim_{\varepsilon\to0}M(1,\varepsilon)\log\frac4\varepsilon\end{equation*}
\noindent gesetzt wurde. Zur Bestimmung dieses Grenzwerts wendet \textsc{Gauss} in der Aufzeichnung [IX.] art. [4.], S. 220, das folgende Verfahren an.
\clearpage
\ArithmeticHead{254}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{261}
\par\indent Wir setzen
\begin{equation*}\tag*{(15)}k=\sqrt{\frac{a^2-b^2}{a^2}}=\frac ca,\quad k'=\frac ba,\quad k^2+k'^2=1,\end{equation*}
\begin{equation*}\tag*{(16)}
\left\{\begin{aligned}
A&=\frac a{M(a,c)}=\frac1{M(1,k)},\\[4pt]
B&=\frac a{M(a,b)}=\frac1{M(1,k')}.
\end{aligned}\right.
\end{equation*}
\noindent Dann lautet die Gleichung (13)
\[-\frac1{c^2}d\log k'=-\frac C{a^2}(AdB-BdA)\]
\noindent oder (vgl. Werke III, S. 222, Gl. [96] und oben [IX.] art. [4.], S. 220)
\begin{equation*}\tag*{(17)}\frac1C=k'(k'^2-1)\left(A\frac{dB}{dk'}-B\frac{dA}{dk'}\right).\end{equation*}
\noindent Für $A,B$ gelten die Reihenentwicklungen
\begin{equation*}\tag*{(18)}
\begin{aligned}
A&=1+\frac14k'^2+\left(\frac{1\, .\,3}{2\, .\,4}\right)^2k'^4+\ldots\\
&=F\left(\frac12,\frac12,1,k'^2\right),\qquad |k'|<1,
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{(19)}
\begin{aligned}
B&=1+\frac14k^2+\left(\frac{1\, .\,3}{2\, .\,4}\right)^2k^2+\ldots\\
&=F\left(\frac12,\frac12,1,k^2\right),\qquad |k|<1,
\end{aligned}
\end{equation*}
\noindent die sich am einfachsten nach der von \textsc{Gauss} in der Abhandlung von 1800 (Werke III, S. 366) angegebenen Methode\textsuperscript{*)} ableiten lassen.
\par\indent Aus ihnen ergibt sich (vgl. den art. 8. der Abhandlung von 1800, Werke III, S. 370) zunächst, dass $A,B$ ein System linear unabhängiger Lösungen der Differentialgleichung
\begin{equation*}\tag*{(20)}k'(k'^2-1)\frac{d^2u}{dk'^2}+(3k'^2-1)\frac{du}{dk'}+k'u=0\end{equation*}
\noindent bilden. Daraus folgt durch einfache Integration, dass die rechte Seite von (17), also auch $C$, von $k'$ unabhängig ist (siehe oben [IX.] art. [4.], S. 220\textsuperscript{**)}).
\par\indent Ferner lässt sich mit Hilfe der Reihenentwicklungen (18), (19) leicht die Beziehung angeben, die das agM. mit dem Ellipsenquadranten verknüpft.
\par\indent Für eine Ellipse mit den Halbachsen $a$ und $b$, $a>b$, gelten die bekannten Darstellungen des Quadranten $q$ durch ein Integral und eine Reihe\textsuperscript{***)}
\begin{equation*}\tag*{(21)}
\left\{\begin{aligned}
q&=a\int_0^1\frac{(1-k^2x^2)dx}{\sqrt{(1-x^2)(1-k^2x^2)}}\\[4pt]
&=\frac\pi2a\left(1-\left(\frac12\right)^2\frac{k^2}1-\left(\frac{1\, .\,3}{2\, .\,4}\right)^2\frac{k^4}3-\ldots\right).
\end{aligned}\right.
\end{equation*}
\noindent Der Vergleich mit (19) ergibt (siehe oben [II.] art. [2.], Gl. [14], S. 178)
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Vgl. H. v. \textsc{Mangoldt}, \textit{Über eine Stelle aus den von Gauss nachgelassenen Schriften über das arithm.-geom. Mittel}, Zeitschrift für Mathem. und Physik \textbf{20}, 1875, S. 362.
\par\indent **) Vgl. auch den art. [4.] des Abschnitts [VII.] S. 211.
\par\indent ***) Siehe z. B. \textsc{Euler}, \textit{Animadversiones in Rectificationem Ellipsis}, Opuscula varii argumenti II (1750), S. 128; Opera omnia, ser. I, vol. 20, S. 21. Vgl. oben [II.], art. [1.], S. 177.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small255}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABRISS DER THEORIE.}
\SourceLeaf{262}
\begin{equation*}\tag*{(22)}q=\frac\pi2a\left(k(1-k^2)\frac{dB}{dk}+(1-k^2)B\right).\end{equation*}
\par\indent Nun folgt aus der Differentialgleichung (20) auf elementare Weise, dass
\begin{equation*}\tag*{(23)}\lim_{k\to1}(1-k)B=0,\end{equation*}
\noindent ferner ist \textls[120]{geometrisch} offensichtlich, dass bei festem $a$ und gegen null abnehmendem $b$ der Viertelumfang der Ellipse gegen den Grenzwert $a$ strebt, also dass
\begin{equation*}\tag*{(24)}\lim_{k\to1}q=a\end{equation*}
\noindent ist. Danach ergibt sich aus (22)
\begin{equation*}\tag*{(25)}\lim_{k\to1}k(1-k^2)\frac{dB}{dk}=\frac2\pi.\end{equation*}
\par\indent Da $A$ ebenso von $k'$ abhängt wie $B$ von $k$, folgt aus (23) und (25)
\begin{equation*}\tag*{(26)}\lim_{k'\to1}(1-k')A=0,\quad\lim_{k'\to1}k'(1-k'^2)\frac{dA}{dk'}=\frac2\pi,\end{equation*}
\noindent und da nach (19) offenbar
\[\lim_{k'\to1}B=1,\qquad\lim_{k'\to1}\frac{dB}{dk'}=-\frac12\]
\noindent ist, erhalten wir, indem wir in der Gleichung (17) $k'$ gegen $1$ konvergieren lassen,
\begin{equation*}\tag*{(27)}\frac1C=\frac2\pi\end{equation*}
\noindent woraus sich für den Grenzwert (14) der Wert $\dfrac\pi2$ und damit die Gleichung
\begin{equation*}\tag*{(14a)}\lim_{\varepsilon\to0}M(1,\varepsilon)\log\frac4\varepsilon=\frac\pi2\end{equation*}
\noindent ergeben. Die Gleichung (13) hat demnach die Form
\begin{equation*}\tag*{(13a)}\frac1{c^2}d\log\frac ab=-\frac\pi2\frac1{M(a,b)^2}d\frac{M(a,b)}{M(a,c)},\end{equation*}
\noindent und aus (12) ergibt sich, indem man $n$ ins Unendliche wachsen lässt,
\begin{equation*}\tag*{(12a)}\lim_{n\to\infty}\frac1{2^n}\log\frac{4a_n}{c_n}=\frac\pi2\, .\,\frac{M(a,b)}{M(a,c)}.\end{equation*}
\par\indent Die Gleichung (13a) hat \textsc{Gauss} für außerordentlich wichtig gehalten; er hat sie wiederholt aufgezeichnet, oben [IX.] art. [4.] als \textls[120]{schönen Lehrsatz}, in der in Werke VIII, S. 98, abgedruckten Aufzeichnung als \textls[120]{höchst eleganten Lehrsatz}.
\Needspace{10\baselineskip}
\begin{center}3.\end{center}
\par\indent Die für $|x|<1$ konvergenten Reihen, deren Exponenten die Quadratzahlen sind,
\begin{equation*}\tag*{(28)}\left\{\begin{aligned}p(x)&=1+2x+2x^4+2x^9+\ldots\\q(x)&=1-2x+2x^4-2x^9+\ldots\end{aligned}\right.\end{equation*}
\noindent erfüllen (vgl. Werke III, S. 466) die Gleichungen
\begin{equation*}\tag*{(29)}\left\{\begin{aligned}\tfrac12[p(x)^2+q(x)^2]&=p(x^2)^2,\\p(x)\, .\,q(x)&=q(x^2)^2.\end{aligned}\right.\end{equation*}
\clearpage
\ArithmeticHead{256}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{263}
\noindent Setzt man also
\begin{equation*}\tag*{(30)}a=\mu p(x)^2,\qquad b=\mu q(x)^2,\end{equation*}
\noindent so ist
\begin{equation*}\tag*{(31)}a_n=\mu p(x^{2^n})^2,\quad b_n=\mu q(x^{2^n})^2.\quad(n=\pm1,\pm2,\ldots)\end{equation*}
\noindent Es stellt sich nun die Frage, ob sich bei gegebenen $a,b$ die Größen $\mu$ und $x$ stets so bestimmen lassen, dass die Gleichungen (30) gelten.
\par\indent Da
\[\lim_{n\to\infty}p(x^{2^n})=\lim_{n\to\infty}q(x^{2^n})=1\]
\noindent gilt, ist das arithmetisch-geometrische Mittel von $p(x)^2$ und $q(x)^2$ gleich eins (vgl. Werke III, S. 467, Theorem (23)); wir erhalten also
\begin{equation*}\tag*{(32)}\mu=M(a,b).\end{equation*}
\noindent Definiert man nun $r(x)$ so, dass
\[r(x)^4=p(x)^4-q(x)^4,\]
\noindent so gilt also
\begin{equation*}\tag*{(33)}c=M(a,b)r(x)^2\end{equation*}
\noindent und allgemein
\begin{equation*}\tag*{(33a)}c_n=M(a,b)r(x^{2^n})^2,\qquad(n=\pm1,\pm2,\ldots)\end{equation*}
\noindent und aus der zweiten der Gleichungen (10) ergibt sich für $n=0$
\begin{equation*}\tag*{(34)}2r(x^4)=p(x)-q(x),\end{equation*}
\begin{equation*}\tag*{(35)}r(x)=2x^{\frac14}(1+x^2+x^6+x^{10}+\ldots)\end{equation*}
\noindent Daraus folgt
\begin{equation*}\tag*{(36)}\lim_{n\to\infty}\left\{\frac{r(x^{2^n})}{2}\right\}^{\frac1{2^{n-2}}}=x,\end{equation*}
\noindent also nach (33)
\begin{equation*}\tag*{(37)}x=\lim_{n\to\infty}\left\{\frac{c_n}{4M(a,b)}\right\}^{\frac1{2^{n-1}}}=\lim_{n\to\infty}\left(\frac{c_n}{4a_n}\right)^{\frac1{2^{n-1}}}\end{equation*}
\noindent (vgl. oben [IX.] art. [11.], S. 227)), sodass sich aus dem Vergleich mit (12a) die Formel
\begin{equation*}\tag*{(38)}x=e^{-\pi\frac{M(a,b)}{M(a,c)}}\end{equation*}
\noindent ergibt.
\Needspace{10\baselineskip}
\begin{center}4.\end{center}
\par\indent Die Beziehung des arithmetisch-geometrischen Mittels zum vollständigen elliptischen Integral erster Art wird durch die Formeln (vgl. (15), (16))
\begin{equation*}\tag*{(39)}
\left\{\begin{aligned}
A&=\frac a{M(a,c)}=\frac1{M(1,k)}=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-k'^2x^2)}}\\[6pt]
B&=\frac a{M(a,b)}=\frac1{M(1,k')}=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}}
\end{aligned}\right.
\end{equation*}
\clearpage
\fancyhead{}\fancyhead[R]{\small257}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT I.}
\SourceLeaf{264a}
\noindent dargestellt. Für ihre Herleitung hat \textsc{Gauss} zwei verschiedene Methoden angegeben. Bei der älteren\textsuperscript{*)} wird zuerst mithilfe der Reihenentwicklung (18) von $A$ gezeigt, dass in der Entwicklung nach den Kosinus der Vielfachen von $\varphi$ für die Funktion
\[\frac1{\sqrt{1-k'^2\cos^2\varphi}}=P+2Q\cos2\varphi+2R\cos4\varphi+\ldots\]
\noindent der von $\varphi$ unabhängige Teil
\[P=\frac1{M(1,\sqrt{1-k'^2})}=A\]
\noindent ist, woraus dann durch Integration nach $\varphi$ zwischen den Grenzen $0$ und $\dfrac\pi2$ die Integraldarstellung (39) von $A$ folgt. Bei der späteren\textsuperscript{**)} wird durch Anwendung der \textsc{Landen}-Transformation\textsuperscript{***)} direkt die Invarianz des Integrals
\[\int_0^{\frac\pi2}\frac{d\varphi}{\sqrt{a^2\cos^2\varphi+b^2\sin^2\varphi}}\]
\noindent beim Übergang von $a,b$ zu $a_1,b_1$ gezeigt und daraus die Darstellung (39) durch Grenzübergang gewonnen.
\ClosingRule
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Siehe die Aufzeichnungen [III.] art. [2.], oben S. 182 und [IV.] artt. [1.], [2.], S. 184, 185, ferner die Abhandlung von 1800, art. 8, Werke III, S. 370 und Werke VIII, S. 84.
\par\indent **) Siehe die Aufzeichnung [IX.] art. [10.] oben S. 227 und die \textit{Determinatio attractionis} (1818), art. 16, Werke III, S. 352.
\par\indent ***) Diese findet sich schon bei \textsc{Lagrange} a. a. O. Oeuvres II, S. 273.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small257}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT I.}
\SourceLeaf{264b}
\pdfbookmark[1]{Erläuterungen zu [I.]}{de-x1-agm-erlaeuterung-i}
\begin{center}\textls[120]{Erläuterungen zu [I.], S. 172—176.}\end{center}
\par\indent In der Formel [1] des art. [1.] bedeutet $\mathrm{Tm.}\,(1+x)$, was als »Mittel von $1+x$« zu lesen wäre, das agM. zwischen $1+x$ und $1$, also
\begin{equation*}\tag*{$[1]'$}\mathrm{Tm.}\,(1+x)=M(1+x,1),\end{equation*}
\noindent die für $|x|<1$ konvergente Potenzreihe findet sich (mit einer Methode zu ihrer Herleitung) im art. 5. der Abhandlung von 1800, Werke III, S. 365 Eine andere Methode, um zu dieser Reihenentwicklung zu gelangen, gibt \textsc{Pfaff} in seinem Brief vom 24. November 1799 (siehe Briefwechsel [1.], S. 232, vgl. auch die unten folgenden Erläuterungen dazu). In [2] stellt \textsc{Gauss} die Umkehrung der Reihe [1] auf.
\par\indent In [3] wird eine neue Funktion eingeführt, die \textsc{Gauss} als »Basis mit dem Modul $u$«, also als Umkehrfunktion einer Funktion namens »Modul«, bezeichnet\textsuperscript{$\dagger$)}. Diese erscheint am Ende des art. [2.] als $\lambda(1+z)$; in dem der Scheda Ab entnommenen art. [3.] wird sie mit $l(1+x)$ bezeichnet. Die im art. [4.], Formel [8], oben S. 175 angedeutete Rechnung zeigt, dass, soweit die ersten Glieder in Betracht kommen,
\begin{equation*}\tag*{$[3]'$}1+x=1+u+\frac{u^2}{4}+\frac{u^4}{448}-\frac{u^5}{2240}+\ldots\end{equation*}
\noindent in der Tat die Umkehrung der Reihe
\begin{equation*}\tag*{$[6]'$}u=l(1+x)=x-\frac{x^2}{4}+\frac{x^3}{8}-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots\end{equation*}
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent $\dagger$) Vgl. die Angabe zu Beginn des art. [1.]; die Reihe [3] liefert für $u=0{,}82781$ in der Tat näherungsweise den Wert $2$.\par}
\noindent X1.\hfill33\par
\clearpage
\ArithmeticHead{258}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{265}
\noindent ist; die Addition der in [8] untereinander stehenden Reihen ergibt nämlich $1+x$. Zu einer analytischen Definition der Funktion »Basis mit dem Modul $u$« oder $1+x$ führt die Darstellung [4] (oben S. 172) für $x^2$. Danach gilt nämlich
\begin{equation*}\tag*{$[4]'$}x^2=u^2+\frac{u^3}{1\, .\,2}+\frac{u^4}{1\, .\,2\, .\,8}+\frac{u^5}{1\, .\,2\, .\,8\, .\,14}+\frac{u^6}{1\, .\,2\, .\,8\, .\,14\, .\,20}+\ldots,\end{equation*}
\noindent also, wenn wir in bekannter Weise\textsuperscript{*)}
\[
P_u(k)=\int_0^u e^{-t}t^{k-1}dt=e^{-u}u^k\left\{\frac1k+\frac{u}{k(k+1)}+\frac{u^2}{k(k+1)(k+2)}+\ldots\right\}
\]
\noindent setzen,
\begin{equation*}\tag*{$[4]''$}x^2=u^2+\frac{u^3}{1\, .\,2}\left\{1+e^{\frac u6}\left(\frac u6\right)^{-\frac13}P_{\frac u6}\left(\frac86\right)\right\}.\end{equation*}
\noindent Hieraus folgt
\[1+x=1+\sqrt{u^2+\frac{u^3}{2}\left(1+e^{\frac u6}\left(\frac u6\right)^{-\frac13}\int_0^{\frac u6}e^{-t}t^{\frac13}dt\right)}\]
\noindent oder
\begin{equation*}\tag*{$[3]''$}x=u\sqrt{1+\frac u2\left(1+e^{\frac u6}u^{-\frac13}\frac16\int_0^u e^{-\frac u6}u^{\frac13}du\right)}.\end{equation*}
\noindent Daraus ergibt sich für $x$ und $u$ die Differentialgleichung
\begin{equation*}\tag*{$(\alpha)$}du(16x^2-4u^2+ux^2)=12uxdx.\end{equation*}
\par\indent Die neuere Theorie der Differentialgleichungen erster Ordnung ermöglicht es, mithilfe dieser Differentialgleichung die Angaben von \textsc{Gauss} zu bestätigen. Ich verdanke der Freundlichkeit von J. \textsc{Horn} die folgende Analyse der Differentialgleichung $(\alpha)$.
\par\indent »Setzt man $u=x(1+w)$, so verwandelt sich unsere Differentialgleichung in
\begin{equation*}\tag*{$(\beta)$}x\frac{dw}{dx}=\frac{8w-x+12w^2-2xw+4w^3-xw^2}{12-8w+x-4w^2+xw},\end{equation*}
\noindent die für kleine Werte von $x$ und $w$ die Form
\[x\frac{dw}{dx}=\frac23w-\frac1{12}x+\ldots\]
\noindent hat. Setzt man also $\xi=cx^{\frac23}$ ($c$ ist eine Konstante), so wird die Differentialgleichung $(\beta)$ durch eine Potenzreihe
\[w=C_{10}x+C_{01}\xi+\ldots\]
\noindent in $x$ und $\xi$ erfüllt, die für kleine $|x|$ und $|\xi|$ konvergiert. Für $c=0$ erhält man die in einer Umgebung von $x=0$ holomorphe Lösung
\[w=C_1x+C_2x^2+C_3x^3+\ldots\]
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Vgl. z. B. \textsc{Niels Nielsen}, \textit{Handbuch der Theorie der Gammafunktion}, Leipzig 1906, S. 25, l. (1), S. 28, Gl. (4), S. 210, Gl. (1).\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small259}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT I.}
\SourceLeaf{266}
\noindent Bestimmt man in dieser die Koeffizienten $C_1,C_2,C_3,\ldots$ durch Einsetzen in die Differentialgleichung und geht dann zu $u=x(1+w)$ zurück, so findet man für $u$ in der Tat die Reihe $[6]'$. — Andererseits lautet für $x^2=X$ die Differentialgleichung $(\alpha)$:
\[6u\frac{dX}{du}=(16+u)X-4u^2;\]
\noindent sie hat die Lösung
\[X=Cu^{\frac83}e^{\frac u6}+\sum_{n=2}^{\infty}c_nu^n,\]
\noindent wobei $C$ beliebig ist und $c_2=1$ sowie $(6n-16)c_n=c_{n-1}$ gelten. Für $C=0$ ergibt sich für $X$ die \textls[120]{überall konvergente} Potenzreihe $[4]'$.«
\par\indent So weit die Mitteilung von \textsc{Horn}.
\par\indent Wie die Funktion $l(1+x)$ mit dem agM. zusammenhängt, lässt sich dem art. [3.] entnehmen. Addiert man die in [5] (oben S. 174) untereinander geschriebenen Reihen, so erhält man
\[\frac12x-\frac18x^2+\frac1{16}x^3-\frac9{224}x^4+\ldots,\]
\noindent d. h. $\frac12l(1+x)$. Setzt man also die Reihe [7]
\[z=\mathrm{Tm.}\,(1+x)-1=\frac12x+\frac1{16}xx+\frac1{32}x^3-\frac{21}{1024}x^4+\ldots\]
\noindent in $l(1+x)$ an die Stelle von $x$ ein, so ist
\begin{equation*}\tag*{$[5]'$}l(1+z)=\frac12l(1+x).\end{equation*}
\noindent Im art. [5.] wird diese Gleichung in etwas anderer Form ausdrücklich angegeben. Das $y$ der dortigen Gleichung [12], oben S. 175, ist nämlich mit dem $x$ der Gleichung [2] des art. [1.] identisch, d. h. $y$ ist mit $z$ durch die Gleichung
\[1+z=\mathrm{Tm.}\,(1+y)=M(1+y,1)\]
\noindent verknüpft; lässt man also $\varphi z$ dasselbe bedeuten wie $l(1+z)$, so stimmt die Gleichung [13] vollständig mit $[5]'$ überein.
\par\indent Wir wollen nun in diese Funktionalgleichung $[5]'$ noch die Umkehrfunktion zu $u=l(1+x)$ einführen, also die Funktion, die \textsc{Gauss} in den artt. [1.] und [2.] \textls[120]{Basis mit dem Modul} $=u$ nennt und im art. [2.] auf S. 173 mit
\[\varepsilon^{*u*}=1+x=1+\sqrt{u^2+\frac12u^3+\frac1{16}u^4+\ldots}=1+u+\frac{u^2}{4}+\frac{u^4}{448}-\ldots\]
\noindent bezeichnet\textsuperscript{*)}; hier ist also $x^2$ eine \textls[120]{ganze transzendente Funktion} von $u$, vgl. oben die Gleichungen $[4]'$ und $[4]''$. Die Gleichung $[5]'$ ergibt dann die Darstellung
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Dass $\varepsilon^{*u*}$ tatsächlich diese Bedeutung hat, ergibt sich daraus, dass die Reihe für $\surd(\varepsilon^{*t*})$, ins Quadrat erhoben, die Reihe $1+t+\frac{t^2}{4}+\frac{t^4}{448}+\ldots$ liefert und dass auch die numerischen Werte von $\varepsilon^{*0{,}1*}$, ferner von $\varepsilon=\varepsilon^{*1*}$ und von $\varepsilon^{-1}=\varepsilon^{*-1*}$ stimmen. Wie $l(1+x)$ an den Logarithmus, so soll also die Umkehrfunktion an die Exponentialfunktion erinnern. Im art. [4.], S. 175, wird in [9] versucht, einen unmittelbaren Zusammenhang zwischen den Funktionen $l(1+x)$ und $\log(1+x)$ herzustellen; addiert man nämlich die untereinander geschriebenen Reihen, so erhält man\par}
\begin{flushright}33\textsuperscript{*}\end{flushright}
\clearpage
\ArithmeticHead{260}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{267}
\begin{equation*}\tag*{$[5]''$}1+x=\varepsilon^{*u*},\qquad\mathrm{Tm.}\,(1+x)=1+z=\varepsilon^{*\frac u2*}\end{equation*}
\noindent die \textsc{Gauss} vermutlich vor Augen hatte, als er die hier verwendeten Bezeichnungen einführte. Man kann die Bedeutung der im Abschnitt [I.] enthaltenen Aufzeichnungen wohl darin sehen, dass \textsc{Gauss} \textls[120]{die durch die Darstellung} $[5]''$ \textls[120]{bewirkte Uniformisierung des agM.} $M(1+x,1)$ \textls[120]{angestrebt hat.} Dass er diesen Weg später verlassen hat, zeigt, dass ihm dessen Mängel bewusst geworden sind. Die Uniformisierung $[5]''$ gilt nämlich nur für den in der Umgebung von $x=0$ durch die Reihe [1] dargestellten Zweig von $M(1+x,1)$, wie auch die Funktionalbeziehung $[5]'$ auf die Konvergenzbereiche der Reihen für $z$ und für $l(1+x)$ beschränkt ist. Wie \textsc{Gauss} zu der Erkenntnis gelangt sein mag, dass der hier verfolgte Gedankengang unzulänglich ist, ließ sich aus dem uns überlieferten Nachlass ebenso wenig feststellen wie der Ursprung der Funktion $l(1+x)$. Charakteristisch ist, dass \textsc{Gauss} sich hier der bloßen Induktion bedient, indem er Reiheninversionen, das Einsetzen einer Reihe in eine andere usw. durch die Berechnung der ersten 4 bis 5 Glieder erledigt; dies weist auf eine sehr frühe Abfassungszeit hin.
\par\indent Der Zettel, dem die artt. [1.] und [2.] entstammen und der die Überschrift trägt, die hier dem ganzen Abschnitt [I.] vorangestellt wurde, ist die älteste Aufzeichnung über das agM., die wir besitzen, und jedenfalls die erste, in der die Bezeichnung »agM.« verwendet wird\textsuperscript{*)}; er dürfte älter sein als die Aufzeichnungen in den artt. [3.]—[5.] der Scheda Ab, die aus den ersten Monaten des Jahres 1799 stammen\textsuperscript{**)}. In der Scheda Ab werden auch andere Bezeichnungen verwendet als auf dem Zettel: So heißt die Funktion »Modul von $1+x$« auf dem Zettel (siehe art. [2.]) $\lambda(1+x)$, in der Scheda Ab (siehe art. [3.]) dagegen $l(1+x)$, und für das agM. wird statt der Bezeichnung Tm. auf dem Zettel (art. [1.]) in der Scheda Ab (art. [5.]) die auch später beibehaltene Bezeichnung $M$ benutzt.
\par\indent Besonders bemerkenswert ist, dass auf S. 26 der Scheda Ab (siehe den art. [5.], S. 176) zum ersten Mal der \textls[120]{Kehrwert} des agM. erscheint. In seiner Abhandlung aus dem Jahr 1800 (aus dem Nachlass abgedruckt in Werke III, S. 361) vollzieht \textsc{Gauss} den Übergang vom agM. selbst zu seinem Kehrwert im art. 6 (a. a. O., S. 366, 367) und kündigt ihn am Schluss des art. 5 (a. a. O., S. 366) mit folgenden Worten an: »Da diese Koeffizienten\textsuperscript{***)} keine leicht erkennbare Gesetzmäßigkeit aufweisen, lassen wir diese Reihen beiseite und versuchen es auf einem anderen Weg, der mehr Erfolg bringen wird«. In diesen Worten kommt ein Erlebnis zum Ausdruck, und dieses kann nichts anderes sein als die in der Tagebuchnotiz Nr. 98 vom 30. Mai 1799 festgehaltene Bemerkung:
\begin{quote}»Wir haben bis zur elften Stelle bestätigt, dass das arithmetisch-geometrische Mittel zwischen $1$ und $\surd2$ $=\dfrac\pi\varpi$ ist; wenn dies bewiesen ist, wird sich in der Analysis gewiss ein ganz neues Gebiet eröffnen«\end{quote}
\noindent die ja im besonderen Fall von $M(\surd2,1)$ die Bedeutung gerade des Kehrwerts dieser Größe hervortreten lässt. Beachtet man, dass in der Scheda Ab, nämlich im art. [3.], oben S. 174, das agM. zwischen
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\[x-\frac14x^2+\frac18x^3-\frac9{112}x^4+\frac{131}{2240}x^5+\ldots=l(1+x).\]
\noindent Übrigens reduziert sich die oben von uns für die Darstellung von $x^2$ herangezogene Funktion $P_u(k)$ für $k=1$ auf $1-e^{-u}$.
\par\indent *) Die linke obere Ecke dieses Zettels ist abgerissen; dadurch sind die in eckigen Klammern stehenden Ergänzungen in der Überschrift auf S. 172 sowie in der ersten und dritten Textzeile auf S. 173 nötig geworden.
\par\indent **) Die Scheda Ab enthält nämlich auf S. 3 das Datum 1798, Nov. 28, auf S. 4 Dec. 10 und auf S. 5 1799, Febr. 5. Unsere Aufzeichnungen beginnen auf S. 20.
\par\indent ***) Gemeint sind die Koeffizienten der Reihe [1] (oben S. 172) für $M(1+x,1)$.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small261}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT II.}
\SourceLeaf{268a}
\noindent $1$ und $\surd2$ vorkommt\textsuperscript{*)}, so steht fest, dass diese Bemerkung über $M(\surd2,1)$\textsuperscript{**)} den Schritt ausgelöst hat, der auf jenen verheißungsvollen »anderen Weg« hinüberführte, und dass unsere Aufzeichnungen in der Scheda Ab gerade in jenen letzten Maitagen des Jahres 1799 entstanden sind. Was die Entwicklungen auf dem Zettel, d. h. die artt. [1.] und [2.], betrifft, so gibt es für ihre Datierung keinen sicheren Anhaltspunkt; sollte das $l(1+x)$ der Tagebuchnotiz Nr. 83 mit der durch die Reihe [6] definierten Funktion übereinstimmen, so müsste der Zettel vor April 1798 geschrieben worden sein; andernfalls könnte er mit der Tagebuchnotiz Nr. 95 vom Oktober 1798 in Verbindung gebracht werden, in der ja wie auch in Nr. 98 das »neue Feld in der Analysis« erwähnt wird.
\par\indent Die in den Abschnitten [II.], [III.], [IV.] zusammengestellten Aufzeichnungen zeigen das zielbewusste Fortschreiten auf dem nach dem 30. Mai 1799 eingeschlagenen Weg und die Eröffnung des neuen Feldes der Analysis: der Theorie der Modulfunktion und der elliptischen Funktionen. — Vgl. den Abschnitt III. des Aufsatzes »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X2.
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Die Zahl $0{,}19814$ entspricht $M(\surd2,1)-1$ auf fünf Dezimalstellen genau; vgl. Werke III, S. 364, Beispiel 4.
\par\indent **) Wie aus dem bereits erwähnten Brief [1.], S. 232, von \textsc{Pfaff} hervorgeht, hat \textsc{Gauss} diese Bemerkung an \textsc{Pfaff} brieflich mitgeteilt.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small261}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM ARITHMETISCH-GEOMETRISCHEN MITTEL. ABSCHNITT II.}
\SourceLeaf{268b}
\pdfbookmark[1]{Erläuterungen zu [II.]}{de-x1-agm-erlaeuterung-ii}
\begin{center}\textls[120]{Erläuterungen zu [II.], S. 177—180.}\end{center}
\par\indent Die Formeln [1], [5], [17] geben die bekannte\textsuperscript{***)} Reihenentwicklung des Ellipsenquadranten $q$ mit den Halbachsen $a,b$ $(a>b)$ nach Potenzen der Größe
\[B=\sqrt{\frac{a^2-b^2}{a^2}}\]
\noindent (siehe \textit{Abriß}, Gl. (21), S. 254; dort ist $k=B$ zu setzen).
\par\indent In den Formeln [1], [5] ist der Faktor $\frac\pi2a$ weggelassen. Die Gleichung [18] stellt, wenn man auf beiden Seiten den Faktor $a$ weglässt, die Entwicklung von $\frac{a}{M(a,b)}$ nach Potenzen von $B$ dar (vgl. \textit{Abriß}, Gl. (19), S. 254). \textsc{Gauss} dürfte diese Entwicklung auf dieselbe Weise gefunden haben, wie er sie im art. 7 der Abhandlung von 1800 (Werke III, S. 361, siehe dort S. 367) abgeleitet hat. Wir geben diese Herleitung hier wieder und verweisen auf eine zweite Art der Herleitung, die in der Aufzeichnung [III.] enthalten ist und auf die wir weiter unten zurückkommen.
\par\indent Es ist
\[\frac{a}{M(a,b)}=\frac{a}{M(a+c,a-c)}=\frac1{M(1+B,1-B)}=\frac1{M(1,\sqrt{1-B^2})};\]
\noindent setzt man nun
\[B=\frac{2t}{1+t^2},\]
\vfill
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent ***) Vgl. die oben auf S. 254 in der Fußnote angeführte Abhandlung \textsc{Eulers}, in der auf S. 128 die Reihenentwicklung für den Ellipsenquadranten genau in der von \textsc{Gauss} verwendeten Form angegeben wird. Dass auch die Bezeichnungen übereinstimmen, bestätigt, dass \textsc{Gauss} jene Abhandlung \textsc{Eulers} kannte. Sowohl \textsc{Euler} als auch \textsc{Gauss} verwenden $q$. Anstelle von \textsc{Euler}s $n$ verwendet \textsc{Gauss} in den Formeln des art. [1.] $B$, in späteren Formeln der artt. [2.] und [5.] dagegen $\nu$; den Buchstaben $n$ dürfte \textsc{Gauss} vermieden haben, weil er mit $n$ gewöhnlich eine ganze Zahl bezeichnete. Auf den ersten Durchschussblättern des \textsc{Leiste} legte sich \textsc{Gauss} (anscheinend nach der Liste von \textsc{Fuss} aus dem Jahr 1783) ein Verzeichnis der Werke \textsc{Eulers} an; er interessierte sich also schon sehr früh lebhaft für \textsc{Euler}.\par}
\clearpage
\ArithmeticHead{262}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{269}
\noindent so ergibt sich
\[M(1+B,1-B)=M(1,\sqrt{1-B^2})=M\left(1,\frac{1-t^2}{1+t^2}\right)=\frac1{1+t^2}M(1+t^2,1-t^2).\]
\noindent Setzt man außerdem in die Funktionalgleichung
\[M\left(1+\frac{2t}{1+t^2},\,1-\frac{2t}{1+t^2}\right)=\frac1{1+t^2}M(1+t^2,1-t^2)\]
\noindent die Entwicklung
\[\frac1{M(1+B,1-B)}=1+\alpha B^2+\beta B^4+\gamma B^6+\ldots\]
\noindent mit unbestimmten Koeffizienten ein, so findet man
\[\alpha=\frac14,\ \beta=\frac14\,.\,\frac9{16},\ \gamma=\frac14\,.\,\frac9{16}\,.\,\frac{25}{36},\ldots\]
\par\indent Den allgemeinen Zusammenhang zwischen dem arithmetisch-geometrischen Mittel und dem vollständigen elliptischen Integral erster Art kannte \textsc{Gauss} zu der Zeit, als er jene Formeln in den \textsc{Leiste} eintrug, jedenfalls noch nicht (siehe weiter unten).
\par\indent Die linke Seite der Formel [2] und das erste Glied von [6] geben also die Entwicklung von
\[\frac{Ba}{M(a,b)}=\frac{\sqrt{a^2-b^2}}{M(a,b)}=\frac{c}{M(a,b)}.\]
\par\indent Die Gleichung [6] entspricht somit der Formel (33) des \textit{Abrisses}, wenn man dort $x=z^2$ setzt. Sie enthält also den Zusammenhang zwischen dem arithmetisch-geometrischen Mittel und den Reihen, deren Exponenten eine arithmetische Folge zweiter Ordnung bilden beziehungsweise die Quadratzahlen sind\textsuperscript{*)}.
\par\indent Die Gleichung [2] enthält auf der rechten Seite nur die ersten beiden Glieder der Reihe $r^2$. Die Gleichung [3] ergibt sich aus [2] beziehungsweise [6], indem man $B$ berechnet. In solchen Operationen mit Reihen, etwa der Reihenumkehr und ähnlichen Verfahren, war \textsc{Gauss} schon sehr früh versiert\textsuperscript{**)}.
\par\indent Übrigens ist der Koeffizient von $z^5$ in [3] falsch. Die Reihe lautet
\begin{equation*}\tag*{$[3]'$}B=4z-16z^3+56z^5-160z^7-\ldots\end{equation*}
\par\indent Die Gleichung [4] ergibt sich, indem man [3] in [1] einsetzt. Daher ist auch in [4] der Koeffizient von $z^6$ falsch. Die richtige Formel lautet
\begin{equation*}\tag*{$[4]'$}1-4z^2+20z^4+663z^6+\ldots\end{equation*}
\par\indent Wenn wir die Bedeutung der Formeln [3], [4] in moderner Ausdrucksweise hervorheben wollen, so werden wir sagen: \textls[120]{Diese Formeln stellen die Uniformisierung des vollständigen elliptischen Integrals zweiter Art als Funktion des Moduls} $B$ \textls[120]{mithilfe der Modulfunktion dar.} Allerdings ist hier noch alles rein formal, da eine analytische Bestimmung der Variablen
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Solche Reihen betrachtet \textsc{Gauss} auch in der Tagebuchnotiz Nr. 58 vom 16. Febr. 1797; vgl. auch die Bemerkung \textsc{Scherings}, Werke III, S. 493, Zeilen 4—6, wonach \textsc{Gauss} den Zusammenhang zwischen dem arithmetisch-geometrischen Mittel und den Reihen, deren Exponenten die Quadratzahlen sind, 1794 gekannt haben soll. Mit dem arithmetisch-geometrischen Mittel hat sich \textsc{Gauss}, wie er im April 1816 an \textsc{Schumacher} schreibt (siehe oben Briefwechsel [7.], S. 247), seit 1791 beschäftigt. Wie \textsc{Gauss} in der Anzeige seiner Abhandlung \textit{Determinatio attractionis etc.} (Werke III, S. 360) angibt, hat er die Untersuchungen über das arithmetisch-geometrische Mittel unabhängig von den ähnlichen Untersuchungen von \textsc{Lagrange} (vgl. oben S. 251, Fußnote) und \textsc{Legendre} durchgeführt.
\par\indent **) Vgl. z. B. die Tagebuchnotiz Nr. 49 vom 27. Dezember 1796 und die Methoden des Abschnitts [I.].
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small263}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM ARITHMETISCH-GEOMETRISCHEN MITTEL. ABSCHNITT II.}
\SourceLeaf{270}
\noindent $z$ noch nicht angegeben wird. Sie ergibt sich erst später (siehe Abschnitt [IV.]). Der Ausdruck [7] hat den Wert
\begin{equation*}\tag*{$[7]'$}\frac1{B^2}\left(\frac2\pi\frac qa-\frac{a}{M(a,b)}\right);\end{equation*}
\noindent aus der Gleichung (siehe \textit{Abriß}, Gleichung (33))
\[r^2=\frac{c}{M(a,b)}\]
\noindent folgt nämlich
\[\frac{a}{M(a,b)}=\frac{r^2}{B}.\]
\par\indent Bis auf den Faktor $-\frac1{B^2}$ kommt der Ausdruck $[7]'$ auch in [19], oben S. 178, vor. Außerdem steht er mit der in [34], oben S. 180, auftretenden Größe $\mathbf L$ in der Beziehung
\begin{equation*}\tag*{$[7]''$}\frac{a}{M(a,b)}-\frac{2q}{\pi a}=\nu\mathbf L\qquad\left(\nu=B=\frac ca\right).\end{equation*}
\noindent Auf diese Beziehung kommen wir weiter unten (S. 265) zurück.
\par\indent Die Bedeutung der in den Formeln [11]—[16], [28], [29], [30], oben S. 178, 179, auftretenden Größe $\mathbf M$ ergibt sich am einfachsten wie folgt.
\par\indent In [35], oben S. 180, bezeichnet $M$ das arithmetisch-geometrische Mittel, und zwar ist
\[M\sqrt{1-\nu^2}=M(1,\sqrt{1-\nu^2})\,\text{\textsuperscript{*)}},\]
\noindent es ist also
\begin{equation*}\tag*{$[35]'$}K(\nu)=\frac1{M(1,\sqrt{1-\nu^2})}\,\text{\textsuperscript{**)}}.\end{equation*}
\par\indent Damit stimmen die Reihenentwicklung [33] (vgl. [2] und [6]) sowie die Funktionalgleichung [20] überein, die in [32] und [39] wiederholt wird. Die Gleichung [38], in der $K'$ die Ableitung von $K$ nach $\nu$ bezeichnet, kann zur Definition der Größe $L$ dienen. Aus der für $K'$ geltenden Funktionalgleichung [40] folgt dann in Verbindung mit [20] die in [29] angegebene Funktionalgleichung für $L$; unter derselben Nummer findet man die Definition von $\mathbf M$ als Quotienten von $L$ und $K$. Es ist also
\begin{equation*}\tag*{$[29]'$}\mathbf M(\nu)=1+\left(\nu-\frac1\nu\right)\frac{K'(\nu)}{K(\nu)}.\end{equation*}
\par\indent Mit der durch [38] definierten Größe $L$ steht die durch die Reihenentwicklung [34] festgelegte Größe $\mathbf L$ in enger Beziehung\textsuperscript{***)}.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Die Unterscheidung zwischen den Buchstaben $M$ und $\mathbf M$ wird in der Handschrift von \textsc{Gauss} nicht getroffen.
\par\indent **) $K(\nu)$ unterscheidet sich also vom \textsc{Jacobi}'schen
\[K=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}}\]
\noindent nur durch den Faktor $\frac2\pi$.
\par\indent ***) Auch die Unterscheidung zwischen den Buchstaben $\mathbf L$ und $L$ wurde vom Herausgeber eingefügt (vgl. Fußnote *)). Wahrscheinlich hat \textsc{Gauss} die Bezeichnung gegenüber einer »Uraufzeichnung« geändert. So lautete z. B. die Gleichung [38] ursprünglich $\nu K+(\nu^2-1)K'=L$ und wurde dann durch Korrekturen in die oben wiedergegebene Form gebracht.
\par}
\clearpage
\ArithmeticHead{264}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{271}
\par\indent Für $\mathbf L$ zeigt zunächst der Vergleich von [34] mit der Reihenentwicklung (21) des \textit{Abrisses} für den Ellipsenquadranten $q$, dass
\begin{equation*}\tag*{$[34]'$}-\frac\pi2a\mathbf L=\frac{dq}{d\nu}\end{equation*}
\noindent ist (in (21) ist $k=\nu$ zu setzen)\textsuperscript{*)}. Außerdem führt der Vergleich der Reihenentwicklungen [33], [34] und ihrer Ableitungen nach $\nu$ zu den Differentialbeziehungen [36] oder [37]. Der Vergleich der aus [37] folgenden Gleichung
\begin{equation*}\tag*{$[38]'$}\mathbf L=\nu K+(\nu^2-1)K'\end{equation*}
\noindent mit [38] ergibt die Beziehung zwischen $\mathbf L$ und $L$:
\begin{equation*}\tag*{$[34]''$}L=\frac1\nu\mathbf L=\frac12+\frac12\,.\,\frac12\,.\,\frac34\nu^2+\frac{1\,.\,1\,.\,3\,.\,3\,.\,5}{2\,.\,2\,.\,4\,.\,4\,.\,6}\nu^4+\ldots,\end{equation*}
\noindent sodass also (vgl. $[34]'$
\begin{equation*}\tag*{$[34]'''$}-\nu a\frac\pi2L=\frac{dq}{d\nu}\end{equation*}
\noindent ist\textsuperscript{**)}. — Für das durch $[29]'$ definierte $\mathbf M$ lässt sich die Funktionalgleichung [30] oder [12] sofort nachprüfen ([11] ist einfach die Umkehrung von [12]); aus ihr lässt sich die Entwicklung [28] unmittelbar herleiten. Die Potenzreihenentwicklung [13]\textsuperscript{***)} ergibt sich entweder direkt durch Anwendung der Funktionalgleichung [12] oder durch Division von $[34]''$ durch [33]. Diese doppelte Herleitung von [13] ist eine erwünschte Bestätigung unserer Deutung der Formeln von \textsc{Gauss}.
\par\indent Wir merken noch an, dass sich aus den Differentialbeziehungen [37] sofort die homogenen linearen Differentialgleichungen zweiter Ordnung herleiten ließen, denen $K$ und $\mathbf L$ als Funktionen von $\nu$ genügen. Diese Differentialgleichungen gehören (nach $[38]'$) zu derselben \textls[120]{Klasse} (im Sinne von \textsc{Riemann}); $K$ und $\mathbf L$ sind in der späteren Terminologie von \textsc{Gauss} (\textit{Disquisitiones circa seriem}, 1812, Werke III, S. 130) \textls[120]{benachbarte Funktionen}.
\par\indent Nun lässt sich die Darstellung [14] beziehungsweise [15] des Ellipsenumfangs durch Vergleich mit den Reihenentwicklungen [5] oder [17] nachprüfen. Wir geben hier eine Herleitung mithilfe von Integralformeln an.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Dieselbe Entwicklung für $\frac{dq}{d\nu}$ findet sich auf Seite 129 der oben erwähnten \textsc{Euler}'schen Abhandlung. Bei \textsc{Euler} gilt $a=1$. Die Bedeutung der Beziehung $[34]'$ wird weiter unten deutlich.
\par\indent **) Erst wenn man die Integraldarstellung von $K$ berücksichtigt, erkennt man die wahre Bedeutung der von \textsc{Gauss} eingeführten Größe $L$. Aus $[34]'''$ folgt nämlich sofort
\[L=\frac2\pi\int_0^1\frac{x^2dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}},\]
\noindent sodass $L$ gewissermaßen als ein Gegenstück zu
\[K=\frac2\pi\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-\nu^2x^2)}},\]
\noindent erscheint. Das ist umso bemerkenswerter, als \textsc{Gauss}, wie bereits erwähnt, die Integraldarstellung von $K$ nicht kannte, als er diese Aufzeichnungen machte.
\par\indent ***) In [13] ist, wahrscheinlich infolge eines Schreibfehlers, der Koeffizient von $x^6$ falsch; er lautet $\frac{41}{16048}$ (vgl. oben S. 188, art. [5.], Gleichung [28]).
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small265}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM ARITHMETISCH-GEOMETRISCHEN MITTEL. ABSCHNITT II.}
\SourceLeaf{272}
\par\indent Aus den Integraldarstellungen von $q$ und $K$ folgen in bekannter Weise\textsuperscript{*)} die zuerst von \textsc{Legendre} (\textit{Exercices de calcul intégral} I, 1811, S. 61 u. ff.) aufgestellten Relationen (die sogenannten Klassenbeziehungen) zwischen den vollständigen Integralen erster und zweiter Art:
\begin{equation*}\tag*{$(\alpha)$}\frac\pi2\frac{dK}{d\nu}=\frac qa\frac1{\nu(1-\nu^2)}-\frac\pi2\frac K\nu,\end{equation*}
\begin{equation*}\tag*{$(\beta)$}\frac1a\frac{dq}{d\nu}=\frac1a\frac q\nu-\frac\pi2\frac K\nu,\end{equation*}
\noindent von denen die zweite $(\beta)$ vollständig mit der Gleichung $[7]''$ S. 263 übereinstimmt. Aus $(\alpha)$ ergibt sich
\[q=a\nu(1-\nu^2)\frac\pi2\frac{dK}{d\nu}+(1-\nu^2)\frac\pi2K,\]
\noindent und unter Berücksichtigung der Definition von $\mathbf M$ in $[29]'$:
\[q=\frac\pi2aK(1-\nu^2\mathbf M).\]
\noindent Diese Formel ist nichts anderes als die von \textsc{Gauss} aufgezeichnete Formel [14]. Wir haben sie noch einmal überprüft, weil die \textsc{Gauss}'schen Formeln [14] und [15] mehrere Schreibfehler enthalten, die vielleicht darauf zurückgehen, dass \textsc{Gauss} in einer »Uraufzeichnung« $a$ statt $b$ geschrieben hatte (vgl. die Integralformel [10]). Die richtigen Gleichungen für den Quadranten lauten:
\begin{equation*}\tag*{$[14]'$}q=\frac\pi2aK\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)\left\{1-\frac{a^2-b^2}{a^2}\mathbf M\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)\right\},\end{equation*}
\begin{equation*}\tag*{$[15]'$}q=\frac\pi2a\frac{1-N\left(\sqrt{\frac{a^2-b^2}{a^2}}\right)}{\text{Mittel zwischen }1\text{ und }\dfrac ba},\end{equation*}
\noindent wobei $N$ durch die Gleichung [16] definiert wird\textsuperscript{**)}.
\par\indent Setzt man in $[14]'$ für $\mathbf M$ den Wert $\mathbf M=\frac LK$ oder, unter Berücksichtigung von $[34]''$,
\[\mathbf M=-\frac2\pi\frac1{\nu a}\frac1K\frac{dq}{d\nu},\quad\nu=\sqrt{\frac{a^2-b^2}{a^2}},\]
\noindent ein, so erhält man für $q$ den Ausdruck
\begin{equation*}\tag*{$[14]''$}q=\frac\pi2aK(\nu)+\nu\frac{dq}{d\nu},\end{equation*}
\noindent was mit der zweiten der \textsc{Legendre}'schen Gleichungen $(\beta)$, also mit $[7]''$, übereinstimmt.
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Vgl. z. B. H. \textsc{Durège}, \textit{Theorie der elliptischen Funktionen} (Leipzig 1878), S. 290.
\par\indent **) Während uns heute die Beziehung des arithmetisch-geometrischen Mittels zum vollständigen Integral erster Art am naheliegendsten erscheint, tritt bei den älteren Analytikern (\textsc{Landen}, \textsc{Lagrange}) die Beziehung zum vollständigen Integral zweiter Art immer zuerst hervor. Auch \textsc{Schumacher} hat, als er sich gelegentlich (Brief vom 5. April 1816, siehe oben Briefwechsel [6.], S. 246) mit dem arithmetisch-geometrischen Mittel beschäftigte, als erstes Ergebnis die Formel $[15]'$ gefunden. Den Zusammenhang des arithmetisch-geometrischen Mittels mit dem Ellipsenquadranten hat \textsc{Gauss} in der »\textit{Determinatio attractionis}« (1818) (Werke III, S. 354 oben) und in der Anzeige dieser Abhandlung (ebenda, S. 360) mit anderen Methoden abgeleitet. Vgl. auch die aus dem Jahr 1800 stammende nachgelassene Abhandlung über das arithmetisch-geometrische Mittel (Werke III, S. 261 ff., besonders S. 373 mit der Formel für $dM(x,y)$, die auch in der Aufzeichnung [VI.], oben S. 208, vorkommt).
\par}
\noindent X1.\hfill34\par
\clearpage
\ArithmeticHead{266}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{273a}
\par\indent Die Aufzeichnung [6.] auf S. 180 steht in keinem unmittelbaren Zusammenhang mit den Aufzeichnungen in den artt. [1.]—[5.]; sie ist deshalb bemerkenswert, weil sie zeigt, dass \textsc{Gauss} schon damals neben dem einfachen Algorithmus mit den Ausgangswerten $a,b$ auch den mit $a$ und $\sqrt{a^2-b^2}$ sowie die aus beiden durch Rückwärtsverlängerung entstehenden Ketten (vgl. \textit{Abriß}, Artikel 1. S. 252) betrachtet hat. Das Zahlenbeispiel hängt mit $M(\surd2,1)$ (vgl. die Tagebuchnotiz Nr. 98, oben S. 260) zusammen.
\par\bigskip
\par\indent Die in Abschnitt [II.] zusammengestellten Leisteaufzeichnungen beginnen auf Seite 25. Da die den Tagebuchnotizen von 1796 entsprechenden Leistenotizen nur etwa bis Seite 16 reichen, ergibt sich damit als untere Zeitgrenze für alle hier wiedergegebenen Aufzeichnungen das Jahr 1797; eine genaue Zeitbestimmung werden wir erst nach der Besprechung der Abschnitte [III.] und [IV.] vornehmen können. Die Notizen [II.] gehören zu den »irregulären« Eintragungen (vgl. oben S. 170, Fußnote *)), da sie mit erkennbar späterer Schrift und Tinte an verstreuten Stellen eingetragen wurden, die bei den regulären Aufzeichnungen unbeschrieben geblieben waren. Ihre Form ist durchweg fragmentarisch; sie weisen zahlreiche Schreib- und Rechenfehler (vergleiche z. B. [13], [14], [3], [4]) und eine uneinheitliche Notation auf ($M,L$ in verschiedenen Bedeutungen, vgl. oben S. 263). Wir haben in diesen Notizen also keine redigierte Darstellung fertiger Ergebnisse vor uns, sondern Rechnungen, die während der Arbeit, vielleicht zum Teil im Anschluss an ältere, für uns wohl verlorene Notizen, ausgeführt wurden. Dass es solche älteren Notizen gab, steht außer Zweifel, da ja (vgl. oben S. 262, Fußnote *)) \textsc{Gauss} sich seit 1791 mit dem arithmetisch-geometrischen Mittel beschäftigt hatte; auch ist \textsc{Scherings} Angabe, dass \textsc{Gauss} schon 1794 den Zusammenhang des arithmetisch-geometrischen Mittels mit den Reihen, deren Exponenten die Quadratzahlen sind, gekannt habe, in sich sehr plausibel (vgl. die Tagebuchaufzeichnungen Nr. 58 vom 16. Februar 1797 und Nr. 7 vom 24. Mai 1796). Inhaltlich umfassen die Aufzeichnungen [II.] im Wesentlichen drei Elemente:
\par\indent 1) Die Beziehung des arithmetisch-geometrischen Mittels zum Ellipsenquadranten,
\par\indent 2) die Beziehung des arithmetisch-geometrischen Mittels zu den Reihen, deren Exponenten die Quadratzahlen sind, und die dadurch bedingte Einführung der Größe $z$,
\par\indent 3) die grundsätzliche Einführung des Kehrwerts $K$ des arithmetisch-geometrischen Mittels (vgl. oben S. 260) und seine Reihenentwicklung nach positiven ganzzahligen Potenzen von $\nu$ (siehe [2], [6], [18], [33]), die den gesamten Notizen gleichsam als Unterbau zugrunde liegt.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{266}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{273b}
\pdfbookmark[1]{Erläuterungen zu [III.]}{de-x1-agm-erlaeuterung-iii}
\begin{center}\textls[120]{Erläuterungen zu [III.], S. 181—183.}\end{center}
\par\indent Die Reihe $\varphi x$ in art. [1.] auf dem ersten Zettel geht aus der Reihe (18) des \textit{Abrisses} (S. 254) hervor, indem man darin $k'=\frac1x$ setzt und dann noch mit $\frac1x$ multipliziert; sie genügt derselben Differentialgleichung (20) auf S. 254 wie die Reihen (18), (19). Mit Hilfe der Differentialgleichung wird die Funktionalgleichung (1) aus art. [2.] auf S. 182 hergeleitet, aus der dann in art. [2.] auf dem zweiten Zettel geschlossen werden soll, dass $\varphi$ den Kehrwert eines arithmetisch-geometrischen Mittels darstellt, sodass es sich also um eine neue Herleitung der Reihenentwicklung für $\frac1{M(1,k)}$ handelt. Dabei kommt es auf den Schluss an, dass eine Funktion $F(z)$, die der Funktionalgleichung
\begin{equation*}\tag*{$(\alpha)$}F\left(\frac{1+t^2}{2t}\right)=F(t^2)\end{equation*}
\noindent genügt, eine Konstante sein muss (S. 183). Setzt man
\[\xi=\frac1t,\quad G\left(\frac1{t^2}\right)=F(t^2),\]
\noindent so lautet die Gleichung $(\alpha)$:
\clearpage
\fancyhead{}\fancyhead[R]{\small267}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT III.}
\SourceLeaf{274}
\begin{equation*}\tag*{$(\beta)$}G\left(\frac{2\xi}{1+\xi^2}\right)=G(\xi^2).\end{equation*}
\noindent Wendet man den Algorithmus (5) des \textit{Abrisses} (S. 252) an und setzt
\[k_n=\frac{\bar c_n}{a_n}=\frac{2\sqrt{k_{n-1}}}{1+k_{n-1}},\qquad(n=1,2,\ldots)\]
\noindent so folgt aus $(\beta)$
\[G(k_0)=G(k_1)=\ldots=G(k_n).\]
\noindent Nun ist aber nach (6) des \textit{Abrisses} (S. 252)
\[\lim_{n\to\infty}k_n=1.\]
\noindent Wenn also die Funktion $G(x)$ so beschaffen ist, dass $\displaystyle\lim_{x\to1}G(x)$ als endlicher oder unendlich großer Wert existiert, der unabhängig davon ist, auf welchem Weg sich die Variable $x$ dem Punkt $x=1$ nähert, so ist für jedes $k_0$, für das $G(k_0)$ endlich und stetig ist,
\[G(k_0)=\lim_{n\to\infty}G(k_n)=\lim_{x\to1}G(x),\]
\noindent also in der Tat konstant. Dies ist aber nicht notwendig der Fall, wenn die Funktion $G(x)$ die angegebene Bedingung für $x=1$ nicht erfüllt; so erfüllt z. B. die Funktion
\[G(x)=\left\{\frac{iM(1,\sqrt{1-x^2})}{M(1,x)}\right\}^{\frac{2\pi i}{\log2}},\]
\noindent für die jene Bedingung nicht erfüllt ist, die Funktionalgleichung $(\beta)$, ohne sich auf eine Konstante zu reduzieren.
\par\indent Wir bemerken noch, dass die Funktionalgleichung für $M(t)=M(t,1)$, die in art. [2.] verwendet wird, vollständig mit der übereinstimmt, die in art. 5. der Abhandlung von 1800 (Werke III, S. 365) benutzt wird.
\par\indent Aus der Feststellung, dass der Kehrwert von $M(\surd1+y,1)$ mit dem von $V$ unabhängigen Glied der Entwicklung von
\[\frac1{\sqrt{1+y\sin^2 V}}\]
\noindent übereinstimmt (siehe S. 183), folgt für $y=1$, dass der Kehrwert von $M(\surd2,1)$ gleich dem konstanten Glied der Entwicklung von $(1+\sin^2 V)^{-\frac12}$ ist. Zu diesem konstanten Glied hatte \textsc{Gauss} aber schon Anfang des Jahres 1797 bei S. 54 in \textsc{Leiste} eingetragen (siehe oben S. 149, art. [8.], dass es gleich
\[\frac2\pi\int_0^1\frac{dx}{\sqrt{1-x^4}}=\frac\varpi\pi\]
\noindent sei; vgl. auch die Aufzeichnung auf der Rückseite des Leiste-Titelblatts, oben S. 169, art. [5.]. Wir haben damit alles, was für einen Beweis der Bemerkung in Nr. 98 des \textit{Tagebuchs} (siehe oben S. 260) erforderlich ist, hier nachgewiesen.
\par\indent Am Schluss von art. [2.] auf S. 183 stehen $s$ und $c$ für den Sinus und den Kosinus eines Winkels. Die kleine Tabelle gibt für die in der ersten Spalte aufgeführten Gradangaben die Werte von $M(1,\sin\alpha^\circ)$ an; eine ausführlichere und genauere Tabelle dieser Art ist in Abschnitt [IV.], art. [6.], S. 189, aus der Scheda Ac abgedruckt. Vgl. die Bemerkungen zu diesem Abschnitt weiter unten.
\begin{flushright}34\textsuperscript{*}\end{flushright}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{268}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{275}
\pdfbookmark[1]{Erläuterungen zu [IV.]}{de-x1-agm-erlaeuterung-iv}
\begin{center}\textls[120]{Erläuterungen zu [IV.], S. 184—193.}\end{center}
\par\indent Die ersten 8 Seiten der Scheda Ac (begonnen im November 1799) enthalten Aufzeichnungen über die analytische Geometrie des Raums und die sphärische Trigonometrie. Nur auf S. 7 finden sich zwischen diesen geometrischen Notizen, aber in sorgfältiger Schrift und von Linien eingerahmt, drei Zeilen mit den Reihenentwicklungen [1], [2], [3] (oben S. 184) für $\frac\varpi\pi$, von denen die erste und die dritte schon in Werke III, S. 423, art. [15.] abgedruckt sind. Die erste Entwicklung [1] stimmt mit der auf der Titelrückseite im \textsc{Leiste} stehenden und oben S. 169 wiedergegebenen Reihe überein. Ebenda ist auch die Reihe [2] angedeutet und mit ihrer Hilfe der Wert von $\frac\varpi\pi$ auf 15 Dezimalstellen berechnet. Dieselbe Reihe [2] ist auch im \textit{Tagebuch}, Nr. 91a, mit der Datierung Juli 1798 aufgezeichnet. Mit S. 8 enden die geometrischen Betrachtungen, und auf S. 9 folgen zunächst die beiden Reihen [4], [5] für $\frac\varpi\pi-\frac\pi\varpi$, von denen die zweite in Werke III, S. 423, art. [15] abgedruckt ist. Dann folgt die Aufzeichnung art. [2.], die man mit dem Schluss des art. [2.] des vorigen Abschnitts [III.], S. 183, sowie mit dem Brief an \textsc{Bessel} vom 3. September 1805 (siehe oben Briefwechsel, [3.], S. 238) vergleichen kann. Zu diesen Entwicklungen dürfte \textsc{Gauss} durch Untersuchungen auf dem Gebiet der theoretischen Astronomie veranlasst worden sein. In [6] bezeichnet $c$ den Kosinus eines Winkels, $c2,c3,\ldots$ sind die Kosinuswerte der Vielfachen dieses Winkels. Bemerkenswert ist die elegante Kettenbruchentwicklung für den Quotienten der ersten beiden Koeffizienten, $\frac{A'}A$. Dieser Quotient, der auch in der Aufzeichnung [25]—[28], S. 188, betrachtet wird, steht, wie z. B. die Entwicklungen [28] zeigen, in engem Zusammenhang mit der im \textsc{Leiste} vorkommenden Funktion $\mathbf M$ (vgl. insbesondere Abschnitt [II.] Gl. [13] und [28])\textsuperscript{*)}. Der Zusammenhang dieser Entwicklungskoeffizienten mit dem arithmetisch-geometrischen Mittel wird in den Gln. [23], [24], S. 188, in leicht abweichender Form hervorgehoben.
\par\indent Während die bisher betrachteten Notizen über das arithmetisch-geometrische Mittel vorwiegend formaler Natur waren, führen die Aufzeichnungen der artt. [3.] und [4.] tief in diese Theorie hinein. Auf den Weg, der \textsc{Gauss} zu der wichtigen Quotientendarstellung [7] geführt haben mag, wirft die Gleichung [10], S. 186, ein helles Licht, wenn man sie mit den Formeln aus dem Leiste in art. [1.] des Abschnitts [II.], S. 177, vergleicht.
\par\indent Das Verhalten der Funktion $M(1,x)$, die \textsc{Gauss} mit $Mx$ bezeichnet, wird für große Werte von $x$ in erster Näherung durch die Gleichung
\begin{equation*}\tag*{$(\alpha)$}\lim_{x\to\infty}\frac1xM(1,x)\log4x=\frac\pi2\end{equation*}
\noindent beschrieben, die mit der Gleichung (14a) unseres \textit{Abrisses} (S. 255) übereinstimmt. Diese Gleichung kommt zwar in den hier zu besprechenden Aufzeichnungen nicht ausdrücklich vor, sie liegt aber, wie wir sehen werden, der Quotientendarstellung [7] zugrunde und spielt auch in späteren Entwicklungen von \textsc{Gauss} zum arithmetisch-geometrischen Mittel, insbesondere bei der Ableitung des »Schönen Lehrsatzes«\textsuperscript{**)}, eine wichtige Rolle. Dort wird auch ein Weg zur Ableitung dieser Gleichung angedeutet; wir haben diese Andeutungen im Artikel 2. des \textit{Abrisses} ausgearbeitet. Dabei kommt die Beziehung des arithmetisch-geometrischen Mittels zum Ellipsenquadranten zum Tragen: Sie ermöglicht nämlich die Anwendung der Methoden, die \textsc{Euler} in der oben (S. 254, Fußnote) genannten Abhandlung \textit{Animadversiones etc.} aus den Opuscula varii argumenti II angegeben hat. In dieser Abhandlung untersucht \textsc{Euler} das Verhalten des Ellipsenquadranten $q$, wenn die große Achse den festen Wert 1
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Vgl. auch Werke III, S. 371, und \textsc{Gauss}' Brief an \textsc{Schumacher} vom April 1816, siehe oben Briefwechsel [7.], S. 247, ferner die allgemeinen Formeln, Werke III, S. 128, 129, (\textit{Disquisitiones circa seriem etc.} 1812).
\par\indent **) Siehe Abschnitt [IX.] art. [4.], S. 220.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small269}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM ARITHMETISCH-GEOMETRISCHEN MITTEL. ABSCHNITT IV.}
\SourceLeaf{276}
\noindent behält, während sich die kleine Achse $p$ der Null nähert. Zunächst folgt das auch geometrisch offensichtliche Ergebnis, dass
\[\lim_{p\to0}q=1\]
\noindent sein muss. Die Untersuchung der linearen Differentialgleichung zweiter Ordnung, die $q$ als Funktion von $p$ erfüllt (a. a. O. S. 147):
\[p(1-p^2)\frac{d^2q}{dp^2}-(1+p^2)\frac{dq}{dp}+pq=0,\]
\noindent führt \textsc{Euler} zu dem Ansatz (a. a. O. S. 155)
\[q=1+Ap^2+Bp^4+\,.\,.-\left(\frac12p^2+\beta p^4+\,.\,.\right)\log p.\]
\noindent Für $A$ findet \textsc{Euler} zunächst induktiv durch numerische Rechnung den Wert
\[A=\log2-\frac14,\]
\noindent den er dann durch den Vergleich des Ellipsenbogens mit einem Parabelbogen bestätigt. In der von \textsc{Borchardt} ausgearbeiteten und in Band I der Werke \textsc{Jacobis} auszugsweise abgedruckten Vorlesung von \textsc{Jacobi} wird (S. 522—525) die \textsc{Euler}'sche Methode auf das Integral erster Art angewandt. In der ursprünglichen \textsc{Borchardt}'schen Ausarbeitung, die vom abgedruckten Text nicht unerheblich abweicht, lautet die betreffende Stelle wie folgt:
\par\indent »Man erhält als Endwert für $\varkappa=0$
\[K'=\log\frac4{\varkappa}\ \text{\textsuperscript{*})]}.\]
\noindent Dieses Ergebnis hat zuerst \textsc{Euler} gefunden und in dem Werk Opuscula varii argumenti veröffentlicht, das man häufig auf Auktionen bekommt; es findet sich auch bei \textsc{Legendre} [\textit{Exercices de calcul intégral} I, 1811, § 72ff.]. Die Schwierigkeit seiner Herleitung lag nicht in der Form des Ergebnisses, da man schon lange wusste, dass man bei solchen Entwicklungen, die Potenzen enthalten, auch einen logarithmischen Term hinzufügen muss; ja, man konnte in unserem Fall sogar leicht feststellen, dass der Endwert $=\log\frac n{\varkappa}$ war, aber der numerische Wert von $n$ war sehr schwer zu ermitteln, wie man bei \textsc{Legendre} nachlesen kann, der zwar den Wert $n=4$ findet, aber keinen zwingenden Beweis dafür gibt.«
\par\indent Wie man sofort erkennt, ist die Gleichung \textsc{Jacobis} mit der oben angegebenen Gleichung $(\alpha)$ gleichwertig. Da \textsc{Gauss} die Beziehung zwischen dem arithmetisch-geometrischen Mittel und dem Ellipsenquadranten kannte (siehe Abschnitt [II.] Gln. [14], [15], S. 178), könnte er die Gleichung $(\alpha)$ beziehungsweise die Gleichung
\begin{equation*}\tag*{$(\beta)$}\lim_{p\to0}M(1,p)\log\frac4p=\frac\pi2\end{equation*}
\noindent auf folgende Weise unmittelbar aus dem \textsc{Euler}'schen Ergebnis abgeleitet haben. Nehmen wir $a=1$, so folgt aus den Formeln [14] (siehe die berichtigte Formel $[14]'$ S. 265) und [35] des Abschnitts [II.], S. 180, wenn wir $\nu^2=1-p^2$ setzen, die Gleichung
\[\frac1{M(1,p)}=K(\nu)=\frac2\pi\left(\frac{1-p^2}{p}\frac{dq}{dp}+q\right).\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Hier ist $K'=\displaystyle\int_0^{\frac\pi2}\frac{d\varphi}{\sqrt{1-(1-\varkappa^2)\sin^2\varphi}}$.\par}
\clearpage
\ArithmeticHead{270}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{277}
\par\indent Nun ist nach \textsc{Euler}
\[q=1+\left(\log2-\frac14\right)p^2-\frac12p^2\log p+p^4[\ldots],\]
\noindent also
\[\frac{dq}{dp}=(2\log2-1)p-p\log p+p^3[\ldots]\]
\noindent und
\[\frac{1-p^2}{p}\frac{dq}{dp}+q=2\log2-\log p+p^2[\ldots],\]
\noindent woraus die Gleichung $(\beta)$ ohne Weiteres folgt. Dass \textsc{Gauss} ursprünglich diese Herleitung angewandt hat, ist deshalb sehr wahrscheinlich, weil sie sich an die im \textsc{Leiste} aufgezeichneten Formeln des Abschnitts [II.] ganz \textls[120]{unmittelbar} anknüpfen lässt.
\par\indent Dagegen lässt sich der von \textsc{Gauss} in der späteren Aufzeichnung des Abschnitts [IX.] art. [4.] angedeutete Weg eher als eine \textls[120]{Übertragung} des von \textsc{Euler} für den Ellipsenquadranten vorgezeichneten Verfahrens auf das arithmetisch-geometrische Mittel beziehungsweise auf die Funktion $K(\nu)$ bezeichnen; auch dafür standen \textsc{Gauss} schon hier alle erforderlichen Mittel zur Verfügung: Er brauchte aus den Differentialrelationen [37] des Abschnitts [II.] nur die lineare Differentialgleichung zweiter Ordnung für $K(\nu)$ herzuleiten, um Schritt für Schritt dem Vorgehen \textsc{Eulers} folgen zu können.
\par\indent Jedenfalls können wir sagen, \textls[120]{dass} \textsc{Gauss} \textls[120]{das Verhalten von} $M(1,x)$ \textls[120]{für große Werte von} $x$ \textls[120]{mithilfe des Ellipsenquadranten erforscht hat, und zwar auf einem Weg, der ihm durch die} \textsc{Euler}\textls[120]{'sche Abhandlung »}\textit{Animadversiones etc.}\textls[120]{« vorgezeichnet war.}
\begin{center}*\hspace{2cm}*\\[-.7ex]*\end{center}
\par\indent Der weitere Verlauf von \textsc{Gauss}' Untersuchungen liegt jetzt klar zutage.
\par\indent Nach der Formel [3] im \textsc{Leiste} (Abschnitt [II.], S. 177) gilt
\begin{equation*}\tag*{$[3]'$}B=4z-16z^3+56z^5-\ldots;\end{equation*}
\noindent setzt man darin
\[B=\frac1x,\quad z=\frac1{\mathfrak z},\]
\noindent so geht daraus die Formel
\begin{equation*}\tag*{$[10]'$}x=\frac1{\dfrac4{\mathfrak z}-\dfrac{16}{\mathfrak z^3}+\dfrac{56}{\mathfrak z^5}-\dfrac{160}{\mathfrak z^7}-\ldots}\end{equation*}
\noindent hervor, die mit [10], S. 186, übereinstimmt; wir haben nur der Klarheit halber $\mathfrak z$ anstelle des von \textsc{Gauss} verwendeten $z$ geschrieben, weil später in [22], S. 188, und von [32], S. 190, an) $z$ in derselben Bedeutung wie im \textsc{Leiste} verwendet wird.
\par\indent Aus $[10]'$ ergibt sich
\[\log\mathfrak z=\log\left(4x-\frac1x-\frac9{32}\frac1{x^3}-\ldots\right),\]
\noindent sodass die Gleichung $(\alpha)$ auch in der Form
\[\lim_{x\to\infty}\frac1xM(1,x)\log\mathfrak z=C\]
\noindent geschrieben werden kann. Dies führt nun zum Ansatz
\[M(1,x)=\frac{C(x-\alpha x^{-1}-\beta x^{-3}-\ldots)}{\log\mathfrak z};\]
\noindent die Koeffizienten $\alpha,\beta,\ldots$ lassen sich numerisch bestimmen; ihre Werte stehen im art. [3.], S. 186.
\clearpage
\fancyhead{}\fancyhead[R]{\small271}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM ARITHMETISCH-GEOMETRISCHEN MITTEL. ABSCHNITT IV.}
\SourceLeaf{278}
\par\indent Jetzt macht \textsc{Gauss} die »Beobachtung« [9]. Sie führt ihn zu der Vermutung, dass der Zähler »ohne den Faktor $C$« auch allgemein ein agM. sein könnte. Da der Kehrwert des agM. einfacher zu behandeln ist als das agM. selbst, setzt er in [13] den Zähler $=\frac CQ$ und findet für $Q$ die Entwicklung [14], aus der er gemäß Abschnitt [III.] art. [2.], S. 182 die Aussage [15] erschließt. Nun geht er, ähnlich wie schon für $x=\sqrt2$ im \textsc{Leiste} (siehe oben S. 149, art. [8.]), zur Integraldarstellung über, schreibt aber zunächst, wohl infolge eines Rechenfehlers, das falsche
\[\int_0^1\sqrt{\frac{1-r^2}{x^2-r^2}}\,dr,\]
\noindent neben das er erst später (mit erkennbar anderen Schriftzügen und anderer Tinte) zur Berichtigung das Integral erster Art setzt\textsuperscript{*)}. Die Reihenentwicklung [14], die genau mit der Funktion $\varphi x$ der Aufzeichnung [III.] art. [1.] übereinstimmt, lässt jetzt $Q$ als agM. erkennen, wie es in der Gleichung [20] festgehalten ist. »Zähler für $\frac1k$« bedeutet dort so viel wie der Zähler des Ausdrucks in [7] für $x=\frac1k$. Das »bew[iesen]« deutet darauf hin, dass es sich um den Beweis einer früher gehegten Vermutung handelte (vgl. oben). Die unerklärliche Buchstabenfolge GALEN (verschnörkelte Großbuchstaben) erinnert an das »wir haben gesiegt GEGAN« in der Tagebuchnotiz Nr. 43 vom 21. Oktober 1796.
\par\indent Die jetzt gewonnene \textls[120]{allgemeine} Einsicht, dass der Kehrwert des agM. das vollständige Integral erster Art ist, liefert nicht nur erneut den Beweis für die in der Tagebuchnotiz vom 30. Mai 1799 gemachte Bemerkung (siehe oben S. 260), sondern muss als ausschlaggebend dafür gelten, dass \textsc{Gauss} von nun an seine Aufmerksamkeit dem allgemeinen elliptischen Integral \textls[120]{erster} Art als der wahren Verallgemeinerung des lemniskatischen Integrals zuwendet. Der »Umfang der Ellipse« tritt in der Gleichung [22] noch einmal auf. Die kleine Zahlenrechnung zeigt, dass \textsc{Gauss} hier die Formel [4] des \textsc{Leiste} (Abschnitt [II.], S. 177) nachrechnet, indem er in die Entwicklung [1] (S. 177) den Wert [3] einsetzt. Er begeht aber wieder einen Rechenfehler, denn statt $-176$ muss es richtig $+551$ heißen, sodass sich statt $-64z^3$ der richtige Wert $+663z^3$ ergibt.
\par\indent Mit der Formel [22] ändert sich die Bedeutung des Buchstabens $z$; von nun an ist $z$ der Kehrwert der in [10] mit demselben Buchstaben bezeichneten Größe (unseres $\mathfrak z$) und hat also dieselbe Bedeutung wie in den Formeln des \textsc{Leiste}, Abschnitt [II.]. Nach einigen Zwischenrechnungen drückt \textsc{Gauss} in [32] die Größe $z$ durch $s=\frac1x$ aus. Die logarithmische Ableitung dieses Ausdrucks wird schon in [29] betrachtet. Dabei hat $s$ dieselbe Bedeutung wie das $B$ in der Leisteformel [3], Abschnitt [II.], S. 177. Damit ergibt sich [32] durch Umkehrung der berichtigten Reihe [3] beziehungsweise der in $[10]'$, S. 270, angegebenen Reihe, und zwar für $x=\frac1s$, $\mathfrak z=\frac1z$. Nun bildet er die Funktion $P(s)$, die nach der Reihenentwicklung [36] (vgl. [33] im \textsc{Leiste}, Abschnitt [II.], S. 180) und nach [37] (vgl. [35] im \textsc{Leiste}, Abschnitt [II.], S. 180) durch die Gleichung
\begin{equation*}\tag*{$[37]'$}M(1,\sqrt{1-s^2})=\frac1{P(s)}\end{equation*}
\noindent definiert werden kann. Der in [37] verwendete Buchstabe $c$ steht nämlich für $\sqrt{1-s^2}$. Dabei kann man etwa an den Kosinus oder an die \textsc{Gauss} geläufige Bezeichnung $c=\sqrt{a^2-b^2}$ für $a=1$, $b=s$ denken. Setzt man in die Reihe [36] für $s$ den Ausdruck aus $[10]'$
\begin{equation*}\tag*{$[10]''$}s=4z-16z^3+56z^5-160z^7-\ldots\end{equation*}
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Der Abdruck gibt an dieser Stelle (S. 187) die Anordnung der Handschrift genau wieder.\par}
\clearpage
\ArithmeticHead{272}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{279}
\noindent ein, so ergibt sich für $P(s)$ die Darstellung [33], deren Umformung in die Summe zweier Quadrate [34] sehr naheliegt. Die Gleichung [35] dürfte \textsc{Gauss} dann mithilfe der ihm bekannten Formel (\textsc{Leiste}, [6] Abschnitt [II.], S. 177)
\begin{equation*}\tag*{$[6]'$}sP(s)=s+\frac14s^3+\frac14\,.\,\frac9{16}s^5+\ldots=(2z^{\frac12}+2z^{\frac92}+\ldots)^2\end{equation*}
\noindent abgeleitet haben. Die Formel [38] ist nun, ebenso wie die ihr äquivalente [39] (darin steht $c$ wieder für $\sqrt{1-s^2}$), nichts anderes als die Quotientendarstellung aus [7] in den neuen Bezeichnungen. Wir können sie in der Form
\begin{equation*}\tag*{$[38]'$}\log z=-\frac\pi2\frac{M(1,\sqrt{1-s^2})}{M(1,s)}\end{equation*}
\noindent schreiben, in der sie dann unmittelbar mit der Hauptformel (38) unseres \textit{Abrisses} (S. 256) übereinstimmt. Wir werden ihr auf S. 34 der Scheda Ac (Abschnitt [V.] art. [5.], S. 197) wieder begegnen.
\par\indent Wir sehen, dass sich \textsc{Gauss} durch diese Untersuchungen die Theorie des agM. vollständig erschlossen hat. Während er im \textsc{Leiste} die Größe $z$ nur formal, nämlich durch den Reihenansatz [6], S. 177, definierte, gelangt er hier zur eigentlichen analytischen Definition $[38]'$ von $z$ durch das agM., d. h., er hat jetzt das geleistet, was im Artikel 3. unseres \textit{Abrisses} dargestellt ist. Schließlich eröffnet ihm der Zusammenhang zwischen dem agM. und dem vollständigen elliptischen Integral erster Art den Zugang zur allgemeinen Theorie der elliptischen Funktionen, indem die Formel $[38]'$ die Größe $-\frac2\pi\log z$ direkt durch den Periodenquotienten darstellt\textsuperscript{*)}.
\par\indent Die Aufzeichnungen der Scheda Ac zu dieser Theorie sind in Abschnitt [V.] enthalten. Bevor wir auf diesen Abschnitt eingehen, halten wir noch einmal fest, dass die im art. [6.] S. 189 enthaltene Tabelle eine Erweiterung der Tabelle am Ende des Abschnitts [III.], S. 183, darstellt. Außerdem sei noch kurz auf die Bedeutung der Aufzeichnungen in den artt. [8.] und [9.] hingewiesen, die auch schon in Band III der Werke, S. 423—425, abgedruckt sind\textsuperscript{**)}.
\par\indent In [31], S. 189, setzt \textsc{Gauss} für $M(1,\sin\varphi)$ eine trigonometrische Reihe an. Er scheint sich aber davon überzeugt zu haben, dass es auch hier zweckmäßiger ist, den Kehrwert zu entwickeln, und findet, dass die Koeffizienten dieser Entwicklung in einfacher Weise von der lemniskatischen Periode abhängen. Insbesondere ergibt sich für das konstante Glied $N$ der Wert $2\frac{\varpi^2}{\pi^2}$. Dieses Ergebnis hängt mit dem Lehrsatz zusammen, der im art. [13.] des Abschnitts [I.] der weiter unten abgedruckten Abhandlung »\textit{Zur Theorie der transcendenten Functionen gehörig}«\textsuperscript{***)} formuliert ist (und den \textsc{Gauss} dort als »zu den Hauptsätzen dieser Theorie« gehörig bezeichnet). In der Formel für den Maximalwert der dort betrachteten Funktion $\varphi a$ steht nämlich $\varpi$ für die lemniskatische Periode. Die im art. [9.] bewiesene Reihenidentität [41], S. 191,
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Das \textsc{Gauss}’sche $z$ ist nichts anderes als das \textsc{Jacobi}’sche $\sqrt q$.
\par\indent **) Der Abdruck entspricht im Ganzen dem Original, ist aber nicht philologisch genau. In der ersten Formel findet sich jedoch ein störendes Versehen: \textsc{Schering} hat nämlich anstelle des auf der rechten Seite von [40] stehenden Ausdrucks $P\cos\varphi$ den Ausdruck $\frac1{M(1,\cos\varphi)}$ eingesetzt, während es nach [37] $\frac1{M(1,\sin\varphi)}$ heißen müsste.
\par\indent ***) Aus dem Handbuch \textbf{16}, Bb; die Abhandlung ist bereits auszugsweise abgedruckt (Werke III, S. 436). Die hier gemeinte Stelle findet sich (mit Änderungen gegenüber der Handschrift) auf S. 441.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small273}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT IV.}
\SourceLeaf{280}
\noindent hat \textsc{Gauss} im Jahr 1830 der Philosophischen Fakultät in Göttingen als Preisaufgabe vorgeschlagen. Die Aufgabe wurde jedoch nicht gestellt\textsuperscript{*)}.
\par\indent Der Vergleich der Abschnitte [II.], [III.], [IV.] zeigt vor allem, dass die Leisteaufzeichnungen [II.] früher entstanden sind als [III.] und [IV.]. Zum einen sind die in [II.] angewandten Methoden sehr viel primitiver als die der Abschnitte [III.] und [IV.], nämlich rein formal. Zum anderen bilden die in [II.] angegebenen Reihenentwicklungen für den Kehrwert des agM. und die dort zusammengestellten Formeln für den Ellipsenquadranten die Grundlage für die Betrachtungen in [III.] und [IV.]. Aber auch die Aufzeichnungen [II.] dürften nach dem 30. Mai 1799 entstanden sein, denn sie enthalten alle Hilfsmittel, um die in der Tagebuchnotiz Nr. 98 von diesem Tag (siehe S. 260) angegebene Gleichung
\[\frac\pi\varpi=M(\surd2,1)\]
\noindent zu beweisen, und es besteht auch kein Zweifel daran, dass \textsc{Gauss} das auf dem Schutzblatt des Leiste beim Wert $1{,}198\pm$ später hinzugefügte »$=\frac\pi\varpi$« (siehe oben S. 146, art. [3.] und die zugehörige Bemerkung S. 150) gerade um den 30. Mai 1799 geschrieben hat. Wahrscheinlich werden wir die Aufzeichnungen [II.] auf die Sommermonate 1799 datieren müssen.
\par\indent Für die Datierung der Aufzeichnungen [III.] und [IV.] bietet das \textit{Tagebuch} die nötigen Anhaltspunkte. Die Nr. 100 vom November 1799, »Über die arithmetisch-geometrischen Mittelglieder haben wir viel Neues entdeckt«, fällt zeitlich mit dem Beginn der Scheda Ac (November 1799, siehe die Überschrift auf S. 184) zusammen. Der erste Satz der am 14. Dezember 1798 in Helmstedt niedergeschriebenen Nr. 101, »Wir hatten schon vor längerer Zeit herausgefunden, dass sich das arithmetisch-geometrische Mittel als Quotient zweier transzendenter Funktionen darstellen lässt«, bezieht sich offenbar auf die Gleichung [7], S. 186. Damit sind die artt. [1.]—[3.], oben S. 184—187, auf November 1799 datiert; sie wurden noch in Braunschweig geschrieben. Der zweite Satz von Nr. 101, »Nun haben wir entdeckt, dass sich eine dieser beiden Funktionen auf Integralgrößen zurückführen lässt«, bezieht sich auf die Gleichungen [13]—[16] des art. [4.], S. 187; diese Gleichungen und damit der ganze art. [4.] wurden also schon im Dezember in Helmstedt geschrieben\textsuperscript{**)}. Die Funktion $\varphi(x)$ des Abschnitts [III.], S. 181, stimmt, wie schon bemerkt, mit $Q$ in Gl. [15], S. 187, überein. Ferner liest man in Nr. 102 des \textit{Tagebuchs} vom 23. Dezember: »Das arithmetisch-geometrische Mittel selbst ist eine Integralgröße.« Das stimmt fast wörtlich mit der Bemerkung in der Abhandlung von 1800, art. 8, Werke III, S. 370, überein: »Auf diese Weise sind also unsere arithmetisch-geometrischen Mittel auf Integralgrößen zurückgeführt worden.« An der zuletzt genannten Stelle ist von der linearen Differentialgleichung zweiter Ordnung die Rede, die der reziproke Wert des agM. erfüllt; diese Differentialgleichung wird im Abschnitt [III.] aufgestellt. Man wird also den in [III.] abgedruckten Zettel mit der Tagebuchnotiz Nr. 102 in Verbindung bringen müssen.
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Nach den Fakultätsakten lautet die von \textsc{Gauss} vorgeschlagene Aufgabe wie folgt:
\par\noindent »Mit strengen und eleganten Methoden ist zu beweisen, dass Gleichheit besteht zwischen der unendlichen Reihe
\[1+\left(\frac12\right)^3x+\left(\frac{1\,.\,3}{2\,.\,4}\right)^3xx+\left(\frac{1\,.\,3\quad5}{2\,.\,4\,.\,6}\right)^3x^3+\left(\frac{1\,.\,3\,.\,5\,.\,7}{2\,.\,4\,.\,6\,.\,8}\right)^3x^4+\text{etc.}\]
\noindent und dem Quadrat der unendlichen Reihe
\[1+\left(\frac14\right)^2x+\left(\frac{1\,.\,5}{4\,.\,8}\right)^2xx+\left(\frac{1\,.\,5\,.\,9}{4\,.\,8\,.\,12}\right)^2x^3+\left(\frac{1\,.\,5\,.\,9\,.\,13}{4\,.\,8\,.\,12\,.\,16}\right)^2x^4+\text{etc.«}\]
\noindent Wie man sieht, hat \textsc{Gauss} an die Stelle des in der Scheda Ac auftretenden $x^2$ hier $x$ gesetzt. Mit derselben Änderung ist die Gleichung [41] auch in Werke III, S. 424 abgedruckt.
\par\indent **) Ab Gl. [13] wurde erkennbar eine andere Tinte verwendet.
\par}
\par\smallskip\noindent X1.\hfill35
\clearpage
\ArithmeticHead{274}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{281a}
\par\indent An den Schluss von [III.], S. 183, knüpft art. [5.] von [IV.], S. 188, unmittelbar an. Außerdem ist die Tabelle der Werte von $M\sin\varphi$ auf S. 189 eine wesentliche Erweiterung der Tabelle am Ende von [III.], S. 183; \textsc{Gauss} wird also nach dem 23. Dezember 1799 die Eintragungen in die Scheda Ac wieder fortgesetzt und die artt. [5.]ff.\textsuperscript{*)} vor dem 13. Februar 1800 geschrieben haben. Die Tagebuchnotiz Nr. 103 von diesem Tag bezieht sich nämlich auf die Theorie der ternären quadratischen Formen, und eine Eintragung, die von diesen Formen handelt, findet sich auf S. 22 der Scheda (gedruckt in Werke II, S. 311). Die vom 6. Mai 1800 an verfassten Tagebuchaufzeichnungen Nr. 105ff. stimmen wieder mit den späteren Aufzeichnungen der Scheda Ac überein, zu deren Besprechung wir jetzt übergehen.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) Danach gehört der Zettel [III.] also sowohl seiner Entstehungszeit als auch seinem Inhalt nach zwischen die artt. [4.] und [5.] des der Scheda Ac entnommenen Abschnitts [IV.]; er wurde beim Abdruck nur deshalb vorangestellt, um die fortlaufende Wiedergabe des Inhalts der Scheda Ac nicht zu unterbrechen.\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{274}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{281b}
\pdfbookmark[1]{Erläuterungen zu [V.]}{de-x1-agm-erlaeuterung-v}
\begin{center}\textls[120]{Erläuterungen zu [V.], S. 194—206.}\end{center}
\par\indent Die Funktion [2] ist der in der Tagebuchnotiz Nr. 108 von Ende Mai 1800 erwähnte »im allgemeinsten Sinn verstandene lemniskatische Sinus«\textsuperscript{**)}. Sie ist mit den in [1] durch das agM. definierten Größen $\varpi,\varpi'$ in Analogie zum lemniskatischen Sinus gebildet. In der Tat finden wir z. B. in der Scheda Aa, S. 8, die Darstellung
\begin{equation*}\tag*{$[2]'$}\operatorname{sl}\varphi=\frac\pi\varpi\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\operatorname{sc}\varphi-\frac\pi\varpi\frac4{e^{\frac32\pi}-e^{-\frac32\pi}}\operatorname{sc}3\varphi\ \text{etc},\end{equation*}
\noindent wobei sl den lemniskatischen Sinus und sc den Kreissinus (d. h. den gewöhnlichen Sinus) bezeichnet und $\varphi$ auf beiden Seiten im \textls[120]{Gradmaß} zu verstehen ist\textsuperscript{***)}. Will man also, wie es \textsc{Schering} beim Abdruck dieser und ähnlicher Formeln im Band III der Werke (S. 417 ff.) getan hat, ins \textls[120]{Bogenmaß} umrechnen, so muss man für $\varphi=180^0$ auf der linken Seite den halben Lemniskatenumfang $\varpi$ und auf der rechten Seite den halben Kreisumfang, also $\pi$, nehmen. Dabei ist das lemniskatische $\varpi$ aus dem in [1] definierten $\varpi$ zu bilden, indem man $\mu=1$ setzt. In diesem Fall gilt nämlich (siehe die Tagebuchnotiz Nr. 98, oben S. 260)
\begin{equation*}\tag*{$[1]'$}\varpi=\varpi'=\frac\pi{M(\surd2,1)}.\end{equation*}
\noindent Für diesen Wert $\mu=1$ ergibt die Formel [2] unmittelbar die Darstellung $[2]'$ des lemniskatischen Sinus in der Form, die in Werke III, S. 417, art. [6.], angegeben ist\textsuperscript{\(\dagger\))}, d. h. auf beiden Seiten ins Bogenmaß umgerechnet.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent **) An einer späteren Stelle der Scheda Ac, nämlich auf S. 39 (siehe den art. [8] oben S. 200), bezeichnet \textsc{Gauss} die Umkehrfunktion des Integrals
\[\varphi=\int\frac{dx}{\sqrt{(1-x^2)\left(1+\frac{x^2}{\mu^2}\right)}}\]
\noindent direkt mit $x=\operatorname{sl}\varphi$, also mit demselben Zeichen, das er auch häufig (siehe z. B. die gleich folgende Gleichung $[2]'$ in unserem Text) für den lemniskatischen Sinus im engeren Sinn verwendet.
\par\indent ***) Vgl. die Aufzeichnung oben S. 170, art. [8.], in der aber $\varphi$ und $\chi$ im Bogenmaß zu verstehen sind, wie der Faktor $\frac\pi\varpi$ bei $\varphi$ zeigt.
\par\indent $\dagger$) \textsc{Schering} hat in dieser Formel $\psi$ an die Stelle des \textsc{Gauss}'schen $n$ gesetzt; mit derselben Änderung hat er auch die Formel [2] und einen Teil der übrigen in unserem Abschnitt [V.] zusammengestellten Formeln in Werke III, S. 433—435, wiedergegeben.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small275}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT V.}
\SourceLeaf{282}
\par\indent Im art. [2.] werden die Funktionen $T$ und $W$ eingeführt; sie sind ganz in Analogie zu den lemniskatischen Funktionen $P,Q$ gebildet, die \textsc{Gauss} in der Scheda Aa eingeführt hatte (siehe Werke III, S. 415 art. [4.] ff., insbesondere art. [8.], S. 418) und die auch in der Scheda Ac (siehe in den artt. [8.], S. 201, und [11.], S. 203, die Formeln für $P^2$ und $Q^2$) vorkommen. Hier tritt bei den Funktionen $T$ und $W$ auch wieder $\varphi$ im Gradmaß auf, was die Gleichung $T\,90^0=\surd\cos\nu$ besonders deutlich zeigt. Es ist jedoch zu beachten, dass \textsc{Gauss} bei dieser Notation links, d. h. bei $T\varphi,W\varphi$, direkt $\varphi=n\varpi$ und rechts, d. h. unter dem trigonometrischen Funktionszeichen, ebenso $\varphi=n\pi$ ansetzt, also nicht, wie wir erwarten würden, $\varphi^0=n\,.\,180^0$.
\par\indent Um die Beziehung zwischen den Funktionen $T,W$ und den \textsc{Jacobi}'schen Thetafunktionen möglichst deutlich hervortreten zu lassen, sollen die in den artt. [2.], [3.] und [5.] enthaltenen \textsc{Gauss}'schen Formeln hier in der neueren Notation wiedergegeben werden. Dabei wollen wir uns an H. \textsc{Webers} \textit{Elliptische Funktionen und algebraische Zahlen}, Braunschweig 1891, orientieren.
\par\indent Setzt man
\[q=e^{-\frac{\varpi'}\varpi\pi}\]
\noindent und
\[\begin{aligned}
\vartheta_{00}\,n|q&=1+2q\cos2n\pi+2q^4\cos4n\pi+2q^9\cos6n\pi+\ldots\\[4pt]
\vartheta_{11}\,n\,q)&=2q^{\frac14}\sin n\pi-2q^{\frac94}\sin3n\pi+2q^{\frac{25}4}\sin5n\pi-\ldots\\[4pt]
\vartheta_{10}(n|q)&=2q^{\frac14}\cos n\pi+2q^{\frac94}\cos3n\pi+2q^{\frac{25}4}\cos5n\pi+\ldots\\[4pt]
\vartheta_{01}(n|q)&=1\quad2q\cos2n\pi+2q^4\cos4n\pi-2q^9\cos6n\pi+\ldots
\end{aligned}\]
\noindent so ist, wenn wir in Übereinstimmung mit \textsc{Gauss} $\varphi=n\varpi$ nehmen,
\[\begin{aligned}
W\varphi&=\sqrt{M(1,\cos\nu)}\,\vartheta_{00}(n|q)\\[4pt]
T\varphi&=\frac1{\sqrt\mu}\sqrt{M(1,\cos\nu)}\,\vartheta_{11}(n|q)\\[4pt]
T(\tfrac12\varpi-\varphi)&=\frac1{\sqrt\mu}\sqrt{M(1,\cos\nu)}\,\vartheta_{10}(n|q)\\[4pt]
W(\tfrac12\varpi-\varphi)&=\sqrt{M(1,\cos\nu)}\,\vartheta_{01}(n|q\,.
\end{aligned}\]
\noindent Die Formeln [10], [12] stellen also $\vartheta_{11}^2(n|q),\vartheta_{00}^2(n|q)$ durch $\vartheta_{00}(2nq^2)$ und $\vartheta_{10}(2n|q^2)$ dar. Die Formeln [14], [15] sind den folgenden äquivalent (siehe \textsc{Weber} a. a. O., S. 79, 80):
\begin{equation*}\tag*{$[14]'$}\left\{\begin{aligned}
2\vartheta_{00}(0|q^2)\vartheta_{00}(2n|q^2)&=\vartheta_{00}^2(n|q)+\vartheta_{01}^2(n|q),\\[-1pt]
&\hspace{1em}\text{(\textsc{Weber} (16), S. 80)}\\[3pt]
2\vartheta_{00}(0|q^2)\vartheta_{10}(2n|q^2)&=\vartheta_{10}^2(n|q)-\vartheta_{11}^2(n|q),\\[-1pt]
&\hspace{1em}\text{(\textsc{Weber} (14), S. 80)}
\end{aligned}\right.\end{equation*}
\noindent wobei die Gleichungen [16] heranzuziehen sind, die die Quadrate der Funktionen $\vartheta_{10}(n|q),\vartheta_{01}(n|q)$ durch die der Funktionen $\vartheta_{00}(n|q),\vartheta_{11}(n|q)$ darstellen (vgl. \textsc{Weber} a. a. O., S. 54). Die Gleichungen $[14]'$ stellen also für die Thetafunktionen die sogenannte \textsc{Landen}'sche Transformation dar. Demgegenüber stellt die Gleichung [17] $\vartheta_{11}(n|q^{\frac12})$ durch das Produkt $\vartheta_{11}(n|q)\,\vartheta_{01}(n|q)$ dar, nämlich:
\begin{equation*}\tag*{$[17]'$}\begin{gathered}
\vartheta_{10}(0|\sqrt q)\,\vartheta_{11}(n|\sqrt q)=2\vartheta_{01}(n|q)\,\vartheta_{11}(n|q),\\
\text{(\textsc{Weber} (10), S. 79)}
\end{gathered}\end{equation*}
\noindent also die sogenannte \textsc{Gauss}'sche Transformation (vgl. die Gleichung $[6]'$ unten S. 286).
\par\smallskip\hfill35\textsuperscript{*}\par
\clearpage
\ArithmeticHead{276}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{283}
\par\indent In Bezug auf die Konstanten haben wir
\begin{equation*}\tag*{$(\alpha)$}\begin{gathered}
\frac1{M(1,\cos\nu)}=\vartheta_{00}^2(0|q),\qquad\frac{\cos\nu}{M(1,\cos\nu)}=\vartheta_{01}^2(0|q),\\
\frac{\sin\nu}{M(1,\cos\nu)}=\vartheta_{10}^2(0|q);
\end{gathered}\end{equation*}
\noindent die dritte dieser Gleichungen ist nichts anderes als die zweite Gleichung von [3]
\[T\,90^0=T\frac\varpi2=\sqrt{\cos\nu},\]
\noindent die im Wesentlichen auf die im \textsc{Leiste} aufgezeichnete Gleichung [6] des Abschnitts [II.], oben S. 177, hinausläuft, wenn man beachtet, dass unser $q$ gleich dem dortigen $z^2$ ist. —
\par\indent Ferner gelten die Relationen
\begin{equation*}\tag*{$(\beta)$}\left\{\begin{aligned}
\vartheta_{00}^2(0|q^2)+\vartheta_{10}^2(0|q^2)&=\vartheta_{00}^2(0|q)\\
\vartheta_{00}^2(0|q^2)-\vartheta_{10}^2(0|q^2)&=\vartheta_{01}^2(0|q)\\
2\vartheta_{00}(0|q^2)\,\vartheta_{10}(0|q^2)&=\vartheta_{10}^2(0|q),
\end{aligned}\right.\end{equation*}
\noindent die für
\[\begin{array}{l|l}
a_0=M(a_0,b_0)\,\vartheta_{00}^2(0|q)&a_1=M(a_0,b_0)\,\vartheta_{00}^2(0|q^2)\\
b_0=M(a_0,b_0)\,\vartheta_{01}^2(0|q)&b_1=M(a_0,b_0)\,\vartheta_{01}^2(0|q^2)\\
c_0=M(a_0,b_0)\,\vartheta_{10}^2(0|q)&c_1=M(a_0,b_0)\,\vartheta_{10}^2(0|q^2)
\end{array}\]
\noindent den Relationen des agM.:
\[a_0=a_1+c_1,\quad b_0=a_1-c_1,\quad c_0=2\sqrt{a_1c_1}\]
\noindent entsprechen. Mit den in unserem \textit{Abriss}, Artikel 3., S. 255, verwendeten \textsc{Gauss}'schen Bezeichnungen gilt
\[\vartheta_{00}(0|x)=p(x),\quad\vartheta_{01}(0|x)=q(x),\quad\vartheta_{10}(0|x)=r(x).\]
\noindent Die Bezeichnung in den Gln. [19], [20] des art. [5.] weicht etwas davon ab.
\par\indent Charakteristisch für die hier umrissene Theorie der allgemeinen elliptischen Funktionen ist, dass \textsc{Gauss} nicht den in der \textit{Aufgabe} zu Beginn des art. [1.], S. 194, formulierten Gedankengang weiterverfolgt, sondern, völlig losgelöst vom elliptischen Integral, in Analogie zum lemniskatischen Sinus die Funktion $S\varphi$, den im allgemeinsten Sinn verstandenen lemniskatischen Sinus, mit den beiden Perioden $2\varpi$ und $2\varpi'i$ bildet, die er wiederum durch die Gleichungen [1] mit Hilfe des agM. definiert hat. In der oben auf S. 248 abgedruckten Stelle aus dem Brief an \textsc{Bessel} (vom 30. März 1828) sagt \textsc{Gauss}, \textsc{Abel} habe denselben Weg genommen, den er (\textsc{Gauss}) 1798 eingeschlagen hatte; gemeint sind hier offenbar die Arbeiten zu lemniskatischen Funktionen aus der zweiten Hälfte des Jahres 1798 (Juli-Oktober), wie sie in der Scheda Aa aufgezeichnet (gedruckt in Werke III, S. 413—419, artt. [1.]—[4.], [6.]—[8.]) und in den Tagebuchnotizen Nr. 92 und Nr. 95 vermerkt sind. Zugleich geht aber aus diesem Ausspruch von \textsc{Gauss} hervor, dass er bei der Entwicklung der allgemeinen Theorie der elliptischen Funktionen (denn um diese handelt es sich ja bei \textsc{Abel}) ganz in Analogie zu den lemniskatischen Funktionen vorgegangen ist. In der Tat sehen wir auch in den in diesem Abschnitt wiedergegebenen Aufzeichnungen zwischen den Formeln zu den allgemeinen elliptischen Funktionen immer wieder lemniskatische Formeln auftreten, so im art. [2.] und weiterhin in den artt. [7.], [8.], [11.]. Auch die Schlussbemerkung dieses Abschnitts — mit der auch die Scheda Ac endet — zeigt, dass \textsc{Gauss} die ganze hier behandelte Funktionsklasse nach der Lemniskate benannt hat, weil er ihren Ursprung in der Betrachtung dieser Kurve sah.
\par\indent Zur Herleitung der im art. [3.] zusammengestellten Formeln für die Transformation zweiter Ordnung der Thetafunktionen, d. h. um die Quadrate der vier Funktionen
\[T\varphi,\ W\varphi,\ W\left(\frac\varpi2-\varphi\right)\ T\left(\frac\varpi2-\varphi\right)\]
\clearpage
\fancyhead{}\fancyhead[R]{\small277}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT V.}
\SourceLeaf{284}
\noindent und das Produkt $T\varphi\,W\left(\frac\varpi2-\varphi\right)$ darzustellen, scheint sich \textsc{Gauss} schon hier eines Prinzips bedient zu haben, das man heute als das Transformationsprinzip von \textsc{Hermite} bezeichnet\textsuperscript{*)}. Mit voller Deutlichkeit tritt dieses Prinzip allerdings erst im art. [12.] des weiter unten aus dem Handbuch 16, Bb abgedruckten Abschnitts [I.] der Abhandlung »\textit{Zur Theorie der transzendenten Funktionen gehörig}« hervor. Vgl. auch art. [5.] dieses Abschnitts, in dem \textsc{Gauss} die Transformationsformeln zusammenstellt und darüber schreibt: »aus einem allgemeinen Theorem abzuleiten, s. u.«, womit genau der Satz in art. [12.] gemeint ist. Aus diesen Transformationsformeln ergeben sich für die Nullwerte
\[W0,\ W\tfrac12\varpi,\ T\tfrac12\varpi\]
\noindent Beziehungen, die ohne Weiteres den Algorithmus des arithmetisch-geometrischen Mittels liefern und damit zur Bestätigung der Formeln dienen, die \textsc{Gauss} im art. [5.], oben S. 197, zusammengestellt hat\textsuperscript{**)}. Dieser Artikel enthält gegenüber art. [7.] des Abschnitts [IV.] nichts wesentlich Neues; bemerkenswert sind nur die explizite Darstellung der Größe $z$ in den Gln. [18] und [23] sowie die auch weiter unten im art. [8.], S. 200, noch einmal auftretende Gleichung $\sin\psi=\operatorname{tg}^2\frac\varphi2$, die den Modul der \textsc{Landen}-Transformation liefert.
\par\indent In art. [4.], S. 196, findet sich das Additionstheorem für das Integral
\[\varphi=\int\frac{dS}{\sqrt{(1-S^2)(1+\mu^2S^2)}};\]
\noindent durch die Transformation $S=\sin u$ erhält man daraus das Integral
\[\int\frac{du}{\sqrt{1+\mu^2\sin^2u}},\]
\noindent das \textsc{Gauss} auf das Titelblatt der Scheda Ac gesetzt hat. Siehe die Überschrift auf S. 184.
\par\indent Die lemniskatischen Formeln im art. [7.] (die übrigens ebenso wie die in den artt. [2.], [8.] und [11.] zum Teil bereits in Werke III, S. 419, 420, abgedruckt sind) bedürfen keiner Erläuterung. Im art. [8.] bezeichnet sl — wie bereits oben bemerkt — den im allgemeinsten Sinne verstandenen lemniskatischen Sinus. Die am Schluss von art. [8.] stehenden Formeln für die lemniskatischen $(P\varphi)^2,(Q\varphi)^2$ werden im art. [11.] zum Teil wiederholt und numerisch ausgewertet.
\par\indent Bei der im art. [9.] behandelten Umformung von Potenzreihen, deren Exponenten eine arithmetische Folge zweiter Ordnung bilden, in Produkte konnte \textsc{Gauss} an \textsc{Euler} und an seine eigenen früheren Untersuchungen anknüpfen. Von diesen erwähnen wir hier nur art. [9.] der \textit{Exercitationes mathematicae}, oben S. 142, und die auf S. 26 der Scheda Aa (also im Spätsommer 1798) formulierte Aufgabe:
\par\indent{\large Ermittlung der Faktoren der unendlichen Reihe}\par
\[1+x+x^3+x^6+x^{10}+x^{15}+x^{21}+\text{etc.}=S.\]
\noindent Die Lösung dieser Aufgabe steht in Gl. 3) des art. [9.]; sie findet sich auch in der 1808 veröffentlichten \textit{Summa io quarundam serierum singularium}, Werke II, S. 20. Das hier mit $\Pi z$ bezeichnete Produkt hat \textsc{Gauss} später (siehe art. [4.] des Abschnitts [I.] der weiter unten folgenden Abhandlung \textit{Zur Theorie der}
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Siehe \textsc{Hermites} zweiten Brief an \textsc{Jacobi} vom August 1844, \textsc{Crelles} Journal für Mathematik \textbf{32}, 1845, S. 176, Oeuvres de \textsc{Ch. Hermite}, I (1905), S. 18 ff., besonders S. 24, 25.
\par\indent **) Vgl. die Tagebuchaufzeichnung Nr. 106 vom 22. Mai 1800, in der es heißt: »wodurch zugleich alles Vorangegangene [d. h. die Theorie der lemniskatischen Funktionen] und auch die Theorie der arithmetisch-geometrischen Mittel aufs Schönste miteinander verknüpft und ins Unendliche erweitert werden.«
\par}
\clearpage
\ArithmeticHead{278}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{285a}
\noindent\textit{transzendenten Funktionen gehörig} aus Handbuch 16, Bb und die in Werke III, S. 446 ff., aus Handbuch 18, Bd, S. 221—233 abgedruckte Abhandlung) mit $[z]$ und (siehe art. 5 der \textit{Hundert Theoreme über die neuen Transzendenten}, Werke III, S. 465) mit $Fz$ bezeichnet. Die Buchstaben $p,q$ bedeuten hier dasselbe wie im art. [5.]; zu ihren hier angegebenen Ausdrücken vgl. Werke III, S. 446 ff. aus Handbuch 18, Bd.
\par\indent Im art. [10.] treten als völlig neues Element die von zwei Variablen $a,z$ abhängigen Produkte auf. Ihre Umwandlung in eine Reihe erfolgt nach einer Methode, die später auch \textsc{Jacobi} (1829, \textsc{Jacobis} Werke I, S. 232) entwickelt hat. Im art. [12.] werden so das Produkt $K$, das die allgemeine Thetafunktion darstellt, und sein Quadrat jeweils in eine Reihe umgewandelt, wobei aber die konstanten Faktoren $P$ beziehungsweise $P$ und $Q$ unbestimmt bleiben. Nimmt man bei der Umformung von $K$ noch die Bestimmung von $P=\frac1{\Pi x^2}$ hinzu, so erhält man die \textls[120]{berühmte Identität} zwischen der Reihen- und Produktdarstellung der Thetafunktionen in der Form, in der sie \textsc{Gauss} später (siehe Abschnitt [I.], art. [4] der unten folgenden Abhandlung \textit{Zur Theorie der transzendenten Funktionen gehörig}, ferner \textit{Hundert Theoreme}, Werke III, S. 464, das vierte Theorem) wiederholt angegeben hat. Bekanntlich hat \textsc{Jacobi} in einem Brief an P. H. \textsc{Fuss}\textsuperscript{*)} erklärt, diese Identität sei »wohl das Wichtigste und Fruchtbarste«, was er »in reiner Mathematik erfunden habe«. Die artt. [13.], [14.] enthalten die Anwendungen auf die Funktionen $T$ und $W$. Im art. [14.] steht $\varepsilon$ ebenso wie im art. [8.] für $\sqrt{-1}$. Wir merken noch an, dass sich zwischen art. [13.] und dem die Scheda Ac abschließenden art. [14.] eine auf S. 47 beginnende Anwendung der Theorie der elliptischen Funktionen findet: \textit{Motus solidi a nullis viribus sollicitati}, über die \textsc{Schering} in Werke III, S. 495, kurz berichtet.
\par\indent Die hier besprochenen Aufzeichnungen entsprechen den Tagebuchnotizen Nr. 105—Nr. 108; sie sind demnach im Mai 1800 in Braunschweig verfasst worden. Vgl. hierzu Abschnitt V. des Aufsatzes »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) \textit{Briefwechsel zwischen Jacobi und Fuss}, herausg. von \textsc{Stäckel} und \textsc{Ahrens}, 1908, S. 60, siehe auch Bibliotheca Mathematica, (3) \textbf{8}, S. 291.
\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{278}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{285b}
\pdfbookmark[1]{Erläuterungen zu [VI.] und [VII.]}{de-x1-agm-erlaeuterung-vi-vii}
\begin{center}\textls[120]{Erläuterungen zu [VI.] und [VII.], S. 207—212..}\end{center}
\par\indent Die Aufzeichnung aus Scheda Ae in Abschnitt [VI.] kann als Vorarbeit zum zweiten Teil der Abhandlung von 1800 (Werke III, S. 372) angesehen werden und bildet zugleich eine Ergänzung dazu, indem sie einige in jener Abhandlung nur angedeutete Rechnungen ausführt. In den Gleichungen (1), (2) des art. 2. ist
\[x'=\tfrac12(x+y),\quad y'=\sqrt{xy},\]
\noindent ebenso stehen im Folgenden $x'',y''$ usw. für die nachfolgenden Elemente im Algorithmus des agM. In der Formel auf S. 208, Z. 5, fehlen in der Handschrift gewisse Faktoren; die Formel muss lauten
\[\begin{aligned}
\frac{dM(x,y)}{dy}=\frac12\frac M{x'}\Bigl(&1+2\frac{y'(x'x'-y'y')}{y(xx-yy)}\,.\,\frac{x'}{x''}\\
&+4\frac{y''(x''x''-y''y'')}{y(xx-yy)}\,.\,\frac{x'}{x'''}+\ldots\Bigr).
\end{aligned}\]
\par\indent Die Aufzeichnung aus Scheda Af, Abschnitt [VII.], geht weit über den Stand der Abhandlung von 1800 (Werke III, S. 361) hinaus, indem sie bereits alle wesentlichen Bestandteile für eine selbstständige Theorie der \textls[120]{Modulfunktion} enthält. Sie gewinnt besondere historische Bedeutung dadurch, dass sie Ergebnisse, die sonst nur aus erheblich später zu datierenden Aufzeichnungen bekannt waren, für das Jahr 1801 sicher belegt. So die Formel [1], die übersichtliche Zusammenstellung der Ausdrücke für $a,b,\sqrt{a^2-b^2}$ durch die Reihen $p,q,r$ am Anfang des art. [3.] und die wichtige Relation [10], die hier anscheinend unabhängig von der Differentialgleichung [12] aus der Darstellung [2] hergeleitet worden ist.
\clearpage
\fancyhead{}\fancyhead[R]{\small279}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT VIII.}
\SourceLeaf{286a}
\noindent Zum Vergleich siehe art. [1.] des Abschnitts [VIII.], S. 213, die artt. [2.] und [4.] des Abschnitts [IX.], S. 218 und 220, sowie Werke III, S. 468, 469; sie stammen alle aus sehr viel späterer Zeit. In Gleichung [3], S. 210, ist
\[0{,}1660958116=\log_{10}\frac2{m\pi},\]
\noindent wobei $m$ der Modul der \textsc{Brigg}'schen Logarithmen ist; in [5] beziehungsweise [7] ist
\[f=\frac1{M(a,b)},\quad F=\frac1{M(A,B)}.\]
\par\indent Besonders hervorzuheben ist noch der \textit{Lehrsatz} im art. [5.]; er spielt nämlich eine wichtige Rolle bei der im Handbuch 16, Bb, S. 111—112, gegebenen Lösung des Umkehrproblems des elliptischen Integrals erster Art (auszugsweise abgedruckt in Werke III, S. 401, 402, vollständig hier als Abschnitt [II.] des folgenden Hauptteils). \textsc{Gauss} führt ihn dort (siehe Werke III, S. 401) mit der Bemerkung an: »Der Beweis dafür liegt jedoch tiefer.«
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\fancyhead{}\fancyhead[R]{\small279}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT VIII.}
\SourceLeaf{286b}
\pdfbookmark[1]{Erläuterungen zu [VIII.]}{de-x1-agm-erlaeuterung-viii}
\begin{center}\textls[120]{Erläuterungen zu [VIII.], S. 213—216.}\end{center}
\par\indent Die durch [1] eingeführte Größe $x$ ist mit der in Scheda Ac (siehe Abschnitt [V.], Gleichung [18], S. 197) durch $z$ bezeichneten Größe identisch; es gilt
\[x^4=e^{-\pi\frac{M(a,b)}{M(a,c)}}.\]
\noindent Die Darstellung [1] ergibt sich durch Grenzübergang bei wiederholter Anwendung der \textsc{Landen}'schen Transformation
\[\sin\psi=\operatorname{tg}^2\frac\varphi2\]
\noindent vgl. oben S. 198), sie findet sich auch in der Abhandlung aus Handbuch 18, Bd (Werke III, S. 448), in der allerdings die hier mit $x$ bezeichnete Größe mit $\sqrt[4]x$ bezeichnet wird. Die Formeln [2], in denen $h=M(a,b)$ ist, sind uns schon aus Scheda Ac und Scheda Af bekannt. Das wesentlich Neue, das uns hier begegnet, ist der Algorithmus [3]. \textsc{Gauss} erhält ihn anscheinend durch folgenden Gedankengang.
\par\indent Die Gleichungen [5] lauten in neuerer Notation (vgl. oben S. 275)
\begin{equation*}\tag*{$[5]'$}\begin{gathered}
A=H\,.\,\vartheta_{00}^2(v|q,\quad B=H\,.\,\vartheta_{01}^2\,v|q);\quad v=e^{2\pi iy},\ q=x^4.
\end{gathered}\end{equation*}
\noindent Es gilt also
\begin{equation*}\tag*{$[5]''$}\frac BA=\frac{\vartheta_{01}^2(v|q)}{\vartheta_{01}^2(v|q)}.\end{equation*}
\noindent Ähnlich wie aus
\[\frac ba=\frac{\vartheta_{01}^2(0|q)}{\vartheta_{00}^2(0|q)}\]
\noindent gebildet wird
\[\frac{b'}{a'}=\frac{\vartheta_{01}^2(0|q^2)}{\vartheta_{00}^2(0|q^2)},\]
\noindent bildet \textsc{Gauss} nun aus $[5]''$
\[\frac{B'}{A'}=\frac{\vartheta_{01}^2(2v|q^2)}{\vartheta_{00}^2(2v|q^2)}.\]
\noindent Nach den in Scheda Ac enthaltenen Formeln für die Transformation zweiter Ordnung (siehe oben die Gleichungen $[14]'$, $[17]'$, S. 275)
\clearpage
\ArithmeticHead{280}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{287a}
\[\begin{aligned}
2\vartheta_{00}(0|q^2)\,\vartheta_{00}(2v|q^2)&=\vartheta_{00}^2(v\,q)+\vartheta_{01}^2(v|q),\\
\vartheta_{01}(0|q^2)\,\vartheta_{01}(2v|q^2)&=\vartheta_{00}(v|q)\,\vartheta_{01}(v|q)
\end{aligned}\]
\noindent ergibt sich aus den obigen Formeln
\begin{equation*}\tag*{$[5]'''$}\frac{B'}{A'}=\frac{AB}{\left(\frac{A+B}2\right)^2}\frac{a'}{b'}.\end{equation*}
\noindent \textsc{Gauss} legt nun fest, dass wie beim agM.
\[A'=\frac{A+B}2\]
\noindent sein soll; dann folgt aber aus $[5]'''$
\[B'=\frac{2AB}{A+B}\frac{a'}{b'}.\]
\par\indent Auf eine weitere Erläuterung der \textsc{Gauss}'schen Formeln können wir verzichten, da sie sich mithilfe der Theorie der Thetafunktionen leicht bestätigen lassen; wir bemerken nur noch, dass sich die in [6] festgelegte Beziehung zwischen den aufeinanderfolgenden Werten $\varphi,\varphi',\ldots$ in der Form
\begin{equation*}\tag*{$[6]'$}
\sin\varphi=\frac ac\frac{2\sin\varphi'\sqrt{\frac{c'}{a'}}}{1+\sin^2\varphi'\,.\,\frac{c'}{a'}}=\frac{2a\sin\varphi'}{(a+b)+(a-b)\sin^2\varphi'}
\end{equation*}
\noindent darstellen lässt\textsuperscript{*)}. Dies ist die sogenannte \textsc{Gauss}'sche Transformation aus der \textit{Determinatio attractionis} (1818), Werke III, S. 352. Die Darstellung von $\sin\varphi$ und $\operatorname{tang}\varphi$ durch Thetafunktionen in den Gleichungen [8] und [9] stimmt — von geringfügigen Schreibfehlern abgesehen, die beim Abdruck oben auf S. 216 beseitigt wurden — mit der Darstellung aus dem Jahr 1827 im Handbuch 16, Bb (abgedruckt in Werke III, S. 473, art. [5.]) überein, wenn man dort $\vartheta=\varphi-\frac\pi2$ setzt. Bemerkenswert ist, dass oben auf S. 216 in Gleichung [9] (im Nenner von $\operatorname{tang}\varphi$) auch die ungerade Thetafunktion in derselben Form wie a. a. O. S. 472 auftritt\textsuperscript{**)}.
\par\indent Die Aufzeichnung [VIII.] beginnt auf S. 37 der Scheda An; auf S. 35 dieser Scheda findet sich am Schluss einer astronomischen Rechnung die Bemerkung: »beendet d. 2. May 1809«. Demnach ist unser Abschnitt [VIII.] mit der Tagebuchnotiz Nr. 139 vom 20. Juni 1809 »Die Reihen zu den betreffenden arithmetisch-geometrischen Mitteln ausführlicher entwickelt« in Verbindung zu bringen. Vgl. auch die Abhandlung aus dem Handbuch 18, Bd, S. 221—233, die in Werke III, S. 446, abgedruckt ist und (vgl. die Bemerkung \textsc{Scherings} ebenda S. 494) aus derselben Zeit stammt.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Es gilt nämlich $\sin2M=\frac ca$; vgl. auch die aus Scheda Ac stammende Formel $[14]'$, S. 275.
\par\indent **) \textsc{Schering} bemerkt in Werke III, S. 390 (wohl in Bezug auf die vorstehende Aufzeichnung), dass die Bestimmung eines reellen $y$ »durch eine Lücke unvollendet gelassen« sei. Tatsächlich findet sich (siehe oben S. 214, nach Gl. [4]) an der Stelle, an der die Erklärung von $y$ folgen sollte, eine Lücke, die jedoch durch einen Hinweis auf die im art. [2.] folgende Gleichung [7] geschlossen werden konnte. Vgl. auch die in Abschnitt [IX.], artt. [10.—12.], S. 227 ff., wiedergegebenen Aufzeichnungen.
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{280}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{287b}
\pdfbookmark[1]{Erläuterungen zu [IX.]}{de-x1-agm-erlaeuterung-ix}
\begin{center}\textls[120]{Erläuterungen zu [IX.], S. 217—231.}\end{center}
\par\indent In \textsc{Scherings} Untersuchungen über das agM., die in Werke III, S. 374, abgedruckt sind, finden sich zwei Gleichungen: die eine auf S. 377, Zeile 3, die andere auf S. 380, Zeilen 13, 14. \textsc{Schering} sagt auf S. 380, dass \textsc{Gauss} sie nebeneinander aufgezeichnet habe. Tatsächlich sind diese Gleichungen im art. [1.] des
\clearpage
\fancyhead{}\fancyhead[R]{\small281}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. ABSCHNITT IX.}
\SourceLeaf{288}
\noindent Abschnitts [IX.] enthalten, und zwar stimmt die erste mit der Gl. [1] und die zweite mit der Gl. [4] überein. Die Bedeutung insbesondere der ersten Gleichung ergibt sich aus ihrem Zusammenhang mit dem »Schönen Lehrsatz« in art. [4.], S. 220; vgl. den Artikel 2. unseres \textit{Abrisses} oben auf S. 255 und die Erörterungen von \textsc{Schering} im Artikel 13. seines Aufsatzes, Werke III, S. 379, 380. Die Gleichung in der ersten Zeile auf S. 380 ist nichts anderes als jener »Schöne Lehrsatz«, der also auch mit dem in Werke VIII, S. 98, abgedruckten \textit{Theorema elegantissimum} übereinstimmt (vgl. die Bemerkung von R. \textsc{Fricke}, a. a. O.). Übrigens ist die Gleichung [1] mit der historisch so bedeutsamen Gleichung [7] des Abschnitts [IV.] (oben S. 186), die in der Scheda Ac, S. 10, aufgezeichnet ist, vollkommen identisch. In [1], [2], [3] bezeichnet $k$ den Modul der \textsc{Brigg}'schen Logarithmen; vgl. auch art. [2.], S. 218, wo die mit $a$ bezeichnete Größe gleich $k\pi$ ist. Die Handschrift enthält noch eine Formel für den Ellipsenumfang, die mit der in der Anzeige der \textit{Determinatio attractionis} (Werke III, S. 360) angegebenen übereinstimmt und deshalb hier nicht abgedruckt wurde.
\par\indent Die im art. [1.] enthaltene Aufzeichnung stammt aus dem Mai 1809.
\par\indent Die in den artt. [2.]—[9.] wiedergegebenen Aufzeichnungen bieten eine vollständige Skizze der Theorie der Modulfunktion. Der Inhalt der artt. [2.] und [4.] ist im Wesentlichen in der Scheda Af (siehe die artt. [2.], [3.], [4.] des Abschnitts [VII.], S. 210, 211) enthalten. Der Satz [1] des art. [3.], S. 219, gibt den \textit{wechselseitigen Zusammenhang} an, der die \textit{unendlich vielen Glieder des arithmetisch-geometrischen Mittels} miteinander verbindet und den \textsc{Gauss} nach der Notiz Nr. 109 des \textit{Tagebuchs} am 3. Juni 1800 in Braunschweig gefunden hat. Zu diesem Fundamentalsatz der Theorie der Modulfunktion ist Folgendes zu bemerken.
\par\indent Bezeichnet $\mathfrak M(a,b)$ einen \textls[120]{beliebigen} von null verschiedenen Wert des agM. zwischen $a$ und $b$, bei dessen Berechnung mit dem Algorithmus des agM. die Vorzeichen der Quadratwurzeln also beliebig gewählt wurden, so gilt stets
\begin{equation*}\tag*{$(\ast)$}\frac1{\mathfrak M(a,b)}=\frac\delta{M(a,b)}+\frac{i\gamma}{M(a,c)}\mathpunct{\raisebox{.5ex}{.}}\end{equation*}
\noindent Wenn in dieser Formel $M(a,b),\ M(a,c)$ zwei \textls[120]{beliebig} festgelegte Werte des agM. zwischen $a$ und $b$ beziehungsweise zwischen $a$ und $c=\sqrt{a^2-b^2}$ bezeichnen, so sind $\delta,\gamma$ ganze Zahlen, die den Bedingungen
\[\delta\equiv1,\quad\gamma\equiv0\ (\text{mod. }4)\]
\noindent genügen. Nennt man zwei Werte $M(a,b),\ M(a,c)$ \textls[120]{zusammengehörig}, wenn der Realteil des Quotienten $\frac{M(a,b)}{M(a,c)}$ streng positiv ist, so gilt\textsuperscript{*)} das Folgende. Bezeichnen $M(a,b),\ M(a,c)$ zwei zusammengehörige Werte, so ist in der Formel $(\ast)$ genau dann $\delta=1$, wenn auch $\mathfrak M(a,b)$ und $M(a,c)$ zusammengehörige Werte sind. Das ist also die Bedeutung der \textsc{Gauss}'schen Formel [1] oder\textsuperscript{**)}
\begin{equation*}\tag*{$[1]'$}\frac1{\mathfrak M(a,b)}=\frac1{M(a,b)}+\frac{4ik}{M(a,c)}\mathpunct{\raisebox{.5ex}{.}}\end{equation*}
\par\indent Wahrscheinlich hat \textsc{Gauss} diese Formel aus der Theorie der Reihen $p,q,r$ abgeleitet, die er als die \textls[120]{summatorischen Funktionen} bezeichnet\textsuperscript{***)}; diese Vermutung stützt sich auf den art. [6.], S. 222, wo in [5] der allgemeinste Wert der dort mit $M$ bezeichneten Größe angegeben und in den Kettenbruch [4] entwickelt wird, bei dem der Quotient
\[\frac nm=\frac{q^2}{p^2}\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Nach einer Mitteilung von L. v. \textsc{Dávid}.
\par\indent **) Vgl. Werke III, S. 378.
\par\indent ***) Werke III, S. 386 unten; diese Stelle, d. h. die fünf letzten Zeilen dieser Seite, hat \textsc{Gauss} auf der letzten Einbandseite seines Handexemplars der \textit{Disquisitiones arithmeticae} aufgezeichnet.
\par}
\par\smallskip\noindent X1.\hfill36\par
\clearpage
\ArithmeticHead{282}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{289}
\noindent seinen Wert nicht verändert. Hier ist also
\[M=\frac{M(m,n)}{M(m,\sqrt{m^2-n^2})};\]
\noindent auch verwendet \textsc{Gauss} in den artt. [6.], [7.], [8.], [9.] die Funktionszeichen $p,q,r$ etwas anders als sonst, indem er nämlich
\[\begin{aligned}
p(t)&=1+2e^{-\pi t}+2e^{-4\pi t}+2e^{-9\pi t}+\ldots,\\
q(t)&=1-2e^{-\pi t}+2e^{-4\pi t}-2e^{-9\pi t}+\ldots,\\
r(t)&=2e^{-\frac14\pi t}+2e^{-\frac94\pi t}+2e^{-\frac{25}4\pi t}+\ldots
\end{aligned}\]
\noindent setzt; vgl. die in Werke VIII, S. 101, in art. [3.] abgedruckte Aufzeichnung, die aus dem Handbuch 25, Bh, S. 25 stammt und etwa 1825 geschrieben worden sein dürfte. Dass auf S. 223 zusammen mit den Formeln für die lineare Transformation von $pt$ auch die entsprechenden Formeln für die von den \textls[120]{beiden} Variablen abhängige Thetafunktion aufgezeichnet sind (vgl. die ausführliche Darstellung dieser Theorie im Abschnitt [I.], artt. [1.] und [13.], der unten folgenden Abhandlung \textit{Zur Theorie der transscendenten Functionen gehörig}, besonders die letzte Gleichung des art. [13.]), erscheint wegen der Form bemerkenswert, in der \textsc{Gauss} hier die allgemeine Thetafunktion schreibt, nämlich
\[\sum_n h^{\alpha n^2+2\beta n+\gamma},\]
\noindent wobei die binäre quadratische Form im Exponenten den Zusammenhang mit der Zahlentheorie unmittelbar hervortreten lässt.
\par\indent In den artt. [7.] und [8.] wird das Verhalten der drei summatorischen Funktionen $p,q,r$ bei ganzzahliger linearer Transformation von $M$ in den sechs verschiedenen Fällen modulo 2 angegeben und mithilfe der Reduktionstheorie der binären quadratischen Formen mit negativer Determinante die »einfachste Form« von $M$ gefunden. Dass in der Tabelle [6], S. 224, für $h$ der Kehrwert des in der Handschrift und in Werke III, S. 386, angegebenen Wertes $i^\alpha\surd\delta+\gamma t)$ eingesetzt werden muss, hat schon P. \textsc{Pepin}\textsuperscript{*)} bemerkt. Vgl. im Übrigen den Abschnitt V. des Aufsatzes »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.
\par\indent Die beiden Zettel, auf denen die art. [1.]—[9.] aufgezeichnet sind, stammen aus verhältnismäßig später Zeit; das geht u. a. daraus hervor, dass auf dem zweiten Zettel (siehe oben auf S. 226) die von \textsc{Fourier} 1822 eingeführte Schreibweise für die Grenzen eines bestimmten Integrals verwendet wird. Sie dürften etwa 1825 geschrieben worden sein, doch stammt ihr wesentlicher Inhalt, wie bereits bemerkt, aus dem Jahr 1801. Auszüge aus diesen beiden Zetteln sind in Werke III, S. 378, 379, 385—386 und VIII, S. 99, 100—101 abgedruckt.
\par\indent In den artt. [10.] und [12.] werden die elliptischen Integrale erster und zweiter Gattung mit veränderlicher oberer Grenze ähnlich wie in der \textit{Determinatio attractionis} dargestellt; die Rektifikation der Ellipse wird im art. [13.] noch nach einer zweiten Methode behandelt. Diese Untersuchungen lassen sich anhand der Tagebuchnotizen Nr. 110 und Nr. 111 auf den Zeitraum vom 5. bis 10. Juni 1800 datieren. Die \textit{elliptischen Transzendenten}, auf die \textsc{Gauss} nach Nr. 110 seine Theorie nun auch \textls[120]{unmittelbar} angewendet hat, sind die Integrale erster Gattung, und mit der unmittelbaren Anwendung ist der \textit{Algorithmus} gemeint, der $\theta=T^\infty$ liefert (siehe oben auf S. 228). Von den drei verschiedenen Methoden, mit denen \textsc{Gauss} gemäß der Notiz Nr. 111 die Rektifikation durchgeführt hat, sind hier zwei ausgearbeitet. Die in den artt. [10.]—[14.] abgedruckten drei Zettel selbst wurden offensichtlich kurz hintereinander, aber auch sehr viel später als 1800
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) \textit{Introduction à la théorie des fonctions elliptiques d'après les Oeuvres posthumes de Gauss}, Memorie dell’ Accad. Pontif. de’ Nuovi Lincei \textbf{9}, 2, 1893, S. 103.
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small283}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM. BRIEFWECHSEL.}
\SourceLeaf{290a}
\noindent geschrieben\textsuperscript{*)}. Der im art. [13.], S. 230, enthaltenen Rechnung liegt nämlich der \textsc{Walbeck}'sche Wert für die Abplattung der Erde $\frac1{302{,}78}$ zugrunde, der aus dem Jahr 1819 stammt\textsuperscript{**)} und mit dem \textsc{Gauss} in den zwanziger Jahren des XIX. Jahrhunderts gearbeitet hat\textsuperscript{***)}. Bezeichnet man mit $\mathrm a$ die große und mit $\mathrm b$ die kleine Halbachse der Meridianellipse, so gilt
\[a=302{,}78=\frac{\mathrm a}{\mathrm a-\mathrm b},\quad b=1-a=\frac{\mathrm b}{\mathrm a-\mathrm b},\]
\noindent und damit ist tatsächlich
\[\frac1a=\frac{\mathrm a-\mathrm b}{\mathrm a}=\frac1{302{,}78}\]
\noindent die Abplattung. Der \textit{konstante Faktor} ist also $(\mathrm a-\mathrm b)^{-1}$, und der sich ergebende Wert $\log_{10}\mathrm a=6{,}8045975$ stimmt mit dem in Werke IX, S. 69, berechneten Wert überein (dort ist die große Halbachse mit $a$ bezeichnet); zur Berechnung des Ellipsenumfangs dient dort die gewöhnliche Reihe, siehe bei \textsc{Leiste}, oben auf S. 177, Gl. [5].
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Der erste, der den art. [10.] enthält, wurde anscheinend von einem Buchdeckel abgelöst; die beiden anderen und noch ein dritter mit Zahlenrechnungen und der Wiederholung von Formeln, die auch auf den anderen stehen, wurden von demselben Bogen abgetrennt. Die Handschrift enthält in der Formel des art. [10.], S. 227 Zeile 9, ein Versehen: Das Integral im dritten Glied der Gleichung muss nämlich lauten
\[\int\frac{dT''}{\surd(a''a''\sin4T''^2+b''b''\cos4T''^2)};\]
\noindent dabei ist natürlich
\[a'=\frac{a+b}2,\quad b'=\sqrt{ab},\quad a''=\frac{a'+b'}2,\quad a''=\sqrt{a'b'}.\]
\par\indent **) \textsc{Henric. Joh. Walbeck}, \textit{Dissertatio de forma et magnitudine telluris etc.} Aboae 1819.
\par\indent ***) Vgl. die \textit{Zahlen, das Erdsphäroid betreffend}, abgedruckt in Werke IX, S. 69, und die zugehörige Bemerkung ebenda S. 71, ferner die Briefe von \textsc{Gauss} an \textsc{Olbers} vom 18. April 1822, 6. Juli 1824 und 1. März 1827, abgedruckt ebenda S. 369, 320, 377.
\par}
\clearpage
\endgroup

\begingroup
\fancyhead{}\fancyhead[R]{\small283}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM-BRIEFWECHSEL.}
\SourceLeaf{290b}
\pdfbookmark[1]{Erläuterungen zum Briefwechsel}{de-x1-agm-erlaeuterung-briefwechsel}
\begin{center}\textls[120]{Erläuterungen zum Briefwechsel.} S. 232—251.\end{center}
\par\indent Dem Brief [1.] zufolge hat \textsc{Gauss} die in der Tagebuchnotiz Nr. 98 vom 30. Mai 1799 festgehaltene Bemerkung (siehe oben S 260) \textsc{Pfaff} brieflich mitgeteilt\textsuperscript{$\dagger$)}. Die Ausführungen zur Theorie des AGM, die \textsc{Pfaff} daraufhin in seinem Brief macht, sind sehr bemerkenswert. Er beobachtet nämlich, dass für $a=1,\ b=1+x$ in den Entwicklungen der aufeinanderfolgenden arithmetischen und geometrischen Mittel nach Potenzen von $x$ jeweils einige der ersten Koeffizienten übereinstimmen und dass diese übereinstimmenden Koeffizienten in allen folgenden Reihenentwicklungen (also auch in der Grenzreihe) erhalten bleiben\textsuperscript{$\dagger\dagger$)}. Diese Beobachtung wird durch den folgenden Satz erklärt und bestätigt, der zugleich die Antwort auf die von \textsc{Pfaff} aufgeworfenen Fragen gibt.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent $\dagger$) Zum Briefwechsel \textsc{Gauss-Pfaff} vgl. die Bemerkung auf S. 109 dieses Bandes.
\par\indent $\dagger\dagger$) \textsc{Pfaff} hat in der Tat, wie er befürchtet, einen Rechenfehler begangen; es gilt nämlich $\delta''=-\frac{11}{4.128}$, also ist dieser Wert von $D''=-\frac5{2.128}$ verschieden. Erst ab $n=3$ gilt
\[\delta^n=D^n=\frac12(\delta''+D'')=-\frac{21}{8.128}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent Dass die von \textsc{Pfaff} »für jedes $n$« gefundenen Werte der Koeffizienten von $x,x^2,x^3,x^4$ in der Grenzreihe auftreten, lässt sich anhand der z. B. oben auf S. 172 in Gl. [1] angegebenen Reihe für $\operatorname{Tm}(1+x)=M(1+x,1)$ bestätigen.
\par}
\par\smallskip\hfill36\textsuperscript{*}\par
\clearpage
\ArithmeticHead{284}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{291}
\par\indent Wendet man auf die für $|x|<\rho$ konvergenten Reihen
\[\begin{aligned}
a&=1+\alpha_1x+\alpha_2x^2+\ldots,\\
b&=1+\beta_1x+\beta_2x^2+\ldots
\end{aligned}\]
\noindent den Algorithmus des AGM so an, dass alle $a_n,b_n$ für $x=0$ den Wert 1 annehmen, so lassen sich auch die $a_n,b_n$ und $M(a,b)$ als Potenzreihen darstellen, die in einer gewissen Umgebung\textsuperscript{*)} von $x=0$ konvergieren; in den Reihen für $a_n,b_n$ stimmen die Koeffizienten gleich hoher Potenzen von $x$ bis einschließlich der $(2^n-1)$-ten Potenz überein, und diese übereinstimmenden Koeffizienten bleiben bei allen folgenden $a_{n+k},b_{n+k}$ und damit auch in der Grenzpotenzreihe für $M(a,b)$ erhalten\textsuperscript{**)}.
\par\indent Für $a_1,b_1$ ist der Satz unmittelbar einleuchtend. Nimmt man ihn für $a_k,b_k$ als bewiesen an, setzt also
\[\begin{aligned}
a_k&=1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\alpha^{(k)}_{\lambda+1}x^{\lambda+1}+\ldots,\\
b_k&=1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\beta^{(k)}_{\lambda+1}x^{\lambda+1}+\ldots,
\end{aligned}\]
\noindent wobei $\lambda=2^k-1$ gilt, so ist zunächst klar, dass in den Entwicklungen von
\[a_{k+1}=\tfrac12(a_k+b_k),\quad b_{k+1}=\sqrt{a_kb_k}\]
\noindent die Koeffizienten der Potenzen von $x$ bis einschließlich der $(2\lambda+1)$-ten durch
\[\varphi_1,\ldots,\varphi_\lambda,\ \alpha^{(k)}_{\lambda+1},\ldots,\alpha^{(k)}_{2\lambda+1},\ \beta^{(k)}_{\lambda+1},\ldots,\beta^{(k)}_{2\lambda+1}\]
\noindent bestimmt werden. Für das arithmetische Mittel erhält man, wie auch \textsc{Pfaff} bemerkt, unmittelbar\textsuperscript{***)}
\[a_{k+1}=s_{2\lambda+1}+\tfrac12(\alpha^{(k)}_{2\lambda+2}+\beta^{(k)}_{2\lambda+2})x^{2\lambda+2}+\ldots,\]
\noindent wobei
\[\begin{aligned}
s_{2\lambda+1}={}&1+\varphi_1x+\ldots+\varphi_\lambda x^\lambda+\tfrac12(\alpha^{(k)}_{\lambda+1}+\beta^{(k)}_{\lambda+1})x^{\lambda+1}\\
&+\ldots+\tfrac12(\alpha^{(k)}_{2\lambda+1}+\beta^{(k)}_{2\lambda+1})x^{2\lambda+1}
\end{aligned}\]
\noindent gilt. Da aber in $s^2_{2\lambda+1}$ die Glieder bis einschließlich $x^{2\lambda+1}$ mit den entsprechenden Gliedern im Produkt $a_kb_k$ übereinstimmen, folgt, dass auch in $b_{k+1}$ die Glieder bis einschließlich $x^{2\lambda+1}$ durch $s_{2\lambda+1}$ gegeben sind, womit unser Satz allgemein bewiesen ist.
\par\indent Zur Bemerkung \textsc{Pfaffs} über die \textls[120]{inverse Tangentenmethode} vgl. die Schrift \textit{Viro illustri A. G. Kaestner de problemate e geometria curvarum respondet Jo. Frid. Pfaff}, 1799, die als Gratulationsschrift zum 80. Geburtstag \textsc{Kaestners} (27. September 1799) gedruckt wurde, aber die eigentliche Behandlung des geometrischen Problems nicht enthält. Diese sollte vielmehr (nach Blatt 3a, Zeile 15, 16 der Gratulationsschrift; vgl. auch die von \textsc{Kaestner} selbst verfasste Anzeige, Göttingische gelehrte Anzeigen, 1799, III, S. 1761) in einem gesonderten \textit{Tractatus geometrico-analyticus de methodo angentium inversa} erfolgen, der aber niemals erschienen ist.
\par\indent Zu dem in [2.] von \textsc{Pfaff} erörterten Mittel vgl. die im »Anhang« zu diesem Brief zusammengestellten Auszüge aus den »\textit{Gaussiana}« \textsc{Schumachers}\textsuperscript{$\dagger$)}. Die ersten in $\bigl\{\ \bigr\}$ eingeschlossenen Zeilen
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) Diese wird einerseits durch $\rho$ bestimmt, andererseits dadurch, dass sie keine Lösung einer der Gleichungen $a=0,\ b=0,\ a^2-b^2=0$ ($x=0$ ausgenommen) enthalten darf; vgl. L. v. \textsc{Dávid}, \textsc{Crelles} Journal für Mathematik \textbf{140}, 1911, S. 292.
\par\indent **) Siehe H. \textsc{Schapira}, \textit{Über ein allgemeines Princip algebraischer Iterationen}, Verhandlungen des Naturhistorisch-med. Vereins zu Heidelberg, N. F. \textbf{4}, 1887, S. 25 ff., wo auf S. 40—42 ein allgemeiner Satz formuliert ist, der den oben angegebenen als Spezialfall einschließt.
\par\indent ***) Man beachte, dass bei \textsc{Pfaff} $a^n$ das geometrische Mittel bezeichnet und $b^n$ das arithmetische.
\par\indent $\dagger$) Ausführlich behandelt dieses Mittel C. W. \textsc{Borchardt}, In memoriam \textsc{Dominici Chelini},
\par}
\clearpage
\fancyhead{}\fancyhead[R]{\small285}\fancyhead[C]{\scriptsize BEMERKUNGEN ZUM AGM-BRIEFWECHSEL.}
\SourceLeaf{292}
\noindent dieses »Anhangs« sind einer von \textsc{Schumacher} verfassten Aufzeichnung entnommen, während das Folgende eine eigenhändige Aufzeichnung von \textsc{Gauss} wiedergibt. Die Entdeckung, zu der \textsc{Pfaff} am Schluss seines Schreibens [2.] \textsc{Gauss} »im Voraus« Glück wünscht, ist wahrscheinlich die in den Tagebuchnotizen Nr. 114 vom 30. November und Nr. 115 vom 3. Dezember 1800 vermerkte Darstellung der Klassenzahl binärer quadratischer Formen durch unendliche Produkte und unendliche Reihen; vgl. Werke II, S. 285, 286 und die Bemerkungen ebenda auf S. 297.
\par\indent Zum Brief an \textsc{Bessel} [3.] sind die Stellen zur Bestimmung der Koeffizienten der dort behandelten Reihenentwicklung oben auf S. 183, 185 sowie in Werke VIII, S. 84 zu vergleichen. Diesen Brief an \textsc{Bessel} hatte \textsc{Gauss} einem Brief an \textsc{Olbers} vom 3. September 1805 (\textit{Wilhelm Olbers, sein Leben und seine Werke} II, \textit{Briefwechsel zwischen Olbers und Gauss} 1. Abt. 1900, S. 269) mit der Bitte beigelegt, ihn an den Empfänger weiterzuleiten. Im Brief an \textsc{Olbers} heißt es:
{\large
\par\indent »Ich werde daneben meine begonnenen Arbeiten über die Störung der Planeten fortsetzen, sowohl was zur allgemeinen Theorie als auch was zur Anwendung auf die Asteroiden gehört. In der allgemeinen Theorie ist es besonders wichtig, die Koeffizienten, die sich aus
\[\begin{aligned}
(a^2+a'^2-2aa'\cos\varphi)^{-\frac12}={}&A^0+2A'\cos\varphi+2A''\cos2\varphi\\
&+2A'''\cos3\varphi\ \text{etc.}
\end{aligned}\]
\noindent ergeben, leicht angeben zu können, weil man sie für sehr viele Werte von $a,a'$ braucht.«\par}
\noindent Vgl. auch die wahrscheinlich aus dem Oktober 1802 stammende Aufzeichnung im Handbuch 17, Bc (betitelt »Astronomische Untersuchungen und Rechnungen vornehmlich über die Ceres-Ferdinandea, 1802«), S. 24, die in Werke VII, S. 384 abgedruckt ist, ferner den Brief [7.] von \textsc{Gauss} an \textsc{Schumacher}, besonders aber in der aus dem Handbuch 19, Be, S. 36 ff. stammenden, weiter unten abgedruckten Abhandlung »\textit{Einiges über die unendliche Reihe} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$« die artt. [5.] und [6.], S. 42 ff. des Handbuchs, in denen die Beweise für die im Brief an \textsc{Bessel} mitgeteilten Formeln stehen.
\par\indent Zu der im Brief [4.] von \textsc{Schumacher} und im Antwortschreiben [5.] von \textsc{Gauss} genannten Aufgabe von \textsc{Pedrayes} vgl. die ausführlichen Angaben in Abschnitt VI. des Aufsatzes »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«. \textsc{Don Pedro Caro y Sureda Marquis de la Romaña} (1761—1811) war Befehlshaber der spanischen Truppen, die auf Befehl \textsc{Napoleons} in den Monaten März, April und Mai des Jahres 1808 auf den dänischen Inseln landeten, um die Vorhut der für den Einsatz gegen Schweden vorgesehenen Armee des Generals \textsc{Bernadotte} zu bilden\textsuperscript{*)}.
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\noindent Collectanea mathematica etc. 1881, S. 206—212, \textsc{Borchardts} Werke (1888), S. 455. Das im Gaussarchiv aufbewahrte Tagebuch \textsc{Schumachers} \textit{Gaussiana} stammt aus der Zeit, in der sich \textsc{Schumacher} in Göttingen aufhielt, um unter der Anleitung von \textsc{Gauss} astronomische Studien zu betreiben, also aus dem Winter 1808/09 (vgl. \textsc{Gauss} an \textsc{Olbers}, \textit{Wilhelm Olbers, sein Leben und seine Werke} II, 1, 1900, S. 430); es enthält teils Aufzeichnungen \textsc{Schumachers} über Mitteilungen von \textsc{Gauss}, teils von \textsc{Gauss} selbst geschriebene Notizen. Zu der im Anhang zu [2.] wiedergegebenen Notiz vgl. auch noch die Bemerkung \textsc{Schumachers} im Brief an \textsc{Gauss} vom 8. Juni 1816, \textit{Briefwechsel zwischen Gauss und Schumacher} I, 1860, S. 127: »wie Ihre elementaren Mittel, über die ich ein paar Zettel von Ihrer Hand unter den {Kostbarkeiten} aufbewahre«.
\par\indent *) Vgl. \textit{Biographie universelle}, \textbf{38} (1824), S. 497—504.
\par}
\clearpage
\ArithmeticHead{286}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{293}
\par\indent Aus historischer Sicht sind die beiden Briefe [6.] und [7.] besonders wichtig; vgl. Abschnitt VIII des oben genannten Aufsatzes. \textsc{Carl Ferdinand Degen} war in der Tat ein Landsmann von \textsc{Gauss}, denn er wurde am 1. November 1766 in Braunschweig geboren; biografische Angaben über ihn findet man in der \textit{Festskrift ved hundredaarsjubilaeet for N. H. Abels födsel}, Kristiania 1902, Artikel von \textsc{Holst}, S. 13, französische Übersetzung: \textit{N. H. Abel, Mémorial publié à l’occasion du centenaire de sa naissance}, S. 14, 15. \textsc{Joh. Nik. Tetens} (1736—1807) war 1776—1799 Professor in Kiel, dann Etatsrat in Kopenhagen. Die Äußerung von \textsc{Gauss} (siehe oben S. 248), dass er im zweiten Teil seiner Abhandlung \textit{circa seriem} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$ einiges aus seinen Untersuchungen über das arithmetisch-geometrische Mittel bekannt machen wolle, stimmt mit dem ursprünglichen Entwurf dieser Abhandlung überein, den wir weiter unten abdrucken (siehe die bereits erwähnte Abhandlung \textit{Einiges über die unendliche Reihe} $1+\frac{\alpha\cdot\beta}{1\cdot\gamma}x+\ldots$ aus Handbuch 19, Be, besonders den art. [5.]). In der späteren (in Werke III, S. 207, abgedruckten) Bearbeitung der Fortsetzung der von \textsc{Gauss} selbst veröffentlichten Abhandlung von 1812 wird das arithmetisch-geometrische Mittel nicht ausdrücklich erwähnt; doch im art. 46, Werke III, S. 217, steht als Gleichung [90]
\[F\Bigl(\frac12,\frac12,1,1-x\Bigr)=\frac1{M(1,\sqrt{x})}\mathpunct{\raisebox{.5ex}{.}}\]
\par\indent Die Äußerung von \textsc{Gauss} über \textsc{Abel} im Brief [8.] ist deshalb bemerkenswert, weil sie ein helles Licht auf den Weg wirft, den \textsc{Gauss} 1798 bei den lemniskatischen und dann 1800 bei den allgemeinen elliptischen Funktionen eingeschlagen hat. Ganz ähnlich äußert sich \textsc{Gauss} auch in einem Brief an \textsc{Crelle} (siehe Werke III, S. 495, letzter Absatz) und in einem Brief an \textsc{Schumacher} vom 30. Mai 1828 (\textit{Briefwechsel zwischen Gauss und Schumacher} II, 1860, S. 177, 178). Vgl. Abschnitt IX des mehrfach erwähnten Aufsatzes.
\par\indent Zum zweiten Teil des Briefes [8.] und zu den Briefstellen [a.] und [b.], die sich darauf beziehen, ist Folgendes anzumerken. \textsc{Joh. Friedrich Posselt} (1794—1823) war seit 1819 Professor für Mathematik in Jena und damit Nachfolger von \textsc{Karl Dietrich v. Münchow} (1778—1836), der 1810—1818 Professor in Jena und dann in Bonn war. Während man \textsc{Gauss}' Gedächtnis in Bezug auf Ereignisse aus seiner Jugendzeit als fast untrüglich bezeichnen kann, erweist es sich hier im Jahr 1828 bei dem nur wenige Jahre zurückliegenden Anlass als nicht ebenso zuverlässig; der Brief von \textsc{Pfaff} war nicht mehrere Jahre, sondern genau ein halbes Jahr vor dessen Tod geschrieben worden.
\par\indent Mit Ausnahme der Briefstelle [b] sind alle hier wiedergegebenen Briefstellen, auch die bereits anderweitig veröffentlichten, nach den Originalhandschriften im Gaussarchiv ohne jede Änderung abgedruckt worden.
\par\smallskip\hfill\textsc{Schlesinger.}\par
\ClosingRule
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\NoSourceHead
\SourceLeaf{294}
\pdfbookmark[0]{Zur Theorie der transzendenten Funktionen gehörig}{de-x1-transscendenten}\hypertarget{de-x1-transscendenten}{}\zlabel{de-x1-transscendenten}
\begin{center}\large\bfseries ZUR THEORIE\\[.6em]DER TRANSZENDENTEN FUNKTIONEN GEHÖRIG.\end{center}
\SourceGroup{I}
\begin{center}\large [ENTWICKLUNGEN UND UMFORMUNGEN DER UNENDLICHEN\\ REIHEN UND PRODUKTE.]\end{center}
\HistoricCitation{[Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801.]}
\NumberedItem{1}
\noindent {\small[S. 40]}\par
\par\indent Es sei
\[\sum e^{-\alpha(k+\omega)^2}=T,\]
\noindent wobei für $k$ alle positiven und negativen ganzen Zahlen eingesetzt werden, und
\[T=A+2B\cos\omega P+2C\cos2\omega P+2D\cos3\omega P+\text{etc.},\]
\noindent so ist
\[\begin{gathered}
A=\int T d\omega,\quad B=\int T\cos\omega P.d\omega,\\
C=\int T\cos2\omega P.d\omega,\quad D=\int T\cos3\omega P.d\omega\ \text{u. s. w.},
\end{gathered}\]
\noindent wobei sich alle Integrale von $\omega=0$ bis $\omega=1$ erstrecken. Es ist aber klar, dass jene Integrale zwischen diesen Grenzen mit den Integralen
\[\begin{gathered}
\int e^{-\alpha\omega\omega}d\omega,\quad\int e^{-\alpha\omega\omega}\cos\omega P.d\omega,\\
\int e^{-\alpha\omega\omega}\cos2\omega P.d\omega,\quad\int e^{-\alpha\omega\omega}\cos3\omega P.d\omega\ \text{etc.}
\end{gathered}\]
\noindent übereinstimmen, wenn sich diese von $\omega=-\infty$ bis $\omega=+\infty$ erstrecken. Da nun allgemein gilt
\clearpage
\ArithmeticHead{288}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{295}
\[\begin{aligned}
&e^{-\alpha\omega\omega}\cos n\omega P\\
&=\tfrac12e^{-\alpha\omega\omega+in\omega P}+\tfrac12e^{-\alpha\omega\omega-in\omega P}\\
&=\tfrac12e^{-\frac{nnPP}{4\alpha}}\left(e^{-\alpha\left(\omega-\frac{inP}{2\alpha}\right)^2}+e^{-\alpha\left(\omega+\frac{inP}{2\alpha}\right)^2}\right),
\end{aligned}\]
\noindent folgt leicht, dass
\[\int e^{-\alpha\omega\omega}\cos n\omega P.d\omega=e^{-\frac{nn\pi\pi}{\alpha}}\surd\frac\pi\alpha,\]
\noindent folglich
\[\begin{aligned}
T=\surd\frac\pi\alpha\Bigl(&1+2e^{-\frac{\pi\pi}{\alpha}}\cos\omega P+2e^{-4\frac{\pi\pi}{\alpha}}\cos2\omega P\\
&+2e^{-9\frac{\pi\pi}{\alpha}}\cos3\omega P+\text{etc.}\Bigr).
\end{aligned}\]
\par\indent In einer anderen Form lautet dies:
\begin{equation*}\tag*{[1]}
\sum e^{-\alpha\,k+\omega)^2}=\surd\frac\pi\alpha.e^{-\alpha\omega\omega}.\sum e^{-\frac{\pi\pi}{\alpha}\left(k+\frac{\alpha\omega i}{\pi}\right)^2}.
\end{equation*}
\noindent Allgemeiner
\[\begin{aligned}
&\sum e^{-\alpha(k+\omega)^2}\bigl(\cos2(k+\omega)\alpha\psi+i\sin2(k+\omega)\alpha\psi\bigr)\\
&=\surd\frac\pi\alpha.\sum e^{-\frac{\pi\pi}{\alpha}\left(k-\frac{\alpha\psi}{\pi}\right)^2}\bigl(\cos2k\omega\pi-i\sin2k\omega\pi\bigr)[\text{*)}].
\end{aligned}\]
\noindent Oder, wenn man $\alpha\alpha'=\pi\pi$ und $-\alpha\psi=\omega'\pi$ setzt:
\[\begin{aligned}
&\sum e^{-\alpha(k+\omega)^2}\bigl(\cos(2k+2\omega)\omega'\pi-i\sin(2k+2\omega)\omega'\pi\bigr)\\
&=\surd\frac\pi\alpha.\sum e^{-\alpha'(k+\omega')^2}\bigl(\cos2k\omega\pi-i\sin2k\omega\pi\bigr),\\[1em]
&\sum e^{-\alpha\left(k+\omega-\frac14\right)^2}-\sum e^{-\alpha\left(k+\omega+\frac14\right)^2}\\
&=4\surd\frac\pi\alpha.\left(e^{-\frac{\pi\pi}{\alpha}}\sin\omega P-e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P+\text{etc.}\right)[\text{**)}].
\end{aligned}\]
\ClosingRule
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) Links vom Gleichheitszeichen steht in der Handschrift $-i\sin2(k+\omega)\alpha\psi$.]
\par\indent [** Rechts vom Gleichheitszeichen steht in der Handschrift $-3e^{-9\frac{\pi\pi}{\alpha}}\sin3\omega P$.]
\par}
\clearpage
\ArithmeticHead{289}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\SourceLeaf{296}
\par\indent Man kann den Lehrsatz [1, S. 288] auch so ausdrücken:
\[\sum t e^{-\pi t^4kk-2\pi tt k\surd u-\frac12\pi u}\]
\noindent ändert seinen Wert nicht, wenn man $t$ durch $\dfrac1t$ und $u$ durch $-u$ ersetzt.
\ClosingRule
\par\indent Das arithmetisch-geometrische Mittel zwischen
\[(1+2x+\ldots)^2\quad\text{und}\quad\left(2x^{\frac14}+2x^{\frac94}+\text{u. s. w.}\right)^2\]
\noindent ist $\dfrac\pi{\log\dfrac1x}\mathpunct{\raisebox{.5ex}{.}}$
\ClosingRule
\noindent {\small[S. 41]}\par
\par\indent Das Integral
\[\int\frac{d\varphi}{\surd(aa\cos\varphi^2+bb\sin\varphi^2)}\]
\noindent ist gleich dem Integral
\[\int\frac{d\varphi'}{\surd(a'a'\cos\varphi'^2+b'b'\sin\varphi'^2)},\]
\noindent beide von $\varphi$ und $\varphi'=0$ an gerechnet, wenn man
\[a'=\tfrac12(a+b),\quad b'=\surd ab\]
\noindent und
\[\frac1{\sin\varphi}=\frac{a+b}{2a}.\frac1{\sin\varphi'}+\frac{a-b}{2a}.\sin\varphi'\]
\[\begin{aligned}
\sin\varphi'&=\frac{a-\surd(aa\cos\varphi^2+bb\sin\varphi^2)}{(a-b)\sin\varphi}\\
&=\frac{(a+b)\sin\varphi}{a+\surd(aa\cos\varphi^2+bb\sin\varphi^2)}\text{\textsuperscript{*)}}
\end{aligned}\]
\noindent [setzt.]
\Needspace{7\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent *) [in anderer Schrift und mit anderer Tinte am Rand]
\[\frac{a-b}{a+b}=\mu,\quad\frac{2\surd\mu'}{1+\xi'}=\mu,\quad\surd\left(1-\frac{bb}{aa}\right)=\mu,\]
\[\frac2{\mu\sin\varphi}=\sin\varphi'.\surd\mu'+\frac1{\sin\varphi'.\surd\mu'}.\]
\par}
\par\smallskip\noindent{\small X 1.}\hfill 37\par

\clearpage
\endgroup

\begingroup
\ArithmeticHead{290}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{297}
\NumberedItem{2}
\par\indent Man setze
\[\begin{aligned}
P={}&1+\frac{x^n.1-x^{2n+1}}{1+x^n.1+x^{n+1}}
+\frac{x^{2n}.1-x^{2n+2}.1-x^{n+1}}{1+x^n.1+x^{n+1}.1+x^{n+2}}\\
&+\frac{x^{2n}.1-x^{2n+3}.1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}+\text{etc.}
\end{aligned}\]
\[\begin{aligned}
Q={}&\frac{x^n}{1+x^n}+\frac{x^{2n}.1-x^{n+1}}{1+x^n.1+x^{n+1}}
+\frac{x^{3n}.1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n+2}}\\
&+\frac{x^{4n}.1-x^{n+1}.1-x^{n+2}.1-x^{n+3}}{1+x^n.1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}+\text{etc.}
\end{aligned}\]
\[R=P-Q.\]
\noindent Man bestimme zuerst diese Differenz, indem man das erste, zweite, dritte Glied usw. der Reihe $Q$ vom ersten, zweiten, dritten Glied der Reihe $P$ abzieht. Dann ergibt sich
\[\begin{aligned}
R={}&\frac1{1+x^n}+\frac{x^n.1-x^n}{1+x^n.1+x^{n+1}}
+\frac{x^{2n}.1-x^n\,1-x^{n+1}}{1+x^n.1+x^{n+1}\,1+x^{n+2}}\\
&+\frac{x^{3n}.1-x^n\,1-x^{n+1}.1-x^{n+2}}{1+x^n.1+x^{n+1}.1+x^{n-2}.1+x^{n+3}}\ \text{etc.}
\end{aligned}\]
\noindent Wir bezeichnen diese Reihe mit $\varphi(x,n)$.
\par\indent Man bestimme nun dieselbe Differenz $R$, indem man das erste, zweite, dritte Glied usw. der Reihe $Q$ vom zweiten, dritten, vierten usw. der Reihe $P$ abzieht. Dann ergibt sich
\[\begin{aligned}
R={}&1-\frac{x^{2n+1}}{1+x^{n+1}}-\frac{x^{3n+2}.1-x^{n+1}}{1+x^{n+1}.1+x^{n+2}}\\
&-\frac{x^{4n+3}\,1-x^{n+1}.1-x^{n+2}}{1+x^{n+1}.1+x^{n+2}.1+x^{n+3}}-\text{u.s.w.}
\end{aligned}\]
\noindent oder offenbar
\[R=1-x^{2n+1}\varphi(x,n+1)\]
\noindent folglich
\[\varphi(x,n)=1-x^{2n+1}\varphi(x,n+1).\]
\noindent Dieser Schluss gilt allgemein, solange $n>1$ ist. Unter dieser Einschränkung hat man demnach
\[\varphi(x,n)=1-x^{2n+1}+x^{4n+4}-x^{6n+9}+x^{8n+16}-\text{etc.}\]
\noindent Im Fall $n=0$ ist das letzte Glied von $Q$ dagegen nicht als verschwindend anzusehen. Setzt man es $=T$, so ist der erste Wert von $R$ um $T$ kleiner als der zweite, also
\clearpage
\ArithmeticHead{291}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\SourceLeaf{298}
\[T=1-x\varphi(x,1)-\varphi(x,0)\]
\noindent oder
\[\varphi(x,0)=1-x\varphi(x,1)-T=1-x+x^4-x^9+x^{16}-{.}{.}{.}-T,\]
\noindent also, da gilt
\par\noindent{\small[S. 42]}\par
\[\varphi(x,0)=\tfrac12\]
\noindent und
\[2T=\frac{1-x}{1+x}.\frac{1-xx}{1+xx}.\frac{1-x^3}{1+x^3}.\frac{1-x^4}{1+x^4}\ \text{etc.},\]
\noindent ergibt sich
\[\begin{gathered}
\frac{1-x}{1+x}.\frac{1-xx}{1+xx}.\frac{1-x^3}{1+x^3}.\frac{1-x^4}{1+x^4}\ \text{etc.}\\
=1-2x+2x^4-2x^9+2x^{16}-\text{etc.}
\end{gathered}\]
\noindent Der erste Teil ist hier
\[\begin{aligned}
&1-x.1-x^3.1-x^5.1-x^7{.}{.}{.}\frac{1-xx}{1+x}.\frac{1-x^4}{1+xx}.\frac{1-x^6}{1+x^3}\ \text{etc.}\\
&=(1-x)^2(1-xx)(1-x^3)^2(1-x^4)(1-x^5)^2(1-x^6)\ \text{etc.}
\end{aligned}\]
\noindent Bezeichnen wir noch
\[1-2x+2x^4-2x^9+2x^{16}\ \text{etc.}\ \text{mit}\ Fx,\]
\noindent so gilt offenbar
\[Fx.F(-x)=(Fxx)^2.\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{291}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\par\medskip\Needspace{4\baselineskip}\begin{center}[3]\end{center}
\par\indent Zieht man auf ähnliche Weise von der Reihe
\[\begin{aligned}
&\frac{1-x^{2n+2}}{1-x^{n+1}}+\frac{x^n.1-x^{2n+4}.1-x^{n+2}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{2n}.1-x^{2n+6}.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}
\end{aligned}\]
\noindent die Reihe
\[\begin{aligned}
&\frac{x^n.1-x^{n+2}}{1-x^{n+1}}+\frac{x^{2n}.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{3n}.1-x^{n+2}.1-x^{n+4}.1-x^{n+6}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}
\end{aligned}\]
\noindent ab, so erhält man erstens
\[\begin{aligned}
&\frac{1-x^n}{1-x^{n+1}}+\frac{x^n.1-x^n.1-x^{n+2}}{1-x^{n+1}.1-x^{n+3}}\\
&+\frac{x^{2n}.1-x^n.1-x^{n+2}.1-x^{n+4}}{1-x^{n+1}.1-x^{n+3}.1-x^{n+5}}+\text{etc.}=\psi(x,n)
\end{aligned}\]
\noindent und zweitens
\par\smallskip\hfill 37\textsuperscript{*}\par
\clearpage
\ArithmeticHead{292}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{299}
\[\begin{aligned}
&1+x^{n+1}+\frac{x^{2n+3}.1-x^{n+2}}{1-x^{n+3}}
+\frac{x^{2n+3}.x^{n+2}.1-x^{n+2}.1-x^{n+4}}{1\quad x^{n+3}.1-x^{n+5}}+\text{etc.}\\
&\hspace{2em}=1+x^{n+1}+x^{2n+3}\psi(x,n+2).
\end{aligned}\]
\noindent Es gilt also, außer im Fall $n=0$,
\[\psi(x,n)=1+x^{n+1}+x^{2n+3}\psi(x,n+2)\]
\noindent folglich
\[\psi(x,n)=1+x^{n+1}+x^{2n+3}+x^{3n+6}+x^{4n+10}+\text{etc.},\]
\noindent dagegen gilt für den Fall $n=0$
\[\psi(x,0)=1+x+x^3\psi(x,2)-\frac{1-x^2.1-x^4.1-x^6}{1-x.1-x^3.1-x^5}\ \text{etc.},\]
\noindent folglich
\begin{equation*}\tag*{[2]}
\frac{1-x^2.1-x^4.1-x^6{.}{.}{.}}{1-x.1-x^3.1-x^5{.}{.}{.}}=1+x+x^3+x^6+x^{10}+\text{etc.}
\end{equation*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\GaussNewcommand{\TransCrescent}{\tikz[baseline=-.1em,x=.09em,y=.09em]{\draw[line width=.4pt] (5,0) .. controls (-1,0) and (-1,8) .. (5,8) .. controls (0,7.5) and (0,.5) .. (5,0);}}
\ArithmeticHead{292}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{4}
\noindent{\small[S. 43]}\par
\par\indent Bezeichnen wir
\[(1-x)(1-xx)(1-x^3)\ \text{etc.}\ \text{mit}\ \TransBracket{x}[\text{*)}],\]
\noindent so gilt
\[x\TransBracket{x^{24}}=x-x^{25}-x^{49}+x^{121}+x^{169}-x^{289}-x^{361}-\text{etc.}[\text{**)}],\]
\begin{equation*}\tag*{$[2]'$}
\left\{\begin{aligned}
&1+x+x^3+x^6+\text{etc.}\\
&=\frac{(1-xx)(1-x^4)(1-x^6){.}{.}{.}}{(1-x)(1-x^3)(1-x^5){.}{.}{.}}=\frac{\TransBracket{xx}^2}{\TransBracket{x}}\\
&=(1+x)(1+xx)(1+x^3)(1+x^4)(1+x^5){.}{.}{.}\\
&\qquad.(1-x^2)(1-x^4)(1-x^{16}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[3]}
\begin{aligned}
&1-2x+2x^4-2x^9+\text{etc.}\\
&=\frac{(1-x)(1-xx)(1-x^3){.}{.}{.}}{(1+x)(1+xx)(1+x^3){.}{.}{.}}=\frac{\TransBracket{x}^2}{\TransBracket{xx}}
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{[4]}
\left\{\begin{aligned}
&1+2x+2x^4+2x^9+\text{etc.}\\
&=\frac{(1+x)(1-xx)(1+x^3){.}{.}{.}}{(1-x)(1+xx)(1-x^3){.}{.}{.}}=\frac{\TransBracket{xx}^5}{\TransBracket{x}^2\TransBracket{x^4}^2}\\
&=(1+x)^2(1-xx)(1+x^3)^2(1-x^4)(1+x^5)^2{.}{.}{.}[\text{***)}]
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[5]}
\TransBracket{-x}=\frac{\TransBracket{xx}}{\TransBracket{x}\TransBracket{x^4}}.
\end{equation*}
\ClosingRule
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) Im Unterschied zu den Klammern, die die Zusätze des Herausgebers einschließen, sind die hier von \textsc{Gauss} benutzten Klammern verstärkt.]
\par\indent [**)] Folgt aus \# [S. 293], wenn man $x,y$ durch $x^3,-x$ ersetzt [und dann $x$ durch $x^{12}$ ersetzt].
\par\indent [***)] Entwickelt die Potenzen der Reihe.
\par}
\clearpage
\ArithmeticHead{293}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I}}
\SourceLeaf{300}
\[\begin{aligned}
&{.}{.}{.}\left[\left(1+\frac{x^{16}}{yy}\right)\left(1+\frac{x^8}{yy}\right)\right]\left(y+\frac1y\right)\\
&\qquad(1+x^8yy)(1+x^{16}yy)(1+x^{24}yy){.}{.}{.}\\
&=\frac1{\TransBracket{x^8}x}\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+{.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&(1+xy)(1+x^2y)(1+x^3y)(1+x^4y){.}{.}{.}\\
&\qquad\left(1+\frac xy\right)\left(1+\frac{x^2}y\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^4}y\right){.}{.}{.}\\
&=\frac1{\TransBracket{x}}\Biggl\{1+x\left(y-1+\frac1y\right)+x^3\left(yy-y+1-\frac1y+\frac1{yy}\right)\\
&\qquad+x^6\left(y^3-yy+y-1+\frac1y-\frac1{yy}+\frac1{y^3}\right){.}{.}{.}\Biggr\}
\end{aligned}\]
\ClosingRule
\[\TransBracket{x^3}=1-3x+5x^3-7x^6+9x^{10}-\text{etc.}\]
\noindent folgt leicht aus \TransCrescent\ [S. 294], wenn man $y=1+\omega$ setzt und daraus die Bedingungsgl[eichung] bildet.
\ClosingRule
\begin{equation*}\tag*{\#}
\left\{\begin{aligned}
&(1+xy)(1+x^3y)(1+x^5y){.}{.}{.}\left(1+\frac xy\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^5}y\right){.}{.}{.}\\
&=\frac1{\TransBracket{xx}}\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right)+x^9\left(y^3+\frac1{y^3}\right)+{.}{.}{.}\right\},
\end{aligned}\right.
\end{equation*}
\[\begin{aligned}
&\text{etc.}+x^{(\omega-1)^2}+x^{\omega\omega}+x^{(\omega+1)^2}+\text{etc.}\\
&=\frac{\TransBracket{xx}{.}{.}{.}1+x^{2\omega+3}.1+x^{2\omega+1}.1+x^{2\omega-1}.1+x^{2\omega-3}{.}{.}{.}}{x^{-\omega\omega}.x^{2\omega-1}.x^{2\omega-3}{.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransCrescent}{\tikz[baseline=-.1em,x=.09em,y=.09em]{\draw[line width=.4pt] (5,0) .. controls (-1,0) and (-1,8) .. (5,8) .. controls (0,7.5) and (0,.5) .. (5,0);}}
\ArithmeticHead{293}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I}}
\NumberedItem{5}
\par\indent Aus einem allgemeineren Theorem abzuleiten, s. u. [art. 12]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}.
\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}\\
&=(1-2xx+2x^8-2x^{18}{.}{.}{.})\left\{1-xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&\qquad\left\{1+x^4\left(yy+\frac1{yy}\right)+x^{16}\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}\\
&=(x^{\frac12}+x^{\frac92}+x^{\frac{25}2}+x^{\frac{49}2}{.}{.}{.})\left\{\left(y+\frac1y\right)x^{\frac12}+\left(y^3+\frac1{y^3}\right)x^{\frac92}+\text{etc.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^2\\
&\quad+\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^2\\
&=2(1+2xx+2x^8+2x^{18}{.}{.}{.})\left\{1+xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\clearpage
\ArithmeticHead{294}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{301}
\[\begin{aligned}
&\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{1+x^4\left(yy+\frac1{yy}\right)+x^{16}\left(y^4+\frac1{y^4}\right)+{.}{.}{.}\right\}^2\\
&=(1+2xx+2x^8+2x^{18}{.}{.}{.})\left\{1+xx\left(yy+\frac1{yy}\right)+x^8\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^4\\
&\quad-\left\{1-x\left(y+\frac1y\right)+x^4\left(yy+\frac1{yy}\right){.}{.}{.}\right\}^4\\
&=8(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}{.}{.}{.})^3\left\{\left(y+\frac1y\right)x^{\frac14}+\left(y^3+\frac1{y^3}\right)x^{\frac94}+\text{etc.}\right\}[\text{*)}]
\end{aligned}\]
\[\begin{aligned}
&\left\{1+x\left(yy+\frac1{yy}\right)+x^4\left(y^4+\frac1{y^4}\right){.}{.}{.}\right\}^4\\
&\quad-\left\{\left(y+\frac1y\right)x^{\frac14}+\left(y^3+\frac1{y^3}\right)x^{\frac94}+{.}{.}{.}\right\}^4\\
&=(1-2x+2x^4-2x^9{.}{.}{.})^3\left\{1-x\left(y^4+\frac1{y^4}\right)+x^4\left(y^{16}+\frac1{y^{16}}\right)-\text{etc.}\right\}
\end{aligned}\]
\begin{equation*}\tag*{\TransCrescent}
\left\{\begin{aligned}
&\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&\quad.\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}\\
&=(1-2x^8+2x^{32}{.}{.}{.})\left\{\left(yy-\frac1{yy}\right)xx-\left(y^6-\frac1{y^6}\right)x^{18}+\text{etc.}\right\}
\end{aligned}\right.
\end{equation*}
\[\begin{aligned}
&\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)x^9+\left(y^5+\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&=2(1+2x^8+2x^{32}{.}{.}{.})\left\{\left(yy+\frac1{yy}\right)xx+\left(y^6+\frac1{y^6}\right)x^{18}+\text{etc.}\right\}
\end{aligned}\]
\[\begin{aligned}
&-\left\{\left(y-\frac1y\right)x-\left(y^3-\frac1{y^3}\right)x^9+\left(y^5-\frac1{y^5}\right)x^{25}{.}{.}{.}\right\}^2\\
&\quad+\left\{\left(y+\frac1y\right)x+\left(y^3+\frac1{y^3}\right)y^9+\left(y^5+\frac1{y^5}\right)x^{25}+{.}{.}{.}\right\}^2\\
&=4(x^2+x^{18}+x^{50}{.}{.}{.})\left\{1+\left(y^4+\frac1{y^4}\right)x^8+\left(y^8+\frac1{y^8}\right)x^{32}{.}{.}{.}\right\}
\end{aligned}\]
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) In der Handschrift steht rechts vom Gleichheitszeichen im zweiten Faktor $x^{\frac92}$ statt $x^{\frac94}$].\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{295}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I}}
\SourceLeaf{302}
\NumberedItem{6}
\noindent{\small[S. 44]}\par
\par\indent Durch Induktion haben wir gefunden:
\[\begin{aligned}
&1+x+x^5+x^8+x^{16}+x^{21}+x^{33}{.}{.}{.}\\
&=(1+x)(1+x^5)(1-x^6)(1+x^7)(1+x^{11})\\
&\qquad(1-x^{12})(1+x^{13})(1+x^{17})(1-x^{18})(1+x^{19})\\
&=\frac{\TransBracket{xx}^2\TransBracket{x^3}\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^6}}
=\frac{\TransBracket{x^6}^2\TransBracket{-x}}{\TransBracket{-x^3}\TransBracket{xx}}\\
&=(1-x^3-x^9+x^{18}+x^{30}{.}{.}{.})(1+x)(1+x^3)(1+x^5){.}\quad{.},
\end{aligned}\]
\[\begin{aligned}
&\left(1+\left(y^3+\frac1{y^3}\right)x^9+\left(y^6+\frac1{y^6}\right)x^{36}+\text{etc.}\right)\\
&\qquad\left(\frac1y x+yyx^4+\frac1{y^4}x^{16}+y^5x^{25}+{.}{.}{.}\right)\\
&\qquad.\left(yx+\frac1{yy}x^4+y^4x^{16}+\frac1{y^5}x^{25}+{.}{.}{.}\right)\\
&=\left(1+\left(y^3+\frac1{y^3}\right)x^3+\left(y^6+\frac1{y^6}\right)x^{12}+{.}{.}{.}\right)
\frac{xx\TransBracket{x^{18}}^3}{\TransBracket{x^6}},
\end{aligned}\]
\noindent Faktor
\[\frac{\TransBracket{x^{18}}^3}{\TransBracket{x^6}}
=\frac{(1-x^{18})(1-x^{18}\ (1-x^{36})(1-x^{36}){.}{.}{.}}
{(1-x^6\ (1-x^{12})(1-x^{24})(1-x^{30}){.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent Also
\[\begin{aligned}
&(1-2x^{36}+2x^{144}-{.}{.}{.})\\
&\quad.\bigl\{(x-x^{25}-x^{49}+x^{121}+\text{etc.})^2\\
&\qquad\quad+(x^4-x^{16}-x^{64}+x^{100}+x^{196}-\text{etc.})^2\bigr\}\\
&=(1-2x^{12}+2x^{48}-2x^{108}+\text{etc.})\frac{xx\TransBracket{x^{18}}^3}{\TransBracket{x^6}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\[\frac{\TransBracket{x^{36}}^2}{\TransBracket{x^{72}}}
\left\{\TransBracket{x^{24}}^2+x^6\frac{\TransBracket{x^{12}}^2\TransBracket{x^{72}}^4}{\TransBracket{x^{36}}^2\TransBracket{x^{24}}^2}\right\}
=\frac{\TransBracket{x^{12}}^2\TransBracket{x^{18}}^3}{\TransBracket{x^{24}}\TransBracket{x^6}}\mathpunct{\raisebox{.5ex}{.}}\]
\noindent Also
\[\frac{\TransBracket{x}\TransBracket{x^4}^3\TransBracket{x^6}^2}{\TransBracket{xx}^2\TransBracket{x^3}^3\TransBracket{x^{12}}}
+x\frac{\TransBracket{x}\TransBracket{x^{12}}^3}{\TransBracket{x^3}^3\TransBracket{x^4}}=1;\]
\[\TransBracket{x^2}^{24}=16x\TransBracket{x}^8\TransBracket{x^4}^{16}+\TransBracket{x}^{16}\TransBracket{x^4}^8.\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{295}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I}}
\NumberedItem{7}
\par\indent Ferner durch Induktion gefunden:
\begin{equation*}\tag*{[6]}
\left\{\begin{aligned}
&1+x+x^2+x^5+x^7+x^{12}+x^{15}+{.}{.}{.}\\
&=(1+x)(1+x^2)(1-x^3)(1+x^4)(1+x^5)\\
&\qquad(1-x^6)(1+x^7)(1+x^8)(1-x^9){.}{.}{.}\\
&=\frac{(1-x^3)(1-x^6)(1-x^9)(1-x^{12})(1-x^{15})(1-x^{18}){.}{.}{.}}
{(1-x)(1-x^5)(1-x^7)(1-x^{11})\ 1-x^{13})(1-x^{17}){.}{.}{.}}\\
&=\frac{\TransBracket{xx}\TransBracket{x^3}^2}{\TransBracket{x}\TransBracket{x^6}}
\end{aligned}\right.
\end{equation*}
\clearpage
\ArithmeticHead{296}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{303}
\[\frac{4x(2)^3(6)(12)^2}{(1)(3)(4)^2}
=\frac{(2)^{10}}{(1)^4(4)^4}-\frac{(6)^{16}}{(3)^4(12)^4}[\text{*)}]\]
\[-4x\bigl[(1)\bigr]\frac{(3)(12)^3}{(4)(6)^2}
=\frac{(1)^4}{(2)^2}-\frac{(3)^4}{(6)^2}[\text{**)}].\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) Hier ist $(n)=\TransBracket{x^n}$ gesetzt.]
\par\indent [**) In der Handschrift fehlt links vom Gleichheitszeichen der Faktor $(1)$.]
\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{296}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{8}
\noindent{\small[S. 45]}\par
\par\indent Durch Induktion gefunden:
\begin{equation*}\tag*{[7]}
\left\{\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(1+2x^3+2x^{12}+2x^{27}+{.}{.}{.})\\
&=2(1+x)(1+x^3)(1+x^5)(1+x^7){.}{.}{.}\\
&\qquad\times(1-x^5)(1-x^7)(1-x^{17})(1-x^{19}){.}{.}{.}\\
&\qquad\times(1-x^{12})(1-x^{24})(1-x^{36}){.}{.}{.}\\
&=\frac{2\TransBracket{xx}^2\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}}
\times(1-x^5)(1-x^7)(1-x^{17})(1-x^{19}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[8]}
\left\{\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})-(1+2x^3+2x^{12}+2x^{27}+{.}{.}{.})\\
&=2x(1+x)(1+x^3)(1+x^5)(1+x^7){.}{.}{.}\\
&\qquad\times(1-x)(1-x^{11})(1-x^{13})(1-x^{23}){.}{.}{.}\\
&\qquad\times(1-x^{12})(1-x^{24}){.}{.}{.}\\
&=\frac{2x\TransBracket{xx}^2\TransBracket{x^{12}}}{\TransBracket{x}\TransBracket{x^4}}
(1-x)(1-x^{11})(1-x^{13})(1-x^{23}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{296}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{9}
\par\indent Durch Induktion gefunden:
\[\varepsilon-\varepsilon\varepsilon=\surd3\]
\[\begin{aligned}
&\{1+2x+2x^4+2x^9+{.}{.}{.}\}+(\varepsilon-\varepsilon\varepsilon)\{1+2x^3+2x^{12}+2x^{27}+{.}{.}{.}\}\\
&=-2\varepsilon\varepsilon(1-\varepsilon x)(1-\varepsilon\varepsilon x^3)(1-\varepsilon x^5)(1-\varepsilon\varepsilon x^7){.}{.}{.}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15})(1+x^{21}){.}{.}{.}\\
&\qquad\times(1-x^4)(1-x^8)(1-x^{12}){.}{.}{.}
\end{aligned}\]
\noindent Dieselbe Summe wäre demnach
\[\begin{aligned}
&=-2\varepsilon\varepsilon\{1-\varepsilon x-\varepsilon\varepsilon x^3+\varepsilon\varepsilon x^6+\varepsilon x^{10}-x^{15}-x^{21}+\varepsilon x^{28}+\varepsilon\varepsilon x^{36}-\text{etc.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}\\
&=\frac2{x^{\frac18}}\{-\varepsilon\varepsilon x^{\frac18}+x^{\frac98}+\varepsilon x^{\frac{25}8}-\varepsilon x^{\frac{49}8}-x^{\frac{81}8}+\varepsilon\varepsilon x^{\frac{121}8}-\text{etc.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15})\ \text{etc.}
\end{aligned}\]
\clearpage
\ArithmeticHead{297}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I}}
\SourceLeaf{304}
\noindent Daraus folgt
\begin{equation*}\tag*{1.}
\begin{aligned}
&1+2x+2x^4+2x^9+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}+2x^{\frac98}-x^{\frac{25}8}+x^{\frac{49}8}-2x^{\frac{81}8}-{.}{.}{.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}
\end{aligned}
\end{equation*}
\begin{equation*}\tag*{2.}
\begin{aligned}
&1+2x^3+2x^{12}+2x^{27}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}+x^{\frac{25}8}-x^{\frac{49}8}-x^{\frac{121}8}+x^{\frac{169}8}+{.}{.}{.}\}\\
&\qquad.(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}[\text{*)}]
\end{aligned}
\end{equation*}
\[\text{Factor communis}=\frac{\TransBracket{x^6}^2}{\TransBracket{x^3}\TransBracket{x^{12}}}\mathpunct{\raisebox{.5ex}{.}}\]
\par\indent Auch scheint zu gelten
\begin{equation*}\tag*{[9]}
\left\{\begin{aligned}
&1+2x^9+2x^{36}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac18}-x^{\frac{25}8}+x^{\frac{49}8}-x^{\frac{121}8}-x^{\frac{169}8}{.}{.}{.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}
\end{aligned}\right.
\end{equation*}
\begin{equation*}\tag*{[10]}
\left\{\begin{aligned}
&x+x^4+x^{16}+x^{25}+\text{etc.}\\
&=\frac1{x^{\frac18}}\{x^{\frac98}-x^{\frac{81}8}-x^{\frac{225}8}+x^{\frac{441}8}+x^{\frac{729}8}-{.}{.}{.}\}\\
&\qquad(1+x^3)(1+x^9)(1+x^{15}){.}{.}{.}\\
&=x\frac{\TransBracket{x^6}^2\TransBracket{x^9}\TransBracket{x^{36}}}{\TransBracket{x^3}\TransBracket{x^{12}}\TransBracket{x^{18}}},
\end{aligned}\right.
\end{equation*}
\noindent folglich
\[1-x-x^3+x^6+\text{etc.}=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}},\]
\noindent wie es sein soll.
\begin{center}\textit{Alles ist bewiesen.}\end{center}
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) In der Handschrift steht $-x^{\frac{169}8}-{.}{.}{.}$]\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{297}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\NumberedItem{10}
\par\indent Durch Induktion gefunden:
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})-(1+2x^5+2x^{20}+{.}{.}{.})\\
&=2x\ 1+x^3)(1+x^{12})\ 1+x^{23}){.}{.}{.}(1+x^7)(1+x^{17}){.}{.}{.}\\
&\qquad(1-x^4)(1+x^8)(1+x^{12}){.}{.}{.}\\
&\qquad.(1-x^{10})(1-x^{20}){.}{.}{.}\ \text{**)}
\end{aligned}\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent **) $(1-x^4)(1+x^8)(1+x^{12}){.}{.}{.}$ ist
\[\begin{aligned}
&(1-x^4)(1-x^{36})(1-x^{44})(1-x^{76}){.}{.}{.}\\
&\qquad(1+x^8)(1+x^{12})(1+x^{28})(1+x^{32}){.}{.}{.}.
\end{aligned}\]
\par}
\par\bigskip\noindent{\small X1.}\hfill38\par
\clearpage
\ArithmeticHead{298}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{305}
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(1+2x^5+2x^{20}+{.}{.}{.})\\
&=2(1+x)(1+x^9)(1+x^{11})(1+x^{19})(1+x^{21}){.}{.}{.}\\
&\qquad.(1+x^4)(1-x^{12})(1+x^{16})(1+x^{24})(1-x^{10})(1-x^{20}){.}{.}{.}\ \text{*)}
\end{aligned}\]
\[\begin{aligned}
&(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}+x^{\frac{49}4}+{.}{.}{.})+(x^{\frac54}+x^{\frac{45}4}+{.}{.}{.})\\
&=x^{\frac14}(1+x)(1-x^3)(1-x^7)(1+x^9)(1+x^{11}){.}{.}{.}\\
&\qquad.(1+xx)(1+x^4)(1+x^6)(1+x^8)(1-x^{10})(1+x^{12}){.}{.}{.}
\end{aligned}\]
\Needspace{4\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent *) besser: $\begin{array}[t]{@{}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}l@{}}
1+x&1+x^3&1+x^4&1+x^6&1+x^7&1+x^9&1-x^{10}&1+x^{11}&1+x^{13}&1+x^{14}&\text{etc.}\\
&1-x^3&&&1-x^7&&&&1-x^{13}&&
\end{array}$\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{298}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{11}
\noindent[S. 46]\par
\par\indent Zum Beweis der letzteren Gleichung scheint Folgendes brauchbar:
\[\begin{aligned}
&(1+xy)(1-x^3y)\left(1-\frac{x^7}{y}\right)\left(1+\frac{x^9}{y}\right)\\
&\qquad(1+x^{11}y)(1-x^{13}y)\left(1-\frac{x^{17}}{y}\right)\left(1-\frac{x^{19}}{y}\right){.}{.}{.}
\end{aligned}\]
\noindent wird wie folgt entwickelt:
\[\begin{aligned}
&P\left\{\begin{aligned}
&1-x^4yy+x^{28}y^4-x^{72}y^6+{.}{.}{.}\\
&\phantom{1}{-}\frac{x^{16}}{yy}+\frac{x^{52}}{y^4}-\frac{x^{108}}{y^6}+{.}{.}{.}
\end{aligned}\right\}\\[1ex]
&{}+Q\left\{y-\frac{x^6}{y}\quad\begin{aligned}
&-x^{14}y^3+x^{48}y^5-{.}{.}{.}\\
&+\frac{x^{32}}{y^3}-\frac{x^{78}}{y^5}+{.}{.}{.}
\end{aligned}\right\}
\end{aligned}\]
\noindent wobei $P$ und $Q$ nur von $x$ abhängige Funktionen sind.

\par\indent Setzt man $y=x^3$, so verschwindet der mit $Q$ multiplizierte Teil und man erhält
\[\begin{aligned}
&(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.}\\
&\qquad=P(1-2x^{10}+2x^{40}-2x^{90}\ \text{etc.}).
\end{aligned}\]
\noindent Also
\[
P=\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.}
\]
\noindent Setzt man hingegen
\[
y=-\frac1x,
\]
\noindent so verschwindet das erste Produkt und man erhält
\clearpage
\ArithmeticHead{299}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\SourceLeaf{306}
\[\begin{aligned}
&P(1-xx-x^{18}+x^{24}+x^{56}-x^{66}{.}{.}{.})\\
&\qquad=\frac Qx(1-x^8-x^{12}+x^{36}+x^{44}-{.}{.}{.}).
\end{aligned}\]
\noindent Nun ist hier
\[\begin{aligned}
&\text{der Faktor von }P\ { .}\,{.}\,{.}\,{.}\,{.}\ \TransBracket{x^{20}}\\
&\qquad(1-x^2)(1-x^{18})(1-x^{22})(1-x^{38}){.}{.}{.}\\[.6ex]
&\text{der Faktor von }\frac Qx\ { .}\,{.}\,{.}\,{.}\,{.}\ \TransBracket{x^{20}}\\
&\qquad(1-x^8)(1-x^{12})(1-x^{28})(1-x^{32}){.}{.}{.},
\end{aligned}\]
\noindent folglich
\[
Q=\frac{x\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}(1-x^2)(1-x^{18})(1-x^{22})(1-x^{38}){.}{.}{.}
\]
\noindent Setzt man also
\[\begin{aligned}
(1+x)(1-x^3)(1-x^7)(1+x^9){.}{.}{.}&=t,\\
(1-x)(1+x^3)(1+x^7)(1-x^9){.}{.}{.}&=u,
\end{aligned}\]
\noindent so erhält man
\[\begin{aligned}
t&=P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&\qquad+Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.})
\end{aligned}\]
\noindent und
\[\begin{aligned}
u&=P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&\qquad-Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.}),
\end{aligned}\]
\noindent also
\[\begin{aligned}
t+u&=2P(1-x^4-x^{16}+x^{28}+x^{52}-\text{etc.})\\
&=2P\TransBracket{x^{20}}(1-x^4)(1-x^{16})(1-x^{24})(1-x^{36}){.}{.}{.}\\
&=\frac{2\TransBracket{x^{20}}\TransBracket{x^4}}{\TransBracket{x^{10}}^2}\\
&=\frac2{x^{\frac14}}\frac{\TransBracket{x^{20}}\TransBracket{xx}}{\TransBracket{x^{10}}^2\TransBracket{x^4}}\times\{x^{\frac14}+x^{\frac94}+\text{etc.}\},
\end{aligned}\]
\[\begin{aligned}
t-u&=2Q(1-x^6-x^{14}+x^{32}+x^{48}-\text{etc.})\\
&=2Q\TransBracket{x^{20}}(1-x^6)(1-x^{14})(1-x^{26})(1-x^{34}){.}{.}{.}\\
&=\frac{2x\TransBracket{x^{20}}^3}{\TransBracket{x^{10}}^3}\frac{\TransBracket{xx}}{\TransBracket{x^4}}\\
&=\frac2{x^{\frac14}}\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}\frac{\TransBracket{xx}}{\TransBracket{x^4}}\times\{x^{\frac54}+x^{\frac{45}4}+{.}{.}{.}\}.
\end{aligned}\]
\noindent Daraus folgt dann der genannte Lehrsatz [siehe die letzte Gleichung des art. 10.] von selbst.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{300}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{307}
\NumberedItem{12}
\noindent[S. 47]\par
\par\indent Zum Beweis der ersten Sätze hingegen geht man folgendermaßen vor.
\[\begin{aligned}
&(1-xy)(1+xxy)\left(1+\frac{x^8}{y}\right)\left(1-\frac{x^9}{y}\right)\\
&\qquad(1-x^{11}y)(1+x^{12}y)\ \text{etc.}
\end{aligned}\]
\noindent ergibt bei der Entwicklung
\[\begin{aligned}
&P\left\{\begin{aligned}
&1-x^3yy+x^{26}y^4-x^{69}y^6+{.}{.}{.}\\
&\phantom{1}{-}\frac{x^{17}}{yy}+\frac{x^{54}}{y^4}-\frac{x^{111}}{y^6}+{.}{.}{.}
\end{aligned}\right\}\\[1ex]
&{}+Q\left\{\begin{aligned}
&\phantom{{}-{}}y-x^{13}y^3+x^{46}y^5-{.}{.}{.}\\
&-\frac{x^7}{y}+\frac{x^{34}}{y^3}-\frac{x^{81}}{y^5}+{.}{.}{.}
\end{aligned}\right\}
\end{aligned}\]
\noindent wobei $P$ und $Q$ nur Funktionen von $x$ sind. Um diese zu bestimmen, setzen wir zunächst $y=x^{\frac72}$, woraus sich ergibt
\[\begin{aligned}
&(1-x^9)(1-x^{11})(1-x^{29})(1-x^{31}){.}{.}{.}\\
&\qquad=P(1-2x^{10}+2x^{40}-{.}{.}{.})
=P\frac{\TransBracket{x^{10}}^2}{\TransBracket{x^{20}}}.
\end{aligned}\]
\noindent Zweitens setzen wir
\[
y=\frac1x,
\]
\noindent dann ergibt sich
\[\begin{aligned}
&P\{1-x-x^{19}+x^{22}+x^{58}{.}{.}{.}\}\\
&\qquad+\frac Qx\{1-x^9-x^{11}+x^{38}+x^{42}-x^{87}{.}{.}{.}\}=0,\ \text{[*)]}
\end{aligned}\]
\noindent also
\[\begin{aligned}
Q&=-xP\frac{(1-x)(1-x^{19})(1-x^{21}){.}{.}{.}}{(1-x^9)(1-x^{11})(1-x^{29}){.}{.}{.}}\\
&=-x\left[\frac{\TransBracket{x^{20}}}{\TransBracket{x^{10}}^2}\right](1-x)(1-x^{19})(1-x^{21}){.}{.}{.}
\end{aligned}\]
\noindent Setzen wir also
\[\begin{aligned}
(1-x)(1+xx)(1+x^8)(1-x^9){.}{.}{.}&=t\\
(1-x^3)(1+x^4)(1+x^6)(1-x^7){.}{.}{.}&=u,
\end{aligned}\]
\noindent so erhält man (aus $y=1$ und $y=xx$)
\Needspace{3\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*) In der Handschrift steht $x^{67}$ statt $x^{87}$.]\par}
\clearpage
\ArithmeticHead{301}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\SourceLeaf{308}
\[\begin{aligned}
t&=P(1-x^3-x^{17}+x^{26}+x^{54}-{.}{.}{.})\\
&\qquad+Q(1-x^7-x^{13}+{.}{.}{.})\\[.8ex]
u&=P(1-x^7-x^{13}+x^{34}+x^{46}-{.}{.}{.})\\
&\qquad+Qxx(1-x^3-x^{17}+x^{26}+x^{54}{.}{.}{.}).
\end{aligned}\]
\ClosingRule
\par\indent Man findet aber auch durch ein ganz ähnliches Verfahren
\[\begin{aligned}
&(1-x^3y)(1+x^4y)\left(1+\frac{x^6}{y}\right)\left(1-\frac{x^7}{y}\right){.}{.}{.}\\
&=P\left(1-x^7yy-\frac{x^{13}}{yy}\quad\begin{aligned}
&+x^{34}y^4{.}{.}{.}\\
&+\frac{x^{46}}{y^4}{.}{.}{.}
\end{aligned}\right)\\[1ex]
&\qquad+Qxx\left(\begin{aligned}
&\phantom{{}-{}}y-x^{17}y^3+{.}{.}{.}\\
&-\frac{x^3}{y}+\frac{x^{26}}{y^3}-{.}{.}{.}
\end{aligned}\right).
\end{aligned}\]
\ClosingRule
\par\indent Hieraus folgt
\[\begin{aligned}
tx+u&=(P+Qx)\{1+x-x^4-x^7-x^{13}-x^{18}+x^{27}+x^{34}{.}{.}{.}\}\\
-tx+u&=(P-Qx)\{1-x+x^4-x^7-x^{13}+x^{18}-x^{27}+x^{34}{.}{.}{.}\}
\end{aligned}\]
\noindent oder
\[\begin{aligned}
tx+u&=(P+Qx)\TransBracket{-x^5}(1+x)(1-x^4)(1-x^6)(1+x^9){.}{.}{.}\\
u-tx&=(P-Qx)\TransBracket{-x^5}(1-x)(1+x^4)(1+x^6)(1-x^9){.}{.}{.}
\end{aligned}\]
\noindent Nun ist ferner
\[\begin{aligned}
&(P+Qx)(1-x-x^{19}+x^{22}+{.}{.}{.})\\
&\qquad=-\frac Qx(1-xx+x^3-x^9-x^{11}+x^{21}+x^{24}{.}{.}{.})\\
&\qquad=-\frac Qx\TransBracket{-x^5}(1-xx)(1+x^3)(1+x^7)(1-x^8){.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
&(P-Qx)(1-x-x^{19}+x^{22}+{.}{.}{.})\\
&\qquad=-\frac Qx(1+xx-x^3-x^9-x^{11}-x^{21}+x^{24}\quad{.}{.})\\
&\qquad=-\frac Qx\TransBracket{-x^5}(1+xx)(1-x^3)(1-x^7)(1+x^8){.}{.}{.},
\end{aligned}\]
\noindent also
\[\begin{aligned}
P+Qx&=\frac{\TransBracket{-x^5}}{\TransBracket{x^{10}}^2}(1-xx)(1+x^3)(1+x^7)(1-x^8){.}{.}{.}\\
P-Qx&=\frac{\TransBracket{-x^5}}{\TransBracket{x^{10}}^2}(1+xx)(1-x^3)(1-x^7)(1+x^8){.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
tx+u&=(1+x^5)^2(1+x^{15})^2{.}{.}{.}\\
&\qquad.(1+x)(1-xx)(1+x^3)(1-x^4)\\
&\qquad\phantom{.}(1-x^6)(1+x^7)(1-x^8)(1+x^9){.}{.}{.}
\end{aligned}\]
\clearpage
\ArithmeticHead{302}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{309}
\[\begin{aligned}
u-tx&=(1+x^5)^2(1+x^{15})^2{.}{.}{.}\\
&\qquad.(1-x)(1+xx)(1-x^3)(1+x^4)\\
&\qquad\phantom{.}(1+x^6)(1-x^7)(1+x^8)(1-x^9){.}{.}{.}
\end{aligned}\]
\noindent[S. 48]\par
\par\indent Hieraus folgt
\[\begin{aligned}
tx+u&=\frac{\TransBracket{xx}^3}{\TransBracket{x}\TransBracket{x^4}}\cdot\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}\\
&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}(1+2x+2x^4+2x^9{.}{.}{.})\\[1ex]
u-tx&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\cdot\frac{\TransBracket{x^{10}}^6}{\TransBracket{x^5}^3\TransBracket{x^{20}}^3}\\
&=\frac{\TransBracket{x}\TransBracket{x^4}}{\TransBracket{xx}^2}\frac{\TransBracket{x^{10}}}{\TransBracket{x^5}\TransBracket{x^{20}}}(1+2x^5+2x^{20}+2x^{45}{.}{.}{.}).
\end{aligned}\]
\noindent Daraus folgt der Lehrsatz [die beiden ersten Gleichungen aus art. 10., S. 297, 298] von selbst.
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\ArithmeticHead{302}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{13}
\par\indent Zu den Hauptsätzen dieser Theorie gehört der folgende Lehrsatz.
\par\indent Bezeichnet man
\[\begin{aligned}
&\Bigl(e^{-\frac{P\alpha}{24}}-e^{-\frac{25P\alpha}{24}}-e^{-\frac{49P\alpha}{24}}\\
&\qquad+e^{-\frac{121P\alpha}{24}}+e^{-\frac{169P\alpha}{24}}-{.}{.}{.}\Bigr)\IndexSurd{4}\alpha\ \text{mit }\varphi\alpha,
\end{aligned}\]
\noindent so ist
\[
\varphi\alpha=\varphi\frac1\alpha\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Diese Funktion erreicht ihr Maximum für $\alpha=1$; dort ist ihr Wert
\[
=0{,}7682255,\quad\log\,{.}{.}{.}\ 9{,}8854887;
\]
\noindent das Quadrat [ist $=$] $0{,}5901704$, $\surd\frac12$ dadurch dividiert
\[
=1{,}19814=\frac\pi\varpi\ \text{[*)]}.
\]
\Needspace{8\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*)] Das obige Maximum [ist] also
\[
=\frac1{\IndexSurd{4}2\surd1{,}19814{.}{.}{.}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Hier das Numerische:
\begin{center}
\setlength{\tabcolsep}{5pt}
\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l r|r|r|}
$\log P\ { .}\,{.}\,{.}\,{.}\,{.}$&$0{,}798179868358$&$1$&$9{,}8863019705$\\
$\log M\ { .}\,{.}\,{.}\,{.}\,{.}$&$9{,}6377843114$&$25$&$7{,}1575492622$\\
$\mathrm{C}.\log24\ { .}\,{.}\,{.}$&$8{,}619788758288$&$49$&$4{,}4287965540$\\\cline{2-2}
&$9{,}055752938046$&$121$&$6{,}2425384293$\\
\multicolumn{1}{r}{Zahl}&$0{,}11369802951$&\multicolumn{2}{c}{}\\
\end{tabular}
\par\medskip
\begin{tabular}{@{}r|r|r r@{}}
\multicolumn{1}{r}{}&\multicolumn{1}{c}{doppelt}&\multicolumn{2}{c}{halb}\\
$0{,}7696654$&$0{,}5923848$&&$0{,}8773058$\\
$14373\;1$&$21$&$-$&$379118$\\
$26\;8$&&$-$&$16383$\\\cline{1-1}
$0{,}7682254$&&$+$&$1$\\\cline{3-4}
\multicolumn{1}{r}{}&\multicolumn{1}{r}{$9{,}7726024$}&&$0{,}8377558$\\
\multicolumn{1}{r}{$9{,}8854887$}&\multicolumn{1}{r}{$0{,}0752575$}&&$0{,}0752575$\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{$9{,}8478599$}&&$9{,}9231174$\\
\multicolumn{1}{r}{}&\multicolumn{1}{r}{}&&$9{,}8478599$\\
\end{tabular}
\end{center}
\par}
\clearpage
\ArithmeticHead{303}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\SourceLeaf{310}
\noindent Ferner ist
\[
(\varphi2\lambda)^{24}=4(\varphi\lambda)^8(\varphi4\lambda)^8\{(\varphi\lambda)^8+(\varphi4\lambda)^8\}
\]
\[
\varphi\alpha=e^{-\frac\alpha{24}P}\IndexSurd{4}\alpha(1-e^{-\alpha P})(1-e^{-2\alpha P})(1-e^{-3\alpha P}){.}{.}{.}
\]
\noindent oder
\[
\TransBracket{x}=\frac{\displaystyle\varphi\frac{-\log x}{P}\cdot\IndexSurd{24}\frac1x}{\displaystyle\IndexSurd{4}\frac{-\log x}{P}}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\par\indent Es sei
\[\begin{aligned}
&(1+xy)(1+x^3y)(1+x^5y){.}{.}{.}\\
&\qquad\left(1+\frac xy\right)\left(1+\frac{x^3}y\right)\left(1+\frac{x^5}y\right){.}{.}{.}=F(x,y),
\end{aligned}\]
\noindent so ist
\[\begin{aligned}
&F\left(e^{-\frac12\alpha P},e^{P\omega\surd\alpha}\right)e^{-\frac{P}{24\alpha}}\\
&\qquad=F\left(e^{-\frac12\frac P\alpha},e^{iP\omega\surd\frac1\alpha}\right)e^{-\frac{P\alpha}{24}}.\,e^{\frac12P\omega\omega}\ \text{[*)]}.
\end{aligned}\]
\Needspace{5\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small\par\indent [*)] Setzt man $\log x\log x'=\pi\pi$, so gilt
\[
x^{\frac1{12}+\omega\omega}F(x,x^{2\omega})=F(x',e^{-iP\omega})x'^{\frac1{12}}.
\]
\par}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\TransBracket}[1]{\boldsymbol{[}#1\boldsymbol{]}}
\ArithmeticHead{303}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\NumberedItem{14}
\noindent [S. 49]
\par\indent Ist $\varepsilon$ eine Wurzel der Gleichung $x^5-1=0$, also
\[
\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4=\surd5,
\]
\noindent so gilt, weil
\[
\frac2{1+\surd5}=\varepsilon+\varepsilon^4,\qquad
\frac{2\surd5}{1+\surd5}=2-\varepsilon-\varepsilon^4,
\]
\[\begin{aligned}
&(1+2x+2x^4+{.}{.}{.})+\surd5(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=2(1+\surd5)\frac{\TransBracket{xx}^2\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}}.\ \{u-tx(1-\varepsilon-\varepsilon^4)\}.
\end{aligned}\]
\par\indent Das Produkt
\[\begin{aligned}
&(1+\varepsilon y)(1-x\varepsilon\varepsilon y)\left(1-\frac{x\varepsilon^3}y\right)\\
&\quad(1+xx\varepsilon y)\left(1+\frac{xx\varepsilon^4}y\right)(1-x^3\varepsilon\varepsilon y)\left(1-\frac{x^3\varepsilon^3}y\right)\\
&\quad.(1+x^4\varepsilon y)\left(1+\frac{x^4\varepsilon^4}{y^6}\right)\ \text{etc.}
\end{aligned}\]
\clearpage
\ArithmeticHead{304}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{311}
\noindent hat die Form
\[\begin{aligned}
&M\Bigl(1-x\varepsilon^3yy-\frac{x^3\varepsilon\varepsilon}{yy}+x^6\varepsilon^6y^4\\
&\qquad+\frac{x^{10}\varepsilon^4}{y^4}-x^{15}\varepsilon^9y^6-\frac{x^{21}\varepsilon^6}{y^6}+\text{etc.}\Bigr)\\
&+N\Bigl(y-\frac{x\varepsilon\varepsilon}y-x^3\varepsilon^3y^3+\frac{x^6\varepsilon^4}{y^3}+x^{10}\varepsilon^6y^5-\frac{x^{15}\varepsilon^6}{y^5}{.}{.}{.}\Bigr).
\end{aligned}\]
\noindent Man setze
\[y=\varepsilon\surd x,\]
\noindent so wird der Faktor von $N$ gleich $0$, also
\[\begin{aligned}
&(1-\varepsilon^4x)(1-\varepsilon x^3)(1-\varepsilon^4x^5)(1-\varepsilon x^7){.}{.}{.}\\
&\quad=M(1-2xx+2x^8-2x^{18}{.}{.}{.})=M\frac{\TransBracket{xx}^2}{\TransBracket{x^4}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\noindent Man setze ferner
\[y=-\varepsilon^4,\]
\noindent so gilt
\[\begin{aligned}
0={}&M(1-\varepsilon x-\varepsilon^4x^3+\varepsilon\varepsilon x^6+\varepsilon^3x^{10}-\text{etc.})\\
&-N\varepsilon^4(1-\varepsilon^4x-\varepsilon x^3+\varepsilon^3x^6+\varepsilon^2x^{10}-\text{etc.}).
\end{aligned}\]
\noindent Daraus folgt
\[\begin{aligned}
&(1-\varepsilon x)(1-\varepsilon^4x^3)(1-\varepsilon x^5)(1-\varepsilon^4x^7){.}{.}{.}\\
&\quad=N\varepsilon^4\frac{\TransBracket{xx}^2}{\TransBracket{x^4}},
\end{aligned}\]
\noindent also
\[\begin{aligned}
M&=\frac1{\TransBracket{xx}^2}(1-\varepsilon^4x-\varepsilon x^3+\varepsilon^3x^6{.}{.}{.}),\\[4pt]
N&=\frac\varepsilon{\TransBracket{xx}^2}(1-\varepsilon x-\varepsilon^4x^3+\varepsilon\varepsilon x^6{.}{.}{.}),\\[4pt]
M+N\varepsilon&=\frac1{\TransBracket{xx}^2}\{1+\varepsilon\varepsilon-(\varepsilon^4+\varepsilon^3)x{.}{.}{.}\}.
\end{aligned}\]
\noindent Setzt man also
\[\begin{aligned}
&(1-x\varepsilon\varepsilon)(1-x\varepsilon^3)(1+xx\varepsilon)\\
&\qquad(1+xx\varepsilon^4)(1-x^3\varepsilon\varepsilon)(1-x^3\varepsilon^3){.}{.}{.}=m,\\
&(1-x\varepsilon)(1-x\varepsilon^4)(1+xx\varepsilon\varepsilon)\\
&\qquad(1+xx\varepsilon^3)(1-x^3\varepsilon)(1-x^3\varepsilon^4){.}{.}{.}=n,
\end{aligned}\]
\noindent so folgt aus
\[y=1,\quad y=\varepsilon\varepsilon\]
\[\begin{aligned}
(1+\varepsilon)m={}&M(1-x\varepsilon^3-x^3\varepsilon\varepsilon+x^6\varepsilon^6+x^{10}\varepsilon^4-{.}{.}{.})\\
&+N(1-x\varepsilon\varepsilon-x^3\varepsilon^3+x^6\varepsilon^4+x^{10}\varepsilon^6-{.}{.}{.}),\\[5pt]
(1+\varepsilon^3)n={}&M(1-x\varepsilon\varepsilon-x^3\varepsilon^3+x^6\varepsilon^4+x^{10}\varepsilon^6-{.}{.}{.})\\
&+N\varepsilon\varepsilon(1-x\varepsilon^3-x^3\varepsilon\varepsilon+x^6\varepsilon^6+x^{10}\varepsilon^4-{.}{.}{.}),
\end{aligned}\]
\clearpage
\ArithmeticHead{305}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\SourceLeaf{312}
\[\begin{aligned}
&(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(M+N\varepsilon)\{1+\varepsilon-x(\varepsilon\varepsilon+\varepsilon^4)-2x^3\varepsilon^3\\
&\hspace{9em}+x^6(\varepsilon^4+\varepsilon\varepsilon)+x^{10}(\varepsilon^6+1){.}{.}{.}\}\\[5pt]
&-(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(M-N\varepsilon)\{1-\varepsilon-x(\varepsilon\varepsilon-\varepsilon^4)+{.}{.}{.}\}.
\end{aligned}\]
\par\indent Die mit $M+N\varepsilon$ multiplizierte Reihe ist
\[\begin{aligned}
&=1+ix^{\frac12}\left\{ix^{\frac12}\varepsilon^4+\frac1{ix^{\frac12}\varepsilon^4}\right\}+x^2\left\{-x\varepsilon^3+\frac1{-x\varepsilon^3}\right\}+{.}{.}{.}\\
&=\TransBracket{-x}(1+\varepsilon)(1-\varepsilon x)(1-\varepsilon^4x)(1+\varepsilon xx)\\
&\qquad(1+\varepsilon^4xx)(1-\varepsilon x^3)(1-\varepsilon^4x^3){.}{.}{.}
\end{aligned}\]
\par\indent Ferner hat man
\[\begin{aligned}
&(1-\varepsilon x-\varepsilon^4x^3{.}{.}{.})(M+N\varepsilon)\\
&\quad=N\left(\begin{aligned}&\phantom{+}\varepsilon^4-\varepsilon^3x-x^3+\varepsilon^2x^6{.}{.}{.}\\&+\varepsilon-\varepsilon\varepsilon x-x^3+\varepsilon^3x^6{.}{.}{.}\end{aligned}\right)\\
&\quad=\varepsilon N\left(1+ix^{\frac12}\left(i\varepsilon\varepsilon x^{\frac12}+\frac1{i\varepsilon\varepsilon x^{\frac12}}\right)+{.}{.}{.}\right)\\
&\quad=\varepsilon N\TransBracket{-x}(1+x^3)(1-\varepsilon^3x)(1-\varepsilon^2x)(1+\varepsilon^3xx){.}{.}{.}\ \text{[*)]},
\end{aligned}\]
\noindent also
\[\begin{aligned}
&(\varepsilon+\varepsilon\varepsilon)m+(1+\varepsilon^3)n\\
&\quad=(1+\varepsilon+\varepsilon\varepsilon+\varepsilon^3)\frac{\TransBracket{xx}^4}{\TransBracket{x}^2\TransBracket{x^4}^2}.\ \frac{1-x^5}{1-x}.\ \frac{1+x^{10}}{1+xx}.\ \frac{1-x^{15}}{1-x^3}\ \frac{1+x^{20}}{1+x^4}{.}{.}{.}
\end{aligned}\]
\noindent oder
\[\begin{aligned}
&(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n=(\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4)\\
&\qquad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\]
\noindent [S. 50]
\par\indent Ebenso ist die Reihe, mit der $M-N\varepsilon$ multipliziert wird, die folgende
\[\begin{aligned}
&\TransBracket{-x}(1-\varepsilon)(1+\varepsilon x)(1+\varepsilon^4x)\\
&\qquad(1-\varepsilon xx)(1-\varepsilon^4xx){.}{.}{.};
\end{aligned}\]
\noindent ferner hat man
\[\begin{aligned}
&(1-\varepsilon x-\varepsilon^4x^3{.}{.}{.})(M-N\varepsilon)\\
&\quad=(\varepsilon^4-\varepsilon)N\TransBracket{-x}(1+\varepsilon^3x)(1+\varepsilon^2x)\\
&\qquad(1-\varepsilon^3xx)(1-\varepsilon^2xx){.}{.}{.},
\end{aligned}\]
\noindent also
\[\begin{aligned}
&-(\varepsilon^2+\varepsilon^3)m+\varepsilon+\varepsilon^4)n\\
&\quad=\frac{\TransBracket{xx}^4}{\TransBracket{x}^2\TransBracket{x^4}^2}(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)\frac{1+x^5}{1+x}.\ \frac{1-x^{10}}{1-x^2}.\ \frac{1+x^{15}}{1+x^3}{.}{.}{.}\ \text{[**)]}
\end{aligned}\]
\Needspace{6\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*) In der Handschrift steht vor dem Ausdruck auf der rechten Seite der Gleichung das Vorzeichen $-$.]
\par\indent [**) In der Handschrift steht auf der rechten Seite $\varepsilon-\varepsilon\varepsilon-\varepsilon\varepsilon+\varepsilon^4$.]
\par}
\par\medskip\noindent {\small X1.}\hfill39
\clearpage
\ArithmeticHead{306}{L}{ANALYSIS. NACHLASS.}
\SourceLeaf{313}
\par\indent Wir haben folglich
\[\begin{aligned}
&(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n\\
&\quad=(\varepsilon+\varepsilon\varepsilon+\varepsilon^3+\varepsilon^4)\frac{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}(1+2x+2x^4+2x^9+{.}{.}{.}),\\[5pt]
&-(\varepsilon\varepsilon+\varepsilon^3)m+(\varepsilon+\varepsilon^4)n\\
&\quad=(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)\frac{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}(1+2x^5+2x^{20}+2x^{45}+{.}{.}{.}),
\end{aligned}\]
\noindent also
\[\begin{aligned}
&(1+2x+2x^4+2x^9+{.}{.}{.})+(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=-2(\varepsilon\varepsilon+\varepsilon^3)m\frac{\TransBracket{x^4}\TransBracket{x}\TransBracket{x^{10}}^2}{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}},\\[5pt]
&(1+2x+2x^4+2x^9+{.}{.}{.})-(\varepsilon-\varepsilon\varepsilon-\varepsilon^3+\varepsilon^4)(1+2x^5+2x^{20}+{.}{.}{.})\\
&\quad=-2(\varepsilon+\varepsilon^4)n\frac{\TransBracket{x^4}\TransBracket{x}\TransBracket{x^{10}}^2}{\TransBracket{xx}\TransBracket{x^5}\TransBracket{x^{20}}}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\noindent Also ergibt sich als Produkt
\[\begin{aligned}
&(1+2x+{.}{.}{.})^2-5(1+2x^5+{.}{.}{.})^2\\
&\quad=-4\frac{1-x^5}{1-x}.\ \frac{1+x^{10}}{1+xx}.\ \frac{1-x^{15}}{1-x^3}{.}{.}{.}\ \frac{\TransBracket{x}^2\TransBracket{x^{10}}^4}{\TransBracket{x^5}^2\TransBracket{x^{20}}^2}\ \left[\frac{\TransBracket{x^4}^2}{\TransBracket{xx}^2}\right]\\
&\quad=-4\frac{\TransBracket{x}\TransBracket{x^4}\TransBracket{x^{10}}^2}{\TransBracket{x^5}\TransBracket{x^{20}}}\ \text{[*)]}.
\end{aligned}\]
\Needspace{12\baselineskip}
\par\smallskip\noindent\rule{.25\linewidth}{.4pt}\par
{\small
\par\indent [*)] Bedeutet, sofern kein Rechenfehler vorliegt:
\[\begin{aligned}
5PP-pp&=4\sqrt[6]{ppq^5\left(\frac r2\right)^5\frac{PP}{Q\frac R2}}\\[6pt]
5QQ-qq&=\left[4\sqrt[6]{qqp^5\left(\frac r2\right)^5\frac{QQ}{P\frac R2}}\right]\\[6pt]
\frac{5PP-pp}{5QQ-qq}&=\sqrt{\frac qp\frac PQ}\mathpunct{\raisebox{.5ex}{.}}
\end{aligned}\]
\par}
\clearpage
\endgroup

\begingroup
\ArithmeticHead{306}{L}{ANALYSIS. NACHLASS.}
\NumberedItem{15}
\par\indent Die Siebenteilung führt auf folgende Gleichung
\[\begin{aligned}
b&=\left(\frac{1-2x+2x^4-{.}{.}{.}}{1+2x+2x^4+{.}{.}{.}}\right)^2\\[6pt]
A&=\left(\frac{1+2x^7+2x^{28}+{.}{.}{.}}{1+2x+2x^4+{.}{.}{.}}\right)^2\\[6pt]
B&=\left(\frac{1-2x^7+2x^{28}-{.}\quad}{1+2x+2x^4+{.}\,{.}\;}\right)^2
\end{aligned}\]
\clearpage
\ArithmeticHead{307}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\SourceLeaf{314}
\[\begin{aligned}
&A^8-\frac47A^6+\frac{16-32bb}{49}A^5-\frac{30}{343}A^4+\frac{32-64bb}{2401}A^3\\
&\quad-\frac{20+768bb-768b^4}{16807}A^2+\frac{48-2144bb+6144b^4-4096b^6}{823\,543}A\\
&\quad-\frac1{823543}=0
\end{aligned}\]
\[\begin{aligned}
&B^8-\frac47bbB^6+\frac{16b^3-32b}{49}B^5-\frac{30b^4}{343}B^4+\frac{32b^5-64b^3}{2401}B^3\\
&\quad-\frac{20b^6+768b^4-768b^2}{16807}B^2+\frac{48b^4-2144b^5+6144b^3-4096b}{823\,543}[B]\\
&\quad-\frac1{823543}=0.
\end{aligned}\]
\noindent Wenn man in der ersten Gleichung $bb$ durch $1-bb$ und $A$ durch $-A$ ersetzt,
so wird sie nicht geändert.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\ArithmeticHead{307}{R}{{\scriptsize ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN. I.}}
\NumberedItem{16}
\noindent [S. 51]
\par\indent Für die Dreiteilung hat man
\[
\begin{array}{ccc}
a&b&\dfrac ba=t\\[7pt]
A&B&\dfrac BA=T
\end{array}
\]
\begin{equation}
T^4+(12t-16t^3)T^3+6ttT^3-(16t-12t^3)T+t^4=0\tag*{1)}
\end{equation}
\noindent oder
\[(T-t)^4=16(t-t^3)(T-T^3)\]
\[
\frac Aa=\frac{3t-t^3+T(1-3tt)}{3\{T(1-tt)+t(1-TT)\}}\mathpunct{\raisebox{.5ex}{.}}
\]
\noindent Setzt man
\[T=\operatorname{tang}H^2,\quad t=\operatorname{tang}h^2,\]
\noindent so ist
\[\begin{aligned}
\cos(h+H)&=\IndexSurd4\cos2h.\,\cos2H\\
\sin(h+H)&=\IndexSurd4\sin2h.\,\sin2H.
\end{aligned}\]
\noindent Setzt man
\[T=\operatorname{tang}N,\quad t=\operatorname{tang}n,\]
\noindent so ist
\[\begin{aligned}
3\sin(2N-2n)^2&=4\sin(N+3n).\,\sin(3N+n)\\
\sin(N-n)^4&=\sin4n.\,\sin4N
\end{aligned}\]
\[
\frac{A\cos n}{a\cos N}=\frac{B\sin n}{b\sin N}=\frac{2\sin(N+3n)}{3\sin(2N-2n)}=\frac{\sin(2N-2n)}{2\sin(3N+n)}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\par\medskip\noindent\hfill39\textsuperscript{*}
\clearpage
\endgroup

\begingroup
\GaussNewcommand{\IndexSurd}[1]{{}^{#1}\!\surd}
\clearpage\SourceLeaf{315}\NoSourceHead
\SourceGroup{II}
\HistoricTitle{[LÖSUNG DES UMKEHRPROBLEMS FÜR DAS ELLIPTISCHE\\ INTEGRAL ERSTER GATTUNG.]}
\HistoricCitation{[Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet,\\ November 1801, S. 111—112]}
\par\indent Setzt man
\[\begin{gathered}
1+2x\cos\varphi+2x^4\cos2\varphi+2x^9\cos3\varphi+2x^{16}\cos4\varphi+\text{etc.}=P,\\[5pt]
\frac{dP}{d\varphi}=P',\qquad\frac{dP'}{d\varphi}=P'',
\end{gathered}\]
\noindent so ergibt sich
\[\begin{aligned}
&P'P'-PP''\\
&=(4xx+16x^8+36x^{18}+64x^{32}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^4\cos4\varphi+\text{etc.})\\
&\quad+(2x^{\frac12}+18x^{\frac92}+50x^{\frac{25}2}+98x^{\frac{49}2}+\quad{.}{.})\\
&\qquad(x^{\frac12}\cos\varphi+x^{\frac92}\cos3\varphi+x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\noindent Ferner
\[\begin{aligned}
PP&=(1+2xx+2x^8+2x^{18}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.})\\
&\quad+(4x^{\frac12}+4x^{\frac92}+4x^{\frac{25}2}+4x^{\frac{49}2}+\text{etc.})\\
&\qquad(x^{\frac12}\cos\varphi+x^{\frac92}\cos3\varphi+x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\noindent Wird noch
\[
2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+2x^{\frac{25}2}\cos5\varphi+2x^{\frac{49}2}\cos7\varphi+\text{etc.}=B
\]
\noindent gesetzt, so gilt
\[\begin{aligned}
BB={}&(2x+2x^9+2x^{25}+2x^{49}+\text{etc.})\\
&\qquad(1+2x^4\cos4\varphi+2x^{16}\cos8\varphi+2x^{36}\cos12\varphi+\text{etc.})\\
&+(1+2x^4+2x^{16}+2x^{36}+\text{etc.})\\
&\qquad(2x\cos2\varphi+2x^9\cos6\varphi+2x^{25}\cos10\varphi+\text{etc.})
\end{aligned}\]
\clearpage\SourceLeaf{316}\ArithmeticHead{309}{R}{LÖSUNG DES UMKEHRPROBLEMS.}
\noindent oder besser: Wird
\[\begin{aligned}
R={}&2x^{\frac14}\sin\tfrac12\varphi-2x^{\frac92}\sin\tfrac32\varphi\\
&+2x^{\frac{25}4}\sin\tfrac52\varphi-2x^{\frac{49}4}\sin\tfrac72\varphi+\text{etc.}
\end{aligned}\]
\noindent gesetzt, so ergibt sich
\[\begin{aligned}
RR={}&(2x^{\frac12}+2x^{\frac92}+2x^{\frac{25}2}+2x^{\frac{49}2}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.})\\
&-(1+2xx+2x^8+2x^{18}+\text{etc.})\\
&\qquad(2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi\\
&\qquad\quad+2x^{\frac{25}2}\cos5\varphi+2x^{\frac{49}2}\cos7\varphi+\text{etc.})
\end{aligned}\]
\noindent und
\[\begin{aligned}
&R'R'-RR''\\
&=\tfrac12(2x^{\frac12}+18x^{\frac92}+50x^{\frac{25}2}+98x^{\frac{49}2}+\text{etc.})\\
&\qquad(1+2xx\cos2\varphi+2x^8\cos4\varphi+2x^{18}\cos6\varphi+\text{etc.})\\
&\quad-(4xx+16x^8+36x^{18}+64x^{32}+\text{etc.})\\
&\qquad(2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+2x^{\frac{25}2}\cos5\varphi+\text{etc.}).
\end{aligned}\]
\par\indent Setzt man also
\[\begin{gathered}
1+2xx\cos2\varphi+2x^8\cos4\varphi+\text{etc.}=p,\qquad
1+2xx+2x^8+\text{etc.}=a,\\[5pt]
\frac{x\partial a}{\partial x}=a',\\[5pt]
2x^{\frac12}\cos\varphi+2x^{\frac92}\cos3\varphi+\text{etc.}=r,\qquad
2x^{\frac12}+2x^{\frac92}+\text{etc.}=b,\\[5pt]
\frac{x\partial b}{\partial x}=b',
\end{gathered}\]
\noindent so ergibt sich
\[\begin{aligned}
P'P'-PP''&=a'p+b'r,\qquad &PP&=ap+br,\\
R'R'-RR''&=b'p-a'r, &RR&=bp-ar,
\end{aligned}\]
\[\begin{aligned}
P^4+R^4&=(aa+bb)(pp+rr)\\
&=(aa+bb)^{\frac32}(1+2x\cos2\varphi+2x^4\cos4\varphi+2x^9\cos6\varphi+\text{etc.}),
\end{aligned}\]
\[
P'P'-PP''=\frac{aa'+bb'}{aa+bb}PP-\frac{ab'+ba'}{aa+bb}RR,
\]
\[
R'R'-RR''=\frac{ab'-ba'}{aa+bb}PP+\frac{aa'+bb'}{aa+bb}RR,
\]
\[\begin{aligned}
aa+bb&=(1+2x+2x^4+\text{etc.})^2,\\
aa'+bb'&=(1+2x+2x^4+\text{etc.})(2x+8x^4+\text{etc.}).
\end{aligned}\]
\clearpage\SourceLeaf{317}\ArithmeticHead{310}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Hier ist noch zu bemerken (der Beweis dafür liegt jedoch tiefer)
\[ab'-ba'=\tfrac12ab(a^4-b^4),\]
\noindent also
\[
\frac{P'P'-PP''}{PP}-\frac{R'R'-RR''}{RR}=-\frac12\left(\frac{PP}{RR}+\frac{RR}{PP}\right)ab(aa-bb).
\]
\noindent Außerdem findet man
\[\begin{aligned}
PR'-RP'={}&(x^{\frac18}+3x^{\frac98}-5x^{\frac{25}8}-7x^{\frac{49}8}+9x^{\frac{81}8}+{.}{.}{.})\\
&.\,(x^{\frac18}\cos\tfrac12\varphi-x^{\frac98}\cos\tfrac32\varphi\\
&\qquad-x^{\frac{25}8}\cos\tfrac52\varphi+x^{\frac{49}8}\cos\tfrac72\varphi+\text{etc.}).
\end{aligned}\]
\par\indent Für das Quadrat des zweiten Faktors im anderen Teil der vorstehenden Gleichung ergibt sich
\[\begin{aligned}
&=\tfrac12(x^{\frac14}+x^{\frac94}+x^{\frac{25}4}+x^{\frac{49}4}+\text{etc.})\\
&\qquad(1-2x\cos2\varphi+2x^4\cos4\varphi-2x^9\cos6\varphi+\text{etc.})\\
&\quad+\tfrac12(1-2x+2x^4-2x^9+\text{etc.})\\
&\qquad(x^{\frac14}\cos\varphi+x^{\frac94}\cos3\varphi\\
&\qquad\quad+x^{\frac{25}4}\cos5\varphi+x^{\frac{49}4}\cos7\varphi[+\text{etc.}]).
\end{aligned}\]
\noindent Für den ersten Faktor ergibt sich
\[=(aa+bb)\IndexSurd4\frac{(aa-bb)ab}{2}\quad?\]
\noindent Insgesamt ergibt sich nach den nötigen Vereinfachungen
\[\begin{aligned}
(PR'-RP')^2&=\tfrac14(aa+bb)(ap-br)(bp+ar)\\
&=\tfrac14((aa-bb)PP+2abRR)(2abPP-(aa-bb)RR).
\end{aligned}\]
\par\indent Setzt man also
\[\frac RP\surd\frac{aa-bb}{2ab}=\sin\theta,\]
\noindent so ergibt sich
\[
\partial\varphi=\frac{2\partial\theta}{\surd\{(aa-bb)^2\cos\theta^2+(aa+bb)^2\sin\theta^2\}},
\]
\[
\cos\theta=\frac{2x^{\frac14}\cos\tfrac12\varphi+2x^{\frac94}\cos\tfrac32\varphi+2x^{\frac{25}4}\cos\tfrac52\varphi+\text{etc.}}{P}\surd\frac{aa+bb}{2ab}\mathpunct{\raisebox{.5ex}{.}}
\]
\ClosingRule
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{318}\NoSourceHead
\SourceGroup{III}
\HistoricTitle{[IN DEN KLEINSTEN TEILEN ÄHNLICHE ABBILDUNG DER FLÄCHE\\ EINER ELLIPSE AUF DIE FLÄCHE EINES KREISES.]}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen\\ der Mathematik, Angefangen im May 1809.]}
\noindent {\small[S 172]}
\begin{center}\bfseries Anziehung in der Ebene, umgekehrt proport[ional] zum Abstand.\end{center}
\par\indent Es sei eine in sich selbst geschlossene Linie $=L$ gegeben. Man möchte allgemein jede andere $L'$ bestimmen, für die der Flächenring zwischen beiden gar keine Anziehung auf den inneren Raum ausübt.
\par\indent\textsubscript{*} Bei der allgemeinen Lösung kommt es darauf an, dass man, wenn die Koordinaten jedes Punktes auf $L$ mit $x,y$, ferner $x+yi$ mit $t$, eine unbestimmte Größe mit $\varphi$ und $\cos\varphi+i\sin\varphi$ mit $\varepsilon$ bezeichnet werden, $t$ als Funktion von $\varepsilon$ darstellt: $t=f\varepsilon$. Bezeichnet $t'$ den Ausdruck $x'+iy'$ auf $L'$, so gilt dann allgemein $t'=af\varepsilon$.\textsuperscript{*}
\par\medskip\noindent
\begin{minipage}[c]{.25\linewidth}\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,line width=.6pt]
\draw (0,0) ellipse[x radius=1,y radius=.99];
\draw (.64,.94) circle[radius=.60];
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.70\linewidth}
\setlength{\parindent}{1.2em}
\par\indent\textsubscript{**} Schönes Theorem. Wenn eine in sich geschl[ossene] Linie $L$ in jedem Punkt des unendlichen Raums dieselbe Anziehung ausübt wie eine andere Linie $L'$ und beide einander schneiden, so gilt diese Gleichheit auch innerhalb des gemeinsamen Raums.
\end{minipage}
\par\medskip\noindent
\begin{minipage}[c]{.70\linewidth}
\setlength{\parindent}{1.2em}
\par\indent Vielleicht etwas Ähnliches, auch wenn sie sich nicht schneiden, sondern nur einschließen?\textsuperscript{**}[*)]
\end{minipage}\hfill
\begin{minipage}[c]{.25\linewidth}\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,line width=.6pt]
\draw (0,0) circle[radius=1];
\draw (.04,-.19) circle[radius=.49];
\end{tikzpicture}
\end{minipage}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In der Handschrift ist der oben zwischen \textsubscript{*}\ \textsuperscript{*} gesetzte Absatz mit Bleistift, der zwischen \textsubscript{**}\ \textsuperscript{**} gesetzte mit Tinte durchgestrichen.]\par}
\clearpage\SourceLeaf{319}\ArithmeticHead{312}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\noindent {\small[S. 173]}
\par\indent Die Punkte einer Ellipse werden durch
\[2t=(a+b)\varepsilon+(a-b)\varepsilon^{-1}\]
\noindent dargestellt.
\par\indent Hier wird $t$ durch die Gleichung bestimmt:
\[\begin{gathered}
(t+\surd(tt-(aa-bb)))^n\pm(t-\surd(tt-(aa-bb)))^n\\
=(a+b)^n\pm(a-b)^n.
\end{gathered}\]
\NumberedItem{3}
\noindent {\small[S. 176]}
\par\indent Es seien $x,y$ die unbest[immten] Koordinaten der Punkte einer Ellipse, deren Halbachsen $=a,b$ sind, und es sei $x+yi=T$. Ferner sei
\[\frac{aa-bb}{2(aa+bb)}=k.\]
\noindent Es sei ferner $t$ eine Funktion eines unbestimmten Winkels: $=\cos\varphi+i\sin\varphi$. Man soll $T$ in die Form
\begin{equation}
t+At^3+Bt^5+Ct^7\,{.}{.}{.}\tag*{[1]}
\end{equation}
\noindent bringen.
\par\indent Setzt man $x-yi=T'$, so ergibt sich
\begin{equation}
T'=t^{-1}+At^{-3}+Bt^{-5}+Ct^{-7}\,{.}{.}{.}\tag*{[2]}
\end{equation}
\noindent und die Koeffizienten werden durch die Gl[eichung] bestimmt:
\begin{equation}
k(TT+T'T')=TT'-\frac{2aabb}{aa+bb}\mathpunct{\raisebox{.5ex}{.}}\tag*{[3]}
\end{equation}
\noindent Es ergibt sich
\clearpage\SourceLeaf{320}\ArithmeticHead{313}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\[\begin{aligned}
T={}&t\\
&+t^3(k-2k^3+3k^5-k^7\\
&+t^5(2kk-9k^4+24k^6-35k^8\\
&+t^7(5k^3-36k^5+142k^7-348k^9\\
&+t^9(14k^4-140k^6+740k^8\\
&+t^{11}(42k^5-540k^7+3600k^9\\
&+t^{13}(132k^6-2079k^8+16786k^{10}.\\
&+t^{15}(429k^7-8008k^9
\end{aligned}\]
\[\begin{aligned}
t={}&T-T^3(k-2k^3+3k^5-k^7\\
&+T^5(k^2-3k^4+6k^6-7k^8\\
&-T^7(k^3-4k^5+10k^7-24k^9
\end{aligned}\]
\[\begin{aligned}
TT={}&tt\\
&+t^4(2k-4k^3+6k^5-2k^7\\
&+t^6(5kk-22k^4+58k^6-84k^8\\
&+t^8(14k^3-98k^5+380k^7-920k^9\\
&+t^{10}(42k^4-408k^6+2115k^8\\
&+t^{12}(132k^5-1650k^7+10780k^9\\
&+t^{14}(429k^6-6578k^8\\
&+t^{16}(1430k^7-26026k^9\\
&+t^{18}(4862k^8\\
&+t^{20}(16796k^9
\end{aligned}\]
\noindent {\small[S. 177]}
\par\indent Die erste senkrechte Reihe in $T$ ist
\[=\frac{1-(1-4ktt)^{\frac12}}{2kt},\]
\noindent die zweite
\[=\frac{1-(1-2ktt-2kkt^4)(1-4ktt)^{-\frac12}}{2t^3},\]
\noindent die dritte
\[=\frac{k}{t^5}\left\{1-ktt-(1-7ktt+12kkt^4-2k^3t^6-k^4t^8).\,(1-4ktt)^{-\frac32}\right\}.\]
\noindent Für den konstanten Teil von $TT'$ ergibt sich hier
\par\medskip\noindent X1.\hfill40
\clearpage\SourceLeaf{321}\ArithmeticHead{314}{L}{ANALYSIS.\quad NACHLASS.}
\[\begin{aligned}
&=1+kk\quad\ast\quad-k^6-k^8+k^{10}\,{.}{.}{.}\\
&=1:(1-kk+k^4\quad\ast\quad\ast\quad-k^{10}\,{.}{.}{.}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{314}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{4}
\par\indent Es empfiehlt sich, anstelle von $k$ einzuführen
\begin{equation}
\lambda=\frac{a-b}{a+b},\tag*{[4]}
\end{equation}
\[k=\frac{\lambda}{1+\lambda\lambda},\]
\[
\lambda=k+k^3+2k^5+5k^7+14k^9+42k^{11}\,{.}{.}{.}=\frac{1-\surd(1-4kk)}{2k}\mathpunct{\raisebox{.5ex}{.}}
\]
\begin{equation}
\left\{\begin{aligned}
T={}&t+t^3(\lambda-3\lambda^3+10\lambda^5-29\lambda^7+73\lambda^9-{}\\
&+t^5(2\lambda\lambda-13\lambda^4+66\lambda^6-277\lambda^8+1007\lambda^{10}+{}\\
&+t^7(5\lambda^3-51\lambda^5+352\lambda^7-1932\lambda^9+{}\\
&+t^9(14\lambda^4-196\lambda^6+1720\lambda^8-11665\lambda^{10}-{}\\
&+t^{11}(42\lambda^5-750\lambda^7+8010\lambda^9-{}\\
&+t^{13}(132\lambda^6-2871\lambda^8+36190\lambda^{10}-{}\\
&+t^{15}(429\lambda^7-11011\lambda^9+{}
\end{aligned}\right.\tag*{[5]}
\end{equation}
\[\begin{aligned}
t={}&T-T^3(\lambda-3\lambda^3+10\lambda^5-29\lambda^7\\
&+T^5(\lambda^2-5\lambda^4+21\lambda^6-77\lambda^8
\end{aligned}\]
\begin{equation}
[T]=(1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+\overset{\ast}{{.}{.}{.}})(u+\lambda u^{-1}),\tag*{[5a]}
\end{equation}
\noindent wenn
\begin{equation}
u=\cos E+i\sin E,\tag*{[6]}
\end{equation}
\noindent wobei $E$ die exzentrische Anomalie ist.
\par\indent Daraus ergeben sich
\[\begin{aligned}
t={}&u+\lambda(u^{-1}-u^3)+\lambda\lambda(-u+u^5)+\lambda^3(-u^{-1}+2u^3-u^7)\\
&+\lambda^4(-u^{-3}+2u-2u^5+u^9)\,{.}{.}{.}
\end{aligned}\]
\noindent sowie
{\small\begin{equation}
\left\{\begin{aligned}
\log t={}&\log u+\lambda(u^{-2}-u^2)+\lambda\lambda(-\tfrac12u^{-4}+\tfrac12u^4)+{}\\
&+\lambda^3(\tfrac13u^{-6}-u^{-2}+u^2-\tfrac13u^6)+\lambda^4(-\tfrac14u^{-8}+\tfrac14u^8)\quad{.}{.}
\end{aligned}\right.\tag*{[7]}
\end{equation}}
\clearpage\SourceLeaf{322}\ArithmeticHead{315}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\[\begin{aligned}
u={}&t+\lambda(t^3-t^{-1})+\lambda\lambda(2t^5-t-t^{-3})+\lambda^3(5t^7-4t^3+t^{-1}-2t^{-5})\\
&+\lambda^4(14t^9-15t^5+2t+4t^{-3}-5t^{-7})\,{.}{.}{.}
\end{aligned}\]
\[\begin{aligned}
\log u={}&\log t+\lambda(t^2-t^{-2})+\lambda\lambda(\tfrac32t^4-\tfrac32t^{-4})\\
&+\lambda^3(\tfrac{10}3t^6-2t^2+2t^{-2}-\tfrac{10}3t^{-6})\\
&+\lambda^4(\tfrac{35}4t^8-8t^4+8t^{-4}-\tfrac{35}4t^{-8}).
\end{aligned}\]
\begin{center}
\textit{Gesetz gefunden: 1839 Oct. 9. S}[\textit{iehe}] \textit{u}[\textit{nten}] \textit{S. 222}[*)].
\end{center}
\ClosingRule
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) Es folgen noch die Entwicklungen von $T$, $TT$ und $TT'$ nach Potenzen von $\lambda$, in denen die Koeffizienten bis zu $\lambda^{10}$ einschließlich berechnet sind.]\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{322b}\ArithmeticHead{315}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\noindent {\small[S. 222]}
\begin{center}\bfseries Gründe, auf denen die Reihen auf S. 176, 177 beruhen.\end{center}
\NumberedItem{5}
\par\indent Für die Ellipse, deren große und kleine Halbachse $1+\lambda,\ 1-\lambda$ betragen, sei der komplexe Ausdruck für einen beliebigen Punkt
\begin{equation}
(1+\lambda)\cos e+(1-\lambda)\sin e.\,i=u+\lambda u^{-1}.\tag*{[8]}
\end{equation}
\noindent Für einen zweiten Punkt sollen $E,U$ dieselbe Bedeutung haben wie $e,u$ für den ersten. Der Logarithmus des Abstands ist also der Realteil von
\[
\log(U-u)+\log\left(1-\frac{\lambda u^{-1}}{U}\right)
\]
\noindent oder von
\[\begin{aligned}
&\frac uU-\frac12\frac{uu}{UU}-\frac13\frac{u^3}{U^3}\,{.}{.}{.}\\
&-\frac\lambda{uU}-\frac12\frac{\lambda\lambda}{uuUU}-\frac13\frac{\lambda^3}{u^3U^3}\,{.}{.}{.}\text{[**)]},
\end{aligned}\]
\noindent folglich
\begin{equation}
\left\{\begin{aligned}
&=-\cos(E-e)-\tfrac12\cos2(E-e)-\tfrac13\cos3(E-e)-\text{etc.}\\
&\quad-\lambda\cos(E+e)-\tfrac12\lambda\lambda\cos2(E+e)-\tfrac13\lambda^3\cos3(E+e)-\text{etc.}
\end{aligned}\right.\tag*{[9]}
\end{equation}
\par\indent Ist die Masse $2\pi A$ so auf dem Rand der Ellipse verteilt, dass auf jedes Element die Masse
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [**)] Der Kunstgriff bleibt anwendbar, wenn die zwei Punkte in verschiedenen Ellipsen mit gleichen Brennpunkten liegen.\par}
\par\medskip\noindent\hfill$40^{\ast}$
\clearpage\SourceLeaf{323}\ArithmeticHead{316}{L}{ANALYSIS.\quad NACHLASS.}
\begin{equation}
de\left\{\begin{aligned}
&A+A'\cos e+A''\cos2e+A'''\cos3e+\text{etc.}\\
&\quad+B'\sin e+B''\sin2e+B'''\sin3e+
\end{aligned}\right\}\tag*{[10]}
\end{equation}
\noindent entfällt, so ist das Potenzial einer Masse an dem Punkt der Ellipse, auf den sich $E$ bezieht,
{\small\begin{equation}
-\pi\left\{\begin{aligned}
&(1+\lambda)A'\cos E+\tfrac12(1+\lambda\lambda)A''\cos2E+\tfrac13(1+\lambda^3)A'''\cos3E+{.}{.}{.}\\
&+(1-\lambda)B'\sin E+\tfrac12(1-\lambda\lambda)B''\sin2E+\tfrac13(1-\lambda^3)B'''\cos3E
\end{aligned}\right\}\tag*{[11]}
\end{equation}}
\noindent Ist hingegen dieselbe Masse im Zentrum konzentriert, so ist das Potenzial der Realteil von
\[2\pi A\log(U+\lambda U^{-1}),\]
\noindent [also]
\begin{equation}
=2\pi A(\lambda\cos2E-\tfrac12\lambda\lambda\cos4E+\tfrac13\lambda^3\cos6E-{.}{.}{.}).\tag*{[12]}
\end{equation}
\noindent {\small[S. 223]}
\par\indent Damit beide Potenziale gleich groß sind, muss bei der Verteilung auf jedes Element des Randes der Ellipse folgende Masse entfallen:
\begin{equation}
A\,de.\left(1-\frac{4\lambda}{1+\lambda\lambda}\cos2e+\frac{4\lambda\lambda}{1+\lambda^4}\cos4e-\frac{4\lambda^3}{1+\lambda^6}\cos6e\,{.}{.}{.}\right);\tag*{[13]}
\end{equation}
\noindent wird diese Masse $=A\,dp$ gesetzt und $p$ von $e=0$ an gezählt, so ist
\[
p=e-\frac{2\lambda}{1+\lambda\lambda}\sin2e+\frac22.\frac{\lambda\lambda}{1+\lambda^4}\sin4e-\frac23.\frac{\lambda^3}{1+\lambda^6}\sin6e\,{.}{.}{.}
\]
\noindent was mit der Formel auf S. 177 [der Handschrift, siehe Gleichung [7], oben S. 314] übereinstimmt, wenn $ip$ den Imaginärteil von $\log t$ bezeichnet.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{323b}\ArithmeticHead{316}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{6}
\par\indent Ist [log] $t$ die Differenz, die man erhält, wenn man vom vollständigen Potenzial (d. h. einschließlich des Imaginärteils) der im Zentrum konzentrierten Masse das vollständige Potenzial der auf der Ellipse verteilten Masse subtrahiert, wobei beide Potenziale an dem Punkt ausgewertet werden, der durch die komplexe Zahl $u+\frac\lambda u$ gegeben ist, so ergibt sich
\clearpage\SourceLeaf{324}\ArithmeticHead{317}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\begin{equation}
\begin{aligned}
\log t={}&\log u-\frac\lambda{1+\lambda\lambda}(uu-u^{-2})+\frac12\frac{\lambda\lambda}{1+\lambda^4}(u^4-u^{-4})\\
&-\frac13\frac{\lambda^3}{1+\lambda^6}(u^6-u^{-6})\quad\text{u.s.w.,}
\end{aligned}\tag*{[14]}
\end{equation}
\noindent was genau die obige Reihe ist.\quad[Siehe die Gl. [7], oben S. 314].
\par\indent Daraus folgt ferner
\begin{equation}
t=u.\frac{1+\lambda u^{-2}}{1+\lambda uu}.\frac{1+\lambda^3uu}{1+\lambda^3u^{-2}}.\frac{1+\lambda^5u^{-2}}{1+\lambda^5uu}.\text{etc.}\tag*{[15]}
\end{equation}
\par\indent Man kann $t$ auch folgende Form geben, wobei
\[\mu\mu=\lambda\]
\noindent gesetzt ist:
{\small\begin{equation}
\begin{aligned}
t&=\frac{1+\mu^4\left(\dfrac1{\mu\mu uu}+\mu\mu uu\right)+\mu^{16}\left(\dfrac1{\mu^4u^4}+\mu^4u^4\right)+{.}{.}{.}}{\mu\left(\dfrac1{\mu u}+\mu u\right)+\mu^9\left(\dfrac1{\mu^3u^3}+\mu^3u^3\right)+\mu^{25}\left(\dfrac1{\mu^5u^5}+\mu^5u^5\right)+{.}{.}{.}}\\[7pt]
&=u\frac{1+\mu\mu u^{-2}+\mu^6u^2+\mu^{12}u^{-4}+\mu^{20}u^4+{.}{.}{.}}{1+\mu\mu u^2+\mu^6u^{-2}+\mu^{12}u^4+\mu^{20}u^{-4}+{.}{.}{.}}.
\end{aligned}\tag*{[16]}
\end{equation}}
\noindent {\small[S. 224]}
\par\indent Noch eleganter setzt man
\[u=\lambda^\alpha.\]
\noindent Es ist dann
\begin{equation}
t=\frac{\sum\lambda^{\frac18(4n+1+2\alpha)^2}}{\sum\lambda^{\frac18(4n-1+2\alpha)^2}},\tag*{[17]}
\end{equation}
\noindent wobei für $n$ alle ganzen Zahlen einzusetzen sind: die positiven, die negativen und auch $0$.
\par\indent Daraus folgt, wenn
\[t=f(\lambda,u)\]
\noindent gesetzt wird:
\[f(\lambda,\lambda u)f(\lambda,u)=1.\]
\noindent Die allgemeine Gleichung ist
\begin{equation}
\frac{dt}{\surd(aa+bbtt\,\surd(bb-aatt)}=\frac{i\,du}{u}=\frac{dT}{\surd(4\lambda-TT)},\tag*{[18]}
\end{equation}
\noindent wobei $h$ mit $\lambda$ oder $\mu$ durch die Gleichung zusammenhängt
\clearpage\SourceLeaf{325}\ArithmeticHead{318}{L}{ANALYSIS.\quad NACHLASS.}
{\small\begin{equation}
h=\left(\frac{2\mu+2\mu^9+2\mu^{25}+{.}{.}{.}}{1+2\mu^4+2\mu^{16}+{.}{.}{.}}\right)^2=\frac{bb}{aa},\quad\text{\textit{bedarf der Berichtigung}[*)]}\tag*{[19]}
\end{equation}}
\noindent [und] wobei
\begin{equation}
ab=2(\mu^{\frac12}+\mu^{\frac92}+\mu^{\frac{25}2}+{.}{.}{.})^2.\tag*{[20]}
\end{equation}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) Siehe art. [8.], unten S. 319.]\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{325b}\ArithmeticHead{318}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{7}
\par\indent Der Zusammenhang zwischen $t$ und $T$, wenn anstelle von $T$ auf S. 176 [der Handschrift, oben S. 312, vgl. die Gl. [5a], S. 314] $T'$ geschrieben wird,
\begin{equation}
T'=T(1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+{.}{.}{.}),\tag*{[21]}
\end{equation}
\noindent ist enthalten in
\begin{equation}
\begin{aligned}
\log\frac Tt={}&\frac1{2\pi}\int_0^{2\pi}\left(1-\frac{4\lambda}{1+\lambda\lambda}\cos2e+\frac{4\lambda\lambda}{1+\lambda^4}\cos4e-\frac{4\lambda^3}{1+\lambda^6}\cos6e\,{.}{.}{.}\right)\\
&\qquad.\log(u+\lambda u^{-1}-T).\,de.
\end{aligned}\tag*{[22]}
\end{equation}
\par\indent Der von $T$ unabhängige Teil des Integrals ist
{\small\begin{equation}
\left\{\begin{aligned}
&-\frac{2\lambda\lambda}{1+\lambda\lambda}+\frac12.\frac{2\lambda^4}{1+\lambda^4}-\frac13.\frac{2\lambda^6}{1+\lambda^6}+\text{etc.}\\
&=2\log\left\{\frac{1-\lambda\lambda}{1-\lambda^4}.\frac{1-\lambda^6}{1-\lambda^8}.\frac{1-\lambda^{10}}{1-\lambda^{12}}\,{.}{.}{.}\right\}=2\log\left\{\frac1{1+\lambda\lambda+\lambda^6+\lambda^{12}+\lambda^{20}+\lambda^{30}\,{.}{.}{.}}\right\}.
\end{aligned}\right.\tag*{[23]}
\end{equation}}
\noindent {\small[S. 225]}
\par\indent Setzt man
\begin{equation}
t=AT+BT^3+CT^5+{.}{.}{.},\tag*{[24]}
\end{equation}
\noindent wobei nicht zu vergessen ist, dass $A,B,C\,{.}{.}{.}$ und $T$ hier eine andere Bedeutung haben als oben auf S. 176 [der Handschrift, oben S. 312], so ist
{\small\begin{equation}
\left\{\begin{aligned}
A&=(1+\lambda\lambda+\lambda^6+\lambda^{12}+\lambda^{20}+\lambda^{30}\,{.}{.}{.})^2\\
&=1+2\lambda\lambda+\lambda^4+2\lambda^6+2\lambda^8+{.}{.}{.},
\end{aligned}\right\}\quad
\begin{gathered}
\text{\textit{Ist die Reihe }}\ast\ \text{\textit{auf S. 177}}\\
\text{[Gl. [5a], oben S. 314]}
\end{gathered}\tag*{[25]}
\end{equation}}
\noindent wobei der Koeffizient von $\lambda^{2n}$ auf einfache Weise mit der Anzahl der Zerlegungen von $4n+1$ in zwei Quadrate zusammenhängt[**)],
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [**) Die Handschrift hat »abhängt«.]\par}
\clearpage\SourceLeaf{326}\ArithmeticHead{319}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\[\begin{aligned}
B&=-A\left(\frac\lambda{1+\lambda\lambda}+\frac{2\lambda^3}{1+\lambda^4}+\frac{3\lambda^5}{1+\lambda^6}+{.}{.}{.}\right)\\[4pt]
&=-A\left(\frac\lambda{(1-\lambda\lambda)^2}-\frac{\lambda^3}{(1-\lambda^4)^2}+\frac{\lambda^5}{(1-\lambda^6)^2}-{.}{.}{.}\right)\\[4pt]
&=-A\frac{d\log((1+\lambda\lambda)(1+\lambda^4)(1+\lambda^6)\,{.}{.}{.})}{2\,d\lambda}\\[4pt]
&=-A\frac{d\log A}{12\,d\lambda}+\frac{A\,d\log(1-2\lambda\lambda+2\lambda^8-2\lambda^{18}\,{.}{.}{.})}{6\,d\lambda}\\[4pt]
&=-A\{\lambda+\lambda^3+4\lambda^5+\lambda^7+6\lambda^9+4\lambda^{11}+8\lambda^{13}+\lambda^{15}+{.}{.}{.}\},
\end{aligned}\]
\noindent die Koeffizienten von $\lambda^{2n+1}$ sind hier gleich der Summe aller ungeraden Teiler von $2n+2$.
\par\indent Es ist auch
\[\begin{aligned}
B&=-A\left(\frac\lambda{1-\lambda\lambda}+\frac{3\lambda^5}{1-\lambda^6}+\frac{5\lambda^9}{1-\lambda^{10}}+\frac{7\lambda^{13}}{1-\lambda^{14}}\,{.}{.}{.}\right)\\[4pt]
&=+A\frac{d\log(1-\lambda\lambda)(1-\lambda^6)(1-\lambda^{10})\,{.}{.}{.}}{2\,d\lambda},
\end{aligned}\]
\[\frac B{A^3}=\lambda-3\lambda^3+10\lambda^5-29\lambda^7\,{.}{.}{.}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{326b}\ArithmeticHead{319}{R}{{\scriptsize ABBILDUNG DER ELLIPSE AUF DEN KREIS.}}
\NumberedItem{8}
\noindent {\small[S. 226]}
\par\indent Das berichtigte Ergebnis[*)] lautet in einfachster Form, $\mu\mu=\lambda$ [gesetzt,]
\begin{equation}
\left\{\begin{aligned}
1+2\mu^4+2\mu^{16}+2\mu^{36}+{.}{.}{.}&=a\\
2\mu+2\mu^9+2\mu^{25}+{.}{.}{.}&=b
\end{aligned}\right.\tag*{[19a]}
\end{equation}
\begin{equation}
\int\frac{dt}{\surd(aa-bbtt)(bb-aatt)}=\int\frac{dT}{\surd(4\mu\mu-TT)}\ \text{[**)]},\tag*{[18a]}
\end{equation}
\noindent also
\begin{equation}
\left\{\begin{aligned}
&t+\frac16\left(\frac{bb}{aa}+\frac{aa}{bb}\right)t^3+\left(\frac3{40}\frac{b^4}{a^4}+\frac1{20}+\frac3{40}\frac{a^4}{b^4}\right)t^5+{.}{.}{.}\\[4pt]
&\qquad=\frac{ab}{2\mu}\left\{T+\frac1{24\mu\mu}T^3+\frac3{640\mu^4}T^5+{.}{.}{.}\right\},
\end{aligned}\right.\tag*{[26]}
\end{equation}
\noindent also die ersten Glieder:
\begin{equation}
T=\frac{2\mu}{ab}\left\{t+\frac{a^4+b^4-1}{6aabb}t^3+{.}{.}{.}\right\}.\tag*{[27]}
\end{equation}
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) Siehe die Gleichungen [18], [19], [20], oben S. 317, 318.]\par
\indent [**) In der Handschrift fehlt rechts vom Gleichheitszeichen das Integralzeichen.]\par}
\clearpage\SourceLeaf{327}\ArithmeticHead{320}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Auch lässt sich aus dem auf S. 223 [der Handschrift] angegebenen Produktausdruck [Gleichung [15], oben S. 317], wenn man zuerst
\[u=\mu x\]
\noindent schreibt, woraus
\[x+\frac1x=\frac T\mu\]
\noindent folgt, leicht ableiten:
\[t=T\frac{(1-\mu^4)^2+\mu^6TT}{(1-\mu\mu)^2+\mu\mu TT}.\frac{(1-\mu^8)^2+\mu^{14}TT}{(1-\mu^6)^2+\mu^{10}TT}.\text{etc.}\]
\noindent oder
{\small\[\begin{aligned}
t={}&\frac{(1-\mu^4)(1-\mu^8)(1-\mu^{12})\,{.}{.}{.}}{(1-\mu\mu)(1-\mu^6)(1-\mu^{10})\,{.}{.}{.}}.T.\\[6pt]
&\quad\frac{1+\dfrac{\mu^6}{(1-\mu^4)^2}TT}{1+\dfrac{\mu\mu}{(1-\mu\mu)^2}TT}.\frac{1+\dfrac{\mu^{14}}{(1-\mu^8)^2}TT}{1+\dfrac{\mu^{10}}{(1-\mu^6)^2}TT}\,{.}{.}{.},
\end{aligned}\]}
\noindent und daraus der allgemeine Ausdruck für $\log\frac tT$ mithilfe einer nach geraden Potenzen von $T$ aufsteigenden Reihe.
\par\bigskip\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{327b}\ArithmeticHead{320}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\small\bfseries BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.\end{center}
\par\indent Die hier als Hauptüberschrift gewählten Worte gehören in der Handschrift zu der Abhandlung, die den Abschnitt [I.] bildet; wir haben sie mit den Aufzeichnungen zusammengefasst, die in den Abschnitten [II.] und [III.] wiedergegeben sind, weil sich alle drei Texte auf die Theorie der elliptischen Funktionen beziehen.
\begin{center}\bfseries\textls[120]{Erläuterungen zu [I] und [II.], S. 287---311.}\end{center}
\par\indent Der art. [1.] enthält in seinem ersten Teil die Formel für die lineare Transformation der Thetafunktionen; in neuerer Schreibweise gilt nämlich (vgl. oben S. 275)
\[T=\sum_{k=-\infty}^{+\infty}e^{-a(k+\omega)^2}=e^{-a\omega^2}\vartheta_{00}\left(\frac{a\omega}{\pi i}\middle|e^{-a}\right)\]
\noindent und die Formel [1] lautet
\begin{equation}
e^{-a\omega^2}\vartheta_{00}\left(\frac{a\omega}{\pi i}\middle|e^{-a}\right)=\sqrt{\frac\pi a}\,\vartheta_{00}\left(\omega\middle|e^{-\frac{\pi^2}a}\right),\tag*{[1]$'$}
\end{equation}
\noindent also, wenn man $e^{-\frac{\pi^2}a}=q=e^{\tau\pi i}$ setzt (vgl. etwa \textsc{Weber}, \textit{Elliptische Funktionen und algebraische Zahlen}, Braunschweig 1891, S. 78, Gl. (11)),
\clearpage\SourceLeaf{328}\ArithmeticHead{321}{R}{{\scriptsize BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.}}
\begin{equation}
e^{-\frac{\pi i\omega^2}\tau}\vartheta_{00}\left(\frac\omega\tau\middle|e^{-\frac{\pi i}\tau}\right)=\sqrt{-i\tau}\,\vartheta_{00}(\omega\mid e^{\tau\pi i}).\tag*{[1]$''$}
\end{equation}
\noindent $P$ bezeichnet in den Gleichungen des art. [1.], wie auch sonst oft bei \textsc{Gauss} (siehe z. B. \textit{Disquisitiones arithmeticae}, Werke I, S. 413), den Umfang des Kreises mit dem Radius eins. Zu den Formeln selbst vgl. oben S. 223 die Formeln für $p\left(\frac1t,\frac{iu}t\right)$ und für $\sum h^{\alpha n^2+2\beta n+\gamma}$.
\par\indent Die den art. [1.] abschließende Bemerkung über das arithmetisch-geometrische Mittel enthält die auch im art. 16. der \textit{Determinatio attractionis} (1818), Werke III, S. 352 unten, zu findende \textsc{Landen}’sche Transformation. Ihr Auftreten an dieser Stelle zeigt, dass \textsc{Gauss} die Bedeutung der Gleichung [1] als Transformationsformel klar erkannt hat.
\par\indent Die artt. [2.], [3] geben die Umformung der Potenzreihen, deren Exponenten eine arithmetische Folge zweiter Ordnung bilden (Thetanullreihen), in Produkte an; vgl. dazu schon die Scheda Ac, oben S. 201, art. [9.]. Im art. [4.] wendet sich \textsc{Gauss} nach einer Zusammenfassung dieser Umformungsgleichungen den von den \textls[120]{beiden} Variablen $x$ und $y$ abhängigen Reihen und Produkten (Thetafunktionen) zu. Die Gleichung $\#$ ist die schon in der Scheda Ac (siehe oben S. 204) auftretende berühmte Identität zwischen der Reihen- und der Produktdarstellung der Thetafunktion; vgl. auch die Abhandlung \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 446, Gl. 6. in Verbindung mit Gl. 9. auf S. 447 (diese Abhandlung stammt aus dem Handbuch 18, Bd, S. 221---223 und wurde, wie die Übereinstimmung mit der Tagebuchaufzeichnung Nr. 139 zeigt, im Juni 1809 verfasst). In den artt. [5.]---[10.] werden Transformationsformeln für die allgemeine Thetafunktion durch Induktion aufgestellt und dann in den artt. [11.], [12.] mithilfe des jetzt sogenannten \textsc{Hermite}’schen Transformationsprinzips bewiesen; vgl. oben S. 277. Vgl. zu diesen Formeln auch die bereits erwähnte Abhandlung \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 446, und die \textit{Hundert Theoreme}, ebenda S. 461ff. In der letztgenannten Abhandlung (die wohl aus der Zeit um 1825 stammt) werden für die drei geraden Thetafunktionen »besondere Funktionszeichen eingeführt« (Werke III, S. 465); für $x=q$, $y=e^{2\pi vi}$ gilt
\[P(x,y)=\vartheta_{00}(v\mathord{\raisebox{.75ex}{\rule{.3pt}{.65ex}}}q),\quad Q(x,y)=\vartheta_{01}(v\mid q),\quad R(x,y)=\vartheta_{10}(v\mid q);\]
\noindent zu diesen tritt später (1827, Werke III, S. 472) das Zeichen $S(x,y)$ für die ungerade Thetafunktion. Wir fügen noch für einige der wichtigsten Formeln Verweise auf die entsprechenden Stellen in den oben genannten späteren Abhandlungen hinzu.
\par\medskip
{\small\setlength{\tabcolsep}{2pt}\GaussNewcommand{\arraystretch}{1.0}
\noindent\begin{tabular}{@{}lclcccp{6.4cm}@{}}
Im art. [3.],&zu&[2]&vgl.&Werke&III,&S. 447, Gl. 14. (auch Werke II, S. 20),\\
art. [4.],&»&[3]&»&»&»,&S. 447, Gl. 10.,\\
&»&[4]&»&»&»,&S. 447, Gl. 11.,\\
&»&[5]&»&»&»,&S. 446, Gl. 5.,\\
art. [7.],&»&[6]&»&»&»,&S. 449, Gl. 24.,\\
art. [8.],&»&[7]&»&»&»,&S. 450, Gl. 36.,\\
&»&[8]&»&»&»,&S. 451, Gl. 41.,\\
art. [9.],&»&1.&»&»&»,&S. 450, Gl. 29., für $-x$ statt $x$,\\
&»&2.&»&»&»,&S. 450, Gl. 30.,\quad »\qquad »\\
&»&[9]&»&»&»,&S. 449, Gl. 28.,\quad »\qquad »\\
&»&[10]&»&»&»,&S. 449, Gl. 25. und 27.
\end{tabular}\par}
\par\indent Im art. [13.] bezeichnet $\varpi$ die lemniskatische Periode; den dort gefundenen Maximalwert $\frac1{\sqrt[4]{2}}\sqrt{\frac\varpi\pi}$ kann man mit den aus der Scheda Aa stammenden numerischen Werten in Werke III, S. 418 art. [8.], vergleichen. In der Fußnote oben S. 302 gilt $M=\log_{10}e$.
\par\medskip\noindent{\small X~1.\hfill41}\par
\clearpage\SourceLeaf{329}\ArithmeticHead{322}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Im art. [14.] wird bei den Transformationsformeln mit fünften Einheitswurzeln wieder das sogenannte \textsc{Hermite}’sche Prinzip angewandt; man wird diese Rechnungen als Vorbereitungen für die Fünfteilung ansehen müssen, die erst in der Abhandlung \textit{Zur Theorie der neuen Transscendenten}, Werke III, S. 456---459, vollständig ausgeführt wird. Die Formel in der Fußnote am Schluss von art. [14.] hat \textsc{Gauss} mit Bleistift an den Rand geschrieben; sie stimmt mit der in Werke III, S. 475, angegebenen (vom 29. August 1827 und aus demselben Handbuch 16, Bb, S. 140 stammenden) Formel für $5PP-pp$ überein.
\par\indent Siebenteilung und Dreiteilung werden in den artt. [15.], [16.] ausgeführt.
\par\indent Im Handbuch 16, Bb, folgen auf S. 51---53 nun noch Betrachtungen, die bereits in Werke III, S. 442ff., art. [8.], [9.], ohne wesentliche Auslassungen abgedruckt sind und darum hier nicht noch einmal wiedergegeben werden; dagegen mussten des Zusammenhangs wegen die art. [1.]---[7.] der in Werke III, S. 436, beginnenden Abhandlung, die nur einen Auszug aus dem Text des Handbuchs 16, Bb darstellen, hier mit dem ungekürzten Text erneut abgedruckt werden*).
\par\indent Die Abfassungszeit dieses Abschnitts [I.] lässt sich, wie \textsc{Schering} (Werke III, S. 494, Absatz 3) andeutet, anhand einer Mitteilung von \textsc{Gauss} an \textsc{Schumacher} auf das Jahr 1808 festlegen. Zu dieser Mitteilung kam es folgendermaßen. Als \textsc{Jacobis} erster Brief an \textsc{Schumacher} (vom 13. Juni 1827, siehe \textsc{Jacobis} Werke I, S. 31) in Altona ankam, war \textsc{Gauss} gerade bei \textsc{Schumacher} zu Besuch (vgl. \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 2, Berlin 1909, S. 484, Fußnote). Während \textsc{Gauss}’ Anwesenheit und mit seiner »Zustimmung« schrieb \textsc{Schumacher} in seinem Antwortschreiben an \textsc{Jacobi}: »\textsc{Gauss} hat schon im Jahr 1808 die 3\,Teilung, 5\,Teilung und 7\,Teilung entwickelt und dabei die neuen darauf bezogenen Modulskalen gefunden« (siehe den \textit{Briefwechsel zwischen Gauss und Schumacher} II, S. 175; vgl. auch den ersten Brief \textsc{Jacobis} an \textsc{Legendre} vom 5. August 1827, \textsc{Jacobis} Werke I, S. 394, ferner \textsc{Legendre} ebenda S. 398, \textsc{Jacobi} ebenda S. 416, \textsc{Legendre} ebenda S. 418, 428). Nun finden wir in den art. [14.], [15.], [16.] unserer Abhandlung Untersuchungen zur Fünfteilung, Siebenteilung und Dreiteilung. Außerdem hat \textsc{Gauss} am 6. August 1827, also bald nachdem er um den 18 Juli von der Reise heimgekehrt war, auf S. 132 desselben Handbuchs 16, Bb, mit Aufzeichnungen begonnen, die an die hier behandelten Untersuchungen anknüpfen, dann allerdings sehr weit darüber hinausgehen. Diese Aufzeichnungen, die bis S. 145 des Handbuchs reichen, sind in Werke III, S. 470---480, abgedruckt. Die Angaben von \textsc{Gauss}, die \textsc{Schumacher} an \textsc{Jacobi} weitergegeben hat, beziehen sich also sicher auf unsere Abhandlung [I.]. Weiter kann man annehmen, dass der äußere Anstoß, der \textsc{Gauss} im Jahr 1808 dazu brachte, die Arbeiten zur Theorie der elliptischen Funktionen wieder aufzunehmen, durch den Brief \textsc{Schumachers} vom 2. April 1808 (siehe oben S. 242, [4.]) gegeben wurde. Vgl. den Abschnitt VI. des Aufsatzes »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«.
\par\indent Auf den Seiten 63, 72, 73 des Handbuchs 16, Bb, sind Formeln zu lemniskatischen Funktionen aufgezeichnet, die in Werke III auf S. 405, 406 zwischen älteren Aufzeichnungen und von S. 409 Zeile 5 v. u. bis S. 412 zwischen späteren Aufzeichnungen wiedergegeben sind. Sie stehen, wie die Stelle in Werke III, S. 412, zeigt, mit zahlentheoretischen Untersuchungen in Verbindung.
\par\indent Den Seiten 111---112 desselben Handbuchs ist der Abschnitt [II.] entnommen, auf den wir schon
\par\Needspace{12\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Eine von \textsc{Hattendorff} angefertigte \textls[120]{vollständige} Abschrift der Abhandlung [I.] \linebreak mit vielen dazugehörigen Rechnungen und noch einigen anderen Aufzeichnungen zum \textsc{Gauss}’schen Nachlass wurde nach \textsc{Hattendorffs} Tod (1882) für das \textsc{Gauss}-Archiv erworben. Wir haben diese Abschrift beim Abdruck verglichen und konnten ihr einige Verbesserungen der Handschrift entnehmen. Vgl. K. \textsc{Hattendorff}, \textit{Die elliptischen Functionen in dem Nachlasse von Gauss}, Hannover, 1869. Eine Herleitung der in Werke III, S. 436---415, abgedruckten Formeln der hier behandelten \textsc{Gauss}’schen Abhandlung gibt P. \textsc{Pepin} auf S. 94ff. seiner oben S. 282 genannten Schrift.\par}
\clearpage\SourceLeaf{330a}\ArithmeticHead{323}{R}{{\scriptsize BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.}}
\noindent oben auf S. 279 hingewiesen haben*). Dieselbe Rechnung findet sich in etwas gedrängter Darstellung in den erwähnten, am 6. August 1827 begonnenen Aufzeichnungen desselben Handbuchs, abgedruckt in Werke III, S. 473, art. [5.]. Unser Abschnitt [II.] folgt im Handbuch auf Betrachtungen zur Flächentheorie, die in Werke VIII, S. 405---407, abgedruckt sind und die, wie P. \textsc{Stäckel} a. a. O., S. 407, bemerkt, 1825 geschrieben worden sein dürften; auf dieses Jahr wäre also auch der Abschnitt [II.] zu datieren. Dass \textsc{Gauss} diese Verifikationsrechnung aber schon 1800---1801 ausgeführt hat, zeigt nicht nur die Tagebuchnotiz Nr. 108 (vgl. die Erläuterungen zu dieser Notiz im unten folgenden Abdruck des \textit{Tagebuchs}), sondern auch der Umstand, dass der hier angewandte Satz
\[ab'-ba'=\tfrac12ab(a^4-b^4),\]
\noindent von dem \textsc{Gauss} (oben S. 310) sagt, dass der Beweis dafür tiefer liegt, mit dem \textit{Lehrsatz} der Scheda Af (1801), oben S. 212, identisch ist**).
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Ein Auszug ist in Werke III, S. 401, 402, abgedruckt.
\par\indent **) Auf S. 53 des Handbuchs 16, Bb, steht dieser Satz bei der in Werke III, S. 445, abgedruckten Rechnung zu den Differentialgleichungen für die Reihen $p,q$ in der Form
\[p^4-q^4=-4\frac{x\,dq}{q\,dx}+\frac{4x\,dp}{p\,dx}\]
\noindent mit einem Fragezeichen. Diese Formel fehlt im Abdruck in Werke III, S. 445.\par}
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{330b}\ArithmeticHead{323}{R}{{\scriptsize BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.}}
\begin{center}\bfseries\textls[120]{Erläuterungen zu [III.], S. 311---320.}\end{center}
\par\indent Diese Abhandlung besteht aus zwei zu verschiedenen Zeiten entstandenen Teilen. \textls[120]{Der erste}, der die artt. [1.]---[4.] und noch einige beim Abdruck weggelassene Formeln enthält, steht auf den S. 172---177 des Handbuchs 19, Be; er stammt wohl aus dem Jahr 1834, da auf S. 184 des Handbuchs (gedruckt in Werke V, S. 609, art. [7.]) das Datum »1835, Januar 23« steht. Im art. [1.] wird die Aufgabe angesprochen, für eine geschlossene Kurve $L$, deren Punkte die Koordinaten $x,y$ haben, $x+yi$ als Funktion von $\cos\varphi+i\sin\varphi$ darzustellen, d. h. diese Kurve auf den Kreis mit dem Radius eins abzubilden. In den artt. [3.], [4.] versucht \textsc{Gauss} für den Fall, dass $L$ eine Ellipse ist, diese Aufgabe dadurch zu lösen, dass er für $T=x+yi$ die Reihe [1] mit reellen Koeffizienten ansetzt und die Koeffizienten so bestimmt, dass die Reihe [1] und ihr konjugierter Wert [2] die Gleichung [3], die nichts anderes ist als
\[\frac{x^2}{a^2}+\frac{y^2}{b^2}=1,\]
\noindent beim Einsetzen erfüllen, und zwar für $t=\cos\varphi+i\sin\varphi$. Nach der Einführung von $\lambda$ anstelle von $k$ durch die Gleichung [4] ergibt sich die Entwicklung [5], aus der dann mithilfe der Gleichung [5a] der Zusammenhang zwischen $t$ und der durch [6] definierten Größe $u$ hergeleitet wird. Wie \textsc{Gauss} dazu gelangt ist, den Faktor***) von $u+\lambda u^{-1}$ auf der rechten Seite der Gleichung [5a] gerade so zu wählen, geht aus der Aufzeichnung nicht hervor; wahrscheinlich hat ihn eine numerische Induktion dabei geleitet. Den Zusammenhang dieser Reihe sowie der Reihe [7] mit der Theorie der elliptischen Funktionen erkennt \textsc{Gauss} erst etwa fünf Jahre später (siehe die Bemerkung am Schluss des art. [4.]). Zu der durch die Gleichung [5a] gegebenen Darstellung von $x+yi$ für den Fall, dass $x,y$ die Koordinaten eines Ellipsenpunkts sind, vergleiche man den art. [2.] und die in Werke VIII, S. 341 abgedruckte --- wohl aus späterer Zeit stammende --- Aufzeichnung. Mit dieser Form der Darstellung einer Ellipse beginnt auch der \textls[120]{zweite Teil} unserer Abhandlung im art. [5.].
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent ***) \textsc{Gauss} hat später ein $\ast$ hinzugefügt, um diese Reihe anführen zu können; siehe den art. [7.] S. 318.\par}
\par\medskip\hfill41\textsuperscript{*}\par
\clearpage\SourceLeaf{331}\ArithmeticHead{324}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Dieser zweite Teil ist auf S. 222---226 desselben Handbuchs 19, Be aufgezeichnet; der Zeitpunkt seiner Abfassung ist in dem Hinweis am Schluss des art. [4] genau angegeben. Für eine Ellipse, deren Halbachsen mit $1+\lambda$ und $1-\lambda$ angesetzt werden, wird gefragt, mit welcher Dichte die Masse $2\pi A$ auf dem Rand verteilt werden muss, damit ihr \textls[120]{Potenzial}*) in den Punkten der Ellipse mit dem Potenzial der im Ellipsenmittelpunkt konzentrierten Masse übereinstimmt. Die Differenz dieser beiden Potenziale ist also nach heutiger Ausdrucksweise nichts anderes als die \textsc{Green}-Funktion des Ellipsengebiets mit dem Mittelpunkt als Pol, multipliziert mit $2\pi A$. Im art. [6.] bildet \textsc{Gauss} die Differenz der \textls[120]{komplexen Potenziale}, d. h. er ergänzt gedanklich jedes der beiden Potenziale \linebreak durch Hinzufügen der sogenannten harmonisch konjugierten Funktion zu einer holomorphen Funktion der komplexen Variablen $x+yi$ und subtrahiert diese beiden Funktionen voneinander; setzt man diese Differenz gleich $\log t$, so liefert $t$ offenbar die konforme Abbildung der Ellipse auf den Einheitskreis, d. h. das so definierte $t$ stimmt mit der in den artt. [3.] und [4.] ebenso bezeichneten Größe überein. Insbesondere ist die Reihe [14] mit [7] identisch, womit für die letztgenannte Reihe das »Gesetz gefunden« ist. Der Übergang von den Logarithmen zu den Zahlen führt zur Produktdarstellung [15] von $t$, die unmittelbar in die übliche Notation der Theorie der elliptischen Funktionen übertragen werden kann. Setzt man nämlich wie oben auf S. 321
\[\lambda^2=\mu^4=x=q,\quad\lambda u^2=\mu^2u^2=y=e^{2\pi iv},\]
\noindent so ist
\[t=\frac{P(x,y)}{Q(x,y)}=\frac{\vartheta_{00}(v\mid q)}{\vartheta_{10}(v\mid q)}\]
\noindent und der Übergang von [15] zu [16] erfolgt durch Anwendung der oft genannten Identität zwischen den Produkt- und Reihendarstellungen der Thetafunktionen; siehe z. B. die Gleichung $\#$ auf S. 293.
\par\indent In der Gleichung [18] beziehungsweise in ihrer berichtigten Form [18a], S. 319, und ebenso in [21] hat $T$ die Bedeutung
\[T=u+\lambda u^{-1},\]
\noindent während die in den artt. [3.] und [4.] mit $T$ bezeichnete Größe in [21] mit $T'$ bezeichnet wird. In [22] ist $T$ wieder als $U+\lambda U^{-1}$ zu verstehen, wobei also (vgl. art. [5.], S. 315)
\[U=\cos E+i\sin E\]
\noindent auf einen anderen Ellipsenpunkt bezogen ist als $u$. Aus [22] ergibt sich für den Kehrwert des in Gl. [24] mit $A$ bezeichneten Faktors zunächst die in [23] unter dem Logarithmuszeichen auftretende Produktdarstellung, die sich mithilfe der schon in der Scheda Ac (siehe oben S. 201, art. [9.], Gl. 3), wo $z=\lambda^2$ zu setzen ist) angegebenen Umformung in den Kehrwert von
\[(1+\lambda^2+\lambda^6+\lambda^{12}+{.}{.}{.})^2\]
\noindent überführen lässt. Damit ist nun auch für die in der Gl. [5a], oben S. 314, auftretende Reihe $\ast$ das »Gesetz gefunden«. Im art. [8.] gilt in der sonst üblichen Notation
\[\begin{aligned}
a&=p(\mu^4)=p(\lambda^2)=\vartheta_{00}(0\mid\lambda^2),\\
b&=r(\mu^4)=r(\lambda^2)=\vartheta_{10}(0\mid\lambda^2),
\end{aligned}\]
\noindent und nun folgt aus der bekannten Formel
\[2\vartheta_{00}(0\mid q^2)\vartheta_{10}(0\mid q^2)=\vartheta_{10}^2(0\mid q)\]
\noindent die im art. [6.], Gl. [20], angegebene Formel
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent **) Wir weisen besonders darauf hin, dass \textsc{Gauss} im Text die Bezeichnung \textls[120]{Potenzial} benutzt, und zwar in einer Weise, die darauf schließen lässt, dass ihm dieser Fachausdruck damals (1839) völlig geläufig war. Im älteren Teil der Abhandlung, artt. [1.]---[4.], findet er sich nicht.\par}
\clearpage\SourceLeaf{332}\ArithmeticHead{325}{R}{{\scriptsize BEMERKUNGEN ZUR THEORIE DER TRANSZENDENTEN FUNKTIONEN.}}
\[ab=\tfrac12(r(\lambda))^2=\tfrac12\vartheta_{10}^2(0\mathord{\raisebox{-.3ex}{\rule{.3pt}{.6ex}}}\lambda).\]
\noindent Ferner folgt aus [18a], wenn man
\[\tau^2=\frac{a^2}{b^2}t^2,\quad k=\frac{b^2}{a^2}=\frac{\vartheta_{10}^2(0\ \lambda^2)}{\vartheta_{00}^2(0\mid\lambda^2)}\]
\noindent setzt,
\[\frac1{a^2}\int_0^\tau\frac{d\tau}{\sqrt{(1-\tau^2)(1-k^2\tau^2)}}=\int_0^T\frac{dT}{\sqrt{4\mu^2-T^2}}=\arcsin\frac T{2\mu}=i\log u,\]
\noindent also in der Notation von \textsc{Jacobi}
\[t=\sqrt{k}\,\sin\operatorname{am}\left(\frac{2K}\pi\arcsin\frac T{2\mu}\right)=\sqrt{k}\,\sin\operatorname{am}\left(\frac{2K}\pi i\log u\right),\]
\noindent wobei
\[a^2=\vartheta_{00}^2(0\mid\lambda^2)=\frac{2K}\pi=\frac2\pi\int_0^1\frac{d\tau}{\sqrt{1-\tau^2)(1-k^2\tau^2)}},\quad\lambda=\mu^2\]
\noindent gilt. Diese Formel stimmt mit derjenigen Lösung der hier behandelten Aufgabe überein, die H. A. \textsc{Schwarz} in der Abhandlung \textit{Notizia sulla rappresentazione conforme di un’ area ellittica sopra un’ area circolare}, Annali di Matematica pura ed applicata, 2. Serie, \textbf{3} (1870), S. 166, Gesammelte math. Abhandlungen II. 1890, S. 102, gegeben hat.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\bigskip\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\clearpage\NoSourceHead\SourceLeaf{333}
\pdfbookmark[0]{Zur Theorie der unendlichen Reihe F}{de-x1-reihe-F}\hypertarget{de-x1-reihe-F}{}\zlabel{de-x1-reihe-F}
\begin{center}\large\bfseries [ZUR THEORIE DER UNENDLICHEN REIHE $F(\alpha,\beta,\gamma,x)$.]\end{center}
\SourceGroup{I}
\begin{center}\large\bfseries [ENTWICKLUNGEN IN KETTENBRÜCHE.]\end{center}
\HistoricCitation{[Aus Handbuch 18, Bd, Mathematische Brouillons, October 1805.]}
\NumberedItem{1}
\noindent{\small[S. 52]}\par
\par\indent Es sei $\sin\tfrac14\varphi=x$, so ist
\[\begin{aligned}
\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}
&=1+\frac65xx+\frac{6{.}8}{5{.}7}x^4+\frac{6{.}8{.}10}{5{.}7{.}9}x^6+\textit{etc.}\\[1em]
&=\cfrac{1}{1-\cfrac{\frac{3{.}6}{3{.}5}xx}{1+\cfrac{\frac2{5{.}7}xx}{1-\cfrac{\frac{5{.}8}{7{.}9}xx}{1-\cfrac{\frac{4{.}1}{9{.}11}xx}{1-\cfrac{\frac{7{.}10}{11{.}13}xx}{1-\frac{6{.}3}{13{.}15}xx\quad\text{etc.}}}}}}}
\end{aligned}\]
\noindent{\small[S. 54]}\par
\[\begin{aligned}
P&=1+\frac65xx+\frac65{.}\frac87x^4+\frac65{.}\frac87{.}\frac{10}9x^6+{.}{.}{.}\left[=\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}\right]\\[1em]
\alpha&=\frac65xx\\[1em]
Q&=1+\frac87xx+\frac87{.}\frac{10}9x^4+\frac87{.}\frac{10}9{.}\frac{12}{11}x^6+{.}{.}{.}\\[1em]
\beta&=-\frac2{35}xx
\end{aligned}\]
\clearpage\SourceLeaf{334}\ArithmeticHead{327}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad I.}}
\[\begin{aligned}
R&=1+\frac{2{.}8}9xx+\frac{3{.}8{.}10}{9{.}11}x^4+\frac{4{.}8{.}10{.}12}{9{.}11{.}13}x^6+{.}{.}{.}\\[1em]
\gamma&=\frac{5{.}8}{7{.}9}xx\\[1em]
S&=1+\frac{2{.}10}{11}xx+\frac{3{.}10{.}12}{11{.}13}x^4+\frac{4{.}10{.}12{.}14}{11{.}13{.}15}x^6+{.}{.}{.}\\[1em]
\delta&=\frac4{99}xx\\[1em]
T&=1+\frac{3{.}10}{13}xx+\frac{5{.}10{.}12}{13{.}15}x^4+\frac{10{.}10{.}12{.}14}{13{.}15{.}17}x^6+{.}{.}{.}\\[1em]
\varepsilon&=\frac{7{.}10}{11{.}13}xx\\[1em]
U&=1+\frac{3{.}12}{15}xx+\frac{6{.}12{.}14}{15{.}17}x^4+\frac{10{.}12{.}14{.}16}{15{.}17{.}19}x^6+{.}{.}{.}
\end{aligned}\]
\[\begin{gathered}
1=P-\alpha Q\\
P=Q-\beta R\\
Q=R-\gamma S\\
R=S-\delta T\\
S=T-\varepsilon U\\
\text{etc.}
\end{gathered}\]
\[P=\cfrac1{1-\alpha\frac QP}
=\cfrac1{1-\cfrac\alpha{1-\frac{\beta R}Q}}
=\cfrac1{1-\cfrac\alpha{1-\cfrac\beta{1-\frac{\gamma S}R}}}\quad\text{etc.}\]
\par\medskip\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\noindent{\small[S. 55---57]}\par
\par\indent Wenn man $\sin\tfrac12\varphi=s$ setzt, so wird
\[\begin{aligned}
\frac{\varphi-\sin\varphi}{\frac43\sin\frac12\varphi^3}
&=\cos\frac12\varphi\times\left\{1+\frac45ss+\frac{4{.}6}{5{.}7}s^4+\frac{4{.}6{.}8}{5{.}7{.}9}s^6{.}{.}{.}\right\}\\[.6em]
&=1+\frac{1{.}3}{2{.}5}ss+\frac{1{.}3}{2{.}4}\frac37s^4+\frac{1{.}3{.}5}{2{.}4{.}6}\frac39s^6{.}{.}{.}\text{[*)].}
\end{aligned}\]
\par\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In der Handschrift lautet das letzte Glied $\dfrac{1{.}3{.}5}{2{.}4{.}6}{.}\dfrac59s^4$.]\par}
\clearpage\SourceLeaf{335a}\ArithmeticHead{328}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\[\begin{aligned}
&\frac{1+\frac31{.}\frac{12}{15}xx+\frac{3{.}4}{1{.}2}{.}\frac{12{.}14}{15{.}17}x^4{.}{.}{.}}{1+2\frac{12}{13}xx+3\frac{12{.}14}{13{.}15}x^4{.}{.}{.}}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{13{.}15}xx}{1-\cfrac{\frac{3{.}6}{15{.}17}xx}{1-\cfrac{\frac{11{.}14}{17{.}19}xx}{1-\frac{4{.}10}{19{.}21}xx\quad\text{etc.}}}}}
\end{aligned}\]
\[\begin{aligned}
&\frac{1+2\frac{12}{13}xx+3\frac{12{.}14}{13\ 15}x^4+{.}\quad{.}}{1+\frac{12}{11}xx+\frac{12{.}14}{11{.}13}x^4+{.}{.}{.}}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{11{.}13}xx}{1-\cfrac{\frac{2{.}2}{13{.}15}xx}{1-\text{etc.}}}}
\end{aligned}\]
\[\begin{aligned}
&1+\frac{12}{11}xx+\frac{12{.}14}{11{.}13}x^4{.}\quad{.}\\[.8em]
&\quad=\cfrac1{1-\cfrac{\frac{9{.}12}{9{.}11}xx}{1+\cfrac{\frac2{11{.}13}xx}{1-{.}{.}{.}}}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{335b}\ArithmeticHead{328}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{3}
\noindent{\small[S. 59]}\par
\[\begin{aligned}
{}[P=]&1-\frac12[s^2]-\frac12{.}\frac14[s^4]-\frac{1{.}1{.}3}{2{.}4\ 6}[s^6]\\[.6em]
&\quad-\frac{1{.}1{.}3{.}5}{2\ 4{.}6{.}8}\bigl[s^8+{.}{.}{.}=\surd(1-s^2)\bigr]
\end{aligned}\]
\[{}[\alpha=]\frac{1{.}2}{1{.}3}[s^2]\]
\[\begin{aligned}
{}[Q=]&1+\frac12{.}\frac13[s^2]+\frac{1{.}3}{2{.}4}{.}\frac15[s^4]+\frac{1{.}2\ 5}{2{.}4{.}6}{.}\frac17[s^6]\\[.6em]
&\quad+\frac{1{.}3\ 5{.}7}{2{.}4{.}6{.}8}\frac19\left[s^8+{.}{.}{.}=\frac{\arcsin s}{s}\right]
\end{aligned}\]
\[{}[\beta=]\frac{1{.}2}{3{.}5}[s^2]\]
\[\begin{aligned}
{}[R=]&1+\frac12{.}\frac35[s^2]+\frac{1{.}3}{2{.}4}{.}\frac37[s^4]+\frac{1{.}3{.}5}{2{.}4{.}6}{.}\frac39[s^6]\\[.6em]
&\quad+\frac{1{.}3{.}5{.}7}{2{.}4{.}6{.}8}{.}\frac3{11}\left[s^8+{.}{.}{.}=\frac32\frac{\arcsin s-s\surd(1-s^2)}{s^3}\right]
\end{aligned}\]
\[{}[\gamma=]\frac{3{.}4}{5{.}7}[s^2]\]
\[\begin{aligned}
{}[S=]&1+\frac32{.}\frac37[s^2]+\frac{3{.}5}{2{.}4}{.}\frac{3{.}5}{7{.}9}[s^4]+\frac{3\ 5{.}7}{2{.}4\ 6}{.}\frac{3{.}5}{9{.}11}[s^6]\\[.6em]
&\quad+\frac{3{.}5{.}7{.}9}{2{.}4{.}6\ 8}{.}\frac{3{.}5}{11{.}13}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\[{}[\delta=]\frac{3{.}4}{7{.}9}[s^2]\]
\clearpage\SourceLeaf{336}\ArithmeticHead{329}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad I.}}
\[\begin{aligned}
{}[T=]&1+\frac32{.}\frac59[s^2]+\frac{3{.}5}{2{.}4}{.}\frac{5{.}7}{9{.}11}[s^4]+\frac{3{.}5{.}7}{2\ 4{.}6}{.}\frac{5{.}7}{11{.}13}[s^6]\\[.6em]
&\quad+\frac{3{.}5{.}7{.}9}{2{.}4{.}6{.}8}{.}\frac{5{.}7}{13{.}15}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\[{}[\varepsilon=]\frac{5{.}6}{9{.}11}[s^2]\]
\[\begin{aligned}
{}[U=]&1+\frac52{.}\frac5{11}[s^2]+\frac{5{.}7}{2{.}4}\frac{5{.}7}{11{.}13}[s^4]+\frac{5{.}7\ 9}{2{.}4{.}6}{.}\frac{5{.}7{.}9}{11{.}13{.}15}[s^6]\\[.6em]
&\quad+\frac{5{.}7{.}9{.}11}{2{.}4{.}6{.}8}{.}\frac{5{.}7{.}9}{13{.}15{.}17}\bigl[s^8+{.}{.}{.}\bigr]
\end{aligned}\]
\begin{center}u.s.w.\end{center}
\noindent Also
\[\frac\varphi{\cos\varphi}=\cfrac{s}{1-\cfrac{\frac23ss}{1-\cfrac{\frac2{15}ss}{1-\cfrac{\frac{12}{35}ss}{1-\cfrac{\frac{12}{63}ss}{1-\cfrac{\frac{30}{99}ss}{1-\text{etc.}}}}}}}\]
\clearpage\NumberedItem{4}
\noindent{\small[S. 60]}\par
\begin{center}\textls[120]{Theorem.}\end{center}
{\small
\[\begin{aligned}
&\frac{1+\frac{a{.}b}{1\ c}x+\frac{a\ a+1}{1{.}2}{.}\frac{b{.}b+1}{c{.}c+1}xx\ \text{etc.}}{1+\frac{c-a{.}c-b}{1{.}c}x+\frac{c-a\ c+1-a}{1\ 2}{.}\frac{c-b\ c+1-b}{c\ c+1}xx\ \text{etc}}\\[.6em]
&\quad=(1-x)^{-a-b+c}.
\end{aligned}\]
}
\par\medskip\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\noindent{\small[S. 122]}\par
\begin{center}\textls[120]{Umformung.}\end{center}
\[\begin{aligned}
&\cfrac1{1-\cfrac{\frac{\alpha{.}\beta}{\gamma{.}\gamma+1}x}{1-\cfrac{\frac{\gamma+1-\alpha{.}\gamma+1-\beta}{\gamma+1{.}\gamma+2}x}{1-\cfrac{\frac{\alpha+1{.}\beta+1}{\gamma+2{.}\gamma+3}x}{1-{.}\quad{.}}}}}\\[1em]
&\quad=\frac{\gamma(\gamma-\alpha-\beta)}{\gamma-\alpha{.}\gamma-\beta}
+\cfrac{\frac{\alpha\beta}{\gamma-\alpha{.}\gamma-\beta}}{1-\cfrac{\frac{\gamma-\alpha\ \gamma-\beta}{\gamma{.}\gamma+1}x}{1-\cfrac{\frac{\alpha+1\ \beta+1}{\gamma+1{.}\gamma+2}x}{1-{.}{.}}}}
\end{aligned}\]
\par\medskip\noindent{\small X1.}\hfill42\par
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{337}\ArithmeticHead{330}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}\bfseries BEMERKUNGEN.\end{center}
\par\indent Die hier zusammengestellten Aufzeichnungen stehen verstreut zwischen astronomischen Rechnungen und Entwicklungen, mit denen aber nicht immer ein unmittelbarer Zusammenhang erkennbar ist. --- Die Funktion, von der der art. [1.] handelt, stimmt, vom Faktor $\frac43$ abgesehen, mit der im art. 90 der \textit{Theoria motus} (1809) mit $X$ bezeichneten Funktion überein; siehe Werke VII (1906), S. 116, wo die hier angegebenen Reihen- und Kettenbruchentwicklungen auftreten; vgl. auch die Abhandlung \textit{circa seriem} (1812), Werke III, S. 137. Das Verfahren, mit dem hier der Kettenbruch aus der Reihe abgeleitet wird, ist das auf \textsc{Lambert}*) zurückgehende Divisionsverfahren, im Wesentlichen also dasselbe wie das im art. 12 der Abhandlung von 1812, Werke III, S. 134, im allgemeinen Fall angewandte. Die am Schluss des art. [1.] gegebene Entwicklung nach Potenzen von $\sin\frac12\varphi$ stimmt mit der Reihe $R$ des art. [3.] überein; wir sehen hier wieder, wie durch das Divisionsverfahren
\[Q-P=\alpha R,\quad R-Q=\beta S,\quad S-R=\gamma T,\quad T-S=\delta U,{.}{.}{.}\]
\noindent der Kettenbruch für $\frac\varphi{\cos\varphi}$ entsteht, wobei man jetzt $s=\sin\varphi$ setzen muss. Dieser Kettenbruch steht auch in der Abhandlung von 1812, Werke III, S. 137, Gleich. [35]. Natürlich sind alle hier auftretenden Reihen besondere Fälle von $F(\alpha,\beta,\gamma,x)$. Das Gleiche gilt für die Reihen des art. [2.]; in der Notation der Abhandlung von 1812, Werke III, S. 134, lautet der erste Kettenbruch des art. [2.]:
\[\begin{aligned}
&G\left(\frac{12}2,2\ \frac{13}2,x^2\right),\\[.6em]
&\text{der zweite: }G\left(\frac{12}2,1,\frac{11}2,x^2\right),\\[.6em]
&\text{der dritte: }F\left(\frac{12}2,1,\frac{11}2,x^2\right);
\end{aligned}\]
\noindent vgl. die im Astronom. Jahrbuch für 1811, Werke VII (1906), S. 301, gegebenen Entwicklungen für $A$, ferner Werke III, S. 209. Anhand von \textsc{Eulers} Abhandlung \textit{Specimen transformationis singularis serierum}, Nova Acta Acad. Petropol. \textbf{12} (1794) 1801, S. 58---70, fand \textsc{Gauss} auch den \textls[120]{allgemeinen Gesichtspunkt}\linebreak für die speziellen Entwicklungen der artt. [1.]---[3.]; aus dieser Abhandlung \textsc{Eulers} (\S\ 10, a. a. O. S. 61, 62) stammt das »Theorem« des art. [4.]. Die darauf folgende »Transformation«, die in der Notation der Abhandlung \textit{circa seriem}
\[\begin{aligned}
G(\alpha,\gamma-\beta,\gamma,x)&=\frac{\gamma(\gamma-\alpha-\beta)}{(\gamma-\alpha)(\gamma-\beta)}\\[.6em]
&\quad+\frac{\alpha\beta}{(\gamma-\alpha)(\gamma-\beta)}G(\gamma-\alpha,\beta,\gamma,x)
\end{aligned}\]
\noindent autet, ergibt sich aus diesem Theorem von \textsc{Euler} unter Hinzunahme der Relation (siehe Werke III, S. 133, Gl. [19])
\begin{equation}
\begin{aligned}
F(\alpha,\beta+1,\gamma+1,x)&=F(\alpha,\beta,\gamma,x)\\[.6em]
&\quad+\frac{\alpha(\gamma-\beta)}{\gamma(\gamma+1)}x\,{.}\,F(\alpha+1,\beta+1,\gamma+2,x),
\end{aligned}\tag*{($\ast$)}
\end{equation}
\noindent aus der die Kettenbruchentwicklung für den Quotienten
\[G(\alpha,\beta,\gamma,x)=\frac{F(\alpha,\beta+1,\gamma+1,x)}{F(\alpha,\beta,\gamma,x)}\]
\par\Needspace{10\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Siehe J. H. \textsc{Lambert}, \textit{Mémoire sur quelques propriétés remarquables des quantités transcendantes circulaires et logarithmiques}, Histoire de l’Académie, Berlin (1761) 1768, Mémoires, S. 265; siehe besonders S. 268. Während \textsc{Lambert} für die von ihm betrachteten besonderen Fälle eine Untersuchung der Konvergenz der Kettenbrüche vornimmt, fehlt eine solche Untersuchung bei \textsc{Gauss}; vgl. dazu die Bemerkung zu der weiter unten folgenden Abhandlung [III.]. Es verdient noch hervorgehoben zu werden, dass \textsc{Gauss} in späterer Zeit auf diese Abhandlung von \textsc{Lambert} ausdrücklich Bezug genommen hat; siehe die Fußnote in Werke X~2, S. 62.\par}
\clearpage\SourceLeaf{338}\ArithmeticHead{331}{R}{{\scriptsize BEMERKUNGEN ZU $F(\alpha,\beta,\gamma,x)$, ABSCHNITT I.}}
\noindent folgt. \textsc{Gauss} hat also zu der Zeit, als er jene »Transformation« ausführte, die Relation ($\ast$) und damit den Schlüssel für die ganze Theorie der Reihe $F(\alpha,\beta,\gamma,x)$ gekannt. Diese Zeit lässt sich mit ziemlicher Genauigkeit bestimmen. Auf S. 43---45 des Handbuchs 18, Bd, beginnt nämlich die Untersuchung zur Identität des Kometen von 1772 mit dem von 1805 damit, dass dort die Beobachtungen des Kometen von 1772 neu reduziert und berechnet werden. Über diese Rechnung berichtet \textsc{Gauss} an \textsc{Olbers} am 3. Januar 1806; siehe \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 279. Andererseits finden sich auf S. 64ff. des Handbuchs Reduktionen von Beobachtungen der Pallas und Juno aus dem Februar 1806. Damit lassen sich die Aufzeichnungen der artt. [1.]---[3.] und das »Theorem« aus [4.] auf den Anfang des Jahres 1806 datieren. Aber auch die »Transformation« stammt aus dem ersten Drittel dieses Jahres, da die auf S. 147 des Handbuchs stehende algebraische Aufzeichnung (abgedruckt oben S. 112, art. [3.]) der Aufzeichnung Nr. 128 des \textit{Tagebuchs} zufolge aus den Monaten April---Mai 1806 herrührt.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\bigskip\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\NoSourceHead\SourceLeaf{339}
\SourceGroup{II}
\begin{center}\large\bfseries [ALLGEMEINES ÜBER DIE REIHE $F(\alpha,\beta,\gamma,x)$.]\end{center}
\HistoricCitation{[Aus Handbuch 18, Bd, Mathematische Brouillons, October 1805.]}
\NumberedItem{1}
\noindent{\small[S. 234]}\par
\par\indent Es sei
\[1+\frac{\alpha{.}\beta}{1{.}n}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}2{.}n{.}n+1}xx+{.}{.}{.}=\{\alpha,\beta,n\}=P\]
\begin{equation}
\{\alpha,\beta,n+1\}=\{\alpha,\beta,n\}-\frac{\alpha\beta x}{n{.}n+1}\{\alpha+1,\beta+1,n+2\},\tag*{1)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n\}=\{\alpha,\beta,n\}+\frac{\alpha x}{n}\{\alpha+1,\beta+1,n+1\},\tag*{2)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n+1\}=\{\alpha,\beta,n\}+\frac{\alpha(n-\beta)x}{n{.}n+1}\{\alpha+1,\beta+1,n+2\}.\tag*{3)}
\end{equation}
\noindent Also
\begin{equation}
(n-\beta)\{\alpha,\beta,n+1\}+\beta\{\alpha,\beta+1,n+1\}=n\{\alpha,\beta,n\},\tag*{4)}
\end{equation}
\begin{equation}
\{\alpha,\beta+1,n\}=\{\alpha+1,\beta,n\}+\frac{(\alpha-\beta)x}{n}\{\alpha+1,\beta+1,n+1\},\tag*{5)}
\end{equation}
\begin{equation}
\beta\{\alpha,\beta+1,n\}=\alpha\{\alpha+1,\beta,n\}-(\alpha-\beta)\{\alpha,\beta,n\}.\quad\text{gut.}\tag*{6)}
\end{equation}
\NumberedItem{2}
\par\indent Wenn in der D[ifferential]g[leichung]
\[\begin{aligned}
&(x-xx)d^2P-(x-xx)\frac{dP\,d^2x}{dx}\\[.6em]
&\quad+\{\gamma-(\alpha+\beta+1)x\}\,dPdx-\alpha\beta Pdx^2\ [=0]
\end{aligned}\]
\noindent statt $[x]$
\clearpage\SourceLeaf{340}\ArithmeticHead{333}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\[x=\frac{t}{t-1}\]
\noindent subst[ituiert] wird, so erhält man[*)
\[\begin{aligned}
&(1-t)(t-t^2)ddP+(1-t)(\gamma+(\alpha+\beta-1-\gamma)t)\,dPdt\\[.4em]
&\quad+\alpha\beta Pdt^2=0.
\end{aligned}\]
\noindent Ferner ergibt sich für]
\[\begin{aligned}
x&=\frac{4t}{(1+t)^2},& dx&=\frac{4(1-t)dt}{(1+t)^3},\\[.7em]
ddx&=[-]\frac{8(2-t)dt^2}{(1+t)^4},& x-xx&=\frac{(1-t)^2[4t]}{(1+t)^4},
\end{aligned}\]
\[\begin{aligned}
&\frac{[4t](1-t)}{(1+t)^4}P''+\frac{[4t](4-2t)}{(1+t)^5}P'\\[.6em]
&\quad+\left\{\gamma-(\alpha+\beta+1)\frac{4t}{(1+t)^2}\right\}P'\frac4{(1+t)^3}
-\alpha\beta P\frac{16(1-t)}{(1+t)^6}\ [=0.]
\end{aligned}\]
\clearpage\NumberedItem{3}
\noindent{\small[S. 235]}\par
\[\frac{1+\frac{A{.}B+\beta}{1{.}C+\gamma}x+\frac{A{.}A+\alpha{.}B+\beta{.}B+2\beta}{1{.}2{.}C+\gamma{.}C+2\gamma}xx{.}{.}{.}}{1+\frac{A{.}B}{1{.}C}x+\frac{A{.}A+\alpha{.}B{.}B+\beta}{1{.}2{.}C{.}C+\gamma}xx{.}{.}{.}}\]
\[\begin{aligned}
&=\left\{\frac A\alpha,\ \frac B\beta,\ \frac C\gamma,\ \frac{\alpha\beta x}\gamma\right\}\ [=]\\[.8em]
&\quad\cfrac1{1-\cfrac{\frac{A{.}\beta C-\gamma B}{C{.}C+\gamma}x}{1-\cfrac{\frac{B+\beta{.}\alpha C+\alpha\gamma-A\gamma}{C+\gamma{.}C+2\gamma}x}{1-\cfrac{\frac{A+\alpha{.}\beta C+\beta\gamma-\gamma B}{C{.}C+\gamma}x}{\text{etc.}}}}}
\end{aligned}\]
\[C=1,\quad\gamma=0\]
\[\begin{aligned}
&\cfrac1{1-\cfrac{A\beta x}{1-\cfrac{(B+\beta)\alpha x}{1-\cfrac{(A+\alpha)\beta x}{1-\cfrac{(B+2\beta)\alpha x}{\begin{array}{@{}l@{}}{.}\\[-.5em]\kern.3em{.}\\[-.5em]\kern.6em{.}\\[-.5em]\kern.9em{.}\end{array}}}}}}\\[.8em]
&\quad=\frac{1+A(B+\beta)x+{.}{.}{.}}{1+ABx+{.}\quad{.}}
\end{aligned}\]
\[\operatorname{tang}[\varphi]=\cfrac\varphi{1-\cfrac{\frac{\varphi\varphi}3}{1-\cfrac{\frac{\varphi\varphi}{15}}{\text{etc.}}}}\]
\par\Needspace{5\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent [*) In der Handschrift ist diese Transformation nicht ganz durchgeführt; das Ergebnis ist deshalb nach Werke III, S. 218 ergänzt.]\par}
\clearpage
\endgroup

\begingroup
\clearpage\SourceLeaf{341}\ArithmeticHead{334}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{4}
\noindent{\small[S. 244]}\par
\[\begin{aligned}
\Pi\,0{,}2&=x\\
\Pi\,0{,}4&=y\\
\Pi\,0{,}6&=0{,}24\pi:y\sin72^0\\
\Pi\,0{,}8&=0{,}16\pi:x\sin36^0\\
\Pi\,9&=10{.}189{.}192\\
\Pi\,9{,}2&=x{.}1066{.}1023{.}966{.}768:10^9\\
\Pi\,9{,}4&=y{.}192^3{.}329{.}561{.}777\\
\Pi\,9{,}6&=\pi{.}96^4{.}462{.}988{.}989:y\sin72^0\\
\Pi\,9{,}8&=\pi{.}672^3{.}528{.}493{.}494:x\sin36^0\\
\Pi\,10{,}0&=100{.}189{.}192.
\end{aligned}\]
\par\indent [Die Logarithmen werden auf 12 Dezimalstellen berechnet, unter Verwendung der Werte:]
\[\begin{aligned}
[\log_{10}]\,x\;&{.}\;{.}\;{.}\;9{,}962922504818,\\
{}[\log_{10}]\,y\;&{.}\;{.}\;{.}\;9{,}948052773504,
\end{aligned}\]
\noindent [die aber (vgl. Werke III, S. 161) von der 9. Ziffer an unrichtig sind.]
\par\indent Wir erhalten nun
\[\begin{aligned}
F(-\tfrac15,-\tfrac15,10,1)&=1{,}0041288636
=\frac{\Pi9{.}\Pi9{,}4}{\Pi9{,}2{.}\Pi9{,}2}\\[.8em]
F(-\tfrac15,-\tfrac15,10\tfrac15,1)&=1{,}0040454154
=\frac{\Pi9{,}2{.}\Pi9{,}6}{\Pi9{,}4{.}\Pi9{,}4}\\[.8em]
F(\tfrac15,\tfrac15,11,1)&=1{,}0038882487
=\left[\frac{\Pi10{.}\Pi9{,}6}{\Pi9{,}8{.}\Pi9{,}8}\right].
\end{aligned}\]
\begin{center}\rule{.22\linewidth}{.4pt}\end{center}
\[\begin{aligned}
\Lambda z&=\log1+\log2+\log3+{.}{.}{.}+\log k+z\log k\\
&\quad-\log(z+1)-\log(z+2)-{.}{.}{.}-\log(z+k)\\[.8em]
\Lambda'z&=-\frac1{z+1}-\frac1{z+2}-\frac1{z+3}-{.}{.}{.}-\frac1{z+k}+\log k\\[.8em]
\Lambda''z&=\frac1{(z+1)^2}+\frac1{(z+2)^2}+\frac1{(z+3)^2}+\text{etc.}\\[.8em]
\Lambda'''z&=-\frac2{(z+1)^3}-\frac2{(z+2)^3}-\frac2{(z+3)^3}-{.}{.}{.}
\end{aligned}\]
\begin{center}usw.\end{center}
\clearpage\SourceLeaf{342}\ArithmeticHead{335}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\[\begin{aligned}
\Lambda(z+\omega)&=\Lambda z+\omega\left(1+\frac12+\frac13+\text{etc.}+\frac1z-0{,}[57721\;{.}\;{.}\;{.}]\right)\\[.8em]
&\quad+\frac12\omega\omega\left(\frac1{(z+1)^2}+\frac1{(z+2)^2}+\frac1{(z+3)^2}+\text{etc.}\right)\\[.8em]
&\quad-\frac13\omega^3\left(\frac1{(z+1)^3}+\frac1{(z+2)^3}+\frac1{(z+3)^3}+\text{etc.}\right)\\[.8em]
&\quad+\frac14\omega^4\left(\frac1{z+1)^4}+\frac1{(z+2)^4}+\frac1{(z+3)^4}+\text{etc.}\right)
\end{aligned}\]
\[ {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.} \]
\noindent [Auf S. 245 folgt eine Tabelle mit den Werten von $\log_{10}\Pi z$ für $z$-Werte von $9{,}20$ bis $10{,}20$ in Schritten von $0{,}02$; die Tabelle ist auf 10 Dezimalstellen berechnet, aber unter Verwendung der ungenauen Werte von $\log x$ und $\log y$.]
\clearpage
\endgroup

\begingroup
\clearpage\ArithmeticHead{335}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\NumberedItem{5}
\noindent{\small[S. 246]}\par
\begin{center}\textls[120]{Berechnung von} $\displaystyle\log\varpi\left[=\log_{10}\int_0^1\frac{dx}{\surd(1-x^4)}\right]$\end{center}
\[\begin{aligned}
[\varpi=]\;&1{,}31102877714605987\\
{}[3\varpi=]\;&3{,}93308633143817961
\end{aligned}\]
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{r}
983\,271\,582\,859\,544\,902\\
15\,732\,345\,325\,752\,718\\
983\,271\,582\,859\,545\\ \hline
999\,987\,199\,768\,157\,165\\
9\,999\,871\,997\,682\\
2\,999\,961\,599\,305\\ \hline
1{,}000\,000\,199\,601\,754\,152
\end{array}\]
\clearpage
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{@{}r@{\;}r@{\qquad}r@{}}
[2\log_{10}e=0{,}]&86\,858\,896\,380\,650\,365&\\
&173\,717\,792\,761\,301&\\ \cline{2-2}
&86\,685\,178\,587\,889\,064&\\
&760\,015\,343\,33\phantom{0}&\\
&1\,737\,177\,927&\\
&65\,144\phantom{000}&\\
&869\phantom{000}&866\,859\,404\,064\\ \cline{2-2}
&86\,685\,940\,406\,423\phantom{000}&1\,733\,718\,808\\ \cline{3-3}
&8\,651\,333\phantom{000}&865\,125\,685\,256\\ \cline{2-2}
&[86\,685\,931\,755\,090]\phantom{000}&758\phantom{000}\\ \cline{3-3}
&&[865\,133\,26]\phantom{000}
\end{array}\]
\clearpage\SourceLeaf{343}\ArithmeticHead{336}{L}{ANALYSIS.\quad NACHLASS.}
\[\GaussNewcommand{\arraystretch}{1.18}\begin{array}{@{}r@{\;}rrrr@{}}
339\;{.}\;{.}\;{.}&2{,}53019&96982&03082&16009\\
{}[225]\;{.}\;{.}\;{.}&2{,}35218&25181&11362&48416\\ \cline{2-5}
&4{,}88238&22163&14444&64425\\
&0&56457&91567&17660\\ \cline{2-5}
&88238&78621&06011&82085\\
&&866&85931&75509\\ \cline{2-5}
\log\varpi=&0{,}11761&22245&79919&93424\\
\multicolumn{4}{@{}l}{\text{eine präzise Rechnung ergab}}&94762
\end{array}\]
\begin{center}\rule{.22\linewidth}{.4pt}\end{center}
\[\GaussNewcommand{\arraystretch}{1.2}\begin{array}{@{}r@{\quad}rrrrrr@{}}
\varpi\;{.}\;{.}\;{.}&0{,}11761&22245&79919&94586&18858&564\\
\surd\pi\;{.}\;{.}\;{.}&0{,}24857&49363&47066&92717&56368&\\[1em]
\pi^{\frac14}\varpi^{\frac12}&0{,}18309&35804&63493&43651&87610&\\
\overset{\scriptscriptstyle4}{\surd}8&0{,}22577&24967&47985&89641&03042&\\ \cline{2-6}
\Pi\,0{,}25&9{,}95732&10837&15507&54010&84568&\\[.5em]
\left[\frac{\surd\pi}{\varpi}\right]&0{,}13096&27117&67146&98131&37517&\\[.5em] \cline{2-6}
\Pi-0{,}25&0{,}08828&37954&82654&52142&22085&\\
0{,}75&9{,}87506&12633&91700&04686&75501&\\ \cline{2-6}
\Pi\,0{,}75&9{,}96334&50588&74354&56828&97586&
\end{array}\]
\[ {.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.} \]
\noindent [Es folgt durch wiederholte Anwendung desselben Verfahrens die Berechnung der Logarithmen von $\Pi\,1{,}75$, $\Pi\,2{,}75$, $ {.}\;{.}\;{.}\;\Pi\,11{,}75$ auf je 20 Dezimalstellen. Dann, ausgehend von $\Pi\frac14$, die Berechnung der Logarithmen von $\Pi\,1{,}25$, $\Pi\,2{,}25$, $ {.}\;{.}\;{.}\;\Pi\,12{,}25$.]
\par\bigskip\noindent{\small[S. 247]}\par
\[\Pi\,7{,}5=\frac{1001{.}8100}{1024}\,\surd\pi\]
\[\GaussNewcommand{\arraystretch}{1.25}\begin{array}{@{}r@{\quad}rrrr@{}}
\frac{1001}{1024}&9{,}99013&41208&39506&68853\\[.5em]
{}[8100]&3{,}90848&50188&78649&74918\\ \cline{2-5}
&3{,}89861&91397&18156&43771\\
{}[\surd\pi]&0{,}24857&49363&47066&92718\\ \cline{2-5}
\Pi\,7{,}5&4{,}14719&40760&65223&36489
\end{array}\]
\clearpage\SourceLeaf{344}\ArithmeticHead{337}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\noindent [Es folgt die Berechnung der Logarithmen von $\Pi\,8{,}5$, $\Pi\,9{,}5$, $\Pi\,10{,}5$, $\Pi\,11{,}5$, dann von $\Pi\,8{,}25$ bis $\Pi\,13{,}00$ in Schritten von $0{,}25$, alles auf 20 Dezimalstellen.]
\endgroup

\begingroup
\ArithmeticHead{337}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad II.}}
\begin{center}\bfseries BEMERKUNGEN.\end{center}
\par\indent Die in den artt. [1.]---[3] wiedergegebenen Aufzeichnungen folgen im Handbuch 18, Bd, unmittelbar auf die in Werke III, S. 446---460, abgedruckte Abhandlung, die die Seiten 221---233 des Handbuchs füllt.
Nach Nr. 140 des \textit{Tagebuchs} ist diese Abhandlung auf Juni 1809 zu datieren; damit stimmt auch überein, dass am Ende von S. 220 des Handbuchs (vgl. die Bemerkung von \textsc{Schering}, Werke III, S. 494) die Bemerkung steht: »Beendet am 28. April 1809.«
\par\indent Unsere artt. [1.]---[3.] wurden also um die Mitte des Jahres 1809 niedergeschrieben. --- Die Gleichungen 1), 2), 3) des art. [1.] sind Beziehungen zwischen \textls[120]{verwandten Reihen}*), die den Gleichungen [16], [17], [19] der Abhandlung \textit{circa seriem} (Werke III, S. 133) entsprechen.
Die im art. [2.] angegebene Differentialgleichung steht schon auf S. 46, 47 der 1803 begonnenen Scheda Am, wo auch die allgemeine Reihe mit $\alpha,\beta,\gamma$ auftritt; die beiden im art. [2.] vorgenommenen Transformationen sind auch in Werke III, S. 217 bezw. 224, aus dem Nachlass abgedruckt.
Der Zweck der im art. [4.] eingeführten Verallgemeinerung geht aus dem Beispiel $C=1$, $\gamma=0$ hervor.
Zu den numerischen Angaben der artt. [4.] und [5.], die auch aus dem Jahr 1809 stammen dürften, ist Folgendes zu bemerken. Den ersten Gleichungen des art. [4.] für $\Pi\,0{,}6$ und $\Pi\,0{,}8$ liegt die Formel
\[\Pi z\,{.}\,\Pi(1-z)=\frac{z(1-z)\pi}{\sin z\pi},\]
\noindent (Werke III, S. 148) zugrunde.
Die mit $\Lambda z$ bezeichnete Größe ist der Logarithmus der im art. 18. der Abhandlung \textit{circa seriem} (Werke III, S. 144, Gleichung [38]) definierten Funktion $\Pi(k,z)$.
Zur der Formel für $\Lambda(z+\omega)$ vergleiche man die Gleichung [60] derselben Abhandlung, a. a. O. S. 153; der Koeffizient von $\omega$ auf der rechten Seite unserer Formel ist nach Gleichung [67] (Werke III, S. 154) nichts anderes als $\Psi z$. Die Zahl, deren Mantisse in der Handschrift nicht angegeben ist, soll die \textsc{Euler-Mascheroni}sche Konstante sein.
Im art. [5.] steht $\varpi$ für die Hälfte der in den Arbeiten über lemniskatische Funktionen ebenso bezeichneten Größe. Der dafür angegebene numerische Wert ist der von \textsc{Stirling} (vgl. oben S. 145). Von dem hier berechneten Wert von $\log_{10}\varpi$ weicht der in Werke III, S. 414, angegebene Wert (der aus Scheda Aa, S. 3, stammt) von der 9. Dezimalstelle an ab.
Bei der Berechnung von $\log_{10}\Pi\frac14$ wird die Formel
\[\Pi\frac14=\sqrt[4]{\frac18\pi\varpi^2},\]
\noindent bei der von $\log_{10}\Pi(-\frac14)$ die Formel
\[\Pi(-\frac14)=\Pi\frac14\mathbin{\cdot}\frac{\surd\pi}{\varpi}\]
\noindent verwendet, vgl. Werke III, S. 150. Die Werte von $\log_{10}\Pi\frac14$ und $\log_{10}\Pi\frac34$ sind auch in der Tabelle (Werke III, S. 161) auf 20 Dezimalstellen angegeben.
Im Weiteren wird jeweils die Formel
\[\Pi(z+n)=\Pi z\,{.}\,(z+1)(z+2){.}{.}{.}(z+n)\]
\noindent (Werke III, S. 146, Gl. 45) verwendet.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\par\Needspace{6\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) Diese deutsche Bezeichnung für \textls[120]{benachbarte Reihen} schlägt \textsc{Gauss} selbst in der Anzeige der Abhandlung \textit{circa seriem} vor, siehe Werke III, S. 199.\par}
\ClosingRule
\par\bigskip\noindent{\small\tikz[baseline=0pt,x=1em,y=1em]{\draw[line width=.45pt] (0,.75)--(.5,0); \draw[line width=.45pt] (.25,.375)--(0,0);}\,1.}\hfill 43
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\NoSourceHead\SourceLeaf{345}
\SourceGroup{III}
\begin{center}\large\bfseries EINIGES ÜBER DIE UNENDLICHE REIHE\end{center}
\[\begin{aligned}
&1+\frac{\alpha{.}\beta}{1{.}\gamma}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}2{.}\gamma{.}\gamma+1}xx\\[.5em]
&\quad+\frac{\alpha{.}\alpha+1{.}\alpha+2{.}\beta{.}\beta+1{.}\beta+2}{1{.}2{.}3{.}\gamma{.}\gamma+1{.}\gamma+2}x^3{.}{.}{.}{.}
\end{aligned}\]
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Teilen der Mathematik,\\begonnen im May 1809.]}
\NumberedItem{1}
\noindent{\small[S. 36]}\par
\par\indent Wir bezeichnen den Wert dieser Reihe, die stets konvergiert, wenn $x$ kleiner als 1 ist, mit dem Zeichen $F(\alpha,\beta,\gamma)$ und ihre Ableitungsfunktion, also $\frac{dF(\alpha,\beta,\gamma)}{dx}$, mit $F'(\alpha,\beta,\gamma)$. Damit erhalten wir unmittelbar
\begin{equation}
F'(\alpha,\beta,\gamma)=\frac{\alpha\beta}{\gamma}F(\alpha+1,\beta+1,\gamma+1).\tag*{(1)}
\end{equation}
\par\indent Die Koeffizienten von $x^r$ verhalten sich bei den drei Funktionen
\[F(\alpha,\beta,\gamma),\quad xF'(\alpha,\beta,\gamma),\quad F(\alpha+1,\beta,\gamma)\]
\noindent offenbar wie
\[1,\qquad r,\qquad \frac{\alpha+r}{\alpha}\mathpunct{\raisebox{.45ex}{.}}\]
\noindent Wir schließen daraus
\begin{equation}
F(\alpha+1,\beta,\gamma)=F(\alpha,\beta,\gamma)+\frac{x}{\alpha}F'(\alpha,\beta,\gamma)\tag*{(2)}
\end{equation}
\noindent und auf ähnliche Weise
\begin{equation}
F(\alpha,\beta+1,\gamma)=F(\alpha,\beta,\gamma)+\frac{x}{\beta}F'(\alpha,\beta,\gamma).\tag*{(3)}
\end{equation}
\clearpage\SourceLeaf{346}\ArithmeticHead{339}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\noindent Hingegen verhalten sich die Koeffizienten derselben Potenz von $x$ in $F'(\alpha,\beta,\gamma)$ und $F'(\alpha+1,\beta,\gamma)$ noch wie
\[\frac{\alpha+r{.}\beta+r}{\gamma+r}\quad\text{und}\quad\frac{(\alpha+r+1)(\alpha+r)(\beta+r)}{\alpha(\gamma+r)}\]
\noindent und der Koeffizient von $xF'(\alpha+1,\beta,\gamma)$ wie $\frac{(\alpha+r)r}{\alpha}$.
\[(1-x)F'(\alpha+1,\beta,\gamma)\]
\noindent verhält sich also wie
\[\frac{(\alpha+r)(\alpha\beta+\beta+(\alpha+\beta-\gamma+1)r)}{\alpha(\gamma+r)},\]
\noindent folglich der in
\[(\alpha+1-\gamma)F'(\alpha,\beta,\gamma)-\alpha(1-x)F'(\alpha+1,\beta,\gamma)\]
\noindent wie $-\beta(\alpha+r)$. Wir haben also
\par\smallskip\noindent{\small[S. 37]}\par
\begin{equation}
F'(\alpha+1,\beta,\gamma)=\frac{\beta}{1-x}F(\alpha,\beta,\gamma)+\frac{\alpha-\gamma+1+\beta x}{\alpha(1-x)}F'(\alpha,\beta,\gamma)\tag*{(4)}
\end{equation}
\noindent und ebenso gilt offenbar
\begin{equation}
F'(\alpha,\beta+1,\gamma)=\frac{\alpha}{1-x}F(\alpha,\beta,\gamma)+\frac{\beta-\gamma+1+\alpha x}{\beta(1-x)}F'(\alpha,\beta,\gamma).\tag*{(5)}
\end{equation}
\noindent Aus der Kombination von (2) und (4) schließen wir ferner
\begin{equation}
F(\alpha-1,\beta,\gamma)=\frac{\alpha-\gamma+\beta x}{\alpha-\gamma}F(\alpha,\beta,\gamma)-\frac{x-xx}{\alpha-\gamma}F'(\alpha,\beta,\gamma)\tag*{(6)}
\end{equation}
\noindent und ebenso
\begin{equation}
F(\alpha,\beta-1,\gamma)=\frac{\beta-\gamma+\alpha x}{\beta-\gamma}F(\alpha,\beta,\gamma)-\frac{x-xx}{\beta-\gamma}F'(\alpha,\beta,\gamma),\tag*{(7)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta,\gamma)=-\frac{(\alpha-1)\beta}{\alpha-\gamma}F(\alpha,\beta,\gamma)+\frac{(\alpha-1)(1-x)}{\alpha-\gamma}F'(\alpha,\beta,\gamma),\tag*{(8)}
\end{equation}
\begin{equation}
F'(\alpha,\beta-1,\gamma)=-\frac{(\beta-1)\alpha}{\beta-\gamma}F(\alpha,\beta,\gamma)+\frac{(\beta-1)(1-x)}{\beta-\gamma}F'(\alpha,\beta,\gamma).\tag*{(9)}
\end{equation}
\par\indent Daraus geht klar hervor, dass man aus $F(\alpha,\beta,\gamma)$ und $F'(\alpha,\beta,\gamma)$ allgemein
\[F(\alpha+k,\beta+l,\gamma)\quad\text{und}\quad F'(\alpha+k,\beta+l,\gamma)\]
\noindent für beliebige ganzzahlige Werte von $k$ und $l$, ob positiv oder negativ, durch rationale Operationen ableiten kann.
\par\bigskip\noindent\hfill 43\textsuperscript{*}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\clearpage\SourceLeaf{347}\ArithmeticHead{340}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{2}
\par\indent Der Koeffizient von $x^r$ in $F(\alpha,\beta,\gamma-1)$ verhält sich wie $\frac{\gamma-1+r}{\gamma-1}$, daher ergibt sich
\begin{equation}
F(\alpha,\beta,\gamma-1)=F(\alpha,\beta,\gamma)+\frac{x}{\gamma-1}F'(\alpha,\beta,\gamma).\tag*{(10)}
\end{equation}
\noindent Schließlich sind die Koeffizienten in $xF'(\alpha,\beta,\gamma-1)$ und $F'(\alpha,\beta,\gamma-1)$ proportional zu den Zahlen
\[\frac{r(\gamma-1+r)}{\gamma-1}\quad\text{und}\quad\frac{(\alpha+r)(\beta+r)}{\gamma-1},\]
\noindent folglich ist der Koeffizient in $(1-x)F'(\alpha,\beta,\gamma-1)$ proportional zu
\[\frac{\alpha\beta+(\alpha+\beta+1-\gamma)r}{\gamma-1},\]
\noindent also
\begin{equation}
F'(\alpha,\beta,\gamma-1)=\frac{\alpha\beta}{(\gamma-1)(1-x)}F(\alpha,\beta,\gamma)+\frac{(\alpha+\beta+1-\gamma)x}{(\gamma-1)(1-x)}F'(\alpha,\beta,\gamma).\tag*{(11)}
\end{equation}
\noindent Aus der Kombination der Gleichungen (10) und (11) folgt schließlich
\begin{equation}
F(\alpha,\beta,\gamma+1)=-\frac{(\alpha+\beta-\gamma)\gamma}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(12)}
\end{equation}
\begin{equation}
F'(\alpha,\beta,\gamma+1)=\frac{\alpha\beta\gamma}{(\alpha-\gamma)(\beta-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma\gamma(1-x)}{(\alpha-\gamma)(\beta-\gamma)x}F'(\alpha,\beta,\gamma).\tag*{(13)}
\end{equation}
\par\smallskip\noindent{\small[S. 38]}\par
\par\indent Man sieht also, dass sich nun aus $F(\alpha,\beta,\gamma)$ und $F'(\alpha,\beta,\gamma)$ allgemein $F(\alpha',\beta',\gamma')$ und $F'(\alpha',\beta',\gamma')$ durch rationale Operationen ableiten lassen, wenn
\[\alpha'-\alpha,\quad\beta'-\beta,\quad\gamma'-\gamma\]
\noindent ganze Zahlen sind.
\par\indent Die folgende Tabelle stellt die bei der Ableitung dieser Lehrsätze verwendeten Beziehungen zwischen den Koeffizienten dar:
\clearpage\SourceLeaf{348}\ArithmeticHead{341}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begingroup\GaussNewcommand{\arraystretch}{1.45}
\[\begin{array}{@{}l|c|c@{}}
\hline\hline
&\multicolumn{2}{c}{\text{Koeffizient von}}\\\cline{2-3}
\text{In}&x^{r-1}&x^r\\\hline\hline
F(\alpha,\beta,\gamma)&&C\\[.7em]
F'(\alpha,\beta,\gamma)&Cr&\dfrac{C(r+\alpha)(r+\beta)}{r+\gamma}\\[.9em]
F(\alpha+1,\beta,\gamma)&&\dfrac{C(r+\alpha)}{\alpha}\\[.9em]
F'(\alpha+1,\beta,\gamma)&\dfrac{Cr(r+\alpha)}{\alpha}&\dfrac{Cr+\alpha)(r+\alpha+1)(r+\beta)}{\alpha(r+\gamma)}\\[.9em]
F(\alpha,\beta,\gamma-1)&&\dfrac{C(r+\gamma-1)}{\gamma-1}\\[.9em]
F'(\alpha,\beta,\gamma-1)&\dfrac{Cr(r+\gamma-1)}{\gamma-1}&\dfrac{C(r+\alpha)(r+\beta)}{\gamma-1}
\end{array}\]
\endgroup
\par\indent Aus der Kombination der vorhergehenden Formeln oder, wenn man es vorzieht, auf ähnliche Weise, wie diese gefunden wurden, ergeben sich noch folgende:
\begin{equation}
F(\alpha+1,\beta,\gamma+1)=-\frac{\gamma}{\beta-\gamma}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{\alpha(\beta-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(14)}
\end{equation}
\begin{equation}
F(\alpha,\beta+1,\gamma+1)=-\frac{\gamma}{\alpha-\gamma}F(\alpha,\beta,\gamma)+\frac{\gamma(1-x)}{\beta(\alpha-\gamma)}F'(\alpha,\beta,\gamma),\tag*{(15)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta,\gamma+1)=\frac{\beta\gamma}{(\beta-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-\beta x)}{\alpha(\beta-\gamma)x}F'(\alpha,\beta,\gamma),\tag*{(16)}
\end{equation}
\par\smallskip\noindent{\small[S. 39]}\par
\begin{equation}
F'(\alpha,\beta+1,\gamma+1)=\frac{\alpha\gamma}{(\alpha-\gamma)x}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-\alpha x)}{\beta(\alpha-\gamma)x}F'(\alpha,\beta,\gamma),\tag*{(17)}
\end{equation}
\begin{equation}
F(\alpha-1,\beta,\gamma-1)=\frac{\gamma-1-\beta x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x-xx}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(18)}
\end{equation}
\begin{equation}
F(\alpha,\beta-1,\gamma-1)=\frac{\gamma-1-\alpha x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x-xx}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(19)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta,\gamma-1)=\frac{(\alpha-1)\beta}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{(\alpha-1)x}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(20)}
\end{equation}
\begin{equation}
F'(\alpha,\beta-1,\gamma-1)=\frac{\alpha(\beta-1)}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{(\beta-1)x}{\gamma-1}F'(\alpha,\beta,\gamma),\tag*{(21)}
\end{equation}
\begin{equation}
F(\alpha+1,\beta+1,\gamma)=\left[\frac{1}{1-x}F(\alpha,\beta,\gamma)+\frac{x(\alpha+\beta-\gamma+1)}{\alpha\beta(1-x)}F'(\alpha,\beta,\gamma)\right],\tag*{(22)}
\end{equation}
\begin{equation}
\begin{aligned}
&F'(\alpha+1,\beta+1,\gamma)=\Biggl[\frac{\beta+\alpha-\gamma+2}{(1-x)^2}F(\alpha,\beta,\gamma)\\[.7em]
&\quad+\frac{\alpha\beta(1-x)+(\alpha+\beta-\gamma+1)(\gamma+1-(\alpha+\beta+1)x)}{\alpha\beta(1-x)^2}F'(\alpha,\beta,\gamma)\Biggr].
\end{aligned}\tag*{(23)}
\end{equation}
\clearpage\SourceLeaf{349}\ArithmeticHead{342}{L}{ANALYSIS.\quad NACHLASS.}
\begin{equation}
\begin{aligned}
&F(\alpha-1,\beta-1,\gamma)=\Biggl[\\[.5em]
&\quad\frac{(\alpha-\gamma)(\beta-\gamma)+(\alpha(\alpha-\gamma)+(\beta+\alpha-\gamma)(\beta-1))x}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)\\[.7em]
&\quad-\frac{x(1-x)(\alpha+\beta-\gamma-1)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma)\Biggr],
\end{aligned}\tag*{(24)}
\end{equation}
\begin{equation}
\begin{aligned}
&F'(\alpha-1,\beta-1,\gamma)=\Biggl[\frac{(\gamma-\alpha-\beta)(\alpha-1)(\beta-1)}{(\alpha-\gamma)(\beta-\gamma)}F(\alpha,\beta,\gamma)\\[.7em]
&\quad+\frac{(\alpha-1)(\beta-1)(1-x)}{(\alpha-\gamma)(\beta-\gamma)}F'(\alpha,\beta,\gamma)\Biggr],
\end{aligned}\tag*{(25)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta+1,\gamma+1)=\frac{\gamma}{\alpha\beta}F'(\alpha,\beta,\gamma),\tag*{(26)}
\end{equation}
\begin{equation}
F'(\alpha+1,\beta+1,\gamma+1)=\frac{\gamma}{x-xx}F(\alpha,\beta,\gamma)-\frac{\gamma(\gamma-(\alpha+\beta+1)x)}{\alpha\beta(x-xx)}F'(\alpha,\beta,\gamma),\tag*{(27)}
\end{equation}
\begin{equation}
F(\alpha-1,\beta-1,\gamma-1)=\left[\frac{\gamma-1-(\alpha+\beta-1)x}{\gamma-1}F(\alpha,\beta,\gamma)+\frac{x(1-x)}{\gamma-1}F'(\alpha,\beta,\gamma)\right],\tag*{(28)}
\end{equation}
\begin{equation}
F'(\alpha-1,\beta-1,\gamma-1)=\frac{(\alpha-1)(\beta-1)}{\gamma-1}F(\alpha,\beta,\gamma).{}^{\text{*)}}\tag*{(29)}
\end{equation}
\par\Needspace{4\baselineskip}\bigskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\par\indent *) \textit{Das Bisherige wurde veröffentlicht in Comment. Recent. Soc. Gott. T. II} [, Werke III, S. 123].\par}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{342}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{3}
\par\indent Aus der Verbindung der Gleichungen (1) und (27) folgt nun leicht, wenn man die zweite Ableitung mit $F''(\alpha,\beta,\gamma)$ bezeichnet,
\begin{equation}
\alpha\beta F(\alpha,\beta,\gamma)-(\gamma-(\alpha+\beta+1)x)F'(\alpha,\beta,\gamma)-(x-xx)F''(\alpha,\beta,\gamma)=0.\tag*{(30)}
\end{equation}
\par\indent Es sei $P$ der Wert von $F(\alpha,\beta,\gamma)$ und $Q$ der Wert derselben Funktion, wenn man für $x$ $1-x$ einsetzt. Dann gilt:
\[\begin{aligned}
\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.7em]
\alpha\beta Q-(\alpha+\beta+1-\gamma-(\alpha+\beta+1)x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0,
\end{aligned}\]
\noindent also für den Fall, in dem $2\gamma=\alpha+\beta+1$ gilt und der besondere Aufmerksamkeit verdient,
\par\smallskip\noindent{\small[S. 40]}\par
\[\begin{aligned}
\alpha\beta P-\gamma(1-2x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.7em]
\alpha\beta Q-\gamma(1-2x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0.
\end{aligned}\]
\noindent Hieraus folgt
\clearpage\SourceLeaf{350}\ArithmeticHead{343}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[-\frac{\gamma(1-2x)dx}{x-xx}=\frac{Qd^2P-Pd^2Q}{QdP-PdQ},\]
\noindent also
\begin{equation}
Q\frac{dP}{dx}-P\frac{dQ}{dx}=A(x-xx)^{-\gamma},\tag*{(31)}
\end{equation}
\noindent wobei $A$ eine Konstante ist, deren Wert im Folgenden als
\[\frac{\alpha{.}\beta{.}\alpha+1{.}\beta+1{.}\alpha+2{.}\beta+2}{\gamma{.}\gamma{.}\gamma+1{.}\gamma+1{.}\gamma+2}\mathpunct{\raisebox{.4ex}{.\,.\,.}}\]
\noindent bestimmt wird. Also z.\,B. für $\alpha=\frac12$, $\beta=\frac12$, $\gamma=1$
\[A=\frac14\cdot\frac98\cdot\frac{25}{24}\cdot\frac{49}{48}\mathpunct{\raisebox{.4ex}{.\,.\,.}}=\frac1\pi\mathpunct{\raisebox{.35ex}{.}}\]
\noindent Sie kann auch allgemein durch
\[\begin{aligned}
&\frac{\alpha\beta}{\gamma}\Biggl(1+\frac{\gamma-\alpha{.}\gamma-\beta}{1{.}\gamma+1}\\[.7em]
&\qquad+\frac{\gamma-\alpha{.}\gamma+1-\alpha{.}\gamma-\beta{.}\gamma+1-\beta}{1{.}2{.}\gamma+1{.}\gamma+2}+\text{etc.}\Biggr)
\end{aligned}\]
\noindent dargestellt werden.
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{343}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{4}
Eine der bemerkenswertesten Beziehungen finden wir folgendermaßen: Setzt man
\[P=P'(1-x)^\mu,\]
\noindent so lautet die Differentialgleichung
\[
\begin{aligned}
&\left(\alpha\beta+\frac{\mu(\gamma-(\alpha+\beta+\mu)x)}{1-x}\right)P'\\
&\quad -(\gamma-(\alpha+\beta+2\mu+1)x)\frac{dP'}{dx}-(x-xx)\frac{d^2P'}{dx^2}=0.
\end{aligned}
\]
\noindent Setzt man $\mu=\gamma-\alpha-\beta$, so lautet diese Gleichung
\[
\begin{aligned}
&(\gamma-\alpha)(\gamma-\beta)P'-(\gamma-(2\gamma-\alpha-\beta+1)x)\frac{dP'}{dx}\\
&\quad -(x-xx)\frac{d^2P'}{dx^2}=0,
\end{aligned}
\]
\noindent woraus leicht folgt
\[P'=F(\gamma-\alpha,\gamma-\beta,\gamma),\]
\noindent also
\begin{equation}
F(\alpha,\beta,\gamma)=(1-x)^{-\alpha-\beta+\gamma}F(\gamma-\alpha,\gamma-\beta,\gamma).
\tag*{(32)}
\end{equation}
\clearpage\SourceLeaf{351}\ArithmeticHead{344}{L}{ANALYSIS.\quad NACHLASS.}
Zur Umwandlung unserer Funktionen oder ihrer Quotienten in Kettenbrüche eignen sich die folgenden Beziehungen:
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=-\frac{\alpha\beta x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(33)}
\end{equation}
\begin{equation}
F(\alpha,\beta+1,\gamma)-F(\alpha,\beta,\gamma)=\frac{\alpha x}{\gamma}F(\alpha+1,\beta+1,\gamma+1),
\tag*{(34)}
\end{equation}
\begin{equation}
F(\alpha+1,\beta,\gamma)-F(\alpha,\beta,\gamma)=\frac{\beta x}{\gamma}F(\alpha+1,\beta+1,\gamma+1),\text{[*)]}
\tag*{(35)}
\end{equation}
\noindent {\small [S. 41]}
\begin{equation}
\begin{aligned}
&F(\alpha,\beta+1,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{\alpha(\gamma-\beta)x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(36)}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha+1,\beta,\gamma+1)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{\beta(\gamma-\alpha)x}{\gamma{.}\gamma+1}F(\alpha+1,\beta+1,\gamma+2),
\end{aligned}\tag*{(37)}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha-1,\beta+1,\gamma)-F(\alpha+1,\beta-1,\gamma)\\
&\quad=\frac{(\alpha-\beta)x}{\gamma}F(\alpha+1,\beta+1,\gamma+1).
\end{aligned}\tag*{(38)}
\end{equation}

Aus der Verbindung von (36) und (37) folgt
\begin{equation}
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}
=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\alpha(\gamma-\beta)x}{\gamma{.}\gamma+1}}
 {1-\cfrac[l]{\dfrac{(\beta+1)(\gamma+1-\alpha)x}{\gamma+1{.}\gamma+2}}
 {1-\cfrac[l]{\dfrac{(\alpha+1)(\gamma+1-\beta)x}{\gamma+2{.}\gamma+3}}
 {1-\cfrac[l]{\dfrac{(\beta+2)(\gamma+2-\alpha)x}{\gamma+3{.}\gamma+4}}
 {1-\mathrm{etc.}}}}}}
\tag*{(39)}
\end{equation}
\begin{equation}
\frac{F(\alpha+1,\beta,\gamma)}{F(\alpha,\beta,\gamma)}
=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\beta x}{\gamma}}
 {1-\cfrac[l]{\dfrac{(\alpha+1)(\gamma-\beta)x}{\gamma{.}\gamma+1}}
 {1-\cfrac[l]{\dfrac{(\beta+1)(\gamma-\alpha)x}{\gamma+1{.}\gamma+2}}
 {1-\underset{\mathrm{etc.}}{\dfrac{(\alpha+2)(\gamma+1-\beta)x}{\gamma+2{.}\gamma+3}}}}}}
\tag*{(40)}
\end{equation}
\noindent Also für $\alpha=0$
\par\medskip\hrule\smallskip
{\small\noindent [*) Zwischen die Gleichungen (35) und (36) hat \textsc{Gauss} später die folgende Gleichung geschrieben:]
\[
\begin{aligned}
&F(\alpha-1,\beta+1,\gamma)-F(\alpha,\beta,\gamma)\\
&\quad=\frac{(\alpha-\beta-1)x}{\gamma}F(\alpha,\beta+1,\gamma+1).
\end{aligned}
\]
}
\clearpage\SourceLeaf{352}\ArithmeticHead{345}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begin{equation}
\begin{aligned}
&1+\frac{\beta}{\gamma}x+\frac{\beta{.}\beta+1}{\gamma{.}\gamma+1}xx
 +\frac{\beta{.}\beta+1{.}\beta+2}{\gamma{.}\gamma+1{.}\gamma+2}x^3+\mathrm{etc.}\\[1.2ex]
&\quad=\cfrac[l]{1}{1-\cfrac[l]{\dfrac{\beta}{\gamma}x}
 {1-\cfrac[l]{\dfrac{2(\gamma-\beta)}{\gamma{.}\gamma+1}x}
 {1-\cfrac[l]{\dfrac{(\beta+1)\gamma}{\gamma+1{.}\gamma+2}x}
 {1-\dfrac{3(\gamma+1-\beta)}{\gamma+2{.}\gamma+3}x\ \mathrm{etc.}}}}}
\end{aligned}\tag*{(41)}
\end{equation}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{345}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{5}
\noindent {\small [S. 42]}\par
Mithilfe des Vorhergehenden hat man nun auch sofort das Nötige zur Bestimmung der Koeffizienten der Reihe, in die
\[\frac{1}{\surd(aa+a'a'-2aa'\cos\varphi)}\]
\noindent entwickelt wird. Schreibt man diese Reihe als
\[T=A^0+2A'\cos\varphi+2A''\cos2\varphi+2A'''\cos3\varphi\ \text{u.s.w.},\]
\noindent so ergibt sich, wenn man $f$ statt $\frac{a}{a'}$ und $r$[*)] statt $\cos\varphi+i\sin\varphi$ schreibt,
\[\frac{1}{a'}(1-fr)^{-\frac12}(1-fr^{-1})^{-\frac12}=T,\]
\noindent also
\[
\begin{aligned}
a'A^0={}&1+\frac{1{.}1}{2{.}2}ff+\frac{1{.}1{.}3{.}3}{2{.}2{.}4{.}4}f^4
 +\frac{1{.}1{.}3{.}3{.}5{.}5}{2{.}2{.}4{.}4{.}6{.}6}f^6\,{.}\,{.}\,{.}\\
={}&F\left(\frac12,\frac12,1,f^2\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A'={}&\frac12 f\Bigl(1+\frac{1{.}3}{2{.}4}ff+\frac{1{.}3{.}3{.}5}{2{.}4{.}4{.}6}f^4\\
&\qquad+\frac{1{.}3{.}3{.}5{.}5{.}7}{2{.}4{.}4{.}6{.}6{.}8}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac12 f{.}F\left(\frac12,\frac32,2,f^2\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A''={}&\frac12{.}\frac34 ff\Bigl(1+\frac{1{.}5}{2{.}6}ff+\frac{1{.}5{.}3{.}7}{2{.}6{.}4{.}8}f^4\\
&\qquad+\frac{1{.}5{.}3{.}7{.}5{.}9}{2{.}6{.}4{.}8{.}6{.}10}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac{1{.}3}{2{.}4}ff{.}F\left(\frac12,\frac52,3,ff\right),
\end{aligned}
\]
\[
\begin{aligned}
a'A'''={}&\frac{1{.}3{.}5}{2{.}4{.}6}f^3\Bigl(1+\frac{1{.}7}{2{.}8}ff+\frac{1{.}7{.}3{.}9}{2{.}8{.}4{.}10}f^4\\
&\qquad+\frac{1{.}7{.}3{.}9{.}5{.}11}{2{.}8{.}4{.}10{.}6{.}12}f^6\,{.}\,{.}\,{.}\Bigr)\\
={}&\frac{1{.}3{.}5}{2{.}4{.}6}f^3{.}F\left(\frac12,\frac72,4,ff\right)
\end{aligned}
\]
\centerline{u.s.w.}
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) Statt $r$ steht in der Handschrift $\rho$.]}
\par\medskip\noindent X 1.\hfill 44
\clearpage\SourceLeaf{353}\ArithmeticHead{346}{L}{ANALYSIS.\quad NACHLASS.}
Aus der Verbindung der Gleichungen (15) und (19) folgt
\[
\begin{aligned}
&\beta(\alpha-\gamma)xF(\alpha,\beta+1,\gamma+1)\\
&\quad-\gamma(\gamma-1)F(\alpha,\beta-1,\gamma-1)\\
&\quad+\gamma(\gamma-1+(\beta-\alpha)x)F(\alpha,\beta,\gamma)=0.
\end{aligned}
\]
\noindent Für unseren Fall mit $\alpha=\frac12$ und $\beta=\gamma-\frac12$ gilt also
\[
\begin{aligned}
&-\left(\gamma-\frac12\right)^2xF\left(\frac12,\gamma+\frac12,\gamma+1\right)\\
&\quad-\gamma(\gamma-1)F\left(\frac12,\gamma-\frac32,\gamma-1\right)\\
&\quad+\gamma(\gamma-1+(\gamma-1)x)F\left(\frac12,\gamma-\frac12,\gamma\right)=0.
\end{aligned}
\]
\noindent Es gilt folglich, weil
\[ffA^{(\gamma-2)},\qquad fA^{(\gamma-1)};\qquad A^{(\gamma)}\]
\noindent proportional sind zu
\[
\begin{gathered}
\gamma(\gamma-1)F\left(\frac12,\gamma-\frac32,\gamma-1\right),\\
\left(\gamma-\frac32\right)\gamma F\left(\frac12,\gamma-\frac12,\gamma\right),\\
\left(\gamma-\frac32\right)\left(\gamma-\frac12\right)F\left(\frac12,\gamma+\frac12,\gamma+1\right),
\end{gathered}
\]
\noindent allgemein[*)]
\begin{equation}
\begin{aligned}
&\left(\gamma-\frac32\right)A^{(\gamma-2)}-(\gamma-1)\left(f+\frac1f\right)A^{(\gamma-1)}\\
&\quad+\left(\gamma-\frac12\right)A^{(\gamma)}=0,
\end{aligned}\tag*{(43)}
\end{equation}
\noindent also
\[
\begin{aligned}
A^{(0)}-2\left(f+\frac1f\right)A'+3A''&=0,\\
3A'-4\left(f+\frac1f\right)A''+5A'''&=0,\\
5A''-6\left(f+\frac1f\right)A'''+7A^{\mathrm{IV}}&=0\ \mathrm{etc.}
\end{aligned}
\]
\noindent Man setze
\begin{equation}
\begin{gathered}
\frac21\cdot\frac{1+ff}{f}\cdot\frac{A'}{A^0}=B^0,\qquad
\frac43\cdot\frac{1+ff}{f}\cdot\frac{A''}{A'}=B',\\
\frac65\cdot\frac{1+ff}{f}\cdot\frac{A'''}{A''}=B''\ \mathrm{etc.},
\end{gathered}\tag*{(44)}
\end{equation}
\noindent so ergibt sich
\begin{equation}
\begin{gathered}
B^0=\frac{1}{1-\frac98\left(\frac{f}{1+ff}\right)^2B'},\qquad
B'=\frac{1}{1-\frac{25}{24}\left(\frac{f}{1+ff}\right)^2B''},\\[1.2ex]
B''=\frac{1}{1-\frac{49}{48}\left(\frac{f}{1+ff}\right)^2B'''}\\
\mathrm{etc.}
\end{gathered}\tag*{(45)}
\end{equation}
\noindent {\small [S. 43]}\par
Nun ist aber auch
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) In der Handschrift steht hier »und«.]}\par
\clearpage\SourceLeaf{354}\ArithmeticHead{347}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[
\begin{gathered}
B^0=\frac{(1+ff)F\left(\frac12,\frac32,2,ff\right)}{F\left(\frac12,\frac12,1,ff\right)},\\[1ex]
B'=\frac{(1+ff)F\left(\frac12,\frac52,3,ff\right)}{F\left(\frac12,\frac32,2,ff\right)}\ \mathrm{etc.}
\end{gathered}
\]
\noindent Man hat also auch
\begin{equation}
B^{(n-2)}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1{.}1}{(2n-2)2n}ff}
 {1-\cfrac[l]{\dfrac{(2n-1)^2}{2n(2n+2)}ff}
 {1-\cfrac[l]{\dfrac{9}{(2n+2)(2n+4)}ff}
 {1-\cfrac[l]{\dfrac{(2n+1)^2}{(2n+4)(2n+6)}ff}
 {1+\mathrm{etc.}}}}}}
\tag*{(46)}
\end{equation}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{347}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{6}
Will man nun die Koeffizienten $A^0,A',A''$ usw. bis einschließlich $A^{(n)}$ berechnen, so bestimmt man zuerst $B^{(n-1)}$ mithilfe der eben angegebenen Formel; dann die vorhergehenden $B^{(n-2)}$, $B^{(n-3)}$ usw. bis $B^0$ mit den Formeln (45) und schließlich aus $A^0$, das aus (42) oder mit speziellen Methoden bestimmt worden sein kann, mithilfe der Formeln (43) die übrigen $A',A''$ usw. Dabei ist es praktisch, einen Hilfswinkel $\theta$ einzuführen, dessen Tangens $=f$ ist. Dann gilt
\[\frac{f}{1+ff}=\tfrac12\sin2\theta\]
\noindent und
\[
A^0=\frac{1}{a'\text{ Mittel zwischen 1 und }\surd(1-ff)}
=\frac{\cos\theta}{a'M(\cos\theta,\surd\cos2\theta)}.
\]
\noindent Will man ein für alle Mal eine Tabelle berechnen, so ist es am zweckmäßigsten, sie nach den Winkeln $\theta$ zu ordnen und zur leichteren Interpolation nicht die Koeffizienten $A^0,A',A''$ usw. selbst, sondern die Logarithmen von
\[
\begin{gathered}
a'A^0\surd(1-ff),\qquad\frac{a'A'\surd(1-ff)}{f},\\[1ex]
\frac{a'A''\surd(1-ff)}{ff},\qquad\frac{a'A'''\surd(1-ff)}{f^3}\ \text{usw.}
\end{gathered}
\]
\noindent oder etwa von den doppelten Größen einzutragen.

Setzt man also etwa
\[
\begin{aligned}
2a'A^0\surd(1-ff)&=\varpi^0,&2a'A'\surd(1-ff)&=\varpi'f,\\
2a'A''\surd(1-ff)&=\varpi''ff,&2a'A'''\surd(1-ff)&=\varpi'''f^3\ \text{usw.},
\end{aligned}
\]
\noindent so führt man die Rechnung am einfachsten wie folgt durch:
\par\medskip\hfill $44^{*}$\par
\clearpage\SourceLeaf{355}\ArithmeticHead{348}{L}{ANALYSIS.\quad NACHLASS.}
Man bestimme das arithmetisch-geometrische Mittel zwischen
\[\frac{\cos\theta}{2\surd\cos2\theta}=\xi\ \text{und}\ \tfrac12=\eta.\]
\noindent Dieses Mittel sei $=M$, und die aufeinanderfolgenden Werte des arithmetischen Mittels seien $\xi',\xi'',\xi'''$ usw. Man setze
\[
\zeta=\tfrac1{16}\xi\xi\operatorname{tang}\theta^2,\quad
\zeta'=\frac{\zeta\zeta}{\xi'\xi'},\quad
\zeta''=\frac{\zeta'\zeta'}{\xi''\xi''}\ \text{u.s.w.},
\]
\noindent so ist
\begin{equation}
\varpi^0=\frac1M\tag*{I}
\end{equation}
\begin{equation}
\varpi'=\varpi^0\left(\frac12+\frac{\zeta'}{\zeta}+\frac{2\zeta''}{\zeta}+\frac{4\zeta'''}{\zeta}+\text{u.s.w.}\right).
\tag*{II}
\end{equation}
\noindent {\small [S. 44]}\par
Diese zweite Formel soll eigentlich nur zur Kontrolle dienen, da aus $\varpi^0$ die folgenden mithilfe der Gleichungen
\[
\begin{aligned}
\varpi'&=\tfrac12\varpi^0B^0\cos\theta^2,\\
\varpi''&=\tfrac34\varpi'B'\cos\theta^2,\\
\varpi'''&=\tfrac56\varpi''B''\cos\theta^2\ \text{u.s.w.}
\end{aligned}
\]
\noindent abgeleitet werden.

Geht man dabei bis $\varpi^{\mathrm{X}}$, so hat man
\[
B^{\mathrm{IX}}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1}{440}ff}
 {1-\cfrac[l]{\dfrac{441}{528}ff}
 {1-\cfrac[l]{\dfrac{9}{624}ff}
 {1-\cfrac[l]{\dfrac{529}{728}ff}
 {1-\cfrac[l]{\dfrac{25}{840}ff}
 {1-\dfrac{625}{960}ff\ \mathrm{etc.}}}}}}}
\]
\clearpage\SourceLeaf{356}\ArithmeticHead{349}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[
B^{\mathrm{X}}=\cfrac[l]{1+ff}{1-\cfrac[l]{\dfrac{1}{528}ff}
 {1-\cfrac[l]{\dfrac{529}{624}ff}
 {1-\cfrac[l]{\dfrac{9}{728}ff}
 {1-\cfrac[l]{\dfrac{625}{840}ff}
 {1-\dfrac{25}{960}ff\ \mathrm{etc.}\text{[*)]}}}}}}
\]
\ClosingRule
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) In der Handschrift folgt hier die durchgeführte Rechnung für das Beispiel $\theta=36^0\,20'$.]}
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{349}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{7}
\noindent{\small[S. 45]}\par
\indent Wir kommen auf die Gleichung (30) zurück und bemerken, dass, wenn man allgemein
\[F(\alpha,\beta,\gamma,x)=P\ \text{und}\ F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x)=Q\]
\noindent setzt, die beiden Gleichungen gelten:
\[\begin{aligned}
\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{d^2P}{dx^2}&=0,\\[.6em]
\alpha\beta Q-(\gamma-(\alpha+\beta+1)x)\frac{dQ}{dx}-(x-xx)\frac{d^2Q}{dx^2}&=0.
\end{aligned}\]
\noindent Hieraus folgt \textls[120]{erstens}, dass die allgemeine Lösung der Gleichung
\[\alpha\beta y-(\gamma-(\alpha+\beta+1)x)\frac{dy}{dx}-(x-xx)\frac{d^2y}{dx^2}=0\]
\noindent lautet:
\[y=\mathfrak{A}F(\alpha,\beta,\gamma,x)+\mathfrak{B}F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x),\]
\noindent wobei $\mathfrak{A}$ und $\mathfrak{B}$ Konstanten sind.
\par\smallskip\noindent{\small[S. 46]}\par
\indent\textls[120]{Zweitens}, dass
\[-\frac{\gamma-(\alpha+\beta+1)x}{x-xx}dx=d\log(QdP-PdQ),\]
\noindent also
\begin{equation}
\frac{QdP-PdQ}{dx}=\frac{A}{x^\gamma(1-x)^{\alpha+\beta+1-\gamma}}\mathpunct{\raisebox{.35ex}{.}}\tag*{[31a]}
\end{equation}
\clearpage\SourceLeaf{357}\ArithmeticHead{350}{L}{ANALYSIS.\quad NACHLASS.}
\par\indent Eine weitere wichtige Transformation führt man folgendermaßen durch:
\par\indent Man setze
\[x=\frac{t}{t-1},\]
\noindent also
\[\frac{dx}{dt}=-\frac{1}{(t-1)^2},\qquad\frac{d^2x}{dt^2}=\frac{2}{(t-1)^3}\mathpunct{\raisebox{.35ex}{.}}\]
\noindent Dadurch erhält die Gleichung für $F(\alpha,\beta,\gamma,x)=P$ die Form
\[\frac{\alpha\beta}{t-1}P-(\gamma+(\alpha+\beta-1-\gamma)t)\frac{dP}{dt}-(t-tt)\frac{d^2P}{dt^2}=0.\]
\noindent Setzt man also
\[P=(t-1)^\mu P',\]
\noindent so ergibt sich
\[\begin{aligned}
&\frac{\alpha\beta-\gamma\mu+\mu t(\gamma-\alpha-\beta+\mu)}{t-1}P'\\
&\qquad-(\gamma+(\alpha+\beta-1-\gamma-2\mu)t)\frac{dP'}{dt}-(t-tt)\frac{d^2P'}{dt^2}=0.
\end{aligned}\]
\noindent Um den Bruch zu beseitigen, setzt man
\[\alpha\beta-\alpha\mu-\beta\mu+\mu\mu=0,\]
\noindent also entweder $\mu=\alpha$ oder $\mu=\beta$. Im ersten Fall ergibt sich
\[(-\alpha\beta+\alpha\gamma)P'-(\gamma-(\gamma+1+\alpha-\beta)t)\frac{dP'}{dt}-(t-tt)\frac{d^2P'}{dt^2}=0,\]
\noindent woraus folgt:
\[P'=\mathfrak{A}'F(\alpha,\gamma-\beta,\gamma,t)+\mathfrak{B}'F(\alpha,\gamma-\beta,\alpha+1-\beta,1-t).\]
\noindent Hieraus folgert man leicht
\[\begin{aligned}
F(\alpha,\beta,\gamma,x)&=(1-x)^{-\alpha}F\left(\alpha,\gamma-\beta,\gamma,-\frac{x}{1-x}\right),\\[.7em]
&=(1-x)^{-\beta}F\left(\beta,\gamma-\alpha,\gamma,-\frac{x}{1-x}\right).
\end{aligned}\]
\noindent Mithilfe dieser Transformation kann man die Werte unserer Funktionen für negative $x$ auf die Werte für positive zurückführen.[*)]
\[\begin{aligned}
F\left(\alpha,\beta,\gamma,\frac1x\right)&=Ax^\alpha F(\alpha,\alpha+1-\gamma,\alpha+1-\beta,x)\\[.7em]
&\qquad+Bx^\beta F(\beta,\beta+1-\gamma,\beta+1-\alpha,x),
\end{aligned}\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) Die folgenden Formeln ohne Text sind ersichtlich später hinzugefügt.]}
\clearpage\SourceLeaf{358}\ArithmeticHead{351}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\[\begin{aligned}
A&=(\cos\alpha\pi+i\sin\alpha\pi)\frac{\Pi(\gamma-1)\Pi(\beta-1-\alpha)}{\Pi(\beta-1)\Pi(\gamma-1-\alpha)}\\[1em]
B&=(\cos\beta\pi+i\sin\beta\pi)\frac{\Pi(\gamma-1)\Pi(\alpha-1-\beta)}{\Pi(\alpha-1)\Pi(\gamma-1-\beta)}\mathpunct{\raisebox{.35ex}{.}}
\end{aligned}\]
\clearpage
\endgroup

\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\ArithmeticHead{351}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{8}
\noindent{\small[S. 67]}\par
\indent Zu den oben vorgelegten Untersuchungen können wir noch folgende wichtige Nachträge geben.
\begin{equation}
(1+x)^\alpha F(\alpha,\alpha+1-\gamma,\gamma,x)=F\left(\tfrac12\alpha,\tfrac12\alpha+\tfrac12,\gamma,\frac{4x}{(1+x)^2}\right),\tag*{I.}
\end{equation}
\begin{equation}
(1+x)^{2\alpha}F(\alpha,\alpha+1-\gamma,\gamma,xx)=F\left(\alpha,\gamma-\tfrac12,2\gamma-1,\frac{4x}{(1+x)^2}\right),\tag*{II.}
\end{equation}
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma,1)=\frac{(\gamma-\alpha)(\gamma-\beta)}{\gamma(\gamma-\alpha-\beta)}\cdot\frac{(\gamma+1-\alpha)(\gamma+1-\beta)}{(\gamma+1)(\gamma+1-\alpha-\beta)}\\[.7em]
&\qquad\cdot\frac{(\gamma+2-\alpha)(\gamma+2-\beta)}{(\gamma+2)(\gamma+2-\alpha-\beta)}\ \mathrm{etc.}\\[.7em]
&\qquad=\frac{\Pi(\gamma-1)\Pi(\gamma-1-\alpha-\beta)}{\Pi(\gamma-1-\alpha)\Pi(\gamma-1-\beta)},
\end{aligned}\tag*{III.}
\end{equation}
\noindent wenn man mit $\Pi z$ den Wert des Integrals
\[\int e^{-x}x^z dx\]
\noindent von $x=0$ bis $x=\infty$ bezeichnet, der, falls $z$ eine ganze Zahl ist, durch das Produkt $1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,z$ ausgedrückt wird.
\begin{equation}
\begin{aligned}
&F(\alpha,\beta,\gamma,1)=\frac{i^{\gamma-1}F(-i,\gamma-1,\gamma,1)}{i^{\gamma-1-\alpha}F(-i,\gamma-1-\alpha,\gamma-\alpha,1)}\mathpunct{\raisebox{.35ex}{.}}\\[.7em]
&\qquad\mathpunct{\raisebox{.35ex}{.}}\frac{i^{\gamma-1-\alpha-\beta}F(-i,\gamma-1-\alpha-\beta,\gamma-\alpha-\beta,1)}{i^{\gamma-\beta-1}F(-i,\gamma-1-\beta,\gamma-\beta,1)}F(\alpha,\beta,i+\gamma,1),
\end{aligned}\tag*{IV.}
\end{equation}
\begin{equation}
\begin{aligned}
F\left(\alpha,\beta,\tfrac12,x\right)&=\mathfrak{A}F\left(2\alpha,2\beta,\alpha+\beta+\tfrac12,\frac{1+\surd x}{2}\right)\\[.7em]
&\qquad+\mathfrak{A}F\left(2\alpha,2\beta,\alpha+\beta+\tfrac12,\frac{1-\surd x}{2}\right),
\end{aligned}\tag*{V.}
\end{equation}
\noindent wobei
\[\mathfrak{A}=\frac{\Pi(-\tfrac12){.}\,\Pi(-\tfrac12-\alpha+\beta){.}\,\Pi(-\tfrac12+\alpha-\beta)}{\Pi(-\tfrac12-\alpha){.}\,\Pi(-\tfrac12-\beta){.}\,\Pi(-\tfrac12-\alpha-\beta)};\]
\begin{equation}
\begin{aligned}
F\left(\alpha,\beta,\tfrac32,x\right)&=\frac{\mathfrak{B}}{\surd x}F\left(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\frac{1+\surd x}{2}\right)\\[.7em]
&\qquad-\frac{\mathfrak{B}}{\surd x}F\left(2\alpha-1,2\beta-1,\alpha+\beta-\tfrac12,\frac{1-\surd x}{2}\right),
\end{aligned}\tag*{VI.}
\end{equation}
\clearpage\SourceLeaf{359}\ArithmeticHead{352}{L}{ANALYSIS.\quad NACHLASS.}
\noindent wobei
\[\mathfrak{B}=\frac{2\alpha+2\beta-1}{(2\alpha-1)(2\beta-1)}\mathfrak{A}.\]
\clearpage
\endgroup

\ArithmeticHead{352}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{9}
\noindent\hspace*{\parindent}Es sei ferner wie oben [art. 7.]
\[
P=F(\alpha,\beta,\gamma,x),\qquad Q=F(\alpha,\beta,\alpha+\beta+1-\gamma,1-x),
\]
\noindent so dass
\[
Q\frac{dP}{dx}-P\frac{dQ}{dx}=\frac{A}{x^\gamma(1-x)^{\alpha+\beta+1-\gamma}},
\]
\noindent wobei
\[
A=\frac{\Pi(\gamma-1)\Pi(\alpha+\beta-\gamma)}{\Pi(\alpha-1)\Pi(\beta-1)}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent Ferner
\[
Q=B{.}\,P-\frac{A}{1-\gamma}{.}\,x^{1-\gamma}F(\alpha+1-\gamma,\beta+1-\gamma,2-\gamma,x),
\]
\noindent wobei
\[
B=\frac{\Pi(-\gamma)\Pi(\alpha+\beta-\gamma)}{\Pi(\alpha-\gamma)\Pi(\beta-\gamma)}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent{\small[S. 68]}\par
\indent Dadurch kann also die bei $x>0{,}5$ langsamere Konvergenz in eine schnellere überführt werden. Dieses Verfahren ist jedoch nicht anwendbar, wenn $\gamma=1$. Setzt man in diesem Fall
\[
Q=R-AP\log x,
\]
\noindent wobei
\[
A=\frac{\Pi(\alpha+\beta-1)}{\Pi(\alpha-1)\Pi(\beta-1)},
\]
\noindent so ergibt sich
\[
\begin{aligned}
&R=A\left(-2\Pi'0-\frac{\Pi'(\alpha-1)}{\Pi(\alpha-1)}-\frac{\Pi'(\beta-1)}{\Pi(\beta-1)}\right)+(1)\alpha\beta x\\[.7em]
&\qquad+((1)+(2))\frac{\alpha{.}\,\alpha+1{.}\,\beta{.}\,\beta+1}{1{.}\,2{.}\,1{.}\,2}xx\\[.7em]
&\qquad+((1)+(2)+(3))\frac{\alpha{.}\,\alpha+1{.}\,\alpha+2{.}\,\beta{.}\,\beta+1{.}\,\beta+2}{1{.}\,2{.}\,3{.}\,1{.}\,2{.}\,3}x^3+\mathrm{etc.},
\end{aligned}
\]
\noindent wobei
\[
\begin{aligned}
(1)&=\frac{1-(2\alpha-1)(2\beta-1)}{2\alpha\beta}=\frac1\alpha+\frac1\beta-2,\\[.8em]
(2)&=\frac{4-2\alpha{.}\,2\beta}{4{.}\,\alpha+1{.}\,\beta+1}=\frac1{\alpha+1}+\frac1{\beta+1}-\frac22,\\[.8em]
(3)&=\frac{9-(2\alpha+1)(2\beta+1)}{6{.}\,\alpha+2{.}\,\beta+2}=\frac1{\alpha+2}+\frac1{\beta+2}-\frac23
\end{aligned}
\]
\begin{center}usw.\end{center}
\clearpage

\SourceLeaf{360}\ArithmeticHead{353}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\NumberedItem{10}
\[
\Pi(a-1)\Pi(-a)=\frac\pi{\sin a\pi},\qquad \Pi a{.}\,\Pi(-a)=\frac{a\pi}{\sin a\pi},
\]
\[
\Pi a=\frac{1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,f{.}\,f^a}{1+a{.}\,2+a{.}\,3+a\,{.}\,{.}\,{.}\,f+a}\qquad\text{für }f=\infty,
\]
\[
\begin{aligned}
&\frac{\Pi'a}{\Pi a}=-\frac1{1+a}-\frac1{2+a}-\frac1{3+a}-\frac1{4+a}\\[.7em]
&\qquad-\,{.}\,{.}\,{.}\,-\frac1{f+a}+\log f\quad[\text{für }f=\infty]
\end{aligned}
\]
\[
\frac{\Pi'(a-1)}{\Pi(a-1)}-\frac{\Pi'(-a)}{\Pi(-a)}=\pi\operatorname{cotang}a\pi.
\]
\begin{center}\rule{.2\textwidth}{.4pt}\end{center}
\clearpage

\ArithmeticHead{353}{R}{{\scriptsize ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad III.}}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{\parindent}Neben der lateinischen Bearbeitung der \emph{Disquisitiones circa seriem}, über die \textsc{Schering} in den \textls[120]{Bemerkungen} zu dem aus dem Nachlass herausgegebenen zweiten Teil dieser Abhandlung berichtet (Werke III, S. 230), verdient die vorstehende deutsche Bearbeitung derselben Abhandlung besondere Beachtung.
Sie besteht aus zwei Teilen, die aber kurz nacheinander niedergeschrieben worden sein dürften. Der erste umfasst die artt. [1.]—[7.], der zweite die artt. [8.] und [9.]; beide sind wohl auf das Jahr 1809 zu datieren.
Gegenüber den \emph{Disquisitiones} (Werke III, S. 132) fällt zunächst auf, dass die Beziehungen zwischen verwandten Reihen (siehe die Gleichungen (2) bis (29), oben S. 339—342) hier immer in der besonderen Form angegeben werden, dass für $u=F(\alpha,\beta,\gamma,x)$, eine verwandte Reihe $v$ und die zugehörigen Ableitungen $u',v'$
\[
v=Au+Bu',\quad v'=Cu+Du'
\]
\noindent angesetzt wird, wobei $A,B,C,D$ bestimmte rationale Funktionen von $x$ sind. Das ist also die Form der Transformation, durch die die Differentialgleichung (30), der $u$ genügt, in die (nach \textsc{Riemann}\textsuperscript{*})) \textls[120]{zu derselben Klasse} gehörige Differentialgleichung übergeht, der $v$ genügt.

\indent Bei der Bestimmung der in der Gleichung (31) des art. [3.] auftretenden Konstanten $A$ wird auf eine spätere Stelle verwiesen.
Nun erscheint zwar im art. [7.] die analoge Gleichung [31a] für beliebige Werte von $\alpha,\beta,\gamma$, und im art. [9.] wird diese allgemeine Konstante mithilfe der $\Pi$-Funktion dargestellt, aber ohne Beweis.
Ein Beweis findet sich im nachgelassenen art. 50. der \emph{Disquisitiones}, Werke III, S. 221.\quad Bemerkenswert ist im art. [3.] das Beispiel $\alpha=\tfrac12$, $\beta=\tfrac12$, $\gamma=1$, das dem arithmetisch-geometrischen Mittel entspricht; in diesem Fall ergibt sich $A=\tfrac1\pi$, und die Gleichung (31) ist nichts anderes als der \textls[120]{Schöne Lehrsatz}, oben S. 218, oder das \textls[120]{Theorema elegantissimum}, Werke VIII, S. 98.
Im art. [4.] wird die \textsc{Euler}'sche Gleichung (32), vgl. oben S. 329, ähnlich wie auch im nachgelassenen art. 40 der \emph{Disquisitiones}, Werke III, S. 209, hergeleitet; »eine der bemerkenswertesten Relationen« nennt sie \textsc{Gauss}, ohne übrigens \textsc{Euler} zu erwähnen.
Es folgen dann die Umwandlungen der Quotienten
\[
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}\quad\text{und}\quad\frac{F(\alpha+1,\beta,\gamma)}{F(\alpha,\beta,\gamma)}
\]
\noindent in Kettenbrüche, ganz ähnlich wie im art. 12. der \emph{Disquisitiones}, Werke III, S. 134. Die Frage der
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) B. \textsc{Riemann}, Gesammelte Werke, 2. Aufl., 1892, S. 380.\par}
\par\bigskip\noindent\small X1.\hfill45\normalsize
\clearpage\SourceLeaf{361}\ArithmeticHead{354}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Konvergenz dieser Kettenbrüche hat \textsc{Gauss} nicht erörtert, während er die Konvergenz der Reihe $F(\alpha,\beta,\gamma,x)$ insbesondere auch für den Punkt $x=1$ in der Abhandlung von 1812 genau untersucht.
Dass er aber über die formale Umformung hinaus auch die quantitative Bedeutung der Kettenbruchentwicklung erkannt hat, ergibt sich schon aus dem oben S. 237 abgedruckten Brief an \textsc{Bessel}, in dem die Eignung der dort betrachteten speziellen Kettenbrüche für die numerische Berechnung maßgeblich ist. — Wie L. W. \textsc{Thomé}\textsuperscript{*}) gezeigt hat, konvergiert der Kettenbruch, der dem Quotienten
\[
\frac{F(\alpha,\beta+1,\gamma+1)}{F(\alpha,\beta,\gamma)}
\]
\noindent entspricht, in der ganzen komplexen $x$-Ebene mit Ausnahme der reellen Werte, die nicht kleiner als 1 sind, und stellt dort den Quotienten jener Reihen beziehungsweise den ihrer analytischen Fortsetzungen innerhalb der durch den Schnitt $(1,+\infty)$ geschlitzten Ebene dar.

\indent Die artt. [5.], [6.] begründen die im Brief an \textsc{Bessel}, oben S. 237, dargelegten Entwicklungen, wobei wieder das agM. eine Rolle spielt, das diesmal auch ausdrücklich genannt wird.
Die am Schluss von art. [7.] nachträglich hinzugeschriebenen Formeln enthalten bereits die erst im art. [8.] eingeführte $\Pi$-Funktion.
In den Gleichungen I., II. des art. [8.], die mit den Gln. [100], [101] (Werke III, S. 225) gleichbedeutend sind, entspricht die angewandte Transformation von $x^2$ in $\frac{4x}{(1+x)^2}$ dem Übergang von $x=\frac ba$ zu $x_1=\frac{b_1}{a_1}$, wobei gilt:
\[
a_1=\frac{a+b}{2},\quad b_1=\sqrt{ab};
\]
\noindent vgl. auch in der Abhandlung von 1812, Werke III, S. 129, die \textls[120]{dritte} Form (»drittens ergibt sich«) der dort auftretenden Koeffizienten.
In der Gleichung IV. kann $i$ einen ganz beliebigen Wert haben.
Zu V. vergleiche man Werke III, S. 227, Gleich. [106] und S. 228, Gleich. [107].
Für den am Schluss von art. [9.] behandelten Ausnahmefall $\gamma=1$, der auch beim agM. auftritt, vgl. den nachgelassenen art. 45 der \emph{Disquisitiones}, Werke III, S. 214; für art. [10.] die artt. [18.] und ff. der \emph{Disquisitiones}, ebenda S. 144.
\par\hfill\textsc{Schlesinger.}\par
\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) \emph{Über die Kettenbruchentwicklung der Gaussschen Function} $F(\alpha,1,\gamma,x)$, \textsc{Crelles} Journal für Mathematik \textbf{66}, 1866, S. 322 und \emph{Über die Kettenbruchentwicklung des Gaussschen Quotienten} $F(\alpha,\beta+1,\gamma+1,x):F(\alpha,\beta,\gamma,x)$, ebenda \textbf{67}, 1867, S. 299; siehe auch \textsc{Riemanns} aus dem Jahr 1863 stammendes Fragment \emph{Sullo svolgimento del quoziente di due serie ipergeometriche in frazione continua infinita}, in der Bearbeitung von H. A. \textsc{Schwarz} erstmals 1876 in der 1. Auflage von \textsc{Riemanns} Gesammelten Werken veröffentlicht (2. Auflage, 1892, S. 424).\par}
\begin{center}\rule{.25\textwidth}{.4pt}\end{center}
\clearpage

\clearpage\NoSourceHead\SourceLeaf{362}
\SourceGroup{IV}
\HistoricTitle{[NACHTRÄGE ZUM ART. 6. DER ABHANDLUNG VON 1812\textsuperscript{*}).]}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze u s w, May 1809]}
\noindent{\small[S. 289]}\par
\NumberedItem{1}
\noindent\hspace*{\parindent}Zu den die Reihe
\[
1+\frac{\alpha\beta}{1{.}\,\gamma}x+\frac{\alpha\ \alpha+1{.}\,\beta{.}\,\beta+1}{1{.}\,2{.}\,\gamma{.}\,\gamma+1}xx\ \text{u.s.w.}
\]
\noindent betreffenden Relationen kann man noch Folgendes hinzufügen:
\[
\begin{aligned}
0&=\gamma(\alpha-\beta)F(\alpha,\beta,\gamma)+\beta(\gamma-\alpha)F(\alpha,\beta+1,\gamma+1)\\[.5em]
&\qquad+\alpha(\beta-\gamma)F(\alpha+1\mathpunct{.}\,\beta,\gamma),\\[.9em]
0&=\gamma(\gamma-1)F(\alpha,\beta-1,\gamma-1)+\gamma((\alpha-\beta)x-(\gamma-1))F(\alpha,\beta,\gamma)\\[.5em]
&\qquad+\beta(\gamma-\alpha)xF(\alpha,\beta+1,\gamma+1).
\end{aligned}
\]
\NumberedItem{2}
\noindent\hspace*{\parindent}Bei der Entwicklung von $(1+ff-2f\cos\varphi)^{-\theta}$ in die Reihe
\[
A_0+2A_1\cos\varphi+2A_2\cos2\varphi+2A_3\cos3\varphi+\text{u.s.w.}
\]
\noindent erhält man
\[
\begin{array}{rcl}
A_0&=&F(\theta,\theta,1,ff),\\[.8em]
A_1&=&\theta f F(\theta,1+\theta,2,ff),\\[.8em]
A_2&=&\displaystyle\frac{\theta{.}\,1+\theta}{1{.}\,2}ff F(\theta,2+\theta,3,ff),\\[.8em]
\multicolumn{3}{c}{{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}}\\[.8em]
A_n&=&\displaystyle\frac{\theta{.}\,1+\theta{.}\,2+\theta{.}\,3+\theta\,{.}\,{.}\,{.}\,n-1+\theta}{1{.}\,2{.}\,3{.}\,4\,{.}\,{.}\,{.}\,n}f^nF(\theta,n+\theta,n+1,ff).
\end{array}
\]
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) Siehe Werke III, S. 128.]\par}
\par\bigskip\hfill45\textsuperscript{*}\par
\clearpage\SourceLeaf{363}\ArithmeticHead{356}{L}{ANALYSIS.\quad NACHLASS.}
\noindent\hspace*{\parindent}Setzt man den Faktor
\[
F(\theta,n+\theta,n+1,ff)=F_n,
\]
\noindent so ergibt die [zweite] der obigen Relationen
\[
0=n(n+1)\{F_{n-1}-(1+ff)F_n\}+(n+\theta)(n+1-\theta)ffF_{n+1}.
\]
\clearpage

\NumberedItem{3}
\noindent\hspace*{\parindent}[Es ist]
\[
F_n=(1-ff)^{-\theta}+\frac{\theta(\theta-1)}{n[+1]}(1-ff)^{-\theta-1}ff-\,{.}\,{.}\,{.}.
\]

\indent Schon die Formel auf S. 46 [des Handbuchs\textsuperscript{*)}] enthält
\[
F_n=(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)
\]
\noindent und [es] bleibt also nur noch nachzuweisen, inwieweit diese Formel ihre Bedeutung behält, wenn sie divergiert.
\par\smallskip\noindent{\small[S. 290]}\par
\noindent\hspace*{\parindent}Die Herleitung der Gleichung
\[
F(\theta,n+\theta,n+1,ff)=(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)
\]
\noindent erfolgt zu diesem Zweck am besten, indem man die einzelnen Glieder der rechten Seite nach Potenzen von $ff$ entwickelt und alles, was dieselbe Potenz von $ff$ enthält, zusammenfasst. Dann erkennt man leicht die Gleichheit mit dem entsprechenden Glied der linken Seite. So lautet z. B. das Glied der linken Seite, das $f^6$ enthält,
\[
\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,
\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2}{n+1{.}\,n+2{.}\,n+3}f^6,
\]
\noindent während sich aus der rechten Seite ergibt
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent *) [Gemeint ist die Formel (oben S. 350): $F(\alpha,\beta,\gamma,x)=(1-x)^{-\alpha}F\left(\alpha,\gamma-\beta,\gamma,-\frac{x}{1-x}\right)\mathpunct{\raisebox{.35ex}{.}}$]\par}
\clearpage\SourceLeaf{364}\ArithmeticHead{357}{R}{ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad IV.}
\[
\begin{aligned}
&\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,f^6\\[.8em]
&-\frac{\theta+1{.}\,\theta+2}{1{.}\,2}{.}\,\frac{\theta{.}\,1-\theta}{1{.}\,n+1}{.}\,f^6\\[.8em]
&+\frac{\theta+2}{1}{.}\,\frac{\theta{.}\,\theta+1}{1{.}\,2}{.}\,\frac{1-\theta{.}\,2-\theta}{n+1{.}\,n+2}{.}\,f^6\\[.8em]
&-\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,\frac{1-\theta{.}\,2-\theta{.}\,3-\theta}{n+1{.}\,n+2{.}\,n+3}{.}\,f^6\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}{.}\,f^6{.}\,F(-3,1-\theta,n+1,1)\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}f^6{.}\,\frac{\Pi n{.}\,\Pi(n+2+\theta)}{\Pi(n+3)\Pi(n+\theta-1)}\\[.8em]
&=\frac{\theta{.}\,\theta+1{.}\,\theta+2}{1{.}\,2{.}\,3}\,
\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2}{n+1{.}\,n+2{.}\,n+3}[{.}\,f^6]
\end{aligned}
\]
\clearpage

\NumberedItem{4}
\noindent{\small[S. 291]}\par
\noindent\hspace*{\parindent}Setzt man
\[
\begin{aligned}
&1+\frac{\alpha\beta}{\gamma\delta}x+\frac{\alpha{.}\,\alpha+1{.}\,\beta{.}\,\beta+1}{\gamma{.}\,\gamma+1{.}\,\delta{.}\,\delta+1}xx+\text{u.s.w.}\\[.4em]
&\qquad=\psi(\alpha,\beta,\gamma,\delta,x)=P,
\end{aligned}
\]
\noindent so ist
\[
\begin{aligned}
&(\alpha\beta-(\gamma-1)(\delta-1))P+((\alpha+\beta+1)x-(\gamma+\delta-1))\frac{dP}{dx}\\[.5em]
&\qquad+(xx-x)\frac{ddP}{dx^2}\\[.8em]
&=\frac{(\alpha\beta-\gamma\delta)(\gamma-1)(\delta-1)}{\gamma\delta}\\[.5em]
&\qquad+\frac{\alpha\beta(\gamma-1)(\delta-1)((\alpha+1)(\beta+1)-(\gamma+1)\delta+1))}{\gamma{.}\,\gamma+1{.}\,\delta{.}\,\delta+1}x\\[.8em]
&=A+Bx.
\end{aligned}
\]
\noindent Schreibt man
\[
x=\frac{t}{t-1},
\]
\noindent so wird die Gleichung
\[
\begin{aligned}
&\frac{\alpha\beta-(\gamma-1)(\delta-1)}{t-1}P-((\alpha+\beta-\gamma-\delta+2)t+\gamma+\delta-1)\frac{dP}{dt}\\[.5em]
&\qquad+(tt-t)\frac{ddP}{dt^2}\\[.8em]
&=\frac{-A+(A+B)t}{(t-1)^2}\mathpunct{\raisebox{.35ex}{.}}
\end{aligned}
\]
\noindent Dieses Verfahren führt nicht auf einfache Weise zum Ziel. Wohl aber das auf S. 290 [des Handbuchs, siehe art. 3] angedeutete.
\clearpage

\clearpage\SourceLeaf{365}\ArithmeticHead{358}{L}{ANALYSIS.\quad NACHLASS.}
\NumberedItem{5}
\noindent\hspace*{\parindent}Es kommt nur darauf an, zu zeigen, dass für die Reihe[\textsuperscript{*)}]
\[
\begin{aligned}
&1-\frac{k(1-\theta)}{n+1}+\frac{k{.}\,k-1}{1{.}\,2}\,\frac{1-\theta{.}\,2-\theta}{n+1{.}\,n+2}\\[.7em]
&\qquad-\frac{k{.}\,k-1{.}\,k-2}{1{.}\,2{.}\,3}\,\frac{1-\theta{.}\,2-\theta{.}\,3-\theta}{n+1{.}\,n+2{.}\,n+3}+\text{u.s.w.},
\end{aligned}
\]
\noindent{\small[S. 292]}\par
\noindent bei der $k$ ebenso wie $n$ eine positive ganze Zahl ist und deren Summe
\[
=\frac{n+\theta{.}\,n+\theta+1{.}\,n+\theta+2\,{.}\,{.}\,{.}\,n+\theta+k-1}{n+1{.}\,n+2{.}\,n+3\,{.}\,{.}\,{.}\,n+k}=S
\]
\noindent ist, bei der Summation nur bis zum $m$-ten Glied aber $=S_m$ gesetzt wird, stets $S-S_m$ dasselbe Vorzeichen hat wie das erste weggelassene Glied. Wenn $1-\theta$ positiv ist, ist dieser Beweis sehr einfach. Denn es alternieren die Vorzeichen der Glieder der Reihe
\[
1\quad-a\quad+b\quad-c\quad+d\,{.}\,{.}\,{.}\,{.}\,{.}\,g\,{.}\,{.}\,{.}\,{.}\,{.}\,p
\]
\noindent und die Beträge der Glieder nehmen bis zu einem bestimmten Glied, z. B. $g$, zu und von da an ab. Dann ist klar, dass
\[
\begin{array}{l}
1-S\ \text{positiv und kleiner als }1,\\[.3em]
1-a-S\ \text{negativ und dem Betrag nach kleiner als }a,\\[.3em]
1-a+b-S\ \text{positiv und kleiner als }b,\\[.3em]
1-a+b-c-S\ \text{negativ usw.}
\end{array}
\]
\noindent sein wird. Dieses Argument gilt, bis man bei der Summation zu $g$ gelangt ist. Für die übrigen Glieder braucht man nur von hinten anzufangen, wobei
\begin{center}
\begin{tabular}{l}
das letzte Glied,\\
die algebraische Summe der beiden letzten,\\
die algebraische Summe der drei letzten usw.
\end{tabular}
\end{center}
\noindent eine Reihe mit alternierenden Vorzeichen bilden.
\par\smallskip\noindent{\small[S. 293]}\par
\noindent\hspace*{\parindent}Es scheint, dass sich der Beweis viel leichter führen lässt, indem man nachweist, dass aus der Gültigkeit des Satzes bis zu einem bestimmten Wert von $k$ auch seine Richtigkeit für den nächsten Wert folgt.
\par\medskip\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\small\noindent [*) In der Handschrift steht »dass wenn die Reihe«.]\par}
\clearpage

\clearpage\SourceLeaf{366}\ArithmeticHead{359}{R}{ZUR THEORIE DER REIHE $F(\alpha,\beta,\gamma,x)$.\quad IV.}
\NumberedItem{6}
\noindent\hspace*{\parindent}Nachdem dieser Satz feststeht, ist zunächst zu beachten, dass die Entwicklung von
\[
(1-ff)^{-\theta-\mu}
\]
\noindent nur Glieder mit demselben Vorzeichen enthält, sobald $\mu+\theta$ positiv geworden ist. Dann ergibt sich aus dem Hilfssatz leicht: Wird
\[
F(\theta,n+\theta,n+1,ff)=A
\]
\noindent gesetzt und [ferner]
\[
(1-ff)^{-\theta}F\left(\theta,1-\theta,n+1,-\frac{ff}{1-ff}\right)=B_\mu,
\]
\noindent wobei von $F\left(\theta,1+\theta,n+1,-\frac{ff}{1-ff}\right)$ die ersten $\mu$ Glieder summiert werden, während das nächste Glied $b_{\mu+1}$ heißt, so wird $A-B_\mu$ dasselbe Vorzeichen haben wie $b_{\mu+1}$.

\indent Dieser Hilfssatz ist übrigens ein Spezialfall des allgemeineren Satzes:

\indent Wenn $a,b,c,d$ usw. positive Größen sind und jede folgende größer ist als die vorhergehende, so hat die Summe
\[
a-kb+\frac{k\ k-1}{1{.}\,2}c-\frac{k{.}\,k-1{.}\,k-2}{1{.}\,2{.}\,3}d+\text{u.s.w.}
\]
\noindent unabhängig davon, wo man abbricht, immer dasselbe Vorzeichen wie das letzte einbezogene Glied.

\indent Man wendet dies an, indem man von hinten anfängt. Der Satz gilt auch dann, wenn die Größen $a,b,c,d$ usw. von irgendeiner Stelle an alternierende Vorzeichen haben.
\par\bigskip\begin{center}\bfseries BEMERKUNG.\end{center}
{\small
\noindent\hspace*{\parindent}Dieser Aufzeichnung (der letzten im Handbuch 19, Be) geht unmittelbar (auf S. 288 des Handbuchs) die von \textsc{Schering} in den \textls[120]{Bemerkungen}, Werke III, S. 230, erwähnte Berechnung von $\log\Pi i$ und $\Pi i$ voraus. Dass diese, wie \textsc{Schering} angibt, »\textls[120]{nach dem Jahr 1847}« anzusetzen ist, folgt daraus, dass sich auf S. 276 des Handbuchs die Zeitangabe »1847, Mai 13« findet. Natürlich gilt dieselbe Zeitbestimmung für die oben abgedruckte Aufzeichnung. Zu diesem Thema vergleiche man den art. 6. der \textit{Disquisitiones circa seriem}, Werke III, S. 128.
\par\smallskip\hfill\textsc{Schlesinger.}\par
}
\ClosingRule
\clearpage

\clearpage\SourceLeaf{367}\NoSourceHead
\HistoricTitle{BRIEFWECHSEL.}
\NumberedItem{1}
\HistoricTitle{\textsc{Gauss} an \textsc{Bessel}. Göttingen 21. October 1810.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 128--129.]}
\noindent {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad Durch Ihre Untersuchung über das Integral
\[
\int\frac{dx}{\log x}
\]
\noindent haben Sie mir eine große Freude gemacht. Ich hatte im Grunde denselben Weg eingeschlagen, bin darauf aber bei weitem nicht so weit vorangekommen wie Sie.\quad Ich setzte nämlich $x=e^y$, wodurch das Integral in
\[
\int\frac{e^y\,dy}{y}
\]
\noindent übergeht. Um dies von $y=a$ bis $y=a+t$ zu integrieren, schreibe ich
\[
\frac{e^{a+t}\,dt}{a+t}
\]
\noindent als
\[
\begin{array}{@{}r@{}r@{}r@{}r@{}l@{}}
e^a\,dt\Bigl\{\dfrac{1}{a}&+\dfrac{t}{a}&+\dfrac{tt}{2a}&+\dfrac{t^3}{6a}&+\\[6pt]
&-\dfrac{t}{aa}&-\dfrac{tt}{aa}&-\dfrac{t^3}{2aa}&-\\[6pt]
&&+\dfrac{tt}{a^3}&+\dfrac{t^3}{a^3}&+\text{etc.}\Bigr\}
\end{array}
\]
\noindent und damit das Integral
\clearpage\SourceLeaf{368}\ArithmeticHead{361}{R}{GAUSS AN OLBERS.}
\[
\begin{aligned}
=e^a\Bigl\{&\frac{1}{a}\left(t+\frac{1}{2}tt+\frac{1}{6}t^3+\text{etc.}\right)\\[6pt]
&-\frac{1}{aa}\left(\frac{1}{2}tt+\frac{1}{3}t^3+\frac{1}{6}t^4+\text{etc.}\right)\\[6pt]
&+\frac{1}{a^3}\left(\frac{1}{3}t^3+\frac{1}{4}t^4+\frac{1}{10}t^5+\text{etc.}\right)\\[4pt]
&\qquad\text{etc.}\qquad\qquad\qquad\Bigr\}
\end{aligned}
\]
\noindent wobei man die Koeffizienten von $\dfrac{1}{a},\ \dfrac{1}{aa},\ \dfrac{1}{a^3}$ usw. für bestimmte Werte von $t$ ein für alle Mal berechnen kann. Offenbar kann man $t$ auch negativ wählen, und dann stimmt das Verfahren mit Ihrem überein. Nur hatte ich mich darauf beschränkt, für $t$ die rationalen Werte $\frac{1}{2}$ und $1$ einzusetzen, und so die Integrale für $y=5,\ 6,\ 7,\ 8,\ 9,\ 10,\ 11$ bestimmt\quad {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par

\NumberedItem{2}
\HistoricTitle{\textsc{Gauss} an \textsc{Olbers}. Göttingen, 17. Oktober 1811.}
\HistoricCitation{[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1, (1900), S. 482.]}
\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\noindent\hspace*{\parindent}Meine Pallasrechnungen haben nun seit 6 Wochen ganz ruhen müssen. Ich habe mich in dieser Zeit viel mit den transzendenten Funktionen, zu denen die Integration der Gleichung
\[
(\alpha+\beta x+\gamma xx)\frac{ddy}{dx^2}+(\delta+\varepsilon x)\frac{dy}{dx}+\zeta y=0
\]
\noindent führt, beschäftigt und sehr hübsche Dinge gefunden. Die meisten transzendenten Funktionen, mit denen man sich bisher beschäftigt hat, sind darin als Spezialfälle enthalten. — Auch mit den nicht explizit darstellbaren Funktionen
\[
1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x\ \text{und}\ 1+\frac{1}{2}+\frac{1}{3}+{.}\,{.}\,{.}+\frac{1}{x}
\]
\noindent hängt diese Untersuchung zusammen.
\par

\clearpage\SourceLeaf{369}\ArithmeticHead{362}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\NumberedItem{3}
\HistoricTitle{\textsc{Gauss} an \textsc{Bessel}. Göttingen, 21. November 1811.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880, S. 151--154.]}
\noindent {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad Mit Vergnügen entnehme ich Ihrem Brief, dass Sie auch über die Fakultäten gearbeitet haben. Wahrscheinlich werden sich unsere Ansichten öfter decken. Ich arbeite nämlich gerade an einer Abhandlung für unsere Soz[ietät], die in etwa 6 Wochen abgeschlossen sein wird und die Reihe
{\small
\[
1+\frac{\alpha{.}\beta}{1{.}\gamma}x+\frac{\alpha{.}\alpha+1{.}\beta{.}\beta+1}{1{.}\,2{.}\gamma{.}\gamma+1}xx+\frac{\alpha{.}\alpha+1{.}\alpha+2{.}\beta{.}\beta+1{.}\beta+2}{1{.}\,2{.}\,3{.}\gamma{.}\gamma+1{.}\gamma+2}x^3+\text{etc.}
\]
}
\noindent betrifft und auch die Funktionen berührt, die mit \textsc{Kramps} Fakultäten[\textsuperscript{*})] zusammenhängen. Eine solche Funktion ist allerdings in die Analysis einzuführen; ich finde es aber nicht zweckmäßig, wie \textsc{Kramp} es getan hat, eine solche Funktion $a^{bIc}$ aufzunehmen, die von drei veränderlichen Größen abhängt, da man mit einer Funktion einer einzigen veränderlichen Größe, $1^{xI1}$, genauso weit kommt. Also: Das Produkt
\[
1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x=\Pi x
\]
\noindent ist die Funktion, die meiner Meinung nach in die Analysis eingeführt werden muss und auf die ebenso wie auf die von ihr abgeleiteten Funktionen
\[
\frac{d\Pi x}{\Pi x{.}\,dx}\ \text{etc.}
\]
\noindent sich unzählige Aufgaben zurückführen lassen. Will man sich aber nicht wie \textsc{Kramp} zahllosen Fehlschlüssen, Paradoxien und Widersprüchen[\textsuperscript{**})] aussetzen, so darf $1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,x$ nicht als \textls[120]{Definition} von $\Pi x$ verwendet werden, da eine solche nur dann einen bestimmten Sinn hat, wenn $x$ eine ganze Zahl ist; vielmehr muss man von einer höheren, \textls[120]{allgemein} und selbst auf imaginäre Werte von $x$ anwendbaren Definition ausgehen, von der, wie Sie zu Recht bemerken,
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe: \textit{Analyse des réfractions astronomiques et terrestres}, vom Bürger \textsc{Kramp}, Leipzig 1799, Kapitel III, Analyse des facultés numériques, S. 46 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe z. B. die von \textsc{Bessel}, \textit{Briefwechsel}, S. 200, erwähnten Stellen in \textsc{Kramps} Abhandlung: § 40, S. 56 und § 200, S. 108.]
\par}
\clearpage\SourceLeaf{370}\ArithmeticHead{363}{R}{GAUSS AN BESSEL.}
\noindent jene einen Spezialfall darstellt. Ich habe die folgende gewählt[\textsuperscript{*})]:
\[
\Pi x=\frac{1{.}\,2{.}\,3\,{.}\,{.}\,{.}\,k{.}\,k^x}{x+1{.}\,x+2{.}\,x+3\,{.}\,{.}\,{.}\,x+k},
\]
\noindent wenn $k$ gegen unendlich strebt. Ich freue mich, dass unsere Ansichten hier wie in anderen Punkten übereinstimmen.

\indent Das \textls[120]{Wesen} einer Funktion ist ihre \textls[120]{Bestimmtheit}, und darauf beruht die wichtigste Anforderung an eine gute Definition. Höchst verwerflich ist daher eine Definition durch eine ihrer Natur nach divergierende Reihe wie bei \textsc{Kramp}s $\Gamma x$[\textsuperscript{**})], das
\[
=\log\Pi\frac{1}{x}+\left(\frac{1}{x}+\frac{1}{2}\right)\log x+\frac{1}{x}-\frac{1}{2}\log2\pi.
\]
\noindent Eine Reihe, die nicht immer konvergiert, wie meine obige, kann auch nur innerhalb der Grenzen, in denen sie konvergiert, als Definition gelten, und die Frage, was aus der Funktion werden soll\textsuperscript{***}), wenn man ihr Argument diese Grenzen überschreiten lässt, kann erst dann beantwortet werden, wenn ein höheres
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) In Wirklichkeit geht diese Definition der Funktion $\Pi x$ auf \textsc{Euler} zurück, der sich im Brief an \textsc{Goldbach} vom 13. Oktober 1729 (P. H. \textsc{Fuss}, \textit{Correspondance mathématique et physique} I, St Pétersbourg 1843, S. 3) und in den \textit{Institutiones calculi differentialis} II, 1755, cap. XVII, Opera omnia ser. I, vol. 10, S. 641 zur Definition von $x!$ des unendlichen Produkts
\[
\frac{1^{1-x}{.}\,2^x}{1+x}\cdot\frac{2^{1-x}{.}\,3^x}{2+x}\cdot\frac{3^{1-x}{.}\,4^x}{3+x}\ \mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}
\]
\noindent bedient. \textsc{Gauss} weist (\textit{Disquisitiones circa seriem}, art. 20, Werke III, S. 145, 146) selbst — allerdings ohne \textsc{Euler} zu nennen — auf die Identität seiner Definition von $\Pi x$ mit der von \textsc{Euler} gegebenen hin.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe a. a. O. § 179, S. 102, wo $\Gamma y$ durch die Reihe
\[
\beta y+\tfrac{1}{3}\delta y^3+\tfrac{1}{5}\zeta y^5+\tfrac{1}{7}\vartheta y^7+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}
\]
\noindent definiert wird, in der nach § 129, 130, S. 85
\[
\beta=\tfrac{1}{1\,2},\quad\delta=-\tfrac{1}{1\,2\,0},\quad\zeta=\tfrac{1}{2\,5\,2},\quad\vartheta=-\tfrac{1}{2\,4\,0},\,{.}\,{.}\,{.}
\]
\noindent also
\[
\beta=\tfrac{1}{2}\mathfrak A,\quad\delta=-\tfrac{1}{4}\mathfrak B,\quad\zeta=\tfrac{1}{6}\mathfrak C,\quad\vartheta=-\tfrac{1}{8}\mathfrak D,\,{.}\,{.}\,{.},
\]
\noindent wobei $\mathfrak A,\mathfrak B,\mathfrak C,\mathfrak D,\,{.}\,{.}\,{.}$ die \textsc{Bernoulli}-Zahlen sind; vgl. den art. 20. der \textit{Disquisitiones circa seriem}, Werke III, S. 152.]
\par}
\noindent\hspace*{\parindent}\textsuperscript{***}) Man sollte überhaupt nie vergessen, dass die Funktionen, wie alle mathematischen Begriffskonstruktionen, nur unsere eigenen Geschöpfe sind und dass man dort, wo die Definition, von der man ausgegangen ist, keinen Sinn mehr hat, eigentlich nicht fragen soll: »\textls[120]{Was ist?}«, sondern: »Was \textls[120]{ist zweckmäßig anzunehmen}, damit ich immer konsequent bleiben kann?« So z. B. das Produkt aus $-\mathord{\cdot}-.$
\par\smallskip\hfill46\textsuperscript{*}\par
\clearpage\SourceLeaf{371}\ArithmeticHead{364}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent Prinzip zur Definition gefunden ist, wie bei meiner Reihe die Differentialgleichung
\[
0=\alpha\beta P-(\gamma-(\alpha+\beta+1)x)\frac{dP}{dx}-(x-xx)\frac{ddP}{dx^2}\ \text{*)}.
\]
\noindent Auf die gleiche Weise fallen alle Paradoxien, die einige Mathematiker bei den Logarithmen gefunden haben, von selbst weg, wenn man nicht von der gewöhnlichen Definition $\mathrm{basis}^{\mathrm{logar.}}=\text{Zahl}$ ausgeht, die eigentlich nur dann recht befriedigend ist, wenn der Exponent eine ganze Zahl ist, und ganz [und gar] keinen Sinn ergibt, wenn der Exponent sogar imaginär werden soll — sondern jede Größe, die, in der Reihe
\[
1+x+\tfrac{1}{2}xx+\tfrac{1}{6}x^3+\text{etc.}\,{.}\,{.}\,{.}
\]
\noindent für $x$ subst[ituiert], ihr den Wert $A$ gibt, Logarithmus von $A$[\textsuperscript{**})] \textls[120]{nennt}; wie ich mit Vergnügen sehe, hat der Portugiese \textsc{Acunha}[\textsuperscript{***})] diese Definition tatsächlich gewählt — in einer schlechten Rez[ension] in unseren Gel[ehrten] Anz[eigen $\dagger$)] wurde er deswegen getadelt —, aber freilich die nötigen Beweise für die allgemeine Gültigkeit von
\[
(1+x+\tfrac{1}{2}xx\,{.}\,{.}\,{.})(1+y+\tfrac{1}{2}yy\,{.}\,{.}\,{.})=1+(x+y)+\tfrac{1}{2}(x+y)^2+{.}\,{.}\,{.}
\]
\noindent nur schlecht geführt, nämlich bloß durch Induktion, obwohl es \textls[120]{so sehr} leicht ist, das streng zu beweisen.

\indent So wie es mir immer Vergnügen macht, in wesentlichen Dingen mit Ihnen, lieber \textsc{Bessel}, übereinzustimmen, so kann ich nicht leugnen, dass ich auch mit Vergnügen bemerke, wenn sich unsere Ansichten bei Kleinigkeiten decken, die eher nur Geschmackssache sind. Noch heute las ich Ihre Rezension
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Nach der \textls[120]{jedem} reellen oder imaginären Wert von $x$ durch einen \textls[120]{stetigen} Übergang von $x=0$ aus, ohne $x=1$ zu berühren (was über imaginäre Zwischenwerte möglich ist), ein, gewöhnlich mehrere, ja unendlich viele Werte von $P$ entsprechen.
\par{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) In der Handschrift steht $x$ statt $A$.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{José Anastasio da Cunha}, \textit{Principios Mathematicos}, Lisboa 1790. \textsc{Gauss} kannte wahrscheinlich die Übersetzung \textit{Principes Mathématiques} des verstorbenen \textsc{J.-A. da Cunha}, wörtlich aus dem Portugiesischen übersetzt von \textsc{J. M. d’Abreu}, Bordeaux 1811, siehe Buch IX, S. 117 ff., wo die Potenzen und Logarithmen in dem von \textsc{Gauss} angegebenen Sinn behandelt werden.]
\par\noindent\hspace*{\parindent}[$\dagger$) Göttingische Gelehrte Anzeigen 1811, 181. Stück, S. 1801, siehe besonders S. 1804--1805; diese Rezension bezieht sich auf die französische Übersetzung des betreffenden Werks.]
\par}
\clearpage\SourceLeaf{372}\ArithmeticHead{365}{R}{GAUSS AN BESSEL.}
\noindent zu \textsc{Cagnoli} in der Jen[aischen] A[llgemeinen] L[iteraturzeitung\textsuperscript{*})], wobei es mich freute, dass Sie sich gegen das widerwärtige $\sim$ aussprechen. Auch stört mich jedes Mal das gar nicht der Analogie entsprechende $\sin^2\varphi$, obwohl es auch \textsc{Laplace} verwendet; fürchtet man, dass $\sin\varphi^2$ zweideutig werden könnte (was doch vielleicht nie oder höchst selten vorkäme, wenn man von $\sin(\varphi^2)$ spräche), nun, so schreibe man $(\sin\varphi)^2$, aber nicht $\sin^2\varphi$, was der Analogie nach nur $\sin(\sin\varphi)$ bedeuten sollte. Noch unausstehlicher ist mir das barbarische, den Franzosen nachgeäffte »\textls[120]{Sei} $a=b$«. Das sind freilich alles nur belanglose Kleinigkeiten, aber wenn mir bei einer analytischen Ausführung Eleganz immer ein wohltuender Genuss ist, so möchte ich auch, dass am äußeren Kleid nichts mein Auge beleidigt.\quad {.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Jahrgang 1811, Nr. 206, 207, \textit{Recensionen von Fr. W. Bessel}, herausgegeben von \textsc{Engelmann}, Leipzig 1878, S. 138; die Rezension bezieht sich auf die \textit{Trigonométrie rectiligne et sphérique} von \textsc{Antoine Cagnoli}, aus dem Italienischen übersetzt von \textsc{N. M. Chompré}, 2\textsuperscript{de} éd., Paris 1808.]
\par}

\NumberedItem{4}
\HistoricTitle{\textsc{Gauss} an \textsc{Bessel}. Göttingen, den 18. Dezember 1811.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}. Leipzig 1880, S. 155.]}
\noindent\hspace*{\parindent}Seit einigen Tagen liegt mir endlich das \textls[120]{Königsberger Archiv}, das ich mir bestellt hatte, vor. Mit großem Interesse habe ich Ihren ersten Aufsatz[\textsuperscript{**})], liebster \textsc{Bessel}, gelesen und den anderen[\textsuperscript{***})] wenigstens fürs Erste durchgeblättert. Der erste Aufsatz und die schönen Hilfsmittel, die er bietet, um li für große Zahlen zu berechnen, sind mir jetzt umso willkommener, da ich vor Kurzem eine schöne, in diesem Jahr in Deventer erschienene Faktorentafel von \textsc{Chernac}[$\dagger$)] bis $1\,020\,000$ erhalten habe, aus der ich nach und nach die Primzahlen in Zehntausenderabschnitten abzählen lassen will, um sie
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Untersuchung der durch das Integral $\displaystyle\int\frac{dx}{lx}$ ausgedrückten transcendenten Function}, Königsberger Archiv für Naturwissenschaften und Medicin \textbf{1}, 1812, S. 1, \textsc{Fr. W. Bessels} Abhandlungen II, Leipzig 1876, S. 330.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textit{Über die Theorie der Zahlenfacultäten}, Königsberger Archiv u.s.w. \textbf{1}, 1812, S. 241, \textsc{Fr. W. Bessels} Abhandlungen II, 1876, S. 342.]
\par\noindent\hspace*{\parindent}[$\dagger\dagger$) \textit{Cribrum Arithmeticum sive tabula continens numeros primos etc.}, zusammengestellt von \textsc{Ladislaus Chernac}, einem Pannonier, Daventriae 1811, vgl. auch \textsc{Gauss}’ Besprechung dieses Werks, Gött. Gel. Anzeigen 1812, S. 477, Werke II, S. 181.]
\par}
\clearpage\SourceLeaf{373}\ArithmeticHead{366}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent mit dem Wert des Integrals
\[
\int\frac{e^x-1}{x}dx
\]
\noindent von $x=0$ an gerechnet zu vergleichen[\textsuperscript{*})]. Sie haben mir gegenüber den Wunsch erkennen lassen, ich möge diese Aufsätze in unseren Gel[ehrten] Anz[eigen] besprechen: Unsere Freundschaft, lieber \textsc{Bessel}, macht es mir zur Pflicht, mich, bevor ich das tue, schriftlich mit Ihnen über den einen oder anderen Punkt auszutauschen, in dem meine Ansicht nicht ganz mit Ihrer übereinstimmt. Nehmen Sie also die folgenden Bemerkungen wohlwollend auf und teilen Sie mir Ihre Meinung dazu ebenso freimütig und offen mit, wie ich Ihnen meine mitteile. Ich glaube, aus einer Ihrer beiläufigen Äußerungen schließen zu können, dass wir beide einen Grundsatz teilen: »Es gibt in der Mathematik keine wirklichen Kontroversen«, und so zweifle ich nicht daran, dass wir uns durch den gegenseitigen Austausch unserer Ideen schon verständigen werden.

\indent Zunächst würde ich jemanden, der eine neue Funktion in die Analysis einführen will, um eine Erklärung bitten, ob er sie ausschließlich auf reelle Größen (reelle Werte des Arguments der Funktion) angewandt wissen will und die imaginären Werte des Arguments gleichsam nur als ein lästiges Anhängsel ansieht oder ob er sich meinem Grundsatz anschließt, dass man im Reich der Größen die imaginären $a+b\surd{-1}=a+bi$ als den reellen gleichberechtigt ansehen muss. Hier geht es nicht um praktischen Nutzen; für mich ist die Analysis vielmehr eine eigenständige Wissenschaft, die durch die Vernachlässigung jener fiktiven Größen außerordentlich an Schönheit und Geschlossenheit verlieren und sich ständig gezwungen sehen würde, Wahrheiten, die sonst allgemein gelten, mit höchst lästigen Einschränkungen zu versehen. Ich glaube voraussetzen zu müssen, dass Sie mir in diesem Punkt im Wesentlichen zustimmen, da schon Ihre Erklärungen im Artikel 18.[\textsuperscript{**})] zeigen, dass Sie sich den Weg zu Untersuchungen über $\operatorname{li}(a+bi)$ keineswegs versperren wollen. Was soll man sich nun unter $\int\varphi x{.}\,dx$ für $x=a+bi$ vorstellen? Wenn man von klaren Begriffen ausgehen will, muss man offenbar annehmen, dass $x$ in unendlich kleinen Inkrementen (jeweils von der Form $a+\beta i$) von
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Vgl. hierzu die in Werke II, S. 435 abgedruckte \textit{Tafel der Frequenz der Primzahlen} und den Brief an \textsc{Encke} vom 24. Dezember 1849, ebenda S. 444 ]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe \textsc{Fr. W. Bessels} Abhandlungen II, Leipzig 1876, S. 341, 1. Spalte.]
\par}
\clearpage\SourceLeaf{374}\ArithmeticHead{367}{R}{GAUSS AN BESSEL.}
\noindent dem Wert, für den das Integral 0 sein soll, bis zu $x=a+bi$ übergeht, und dann summiert man alle $\varphi x{.}\,dx$. Damit ist die Bedeutung vollständig festgelegt. Nun kann der Übergang aber auf unendlich viele Arten erfolgen: So wie man sich das ganze Reich aller reellen Größen durch eine unendliche Gerade [dargestellt] vorstellen kann, so kann man sich das \textls[120]{ganze} Reich \textls[120]{aller} Größen, der reellen und der imaginären Größen, durch eine unendliche Ebene veranschaulichen, in der jeder durch die Abszisse $=a$ und die Ordinate $=b$ bestimmte Punkt gleichsam die Größe $a+bi$ repräsentiert. Der stetige Übergang von einem Wert von $x$ zu einem anderen $a+bi$ erfolgt demnach entlang einer Kurve und ist daher auf unendlich viele Arten möglich.

\indent Ich behaupte nun, dass das Integral $\int\varphi x{.}\,dx$ bei zwei verschiedenen Übergängen immer denselben Wert annimmt, wenn innerhalb des Gebiets, das die beiden die Übergänge darstellenden Kurven einschließen, nirgends $\varphi x=\infty$ gilt. Das ist ein schöner Lehrsatz\textsuperscript{*}), dessen nicht besonders schwierigen Beweis ich bei passender Gelegenheit geben werde. Er hängt mit anderen schönen Wahrheiten über Reihenentwicklungen zusammen. Der Übergang zu jedem Punkt lässt sich immer ausführen, ohne jemals eine Stelle zu berühren, an der $\varphi x=\infty$ gilt. Ich verlange daher, dass man solchen Punkten ausweicht, an denen der ursprüngliche Grundbegriff von $\int\varphi x{.}\,dx$ offenbar seine Klarheit verliert und leicht zu Widersprüchen führt. Übrigens ist daraus zugleich klar, wie eine durch $\int\varphi x{.}\,dx$ erzeugte Funktion für ein und denselben Wert von $x$ mehrere Werte haben kann: Beim Übergang dorthin kann man nämlich einen solchen Punkt, an dem $\varphi x=\infty$[\textsuperscript{**})] gilt, entweder gar nicht, einmal oder mehrmals umlaufen. Definiert man z. B. $\log x$ durch
\[
\int\frac{1}{x}\cdot dx,
\]
\noindent ausgehend von $x=1$, so gelangt man zu $\log x$ entweder, ohne den Punkt $x=0$ einzuschließen, oder indem man ihn einmal oder mehrmals umläuft; jedes Mal kommt dann die Konstante $+2\pi i$ oder $-2\pi i$ hinzu: So sind die
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Eigentlich wird hierbei noch vorausgesetzt, dass $\varphi x$ selbst eine einwertige Funktion von $x$ ist oder dass zumindest für ihren Wert innerhalb jenes ganzen Gebiets nur ein einziges System von Werten ohne Unterbrechung der Stetigkeit angenommen wird.
\par{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) In der Handschrift steht $x=\infty$.]
\par}
\clearpage\SourceLeaf{375}\ArithmeticHead{368}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent verschiedenen Logarithmen jeder Zahl ganz klar. Kann $\varphi x$ für keinen endlichen Wert von $x$ unendlich werden, so ist das Integral immer nur eine einwertige Funktion. Das ist z. B. der Fall für
\[
\varphi x=\frac{e^x-1}{x},
\]
\noindent so dass
\[
\int\frac{e^x-1}{x}dx
\]
\noindent gewiss eine einwertige Funktion von $x$ ist, deren Wert durch die \textls[120]{immer} konvergierende Reihe dargestellt wird, die also stets eine und nur eine Bedeutung hat:
\[
x+\frac{1}{4}xx+\frac{1}{18}x^3+\frac{1}{96}x^4+\text{etc.}
\]
\noindent Ich wünschte, Herr \textsc{Soldner} hätte, da er nun einmal eine neue Funktion einführen wollte[\textsuperscript{*})], statt seines
\[
\operatorname{li}x=\int\frac{dx}{\log x}
\]
\noindent lieber jene gewählt, da eine einwertige Funktion stets als unvergleichlich klassischer und einfacher anzusehen ist als eine mehrwertige, zumal $\log x$ selbst schon eine mehrwertige Funktion ist. Es wäre vielleicht gut, auch für
\[
\int\frac{e^x-1}{x}dx
\]
\noindent oder wenigstens für
\[
\int\frac{e^x dx}{x}
\]
\noindent ein eigenes Zeichen und einen eigenen Namen einzuführen, umso mehr, als bei den Aufgaben aus der Physik [, die] auf $\operatorname{li}x$ führen, gewöhnlich $x$ selbst eine Exponentialgröße ist. Wenn man die Wahrheiten über \textsc{Soldners} li auf mein
\[
\int\frac{e^x dx}{x}\mathpunct{\raisebox{.35ex}{,}}
\]
\noindent das ich der Kürze halber einmal mit $\operatorname{Ei}x$, »Exponentiallogarithmen«, bezeichnen will,
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Johann Georg} v. \textsc{Soldner}, \textit{Théorie et tables d’une nouvelle fonction transcendante}, München 1809.]
\par}
\clearpage\SourceLeaf{376}\ArithmeticHead{369}{R}{GAUSS AN BESSEL.}
\noindent übertragen will, dann ist die Integration so zu wählen, dass Ei für eine reelle negative unendliche Größe verschwindet.

\indent Ich habe all dies vorausgeschickt, um meine Ansicht zu begründen, dass ich \textsc{Euler} zustimmen muss, wenn er sagt[\textsuperscript{*})], dass
\[
\int\frac{dx}{\log x}\mathpunct{\raisebox{.35ex}{,}}
\]
\noindent falls es für $x<1$ als reell angenommen wird, für Werte $>1$ notwendigerweise nichtreelle Werte annimmt. Ihre Differenz zu den reellen, die \textsc{Mascheroni}[\textsuperscript{**})], \textsc{Soldner} und Sie ihm zuschreiben, ist $=\pi i$ oder $3\pi i$ oder $5\pi i$ usw. Den Übergang durch $x=1$ lasse ich nicht zu; man könnte auf ganz ähnliche Weise beweisen, dass $\log-x=\log+x$ (ein Satz, den man gelten lassen kann, wenn man sich auf reelle Größen beschränkt, der aber sofort wegfallen muss, wenn man dem Bereich aller Größen nach meinem obigen Grundsatz zwei Dimensionen zuschreibt). Setzen Sie $\operatorname{li}x$ für irgendeinen Wert von $x$ zwischen 0 und 1 als reell an – gut! Aber welche Werte wollen Sie nun
\[
\begin{gathered}
\operatorname{li}(0{,}5+0{,}001i),\quad\operatorname{li}(0{,}6+0{,}001i),\\
\operatorname{li}(0{,}7+0{,}001i),\quad\operatorname{li}(0{,}8+0{,}001i),\\
\operatorname{li}(0{,}9+0{,}001i),\quad\operatorname{li}(1{,}0+0{,}001i),\\
\operatorname{li}(1{,}1+0{,}001i)\ \text{etc. bis}\ \operatorname{li}(1{,}5+0{,}001i)
\end{gathered}
\]
\noindent zuschreiben? Nichtreelle, ohne Zweifel, aber sie sollen doch dem Gesetz der Stetigkeit folgen, und nirgends soll es einen unvermittelten Sprung geben? Gehen Sie dann von $\operatorname{li}(1{,}5+0{,}001i)$, indem Sie den imaginären Anteil $0{,}001i$ bis auf 0 abnehmen lassen, [zu $\operatorname{li}1{,}5$] über, so gelangen Sie \textls[120]{gewiss nicht} zu einem reellen Wert von $\operatorname{li}1{,}5$, sondern zu einem mit dem Zusatz $-\pi i$.\quad Zu dem, was Sie als Beweis gegen \textsc{Euler} und mich anführen, habe ich anzumerken: 1) Sie sagen: Soll $\operatorname{li}x$ im gesamten Bereich reell werden, so muss man usw. Doch das Sollen hängt ja nicht von uns ab, wenn die Stetigkeit nicht ohne Grund aufgehoben werden darf, und es soll ja gerade bewiesen werden, dass es im gesamten Bereich als reell angenommen werden darf. 2) Allerdings ist
\[
\int\frac{dy}{y}
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Institutiones calculi integralis} I, 1768, § 228, L. \textsc{Euleri} Opera omnia, ser. I, vol. 11, S. 128.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textsc{Lorenzo Mascheroni}, \textit{Adnotationes ad calculum integralem Euleri}, Ticini, 1790, Anmerkung I, wieder abgedruckt in L. \textsc{Euleri} Opera omnia, ser. I, vol. 11, siehe dort S. 432.]
\par}
\noindent X1.\hfill47\par
\clearpage\SourceLeaf{377}\ArithmeticHead{370}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent sowohl $\log y$ als auch $\log-y$, aber nie beides zugleich, sondern Ersteres, wenn man das Integral bei $y=1$ beginnen lässt, und Letzteres, wenn es bei $y=-1$ beginnt; das zweite Integral ist ebenso wie das erste im allgemeinen Ausdruck $\log y+C$ enthalten, wenn man im ersten Fall $C=0$, im zweiten Fall $C=\pm\pi i$ oder $\pm3\pi i$ usw. setzt. Es trifft aber durchaus zu, dass \textsc{Eulers} Bemerkung insofern berichtigt werden muss, als $C$ keineswegs unendlich wird, wenn das Integral bei $z=0$ beginnen soll[\textsuperscript{*})]. — Meiner Ansicht nach darf man also nicht setzen
\[
\int\frac{dx}{\log x}=C+l(\pm lx)+\text{etc.},
\]
\noindent sondern muss sich entweder für $l(+lx)$ oder für $l(-lx)$ aussprechen, sich aber eindeutig auf nur eines von beiden festlegen. —

\indent Übrigens glaube ich, dass die Ausweitung der Untersuchungen auf nichtreelle Argumente zu höchst interessanten Ergebnissen führen wird. Doch möchte ich aus den oben angeführten Gründen lieber die Funktion
\[
\int\frac{e^x-1}{x}dx
\]
\noindent als
\[
\int\frac{dx}{\log x}
\]
\noindent wählen, weil ich vermute, dass die erste elegantere Ergebnisse liefern wird. So möchte ich zum Beispiel sehr gern wissen, ob diese Funktion oder, was dasselbe ist, die Reihe
\[
x+\frac{1}{4}xx+\frac{1}{18}x^3+\text{etc.}
\]
\noindent für gewisse endliche Werte von $x$ der Form $a+bi$ wohl 0 werden kann. Mit Gewissheit kann ich das noch nicht behaupten, obwohl es mir sehr wahrscheinlich erscheint. Gibt es solche Werte (dann gewiss unendlich viele), so werden das sehr bemerkenswerte Größen sein, und die ganze Reihe wird sich in unendlich viele Faktoren der Form $(1+2ax+\beta xx)$ zerlegen lassen[\textsuperscript{**})]. —

\indent Zu ein paar anderen Kleinigkeiten kann ich diesmal nur einige Worte hinzufügen. Ich hätte mir gewünscht, dass Sie etwas ausführlicher (pag. 6[\textsuperscript{***})] am
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe \textit{Institutiones calculi integralis} I, a. a. O.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Vgl. den auf S. 374 folgenden Brief an \textsc{Bessel} vom 5. Mai 1812.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{Fr. W. Bessel}, Abhandlungen II, 1876, S. 331, 1. Spalte.]
\par}
\clearpage\SourceLeaf{378}\ArithmeticHead{371}{R}{GAUSS AN LAPLACE.}
\noindent Ende der Anmerkung) gezeigt hätten, wie sich die \textls[120]{allgemeine Gültigkeit} des Gesetzes des Kettenbruchs \textls[120]{nach dem von Ihnen angedeuteten Verfahren} ergibt. Die Konstante $0{,}577\,{.}\,{.}\,{.}$ hatte ich schon vor längerer Zeit mit einer Genauigkeit von 23 Stellen auf zwei Wegen aus 10 und 20 Gliedern berechnet und einen Wert erhalten, der von der 20\textsuperscript{sten} Stelle an von \textsc{Mascheroni}s Angabe abweicht, nämlich $\overset{\scriptscriptstyle18}{0}60653$[\textsuperscript{*})]; ich glaube, dass meine Zahl die richtige ist, habe aber die Rechnungen selbst nicht aufbewahrt. — In meiner Abhandlung, die nun bald abgeschlossen sein wird, werden Sie Berührungspunkte mit verschiedenen Ihrer Untersuchungen finden. — Die Herleitungen in Artikel 17.[\textsuperscript{**})], die sich auf divergierende Reihen und divergierende unendliche Produkte stützen, also einem stets etwas rutschigen Weg folgen, dürften doch wohl noch Raum für einige Bedenken lassen. —\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe \textsc{Mascheroni}, a. a. O. S. 431; die zwanzigste, einundzwanzigste und zweiundzwanzigste Stelle sind bei \textsc{Mascheroni} in der Tat fehlerhaft, dagegen sind von der dreiundzwanzigsten Stelle an die Ziffern richtig, bis auf die letzte (zweiunddreißigste), die um eine Einheit erhöht werden muss. Man wird daher bei \textsc{Mascheroni} einen \textls[120]{Druck}fehler vermuten. Die von \textsc{Gauss} hier als 3 angegebene dreiundzwanzigste Stelle lautet richtig 1; vgl. auch \textit{Disquisitiones circa seriem} art. 31, Werke III, S. 154, Text und Fußnote. Die bei \textsc{Mascheroni} fehlerhaften Ziffern hat auch \textsc{Soldner} a. a. O. S. 13 richtig angegeben.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textsc{Fr. W. Bessel}, Abhandlungen II, 1876, S. 340, 1. Spalte.]
\par}

\NumberedItem{5}
\HistoricTitle{\textsc{Gauss} an \textsc{Laplace}.}
\begin{flushright}\bfseries Göttingen, den 30. Januar 1812\end{flushright}
\noindent\hspace*{.22\linewidth}{\bfseries Mein Herr}\par\smallskip
\noindent\hspace*{\parindent}Ich danke Ihnen tausendmal für die beiden Abhandlungen, die Sie mir zu senden die Ehre erwiesen haben[\textsuperscript{***})] und die ich in diesen Tagen erhalten habe. Die Funktionen, die Sie darin behandeln, ebenso wie die Fragen der Wahrscheinlichkeit, über die Sie ein großes Werk vorbereiten, üben einen großen Reiz auf mich aus, obwohl ich selbst über die letzteren wenig gearbeitet habe. Ich erinnere mich jedoch an eine merkwürdige Aufgabe, mit der ich mich vor 12 Jahren beschäftigt habe, die ich damals aber nicht zu meiner Zufriedenheit zu lösen vermochte[$\dagger$)]. Vielleicht geruhen Sie,
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{***}) Es handelt sich wohl um die beiden folgenden Abhandlungen von \textsc{Laplace}: \textit{Mémoire sur les approximations des formules qui sont fonctions de très grands nombres et sur leur application aux probabilités}, Mémoires de l’Académie des Sciences \textbf{10} (1809), Paris 1810, S. 353 und \textit{Mémoire sur les intégrales définies et sur leur application aux probabilités etc.}, ebenda \textbf{11} (1810), Paris 1811, S. 279.]
\par\noindent\hspace*{\parindent}[$\dagger$) Siehe die Tagebuchaufzeichnung Nr. 113 vom 25. Oktober 1800.]
\par}
\par\noindent\hfill 47\textsuperscript{*}\par
\clearpage\SourceLeaf{379}\ArithmeticHead{372}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent sich einige Augenblicke damit zu beschäftigen: In diesem Fall bin ich sicher, dass Sie eine vollständigere Lösung finden werden. Hier ist sie. Es sei $M$ eine unbekannte Größe zwischen den Grenzen 0 und 1, für die alle Werte entweder gleich wahrscheinlich sind oder mehr oder weniger nach einem gegebenen Gesetz: Man nehme an, sie sei in einen Kettenbruch verwandelt
\[
M=\frac{1}{a'+\dfrac{1}{a''+\text{etc.}}}
\]

\indent Wie groß ist die Wahrscheinlichkeit, dass, wenn man in der Entwicklung bei einem endlichen Glied $a^{(n)}$ anhält, der folgende Bruch
\[
\frac{1}{a^{(n+1)}+\dfrac{1}{a^{(n+2)}+\text{etc.}}}
\]
\noindent zwischen den Grenzen 0 und $x$ liegt? Ich bezeichne sie mit $P(n,x)$ und habe, wenn ich für $M$ alle Werte als gleich wahrscheinlich annehme,
\[
P(0,x)=x;
\]
\noindent $P(1,x)$ ist eine transzendente Funktion, abhängig von der Funktion
\[
1+\frac{1}{2}+\frac{1}{3}+{.}\,{.}\,{.}+\frac{1}{x}
\]
\noindent die \textsc{Euler} inexplikabel nennt und über die ich soeben mehrere Untersuchungen in einer Abhandlung vorgelegt habe, die unserer Gesellschaft der Wiss[enschaften] eingereicht wurde und bald gedruckt wird[\textsuperscript{*})]. Für die Fälle aber, in denen $n$ größer ist, scheint der genaue Wert von $P(n,x)$ nicht zu bewältigen. Jedoch habe ich durch sehr einfache Überlegungen gefunden, dass für unendliches $n$ gilt
\[
P(n,x)=\frac{\log(1+x)}{\log 2}.
\]
\noindent Aber die Bemühungen, die ich bei meinen Untersuchungen unternommen habe, um
\[
P(n,x)-\frac{\log(1+x)}{\log 2}
\]
\noindent für einen sehr großen, aber nicht unendlichen Wert von $n$ anzugeben, sind erfolglos geblieben.
\par\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Disquisitiones circa seriem etc.}, der Gesellschaft der Wissenschaften vorgelegt am 30. Januar 1812, Werke III, S. 123; siehe insbesondere S. 154 ff.]
\par}
\clearpage\SourceLeaf{380}\ArithmeticHead{373}{R}{GAUSS AN LAPLACE.}
\noindent\hspace*{\parindent}Ich habe die Methode der kleinsten Quadrate seit dem Jahr 1795 angewandt, und ich finde in meinen Papieren, dass der Juni 1798 der Zeitpunkt ist, zu dem ich sie mit den Grundsätzen der Wahrscheinlichkeitsrechnung in Verbindung gebracht habe: Eine Notiz darüber findet sich in einem Tagebuch, das ich seit dem Jahr 1796 über meine mathematischen Beschäftigungen geführt habe und das ich in diesen Tagen Herrn \textsc{de Lindenau}[\textsuperscript{*})] gezeigt habe.

Meine \textls[120]{häufigen} Anwendungen dieser Methode datieren jedoch erst seit dem Jahr 1802; seit dieser Zeit verwende ich sie sozusagen täglich in meinen astronomischen Rechnungen über die neuen Planeten. Da ich mir seit dieser Zeit vorgenommen hatte, alle Methoden, deren ich mich bedient habe, in einem umfangreichen Werk zu vereinigen (das ich 1805 begonnen habe und dessen zunächst deutsches Manuskript 1806 vollendet war, das ich aber auf die Bitte von Herrn \textsc{Perthes} hin später ins Lateinische übersetzt habe; der Druck hat 1807 begonnen und ist erst 1809 beendet worden[\textsuperscript{**})]), habe ich mich nicht beeilt, ein losgelöstes Stück daraus zu veröffentlichen; so ist mir Herr \textsc{Legendre} zuvorgekommen. Im Übrigen hatte ich ebendiese Methode schon lange vor der Veröffentlichung des Werkes von Herrn \textsc{Legendre}[\textsuperscript{***})] mehreren Personen mitgeteilt, unter anderen 1803 Herrn \textsc{Olbers}, der sich gewiss daran erinnern muss. Konnte ich also in meiner \textit{theorie des mouvement\textup{[s]} des planetes} von der Methode der kleinsten Quadrate, die ich seit 7 Jahren tausend und abertausend Mal angewandt hatte, deren Theorie ich im 3\textsuperscript{ten} Abschnitt des II.\textsuperscript{Buches} dieses Werkes[$\dagger$)], wenigstens auf Deutsch, lange bevor ich das Werk von Herrn \textsc{Legendre} gesehen hatte, entwickelt hatte — ich sage, konnte ich von diesem Prinzip, das ich mehreren meiner Freunde schon 1803 als Teil des Werkes angekündigt hatte, das ich vorbereitete, — als von einer \textls[120]{entlehnten Methode} des Herrn \textsc{Legendre} sprechen? Ich hatte keine Vorstellung davon, dass
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Es handelt sich hier um die Aufzeichnung des \textit{Tagebuchs} Nr. 88 vom 17. Juni 1798; siehe auch den Brief an \textsc{Olbers} vom 24. Januar 1812, Werke VIII, S. 140. Vgl. zum Folgenden überhaupt die Werke VIII, S. 136—141 abgedruckten Veröffentlichungen und Briefstellen, wo übrigens S. 138 und S. 139 das Jahr 1794 — nicht wie im Text und in der \textit{Theoria motus}, art. 186, Werke VII, S. 253, 1795 — als dasjenige angegeben ist, seitdem \textsc{Gauss} die Methode der kleinsten Quadrate angewandt hatte.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Theoria motus corporum coelestium}, Hamburgi 1809, Werke VII (1906), S. 1.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textsc{A. M. Legendre}, \textit{Nouvelles Méthodes pour la détermination des orbites des comètes}, Paris 1806, datiert vom 6. März 1805; \textsc{Abbe} hat 1871 noch auf eine zweite vor der \textit{Theoria motus} erschienene Arbeit verwiesen, nämlich auf die des Amerikaners \textsc{Adrain}: \textit{Research concerning the probabilities of the errors wich happen in making observations}, The Analyst or Mathem. Museum \textbf{1}, 1808, S. 93, der unabhängig von \textsc{Legendre} zur Methode der kleinsten Quadrate gelangt sein soll.]
\par\noindent\hspace*{\parindent}[$\dagger$) A. a. O. artt. 175—186, Werke VII (1906), S. 240—254.]
\par}
\clearpage\SourceLeaf{381}\ArithmeticHead{374}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent Herr \textsc{Legendre} einem so \textls[120]{einfachen} Gedanken, bei dem man sich eher wundern muss, dass man ihn nicht schon seit 100 Jahren gehabt hat, so viel Wert beimessen könnte, um sich darüber zu ärgern, dass ich erzähle, ich hätte mich seiner vor ihm bedient? In der Tat wäre es sehr leicht, dies jedermann durch Zeugnisse zu beweisen, die man nicht zurückweisen könnte, wenn es der Mühe wert wäre. Aber ich glaubte, dass alle, die mich kennen, es mir auch auf mein Wort hin glauben würden, so wie ich es von ganzem Herzen geglaubt hätte, wenn Herr \textsc{Legendre} behauptet hätte, er habe die Methode schon vor 1795 besessen. Ich habe in meinen Papieren viele Dinge, bei denen ich vielleicht die Priorität der Veröffentlichung verlieren kann: aber sei es drum, ich lasse die Dinge lieber \textls[120]{reifen}.
\par\noindent\makebox[\linewidth][s]{{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}\hfill{.}}\par
\indent Fahren Sie fort, mein Herr, mich mit Ihrem Wohlwollen zu beehren, das ich zu den für mein Glück wesentlichsten Dingen zähle.
\par\noindent\hfill\textsc{Ch. Fr. Gauss.}\par

\NumberedItem{6}
\HistoricTitle{\textsc{Gauss} an \textsc{Bessel}. Göttingen, 5. Mai 1812.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}. Leipzig 1880, S. 169–174.]}
\noindent{.}\quad{.}\quad{.}\quad{.}\quad Meine Abhandlung über die transzendenten Funktionen[\textsuperscript{*})] habe ich teilen müssen, weil sie zu umfangreich wurde. Der erste Teil wurde schon im Januar der Sozietät übergeben und ist jetzt auch schon abgedruckt. Er enthält, wenn auch eigentlich nur als Nebenuntersuchungen, das Wichtigste, was ich bisher über die transz[endente] Funktion
\[
\Pi x=1\,{.}\,2\,{.}\,3\,{.}\,{.}\,{.}\,x
\]
\noindent und
\[
\Psi x=\frac{d\Pi x}{\Pi x\,{.}\,dx}
\]
\noindent zu sagen weiß. Auch eine Tabelle für beide Funktionen, oder vielmehr für log brigg. $\Pi x$ und $\Psi x$, von $x=0$ bis $x=1$ in Hundertstelschritten. Ich hätte den ersten Teil dieser Tabelle, da ich aus Ihrem vorletzten Brief erfuhr, dass Sie eine ähnliche für $\log\Pi x$ berechnet haben, beim Abdruck meiner Abhandlung weg-
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Disquisitiones circa seriem etc.} 1812, Werke III, S. 123.]
\par}
\clearpage\SourceLeaf{382}\ArithmeticHead{375}{R}{GAUSS AN BESSEL.}
\noindent gelassen, wenn die zweite für $\Psi x$ (die Herr \textsc{Nicolai} unter meiner Aufsicht sorgfältig auf 18 Dezimalstellen berechnet hatte) nicht so eng mit der ersten verbunden wäre. Außerdem ist meine Tabelle für $\log\Pi x$ auf 20 Dezimalstellen berechnet, von denen die letzte hin und wieder um 1 oder 2 Einheiten unsicher sein kann. Man kann daraus also auch die Logarithmen aller Sinuswerte auf ebenso viele Dezimalstellen ableiten, wenn man sie benötigt. Ich hoffe, auch den zweiten Teil meiner Abhandlung bald abschließen zu können.[\textsuperscript{*})]
\par\noindent{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\indent Ich schreibe Ihnen heute ungern darüber, ob die Integrallogarithmen reell sind oder nicht, und zwar deshalb ungern, weil ich vor lauter anderen Verpflichtungen diesmal nicht die Zeit finde, Ihnen so ausführlich zu schreiben, wie ich es gern täte und wie es nötig wäre. Dennoch kann ich darüber auch nicht ganz schweigen und füge daher noch einiges dazu an, in der Hoffnung, dass Sie es nicht missverstehen. Sie scheinen mir, liebster \textsc{Bessel}, in Ihrem vorletzten Brief nicht so sehr auf meine Ansichten eingegangen zu sein und darauf geantwortet zu haben, als vielmehr einige ganz neue Gründe dafür angeführt zu haben, dass die Integrallogarithmen reell sind. Und doch scheint mir nach wie vor, dass zunächst klar gesagt werden muss, ob die Untersuchung ausnahmslos und für immer nur auf reelle Argumente der Funktion
\[
\int\frac{e^x dx}{x}=Fx
\]
\noindent d. h. auf reelle Werte von $x$ beschränkt oder auch auf imaginäre ausgedehnt werden soll. In den beiden Fällen würde ich mich auf unterschiedliche Weise dazu äußern. Im letzteren Fall sehe ich die imaginären Werte von $x$ nicht als Beiwerk an, sondern als ebenso gute Größen wie die reellen, und dann lässt sich leicht zeigen, dass beim Übergang von einem negativen reellen Wert von $x$ zu einem positiven reellen (und zwar nicht durch null, denn einen solchen Übergang lasse ich nicht zu, weil man sich dabei gar nichts Klares vorstellen kann, sondern über die imaginären Werte; dieser Übergang kann auf 1000 verschiedene Arten erfolgen, z. B. indem Sie
\[
x=a(\cos\varphi+\surd{-1}\sin\varphi)
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Der hier folgende Teil des Briefes ist astronomischen Inhalts und bereits im VII. Band der Werke, S. 421 abgedruckt.]
\par}
\clearpage\SourceLeaf{383}\ArithmeticHead{376}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent setzen und $\varphi$ von $180^{0}$ bis $360^{0}$ wachsen lassen) keine Stetigkeit besteht, wenn Sie nicht \textls[120]{allgemein}
\[
Fx=A+\log x+x+\tfrac{1}{4}xx\ \text{etc.}
\]
\noindent setzen. — Im ersten Fall hingegen, wenn man $x$ nur auf reelle Werte beschränkt (was Sie aber wohl doch nicht tun wollen), würde ich sagen, die Definition von $Fx$ sei nur zur Hälfte bestimmt: Die Werte der Funktion für positive $x$ sind von denen für negative durch eine unüberwindbare Kluft getrennt. Sie bilden zwei eigenständige Systeme, zwischen denen \textls[120]{entweder} nur die Willkür oder irgendein fremdes, neues Prinzip eine Verbindung herstellen kann. Deshalb würde ich es in diesem Fall für zulässig halten, $Fx$ immer als reell anzunehmen und, weil dies das \textls[120]{Einfachste ist}, für negative $x$
\[
Fx=A+\log(-x)+x+\tfrac{1}{4}xx+{.}\,{.}\,{.},
\]
\noindent für positive
\[
Fx=A+\log(+x)+\text{etc.}
\]
\noindent setzen (denn meiner Meinung nach hätte man übrigens ebenso viel \textls[120]{Recht}, auch ein anderes $A$ für positive und ein anderes für negative Werte anzunehmen, obwohl dies unnatürlich wäre). Das fremde oder neue Prinzip, das hier zur Vervollständigung der Definition dient, wäre, dass sich $F\omega$ und $F(-\omega)$ umso mehr der Gleichheit nähern sollen, je kleiner $\omega$ ist. Aber \textls[120]{zweckmäßiger} scheint mir doch auch in diesem Fall folgendes Prinzip zu sein: »\textls[120]{Wenn $\Phi(Fx)$ eine Funktion ist, die für ein sich der 0 immer weiter näherndes $x$ einen endlichen Wert behält, dann soll die Stetigkeit an der Stelle $x=0$ nicht unterbrochen werden.}« Nehme ich nun z. B. die Funktion
\[
e^{Fx}=y,
\]
\noindent so wird ihre Stetigkeit offenbar unterbrochen, wenn Sie nicht \textls[120]{allgemein}
\[
Fx=A+\log x+\text{etc.}
\]
\noindent setzen, $Fx$ also für positive $x$ als imaginär annehmen, wenn Sie es für negative als reell angenommen haben. So wäre bei Ihrer Auffassung der Integrallogarithmen ein Fall denkbar, in dem man bei einer Aufgabe die Lösung so angeben müsste:
\clearpage\SourceLeaf{384}\ArithmeticHead{377}{R}{GAUSS AN BESSEL.}
\[
y=e^{\operatorname{li}t}
\]
\noindent solange $t<1$ und
\[
y=-e^{\operatorname{li}t}
\]
\noindent sobald $t>1$. —

\indent Auf Ihre \textls[120]{neuen} Gründe würde ich im Wesentlichen etwa Folgendes erwidern.

\indent 1\textsuperscript{0}. Ihre Bemerkung, dass es bei der Entwicklung von $f(x+\lambda)$ in eine Reihe nach Potenzen von $\lambda$ gemäß \textsc{Taylors} Satz Ausnahmen gibt, scheint mir auf die Entwicklung von $Fx$ in
\[
A+\log x+x+\tfrac{1}{4}xx+\text{etc.}
\]
\noindent nicht ganz anwendbar zu sein, da ja $\log x$ keine Potenz von $x$ ist und daher eigentlich nicht $Fx$, sondern $Fx-\log x$ in eine \textls[120]{solche} Reihe entwickelt wird. \textls[120]{Dabei} entfällt Ihr Grund für die Ausnahme. — Übrigens ist mir auch nicht bekannt, dass der \textsc{Taylor}sche Satz je eine \textls[120]{falsche} Reihe liefern kann, solange sie \textls[120]{konvergent} bleibt[\textsuperscript{*})], und sobald sie nicht mehr konvergent ist, hat ihre Summe als \textls[120]{Summe} keinen Sinn.

\indent 2\textsuperscript{0}. Sie schließen aus
\[
\operatorname{li}x-\operatorname{li}\frac{1}{x}=C+2(\log x+\text{etc.})
\]
\noindent \textls[120]{durch Einsetzen von $x=1$} auf $C=0$. Das halte ich aber nicht für zulässig, weil ich mir unter $\operatorname{li}1$ gar keine Größe im eigentlichen Sinn vorstellen kann. Sie könnten \textls[120]{nach demselben Beweismuster} auch $\tfrac{1}{0}=0$ ableiten. Bezeichnet man die Funktion $\dfrac{1}{x}$ mit $fx$, so gilt $fx+f(-x)=0$. Also gilt $f0+f0=0$. Wenn man sich also erlaubt, $f0$ als eine bestimmte Größe anzusehen, folgt daraus $2f0=0$ oder $f0=0$[\textsuperscript{**})].

\indent 3\textsuperscript{0}. Auf Ihre Bemerkung, dass Sie $\operatorname{li}x$ als die Summe aller $\dfrac{dx}{\log x}$[\textsuperscript{***})] von 0 an ansehen, habe ich oben schon implizit geantwortet. Sie können dann nicht über $x=1$ hinausgehen, ohne ein neues Prinzip zu Hilfe zu nehmen.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Bekanntlich kann dieser Fall im Bereich der reellen Variablen durchaus eintreten, wie das von \textsc{Cauchy} angeführte Beispiel der Entwicklung von $e^{-\frac{1}{x^2}}$ nach Potenzen von $x$ zeigt ]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Die drei letzten Sätze dieses Absatzes lauten ursprünglich anders; in einer Nachschrift vom 10. Mai 1812 hat \textsc{Gauss} die ursprüngliche Fassung durch die im Text wiedergegebene ersetzt.]
\par\noindent\hspace*{\parindent}$\Biggl[$\textsuperscript{***}) In der Handschrift steht $\displaystyle\int\frac{dx}{\log x}\mathpunct{\raisebox{.35ex}{.}}\Biggr]$
\par}
\noindent X1.\hfill48\par
\clearpage\SourceLeaf{385}\ArithmeticHead{378}{L}{ANALYSIS.\quad BRIEFWECHSEL.}
\noindent\hspace*{\parindent}Ich wünsche mir nichts mehr, liebster \textsc{Bessel}, als dass Sie diese Bemerkungen wohlwollend aufnehmen und die Eile entschuldigen, mit der sie niedergeschrieben sind. Vielleicht interessiert Sie noch der folgende Zusatz zu meinem letzten Brief[\textsuperscript{*})]. Ich habe den kleinsten imaginären Wert, für den $Fx-\log x$ oder
\[
\int\frac{e^x-1}{x}dx=x+\frac{1}{4}xx+\text{etc.}
\]
\noindent $=0$ gilt, sorgfältig berechnet und Folgendes gefunden:
\[
\begin{aligned}
x&=3{,}183\,297\pm6{,}896\,441\surd{-1}\\
&=7{,}598\,016\,(\cos65^{0}\,12'\,20^{\prime\prime}{,}8\pm i\sin65^{0}\,12'\,20^{\prime\prime}{,}8).
\end{aligned}
\]
\noindent Der nächste Wert ist ungefähr
\[
x=3{,}796\pm13{,}296i.
\]
\noindent Ich erkenne aber in diesen Zahlen bisher nichts Klassisches.
\par\noindent{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe oben S. 370.]
\par}

\NumberedItem{7}
\HistoricTitle{\textsc{Gauss} an \textsc{Laplace}.}
\begin{flushright}Göttingen, den 5. Nov. 1812\end{flushright}
\noindent\hspace*{.27\linewidth}Mein Herr

\indent Ich schulde Ihnen noch tausendfachen Dank für das kostbare Geschenk Ihrer \textit{Théorie des Probabilités}[\textsuperscript{**})], das Sie mir zu machen die Ehre erwiesen haben: Herr \textsc{Olbers} hat mir den zweiten Band übergeben und Herr \textsc{de Lindenau} den ersten. Es ist überflüssig zu sagen, wie interessant und lehrreich mir die Lektüre dieses Werkes gewesen ist und noch ist. Sie werden ein Exemplar einer Abhandlung über eine sehr allgemeine transzendente Funktion erhalten haben, das ich Ihnen zu übersenden die Ehre hatte. Diese Abhandlung enthält nur den ersten Teil meiner Untersuchungen über diesen Gegenstand; ich hatte noch nicht die Muße, die zweite Abhandlung zu vollenden, die deren Fortsetzung enthalten wird. In der Tat haben mich außer den gewöhnlichen Beschäftigungen meines Amtes die Berechnungen der Störungen seit zwei Jahren viel Zeit gekostet. Oft wäre ich versucht, dies zu bedauern, da diese Zeit vielleicht besser [hätte]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{**}) P. S. \textsc{Laplace}, \textit{Théorie analytique des Probabilités}, Paris 1812.]
\par}
\clearpage\SourceLeaf{386}\ArithmeticHead{379}{R}{GAUSS AN LAPLACE.}
\noindent verwendet werden können als nur für mechanische Rechnungen, wenn mich nicht die Betrachtung des Nutzens einer solchen Arbeit trösten würde. Vielleicht wird noch ein ganzes Jahr nötig sein, um die Berechnungen der allein von Jupiter hervorgerufenen Störung abzuschließen. Kürzlich habe ich mich, um mich nach ermüdenden Rechnungen ein wenig zu erholen, mit der berühmten Aufgabe der Anziehungen eines elliptischen Sphäroids beschäftigt[\textsuperscript{*})]. Sie, mein Herr, haben vor 30 Jahren als Erster deren vollständige Lösung gegeben[\textsuperscript{**})], deren Scharfsinn ich so oft bewundert habe. Ich schmeichle mir, dass die neue Art, in der ich diese Frage behandle, die Aufmerksamkeit der Geometer verdienen wird. Ich habe darüber eine Abhandlung verfasst, die bald in der Königlichen Gesellschaft vorgelesen und danach in deren »Commentationes«[\textsuperscript{***})] gedruckt werden wird. Ich habe die Ehre, Ihnen hier einen Auszug dessen anzubieten, was für die genannte Aufgabe wesentlich ist, und ich bitte Sie, ihn dem Institut vorzulegen, von dem sich mehrere Mitglieder um eben diese Aufgabe verdient gemacht haben. Sie werden mit Vergnügen sehen, dass mir zwei Seiten genügt haben, um die vollständige Lösung zu erhalten.

\indent Fahren Sie fort, mein Herr, mich mit Ihrem Wohlwollen zu beehren, und nehmen Sie die Versicherung der tiefsten Hochachtung entgegen, mit der ich die Ehre habe, zu sein Ihr ergebenster Diener
\begin{flushright}\textsc{Charles-Frederic Gauss}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Vgl. die Tagebuchaufzeichnungen Nr. 142 vom 26. September und Nr. 143 vom 15. Oktober 1812.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Théorie des attractions des sphéroïdes et de la figure des planètes}, Histoire de l’Académie des Sciences, Année 1782, Paris 1785, Mémoires de Math. et Phys., S. 113.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) \textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum methodo novo tractata.} Soc. Reg. Scient. tradita XVIII. Mart. MDCCCXIII, Werke V, S. 1.]
\par}

\HistoricTitle{BEMERKUNGEN.}
{\small
\noindent\hspace*{\parindent}Die vorstehenden, von \textsc{Gauss} zwischen dem 21. Oktober 1810 und dem 5. November 1812 geschriebenen Briefstellen gewähren einen Einblick in die verschiedenartigen Gedankenverbindungen, die \textsc{Gauss} um die Zeit der Abfassung der \textit{Disquisitiones circa seriem} an die Reihe \(F(\alpha,\beta,\gamma,x)\) angeknüpft hat. Das Interesse von \textsc{Gauss} am Integrallogarithmus reicht, wie der Werke II, S. 444 abgedruckte Brief an \textsc{Encke} zeigt, bis in die Göttinger Studentenzeit zurück\textsuperscript{\(\dagger\)}); dem oben abgedruckten Brief [5.] an \textsc{Laplace} entnehmen wir, dass \textsc{Gauss} sich auch schon 1800 mit der inexplikablen Funktion \(\Psi(x)\) beschäftigt hat.

\indent Zu der Stelle des Briefes [3] an \textsc{Bessel}, wo von der \textls[100]{Fortsetzung} der Reihe \(F(\alpha,\beta,\gamma,x)\) aufgrund eines »höheren Prinzips« die Rede ist, vergleiche man die Schlusssätze des nachgelassenen art. 38. der Abhandlung \textit{circa seriem}, Werke III, S. 209–210. Die bei \textsc{Acunha} (1790) auftretende Erklärung des Logarithmus durch Umkehrung der Exponentialreihe, die \textsc{Gauss} in demselben Brief lobend erwähnt, findet sich
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{\(\dagger\)}) Vgl. auch den Abschnitt [I.] des folgenden Hauptstücks \textit{Zur Lehre von den Reihen}.
\par\smallskip\noindent\hfill48\textsuperscript{*}
\clearpage\SourceLeaf{387}\ArithmeticHead{380}{L}{ANALYSIS BRIEFWECHSEL.}
\noindent auch in den beiden Preisschriften, die \textsc{Wolfgang} und \textsc{Johann Bolyai} 1837 der \textsc{Jablonowski}schen Gesellschaft der Wissenschaften eingereicht hatten; siehe P. \textsc{Stäckel}, \textit{Wolfgang und Johann Bolyai, Geometrische Untersuchungen}, Leipzig 1913, I, S. 129, 245 und II, S. 228. Über die Bezeichnung \(\sin^2\varphi,\cos^2\varphi\) hat sich \textsc{Gauss} in ähnlicher Weise wie hier S. 365 im Jahre 1814 auch öffentlich geäußert, siehe Werke IV, S. 361; vgl. dazu auch \textit{Briefwechsel zwischen Gauss und Schumacher} III, S. 292.

\indent Zu den auf die Integration im komplexen Gebiet bezüglichen Erörterungen des Briefes [4.] an \textsc{Bessel}\textsuperscript{*}) vergleiche man das im Folgenden als Abschnitt [VI.] der \textit{Lehre von den Reihen} abgedruckte Bruchstück \textit{Bestimmung der Convergenz der Reihen u.s.w.}

\indent Über die von \textsc{Gauss} in dem Brief [5.] berührte Aufgabe der Wahrscheinlichkeitsrechnung vergleiche man die Bemerkung zu der Aufzeichnung Nr. 113 in dem unten folgenden Abdruck des \textit{Tagebuchs}. Zu der in demselben Brief erörterten Prioritätsfrage, oben S. 373–374, ist noch Folgendes zu bemerken. In einem an \textsc{Gauss} gerichteten Brief\textsuperscript{**}) vom 31. Mai 1809 schreibt \textsc{Legendre} in Bezug auf die Methode der kleinsten Quadrate:

\indent »Ich will Ihnen also nicht verhehlen, mein Herr, dass ich ein gewisses Bedauern empfunden habe, als ich sah, dass Sie, indem Sie meine Abhandlung pag. 221[\textsuperscript{***})] zitieren, sagen: \textls[100]{unser Prinzip, das wir schon seit dem Jahre 1795 benutzt haben} usw. Es gibt keine Entdeckung, die man sich nicht zuschreiben könnte, indem man sagt, man habe dasselbe einige Jahre zuvor gefunden; wenn man aber den Beweis dafür nicht erbringt, indem man die Stelle angibt, wo man es veröffentlicht hat, wird diese Behauptung gegenstandslos und ist nur noch eine Kränkung für den wahren Urheber der Entdeckung. In der Mathematik kommt es sehr oft vor, dass man dieselben Dinge findet, die von anderen gefunden worden sind und die wohlbekannt sind; das ist mir vielfach passiert, aber ich habe es nicht erwähnt, und ich habe niemals ein Pr[inzip], das ein anderer vor mir veröffentlicht hatte, \textls[100]{unser Prinzip} genannt. Sie sind an [Ihrem] eigenen Gut reich genug, mein Herr, um niemandem etwas neiden zu müssen; und [ich bin] im Übrigen fest überzeugt, dass ich mich nur über den Ausdruck und keineswegs über die Absicht zu beklagen habe \({.}\;{.}\;{.}\;{.}\;{.}\;{.}\;{.}\)«

\indent Dass \textsc{Gauss} in seinem Brief auf diese Prioritätsfrage einging, war durch einen an ihn gerichteten Brief von \textsc{Laplace} vom 15. November 1811 verursacht, in dem es in Bezug auf die Methode der kleinsten Quadrate heißt:

\indent »Herr \textsc{gauss} sagt in seinem Werk über die elliptische Bewegung, dass er sie besessen habe, bevor Herr \textsc{le gendre} sie veröffentlicht hat; ich möchte gern wissen, ob vor dieser Veröffentlichung in Deutschland etwas über diese Methode gedruckt worden war, und ich bitte Herrn \textsc{gauss}, mich freundlicherweise darüber zu unterrichten.«

\indent In Bezug auf den \textls[100]{Auszug} aus der Abhandlung über die Anziehung der elliptischen Sphäroide, den \textsc{Gauss} dem Brief [7.] beigelegt hatte (siehe oben S. 379), vergleiche man die Briefe an \textsc{Schumacher} vom 31. Dezember 1812, \textit{Briefwechsel zwischen Gauss und Schumacher} I, 1860, S. 95, und an \textsc{Olbers} vom 8. April 1813, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 515. In seinem Antwortschreiben vom 20. November 1812 schreibt \textsc{Laplace} darüber Folgendes:

\indent »Ihrem Brief war ein sehr einfacher Beweis des Satzes über die Anziehungen der elliptischen Sphäroide beigefügt. Ich habe damit begonnen, ihn zu lesen, und war von seiner Einfachheit entzückt. Er hat dieselbe Wirkung auf diejenigen Mitglieder des Instituts ausgeübt, die sich mit diesem Gegenstand beschäftigt haben und denen ich ihn Ihren Absichten gemäß mitgeteilt habe. Dieser Beweis hat eine gewisse Ähnlichkeit mit einem sehr einfachen Beweis desselben
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Dieser Teil des Briefes ist auch schon Werke VIII, S. 90–92 abgedruckt.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Der Brief befindet sich im \textsc{Gauss}archiv; die in der folgenden Wiedergabe eingeklammerten Worte sind aus der Handschrift beim Öffnen des Briefes weggeschnitten worden.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Werke VII, 1906, S. 253.
\clearpage\SourceLeaf{388}\ArithmeticHead{381}{R}{BEMERKUNGEN.}
\noindent Satzes, den Herr \textsc{jvori}, ein englischer Geometer, im zweiten Teil der transactions philosophiques von 1809[\textsuperscript{*})] gegeben hat. Vielleicht kennen Sie ihn nicht; ich rate Ihnen, ihn sich anzusehen. \({.}\;{.}\;{.}\;{.}\)«

\indent Diese Mitteilung von \textsc{Laplace} erwähnt \textsc{Gauss} in dem \textit{Additamentum} zu seiner Abhandlung, Werke V, S. 21, und in seiner \textit{Anzeige} vom 5. April 1813 in den Göttingischen Gelehrten Anzeigen, Werke V, S. 279, siehe insbesondere S. 285.

\indent Die vorstehend wiedergegebenen Auszüge aus Briefen von \textsc{Laplace} sind ebenso wie die Briefstellen [1.], [3.], [4.], [6.] an \textsc{Bessel} nach den im \textsc{Gauss}archiv befindlichen Handschriften, die an \textsc{Laplace} nach den ebenda befindlichen Abschriften abgedruckt. Es sind Abschriften von 8 Briefen von \textsc{Gauss} an \textsc{Laplace} vorhanden, deren Urschriften sich in Paris in Privatbesitz befinden; die Abschriften sind 1877 angefertigt und von J. \textsc{Bertrand}, dem damaligen vorsitzenden Sekretär der Pariser Akademie der Wissenschaften, beglaubigt.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) \textsc{James Ivory}, \textit{On the Attractions of homogeneous Ellipsoids} Philosophical Transactions of the Royal Society of London 1809, S. 345.
\par
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}
\clearpage}

\clearpage\NoSourceHead\SourceLeaf{389}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\HistoricTitle{[ZUR LEHRE VON DEN REIHEN.]}
\SourceGroup{I}
\HistoricTitle{NEUE METHODE, DIE SUMME DER DIVERGIERENDEN REIHE\\
\(1-1+2-6+24-\text{etc.}\ [=]\ 0{,}5963\,{.}\,{.}\,{.}\)\\
ZU FINDEN.}
\HistoricCitation{[Ein Blatt in Fa, Kapsel 46a]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Es sei
\begin{equation}
x-x^2+2x^3-6x^4+\text{etc.}=\xi\tag*{[1]}
\end{equation}
\noindent und man wird finden
\begin{equation}
\xi+xx\xi'-x=0.\tag*{[2]}
\end{equation}
\noindent Diese Different[ial]gl[eichung] muss so integriert werden, dass für \(x=0,\ \xi=0\) wird; der Wert von \(\xi\) für \(x=1\), den wir \(c\) nennen[\textsuperscript{*})], ist die gesuchte Summe.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Wir bekommen durch fortgesetzte Differentiation folgende Gleich[ungen]:
\[
\begin{gathered}
\xi+xx\xi'-x=0\\
(1+2x)\xi'+xx\xi''-1=0\\
2\xi'+(1+4x)\xi''+xx\xi'''=0\\
6\xi''+(1+6x)\xi'''+xx\xi^{\mathrm{IV}}=0\\
12\xi'''+(1+8x)\xi^{\mathrm{IV}}+xx\xi^{\mathrm{V}}=0\\
\text{etc.}
\end{gathered}
\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) In der Handschrift wird dieser Wert mit \(e\) bezeichnet.]\par}
\clearpage\endgroup

\clearpage\SourceLeaf{390}\ArithmeticHead{383}{R}{SUMMATION EINER DIVERGIERENDEN REIHE.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Hieraus folgt, dass für \(x=1\)
\[
\begin{aligned}
\xi&=c\\
\xi'&=-c+1\\
\xi''&=+3c-2\\
\xi'''&=-13c+8\\
\xi^{\mathrm{IV}}&=+73c-44\\
\xi^{\mathrm{V}}&=-501c+300\\
\xi^{\mathrm{VI}}&=+4051c-2420\\
\xi^{\mathrm{VII}}&=-37633c+22460.
\end{aligned}
\]
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Mithin der Wert von \(\xi\) für \(x=1-\omega\)
\begin{equation}
\left\{\begin{aligned}
&c\left(1+\omega+\frac32\omega^2+\frac{13}{6}\omega^3+\frac{73}{24}\omega^4+\frac{501}{120}\omega^5+\text{etc.}\right)\\[.5em]
&-\left(\omega+\omega^2+\frac86\omega^3+\frac{44}{24}\omega^4+\frac{300}{120}\omega^5+\frac{2420}{720}\omega^6+\text{etc.}\right)
\end{aligned}\right.\tag*{[3]}
\end{equation}
\noindent Diese Reihen konvergieren, wenn \(\omega<1\).
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Endlich ist
\begin{equation}
c=\frac{\omega+\omega\omega+\frac86\omega^3+\text{etc.}}{1+\omega+\frac32\omega^2+\text{etc.}}\tag*{[4]}
\end{equation}
\begin{equation}
{}=1-\frac16\omega^2-\frac16\omega^3-\frac18\omega^4-\frac7{90}\omega^5-\frac{37}{1008}\omega^6-\frac{17}{3360}\omega^7\,{.}\,{.}\,{.}\tag*{[5]}
\end{equation}
\noindent für \(\omega=1\); also
\[
\setlength{\arraycolsep}{.4pt}
\begin{array}{r@{\quad}r@{}rrrr}
[1-]c={}&0{,}&1&6&6&7\\
&&1&6&6&6\\
&&1&2&5&{.}\\
&&&7&7&8\\
&&&3&6&7\\ \cline{2-6}
&&5&7&2&8\\
&&&&5&1
\end{array}
\]
\clearpage\SourceLeaf{391}\ArithmeticHead{384}{L}{ANALYSIS.\quad NACHLASS.}
\begin{center}[6]\end{center}
\begin{equation}
(A+ax)y+(B+bx)y'+(C+cx)y''\,{.}\,{.}\,{.}=0\tag*{[6]}
\end{equation}
\begin{equation}
Pe^{px}+Qe^{qx}+{.}\,{.}\,{.}\tag*{[7]}
\end{equation}
\[
\left.\begin{aligned}
&A{.}\,P+BPp\,{.}\,{.}\,{.}\\
&+A{.}\,Q+BQq\,{.}\,{.}\,{.}
\end{aligned}\right\}=0
\]
\begin{equation}
\frac1x y+xy'=1\tag*{[8]}
\end{equation}
\begin{equation}
-\frac1{xx}y+\left(1+\frac1x\right)y'+xy''=0\text{[\textsuperscript{*})]}\tag*{[9]}
\end{equation}
\begin{equation}
y=e^{\alpha x}+e^{\beta x}\tag*{[10]}
\end{equation}
\begin{equation}
\frac{\int e^{-1:x}dx:x}{e^{-1:x}}\mathpunct{\raisebox{.45ex}{.}}\tag*{[11]}
\end{equation}
\ClosingRule
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\(\Bigl[\)\textsuperscript{*}) In der Handschrift steht irrtümlich: \(\displaystyle\frac1x y+\left(1-\frac1{xx}\right)y'+xy''=0.\Bigl]\)\par}
\par\endgroup\ArithmeticHead{384}{L}{ANALYSIS.\quad NACHLASS.}

\ArithmeticHead{384}{L}{ANALYSIS.\quad NACHLASS.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}[7.]\par\medskip
\rule{.36\linewidth}{.4pt}\par\smallskip
{\small[Eintragungen im \textsc{Leiste}.]}\par\smallskip
\rule{.36\linewidth}{.4pt}
\end{center}
\noindent{\small[S. 58]}
\[
\begin{aligned}
1-x+\frac{xx}{4}-\frac{x^3}{36}+\text{etc.}&=\varphi\\[.5em]
x-\frac{x^2}{2}+\frac{x^3}{12}-\text{etc.}&=\psi\\[.5em]
\varphi'=-\psi:x,\qquad\psi'&=\varphi.
\end{aligned}
\]
\noindent{\small[S. 65]}
\[
z=1-x+\frac{x^2}{4}-\frac{x^3}{4{.}9}+{.}\,{.}\,{.}\ [=\varphi]
\]
\[
x\frac{dz}{dx}=-x+\frac{x^2}{2}-\frac{x^3}{4{.}3}+\frac{x^4}{4{.}9{.}4}\text{etc.}\ [=-\psi]
\]
\begin{equation}
x\frac{d^2z}{dx^2}+\frac{dz}{dx}+z=0.\tag*{[12]}
\end{equation}
\begin{equation}
\begin{aligned}[t]
z=yx^m,\qquad\frac{dz}{dx}&=mx^{m-1}y+x^m\frac{dy}{dx}\\[.7em]
\frac{d^2y}{dx^2}+\frac{2m+1}{x}\frac{dy}{dx}&+\left(\frac{mm}{xx}+\frac1x\right)y\ [=0]
\end{aligned}\tag*{[13]}
\end{equation}
\clearpage\SourceLeaf{392}\ArithmeticHead{385}{R}{SUMMATION EINER DIVERGIERENDEN REIHE.}
\begin{equation}
m=-\tfrac12\tag*{[14]}
\end{equation}
\begin{equation}
\frac{d^2y}{dx^2}+\left(\frac14\,\frac1{x^2}+\frac1x\right)y\ [=0].\tag*{[15]}
\end{equation}
\ClosingRule
\begin{center}[8.]\par\medskip
\rule{.36\linewidth}{.4pt}\par\smallskip
{\small[Aus dem \textit{Tagebuch}, Nr. 82.]}\par\smallskip
\rule{.36\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Von der Reihe
\begin{equation}
x-\frac12x^2+\frac1{12}x^3-\frac1{144}x^4\,{.}\,{.}\,{.}\ [=\psi]\tag*{[16]}
\end{equation}
\noindent haben wir die Summe betrachtet und gefunden, dass sie \(=0\) ist, wenn
\begin{equation}
2\surd x+\frac3{16}\,\frac1{\surd x}-\frac{21}{1024}\,\frac1{\surd x^3}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi\text{[\textsuperscript{*})]}\tag*{[17]}
\end{equation}
\begin{flushright}Brunsv[igae,] Oct. 16. [1797]\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) In der Handschrift steht links vom Gleichheitszeichen im dritten Glied \(\surd{.}\,3x\) statt \(\surd x^3\); vgl. in den \textls[120]{Bemerkungen} S. 389 die Bestätigung der obigen Formel]\par}
\par\endgroup\ArithmeticHead{385}{R}{SUMMATION EINER DIVERGIERENDEN REIHE.}

\ArithmeticHead{385}{R}{SUMMATION EINER DIVERGIERENDEN REIHE.}
\begingroup
\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}BEMERKUNGEN.\end{center}
\noindent\hspace*{\parindent}Mit der Aufgabe, die »Summe« der divergenten Reihe
\begin{equation}
1-1+2!-3!+4!-5!+{.}\,{.}\,{.}\tag*{(\(\alpha\))}
\end{equation}
\noindent zu finden, hat sich \textsc{Euler} in seiner Abhandlung \textit{De seriebus divergentibus}\textsuperscript{**}) beschäftigt. Die Reihe ist, wie \textsc{Euler} (a. a. O. S. 213, § 13) bemerkt, »von \textsc{Wallisio} hypergeometrisch genannt, mit alternierenden Vorzeichen versehen«\textsuperscript{***}). Im art. 1. des vorstehenden Bruchstücks schließt sich \textsc{Gauss} ganz an \textsc{Euler} an. \textsc{Euler} bildet (a. a. O. § 19, S. 220) die Reihe [1], zeigt, dass sie formal der Differentialgleichung [2] genügt, stellt dann die allgemeine Lösung von [1] in der Form [11] dar und definiert die »Summe« von \((\alpha)\) durch die Gleichung
\begin{equation}
c=1-1+2-6+{.}\,{.}\,{.}=e\int_0^1e^{-\frac1x}\frac{dx}{x}\mathpunct{\raisebox{.45ex}{.}}\tag*{(\(\beta\))}
\end{equation}
\noindent Durch Umwandlung der Reihe [1] in einen Kettenbruch (a. a. O. § 21, S. 224) findet \textsc{Euler} dann für \(c\) den Wert \(0{,}5963473621237\)\textsuperscript{\(\dagger\)}). Im Sinne von H. \textsc{Poincaré} kann man die Beziehung der divergenten
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{**}) Novi Commentarii Acad. Petropol. \textbf{5} (1754/5) 1760, S. 205
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Hypergeometrisch heißt nach J. \textsc{Wallis} (\textit{Arithmetica infinitorum}, 1655, Lehrsatz 190) eine Reihe, deren \(n\)-tes Glied das Produkt der \(n\) ersten Glieder einer arithmetischen Reihe ist. Auch \textsc{Gauss} verwendet im art. 29 der Abhandlung \textit{circa seriem}, Werke III, S. 159, diesen Fachausdruck.
\par\noindent\hspace*{\parindent}\textsuperscript{\(\dagger\)}) In den \textit{Institutiones calculi differentialis}, 1755, Zweiter Teil, Cap. I, § 10, III (L. \textsc{Euleri} Opera
\par}
\par\smallskip\noindent X1.\hfill49
\clearpage\SourceLeaf{393}\ArithmeticHead{386}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Potenzreihe [1] zur Differentialgleichung [2], der sie formal genügt, so formulieren, dass der Ausdruck
\[
\frac1{x^n}\bigl(\xi_0-x+1!x^2-2!x^3+{.}\,{.}\,{.}+(-1)^n(n-1)!x^n\bigr),
\]
\noindent wobei
\begin{equation}
\xi_0=e^{\frac1x}\int_0^x e^{-\frac1x}\frac{dx}{x}\tag*{(\(\gamma\))}
\end{equation}
\noindent gilt, sich für jeden positiven ganzzahligen Wert von \(n\) dem Grenzwert null nähert, wenn \(x\) als positive reelle Größe gegen den Punkt \(x=0\) strebt\textsuperscript{*}); man sagt, die Reihe [1] stelle die Lösung \((\gamma)\) der Differentialgleichung [2] für kleine positive Werte von \(x\) asymptotisch dar.

\indent\textsc{Gauss} schlägt zur Bestimmung der durch die Gleichung \((\beta)\) definierten Konstanten \(c\) in den artt. 2.—5. der vorstehenden Aufzeichnung den folgenden Weg ein. Er entwickelt die allgemeine Lösung der Differentialgleichung [2] nach Potenzen von \(\omega=1-x\); diese in der Umgebung der regulären Stelle \(x=1\), d. h. also für \(|\omega|<1\), konvergente Entwicklung [3] hängt linear von dem Wert \(c\) ab, den die Lösung für \(x=1\) annimmt, und zwar ist in [3] die mit \(c\) multiplizierte Reihe die Entwicklung von \(e^{\frac1x-1}\) und die in der zweiten Zeile in der Klammer stehende Reihe die Entwicklung von
\[
-e^{\frac1x}\int_1^x e^{-\frac1x}\frac{dx}{x}
\]
\noindent nach Potenzen von \(\omega\). In [4] stellt also der Quotient rechts vom Gleichheitszeichen die Funktion
\begin{equation}
-e\int_1^x e^{-\frac1x}\frac{dx}{x}=e\int_0^\omega e^{-\frac1{1-\omega}}\frac{d\omega}{1-\omega}\tag*{(\(\delta\))}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent omnia, ser. I, vol. 10, S. 225) betrachtet \textsc{Euler} die divergente Reihe
\begin{equation}
1-2!+3!-4!+{.}\,{.}\,{.}\tag*{(\(\alpha'\))}
\end{equation}
\noindent und gibt ihre »Summe« mit \(0{,}4036524077\) an, was in den letzten vier Stellen vom Wert \(1-c\) abweicht. Dass die letzten Stellen des von \textsc{Euler} im \textit{Calculus differentialis} angegebenen Werts der »Summe« von \((\alpha')\) falsch sind, bemerkt \textsc{Mascheroni} in seinen oben auf S. 369 in der Fußnote angeführten \textit{Adnotationes} siehe a. a. O. S. 426), wo er zwischen der »Summe« \(c\) der Reihe \((\alpha)\) und der \textsc{Euler-Mascheroni}-Konstante \(A=0{,}57721\,{.}\,{.}\,{.}\) die Beziehung
\[
c+e\left(A-1+\frac1{2{.}2!}-\frac1{3{.}3!}+\frac1{4{.}4!}-{.}\,{.}\right)=0
\]
\noindent herleitet. Die Lösung [11] der Differentialgleichung [2] wird durch die Transformation \(x=-\dfrac1{\log z}\), wenn man außerdem \(0\) als untere Grenze des Integrals wählt, zu \(-\dfrac1z\operatorname{li}z\); die Reihe [1] geht durch dieselbe Transformation in die von \textsc{Mascheroni} a. a. O. S. 426 in der Gleichung (3) angegebene divergente Entwicklung des Integrallogarithmus über.
\par\noindent\hspace*{\parindent}\textsuperscript{*}) Vgl. J. \textsc{Horn}, \textit{Über das Verhalten der Integrale einer linearen Differentialgleichung erster Ordnung in der Umgebung einer Unbestimmtheitsstelle}, \textsc{Crelles} Journal für Mathematik \textbf{120}, 1899, S. 1, wo auf S. 17 gerade die Differentialgleichung [2] als Beispiel behandelt wird.
\par}
\clearpage\SourceLeaf{394}\ArithmeticHead{387}{R}{BEMERKUNGEN ZUR REIHENLEHRE.\quad ABSCHNITT I.}
\noindent dar, und in [5] steht rechts vom Gleichheitszeichen die Entwicklung dieser Funktion in der Umgebung von \(x=1\) oder \(\omega=0\), nach Weglassen des Faktors \(\omega\).

\indent Die Funktion \((\delta)\) nähert sich dem Grenzwert \(c\), wenn \(x\) mit einem zwischen \(-\dfrac\pi2\) und \(\dfrac\pi2\) liegenden Argument gegen den Punkt \(0\) strebt, also jedenfalls dann, wenn die Annäherung zwischen zwei von \(x=0\) ausgehenden Sehnen des Konvergenzkreises der in [5] auftretenden Reihe erfolgt. Die Angabe von \textsc{Gauss}, dass diese Reihe für \(\omega=1\) oder \(x=0\) die durch die Gleichung \((\beta)\) definierte Konstante \(c\) darstellt, ist also\textsuperscript{*}) bestätigt, wenn es gelingt, die Konvergenz jener Reihe für \(\omega=1\) nachzuweisen. \textsc{Gauss} hat in der hier vorliegenden Aufzeichnung diesen Konvergenzbeweis nicht geführt; er lässt sich aber auf folgende Weise erbringen.

\indent Wie L. \textsc{Fejér} gezeigt hat\textsuperscript{**}), gilt für die Koeffizienten der Entwicklung
\[
\frac{e{.}\,e^{-\frac1{1-\omega}}}{1-\omega}=\gamma_0+\gamma_1\omega+\gamma_2\omega^2+{.}\,{.}
\]
\noindent die asymptotische Darstellung
\[
\gamma_n=\sqrt{\frac e\pi}\,\frac{\sin\left(2\surd n+\frac\pi4\right)+\frac{\lambda(n)}{n^{\frac14}}}{n^{\frac14}},\qquad(n=1,2,3,{.}\,{.}\,{.}),
\]
\noindent wobei \(\lambda(n)\) dem absoluten Betrag nach für jedes \(n\) kleiner ist als eine angebbare Konstante. Hieraus ergeben sich für die Entwicklung der Funktion \((\delta)\)
\[
e\int_0^\omega e^{-\frac1{1-\omega}}\frac{d\omega}{1-\omega}=g_1\omega+g_2\omega^2+g_3\omega^3+{.}\,{.}\,{.}
\]
\noindent zwei Folgerungen, die wir einer brieflichen Mitteilung von L. \textsc{Fejér} entnehmen. »Erstens ist
\[
|g_n|=\left|\frac{\gamma_{n-1}}n\right|<\frac{\text{const.}}{n^{\frac54}},
\]
\noindent was die unbedingte Konvergenz der Reihe
\[
g_1+g_2+g_3+{.}\,{.}\,{.},
\]
\noindent d. h. also der Reihe [5] für \(\omega=1\), erkennen lässt. Zweitens zeigt die asymptotische Darstellung von \(\gamma_n\), dass die \(g_n\) in unendlich viele Gruppen zerfallen, in denen abwechselnd das positive beziehungsweise das negative Vorzeichen herrscht.« —

\indent Der zuletzt genannte Umstand erklärt, weshalb \textsc{Gauss} bei der von ihm (am Ende des art. 5, S. 383) vorgenommenen Summation der ersten Glieder eine schlechte Annäherung an den wahren Wert der Konstanten \(c\) erhielt.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Nach einem bekannten Satz von \textsc{Abel}, siehe Oeuvres, nouv. édit. I, Christiania 1881, S. 223, Lehrsatz IV, vgl. A. \textsc{Pringsheim}, Münchener Sitzungsberichte \textbf{27}, 1897, S. 347.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Siehe Comptes Rendus \textbf{147}, Paris 1908, S. 1040; der Beweis, der sich auf ein von \textsc{Riemann} in seiner Habilitationsschrift über trigonometrische Reihen (§ 13, \textsc{Riemanns} Werke, 2. Aufl., S. 260 ff.) angegebenes Verfahren stützt, ist im Mathem. und naturw. Anzeiger (Értesitö) der ungar. Akademie der Wissensch. \textbf{27}, 1909, S. 1, ausgeführt. Einen anderen Beweis der \textsc{Fejér}’schen Formel findet man bei O. \textsc{Perron}, Archiv der Mathem. und Physik, 3. Reihe, \textbf{22}, 1914, S. 329.
\par}
\begin{flushright}49\textsuperscript{*}\end{flushright}
\clearpage\SourceLeaf{395}\ArithmeticHead{388}{L}{ANALYSIS.\quad NACHLASS.}
\indent Im art. [6.] hat nun \textsc{Gauss} versucht, die Beziehung der divergenten Reihe [1] zur Differentialgleichung [2] dadurch klarzustellen, dass er einen Zusammenhang mit den Untersuchungen von \textsc{Laplace} über die homogene lineare Differentialgleichung mit linearen Koeffizienten (siehe die Gleichung [6]) herstellte\textsuperscript{*}). Die Formel [7] weist deutlich auf die asymptotischen Reihenansätze von \textsc{Laplace} hin. \textsc{Gauss} geht durch Differentiation von der Differentialgleichung [2] oder [8] zur homogenen linearen Differentialgleichung zweiter Ordnung [9] über, die, wenn man \(\dfrac1x\) als neue unabhängige Variable einführt, die Form
\begin{equation}
x\frac{d^2y}{dx^2}+(1-x)\frac{dy}{dx}-y=0\tag*{\([9]'\)}
\end{equation}
\noindent annimmt. Diese Gleichung \([9]'\) ist in der Tat ein besonderer Fall der \textsc{Laplace}’schen Differentialgleichung [6]; sie ist zwar im \textsc{Gauss}’schen Text nicht ausdrücklich angegeben, aber der Ansatz [10], der ebenso wie [7] zur asymptotischen Darstellung in der Nähe von \(x=\infty\) gehört, bezieht sich nicht auf [9], sondern auf \([9]'\).

\indent Dem Bruchstück, das die artt. 1.—[6.] umfasst, haben wir in den artt. [7.] und [8.] zwei andere Aufzeichnungen hinzugefügt, die insbesondere mit den Betrachtungen in art. [6.] eng zusammenhängen. Die in [7.] eingeführten Reihen \(\varphi\) und \(\psi\) sind sogenannte \textsc{Bessel}’sche Funktionen oder Zylinderfunktionen, und zwar haben wir in der jetzt üblichen Schreibweise
\[
\varphi=J_0(2\sqrt{x}),\quad\psi=-x\varphi'=-\sqrt{x}\,J'_0(2\sqrt{x})=\sqrt{x}\,J_1(2\sqrt{x}),
\]
\noindent wobei
\[
\begin{aligned}
J_0(t)&=\sum_{n=0}^\infty\frac{(-1)^n}{(n!)^2}\left(\frac t2\right)^{2n},\\[.5em]
J_1(t)&=\sum_{n=0}^\infty\frac{(-1)^n}{n!(n+1)!}\left(\frac t2\right)^{2n+1}
\end{aligned}
\]
\noindent gilt\textsuperscript{**}). Die Differentialgleichung [12], der \(\varphi\) genügt, ist ein besonderer Fall der \textsc{Laplace}’schen Gleichung [6] in art. [6.]. Dass \textsc{Gauss} die für große Werte von \(x\) geltenden asymptotischen Darstellungen der ganzen transzendenten Funktionen \(\varphi\) und \(\psi\) betrachtet hat, zeigt die in art. [8.] wiedergegebene Aufzeichnung Nr. 82 des \textit{Tagebuchs}, in der mit Gleichung [17] eine asymptotische Bestimmung für die Nullstellen der Funktion \(\psi\) angegeben wird\textsuperscript{***}) J. \textsc{Horn} bestätigt die Gleichung [17] durch die folgende Rechnung.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Siehe \textsc{de la Place}, \textit{Mémoire sur les approximations des formules qui sont fonctions de très-grands nombres}, Histoire de l’Académie des Sciences, Jahrgang 1782, Paris 1785, Mémoires, S. 1 ff.; siehe insbesondere S. 47 ff.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Die Funktion \(J_0(t)\) findet sich wohl zuerst bei \textsc{Daniel Bernoulli}, \textit{Theoremata de oscillationibus corporum etc.} Commentarii Acad. Petrop. \textbf{6} (1732/33) 1738, S. 116, 118; die Differentialgleichung, der sie genügt, findet sich ebenda \textbf{7} (1734/35) 1740, S. 171. Die allgemeine \textsc{Bessel}’sche Funktion \(J_\nu(t)\) kommt in der Abhandlung von \textsc{Euler} \textit{De motu vibratorio tympanorum}, Novi Commentarii Acad. Petropol. \textbf{10}, (1764) 1766, S. 243, auf S. 256 vor; diese Abhandlung hat \textsc{Gauss} jedenfalls gekannt.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Die asymptotische Darstellung von \(J_0(t)\) wurde erstmals bei S. D. \textsc{Poisson}, \textit{Sur la distribution de la chaleur dans les corps solides}, Journal de l’École Polytechnique, cah. 19, 1823, S. 249, auf S. 350 veröffentlicht; die analoge Darstellung für \(J_1(t)\) gibt wohl zum ersten Mal P. A. \textsc{Hansen}, \textit{Ermittelung der absoluten Störungen u.s.w.} I. Teil, Schriften der Sternwarte Seeberg, Gotha, 1843, S. 115, § 51, der auch in einer Fußnote auf S. 116 die asymptotische Formel
\par}
\clearpage\SourceLeaf{396}\ArithmeticHead{389}{R}{BEMERKUNGEN ZUR REIHENLEHRE.\quad ABSCHNITT I.}
\indent »Für die \textsc{Bessel}’sche Funktion \(J_1(x)\) gilt\textsuperscript{*}) die asymptotische Darstellung
\[
J_1(x)=\sqrt{\frac2{\pi x}}\left\{P\cos\left(\frac{3\pi}4-x\right)+Q\sin\left(\frac{3\pi}4-x\right)\right\},
\]
\noindent wobei
\[
P=1+\frac{15}{128x^2}-{.}\,{.}\,{.},\quad Q=\frac3{8x}-\frac{105}{1024x^3}+{.}\,{.}\,{.}
\]
\noindent gilt. Die Gleichung \(J_1(x)=0\) lässt sich also so schreiben
\[
\operatorname{cotg}\left(\frac{3\pi}4-x\right)=\operatorname{tg}\left(x-\left(k+\frac14\right)\pi\right)=-\frac QP=-\frac3{8x}+\frac{75}{512x^3}\,{.}\,{.}\,{.},
\]
\noindent wobei \(k\) für eine ganze Zahl steht; daraus folgt
\[
\left(k+\frac14\right)\pi-x=\operatorname{arctg}\left(\frac3{8x}-\frac{75}{512x^3}\,{.}\,{.}\,{.}\right)=\frac3{8x}-\frac{21}{128x^3}\,{.}\,{.}\,{.},
\]
\noindent also
\[
x+\frac3{8x}-\frac{21}{128x^3}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi.
\]
\noindent Aus der Gleichung \(\psi=0\) oder \(J_1(2\sqrt{x})=0\) folgt demnach
\[
2\sqrt{x}+\frac3{16\sqrt{x}}-\frac{21}{1024x\sqrt{x}}\,{.}\,{.}\,{.}=\left(k+\frac14\right)\pi,
\]
\noindent was mit der Formel [17] übereinstimmt.«

\indent Demnach steht fest, dass \textsc{Gauss} die asymptotische Darstellung der Funktion \(\psi\), zumindest so weit, wie sie in der vorstehenden Rechnung benutzt wird, am 16 Oktober 1797 kannte, als er die Tagebuchnotiz Nr. 82 schrieb. Aus derselben Zeit dürften auch die Leisteaufzeichnung in art. [7.] und der Zettel stammen, der die artt. 1.—[6.] enthält. Untersuchungen zum \textsc{Kepler}’schen Problem, die \textsc{Gauss} einige Jahre später durchgeführt hat und die mit den hier besprochenen Ansätzen zusammenhängen, sind weiter unten im Abschnitt [VII.] abgedruckt; vgl. die Bemerkungen zum Abschnitt [VII.] und zu dem auf diesen Abschnitt folgenden Briefwechsel.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\footnotesize
\[
\lambda=\frac12\pi\left(k+\frac12\right)-\frac3{32\lambda}+\frac{21}{2048\lambda^3}-\frac{1899}{327680\lambda^5}\pm\text{etc.}
\]
\noindent für die Lösungen der Gleichung \(J_1(t)=0\) aufstellt. Wie man sieht, stimmt diese Formel mit der \textsc{Gauss}’schen Gleichung [17] überein.
\par\noindent\hspace*{\parindent}\textsuperscript{*}) Siehe \textsc{Hansen} a. a. O.
\par}
\ClosingRule
\clearpage\endgroup

\clearpage\NoSourceHead\SourceLeaf{397}
\SourceGroup{II}
\HistoricTitle{GRUNDBEGRIFFE DER LEHRE VON DEN REIHEN.}
\HistoricCitation{[Handschrift von 6 Seiten in Fa, Kapsel 46 a.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Die Gesamtheit einer beliebigen Anzahl beliebiger Größen kann im weiteren Sinn des Wortes \textls[120]{eine Reihe} genannt werden. Diese Ausweitung des Begriffs wäre jedoch wenig nützlich, und daher beschränkt man in der höheren Mathematik den Ausdruck \textls[120]{Reihe} auf die Gesamtheit solcher Größen, die, sofern man jeder von ihnen ihre eigene \textls[120]{Stelle} zuweist, d. h. die erste, zweite, dritte Größe usf. unterscheidet. alle \textls[120]{nach einem Prinzip} bestimmt werden. Das wesentliche Merkmal einer Reihe ist also, dass für jede Position in ihr die entsprechende Größe (das \textls[120]{Glied} der Reihe) sofort vollständig bestimmt ist und dass es daher als möglich gilt, sie, sobald man das Prinzip kennt, nach dem sie gebildet wird (ihr \textls[120]{Gesetz}), so weit fortzusetzen, wie man will. Die Position jedes Glieds bezeichnet man mit einer Zahl, die sein \textls[120]{Index} heißt, sodass 1 der Index des ersten Glieds ist, 2 der des zweiten usf.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Der hier gegebene Begriff einer Reihe ist weiter gefasst als der gewöhnliche, da man sie als die Gesamtheit derjenigen Werte definiert, die eine Funktion einer einzigen Variablen annimmt, wenn man diese Variable nacheinander \(=1,\,2,\,3\) usf. setzt, sofern man nicht auch den Ausdruck Funktion in einem weiteren Sinn verwenden
\clearpage\SourceLeaf{398}\ArithmeticHead{391}{R}{GRUNDBEGRIFFE DER LEHRE VON DEN REIHEN.}
\noindent will, als es bisher üblich war. Denn nach dieser Definition wäre z. B. die Reihe der Primzahlen \(1,\,2,\,3,\,5,\,7\) usf. oder jede daraus abgeleitete Reihe wie
\[
1,\ \frac14,\ \frac19,\ \frac1{25},\ \frac1{49},\ \frac1{121}\ \text{u. s. f.}
\]
\noindent nicht zu den Reihen zu zählen, was dem Sprachgebrauch weniger entspricht. Zur Unterscheidung kann man solche Reihen, in denen jedes Glied durch eine analytische Funktion des Index dargestellt wird, \textls[120]{analytische} Reihen nennen, so wie man die Funktion selbst, in allgemeiner Form dargestellt. das \textls[120]{allgemeine Glied} der Reihe zu nennen pflegt.

\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Ist eine Reihe \(a',\,a'',\,a'''\) usf. \({.}\,{.}\,{.}\ [R]\), in der das entsprechende Glied für jeden endlichen Index einen endlichen reellen Wert annimmt, so beschaffen, dass in ihr, wie weit man sie auch fortsetzt, kein Glied vorkommt, das größer\textsuperscript{*}) als eine gegebene Größe \(\lambda\) wäre, so kann man \(\lambda\) eine obere Schranke der Reihe nennen (Schranke über der Reihe, eine Schranke nach oben). Ist hingegen keine Größe groß genug, um in diesem Sinn als obere Schranke bezeichnet werden zu können, oder kann man, mit anderen Worten, in der Reihe zu so großen Größen, wie man will, oder zu noch größeren gelangen, wenn man sie nur weit genug fortsetzt, so sagt man, die Reihe habe keine obere Schranke. Ist \(\lambda\) eine obere Schranke der Reihe \([R]\), so ist offensichtlich jede Größe, die größer als \(\lambda\) ist, ebenfalls eine obere Schranke der Reihe. Falls nicht schon \(\lambda\) selbst die kleinste obere Schranke ist, gibt es noch kleinere als \(\lambda\). Nun ist aber ohne Weiteres klar, dass es kleinere Größen als \(\lambda\) gibt, die nicht mehr als obere Schranken der Reihe bezeichnet werden können. Lässt man demnach \(\lambda\) stetig abnehmen und dabei alle Zwischengrößen durchlaufen, so muss man notwendigerweise zu einer kleinsten oberen Schranke \(L'\) gelangen, die also die
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\textsuperscript{*}) Die Wörter größer und kleiner werden hier, sofern nicht das Gegenteil vermerkt ist, stets unter Berücksichtigung der Vorzeichen verstanden, sodass 0 und jede positive Größe größer sind als jede negative und von zwei negativen Größen diejenige die größere genannt wird, die ohne Berücksichtigung des Vorzeichens die kleinere wäre. Ebenso sind die Ausdrücke zunehmen und abnehmen zu verstehen.\par}
\clearpage\SourceLeaf{399}\ArithmeticHead{392}{L}{ANALYSIS.\quad NACHLASS.}
\noindent Eigenschaft hat, dass kein Glied der Reihe \([R]\) größer als \(L'\) ist, wohl aber in dieser Reihe, wenn man sie nur weit genug fortsetzt, Glieder vorkommen können, die größer sind als jede andere Größe, die kleiner als \(L'\) ist.

\indent Ganz ähnlich kann man \(\mu\) eine untere Schranke (eine Schranke nach unten) der Reihe \([R]\) nennen, wenn in ihr kein Glied vorkommen kann, das kleiner als \(\mu\) wäre. Daraus ergibt sich von selbst, was Reihen ohne untere Schranke sind. Bei jeder Reihe, die untere Schranken hat, gibt es eine größte untere Schranke \(M'\), sodass jede Größe, die größer als \(M'\) ist, nicht mehr als untere Schranke der Reihe bezeichnet werden kann. — Da wir nur diese kleinsten oberen und größten unteren Schranken brauchen, wollen wir sie im Folgenden einfach die obere und die untere Schranke nennen und daher den bisherigen allgemeineren Begriff einer oberen oder unteren Schranke, den wir nur zur Herleitung des jetzigen Begriffs verwendet haben, ganz beiseitelassen.

\indent Übrigens sieht man leicht, dass eine Größe \(L'\) auf zwei verschiedene Arten die obere Schranke einer Reihe sein kann, und zwar entweder dann, wenn es in der Reihe wirklich ein Glied (oder mehrere) gibt, dass [es] der \(L'\) gleich ist, die übrigen aber alle kleiner sind, oder dann, wenn zwar in der Reihe kein Glied vorkommen kann, das der Größe \(L'\) gleich ist, wohl aber, wenn man \([R]\) weit genug fortsetzt, Glieder, die so wenig von \(L'\) abweichen, wie man will. Genauso verhält es sich mit den unteren Schranken.

\indent Damit gibt es vier verschiedene Arten von Reihen:
\begin{list}{}{\setlength{\leftmargin}{3em}\setlength{\labelwidth}{2.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.35em}\setlength{\parsep}{0pt}}
\item[I.] Reihen, die weder eine obere noch eine untere Schranke haben, z. B. \(1,\allowbreak\,-2,\allowbreak\,+3,\allowbreak\,-4,\allowbreak\,+5\) usf.
\item[II.] Reihen, die keine obere, aber eine untere Schranken haben, wie \(1,\,2,\,3,\,4\) usf., mit der unteren Schranke 1.
\item[III.] Reihen, die keine untere, aber eine obere Schranke haben, wie \(-1,\,-2,\,-3\) usf.
\item[IV.] Reihen, die sowohl eine obere als auch eine untere Schranke haben. Diese beiden Schranken sind immer verschieden, wenn nicht alle Glieder der Reihe einander gleich sind. Z. B. \(\frac12,\,\frac23,\,\frac34,\,\frac45\) usf., mit der oberen Schranke 1 und der unteren \(\frac12\).
\end{list}
\indent Die zuletzt genannte Art von Reihen ist hier für uns die wichtigste.

\clearpage\SourceLeaf{400}\ArithmeticHead{393}{R}{GRUNDBEGRIFFE DER LEHRE VON DEN REIHEN.}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Wenn die Reihe \(a',\,a'',\,a'''\) usf. die obere Schranke \(L'\) hat, sieht man leicht, dass auch dieselbe Reihe ohne ihr erstes Glied, also die Reihe \(a'',\,a'''\) usf., eine obere Schranke \(L''\) haben muss. Dabei ist \(L''\) kleiner als \(L'\), wenn \(a'=L'\) und alle folgenden Glieder um mindestens eine bestimmte Größe kleiner sind. Sonst gilt \(L''=L'\), in keinem Fall aber \(L''>L'\). Ebenso hat die Reihe \(a''',\,a^{\mathrm{IV}}\) usf. die obere Schranke \(L'''\), die Reihe \(a^{\mathrm{IV}},\,a^{\mathrm{V}}\) usf. die obere Schranke \(L^{\mathrm{IV}}\) usf., und so bilden alle diese oberen Schranken eine neue Reihe \(L',\,L'',\,L''',\,L^{\mathrm{IV}}\) usf., in der kein Glied größer[\textsuperscript{*})] sein kann als das vorhergehende. So leitet man aus der ursprünglichen Reihe \(-1,\,-2,\,-3\) usf. die Reihe \(-1,\,-2,\,-3\) usf. als Reihe der oberen Schranken ab, die mit der ursprünglichen Reihe selbst übereinstimmt; aus der Reihe
\[
\frac12,\ \frac23,\ \frac34\ \text{u. s. f.}
\]
\noindent diese \(1,\,1,\,1\) usf., in der alle Glieder 1 sind; aus der Reihe
\begin{equation}
1,\ \frac12,\ -\frac14,\ -\frac38,\ -\frac1{16},\ \frac5{32},\ \frac7{64},\ -\frac3{128}\ \text{u. s. f.,}\tag*{[1]}
\end{equation}
\noindent die durch Entwicklung des Bruchs
\begin{equation}
\frac1{1-\frac12x+\frac12xx}\tag*{[2]}
\end{equation}
\noindent entsteht\textsuperscript{**}), diese
\[
1,\ \frac12,\ \frac5{32},\ \frac5{32},\ \frac5{32},\ \frac5{32},\ \frac7{64},\ \frac{23}{1024}\ \text{u. s. f.}
\]
\noindent Ebenso haben, wenn die Reihe \(a',\,a'',\,a''',\,a^{\mathrm{IV}}\) usf. eine untere Schranke \(M'\) hat, auch die Reihen \(a'',\,a'''\) usf., \(a''',\,a^{\mathrm{IV}}\) usf., \(a^{\mathrm{IV}},\,a^{\mathrm{V}}\) usf. usf. untere Schranken \(M'',\,M''',\,M^{\mathrm{IV}}\) usf. Diese bilden eine neue Reihe \(M',\,M'',\,M''',\,M^{\mathrm{IV}}\) usf., in der kein Glied kleiner sein kann als das vorhergehende.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Die Handschrift hat: \textls[120]{kleiner}.]
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Die Gründe, auf denen die Bildung dieser Reihen beruht, werden an anderer Stelle dargelegt werden.
\par}
\par\smallskip\noindent X1.\hfill50
\clearpage\endgroup

\clearpage\SourceLeaf{401}\ArithmeticHead{394}{L}{ANALYSIS. NACHLASS.}
\noindent\hspace*{\parindent}Wenn beide Umstände zusammentreffen, wenn also die ursprüngliche Reihe sowohl eine obere als auch eine untere Grenze hat oder zur IV\,ten Gattung gehört, dann kann in [der] Reihe \(L',\,L'',\,L'''\) usf. kein Glied vorkommen, das kleiner ist als irgendein Glied der Reihe \(M',\,M'',\,M'''\) usf. Denn angenommen, es wäre \(L'<M^m\). Wenn \(n\) eine beliebige ganze Zahl bezeichnet, die kleiner als 1 und \(m\) (oder auch gleich der kleinsten der beiden Zahlen) ist, dann würde \(L^n\leqq L'\), \(M^n\geqq M^m\) und folglich \(L^n<M^n\) gelten. Das ist ein Widerspruch, da \(L^n\) die obere und \(M^n\) die untere Grenze ein und derselben Reihe \(a^n,a^{n+1},a^{n+2}\) usw. bezeichnen. — Daraus folgt nun leicht, dass die Reihe \(L',\,L'',\,L'''\) usf. eine untere, die Reihe \(M',\,M'',\,M'''\) usf. aber eine obere Grenze hat; jene wollen wir mit \(L\), diese [mit] \(M\) bezeichnen\textsuperscript{*}), und man sieht leicht, dass \(L\) nicht kleiner als \(M\) sein kann, sondern dass entweder \(L>M\) oder \(L=M\) gelten muss. \(L\) nennen wir die letzte obere Grenze der ursprünglichen Reihe \([R]\), \(M\) ihre letzte untere Grenze. Zugleich ist klar, dass \(L,\,M\) auch die letzten beiderseitigen Grenzen der Reihen \(a'',\,a''',\,a^{\mathrm{IV}}\) usf.; \(a''',\,a^{\mathrm{IV}}\) usf. usf. sind, das heißt, dass man bei der Bestimmung der letzten Grenzen einer Reihe so viele ihrer Anfangsglieder weglassen kann, wie man will.
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}\textls[120]{Definition}. Wenn in einer Reihe der vierten Art die letzte obere Grenze und die letzte untere einander gleich sind, so nennt man sie die \textls[120]{absolute} Grenze der Reihe.
\begin{center}6.\end{center}
\noindent\hspace*{\parindent}\textls[120]{Lehrsatz}. Wenn \(a,\,a',\,a''\) usw. eine Reihe mit der absoluten Grenze \(A\) und \(b,\,b',\,b'',\,b'''\) usw. eine Reihe mit der absoluten Grenze \(B\) ist, so hat die Reihe \(a+b,\,a'+b',\,a''+b''\) usw. die absolute Grenze \(A+B\).
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}\textsuperscript{*}) Die erste Reihe hat auch eine obere Grenze \(L'\), die zweite eine untere \(M'\); beide brauchen aber nicht weiter berücksichtigt zu werden.\par}

\clearpage\SourceLeaf{402}\ArithmeticHead{395}{R}{BEMERKUNGEN ZUR REIHENLEHRE. ABSCHNITT II.}
\begin{center}BEMERKUNGEN.\end{center}
\noindent\hspace*{\parindent}Die Begriffe und Sätze, die \textsc{Gauss} in dem vorstehenden Bruchstück entwickelt, sind lange vor der ersten Veröffentlichung dieser Aufzeichnung (1912 im Heft III der \textit{Materialien zu einer wissenschaftlichen Biographie von Gauss}, S. 136) von anderen Mathematikern formuliert und bekannt gemacht worden. Was \textsc{Gauss} kleinste obere beziehungsweise größte untere Grenze nennt, wird gewöhnlich auf B. \textsc{Bolzano} zurückgeführt\textsuperscript{*}); nach M. \textsc{Pasch}\textsuperscript{**}) heißt das obere beziehungsweise untere \textls[120]{Schranke}. Was \textsc{Gauss} als letzte obere beziehungsweise letzte untere Grenze bezeichnet, heißt bei \textsc{Cauchy} der größte beziehungsweise der kleinste der Grenzwerte\textsuperscript{***}); P. \textsc{du Bois Reymond}\textsuperscript{\dag}) spricht von oberer und unterer \textls[120]{Unbestimmtheitsgrenze}. Der Begriff der oberen Schranke findet sich übrigens schon im art. 6. Absatz 4. von \textsc{Gauss}' \textit{Demonstratio nova} (1799), Werke III, S. 10. Während letzte obere und untere Grenzen stets vorhanden sind, ist das Vorhandensein einer \textls[120]{absoluten} Grenze (art. 5.), d. h. eines Grenzwerts oder Limes einer Reihe, ein besonderer Fall.

Die \textls[120]{Reihen}, die \textsc{Gauss} hier betrachtet und auf die er sich \textls[120]{absichtlich} beschränkt, ließen sich mit einem neueren Fachausdruck als abzählbare Mengen bezeichnen, die überdies in einer bestimmten Anordnung vorliegen. Von einer Ausdehnung der Untersuchung auf die »Gesamtheit einer beliebigen Anzahl beliebiger Größen«, d. h. also auf allgemeine Punktmengen auf einer Geraden, versprach sich \textsc{Gauss} »wenig Nutzen« (siehe die einleitenden Worte, S. 390).

Zum art. 4., S. 393, ist noch zu bemerken, dass die Glieder der Reihe [1] die Koeffizienten der Entwicklung der rationalen Funktion [2] nach positiven ganzzahligen Potenzen von \(x\) sind. Mit den sogenannten \textls[120]{rekurrierenden Reihen}, die aus der Entwicklung rationaler Funktionen hervorgehen, besonders mit den zugehörigen \textls[120]{Relationsskalen} und ihren Verallgemeinerungen, hat sich \textsc{Gauss} in jungen Jahren vielfach beschäftigt; siehe die Tagebuchaufzeichnungen Nr. 8 vom 26. Mai, Nr. 10 vom 3. Juni und Nr. 20 vom 16. Juli 1796.

Die letzte Seite der Handschrift enthält Rechnungen zur Osterformel, und zwar mit Beispielen für das achtzehnte Jahrhundert; mit Blick auf die Tagebuchnotiz Nr. 107 vom 16. Mai 1800 wird man daher die Abfassung dieses Bruchstücks auf die Wende vom XVIII. zum XIX. Jahrhundert datieren können.
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}\textsuperscript{*}) \textit{Rein analytischer Beweis des Lehrsatzes, dass zwischen je zwei Werthen, die ein entgegengesetztes Resultat gewähren, wenigstens eine reelle Wurzel der Gleichung liege}, Prag 1817, S. 41, vgl. O. \textsc{Stolz} Mathematische Annalen \textbf{18}, 1881, S. 257.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Mathematische Annalen \textbf{30}, 1887, S. 132.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) \textit{Analyse algébrique}, 1821, S. 132, 151 bezw. 390, 399; Oeuvres, 2. Reihe, t. III, S. 121, 136 bezw. 322, 329.
\par\noindent\hspace*{\parindent}\textsuperscript{\dag}) Antrittsprogramm der Universität Freiburg, 1871, S. 3, vgl. \textit{Allgemeine Functionentheorie} I, 1882, S. 266.
\par}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hfill50\textsuperscript{*}

\clearpage\NoSourceHead\SourceLeaf{403}
\SourceGroup{III}
\HistoricTitle{FRAGEN ZUR METAPHYSIK DER MATHEMATIK.}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, Angefangen im May 1809, S. 136, 137.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Was ist die wesentliche Bedingung dafür, dass eine Verknüpfung von Begriffen als auf eine \textls[120]{Größe} bezogen gedacht werden kann?
\begin{center}2.\end{center}
\noindent\begin{minipage}[t]{.24\linewidth}\vspace{0pt}\centering
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.4pt]
\coordinate (A) at (209,1101);\coordinate (B) at (286,1103);\coordinate (C) at (365,1105);\coordinate (D) at (441,1104);
\coordinate (E) at (209,1180);\coordinate (F) at (283,1181);\coordinate (G) at (362,1184);\coordinate (H) at (440,1185);
\coordinate (I) at (208,1258);\coordinate (J) at (280,1259);\coordinate (K) at (360,1261);\coordinate (L) at (439,1266);
\coordinate (M) at (205,1338);\coordinate (N) at (279,1340);\coordinate (O) at (358,1342);\coordinate (P) at (435,1345);
\foreach \a/\b in {A/B,B/C,C/D,E/F,F/G,G/H,I/J,J/K,K/L,M/N,N/O,O/P,A/E,E/I,I/M,B/F,F/J,J/N,C/G,G/K,K/O,D/H,H/L,L/P}{\draw (\a)--(\b);}
\foreach \p in {A,B,C,D,E,F,G,H,I,J,K,L,M,N,O,P}{\draw[fill=white] (\p) circle[radius=.055cm];}
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[t]{.72\linewidth}\vspace{0pt}\setlength{\parindent}{1.2em}
\noindent\hspace*{\parindent}Alles wird viel einfacher, wenn man zunächst von der unendlichen Teilbarkeit abstrahiert und nur diskrete Größen betrachtet. Zum Beispiel wie bei den biquadratischen Resten: die Punkte als Gegenstände, die \textls[120]{Übergänge}, also Verhältnisse, als Größen. Dabei ist die Bedeutung von \(a+bi-c-di\) sofort klar.
\end{minipage}\par
\begin{center}[3.]\end{center}
\noindent\hspace*{\parindent}Somit ist die Mathematik im allgemeinsten Sinn die Wissenschaft der Verhältnisse, wobei man von allem Inhalt der Verhältnisse abstrahiert.

Ein Verhältnis setzt zwei Dinge voraus und heißt dann einfaches Verhältnis usw.
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}Die allgemeine Vorstellung von Dingen, von denen jedes nur zu zwei anderen in einem Verhältnis der Ungleichheit steht, ist die von Punkten auf einer Linie.
\clearpage\SourceLeaf{404}\ArithmeticHead{397}{R}{FRAGEN ZUR METAPHYSIK DER MATHEMATIK.}
\noindent\hspace*{\parindent}Kann ein Punkt zu mehr als zwei anderen in einem Verhältnis stehen, so ist das Bild dafür die Anordnung durch Linien verbundener Punkte auf einer Fläche. Soll hier aber eine Untersuchung möglich sein, so kann sie nur die Punkte betreffen, die zu dritt in einem Wechselverhältnis stehen und bei denen zwischen den Verhältnissen ein Verhältnis besteht.
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}Ganz besonders wichtig wird es sein, die Theorie des Gegensatzes ohne \textls[120]{Größe} zu klären. So kommen z. B. beim Nivellieren einer Ebene folgende Gegensätze vor. Die Lage der Blase in der Glasröhre ist im Ruhezustand durch [die] geometrische Achse der Röhre [und eine] Linie durch die Ebene der Füße bestimmt.
\begin{center}BEMERKUNG.\end{center}
{\small\noindent\hspace*{\parindent}Die vorstehende Aufzeichnung folgt unmittelbar auf die in den Werken VIII, S. 444, abgedruckte Bemerkung, die auf »1825, Dec. 4« datiert ist. Man vergleiche zu diesem Thema die \textit{Anzeige} der zweiten Abhandlung über die biquadratischen Reste aus dem Jahr 1831, Werke II, S. 169, besonders S. 174 ff., sowie den weiter unten im \textit{Briefwechsel} abgedruckten Brief [6.] von \textsc{Gauss} an \textsc{Grassmann} vom 14. Dezember 1844. Zu dem im art. [5.] als Beispiel herangezogenen Nivellieren einer Ebene vergleiche man die Notiz in den Werken VIII, S. 197.\par}
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{405}
\SourceGroup{IV}
\HistoricTitle{[DARSTELLUNG VON DISKONTINUIERLICHEN FUNKTIONEN.]}
\HistoricCitation{[Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik, Angefangen im May 1809, S. 277.]}
\noindent\hspace*{\parindent}Die diskontinuierliche Funktion von \(t\), die für \(t\) von 0 bis \(180^0\) mit \(\sin t\) übereinstimmt, von \(180^0\) bis \(360^0\) aber verschwindet, ist
\[
=\frac1\pi+\frac12\sin t-\frac2{1{.}3{.}\pi}\cos2t-\frac2{3{.}5{.}\pi}\cos4t-\frac2{5{.}7{.}\pi}\cos6t-\ \text{u.s.w.}
\]
\noindent oder, was dasselbe ist: Wenn der Wert von \(90^0\) bis \(270^0\) verschwinden, von 0 bis \(90^0\) und von \(270^0\) bis \(360^0\) aber mit \(\cos t\) übereinstimmen soll, lautet die Formel
\[
=\frac1\pi+\frac12\cos t+\frac2{1{.}3{.}\pi}\cos2t-\frac2{3{.}5{.}\pi}\cos4t+\frac2{5{.}7{.}\pi}\cos6t-\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}.
\]
\noindent Man kann dies auch so ausdrücken:
\[
\frac2\pi-\frac4{3\pi}\cos u-\frac4{15\pi}\cos2u-\frac4{35\pi}\cos3u-\ \text{u.s.w.}
\]
\noindent ergibt immer den positiven Wert von \(\sin\frac12u\).
\ClosingRule
\par\bigskip\noindent\hspace*{\parindent}Die Funktion von \(u\), die von \(u=-A\) bis \(u=+A\) konstant \(=1\) sein, für alle übrigen Werte aber verschwinden soll, ist
\[
\frac A\pi+\frac{2\sin A}\pi\cdot\cos u+\frac{2\sin2A}{2\pi}\cdot\cos2u+\frac{2\sin3A}{3\pi}\cdot\cos3u+\ \text{u.s.w.}
\]
\ClosingRule
\clearpage\SourceLeaf{406}\ArithmeticHead{399}{R}{DARSTELLUNG VON DISKONTINUIERLICHEN FUNKTIONEN.}
\noindent\hspace*{\parindent}Die Funktion soll von \(u=0\) bis \(u=A\) durch \(A-u\), von \(u=-A\) bis \(u=0\) durch \(A+u\) dargestellt werden, außerhalb dieser Grenzen aber verschwinden:
\[
\begin{aligned}
\frac1\pi\Bigl(\frac12AA+2(1-\cos A)\cos u+\frac24(1-\cos2A)\cos2u\qquad\\
+\frac29(1-\cos3A)\cos3u+\text{u.s.w.}\Bigr)
\end{aligned}
\]
\ClosingRule
\par\bigskip\noindent\hspace*{\parindent}Die Funktion soll konstant \(=B-A\) sein für \(u=-A\) bis \(u=+A\), ferner von \(u=A\) bis \(u=B\) gleichmäßig abnehmen, bis sie für \(u=B\) verschwindet; ebenso soll sie, wenn \(u\) von \(-A\) zu \(-B\) übergeht, gleichmäßig von \(B-A\) zu 0 übergehen und außerhalb der Grenzen \(-B\) und \(+B\), d. h. von \(-180^0\) bis \(-B\) und von \(+B\) bis \(+180^0\), verschwinden:
\[
\begin{aligned}
\frac1\pi\Bigl\{\frac12(BB-AA)+2(\cos A-\cos B)\cos u\qquad\\
+\frac24(\cos2A-\cos2B)\cos2u+\frac29(\cos3A-\cos3B)\cos3u+\text{etc.}\Bigr\}.
\end{aligned}
\]
\begin{center}BEMERKUNG.\end{center}
{\small\noindent\hspace*{\parindent}Auf der vorhergehenden Seite 276 des Handbuchs endet die auf S. 273 beginnende Abhandlung über den Lehrsatz von \textsc{Lagrange}, die in Werke VIII, S. 80—83 abgedruckt ist, mit der Datierung »1847, Mai 13.«\par}
\begin{flushright}\textsc{Schlesinger}.\end{flushright}
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{407}
\SourceGroup{V}
\HistoricTitle{KONVERGENZ DER REIHEN, IN DIE DIE PERIODISCHEN FUNKTIONEN EINER VERÄNDERLICHEN GRÖSSE ENTWICKELT WERDEN.}
\HistoricCitation{[Handschrift von {\scriptsize 13} mit A{\scriptsize 1} bis A{\scriptsize 13} bezeichneten Blättern in Fa, Kapsel {\scriptsize 46}a.]}
\noindent\hspace*{\parindent}Bevor ich zu der Untersuchung selbst übergehe, der diese Denkschrift gewidmet ist, befasse ich mich kurz mit einigen Begriffsbestimmungen, die anderswo entweder noch gar nicht vorkommen oder nicht überall auf die gleiche Weise angewandt werden.
\begin{center}1.\par\smallskip\bfseries Konvergenz der unendlichen Reihen im Allgemeinen.\end{center}
\noindent\hspace*{\parindent}Ich werde unter \textls[120]{Konvergenz}, wenn sie einer unendlichen Reihe ohne weiteren Zusatz zugeschrieben wird, nichts anderes verstehen als die beim unendlichen Fortschreiten der Reihe eintretende unendliche Annäherung ihrer Glieder an 0. Die Konvergenz einer Reihe an sich ist also klar von der Konvergenz ihrer Summation gegen einen endlichen Grenzwert zu unterscheiden; Letztere schließt zwar Erstere ein, aber nicht umgekehrt.

Divergent heißt eine unendliche Reihe, in der bei hinreichend weiter Fortsetzung Glieder auftreten, die jede (vorher) gegebene Größe überschreiten.

Reihen, die weder ohne weiteren Zusatz konvergent noch divergent sind, weisen entweder bei ihrem unendlichen Fortschreiten eine unendliche Annäherung an einen von 0 verschiedenen Grenzwert auf, sodass man sie in diesem Fall als gegen diesen Wert konvergent bezeichnen kann, oder sie sind so beschaffen, dass sie
\clearpage\SourceLeaf{408}\ArithmeticHead{401}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\noindent nie aufhören, in einem endlichen Intervall hin und her zu schwanken. Für unseren Zweck ist es jedoch nicht notwendig, diese Unterscheidung noch weiter im Einzelnen zu verfolgen.

Wir haben demnach drei Arten oder Ordnungen von unendlichen Reihen oder, da zwei dieser Arten wieder in je zwei zerfallen, fünf Ordnungen, nämlich:

I. Divergente Reihen.

II. Reihen, die stets zwischen gewissen Grenzen schwanken.

Schließlich die gegen einen bestimmten Grenzwert konvergierende[n] Reihen, nämlich

III. Reihen, die gegen einen von 0 verschiedenen Grenzwert konvergieren.

IV. und V. Die gegen 0 konvergierenden Reihen, die ich ohne weiteren Zusatz konvergierende Reihen nenne. Der V. Klasse ordne ich diejenigen zu, bei denen die schrittweise Summation eine unendliche Annäherung an eine bestimmte endliche Grenze zeigt, der IV. diejenigen, bei denen dies nicht der Fall ist.

Durch Addition zweier Reihen (indem man das erste Glied der einen Reihe zum ersten der anderen addiert, das zweite zum zweiten usw.) entsteht eine neue Reihe, über deren Klasse sich Folgendes sagen lässt. Die Addition zweier Reihen der fünften Klasse ergibt eine der fünften; die Addition einer Reihe der fünften zu einer der vierten ergibt eine der vierten, und allgemein bleibt die Ordnung unverändert, wenn eine Reihe der fünften oder überhaupt eine von höherer Ordnung hinzuaddiert wird. Daraus lässt sich leicht der allgemeine Schluss ziehen, dass durch Addition beliebig vieler Reihen eine Reihe entsteht, deren Ordnung mit der niedrigsten Ordnung übereinstimmt, zumindest immer dann, wenn nur eine der addierten Reihen diese niedrigste Ordnung hat: Die Addition zweier oder mehrerer Reihen derselben Ordnung kann allerdings in speziellen Fällen eine von höherer Ordnung hervorbringen. Damit hängt auch die Klassifikation derjenigen Reihen zusammen, deren Glieder komplexe Größen sind. Man betrachtet die Reihe der Realteile und die der Imaginärteile jeweils für sich: Gehören sie derselben Ordnung an, so ordnet man auch die ganze Reihe derselben Ordnung zu; im entgegengesetzten Fall richtet sich Letztere nach der niedrigeren Stufe.

Wenn man die Glieder einer unendlichen Reihe
\[
R=A,A',A'',A'''\ \text{u.s.w.}
\]
\par\vfill\noindent{\small X1.}\hfill{\small 51}\par
\clearpage\SourceLeaf{409}\ArithmeticHead{402}{L}{ANALYSIS. NACHLASS.}
\noindent mit den Gliedern einer geometrischen Reihe
\[
1,h,hh,h^3\ \text{u.s.w.}
\]
\noindent multipliziert, so wird die neue Reihe
\[
S=A,hA',hhA'',h^3A'''\ \text{u.s.w.}
\]
\noindent in dem Fall, dass \(h\) kleiner als 1 ist, nicht nur konvergent sein, sondern auch eine konvergente Summation aufweisen, also zur 5\,ten Ordnung gehören, und zwar immer dann, wenn \(R\) nicht divergent ist, also zur 2., 3., 4. oder 5. Ordnung gehört. In der Tat wird, da in jeder nicht divergierenden Reihe keines der Glieder eine gewisse Größe \(g\)[\textsuperscript{*})] überschreiten kann, in der Reihe \(S\) das Glied mit dem Index \(n\) jedenfalls nicht größer sein als \(gh^n\) und jedes der folgenden noch kleiner; ebenso ergibt die Summation der auf dieses Glied folgenden Glieder, wie weit man sie auch fortsetzt, keinen größeren Wert als
\[
\frac{gh^n}{1-h},
\]
\noindent wobei diese Größe einen so kleinen, nicht verschwindenden Wert \(c\) annehmen kann, wie man nur möchte, wenn man \(n\) nur groß genug wählt.

Ist \(h\) größer als 1 oder werden die Glieder der Reihe \(R\) mit den Gliedern einer wachsenden geometrischen Folge multipliziert, so sind drei Fälle denkbar:

I. Betrachtet man \(h\) als veränderlich und lässt es vom Wert [Eins] an allmählich wachsen, so hört \(S\) sofort auf, konvergent zu sein, wie wenig \(h\) den Wert 1 auch überschreitet.

II. \(S\) bleibt bis zu einem bestimmten Wert von \(h\) konvergent, nämlich \(h=\frac1e\), wobei \(e\) ein echter Bruch ist. Dieses »bis« kann einschließlich oder ausschließlich gemeint sein: \(\frac1e\) ist nämlich entweder der letzte Wert des wachsenden \(h\), für den \(S\) konvergent ist, oder der erste, für den \(S\) nicht konvergent ist.

III. \(S\) bleibt stets konvergent, wie groß man \(h\) auch wählen mag, etwa in dem Fall, in dem \(R\) eine Exponentialgröße oder den Sinus oder Kosinus eines Bogens ausdrückt.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) In der Handschrift steht an dieser Stelle noch das Wort »nicht«.]\par}
\clearpage\SourceLeaf{410}\ArithmeticHead{403}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\noindent\hspace*{\parindent}Im Fall I. konvergiert die Reihe \(R\) also langsamer, im Fall III. schneller als jede fallende geometrische Folge; entsprechend konvergiert im Fall II. diese Reihe langsamer als jede fallende geometrische Folge mit einem kleineren Exponenten als \(e\), aber schneller als jede mit irgendeinem größeren Exponenten als \(e\). Insofern steht also unter allen fallenden geometrischen Folgen diejenige, deren Exponent \(=e\) ist, der Reihe \(R\) hinsichtlich der Konvergenz \textls[120]{am nächsten}, und es dürfte daher nicht unpassend sein, \(e\) den Exponenten der Konvergenz der Reihe \(R\) zu nennen. Bei alledem ist klar, dass jene Folge, je nachdem, ob \(S\) selbst für \(h=\frac1e\) noch konvergent ist oder schon divergent wird, noch weniger oder mehr konvergent ist als \(R\), und wir werden weiter unten zeigen, wie eine noch engere Anpassung erreicht werden kann[\textsuperscript{*})].
\begingroup\makeatletter
\long\def\@makefntext#1{\noindent\hspace*{\parindent}#1}
\footnotetext{[\textsuperscript{*}) Siehe den unten folgenden \textls[120]{Anhang}.]}
\endgroup

\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Die zur Analysis gehörenden Begriffsbestimmungen, ihre Unterscheidungen und gegliederten Klassifizierungen, wie sie in den Lehrbüchern gewöhnlich aufgestellt werden, lassen zum Teil noch erkennen, dass man sich bei ihrer Einführung auf einem niedrigen Standpunkt mit einem engeren Blickwinkel befand. Man bildete einen Begriff, um diesem oder jenem praktischen Bedürfnis entgegenzukommen, und fasste dabei keine weiter gesteckten Grenzen ins Auge, als dieses Bedürfnis erforderte. Über diese Grenzen hinaus hatte die Begriffsbestimmung keinen klaren Sinn mehr. Kein Wunder also, dass Widersprüche und Verwirrung die Folge waren, wenn man sich auf Fragen einließ, bei denen dieselben Begriffe außerhalb des Gebiets herangezogen wurden, in dem allein sie ihre Berechtigung hatten. Dazu gehören z. B. die lange umstrittenen Fragen nach den Logarithmen negativer Größen, deren Erörterung immer nur ein Streit um des Kaisers Bart bleiben musste, solange der Begriff des Logarithmus nicht aus einem Guss und in einer für das ganze Gebiet der Größen gültigen, vollkommen klaren Weise festgelegt war. Zu den Ursachen, denen man eine solche Unzulänglichkeit bei den mathematischen Begriffsbestimmungen, die im 17. und 18. Jahrhundert so oft vorkam und zum Teil auch noch in das gegenwärtige Jahrhundert hineinreicht, vor allem zuschreiben muss und auf deren
\par\vfill\hfill{\small 51\textsuperscript{*}}\par
\clearpage\SourceLeaf{411}\ArithmeticHead{404}{L}{ANALYSIS. NACHLASS.}
\noindent nähere Erörterung ich mich hier nicht einlassen will, gehört auch der falsche Blickwinkel, aus dem man die jetzt sogenannten imaginären Größen so lange betrachtet hat. Wir begegnen ihnen zuerst unter der Bezeichnung „unmögliche Größen“ bei denjenigen quadratischen Gleichungen, zu deren Lösung die Quadratwurzel aus einer negativen Größe gezogen werden muss. Insofern bedeutete die Aussage, die Wurzeln der Gleichung seien unmöglich, eigentlich nichts weiter, als dass es keine Wurzeln gebe. Später bemerkte man, dass auch bei algebraischen Gleichungen höheren Grades in den Fällen, in denen sie entweder gar nicht lösbar waren oder zumindest nicht die ihrem Grad entsprechende Anzahl von Wurzeln hatten, die Unlösbarkeit oder die zu geringe Anzahl von Lösungen stets nur darauf beruhte, dass sich aus einer negativen Größe keine Quadratwurzel ziehen ließ, und \textsc{d’Alembert} und \textsc{Euler} verallgemeinerten diese Beobachtung (dem Wesen nach, wenn auch nicht in dieser klaren Ausdrucksweise) zu der Aussage, dass es genüge, eine fiktive Größe \(\surd{-1}\) zuzulassen, damit jede algebraische Gleichung in entwickelter Form ebenso viele Wurzeln habe, wie ihr Grad angibt. Ein hinreichend strenger Beweis dies[es] wichtigsten Lehrsatzes in der Theorie der algebraischen Gleichungen gelang zwar erst viel später; aber schon von da an wurde es immer üblicher, die unpassenden Bezeichnungen als „unmögliche Größen“ aufzugeben und die Größen, die jene fiktive \(\surd{-1}\) enthalten, imaginär zu nennen, im Gegensatz zu den reellen Größen, unter denen man die Gesamtheit aller positiven und negativen Größen verstand. Seitdem sind die imaginären Größen als besondere Art von Größen in den analytischen Kalkül aufgenommen worden, und man ist damit gut gefahren: Mit ihrer Hilfe gelangt man sehr häufig überraschend leicht zu einem Ziel, das ohne sie nur viel mühsamer zu erreichen wäre, oder ihre Einbeziehung rundet manche mathematische Lehre, die nur ungelenk und lückenhaft erscheinen würde, wenn man sie allein auf das Gebiet der reellen Größen beschränken müsste, aufs Schönste ab.

Bei alledem wurden die imaginären Größen, solange ihre Grundlage immer nur in einer Fiktion bestand, in der Mathematik eher als bloß geduldet denn als eingebürgert angesehen und blieben weit davon entfernt, den reellen Größen gleichgestellt zu werden.
\clearpage\SourceLeaf{412}\ArithmeticHead{405}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\noindent Für eine solche Zurücksetzung gibt es jetzt aber keinen Grund mehr, nachdem die Metaphysik der imaginären Größen ins rechte Licht gerückt und nachgewiesen worden ist, dass diese ebenso gut wie die negativen Größen ihre reale, gegenständliche Bedeutung haben\textsuperscript{*}). Ein vollständiges Verständnis der Natur einer analytischen Funktion muss auch die Einsicht in ihr Verhalten bei imaginären Werten des Arguments einschließen, und oft ist diese Einsicht sogar unentbehrlich, um das Verhalten der Funktion im Gebiet der reellen Argumente richtig zu beurteilen. Unerlässlich ist es daher auch, dass sich die ursprüngliche Festlegung des Funktionsbegriffs mit gleicher Präzision auf das ganze Gebiet der Größen erstreckt, das die reellen und die imaginären Größen unter dem gemeinsamen Namen „komplexe Größen“ umfasst[\textsuperscript{**})].
\ClosingRule
\begin{center}[Anhang.]\end{center}
\begin{center}\begin{minipage}{.45\linewidth}
\hrule\smallskip\centering\small [Ein Blatt in Fa, Kapsel {\scriptsize 46}a.]\par\smallskip\hrule
\end{minipage}\end{center}
\begin{center}\bfseries Maßstab für die Konvergenz der Reihen.\end{center}
\begin{center}Allgemeines Glied der Reihe: \(R_n\), der Partialsummenfolge: \(S_n\).\end{center}
\noindent\hspace*{\parindent}Es sei \(\rho_nR_n\) das allgemeine Glied einer neuen Reihe, die weder konvergent noch divergent ist. Dann wird man die Konvergenzen der Reihen \((R)\) und \(\left(\frac1\rho\right)\) als gleich ansehen müssen.

Man wird \(\rho_n\) in die Form bringen müssen
\[
\rho_n=e^{\alpha n}n^\beta(\log n)^\gamma\,{.}\,(\log\log n)^\delta\,{.}\,(\log^3 n)^\varepsilon\ \text{u.s.w.},
\]
\noindent wobei \(\alpha,\beta,\gamma,\delta,{.}\,{.}\,{.}\) positive oder negative Zahlen oder 0 sein können, die erste nicht verschwindende Zahl aber auf jeden Fall positiv sein muss.

Die Bedeutung lässt sich so ausdrücken:
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Göttingische gelehrte Anzeigen, 1831, St. 64. [Werke II, S. 169.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) In der Handschrift folgen noch zwei Artikel, die hier nicht mit abgedruckt wurden.]\par}
\clearpage\SourceLeaf{413}\ArithmeticHead{406}{L}{ANALYSIS. NACHLASS.}
\noindent\hspace*{\parindent}Die Reihe
\begingroup\small\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.85}
\[
\begin{array}{@{}l|c|c|c|c@{}}
\begin{array}{@{}l@{}}
e^{\alpha'n}R_n\\\hline
e^{\alpha n}n^{\beta'}R_n\\\hline
e^{\alpha n}n^\beta(\log n)^{\gamma'}R_n\\\hline
e^{\alpha n}n^\beta(\log n)^\gamma(\log\log n)^{\delta'}[R_n]\\\hline
e^{\alpha n}n^\beta(\log n)^\gamma(\log^2 n)^\delta(\log^3 n)^{\varepsilon'}[R_n]
\end{array}
&\GaussNewcommand{\arraystretch}{1.32}\begin{array}{c}\text{konver-}\\\text{giert}\\\text{oder}\\\text{diver-}\\\text{giert,}\\\text{je nachdem,}\\\text{ob}\end{array}
&\begin{array}{c}\alpha'\\\hline\beta'\\\hline\gamma'\\\hline\delta'\\\hline\varepsilon'\end{array}
&\begin{array}{c}\text{kleiner}\\\text{oder}\\\text{größer}\\\text{[ist]}\\\text{als}\end{array}
&\begin{array}{c}\alpha\\\hline\beta\\\hline\gamma\\\hline\delta\\\hline\varepsilon\end{array}
\end{array}
\]
\endgroup
\noindent Wenn eine der Reihen
\[
e^{\alpha n}R_n,\ e^{\alpha n}n^\beta R_n,\ e^{\alpha n}n^\beta(\log n)^\gamma[R_n]\ \text{u.s.w.}
\]
\noindent weder divergiert noch konvergiert, endet der Ausdruck an dieser Stelle. Trifft d[ies] z. B. auf die dritte zu, so gilt \(\delta=0\), \(\varepsilon=0\) usw.

Die Partialsummenfolge \(S_n\) wird unter [der] Voraussetzung, dass alle Glieder von \((R)\), wenn nicht von Anfang an, so doch von irgendeiner Stelle an das gleiche Vorzeichen haben, unendlich, wenn die erste der Größen
\[
\alpha-1,\ \beta-1,\ \gamma-1,\ \text{u.s.w.},
\]
\noindent die nicht \(=0\) ist, negativ ist oder wenn alle \(=0\) [sind].
\ClosingRule

\clearpage\NoSourceHead\SourceLeaf{414}
\SourceGroup{VI}
\HistoricTitle{BESTIMMUNG DER KONVERGENZ DER REIHEN, IN DIE DIE PERIODISCHEN FUNKTIONEN EINER VARIABLEN ENTWICKELT WERDEN.}
\HistoricCitation{[Handschrift von {\scriptsize 16} mit B{\scriptsize 1} bis B{\scriptsize 16} bezeichneten Seiten in Fa, Kapsel {\scriptsize 46}a.]}
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Die Überschrift bezeichnet zwar den Hauptgegenstand dieser Denkschrift, der jedoch nur einen Teil ihres Inhalts ausmacht. Die Lösung der Aufgabe gehört im eigentlichen Sinne in das Gebiet der Theorie der komplexen (imaginären) Größen, auf die man es sich früher nur ausnahmsweise erlaubte, die Verfahren der Analysis auszudehnen. Die volle Berechtigung, das ganze Gebiet der komplexen Größen gleichermaßen der Analysis zu unterwerfen, habe ich im Jahr 1831 nachgewiesen; doch sind die Wege in diesem Gebiet noch nicht überall gebahnt, und die bisher in der Analysis üblichen Begriffsabgrenzungen wurden ursprünglich fast immer nur unter der stillschweigenden Voraussetzung vorgenommen, dass man nicht über das Gebiet der reellen Größen hinausgeht, und lassen selbst unter dieser Beschränkung nicht selten eine befriedigende Schärfe vermissen. Daher werden mit dem Hauptgegenstand einige Nebenuntersuchungen und Erörterungen zu verbinden sein, die jedoch nicht ausführlicher ausfallen sollen, als es für unsere Zwecke nötig ist.
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Zunächst ist an die bekannte Veranschaulichung der komplexen Größen zu erinnern, bei der jede komplexe Größe \(x+iy\) (die imaginäre Einheit
\clearpage\SourceLeaf{415}\ArithmeticHead{408}{L}{ANALYSIS. NACHLASS.}
\noindent \(\surd{-1}\) wird mit \(i\) bezeichnet) durch den Punkt einer unbegrenzten Ebene dargestellt wird, dessen rechtwinklige Koordinaten in einem beliebig gewählten System \(x\) und \(y\) sind. Damit soll, wie schon an anderer Stelle[\textsuperscript{*})] bemerkt wurde, nur die Bewegung im an sich vom Räumlichen unabhängigen Bereich der abstrakten komplexen Größen erleichtert und eine Sprache dafür bereitgestellt werden.

Auf diese Weise veranschaulicht eine Linie in der Ebene eine mit unendlich kleinen Differenzen stetig fortschreitende Reihe komplexer Größen. Diese Reihe werde ich einen \textls[120]{Zug} nennen und jede Größe, die zu einem bestimmten Zug gehört, eine \textls[120]{Stelle} in diesem Zug. Ist die letzte der komplexen Größen, die einen Zug bilden, gleich der ersten, während alle dazwischenliegenden paarweise verschieden sind, so wird dieser \textls[120]{geschlossene} Zug durch eine geschlossene Linie dargestellt. Der von dieser Linie eingeschlossene Bereich der Ebene stellt wiederum alle diejenigen komplexen Größen dar, die stetig miteinander zusammenhängen und in diesem Zug ihre Begrenzung finden. Sie werde ich eine \textls[120]{Schicht} komplexer Größen nennen. Dieser Begriff lässt sich noch allgemeiner auffassen als die Gesamtheit aller komplexen Größen, die stetig miteinander zusammenhängen und von den übrigen, nicht dazu zählenden Größen durch \textls[120]{einen oder mehrere} geschlossene Züge getrennt sind. Im letzteren Fall bildet einer dieser Züge, der äußerste, die Grenze zum übrigen unendlichen Gebiet (das dann auch als eine unendliche Schicht bezeichnet werden kann); die anderen dienen dazu, im Inneren eine oder mehrere Schichten --- in der räumlichen Vorstellung: Inseln oder Enklaven --- abzutrennen.
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Eine durch einen Zug komplexer Größen begrenzte Schicht steht zu diesem Zug in einer gewissen Beziehung, ähnlich derjenigen, die man ausdrückt, wenn man von einem Flächenstück sagt, es liege rechts oder links von seiner Begrenzungslinie\textsuperscript{**}). Diese Unterscheidung ist nur dann eindeutig, wenn man auf der
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe den art. {\scriptsize 5}. der Jubiläumsschrift von {\scriptsize 1849} \textit{Beiträge zur Theorie der algebraischen Gleichungen}, Werke III, S. {\scriptsize 79}.]\par
\noindent\hspace*{\parindent}\textsuperscript{**}) Da hier nicht der Ort ist, weiter in die Metaphysik des Räumlichen einzudringen, gehe ich nicht darauf ein, dass die Wechselbeziehung zwischen Vorwärts-\par}
\clearpage\SourceLeaf{416}\ArithmeticHead{409}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\noindent Linie eine bestimmte Richtung als Vorwärtsrichtung festlegt: Wählt man dafür die entgegengesetzte Richtung, so liegt links, was vorher rechts lag, und umgekehrt. Ebenso muss bei einem Zug komplexer Größen, der eine Schicht \(S\) begrenzt oder, was dasselbe ist, zwei solche Schichten \(S\) und \(S'\) trennt, eine bestimmte Durchlaufrichtung festgelegt werden. Das Kennzeichnende am Verhältnis einer Schicht zu ihrem Grenzzug lässt sich dann am einfachsten so ausdrücken: Es seien \(t,t+\alpha\) zwei komplexe Größen in diesem Zug, die sich unendlich wenig unterscheiden, wobei die erste vorangeht und die andere folgt; \(t+\beta\) sei eine andere, ebenfalls unendlich wenig von \(t\) verschiede[ne] komplexe Größe, und
\[
\frac\beta\alpha=k+il.
\]
\noindent Dann wird (wenn wir den singulären Fall ausschließen, in dem die Größe \(t\) in der räumlichen Darstellung des Zuges eine Spitze bildet) \(l=0\) oder unendlich klein sein, wenn \(t+\beta\) zum Zug selbst gehört. Für einen positiven endlichen Wert von \(l\) gehört dagegen die Größe \(t+\beta\) zu einer der beiden Schichten \(S\) und \(S'\), für einen negativen zur anderen. Dieses Verhältnis bleibt für den ganzen Zug dasselbe, ebenso wie jemand, der einen See unmittelbar am Ufer so zu umrunden beginnt, dass der See rechts von ihm liegt, ihn stets zu seiner Rechten behält, solange er nicht umkehrt.

Man kann dies so ausdrücken: Die Schicht, der die positiven Werte von \(l\) entsprechen, hat ein positives Verhältnis zum Grenzzug, die andere ein negatives. Offenbar vertauschen sich diese Bezeichnungen, sobald man im Grenzzug die entgegengesetzte Durchlaufrichtung wählt. Daraus lässt sich die Bedeutung eines Ausdrucks erkennen, den ich im Folgenden gelegentlich verwenden werde. Es seien \(F,F'\) die beiden möglichen Durchlaufrichtungen in einem Zug \(Z\), der die Schicht \(S\) begrenzt; ebenso
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent Rückwärts und Rechts-Links erst durch Hinzunahme des dritten Gegensatzes Oben-Unten zwischen den Raumteilen, die die Fläche trennt, einen festen Sinn erhält, und auch nicht darauf, dass dieses Verhältnis nicht durch eine apriorische Definition gegeben ist, sondern nur durch den Vergleich mit etwas \textls[120]{wirklich Vorhandenem}, das drei Dimensionen aufweist, erkannt werden kann, sofern darin die Bezeichnungen bereits feststehen. Vgl. Göttingische gelehrte Anzeigen 1831, S. 637 [Werke II, S. 177]. Die abstrakte allgemeine Theorie der komplexen Größen hat mit beidem nichts zu tun.\par}
\smallskip\noindent{\small X1.}\hfill{\small 52}\par
\clearpage\SourceLeaf{417}\ArithmeticHead{410}{L}{ANALYSIS. NACHLASS.}
\noindent \(f,f'\) die beiden Durchlaufrichtungen in einem Zug \(z\), der die Schicht \(s\) begrenzt. Ist nun das Verhältnis von \(S\) zu \(Z\) bei der Durchlaufrichtung \(F\) dasselbe wie das Verhältnis von \(s\) zu \(z\) bei der Durchlaufrichtung \(f\), sind also beide positiv oder beide negativ, so drücke ich dies aus, indem ich die Durchlaufrichtungen \(F\) in Bezug auf \(S\) und \(f\) in Bezug auf \(s\) als gleich betrachte. Dann sind offenbar auch \(F'\) und \(f'\) gleich. Daraus ergibt sich von selbst, was in dem am Ende des zweiten Abschnitts [S. {\small 408}] erwähnten Fall, in dem eine Schicht komplexer Größen durch \textls[120]{mehrere} voneinander verschiedene Züge begrenzt wird, unter gleicher Durchlaufrichtung in diesen Zügen zu verstehen ist. Es verhält sich damit ebenso, wie wenn man sämtliche Uferlinien eines[\textsuperscript{*})] eine oder mehrere Inseln einschließenden Sees in einer solchen Richtung abläuft, dass man den See immer auf derselben Seite hat, also entweder immer rechts oder immer links.
\begingroup\makeatletter\long\def\@makefntext#1{\noindent\hspace*{1.2em}#1}\makeatother
\footnotetext{[\textsuperscript{*}) Hier stehen in der Handschrift noch die Worte: \textls[120]{Sees, welcher}]}\endgroup

\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Um dies an einem einfachen Beispiel zu erläutern, seien \(A,a,a',A'\) reelle Größen, wobei jede folgende algebraisch größer ist als die vorhergehende, das heißt, \(a-A\), \(a'-a\), \(A'-a'\) sind alle positiv; Entsprechendes gilt für die reellen Größen \(B,b,b',B'\). Ich bezeichne die acht komplexen Größen
\[
\begin{gathered}
A+Bi,\quad A'+Bi,\quad A+B'i,\quad A'+B'i,\\
a+bi,\quad a'+bi,\quad a+b'i,\quad a'+b'i
\end{gathered}
\]
\noindent der Reihe nach mit \(C^{0,0},\,C^{1,0},\,C^{0,1},\,C^{1,1},\,c^{0,0},\,c^{1,0},\,c^{0,1},\,c^{1,1}\). Ferner bezeichne ich den Bereich der komplexen Größen \(x+yi\), in dem \(x\) zwischen \(A\) und \(A'\), \(y\) hingegen zwischen \(B\) und \(B'\) liegt, mit \(S\). Ebenso bezeichne ich denjenigen Bereich, in dem \(x\) zwischen \(a\) und \(a'\), \(y\) hingegen zwischen \(b\) und \(b'\) liegt, mit \(s\). Schließlich ist zu beachten, dass \(S\) durch den geschlossenen Weg \(Z\) begrenzt wird, der sich aus vier Teilwegen von \(C^{00}\) nach \(C^{10}\), von \(C^{10}\) nach \(C^{11}\), von \(C^{11}\) nach \(C^{01}\) und von \(C^{01}\) nach \(C^{00}\) zusammensetzt, und zwar so, dass im ersten und dritten Abschnitt der Imaginärteil konstant bleibt, im zweiten und vierten hingegen der Realteil. Entsprechend sei \(z\) der geschlossene Weg, der den Bereich \(s\) begrenzt und dessen vier Bestandteile man erhält, wenn man in denen von \(Z\) einfach überall \(C\) durch \(c\) ersetzt. Man erkennt leicht, dass auf diese Weise sowohl der Bereich \(S\)
\clearpage\SourceLeaf{418}\ArithmeticHead{411}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\noindent zum Weg \(Z\) als auch der Bereich \(s\) zum Weg \(z\), wenn bei beiden Wegen die angegebene Durchlaufrichtung vorausgesetzt wird, in einem positiven Verhältnis stehen oder dass diese Durchlaufrichtungen für \(Z\) in Bezug auf \(S\) und für \(z\) in Bezug auf \(s\) gleich sind.

Nehmen wir nun aber aus den komplexen Größen in \(S\) diejenigen heraus, die den Bereich \(s\) bilden, und zugleich diejenigen, die den Weg \(z\) bilden, so bleibt ein einziger zusammenhängender Bereich übrig, den ich mit \(\Sigma\) bezeichne und dessen vollständigen Rand die beiden Wege \(Z,z\) bilden. In Bezug auf diesen Bereich \(\Sigma\) sind nun die oben angegebenen Durchlaufrichtungen der Wege nicht gleich, sondern entgegengesetzt: Der Durchlaufrichtung \(C^{00}\ C^{10}\ C^{11}\ C^{01}\ C^{00}\) würde die folgende entsprechen: \(c^{00}\ c^{01}\ c^{11}\ c^{10}\ c^{00}\). Vgl. die räumliche Darstellung, in der die gleichen Durchlaufrichtungen durch die Pfeile gekennzeichnet sind.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.5pt]
\draw (0,0) rectangle (6,4.8);
\draw (1.33,1.8) rectangle (2.88,3.88);
\node[above left,inner sep=2pt] at (0,4.8) {\(C^{11}\)};
\node[above right,inner sep=2pt] at (6,4.8) {\(C^{01}\)};
\node[below left,inner sep=2pt] at (0,0) {\(C^{10}\)};
\node[below right,inner sep=2pt] at (6,0) {\(C^{00}\)};
\node[above left,inner sep=2pt] at (1.33,3.88) {\(c^{11}\)};
\node[above right,inner sep=2pt] at (2.88,3.88) {\(c^{01}\)};
\node[below left,inner sep=2pt] at (1.33,1.8) {\(c^{10}\)};
\node[below right,inner sep=2pt] at (2.88,1.8) {\(c^{00}\)};
\draw[->,>=stealth] (-.42,1.23)--(-.42,3.65);
\draw[->,>=stealth] (4.2,-.48)--(1.5,-.48);
\draw[->,>=stealth] (2.1,1.27) .. controls (3.2,1.02) and (3.72,1.83) .. (3.63,2.78);
\end{tikzpicture}
\end{center}
\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Hier muss noch der Satz hervorgehoben werden, dass sich ein Bereich \(\Sigma\), der durch zwei oder mehr geschlossene Wege begrenzt ist, in ebenso viele Teilbereiche zerlegen lässt, die jeweils nur von einem einzigen Weg begrenz\raisebox{.45ex}{t} werden. Zum Beweis dieses Satzes braucht man nur zu zeigen, dass sich \(\Sigma\) stets in zwei andere Bereiche \(\Sigma'\) und \(\Sigma''\) zerlegen lässt, sodass \(\Sigma'\) nur durch einen einzigen Weg begrenzt wird und die Anzahl der Wege, durch die \(\Sigma''\) begrenzt ist, um eins kleiner ist als die Zahl der Randwege von \(\Sigma\). Es seien \(Z\) und \(z\) zwei voneinander getrennte Randwege von \(\Sigma\) und \(\zeta=Cc\), \(\zeta'=C'c'\) zwei weitere Wege, die so beschaffen sind, dass ihre Anfangspunkte \(C\) und \(C'\) zu \(Z\) und ihre Endpunkte \(c\) und \(c'\) zu \(z\) gehören, dass sie selbst keinen Punkt gemeinsam haben und dass der Bereich, der durch den geschlossenen Weg \(CC'c'cC\) begrenzt wird (wobei \(CC',\,cc'\) jeweils Teile von \(Z,z\) sind), ganz zum Bereich \(\Sigma\) gehört, also einen Teil davon bildet. Von der Möglich-
\par\vfill\hfill{\small 52\textsuperscript{*}}\par
\clearpage\SourceLeaf{419}\ArithmeticHead{412}{L}{ANALYSIS. NACHLASS.}
\noindent keit, diese Bedingungen zu erfüllen, überzeugt man sich leicht, wenn man bedenkt, dass sich aufgrund des Wegzusammenhangs des Bereichs \(\Sigma\) die beiden Wege \(Z,z\) durch einen ganz in diesem Bereich liegenden Weg \(Cc\) verbinden lassen und dass man nötigenfalls den zweiten Weg \(C'c'\) beliebig nahe am ersten wählen darf. Der durch den Weg \(CC'c'cC\) begrenzte Bereich ist also das geforderte \(\Sigma'\); bezeichnet man das, was nach dem Abtrennen dieses Bereichs von \(\Sigma\) übrig bleibt, mit \(\Sigma''\), so gehören zu seinem Rand erstens diejenigen Wege, die gegebenenfalls außer \(Z\) und \(z\) noch den Rand von \(\Sigma\) bildeten, und zweitens anstelle dieser beiden Wege \(Z,z\) der einfache, ebenfalls geschlossene Weg \(Ccc''c'C'C''C\), wobei \(c''\) einen beliebigen Punkt auf dem nicht geschlossenen Weg bezeichnet, der von \(z\) übrig bleibt, wenn man \(cc'\) davon abtrennt, und ebenso \(C''\) einen beliebigen Punkt auf \(Z\) außerhalb von \(CC'\).

Es ließe sich übrigen[s] auch nachweisen, dass auf diese Weise \(\Sigma''\) tatsächlich einen einzigen wegzusammenhängenden Bereich bildet, was ich hier aber unterlasse, teils weil dazu noch einige weitere Erörterungen erforderlich wären, teils weil es für den vorliegenden Zweck ausreicht, dass \(\Sigma''\), ob es nun einen einzigen zusammenhängenden [Bereich] oder mehrere getrennte darstellt, insgesamt gewiss eine um eins geringere Anzahl geschlossener Randwege aufweist als \(\Sigma\).

Man beachte noch, dass in der Gesamtheit der Randwege von \(\Sigma'\) und \(\Sigma''\) erstens die Randwege von \(\Sigma\) wieder auftreten und zweitens noch die Wege \(\zeta\) und \(\zeta'\) hinzukommen, und zwar jeder zweimal. Man sieht aber leicht, dass für \(\zeta\) als Randweg von \(\Sigma'\) und für \(\zeta\) als Randweg von \(\Sigma''\) entgegengesetzte Durchlaufrichtungen gelten müssen, wenn diese Bereiche in demselben Verhältnis zu ihm stehen sollen, und dasselbe gilt für \(\zeta'\). In den Anwendungen also, in denen sich zwei an sich gleiche, aber mit entgegengesetzten Durchlaufrichtungen auftretende Wege als einander aufhebend betrachten lassen, kann man die Gesamtheit der Randwege von \(\Sigma\) mit der Gesamtheit der Randwege von \(\Sigma'\) und \(\Sigma''\) gleichsetzen und demnach auch mit der Gesamtheit der einfachen Randwege sämtlicher Bereiche, die aus weiterer Zerlegung hervorgehen.

\begin{center}6.\end{center}
\noindent\hspace*{\parindent}Die Definition eines Integrals \(\int ft\,dt\) lässt sich auf zwei verschiedene Arten angeben.
\clearpage\SourceLeaf{420}\ArithmeticHead{413}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\noindent\hspace*{\parindent}Zum einen definiert man das Integral als eine Funktion von \(t\), deren Differentiation \(ft\,{.}\,dt\) ergibt.

Die zweite Art geht zunächst von einer Integration zwischen bestimmten Grenzen \(t_0\) und \(T\) aus. Man teilt die Differenz \(T-t_0\) in eine beliebige Anzahl, z. B. \(n\), gleicher oder ungleicher Teile
\[
t_1-t_0,\ t_2-t_1,\ t_3-t_2,\ { .}\,{.}\,{.},\ T-t_{n-1},
\]
\noindent und bestimmt die Summe
\[
\begin{gathered}
(t_1-t_0)ft_0+(t_2-t_1)ft_1+(t_3-t_2)ft_2\\
+\mathinner{\cdotp\,\cdotp\,\cdotp}+(T-t_{n-1})ft_{n-1}.
\end{gathered}
\]
\noindent Diese Summe wird je nach Art und Anzahl der Teilstücke verschieden sein, aber einem bestimmten Grenzwert \(S\) beliebig nahe kommen, wenn man die Größe der Teile immer weiter abnehmen und damit ihre Anzahl unbegrenzt zunehmen lässt. Mit dem Ausdruck Integral \(\int ft\,{.}\,dt\), von \(t=t_0\) bis \(t=T\) genommen, oder symbolisch mit
\[
\int\limits_{t_0}^{T} ft\,{.}\,dt
\]
\noindent bezeichnet man nun genau diesen Grenzwert \(S\), der in verkürzter Ausdrucksweise als Summe unendlich vieler unendlich kleiner Elemente \(ft\,{.}\,dt\) zwischen den Werten \(t=t_0\) und \(t=T\) auftritt oder in geometrischer Darstellung als Quadratur. Da dieses \(S\) von der Wahl der Integrationsgrenzen \(t_0\) und \(T\) abhängt und sich bei gleichbleibendem \(t_0\) zugleich mit \(T\) ändert, kann man es als Funktion von \(T\) betrachten; bezeichnet man diese Funktion mit \(FT\), so wird, wie sich leicht nachweisen lässt,
\[
dFT=fT\,{.}\,dT
\]
\noindent gelten oder, wenn man \(t\) statt \(T\) schreibt,
\[
dFt=ft\,{.}\,dt.
\]
\noindent Daraus geht klar hervor, dass beide Definitionen übereinstimmen.

\begin{center}7.\end{center}
\noindent\hspace*{\parindent}Der zweiten, summatorischen Begründungsweise liegt in Bezug auf die Funktion \(ft\) stillschweigend die Voraussetzung zugrunde, dass ihr
\clearpage\SourceLeaf{421}\ArithmeticHead{414}{L}{ANALYSIS. NACHLASS.}
\noindent Wert zwischen den Grenzen \(t=t_0\) und \(t=T\) überall bestimmt und dabei endlich ist. Dazu füge ich einige Erläuterungen hinzu.

Die Forderung, dass der Wert von \(ft\) bestimmt sein soll, ist schon von selbst erfüllt, wenn diese Funktion zu der Klasse derjenigen gehört, die \textsc{Euler}, nicht gerade glücklich, als einförmig\textsuperscript{*}) bezeichnet hat und die man treffender einwertig nennen könnte, da ihr Kennzeichen gerade darin besteht, dass jedem Wert der Variablen nur ein einziger Wert der Funktion entspricht.

Ist hingegen \(ft\) eine mehrwertige Funktion, so muss nach einem Prinzip bestimmt werden, welcher der verschiedenen Werte der Funktion für jeden Wert von \(t\) zwischen den Grenzen \(t_0\) und \(T\) gelten soll. Das Prinzip, dass die Werte der Funktion stetig zusammenhängen sollen, wird, sobald \(ft\) für einen der Werte von \(t\) gegeben ist, zur Bestimmung des Zweigs ausreichen, solange man nicht auf einen Wert von \(t\) stößt, für den der betreffende Wert von \(ft\) mit einem anderen zusammenfällt (sich also zwei Zweige kreuzen); in diesem Fall muss der weitere Verlauf auf andere Weise festgelegt werden. Übrigens verstehe ich unter einem stetigen Verlauf nur, dass unendlich kleinen Veränderungen von \(t\) unendlich kleine Änderungen von \(ft\) entsprechen, und sehe einen Übergang von reellen zu imaginären Werten \textls[120]{nicht} als Unterbrechung der Stetigkeit an.

Die zweite Bedingung, nach der der Wert von \(ft\), solange \(t\) die Grenzen \(t_0\) und \(T\) nicht überschreitet, überall endlich sein soll, ist übrigens nicht zwingend erforderlich. Man nehme an, dass \(ft\) für \(t=t'\) unendlich wird, aber für alle zwischen \(t_0\) und \(t'\) liegenden Werte endlich bleibt. Ist \(t'-\omega\) ein solcher Wert, so hat \(\displaystyle\int\limits_{t_0}^{t'-\omega} ft\,{.}\,dt\) einen bestimmten endlichen Wert, und wenn dieser bei gegen null abnehmendem \(\omega\) nicht über alle Grenzen wächst, sondern nur einem endlichen Grenzwert \(G\) beliebig nahe kommt, so wird es zulässig
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}\textsuperscript{*}) Angemessener wäre es, diejenigen Funktionen einförmig oder einformig zu nennen, die für alle Werte von \(x\) nach einem einzigen Gesetz gebildet werden; zweiförmig oder vielförmig wären dann dagegen die Funktionen, bei denen für die Werte zwischen bestimmten Grenzen ein Gesetz und zwischen anderen ein anderes gilt, kurz: diejenigen, die man früher unstetige Funktionen nannte. In jüngster Zeit hat [man] aber begonnen, die Bezeichnungen stetige und unstetige Funktion in einer anderen Bedeutung zu verwenden.\par}
\clearpage\SourceLeaf{422}\ArithmeticHead{415}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\noindent sein, unter \(\displaystyle\int\limits_{t_0}^{t'}\) genau diesen Grenzwert zu verstehen. Bleibt dann auch \(ft\) für alle Werte von \(t\) endlich, die zwischen \(t'\) und \(T\) liegen, den letzteren eingeschlossen, und ist \(t'+\omega\) ein solcher Wert, so hat \(\displaystyle\int\limits_{t'+\omega}^{T} ft\,{.}\,dt\) einen bestimmten endlichen Wert. Kommt dieser bei gegen null abnehmendem \(\omega\) nur einem endlichen Grenzwert beliebig nahe, so darf dieser Grenzwert \(G'\) als Wert von \(\displaystyle\int\limits_{t'}^{T} ft\,{.}\,dt\) betrachtet werden und mit gleichem Recht die Summe \(G+G'\) als Wert von \(\displaystyle\int\limits_{t_0}^{T} ft\,{.}\,dt\)[\textsuperscript{*})].

Wenn hingegen diese Bedingungen nicht beide erfüllt sind, das heißt, wenn bei unendlich werdendem \(ft'\)
\[
\int\limits_{t_0}^{t'-\omega} ft\,{.}\,dt\ \text{und}\ \int\limits_{t'+\omega}^{T} ft\,{.}\,dt,
\]
\noindent bei gegen null abnehmendem \(\omega\), nicht beide einen endlichen Grenzwert haben, so bildet bei der zweiten Begründungsweise der Wert \(t=t'\) eine unüberwindbare Trennwand, solange man sich dabei (wie man es bisher immer getan hat) ausschließlich auf reelle Werte von \(t\) beschränkt. Hier zeigt sich also eine Lücke in der Integralrechnung: Denn in all den unzähligen Fällen, in denen \(ft\,{.}\,dt\) nicht als das Differential einer analytischen[\textsuperscript{**})] Funktion \(Ft\) dargestellt werden kann, das heißt einer solchen, die für jeden Wert von \(t\) eine allgemeingültige Wertbestimmung durch algebraische oder fest etablierte transzendente Operationen ermöglicht, und in denen man daher die Bedeutung von \(\int ft\,{.}\,dt\) nur nach unserer zweiten Begründungsweise auffassen kann, bleiben unter den zuvor genannten Umständen die beiden Gruppen von Funktionswerten diesseits und jenseits der Trennwand ohne Verbindung. Infolgedessen hat man dann in solchen Fällen öfter ungerechtfertigte Willkür zugelassen, während die strenge Wissenschaft für jede analytische Funktion, die sie in ihren Bereich aufnimmt, eine allgemeingültige Herleitung aus einem einheitlichen Prinzip verlangt. Allerdings ist in der neueren Mathematik immer wieder und in vielen Fällen gegen diese Forderung verstoßen worden.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) In der Handschrift lautet die untere Grenze des Integrals \(t'\); zuvor schrieb \textsc{Gauss} für die untere Grenze abwechselnd \(t_0\) und \(t^0\).]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Früher hieß es »entwickelten«, was \textsc{Gauss} durchgestrichen hat.]\par}

\clearpage\SourceLeaf{423}\ArithmeticHead{416}{L}{ANALYSIS. NACHLASS.}
\begin{center}8.\end{center}
\noindent\hspace*{\parindent}Dieser Mangel lässt sich nur dadurch gründlich beheben, dass man den imaginären Größen völlig gleiche Rechte einräumt, also die Analysis gleichmäßig auf das ganze Gebiet der komplexen Größen ausdehnt. In diesem Gebiet kann man auf unendlich vielen verschiedenen Wegen stetig von einem Wert der veränderlichen Größe \(t\) zu einem anderen gelangen und so bei der Integration \(\int ft\,{.}\,dt\) solche Werte von \(t\) umgehen, für die \(ft\) unendlich groß wird. Eine vollständige Abhandlung über die unter diesem Gesichtspunkt betrachtete Theorie der Integration würde viel mehr Raum erfordern, als hier zulässig ist: Einige für unsere Hauptuntersuchung notwendige Sätze müssen jedoch hier entwickelt werden.

\raisebox{-.4ex}{*}I. Wenn sich eine analytische Funktion \(Ft\) angeben lässt, aus deren Differentiation \(ft\,{.}\,dt\) hervorgeht, und diese Funktion einwertig ist, so ist auch \(ft\) eine einwertige Funktion.\textsuperscript{*} [\textsuperscript{*})]
\begin{center}9.\end{center}
\noindent\makebox[\linewidth][s]{.\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}\par
\begin{center}\rule{.36\linewidth}{.4pt}\\[2pt]{\small [Ein Zettel in Fa, Kapsel {\scriptsize 46}a.]}\\[-2pt]\rule{.36\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Die Funktion \(ft\) habe für alle Werte von \(t=x+iy\), deren imaginärer Teil \(iy\) unterhalb bestimmter Grenzen liegt, für die also \(y\) nicht größer als \(h\) ist, bestimmte endliche gewählte Funktionswerte, die stetig zusammenhängen und mit der Periode \(2\pi\) in \(x\) periodisch sind, sodass
\[f(t+2\pi)=ft.\]
\noindent Für jeden bestimmten Wert von \(y\), der nicht größer als \(h\) ist, lässt sich \(ft\) durch die konvergente Reihe[\textsuperscript{**})]
\[\begin{aligned}
ft={}&P+2P_1\cos x+2P_2\cos 2x+2P_3\cos 3x+\text{u.s.w.}\\
 &+2Q_1\sin x+2Q_2\sin 2x+2Q_3\sin 3x+\text{u.s.w.}
\end{aligned}\]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) Die zwischen \raisebox{-.4ex}{*} und \textsuperscript{*} gesetzte Stelle ist in der Handschrift durchgestrichen.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) Vgl. den auf der ungerechtfertigten Vertauschung zweier Grenzübergänge beruhenden Beweisversuch für die Konvergenz der \textsc{Fourier}reihe einer stetigen Funktion, Werke VII, {\scriptsize 1906}, S. {\scriptsize 470}.]\par}
\clearpage\SourceLeaf{424}\ArithmeticHead{417}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\noindent ausdrücken, wobei gilt
\[\begin{aligned}
2\pi P_n&=\int\limits_0^{2\pi}\cos nx\,{.}\,f(x+iy)\,{.}\,dx\\
2\pi Q_n&=\int\limits_0^{2\pi}\sin nx\,{.}\,f(x+iy)\,{.}\,dx,
\end{aligned}\]
\noindent sodass sie bestimmte Funktionen von \(y\) sind. Für \(y=0\) gehe
\[\begin{array}{cccc}P_n&\text{über}&\text{in}&A_n\\Q_n&\text{„}&\text{„}&B_n.\end{array}\]
\noindent Setzt man \(dft=f't\,{.}\,dt\), so erhält man
\[\begin{aligned}
2\pi\frac{dP_n}{dy}&=i\int\limits_0^{2\pi}\cos nx f'(x+iy)dx\\
2\pi\frac{dQ_n}{dy}&=i\int\limits_0^{2\pi}\sin nx f'(x+iy)dx,
\end{aligned}\]
\noindent wobei man sich leicht davon überzeugen kann, dass diese Ergebnisse auch dann gültig blieben, wenn innerhalb der festgesetzten Grenzen \(f'(x+iy)\) auch einmal oder einige Male unendlich würde\textsuperscript{*}), obwohl dieser Fall schon mit unserer Voraussetzung, dass der gewählte Funktionszweig nur einen Wert hat, unvereinbar ist.
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}\textsuperscript{*}) Die wesentlichen Punkte des Beweises sind folgende. \(Fx,fx\) seien Funktionen von \(x\), die von \(x=A\) bis \(x=A+D\) endliche gewählte Funktionswerte haben, die sich stetig ändern, wobei \(D\) positiv ist. Man kann beweisen, dass \(\frac{dFx}{dx}=fx\) für jeden Wert von \(x\) in diesem Intervall gilt, doch ist der Beweis auf den Fall \(x=A\) nicht anwendbar. Ich behaupte, dass diese Beziehung auch für diesen Wert selbst gilt.

Es sei \(a\) eine unendlich kleine Größe,
\[FA=G,\quad fA=g,\quad F(A+ab)=G+ac,\]
\noindent wobei man annehmen darf, dass auch \(b\) und \(c\) unendlich klein sind. Es sei ferner
\[\begin{gathered}
f(A+ab)=g+d\\
\int\limits_{A+ab}^{A+a}fx\,{.}\,dx=(a-ab)(g+d+e),
\end{gathered}\]
\noindent wobei \(d,e\) unendlich klein sein werden. Also\par}
\par\noindent{\footnotesize X1.}\hfill{\footnotesize 53}\par
\clearpage\SourceLeaf{425}\ArithmeticHead{418}{L}{ANALYSIS. NACHLASS.}
\noindent\hspace*{\parindent}Betrachtet man aber \(y\) als konstant, so gilt
\[\begin{aligned}
\frac{d\cos nx f(x+iy)}{dx}&=-n\sin nx f(x+iy)+\cos nx f'(x+iy)\\
\frac{d\sin nx f(x+iy)}{dx}&=n\cos nx f(x+iy)+\sin nx f'(x+iy).
\end{aligned}\]
\noindent Also
\[\begin{aligned}
-n\int\limits_0^{2\pi}\sin nx f(x+iy)dx+\int\limits_0^{2\pi}\cos nx f'(x+iy)dx&=0\\
n\int\limits_0^{2\pi}\cos nx f(x+iy)dx+\int\limits_0^{2\pi}\sin nx f'(x+iy)dx&=0,
\end{aligned}\]
\noindent weil \(\cos nx f(x+iy)\) nach Voraussetzung an den Integrationsgrenzen \(x=0\) und \(x=2\pi\) gleiche Werte annimmt und \(\sin nx f(x+iy)\) an beiden Grenzen \(=0\) ist. Folglich gilt
\[\begin{aligned}
-2n\pi Q_n-2\pi i\frac{dP_n}{dy}&=0\\
2n\pi P_n-2\pi i\frac{dQ_n}{dy}&=0
\end{aligned}\]
\noindent d. i.
\[\frac{dP_n}{dy}=inQ_n,\quad\frac{dQ_n}{dy}=-inP_n\]
\noindent und folglich
\[\frac{ddP_n}{dy^2}=nnP_n,\]
\noindent mit der allgemeinen Lösung
\[P_n=\alpha_n e^{ny}+\beta_n e^{-ny}\]
\noindent in der \(\alpha_n,\beta_n\) zwei beliebige Konstanten bezeichnen. Damit ergibt sich dann auch
\[Q_n=-\alpha_n i e^{ny}+\beta_n i e^{-ny}.\]
\noindent Diese Konstanten sind dadurch bestimmt, dass für \(y=0\)
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\[F(A+a)=G+ac+(a-ab)(g+d+e)\]
\noindent und
\[\frac{F(A+a)-FA}{a}=(g+d+e)(1-b)+c,\]
\noindent also von \(g\) um eine unendlich kleine Größe verschieden.\par}
\clearpage\SourceLeaf{426}\ArithmeticHead{419}{R}{KONVERGENZ DER ENTWICKLUNG PERIODISCHER FUNKTIONEN.}
\[P_n=A_n,\quad Q_n=B_n\]
\noindent gelten muss, also
\[\alpha_n=\tfrac12(A_n+iB_n),\quad\beta_n=\tfrac12(A_n-iB_n).\]
\noindent Wir haben demnach
\[P_0=A_0,\quad P_1=\tfrac12 A_1(e^y+e^{-y})+\tfrac12 iB(e^y-e^{-y})\]
\noindent und allgemein
\[P_n=\tfrac12 A_n(e^{ny}+e^{-ny})+\tfrac12 iB_n(e^{ny}-e^{-ny}),\]
\noindent und ebenso
\[Q_n=\tfrac12 B_n(e^{ny}+e^{-ny})-\tfrac12 iA_n(e^{ny}-e^{-ny}).\]
\begin{center}\vspace{3em}\rule{.24\linewidth}{.4pt}\end{center}

\clearpage\SourceLeaf{427}\NoSourceHead
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}[VII.]\par\medskip\large [ÜBER DIE KONVERGENZ\\DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.]\end{center}
\begin{center}\rule{.36\linewidth}{.4pt}\\[2pt]{\small [Vier Zettel, Astr. d{\scriptsize 1}, Kapsel {\scriptsize 90}.]}\\[-2pt]\rule{.36\linewidth}{.4pt}\end{center}
\begin{center}[1.]\end{center}
\noindent{\small [Erster Zettel]}\par
\noindent\hspace*{\parindent}[Es sei für]
\begin{equation}t=\cos u+i\sin u\tag*{[1]}\end{equation}
\begin{equation}\frac{1}{(1-\alpha t)(1-\alpha t^{-1})}=T,\tag*{[2]}\end{equation}
\noindent so haben [wir]
\begin{equation}(1-\alpha\alpha)T=1+2\alpha\cos u+2\alpha\alpha\cos 2u+2\alpha^3\cos 3u+\text{u.s.w.},\tag*{[3]}\end{equation}
\[\begin{aligned}
(1-\alpha\alpha)^3TT={}&1+\alpha\alpha+4\alpha\cos u+(6\alpha\alpha-2\alpha^4)\cos 2u\\
 &+(8\alpha^3-4\alpha^5)\cos 3u+(10\alpha^4-6\alpha^6)\cos 4u+\text{etc.}
\end{aligned}\]
\noindent [Für] \(\alpha=\operatorname{tang}\theta\) [ist]
\begin{equation}T=\frac{1}{1+\alpha\alpha-2\alpha\cos u}=\frac{\cos\theta^2}{1-\sin 2\theta\,{.}\,\cos u},\tag*{[4]}\end{equation}
\begin{equation}(1-\alpha\alpha)T=\frac{\cos 2\theta}{1-\sin 2\theta\,{.}\,\cos u}.\tag*{[5]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}[Es bezeichne\textsuperscript{*}) \(v\) die wahre, \(E\) die exzentrische, \(M\) die mittlere Anomalie und \(\varepsilon=\sin\varphi\) die Exzentrizität, so ist]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Die Bezeichnungen entsprechen denen der \textit{Theoria motus}, {\scriptsize 1809}, siehe Werke VII ({\scriptsize 1906}), S. {\scriptsize 17, 19}.]\par}
\clearpage\SourceLeaf{428}\ArithmeticHead{421}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\begin{equation}\frac{dv}{dM}=\frac{\surd(1-\varepsilon\varepsilon)}{(1-\varepsilon\cos E)^2}=\frac{\cos\varphi}{(1-\sin\varphi\,{.}\,\cos E)^2}.\tag*{[6]}\end{equation}
\noindent\hspace*{\parindent}[Ferner ist]
\begin{equation}1-\varepsilon\cos E=0\tag*{[7]}\end{equation}
\noindent für
\begin{equation}\left\{\begin{aligned}
\cos E&=\frac1\varepsilon\\
\sin E&=i\frac{\surd(1-\varepsilon\varepsilon)}{\varepsilon}\\
E&=i\log\frac{1+\surd(1-\varepsilon\varepsilon)}{\varepsilon}
\end{aligned}\right.\tag*{[8]}\end{equation}
\begin{equation}M[=E-\varepsilon\sin E]=i\left\{\log\frac{1+\surd(1-\varepsilon\varepsilon)}{\varepsilon}-\surd(1-\varepsilon\varepsilon)\right\}\tag*{[9]}\end{equation}
\begin{equation}\left\{\begin{aligned}
\cos M+i\sin M&=\left\{\frac{1-\surd(1-\varepsilon\varepsilon)}{\varepsilon}\right\}e^{+\surd(1-\varepsilon\varepsilon)}\\
 &=\operatorname{tg}\tfrac12\varphi\,{.}\,e^{+\cos\varphi}.
\end{aligned}\right.\tag*{[10]}\end{equation}
\begin{center}\textls[120]{Beispiel:}\end{center}
\begingroup\small\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.35}
\[\begin{array}{lrr}
\hfill\varepsilon=0{,}254236&0{,}4685742&2{,}3666507\\
\hfill\varphi=14^0\,43'\,41''{,}950&\underline{5{,}0172181}&\underline{2{,}3428710}\\
\hfill\cos\varphi\;{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\;9{,}9854903&4{,}2115277&1{,}8118966\\
\hfill\kappa[=\log_{10}e]\;{.}\,{.}\,{.}\,{.}\;9{,}6377843&\underline{0{,}9371484}&\underline{2{,}8114452}\\
\hfill\operatorname{tg}\tfrac12\varphi\;{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\,{.}\;9{,}1114013&3{,}5474520&1{,}2707953\\
\hfill+0{,}4200245&\underline{1{,}4057226}&\underline{3{,}2800194}\\
\raisebox{-.7\baselineskip}{\([\log_{10}\operatorname{tg}\tfrac12\varphi\,{.}\,e^{\cos\varphi}=]\;9{,}5314258\)}&2{,}9412684&0{,}7396514\\
&1{,}8742968&3{,}7485936
\end{array}\]\endgroup
\bigskip\noindent{\small [Zweiter Zettel]}\par
\begin{center}\bfseries Verzweigungspunkte beim Kepler-Problem.\end{center}
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}Die Exzentrizität \(=f\); sonst die üblichen Bezeichnungen [wie im art. 1.].
\clearpage\SourceLeaf{429}\ArithmeticHead{422}{L}{ANALYSIS. NACHLASS.}
\begin{equation}\left\{\begin{aligned}
\cos E&=\frac1{\sin\varphi}\\
\sin E&=i\operatorname{cotang}\varphi\\
e^{iE}&=\operatorname{tang}\tfrac12\varphi\\
E&=i\log\operatorname{cotg}\tfrac12\varphi
\end{aligned}\right.\tag*{[11]}\end{equation}
\begin{equation}\left\{\begin{aligned}
M&=i(\log\operatorname{cotg}\tfrac12\varphi-\cos\varphi)\\
e^{iM}&=\operatorname{tang}\tfrac12\varphi\,{.}\,e^{\cos\varphi}=\operatorname{tang}\tfrac12\theta\\
\cos M&=\frac1{\sin\theta}=\frac1g\\
\sin M&=i\operatorname{cotg}\theta.
\end{aligned}\right.\tag*{[12]}\end{equation}
\noindent\hspace*{\parindent}Geht hier
\[E\ \text{in}\ E+\varepsilon\]
\noindent und damit
\[M\ \text{in}\ M+\mu\]
\noindent über, so ist
\begin{equation}\mu=\frac12 f\sin E\,{.}\,\varepsilon\varepsilon+\frac16 f\cos E\,{.}\,\varepsilon^3-\frac1{24}f\sin E\,{.}\,\varepsilon^4\ \text{u.s.w.}\tag*{[13]}\end{equation}
\noindent und es ergeben sich die Werte von \(1-f\cos E\)
\begin{equation}=f\sin E\,{.}\,\varepsilon+\frac12 f\cos E\,{.}\,\varepsilon\varepsilon-\frac16 f\sin E\,{.}\,\varepsilon^3\ \text{u.s.w.}\tag*{[14]}\end{equation}
\noindent [und von] \(1-g\cos M\)
\begin{equation}=g\sin M\,{.}\,\mu+\frac12 g\cos M\,{.}\,\mu\mu-\frac16 g\sin M\,{.}\,\mu^3\ \text{u.s.w.}\tag*{[15]}\end{equation}
\noindent\hspace*{\parindent}Man hat also
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{g\sin M\,{.}\,\cos\varphi}{2f\sin E\,{.}\,(1-g\cos M)}\Omega,\tag*{[16]}\end{equation}
\noindent wobei
\begin{equation}\Omega=\frac{1+\tfrac13\operatorname{cotg}E\,{.}\,\varepsilon}{1+\operatorname{cotg}E\,{.}\,\varepsilon}\tag*{[17]}\end{equation}
\begin{equation}=1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon,\tag*{[18]}\end{equation}
\noindent oder
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}\left(1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon\right).\tag*{[19]}\end{equation}
\noindent Oder, da
\clearpage\SourceLeaf{430}\ArithmeticHead{423}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\begin{equation}\varepsilon\varepsilon=\frac{2\mu}{f\sin E}=\frac{2(1-g\cos M)}{fg\sin E\,{.}\,\sin M}=\frac{2(1-g\cos M)}{-\cos\varphi\,{.}\,\cos\theta},\tag*{[20]}\end{equation}
\noindent also
\begin{equation}\varepsilon=-i\vsroot{\frac{2(1-g\cos M)}{\cos\varphi\,{.}\,\cos\theta}}\tag*{[21]}\end{equation}
\noindent [ist, so folgt]
\begin{equation}1-\frac23\operatorname{cotg}E\,{.}\,\varepsilon=1+\frac{\surd8}{3\cos\varphi^{\frac32}}\vsroot{\frac{1-g\cos M}{\cos\theta}},\tag*{[22]}\end{equation}
\begin{equation}\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}+\frac{\surd2}{3\cos\varphi^{\frac32}}\vsroot{\frac{\cos\theta}{1-g\cos M}}.\tag*{[23]}\end{equation}
\begin{center}[3.]\end{center}
\noindent\hspace*{\parindent}Es ist, wenn man \(\operatorname{tang}\tfrac12\theta=\gamma\) setzt [vgl. die Gleichungen [1] bis [5] des art. 1.],
\begin{equation}\left\{\begin{aligned}
\frac{\cos\theta}{1-g\cos M}&=\frac{1-\gamma\gamma}{(1-\gamma e^{iM})(1-\gamma e^{-iM})}\\
 &=1+2\gamma\cos M+2\gamma\gamma\cos 2M+\text{etc.},
\end{aligned}\right.\tag*{[24]}\end{equation}
\begingroup\small
\begin{equation}\begin{gathered}
\vsroot{\frac{\cos\theta}{1-g\cos M}}=\surd(1-\gamma\gamma)\\
\left\{\begin{aligned}
&1+\tfrac12\,{.}\,\tfrac12\gamma\gamma+\tfrac{1\,{.}\,1\,{.}\,3\,{.}\,3}{2\,{.}\,2\,{.}\,4\,{.}\,4}\gamma^4+{.}\,{.}\,{.}\\
&+2\,{.}\,\tfrac12\gamma\left(1+\tfrac12\,{.}\,\tfrac34\gamma\gamma+\tfrac{1\,{.}\,3\,{.}\,3\,{.}\,5}{2\,{.}\,4\,{.}\,4\,{.}\,6}\gamma^4\,{.}\,{.}\,{.}\right)\cos M\\
&+2\,{.}\,\tfrac12\,{.}\,\tfrac34\gamma\gamma\left(1+\tfrac12\,{.}\,\tfrac56\gamma\gamma+{.}\,{.}\,{.}\right)\cos 2M\\
&{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\right.
\end{gathered}\tag*{[25]}\end{equation}
\endgroup
\noindent Also der Koeffiz[ient] von \(\cos nM\)
\begin{equation}\begin{aligned}
={}&2\surd(1-\gamma\gamma)\,\frac12\,{.}\,\frac34\,{.}\,\frac56\,{.}\,{.}\,{.}\,\frac{2n-1}{2n}\gamma^n\\
 &\qquad\left(1+\frac12\,{.}\,\frac{2n+1}{2n+2}\gamma\gamma+\text{etc.}\right)
\end{aligned}\tag*{[26]}\end{equation}
\noindent oder näherungsweise
\begin{equation}=2\gamma^n\frac{\Pi2n}{2^{2n}\Pi n^2}=\frac{2\gamma^n}{\surd n\pi}.\tag*{[27]}\end{equation}
\noindent Es ist also in der Entwickl[ung] von \(\frac{dv}{dM}\) [siehe die Gleichung [6] des art. 1.] der Koeffizient von \(\cos nM\)
\begin{equation}=\gamma^n\!\left\{1+\frac{\surd8}{3\cos\varphi^{\frac32}\,{.}\,\surd n\pi}\right\}.\tag*{[28]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\SourceLeaf{431}\ArithmeticHead{424}{L}{ANALYSIS. NACHLASS.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}\textls[120]{Berechnung von}\end{center}
\[\frac{\cos\varphi}{rr}-\frac12\,{.}\,\frac{\cos\theta}{1-g\cos M}-\vsroot{\frac{2\cos\theta}{9\cos\varphi^3}}\,{.}\,\frac1{\surd(1-g\cos M)}.\]
\begingroup\small\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.12}
\[\begin{array}{|r|r|r|r|r|}\hline
\mathbf{0}&\mathbf{7{.}30}&\mathbf{15}&\mathbf{22{.}30}&\mathbf{30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
9{,}0755074&9{,}1775110&9{,}3721414&9{,}5531812&9{,}7012866\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
1{,}5860936&1{,}4650937&1{,}2282173&0{,}9996419&0{,}8056631\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}7930468&0{,}7325468{}^{1}\! /\! {}_{2}&0{,}6141086{}^{1}\! /\! {}_{2}&0{,}4998209{}^{1}\! /\! {}_{2}&0{,}4028315{}^{1}\! /\! {}_{2}\\[5pt]
6{,}3500223&5{,}0207860&3{,}2073126&2{,}1139830&1{,}5031284\\
4{,}3621180&3{,}3013954&1{,}9134674&1{,}1304353&0{,}7232142\\
2{,}1199858&1{,}8443079&1{,}4040911&1{,}0792140&0{,}8632133\\
-0{,}1320815&-0{,}1249173&-0{,}1102459&-0{,}0956663&-0{,}0832991\\\hline
\mathbf{37{.}30}&\mathbf{45}&\mathbf{52{.}30}&\mathbf{60}&\mathbf{67{.}30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
9{,}8210018&9{,}9189472&0{,}0003148&0{,}0688354&0{,}1271730\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}6435474&0{,}5069145&0{,}3903762&0{,}2899096&0{,}2025649\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}3217737&0{,}2534572{}^{1}\! /\! {}_{2}&0{,}1951881&0{,}1449548&0{,}1012824{}^{1}\! /\! {}_{2}\\[5pt]
1{,}1409876&0{,}9106165&0{,}7550363&0{,}6448331&0{,}5637800\\
0{,}4979105&0{,}3635116&0{,}2779585&0{,}2205532&0{,}1803718\\
0{,}7162428&0{,}6119894&0{,}5351490&0{,}4766959&0{,}4310911\\
0{,}0731657&0{,}0648845&0{,}0580712&0{,}0524160&0{,}0476829\\\hline
\end{array}\]
\clearpage
\[\begin{array}{|r|r|r|r|r|}
\mathbf{75}&\mathbf{82{.}30}&\mathbf{90}&\mathbf{97{.}30}&\mathbf{105}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}1772582&0{,}2205162&0{,}2580194&0{,}2905886&0{,}3188614\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}1261601&0{,}0590558&0&0{,}0519782&0{,}0976412\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}0630800{}^{1}\! /\! {}_{2}&0{,}0295279&0&0{,}0259891&0{,}0488206\\[5pt]
0{,}5023709&0{,}4547435&0{,}4171224&0{,}3869850&0{,}3625946\\
0{,}1512739&0{,}1296163&0{,}1131365&0{,}1003750&0{,}0903572\\
0{,}3947905&0{,}3654387&0{,}3414181&0{,}3215863&0{,}3051167\\
0{,}0436935&0{,}0403115&0{,}0374322&0{,}0349763&0{,}0328793\\\hline
\mathbf{112{.}30}&\mathbf{120}&\mathbf{127{.}30}&\mathbf{135}&\mathbf{142{.}30}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}3433384&0{,}3644158&0{,}3824100&0{,}3975726&0{,}4101036\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}1375940&0{,}1723203&0{,}2022082&0{,}2275697&0{,}2486541\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}0687970&0{,}0861601{}^{1}\! /\! {}_{2}&0{,}1011041&0{,}1137848{}^{1}\! /\! {}_{2}&0{,}1243270{}^{1}\! /\! {}_{2}\\[5pt]
0{,}3427239&0{,}3264877&0{,}3132368&0{,}3024894&0{,}2938861\\
0{,}0824157&0{,}0760823&0{,}0710224&0{,}0669937&0{,}0638190\\
0{,}2914001&0{,}2799796&0{,}2705095&0{,}2627252&0{,}2564245\\
0{,}0310919&0{,}0295742&0{,}0282951&0{,}0272295&0{,}0263574\\\hline
\mathbf{150}&\mathbf{157{.}30}&\mathbf{165}&\mathbf{172{.}30}&\mathbf{180}\\
9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827&9{,}8782827\\
0{,}4201606&0{,}4278648&0{,}4333064&0{,}4365470&0{,}4376232\\[5pt]
9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038&9{,}0536038\\
0{,}2656582&0{,}2787348&0{,}2879972&0{,}2935240&0{,}2953612\\[5pt]
9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866&9{,}5332866\\
0{,}1328291&0{,}1393674&0{,}1439986&0{,}1467620&0{,}1476806\\[5pt]
0{,}2871588&0{,}2821096&0{,}2785969&0{,}2765259&0{,}2758415\\
0{,}0613685&0{,}0595482&0{,}0582917&0{,}0575546&0{,}0573116\\
0{,}2514534&0{,}2476962&0{,}2450688&0{,}2435144&0{,}2429998\\
0{,}0256631&0{,}0251348&0{,}0247636&0{,}0245431&0{,}0244699\\\hline
\end{array}\]\endgroup
\clearpage\SourceLeaf{432}\ArithmeticHead{425}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\noindent\hspace*{\parindent}Der konstante Teil von
\[\frac{\surd2}{3\cos\varphi^{\frac32}}\vsroot{\frac{\cos\theta}{1-g\cos M}}\]
\noindent ist gleich
\[\vsroot{\frac{\cos\theta}{9\cos\varphi^3}}\,{.}\,\frac1{\operatorname{Med}(\sin(45^0-\tfrac12\theta),\;\sin(45^0+\tfrac12\theta))},\]
\noindent in Zahlen \(0{,}5508570\), auch
\begin{equation}\frac{\surd2}{3\cos\varphi^{\frac32}}\,{.}\,\frac1{\operatorname{M[ed]}\left(1,\frac{\cos\tfrac12\theta}{\surd\cos\theta}\right)}.\tag*{[29]}\end{equation}
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\endgroup\ArithmeticHead{425}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}

\clearpage\ArithmeticHead{425}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\GaussNewcommand{\vsroot}[1]{\mathord{\vcenter{\hbox{\Large\(\surd\)}}}#1}
\begin{center}[4.]\end{center}
\noindent{\small [Dritter Zettel]}\par
\begin{center}\textbf{Nr. 2 als weiterer Zusatz.}\end{center}
\noindent\hspace*{\parindent}Indem man
\begin{equation}\begin{gathered}
\cos\varphi=p,\ \cos\theta=q,\\
{}[x=1-g\cos M,\ y=1-f\cos E]
\end{gathered}\tag*{[30]}\end{equation}
\noindent setzt, erhält man[\textsuperscript{*})]
\begin{equation}\left\{\begin{aligned}
\frac{px}{yy}={}&\frac12q\left(\begin{aligned}
 &1-\frac13\,{.}\,\frac1p\,{.}\,i\varepsilon-\frac1{12}\varepsilon\varepsilon+\frac1{60}\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac pq\varepsilon\varepsilon-\frac16\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\right)\\
 &\ \times\left(\begin{aligned}
 &1+\frac1p\,{.}\,i\varepsilon+\frac13\varepsilon\varepsilon+\frac5{12}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad-\frac34\,{.}\,\frac1{pp}\varepsilon\varepsilon-\frac12\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\right)
\end{aligned}\right.\tag*{[31]}\end{equation}
\[\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}=\right]1
 &+\frac23\,{.}\,\frac1p i\varepsilon+\frac14\varepsilon\varepsilon+\frac{13}{30}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &+\frac14\,{.}\,\frac pq\varepsilon\varepsilon-\frac16\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}\\
 &-\frac5{12}\,{.}\,\frac1{pp}\varepsilon\varepsilon-\frac12\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad-\frac7{36}\,{.}\,\frac1p i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac1q i\varepsilon^3\,{.}\,{.}\,{.}\\
 &\qquad+\frac14\,{.}\,\frac1{p^3}i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\]
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Die in der Handschrift an dieser Stelle folgende Gleichung ist unvollständig, die vollständige Gleichung findet sich auf der zweiten Seite des Blättchens; wir haben diese gleich hier eingefügt und die unvollständige weggelassen.]\par}
\noindent{\scriptsize X\,1.}\hfill{\small 54}\par
\clearpage\SourceLeaf{433}\ArithmeticHead{426}{L}{ANALYSIS. NACHLASS.}
\begin{equation}\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}\right]={}&1+\frac23\frac1p i\varepsilon+\frac1{12ppq}(3ppq+3p^3-5q)\varepsilon\varepsilon\\
 &+\frac1{180p^3q}(43ppq+15p^3-45q)i\varepsilon^3\,{.}\,{.}\,{.}
\end{aligned}\tag*{[32]}\end{equation}
\begin{equation}\begin{aligned}
\varepsilon={}&-i\vsroot{\frac{2x}{pq}}-\frac13 i\frac{x}{ppq}\\
 &-\frac1{36}i\vsroot{\frac{2x^3}{pq}}\left\{\frac5{p^3q}-\frac3{pq}+\frac9{qq}\right\}\,{.}\,{.}\,{.}
\end{aligned}\tag*{[33]}\end{equation}
\[\begin{aligned}
\left[\frac2q\,{.}\,\frac{px}{yy}=\right]1
 &+\frac23\vsroot{\frac{2x}{p^3q}}+\frac29\,{.}\,\frac{x}{p^3q}\\
 &\qquad+\frac1{54}\vsroot{\frac{2x^3}{p^9q^5}}(5q-3ppq+9p^3)\\
 &-\frac16\,{.}\,\frac{x}{p^3qq}(3ppq+3p^3-5q)\\
 &\qquad-\frac1{18}\vsroot{\frac{2x^3}{p^9q^5}}(3ppq+3p^3-5q)\\
 &\qquad-\frac1{90}\vsroot{\frac{2x^3}{p^9q^5}}(43ppq+15p^3-45q)\\
 &\qquad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\]
\begin{equation}\begin{aligned}
={}&1+\frac23\vsroot{\frac{2x}{p^3q}}+\frac1{18}\,{.}\,\frac{x}{p^3qq}(19q-9ppq-9p^3)\\
 &+\frac1{270}\vsroot{\frac{2x^3}{p^9q^5}}(235q-189ppq-45p^3)\\
 &\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}
\end{aligned}\tag*{[34]}\end{equation}
\noindent\hspace*{\parindent}Der Logarithmus von
\begin{equation}\frac1{540}\vsroot{\frac2{p^9q^3}}(235q-189ppq-45p^3)\tag*{[35]}\end{equation}
\noindent ist \(9{,}9046115\). Die Multiplikation mit \(\surd(1-g\cos M)\) auf der dritten Seite[\textsuperscript{*})].
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Näherungsweise wird \((n)\) dargestellt durch
\[\frac{G(\operatorname{tang}\frac12\theta)^n}{(n+2{,}6)^{\frac52}},\quad \log G=7{,}18800\]
\noindent oder auch
\[\frac{G(\operatorname{tang}\frac12\theta)^n}{(n+2{,}54)^{\frac52}},\quad [\log]G\ [=]\ 7{,}18234.\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Die dritte und vierte Seite unseres Blättchens enthalten fast nur Zahlenreihen, die nicht abgedruckt sind.]\par}
\clearpage\endgroup

\clearpage\SourceLeaf{434}\ArithmeticHead{427}{R}{KONVERGENZ DER ENTWICKLUNG DER MITTELPUNKTSGLEICHUNG.}
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\noindent{\small [Vierter Zettel]}\par
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}Bestimmung des Kurvenzugs komplexer Werte von
\[E=p+qi;\]
\begin{equation}q=\log\operatorname{tg}(45^0+\tfrac12\theta),\tag*{[36]}\end{equation}
\noindent [für reelle Werte von \(M=E-f\sin E,\)]
\begin{equation}p-\frac{f\sin p}{\cos\theta}=M,\text{[\textsuperscript{*})]}\tag*{[37]}\end{equation}
\begin{equation}\frac{\log\operatorname{tg}(45^0+\tfrac12\theta)}{kf\,{.}\,\operatorname{tg}\theta}=\cos p,\tag*{[38]}\end{equation}
\noindent \(k\) [der] Modul[\textsuperscript{**})] d[er] \textsc{Brigg}[schen] Log[arithmen.]
\par\noindent\hspace*{\parindent}Für \(M=0;\quad p=0;\quad\theta=68.\ 27.\ 39{,}75\)
\[\begin{array}{r@{\;}l@{\qquad}l}
\log\operatorname{tg}\left(45^0+\dfrac\theta2\right)\;{.}\,{.}\,{.}&9{,}8577971\ 5&\text{Zahl}=0{,}7207708\\[4pt]
\operatorname{tg}\theta\;{.}\,{.}\,{.}&0{,}4037371\ 5&\\
kf\;{.}\,{.}\,{.}&9{,}4540600.&
\end{array}\]
\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\begingroup\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.2}
\[\begin{array}{c|r|l}
\theta&p&M\\\hline
71^0&-20^0\ 0'\ 0''&+\ 19.\ 25.\ 42\\
76&-37.\ 2.\ 0&+\ 56.\ 24.\ 12\text{[\textsuperscript{***})]}\\
81&-52.\ 4.\ 22&+137.\ 10.\ 24
\end{array}\]
\endgroup
\par\vfill\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Gauss} hat hier und im Folgenden die Exzentrizität mit \(e\) bezeichnet; wir haben in Übereinstimmung mit dem art. [2.] dafür \(f\) gesetzt.]\par
\noindent\hspace*{\parindent}[\textsuperscript{**}) In der Handschrift steht hier \textls[120]{Basis}.]\par
\noindent\hspace*{\parindent}[\textsuperscript{***}) In der Handschrift sind hier und in der Tabelle auf der folgenden Seite für \(\theta=76^0\) die unrichtigen Werte \(p=-35^0\,13'\,33''\), \(M-p=89^0\,29'\,3''\), \(M=54^0\,15'\,30''\) angegeben und errechnet. Nun ist der Logarithmus von \(\cos35^0\,13'\,33''\) gleich \(9{,}9\underline{1}216\), während der richtige Wert von \(\log_{10}\cos p\), wie er sich durch Subtraktion der Zahlen \(9{,}35622\) und \(9{,}45406\) (siehe auf der folgenden Seite) ergibt, \(9{,}9\underline{0}216\) lautet. \textsc{Gauss} hat also bei dieser Subtraktion ein Versehen begangen. Im Text sind überall die richtigen Zahlen eingesetzt.]\par}
\noindent\hfill{\small 54\textsuperscript{*}}\hspace*{.1\linewidth}\par
\clearpage\SourceLeaf{435}\ArithmeticHead{428}{L}{ANALYSIS. NACHLASS.}
\begingroup\setlength{\arraycolsep}{8pt}\GaussNewcommand{\arraystretch}{1.3}
\[\begin{array}{r@{\;}c|c}
&\theta=76^0&\theta=81^0\\\cline{2-3}
\log\operatorname{tg}\left(45^0+\dfrac\theta2\right)&9{,}95945&0{,}04298\\[3pt]
\operatorname{tg}\theta&0{,}60323&0{,}80029\\
&9{,}35622&9{,}24269\\
kf&\underline{9{,}45406}&\underline{9{,}45406}\\
{}[\cos p&9{,}90216&9{,}78863]\\
p&-37.\ 2.\ 0\text{[\textsuperscript{*})]}&[-52.\ 4.\ 22]\\
\sin p&9{,}77980&9{,}89696\\
f\text{ in Bogensekunden}&\underline{5{,}13070}&\underline{5{,}13070}\\
&4{,}91050&5{,}02766\\
\cos\theta&9{,}38368&9{,}19433\\
{}[M-p\text{ in Bogensekunden }=]&336372&681286\\
&93.\ 26.\ 12\text{[\textsuperscript{*})]}&189.\ 14.\ 46
\end{array}\]
\endgroup
\par\noindent\rule{.25\linewidth}{.4pt}\par\smallskip
{\footnotesize\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe die Fußnote \textsuperscript{***}) auf der vorigen Seite.]\par}
\vspace{2cm}\begin{center}\rule{.32\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\SourceLeaf{436}\NoSourceHead
\HistoricTitle{BRIEFWECHSEL.}
\NumberedItem{1}
\HistoricTitle{\textsc{Gauss} an C. F. \textsc{Hindenburg}.}
\begin{flushright}Braunschweig d. 8\textsuperscript{ten} Oct. 1799.\end{flushright}
\noindent\hspace*{.18\linewidth}Sehr geehrter,\par
\noindent\hspace*{.18\linewidth}hochverehrter Herr Professor,

\indent ich nehme mir die Freiheit, Ihnen hiermit ein Exemplar einer von mir vor Kurzem fertiggestellten kleinen Schrift[\textsuperscript{*})] zukommen zu lassen, und bitte Sie, es freundlicherweise als ein bescheidenes Zeichen meiner Hochachtung vor Ihren großen Verdiensten anzunehmen. Vielleicht haben Sie auf die eine oder andere Weise Gelegenheit, etwas dazu beizutragen, dass diese Schrift allgemein bekannt wird; mir aber wird es die größte Freude bereiten, wenn Sie ihr Ihre überaus wertvolle Zustimmung schenken. Erlauben Sie mir nur die eine Bemerkung, dass ich sie aus mehr als einem sehr wichtigen Grund so kurz und knapp geschrieben habe; zwar hat das zur Folge, dass nicht jeder gleich beim ersten flüchtigen Lesen das Ganze erfasst; doch das spielt bei einem Aufsatz, der eigentlich nur für die Geübtere bestimmt sein kann, keine Rolle, und ich habe schon mehrere überzeugende Belege dafür, dass man bei aufmerksamer, nicht übereilter Lektüre nichts Unklares darin gefunden hat.

\indent Es ist schon zweieinhalb Jahre her, dass ich mir einmal die Freiheit nahm, Ihnen zu schreiben und Ihnen einen kleinen Aufsatz über
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Demonstratio nova etc.} Helmstadii 1799, Werke III, S. 1.]
\par}
\clearpage\SourceLeaf{437}\ArithmeticHead{430}{L}{ANALYSIS. BRIEFWECHSEL.}
\noindent den wichtigen Lehrsatz \textsc{von Lagrange} zu übermitteln[\textsuperscript{*})], wobei Herr H[of]r[at] \textsc{Kästner} in Göttingen damals freundlicherweise die Weiterleitung übernehmen wollte. Da ich nicht feststellen konnte, dass Sie davon in Ihrem \textls[120]{Archiv} Gebrauch gemacht haben, und von Ihnen auch keine Antwort auf mein Schreiben erhalten habe, muss ich daraus wohl schließen, dass es Sie nicht erreicht hat. Wie dem auch sei, aus mehreren Gründen bin ich jetzt froh, dass mein Beweis jenes Lehrsatzes \textls[120]{nicht} gedruckt worden ist, teils weil ich das \textsc{Laplace}’sche Verfahren[\textsuperscript{**})], das mir damals noch unbekannt war, bei Weitem vorziehe und für eleganter und subtiler halte, teils weil ich später erhebliche Erweiterungen des Lehrsatzes selbst gefunden habe[\textsuperscript{***})], die ich bekannt machen werde, sobald mir andere Arbeiten die Muße dazu lassen. Ich wäre Ihnen jedoch dankbar, wenn Sie mir freundlicherweise mitteilen könnten, ob Sie den erwähnten Aufsatz erhalten haben oder nicht, und ihn mir im ersten Fall zurückschicken würden, zumal Sie nach der ausführlichen Behandlung dieser Themen durch meinen hochverehrten Freund, Herrn Prof. \textsc{Pfaff}[\textsuperscript{\ensuremath{\dagger}})], ohnehin nicht mehr daran denken dürften, davon Gebrauch zu machen.

\indent Der Druck meiner auf der letzten Messe angekündigten \textit{Disquiss. Arithmett.} hat sich leider durch verschiedene ärgerliche Umstände stark verzögert; das Werk wird etwa 30 bis 40 Bogen umfassen, von denen kaum die Hälfte gedruckt ist; ich hoffe jedoch, den Druck, der seit einigen Monaten ganz unterbrochen ist, bald wieder zügig fortzusetzen und das Ganze dann bald zu vollenden.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Dieser Aufsatz ist nach einer Handschrift im Nachlass (Fb, Kapsel 46a) abgedruckt: Werke VIII, S. 76; vgl. auch die Tagebuchaufzeichnung Nr. 49 vom 27. Dezember 1796.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe den VII. Abschnitt der Abhandlung von \textsc{Laplace} \textit{Mémoire sur l’usage du calcul aux différences partielles dans la théorie des suites}, Histoire de l’Acad. des Sciences, Jahrgang 1777, Paris 1780, Mémoires etc. S. 113; vgl. \textit{Mécanique céleste} I, Paris, an VII (1798—99), Buch II, Nr. 22.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) Siehe die Tagebuchaufzeichnung Nr. 86 vom Mai 1798.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Außer der Arbeit von \textsc{J. Fr. Pfaff}, die \textsc{Gauss} in dem bei \textsc{Hindenburg} eingereichten Aufsatz anführt (siehe Werke VIII, S. 76, letzte Zeile), \textit{Analysis einer wichtigen Aufgabe des Herrn de la Grange}, Archiv der r. u. a. Mathematik \textbf{1}, Heft 1, S. 81, kommen noch folgende Aufsätze in Betracht: \textit{Allgemeine Summation einer Reihe, worin höhere Differenziale vorkommen}, ebenda \textbf{1}, Heft 3, 1795, S. 337 und \textbf{2}, Heft 5, 1796, S. 67; ferner \textit{Auszug aus einem Briefe vom Herrn Prof. Pfaff an den Herausgeber}, ebenda \textbf{2}, Heft 7, 1797, S. 347 und \textit{Disquisitiones analyticae}, Helmstadii 1797, 3. Abhandlung: \textit{Investigatio serierum transcendenter summabilium}, S. 65—132.]
\par}
\clearpage\SourceLeaf{438}\ArithmeticHead{431}{R}{GAUSS AN SCHUMACHER.}
\indent Mit größter Hochachtung habe ich die Ehre, Ihr
\begin{flushright}ganz ergebener Diener zu bleiben\par Doktor \textsc{Gauss}.\end{flushright}
\NumberedItem{2}
\HistoricTitle{\textsc{Gauss} an \textsc{Schumacher}.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 51.]}
\noindent {\ensuremath{{.}\;{.}\;{.}\;{.}}} Über {\ensuremath{{.}\;{.}\;{.}}} die Konvergenz der Reihe für die Mittelpunktsgleichung kann ich mich vorerst nicht weiter äußern. Da ich die Aufgabe selbst lange vor 1817 (dem Jahr, in dem ich \textsc{Carlinis} Abh[andlung] in den Effem. für 1818[\textsuperscript{*})] erhielt) auf unvergleichlich kürzere Weise gelöst hatte, habe ich diese Abhandl[ung] damals ebenso wie jetzt \textsc{Jacobis} Aufsatz[\textsuperscript{**})] nur ganz flüchtig angesehen und sie nicht weitergelesen, nachdem ich festgestellt hatte, dass ihr Hauptergebnis mit meinem übereinstimmte; daher war mir das von \textsc{Jacobi} jetzt beanstandete Versehen nicht aufgefallen.
\begin{flushright}Stets Ihr\hspace*{.18\linewidth}\par C. F. \textsc{Gauss}.\end{flushright}
\indent Göttingen, 4. Dec[ember] 1849.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Ricerche sulla convergenza della serie che serve alla soluzione del problema di Keplero}, Abhandlung von \textsc{Francesco Carlini}, Milano 1817; auch als \textls[120]{Anhang} zu den Effemeridi di Milano 1818.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Über die annähernde Bestimmung sehr entfernter Glieder in der Entwickelung der elliptischen Coordinaten, nebst einer Ausdehnung der Laplaceschen Methode zur Bestimmung der Functionen grosser Zahlen}, Astronomische Nachrichten \textbf{28}, Nr. 665, März 1849, S. 257, \textsc{Jacobis} Werke VII, S. 175.]
\par}

\NumberedItem{3}
\HistoricTitle{\textsc{Gauss} an \textsc{Schumacher}.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 53.]}
\indent Ich kann es nicht unterlassen, eine Unrichtigkeit, die sich in den Schluss meines letzten Briefes eingeschlichen hat, sogleich zu berichtigen. Diesen Schluss schrieb ich bloß nach dem, was ich von \textsc{Jacobis} Aufsatz (seit März 1849,
\clearpage\SourceLeaf{439}\ArithmeticHead{432}{L}{ANALYSIS. BRIEFWECHSEL.}
\noindent nach einer damals nur flüchtigen Durchsicht) im Gedächtnis hatte oder zu haben glaubte, ohne überhaupt selbst noch einmal darin nachzusehen.

\indent Ich glaubte nämlich, in \textsc{Jacobis} Aufsatz stehe, dass \textsc{Carlini} die Konvergenz für die Mittelpunktsgleichung richtig, aber für den Radiusvektor falsch angegeben habe; auch die Formel selbst hatte ich nur ihrer Form nach im Gedächtnis und meinte, dass sie mit meiner vor 40 oder mehr Jahren [gefundenen] übereingestimmt habe. Tatsache ist, dass meine Konvergenzformel[\textsuperscript{*})] mit der von \textsc{Jacobi}[\textsuperscript{**})] übereinstimmt: Wenn nämlich \(\varepsilon\) für die Exzentrizität und \(e\) für die Basis der nat[ürlichen] Log[arithmen] steht, so konvergieren die Koeffizienten jener Reihe langsamer als jede fallende geometrische Folge, deren Quotient kleiner ist als
\[
\frac{\varepsilon e^{\surd(1-\varepsilon\varepsilon)}}{1+\surd(1-\varepsilon\varepsilon)}
\]
\noindent oder als
\[
\operatorname{tg}\tfrac12\varphi\,{.}\,e^{\cos\varphi},\quad (\text{wenn }\varepsilon=\sin\varphi)
\]
\noindent aber etwas schneller als die geometr[ische] Fol[ge], deren Quotient dieser Größe gleich ist.

\indent Geirrt habe ich mich also gestern ohne Zweifel\textsuperscript{***}), als ich sagte, dass ich 1817 \textsc{Carlinis} Abhandl[ung] nur bis zu der Stelle angesehen habe, an der die Übereinstimmung in der Hauptsache (s. oben) deutlich geworden sei. Ohne Zweifel habe ich sie damals \textls[120]{gar nicht} näher angesehen, weil ich keine Lust hatte, eine 48 Seiten lange Abhandlung durchzulesen, die durch eine höchst komplizierte Rechnung eine Aufgabe lösen sollte, die ich selbst (soweit es nötig war) schon lange vorher auf einer halben Oktavseite gelöst hatte.

\indent Ich glaube mich übrigens sicher zu erinnern, dass ich damals, als ich meine Lösung gefunden hatte (ich meine, in einem der ersten Jahre dieses Jahrhunderts[\textsuperscript{\ensuremath{\dagger}})], ich sogar die Richtigkeit jener Konvergenzbestimmung durch
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe oben Abschnitt [VII.], art. [2.], Gleichung [28], S. 423.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Siehe \textsc{Jacobi}, a. a. O., \textsc{Jacobis} Werke VII, S. 178 und 188, vgl. ferner die bald nach Abfassung dieses Briefes erschienene Bearbeitung der Abhandlung von \textsc{Carlini} durch \textsc{Jacobi}: \textit{Untersuchungen über die Convergenz der Reihe, durch welche das Keplersche Problem gelöst wird}, Astronomische Nachrichten \textbf{30}, Nr. 709—712, 1850, S. 197, \textsc{Jacobis} Werke VII, S. 189, insbesondere S. 237.]
\par}
\noindent\hspace*{\parindent}\textsuperscript{***}) „Ohne Zweifel“ sage ich, weil ich in \textls[120]{diesem Augenblick} nicht selbst in \textsc{Carlinis} Abhandlung nachgesehen, sondern bloß flüchtig den Bericht von \textsc{Jacobi} gelesen habe.
\par{\small\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Vgl. die Angabe im folgenden Brief vom 5. Februar 1850.]\par}
\clearpage\SourceLeaf{440}\ArithmeticHead{433}{R}{GAUSS AN SCHUMACHER.}
\noindent einen konkreten Fall bei einer großen Exzentrizität bestätigt habe, worüber sich vielleicht noch ein Blatt finden lassen wird.

\indent So viel heute in Eile, weil es mir unangenehm war, Ihnen gestern etwas Unrichtiges aus dem Gedächtnis geschrieben zu haben.
\begin{flushright}Ihr\hspace*{.15\linewidth}\end{flushright}
\noindent\hspace*{\parindent}Göttingen den 6. December 1849.\hfill C. F. \textsc{Gauss}.
\NumberedItem{4}
\HistoricTitle{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 5. Februar 1850.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 58.]}
\indent Zu meiner Methode, die Konvergenzgeschwindigkeit der Reihe zu bestimmen, die nach den Kosinus und Sinus der Vielfachen eines Winkels fortschreitet und eine beliebige periodische Funktion darstellt, habe ich noch eine numerische Rechnung gefunden, die sich auf ein Beispiel der Mittelpunktsgleichung bezieht; das Blatt dürfte wohl \(50\pm\) Jahre alt sein[\textsuperscript{*})]. Die Methode leistet aber viel mehr, als bloß einen Näherungsausdruck für ein sehr weit vom Anfang entferntes Glied zu liefern; sie eignet sich auch dazu, alle Glieder bis hin zum Anfang numerisch zu berechnen, und zwar mit aller wünschenswerten Genauigkeit. So weit wurde dieses Beispiel damals nicht durchgerechnet, und mir fehlt jetzt die Zeit, es zu ergänzen. Weit mehr Zeit wird aber nötig sein, um die ganze Theorie in einer meinen eigenen Ansprüchen genügenden Form\textsuperscript{**}) auszuarbeiten. Ich bin nicht abgeneigt, die Muße, die sich mir bietet, dafür zu nutzen; möglicherweise nimmt die Arbeit dann aber einen größeren Umfang an, als für eine Aufnahme in die A[stronomischen] N[achrichten] angemessen wäre. \(\,{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\quad{.}\)
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) Siehe den Abschnitt VII, S. 420, insbesondere die Zahlentafel des art. 3., S. 424.]\par}
\noindent\hspace*{\parindent}\textsuperscript{**}) Sie irren sich ganz und gar, wenn Sie glauben, dass ich darunter nur den letzten Feinschliff in Bezug auf Sprache und Eleganz der Darstellung verstehe. Diese erfordern vergleichsweise nur einen geringen Zeitaufwand; was ich meine, ist die \textls[120]{innere} Vollkommenheit. In manchen meiner Arbeiten gibt es solche Knotenpunkte, die mich jahrelanges Nachdenken gekostet haben und deren auf engem Raum konzentrierter Darstellung nachher niemand anmerkt, welche Schwierigkeit erst überwunden werden musste.
\par\smallskip\noindent{\small X1.}\hfill{\small 55}

\clearpage\SourceLeaf{441}\ArithmeticHead{434}{L}{ANALYSIS. BRIEFWECHSEL.}
\NumberedItem{5}
\HistoricTitle{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 1. September 1850.}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} VI, Altona 1865, S. 107.]}
\noindent \(\,{.}\;{.}\;{.}\;{.}\) Als ich gerade im Begriff war, diesen Brief abzuschließen, erhielt ich die von Ihnen übersandte \textsc{Prehn}'sche Abhandlung[\textsuperscript{*})], in die ich doch erst einen flüchtigen Blick werfen wollte. Wenn ich Ihnen gegenüber offen sein darf: Ich glaube nicht, dass eine Reise des H[errn] Verfassers zu seiner Zufriedenheit ausfallen würde. Meine Anforderungen an mathematische Argumentation sind in Bezug auf Strenge und Klarheit in der Tat so weit von denen des Verfassers entfernt, dass ich an einer gegenseitigen Verständigung zweifle; wir stehen auf ganz verschiedenem Boden, wie ein Konservativer und ein Radikaler. Solche Vergleiche hinken allerdings: In \textls[120]{diesem} Fall wäre ich der Radikale, der kein historisches Recht anerkennt, sondern nichts ohne strengen Beweis des Rechtstitel[s] gelten lässt. Der Unterschied ist aber, dass im Leben der Konservative und der Radikale ihre Ansprüche um jeden Preis durchsetzen, während in der Wissenschaft die strengsten Forderungen nur zu unserer eigenen Befriedigung gestellt werden und man den anderen, der sich mit laxen oder unklaren Beweisen begnügen mag, gern gewähren lässt. Der eigentliche Kern der Sache ist, wie mir scheint, folgender.

\indent Es ist kennzeichnend für die Mathematik der neueren Zeit (im Gegensatz zum Altertum), dass wir dank unserer Zeichensprache und unserer Benennungen einen Hebel besitzen, mit dem sich die kompliziertesten Argumentationen auf einen gewissen Mechanismus reduzieren lassen. Dadurch hat die Wissenschaft unendlich an Reichtum gewonnen, bei der üblichen Arbeitsweise aber ebenso sehr an Schönheit und Solidität verloren. Wie oft wird dieser Hebel rein mechanisch eingesetzt, obwohl die Berechtigung dazu in den meisten Fällen an bestimmte stillschweigende Voraussetzungen gebunden ist. Ich fordere, dass man sich bei jedem Gebrauch des Kalküls, bei allen Begriffsverwen-
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small\noindent\hspace*{\parindent}[\textsuperscript{*}) \textsc{Jeppe Prehn}, \textit{Über die Bedeutung der divergenten unendlichen Reihen, die Bestimmung ihrer Werthe, und über die Zulässlichkeit ihrer Anwendung bei analytischen Rechnungen}, \textsc{Crelles} Journal für Mathematik \textbf{41} (1850), S. 1, vgl. \textit{Berichtigungen}, ebenda S. 364. Nach dem Tod des Verfassers am 28. November 1850 sind diese erschienen.]\par}
\clearpage\SourceLeaf{442}\ArithmeticHead{435}{R}{GAUSS AN SCHUMACHER.}
\noindent dungen immer der ursprünglichen Bedingungen bewusst bleibt und \textls[120]{alle} Produkte des Mechanismus nur insoweit als Eigentum betrachtet, wie man dazu eindeutig berechtigt ist. Üblicherweise geht man aber so vor, dass man für die Analysis Allgemeingültigkeit beansprucht und dem \textls[120]{anderen}, der so gewonnene Ergebnisse noch nicht als bewiesen anerkennt, zumutet, das Gegenteil nachzuweisen. Das darf man aber nur dem zumuten, der seinerseits \textls[120]{behauptet}, ein Ergebnis sei falsch, nicht aber dem, der ein Ergebnis nicht als bewiesen anerkennt, das auf einem Mechanismus beruht, dessen ursprüngliche, wesentliche Bedingungen im vorliegenden Fall gar nicht erfüllt sind. Das ist sehr oft bei divergierenden Reihen der Fall. Reihen haben eine klare Bedeutung, wenn sie konvergieren; ist diese Bedingung nicht erfüllt, geht die Klarheit der Bedeutung verloren, und es ändert im Wesentlichen nichts, ob man das Wort Summe oder Wert verwendet. Ein Brief bietet aber viel zu wenig Platz, um alles weiter auszuführen. — Nehmen Sie meinetwegen statt des obigen Vergleichs mit einer Maschine den mit Papiergeld. Es lässt sich für große Vorhaben äußerst vorteilhaft einsetzen, aber solide ist sein Gebrauch nur, wenn ich sicher bin, es jederzeit in klingende Münze umtauschen zu können.

\indent Einige Indizien scheinen mir übrigens darauf hinzudeuten, dass der Verfasser mit \textls[120]{meinen} Arbeiten nicht vertraut ist. Er meint, der Gebrauch divergierender Reihen sei noch in den ersten Jahrzehnten des gegenwärtigen Jahrhunderts allgemein und ohne Bedenken als zulässig anerkannt worden. Ich habe seine Zulässigkeit nie anerkannt; zwar habe ich nie eigens dagegen geschrieben, aber wo immer sich ein Anlass bot, habe ich mit Nachdruck erklärt, dass Reihen selbstverständlich nur unter der Bedingung der Konvergenz zulässig sind. Im Augenblick würde ich nur [hinweisen], z. B. auf meine Schrift von 1799, p. 12[\textsuperscript{*})]. Meine Schrift von 1812 über die Reihe \(1+\frac{\alpha\beta}{1\,{.}\,\gamma}x\) \textit{usw.}[\textsuperscript{**})]. Die Anzeige meiner Schrift über die Anziehung der ellipt[ischen] Sphäroide in den Göttinger gelehrten Anzeigen 1813, p. 547, auch abgedruckt in: Monatliche Correspondenz 27. Bd. p. 424[\textsuperscript{***})]. Auch die Art, wie Herr \textsc{Pr[ehn]} über die
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) Werke III, S. 9—10, Absatz 3.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) Werke III, S. 123 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) Werke V, S. 281 oben.]
\par}
\par\smallskip\noindent\hfill{\small 55\textsuperscript{*}}
\clearpage\SourceLeaf{443}\ArithmeticHead{436}{L}{ANALYSIS. BRIEFWECHSEL.}
\noindent imaginären Größen spricht, zeigt, dass er noch ganz auf dem Standpunkt steht, den man vor 1831 einnahm, und die völlig veränderte Gestalt gar nicht kennt, die ich dieser Lehre gegeben habe – auf nur ein paar Seiten, aber mit einer erschöpfenden Behandlung des Kerns der Sache. \(\,{.}\quad{.}\quad{.}\quad{.}\quad{.}\)

\NumberedItem{6}
\HistoricTitle{\textsc{Gauss} an H. G. \textsc{Grassmann}.}
\par\medskip\noindent\hspace*{.26\linewidth}Ihr
\par\indent geschätztes Schreiben hätte ich schon früher mit meinem ehrerbietigsten Dank für Ihr so freundlich übersandtes Werk[\textsuperscript{*})] beantwortet, wenn ich mir nicht erst eine Meinung darüber hätte bilden wollen. Zunächst hat mich der Buchbinder lange aufgehalten. Danach habe ich inmitten vieler anderer, ganz verschiedenartiger Arbeiten Ihr Buch durchgesehen und glaube zu erkennen, dass sich seine Tendenzen \textls[120]{teilweise} mit den Wegen berühren, die ich selbst nun seit fast einem halben Jahrhundert gehe. Davon wurde freilich nur ein kleiner Teil 1831 in den Comment. der Göttingischen Societät[\textsuperscript{**})] und mehr noch in den Göttingischen Gelehrten Anzeigen (1831, Stück 64)[\textsuperscript{***})] gleichsam im Vorbeigehen erwähnt, nämlich die konzentrierte Metaphysik der komplexen Größen. Die unendliche Fruchtbarkeit dieses Prinzips für Untersuchungen zu räumlichen Verhältnissen habe ich dagegen in meinen Vorlesungen zwar vielfach behandelt[\textsuperscript{\ensuremath{\dagger}})], aber Beispiele dafür, die \textls[120]{als solche} nur für das aufmerksame Auge erkennbar sind, habe ich nur hin und wieder bei anderen Gelegenheiten mitgeteilt[\textsuperscript{\ensuremath{\dagger\dagger}})]. Allerdings scheint
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
{\small
\noindent\hspace*{\parindent}[\textsuperscript{*}) \textit{Die Wissenschaft der extensiven Grösse oder die Ausdehnungslehre} von \textsc{Hermann Grassmann}, I. Teil, \textit{Die lineale Ausdehnungslehre}. Leipzig 1844; Gesammelte mathem. und physikal. Werke I, 1, Leipzig 1894.]
\par\noindent\hspace*{\parindent}[\textsuperscript{**}) \textit{Theoria Residuorum biquadraticorum, Commentatio secunda}, Werke II, S. 93, siehe besonders S. 102 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{***}) Werke II, S. 169, siehe besonders S. 175 ff.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger}}) Vgl. die Auszüge aus einer von Dezember 1839 bis Ostern 1840 gehaltenen Vorlesung über die \textit{Theorie der imaginären Grössen}: Werke VIII, S. 331—334 und 346—347.]
\par\noindent\hspace*{\parindent}[\textsuperscript{\ensuremath{\dagger\dagger}}) Vgl. die bereits erwähnte Stelle, Werke II, S. 175, wo mit ähnlichen Worten auf die Inauguraldissertation von 1799 (Werke III, S. 1) und auf die Preisschrift von 1822 (Werke IV, S. 189) hingewiesen wird.]
\par}
\clearpage\SourceLeaf{444}\ArithmeticHead{437}{R}{GAUSS AN GRASSMANN.}
\noindent dies nur eine partielle und eher entfernte Ähnlichkeit in der Tendenz zu sein. Mir ist auch klar, dass man sich erst mit Ihren eigenen Terminologien vertraut machen muss, um den eigentlichen Kern Ihres Werks herauszufinden. Da ich dafür aber unbedingt eine Zeit brauchen werde, in der mich andere Beschäftigungen weniger in Anspruch nehmen, darf ich jetzt nicht länger zögern, Ihnen meinen ergebensten Dank für die freundliche Übersendung Ihres Werks auszusprechen. Diesem Dank füge ich die Versicherung meiner besonderen Hochachtung bei, mit der ich verbleibe
\par\noindent\hspace*{.54\linewidth}Ihr
\par\noindent\hspace*{.62\linewidth}ergebenster Diener
\par\noindent\hspace*{\parindent}Göttingen, 14. December 1844.\hfill C. F. \textsc{Gauss}.\hspace*{.06\linewidth}

\par\bigskip
\begingroup\small
\begin{center}BEMERKUNGEN ZU DEN ABSCHNITTEN V, VI, VII UND ZUM BRIEFWECHSEL.\end{center}
\begin{center}\textls[120]{Die Abschnitte} [V.] \textls[120]{und} [VI.], S. 400—419.\end{center}
\indent Im Nachlass von \textsc{Gauss} finden sich \textls[120]{fünf} verschiedene Fassungen des Anfangs einer Abhandlung »\textit{Convergenz der Reihen, in welche die periodischen Functionen einer veränderlichen Grösse entwickelt werden}«.

\indent Die vier älteren Fassungen haben gemeinsam, dass sie mit der Erörterung des Begriffs der »\textls[120]{Konvergenz einer Reihe}« beginnen und auch nicht wesentlich über diese Erörterung hinausgehen\textsuperscript{*}). Wir haben in Abschnitt [V.] die ersten beiden Artikel des \textls[120]{vierten} und ausführlichsten dieser älteren Entwürfe wiedergegeben; in der Handschrift folgen noch zwei Artikel, in denen die Einteilung in explizite und implizite Funktionen erörtert wird. Der Abdruck dieser beiden Artikel 3. und 4. erschien zwecklos. Dagegen haben wir die am Schluss des art. 1., oben auf S. 403, erwähnte Erweiterung, die sich auf einem einzelnen Blatt fand, als \textls[120]{Anhang} abgedruckt. Man wird in den Erörterungen dieses art. 1. und des Anhangs die Anfänge der Betrachtungen wiedererkennen, die \textsc{Paul du Bois-Reymond} als \textls[120]{Infinitärkalkül}\linebreak bezeichnet hat\textsuperscript{**}). Bei der Einführung der iterierten Logarithmen neben der Potenz im \textls[120]{Anhang}, wodurch eine »genauere Annäherung erreicht werden kann« (oben auf S. 403), hätte \textsc{Gauss} auf \textsc{Abel}\textsuperscript{***}) verweisen können, falls er auch diese Untersuchungen nach 1831 durchgeführt haben sollte. Für die artt. 1. und 2. steht das durch die Erwähnung der Anzeige von 1831 im art. 2., oben auf S. 405, fest. Während bei \textsc{Gauss} nur der einfache Exponentialausdruck \(e^{\alpha n}\) auftritt, hat \textsc{P. du Bois-Reymond} a. a. O. seine Skalen noch durch iterierte Exponentialfunktionen erweitert. Wir merken auch an, dass \textsc{P. du Bois-Reymond} ausdrücklich auf die Bedeutung des Infinitärkalküls für die Theorie der \textsc{Fourier}’schen Reihen hinweist; es
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Der erste Entwurf enthält 3 Quartseiten, der zweite 3 Oktavseiten, der dritte 6 Quartseiten, der vierte 13 Quartseiten.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Siehe Annali di Matematica, 2. Serie \textbf{4}, 1870, S. 339; \textsc{Crelles} Journal für Mathematik \textbf{74}, 1872, S. 294; Mathem. Annalen \textbf{8}, 1875, S. 363; \textbf{11}, 1877, S. 149; vgl. auch A. \textsc{Pringsheim}, Mathem. Annalen \textbf{35}, 1890, S. 302 und \textit{Vorlesungen über Zahlen- und Funktionenlehre} I, 1, 1916, S. 224 ff.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) \textsc{Crelles} Journal für Mathematik \textbf{3}, 1828, S. 79, Oeuvres de N. H. \textsc{Abel}, neue Ausgabe, I, 1881, S. 399.
\clearpage\SourceLeaf{445}\ArithmeticHead{438}{L}{ANALYSIS. NACHLASS.}
\noindent wird dadurch deutlich, dass die Untersuchungen des art. 1. und des \textls[120]{Anhangs} in engem Zusammenhang mit dem im Titel der Abhandlung genannten Gegenstand stehen.

\indent Die Erörterungen in art. 2. des Abschnitts [V.] werden in der \textls[120]{fünften} Fassung, die wir in den artt. 1.—8. des Abschnitts [VI.] ungekürzt wiedergeben, weiter ausgearbeitet. Zu Beginn von art. 1. dieses Abschnitts heißt es von der in der Überschrift genannten Aufgabe, dass sie »im eigentlichen Sinne« zur komplexen Analysis gehöre; in den artt. 2.—5. folgen dann Erörterungen, auf die die Worte zutreffen, mit denen \textsc{Gauss} den art. 5. seiner \textit{Jubiläumsschrift} (Werke III, S. 79) abschließt: Ihr »Gegenstand sind die durch Stetigkeit zusammenhängenden Größenkombinationen«, die zwar »einem höheren, vom Räumlichen unabhängigen Gebiet der allgemeinen abstrakten Größenlehre« angehören, »in dem man sich \({.}\;{.}\;{.}\) [aber] nicht ohne eine von räumlichen Bildern entlehnte Sprache bewegen kann«. Die in den artt. 6.—8. enthaltenen Untersuchungen über Integrale zeigen, dass \textsc{Gauss} die Untersuchungen der artt. 2.—5. auf die Theorie der Integration im Komplexen anwenden wollte\textsuperscript{*}). Leider wurde im Nachlass keine Aufzeichnung gefunden, die sich auf diese Anwendung bezieht, und auch keine, in der von der weiteren Anwendung der komplexen Analysis auf den in der Überschrift genannten Gegenstand die Rede wäre. Die Aufzeichnung, die wir dem Abschnitt [VI.] als art. 9. hinzugefügt haben, bezieht sich zwar auf einen Gegenstand, der hierher gehört, lässt aber ebenfalls kaum erkennen, was \textsc{Gauss} beabsichtigt haben mag. Dagegen werden wir im Folgenden anhand der Stücke [2.]—[4.] des \textit{Briefwechsels} zeigen, dass die Wurzel der geplanten Abhandlung, von der uns in den Abschnitten [V.] und [VI.] nur einige einleitende Kapitel überliefert sind, in den in Abschnitt [VII.] zusammengestellten Aufzeichnungen liegt, deren Deutung und Erklärung wir uns jetzt zuwenden.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) R. \textsc{Dedekind} berichtet in seiner Biografie \textsc{Riemanns} (siehe \textsc{Riemanns} Werke, 2. Auflage, 1891, S. 545), dass \textsc{Gauss}, als \textsc{Riemann} ihn 1851 vor der mündlichen Doktorprüfung besuchte, geäußert habe, er bereite seit Jahren eine Schrift vor, die denselben Gegenstand behandle wie \textsc{Riemanns} Dissertation, sich allerdings nicht darauf beschränke. Offenbar hat \textsc{Gauss} dabei an die hier besprochene Abhandlung »\textit{Bestimmung der Convergenz der Reihen u.s.w.}« gedacht.
\par\endgroup
\ArithmeticHead{438}{L}{ANALYSIS. NACHLASS.}

\par\bigskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}\textls[120]{Erläuterungen zum Abschnitt} [VII.], S. 420—428.\end{center}
\indent Um das Verständnis der im Abschnitt [VII.] zusammengestellten, recht lückenhaften und nicht einheitlich entworfenen Aufzeichnungen zu erleichtern, geben wir hier zunächst eine zusammenfassende Darstellung ihres Inhalts, bei der auch auf die Erläuterung der Einzelheiten des Textes eingegangen werden soll.

\indent Wie in der \textit{Theoria motus}, artt. 5., 6. (Werke, VII, 1906, S. 17, 19), bezeichne \(v\) die wahre, \(E\) die exzentrische und \(M\) die mittlere Anomalie, und wie im art. [2.] unseres Textes bezeichne \(f=\sin\varphi\) die Exzentrizität\textsuperscript{**}); dann gelten die Gleichungen
\begin{equation}\tag*{(I)}
\begin{aligned}M&=E-f\sin E\qquad (\text{\textit{Theoria motus}, Gl. XII, S. 21})\end{aligned}
\end{equation}
\begin{equation}\tag*{(II)}
\operatorname{tang}\frac E2=\sqrt{\frac{1-f}{1+f}}\operatorname{tang}\frac v2
\qquad (\text{\textit{Theoria motus}, Gl. VII, S. 20}),
\end{equation}
\noindent also (siehe die Gl. [6], oben S. 421)
\begin{equation}\tag*{[6]$'$}
\frac{dv}{dM}=\frac{dv}{dE}\cdot\frac{dE}{dM}
=\frac{\sqrt{1-f^2}}{(1-f\cos E)^2}
=\frac{\cos\varphi}{(1-\sin\varphi\,{.}\,\cos E)^2}\mathpunct{\raisebox{.5ex}{.}}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{**}) Im art [1.] wird die Exzentrizität mit \(\varepsilon\), in der \textit{Theoria motus} mit \(e\) bezeichnet.
\clearpage\SourceLeaf{446}\ArithmeticHead{439}{R}{BEMERKUNGEN ZUR REIHENTHEORIE. ABSCHNITT VII.}
\indent Es sei nun
\begin{equation}\tag*{(III)}
\frac{dv}{dM}=1+C_1\cos M+C_2\cos2M+C_3\cos3M+\cdotp\cdotp\cdotp,
\end{equation}
\noindent woraus sich durch Integration für die sogenannte \textls[120]{Mittelpunktsgleichung} \(v-M\) die Entwicklung
\begin{equation}\tag*{(IV)}
v-M=C_1\sin M+\frac{C_2}{2}\sin2M+\frac{C_3}{3}\sin3M+\cdotp\cdotp\cdotp
\end{equation}
\noindent ergibt. Die \(C_1,C_2,C_3,{.}\;{.}\;{.}\) sind Funktionen der Exzentrizität \(f\); \textls[120]{es handelt sich um eine asymptotische Darstellung von} \(\frac1n C_n\) \textls[120]{für große Werte von} \(n\).

\indent Die Lösung der Gleichung [7], oben S. 421,
\begin{equation}\tag*{[7]$'$}1-\sin\varphi\cos E=0\end{equation}
\noindent ist (siehe die Gln. [8], [11], in denen diese Lösung mit \(E\) bezeichnet wird)
\[\mathfrak E=i\log\operatorname{cotang}\frac\varphi2.\]
\noindent Setzt man
\[\mathfrak M=\mathfrak E-f\sin\mathfrak E,\]
\noindent so ist (siehe die Gln. [9], [10], [12], in denen diese Größe mit \(M\) bezeichnet wird)
\[\mathfrak M=i\log\operatorname{cotang}\frac\theta2,\]
\noindent für
\[\operatorname{tang}\frac\theta2=\operatorname{tang}\frac\varphi2 e^{\cos\varphi},\]
\noindent und somit ist \(\mathfrak M\) die Lösung der Gleichung
\[1-g\cos M=0,\]
\noindent wobei
\[g=\sin\theta\]
\noindent gilt. Setzt man nun\textsuperscript{*})
\begin{equation}\tag*{($\ast$)}E=\mathfrak E+\varepsilon,\quad M=\mathfrak M+\mu,\end{equation}
\noindent so ist also
\[\mu=\varepsilon-f\{\sin(\mathfrak E+\varepsilon)-\sin\mathfrak E\}\]
\noindent und, da \(\cos\mathfrak E=\frac1f\) ist (siehe die Gl. [11], oben S. 422),
\begin{equation}\tag*{[13]$'$}
\mu=\frac12 f\sin\mathfrak E\,{.}\,\varepsilon^2+\frac16\varepsilon^3-\frac1{24}f\sin\mathfrak E\,{.}\,\varepsilon^4-\cdotp\;\cdotp,
\end{equation}
\noindent woraus (siehe die Gl. [14], oben S. 422)
\begin{equation}\tag*{[14]$'$}
\frac{d\mu}{d\varepsilon}=1-f\cos E=f\sin\mathfrak E\,{.}\,\varepsilon+\frac12\varepsilon^2-\frac16 f\sin\mathfrak E\,{.}\,\varepsilon^3-\cdotp\cdotp\cdotp
\end{equation}
\noindent folgt. Analog ist dann (siehe die Gl. [15], oben S. 422)
\begin{equation}\tag*{[15]$'$}
1-g\cos M=g\sin\mathfrak M\,{.}\,\mu+\frac12\mu^2-\frac16g\sin\mathfrak M\,{.}\,\mu^3+\cdotp\cdotp\cdotp.
\end{equation}

\indent Wir setzen nun (nach Gl. [30], oben S. 425\textsuperscript{**}))
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Zur Bedeutung dieser Substitution siehe weiter unten S. 445.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Die Formeln des art. [2.] ab Gl. [16] sind nichts anderes als erste Näherungen für die Entwicklungen des art. [4.]; wir gehen hier also zunächst nach diesem art. [4.] vor.
\clearpage\SourceLeaf{447}\ArithmeticHead{440}{L}{ANALYSIS. NACHLASS.}
\[\cos\varphi=p,\quad\cos\theta=q,\quad x=1-g\cos M,\quad y=1-f\cos E,\]
\noindent dann folgt nach [14]$'$
\begin{equation}\tag*{[14]$''$}
\begin{aligned}
\frac1{y^2}={}&\frac{-1}{p^2}\cdot\frac1{\varepsilon^2}\Bigl\{1+\frac1p i\varepsilon+\frac13\varepsilon^2+\frac5{12}\cdot\frac1p i\varepsilon^3+\cdotp\cdotp\cdotp\\
&\hspace{5em}-\frac34\cdot\frac1{p^2}\varepsilon^2-\frac12\cdot\frac1{p^3}i\varepsilon^3-\cdotp\cdotp\cdotp\Bigr\},
\end{aligned}
\end{equation}
\noindent und nach [15]$'$, wenn man für \(\mu\) die Reihenentwicklung [13]$'$ einsetzt,
\begin{equation}\tag*{[15]$''$}
\begin{aligned}
x={}&\frac{-pq\varepsilon^2}{2}\Bigl\{1-\frac13\cdot\frac1p i\varepsilon-\frac1{12}\varepsilon^2+\frac1{60}\cdot\frac1p i\varepsilon^3+\cdotp\cdotp\cdotp\\
&\hspace{5em}+\frac14\frac pq\varepsilon^2-\frac16\cdot\frac1q i\varepsilon^3+\cdotp\cdotp\cdotp\Bigr\}.
\end{aligned}
\end{equation}
\noindent Multipliziert man diese beiden Ausdrücke miteinander und mit \(p\), so erhält man zunächst die Gleichung [31], oben S. 425, aus der dann die Gleichung [32] oder
\begin{equation}\tag*{[32]$'$}
\frac{\cos\varphi}{(1-f\cos E)^2}=\frac{\cos\theta}{2(1-g\cos M)}\Bigl\{1-\frac23\operatorname{cotang}\mathfrak E\,{.}\,\varepsilon+\cdotp\cdotp\cdotp\Bigr\}.
\end{equation}
\noindent folgt. Zieht man in [15]$''$ auf beiden Seiten die Quadratwurzel und berechnet aus der so entstehenden Gleichung \(\varepsilon\) durch Reihenumkehrung, so erhält man die Gleichung [33], oben S. 426, oder
\begin{equation}\tag*{[33]$'$}
\varepsilon=-i\sqrt{\frac{2(1-g\cos M)}{\cos\varphi\,{.}\,\cos\theta}}-\frac13 i\frac{1-g\cos M}{\cos^2\varphi\,{.}\,\cos\theta}-\cdotp\cdotp\cdotp.
\end{equation}
\noindent Setzt man diesen Wert von \(\varepsilon\) in [32] ein, so ergibt sich [34] oder
\begin{equation}\tag*{[34]$'$}
\frac{\cos\varphi}{(1-\sin\varphi\cos E)^2}=\frac{\cos\theta}{2(1-\sin\theta\cos M)}+\frac{\surd2}{3\cos^{\frac32}\varphi}\sqrt{\frac{\cos\theta}{1-\sin\theta\cos M}}+\cdotp\cdotp\cdotp.
\end{equation}

\indent Bis hierher ist alles ganz streng, und die auftretenden Reihenentwicklungen konvergieren für hinreichend kleine Werte von \(\varepsilon\) und \(\mu\), das heißt also, wenn \(E\) hinreichend nahe an \(\mathfrak E\) und \(M\) hinreichend nahe an \(\mathfrak M\) liegt. Bei der weiteren Rechnung ersetzt nun \textsc{Gauss} die auf den rechten Seiten der Gleichungen [32], [33], [34] auftretenden Reihen durch ihre ersten Glieder; in der Tat sind die Gleichungen [19], [21], [23] des art. [2.], oben S. 422, 423, nichts anderes als die in der angegebenen Weise reduzierten Gleichungen [32]$'$, [33]$'$, [34]$'$. Die Gleichung [23], das heißt [34]$'$ unter Vernachlässigung der nicht ausgeschriebenen Glieder, bildet also jetzt den Ausgangspunkt für alles Folgende.

\indent Setzt man, wie im art. [3.], oben S. 423, \(\operatorname{tang}\tfrac12\theta=\gamma\), so ergeben die Gleichungen [1]—[5] des art. [1.], oben S. 420\textsuperscript{*}), die Gleichungen [24] und [25], oben S. 423, das heißt die Entwicklungen von
\[\frac{\cos\theta}{1-g\cos M}\quad\text{und}\quad\sqrt{\frac{\cos\theta}{1-g\cos M}}\]
\noindent nach dem Kosinus der Vielfachen von \(M\). In der Entwicklung der Quadratwurzel lautet der Koeffizient von \(\cos nM\)
\[\begin{aligned}
&2(1-\gamma^2)^{\frac12}\frac12\cdot\frac34\cdotp\cdotp\cdotp\frac{2n-1}{2n}\gamma^n\Bigl(1+\frac12\cdot\frac{2n+1}{2n+2}\gamma^2\\
&\hspace{7em}+\frac12\cdot\frac34\cdot\frac{2n+1}{2n+2}\cdot\frac{2n+3}{2n+4}\gamma^4+\cdotp\cdotp\cdotp\Bigr).
\end{aligned}\]
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Um Übereinstimmung zwischen den Bezeichnungen der artt. [1.] und [3.] zu erzielen, muss man in den Gleichungen [3] und [5] \(\alpha=\gamma=\operatorname{tang}\frac\theta2\) (also das dortige \(\theta\) gleich der Hälfte des hier mit \(\theta\) bezeichneten Winkels) und \(u=M\) setzen. Vgl. übrigens den art. [5.] des Abschnitts [III.] über \(F(\alpha,\beta,\gamma,x)\), oben S. 345.
\par\endgroup
\ArithmeticHead{440}{L}{ANALYSIS. NACHLASS.}

\clearpage\SourceLeaf{448}\ArithmeticHead{441}{R}{BEMERKUNGEN ZUR THEORIE DER REIHEN. ABSCHNITT VII.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent Da nun
\[
\lim_{n\to\infty}\Bigl(1+\frac12\cdot\frac{2n+1}{2n+2}\gamma^2+\frac12\cdot\frac34\cdot\frac{2n+1}{2n+2}\cdot\frac{2n+3}{2n+4}\gamma^4+\cdotp\cdotp\cdotp\Bigr)=(1-\gamma^2)^{-\frac12}
\]
\noindent gilt, ergibt sich für diesen Koeffizienten bei großen Werten von \(n\) der Wert:
\[
2\gamma^n\frac12\cdot\frac34\cdotp\cdotp\cdotp\frac{2n-1}{2n}=2\gamma^n\frac{(2n)!}{2^{2n}(n!)^2},
\]
\noindent und daraus folgt mithilfe der \textsc{Stirling}’schen Näherungsformel
\[n!=n^n e^{-n}\sqrt{2\pi n}\]
\noindent der von \textsc{Gauss} in der Gleichung [27], S. 423, angegebene Näherungswert \(2\gamma^n\frac1{\sqrt{\pi n}}\). Mithilfe der Gleichung [23] findet man nun für den Koeffizienten \(C_n\) der Entwicklung (III) auf S. 439 den in der Gl. [28] oben auf S. 423 angegebenen Wert, also für den Koeffizienten von \(\sin nM\) in der Entwicklung (IV) der Mittelpunktsgleichung den Näherungswert
\begin{equation}\tag*{[28]$'$}
\frac{C_n}{n}=\frac1n\Bigl(\operatorname{tg}\frac\varphi2 e^{\cos\varphi}\Bigr)^n\Bigl(1+\frac43\frac1{\sqrt{2n\pi\cos^3\varphi}}\Bigr).
\end{equation}

\indent In der Tabelle am Schluss des art. [3.], oben auf S. 424, hat \textsc{Gauss} für einen bestimmten Wert der Exzentrizität den Fehler berechnet, der entsteht, wenn man sich auf die durch die Gleichung [23], oben auf S. 423, dargestellte Näherung beschränkt. Die 25 Zahlengruppen beziehen sich auf die 25 jeweils um \(7^0\,30'\) zunehmenden Werte der mittleren Anomalie \(M\) von \(0^0\) bis \(180^0\); die in einer Gruppe untereinander stehenden Zahlen geben der Reihe nach an:
\[
\begin{array}{r@{\,}l}
&\text{den Wert von }M\text{ (fett gedruckt)}\\[3pt]
&\log_{10}\cos\varphi\\[3pt]
&\log_{10}(1-f\cos E)^2\\[3pt]
&\log_{10}\frac12\cos\theta\\[3pt]
\pm&\log_{10}(1-g\cos M)^{-1},\ \text{je nachdem, ob }M\lessgtr90^0,\\[5pt]
&\log_{10}\sqrt{\frac{2\cos\theta}{9\cos^3\varphi}}\\[5pt]
\pm&\log_{10}(1-g\cos M)^{-\frac12},\ \text{je nachdem, ob }M\lessgtr90^0,\\[5pt]
&\dfrac{\cos\varphi}{(1-f\cos E)^2}\\[9pt]
&\dfrac12\dfrac{\cos\theta}{1-g\cos M}\\[9pt]
&\sqrt{\dfrac{2\cos\theta}{9\cos^3\varphi}}\ \dfrac1{\sqrt{1-g\cos M}}\\[9pt]
&\dfrac{\cos\varphi}{r^2}-\dfrac12\dfrac{\cos\theta}{1-g\cos M}-\sqrt{\dfrac{2\cos\theta}{9\cos^3\varphi}}\ \dfrac1{\sqrt{1-g\cos M}},
\end{array}
\]
\noindent wobei \(r=1-f\cos E\) gilt, sodass die letzte Zahl also den dabei entstehenden Fehler angibt. Der dieser Tabelle zugrunde liegende Wert der Exzentrizität ist demnach
\[f=\sin\varphi=0{,}6550518\]
\noindent entsprechend dem Wert
\begin{equation}\tag*{($\ast$)}\log_{10}f=9{,}8162757-10.\end{equation}
\par\smallskip\noindent X1.\hfill 56
\clearpage\SourceLeaf{449}\ArithmeticHead{442}{L}{ANALYSIS. NACHLASS.}
\noindent Für diesen Wert der Exzentrizität wurde auch der am Schluss des art. [3.], oben auf S. 425, angegebene Zahlenwert \(0{,}5508570\) des Ausdrucks [29] berechnet\textsuperscript{*}). Da der konstante Teil von
\[\frac{\cos\theta}{2(1-g\cos M)}\]
\noindent gleich \(\tfrac12\) ist, ergibt die Näherungsformel [23] also für den konstanten Teil von \(\dfrac{dv}{dM}\) den Wert \(1{,}0508570\) statt 1. — Auch der Wert \(9{,}9046115\) für den Logarithmus des Ausdrucks [35], oben auf S. 426, und die Zahlenbeispiele des art. [5.], oben auf S. 427, wurden für genau denselben Wert der Exzentrizität berechnet. Für die Beispiele des art. [5.] zeigt dies schon der dort angegebene Wert
\[\log_{10}kf=9{,}4540600,\]
\noindent den man in der Tat erhält, wenn man zu dem in (\(\ast\)) angegebenen Wert von \(\log_{10}f\) den Wert
\[\log_{10}k=\log_{10}\log_{10}e=9{,}6377843\]
\noindent addiert. Zu art. [5.] wäre noch zu bemerken, dass \(\theta\) hier lediglich für einen durch die Gleichung [36] definierten Hilfswinkel steht, also mit dem in den artt. [2.]—[4.] durch \(\theta\) bezeichneten Winkel nichts zu tun hat. Die Ausdrücke [37], [38] ergeben sich, wenn man in \(M=E-f\sin E\) Folgendes einsetzt
\[E=p+i\log\operatorname{tang}(45^0+\tfrac12\theta)\]
\noindent und dann die Bedingung formuliert, dass \(M\) reell sein soll. Die Bezeichnung »Weg in der komplexen Ebene«, die \textsc{Gauss} hier verwendet, wird in Abschnitt [VI.], art. 2., oben auf S. 408 erklärt. So kommen wir zu dem Zusammenhang, der zwischen den Abschnitten [V.], [VI.] und [VII.] besteht, und damit auch zu den hier in Betracht kommenden historischen Feststellungen.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Es gilt: \(\log_{10}\cos\varphi=9{,}8782827-10;\ \log_{10}(\frac12\cos\theta)=9{,}0536038-10\), also \(\theta=76^0\,55'\,20''\).
\par\endgroup
\ArithmeticHead{442}{L}{ANALYSIS. NACHLASS.}

\par\bigskip\begingroup\small
\begin{center}\textls[120]{Erläuterungen zum Briefwechsel}, S. 429—437.\\
\textls[120]{Geschichtliches zu den Abschnitten} [V.], [VI.], [VII.].\end{center}
\indent In den Briefstellen [3.] und [4.] schreibt \textsc{Gauss}, dass er in den ersten Jahren des XIX. Jahrhunderts, beziehungsweise etwas mehr oder weniger als 50 Jahre vor dem 5. Februar 1850, eine Methode gefunden habe, um den »Grad der Konvergenz« trigonometrischer Reihen, insbesondere der Entwicklung der Mittelpunktsgleichung, zu bestimmen. Auch habe er damals die Richtigkeit dieser Konvergenzuntersuchung durch eine numerische Berechnung an einem Beispiel der Mittelpunktsgleichung für einen großen Wert der Exzentrizität bestätigt; seine »Konvergenzformel« für die Koeffizienten der Entwicklung der Mittelpunktsgleichung stimme mit der von \textsc{Jacobi} (siehe das Zitat oben S. 432, Fußnote **)) angegebenen überein.

\indent Dazu ist zunächst zu bemerken, dass der Ausdruck »Grad der Konvergenz« hier im Sinne des art. 1. von Abschnitt [V.], oben S. 400, den Grad der Annäherung der Reihenkoeffizienten an null bezeichnet. Auch die in der Briefstelle [3.] aus der »Konvergenzformel« gezogene Folgerung, nämlich der Vergleich der Konvergenz der Reihenkoeffizienten mit der einer geometrischen Folge, entspricht ganz dem Sinn dieses art. [1.].

\indent Die Feststellung vom 5. Februar 1850 trifft \textsc{Gauss} aufgrund einer Aufzeichnung, die er damals gefunden hatte und die diese numerische Berechnung enthielt. Auf dem zweiten Zettel, der in den artt. [2.] und [3.] des Abschnitts [VII.] abgedruckt ist, finden wir nun zum einen die mit der von \textsc{Jacobi} völlig übereinstimmende
\clearpage\SourceLeaf{450}\ArithmeticHead{443}{R}{BEMERKUNGEN ZUR REIHENTHEORIE. BRIEFWECHSEL.}
\noindent asymptotische Formel für die Entwicklungskoeffizienten der Mittelpunktsgleichung\textsuperscript{*}); zum anderen wurde die Tabelle des art. [3.], wie wir oben auf S. 441 gesehen haben, für den Wert \(0{,}6550518\) der Exzentrizität berechnet, und dieser Wert ist in der Tat als \textls[120]{groß} zu bezeichnen (siehe oben S. 433, erste Zeile), da er die Exzentrizitäten der großen Planeten erheblich übertrifft und schon nahe an der \textsc{Laplace}-Grenze \(0{,}6627430\,{.}\;{.}\)\textsuperscript{**}) liegt. Auch die Angabe in der Briefstelle [3.], dass die Herleitung der Formel eine halbe Oktavseite einnehme, trifft auf unseren Zettel zwar nicht wörtlich, aber doch sinngemäß zu, da die Entwicklung, die zu dem Ergebnis führt, in der Tat sehr kurz ist. Die Bemerkung in der Briefstelle [4.], dass sich die Methode auch dazu eigne, alle Glieder numerisch zu berechnen, nicht nur die weiter hinten stehenden, und zwar mit beliebiger Genauigkeit, wird durch den dritten Zettel bestätigt (siehe unseren art. [4.]); die nicht mit abgedruckten numerischen Berechnungen auf diesem Zettel beziehen sich ebenfalls auf das im art. [3.] behandelte Beispiel, wurden aber nicht zu Ende geführt, was mit der Briefstelle [4.] im Einklang steht.

\indent Es steht also außer Zweifel, dass wir in den beiden Zetteln, die in den artt. [2.], [3.], [4.] abgedruckt sind, die von \textsc{Gauss} 1850 wiedergefundenen Aufzeichnungen vor uns haben. Was ihre Entstehungszeit betrifft, können wir das »\(50\pm\)« aus dem Brief [4.] in Übereinstimmung mit der Angabe im Brief [3.] genauer als »\(50-\)« bestimmen, d. h. also die Abfassung \textls[120]{dieser} Aufzeichnungen auf die ersten Jahre des XIX. Jahrhunderts datieren. Denn erstens verwendet \textsc{Gauss} darin stets die Notation \(i\) für \(\sqrt{-1}\), was er im XVIII. Jahrhundert noch nicht getan hatte; zweitens findet sich am Schluss des art. [3.] die Darstellung des konstanten Teils von \((1-g\cos M)^{-\frac12}\) durch das arithmetisch-geometrische Mittel, und diese Darstellung hat \textsc{Gauss} erst um den 23. Dezember 1799 gefunden (siehe oben S. 183, 185 und die zugehörigen Bemerkungen S. 273—274). Im Beispiel auf dem \textls[120]{ersten} Zettel, oben S. 421, ist der Wert der Exzentrizität \(\varepsilon=0{,}254236\) den V. Bahnelementen des Kleinplaneten Juno entnommen, die in der Monatlichen Correspondenz \textbf{11}, S. 476, Mai 1805 (Werke VI, S. 264) veröffentlicht sind und die \textsc{Gauss} auf der Grundlage seiner Beobachtung vom 20. Februar 1805 berechnet hatte. Die VI. Bahnelemente der Juno, die \textsc{Gauss} am 25. August 1806 an die Monatliche Correspondenz geschickt hat (siehe Monatl. Corr. \textbf{14}, S. 378, Werke VI, S. 280, vgl. auch S. 279), geben die Exzentrizität \(0{,}254944\) an. Der erste Zettel wurde also jedenfalls zwischen dem 20. Februar 1805 und dem 25. August 1806 geschrieben. Wahrscheinlich stammt auch der \textls[120]{vierte} Zettel aus dieser Zeit; \textsc{Gauss} hätte also den Fachausdruck »Zug komplexer Werte«, den er im Abschnitt [VI.] art. 2., oben S. 408, erklärt, schon zu Beginn des XIX. Jahrhunderts verwendet, was immerhin Rückschlüsse darauf zulässt, wie vertraut er damals mit der Analysis komplexer Variablen war.

\indent Es gibt aber noch andere, bis ins XVIII. Jahrhundert zurückreichende Spuren, die auf die Beschäftigung von \textsc{Gauss} mit diesem Gegenstand hinweisen und darüber hinaus einen Einblick in den gesamten Gedankenkreis geben, der für \textsc{Gauss} in diesem Zusammenhang in Betracht kam.

\indent Den Ausgangspunkt bildete für \textsc{Gauss} seine Beschäftigung mit dem Lehrsatz von \textsc{Lagrange}, die noch in seine Göttinger Studienjahre fiel und in der Aufzeichnung Nr. 49 des \textit{Tagebuchs} vom 27. Dezember 1796 vermerkt ist. Dazu sind der Brief [1.] an \textsc{Hindenburg}\textsuperscript{***}) sowie die in Werke VIII, S. 76 abgedruckte
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Um den Ausdruck von \textsc{Jacobi} (siehe \textsc{Jacobis} Werke VII, S. 188 und 237)
\[
\left\{\frac{e i^{\sqrt{1-ee}}}{1+\sqrt{1-ee}}\right\}^{p}
\left(\frac1p+\frac4{3\sqrt{2p^3\pi}}\frac1{\sqrt[4]{(1-ee)^3}}\right)
\]
\noindent mit dem von \textsc{Gauss} in Übereinstimmung zu bringen, setzt man \(f=\sin\varphi\) für \(e\), \(e\) für \(i\) und \(n\) für \(p\); dann ergibt sich unmittelbar unsere Formel [28]$'$, oben S. 441.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textsc{Laplace}, \textit{Mécanique céleste}, t. V, 1825, Suppl. \textit{Sur le développement des coord. ellipt.} S. 11.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Das Original dieses Briefes befindet sich in Privatbesitz; dem Abdruck liegt eine im \textsc{Gauss}-Archiv aufbewahrte, von C. H. \textsc{Müller} angefertigte Abschrift zugrunde.
\par\smallskip\hfill 56\textsuperscript{*}
\clearpage\SourceLeaf{451}\ArithmeticHead{444}{L}{ANALYSIS. NACHLASS.}
\noindent Abhandlung mit der zugehörigen Bemerkung von R. \textsc{Fricke} heranzuziehen\textsuperscript{*}). \textsc{Gauss} dürfte die Abhandlung von \textsc{Lagrange} \textit{Sur le problème de Képler}, die im 25. Band (1769), 1771, S. 204 der Memoiren der Berliner Akademie\textsuperscript{**}) steht, auch schon um diese Zeit gekannt haben, da er die Abhandlung zur Umkehrungsformel, die im 24. Band derselben Sammlung steht, in der Abhandlung Werke VIII, S. 76 selbst zitiert\textsuperscript{***}). In jener Abhandlung \textit{Sur le problème de Képler} gewinnt \textsc{Lagrange} die Entwicklungen der drei Größen \(E,r,v\) (in der Notation von \textsc{Gauss}) nach den Sinus- beziehungsweise Kosinusfunktionen der Vielfachen der mittleren Anomalie \(M\), indem er die Größen aus den Gleichungen (I), (II), oben S. 438, und aus der Polargleichung der Ellipse mithilfe seiner Umkehrungsformel zunächst nach Potenzen der Größe \(f\sin M\) entwickelt, dann die Potenzen von \(\sin M\) durch die trigonometrischen Funktionen der Vielfachen von \(M\) ausdrückt und nach diesen ordnet; er setzt:
\[
\begin{aligned}
E&=M+\sum A_n\sin nM,\\
r&=1+\frac{f^2}{2}-\sum B_n\cos nM,\\
v&=M+\sum K_n\sin nM
\end{aligned}
\]
\noindent und drückt die \(A_n,B_n\) durch einfache, die \(K_n\) durch kompliziertere Reihen aus, die nach Potenzen der Exzentrizität \(f\) geordnet sind. Die Bestimmung des asymptotischen Verhaltens der Koeffizienten \(A_n,B_n\) läuft darauf hinaus, die \textsc{Bessel}-Funktion \(J_n(nf)\) und ihre Ableitung für große Werte von \(n\) zu untersuchen. Die oben auf S. 385 abgedruckte Notiz Nr. 82 des \textit{Tagebuchs} vom 16. Oktober 1797 zeigt, wie wir auf S. 389 nachgewiesen haben, dass sich \textsc{Gauss} etwa 10 Monate nach den Studien zur \textsc{Lagrange}-Reihe mit der asymptotischen Darstellung der \textsc{Bessel}-Funktion \(J_1(x)\) beschäftigt hat.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) An der von \textsc{Fricke} zitierten Stelle (\textsc{Sartorius v. Waltershausen}, \textit{Gauss zum Gedächtniss}, 1856, S. 22) heißt es, \textsc{Pfaff} habe damals (also im April 1797) den Aufsatz von \textsc{Gauss} an \textsc{Hindenburg} weitergeleitet; wie der Brief [1.] zeigt, war es aber nicht \textsc{Pfaff}, sondern \textsc{Kaestner}. Auch die Angabe \textsc{Sartorius v. Waltershausens}, \textsc{Hindenburg} sei bald nach Erhalt des Manuskripts von \textsc{Gauss} gestorben, trifft nicht zu, denn \textsc{C. Fr. Hindenburg} starb in Leipzig am 17. März 1808.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) Oeuvres de \textsc{Lagrange} III, S. 113.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Unter den im Nachlass aufbewahrten \textls[120]{Auszügen} aus Zeitschriften usw. (Ca4) finden sich Bemerkungen zu den in den Bänden 1—25 der Berliner \textls[120]{Mémoires} enthaltenen mathematischen Abhandlungen.
\par\endgroup
\ArithmeticHead{444}{L}{ANALYSIS. NACHLASS.}

\par\begingroup\small
\indent Weitere Spuren finden wir in den Tagebuchnotizen Nr. 83 vom April 1798 (eine asymptotische Formel), Nr. 86 vom Mai 1798 (die \textsc{Lagrange}'sche Reihe), Nr. 87 vom Juni 1798 (die allgemeinen trigonometrischen Reihen), Nr. 88 vom 17. Juni 1798 (Beschäftigung mit \textsc{Laplace}), Nr. 104 vom 27. April 1800 (ein Satz über die Konvergenz trigonometrischer Reihen), Nr. 113 vom 25. Oktober 1800 (Hinweis auf \textls[120]{frühere} Beschäftigung mit einer asymptotischen Formel; vgl. eine Aufzeichnung in dem als Scheda A b bezeichneten Heft des Nachlasses, die auf den 5. Februar 1799 datiert ist, und den Brief an \textsc{Laplace} vom 30. Januar 1812, oben S. 371); zu allen diesen Notizen siehe die Bemerkungen im unten folgenden Abdruck des \textit{Tagebuchs}. Schließlich ist hier noch die briefliche Mitteilung zu erwähnen, die \textsc{Gauss} im Frühjahr 1799 an \textsc{v. Zach} in Bezug auf die Zeitgleichungstafel von \textsc{Ulugh-Beigh}\textsuperscript{†}) sandte und die \textsc{Gauss} in seinen Briefen an \textsc{Olbers} vom 27. Januar 1812, Werke VIII, S. 140, und an \textsc{Schumacher} vom 3. Dezember 1831, ebenda, S. 138, erwähnt. Eine Aufzeichnung mit der Überschrift
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{†}) Ein Auszug aus dieser Tafel war in den Allgemeinen Geographischen Ephemeriden \textbf{3}, 1799, 2. Stück, Februar, S. 182, 183, in einem Bericht von \textsc{Burckhardt} über die Tafeln des \textsc{Ulugh-Beigh} erschienen; auf S. 181 a. a. O. heißt es: »Die 8. Tafel enthält die Mittelpunktsgleichung; sie ist in Schritten von 6 Minuten der Anomalie auf Tertien genau berechnet.«
\clearpage\SourceLeaf{452}\ArithmeticHead{445}{R}{BEMERKUNGEN ZUR REIHENLEHRE. BRIEFWECHSEL.}
\noindent »\textls[120]{Mittelpunktsgleichung nach \textsc{Ulugh Bey} in Zeittertien}«, in der \textsc{Gauss} die erwähnte Zeitgleichungstafel benutzt, findet sich im Nachlass (Astr. d. 7, Kapsel 90)\textsuperscript{*}).

\indent \textsc{Jacobi} sagt (a. a. O., \textsc{Jacobis} Werke VII, S. 175), vor \textsc{Carlini} (1817) habe kein anderer Mathematiker oder Astronom die Aufgabe behandelt, den Koeffizienten des Sinus eines sehr großen Vielfachen der mittleren Anomalie in der Entwicklung der Mittelpunktsgleichung annähernd zu bestimmen, eine Aufgabe, die zu den schwierigsten ihrer Art gehöre. Natürlich konnte \textsc{Jacobi} nicht wissen, dass \textsc{Gauss} schon lange vor \textsc{Carlini} diese Aufgabe \textls[120]{richtig} gelöst hatte (während ja \textsc{Carlinis} Lösung fehlerhaft war) und so zu einem Ergebnis gelangt war, das mit dem übereinstimmt, das \textsc{Jacobi} selbst etwa 50 Jahre später auf dem von \textsc{Carlini} vorgezeichneten Weg erneut abgeleitet hat. —

\par\medskip\indent In der Briefstelle [4.] schreibt \textsc{Gauss}, er sei geneigt, seine Methode in einer ihm »selbst genügenden Form auszuarbeiten«, und bemerkt, dass die Arbeit »einen größeren Umfang erhalten« würde; auch \textsc{Sartorius v. Waltershausen} berichtet\textsuperscript{**}), dass \textsc{Gauss} nach seinem Doktorjubiläum (16. Juli 1849) »mit der Theorie der Konvergenz der Reihen« beschäftigt gewesen sei. Wir werden die Entwürfe [V.] und [VI.] also als Vorarbeiten zu der Abhandlung ansehen müssen, deren Plan \textsc{Gauss} in der Briefstelle [4.] erwähnt. Diese Entwürfe sind also nach dem 5. Februar 1850 entstanden\textsuperscript{***}), und wir können nun die folgenden zusammenfassenden Angaben dazu machen, was jene geplante Abhandlung enthalten sollte. Auf eine Theorie der komplexen Größen sollte die Entwicklung der Lehre vom Zusammenhang der Flächen (Topologie) folgen, die der Lehre von der Integration im komplexen Gebiet als Grundlage dienen sollte. Wahrscheinlich hätte sich \textsc{Gauss} aber auch hier — ähnlich wie im Brief an \textsc{Bessel} vom 18. Dezember 1811 (siehe oben S. 365, besonders S. 367, Fußnote) — auf die Integrale \textls[120]{einwertiger} Funktionen beschränkt, wenngleich die von \textsc{Dedekind} berichtete Äußerung (oben S. 438, Fußnote) auch die gegenteilige Möglichkeit offenlässt. Eine Erörterung der Eigenschaften allgemeiner (auch komplexer) Zahlenfolgen hätte zum eigentlichen Gegenstand der Abhandlung übergeleitet: zur Bestimmung des asymptotischen Verhaltens der Koeffizienten einer allgemeinen trigonometrischen Reihe und zur Untersuchung ihrer Konvergenz. Die Anwendung auf die Entwicklung der Mittelpunktsgleichung hätte den Abschluss gebildet\textsuperscript{†}).

\indent Der Nachlass gibt kaum einen Hinweis darauf, wie \textsc{Gauss} die \textls[120]{allgemeinen} trigonometrischen Reihen behandeln wollte; dass bei der Mittelpunktsgleichung die imaginäre Substitution (siehe oben die Gleichungen (\(\ast\)) auf S. 439)
\begin{equation}
E=i\log\operatorname{cotang}\frac\varphi2+\varepsilon\tag*{(**)}
\end{equation}
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Im erwähnten Brief an \textsc{Olbers} vom 27. Januar 1812, Werke VIII, S. 140, schreibt \textsc{Gauss}, dass die Papiere, in denen er 1799 die Methode der kleinsten Quadrate auf \textsc{Ulugh-Beighs} Zeitgleichungstafel angewandt hatte, verloren gegangen seien; allem Anschein nach hat \textsc{Gauss} sie 1850 zugleich mit den Aufzeichnungen zur Mittelpunktsgleichung wiedergefunden.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textit{Gauss zum Gedächtniss}, 1856, S. 69.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Im art. 2. des Abschnitts [VI.], oben S. 408, wird auf die \textit{Jubiläumsschrift} von 1849 Bezug genommen.
\par\noindent\hspace*{\parindent}\textsuperscript{†}) Nach den Akten der Philosophischen Fakultät in Göttingen (vol. 117, S. 84) hat \textsc{Gauss} im Jahr 1833 drei Preisaufgaben vorgeschlagen, von denen eine folgenden Wortlaut hatte: »Die verschiedenen Methoden zur Lösung der Aufgabe von \textsc{Kepleri} sollen dargelegt werden, insbesondere die mit unendlichen Reihen, und der Grad der Konvergenz, die diese Reihen aufweisen, soll genau bestimmt werden.« Die Fakultät hat aber eine andere der vorgeschlagenen Aufgaben (nämlich die Trägheitsmomente der regelmäßigen Körper zu bestimmen) gewählt und gestellt.
\clearpage\SourceLeaf{453}\ArithmeticHead{446}{L}{ANALYSIS. NACHLASS.}
\noindent sofort auf Integrale im komplexen Gebiet führt, wenn man die Koeffizienten der Entwicklung in Integralform darstellt, ist einleuchtend. Die Bedeutung dieser Substitution erläutert J. \textsc{Horn} in einer brieflichen Mitteilung wie folgt:

\indent »Für die Entwicklung (III), oben S. 439, ist
\[
C_n=\frac1\pi\int_{-\pi}^{+\pi}\frac{dv}{dM}e^{inM}\,dM
=\frac{\cos\varphi}\pi\int_{-\pi}^{+\pi}e^{inM}\frac{dE}{1-f\cos E},
\]
\noindent oder, indem man\textsuperscript{*}) \(z=e^{iE}\) einführt,
\[
C_n=-\frac{i\cos\varphi}\pi\int F(z)(\Phi(z))^n\,dz,
\]
\noindent wobei
\[
F(z)=\frac1{z-\frac f2(z^2+1)},\quad
\Phi(z)=ze^{-\frac f2\left(z-\frac1z\right)}
\]
\noindent gesetzt ist und über den Kreis \(|z|=1\) integriert wird. Die Funktion \(F(z)\) hat die reellen singulären Stellen
\[
\begin{aligned}
z_0&=\frac{1-\sqrt{1-f^2}}f=\operatorname{tang}\frac\varphi2=e^{i\mathfrak E}<1,\\[4pt]
z_1&=\frac{1+\sqrt{1-f^2}}f=\operatorname{cotang}\frac\varphi2=e^{-i\mathfrak E}>1,
\end{aligned}
\]
\noindent die zugleich Nullstellen von \(\Phi'(z)\) sind. Der Integrationsweg \(|z|=1\) kann durch den Integrationsweg \(|z|=z_0\) ersetzt werden, der nur der singulären Stelle \(z_0\) ausweichen muss. Dementsprechend ist zu setzen
\[
z=z_0e^{i\varepsilon}
\]
\noindent oder, was dasselbe ist,
\[
E=\mathfrak E+\varepsilon=i\log\operatorname{cotg}\frac\varphi2+\varepsilon,
\]
\noindent und dies ist eben die von \textsc{Gauss} angewandte Substitution. Nimmt man als Integrationsweg den Kreis \(|z|=z_1\) und umgeht dabei die singuläre Stelle \(z_1\), so erhält man
\[
z=z_1e^{\vartheta i}\ \text{oder}\ E=\vartheta-i\log\operatorname{cotg}\frac\varphi2,
\]
\noindent eine Substitution, die in einer Abhandlung von W. \textsc{Scheibner}\textsuperscript{**}) benutzt wird.«

\indent So weit die Mitteilung von \textsc{Horn}\textsuperscript{***}).
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Vgl. zum Folgenden H. \textsc{Burkhardt}, \textit{Über Funktionen großer Zahlen, insbesondere über die näherungsweise Bestimmung entfernter Glieder in den Reihenentwicklungen der Theorie der keplerschen Bewegung}, Sitzungsberichte der Kgl. Bayerischen Akademie der Wissensch. 1914, S. 1.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) W. \textsc{Scheibner}, \textit{Über die asymptotischen Werte der Koeffizienten in den nach der mittleren Anomalie vorgenommenen Entwicklungen}, zuerst erschienen in den Berichten der Kgl. Sächsischen Gesellsch. der Wissensch. zu Leipzig, Mathem.-phys. Klasse \textbf{8}, 1856, S. 40, dann gekürzt in den Mathematischen Annalen \textbf{17}, 1880, S. 545, siehe hier S. 551.
\par\noindent\hspace*{\parindent}\textsuperscript{***}) Vgl. auch die in der erwähnten Abhandlung von \textsc{Burkhardt} angeführte Literatur, die noch um folgende Arbeit zu ergänzen wäre: A. L. \textsc{Cauchy}, \textit{Mémoire sur divers points d'Analyse}, Mémoires de l'Académie des Sciences \textbf{8}, Paris 1829, S. 101, Oeuvres 1. Reihe, II, S. 33.
\clearpage\SourceLeaf{454}\ArithmeticHead{447}{R}{BEMERKUNGEN ZUR REIHENTHEORIE. BRIEFWECHSEL.}
\indent In dem auf S. 382 beginnenden Hauptabschnitt haben wir das im Nachlass enthaltene Material zusammengestellt, das mit dieser unvollendet gebliebenen Abhandlung von \textsc{Gauss} zusammenhängt. Der Brief [5.] gehört hierher, weil sich \textsc{Gauss} darin zu seiner Auffassung der Reihenkonvergenz äußert, der Brief [6.], weil darin die »Metaphysik der komplexen Größen« behandelt wird\textsuperscript{*}). Der Vollständigkeit halber wäre noch eine Stelle im Brief von \textsc{Gauss} an \textsc{Wolfgang Bolyai} vom 20. April 1848\textsuperscript{**}) zu nennen, an der von einem allgemeinen Kriterium für die Konvergenz der Reihensummen die Rede ist.
\par\hfill\textsc{Schlesinger}.
\par\medskip\noindent\rule{.24\linewidth}{.4pt}\par\smallskip
\noindent\hspace*{\parindent}\textsuperscript{*}) Das Original des an \textsc{Grassmann} gerichteten Briefes befindet sich im Besitz der Familie \textsc{Grassmanns}; der Brief wurde bereits bei V. \textsc{Schlegel}, \textit{H. Grassmann, sein Leben und seine Werke}, Leipzig 1878, S. 22—23, und in H. \textsc{Grassmanns} Gesammelten Werken I, 2, Leipzig 1896, S. 397, abgedruckt. Der oben stehende Abdruck wurde mit dem Original verglichen.
\par\noindent\hspace*{\parindent}\textsuperscript{**}) \textit{Briefwechsel zwischen C. Fr. Gauss und W. Bolyai}, herausg. von F. \textsc{Schmidt} und P. \textsc{Stäckel}, Leipzig 1899, S. 133, 5); vgl. \textsc{Bolyais} Bemerkung, ebenda, S. 139, und die zu S. 133—134 gehörende Anmerkung \textsc{Stäckels}, ebenda, S. 195, 196.
\par\bigskip\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\endgroup
\ArithmeticHead{447}{R}{BEMERKUNGEN ZUR REIHENTHEORIE. BRIEFWECHSEL.}

\clearpage\SourceLeaf{455}\SourceLeaf{456}\NoSourceHead
\pdfbookmark[0]{Geometrie}{de-geometrie}\hypertarget{de-geometrie}{}\zlabel{de-geometrie}
\vspace*{.25\textheight}
\begin{center}\Large\bfseries GEOMETRIE.\end{center}
\bigskip
\begin{center}\large NACHTRÄGE ZU DEN BÄNDEN IV UND VIII.\end{center}
\vfill\noindent X\textsubscript{1}.\hfill 57
\clearpage
\SourceLeaf{457}

\SourceLeaf{458}\NoSourceHead
\pdfbookmark[1]{Ansätze zur transzendenten Trigonometrie}{de-transzendente-trigonometrie}
\HistoricTitle{NACHLASS.}
\bigskip
\HistoricTitle{[ANSÄTZE ZUR TRANSZENDENTEN TRIGONOMETRIE.]}
\HistoricCitation{[Aus Scheda Af, Mémoires de Mathématique, Bronsuic 1801.]}
\SourceGroup{I}
\noindent [S. 68]\par\smallskip
\noindent\begin{minipage}[c]{.68\linewidth}
\[
\begin{aligned}
\omega\partial\psi\Delta&=2i\psi(\omega\varphi\Delta)\\
\partial\Delta&=i\varphi(\omega\varphi\Delta)\\
\varphi(\omega\varphi\Delta)\omega\partial\psi\Delta&=2\partial\Delta\mathbin{.}\psi(\omega\varphi\Delta)\\
\psi'\Delta&=\frac{2\psi(\omega\varphi\Delta)}{\omega\varphi(\omega\varphi\Delta)}\\
\chi'\Delta&=\varphi\Delta\\
\psi'\Delta&=\frac{2\psi\{\omega\chi'\Delta\}}{\omega\chi'\{\omega\chi'\Delta\}}\\
\psi'\Delta\mathbin{.}\alpha\omega\omega\chi'\Delta&=2\beta\omega\omega\chi'\Delta^2\\
\alpha\psi'\Delta&=2[\beta]\chi'\Delta.
\end{aligned}
\]
\end{minipage}\hfill\begin{minipage}[c]{.30\linewidth}\centering
\begin{tikzpicture}[x=.009cm,y=-.009cm,line width=.45pt]
\draw (33,383)--(100,148)--(270,326)--cycle;
\draw (83,206)--(210,341);
\draw (65,265)--(150,354);
\draw (48,324)--(92,368);
\draw (143,191)--(92,368);
\draw (185,234)--(150,354);
\draw (227,278)--(210,341);
\draw (339,50)--(322,466)--(373,466)--cycle;
\draw (324,423)--(370,423);
\draw (324,423)--(373,466);
\node[above,inner sep=2pt] at (339,50) {$\omega$};
\node[right,inner sep=2pt] at (380,255) {$\Delta$};
\node[left,inner sep=2pt] at (316,423) {$i$};
\end{tikzpicture}
\end{minipage}
\SourceGroup{II}
\begin{center}
\begin{tikzpicture}[x=.015cm,y=-.015cm,line width=.45pt]
\draw (0,99)--(238,12)--(241,88)--cycle;
\draw (204,25)--(207,90);
\node[left,inner sep=4pt] at (0,99) {$\omega$};
\node[below,inner sep=3pt] at (128,94) {$\Delta$};
\node[right,inner sep=3pt] at (241,51) {$\varphi(\omega,\Delta)$};
\node[above,inner sep=4pt] at (252,12) {$90^{0}-\psi(\omega,\Delta)$};
\end{tikzpicture}
\end{center}
\[
\frac{\partial\varphi(\omega,\Delta)}{\partial\Delta}=\psi(\omega,\Delta).
\]
\par\medskip\noindent\hfill 57\textsuperscript{*}
\clearpage\SourceLeaf{459}\ArithmeticHead{452}{L}{GEOMETRIE. NACHLASS.}
\noindent [S. 69]
\SourceGroup{III}
\begin{center}
\begin{tikzpicture}[x=.015cm,y=-.015cm,line width=.45pt]
\draw (0,99)--(281,19)--(277,108)--cycle;
\draw (254,28)--(256,34);
\draw (258,41)--(260,46);
\draw (261,53)--(263,58);
\draw (264,65)--(266,70);
\draw (267,77)--(269,82);
\draw (270,90)--(272,95);
\draw (274,102)--(276,107);
\node[below,inner sep=3pt] at (140,104) {$\chi$};
\end{tikzpicture}
\end{center}
\[
\begin{gathered}
\varphi(\omega,\Delta)\\
\psi\{\omega,\chi(\omega,\Delta)\}
\end{gathered}
\]
\[
\begin{aligned}
\Delta&=\chi\{\omega,\chi(\omega,\Delta)\}+\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\psi(\omega,\Delta)&=\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\varphi\{\omega,\chi(\omega,\Delta)\}&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}\\
\varphi(\omega,\Delta)&=\omega f\Delta+\omega\omega f'\Delta\\
\chi(\omega,\Delta)&=\Delta+\omega g\Delta+\omega\omega g'\Delta\\
\psi(\omega,\Delta)&=\omega+\omega\omega h'\Delta.
\end{aligned}
\]
\clearpage
\noindent [S. 70]
\SourceGroup{IV}
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (67,8)--(63,327);
\draw (67,8)--(20,120)--(63,327);
\draw (67,8)..controls (48,40) and (27,86)..(20,120)..controls (4,185) and (21,266)..(63,327);
\draw (20,120)--(66,121);
\draw (43,67)--(302,171)--(41,223);
\end{tikzpicture}
\end{center}
\[
\begin{aligned}
&\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\\
&\quad=\varphi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b)\}
\end{aligned}
\]
\[
\begin{aligned}
&\psi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\\
&\quad+\psi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b)\}\\
&\qquad=\psi(\Delta,\tfrac12 a)+\psi(\Delta,\tfrac12 b)
\end{aligned}
\]
\[
\begin{aligned}
&\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi^{0,1}(\Delta,\tfrac12 a)\partial\tfrac12 a\}\\
&\quad=\varphi\{2\varphi(\Delta,\tfrac12\partial a),\ \psi(\Delta,\tfrac12 a)\}
\end{aligned}
\]
\[
\begin{aligned}
\varphi(\Delta,a)&=\Delta f a+\Delta^3 f'a\\
\psi(\Delta,a)&=a+\Delta\Delta g a.
\end{aligned}
\]

\clearpage\SourceLeaf{460}\ArithmeticHead{453}{R}{BEMERKUNGEN ZUR TRANSZENDENTEN TRIGONOMETRIE.}
\begingroup\small
\GaussNewcommand{\GeomAngle}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=.75em,y=.75em,line width=.35pt]\draw (0,.35)--(.9,.65);\draw (0,.35)--(.9,.05);\draw (.15,.8)..controls (.6,.65) and (.6,.05)..(.15,-.1);\end{tikzpicture}}}}}
\HistoricTitle{BEMERKUNGEN.}
\indent Das als Scheda Af bezeichnete Heft enthält Aufzeichnungen der verschiedensten Art, die, wie wiederholte Datierungen zeigen, aus den Jahren 1801 bis 1803 stammen. Da die hier abgedruckten Notizen fast am Ende des Heftes stehen, ist anzunehmen, dass sie im Jahr 1803 verfasst wurden. Neben der Aufzeichnung Nr. 99 des \textit{Tagebuchs} („\textls[120]{In den Grundlagen der Geometrie haben wir hervorragende Fortschritte gemacht}“, Br[unovici 1799] Sept.) und den Äußerungen im Brief an \textsc{Wolfgang Bolyai} vom 16. Dez. 1799 (Werke VIII, S. 159) bilden die vorstehenden Notizen das älteste Zeugnis für \textsc{Gauss}’ Beschäftigung mit den Grundlagen der Geometrie; sie sind umso wertvoller, als es sich in ihnen um Versuche handelt, einen Zugang zur \textls[120]{transzendenten Trigonometrie} zu gewinnen, von der \textsc{Gauss} seinem Schüler \textsc{Wachter} bei dessen Besuch im April 1816 erzählt hat (Werke VIII, S. 176).

\indent Die Notiz [I.] enthält einen Ansatz, um für ein rechtwinkliges Dreieck, bei dem der eine spitze Winkel \(\omega\) so klein ist, dass man in den Reihenentwicklungen nach Potenzen von \(\omega\) die Glieder dritter und höherer Ordnung vernachlässigen darf, Beziehungen zwischen den Seiten und Winkeln zu finden. Im Dreieck \(ABC\) sei also der Winkel bei \(C\) ein rechter Winkel und der Winkel \(\omega\) bei \(A\) sehr klein; die Kathete \(AC\) wird mit \(\Delta\) bezeichnet. Dann gilt in erster Näherung:
\begin{center}
\begin{tikzpicture}[x=.011cm,y=-.011cm,line width=.45pt]
\draw (278,0)--(65,292)--(0,385)--(278,385)--cycle;
\draw (65,292)--(278,292);
\draw (65,292)--(278,385);
\node[above] at (278,0) {$A$};
\node[left] at (65,292) {$B$};
\node[right] at (278,292) {$C$};
\node[left] at (0,385) {$B'$};
\node[right] at (278,385) {$C'$};
\node at (259,55) {$\omega$};
\node[right] at (283,150) {$\Delta$};
\node at (132,309) {$i$};
\node[right] at (283,338) {$\partial\Delta$};
\end{tikzpicture}
\end{center}
\begin{equation}BC=\omega\varphi(\Delta),\tag{1}\end{equation}
\begin{equation}\GeomAngle ABC=90^{0}-\omega-\omega\psi(\Delta),\tag{2}\end{equation}
\noindent wobei \(\varphi(\Delta),\ \psi(\Delta)\) für noch zu bestimmende Funktionen stehen. Die Winkelsumme im Dreieck \(ABC\) ist \(180^{0}-\omega\psi(\Delta)\), also, wenn die Funktion \(\psi(\Delta)\) positiv ist, kleiner als \(180^{0}\). Um die unbekannten Funktionen \(\varphi(\Delta)\) und \(\psi(\Delta)\) zu bestimmen, verlängert man \(AC\) um \(CC'=\partial\Delta\), errichtet in \(C'\) auf \(AC'\) das Lot \(C'B'\), das die Verlängerung von \(AB\) in \(B'\) schneidet, und zieht \(BC'\); der Winkel \(CBC'\) wird mit \(i\) bezeichnet. Dann ergibt die Anwendung der Formel (1) auf das Dreieck \(BCC'\):
\begin{equation}\partial\Delta=i\varphi(\omega\varphi(\Delta)).\tag{3}\end{equation}
\noindent Das quergestreifte Dreieck in der Notiz [I.], S. 451, soll auf den \textls[120]{Flächeninhalt} des Dreiecks hinweisen. Dieser ist in der nichteuklidischen Geometrie proportional zur Abweichung der Winkelsumme von \(180^{0}\). Somit ist der Flächeninhalt des Dreiecks \(ABC\) proportional zu \(\omega\psi(\Delta)\), und daher ist der Flächeninhalt des Vierecks \(BCC'B'\) proportional zu \(\omega\partial\psi(\Delta)\). Nun ist das Viereck \(BCC'B'\) bis auf Größen höherer Ordnung doppelt so groß wie das Dreieck \(BCC'\), dessen Flächeninhalt proportional zu \(i\psi(\omega\varphi(\Delta))\) ist. Folglich gilt die Gleichung
\begin{equation}\omega\partial\psi(\Delta)=2i\psi(\omega\varphi(\Delta)).\tag{4}\end{equation}
\noindent Kombiniert man (3) und (4), erhält man die Funktionalgleichung
\begin{equation}\psi'(\Delta)=\frac{2\psi(\omega\varphi(\Delta))}{\omega\varphi(\omega\varphi(\Delta))}\mathpunct{\raisebox{.45ex}{.}}\tag{5}\end{equation}
\noindent Um sie zu lösen, setzt \textsc{Gauss}
\begin{equation}\varphi(\Delta)=\chi'(\Delta)\tag{6}\end{equation}
\noindent und betrachtet die Entwicklung von \(\chi'(\Delta)\) nach Potenzen von \(\Delta\):
\begin{equation}\chi'(\Delta)=\alpha\Delta+\mathinner{\cdotp\cdotp\cdotp},\tag{7}\end{equation}
\clearpage\SourceLeaf{461}\ArithmeticHead{454}{L}{GEOMETRIE. NACHLASS.}
\noindent das konstante Glied fehlt, weil \(\varphi(0)=0\) ist. Nun ergibt sich nach (5):
\begin{equation}\psi'(\Delta)\{\alpha\omega^2\chi'(\Delta)+\mathinner{\cdotp\cdotp\cdotp}\}=2\psi(\omega\chi'(\Delta)),\tag{8}\end{equation}
\noindent somit muss die Entwicklung von \(\psi(\Delta)\) nach Potenzen von \(\Delta\) mit einem Glied \(\beta\Delta^2\) beginnen, und bei der Entwicklung nach Potenzen von \(\omega\) erhält man:
\begin{equation}\psi'(\Delta)\mathbin{.}\alpha\omega^2\chi'(\Delta)+\mathinner{\cdotp\cdotp\cdotp}=2\beta\omega^2(\chi'(\Delta))^2+\mathinner{\cdotp\cdotp\cdotp},\tag{9}\end{equation}
\noindent woraus sich durch Vergleich der Koeffizienten von \(\omega^2\) die Schlussformel von \textsc{Gauss} ergibt:
\begin{equation}\alpha\psi'(\Delta)=2\beta\chi'(\Delta).\tag{10}\end{equation}

\indent Um die Rechnung zu Ende zu führen, integriert man die Gleichung (10) und setzt
\begin{equation}\psi(\Delta)=\frac{2\beta}{\alpha}\chi(\Delta)\tag{11}\end{equation}
\noindent in die Funktionalgleichung (5) ein. Setzt man außerdem \(\omega\chi'(\Delta)=\xi\), so ergibt sich daraus die Differentialgleichung
\begin{equation}\xi\chi'(\xi)=2\chi(\xi),\tag{12}\end{equation}
\noindent somit ist \(\chi(\xi)=\tfrac12\alpha\xi^2\) und
\begin{equation}\varphi(\xi)=\alpha\xi,\quad\psi(\xi)=\beta\xi^2.\tag{13}\end{equation}
\noindent Dabei ist \(\xi=\omega\chi'(\Delta)\). Berücksichtigt man, dass bei den Entwicklungen nach Potenzen von \(\omega\) von vornherein die Glieder dritter und höherer Ordnung vernachlässigt wurden, ergibt sich schließlich, dass der Ansatz unter den genannten Voraussetzungen zu folgenden Gleichungen führt:
\begin{equation}
\left\{\begin{aligned}
\varphi(\Delta)&=\alpha\Delta+\ast+\alpha_3\Delta^3+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\Delta)&=\ast+\beta\Delta^2+\beta_3\Delta^3+\mathinner{\cdotp\cdotp\cdotp},
\end{aligned}\right.\tag{14}
\end{equation}
\noindent wobei die Koeffizienten \(\alpha,\ \alpha_3,\mathinner{\ldotp\ldotp\ldotp};\ \beta,\ \beta_3,\mathinner{\ldotp\ldotp\ldotp}\) \textls[120]{unbestimmt} bleiben.

\indent \textsc{Gauss} hat neben die letzten Formeln der Notiz [I.] geschrieben:
\[\varphi(\Delta)=\sin\Delta.\]
\noindent In der Tat wird die Funktionalgleichung (5) durch diese Annahme für \(\varphi(\Delta)\) in Verbindung mit
\[\psi(\Delta)=-(1-\cos\Delta)\]
\noindent erfüllt, wenn man entsprechend den Voraussetzungen \(\sin(\omega\sin\Delta)\) durch \(\omega\sin\Delta\) und \(\cos(\omega\sin\Delta)\) durch \(1-\tfrac12\omega^2\sin^2\Delta\) ersetzen darf. So gelangt man zu den in der \textls[120]{sphärischen Trigonometrie} geltenden Gleichungen.

\indent Anders als in der Notiz [I.] wird in der Notiz [III.] ein Ansatz erprobt, bei dem \(\omega\) einen beliebigen spitzen Winkel bezeichnet. Einen Übergang dazu bildet die kurze Notiz [II.], in der bereits \(\omega\varphi(\Delta)\) und \(\omega\psi(\Delta)\) durch \(\varphi(\omega,\Delta)\) und \(\psi(\omega,\Delta)\) ersetzt werden. Jedoch gilt die Gleichung
\[\frac{\partial\varphi(\omega,\Delta)}{\partial\Delta}=\psi(\omega,\Delta),\]
\noindent wie man leicht nachprüfen kann, nur für kleine Winkel \(\omega\) im Sinne der Notiz [I.].

\indent In der Aufzeichnung [III.] geht es um ein rechtwinkliges Dreieck mit dem spitzen Winkel \(\omega\), dessen Hypotenuse mit \(\Delta\) bezeichnet wird; die Katheten heißen \(\varphi(\omega,\Delta)\) und \(\chi(\omega,\Delta)\), der andere spitze
\clearpage\SourceLeaf{462}\ArithmeticHead{455}{R}{BEMERKUNGEN ZUR TRANSZENDENTEN TRIGONOMETRIE.}
\noindent Winkel wird gleich \(90^{0}-\psi(\omega,\Delta)\) gesetzt. In der Abbildung gilt also:
\begin{center}
\begin{tikzpicture}[x=.013cm,y=-.013cm,line width=.45pt]
\draw (0,217)--(280,54)--(377,0)--(375,221)--cycle;
\draw (280,54)--(375,221);
\draw (225,41)--(250,26)..controls (254,29) and (259,27)..(258,22)--(287,5);
\node[left] at (0,217) {$A$};
\node[above] at (377,0) {$B$};
\node[right] at (375,221) {$C$};
\node[above left] at (280,54) {$D$};
\node[above] at (239,10) {$\Delta$};
\node[right] at (377,108) {$\varphi(\omega,\Delta)$};
\node[below] at (190,219) {$\chi(\omega,\Delta)$};
\end{tikzpicture}
\end{center}
\begin{equation}
\left\{\begin{aligned}BC&=\varphi(\omega,\Delta),\\AC&=\chi(\omega,\Delta),\\\GeomAngle ABC&=90^{0}-\psi(\omega,\Delta).\end{aligned}\right.\tag{I}
\end{equation}

\indent Um Beziehungen zwischen den Funktionen \(\varphi(\omega,\Delta),\ \chi(\omega,\Delta)\) und \(\psi(\omega,\Delta)\) herzuleiten, fällt man von \(C\) das Lot \(CD\) auf die Hypotenuse \(AB\) und betrachtet die rechtwinkligen Teildreiecke \(ACD\) und \(BCD\). Zunächst gilt im Dreieck \(ACD\):
\begin{equation}
\left\{\begin{aligned}CD&=\varphi(\omega,\chi(\omega,\Delta)),\\AD&=\chi(\omega,\chi(\omega,\Delta)),\\\GeomAngle ACD&=90^{0}-\psi(\omega,\chi(\omega,\Delta)).\end{aligned}\right.\tag{II}
\end{equation}
\noindent Somit ist im Dreieck \(BCD\) der Winkel \(BCD\) gleich \(\psi(\omega,\chi(\omega,\Delta))\), und daher gilt:
\begin{equation}
\left\{\begin{aligned}
DB&=\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
CD&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\GeomAngle CBD&=90^{0}-\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}.
\end{aligned}\right.\tag{III}
\end{equation}
\noindent Nun gilt \(AD+DB=AB,\ \GeomAngle CBD=\GeomAngle ABC\), und die beiden für \(CD\) gefundenen Werte müssen übereinstimmen. Daraus folgen die Funktionalgleichungen:
\begin{equation}
\left\{\begin{aligned}
\Delta&=\chi(\omega,\chi(\omega,\Delta))+\varphi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\psi(\omega,\Delta)&=\psi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\},\\
\varphi(\omega,\chi(\omega,\Delta))&=\chi\{\psi(\omega,\chi(\omega,\Delta)),\varphi(\omega,\Delta)\}.
\end{aligned}\right.\tag{IV}
\end{equation}

\indent Um aus ihnen die Funktionen \(\varphi,\chi,\psi\) zu bestimmen, entwickelt \textsc{Gauss} nach Potenzen von \(\omega\) und setzt:
\begin{equation}
\left\{\begin{aligned}
\varphi(\omega,\Delta)&=\omega f(\Delta)+\omega^2 f'(\Delta)+\omega^3 f''(\Delta)+\mathinner{\cdotp\cdotp\cdotp},\\
\chi(\omega,\Delta)&=\Delta+\omega g(\Delta)+\omega^2 g'(\Delta)+\omega^3 g''(\Delta)+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\omega,\Delta)&=\omega+\omega^2 h'(\Delta)+\omega^3 h''(\Delta)+\mathinner{\cdotp\cdotp\cdotp};
\end{aligned}\right.\tag{V}
\end{equation}
\noindent die Striche bedeuten hier nicht wie in der Notiz [I.] Ableitungen nach \(\Delta\), sondern sind als Indizes aufzufassen. Warum als Anfangsglieder der Entwicklungen \(\omega f(\Delta),\ \Delta\) und \(\omega\) angesetzt wurden, ergibt sich aus der Abbildung, wenn man zum Grenzfall \(\omega=0\) übergeht; vgl. auch die Gleichung (2) zur Notiz [I.].

\indent In der Scheda Af folgen noch einige flüchtig hingeworfene Zeilen, die zeigen, dass \textsc{Gauss} die Entwicklungen (V) in die Gleichungen (IV) eingesetzt hat, aber nicht bis zur Bestimmung der Koeffizienten gelangt ist; ihr Abdruck erschien nicht erforderlich. Erwähnenswert ist dagegen, dass \textsc{Gauss} dazwischen die Formel
\[
\operatorname{Arctang}(\cos\omega\mathbin{.}\operatorname{tang}\Delta)=\cos\omega\mathbin{.}\operatorname{t}[\operatorname{ang}\Delta]-\tfrac13\cos\omega^3\mathbin{.}\operatorname{t}[\operatorname{ang}\Delta^3+\mathinner{\cdotp\cdotp\cdotp}]
\]
\noindent vermerkt hat, deren linke Seite in der sphärischen Trigonometrie der Ausdruck für die Funktion \(\chi(\omega,\Delta)\) ist.

\indent Die Notiz [IV.] enthält einen anderen Ansatz, bei dem nur zwei zu bestimmende Funktionen auftreten. Man zeichne um den Punkt \(O\) den Kreis mit dem Radius \(\Delta\). Es seien \(AB\) und \(BC\)
\clearpage\SourceLeaf{463}\ArithmeticHead{456}{L}{GEOMETRIE. NACHLASS.}
\noindent zwei Sehnen mit den Mittelpunktswinkeln \(a\) und \(b\). Von \(O\) fälle man auf \(AB\) das Lot \(OD\), auf \(AC\) das Lot \(BF\). Wenn dann die Funktionen \(\varphi(\omega,\Delta)\) und \(\psi(\omega,\Delta)\) dieselbe Bedeutung haben wie in der Notiz [III.], so gilt
\begin{center}
\begin{tikzpicture}[x=.013cm,y=-.013cm,line width=.45pt]
\draw (0,0)--(0,464)--(467,464);
\draw (0,0)--(209,133)--(422,268)--(445,366)--(467,464);
\draw (0,0)..controls (190,0) and (342,95)..(422,268)..controls (455,342) and (467,418)..(467,464);
\draw (0,0)--(346,345)--(467,464);
\draw (0,464)--(209,133);
\draw (0,464)--(422,268);
\draw (0,464)--(445,366);
\draw (422,268)--(346,345);
\node[above] at (0,0) {$A$};
\node[above right] at (422,268) {$B$};
\node[below] at (467,464) {$C$};
\node[above right] at (209,133) {$D$};
\node[right] at (460,366) {$E$};
\node[below left] at (346,345) {$F$};
\node[below] at (0,464) {$O$};
\node[below] at (210,467) {$\Delta$};
\node[inner sep=0pt] at (25,397) {$\tfrac12 a$};
\node[inner sep=0pt] at (58,418) {$\tfrac12 a$};
\node[inner sep=0pt] at (117,434) {$\tfrac12 b$};
\node[inner sep=0pt] at (125,453) {$\tfrac12 b$};
\end{tikzpicture}
\end{center}
\[
\begin{gathered}
AB=2\varphi(\Delta,\tfrac12 a),\quad BC=2\varphi(\Delta,\tfrac12 b),\\
\GeomAngle OAD=\GeomAngle OBD=90^{0}-\psi(\Delta,\tfrac12 a),\\
\GeomAngle OBE=\GeomAngle OCE=90^{0}-\psi(\Delta,\tfrac12 b),\\
\GeomAngle OAF=\GeomAngle OCF=90^{0}-\psi(\Delta,\tfrac12(a+b))
\end{gathered}
\]
\noindent und daher
\[
\begin{aligned}
\GeomAngle BAF&=\psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a),\\
\GeomAngle BCF&=\psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 b).
\end{aligned}
\]
\noindent Somit gilt im Dreieck \(BAF\):
\[BF=\varphi\{2\varphi(\Delta,\tfrac12 a),\ \psi(\Delta,\tfrac12(a+b))-\psi(\Delta,\tfrac12 a)\}\]
\noindent und im Dreieck \(BCF\):
\[BF=\varphi\{2\varphi(\Delta,\tfrac12 b),\ \psi(\Delta,\tfrac12))-\psi(\Delta,\tfrac12 b)\}.\]
\noindent Dies ist die erste Funktionalgleichung des Textes. Die zweite erhält man aus der doppelten Zerlegung des Winkels \(ABC\):
\[\GeomAngle ABC=\GeomAngle ABF+\GeomAngle CBF=\GeomAngle OBD+\GeomAngle OBE.\]

\indent Die weiteren Rechnungen brechen gleich wieder ab. \textsc{Gauss} hat noch für \(\varphi(\Delta,a)\) und \(\psi(\Delta,a)\) die Ausdrücke notiert, die in der sphärischen Trigonometrie gelten, nämlich
\[
\begin{aligned}
\varphi(\Delta,a)&=\Delta\sin a-\tfrac16\Delta^3\sin a\mathbin{.}\cos a^2+\mathinner{\cdotp\cdotp\cdotp},\\
\psi(\Delta,a)&=a-\tfrac12\Delta\Delta\sin a\mathbin{.}\cos a+\mathinner{\cdotp\cdotp\cdotp}.
\end{aligned}
\]

\indent Auf weitere Untersuchungen zur transzendenten Trigonometrie deuten einige Abbildungen auf S. 71 der Scheda hin, von denen eine hier wiedergegeben wird. Was damit beabsichtigt ist, hat sich nicht feststellen lassen. Es ist bemerkenswert, dass die in Werke VIII, S. 255—257 abgedruckte Notiz, in der \textsc{Gauss} eine Herleitung der transzendenten Trigonometrie gibt, ebenfalls auf geometrischen Konstruktionen und daraus folgenden Beziehungen für zwei unbekannte Funktionen beruht. Man vergleiche auch den in der zweiten Abteilung dieses Bandes abgedruckten Aufsatz »\textsc{Gauss} als Geometer«.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,0)--(63,13)--(296,56)--(64,100)--(-1,112)--cycle;
\draw (63,13)--(64,100);
\draw (0,0)--(64,100);
\draw (-1,112)--(63,13);
\end{tikzpicture}
\end{center}
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup\ArithmeticHead{456}{L}{GEOMETRIE. NACHLASS.}

\clearpage\SourceLeaf{464}\NoSourceHead
\pdfbookmark[1]{Zur sphärischen Trigonometrie}{de-spherical-trigonometry}
\HistoricTitle{[ZUR SPHÄRISCHEN TRIGONOMETRIE.]}
\indent \{Die Fundamentalgleichung
\[
\cos c\cos A=\sin c\cot b-\sin A\cot B
\]
\noindent kann, mit Vertauschung der Buchstaben, noch auf folgende 5 Arten geschrieben werden:
\[
\begin{aligned}
\cos a\cos C&=\sin a\cot b-\sin C\cot B\\
\cos c\cos B&=\sin c\cot a-\sin B\cot A\\
\cos b\cos C&=\sin b\cot a-\sin C\cot A\\
\cos b\cos A&=\sin b\cot c-\sin A\cot C\\
\cos a\cos B&=\sin a\cot c-\sin B\cot C.
\end{aligned}
\]

\indent Die Form, in der diese Gleichungen hier geschrieben sind, eignet sich am besten dazu, sie im Gedächtnis zu behalten. Da nämlich die vier Bestandteile, die hier in Betracht kommen, am Umfang des Dreiecks unmittelbar aufeinanderfolgen, kann man immer zwei von ihnen als mittlere und die beiden anderen als äußere ansehen. Dann lautet die Gleichung in Worten: Das Produkt der Kosinus der \textls[120]{beiden mittleren} Bestandteile ist gleich dem Produkt aus dem Sinus der \textls[120]{mittleren Seite} und dem Kotangens der \textls[120]{äußeren Seite}, vermindert um das Produkt aus dem Sinus des \textls[120]{mittleren Winkels} und dem Kotangens des \textls[120]{äußeren Winkels}. Man beachte dabei, dass cos, sin und cot in ähnlicher Weise vorkommen wie in den \textsc{Napier}'schen Regeln.

\indent Dieses mnemonische Hilfsmittel pflegte \textsc{Gauss} seinen Zuhörern mitzuteilen.\}
\par\vfill\noindent X\textsubscript{1}.\hfill 58
\clearpage\SourceLeaf{465}\ArithmeticHead{458}{L}{GEOMETRIE. NACHLASS.}
\begingroup\small
\HistoricTitle{BEMERKUNG.}
\indent In dem \textit{Lehrbuch der Elementar-Mathematik} von \textsc{Th. Wittstein}, 2. Band, 2. Abteilung: \textit{Stereometrie}, Hannover 1862, finden sich, wie im Vorwort, S. VIII, hervorgehoben wird, drei auf \textsc{Gauss} zurückgehende Stellen. Die Stelle über flächengleiche sphärische Dreiecke, S. 119, deckt sich mit dem in Werke VIII, S. 293, abgedruckten Brief von \textsc{Gauss} an \textsc{Schumacher} vom 6. Jan. 1842. Die in der zweiten, S. 161, gegebene Herleitung der sogenannten \textsc{Mollweide}'schen Gleichungen findet sich schon in dem in Werke VIII, S. 289, abgedruckten Brief von \textsc{Gauss} an \textsc{Gerling} vom 18. Februar 1815. Dagegen verdient die auf S. 146 des \textsc{Wittstein}'schen Buches mitgeteilte Gedächtnisregel für die Fundamentalgleichung, hier nachgetragen zu werden.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup

\clearpage\SourceLeaf{466}\NoSourceHead
\pdfbookmark[1]{Geometrie: Briefwechsel}{de-geometry-correspondence}
\HistoricTitle{\textls[180]{BRIEFWECHSEL.}}
\NumberedItem{1}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 19. März 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 7—8.]}
\indent \{.\enspace.\enspace.\enspace.\quad Mir ist neulich ein Paradox begegnet, das ich mir erlaube, Ihnen vorzulegen. Ich kann es noch nicht genügend erklären.

\indent Sucht man bei einem Viereck \(ABCD\) einen Punkt, für den die Summe der Längen der von ihm zu den Eckpunkten gezogenen Strecken ein Minimum annehmen soll, so ist der gesuchte Punkt bekanntlich der Schnittpunkt \(E\) der Diagonalen. Lässt man nun die Punkte \(A,\ B\) auf den Geraden \(DA,\ BC\) immer weiter nach oben rücken, bis sie schließlich in \(F\) zusammenfallen, so fällt auch \(E\) zugleich mit \(F\) zusammen; das Viereck wird zum Dreieck \(DFC\), und der Punkt \(F\) wäre derjenige, für den die Summe der Längen der von ihm zu den Eckpunkten \(F,\ C,\ D\) des Dreiecks gezogenen Strecken ein Minimum annimmt. Das gilt aber bekanntlich nur, wenn der Winkel die Bedingung \(F\geqq120^{0}\) erfüllt.
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,500)--(162,174)--(311,175)--(425,500)--cycle;
\draw (162,174)--(229,260)--(425,500);
\draw (0,500)--(229,260)--(311,175);
\draw[dash pattern=on 1.6pt off 2.9pt] (162,174)--(247,0)--(311,175);
\draw[fill=white] (0,500) circle[radius=4.8];
\draw[fill=white] (425,500) circle[radius=4.8];
\draw[fill=white] (162,174) circle[radius=4.8];
\draw[fill=white] (311,175) circle[radius=4.8];
\draw[fill=white] (229,260) circle[radius=4.8];
\node[above left] at (162,174) {$A$};
\node[right] at (311,175) {$B$};
\node[below] at (425,500) {$C$};
\node[below left] at (0,500) {$D$};
\node[below] at (229,265) {$E$};
\node[above] at (247,0) {$F$};
\end{tikzpicture}
\end{center}

\indent Mehr noch: Man kann dieselbe Konstruktion an jedem der beiden anderen Eckpunkte des Dreiecks vornehmen und würde so, wenn die Seiten des Dreiecks \(a,\ b,\ c\) sind, 3 Gleichungen erhalten:
\par\vfill\noindent\hfill 58\textsuperscript{*}
\clearpage\SourceLeaf{467}\ArithmeticHead{460}{L}{GEOMETRIE. BRIEFWECHSEL.}
\[
\begin{aligned}
a+b&=\text{Minimum}\\
b+c&=\text{Minimum}\\
a+c&=\text{Minimum},
\end{aligned}
\]
\noindent also \(a+b=b+c=a+c\), was absurd ist. Daraus folgt \(a=b=c\).

\indent Ebenso ist, wenn man das Viereck \(ABCD\) betrachtet, der gesuchte Punkt wiederum \(E\). Lässt man nun \(D\) auf \(AD\) immer weiter in Richtung \(E\) rücken, bis dieser Punkt auf \(CB\) liegt, so wird das Viereck zum Dreieck \(ABC\), und der gesuchte Punkt muss, da der Schnitt wegfällt, irgendwo auf der Geraden \(CB\) liegen. Offenbar erfüllt jeder Punkt auf dieser Geraden (der zwischen \(C\) und \(B\) liegt\footnotemark{}) die Bedingung für die Punkte \(C,\ B\); soll er sie auch für den Punkt \(A\) erfüllen, so muss es das Lot von \(A\) auf \(CB\) sein. Ebenso kann man bei jeder der beiden anderen Seiten des Dreiecks argumentieren. Wenn also die Seiten \(s,\ s',\ s''\) und die darauf gefällten Lote \(p,\ p',\ p''\) sind, so erhält man:
\footnotetext{auch \(C\) und \(B\) selbst. Dann ist
\[\begin{aligned}BC+BA&=\text{Minimum}\\CA+BC&=\text{Minimum},\end{aligned}\]
\noindent also \(CA=BA\), was absurd ist.}
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,161)--(232,0)--(522,161)--(300,340)--cycle;
\draw (0,161)--(268,161)--(522,161);
\draw (232,0)--(268,161)--(277,218)--(289,274)--(300,340);
\draw (0,161)--(277,218)--(522,161);
\draw (0,161)--(289,274)--(522,161);
\draw[fill=white] (0,161) circle[radius=4.8];
\draw[fill=white] (232,0) circle[radius=4.8];
\draw[fill=white] (522,161) circle[radius=4.8];
\draw[fill=white] (268,161) circle[radius=4.8];
\draw[fill=white] (277,218) circle[radius=4.8];
\draw[fill=white] (289,274) circle[radius=4.8];
\draw[fill=white] (300,340) circle[radius=4.8];
\node[above] at (232,0) {$A$};
\node[right] at (522,161) {$B$};
\node[left] at (0,161) {$C$};
\node[above right] at (268,161) {$E$};
\node[below right] at (277,218) {$D$};
\node[below right] at (289,274) {$D$};
\node[below right] at (300,340) {$D$};
\end{tikzpicture}
\end{center}
\[
\begin{aligned}
s+p&=\text{Min.}\\
s'+p'&=\text{Min.}\\
s''+p''&=\text{Min.},
\end{aligned}
\]
\noindent also \(s+p=s'+p'=s''+p''\), was wiederum absurd ist, denn bekanntlich gilt:
\[sp=s'p'=s''p''.\text{\}}\]

\clearpage\SourceLeaf{468}\ArithmeticHead{461}{R}{GAUSS AN SCHUMACHER.}
\par\medskip\Needspace{4\baselineskip}\begin{center}[2]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 21. März 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 13—14.]}
\indent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\quad Was Ihr Viereck betrifft, so lautet die Aufgabe doch wie folgt: Vier Punkte \(a,\ b,\ c,\ d\) sind gegeben; man soll einen 5.\,\(x\) finden, sodass \(ax+bx+cx+dx\) ein Minimum annimmt. Dieser Punkt ist einer der 3 Schnittpunkte von \(ab\) mit \(cd\), \(ac\) mit \(bd\), \(ad\) mit \(bc\), wobei man die Bedingung für die Auswahl entweder leicht auf die Anschauung zurückführen oder analytisch formulieren könnte. Halten Sie nun \(a,\ b,\ c\) fest und lassen Sie \(d\) immer näher an \(c\) heranrücken, so bleibt diese Lösung weiterhin richtig, solange Sie \(c\) und \(d\) nicht zusammenfallen lassen. Fällt aber \(c\) mit \(d\) zusammen, so verlangen Geist und Buchstabe der \textls[120]{mathematischen} Aufgabe als solcher, dass Sie dann \(c\) \textls[120]{zweimal} zählen, also im Dreieck \(abc\) \(ax+bx+2cx\) minimieren, wobei sich die allgemeine Lösung noch immer als richtig erweist.

\indent Ist bei einem 4-Eck nicht von der mathematischen Aufgabe im strengen Sinn, wie sie oben formuliert ist, sondern vom kürzesten Verbindungsnetz die Rede, so wird man mehrere einzelne Fälle voneinander unterscheiden müssen. So ergibt sich eine recht interessante mathematische Aufgabe, die mir nicht fremd ist; vielmehr habe ich sie im Zusammenhang mit einer Eisenbahnverbindung zwischen Harburg, Bremen, Hannover und Braunschweig in Erwägung gezogen und bin selbst auf den Gedanken gekommen, dass sie sich bei Gelegenheit gut als Preisfrage für unsere Studenten eignen könnte. Die folgenden Abbildungen verdeutlichen wohl hinreichend, dass verschiedene Fälle möglich sind:
\begin{center}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (3,99)--(171,0)--(352,155)--(0,284)--cycle;
\draw (3,99)--(81,106)--(171,0);
\draw (81,106)--(125,189);
\draw (0,284)--(125,189)--(352,155);
\draw[fill=white] (3,99) circle[radius=4];
\draw[fill=white] (171,0) circle[radius=4];
\draw[fill=white] (352,155) circle[radius=4];
\draw[fill=white] (0,284) circle[radius=4];
\draw[fill=white] (81,106) circle[radius=4];
\draw[fill=white] (125,189) circle[radius=4];
\node[left] at (3,99) {$a$};
\node[above] at (171,0) {$b$};
\node[below] at (0,284) {$c$};
\node[right] at (352,155) {$d$};
\node[right] at (81,106) {$x$};
\node[below] at (125,189) {$x'$};
\end{tikzpicture}\hspace{.45cm}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (5,73)--(361,0)--(275,329)--(0,327)--cycle;
\draw (5,73)--(64,220)--(0,327);
\draw (64,220)--(256,205);
\draw (361,0)--(256,205)--(275,329);
\draw[fill=white] (5,73) circle[radius=4];
\draw[fill=white] (361,0) circle[radius=4];
\draw[fill=white] (0,327) circle[radius=4];
\draw[fill=white] (275,329) circle[radius=4];
\draw[fill=white] (64,220) circle[radius=4];
\draw[fill=white] (256,205) circle[radius=4];
\node[left] at (5,73) {$a$};
\node[above] at (361,0) {$b$};
\node[below] at (0,327) {$c$};
\node[below] at (275,329) {$d$};
\node[above right] at (64,220) {$x$};
\node[above] at (256,205) {$x'$};
\end{tikzpicture}\hspace{.45cm}
\begin{tikzpicture}[x=.010cm,y=-.010cm,line width=.45pt]
\draw (17,1)--(294,0)--(125,339)--(0,240)--cycle;
\draw (17,1)--(81,96)--(294,0);
\draw (81,96)--(0,240);
\draw[fill=white] (17,1) circle[radius=4];
\draw[fill=white] (294,0) circle[radius=4];
\draw[fill=white] (0,240) circle[radius=4];
\draw[fill=white] (125,339) circle[radius=4];
\draw[fill=white] (81,96) circle[radius=4];
\node[above] at (17,1) {$a$};
\node[above] at (294,0) {$b$};
\node[left] at (0,240) {$c$};
\node[below] at (125,339) {$d$};
\node[right] at (81,96) {$x$};
\end{tikzpicture}
\end{center}
\clearpage\SourceLeaf{469}\ArithmeticHead{462}{L}{GEOMETRIE. BRIEFWECHSEL.}
\noindent Dabei muss in der dritten Abbildung die Verbindung von \(c\) nach \(d\) direkt verlaufen (was im obigen Beispiel tatsächlich der Fall sein wird). Doch die Zeit drängt, also heute nicht mehr dazu .\enspace.\enspace.\enspace.\enspace.\enspace.

\NumberedItem{3}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 2. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 24—25.]}
\indent \{.\enspace.\enspace.\enspace.\enspace.\enspace.\quad Bei Ihrem Problem der vorteilhaftesten Verbindung von 4 Städten kann es auch vorkommen, dass eine Verbindung zwischen zwei von ihnen ein größeres Gewicht erhält, weil diese Verbindung für denjenigen, der die Kosten der Eisenbahn trägt, wichtiger ist als die anderen. In diesem Fall müsste man den Streckenzug zwischen den beiden Städten der Geraden, die durch beide verläuft, stärker annähern. Verläuft die Verbindung von Braunschweig nach Hannover aus diesem Grund auf der Geraden, hat sie also das höchste Gewicht, oder ist das, abgesehen von dem von mir erwähnten Gewicht, eine Folge ihrer Lage zueinander?\}

\NumberedItem{4}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 7. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 26—28.]}
\indent \{Ich muss Sie, mein liebster Freund, noch einmal mit einer Kleinigkeit bemühen, nämlich mit der Lösung der Aufgabe, bei 4 gegebenen Punkten einen 5. zu finden, für den die von ihm zu den gegebenen 4 gezogenen Strecken ein Minimum ergeben. Ich komme nicht auf die in Ihrem Brief angedeutete Lösung, nämlich dass es sich um einen der Schnittpunkte der durch je 2 dieser Punkte gezogenen Geraden handelt. Damit Sie besser beurteilen können, worin mein Fehler liegt, will ich Ihnen kurz darlegen, wie ich die Sache angegangen bin.
\clearpage\SourceLeaf{470}\ArithmeticHead{463}{R}{SCHUMACHER AN GAUSS.}
\indent Zuerst ging ich die Aufgabe im großen Stil an und begann mit einer beliebigen Anzahl von Punkten, deren rechtwinklige Koordinaten \((a,b),\ (a',b'),\ (a'',b'')\ .\ .\ .\) usw. sind. Bezeichne ich die Koordinaten des unbekannten Punktes mit \((x,y)\), so ergeben sich sofort die Gleichungen
\[
\begin{aligned}
0&=\frac{x-a}{\surd\{(x-a)^2+(y-b)^2\}}+\frac{x-a'}{\surd\{(x-a')^2+(y-b')^2\}}\\
&\qquad{}+\frac{x-a''}{\surd\{(x-a'')^2+(y-b'')^2\}}+.\ .\ .\ \text{u. s. w.}\\[1em]
0&=\frac{y-b}{\surd\{(x-a)^2+(y-b)^2\}}+\frac{y-b'}{\surd\{(x-a')^2+(y-b')^2\}}\\
&\qquad{}+\frac{y-b''}{\surd\{(x-a'')^2+(y-b'')^2\}}+.\ .\ .\ \text{u. s. w.}
\end{aligned}
\]
\noindent Daraus erhielt ich dann, da \(\dfrac{y-b}{x-a}\) der Tangens des Winkels ist, den die durch die Punkte \((x,y),\ (a,b)\) gezogene Gerade mit der Abszissenachse\footnote{oder mit einer durch \((x,y)\) gezogenen Parallelen zur Abszissenachse.} bildet (wenn man diese Winkel mit \(w,\ w',\ w''\) usw. bezeichnet), für das Minimum die beiden Gleichungen
\[
\text{(A)}\qquad\left\{\begin{aligned}
0&=\cos w+\cos w'+\cos w''+.\ .\ .\\
0&=\sin w+\sin w'+\sin w''+.\ .\ .,
\end{aligned}\right.
\]
\noindent und da die Lage der Abszissenachse beliebig ist, weil die gegebenen Abszissen, die sich auf die angenommene Lage der Abszissenachse bezogen, aus diesen Ausdrücken vollständig verschwunden sind, kann man die Winkel \(w,\ w',\ w''\ .\ .\ .\) von jeder beliebigen Geraden durch \((x,y)\) aus messen. Die Gleichungen (A) sind erfüllt, wenn die von \((x,y)\) zu \((a,b),\ (a',b')\) usw. gezogenen Strecken lauter gleiche Winkel bilden, und bei einem Viereck, dessen Innenwinkel alle \(<180^{0}\) sind, im Schnittpunkt der Diagonalen. Mehr kann ich aber aus den Grundgleichungen nicht ableiten. Will ich \(x\) und \(y\) direkt bestimmen, so stoße ich auf Komplikationen, die ich nicht überblicken kann.

\indent Ich versuchte es für das Viereck noch auf eine andere Weise. Sind \(A,\ B,\ C,\ D\) die gegebenen Punkte und \(X\) der gesuchte Punkt, so nahm ich als gegebene Größen der Aufgabe \(a,\ b,\ c\) und die Winkel \(\alpha,\ \beta\), als Unbekannte die Winkel \(\varphi,\ u\). Die
\begin{center}
\begin{tikzpicture}[x=.012cm,y=-.012cm,line width=.45pt]
\draw (0,353)--(90,117);
\draw (0,353)--(491,353)--(372,0);
\draw[dash pattern=on 1.6pt off 2.6pt] (0,353)--(236,237)--(372,0);
\draw[dash pattern=on 1.6pt off 2.6pt] (90,117)--(236,237)--(491,353);
\draw (95,353) .. controls (96,312) and (71,275) .. (34,264);
\draw (171,353) .. controls (172,319) and (162,293) .. (151,279);
\draw (382,353) .. controls (383,309) and (418,264) .. (457,252);
\draw (310,353) .. controls (311,317) and (324,292) .. (329,279);
\draw[fill=white] (0,353) circle[radius=4];
\draw[fill=white] (491,353) circle[radius=4];
\draw[fill=white] (372,0) circle[radius=4];
\draw[fill=white] (90,117) circle[radius=4];
\draw[fill=white] (236,237) circle[radius=4];
\node[left] at (0,353) {$A$};
\node[right] at (491,353) {$B$};
\node[above right] at (372,0) {$C$};
\node[above left] at (90,117) {$D$};
\node[above left] at (236,237) {$X$};
\node[below] at (246,353) {$a$};
\node[right] at (440,195) {$b$};
\node[left] at (45,235) {$c$};
\node at (65,299) {$\alpha$};
\node at (432,298) {$\beta$};
\node[right] at (175,323) {$\varphi$};
\node[left] at (307,323) {$u$};
\end{tikzpicture}
\end{center}
\clearpage\SourceLeaf{471}\ArithmeticHead{464}{L}{GEOMETRIE. BRIEFWECHSEL.}
\noindent Funktion
\[
\begin{aligned}
U={}&a\frac{\sin u}{\sin(\varphi+u)}+a\frac{\sin\varphi}{\sin(\varphi+u)}
+\surd\!\left(\frac{aa\sin\varphi^2}{\sin(\varphi+u)^2}+bb-2ba\frac{\sin\varphi}{\sin(\varphi+u)}\cos(\beta-u)\right)\\[1em]
&+\surd\!\left(\frac{aa\sin u^2}{\sin(\varphi+u)^2}+cc-2ca\frac{\sin u}{\sin(\varphi+u)}\cos(\alpha-\varphi)\right)
\end{aligned}
\]
\noindent soll dann ein Minimum annehmen. Die Gleichungen \(\dfrac{\partial U}{\partial\varphi}=0\) und \(\dfrac{\partial U}{\partial u}=0\) sind für mich aber ebenfalls zu kompliziert.

\indent Würden Sie mir wohl, mein liebster Freund, wenn Sie einen freien Augenblick haben, Ihre Methode mitteilen? Man könnte es wohl so machen, dass man sich gleiche Gewichte vorstellt, die an 4 von einem Punkt ausgehenden und über Rollen an den Punkten \(A,\ B,\ C,\ D\) geführten Fäden hängen; dann wäre das Gleichgewicht zu suchen, bei dem die Gewichte den Verbindungspunkt der Fäden zum gesuchten Punkt ziehen würden. Will man dann einigen Punkten eine größere relative Bedeutung beimessen, so lässt sich das leicht ausdrücken, indem man an diesen Punkten ein größeres Gewicht anbringt. Ich vermute aber, Sie haben einen rein analytischen oder geometrischen Weg gewählt .\enspace.\enspace.\enspace.\enspace.\}

\NumberedItem{5}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 13. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 30—32.]}
\indent Was die geometrische Aufgabe betrifft, bin ich sehr gern bereit, mich Ihnen gegenüber näher zu erklären, sobald Sie, mein liebster Freund, mir zunächst genauer sagen, was Ihnen dabei eigentlich einer näheren Erklärung zu bedürfen scheint. Obwohl ich Ihren Brief wiederholt gelesen habe, konnte ich das daraus doch nicht entnehmen. Da nun aber der Gegenstand \textls[120]{viele Seiten} hat und eine \textls[120]{vollständige} Darlegung von \textls[120]{allem} ein kleines Buch füllen könnte, würde ich, wenn ich auf gut Glück eine Seite hervorhöbe und alles ausführte, was ich darüber sagen könnte, riskieren, mich ganz vergeblich abgequält zu haben, wenn sich nachher herausstellte, dass das gar nicht der für Sie unklare Punkt war. Sie leiten aus Ihrer
\clearpage\SourceLeaf{472}\ArithmeticHead{465}{R}{GAUSS AN SCHUMACHER.}
\noindent Rechnung zwei Gleichungen ab:
\[
\text{(A)}\qquad\left\{\begin{aligned}
0&=\cos w+\cos w'+\cos w''+\cos w'''\ .\ .\ .\\
0&=\sin w+\sin w'+\sin w''+\sin w'''\ .\ .\ .\,.
\end{aligned}\right.
\]
\noindent Sie sagen ferner: Diese Gleichungen seien erfüllt, wenn die von \((x,y)\) nach \((a,b),\ (a',b'),\ (a'',b'')\ .\ .\ .\) gezogenen Linien lauter gleiche Winkel bilden, und bei einem Viereck, dessen Innenwinkel alle \(<180\) sind, seien sie im Schnittpunkt der Diagonalen erfüllt. (Ich verstehe das so, dass Ihnen zwei Fälle unmittelbar einleuchten: 1) allgemein, wenn \(w'-w=w''-w'=w'''-w''=\text{etc.}=w-w^n\), 2) wenn bei 4 Punkten \(w''=w+180^{0},\ w'''=w'+180^{0}\).) Mehr (fahren Sie fort) kann ich aber nicht aus den Grundgleichungen ableiten.

\indent Ich weiß nun eigentlich nicht, was Sie sich denn noch gewünscht haben. Ich kann also nur raten. Zum Beispiel:

\indent 1) Wollen Sie sich nicht auf die Aufgabe beschränken, bei der nur von 4 Punkten die Rede ist (von der allein in unseren früheren Briefen die Rede war), sondern sich auch mit einer größeren Zahl beschäftigen? Eine solche Aufgabe wird, \textls[120]{allgemein} betrachtet, immer zu Gleichungen höheren Grades führen müssen.

\indent 2) Oder wenn Sie sich, wie der Anfang Ihres Briefes vermuten lässt, \textls[120]{nur} mit 4 Punkten beschäftigen, was wünschen Sie sich in diesem Fall darüber hinaus? Leuchtet es Ihnen vielleicht nicht ein, dass Ihr Schluss dann aus den Gleichungen (A) \textls[120]{mit Notwendigkeit} folgt? Das ließe sich (sobald ich weiß, dass dies Ihr Bedenken ist) leicht klären, oder

\indent 3) stoßen Sie sich daran, dass das Ergebnis (Schnittpunkt von 2 Diagonalen) nur für Vierecke gilt, deren Winkel alle \(<180^{0}\) sind, und dass bei vier Punkten, wie [die Abbildung sie zeigt], die ein Dreieck mit dem vierten Punkt im Inneren bilden, notwendigerweise dieser vierte Punkt die Lösung liefert? Dann ließe sich leicht klären, worin die Metaphysik dahinter besteht und \textls[120]{warum} hier die blinde Rechnung mit den Gleichungen (A) nicht ausreicht.\quad Oder verlangen Sie,
\begin{center}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (77,0) circle[radius=3.3];
\draw (78,56) circle[radius=3.3];
\draw (0,98) circle[radius=3.3];
\draw (149,137) circle[radius=3.3];
\end{tikzpicture}
\end{center}
\par\vfill\noindent X1.\hfill59
\clearpage\SourceLeaf{473}\ArithmeticHead{466}{L}{GEOMETRIE. BRIEFWECHSEL.}
\indent 4) dass die Unterscheidung zwischen den beiden Fällen
\begin{center}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (64,2) circle[radius=3.3];
\draw (185,0) circle[radius=3.3];
\draw (0,102) circle[radius=3.3];
\draw (142,98) circle[radius=3.3];
\end{tikzpicture}\hspace{1.8cm}
\begin{tikzpicture}[x=.016cm,y=-.016cm,line width=.45pt]
\draw (0,0) circle[radius=3.3];
\draw (60,50) circle[radius=3.3];
\draw (194,76) circle[radius=3.3];
\draw (2,116) circle[radius=3.3];
\end{tikzpicture}
\end{center}
\noindent auf eine analytische Bedingung zurückgeführt wird? Auch das ließe sich tun, obwohl ich die Ausführung im Augenblick nicht im Kopf habe .\enspace.\enspace.\enspace.\enspace.

\NumberedItem{6}
\begin{center}\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 19. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 39—40.]}
\indent \{Ich entnehme Ihrer Antwort, mein liebster Freund, zu meiner Beschämung, dass ich mich sehr undeutlich ausgedrückt haben muss. Vor allem bitte ich Sie, mir zu glauben, dass es nie meine Absicht war, dass Sie sich \textls[120]{abquälen} sollten – ein Missverständnis, das ich kaum für möglich gehalten hätte, auch wenn ich vergessen habe hinzuzufügen, dass ich meine Bitten nur unter der Voraussetzung geäußert hatte, dass Sie sie in ein paar freien Augenblicken erfüllen konnten.

\indent Von dem, was ich mir gewünscht hatte, kann jetzt nicht mehr die Rede sein; gestatten Sie mir nur, zur Vorgeschichte anzumerken, dass ich in Bezug auf Ihren Brief vom 21. März (in dem Sie den Punkt, der dem gesuchten Minimum bei einem Viereck \(abcd\) entspricht, in \textls[120]{einen} der 3 Schnittpunkte der Linien \(ab,\ cd;\ ac,\ bd;\ ad,\ bc\) legen) versuchte, \textls[120]{diese 3 Punkte} aus den Gleichungen zwischen den Kosinus- und Sinuswerten von \(w\) abzuleiten, aber nur dann, wenn alle Innenwinkel \(<180^{0}\) sind, den Schnittpunkt der Diagonalen finden konnte und daher wissen wollte, wie man diese 3 Punkte \textls[120]{durch Rechnung} aus den bekannten Gleichungen finden könnte.

\indent Ich wollte ferner wissen, ob sich die gesuchten Koordinaten \(x,y\) aus den Gleichungen zwischen den Koordinaten finden lassen, wobei ich schon beim Viereck auf eine unüberschaubare Komplexität stieß.

\indent Dass mein Schluss aus den Gleichungen für \(\sin\) und \(\cos\) der Winkel \(w\) mit Notwendigkeit folgt, hatte ich freilich nicht bewiesen; ich vermute aber,
\clearpage\SourceLeaf{474}\ArithmeticHead{467}{R}{SCHUMACHER AN GAUSS.}
\noindent der Beweis wird sich aus dem Umstand herleiten lassen, dass die Lage der Linie, von der aus die Winkel \(w\) gemessen werden, \textls[120]{beliebig} ist.

\indent Nachdem ich so erklärt habe, was ich sagen wollte, bitte ich Sie herzlich, meinen Wunsch als nicht geäußert anzusehen und ihn nicht weiter zu beachten .\enspace.\enspace.\enspace.\enspace.\}

\NumberedItem{7}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 21. April 1836.\end{center}
\HistoricCitation{[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 44—45.]}
\indent Es scheint, mein liebster Freund, dass Sie den Ausdruck „abquälen“, den ich ungeschickterweise gebraucht habe, härter auffassen, als er gemeint war. Ich nehme gern (wie ich schon öfter gezeigt zu haben glaube) selbst ausführliche Darlegungen auf mich, wenn ich weiß, dass ich Ihnen damit einen Gefallen tue. Ich wollte nur sagen, dass ich vorher sicher wissen wollte, \textls[120]{welcher} Punkt unklar ist, um nicht zu riskieren, das zu tun, was die Römer „einen Ziegenbock streicheln“ nannten.

\indent In der Tat bin ich mir darüber in der vorliegenden Sache noch immer nicht sicher. Es lässt sich

\indent 1) aus Ihren Gleichungen \textls[120]{beweisen}, dass nur der Schnittpunkt zweier Seitenpaare die Gleichungen erfüllt.

\indent Nach Ihrem Brief zu urteilen, legen Sie aber keinen Wert auf die Ausführung dieses Beweises, der die \textls[120]{Notwendigkeit} zeigt, und \textls[120]{in dieser Ungewissheit} sehe ich jetzt von der Ausführung ab.

\indent Dann bereitet aber auch die analytische Lösung der Aufgabe, den Punkt zu finden, in dem sich zwei Linien schneiden, die durch zwei Paare gegebener Punkte gezogen sind, gar keine Schwierigkeiten. In der Tat erhält man, wenn es sich um die beiden Paare \(a,b\) mit \(a',b'\) und \(a'',b''\) mit \(a''',b'''\) handelt, die beiden Gleichungen
\[
\begin{aligned}
x(b'-b)+y(a-a')+a'b-ab'&=0\\
x(b'''-b'')+y(a''-a''')+a'''b''-a''b'''&=0,
\end{aligned}
\]
\noindent woraus \(x\) und \(y\) durch Elimination folgen.

\indent Und ebenso erhält man die beiden anderen Schnittpunkte .\enspace.\enspace.\enspace.\enspace.
\par\vfill\noindent\hfill59\textsuperscript{*}

\clearpage\SourceLeaf{475}\ArithmeticHead{468}{L}{GEOMETRIE. BRIEFWECHSEL.}
\begingroup\small
\HistoricTitle{BEMERKUNG.}
\indent Dass bei einem ebenen Viereck, dessen Winkel kleiner als \(180^{0}\) sind, der Schnittpunkt der Diagonalen den Punkt mit der kleinsten Abstandssumme liefert, hatte bereits \textsc{J. Fr. A. Fagnano} bewiesen: \textit{Problemata quaedam ad methodum maximorum et minimorum spectantia}, Nova acta eruditorum anni 1775, Lipsiae 1779, S. 281. Die Verallgemeinerung auf \(n\) Punkte haben \textsc{Tédenat} und \textsc{L’Huilier} behandelt, Annales de mathématiques pures et appliquées, herausgegeben von \textsc{Gergonne}, \textbf{1}, 1810—11, S. 285 und 291; bei ihnen findet sich auch schon die von \textsc{Schumacher} im Brief [4.] hergeleitete Gleichung (A).

\indent Die Worte \textls[120]{einen Ziegenbock streicheln}, die \textsc{Gauss} im ersten Absatz der Briefstelle [7.] verwendet, sind eine Anspielung auf den Vers in \textsc{Vergil}s \textit{Bucolica}, Ekloge III, 91:
\begin{center}Und derselbe soll Füchse einspannen und Ziegenböcke melken.\end{center}

\indent Die beiden im dritten Band des Briefwechsels zwischen \textsc{Gauss} und \textsc{Schumacher} als Nr. 528 und Nr. 529 abgedruckten Briefe (unter [7.] ist der erste Teil von Nr. 528 wiedergegeben) bilden in Wirklichkeit einen einzigen Brief, der auf den 21. April 1836 zu datieren ist; dies geht ganz deutlich daraus hervor, dass \textsc{Schumacher} im Brief Nr. 531 den \textsc{Gauss}’schen Brief vom 21. April »Ihren vorletzten Brief« nennt (a. a. O. S. 53 und 54), sodass also zwischen Nr. 529 und Nr. 530 kein Brief von \textsc{Gauss} an \textsc{Schumacher} liegt, während \textsc{Gauss} auf \textsc{Schumacher}s Brief Nr. 527 vom 19. April nicht \textls[120]{vor} dem 21. April antworten konnte.

\indent Die hier abgedruckten Briefstellen sind nach den Handschriften im \textsc{Gauss}archiv ohne jede Anderung wiedergegeben.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\par\endgroup

\clearpage\SourceLeaf{476}\NoSourceHead
\pdfbookmark[1]{Mannigfaltigkeiten von n Dimensionen}{de-manifolds-n}
\HistoricTitle{[MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.]}
\begin{center}[I.]\end{center}
\HistoricTitle{ÜBER DIE ERMITTLUNG DES KLEINSTEN WERTES\\ FÜR DAS MASS DES ZWANGS.}
\HistoricCitation{[\textsc{A. Ritter}, \textit{Ueber das Princip des kleinsten Zwanges}, Inauguraldissertation, Göttingen 1853, S. 20—23.]}
\indent \{Die Regel, die die Mathematik für die Suche nach den größten und kleinsten Werten einer »stetigen« Funktion angibt, lautet bekanntlich: Man variiere die Funktion und setze die Koeffizienten der voneinander unabhängigen Variationen gleich null; löst man die so erhaltenen Gleichungen, ergeben sich die gesuchten Werte der unabhängigen Variablen. Die Gleichung \(dZ=0\) würde daher unsere Aufgabe sofort zum Abschluss bringen, vorausgesetzt, dass \(Z\) eine stetige Funktion ist; sie bringt das \textsc{Lagrange}’sche Prinzip zum Ausdruck und ist somit identisch mit der Gleichung, die sich aus der Verbindung des Prinzips der virtuellen Geschwindigkeiten mit dem \textsc{Dalembert}’schen Prinzip ergibt. Sie enthält in der Tat die allgemeinen Bewegungsgesetze eines Systems von Massenpunkten für alle Fälle, in denen sich die Bedingungen, denen die Bewegung unterliegt, durch »Gleichungen« ausdrücken lassen.

\indent Anders verhält es sich jedoch, wenn unter den gegebenen äußeren Beschränkungen auch solche vorkommen, die sich nur durch »Ungleichungen«, z. B. von der Form
\[
f(\xi,\eta,\zeta,.\ .\ .)\geqq 0
\]
\noindent ausdrücken lassen. In diesem Fall wird die Funktion \(Z\) unstetig, und man muss dann vor der Anwendung dieser Regel denjenigen Teil ihrer
\clearpage\SourceLeaf{477}\ArithmeticHead{470}{L}{GEOMETRIE. NACHLASS.}
\noindent Wertreihe untersuchen, der bei der vorliegenden Frage in Betracht kommt.

\indent Mithilfe jeder gegebenen Bedingungsgleichung lässt sich eine der veränderlichen Größen in der Funktion \(Z\) eliminieren. Nennen wir die Gesamtheit aller Werte einer von \(N\) veränderlichen Größen abhängigen Funktion für alle Kombinationen dieser Größen von \(-\infty\) bis \(+\infty\) einen \textls[120]{analytischen Raum von} \(N\) \textls[120]{Dimensionen}\footnote{Die dadurch wesentlich vereinfachte Ausdrucksweise möge diese Darstellungsform entschuldigen.}, so hat die Berücksichtigung jeder »Gleichung« zur Folge, dass sich die Anzahl der Dimensionen des analytischen Raums der Funktion \(Z\) um eine verringert. Jede »Ungleichung« dagegen beschränkt den Variationsbereich, ohne eine Dimension wegzunehmen. Sie teilt den gesamten analytischen Raum der Funktion in zwei Teile, von denen der eine als »möglich«, der andere dagegen als »unmöglich« betrachtet werden soll.

\indent Unsere Aufgabe lautet nun: Unter allen »möglichen« Wertekombi\-nationen ist diejenige zu suchen, bei der die Funktion \(Z\) ein Minimum annimmt. Als Nächstes müssen wir daher die Ausdehnung des »möglichen« Bereichs im analytischen Raum dieser Funktion ermitteln. Die Anzahl seiner Dimensionen sei nun durch Berücksichtigung sämtlicher »Gleichungen« auf \(n\) verringert, und die Anzahl der noch zu berücksichtigenden »Ungleichungen« sei \(=\mu\); bezeichnen wir den gesamten analytischen Raum von \(n\) Dimensionen mit \(\mathfrak{R}_n\), so besteht die Wirkung der Ungleichungen darin, den möglichen Bereich auf ein begrenztes Stück des Raums \(\mathfrak{R}_n\) einzuschränken. Dieses Stück, das wir \(\mathfrak{r}_n\) nennen, bildet dabei weiterhin einen Raum von \(n\) Dimensionen.

\indent Nun sind zwei Fälle möglich: Entweder liegt der Punkt, der die gesuchte Wertekombination repräsentiert, »innerhalb« des Raums \(\mathfrak{r}_n\), oder er liegt auf dessen Rand. Um das zu klären, suchen wir zunächst denjenigen Punkt des Raums \(\mathfrak{R}_n\), der das absolute Minimum der Funktion \(Z\) repräsentiert, d. h., wir suchen nach der bekannten Regel ihr Minimum, ohne die Ungleichungen zu berücksichtigen. Zeigt sich dann, dass beim Einsetzen der gefundenen Werte alle Unglei-
\clearpage\SourceLeaf{478}\ArithmeticHead{471}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent chungen positiv werden, so ist die Aufgabe gelöst, und es ist, als hätte es gar keine Ungleichungen gegeben.

\indent Im entgegengesetzten Fall ist der Punkt auf dem Rand des Stücks \(\mathfrak{r}_n\) zu suchen. Im Allgemeinen ist dabei das folgende Verfahren anzuwenden. Unter der Voraussetzung, dass die Ungleichungen voneinander unabhängig sind, d. h., dass keine von ihnen in einer oder mehreren der anderen enthalten ist, werden die Grenzen des Stücks \(\mathfrak{r}_n\) durch \(\mu\) Räume von \(n-1\) Dimensionen gebildet, und je \(n\) dieser Randräume schneiden sich in einem Punkt; oder — wenn \(n>\mu\) — haben alle Randräume einen Raum von \(n-\mu\) Dimensionen gemeinsam. Der erste Schritt besteht nun darin, einen der Schnittpunkte (im ersten Fall) oder einen Punkt des Schnittraums (im zweiten Fall) aufzusuchen; dieser Punkt bildet den Ausgangspunkt für unsere Untersuchung. Wir finden ihn, indem wir irgendein Wertesystem suchen, bei dem \(n\) der Ungleichungen \(=\) null und die übrigen positiv werden oder — wenn \(n>\mu\) — alle \(\mu\) Ungleichungen \(=\) null werden. Anschließend untersuchen wir, in welcher Richtung wir von diesem Punkt aus weitergehen müssen, damit der Wert der Funktion \(Z\) am schnellsten abnimmt, oder wie sich eine gegebene Änderung von \(Z\) durch eine möglichst kleine Änderung des Wertesystems erreichen lässt. Als Maß für diese letztere Änderung kann dabei die Summe der Quadrate der einzelnen Änderungen dienen. In der gefundenen Richtung bewegen wir den Punkt dann so lange weiter, bis entweder der Punkt erreicht ist, an dem die Funktion ein Minimum annimmt, oder eine der zuvor positiven Ungleichungen nicht mehr erfüllt ist, d. h. null wird. Im ersten Fall ist die Aufgabe gelöst. Im zweiten Fall bildet der gefundene Punkt den Ausgangspunkt für eine ähnliche Untersuchung, die ihrerseits wieder zu einem anderen Punkt führt, der entweder selbst das Minimum repräsentiert oder wieder als Ausgangspunkt für einen dritten Schritt dient — kurz: Das ganze Verfahren wird so lange fortgesetzt, bis man zu einem Wertesystem gelangt, das die Eigenschaft hat, dass jede »mögliche« Änderung daran mit einem größeren Wert der Funktion \(Z\) verbunden ist. Die Randräume, in deren gemeinsamem Schnittraum der schließlich gefundene Punkt liegt, repräsentieren die »aktiven« Ungleichungen, d. h. diejenigen, die als Gleichungen erfüllt sind.
\clearpage\SourceLeaf{479}\ArithmeticHead{472}{L}{GEOMETRIE. NACHLASS.}
\indent Die Aufgabe wäre daher genau dieselbe gewesen, wenn diese aktiven Ungleichungen von vornherein als Gleichungen vorgegeben worden wären, die übrigen Ungleichungen aber gar nicht. Die mögliche Veränderlichkeit der Funktion \(Z\) wäre dann schon durch die Natur der Aufgabe auf die richtige Anzahl »unabhängiger« Variablen beschränkt und innerhalb dieser Beschränkung stetig gewesen. In diesem Fall hätte also der Anwendung des \textsc{Lagrange}’schen Prinzips oder der entsprechend modifizierten Gleichung \(dZ=0\) nichts entgegengestanden. Wenn dagegen ungewiss ist, welche Ungleichungen aktiv sind oder welche Variablen tatsächlich unabhängig sind, dürfte dieses Prinzip, um allgemein gültig zu sein, nur in der Form \(dZ\geqq 0\) ausgesprochen werden, also in Form einer Ungleichung, eines indirekten Urteils. Dem Sinn nach würde es in dieser Fassung mit dem \textsc{Gauss}’schen Prinzip übereinstimmen, ohne jedoch dessen formale Eleganz und unmittelbare Evidenz zu erreichen.\}
\ClosingRule

\clearpage\SourceLeaf{480}\NoSourceHead
\pdfbookmark[2]{Bestimmung des kleinsten Wertes der Summe}{de-manifolds-II}
\begin{center}[II.]\end{center}
\HistoricTitle{BESTIMMUNG DES KLEINSTEN WERTES DER SUMME}
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2=R^2
\]
\HistoricTitle{FÜR \(m\) GEGEBENE UNGLEICHUNGEN \(u\geqq 0\).}
\HistoricCitation{[Aus der Vorlesung \textit{Über die Methode der kleinsten Quadrate}, Wintersemester 1850/51, mitgeschrieben von \textsc{August Ritter}.]}
\begin{center}[1.]\end{center}
\indent Die gegebenen Ungleichungen seien linear und ihre Anzahl größer als die der Variablen. In diesem Fall sieht das Verfahren folgendermaßen aus. Wir setzen \(n\) der Ungleichungen gleich 0, und zwar eine solche Kombination von \(n\) Ungleichungen, bei der die übrigen \(m-n\) positiv werden, d. h., wir suchen für die Größen
\[
x_1,\ x_2,\ .\ .\ .,\ x_n
\]
\noindent ein System von Werten
\[
k_1,\ k_2,\ .\ .\ .,\ k_n,
\]
\noindent die \(n\) der Ungleichungen 0 und die übrigen \(m-n\) positiv werden lassen. Von diesem bestimmten Wertesystem gehen wir nun aus und untersuchen zunächst, wie man es ändern muss, damit die Summe der Quadrate seiner Werte am schnellsten abnimmt, oder, was dasselbe bedeutet, wie man eine vorgeschriebene Abnahme dieser Summe durch eine möglichst geringe Änderung des Wertesystems erreichen kann. Als Maß für diese Änderung betrachten wir die Wurzel aus der Summe der Quadrate der einzelnen Änderungen. Unter allen Kombinationen \(\delta x_1,\ \delta x_2,\ .\ .\ .,\ \delta x_n\), die eine vorgeschriebene
\par\vfill\noindent X1.\hfill60
\clearpage\SourceLeaf{481}\ArithmeticHead{474}{L}{GEOMETRIE. NACHLASS.}
\noindent Änderung \(-2\lambda_1\) unserer Funktion bewirken, suchen wir also diejenige heraus, bei der die Größe
\[
\sqrt{\delta x_1^2+\mathinner{\cdotp\cdotp\cdotp}+\delta x_n^2}
\]
\noindent den kleinsten Wert annimmt. Um dies analytisch auszudrücken, müssen wir die Variation der Größe \(R^2\) gleich \(-2\lambda_1\) setzen, nachdem wir darin die Werte \(k_1,.\ .\ .,k_n\) für die Größen \(x_1,.\ .\ .,x_n\) eingesetzt haben, und dann untersuchen, wie unter dieser Bedingung und unter den aus der Variation von
\[
u_1=0,\quad u_2=0,\quad .\ .\ .,\quad u_n=0
\]
\noindent hervorgehenden Bedingungen
\[
\delta u_1\geqq 0,\quad\delta u_2\geqq 0,\quad .\ .\ .,\quad\delta u_n\geqq 0
\]
\noindent die Größe
\[
\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}+\delta x_n^2=R_1^2
\]
\noindent ein Minimum annimmt. Wir haben also jetzt in Bezug auf die Größen \(\delta x_1,.\ .\ .,\delta x_n\) genau dieselbe Aufgabe zu lösen wie vorher in Bezug auf \(x_1,.\ .\ .,x_n\), nur dass wir jetzt statt der bisherigen \(n\) nur \(n-1\) Variablen haben (denn eine kann mithilfe der Gleichung
\[
\delta(R^2)=-2\lambda_1
\]
\noindent eliminiert werden) und statt der \(m\) früheren Ungleichungen nur \(n\). Wenden wir daher dasselbe Verfahren auf diese neue Aufgabe an. —

\indent Wir suchen wieder zuerst eine Kombination von Werten für \(\delta x_1,.\ .\ .,\delta x_n\), die \(n-1\) der Ungleichungen 0 und die letzte positiv werden lässt und die Gleichung
\[
\delta(R^2)+2\lambda_1=0
\]
\noindent [erfüllt]; diese Werte seien
\[
l_1,\ l_2,\ .\ .\ .,\ l_n.
\]
\noindent Ausgehend von dieser Kombination von Werten suchen wir dann die kleinste Änderung dieses Wertesystems, die eine vorgeschriebene Abnahme der Funktion \(R_1^2\) um \(2\lambda_2\) bewirkt. Die Änderungen \([\xi_1,\xi_2,.\ .\ .,\xi_n]\) der einzelnen Werte müssen dabei also folgenden Bedingungen genügen:
\[
\delta^2(R^2)=0,\quad\delta(R_1^2)=-2\lambda_2;\quad\delta^2u_1\geqq0,\quad\delta^2u_2\geqq0,\quad .\ .\ .,\quad\delta^2u_{n-1}\geqq0,
\]
\clearpage\SourceLeaf{482}\ArithmeticHead{475}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent und wie schon bemerkt, soll die Summe ihrer Quadrate \(\xi_1^2+\xi_2^2+\mathinner{\cdotp\cdotp\cdotp}+\xi_n^2=R_2^2\) dabei ein Minimum sein. Dies ist wiederum eine Aufgabe, die der ursprünglichen völlig analog ist; wir haben jetzt aber statt der \(n\) Variablen nur \(n-2\) (weil zwei von ihnen mithilfe der beiden Gleichungen \([\delta R^2+2\lambda_1=0,\ \delta R_1^2+2\lambda_2=0]\) eliminiert werden können) und statt der \(m\) Ungleichungen nur \(n-1\).

\indent Die Lösung dieser dritten Aufgabe führt wieder zu einer ähnlichen vierten, diese zu einer fünften usw., wobei jede folgende Aufgabe eine Variable und eine Ungleichung weniger enthält als die vorhergehende.

\indent Im weiteren Verlauf dieses Verfahrens können nun zwei verschiedene Fälle eintreten: Entweder lässt es sich bis zum letzten Schritt, bei dem man es nur noch mit einer Variablen und 2 Ungleichungen zu tun hat, ohne Hindernis fortführen, oder aber es tritt schon vorher ein Hindernis auf, das eine Fortsetzung des Verfahrens auf die bisherige Weise verhindert.

\indent Bei jeder neuen Aufgabe stellt sich nämlich, wie wir gesehen haben, die Frage, wie man durch eine möglichst geringe Änderung des vorliegenden Wertesystems eine gewisse Abnahme der Funktion \(R^2\) um \(2\lambda\) erreichen kann. Es kann nun der Fall eintreten — und darin besteht eben das erwähnte mögliche Hindernis —, dass eine solche Abnahme der Größe \(R^2\) durch überhaupt keine Änderung des Wertesystems erreicht werden kann, eben weil die Größe durch Einsetzen der betreffenden Werte schon ihren kleinsten Wert angenommen hat.

\indent In beiden Fällen ist man zu gewissen Endwerten gelangt, die der letzten Teilaufgabe genügen, und es stellt sich nun die Frage, wie man diese Werte zur Lösung der Hauptaufgabe weiter verwenden kann. Zuvor ist jedoch noch zu bemerken, dass im ersten Fall, in dem es die Natur der Aufgabe mit sich bringt, dass man das angegebene Verfahren bis zum letzten Schritt fortführen muss, das Verfahren gerade in Bezug auf diesen letzten Schritt — auch wenn es an sich dasselbe bleibt — in seiner Darstellung doch etwas anders aussehen wird. Bevor man nämlich zur Lösung der letzten Aufgabe übergeht, bei der es also \(n-1\) Gleichungen und 2 Ungleichungen für die Größen gibt, deren Minimalwerte man sucht, muss man bedenken, dass die Änderung des Wertesystems nunmehr nur noch auf eine einzige Weise ge-
\par\vfill\noindent\hfill60\textsuperscript{*}
\clearpage\SourceLeaf{483}\ArithmeticHead{476}{L}{GEOMETRIE. NACHLASS.}
\noindent schehen kann, da die Änderung eines Wertes die aller übrigen bereits festlegt. Die Frage nach der Art und Weise der Änderung des Wertesystems, wie sie sich bei allen vorhergehenden Schritten stellte, ist hier also überflüssig; es geht hier nur um die Größe dieser Änderung, und diese ergibt sich daraus, dass das zugehörige letzte \(\lambda\), das eine Funktion dieser Größe ist, null werden muss, wenn die Änderung nicht schon vorher den Punkt erreicht, an dem die letzte verbliebene Ungleichung nicht mehr erfüllt ist. In beiden Fällen erhält \(\lambda\) einen bestimmten Wert, und die Werte, die die vorhergehende Minimalgleichung erfüllen, sind demnach gefunden.

\indent Diese Werte werden nun auf folgende Weise zur Lösung der Hauptaufgabe verwendet. Ist die letzte Minimalgleichung erfüllt, so gibt sie an, auf welche Weise man die in der vorhergehenden eingesetzten bestimmten Werte ändern muss, damit diese am schnellsten abnimmt. Um sie nun auf ein wirkliches Minimum zu bringen, brauchen wir nur die Werte tatsächlich auf die angegebene Weise so weit zu ändern, bis entweder die entsprechende Größe \(\lambda\) 0 wird oder die überzählige, positiv belassene Ungleichung nicht mehr erfüllt ist. Die dadurch erhaltenen Werte geben dann an, auf welche Weise das in der vorhergehenden Minimalgleichung eingesetzte Wertesystem geändert werden muss, damit diese am schnellsten abnimmt, sodass man auch sie auf ein wirkliches Minimum bringen kann; so kann man rückwärts eine Minimalgleichung nach der anderen auf ein wirkliches oder relatives Minimum bringen, bis man schließlich auch die Hauptgleichung
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent auf ein solches gebracht hat.

\indent Die Aufgabe ist gelöst, wenn bei zunehmender Änderung der Werte \(x_1,.\ .\ .,x_n\) die Variation von \(R^2\) null wird; sie ist dagegen noch nicht erledigt, wenn die Änderung des Wertesystems dadurch aufgehalten wird, dass eine oder mehrere der zuvor positiv belassenen \(m-n\) Ungleichungen null werden. In diesem Fall ist das ganze bis dahin beschriebene Verfahren noch einmal in Bezug auf die jetzt null gewordenen Ungleichungen zu wiederholen.
\clearpage\SourceLeaf{484}\ArithmeticHead{477}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent Man sucht wieder die Richtung, in der man das neue Wertesystem ändern muss, damit \(R^2\) am schnellsten abnimmt, ändert es dann entsprechend, soweit es die Ungleichungen zulassen, usw. und wiederholt das Verfahren so oft, bis schließlich
\[
\delta(R^2)\geqq0
\]
\noindent gilt; in diesem Fall sind die wirklichen Minimalwerte der Größen \(x_1,.\ .\ .,x_n\) gefunden.

\begin{center}[2.]\end{center}
\indent Sind \(n\) Veränderliche vorhanden, so können nicht mehr als \(n\) Bedingungsungleichheiten wirksam sein, und diese, als Gleichungen betrachtet, liefern unmittelbar die Minimalwerte, wenn sie alle wirksam sind.

\indent Nennen wir den analytischen Ort für den Wert der Funktion von \(n\) Variablen einen Punkt, wenn alle \(n\) einen bestimmten Wert haben, eine Linie für \(n-1\), eine Fläche für \(n-2\), einen Raum für \(n-3\) usw., so ist in unserer Aufgabe der Punkt zu suchen, der einer bestimmten Kombination der \(n\) Variablen entspricht. Der Punkt ist also \textls[120]{gefunden}, wenn \(n\) Ungleichheiten wirksam sind; er ist auf einer Linie zu suchen, wenn \(n-1\) wirksam sind, auf einer Fläche, wenn \(n-2\) usw.

\indent Die Funktion, die ein Minimum werden soll, ist die Summe der Quadrate sämtlicher Koordinaten oder das Quadrat der Entfernung des gesuchten Punktes vom Ursprung, das Quadrat des Radiusvektors im weiteren Sinn genommen. Sind gar keine Ungleichheiten gegeben, so ist der Ursprung selbst der gesuchte Punkt. Ist eine wirksame Ungleichheit gegeben, so liegt der Punkt in einem Mannigfaltigen von \(n-1\) Dimensionen, und zwar so, dass er dem Ursprung möglichst nahe liegt; bei 2 wirksamen in einer Mannigfaltigkeit von \(n-2\) Dimensionen usw. Jede hinzukommende wirksame Ungleichheit entfernt den Punkt vom Ursprung und schränkt zugleich seinen Spielraum um eine Dimension ein. Die ganze Schwierigkeit liegt im Aufsuchen der wirksamen Ungleichungen.

\indent [Es soll]
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2=\mathrm{Min[imum]}
\]
\noindent [sein, und] es seien [die Ungleichungen] gegeben:
\clearpage\SourceLeaf{485}\ArithmeticHead{478}{L}{GEOMETRIE. NACHLASS.}
\[
\begin{array}{@{}l@{\qquad}l@{}}
a_1'x_1+a_2'x_2+\mathinner{\cdotp\cdotp\cdotp}+b'=u';&u'\geqq0,\\
a_1''x_1+a_2''x_2+\mathinner{\cdotp\cdotp\cdotp}+b''=u'';&u''\geqq0,\\
\multicolumn{2}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .}\\
a_1^{(m)}x_1+a_2^{(m)}x_2+\mathinner{\cdotp\cdotp\cdotp}+b^{(m)}=u^{(m)};&u^{(m)}\geqq0,
\end{array}
\]
\noindent wobei wir voraussetzen, dass alle linearen Gleichungen \(u',u'',.\ .\ .\) auf die Form gebracht sind, dass die Summe der Quadrate ihrer Koeffizienten \(=1\) ist. Dann ist das Verfahren folgendes:

\indent Man sucht zuerst ein System von Werten der \(x_1,x_2,.\ .\ .\), das \(n\) der Ungleichungen zu 0 macht und die übrigen \(m-n\) positiv. Dann erhält man \(x_1,x_2,.\ .\ .\) als Funktionen von \(u',.\ .\ .,u^{(n)}\), und zwar, worin letztere \(=0\) gesetzt sind. Substituiert man diese Funktionen in \(u^{(n+1)},.\ .\ .,u^{(m)}\), so hat man
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)&\left\{\begin{array}{@{}r@{}l@{}}
u^{(n+1)}={}&A_1'u'+A_2'u''+\mathinner{\cdotp\cdotp\cdotp}+A_n'u^{(n)}+C',\\
u^{(n+2)}={}&A_1''u'+A_2''u''+\mathinner{\cdotp\cdotp\cdotp}+A_n''u^{(n)}+C'',\\
\multicolumn{2}{c}{.\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .\; .}\\
u^{(m)}={}&A_1^{(m-n)}u'+A_2^{(m-n)}u''+\mathinner{\cdotp\cdotp\cdotp}+A_n^{(m-n)}u^{(n)}+C^{(m-n)},
\end{array}\right.
\end{array}
\]
\noindent worin also, nachdem die Werte \(u',.\ .\ .,u^{(n)}\) gleich 0 gesetzt sind, nur die Konstanten \(C',.\ .\ .,C^{(m-n)}\) übrig bleiben, die dann nach der obigen Voraussetzung positive Größen sein sollen. Diesem Wertesystem entspricht dann ein Punkt, der in dem von sämtlichen Ungleichungen abgegrenzten Spielraum liegt, und zwar auf dessen Begrenzung. Den Ungleichungen genügt er demnach, im Allgemeinen aber noch nicht der Bedingung, dass das Quadrat seines Abstandes vom Koordinatenursprung ein Minimum sei. Es kann vielmehr andere Punkte der Begrenzung geben, die ebenfalls \(n\) der Ungleichungen gleich 0 und die übrigen positiv machen, dabei aber näher am Ursprung liegen. Solchen Punkten entsprechen jedoch Systeme von Werten der Größen \(x_1,.\ .\ .,x_n\), die nicht mehr sämtliche \(u',.\ .\ .\ u^{(n)}\) zu 0 machen; vielmehr werden einige von ihnen unwirksam, d. h. positiv, und an ihrer Stelle werden ebenso viele der \(u^{(n+1)},.\ .\ .,u^{(m)}\) zu 0.

\indent Um nun von unserem durch die \(n\) Gleichungen \([u'=0,.\ .\ .,u^{(n)}=0]\) fixierten Ausgangspunkt, den wir uns als Schnittpunkt von \(n\) Mannigfaltigkeiten von \(n-1\) Dimensionen vorstellen, zu solchen näher liegenden Punkten zu gelangen, müssen wir dem Punkt \([x_1,.\ .\ .,x_n]\) eine gewisse Beweglichkeit einräumen, d. h. den Größen \(u',.\ .\ .,u^{(n)}\), deren Funktion seine Lage ist, eine
\clearpage\SourceLeaf{486}\ArithmeticHead{479}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent gewisse Veränderlichkeit von ihrem augenblicklichen Wert 0 aus nach der positiven Seite hin. Um aber gleich die wirksamste Ortsveränderung mit ihm vorzunehmen, d. h. diejenige, mittels derer er sich innerhalb der ihm auferlegten Beschränkungen am schnellsten dem Koordinatenursprung nähert, bilden wir zunächst aus den Formeln \(u',u'',.\ .\ .,u^{(n)}\) einen Ausdruck für den Radiusvektor unseres Punktes oder für die Summe
\[
x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent und erhalten daraus
\[
\begin{array}{@{}l@{\qquad}l@{}}
(2)&\left\{\begin{array}{@{}r@{}l@{}}
x_1={}&k_1+\alpha_1'u'+\alpha_1''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_1^{(n)}u^{(n)},\\
x_2={}&k_2+\alpha_2'u'+\alpha_2''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_2^{(n)}u^{(n)},\\
\multicolumn{2}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .}\\
x_n={}&k_n+\alpha_n'u'+\alpha_n''u''+\mathinner{\cdotp\cdotp\cdotp}+\alpha_n^{(n)}u^{(n)}.
\end{array}\right.
\end{array}
\]
\indent Wir untersuchen jetzt, wie die Summe der Quadrate dieser Ausdrücke:
\[
R^2=x_1^2+x_2^2+\mathinner{\cdotp\cdotp\cdotp}+x_n^2
\]
\noindent am schnellsten zu verkleinern ist, d. h. welche der Größen \(u',.\ .\ .,u^{(n)}\) wir als veränderlich annehmen müssen, um der Variation
\[
\delta(R^2)
\]
\noindent den größten negativen Wert zu erteilen. Fassen wir also in der vollständigen Variation die mit \(\delta u',\delta u'',.\ .\ .\) multiplizierten Glieder jeweils zusammen, so haben wir nur auf deren Faktoren zu sehen:
\[
\delta(R^2)=A\delta u'+B\delta u''+\mathinner{\cdotp\cdotp\cdotp}+L\delta u^{(n)}.
\]
\noindent Hat zum Beispiel der Faktor \(L\) den größten negativen Wert, so wissen wir, dass eine Änderung von \(u^{(n)}\) den Punkt am schnellsten dem Koordinatenursprung nähert. Wir geben also der Größe \(u^{(n)}\) einen von 0 verschiedenen Wert und lassen diesen so lange zunehmen, bis in einer der Gleichungen (1) das Glied \(A_nu^{(n)}\) einen ebenso großen negativen Wert erhält wie das positive Glied \(C\); oder, wenn dies nicht der Fall ist, bis der Faktor \(L\) durch diese Änderung aufhört, negativ zu sein, in welchem letzteren Fall der gesuchte Punkt gefunden ist. Im ersteren Fall setzt man diejenige der Gleichungen (1), die 0 wird, an die Stelle von \(u^{(n)}\), welche letztere nunmehr
\clearpage\SourceLeaf{487}\ArithmeticHead{480}{L}{GEOMETRIE. NACHLASS.}
\noindent als unwirksam zu streichen ist. Mit den übrigen \(m-1\) Ungleichungen setzt man nun das Verfahren in derselben Weise fort, und zwar so lange, bis im Ausdruck \(\delta(R^2)\) sämtliche Koeffizienten positiv.

\indent Mittels der übrig bleibenden Gleichungen kann man dann ebenso viele \(x,.\ .\ .\) aus der Minimalgleichung eliminieren und dann nach den gewöhnlichen Regeln verfahren. Man sucht ein Wertesystem, das \(n\) der Ungleichheiten zu 0, die übrigen \(m-n\) positiv macht — wir nennen diese Werte \(k_1,k_2,.\ .\ .,k_n\) —, und bestimmt dann durch Variation der Größe \(R^2\) diejenige Änderung des Wertesystems, die \(R^2\) am schnellsten vermindert, d. h. die kleinste Änderung des Wertesystems, die eine bestimmte Abnahme der Größe \(R^2\) um \(\lambda\) bewirkt. Als Maß der Änderung des Wertesystems nehmen wir dabei
\[
\sqrt{\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}}.
\]
\noindent Wir haben also in dem Ausdruck
\[
2\{x_1\delta x_1+x_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}\}
\]
\noindent für \(x_1,x_2,.\ .\ .\) die Werte \(k_1,k_2,.\ .\ .\) einzusetzen und ihn dann \(=-[2]\lambda_1\) zu setzen:
\[
\begin{array}{@{}l@{\qquad}l@{}}(3)&k_1\delta x_1+k_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_1.\end{array}
\]
\noindent Ferner soll gelten
\[
\delta x_1^2+\delta x_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}.
\]
\noindent Um die Änderung des Wertesystems \(\delta x_1,\delta x_2,.\ .\ .\) zu finden, die diese Quadratsumme am schnellsten vermindert, oder deren kleinste Änderung, die eine bestimmte Verminderung \(\lambda_2\) bewirkt, haben wir wieder
\[
\delta x_1\delta^2x_1+\delta x_2\delta^2x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_2
\]
\noindent und
\[
\delta^2x_1^2+\delta^2x_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}.
\]
\noindent Ferner haben wir durch Variation der Gleichung (3):
\[
k_1\delta^2x_1+k_2\delta^2x_2+\mathinner{\cdotp\cdotp\cdotp}=0.
\]
\noindent Wenn wir dann in der Gleichung (3) für \(\delta x_1,.\ .\ .\) ihre Werte, in \(\delta u_1,.\ .\ .\)
\clearpage\SourceLeaf{488}\ArithmeticHead{481}{R}{MANNIGFALTIGKEITEN VON \(n\) DIMENSIONEN.}
\noindent ausgedrückt, einsetzen:
\[
-\lambda_1=K_1\delta u_1+K_2\delta u_2+\mathinner{\cdotp\cdotp\cdotp}+K_n\delta u_n,
\]
\noindent so wird der größte positive Koeffizient \(K_n\) entscheiden, welche Größe \(u_n\) durch ihre Änderung am meisten zur Verminderung der ursprünglichen Funktion beiträgt. Wir ändern deshalb diese, d. h. wir setzen \(u_n>0\) statt \(u_n=0\), und behalten also noch \(n-1\) Gleichungen \(u=0\) übrig, mithin auch
\[
\delta u_1\geqq0,\ \delta u_2\geqq0,\ .\ .\ .,\ \delta u_{n-1}\geqq0.
\]
\noindent Bezeichnen wir \(\delta^2x=\delta(\delta x)\) mit \(\xi\), so soll:
\[
\begin{gathered}
\xi_1\delta x_1+\xi_2\delta x_2+\mathinner{\cdotp\cdotp\cdotp}=-\lambda_2;\\
\xi_1^2+\xi_2^2+\mathinner{\cdotp\cdotp\cdotp}=\mathrm{Min[imum]}
\end{gathered}
\]
\noindent [sein].

\begingroup\small
\begin{center}\bfseries BEMERKUNG.\end{center}
\indent Dass \textsc{Gauss} sich mit »Mannigfaltigkeiten von mehr als zwei Dimensionen« beschäftigt hat, zeigt eine Andeutung am Schluss der Selbstanzeige der \textit{Theoria residuorum biquadraticorum, commentatio secunda} vom 23. April 1831, Werke II, S. 178, und bestätigt ein Bericht von \textsc{Sartorius v. Waltershausen} über ein Gespräch mit \textsc{Gauss}, das zwischen 1847 und 1855 stattgefunden hat. »Wir können uns, sagte er, etwa in Wesen hineindenken, die sich nur zweier Dimensionen bewusst sind; Wesen, die höher stehen als wir, würden vielleicht in ähnlicher Weise auf uns herabblicken, und er habe, fuhr er scherzend fort, gewisse Probleme hier beiseitegelegt, die er später in einem höheren Zustand geometrisch behandeln wolle« (\textsc{Gauss} zum Gedächtnis, Leipzig 1856, S. 81). Dass diese Gedanken auf eine frühe Zeit zurückgehen, legt ein Brief \textsc{Wachters} an \textsc{Gauss} vom 12. Dezember 1816 nahe, der eine Unterhaltung widerspiegelt, die im April 1816 zwischen den beiden Männern stattfand. \textsc{Wachter} schreibt\footnote{Siehe P. \textsc{Stäckel}, \textit{F. L. Wachter}, Mathematische Annalen \textbf{54}, 1901, S. 49. Der ganze Brief ist dort auf S. 61—69 veröffentlicht. In Werke VIII, S. 175, sind nur die Stellen abgedruckt, die sich auf die nichteuklidische Geometrie beziehen.}:

\indent »Vor Kurzem suchte ich nach einer allgemeinen Konstruktion des Fundamentalkörpers (dessen, was der Würfel für den Raum mit 3 Dimensionen ist) für einen Raum mit beliebig vielen Dimensionen. Ich fand, dass dies, \textls[120]{sofern eine bestimmte Schlussweise richtig ist}, mit der Zahl der rechten Winkel um einen Punkt in der Ebene zusammenhängt. Der Raum hätte nämlich \(n\) Dimensionen, wenn die Summe der rechten Winkel um einen Punkt herum \(=2^{n-1}\) wäre. Dann wären die Zahl der \textls[120]{Ecken} des Fundamentalkörpers in diesem Raum mit \(n\) Dimens[ionen] durch \(2^n\), die Zahl der Begrenzungen der ersten Art mit der Dimension \((n-1)\) für jede Ecke durch \(n\), die Zahl dieser Grenzkörper mit der Dim[ension] \((n-1)\) für den ganzen Körper durch \(2n\), die Zahl der Begrenzungen\begingroup\makeatletter\def\@makefnmark{\hbox{\normalfont\@thefnmark}}\makeatother\GaussNewcommand{\thefootnote}{[**)]}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In der Handschrift steht \textls[120]{Berührungen}.]}\endgroup\ der zweiten Art mit der Dim[ension] \((n-2)\) durch \(4n\), sein Volumen bei der Seitenlänge \(L\) durch \(L^n\) und seine Diagonale durch \(L\sqrt{n}\) gegeben. —
\par\vfill\noindent X1.\hfill61
\clearpage\SourceLeaf{489}\ArithmeticHead{482}{L}{GEOMETRIE. NACHLASS.}
\noindent Andererseits lässt sich zeigen: \textls[120]{Wenn eine Gerade Zweige haben könnte}, hätte sie unendlich viele davon und \textls[120]{auch der Raum unendlich viele Dimensionen}. Auf \textls[120]{gewisse Weise} könnte man sagen, dass auch in Ihrer, der nichteuklidischen Geometrie, der Raum unendlich viele Dimensionen habe, die aber alle wieder im Unendlichen liegen. Dazu sei \(BAC\) ein rechter Winkel und \(AD\) die Konstante für das rechtwinklige asymptotische Dreieck, dessen anderer Winkel \(=45^0\) ist. Der rechte Winkel \(BAC\) werde durch \(AD\) halbiert. Dann ließe sich dieselbe Konstruktion mit \(DE,EF\) usw. an den Punkten \(D,E,F\) usw. wiederholen, ohne dass die Linie \(AC\) jemals erreicht würde. — Analog räumlich gedacht, ergäbe dies innerhalb des von drei zueinander senkrechten Ebenen begrenzten Raums Raumecken, die zunächst durch 3 Ebenen mit einem Öffnungswinkel von \(45^0\) begrenzt wären und die man sich der Reihe nach als durch ebenso viele Körper der Dimensionen 3, 4, 5 usw. bis \(\infty\) begrenzt vorstellen könnte.«

\indent Auch der Brief von \textsc{Gauss} an \textsc{Grassmann} vom 14. Dezember 1844 (siehe oben S. 436) ist in diesem Zusammenhang zu erwähnen. Darin sagt \textsc{Gauss} nämlich, dass \textsc{Grassmanns} Tendenzen teilweise die Wege berührten, die er selbst nun seit fast einem halben Jahrhundert gehe, und bezeichnet die oben erwähnte Selbstanzeige aus dem Jahr 1831 als ein Zeugnis für diese Bestrebungen. Man vergleiche hierzu auch noch die Andeutungen in art. 5. der \textit{Beiträge zur Theorie der algebraischen Gleichungen} aus dem Jahr 1849, Werke III, S. 79\footnote{Die von \textsc{Gauss} gewünschte Lehre von den »nach der Stetigkeit zusammenhängenden Größenkombinationen« hat \textsc{Riemann} in seinem Habilitationsvortrag vom 10. Juni 1854 begründet, \textsc{Riemanns} Werke, 2. Aufl., S. 272. Bei der Entwicklung des Begriffs mehrfach ausgedehnter Größen verweist \textsc{Riemann} (a. a. O. S. 273 ausdrücklich auf die oben im Text genannten Veröffentlichungen von \textsc{Gauss}.}.

\indent Eine weitere, ergiebigere Quelle ist A. \textsc{Ritter} (1826—1908), der von Michaelis 1850 bis 1853 in Göttingen studierte und 1853 bei \textsc{Gauss} mit einer Abhandlung \textit{Ueber das Princip des kleinsten Zwanges} promoviert wurde. Dass die unter [I.] abgedruckten Ausführungen, die den siebten Abschnitt der Dissertation bilden, auf Anregungen von \textsc{Gauss} zurückgehen, wäre nur eine Vermutung, wenn nicht der in der Bibliothek der Technischen Hochschule zu Aachen aufbewahrte handschriftliche Nachlass \textsc{Ritters} die Ausarbeitung einer Vorlesung über die Methode der kleinsten Quadrate enthielte, die er im Wintersemester 1850/51 bei \textsc{Gauss} gehört hat. Den Schluss der Handschrift bildet nämlich die unter [II.] abgedruckte Notiz, die, wie es scheint, den Inhalt der beiden letzten Vorlesungsstunden wiedergibt.

\indent Ob \textsc{Ritter} die Gedanken von \textsc{Gauss} überall richtig aufgefasst hat, muss dahingestellt bleiben; immerhin macht gerade die Stelle, die sich auf Mannigfaltigkeiten mit \(n\) Dimensionen bezieht, einen vertrauenerweckenden Eindruck. Die Behandlung des Minimierungsproblems ist in verschiedener Hinsicht unvollständig. Hier genügt der Hinweis, dass man nicht immer Punkte finden kann, für die \(n\) der Ausdrücke \(u_1,.\ .\ .,u_m\) verschwinden, während die anderen \(m-n\) gleichzeitig positiv sind. Zum Beispiel verschwinden für \(n=3\) und \(m=8\), wenn es um das Innere eines von acht Dreiecken begrenzten Oktaeders geht, in jeder der sechs Ecken vier der Ausdrücke \(u_1,.\ .\ .,u_8\). Im Übrigen vergleiche man den in der zweiten Abteilung dieses Bandes abgedruckten Aufsatz »\textsc{Gauss} als Geometer«.
\par\noindent\hfill\textsc{Stäckel}.
\ClosingRule
\endgroup

\clearpage\SourceLeaf{490}\NoSourceHead
\pdfbookmark[1]{Nachbildung des Tagebuchs (Notizbuchs)}{de-diary-facsimile-title}
\vspace*{0.26\textheight}
\begin{center}
{\Large\textls[180]{NACHBILDUNG}\\[5pt]\textls[180]{DES TAGEBUCHS}}\par
\medskip
{\large (NOTIZBUCHS)}\par
\medskip
VON\par
\medskip
{\Large\textls[180]{C. F. GAUSS}}\par
\medskip
1796 MART. 30 — 1814 JUL. 9
\end{center}
\vfill
\noindent{\footnotesize C F Gauss Werke Band X1}

\clearpage\SourceLeaf{492}\NoSourceHead
\begingroup\itshape
\begin{center}1796\end{center}
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{Grundlagen, auf denen die Kreisteilung beruht,}\\
\hspace*{2em}\underline{und die geometrische Zerlegbarkeit des Kreises in}\\
\hspace*{2em}\underline{siebzehn Teile} \& so weiter.\hfill Mart 30\quad Brunsv.

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{Dass bei Primzahlen nicht alle}\\
\hspace*{2em}\underline{kleineren Zahlen quadratische Reste}\\
\hspace*{2em}\underline{sein können, ist durch einen Beweis gesichert.}
\begin{flushright}Apr. 8.\quad Ebenda.\end{flushright}

\noindent\underline{Die Formeln für die Kosinuswerte von Winkeln,}\\
\hspace*{2em}\underline{die Stammbruchteile des Vollwinkels sind, werden einen allgemeineren}\\
\hspace*{2em}\underline{Ausdruck \rlap{\raisebox{1.1ex}[2ex][0pt]{\scriptsize nicht}}zulassen, außer bei zwei Perioden}
\begin{flushright}Apr. 12.\quad Ebenda\end{flushright}

\noindent\makebox[1.2em][l]{\tikz[baseline=-.1ex,x=1ex,y=1ex]{\draw[line width=.45pt] (0,0)--(.45,.55)--(.45,1.15); \draw[line width=.45pt] (.45,.55)--(1.05,.2);}}\underline{Erweiterung der Regel für Reste auf Reste}\\
\hspace*{2em}\underline{und Moduln, die nicht prim sind.}
\begin{flushright}Apr. 29\quad Gotting.\end{flushright}

\noindent Zerlegbarkeit jeder beliebigen Zahl in je zwei Primzahlen auf verschiedene Arten
\begin{flushright}Mai. 14\quad Gott\end{flushright}

\noindent\makebox[1.2em][l]{\tikz[baseline=-.1ex,x=1ex,y=1ex]{\draw[line width=.45pt] (0,0)--(.45,.55)--(.45,1.15); \draw[line width=.45pt] (.45,.55)--(1.05,.2);}}Die Koeffizienten von Gleichungen lassen sich durch die Summen\\
\hspace*{2em}der Potenzen ihrer Wurzeln leicht angeben\hfill Mai. 23 Gott.

\medskip
\noindent Umwandlung der Reihe \(1-2+8-64\,{.}\) in\\
\hspace*{2em}einen Kettenbruch
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.center)]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(2\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(8\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.2,-4.4) {\(12\)};
\draw (6.4,-4.9)--(8.0,-4.9);
\node[inner sep=0] at (7.2,-5.5) {\(1+\)};
\node[inner sep=0] at (9,-5.5) {\(32\)};
\draw (8.2,-6)--(9.8,-6);
\node[inner sep=0] at (9,-6.6) {\(1+\)};
\node[inner sep=0] at (11,-6.6) {\(56\)};
\draw (9.9,-7.1)--(12.1,-7.1);
\node[inner sep=0] at (11,-7.7) {\(1+128\)};
\node[anchor=west,inner sep=0] at (14,-3.8) {Mai. 24 G.};
\end{tikzpicture}
\end{center}
\[
1-1+1.3-1.3.7+1.3.7.15=
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.center)]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(1\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(6\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.4,-4.4) {\(12\)};
\draw (6.3,-4.9)--(8.5,-4.9);
\node[inner sep=0] at (7.4,-5.5) {\(1+28\)};
\node[anchor=east,inner sep=0] at (-2,-3.8) {\& andere};
\end{tikzpicture}
\end{center}
\endgroup

\clearpage\SourceLeaf{493}\NoSourceHead
\begingroup\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\GaussNewcommand{\DiaryStet}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);\draw[line width=.6pt,dotted] ([yshift=-.3ex]t.south west)--([yshift=-.3ex]t.south east);}}
\noindent Die einfache Skala bei wechselnd rekurrierenden \rlap{\raisebox{1.6ex}[2ex][0pt]{\scriptsize Reihen}}\DiaryStrike{\SourceUncertain{Brüchen}{Funktionen}}\\
\hspace*{2em}sei eine ähnliche Funktion zweiter Ordnung der zusammensetzenden\\
\hspace*{2em}Skalen\hfill 26 Mai.

\medskip
\noindent Vergleiche der Unendlichkeiten bei Primzahlen \&\\
\hspace*{2em}Faktoren. \DiaryStrike{Zahl.} Forts.~--\hfill --\quad 31 M. G.

\medskip
\noindent Die Skala, wenn die Glieder der Reihe Produkte oder sogar beliebige Funktionen\\
\hspace*{2em}der Glieder beliebig vieler Reihen sind\hfill 3 Iun. G.

\medskip
\noindent Formel für die Summe der Faktoren einer beliebigen\\
\hspace*{2em}zusammengesetzten Zahl \SourceUncertain{F. allgem.}{F. allgem.} \(\dfrac{a^{n+1}-1}{a-1}\)\,\DiaryStrike{\SourceUncertain{eigentlich}{gestrichenes Wort nicht lesbar}}\hfill 5 Iun G.

\medskip
\noindent Summe der Perioden, wenn alle Zahlen \DiaryStet{unter} dem Modul\\
\hspace*{2em}als Elemente genommen werden, Fakt. allg\=em. \(\SourceUncertain{((n+1)a-na)a^{n-1}}{((x+1)a-x)a^{x-1}}\).\hfill 5 Iun. G

\medskip
\noindent Verteilungsgesetze\quad --\,--\quad ---------\quad --\,--\,--\hfill 19 Iun G

\medskip
\noindent Summen der Faktoren \SourceUncertain{im Unendlichen}{ins Unendliche} \(=\frac{\pi\pi}{6}\) Summe d. Zahlen.\hfill 20 Iun. G.

\medskip
\noindent\underline{\SourceUncertain{Ich begann}{Ich begann}, über die Multiplikatoren nachzudenken, die (in den Formen der Teiler}\\
\underline{quadr. Formen) verknüpft sind}\quad --\,--\hfill 22 Iun G

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{Neuer Beweis des goldenen Satzes} a priori,\\
\hspace*{2em}\underline{\SourceUncertain{himmelweit}{himmelweit} verschieden und dabei nicht wenig elegant}\hfill 27 Iun.

\medskip
\noindent\underline{Jede Zerlegung der Zahl \(a\) in \SourceUncertain{drei}{drei} \SourceUncertain{\(\square\)}{\(\Delta\)} ergibt eine Form, die in}\\
\hspace*{2em}\underline{\SourceUncertain{drei}{drei} \(\square\) zerlegbar ist.}\hfill 3 Iul

\medskip

\medskip
\noindent\makebox[1.2em][l]{\(\ast\ast\)}\underline{\(\mathrm{E}\;\Upsilon\mathrm{PHKA}\)}\quad\underline{Zahl}\ \(=\Delta+\Delta+\Delta\).\ --\,--\hfill 10 Iul. Gött

\medskip
\noindent\underline{Eulersche Bestimmung der Formen, in denen zusammen}\\
\underline{gesetzte Zahlen mehr als einmal enthalten sind}

\medskip
\noindent Prinzipien des Zusammensetzens der Skalen wechselnd rekurrierender Reihen\\
\hspace*{\fill}16 Iul. Gött.

\medskip
\noindent Eulersche Methode zum Beweis der Beziehung zwischen \DiaryStrike{\SourceUncertain{Produkten}{Punkten}}\\
\hspace*{2em}den Rechtecken aus den Abschnitten sich schneidender Geraden bei \SourceUncertain{Kegelschn.}{Kegelschnitt.}\\
\hspace*{2em}auf \underline{alle} Kurven angewandt.\hfill 31 Iul. G.
\endgroup

\clearpage\SourceLeaf{494}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{\(a^{2^n\mp1\,(\SourceUncertain{p}{P})}\equiv1\) stets lösen zu \SourceUncertain{können}{können}}.\hfill Aug 3\quad \SourceUncertain{Gött}{Gott}

\medskip
\noindent\underline{Wie man den Grund des goldenen Satzes \SourceUncertain{\DiaryStrike{höher}}{höher, der andere} tie}\\
\llap{\smash{\rule[-2.3\baselineskip]{.6pt}{3.1\baselineskip}\hspace{1.5pt}\rule[-2.3\baselineskip]{.6pt}{3.1\baselineskip}}\hspace{.8em}}\underline{fer erforschen \SourceUncertain{muss}{muss}, habe ich erkannt, und ich rüste mich dazu,}\\
\underline{über \SourceUncertain{\DiaryStrike{zuerst}}{zuerst, die erste} die quadratischen Gleichungen hinauszugehen versu}\\
\underline{chend. Auffindung von Formeln, \SourceUncertain{die}{die} stets durch \SourceUncertain{\DiaryStrike{Pr}}{Pr, durch} Primzahlen:}\\
\underline{\({}^n\!\surd1\) (numerisch) geteilt werden können.}\hfill Aug.\ 13\quad Ebd.

\medskip
\noindent Nebenbei \((a+b\surd-1)^{m+n\surd-1}\) entwickelt\hfill\textemdash.\,14

\medskip
\noindent\underline{Die Hauptsache ist nun schon erkannt. Es bleibt, die Einzel}\hfill\textemdash\ 16. G.\\
\hspace*{6em}\underline{heiten abzusichern}

\medskip
\noindent\underline{\((a^p)\equiv(a)\) mod.\ \(p\). , \(a\) Wurzel einer beliebigen Gleichung,}\\
\hspace*{2em}\underline{auf beliebige Weise irrational.}\hfill \SourceUncertain{18:}{18.}

\medskip
\noindent Wenn \underline{\(P,Q\) Funktio\rlap{\raisebox{-1.5ex}[0pt][0pt]{\scriptsize nen}} alg.\ einer unbestimmten Größe inkomm. sind.}\\
\hspace*{2em}\underline{Es gibt \(tP+uQ=1\) \DiaryStrike{sowohl} in der Algebra, sowohl in der buchsta}\hfill 19 G\\
\makebox[2em][l]{-\,\(\cdot\)}\underline{benmäßigen als auch in der numerischen}.

\medskip
\noindent Die Potenzen der Wurzeln der vorgelegten Gleichung\\
\hspace*{4em}werden summiert durch die Koeffizienten der Gleichung nach einem\\
\hspace*{4em}sehr einfachen Gesetz ausgedrückt. {\footnotesize(mit einigen anderen geometr.\ in den Übungen)}\quad.\hfill 21. G

\noindent Summation der unendlichen Reihe \(1+\frac{x^n}{1\ldots n}+\frac{x^{2n}}{1\ldots 2n}\) \&c\,\SourceUncertain{/}{)}\hfill selb. Tag

\medskip
\noindent\makebox[1.2em][l]{\(\substack{\ast\\\ast}\)}\underline{Von einigen Kleinigkeiten abgesehen, habe ich glücklich das Ziel}\\
\hspace*{1.2em}\underline{erreicht, nämlich: wenn \(p^{n}\equiv1\) (mod \(\pi\)), so ist \(x^\pi-1\) zusammengesetzt}\\
\hspace*{1.2em}\underline{aus Faktoren, die den Grad \(n\) nicht übersteigen, \SourceUncertain{\DiaryStrike{sogar}}{sogar, und somit} \& folglich}\\
\hspace*{1.2em}\underline{ist die Bedingungsgleichung lösbar.}\hfill Sept.\ 2 G:\\
\hspace*{1.2em}woraus ich zwei Bew. des gold. Satz. abgeleitet habe.

\medskip
\noindent Die Anzahl der ungleichen Brüche, deren Nenner eine gewisse Grenze\\
\hspace*{4em}nicht \SourceUncertain{übersteigt}{übersteigen}, verhält sich zur Anzahl aller Brüche, deren Zähl. oder\\
\hspace*{4em}Nenn. unterhalb derselben Grenze verschieden sind, im Unendlichen wie \(6:\pi\pi\)\hfill Sept.\ 6.

\medskip
\endgroup

\clearpage\SourceLeaf{495}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent Ein einfaches Verfahren, um die Gleichung in \(y\) aus\hfill Sept. 14\\
\hspace*{2em}der Gleichung in \(x\) zu finden, wenn man \(x^n+ax^{n-1}+bx^{n-2}\ldotp\,\ldotp\,\ldotp=y\) setzt

\medskip
\noindent Brüche, deren Nenner irrationale Größen enthält\\
\hspace*{2em}(auf welche Weise auch immer?), in andere umwandeln,\\
\hspace*{2em}die von diesem Nachteil befreit sind.\hfill Sept. 16

\medskip
\noindent\underline{Die Koeffizienten der zur Elimination dienenden Hilfsgleichung}\\
\hspace*{2em}\underline{aus den Wurzeln der gegebenen Gleichung bestimmt}\hfill am selben Tag

\medskip
\noindent Ein neues Verfahren, mit dem man die allgemeine Auflösung von Gleichungen\\
\hspace*{2em}wird erforschen und vielleicht finden können\hfill Sept. 17.\\
\hspace*{2em}Nämlich Umwandlung der Gleichung in eine andere mit den Wurzeln
\[
\alpha\varrho'+\beta\varrho''+\gamma\varrho'''+\ldotp\,\ldotp\,\ldotp
\quad\text{wobei}\quad{}^n\!\surd1=\alpha,\beta\ \text{pp.}\quad\&\quad n\ \text{die Zahl}
\]
\hspace*{2em}ist, die den Grad der Gleichung bezeichnet

\medskip
\noindent\underline{Mir kam der Gedanke, die Wurzeln der Gleichung \(x^n-1\) aus Gleichungen, die mit ihr}\\
\hspace*{2em}\underline{gemeinsame Wurzeln haben, zu gewinnen, sodass man folglich meist nur}\\
\hspace*{2em}\underline{Gleichungen, die rationale Koeffizienten hab\DiaryStrike{ibus}en,}\\
\hspace*{2em}\underline{auflösen muss}\hfill Sept. 29 Bruns.

\medskip
\endgroup

\clearpage\SourceLeaf{496}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\underline{Die Wurzeln der Gleichung \(x^p-1=0\), mit ganzen Zahlen}\\
\hspace*{2em}\underline{multipliziert und addiert,}\\
\hspace*{2em}\underline{können nicht null ergeben.}\hfill\(\odot\)\quad Oct. 9. Brunsv.

\medskip
\noindent\underline{Es hat sich einiges über Multiplikatoren}\\
\hspace*{2em}\underline{von Gleichungen zur Beseitigung bestimmter Glieder ergeben, was}\\
\hspace*{2em}\underline{Hervorragendes verspricht}\hfill\(\odot\)\quad Oct 16. Bruns.

\medskip
\noindent\underline{Das Gesetz ist entdeckt: Sobald es auch bewiesen ist,}\\
\hspace*{2em}\underline{werden wir das System zur Vollendung gebracht haben}\hfill Oct 18 Brunsv.

\medskip
\noindent\makebox[1.2em][l]{\(\ast\)}\underline{Wir haben gesiegt GEGAN}\hfill Oct. 21. Bruns.

\medskip
\noindent Elegante Interpolationsformel\hfill Nov. 25 G.

\medskip
\noindent Ich habe begonnen, den Ausdruck \(1-\dfrac1{2^\omega}+\dfrac1{3^\omega}\mathpunct{\raisebox{-1.2ex}{.}}\,\cdotp\,\cdotp\,\cdotp\) in eine Reihe\\
\hspace*{2em}umzuwandeln, die nach den Potenzen von\\
\hspace*{2em}\(\omega\) selbst fortschreitet.\hfill Nov. 26. G

\medskip
\noindent Trigonometrische Formeln durch Reihen ausgedrückt
\begin{flushright}im Laufe des Dec.\end{flushright}

\noindent Allgemeinste Differentiationen\hfill Dec. 23.

\medskip
\noindent Ich habe die Quadratur einer parabolischen Kurve in Angriff genommen.\\
\hspace*{2em}Von ihr sind beliebig viele Punkte gegeben\hfill Dec. 26.

\medskip
\noindent Einen echten Beweis für den Lehrsatz von La Grange\\
\hspace*{2em}habe ich entdeckt\hfill Dec. 27
\endgroup

\clearpage\SourceLeaf{497}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent Die \shortstack[b]{lemniskatische\\\DiaryStrike{elastische}} Kurve, die von
\(\displaystyle\int\frac{dx}{\surd(1-x^4}\Big)\) abhängt,\\
\hspace*{2em}habe ich zu untersuchen begonnen\hfill Jan. 8

\medskip
\noindent Die Begründung des Kriteriums von Euler habe ich selbstständig entdeckt\hfill Jan. 10.

\medskip
\noindent Wie sich das vollständige Integral \(\displaystyle\int\frac{dx}{{}^n\!\surd(1-x^n)}\) auf die Quadratur des Kreises zurückführen lässt,\\
\hspace*{2em}habe ich herausgefunden.\hfill Jan. 12.

\medskip
\noindent\underline{Eine ausgezeichnete Ergänzung zur Konstruktion von Vielecken}\\
\hspace*{2em}\underline{habe ich gefunden. Sind nämlich \(a,b,c,d\) die Primfaktoren}\\
\hspace*{2em}\underline{der um eins verminderten Primzahl \raisebox{1ex}{\(p\)}, dann ist für Vielecke mit \(p\) Seiten}\\
\hspace*{2em}\underline{nichts weiter nötig, als dass \(\underline{\underline{1^0}}\) ein beliebiger Bogen in \(a,b,c\)}\\
\hspace*{2em}\underline{\(d\).. Teile geteilt wird, \(2^0\) dass Vielecke mit \(a,b,c,d\).. Seiten}\\
\hspace*{2em}\underline{konstruiert werden.}\hfill Gotting. Januar. 19

\medskip
\noindent\underline{Die Form \(aa+bb+cc\), was die Teiler}\\
\hspace*{2em}\underline{\(-bc-ac-ab\)}\\
\hspace*{2em}\underline{betrifft, stimmt mit dieser Form \(aa+3bb\) überein}\hfill Febr. 6

\medskip
\noindent Erweiterung des vorletzten Satzes auf p. 1., nämlich
\[
1-a+a^3-a^6+a^{10}\ldotp\,\ldotp\,\ldotp\,\ldotp\ =\qquad\text{Febr. 16}
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[anchor=north west,align=left,inner sep=0] at (-6,-1) {So lassen sich leicht\\alle Reihen, deren\\Exponenten eine Reihe\\zweiter Ordnung bilden,\\umwandeln};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (2,-1.1) {\(a\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1+\)};
\node[inner sep=0] at (4.6,-2.2) {\(a^2-a\)};
\draw (3.2,-2.7)--(6,-2.7);
\node[inner sep=0] at (4.1,-3.3) {\(1+\)};
\node[inner sep=0] at (6.4,-3.3) {\(a^3\)};
\draw (5.4,-3.8)--(8,-3.8);
\node[inner sep=0] at (6.4,-4.4) {\(1+\)};
\node[inner sep=0] at (9.2,-4.4) {\(a^4-a^2\)};
\draw (7.7,-4.9)--(10.7,-4.9);
\node[inner sep=0] at (8.6,-5.5) {\(1+\)};
\node[inner sep=0] at (11,-5.5) {\(a^5\)};
\draw (9.7,-6)--(13.1,-6);
\node[inner sep=0] at (11.4,-6.6) {\(1+\text{\&c.}\)};
\end{tikzpicture}
\end{center}
\endgroup

\clearpage\SourceLeaf{498}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.55pt] ([yshift=.15ex]t.west)--([yshift=.15ex]t.east);}}
\noindent Die Integralformeln der Form
\[
\int e^{-t^a}dt\qquad\text{und}\qquad\int\frac{du}{{}^{\beta}\!\surd1+u^\gamma)}
\]
\noindent habe ich miteinander verglichen.\hfill Mrt 2.

\medskip
\noindent Warum man \DiaryStrike{mehrere} zu einer Gleichung\\
\hspace*{2em}vom Grad \(nn^{\underline{\underline{ti}}}\) gelangt, wenn man die lemniskatische Kurve\\
\hspace*{2em}in \(n\) Teile teilt\quad.\kern.4em.\kern.4em\raisebox{.25ex}{\rule{.45em}{.3pt}}\kern.4em\raisebox{.25ex}{\rule{.7em}{.3pt}}\hfill Mart. 19

\medskip
\noindent Von den Potenzen des Integrals \(\displaystyle\int\frac{dx}{\surd(1-x^4)}\)\raisebox{1.2ex}{\((0-1)\)} abhängig ist
\[
\Sigma\left(\frac{mm+6mn+nn}{(mm+nn)^4}\right)^k
\]

\medskip
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.25pt] (0,-.65)--(.27,1.05);
\draw[line width=.25pt] (.18,-.65)--(.45,1.05);
\draw[line width=.25pt] (.37,-.65)--(.64,.95);
\draw[line width=.7pt] (-.17,.6)--(.8,.53);
\draw[line width=.7pt] (-.17,.32)--(.8,.25);
\draw[line width=.7pt] (-.17,-.12)--(.8,-.13);
}\quad Die Lemniskate lässt sich geometrisch in fünf\\
\hspace*{2em}Teile zerlegen\hfill Mrt. 21.
\endgroup

\clearpage\SourceLeaf{499}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\underline{Elegantere Beweise für den Zusammenhang}\\
\hspace*{2em}\underline{der Teiler der Form \(\square-a,\ +1.\) mit \(-1,\pm2\)}\\
\hspace*{2em}\underline{habe ich gefunden}\hfill Jun 17 Gotting

\medskip
\noindent\underline{Die zweite Herleitung der Theorie der Polygone}\\
\hspace*{2em}\underline{habe ich ausgearbeitet}\hfill Jul. 17 Gotting

\medskip
\noindent\underline{Durch jede der beiden Methoden kann gezeigt werden,}\\
\hspace*{2em}\underline{dass nur \underline{reine} Gleichungen gelöst werden müs}\\
\hspace*{2em}\underline{sen.}

\medskip
\noindent\underline{Was wir am Oct. 1. durch Ind. gefunden haben, haben wir durch einen Beweis}\\
\hspace*{2em}\underline{gesichert}\hfill Jul. 20.
\endgroup

\clearpage\SourceLeaf{500}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (.10,-.25)--(.32,.85);
\draw[line width=.3pt] (.03,-.65)--(.09,-.45);
\draw[line width=.3pt] (.25,-.7)--(.53,.75);
\draw[line width=.8pt] (-.02,.42) .. controls (.2,.14) .. (.62,.17);
\draw[line width=.8pt] (-.10,-.19) .. controls (.2,-.42) .. (.62,-.39);
}\quad\underline{Dass mehrere Perioden der Wurzeln der Gl. \(x^n=1\) dieselbe Summe}\\
\hspace*{2em}\underline{nicht haben können, wird bewiesen}\hfill Jul. 27. Gott
\endgroup

\clearpage\SourceLeaf{501}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStrike}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.6pt] ([yshift=.1ex]t.west)--([yshift=.1ex]t.east);}}
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.1,-1)--(.45,1.1);
\draw[line width=.3pt] (.12,-1)--(.64,1.12);
\draw[line width=.3pt] (.35,-.95)--(.84,1.05);
\draw[line width=.7pt] (.02,.85)--(.99,.55);
\draw[line width=.7pt] (-.01,.52)--(.96,.24);
\draw[line width=.7pt] (-.06,.2)--(.93,-.08);
}\quad Die Möglichkeit des Plans habe ich bewiesen.\hfill Jul. 28
\par\noindent\hfill Gotting.

\medskip
\noindent\underline{Was am Jul. 27. eingetr. wurde, enthält einen Fehler: aber umso glücklicher}\\
\underline{haben wir die Sache nun erschöpft, da wir beweisen können, dass keine}\\
\underline{Periode eine \DiaryStrike{gebr.} rationale Zahl sein kann.}\hfill Aug 1

\medskip
\noindent\underline{Wie. man bei Verdopplung der Anzahl der Perioden}\\
\hspace*{2em}\underline{die Vorzeichen einrichten muss}

\medskip
\noindent\underline{Die Anzahl der Primfunktionen habe ich durch eine höchst}\\
\hspace*{2em}\underline{einfache Analyse ermittelt.}\hfill Aug 26

\medskip
\noindent\underline{Bewiesen, und der Weg zu vielem Größeren durch Einführ. \={d}.}\\
\hspace*{2em}\underline{mehrfachen Moduln gebahnt}\hfill Aug. 31.

\medskip
\noindent Aug. 1. \underline{wird allgemeiner auf beliebige Moduln angepasst}
\par\noindent\hfill Sept. 4.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.15,-.9)--(.55,1);
\draw[line width=.3pt] (.13,-1)--(.93,1.12);
\draw[line width=.3pt] (.03,.43)--(.5,-.85);
\draw[line width=.3pt] (.35,.6)--(.8,-.89);
\draw[line width=.7pt] (-.02,.35)--(.91,.3);
\draw[line width=.7pt] (-.12,-.35)--(.96,-.34);
}\quad\underline{Ich habe die Prinzipien entdeckt, nach denen die Auflösung von Kongruenzen nach}\\
\hspace*{2em}\underline{mehrfachen Moduln auf Kongruenzen nach einem}\\
\hspace*{2em}\underline{linearen Modul zurückgeführt wird}\hfill Sept. 9

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (-.05,-.85)--(.25,.95);
\draw[line width=.4pt] (.24,-1)--(.55,1.1);
\draw[line width=.25pt] (.48,-1.4)--(.72,.85);
\draw[line width=.5pt] (-.02,.6)--(1,.48);
\draw[line width=.8pt] (.22,.12)--(.87,.08);
\draw[line width=.8pt] (.06,-.22)--(1.02,-.37);
}\quad\underline{Dass die Gleichungen imaginäre Wurzeln haben,}\\
\hspace*{2em}\underline{mit einer echten Methode bewiesen.}\hfill Bruns. Oct.
\par\noindent\hspace*{3em}Veröff. in einer eigenen Diss. im Monat Aug. 1799:
\endgroup

\clearpage\SourceLeaf{502}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent Neuer Bew. des pythagoreischen Satzes\hfill Bruns. Oct. 16

\medskip
\noindent Setzt man
\[
l(1+x)=\varphi'x;\qquad l(1+\varphi'x)=\varphi''x;\qquad l(1+\varphi''x)=\varphi'''x
\]
\noindent\&c., so ist \(\displaystyle\varphi^i x={}^3\!\surd\frac1{\frac32 i}\quad+\)\hfill Brunsv. Apr.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (-.08,-.8)--(.27,.88);
\draw[line width=.3pt] (.13,-.85)--(.48,.94);
\draw[line width=.25pt] (.34,-.85)--(.8,1.15);
\draw[line width=.3pt] (.55,-.86)--(1.04,1.15);
\draw[line width=.25pt] (.8,-.75)--(1.3,1.18);
\draw[line width=.6pt] (-.02,.85)--(1.19,.82);
\draw[line width=.7pt] (.05,.53)--(1.3,.52);
\draw[line width=.8pt] (.03,.19)--(1.2,.18);
\draw[line width=.7pt] (-.04,-.13)--(1.26,-.07);
\draw[line width=.8pt] (-.24,-.46)--(1.35,-.44);
}\quad\underline{Dass es in jeder beliebigen Ordnung Klassen gibt; und daraus}\\
\hspace*{2em}\underline{die Zerlegbarkeit der Zahlen in drei Quadrate}\\
\hspace*{2em}\underline{auf eine solide Theorie zurückgeführt}\hfill Brunsv. Apr.

\medskip
\noindent Einen echten Beweis der Zusammensetzung der Kräfte\\
\hspace*{2em}haben wir gefunden\hfill Gotting. Mai.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.25pt] (.1,-.55)--(.28,.85);
\draw[line width=.25pt] (.4,-.65)--(.62,.82);
\draw[line width=.6pt] (.06,.18)--(.92,-.01);
\draw[line width=.6pt] (-.08,-.26)--(.9,-.48);
}\quad Die Wahrscheinlichkeitsrechnung gegen La Place verteidigt
\par\noindent\hfill Gott. Jun 17.
\endgroup

\clearpage\SourceLeaf{503}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent Die Aufgabe der Elimination so gelöst, dass nichts\\
\hspace*{2em}mehr zu wünschen übrig bleiben kann.\hfill Gott. Jun.

\medskip
\noindent Verschiedenes recht Elegantes über die Anziehun\raisebox{-.45ex}{g}\\
\hspace*{2em}der Kugel

\medskip
\[
\begin{aligned}
&1+\frac19\frac{1\,.\,3}{4\,.\,4}+\frac1{81}\frac{1\,.\,3\,.\,5\,.\,7}{4\,.\,4\,.\,8\,.\,8}
+\frac1{729}\frac{1\,.\,3\,.\,5\,.\,7\,.\,9\,.\,11}{4\,.\,4\,.\,8\,.\,8\,.\,12\,.\,12}\ .\,.\,.\,.\ =\\
&\qquad1{,}02220\ .\,.\,.\ =\frac{1{,}3110\ .\,.}{3{,}1415\ .\,.}\surd6
\end{aligned}
\]
\par\noindent\hfill Jul

\medskip
\[
\begin{aligned}
\mathit{Arc.\,sin.\,lem.}\,\mathit{sin}\,\varphi
&=\frac\varpi\pi\varphi\\
&\quad+\left(\frac\varpi\pi-\frac2\varpi\right)\mathit{sin}\,2\varphi\\
&\quad+\biggl(\frac{11}2\frac\varpi\pi-\frac{12}\varpi\quad\mathit{sin}\,4\varphi
\end{aligned}
\]

\medskip
\[
\begin{aligned}
\mathit{sin}^{5}&=0{,}4775031\ .\,.\quad\mathit{sin}\ -\\
&\quad+0{,}03
\end{aligned}
\]
\endgroup

\clearpage\SourceLeaf{504}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent\tikz[baseline=-.4ex,x=1em,y=1em]{
\draw[line width=.45pt] (0,-.9)..controls(-.2,-.65)and(.05,.3)..(.45,1.5);
\draw[line width=.45pt] (.23,-.65)--(.76,1.65);
\draw[line width=.55pt] (-.1,.65)--(.8,-.18);
\draw[line width=.55pt] (-.1,.28)--(.7,-.48);
}\quad Über die Lemniskate haben wir höchst Elegantes, alle Erwartungen\\
\hspace*{2em}Übertreffendes gewonnen, und zwar\\
\hspace*{2em}durch Methoden, die uns ein völlig\\
\hspace*{2em}neues Feld eröffnen.\hfill Gott. Jul.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.45pt] (.2,-.4)--(.33,.53);
\draw[line width=.5pt] (0,.22)--(.53,-.14);
\draw[line width=.5pt] (0,-.13)--(.46,.24);
}\quad Lösung der ballistischen Aufgabe\hfill Gott Jul

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.1,-.35)--(.36,.45);\draw[line width=.3pt] (.28,-.38)--(.56,.48);
\draw[line width=.4pt] (0,.2)--(.6,.04);\draw[line width=.4pt] (0,-.03)--(.59,-.16);
}\quad Die Theorie der Kometen habe ich vollkommener gemacht\hfill Gott \shortstack{J\\ul}

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.6pt] (-.05,-.5)--(.39,.75);\draw[line width=.6pt] (.22,-.42)--(.7,.65);
\draw[line width=.8pt] (-.1,.29)--(.85,.02);\draw[line width=.8pt] (-.1,-.02)--(.83,-.18);
}\quad Wir haben begonnen, die höheren Formen zu betrachten
\par\noindent\hfill Br. Febr. 14
\par\noindent\hfill\raisebox{.2ex}{\scriptsize 1799}

\medskip
\noindent Neue \underline{exakte} Formeln für die Parallaxe\\
\hspace*{2em}haben wir gefunden\quad
\tikz[baseline=.1ex,x=1em,y=1em]{\draw[line width=.5pt] (0,0)..controls(3,.25)and(6,-.45)..(8,.3);}
\quad Br. Apr. 8

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.05,-.5)--(.42,.58);\draw[line width=.3pt] (.2,-.48)--(.68,.62);
\draw[line width=.4pt] (-.06,.16)--(.65,.23);\draw[line width=.4pt] (-.1,-.06)--(.67,-.02);
}\quad Dass das arithmetisch-geometrische Mittel\\
\hspace*{2em}zwischen \(1\) und \(\surd2\) \(=\frac\pi\varpi\) ist, haben wir bis\\
zur elften Stelle bestätigt; wenn dies\\
bewiesen ist, wird sich ein völlig neues Feld in der Analysis\\
gewiss eröffnen\hfill Br. Mai 30.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.4pt] (.07,-.35)--(.34,.5);\draw[line width=.4pt] (.24,-.37)--(.53,.52);
\draw[line width=.6pt] (-.02,.23)--(.62,.08);\draw[line width=.6pt] (-.03,-.01)--(.6,-.13);
}\quad In den Grundlagen der Geometrie haben wir hervorragende Fortschritte\\
\hspace*{2em}gemacht\hfill Br. Sept.

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.12,-.3)--(.24,.4);\draw[line width=.3pt] (.29,-.32)--(.41,.4);
\draw[line width=.4pt] (.02,.16)--(.58,.12);\draw[line width=.4pt] (.02,-.03)--(.6,-.05);
}\quad Über die arithmetisch-geometrischen Mittel\\
\hspace*{2em}haben wir viel Neues entdeckt.\hfill Br. Novemb.
\endgroup

\clearpage\SourceLeaf{505}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryCancelFive}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.5pt] ([xshift=-.05em,yshift=.65ex]t.south west)--([xshift=.08em,yshift=-.4ex]t.north east);\draw[line width=.5pt] ([xshift=.1em,yshift=-.4ex]t.north west)--([xshift=-.05em,yshift=.1ex]t.south east);}}
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.1,-.4)--(.31,.48);\draw[line width=.3pt] (.3,-.42)--(.51,.46);
\draw[line width=.4pt] (0,.25)--(.65,.17);\draw[line width=.4pt] (0,.03)--(.61,-.02);
}\quad\DiaryCancelFive{Qu} Dass das arithmetisch-geometrische Mittel als\\
\hspace*{2em}Quotient zweier transzendenter Funktionen\\
\hspace*{2em}darstellbar\DiaryCancelFive{m} ist, hatten wir schon vor Langem herausgefunden:\\
\hspace*{2em}Jetzt haben wir entdeckt, dass sich eine dieser Funktionen. auf\\
\hspace*{2em}Integralgrößen zurückführen lässt.\hfill Helmst.
\par\noindent\hfill Dec. 14

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.3pt] (-.05,-.6)--(.2,.65);\draw[line width=.3pt] (.17,-.5)--(.43,.68);\draw[line width=.3pt] (.35,-.45)--(.63,.61);
\draw[line width=.6pt] (-.1,.39)--(.82,.31);\draw[line width=.6pt] (-.11,.15)--(.78,.09);\draw[line width=.6pt] (-.1,-.07)--(.77,-.12);
}\quad Das arithmetisch-geometrische Mittel selbst ist eine\\
\hspace*{2em}Integralgröße\quad\tikz[baseline=(t.base)]{
\node[inner sep=0pt] (t) {\strut Bew};
\draw[line width=.4pt] ([xshift=-3em,yshift=-.1ex]t.west)..controls([xshift=-1em,yshift=.1ex]t.west)..([yshift=-.1ex]t.west)--([xshift=2em,yshift=-.1ex]t.east);
}\hfill Dec. 23

\medskip
\noindent\tikz[baseline=-.2ex,x=1em,y=1em]{
\draw[line width=.3pt] (.18,-.5)--(.2,.55);\draw[line width=.3pt] (.36,-.53)--(.42,.6);
\draw[line width=.45pt] (.04,.3)--(.67,.04);\draw[line width=.45pt] (.03,.08)--(.59,-.18);
}\quad In der Theorie der ternären Formen. gelang es, die reduzierten Formen\\
\hspace*{2em}anzugeben\hfill 1800. Febr. 13

\medskip
\noindent Die Reihe \(a\cos A+a'\cos(A+\varphi)+a''\cos(A+2\varphi)+\text{etc.}\)\\
konvergiert gegen einen Grenzwert, wenn \(a,a',a''\) usw. eine Folge bilden,\\
die ohne Vorzeichenwechsel monoton gegen \(0\) konvergiert.\\
Bewiesen\hfill Brunov. Apr. 27.

\medskip
\noindent\tikz[baseline=-.3ex,x=1em,y=1em]{
\draw[line width=.55pt] (.1,.7)--(-.2,-.5);\draw[line width=.55pt] (.37,.65)--(.07,-.53);\draw[line width=.55pt] (.63,.63)--(.34,-.53);\draw[line width=.55pt] (.89,.64)--(.6,-.83);\draw[line width=.55pt] (1.12,.88)--(.85,-1.03);\draw[line width=.55pt] (1.4,.92)--(1.03,-1.18);
\draw[line width=.6pt] (-.04,.74)--(1.35,.53);\draw[line width=.6pt] (-.2,.41)--(1.52,.49);\draw[line width=.6pt] (-.25,.19)--(1.33,.23);\draw[line width=.6pt] (-.3,-.05)--(1.25,-.03);\draw[line width=.6pt] (-.31,-.27)--(1.17,-.29);\draw[line width=.6pt] (-.35,-.5)--(1.25,-.58);
}\quad Die Theorie der transzendenten Größen
\[
\int\frac{dx}{\surd(1-\alpha xx)(1-\beta xx)}
\]
\noindent haben wir bis zur größtmöglichen Allgemeinheit geführt
\par\noindent\hfill Brunov. Mai. 6

\medskip
\noindent\tikz[baseline=-.4ex,x=.65em,y=.65em]{
\draw[line width=.35pt] (.05,1.05)..controls(-.14,.6)and(.08,-.55)..(.07,-1.56);
\draw[line width=.35pt] (.3,1.82)..controls(.35,.5)and(.24,-.25)..(.3,-1.56);
\draw[line width=.35pt] (.67,2.48)--(.63,1.04)--(.7,-1.56);
\draw[line width=.5pt] (1.02,2.42)--(1.02,1.05)..controls(.86,.2)and(1.15,-.3)..(1.02,-1.82);
\draw[line width=.35pt] (1.51,2.43)--(1.49,1.02)..controls(1.4,.4)and(1.64,-.3)..(1.48,-1.56);
\draw[line width=.35pt] (1.9,2.05)--(1.95,1.08)--(1.88,-1.56);
\draw[line width=.4pt] (2.22,1.93)--(2.28,1.03)..controls(2.2,.3)and(2.37,-.6)..(2.18,-1.8);
\draw[line width=.35pt] (2.53,1.02)..controls(2.43,.4)and(2.55,-.25)..(2.53,-1.56);
\draw[line width=.35pt] (.2,1.78)--(2.62,1.57);\draw[line width=.4pt] (.1,1.09)..controls(.9,1.18)and(1.8,.92)..(2.51,1.06);
\draw[line width=.45pt] (-.14,.43)..controls(.9,.5)and(1.4,.66)..(2.7,.32);\draw[line width=.4pt] (-.01,.15)--(2.67,.02);
\draw[line width=.45pt] (-.15,-.37)..controls(.6,-.23)and(2,-.4)..(3.47,-.39);
\draw[line width=.4pt] (-.12,-.78)..controls(1,-.56)and(1.8,-.75)..(2.61,-.6)..controls(3,-.49)and(3.46,-.7)..(3.58,-.45);
\draw[line width=.4pt] (.17,-1.03)--(2.63,-.96);\draw[line width=.6pt] (.07,-1.56)--(2.56,-1.56)--(2.93,-1.45);
\draw[line width=.35pt] (.05,1.05)..controls(-.35,1.1)and(-.32,.43)..(.25,.43);
\draw[line width=.35pt] (2.2,1.03)..controls(2.7,1.38)and(2.76,.65)..(2.2,.72);
\draw[line width=.35pt] (1.02,1.05)..controls(1.36,.9)and(.92,.22)..(1.17,.16)..controls(1.7,.19)and(1.45,.65)..(1.03,.49);
\draw[line width=.35pt] (.07,-1.05)..controls(.07,-1.5)and(.18,-1.87)..(.47,-1.68)..controls(.83,-1.38)and(.35,-1.26)..(.3,-1.07);
\draw[line width=.35pt] (2.18,-1.3)..controls(2.35,-1.86)and(2.54,-1.58)..(2.51,-1.17)..controls(2.47,-.95)and(2.2,-1.17)..(2.18,-1.3);
}\quad Es gelang, eine gewaltige Erweiterung dieser Theorie \underline{\underline{Brunov. Mai.}} 22\\
\hspace*{2em}zu finden, durch die zugleich alles Vorhergehende\\
wie auch die Theorie der arithmetisch-geometrischen Mittel aufs Schöns-\\
te miteinander verknüpft und ins Unendliche erweitert werden.
\endgroup

\clearpage\SourceLeaf{506}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryCancelSix}[1]{\tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut #1};\draw[line width=.7pt] ([xshift=-.06em,yshift=.05ex]t.west)..controls([yshift=.25ex]t.center)..([xshift=.08em,yshift=-.08ex]t.east);}}
\noindent\tikz[baseline=-.25ex,x=.85em,y=.85em]{
\draw[line width=.5pt] (.15,-.65)--(.62,1.05);\draw[line width=.4pt] (.34,-.68)--(.86,1.04);\draw[line width=.4pt] (.55,-.7)--(1.03,1.03);\draw[line width=.35pt] (.78,-.65)--(1.25,1.02);\draw[line width=.4pt] (.98,-.65)--(1.36,.82);
\draw[line width=.6pt] (.19,.7)--(1.48,.56);\draw[line width=.5pt] (.13,.42)--(1.34,.33);\draw[line width=.45pt] (.13,.18)--(1.23,.04);\draw[line width=.5pt] (.09,.04)--(1.35,-.14);\draw[line width=.45pt] (.12,-.18)--(1.34,-.28);
\draw[line width=.4pt] (1.62,-.25)--(2.08,1.01);\draw[line width=.35pt] (1.66,-.64)--(2.25,1.2);\draw[line width=.35pt] (1.94,-.69)--(2.4,1.08);\draw[line width=.35pt] (2.05,-.59)--(2.54,1.16);\draw[line width=.4pt] (2.2,-.34)--(2.65,1.2);\draw[line width=.35pt] (2.28,-.23)--(2.74,1.07);
\draw[line width=.45pt] (1.8,.84)--(2.96,.46);\draw[line width=.45pt] (1.82,.5)--(2.94,.25);\draw[line width=.5pt] (1.54,.41)--(2.88,.09);\draw[line width=.6pt] (1.73,.16)--(2.89,-.09);\draw[line width=.45pt] (1.83,.07)--(2.56,-.26);
}\quad Zähler und Nenner des lemnis-\\
katischen Sinus (im allgemeinsten Sinne verstanden) auf Integral-\\
größen zurückzuführen gelang uns; zugleich wurden für alle lemniskatischen Funktionen,\\
die sich denken lassen, Entwicklungen\\
in unendliche Reihen aus den ihnen eigenen Prinzipien gewonnen,\\
gewiss eine äußerst schöne Entdeckung, die keiner der vorangegangenen nachsteht

\medskip
Außerdem haben wir an denselben Tagen die Prinzipien entdeckt, nach\\
denen arithmetisch-geometrische Reihen interpoliert werden müssen, so\\
dass sich \DiaryCancelSix{alle} Glieder einer gegebenen Folge, die zu einem \DiaryCancelSix{Glied} belie-\\
bigen rationalen Index gehören, durch algebraische Gleichungen\\
nun angeben lassen.\hfill Mai. ult. Jun 2. 3.

\medskip
\noindent\tikz[baseline=-.3ex,x=.8em,y=.8em]{
\draw[line width=.35pt] (.02,-.65)--(.61,.65);\draw[line width=.35pt] (.12,-.65)--(.76,.69);\draw[line width=.35pt] (.32,-.6)--(.98,.67);
\draw[line width=.5pt] (.31,.65)--(1.01,-.02);\draw[line width=.45pt] (.19,.35)--(.86,-.3);\draw[line width=.45pt] (.07,.05)--(.72,-.51);
\draw[line width=.35pt] (1.22,-.55)--(1.78,.6);\draw[line width=.35pt] (1.37,-.62)--(1.94,.67);\draw[line width=.35pt] (1.57,-.58)--(2.16,.65);
\draw[line width=.5pt] (1.49,.67)--(2.06,.02);\draw[line width=.45pt] (1.38,.41)--(1.97,-.27);\draw[line width=.45pt] (1.29,.09)--(1.84,-.52);
}\quad Zwischen zwei gegebenen Zahlen \tikz[baseline=(lo.base)]{
\node[inner sep=0pt,outer sep=0pt] (lo) {\strut zwei};
\node[inner sep=0pt,outer sep=0pt,anchor=south] (hi) at ([xshift=-.4em,yshift=.4ex]lo.north) {\strut wie};
\draw[line width=.5pt] ([xshift=-.03em,yshift=.05ex]lo.west)--([xshift=.12em,yshift=-.05ex]lo.east);
\draw[line width=.3pt] ([yshift=-.22ex]lo.south west)--([yshift=-.1ex]lo.south east);
\draw[line width=.5pt] ([xshift=-.04em,yshift=.1ex]hi.west)..controls([yshift=.3ex]hi.center)..([xshift=.22em,yshift=.06ex]hi.east);
} gibt es stets\\
unendlich viele Mittelglieder, sowohl arithmetisch-geometrische als auch\\
harmonisch-geometrische, deren wechselseitigen Zusammenhang wir das Glück hatten, vollständig\\
zu erfassen.\hfill Junio 3. Brunov.

\medskip
\noindent\tikz[baseline=-.3ex,x=.7em,y=.7em]{
\draw[line width=.3pt] (.02,-.4)--(.7,.7);\draw[line width=.3pt] (.26,-.57)--(.99,.85);
\draw[line width=.45pt] (.27,.67)..controls(.4,.23)and(.62,.12)..(.83,.04);
\draw[line width=.45pt] (.04,.16)..controls(.35,-.1)and(.5,-.12)..(.75,-.15);
\draw[line width=.4pt] (0,-.03)..controls(.25,-.47)and(.48,-.41)..(.7,-.46);
}\quad Unsere Theorie haben wir nun unmittelbar auf die elliptischen\\
Transzendenten angewandt\hfill Junio 5

\medskip
\noindent\tikz[baseline=-.3ex,x=.6em,y=.6em]{
\draw[line width=.35pt] (.12,-.5)--(.62,.62);\draw[line width=.3pt] (.3,-.54)--(.86,.64);
\draw[line width=.4pt] (.37,.55)--(1.04,.35);\draw[line width=.4pt] (.23,.27)--(.89,.11);\draw[line width=.4pt] (.11,-.04)--(.75,-.13);
}\quad Rektifikation der Ellipse auf drei ver-\hfill Juni 10\\
schiedenen Wegen abgeschlossen.

\medskip
\noindent\tikz[baseline=-.3ex,x=.6em,y=.6em]{
\draw[line width=.5pt] (.24,-.5)--(.3,.79);\draw[line width=.4pt] (.42,-.57)--(.54,.74);\draw[line width=.4pt] (.59,-.7)--(.78,.62);
\draw[line width=.5pt] (0,.45)--(.81,.32);\draw[line width=.5pt] (0,.14)--(.77,.01);\draw[line width=.5pt] (.02,-.18)--(.68,-.22);
}\quad Einen völlig neuen numerisch-exponentiellen Kal-\\
kül haben wir gefunden\quad\tikz[baseline=-.3ex,x=1em,y=1ex]{
\draw[line width=.35pt] (0,.15)--(.55,.1);\draw[line width=.6pt] (1.2,.2)--(1.8,.13);\draw[line width=.4pt] (2.5,.22)--(2.82,.14);\draw[line width=.5pt] (3.6,.45)--(3.82,.05);\draw[line width=.45pt] (4.4,.4)--(4.72,.28);
}\hfill Jun 12

\medskip
\noindent Eine Aufgabe aus der Wahrscheinlichkeitsrechnung zu Kettenbrüchen, an der wir uns früher\\
vergeblich versucht hatten, haben wir gelöst\hfill Oct. 25
\endgroup

\clearpage\SourceLeaf{507}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryHashSeven}{\tikz[baseline=-.3ex,x=.7em,y=.7em]{\draw[line width=.4pt](.08,-.65)--(.48,.8);\draw[line width=.4pt](.48,-.7)--(.78,.85);\draw[line width=.45pt](-.05,.35)..controls(.4,.4)and(.7,.25)..(1.05,.24);\draw[line width=.45pt](-.08,.02)--(.98,-.11);}}
\noindent\begin{minipage}[t]{.15\linewidth}\vspace{0pt}
\tikz[x=.11em,y=.11em]{
\draw[line width=.4pt] (7,40)..controls(14,50)and(25,55)..(34,55)..controls(48,54)and(56,47)..(56,36)..controls(56,27)and(49,17)..(43,10)..controls(36,3)and(31,0)..(25,0)..controls(12,0)and(6,6)..(3,16)..controls(0,25)and(0,31)..(4,37);
\draw[line width=.4pt] (17,39)..controls(21,37)and(23,32)..(28,28)..controls(33,25)and(37,25)..(42,24);
\draw[line width=.4pt] (18,38)..controls(21,30)and(25,20)..(28,9);
\draw[line width=.45pt] (30,43)..controls(29,34)and(26,26)..(23,19)..controls(21,15)and(19,14)..(18,13);
\draw[line width=.4pt] (32,43)..controls(33,31)and(35,23)..(39,13);
\draw[line width=.4pt] (38,36)--(14,28);
\draw[line width=.4pt] (38,36)..controls(34,28)and(31,18)..(29,9);
\draw[line width=.4pt] (42,23)--(18,13);
\draw[line width=.65pt] (14,25)..controls(22,20)and(30,17)..(38,12);
\draw[line width=.5pt] (16,39)..controls(12,39)and(13,44)..(16,45)..controls(20,46)and(21,40)..(16,39);
\draw[line width=.45pt] (30,43)..controls(26,44)and(29,50)..(32,50)..controls(36,50)and(36,44)..(32,43)--(30,43);
\draw[line width=.45pt] (38,36)..controls(34,37)and(38,42)..(41,42)..controls(45,40)and(42,36)..(38,36);
\draw[line width=.5pt] (42,24)..controls(41,28)and(43,32)..(45,31)..controls(49,29)and(48,23)..(45,22)--(42,23)--(42,24);
\draw[line width=.5pt] (38,12)..controls(36,13)and(38,16)..(41,15)..controls(46,12)and(42,8)..(39,10)--(38,12);
\draw[line width=.55pt] (28,9)..controls(24,9)and(24,3)..(27,2)..controls(32,2)and(33,8)..(29,9)--(28,9);
\draw[line width=.5pt] (18,13)..controls(14,17)and(11,11)..(12,8)..controls(15,5)and(20,10)..(19,13)--(18,13);
\draw[line width=.6pt] (14,28)..controls(10,33)and(5,28)..(5,23)..controls(7,18)and(14,22)..(14,25)--(14,28);
}
\end{minipage}\hfill\begin{minipage}[t]{.82\linewidth}\vspace{0pt}
\noindent Nov. 30, Es war ein glücklicher Tag, an dem\\
es uns vergönnt war, die Anzahl der Klassen binärer Formen mit drei Methoden\\
zu bestimmen, nämlich 1) durch ein unendliches Produkt
\end{minipage}
\par\noindent 2) durch eine unendliche Summe, 3) durch eine endliche\\
Summe von Kotangenswerten oder Logarithmen von Sinuswerten. Brun.

\medskip
\noindent\DiaryHashSeven\quad Dec. 3. Eine vierte Methode, die \raisebox{1.15ex}{\small von} allen einfachste,\\
haben wir für negative Determinanten entdeckt; sie wird allein aus der Anzahl der\\
Zahlen \(\rho;\rho'\) usw. hergeleitet, wenn \(Ax+\rho,Ax+\rho'\) usw.\\
die linearen Formen der Teiler der Form \(\Box+D\) sind \raisebox{.45ex}{.}\hfill Ebenda.
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\tikz[baseline=-.25ex,x=.6em,y=.6em]{
\draw[line width=.45pt](.1,-.5)--(.75,.67);\draw[line width=.35pt](.28,-.55)--(.85,.55);\draw[line width=.45pt](.12,.55)--(.83,-.2);\draw[line width=.4pt](0,.25)--(.72,-.42);
}\quad Dass es unmöglich ist, die Kreisteilung auf Gleichungen niedrigeren\\
Grades zurückzuführen, als unsere Theorie sie nahelegt, wurde\\
bewiesen\hfill Brunov. Apr. 6
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\underline{In denselben Tagen haben wir gezeigt, wie sich das jüdische Pessachfest mit einer neuen Methode}\\
\underline{bestimmen lässt}\quad (Apr. 1)
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\tikz[baseline=-.25ex,x=.65em,y=.65em]{\draw[line width=.5pt](0,.13)--(.75,.2);\draw[line width=.45pt](.2,-.25)--(.48,.63);\draw[line width=.4pt](.15,.48)--(.64,-.12);}\quad\underline{Eine fünfte Methode zum Beweis des fundamentalen Lehrsatzes}\\
\underline{ergab sich mithilfe eines äußerst eleganten Lehrsatzes der Theorie der Kreisteilung,}
\par\noindent\hspace*{12em}nämlich
\[
\begin{array}{r@{\;}cccc@{\;}l|l}
\displaystyle\sum\left.\begin{matrix}\mathit{sin}\\\mathit{cos}\end{matrix}\right\}\frac{nn}{a}P=
&\multicolumn{1}{c|}{\begin{matrix}+\surd a\\+\surd a\end{matrix}}
&\multicolumn{1}{c|}{\begin{matrix}0\\+\surd a\end{matrix}}
&\multicolumn{1}{c|}{\begin{matrix}0\\0\end{matrix}}
&\begin{matrix}+\surd a\\0\end{matrix}&
&\begin{matrix}\text{\itshape einzusetzen für }n\\\text{\itshape sind alle Zahlen}\end{matrix}\\[5pt]
\text{\itshape je nachdem, ob }a\equiv&0&1&2&3&(\mathrm{mod.}\ 4)&\text{\itshape von }0\text{\itshape bis }a-1
\end{array}
\]
\noindent\hfill Brunsv. Mitte Mai.
\par\smallskip\noindent\rule{\linewidth}{.3pt}

\noindent\DiaryHashSeven\quad\underline{Eine neue, äußerst einfache und äußerst schnelle Methode,}\\
\underline{die \tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut Beweg};\draw[line width=.65pt] ([yshift=.1ex]t.west)..controls([yshift=-.1ex]t.center)..([xshift=.08em,yshift=.03ex]t.east);\draw[line width=.4pt] ([xshift=.1em,yshift=-.4ex]t.west)--([xshift=.04em,yshift=-.35ex]t.east);} Bahnelemente von}\\
\underline{Himmelskörpern zu ermitteln}.\hfill Brunsv. Sept. m

\medskip
\noindent\DiaryHashSeven\quad Wir haben die Theorie der Mondbewegung in Angriff genommen\hfill Aug.
\endgroup

\let\underline\GaussBreakUnderline
\clearpage\SourceLeaf{508}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryHashEight}{\tikz[baseline=-.3ex,x=.7em,y=.7em]{\draw[line width=.45pt](.05,-.6)--(.5,.75);\draw[line width=.4pt](.35,-.62)--(.75,.76);\draw[line width=.4pt](-.08,.29)--(.97,.12);\draw[line width=.4pt](-.09,.04)--(.91,-.14);}}
\noindent\underline{Wir haben sehr viele neue Formeln gewonnen, die für die theoretische Astronomie}\\
\underline{äußerst nützlich sind} .\kern.25em.\hfill 1801 im Monat Octobr

\medskip
\noindent\tikz[baseline=-.4ex,x=.65em,y=.65em]{
\draw[line width=.45pt](.45,.83)..controls(-.18,.88)and(-.25,-.7)..(.25,-.72)..controls(.95,-.68)and(1.05,.69)..(.45,.83);
\draw[line width=.5pt](.15,-.45)--(.34,.52);\draw[line width=.5pt](.45,-.5)--(.62,.54);\draw[line width=.55pt](.02,.22)--(.74,.16);\draw[line width=.55pt](0,-.08)--(.68,-.15);
}\quad\underline{Der Beweis des oben unter 1801 Mai. erwähnten überaus schönen Lehrsatzes,}\\
\underline{nach dem wir 4 Jahre und länger mit aller Kraft gesucht hatten – endlich haben wir ihn}\\
\underline{vollendet.\quad Comment}\quad rec. I\hfill 1805. Aug 30.

\medskip
\noindent Wir haben die Theorie der Interpolation weiter ausgearbeitet\hfill 1805
\tikz[baseline=(n.base)]{\node[inner sep=0pt,outer sep=0pt] (n) {\strut Nov};\node[inner sep=0pt,outer sep=0pt,anchor=base west] (br) at ([yshift=.7ex]n.base east) {br};\draw[line width=.35pt] ([xshift=.04em,yshift=-.05ex]n.base east)--([xshift=-.03em,yshift=-.75ex]br.base east);}

\medskip
\noindent\DiaryHashEight\quad\underline{Eine neue, vollkommen ausgereifte Methode, aus zwei heliozentrischen Positionen eines sich um die Sonne bewegenden Körpers}\\
\underline{dessen \tikz[baseline=(t.base)]{\node[inner sep=0pt,outer sep=0pt] (t) {\strut Bahn};\draw[line width=.65pt] ([yshift=.1ex]t.west)..controls([yshift=-.05ex]t.center)..([xshift=.08em,yshift=.04ex]t.east);} Bahnelemente zu bestimmen,}\\
\underline{haben wir entdeckt.}\hfill 1806. Januar.

\medskip
\noindent\DiaryHashEight\quad\underline{Die Methode, aus drei geozentrischen Positionen eines Planeten seine Bahn zu bestimmen,}\\
\underline{haben wir auf den höchsten Grad der Vollkommenheit gebracht}\hfill 1806. Mai.

\medskip
\noindent\DiaryHashEight\quad\underline{Neue Methode, Ellipse und Hyperbel auf die Parabel zurückzuführen}
\par\noindent\hfill 1806 April.

\medskip
\noindent\DiaryHashEight\quad Etwa zur selben Zeit haben wir die Zerlegung der Funktion \(\dfrac{x^p-1}{x-1}\) in vier Faktoren\\
abgeschlossen.

\medskip
\noindent\DiaryHashEight\quad\underline{Neue Methode, aus vier geozentrischen Positionen eines Planeten, von denen}\\
\underline{\makebox[\linewidth][l]{die beiden äußersten unvollständig sind, seine Bahn zu bestimmen\hfill 1807 Jan21}}

\medskip
\noindent\DiaryHashEight\quad Die Theorie der kubischen und biquadratischen Reste begonnen\hfill 1807 Febr. 15\\
weiter ausgearbeitet und vervollständigt febr. 17. Sie bedarf noch eines Beweises:

\medskip
\noindent\DiaryHashEight\quad Der Beweis dieser Theorie wurde mithilfe einer äußerst eleganten Methode gefunden,\hfill 1807 febr 22\\
sodass sie in jeder Hinsicht vollendet ist und nichts weiter zu wünschen bleibt.\\
Dadurch werden simus die quadratischen Reste und Nichtreste in hervorragender Weise beleuchtet.
\endgroup
\let\underline\GaussOrigUnderline
\clearpage\SourceLeaf{509}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\GaussNewcommand{\DiaryStarNine}{\tikz[baseline=-.3ex,x=.65em,y=.65em]{\draw[line width=.6pt](.15,-.43)--(.49,.58);\draw[line width=.55pt](-.08,.24)--(.75,-.13);\draw[line width=.65pt](.02,-.22)--(.66,.35);}}
\noindent Die Lehrsätze, die der vorangehenden Theorie äußerst wertvolle\\
Erweiterungen hinzufügen, sind mit einem eleganten Beweis versehen \(\{\) nämlich für\\
welche Primitivwurzeln \(b\) selbst positiv anzusetzen ist\\
und für welche negativ \(aa+27bb=4p;\quad aa+4bb=p\ \}\)\hfill Febr 24

\medskip
\noindent Die Theorie der Zerlegung \raisebox{.9ex}{\scriptsize in}\kern-.1em\tikz[baseline=-.3ex,x=.3em,y=.65em]{\draw[line width=.4pt](0,-.3)--(.65,.85);}\kern.1em \underline{drei} Perioden (art. 358) wurde auf\\
weit einfachere Prinzipien zurückgeführt\hfill 1808. May 10

\medskip
\noindent Dass sich die Gleichung \(X-1=0\), die alle\\
Primitivwurzeln der Gleichung \(x^n-1=0\) enthält, nicht in Faktoren\\
mit rationalen Koeffizienten zerlegen lässt,\\
wurde für zusammengesetzte Werte von \(n\) bewiesen\hfill 1808 Jun. 12

\medskip
\noindent\DiaryStarNine\quad Die Theorie der kubischen Formen, die Lösung der Gleichung\\
\(x^3+ny^3+nnz^3-3nxyz=1\) habe ich in Angriff genommen\hfill Dec. 23

\medskip
\noindent Die Reihen, die sich auf die arithmetisch-geometrischen Mittel beziehen, wurden ausführlicher entwickelt
\par\noindent\hfill 1809 Jun 20

\medskip
\noindent\DiaryStarNine\quad Die Fünfteilung für die arithmetisch-geometrischen Mittel abgeschlossen\hfill 1809 Jun 29
\endgroup

\clearpage\SourceLeaf{510}\NoSourceHead
\begingroup\fontsize{10}{15}\selectfont\itshape
\noindent Das vorangehende Verzeichnis, das durch widrige Fügungen des Schicksals erneut unterbrochen wurde,
nehmen wir zu Beginn des Jahres 1812 wieder auf. Im Nov. 1811 war es gelungen,
den Beweis des grundlegenden Lehrsatzes der Gleichungslehre
in rein analytischer Form abzuschließen; da aber nichts
schriftlich festgehalten worden war, war ein Teil
\tikz[baseline=(m.base)]{
\node[anchor=base west,inner sep=0pt,font=\scriptsize\itshape] (e) at (0,1.4ex) {von wesentlicher Bedeutung};
\node[anchor=base west,inner sep=0pt,font=\itshape] (m) at (0,0) {dem Gedächtnis};
\draw[line width=.4pt] (-.2em,-.6ex) .. controls (-.5em,1ex) and (.2em,1ex) .. (e.south east);
}
völlig entfallen. Diesen Teil haben wir recht lange
vergeblich gesucht und schließlich glücklicherweise wiedergefunden. 1812 febr. 29

\medskip
\noindent\underline{Für die Anziehung, die ein elliptisches Sphäroid auf Punkte}\\
\underline{außerhalb des Körpers ausübt, haben wir eine völlig neue Theorie gefunden}
\par\noindent\hfill Seeberg. 1812. Sept. 26

\medskip
\noindent\underline{Auch die übrigen Teile derselben Theorie haben wir mit einer}\\
\underline{neuen Methode von erstaunlicher Einfachheit abgeschlossen}\hfill 1812 Oct. 15 Gott

\medskip
\noindent Dies ist das Subtilste von allem, was wir je
vollbracht haben. Es lohnt sich daher kaum, hier auch noch
einige Vereinfachungen bei der Berechnung
von Parabelbahnen zu erwähnen.

\medskip
\noindent Eine äußerst wichtige, durch Induktion gewonnene Beobachtung, die die Theorie der biquadratischen Reste
auf höchst elegante Weise mit den lemniskatischen Funktionen verbindet. Ist zum Beispiel \(a+bi\)
eine Primzahl, für die \(a-1+bi\) durch \(2+2i\) teilbar ist, so ergibt sich für die Anzahl aller Lösungen
der Kongruenz \(1=xx+yy+xxyy\ (\mathrm{mod}\ a+bi)\), einschließlich \(x=\infty,\ y=\pm i,\)
\(x=\pm i,\ y=\infty\), der Wert \(=(a-1)^2+bb\)
\par\noindent\hfill 1814 Jul 9
\endgroup

\clearpage\SourceLeaf{511}

\clearpage\SourceLeaf{512}\NoSourceHead
\pdfbookmark[1]{Abdruck des Tagebuchs (Notizbuchs) mit Erläuterungen}{de-diary-printed-title}
\vspace*{.20\textheight}
\begin{center}\Large
ABDRUCK DES TAGEBUCHS\\[5pt]
(NOTIZBUCHS)\\[5pt]
MIT ERLÄUTERUNGEN.
\end{center}
\vfill\noindent\hfill61\textsuperscript{*}
\clearpage\SourceLeaf{514}\NoSourceHead
\begin{center}\bfseries
VORBEMERKUNGEN ZUM ERSTEN ABDRUCK DES TAGEBUCHS
\end{center}
\noindent in der »\textit{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}«, Beiträge zur Gelehrtengeschichte Göttingens, Berlin 1901; siehe auch Mathematische Annalen \textbf{57}, 1903, S. 1—34\footnote{Diese \textls[120]{Vorbemerkungen} werden hier unter Auslassung einiger Stellen, die nur für den ersten Abdruck von Bedeutung sind, und mit einigen Änderungen wiedergegeben, die durch die gegenwärtigen Verhältnisse bedingt sind.}.

\medskip
\indent Die tagebuchartigen Aufzeichnungen von \textsc{Gauss} füllen in der Originalhandschrift 19 kleine Oktavseiten eines unscheinbaren Heftchens, das seit \textsc{Gauss}' Tod in der Familie weitervererbt worden ist und uns durch Vermittlung von Herrn \textsc{Stäckel} im Sommer 1898 vom Enkel von \textsc{Gauss}, Herrn C. \textsc{Gauss} in Hameln, zur Benutzung bei der Weiterführung der Gesamtausgabe von \textsc{Gauss}' Werken zur Verfügung gestellt wurde. Herr C. \textsc{Gauss} hat später — unter Wahrung seines persönlichen Eigentumsrechts — dankenswerterweise verfügt, dass dieses Heftchen dauerhaft im hiesigen \textsc{Gauss}archiv aufbewahrt werden soll.

\indent Die außerordentliche wissenschaftliche Bedeutung dieses \textit{Tagebuchs} oder \textit{Notizbuchs} (wie es \textsc{Gauss} selbst einmal in einem Brief an \textsc{Olbers} nennt; siehe Nr. 88 des folgenden Abdrucks) ist bereits im zweiten der Berichte, die der Königlichen Gesellschaft der Wissenschaften jährlich über den Stand der Herausgabe von \textsc{Gauss}' Werken erstattet werden, unter Wiedergabe einiger charakteristischer Stellen hervorgehoben worden\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen 1899, Geschäftliche Mitteilungen, Heft 1. (Abgedruckt Mathematische Annalen \textbf{53}, 1899, S. 45—48.)}\endgroup — sie tritt ebenso deutlich in Band VIII von \textsc{Gauss}' Werken hervor, in dem wir vielfach auf die Angaben des \textit{Tagebuchs} verweisen konnten. Nach dem von der Königlichen Gesellschaft angenommenen allgemeinen Plan für die Weiterführung der Gesamtausgabe soll es in Band X der Werke ausführlich veröffentlicht und bearbeitet werden. Aber bis dahin ist es noch ein langer Weg, dessen Ende noch nicht mit Sicherheit abzusehen sein dürfte. Ich glaube also, mit allgemeiner Zustimmung rechnen zu dürfen, wenn ich das \textit{Tagebuch} hier vorab als Beitrag zu der von der Königlichen Gesellschaft der Wissenschaften anlässlich ihres 150-jährigen Bestehens geplanten historischen Festschrift in \textls[120]{vorläufiger Form} veröffentliche. Die endgültige Bearbeitung in Band X wird damit nichts an ihrem Wert verlieren; sie wird aber dadurch erleichtert, dass das Material schon jetzt öffentlich bekannt wird und zur öffentlichen Diskussion steht.

\indent Gleich hier vorab darf man wohl zwei Dinge hervorheben, die dem \textit{Tagebuch} einen unvergleichlichen biografischen Wert verleihen.

\clearpage\SourceLeaf{515}\ArithmeticHead{486}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\indent Das eine ist der unmittelbare, sozusagen persönliche Einblick, den wir gerade für die entscheidenden Jahre 1796—1800 in den wissenschaftlichen Werdegang des jungen \textsc{Gauss} gewinnen\footnote{\textsc{Gauss} wurde am 30. April 1777 geboren und war also, als er das \textit{Tagebuch} am 30. März 1796 begann, noch nicht ganz 19 Jahre alt.}. Hier findet sich noch keine Spur von der vollen Reife des wissenschaftlichen Urteils oder auch von der vornehmen Zurückhaltung, die \textsc{Gauss} in späteren Lebensjahren auszeichneten. Wichtiges und Unwichtiges wechseln sich ab; neben Entdeckungen von der größten Tragweite finden sich Trivialitäten, wie sie ein Anfänger zu überwinden hat; überall aber kommt auf überschwängliche Weise zum Ausdruck, wie sehr \textsc{Gauss} seine Mühen und Erfolge persönlich bewegen. Und dabei zeigt sich immer wieder die Eigenart seines mathematischen Genies: induktiv, anhand numerischer Rechnungen, die Ergebnisse zu finden, um anschließend langsam und in härtester Arbeit die Beweise zu erringen.

\indent Das andere ist die Verknüpfung der einzelnen wissenschaftlichen Fortschritte, die \textsc{Gauss} erzielt, und die genaue Datierung bestimmter Entdeckungen. Man kann allerdings den Wunsch nicht unterdrücken, dass \textsc{Gauss} bei seinen Aufzeichnungen konsequenter vorgegangen wäre und sich außerdem nicht so oft mit bloßen Andeutungen begnügt hätte. Manche Frage nach der Entstehung von \textsc{Gauss}' späteren mathematischen Auffassungen und Ideen wird sich auch mithilfe des \textit{Tagebuchs} niemals beantworten lassen, und andererseits wird uns manche Tagebuchnotiz dauerhaft unverständlich bleiben. Trotzdem ist der Fortschritt, der sich aus einem genauen Vergleich der einzelnen Nummern des \textit{Tagebuchs} mit den erhaltenen Stücken des Nachlasses ergeben muss, zweifellos sehr bedeutend. Ich habe es bei dieser ersten Veröffentlichung als meine Hauptaufgabe angesehen, in dieser Hinsicht zunächst nur die Wege zu ebnen, und bin nur in \textls[120]{einer} Richtung weitergegangen: Ich habe nämlich das Material aus den Jahren 1797—1800 herangezogen, das sich auf die \textit{Theorie der elliptischen Funktionen} bezieht. Das Hauptergebnis meiner Studien dazu findet sich in einer Bemerkung zu Nr. 111 des \textit{Tagebuchs}: Die Fachkollegen müssen entscheiden, inwieweit sie es als gesicherte Erkenntnis anerkennen und dementsprechend die bisher geltende Auffassung ändern wollen.

\indent Hinsichtlich, der Art der nachstehenden Veröffentlichung und der hinzugefügten Bemerkungen seien übrigens folgende Angaben vorausgeschickt.

\indent Was zunächst die Notizen des \textit{Tagebuchs} selbst betrifft, so habe ich mich bei ihrer Wiedergabe keineswegs genau an die äußere Form des Originals gehalten. Vor allem habe ich im Interesse der Übersichtlichkeit und zur leichteren Bezugnahme sämtliche Sätze fortlaufend nummeriert. Die Angaben zu Ort und Zeit wurden möglichst einheitlich gestaltet, und wo es wünschenswert schien, wurde auch dem Text hin und wieder ein Wort oder eine Silbe hinzugefügt (solche Ergänzungen stehen dann in eckigen Klammern). Leicht erkennbare sprachliche Fehler wurden korrigiert. Die Formeln wurden hervorgehoben und in moderner Form gedruckt. Einigen Nummern hat \textsc{Gauss} bestimmte Markierungen vorangestellt, um ihre Wichtigkeit hervorzuheben. Außerdem sind im Original zahlreiche Notizen, insbesondere die mit zahlentheoretischem Inhalt, mit roter Tinte unterstrichen; im Druck wurden sowohl die Markierungen als auch die Unterstreichungen weggelassen. Es scheint, dass die Unterstreichungen erst nachträglich angebracht wurden und sich darauf beziehen, ob \textsc{Gauss} die jeweilige Notiz bei späteren Arbeiten benutzt hat oder nicht.

\indent Was nun die Bemerkungen angeht, die den einzelnen Nummern hinzugefügt sind, so dienen sie in erster Linie dazu, den dokumentarischen Wert des mitgeteilten Materials zu erhöhen. Dazu schien vor allem ein Hinweis auf parallele Zeitangaben in den bisherigen Veröffentlichungen von \textsc{Gauss}' Werken oder Briefen wünschenswert. Besonders danke ich Herrn \textsc{Dedekind} für einige erläuternde Bemerkungen, die den betreffenden Nummern mit seiner Unterschrift hinzugefügt worden sind. Darüber hinaus habe ich an verschiedenen Stellen auf den handschriftlichen Nachlass von \textsc{Gauss}, wie
\clearpage\SourceLeaf{516}\ArithmeticHead{487}{R}{VORBEMERKUNGEN ZUM TAGEBUCH.}
\noindent er zurzeit im hiesigen \textsc{Gauss}archiv aufbewahrt wird, verwiesen und insbesondere bei den Nummern, die sich auf die elliptischen Funktionen in den Jahren 1797—1800 beziehen, solche Stücke des Nachlasses abgedruckt, die erst jetzt anhand des \textit{Tagebuchs} ihre volle Bedeutung gewinnen. Für die Jahre 1796, 1797 ist in dieser Hinsicht ein mit Schreibpapier durchschossenes Exemplar des Lehrbuchs von \textsc{Leiste}: \textit{Die Arithmetik und Algebra}, Wolfenbüttel 1790, (114 pag.) besonders wertvoll, in dem \textsc{Gauss} damals auf den freien Seiten eine Reihe der interessantesten Einträge gemacht hat (wie er ja überhaupt häufig Notizen in die Bücher seiner Bibliothek eintrug, als wollte er jedes leere Blatt nutzen, das Bestand zu haben schien)\footnote{Die Notizen aus \textsc{Leiste} werden im Folgenden so zitiert, dass jedes Mal die Druckseite angegeben wird, \textls[120]{neben} der sie im durchschossenen Exemplar stehen.}. Für die Jahre 1798—1800 kommen dann neben losen Zetteln, die zufällig erhalten geblieben sind, insbesondere die sogenannten \textls[120]{Schedae} in Betracht, d. h. Notizheftchen, die in ungeordneter Reihenfolge numerische Rechnungen und Bemerkungen verschiedenster Art, häufig auch Ansätze zu zusammenhängenden Darstellungen enthalten; nähere Angaben dazu finden sich unten bei den einzelnen Nummern. —

\indent Ich habe noch mehreren Personen für die vielfältige Unterstützung zu danken, die ich bei meiner Arbeit erfahren habe. Herr \textsc{Brendel} hier am Ort (der jetzige Generalredakteur der \textsc{Gauss}ausgabe) hat mich mit seiner umfassenden Kenntnis des Nachlasses in hohem Maße unterstützt. Ebenso bin ich den Bearbeitern des Bandes VIII der Werke von \textsc{Gauss}, den Herren \textsc{Börsch}, \textsc{Fricke} und \textsc{Stäckel}, sowie den Herren \textsc{Fueter} und \textsc{Sommer} hier am Ort für zahlreiche Bemerkungen und sonstige Hilfe zu Dank verpflichtet. Die Mitwirkung von Herrn \textsc{Dedekind} habe ich bereits oben erwähnt; sie erstreckte sich schließlich auf fast alle Teile des \textit{Tagebuchs} und war für mich besonders wertvoll.
\par\indent Göttingen, den 3. Juli 1901.
\par\noindent\hfill F. \textsc{Klein}.

\bigskip
\begin{center}\bfseries
VORBEMERKUNG ZU DEM HIER FOLGENDEN ABDRUCK\\
DES TAGEBUCHS.
\end{center}
\indent Die Auffindung des \textit{Tagebuchs} durch \textsc{Stäckel} und seine erste Herausgabe durch \textsc{Klein} markieren den Beginn eines neuen Abschnitts in der \textsc{Gauss}forschung, die durch dieses Material neu belebt und in die Bahnen zuverlässiger historischer Untersuchungen gelenkt worden ist. Die folgende, vom Unterzeichneten betreute Ausgabe schließt sich eng an die erste an; nur konnten die Bemerkungen in größerer Zahl aufgenommen und ausführlicher gestaltet werden. Insbesondere bei solchen Aufzeichnungen, die sonst nirgendwo angesprochene Themen betreffen, haben sie oft die Form kleiner Abhandlungen angenommen. Die einzelnen Bemerkungen sind mit den Namen ihrer Verfasser unterzeichnet; der Name \textsc{Kleins}, der bei vielen Einträgen diesen Namen vorangestellt ist, soll darauf hinweisen, dass die betreffende Aufzeichnung in der ersten Ausgabe erläutert wurde und dass der wesentliche Inhalt dieser Erläuterung in die jetzt vorliegende Bemerkung eingearbeitet worden ist. Die meisten Einträge sind jetzt verständlich; die wenigen, zu denen es keine Bemerkungen gibt, ließen sich nicht klären.

\indent Dem Abdruck des \textit{Tagebuchs} in den Werken ist eine fotografische Reproduktion dieses wichtigen Dokuments vorangestellt worden, die alle Einzelheiten der Handschrift deutlich hervortreten lässt. Wir machen besonders auf die in den \textit{Vorbemerkungen} von \textsc{Klein} erwähnten Markierungen und auf die roten Unterstreichungen aufmerksam, die in der Reproduktion im Halbton wiedergegeben sind.
\par\noindent\hfill\textsc{Schlesinger}.
\ClosingRule

\clearpage\SourceLeaf{517}\NoSourceHead
\pdfbookmark[1]{Abdruck des Tagebuchs mit Erläuterungen: 1–6}{de-diary-printed-1}
\begin{center}\bfseries
ABDRUCK DES TAGEBUCHS (NOTIZBUCHS)\\
MIT ERLÄUTERUNGEN.
\end{center}
\begingroup
\GaussNewcommand{\DiaryCeres}{\tikz[baseline=-.1ex,x=1.8ex,y=1.8ex,line width=.06em]{\draw (.05,.65) .. controls (.28,1.13) and (.85,1.03) .. (.8,.55) .. controls (.8,.12) and (.15,.12) .. (.03,.42);\draw (.1,.4)--(.1,-.15);\draw (-.08,.05)--(.34,.05);}}
\GaussNewcommand{\DiaryPallas}{\tikz[baseline=-.1ex,x=1.8ex,y=1.8ex,line width=.06em]{\draw (0,.45)--(.35,1)--(.7,.45)--cycle;\draw (.35,.45)--(.35,-.15);\draw (.12,.1)--(.58,.1);}}
\NumberedItem{1}
\indent Die Prinzipien, auf denen die Kreisteilung beruht, und ihre geometrische Teilbarkeit in siebzehn Teile usw.
\par\noindent\hfill[1796] Mart. 30.\quad Brunsv[igae]

\medskip\begingroup\small
\indent Das gleiche Datum Werke I, S. 476 (handschriftliche Bemerkung zum art. 365. der \textit{Disquis. Arithm.}). Vgl. die oben S. 3 abgedruckte Anzeige im Intelligenzblatt der allgemeinen Litteraturzeitung Nr. 66 vom 1. Juni 1796. Zur Geschichte der Entdeckung vgl. den oben S. 121 abgedruckten Brief an \textsc{Gerling} vom 6. Januar 1819, ferner zwei Stellen aus Briefen von W. \textsc{Bolyai}, die hier nach dem Abdruck im \textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, herausgegeben von P. \textsc{Stäckel} und F. \textsc{Schmidt}, Leipzig 1899, S. 144 und 152, wiedergegeben seien. Am 12. April 1855 schreibt \textsc{Bolyai} an den Wiener Astronomen \textsc{Kreil} »und (in den \textit{Disquis. Arithm.} pag. 662) \(\cos\frac{P}{17}=\ldotp\,\ldotp\,\ldotp\) war noch vor 1797 erfunden, weil er es dann eines Abends bei mir in Göttingen sagte« und am 13. Juli 1855 an W. \textsc{Sartorius v. Waltershausen}: »\(\ldotp\,\ldotp\,\ldotp\) nur einmal sah ich an ihm eine mäßige Freude, als er mir die kleine Tafel, auf der er das 17-Eck \textit{Disquis. Arithm.} p. 662 berechnet hat, zum Andenken gab, und [die] ich nun als etwas Interessantes [nach Göttingen] hinschicke«.

\indent Auf S. 77 der 1801 begonnenen Scheda Af hat \textsc{Gauss} die folgende Zusammenstellung für ihn wichtiger Daten eingetragen:
\begin{center}
\setlength{\fboxsep}{9pt}\fbox{\begin{tabular}{rlll}
1. & Jan. & 1801 & \DiaryCeres\ entdeckt\\
19. & Febr. & 1803 & \DiaryPallas\ wiedergefunden\\
28. & März & 1802 & \DiaryPallas\ entdeckt\\
30. & März & 1796 & Konstruktion des 17-Ecks\\
30. & April & 1777 & \(\ast\)\\
7. & Dec. & 1801 & \DiaryCeres\ wiedergefunden
\end{tabular}}
\end{center}
\noindent\centerline{Es bedeutet hier \DiaryCeres\ Ceres, \DiaryPallas\ Pallas.}
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup\endgroup

\clearpage\SourceLeaf{518}\ArithmeticHead{489}{R}{1796 MART. 30—1796 APR. 29.}
\NumberedItem{2}
\indent Dass von Primzahlen nicht alle Zahlen unterhalb ihrer selbst quadratische Reste sein können, durch einen Beweis gesichert.
\par\noindent\hfill[1796] Apr. 8.\quad Ebd. [Brunsvigae]

\medskip\begingroup\small
\indent Die Zeitangabe stimmt mit einer Werke I, S. 475 wiedergegebenen handschriftlichen Bemerkung von \textsc{Gauss} überein, wo die Worte des art. 130. der \textit{Disquisitiones arithmeticae} (Werke I, S. 98, 99) »Nachdem wir streng bewiesen haben, dass jede Primzahl der Form \(4n+1\), sowohl positiv als auch negativ genommen, Nichtrest irgendeiner Primzahl ist, die kleiner als sie selbst ist \(\ldotp\,\ldotp\,\ldotp\)« mit folgender Bemerkung versehen werden: »diesen Beweis haben wir 1796 Apr. 8. gefunden.« Im Anschluss an diesen Satz gibt \textsc{Gauss} im art. 131. der \textit{Disquisitiones arithmeticae} den ersten seiner sechs Beweise des quadratischen Reziprozitätsgesetzes, über den es Werke I, S. 475 weiter heißt: »Der Fundamentalsatz durch Induktion entdeckt 1795 im März. Der erste Beweis, der in diesem Abschnitt gegeben wird, gefunden 1796 Apr.«. Der Wortlaut der Tagebuchnotiz Nr. 2 stimmt aber nicht mit dem Satz des art. 130. überein, sondern mit dem sehr viel einfacheren des art. 96. der \textit{Disquisitiones arithmeticae} (Werke I, S. 74). \textsc{Gauss} muss also entweder die Beweise \textls[120]{beider} Sätze am 8. April 1796 gefunden haben, oder die Tagebuchnotiz ist verschrieben und sollte lauten: Dass Primzahlen nicht von allen Zahlen unterhalb ihrer selbst usw. Das Letztere ist deshalb anzunehmen, weil der im Text der Tagebuchnotiz angezeigte Beweis dafür, dass quadratische Reste einer Primzahl nicht alle unter ihr liegenden Zahlen sein können, \textsc{Gauss} sicher schon bekannt war, als er (März 1795) das Fundamentaltheorem durch Induktion fand, während er den Beweis des im art. 130. enthaltenen Satzes, dass wenigstens eine Primzahl \(p'<p=4n+1\) vorhanden ist, von der \(p\) Nichtrest ist, wie Werke II, S. 4 (1808) berichtet wird, ein ganzes Jahr lang (nämlich März 1795 bis April 1796) trotz angestrengtester Arbeit nicht zu erzwingen vermochte.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{3}
\indent Die Formeln für die Kosinus von Winkeln, die aliquote Teile des Kreisumfangs sind, werden einen allgemeineren Ausdruck nur in zwei Perioden zulassen.
\par\noindent\hfill[1796] Apr. 12.\quad Ebd. [Brunsvigae]

\NumberedItem{4}
\indent Erweiterung der Regel der Reste auf nicht unteilbare Reste und Moduln.
\par\noindent\hfill[1796] Apr. 29.\quad Götting[ae]

\medskip\begingroup\small
\indent Diese Notiz bezieht sich auf das verallgemeinerte quadratische Reziprozitätsgesetz, das \textsc{Gauss} später im art. 133. der \textit{Disquisitiones arithmeticae}, Werke I, S. 101, entwickelt hat; wegen des Datums vgl. die Bemerkung zu diesem Artikel, Werke I, S. 476.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup
\par\vfill\noindent\small X 1.\hfill62\hspace*{.43\linewidth}\normalsize

\clearpage\SourceLeaf{519}\ArithmeticHead{490}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{5}
\indent Verschiedenartige Teilbarkeit einer beliebigen Zahl in je zwei Primzahlen.
\par\noindent\hfill[1796] Mai. 14.\quad Gött[ingae]

\medskip\begingroup\small
\indent Gemeint ist hier offenbar der Satz, dass jede gerade Zahl als Summe zweier Primzahlen dargestellt werden kann. Man bezeichnet diesen empirischen Satz gemeinhin als \textsc{Goldbach}schen, unter Berufung auf die Briefe \textsc{Goldbachs} und \textsc{Eulers} vom 7. und 30. Juni 1742\footnote{Siehe P. H. \textsc{Fuss}, \textit{Correspondance mathématique et physique etc.} I, St. Petersburg 1843, S. 127 und 135.}. Anscheinend geht diese Bezeichnung auf eine Notiz in den Nouvelles Annales de Mathématiques \textbf{14}, 1855, S. 117 zurück, die von dem damaligen Herausgeber \textsc{Terquem} stammt\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Auf S. 293 desselben Bandes findet sich eine \textit{Note sur le théorème de Goldbach} von \textsc{Desboves}.}\endgroup. Im 18. Band (1859) derselben Zeitschrift, S. 2 des Bulletin de Bibliographie etc., bemerkt \textsc{Terquem} jedoch, dass sich der betreffende Satz auf S. 379 der 3. Ausgabe von E. \textsc{Warings} \textit{Meditationes algebraicae}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Dritte, durchgesehene und erweiterte Ausgabe, Cantabrigiae 1782. Die erste Ausgabe war 1770 erschienen.}\endgroup findet, wo es heißt: »Jede gerade Zahl besteht aus zwei Primzahlen, und jede ungerade Zahl ist entweder eine Primzahl oder besteht aus drei Primzahlen usw.«\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{Vgl. auch die Aufsätze von \textsc{Catalan} und von \textsc{Eneström}, Bulletino di bibliografia e di storia delle scienze matem. e fisiche, pubbl. da B. \textsc{Boncompagni} \textbf{17}, 1884, S. 457, 458.}\endgroup.
\par\noindent\hfill\textsc{Stäckel. Schlesinger.}
\par\endgroup

\NumberedItem{6}
\indent Die Koeffizienten der Gleichungen werden durch die addierten Potenzen der Wurzeln leicht gegeben.
\par\noindent\hfill[1796] Mai. 23.\quad Gött[ingae]

\medskip\begingroup\small
\indent Hierzu wie auch zu Nr. 28 vom 21. August 1796 vgl. man die oben S. 127, 128 abgedruckte Aufzeichnung aus \textsc{Leiste}.
\par\noindent\hfill\textsc{Klein}.
\par\endgroup

\NumberedItem{7}
\indent Umformung der Reihe
\[
1-2+8-64\ldotp\,\ldotp\,\ldotp
\]
\noindent in einen Kettenbruch:
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(2\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(8\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.2,-4.4) {\(12\)};
\draw (6.4,-4.9)--(8,-4.9);
\node[inner sep=0] at (7.2,-5.5) {\(1+\)};
\node[inner sep=0] at (9,-5.5) {\(32\)};
\draw (8.2,-6)--(9.8,-6);
\node[inner sep=0] at (9,-6.6) {\(1+\)};
\node[inner sep=0] at (11,-6.6) {\(56\)};
\draw (9.9,-7.1)--(12.1,-7.1);
\node[inner sep=0] at (11,-7.7) {\(1+128\)};
\node[anchor=west,inner sep=0] at (13,-7.7) {\(\ldotp\,\ldotp\,\ldotp\)};
\end{tikzpicture}
\end{center}

\clearpage\SourceLeaf{520}\ArithmeticHead{491}{R}{1796 MAI. 14—1796 MAI. 24.}
\[
1-1+1.3-1.3.7+1.3.7.15+\ldotp\,\ldotp\,\ldotp
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.6,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(.8,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (1.8,-1.1) {\(1\)};
\draw (1,-1.6)--(2.6,-1.6);
\node[inner sep=0] at (1.8,-2.2) {\(1+\)};
\node[inner sep=0] at (3.6,-2.2) {\(2\)};
\draw (2.8,-2.7)--(4.4,-2.7);
\node[inner sep=0] at (3.6,-3.3) {\(1+\)};
\node[inner sep=0] at (5.4,-3.3) {\(6\)};
\draw (4.6,-3.8)--(6.2,-3.8);
\node[inner sep=0] at (5.4,-4.4) {\(1+\)};
\node[inner sep=0] at (7.4,-4.4) {\(12\)};
\draw (6.3,-4.9)--(8.5,-4.9);
\node[inner sep=0] at (7.4,-5.5) {\(1+28\)};
\node[anchor=west,inner sep=0] at (9.3,-5.5) {\(\ldotp\,\ldotp\,\ldotp\)};
\end{tikzpicture}
\end{center}
\noindent und andere.
\par\noindent\hfill[1796] Mai. 24.\quad G[ottingae]

\medskip\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\indent In sein Exemplar von \textsc{Lamberts} \textit{Tafeln} hat \textsc{Gauss} die Umformung der divergenten Reihe
\begin{equation*}\tag*{(1)}
1-mx+m.\overline{m+n}xx-m.\overline{m+n}.\overline{m+2n}x^3+\text{ etc. bis ins Unendliche}
\end{equation*}
\noindent in den Kettenbruch
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.2) {\(1+\)};
\node[inner sep=0] at (2.2,-1.2) {\(mx\)};
\draw (1.2,-1.7)--(3.3,-1.7);
\node[inner sep=0] at (2.2,-2.4) {\(1+\)};
\node[inner sep=0] at (4.5,-2.4) {\(nx\)};
\draw (3.5,-2.9)--(6.2,-2.9);
\node[inner sep=0] at (4.5,-3.6) {\(1+\)};
\node[inner sep=0] at (7.6,-3.6) {\((m+n)x\)};
\draw (5.8,-4.1)--(9.4,-4.1);
\node[inner sep=0] at (7.6,-4.8) {\(1+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\noindent eingetragen, die \textsc{Euler} zuerst in seiner Abhandlung \textit{De seriebus divergentibus}, Novi Comment. Acad. Petrop. \textbf{5} (1754/55) 1760, S. 205, siehe besonders S. 232, als Verallgemeinerung der analogen Umformung der Reihe
\begin{equation*}\tag*{(1a)}
1-1x+1.2x^2-1.2.3x^3+1.2.3.4x^4-\ldotp\,\ldotp\,\ldotp\text{ bis ins Unendliche}
\end{equation*}
\noindent behandelt hatte\footnote{\textsc{Euler} ist später auf jene Reihe (1) in einer besonderen Abhandlung (Nova Acta Acad. Petrop. \textbf{2} (1784) 1788, S. 36) zurückgekommen. Auf die »Summation« der Reihe (1a) für \(x=1\) bezieht sich die oben auf S. 382 abgedruckte Aufzeichnung von \textsc{Gauss}; vgl. die zugehörige Bemerkung auf S. 385. Die Umformung der Reihe (1) in den Kettenbruch gibt \textsc{Gauss} auch im art. 14. der \textit{Disquisitiones circa seriem}, 1812, Werke III, S. 138, Gl. [86].}. Den \textsc{Euler}'schen Gedanken der Umformung einer divergenten Reihe in einen Kettenbruch wendet \textsc{Gauss} in unserer Tagebuchaufzeichnung auf zwei Beispiele an. Bei beiden erweist sich aber nicht nur die Reihe, sondern auch der Kettenbruch als divergent. Auf das erste Beispiel kommen wir in der Bemerkung zu der Aufzeichnung Nr. 58 vom 16. Februar 1797 zurück, in Bezug auf das zweite Beispiel ist Folgendes zu bemerken.

\indent An der erwähnten Stelle in \textsc{Gauss}' Exemplar der \textsc{Lambert}'schen Tafeln findet sich auch die Umformung:
\begin{equation*}\tag*{(2)}
x-axx+abx^3-abcx^4+\text{etc.}
\end{equation*}
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.8,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.5) {\(\dfrac1x\)};
\node[inner sep=0] at (.9,-1.5) {\(+\)};
\node[inner sep=0] at (2.2,-1.5) {\(1\)};
\draw (1.2,-2)--(3.3,-2);
\node[inner sep=0] at (2.2,-3) {\(\dfrac1a\)};
\node[inner sep=0] at (3.1,-3) {\(+\)};
\node[inner sep=0] at (4.7,-3) {\(1\)};
\draw (3.7,-3.5)--(7.7,-3.5);
\node[inner sep=0] at (5.2,-4.7) {\(\dfrac{a}{b-a}\dfrac1x\)};
\node[inner sep=0] at (7.5,-4.7) {\(+\)};
\node[inner sep=0] at (9.2,-4.7) {\(1\)};
\draw (8.2,-5.2)--(12.8,-5.2);
\node[inner sep=0] at (10,-6.4) {\(\dfrac{(b-a)^2}{ab(c-b)}\)};
\node[inner sep=0] at (12.5,-6.4) {\(+\)};
\node[inner sep=0] at (14.3,-6.4) {\(1\)};
\draw (13.3,-6.9)--(18.5,-6.9);
\node[inner sep=0] at (17,-9.1) {\(\dfrac{ab(c-b)^2\dfrac1x}{(b-a)\{cd(b-a)-bc(c-a)+ab(c-b)\}}\)};
\node[anchor=west,inner sep=0] at (28,-9.1) {\(+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\par\vfill\noindent\hfill62\textsuperscript{*}
\par\endgroup

\clearpage\SourceLeaf{521}\ArithmeticHead{492}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\noindent Mit Hilfe dieser Formel kann für
\[
a=2^1-1,\quad b=2^2-1,\quad c=2^3-1,\quad\ldotp\,\ldotp\,\ldotp
\]
\noindent das Beispiel unserer Tagebuchaufzeichnung berechnet werden. Setzt man allgemein
\begin{equation*}\tag*{(3)}
c_0x-c_1x^2+c_2x^3-c_3x^4+\ldotp\,\ldotp\,\ldotp\text{ bis ins Unendliche}
\end{equation*}
\begin{center}
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.north)]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.6) {\(\dfrac{a_1}{x}\)};
\node[inner sep=0] at (1,-1.6) {\(+\)};
\node[inner sep=0] at (2.5,-1.6) {\(1\)};
\draw (1.5,-2.1)--(3.5,-2.1);
\node[inner sep=0] at (2.5,-2.9) {\(a_2+\)};
\node[inner sep=0] at (4.7,-2.9) {\(1\)};
\draw (3.7,-3.4)--(5.8,-3.4);
\node[inner sep=0] at (4.7,-4.5) {\(\dfrac{a_3}{x}\)};
\node[inner sep=0] at (5.8,-4.5) {\(+\)};
\node[inner sep=0] at (7.7,-4.5) {\(1\)};
\draw (6.7,-5)--(10,-5);
\node[inner sep=0] at (8.4,-5.8) {\(a_4+\text{etc.}\)};
\end{tikzpicture}
\qquad
\begin{tikzpicture}[x=1em,y=1em,baseline=(current bounding box.north)]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(b_0\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.6) {\(\dfrac1x\)};
\node[inner sep=0] at (1,-1.6) {\(+\)};
\node[inner sep=0] at (2.5,-1.6) {\(b_1\)};
\draw (1.5,-2.1)--(3.6,-2.1);
\node[inner sep=0] at (2.5,-2.9) {\(1+\)};
\node[inner sep=0] at (4.7,-2.9) {\(b_2\)};
\draw (3.7,-3.4)--(5.8,-3.4);
\node[inner sep=0] at (4.7,-4.5) {\(\dfrac1x\)};
\node[inner sep=0] at (5.8,-4.5) {\(+\)};
\node[inner sep=0] at (7.3,-4.5) {\(b_3\)};
\draw (6.3,-5)--(8.5,-5);
\node[inner sep=0] at (7.3,-5.8) {\(1+\)};
\node[inner sep=0] at (9.7,-5.8) {\(b_4\)};
\draw (8.6,-6.3)--(12,-6.3);
\node[inner sep=0] at (10.3,-7.4) {\(\dfrac1x+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\noindent so ist
\begin{equation*}\tag*{(4)}
b_0=c_0=\frac1{a_1},\quad b_1=\frac1{a_1a_2},\quad b_2=\frac1{a_2a_3},\quad\ldotp\,\ldotp\,\ldotp,\quad b_m=\frac1{a_ma_{m+1}},\quad\ldotp\,\ldotp\,\ldotp
\end{equation*}
\noindent und zur Bestimmung der \(a_2,a_3,\ldotp\,\ldotp\,\ldotp\) dienen die bekannten Formeln\footnote{Siehe z. B. T.-J. \textsc{Stieltjes}, \textit{Recherches sur les fractions continues}, Annales de la Faculté des Sciences de Toulouse \textbf{8}, 1894, Abhandlung J., S. 26.}
\begin{equation*}\tag*{(5)}
a_{2n}=\frac{A_n^2}{B_nB_{n-1}},\quad a_{2n+1}=\frac{B_n^2}{A_nA_{n+1}}\qquad(n=1,2,3,\ldotp\,\ldotp\,\ldotp),
\end{equation*}
\noindent wobei \(A_0,B_0\) gleich 1 sind und für \(n\geqq1\) die Determinantendarstellungen
\begin{equation*}\tag*{(6)}
A_n=|c_{i+k-2}|,\quad B_n=|c_{i+k-1}|\qquad(i,k=1,2,\ldotp\,\ldotp\,\ldotp,n)
\end{equation*}
\noindent gelten. Für das \textsc{Gauss}'sche Beispiel, d. h. für
\begin{equation*}\tag*{(7)}
c_0=1,\quad c_k=1(2-1)(2^2-1)\ldotp\,\ldotp\,\ldotp(2^k-1)\qquad(k=1,2,3,\ldotp\,\ldotp\,\ldotp)
\end{equation*}
\noindent findet man\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Die Berechnung der Determinanten \(A_n,B_n\) gestaltet sich am einfachsten, wenn man beachtet, dass für die Determinanten
\[
(\nu,n)=|c_{\nu+i+k-2}|\qquad(i,k=1,2,\ldotp\,\ldotp\,\ldotp,n)
\]
die Rekursionsformel
\[
(\nu,n)=c_\nu.c_{n-1}\,2^{(n-1)\nu+\frac12n(n-1)}(\nu+1,n-1)
\]
gilt, aus der sich sofort
\[
\begin{aligned}
(\nu,n)={}&c_\nu c_{\nu+1}\ldotp\,\ldotp\,\ldotp c_{\nu+n-1}c_{n-1}c_{n-2}\ldotp\,\ldotp\,\ldotp c_1\,.
\\[-2pt]&2^{\frac12n(n-1)(n+\nu-1)-\frac16(n-2)(n-1)n}
\end{aligned}
\]
ergibt. Man hat dann
\[
A_n=(0,n),\quad B_n=(1,n).
\]
}\endgroup\ die Werte
\begin{equation*}\tag*{(8)}
a_{2n}=\frac1{2^n-1},\quad a_{2n+1}=\frac1{2^n}\qquad(n=1,2,3,\ldotp\,\ldotp\,\ldotp),
\end{equation*}
\noindent also in Übereinstimmung mit den Angaben von \textsc{Gauss}:
\[
b_0=1,\quad b_1=1,\quad b_2=2,\quad b_3=6,\quad b_4=12,\quad b_5=28
\]
\noindent und allgemein
\[
b_{2n}=2^{2n}-2^n,\quad b_{2n+1}=2^n(2^{n+1}-1).
\]
\par\endgroup

\clearpage\SourceLeaf{522}\ArithmeticHead{493}{R}{1796 MAI. 24—1796 MAI. 31.}
\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\noindent Aus der Konvergenz der mit den Werten (8) gebildeten Reihe \(\displaystyle\sum_{k=1}^{\infty}a_k\) folgt nach M. A. \textsc{Stern}\footnote{Siehe \textsc{Stern}, \textit{Über die Kennzeichen der Convergenz eines Kettenbruchs}, \textsc{Crelles} Journal für Mathem. \textbf{37}, 1848, S. 255, besonders S. 260.} die \textls[120]{Divergenz} des mit eben diesen Werten gebildeten Kettenbruchs für jeden Wert von \(z=\dfrac1x\). Für \(z=1\) ergibt sich das \textsc{Gauss}'sche Beispiel. Da die \(a_k\) positiv sind, ist die Theorie von \textsc{Stieltjes}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Siehe a. a. O. S. 36 ff.}\endgroup auf den divergenten Kettenbruch anwendbar.
\par\noindent\hfill\textsc{Schlesinger}.
\par\endgroup

\NumberedItem{8}
\indent Die einfache Skala ist bei auf verschiedene Weise rekurrenten Reihen eine ähnliche Funktion zweiten Grades der Komponentenskalen.
\par\noindent\hfill[1796] 26. Mai.

\medskip\begingroup\small
\indent Ist \(G(x)\) eine ganze rationale Funktion von \(x\) vom \((n-1)\)-ten oder einem niedrigeren Grad und entwickelt man
\[
\frac{G(x)}{1-a_1x-a_2x^2-\ldotp\,\ldotp\,\ldotp-a_nx^n}
\]
\noindent in die unendliche Reihe \(s_0+s_1x+s_2x^2+\ldotp\,\ldotp\,\ldotp\), so ist
\[
s_{n+t}=a_1s_{n+t-1}+a_2s_{n+t-2}+\ldotp\,\ldotp\,\ldotp+a_ns_t\qquad(t=0,1,2,\ldotp\,\ldotp\,\ldotp).
\]
\noindent Eine solche Reihe nennt A. \textsc{de Moivre} (\textit{Miscellanea analytica de seriebus et quadraturis}, Londini 1730, S. 27, siehe auch schon Philosophical Transactions, London 1722, S. 162) \textls[120]{rekurrent} und bezeichnet die Zahlen \(a_1,a_2,\ldotp\,\ldotp\,\ldotp,a_n\) als \textls[120]{Index} oder \textls[120]{Relationsskala}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Vgl. auch die Kapitel IV, XIII und XVII in \textsc{Eulers} \textit{Introductio in analysin infinitorum} I, Lausannae 1748, wo \textsc{Moivre} angeführt und die Bezeichnung Skala verwendet wird, sowie vom selben Verfasser die \textit{Institutiones calculi differentialis} I, 1755, § 46, L. Euleri Opera omnia, ser. I, vol. 10, S. 45.}\endgroup. Sowohl hier als auch in den Aufzeichnungen Nr. 10 und Nr. 20, die sich auf denselben Gegenstand beziehen, denkt sich \textsc{Gauss} anscheinend den Nenner in Faktoren zerlegt und die zum Nenner gehörige \textls[120]{einfache} Skala aus den zu den Faktoren gehörigen Skalen \textls[120]{zusammengesetzt}. Hier in Nr. 8, wo von einer Funktion zweiten Grades die Rede ist, hat er vermutlich die Zerlegung des Nenners in zwei Faktoren im Auge, während sich Nr. 20 auf den Fall von drei oder mehr Faktoren beziehen könnte. Die Zerlegung des Nenners in ein Produkt von Faktoren ersten Grades und die Entwicklung der Kehrwerte dieser Faktoren in geometrische Reihen kommen im art. 1. der aus dem Nachlass herausgegebenen \textit{Theoria interpolationis methodo nova tractata} (Werke III, S. 265) vor. Ein Beispiel für eine rekurrente Reihe mit \(n=2,\ a_1=\frac12,\ a_2=-\frac12\) findet sich im art. 4. des nachgelassenen Bruchstücks \textit{Grundbegriffe der Lehre von den Reihen} (oben S. 393).
\par\noindent\hfill\textsc{Klein. Loewy.}
\par\endgroup

\NumberedItem{9}
\indent Vergleiche der in Primzahlen und Teilern enth[altenen] Unendlichkeiten.
\par\noindent\hfill[1796] 31. Mai.\quad G[ottingae]

\medskip\begingroup\small
\indent Diese Aufzeichnung sowie Nr. 13 vom 19. Juni 1796 beziehen sich wohl auf die oben S. 11, 12 abgedruckten Einträge in \textsc{Schulzes} \textit{Tafeln}, die auf Mai 1796 datiert sind.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\clearpage\SourceLeaf{523}\ArithmeticHead{494}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{10}
\indent Skala für den Fall, dass die Glieder einer Reihe Produkte oder sogar beliebige Funktionen der Glieder beliebig vieler Reihen sind.
\par\noindent\hfill[1796] 3. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Vgl. die Bemerkung zu Nr. 8.
\par\endgroup

\NumberedItem{11}
\indent Formel für die Summe der Teiler einer beliebigen zusammengesetzten Zahl:
\[
\text{allge[meines] P[rodukt]}\ \frac{a^{n+1}-1}{a-1}.
\]
\par\noindent\hfill[1796] 5. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent Diese Notiz formuliert den Satz, dass für eine Zahl \(N\), deren Zerlegung in Primzahlpotenzen \(\Pi a^n\) lautet, die Summe der Teiler von \(N\) durch das Produkt (Produkt)
\[
\Pi\frac{a^{n+1}-1}{a-1}
\]
\noindent dargestellt wird.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\NumberedItem{12}
\indent Summe der Perioden, wobei alle Zahlen unterhalb des Moduls als Elemente gewählt werden:
\[
\text{allg[emeines] Prod[ukt]}\ ((n+1)a-na)a^{n-1}
\]
\par\noindent\hfill[1796] 5. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent Der Ausdruck Periode hat hier sicher die gleiche Bedeutung wie in den \textit{Disquisitiones arithmeticae} art. 46, Werke I, S. 39. Ist \(N\) teilerfremd zu \(p\) und \(d\) der Exponent, zu dem \(N\) modulo \(p\) gehört, oder allgemeiner derjenige, für den
\[
N^d\equiv1\ (\mathrm{mod.}\,p)
\]
\noindent gilt, so nennt dort \textsc{Gauss} die Potenzen
\[
1,\ N,\ N^2,\ \ldotp\,\ldotp\,\ldotp,\ N^{d-1}
\]
\noindent oder ihre Reste modulo \(p\) eine Periode. Die Wendung »wobei alle Zahlen unterhalb des Moduls als Elemente gewählt werden« zeigt, dass in unserer Aufzeichnung der Modul \(p\) als Primzahl gedacht ist. Nun gibt es für die \textls[120]{Summe} aller dieser Perioden, auch wenn ihre einzelnen Glieder durch die Reste nach dem Modul \(p\) ersetzt werden, keinen Ausdruck, der dem angedeuteten Produkt ähnelt. Würde unter \textls[120]{Periode} nur die Anzahl ihrer Glieder verstanden, so wäre die Summe der Perioden, da \(\varphi(d)\) Zahlen zum Exponenten \(d\) gehören, die auf alle Teiler \(d\) von \(p-1\) bezogene Summe \(\sum d.\varphi(d)\), für die man, wenn man in Primfaktoren zerlegt
\[
p-1=\Pi a^n
\]
\endgroup
\clearpage\SourceLeaf{524}\ArithmeticHead{495}{R}{1796 IUN. 3.—1796 IUN. 20.}
\begingroup\small
\noindent gedacht wird, den Ausdruck
\[
\Pi\frac{a^{2n+1}+1}{a+1}
\]
\noindent erhält. Zieht man nur die voneinander verschiedenen Perioden in Betracht, so ergibt sich (siehe die vorhergehende Nr. 11)
\[
\sum d=\Pi\frac{a^{n+1}-1}{a-1};
\]
\noindent beides stimmt nicht. Versteht man aber den Ausdruck \textls[120]{Summe} im Sinne von \textls[120]{Gesamtheit} oder \textls[120]{Anzahl}, so würde unsere Notiz nichts anderes ausdrücken als den Satz (\textit{Disquis. arithm.} art. 39., Werke I, S. 31)
\[
\sum\varphi(d)=p-1=\Pi a^n,
\]
\noindent was, wenn die Formel von \textsc{Gauss} richtig geschrieben ist, mit ihr übereinstimmen würde; doch wäre dann die Form, die dem Faktor des Produkts gegeben wurde, sehr merkwürdig.

\indent Wahrscheinlich liegt aber hier ein Schreibfehler vor und der Faktor soll
\[
((n+1)a-n)a^{n-1}
\]
\noindent lauten. Bildet man nämlich für alle Reste modulo \(p\) oder, was auf dasselbe hinauskommt, für alle Exponenten \(k=1,2,\ldotp\,\ldotp\,\ldotp,p-1\) und für eine Primitivwurzel \(g\) von \(p\) die Potenzen
\[
1,\ g^k,\ g^{2k},\ \ldotp\,\ldotp\,\ldotp,\ g^{(p-2)k},
\]
\noindent so erscheint für die \(\varphi(d)\) Werte von \(k\), die zum Teiler \(d\) von \(p-1\) teilerfremd sind, jeweils eine \(d\)-gliedrige Periode \(\delta=\dfrac{p-1}{d}\)-mal, und man erhält so eine \textls[120]{Summe} — im Sinne von Gesamtheit oder Anzahl — von
\[
\sum_{d\delta=p-1}\varphi(d).\delta
\]
\noindent Perioden. Hier ist aber
\[
\begin{aligned}
\sum_{d\delta=p-1}\varphi(d).\delta
&=(p-1)\Pi\left(1+\frac{a-1}{a}+\frac{a(a-1)}{a^2}+\ldotp\,\ldotp\,\ldotp+\frac{a^{n-1}(a-1)}{a^n}\right)\\
&=\Pi a^n.\Pi\left(1+n\frac{a-1}{a}\right)\\
&=\Pi((n+1)a-n)a^{n-1}.
\end{aligned}
\]
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\NumberedItem{13}
\indent Verteilungsgesetze.
\par\noindent\hfill[1796] 19. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Vgl. die Bemerkung zu Nr. 9.
\par\endgroup

\NumberedItem{14}
\indent Summen der Teiler im Unendlichen \(=\dfrac{\pi\pi}{6}.\)Sum[me] der Zah[len].
\par\noindent\hfill[1796] 20. Iun.\quad G[ottingae]
\par\medskip\begingroup\small
\indent Vgl. die Notiz Nr. 31 vom 6. September 1796 und die oben S. 14 abgedruckte Aufzeichnung aus den \textit{Exercitationes Mathematicae} sowie die zugehörigen Bemerkungen oben S. 17, 18.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{525}\ArithmeticHead{496}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{15}
\indent Ich habe begonnen, über die (bei den Formen der Teiler quadr[atischer] Formen) verbundenen Multiplikatoren nachzudenken.
\par\noindent\hfill[1796] 22. Iun.\quad G[ottingae]

\medskip\begingroup\small
\indent Vgl. Werke I, S. 476, wo zur Überschrift des fünften Abschnitts der \textit{Disquisitiones arithmeticae} »Über die Formen und unbestimmten Gleichungen zweiten Grades« vermerkt ist: Seit Iun. 22. 1796. Bezüglich der Begriffe »verbundene Multiplikatoren« und »Form der Teiler« vgl. die oben S. 80 abgedruckte Aufzeichnung, wo im ersten Satz von \textls[120]{Formen der Divisoren} und im art. 1. von \textls[120]{verbundenen}, im art. 4. von \textls[120]{zusammenhängenden} Multiplikatoren die Rede ist, sowie die zugehörigen Bemerkungen S. 83.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{16}
\indent Ein neuer Beweis des goldenen Satzes, vom früheren himmelweit verschieden und dabei nicht wenig elegant.
\par\noindent\hfill[1796] 27. Iun.

\medskip\begingroup\small
\indent Vgl. Werke I, S. 476, Bemerkung zum art. 262. der \textit{Disquisitiones arithmeticae}, wo indes als Datum für die Auffindung dieses zweiten Beweises des quadratischen Reziprozitätsgesetzes, in Übereinstimmung mit \textsc{Gauss}' eigener Notiz in seinem Handexemplar der \textit{Disquisitiones arithmeticae}, 1796, Juli 27. angegeben ist. Aus der Reihenfolge der Nummern 15, 16, 17 des \textit{Tagebuchs} ergibt sich aber, dass Juli ein Schreibfehler ist. Wegen der Bezeichnung des Reziprozitätsgesetzes der quadratischen Reste als »goldener Satz« vgl. den Artikel 17 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 44, 45.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{17}
\indent Jede Zerlegung der Zahl \(a\) in drei \(\square\) liefert eine in drei \(\square\) zerlegbare Form.
\par\noindent\hfill[1796] 3. Iul.

\medskip\begingroup\small
\indent Man vgl. zu dieser und zu der folgenden Nr. 18 die oben S. 78 abgedruckte Aufzeichnung aus dem \textsc{Leiste}, ferner den Artikel 12 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 29, 30. Unter dem Zeichen \(\square\) ist eine Quadratzahl bzw. das Quadrat einer Linearform, unter \textls[120]{Form} ohne Zweifel eine \textls[120]{binäre} quadratische Form zu verstehen; somit weist diese Notiz schon auf die allgemeinen Ergebnisse hin, die im art. 280. der \textit{Disquisitiones arithmeticae}, Werke I, S. 318 dargestellt sind.
\par\noindent\hfill\textsc{Bachmann}.
\par\endgroup

\clearpage\SourceLeaf{526}\ArithmeticHead{497}{R}{1796 IUN. 22.—1796 IUL.}
\par\medskip\Needspace{4\baselineskip}\begin{center}[18.\footnotemark]\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zwischen den Notizen Nr. 17 und Nr. 18 steht in der Handschrift noch eine Aufzeichnung, die \textsc{Gauss} durchgestrichen hat und die darum nur schwer lesbar ist (vgl. die Nachbildung). Sie lautet wie folgt:]
\begin{center}[17a.]\end{center}
\indent Die Summe dreier fortlaufend proportionaler Quadrate kann niemals eine Primzahl sein: Wir kennen ein augenfälliges Beispiel, und dies scheint stimmig. Vertrauen wir darauf.
\par\noindent\hfill[1796] 9. Iul.
\par\medskip\indent Wenn die drei Quadrate ganzer Zahlen \(x^2,y^2,z^2\) in fortlaufender Proportion stehen, ist
\[
x:y:z=1:\frac{m}{n}:\frac{m^2}{n^2}.
\]
\noindent Als Summe der drei Quadrate ergibt sich also die zerlegbare Form
\[
m^4+m^2n^2+n^4=(m^2+mn+n^2)(m^2-mn+n^2),
\]
\noindent die \textls[120]{im Allgemeinen} keine Primzahl darstellt. Vielleicht hat \textsc{Gauss} zunächst die Möglichkeit
\[
m^2+mn+n^2=p,\quad m^2-mn+n^2=1
\]
\noindent übersehen, die für \(m=n=1,\ p=3\) eintritt. Bei dem »augenfälligen Beispiel« war wohl für \(m\) oder \(n\) eine von Eins verschiedene ganze Zahl genommen worden.
\par\noindent\hfill\textsc{Bachmann.}}
\endgroup
\indent {Heureka!} Zahl\(=\triangle+\triangle+\triangle\).
\par\noindent\hfill[1796] 10. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent Vgl. die Bemerkung zu der Nr. 17; es soll zum Ausdruck gebracht werden, dass jede Zahl als Summe von drei Dreieckszahlen dargestellt werden kann.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{19}
\indent Eulersche Bestimmung der Formen, in denen zusammengesetzte Zahlen mehr als einmal enthalten sind.
\par\noindent\hfill[1796 Iul.\quad Gottingae]

\medskip\begingroup\small
\indent Gemeint sind hier jedenfalls die Methoden, die \textsc{Euler} für die Entscheidung der Frage angegeben hat, ob eine vorgegebene Zahl der Form \(4n+1\) eine Primzahl ist oder nicht; siehe die §§ 40—43 der Abhandlung \textit{De numeris, qui sunt aggregata duorum quadratorum}, Novi Comm. Acad. Petropol. \textbf{4} (1752/53) 1758, S. 3—40, insbesondere S. 29 ff.\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{L. Euleri Opera omnia, series I, vol. 2, S 295. Vgl. auch noch die Abhandlung \textit{Quomodo numeri praemagni sint explorandi, utrum sint primi nec ne}, Novi Comm. Acad. Petrop. \textbf{13} (1768) 1769, S. 67—88, Opera omnia, ser. I, vol. 3, S. 112.}\endgroup\ und \textit{Extrait d’une lettre de M. Fuss à M. Béguelin}, Nouv. Mémoires de l’Académie de Berlin (1776) 1779, S. 340—346\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{L. Euleri Opera omnia, ser. I, vol. 3, S. 421; diese Note ist ein ausführlicher Bericht über den Inhalt der erst nach \textsc{Eulers} Tod veröffentlichten, 1801 erschienenen Abhandlung \textit{De formulis speciei \(mxx+nyy\) ad numeros primos explorandos idoneis, earumque mirabilibus proprietatibus}, Nova Acta Acad. Petrop. \textbf{12} (1794) 1801, S. 22—46, die \textsc{Gauss} also im Juli 1796 nicht gekannt haben kann.}\endgroup. Im \textsc{Leiste} finden sich an mehreren Stellen nach diesen Methoden ausgeführte Rechnungen, so heißt es z. B. bei S. 48:
\par\endgroup
\par\smallskip\noindent\small X 1.\hfill 63\normalsize

\clearpage\SourceLeaf{527}\ArithmeticHead{498}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\indent Zu zerlegen: 283009 in zwei Quadrate
\[
4225+528^2,
\]
\noindent also Primzahl.
\par\noindent\hfill\textsc{Stäckel. Schlesinger.}
\par\endgroup

\NumberedItem{20}
\indent Prinzipien für die Bildung der Skalen von Reihen, die in wechselnder Weise rekurrent sind.
\par\noindent\hfill[1796] 16. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent Vgl. die Bemerkung zu der Nr. 8. Dass \textsc{Gauss} sich auch noch im folgenden Monat mit rekurrenten Reihen beschäftigt hat, zeigt der vom 28. August 1796 datierte art. [3.] der \textit{Exercitationes mathem.}, oben S. 139.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{21}
\indent Die Eulersche Methode zum Beweis der Beziehung zwischen den Rechtecken aus den Abschnitten sich schneidender Geraden bei Kegelschnitten, auf alle Kurven angewandt[\footnotemark].
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht \textls[120]{applicatum}.]}\endgroup
\par\noindent\hfill[1796] 31. Iul.\quad Gott[ingae]

\medskip\begingroup\small
\indent \textsc{Euler} gibt in der \textit{Introductio in analysin infinitorum}, Lausannae 1748, II, § 92, 93 einen einfachen Beweis für den im Wesentlichen schon von \textsc{Apollonius} (Buch 3, § 17, 19, 22) erkannten Satz: Werden durch einen Punkt \(O\) zwei Geraden gezogen, die einen Kegelschnitt in den Punkten \(A,\ B\) und \(A',\ B'\) treffen, so hat, wenn nur die Geraden ihre Richtung beibehalten, das Verhältnis der Produkte \(OA.OB\) und \(OA'.OB'\) für alle Lagen von \(O\) denselben Wert. Dass der Beweis sich auf Kurven höherer Ordnung übertragen lässt, ist \textsc{Euler} nicht entgangen; an einer späteren Stelle der \textit{Introductio} hat er dies für die Kurven dritter Ordnung ausführlich dargelegt und sagt dann (§ 247): Und eine ähnliche Eigenschaft wird den Linien vierter, fünfter und höherer Ordnungen zukommen.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{22}
\indent \(a^{2^n\mp1\,(p)}\equiv1\) stets zu lösen, steht in der Macht.
\par\noindent\hfill[1796] Aug. 3.\quad Gott[ingae]

\medskip\begingroup\small
\indent Diese Aufzeichnung besagt vermutlich, dass \textsc{Gauss}, wenn \(p\) eine Primzahl der Form \(2^n\mp1\) ist, die Funktion \(x^p-1\) in Bezug auf einen Primzahlmodul in ihre Primfunktionfaktoren zu zerlegen vermochte. Vgl. \textit{Analysis Residuorum}, Werke II, S. 229 und S. 199—211; S. 209 wird der Fall \(p=31=2^5-1\) modulo 331 behandelt.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{528}\ArithmeticHead{499}{R}{1796 IUL.—1796 AUG. 18.}
\NumberedItem{23}
\indent Ich habe erkannt, wie die Begründung des goldenen Lehrsatzes eingehender zu untersuchen ist, und mache mich daran, wobei ich versuche, über quadratische Gleichungen hinauszugehen. Auffindung von Formeln, die sich stets durch Primzahlen: \({}^{n}\!\surd1\) (arithmetisch) teilen lassen.
\par\noindent\hfill[1796] Aug. 13.\quad Ebenda [Gottingae]

\medskip\begingroup\small
\indent Siehe Werke II, S. 230. Gemeint sind die Ausdrücke \(x^\pi-1\), für die \(p^n\equiv1\ (\mathrm{mod.}\,\pi)\). — Im letzten Satz des Textes steht in der Handschrift \textls[120]{qui} statt \textls[120]{quae}.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{24}
\indent Nebenbei \((a+b\sqrt{-1})^{m+n\sqrt{-1}}\) entwickelt.
\par\noindent\hfill[1796 Aug.] 14.

\medskip\begingroup\small
\indent Zu S. 111 bei \textsc{Leiste} findet sich eine Aufzeichnung: »\textit{Canon quantitatum imaginariarum exponentialium}« mit Ausdrücken für \(a^{\surd-1}\) und \((a+b\surd-1)^{n\surd-1}\).
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{25}
\indent Das Wesentliche der Sache ist nun verstanden. Es bleibt noch, die Einzelheiten abzusichern.
\par\noindent\hfill[1796 Aug.] 16.\quad G[ottingae]

\medskip\begingroup\small
\indent Da diese Aufzeichnung, ebenso wie die Nummern 22, 23, 26, 27, in der Handschrift rot (in der Nachbildung im Halbton) unterstrichen ist, bezieht sie sich wahrscheinlich auf einen der in den genannten Nummern behandelten arithmetischen Gegenstände, während die Nr. 24 nur eine beiläufig (nebenbei) gemachte Bemerkung darstellt.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{26}
\indent \((a^p)\equiv(a)\ \mathrm{mod.}\,p,\ a\) eine in beliebiger Weise irrationale Wurzel einer beliebigen Gleichung.
\par\noindent\hfill[1796 Aug.] 18.\quad [Gottingae]

\medskip\begingroup\small
\indent Dies ist der Satz, der im art. 350. der \textit{Analysis Residuorum}, Werke II, S. 224, in der Form
\[
(P,\rho^\tau)\equiv P\ (\mathrm{mod.}\,\tau)
\]
\noindent ausgesprochen ist. Hier bedeutet also \((a)\) eine ganzrationale Funktion von \(x\), die für \(x=a\) verschwindet, und entsprechend \((a^p)\) die Funktion, deren Wurzeln die \(p\)-ten Potenzen der Wurzeln der ersten Funktion sind; \(p\) Primzahl.
\par\noindent\hfill\textsc{Dedekind. Bachmann.}
\par\endgroup
\par\smallskip\noindent\hfill 63\textsuperscript{*}

\clearpage\SourceLeaf{529}\ArithmeticHead{500}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{27}
\indent Sind \(P,Q\) unbek[annte] alg[ebraische] Funktionen einer unbestimmten Größe, so gibt es:
\[
tP+uQ=1
\]
\noindent sowohl in der Buchstabenalgebra als auch in der Zahlenalgebra.
\par\noindent\hfill[1796 Aug.] 19.\quad G[ottingae]

\medskip\begingroup\small
\indent Siehe für die Zahlenalgebra (Zahlentheorie) \textit{Analysis Residuorum}, art. 335., Werke II, S. 215, für die Buchstabenalgebra oder symbolische Algebra (Buchstabenrechnung) \textit{Demonstratio nova etc.}, 1816, art. 2., Werke III, S. 35.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\NumberedItem{28}
\indent Die Potenzsummen der Wurzeln einer gegebenen Gleichung werden nach einem sehr einfachen Gesetz durch die Koeffizienten der Gleichung ausgedrückt (zusammen mit einigen anderen geometr[ischen] Gegenständen in den Exerc[itationibus]).
\par\noindent\hfill[1796 Aug.] 21.\quad G[ottingae]

\medskip\begingroup\small
\indent Vgl. die Bemerkung zu Nr. 6, oben S. 490. Der art. [2.] der dort angeführten Leiste-Aufzeichnung (oben S. 128) zeigt, dass es sich hier um die \textls[120]{explizite} Darstellung der Potenzsummen der Wurzeln durch die Koeffizienten einer algebraischen Gleichung handelt. Für \(n=1,2,3,4\) finden sich diese Formeln bei \textsc{Albert Girard} in der \textit{Invention nouvelle en l’Algèbre}, Amsterdam 1629 (neue Ausgabe Leyden 1884); die allgemeine Darstellung mit dem von \textsc{Gauss} gefundenen Bildungsgesetz gibt \textsc{Waring} in den \textit{Miscellanea analytica de aequationibus algebraicis etc.}, Cambridge 1762\footnote{Vgl. hierzu L. \textsc{Saalschütz}, Bibliotheca mathematica (3) \textbf{9}, 1908, S. 65.}. In \textsc{Eulers} \textit{Introductio in analysin infinitorum}, Lausannae 1748, Buch I, § 166, S. 128, findet man bloß die \textsc{Newton}’schen Formeln, die keine unabhängige, sondern nur eine rekursive Darstellung der Potenzsummen geben. In der Abhandlung \textit{Observationes circa radices aequationum}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Novi Comm. Acad. Petrop. \textbf{15} (1770) 1771, S. 51.}\endgroup\ hat auch \textsc{Euler} eine unabhängige Darstellung der Potenzsummen abzuleiten versucht, doch ist er zu keinem so übersichtlichen Bildungsgesetz gelangt, wie es bei \textsc{Waring} und \textsc{Gauss} vorliegt. Wie wenig bekannt \textsc{Warings} Darstellung geblieben war, geht u. a. daraus hervor, dass von ihr in \textsc{Klügels} \textit{Mathematischem Wörterbuch} I, Leipzig 1803, wo auf S. 467 und 507 (fälschlich als 495 nummeriert) die \textsc{Newton}’schen und die expliziten \textsc{Girard}’schen Formeln behandelt werden, nicht die Rede ist. Auch die im art. [1.] der Leiste-Aufzeichnung (oben S. 127) angegebene explizite Darstellung der Gleichungskoeffizienten durch die Potenzsummen findet sich bei \textsc{Waring} a. a. O., und zwar gibt \textsc{Waring} die allgemeinen Formeln für ein beliebiges \(n\), während \textsc{Gauss} sich auf die ersten vier Koeffizienten beschränkt.

\indent Die in unserer Tagebuchnotiz erwähnten \textit{Exercitationes Mathematicae}, die oben S. 138 abgedruckt sind, enthalten bei den artt. [1.], [2.] in der Tat dieselbe Datumsangabe: 21. August 1796.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\clearpage\SourceLeaf{530}\ArithmeticHead{501}{R}{1796 AUG. 19—1796 SEPT. 2.}
\NumberedItem{29}
\indent Summation der unendlichen Reihe
\[
1+\frac{x^n}{1\ldotp\,\ldotp\,\ldotp n}+\frac{x^{2n}}{1\ldotp\,\ldotp\,\ldotp2n}\ \text{etc.}
\]
\noindent\hfill am selb[en Tag, 1796 Aug. 21.]

\medskip\begingroup\small
\indent Die Reihe erfüllt die Differentialgleichung
\[
\frac{d^n u}{dx^n}=u
\]
\noindent mit den Anfangsbedingungen, dass für \(x=0,\ u=1\) gilt und die ersten \(n-1\) Ableitungen gleich null sind. Daraus ergibt sich
\[
\sum_{\nu=0}^{\infty}\frac{x^{\nu n}}{(\nu n)!}=\frac1n\sum_{\kappa=1}^{n}e^{x\left(\cos\frac{2\kappa\pi}{n}+i\sin\frac{2\kappa\pi}{n}\right)};
\]
\noindent vgl. die Bemerkung zum art. [3.] der \textit{Exercitationes mathematicae}, oben S. 143, 144. Über Funktionen dieser Art, die \textsc{Hoene-Wronski} (\textit{Philosophie des Mathématiques}, Paris 1811) als \textls[120]{Sinus} beziehungsweise \textls[120]{Kosinus höherer Ordnung} bezeichnet hat, gibt es eine umfangreiche Literatur, die bei S. \textsc{Günther}, \textit{Die Lehre von den . . . Hyperbelfunktionen}, Halle 1881, und bei K. \textsc{Wallner}, Programm der K. Realschule Rothenburg o. T. 1913, zusammengestellt ist.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\par\medskip\Needspace{4\baselineskip}\begin{center}[30].\end{center}
\indent Bis auf einige Kleinigkeiten habe ich das Ziel mit Erfolg erreicht, näm[lich]: Gilt
\[
p^n\equiv1\ (\mathrm{mod}\,\pi),
\]
\noindent so setzt sich \(x^\pi-1\) aus Faktoren zusammen, deren Grad \(n\) nicht übersteigt, \textls[120]{und folglich ist die Bedingungsgleichung lösbar}; daraus habe ich zwei Bew[eise] des goldenen Lehr[satzes] abgeleitet.
\par\noindent\hfill[1796] Sept. 2.\quad G[ottingae]

\medskip\begingroup\small
\indent Siehe \textit{Analysis Residuorum} art. 360., Werke II, S. 230, sowie die Tagebuchnotizen Nr. 23 vom 13. August 1796 und Nr. 68 vom 21. Juli 1797. Die \textls[120]{Bedingungsgleichung} ist vermutlich dieselbe, die \textsc{Gauss} sonst \textls[120]{Hilfsgleichung} genannt hat; vgl. \textit{Analysis Residuorum} artt. 365. und 366., Werke II, S. 233, 234, wo sich die beiden Beweise des »goldenen Lehrsatzes« finden. Die \textls[120]{ausgenommenen Kleinigkeiten} sind die am Ende des art. 363., Werke II, S. 232 erwähnten Schwierigkeiten, die erst in der Tagebuchnotiz Nr. 68 als behoben vermerkt werden.
\par\noindent\hfill\textsc{Dedekind. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{531}\ArithmeticHead{502}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{31}
\indent Die Anzahlen der ungleichen Brüche, deren Nenner eine bestimmte Grenze nicht überschreiten, verhalten sich zur Anzahl aller Brüche, deren Zähl[er] oder Nenn[er] unterhalb derselben Grenze verschieden sind, im Unendlichen wie \(6:\pi\pi\).
\par\noindent\hfill[1796] Sept. 6.

\medskip\begingroup\small
\indent Vgl. die Bemerkung zu Nr. 14, oben S. 495.
\par\endgroup

\NumberedItem{32}
\indent Set[zt] man für \(\displaystyle\int\frac{dx}{\surd(1-x^3)}\) \(\Pi:x=z\) an und setzt \(x=\Phi:z\), so ergibt sich
\[
\begin{aligned}
\Phi:z={}&z-\frac18z^4+\frac1{112}z^7-\frac1{1792}z^{10}+\frac3{1792.52}z^{13}\\
&-\frac{3.185}{1792.52.14.15.16}z^{16}\ \ldotp\,\ldotp\,\ldotp
\end{aligned}
\]
\noindent\hfill[1796] Sept. 9.

\medskip\begingroup\small
\indent Vgl. den art. [5.] der \textit{Exercitationes mathematicae}, oben S. 140 und die zugehörige Anmerkung S. 144. Im Zähler des Koeffizienten von \(z^{16}\) muss es statt 185 heißen: 165\footnote{Der Koeffizient von \(z^{16}\) lautet nämlich, vgl. S. 140, letzte Zeile
\[
-\frac{1.3.3.5.5.9.9.11.11.15}{1.2.3.4.5.6.7.8.9.10.11.12.13.14.15}\mathpunct{\raisebox{.5ex}{\normalfont .}}
\]
}. Das hier betrachtete Integral kommt auch in der oben S. 152 abgedruckten Leiste-Aufzeichnung vor. In der in Werke VIII, S. 93, abgedruckten, aus dem Jahr 1800 stammenden Aufzeichnung untersucht \textsc{Gauss} die Umkehrung des Integrals \(\displaystyle\int\frac{dx}{\sqrt{1+x^3}}\). Vgl. auch die folgende Notiz Nr. 33.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{33}
\indent Gilt
\[
\Phi:\int\frac{dx}{\surd(1-x^n)}=x
\]
\noindent so ergibt sich:
\[
\Phi:z=z-\frac{1.z^n}{2.n+1}A+\frac{n-1.z^n}{4.2n+1}B-\frac{nn-n-1.[z^n]}{2.n+1.3n+1}C\ \ldotp\,\ldotp\,\ldotp
\]
\noindent\hfill[1796] Sept. 14.

\medskip\begingroup\small
\indent Hier bedeutet (vgl. die Bemerkung zum art. [5.] der \textit{Exercitationes mathematicae}, oben S. 144) \(A\) das erste Glied der Reihe, also \(z\), \(B\) das zweite, also \(+\frac{1.z^n}{2(n+1)}.z\), \(C\) das dritte, also \(\frac{(n-1)z^n}{4(2n+1)}.\frac{1.z^n}{2(n+1)}.z\) usw. Diese Schreibweise wird auf \textsc{Newton} zurückgeführt. Für \(n=3\) ergeben sich die in der vorhergehenden Nummer betrachteten Ausdrücke.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{532}\ArithmeticHead{503}{R}{1796 SEPT. 6—1796 SEPT. 17.}
\NumberedItem{34}
\indent Einfache Methode, die Gleichung in \(y\) aus der Gleichung in \(x\) zu finden, wenn man setzt:
\[
x^n+ax^{n-1}+bx^{n-2}\ \ldotp\,\ldotp\,\ldotp=y.
\]
\noindent\hfill[1796 Sept. 16.]

\medskip\begingroup\small
\indent \textsc{Gauss} hat wohl die sogenannte \textsc{Tschirnhausen}sche Transformation im Auge: Aus einer Gleichung \(x^m+Ax^{m-1}+Bx^{m-2}+\ldotp\,\ldotp\,\ldotp+M=0\) soll die transformierte Gleichung in \(y\) abgeleitet werden, wenn \(y=x^n+ax^{n-1}+bx^{n-2}+\ldotp\,\ldotp\,\ldotp\) ist. Mit der \textls[120]{bequemen Methode}, die Gleichung in \(y\) zu finden, könnte dann die auf Potenzsummen beruhende Methode gemeint sein, die für den besonderen Fall \(y=x^\tau\) im art. 348. der \textit{Analysis Residuorum}, Werke II, S. 223, als \textls[120]{Erste Lösung} dargelegt ist. Damit ergäbe sich ein unmittelbarer Anschluss an die Notiz Nr. 28 vom 21. August 1796.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{35}
\indent Brüche, deren Nenner irrationale Größen enthält (wie auch immer?), in andere umwandeln, die diesen Nachteil nicht mehr aufweisen.
\par\noindent\hfill[1796] Sept. 16.

\medskip\begingroup\small
\indent Vermutlich handelt es sich um die Umwandlung einer gebrochenen rationalen Funktion einer Wurzel einer algebraischen Gleichung in eine ganze rationale Funktion dieser Wurzel. Ausführlich behandelt \textsc{Gauss} die »Grundlagen einer solchen Umwandlung, da sie in den Büchern zur Algebra nicht zu finden sind« im art. 11. der \textit{Methodus nova integralium valores per approximationem inveniendi} (Werke III, S. 177). Auf die Möglichkeit einer solchen Umwandlung wird auch schon im art. 360. III der \textit{Disquisitiones arithmeticae} (Werke I, S. 453) hingewiesen.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{36}
\indent Koeffizienten der zur Elimination dienenden Hilfsgleichung aus den Wurzeln der gegebenen Gleichung bestimmt.
\par\noindent\hfill am selben [Tag, 1796 Sept. 16.]

\medskip\begingroup\small
\indent Vermutlich hängt diese Aufzeichnung mit den Untersuchungen über Elimination zusammen, von denen in der Aufzeichnung Nr. 89 des \textit{Tagebuchs} vom Juni 1798 die Rede ist.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{37}
\indent Neue Methode, die es ermöglichen wird, die allgemeine Auflösung von Gleichungen zu untersuchen und vielleicht zu finden. Dazu wandle man die Gleichung in eine andere um; diese hat die
\clearpage\SourceLeaf{533}\ArithmeticHead{504}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\noindent Wurzeln
\[
\alpha\rho'+\beta\rho''+\gamma\rho'''+\ldotp\,\ldotp\,\ldotp,
\]
\noindent wobei
\[
{}^{n}\!\surd1=\alpha,\ \beta,\ \gamma\ \text{etc.}
\]
\noindent und \(n\) die Zahl ist, die den Grad der Gleichung angibt.
\par\noindent\hfill[1796] Sept. 17.

\medskip\begingroup\small
\indent Diese Aufzeichnung zeigt, dass \textsc{Gauss} mit Hilfe der sogenannten \textsc{Lagrange}schen Resolvente\footnote{Siehe \textsc{Lagrange}, \textit{Réflexions sur la résolution algébrique des équations}, Nouveaux Mémoires de l’Académie, Jahrgang 1770, Berlin 1772, S. 134 und \textit{Suite des réflexions etc.}, ebenda, Jahrgang 1771, Berlin 1773, S. 138, besonders S. 163 der \textit{Suite}, Oeuvres III, S. 331. Eine deutsche Übersetzung beider Teile dieser Abhandlung findet sich in \textit{Leonh. Eulers Einleitung in die Analysis des Unendlichen}, . . . übersetzt und mit . . . Zusätzen begleitet von J. A. Chr. \textsc{Michelsen}, 3. Buch: \textit{Die Theorie der Gleichungen aus den Schriften der Hrn. Euler und de la Grange}, Berlin 1791, S. 271 ff.; der zweite Teil beginnt auf S. 378. \textsc{Gauss} kannte das \textsc{Michelsen}sche \textit{dritte Buch} spätestens im April 1797, da er es in der Abhandlung \textit{Neuer Beweis des Lagrangeschen Lehrsatzes} (Werke VIII, S. 76) anführt, die er etwa im April 1797 (nämlich zweieinhalb Jahre vor dem 8. Oktober 1799, siehe den Brief an \textsc{Hindenburg} von diesem Tag, oben S. 429) durch \textsc{Kaestner} an \textsc{Hindenburg} senden ließ; vgl. auch die Tagebuchnotiz Nr. 49 vom 27. Dezember 1796. Die Arbeit von \textsc{Lagrange}, \textit{Réflexions sur la résolution etc.}, von der hier die Rede ist, meint \textsc{Pfaff} in dem oben auf S. 101 abgedruckten Brief, wenn er auf S. 104, Zeile 5, 4 v. u., von »der früheren Abhandlung von \textsc{La Grange}, die bekanntlich auch von \textsc{Michelsen} ins Deutsche übersetzt ist« spricht.}\ die algebraische Auflösbarkeit der allgemeinen algebraischen Gleichung untersucht und damals noch an die Möglichkeit gedacht hat, die Auflösung auf diese Weise auch wirklich zu finden. Dass \textsc{Gauss} sich viel mit dieser Frage beschäftigt hat, geht aus einer Stelle im unveröffentlichten Teil des \textls[120]{sechsten Kapitels} der \textit{Analysis Residuorum}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Zu dieser Handschrift (Ea 9, Kapsel 40) siehe die Bemerkungen, die R. \textsc{Dedekind} dem Abdruck zweier Abschnitte, Werke II, S. 240, hinzugefügt hat, und den Artikel 2 in P. \textsc{Bachmanns} Aufsatz »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 6; danach ist das 6. Kapitel der \textit{Analysis Residuorum} vermutlich vor dem 20. Juli 1797 verfasst worden.}\endgroup\ hervor, wo es im art. 262. heißt:
\par\endgroup

\indent Nach den wiederholten Bemühungen der berühmtesten Mathematiker scheint keine Hoffnung mehr zu bestehen, dass eine allgemeine Lösung von Gleichungen möglich ist (d. h. die Zurückführung auf reine Gleichungen\textsuperscript{\(\dagger\))}). Dennoch ist es höchst bemerkenswert, dass sich alle Gleichungen, zu denen die Lösung der Gleichung \(x^n=1\) führt, auflösen lassen, das heißt, dass sie auf reine Gleichungen desselben Grades zurückgeführt werden können . . . .
\par\smallskip\noindent\rule{.24\linewidth}{.4pt}
\par\indent \(\dagger\)) Auch wir haben viel Mühe auf diese Frage verwendet und sind uns der Unmöglichkeit beinahe sicher. Vielleicht werden wir bei anderer Gelegenheit veröffentlichen, was wir uns auf diesem Gebiet überlegt haben und was vielleicht zu einem strengen Beweis dieser Unmöglichkeit führen kann.

\clearpage\SourceLeaf{534}\ArithmeticHead{505}{R}{1796 SEPT. 17.—1796 OCTOB. 1.}
\begingroup\small
\indent Diese Stelle zeigt auch, dass \textsc{Gauss} schon im Jahr 1797 zu der Überzeugung gelangt war, die allgemeine algebraische Gleichung sei durch Wurzelziehen nicht auflösbar; öffentlich ausgesprochen hat er diese Überzeugung erst im art. 9. der \textit{Inauguraldissertation} (1799, Werke III, S. 17) und im art. 359. der \textit{Disquisitiones arithmeticae} (1801, Werke I, S. 449).

\indent Die Anwendung der \textsc{Lagrange}schen Resolvente auf die Kreisteilungsgleichung (siehe \textit{Disquisitiones arithmeticae} art. 360., Werke I, S. 450) ist erst in den Tagebuchnotizen Nr. 65 und Nr. 66 vom Juli 1797 vermerkt.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{38}
\indent Mir kam der Gedanke, die Wurzeln der Gleichung \(x^n-1\ [=0]\) aus Gleichungen mit gemeinsamen Wurzeln zu gewinnen, sodass man also meist nur Gleichungen mit rationalen Koeffizienten lösen muss.
\par\noindent\hfill[1796] Sept. 29. Bruns[vigae\textsuperscript{*)}]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zwischen dem 17. und dem 29. September 1796 scheint \textsc{Gauss} von Göttingen nach Braunschweig abgereist zu sein. Dann wären die Tagebuchnotizen Nr. 4 bis Nr. 37 in Göttingen geschrieben worden; bei Nr. 38 wechselt auch die Tinte.]}\endgroup

\medskip\begingroup\small
\indent Wahrscheinlich hat \textsc{Gauss} hier die Rückführung der Lösung der Gleichung \(x^n=1\) auf
\[
x^{a^\alpha}=1,\quad x^{{a'}^{\alpha'}}=1,\quad x^{{a''}^{\alpha''}}=1,\quad\ldotp\,\ldotp\,\ldotp
\]
\noindent im Auge, wenn \(n=a^\alpha.{a'}^{\alpha'}.{a''}^{\alpha''}\ \ldotp\,\ldotp\,\ldotp\) gilt und \(a,a',a'',\ldotp\,\ldotp\,\ldotp\) paarweise verschiedene Primzahlen sind; vgl. \textit{Disquisitiones arithmeticae}, art. 336. (Werke I, S. 413) und art. 366. (Werke I, S. 463). Dort ist auch von der weiteren Rückführung der Gleichungen, deren Grad eine Primzahlpotenz ist, auf Gleichungen von Primzahlgrad die Rede. Das erfordert aber die Kenntnis der Lösungen von \(x^\alpha=1,\ x^{\alpha'}=1,\ x^{\alpha''}=1,\ldotp\,\ldotp\,\ldotp\), also die Einführung von Irrationalitäten. Vgl. auch den ersten Absatz des art. [2.] des nachgelassenen Bruchstücks \textit{Über die Unzerlegbarkeit der Kreisteilungsgleichung}, oben S. 118\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Die Angabe von \textsc{Gauss} oben S. 118, Zeile 7 v. u., die Zahlen \(\beta,\beta',\ldotp\,\ldotp\,\ldotp\) seien Teiler von
\[
a^{\alpha-1}(a-1),\ {a'}^{\alpha'-1}(a'-1),\ \ldotp\,\ldotp\,\ldotp
\]
trifft nicht zu. Für \(\beta\) kommen vielmehr nur die \(a^{\alpha-1}(a-1)\) Zahlen infrage, die kleiner als \(a^\alpha\) und zu \(a^\alpha\) teilerfremd sind; Entsprechendes gilt für \(\beta',\beta'',\ldotp\,\ldotp\,\ldotp\).}\endgroup, und besonders den art. 238. des aus dem Jahr 1797 stammenden 6. Kapitels der \textit{Analysis Residuorum}, Werke II, S. 199.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{39}
\indent Die Gleichung dritten Grades lautet:
\[
x^3+xx-nx+\frac{nn-3n-1-mp}{3}=0,
\]
\noindent wobei \(3n+1=p\) gilt und \(m\) die Anzahl der kubischen Reste ist, die unmittelbar auf ihresgleichen folgen. Daraus folgt: Ist \(n=3k\), so gilt \(m+1=3l\); ist \(n=3k\pm1\), so gilt \(m=3l\).
\par\vfill\noindent\textsc{X1.}\hfill64
\clearpage\SourceLeaf{535}\ArithmeticHead{506}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\indent Oder
\[
z^3-3pz+pp-8p-9pm=0.
\]
\noindent Auf diese [Weise] ist \(m\) vollständig bestimmt; \(m+1\) hat stets die Form \(\square+3\square\).
\par\noindent\hfill[1796] Octob. 1. Bruns[vigae]

\medskip\begingroup\small
\indent Hier bezeichnet \(m\) die Anzahl der Lösungen der Kongruenz
\[
1+g^{3t}\equiv g^{3z}\ (\operatorname{mod.}p),
\]
\noindent also dasselbe, was im art. 358. der \textit{Disquisitiones arithmeticae}, Werke I, S. 445, mit \((\mathfrak K,\mathfrak K)=a-1\) bezeichnet wird\footnote{Die dort mit \(n,m\) bezeichneten Größen heißen in unserer Tagebuchnotiz \(p,n\).}. Setzt man ferner unter Beibehaltung der dortigen Bezeichnungen \(k,a,b,c,\ k=2a-b-c\), so gilt
\[
m=\frac{k+n}{3}-1.
\]
\noindent Die erste der obigen Gleichungen erhält dann die Form
\[
x^3+x^2-nx-\tfrac19(kp+n)=0
\]
\noindent und geht durch die Substitution \(z=3x+1\) in die zweite Gleichung über. Da zudem nach art. 358. der \textit{Disquisitiones arithmeticae}, Werke I, S. 447, Gleichung II,
\[
m+1=\frac{k+n}{3}=a^2+b^2+c^2-ab-ac-bc
\]
\noindent gilt, folgt
\[
\begin{aligned}
4(m+1)&=(2a-b-c)^2+3(b-c)^2,\\
&=(2b-a-c)^2+3(a-c)^2\\
&=(2c-a-b)^2+3(b-c)^2.
\end{aligned}
\]
\noindent Da nach Werke I, S. 447, Gleichung I, \(a+b+c=n\) gilt und die Summe daher gerade ist, sind eine der Zahlen \(a,b,c\), etwa \(a\), sowie die Summe und die Differenz der beiden anderen, \(b\pm c\), gerade. Also gilt
\[
m+1=\left(a-\frac{b+c}{2}\right)^2+3\left(\frac{b-c}{2}\right)^2.
\]
\noindent Die zweite Gleichung hat \textsc{Gauss} auch in sein Exemplar von \textsc{Lamberts} \textit{Tabellen}, S. 223, eingetragen, und zwar in der Form
\[
z^3-3pz-p(9a-(p+1))\ [=0]
\]
\noindent mit der Angabe
\[
4p=3NN+(9a-p-1)^2;
\]
\noindent hier haben \(p,a\) die oben angegebene Bedeutung, und wie aus den letzten sieben Zeilen von S. 447, Werke I, hervorgeht, ist \(N=3(b-c)\) zu setzen. Beispiele findet man in der oben S. 111 abgedruckten Leisteaufzeichnung. Vgl. auch die Tagebuchnotiz Nr. 67 vom 20. Juli 1797 sowie den Artikel 15 des Aufsatzes von \textsc{Bachmann}, Werke X2, S. 39.

\indent Im Text muss es statt \textls[120]{excipientes} wohl \textls[120]{excipientium} heißen.
\par\noindent\hfill\textsc{Klein. Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{536}\ArithmeticHead{507}{R}{1796 OCTOB. 1.—1796 OCT. 21.}
\NumberedItem{40}
\indent Bei der Gleichung
\[
x^p-1=0
\]
\noindent können die Wurzeln, wenn man sie mit ganzen Zahlen multipliziert und anschließend addiert, nicht null ergeben.
\par\noindent\hfill[1796] \(\odot\) Oct. 9. Brunsv[igae]

\medskip\begingroup\small
\indent Ist \(p\) eine Primzahl, so ist die Aussage, dass die Primitivwurzeln von \(x^p-1=0\) nach Multiplikation mit ganzen Zahlen in der Summe nicht null ergeben können, gleichbedeutend mit der Irreduzibilität der Kreisteilungsgleichung; siehe den art. 341. der \textit{Disquisitiones arithmeticae}, Werke I, S. 417. Für einen zusammengesetzten Exponenten vgl. die Tagebuchaufzeichnung Nr. 136 vom 12. Juni 1808.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{41}
\indent Zur Beseitigung bestimmter Glieder von Gleichungen mithilfe von Multiplikatoren haben sich einige Ansätze ergeben, die Großes versprechen.
\par\noindent\hfill[1796] \(\odot\) Oct. 16. Bruns[vigae]

\medskip\begingroup\small
\indent Unter Multiplikatoren versteht \textsc{Gauss} hier wohl Transformationen, möglicherweise \textsc{Tschirnhausen}sche, also solche von der in Nr. 34 betrachteten Form. Dann wäre die vorliegende Aufzeichnung auf die Beseitigung bestimmter Gleichungskoeffizienten durch \textsc{Tschirnhausen}sche Transformationen zu beziehen. Die Wendung »Großes versprechen« scheint anzudeuten, dass die Frage nach der Auflösbarkeit der allgemeinen Gleichung durch Radikale das Ziel dieser Untersuchungen war. Die beiden folgenden, für sich genommen nicht zu deutenden Nummern 42, 43 können Fortschritte auf dem hier eingeschlagenen Weg ankündigen. Die rote Unterstreichung in der Handschrift würde sich dann auf die in der Bemerkung zu Nr. 37 genannten Veröffentlichungen in der \textit{Dissertation} und in den \textit{Disquisitiones arithmeticae} beziehen.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{42}
\indent Gesetz entdeckt: Sobald es auch bewiesen ist, werden wir das System zur Vollendung gebracht haben.
\par\noindent\hfill[1796] Oct. 18. Brunsv[igae]

\NumberedItem{43}
\indent Wir haben GEGAN besiegt.
\par\noindent\hfill[1796] Oct. 21, Bruns[vigae]
\par\vfill\noindent\hfill64\textsuperscript{*}

\clearpage\SourceLeaf{537}\ArithmeticHead{508}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{44}
\indent Elegante Interpolationsformel.
\par\noindent\hfill[1796] Nov. 25. G[ottingae]

\medskip\begingroup\small
\indent \textsc{Gauss} hat hier vielleicht die sogenannte \textsc{Lagrange}’sche Interpolationsformel gemeint. Sie findet sich in \textsc{Lagranges} \textit{Leçons élémentaires sur les mathématiques} (Oeuvres de \textsc{Lagrange} VII, S. 286), die nach den Angaben in den Oeuvres zuerst in den zwei Ausgaben der Séances des Écoles normales, an III (1794—1795) erschienen sind und dann wieder im Journal de l’École Polytechnique, Band 2 (1812) abgedruckt wurden. Vorher war übrigens schon \textsc{Waring} zu dieser Formel gelangt. (Vgl. A. \textsc{von Braunmühl}, Bibliotheca mathematica (3) 2, 1904, S. 95 und 96). Bei \textsc{Gauss} steht die betreffende Formel in der aus seinem Nachlass herausgegebenen Abhandlung \textit{Theoria interpolationis methodo nova tractata} (Werke III, S. 273), deren erster Entwurf nach \textsc{Schering} (ebenda, S. 328) aus dem Jahr 1805 zu stammen scheint. Auch in dem Aufsatz \textit{Über Interpolation} von J. F. \textsc{Encke} (Berliner Astronomisches Jahrbuch, 1830, Ges. math. u. astron. Abhandlungen, Berlin 1888, S. 4), der aus den bei \textsc{Gauss} im Jahr 1812 gehörten Vorlesungen hervorgegangen ist, spielt die Interpolationsformel eine grundlegende Rolle; schließlich findet sie sich im art. 7. der Abhandlung \textit{Methodus nova integralium valores per approximationem inveniendi} (1814, Werke III, S. 172).
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{45}
\indent Ich habe begonnen, den Ausdruck
\[
1-\frac1{2^\omega}+\frac1{3^\omega}\ \cdotp\,\cdotp\,\cdotp
\]
\noindent in eine nach Potenzen von \(\omega\) selbst fortschreitende Reihe umzuwandeln.
\par\noindent\hfill[1796] Nov. 26. G[ottingae]

\medskip\begingroup\small
\indent Mit der hier von \textsc{Gauss} betrachteten Reihe hat sich \textsc{Euler} in der Arbeit (Histoire de l’Académie Berlin, 17 (1761) 1768, Mémoires, S. 83) beschäftigt (vgl. E. \textsc{Landau}, Bibliotheca mathem. (3) 7, S. 69). Dass diese Reihe nur dann unbedingt konvergiert, wenn der reelle Teil von \(\omega\), \(\Re(\omega)\), größer als eins ist, dass sie ferner, wie unsere Tagebuchnotiz angibt, in eine gewöhnliche Potenzreihe von \(\omega\) verwandelt werden kann und dass diese Potenzreihe dann überall konvergent ist, folgt aus \textsc{Riemanns} Abhandlung (Monatsberichte der Berliner Akademie 1859, S. 671, Werke, 2. Aufl. 1892, S. 145). Nach neueren Untersuchungen ist die ursprüngliche Reihe für \(0<\Re(\omega)\leqq1\) bedingt konvergent.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{46}
\indent Durch Reihen dargestellte trigonometrische Formeln.
\par\noindent\hfill[1796] im Laufe des Dec.

\NumberedItem{47}
\indent Differentiationen in größter Allgemeinheit.
\par\noindent\hfill[1796] Dec. 23.

\medskip\begingroup\small
\indent Es handelt sich jedenfalls um die Differentiation mit einem Index, der keine positive ganze Zahl ist.
\par\endgroup
\clearpage\SourceLeaf{538}\ArithmeticHead{509}{R}{1796 NOV. 25—1797 IAN. 7.}
\begingroup\small
\noindent Versuche, die sich auf solche Verallgemeinerungen beziehen, finden sich schon bei \textsc{Leibniz} in verschiedenen Briefen\footnote{Eine Zusammenstellung der einschlägigen Briefstellen gibt C. W. \textsc{Borchardt} in \textsc{Boncompagnis} Bulletino di bibliografia 2, 1869, S. 277, Ges. Werke, 1888, S. 486.}. \textsc{Gauss} hat wohl an \textsc{Euler} angeknüpft; siehe dessen Abhandlung \textit{De progressionibus transcendentibus etc.}, Comm. Acad. Petrop. 5 (1730/31) 1738, S. 36, besonders S. 55. Im Nachlass von \textsc{Gauss} findet sich keine Spur dieser Untersuchungen.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{48}
\indent Ich habe die Quadratur einer parabolischen Kurve, von der beliebig viele Punkte gegeben sind, in Angriff genommen.
\par\noindent\hfill[1796] Dec. 26.

\medskip\begingroup\small
\indent Dazugehörige Formeln finden sich bei S. 13 des \textsc{Leiste}.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{49}
\indent Ich habe einen echten Beweis für den Lehrsatz von \textsc{La Grang} entdeckt.
\par\noindent\hfill[1796] Dec. 27.

\medskip\begingroup\small
\indent Aus dem oben auf S. 429 abgedruckten Brief von \textsc{Gauss} an C. F. \textsc{Hindenburg} vom 8. Oktober 1799 geht hervor, dass \textsc{Gauss} etwa im April 1797 einen Aufsatz mit seinem Beweis des \textsc{Lagrange}’schen Lehrsatzes durch \textsc{Kaestner} an \textsc{Hindenburg} hat senden lassen, damit dieser den Aufsatz in seinem Archiv der reinen und angew. Mathematik veröffentlicht. Die Veröffentlichung ist unterblieben und, wie \textsc{Sartorius v. Waltershausen}\textsuperscript{*)} berichtet, »kam das eingesandte Manuskript nie wieder zum Vorschein«. Es befindet sich jedoch im Gaussarchiv eine Handschrift dieses Beweises, die in Werke VIII, S. 76 abgedruckt ist. Eine etwas andere Darstellung desselben Beweises mit weniger Text ist im \textsc{Leiste} neben den Druckseiten 10—12 aufgezeichnet. Vgl. auch die Nr. 86 vom Mai 1798.
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{\textit{Gauss zum Gedächtniss}, 1856, S. 22; einige irrtümliche Angaben, die sich an dieser Stelle finden, sind schon oben auf S. 444 berichtigt worden.}\endgroup
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{50}
\[
\left.\begin{aligned}
\int\surd\sin x.dx&=2\int\frac{yy\,dy}{\surd(1-y^4)}\\[.5ex]
\int\surd\operatorname{tang}x.dx&=2\int\frac{dy}{{}^{4}\!\surd(1-y^4)}\\[.5ex]
\int\surd\frac1{\sin x}.dx&=2\int\frac{dy}{\surd(1-y^4)}
\end{aligned}\right\}\quad yy=\genfrac{}{}{0pt}{}{\sin}{\cos}x.
\]
\noindent\hfill1797 Ian. 7.

\medskip\begingroup\small
\indent Zum ersten und dritten der hier auftretenden Integrale vgl. die in Abschnitt [I.] der \textit{Ältesten Untersuchungen über lemniskatische Funktionen}, art. [1.], S. 145 und art. [3.], S. 146 wiedergegebenen
\par\endgroup
\clearpage\SourceLeaf{539}\ArithmeticHead{510}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent Leisteaufzeichnungen sowie die dazugehörigen Bemerkungen auf S. 149, wo auch Literaturnachweise gegeben sind. Das zweite Integral ist ein besonderer Fall des in Nr. 53 vom 12. Januar 1797 aufgezeichneten Integrals \(\displaystyle\int\frac{dx}{\sqrt[n]{1-x^n}}\), das durch die Substitution\footnote{Für \(n=4\) ist diese Substitution bei S. 27 des \textsc{Leiste} ausgeführt; ebenda bei S. 104 finden sich unter der Überschrift »\textls[120]{Untersuchungen über das Integral} \(\displaystyle y=\int\frac{dx}{{}^{4}\!\surd(1-x^4)}\)« Reihenentwicklungen und numerische Rechnungen.}\ \(z^n=\frac{1-x^n}{x^n}\) in \(\displaystyle-\int\frac{z^{n-2}\,dz}{1+z^n}\) übergeht und so wieder als besonderer Fall des in Nr. 54 betrachteten Integrals \(\displaystyle\int\frac{x^n\,dx}{1+x^m}\) erscheint.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{51}
\indent Die (elastische) Lemniskatenkurve, die von
\[
\int\frac{dx}{\surd(1-x^4)}
\]
\noindent abhängt, habe ich eingehend zu untersuchen begonnen.
\par\noindent\hfill[1797] Ian. 8.

\medskip\begingroup\small
\indent Damit stimmt die Notiz auf dem letzten Blatt der Scheda Ac überein: »Wir hatten begonnen, die lemniskatischen Funktionen zu betrachten – 1797. Januar. 8.«; siehe oben auf S. 206. Dass \textsc{Gauss} schon früher die Umkehrung des lemniskatischen Integrals in eine Reihe entwickelt hatte (siehe den art. [6.] der \textit{Exercitationes mathematicae}, oben auf S. 141), steht mit diesen Angaben nicht im Widerspruch, sondern zeigt, dass \textsc{Gauss} erst am 8. Januar 1797 die volle Bedeutung des lemniskatischen Integrals erkannt und es zum Ausgangspunkt einer selbständigen Theorie gemacht hat, während es ihm früher nur als ein einzelner Fall des allgemeinen Integrals
\[
\int\frac{dx}{\surd(1-x^n)}
\]
\noindent erschienen war (siehe die Tagebuchaufzeichnungen Nr. 32 und Nr. 33 vom September 1796). Die wahre Eigenart des Falls \(n=4\) hat \textsc{Gauss} durch Anwendung des \textsc{Euler}’schen Additionstheorems erkannt; dies zeigen die oben auf S. 147 ff. in den artt. [4.]—[7.] abgedruckten Leistenotizen. Dass diese Notizen mit den am 8. Januar 1797 begonnenen Untersuchungen in Verbindung stehen, geht auch schon aus dem äußeren Merkmal hervor, dass hier wie dort in der Überschrift das Wort \textit{elastische} durchgestrichen und an seine Stelle \textit{Lemniskate} gesetzt ist.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{52}
\indent Ich habe die Begründung des \textsc{Euler}’schen Kriteriums selbstständig entdeckt.
\par\noindent\hfill[1797] Ian. 10.

\medskip\begingroup\small
\indent Die beiden folgenden Notizen Nr. 53, 54 (vgl. auch Nr. 50) zeigen, dass es sich um das \textsc{Euler}’sche (richtiger \textsc{Newton}’sche) Kriterium für die sogenannten binomischen Integrale \(\int x^{m-1}(a+bx^n)^{\frac\mu\nu}\,dx\) handelt. Siehe \textsc{Euler}, \textit{Institutiones calculi integralis} I, 1768, § 104, Opera omnia, ser. I, vol. 11, S. 62.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{540}\ArithmeticHead{511}{R}{1797 IAN. 7—1797 IAN. 19.}
\NumberedItem{53}
\indent Für das vollständige Integral
\[
\int\frac{dx}{{}^{n}\!\surd(1-x^n)}
\]
\noindent habe ich einen Weg gefunden, es auf die Quadr[atur] des Kreis[es] zurückzuführen.
\par\noindent\hfill[1797] Ian. 12.

\medskip\begingroup\small
\indent Vgl. die Bemerkung zu Nr. 50 und die Nr. 59 vom 2. März 1797. In § 352 von \textsc{Eulers} \textit{Institutiones calculi integralis} I, 1768, Opera omnia, ser. I, vol. 11, S. 226, wird für dieses \textit{vollständige Integral} der Wert
\[
\int\limits_0^1\frac{dx}{{}^{n}\!\surd(1-x^n)}=\frac\pi{n\sin\frac\pi n}
\]
\noindent gegeben; in § 353 werden dann die einfachsten Fälle \(n=2,3,4,6\) berechnet. \textsc{Gauss} will sagen: Da \(\sin\frac\pi n\) für ein beliebiges \(n\) durch Wurzeln aus ganzen Zahlen dargestellt werden kann, hängt der betreffende Integralwert, was seinen transzendenten Charakter angeht, nur von \(\pi\) ab.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{54}
\indent Ein einfaches Verfahren,
\[
\int\frac{x^n\,dx}{1+x^m}
\]
\noindent zu bestimmen.
\par\noindent\hfill[1797 Ian.]

\medskip\begingroup\small
\indent Dazugehörige Formeln und Rechnungen findet man im \textsc{Leiste} bei den Seiten 27, 91, 92 aufgezeichnet; sie schließen sich durchweg an die Methode an, nach der \textsc{Euler} diese Integrale behandelt. Siehe \textit{Institutiones calculi integralis} I, 1768, art. 77., Opera omnia, ser. I, vol. 11, S. 41, oder auch \textit{Methodus integrandi formulas differentiales rationales unicam variabilem involventes}, Comm. Acad. Petrop. 14 (1744/6), 1751, S. 3, Opera omnia, ser. I, vol. 17, S. 70, besonders die artt. 44—59.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{55}
\indent Ich habe eine bemerkenswerte Ergänzung zur Konstruktion von Vielecken gefunden. Sind nämlich \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) die Primfaktoren der um eins verminderten Primzahl \(p\), so ist zur Konstruktion eines Vielecks mit \(p\) Seiten nur Folgendes erforderlich:
\par\indent \(1^0.\) einen beliebigen Bogen in \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) Teile zu teilen,
\par\indent \(2^0.\) Vielecke mit \(a,b,c,d,\ldotp\,\ldotp\,\ldotp\) Seiten zu konstruieren.
\par\noindent\hfill Gotting[ae, 1797] Ian. 19.

\medskip\begingroup\small
\indent Hier ist jedenfalls Folgendes gemeint. Bedeuten wie im Text \(a,b,c,\ldotp\,\ldotp\,\ldotp\) die Primteiler von \(p-1\)
\par\endgroup
\clearpage\SourceLeaf{541}\ArithmeticHead{512}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent und setzt man
\[
p-1=aA,\quad A=bB,\quad B=cC,\quad\ldotp\,\ldotp\,\ldotp,
\]
\noindent so lassen sich die \(A\)-gliedrigen Perioden nach der im art. 352. der \textit{Disquisitiones arithmeticae}, Werke I, S. 431, entwickelten Methode durch eine Gleichung \(a\)-ten Grades bestimmen, die durch Auflösung von \(x^a=1\) und Teilung eines bestimmten Winkels in \(a\) gleiche Teile gelöst wird; anschließend die \(B\)-gliedrigen Perioden durch eine Gleichung \(b\)-ten Grades, die durch Auflösung von \(x^b=1\) und Teilung eines bestimmten Winkels in \(b\) gleiche Teile gelöst wird usw.; vgl. die Bemerkung zu Nr. 66.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{56}
\indent Die Lehrsätze über die Reste \(-1,\mp2\) wurden mit einer ähnlichen Methode bewiesen wie die übrigen. . . .
\par\noindent\hfill Gott[ingae, 1797] Febr. 4.

\medskip\begingroup\small
\indent Dieselbe Zeitangabe Werke I, S. 476, Anmerkung zum art. 145. der \textit{Disquisitiones arithmeticae}, Werke I, S. 110.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{57}
\indent Die Form
\[
aa+bb+cc-bc-ac-ab,
\]
\noindent stimmt, was die Teiler betrifft, mit dieser überein:
\[
aa+3bb.
\]
\noindent\hfill[1797] Febr. 6.

\medskip\begingroup\small
\indent Setzt man
\[
a^2+b^2+c^2-bc-ac-ab=\alpha,
\]
\noindent so ist
\[
(2a-b-c)^2+3(b-c)^2=4\alpha.
\]
\noindent Jeder ungerade Primteiler der ersten Form ist also auch Teiler der Form \(x^2+3y^2\). Ist umgekehrt \(p\) ein Teiler der letzteren, so gibt es eine ungerade Zahl \(A\), für die
\[
A^2\equiv-3\ (\operatorname{mod.}p)
\]
\noindent ist; setzt man \(B=1\), so ist also:
\[
A^2+3B^2\equiv0\ (\operatorname{mod.}p).
\]
\noindent Wählt man dann
\[
a=0,\quad b=\frac{A+B}{2},\quad c=\frac{A-B}{2},
\]
\noindent so ist \(p\) auch Teiler der ersten Form.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{542}\ArithmeticHead{513}{R}{1797 IAN. 19—1797 FEBR. 16.}
\par\medskip\begin{center}[58].\end{center}
\indent Erweiterung des vorletzten Satzes auf Seite 1, nämlich
\[
1-a+a^3-a^6+a^{10}\ldotp\,\ldotp\,\ldotp
\]
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[inner sep=0] at (-1.5,-.5) {\(=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.8,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1+\)};
\node[inner sep=0] at (2,-1.1) {\(a\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1+\)};
\node[inner sep=0] at (4.6,-2.2) {\(a^2-a\)};
\draw (3.2,-2.7)--(6,-2.7);
\node[inner sep=0] at (4.1,-3.3) {\(1+\)};
\node[inner sep=0] at (6.4,-3.3) {\(a^3\)};
\draw (5.4,-3.8)--(8,-3.8);
\node[inner sep=0] at (6.4,-4.4) {\(1+\)};
\node[inner sep=0] at (9.2,-4.4) {\(a^4-a^2\)};
\draw (7.7,-4.9)--(10.7,-4.9);
\node[inner sep=0] at (8.6,-5.5) {\(1+\)};
\node[inner sep=0] at (11,-5.5) {\(a^5\)};
\draw (9.7,-6)--(13.1,-6);
\node[inner sep=0] at (11.4,-6.6) {\(1+\text{etc.}\)};
\end{tikzpicture}
\end{center}
\indent Damit lassen sich alle Reihen, deren Exponenten eine Reihe zweiter Ordnung bilden, leicht umformen.
\par\noindent\hfill[1797] Febr. 16.

\medskip\begingroup\small
\indent Der »vorletzte Satz« der ersten Seite des \textit{Tagebuchs}, auf den hier Bezug genommen wird, ist das erste Beispiel der Notiz Nr. 7 vom 24. Mai 1796, das für \(a=2\) aus der hier angegebenen Formel hervorgeht. Eine Umformung, die der hier von \textsc{Gauss} aufgezeichneten nahe verwandt ist, findet sich ohne Beweis in einem \textit{Theorema} betitelten Aufsatz von G. \textsc{Eisenstein}\footnote{\textsc{Crelles} Journal f. Mathematik \textbf{29}, 1846, S. 96, Mathematische Abhandlungen von G. \textsc{Eisenstein}, Berlin 1847, S. 175; vgl. auch die zweite Fußnote auf der folgenden Seite.}; beide Umformungen sind als besondere Fälle in einer Gleichung enthalten, die \textsc{Eisenstein} in der Abhandlung \textit{Théorèmes sur les formes cubiques etc.}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{Crelles} Journal f. Mathematik \textbf{27}, 1844, S. 75, siehe besonders S. 78.}\endgroup ebenfalls ohne Beweis angegeben hat. Ein Beweis dieser \textsc{Eisenstein}’schen Gleichung lässt sich einem Brief von \textsc{Stieltjes} an \textsc{Hermite}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Siehe \textit{Correspondance d’Hermite et de Stieltjes} II, Paris 1905, S. 423—425, vgl. auch das Briefbruchstück Nr. 387, S. 340.}\endgroup entnehmen. Die \textsc{Gauss}’sche Umformung ergibt sich in folgender Weise aus den oben auf S. 492 in der Bemerkung zu der Notiz Nr. 7. angegebenen allgemeinen Formeln. Setzt man dort in (3) und (6)
\[
c_0=r^{\frac14},\quad c_1=r^{(\frac12+1)^2},\quad c_2=r^{(\frac12+2)^2},\quad c_3=r^{(\frac12+3)^2},\quad\ldotp\,\ldotp\,\ldotp,
\]
\noindent so ist
\[
\begin{aligned}
A_n&=r^{\frac12n(\frac12+2n-2)}\bigl|r^{(i+k-2)^2}\bigr|&\qquad(i,k&=1,2,\ldotp\,\ldotp\,\ldotp,n),\\
B_n&=r^{\frac32n(\frac32+2n-2)}\bigl|r^{(i+k-2)^2}\bigr|&\qquad(i,k&=1,2,\ldotp\,\ldotp\,\ldotp,n),
\end{aligned}
\]
\noindent und für die als Faktor auftretende Determinante findet man\begingroup\GaussNewcommand{\thefootnote}{\(\dagger\))}\footnote{Vgl. \textsc{Stieltjes}, a. a. O. S. 424, Gleichung (\(\gamma\)).}\endgroup
\[
\bigl|r^{(i+k-2)^2}\bigr|=r^{n(n-1)^2}(r^2-1)^{n-1}(r^4-1)^{n-2}\ldotp\,\ldotp\,\ldotp(r^{2n-2}-1).
\]
\noindent Die Ausdrücke (5) und (4) oben auf S. 492 ergeben also
\[
b_0=r^{\frac14},\quad b_{2n}=r^{2n}(r^{2n}-1),\quad b_{2n+1}=r^{4n+2}\qquad(n=0,1,2,\ldotp\,\ldotp\,\ldotp),
\]
\noindent was nach Weglassen des Faktors \(r^{\frac14}\) in Reihe und Kettenbruch für \(x=1,\ r^2=a\) mit der Forme
\par\vfill\noindent X 1.\hfill65
\par\endgroup

\clearpage\SourceLeaf{543}\ArithmeticHead{514}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent von \textsc{Gauss} übereinstimmt. Reihe und Kettenbruch von \textsc{Gauss} konvergieren\footnote{Vgl. \textsc{Eisenstein}, Mathem. Abhandlungen, S. 176.} für \(|a|<1\), sie sind also im ersten Beispiel der Nr. 7, in dem \(a=2\) gilt, beide divergent.

\indent Die Tagebuchaufzeichnung, von der hier die Rede ist, stellt das älteste \textls[120]{unmittelbare} Zeugnis dafür dar, dass \textsc{Gauss} sich mit den Potenzreihen beschäftigt hat, deren Exponenten eine arithmetische Reihe zweiter Ordnung bilden; vgl. die Bemerkungen oben auf S. 262, 266 und den in der zweiten Abteilung dieses Bandes abgedruckten Aufsatz »Über \textsc{Gauss}' Arbeiten zur Funktionentheorie«.

\indent \textsc{Eisenstein} ist im Juli 1844 nach Göttingen gekommen (siehe \textit{Briefwechsel zwischen Gauss und Schumacher} IV, Altona 1862, S. 265, 266); der auf Dezember 1843 datierte Aufsatz im 27. Band des \textsc{Crelle}’schen Journals ist also sicher nicht unmittelbar von \textsc{Gauss} beeinflusst. Dagegen könnte dem \textit{Theorema} im 29. Band des Journals eine persönliche Anregung von \textsc{Gauss} vorangegangen sein; man ist versucht, die einleitenden Worte\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{»Der hoch angesehene \textsc{Gauss} [\textit{Summatio quarundam serierum singularium}, 1811, art. 8., Werke II, S. 20] fand die folgende Gleichheit zwischen zwei recht schwer zugänglichen Ausdrücken
\[
1+x+x^3+x^6+x^{10}+\text{etc.}=\frac{1-x^2}{1-x}.\frac{1-x^4}{1-x^3}.\frac{1-x^6}{1-x^5}.\frac{1-x^8}{1-x^7}\ \text{etc.}
\]
\noindent Nicht weniger bemerkenswert dürfte die folgende Entwicklung derselben Reihe sein
\begin{center}
\begin{tikzpicture}[x=1em,y=1em]
\node[anchor=east,inner sep=0] at (-1.2,-.5) {\(1+x+x^3+x^6+x^{10}+\text{etc.}=\)};
\node[inner sep=0] at (0,0) {\(1\)};
\draw (-.9,-.5)--(1,-.5);
\node[inner sep=0] at (0,-1.1) {\(1-\)};
\node[inner sep=0] at (2,-1.1) {\(x\)};
\draw (1.1,-1.6)--(3,-1.6);
\node[inner sep=0] at (2,-2.2) {\(1-\)};
\node[inner sep=0] at (4.5,-2.2) {\(x^2-x\)};
\draw (3.2,-2.7)--(5.8,-2.7);
\node[inner sep=0] at (4.5,-3.3) {\(1-\text{etc.}\)};
\node[anchor=west,inner sep=0] at (6,-2.7) {«};
\end{tikzpicture}
\end{center}
}\endgroup geradezu für die Wiedergabe einer von \textsc{Gauss} gemachten Äußerung zu halten.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{59}
\indent Die Formen der Integralformeln:
\[
\int e^{-t^\alpha}dt\quad\text{und}\quad\int\frac{du}{{}^{\beta}\!\surd(1+u^\gamma)}
\]
\noindent habe ich miteinander verglichen.
\par\noindent\hfill[1797] M[a]rt. 2.

\medskip\begingroup\small\makeatletter\let\veqno\@@leqno\makeatother
\indent Wahrscheinlich sind hier die zwischen den Grenzen \(0\) und \(+\infty\) genommenen bestimmten Integrale gemeint. Die Substitutionen
\[
t^\alpha=x\quad\text{beziehungsweise}\quad u^\gamma=\frac{x}{1-x}
\]
\noindent ergeben nämlich
\begin{equation*}\tag*{(1)}
\int_0^{+\infty}e^{-t^\alpha}dt=\frac1\alpha\int_0^{+\infty}e^{-x}x^{\frac1\alpha-1}dx,
\end{equation*}
\begin{equation*}\tag*{(2)}
\int_0^{+\infty}\frac{du}{\sqrt[\beta]{1+u^\gamma}}=\frac1\gamma\int_0^1x^{\frac1\gamma-1}(1-x)^{\frac1\beta-\frac1\gamma-1}dx,
\end{equation*}
\par\endgroup

\clearpage\SourceLeaf{544}\ArithmeticHead{515}{R}{1797 FEBR. 16—1797 MART.}
\begingroup\small
\noindent sodass die Beziehung zwischen den Integralen (1) und (2) auf die bekannte Gleichung zwischen den \textsc{Euler}'schen Integralen hinausläuft, die \textsc{Euler} in der Abhandlung \textit{Evolutio formulae integralis \(\int x^{f-1}dx\,(lx)^{\frac mn}\) integratione a valore \(x=0\) ad \(x=1\) extensa}\footnote{Novi Commentarii Acad. Petrop. \textbf{16} (1771), 1772, S. 91, L. \textsc{Euleri} Opera omnia, ser. I, vol. 17, S. 316, siehe insbesondere § 25, S. 330 und das \textit{Supplementum}, S. 354 der Opera.} angegeben hat und die in den jetzt üblichen Bezeichnungen so lautet:
\[
\mathrm{B}(p,q)=\frac{\Gamma(p)\Gamma(q)}{\Gamma(p+q)};
\]
\noindent vgl. auch den art. 28. der \textsc{Gauss}'schen Abhandlung \textit{circa seriem} aus dem Jahr 1812, Werke III, S. 251.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{60}
\indent Warum man zu einer Gleichung vom Grad \(nn^{\mathrm{ti}}\) gelangt, wenn man die Lemniskatenkurve in \(n\) Teile teilt.
\par\noindent\hfill[1797] M[a]rt. 19.

\medskip\begingroup\small
\indent Während der Grad der Gleichung, von der die Teilung des Kreises in \(n\) gleiche Teile abhängt, gleich der Anzahl der Teile ist, ergab sich für die mithilfe des \textsc{Euler}'schen Additionstheorems gebildete Gleichung, von der die Teilung der Lemniskate in \(n\) Teile abhängt, als Grad \(n^2\). Der Grund hierfür, d. h. die Bedeutung nicht nur der \(n\) reellen, sondern auch der \(n^2-n\) komplexen Wurzeln\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Vgl. oben S. 162 das »Determ. rad. imag.« für die Fünfteilung. Im Text der Tagebuchaufzeichnung hieß das zweite Wort (vgl. die Nachbildung) ursprünglich \textls[120]{mehr}; \textsc{Gauss} wollte also etwa schreiben: Warum mehr als \(n\) Wurzeln vorhanden sind usw.}\endgroup, ergibt sich nur aus der \textls[120]{doppelten Periodizität} der lemniskatischen Funktion. \textsc{Gauss} hatte also am 19. März 1797 bereits die doppelte Periode entdeckt. Damit war ihm der Weg eröffnet, die Nullstellen und Polstellen des lemniskatischen Sinus und Kosinus zu finden und diese Funktionen als Quotienten doppelt unendlicher Produkte darzustellen; siehe die oben S. 153 ff. in den art. [2.]—[6.] abgedruckten Leiste-Aufzeichnungen. Ferner sah er sich genötigt, seine Funktionen auch für komplexe Werte des Arguments zu betrachten. In der Tat findet sich auf dem letzten Blatt des \textit{Tagebuchs}, mit dem etwas verwischten, aber noch deutlich erkennbaren Datum »1797, Apr. 15.«, also im unmittelbaren Anschluss an die in den Tagebuchnotizen Nr. 60 bis Nr. 63 vermerkten Entdeckungen, die Aufzeichnung:
\par\endgroup
\indent \textls[120]{Imaginäre Größen:} Gesucht wird ein allgemeines Kriterium, nach dem\linebreak komplexe Funktionen mehrerer Variablen von nichtkomplexen unterschieden werden können.

\begingroup\small
\indent Zur Lemniskatenteilung selbst vgl. die oben S. 160 ff. im Abschnitt [III.] zusammengestellten Aufzeichnungen, ferner die Tagebuchnotiz Nr. 62 und die berühmte Stelle im art. 335. des siebten Abschnitts der \textit{Disquisitiones arithmeticae} (1801), Werke I, S. 412, 413.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{61}
\indent Von den Potenzen des Integ[rals]
\[
\int\frac{dx}{\surd(1-x^4)}\qquad(0\ldotp\,\ldotp\,\ldotp1)
\]
\par\vfill\noindent\hfill65\textsuperscript{*}

\clearpage\SourceLeaf{545}\ArithmeticHead{516}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\noindent ist abhängig
\[
\Sigma\left(\frac{mm+6mn+nn}{(mm+nn)^4}\right)^k.
\]
\noindent\hfill[1797 Mart.]

\medskip\begingroup\small
\indent Es ist für positive ganzzahlige Werte von \(k\)
\[
S_k=\sum_{m,n}\left\{\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}\right\}^k
=\frac12\sum_{m,n}\left\{\frac1{(m+n\sqrt{-1})^4}+\frac1{(m-n\sqrt{-1})^4}\right\}^k,
\]
\noindent wobei \(m,n\) alle Paare ganzer Zahlen mit Ausnahme von \(m=0,n=0\) durchlaufen. Die \(S_k\) lassen sich also in einfacher Weise durch die
\[
s_k=\sum_{m,n}\frac1{(m+n\sqrt{-1})^{4k}}\qquad(k=1,2,3,\ldotp\,\ldotp\,\ldotp)
\]
\noindent ausdrücken, und von dieser Summe lässt sich leicht zeigen, dass sie sich von der \(k\)-ten Potenz der Größe
\[
\Pi=\int_0^1\frac{dx}{\sqrt{1-x^4}}
\]
\noindent nur durch einen rationalen Zahlenfaktor unterscheidet. Man braucht dazu nur auf die Formeln zurückzugreifen, die \textsc{Gauss} um dieselbe Zeit (März 1797) in den \textsc{Leiste} eingetragen hat und die in dem Abschnitt [II.] über \textit{Lemniskatische Funktionen} oben S. 153 ff. abgedruckt sind. Man bilde nämlich den Logarithmus jedes einzelnen Faktors des doppelt unendlichen Produkts, das in der Darstellung von \(\operatorname{sinlemn}x\), oben art. [2.], S. 153, den Zähler bildet, also \(\displaystyle\log\left(1-\frac1{(m+n\sqrt{-1})^4}\frac{x^4}{\Pi^4}\right)\), entwickle ihn nach Potenzen von \(\displaystyle\left\{\frac1{m+n\sqrt{-1}}\frac{x}{\Pi}\right\}^4\) und summiere wie angegeben über \(m,n\). Man erhält dann für den Logarithmus des Zählers von \(\operatorname{sinlemn}x\), abgesehen von dem Glied \(\log x\), eine nach Potenzen von \(\dfrac{x^4}{\Pi^4}\) fortschreitende Reihe, in der der Koeffizient von \(-\dfrac1k\dfrac{x^{4k}}{\Pi^{4k}}\) gleich \(s_k\) ist. Vergleicht man diese Reihe mit der auf anderem Weg erhaltenen Entwicklung dieses Zählerlogarithmus (siehe oben art. [10.], S. 159, den »log. Numeratoris«), in der die Koeffizienten rationale Zahlen sind, so ergibt sich die Richtigkeit unserer Aussage. Man wird mit Sicherheit behaupten können, dass \textsc{Gauss} diesen Gedankengang verfolgt hat, da sich so am ungezwungensten erklären lässt, weshalb \textsc{Gauss} damals gerade auch die Entwicklungen der Logarithmen von Zähler und Nenner des \(\operatorname{sinlemn}x\) aufgezeichnet hat; vgl. auch die sehr viel spätere Aufzeichnung (auf S. 88 des im Mai 1809 begonnenen Handbuchs 19, Be), die in Werke III, S. 408, abgedruckt ist. Allerdings würde dann das \(mm+6mn+nn\) in unserer Tagebuchnotiz als Schreibfehler für \(m^4-6m^2n^2+n^4\) gelten müssen, was aber umso eher vertretbar ist, als die Größe
\[
\frac{m^4-6m^2n^2+n^4}{(m^2+n^2)^4}
\]
\noindent in dem Doppelprodukt oben S. 153 wirklich vorkommt und auch die Summe \(S_1\) noch an zwei anderen Stellen dieser Leiste-Aufzeichnung (oben S. 155, 156) erscheint. \textsc{Gauss} würde dann hier zum ersten Mal in der Entwicklungsgeschichte der elliptischen Funktionen die Klasse von Reihen betrachtet haben, die in allgemeinster Form in \textsc{Eisensteins} Abhandlung \textit{Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{35}, 1847, S. 153, Mathematische Abhandlungen, 1847, S. 213.} auftreten.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{546}\ArithmeticHead{517}{R}{1797 MART.—1797 MART. 29.}
\NumberedItem{62}
\indent Die Lemniskate lässt sich geometrisch in fünf Teile teilen.
\par\noindent\hfill[1797] M[a]rt. 21.

\medskip\begingroup\small
\indent »Geometrisch« heißt mit Zirkel und Lineal. Die Gleichung für die Fünfteilung siehe oben S. 161 ff. artt. [4.] und [5.], die algebraische Darstellung ihrer reellen Wurzeln ebenda und S. 163, art. [6.]. Vgl. auch die bei Nr. 60 angeführte Stelle der \textit{Disquisitiones arithmeticae}, wobei jedoch zu bemerken ist, dass schon der Graf \textsc{Fagnano} im II. Band der \textit{Produzioni matematiche} (Pesaro, 1750), S. 356 ff.\footnote{Opere matematiche del \textsc{Marchese G. C. de’ Toschi di Fagnano}, II, 1911, S. 304 ff. \textit{Metodo per misurare la lemniscata}, Schediasma II.} gezeigt hat, dass sich die Lemniskate »algebraisch« in gleiche Teile zerlegen lässt, wenn die Anzahl der Teile eine der drei Formen \(2.2^m,\ 3.2^m,\ 5.2^m\) hat, wobei \(m\) eine positive ganze Zahl bezeichnet. Anknüpfend an die bei Nr. 60 erwähnte Stelle der \textit{Disquisitiones arithmeticae} und unter Anwendung der von \textsc{Gauss} für die Kreisteilung entwickelten Methode hat N. H. \textsc{Abel} in seinen \textit{Recherches sur les fonctions elliptiques} (\textsc{Crelles} Journal für Mathematik \textbf{2}, 1827, und \textbf{3}, 1828, Oeuvres, neue Ausgabe, I, 1881, S. 261 ff.) nachgewiesen, dass die Teilung der Lemniskate in \(n\) gleiche Teile für diejenigen Werte von \(n\) mit Zirkel und Lineal ausgeführt werden kann, für die dies beim Kreis möglich ist (siehe Oeuvres I, S. 314 und 361).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{63}
\indent Neben vielem anderen, was die Lemniskatenkurve betrifft, habe ich Folgendes beobachtet:
\par\indent [1)] Der Zähler des als Bruch dargestellten Sinus des doppelten Bogens ist \(=\)
\par\noindent 2 Zähl. Nenn. des Sinus \(\times\) Zähl. Nenn. des Kos. des einfachen Bogens;
\par\indent [2)] Der Nenner dagegen ist \(=(\text{Num. sin.})^4+(\text{Denom. sin.})^4\).
\par\indent [3)] Setzt man nun diesen Nenner für den Bogen \(\pi^l\) gleich \(\theta\), so ist der Nenner des Sinus des Bogens \(k\pi^l,=\theta^{kk}\).
\par\indent [4)] Nun ist
\[
\theta=4{,}810480,
\]
\indent [5)] und der natürliche Logarithmus dieser Zahl ist
\[
=1{,}570796\quad\text{i. e.}\ =\tfrac12\pi,
\]
\noindent was höchst bemerkenswert ist. Der Beweis dieser Eigenschaft verspricht äußerst bedeutende Fortschritte in der Analysis.
\par\noindent\hfill[1797] Mart. 29.

\medskip\begingroup\small
\indent Man findet die hier zusammengestellten fünf Aussagen in den oben S. 156 ff. artt. [7.] und [8.] abgedruckten Leisteaufzeichnungen entwickelt. Setzt man wie a. a. O.
\[
\operatorname{sin\,lemn}\varphi=\frac{M(\varphi)}{N(\varphi)},\quad\operatorname{cos\,lemn}\varphi=\frac{\mu(\varphi)}{\nu(\varphi)},
\]
\par\endgroup

\clearpage\SourceLeaf{547}\ArithmeticHead{518}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent so ist nach den beiden ersten Aussagen (siehe oben S. 157)
\[
\begin{aligned}
M(2\varphi)&=2M(\varphi)N(\varphi)\mu(\varphi)\nu(\varphi),\\
N(2\varphi)&=M(\varphi)^4+N(\varphi)^4.
\end{aligned}
\]
\indent Die hier in der Tagebuchaufzeichnung mit \(\pi^l\) bezeichnete Größe wird in der Leistehandschrift mit \(\Pi\) bezeichnet, wir haben dafür in dem Abdruck das von \textsc{Gauss} später stets benutzte \(\varpi\) gesetzt. Die hier mit \(\theta\) bezeichnete Größe heißt im \textsc{Leiste} (siehe oben S. 157) \(2a^4\); es ist also nach der dritten Aussage (siehe oben S. 157)
\[
N(\varpi)=\theta,\quad N(k\varpi)=\theta^{kk}
\]
\noindent für ein positives ganzzahliges \(k\). Ferner ist nach der vierten und fünften Aussage (siehe oben S. 158)
\[
N(\varpi)=4{,}81048,\quad\log4{,}81048=1{,}5708=\frac\pi2.
\]
\noindent Der »Beweis« der hier nur durch numerische Rechnung erkannten Eigenschaft [5)] gelingt \textsc{Gauss} erst im Juli 1798; vgl. die Bemerkungen zu der Tagebuchaufzeichnung Nr. 92.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{64}
\indent Ich habe elegantere Beweise für den Zusammenhang der Teiler der Form \(\square-a,+1\) mit \(-1,\pm2\) gefunden.
\par\noindent\hfill[1797] Iun. 17.\quad Gotting[ae]

\medskip\begingroup\small
\indent Dies bezieht sich auf die in den artt. 147.—150. der \textit{Disquisitiones arithmeticae}, Werke I, S. 113 behandelte Frage. Es werden dort bezüglich der Teiler von \(x^2-\alpha\) die Fälle unterschieden:
\par\indent 1) \(\alpha\) von der Form \(4n+1\) oder \(-(4n-1)\),
\par\indent 2) \(\alpha\) von der Form \(-(4n+1)\) oder \(4n-1\),
\par\indent 3) \(\alpha\) von der Form \(\pm(4n+2)\).
\par\noindent Die Aufzeichnung wäre also so zu lesen: Ich habe elegantere Beweise für den Zusammenhang der Teiler der Form \(\square-\alpha\) mit \(+1,-1,\pm2\) gefunden. (Nach einer Mitteilung von S. \textsc{Gundelfinger} in einem Brief an F. \textsc{Klein} vom 10. April 1903.)
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{65}
\indent Ich habe die zweite Herleitung der Theorie der Vielecke ausgearbeitet.
\par\noindent\hfill[1797] Iul. 17.\quad Gotting[ae]

\medskip\begingroup\small
\indent Vgl. die folgende Notiz.
\par\endgroup

\NumberedItem{66}
\indent Mit jeder der beiden Methoden lässt sich zeigen, dass nur \textls[120]{reine} Gleichungen gelöst werden müssen.
\par\noindent\hfill[1797 Iul.]

\medskip\begingroup\small
\indent Außer der Methode des art. 352. der \textit{Disquisitiones arithmeticae} (Werke I, S. 431) hat \textsc{Gauss} für die Lösung der Kreisteilungsgleichung noch eine auf der Anwendung der \textsc{Lagrange}schen Resolvente (vgl.
\par\endgroup

\clearpage\SourceLeaf{548}\ArithmeticHead{519}{R}{1797 MART. 29—1797 IUL. 23.}
\begingroup\small
\noindent die Tagebuchnotiz Nr. 37) beruhende Methode angegeben, die im art. 360. der \textit{Disquisitiones arithmeticae} (Werke I, S. 450) dargelegt ist. Am Schluss des art. 18. der nachgelassenen Abhandlung \textit{Disquisitionum circa aequationes puras ulterior evolutio} (Werke II, S. 263) spricht \textsc{Gauss} von gewissen allgemeinen Untersuchungen, »die die \textls[120]{zweite} Theorie der reinen Gleichungen, die in art. 360. der \textit{Disquiss. Arithm.} begonnen wurde, näher erläutern«; daraus geht hervor, dass er in der Tagebuchnotiz Nr. 65 mit der \textls[120]{zweiten Herleitung} eben die Methode des art. 360. meint.\linebreak Es scheint übrigens, dass \textsc{Gauss} das Wesen dieser Methode schon erkannt hatte, als er die Tagebuchnotiz Nr. 55 schrieb, und dass es sich bei Nr. 65 nur noch um die vollständige Durchführung handelte. Die Notiz Nr. 66 hebt hervor, dass beide Methoden die Lösung der Kreisteilungsgleichung durch reine Gleichungen, d. h. durch Wurzelziehen, ermöglichen. Vgl. den Artikel 15 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 37.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{67}
\indent Was wir am Oct. 1. durch Induktion gefunden haben, haben wir durch einen Beweis abgesichert.
\par\noindent\hfill[1797] Iul. 20.

\medskip\begingroup\small
\indent Siehe oben S. 505 die Notiz Nr. 39 vom 1. Oktober 1796 und die zugehörige Anmerkung. Der Beweis findet sich im art. 358. der \textit{Disquisitiones arithmeticae}, Werke I, S. 445.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{68}
\indent Den Sonderfall bei der Lösung der Kongruenz
\[
x^n-1\equiv0
\]
\noindent (nämlich wenn die Hilfskongruenz gleiche Wurzeln hat), der uns so lange zu schaffen gemacht hat, haben wir mit größtem Erfolg bewältigt, und zwar durch die Lösung von Kongruenzen für den Fall, dass der Modul eine \textls[120]{Potenz} einer Primzahl ist.
\par\noindent\hfill[1797] Iul. 21.

\medskip\begingroup\small
\indent Vgl. hierzu die \textit{Anmerkung} zum art. 251. der \textit{Analysis Residuorum}, Werke II. S. 209, und die zu diesem Artikel gehörige Bemerkung von \textsc{Dedekind} ebenda, S. 241, ferner das Ende des art. 363. ebenda S. 232 und den art. 372. ebenda S. 237. Siehe auch den Artikel 16 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten«, Werke X 2, S. 42.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{69}
\indent Wenn
\begingroup\makeatletter\let\veqno\@@leqno\makeatother
\begin{equation*}\tag*{(A)}
x^{\mu+\nu}+ax^{\mu+\nu-1}+bx^{\mu+\nu-2}+\ldotp\,\ldotp\,\ldotp+n
\end{equation*}
\noindent durch
\begin{equation*}\tag*{(B)}
x^\mu+\alpha x^{\mu-1}+\beta x^{\mu-2}+\ldotp\,\ldotp\,\ldotp+m
\end{equation*}
\par\endgroup

\clearpage\SourceLeaf{549}\ArithmeticHead{520}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\noindent geteilt wird und alle Koeffizienten in (A), \(a,b,c,\) usw., ganze Zahlen sind, alle Koeffizienten in (B) dagegen rational, so sind auch diese alle ganzzahlig, und der letzte Koeffizient \(n\) ist durch den letzten Koeffizienten \(m\) teilbar.
\par\noindent\hfill[1797] Iul. 23.

\medskip\begingroup\small
\indent Dieser Satz wird im art. 42. der \textit{Disquisitiones arithmeticae}, Werke I, S. 34, bewiesen. \textsc{Gauss} benutzt ihn auch im art. 341. der \textit{Disquisitiones arithmeticae}, Werke I, S. 418, 419, beim Beweis der Irreduzibilität der Kreisteilungsgleichung für den Fall eines Primzahlgrades. Mithin muss \textsc{Gauss} die Aussage der Tagebuchnotiz Nr. 40, die ja auf den Satz des art. 341. hinausläuft, am 9. Oktober 1796 entweder anders als in den \textit{Disquisitiones arithmeticae} oder noch nicht vollständig bewiesen haben. Vgl. auch die Anmerkung zum art. 42. der \textit{Disquisitiones arithmeticae}, Werke I, S. 475, wo das Datum 1797 Jul. 22. angegeben ist. — In der Handschrift stehen in den Exponenten der Ausdrücke (A), (B) die Buchstaben \(m,n\) statt \(\mu,\nu\).
\par\noindent\hfill\textsc{Klein.\quad Loewy.}
\par\endgroup

\NumberedItem{70}
\indent Vielleicht können alle Produkte aus
\[
(a+b\rho+c\rho^2+d\rho^3+\ldotp\,\ldotp\,\ldotp)
\]
\noindent (wobei \(\rho\) alle Primitivwurzeln der Gleichung \(x^n=1\) durchläuft) auf die Form
\[
(x-\rho y)(x-\rho^2y)\ldotp\,\ldotp\,\ldotp
\]
\noindent zurückgeführt werden[\textsuperscript{*})]\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht \textls[120]{kann}.]}\endgroup. Denn es gilt:
\[
\begin{aligned}
(a+b\rho+c\rho^2)\times(a+b\rho^2+c\rho)&={}\\
&(a-b)^2+(a-b)(c-a)+(c-a)^2
\end{aligned}
\]
\[
\begin{aligned}
(a+b\rho+c\rho^2+d\rho^3)\times(a+b\rho^3+c\rho^2+d\rho)&={}\\
&(a-c)^2+(b-d)^2
\end{aligned}
\]
\[
\begin{aligned}
&(a+b\rho+c\rho^2+d\rho^3+e\rho^4+f\rho^5)\times\qquad=(a+b-d-e)^2\\
&\qquad-(a+b-d-e)(a-c-d-f)+(a-c-d-f)^2\\
&\hspace{15em}=(a+b-d-e)^2\\
&\qquad+(a+b-d-e)(b+c-e-f)+(b+c-e-f)^2.
\end{aligned}
\]
\noindent\hfill Siehe Febr. 4.

\indent Das ist falsch. Daraus würde nämlich folgen, dass das Produkt zweier Zahlen, die sich in der Form eines Produkts aus \((x-\rho y)\) darstellen lassen, dieselbe Form hat, was sich leicht widerlegen lässt.
\par\noindent\hfill[1797 Iul.]

\medskip\begingroup\small
\indent Im zweiten und dritten Glied der letzten Gleichung scheinen einige Vorzeichen falsch notiert worden zu sein, denn es gilt die Identität:
\[
\begin{aligned}
&-(a+b-d-e)(a-c-d+f)+(a-c-d+f)^2\\
&\qquad=-(a+b-d-e)(b+c-e-f)+(b+c-e-f)^2.
\end{aligned}
\]
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{550}\ArithmeticHead{521}{R}{1797 IUL. 23—1797 AUG. 1.}
\NumberedItem{71}
\indent Es wird bewiesen, dass mehrere Perioden der Wurzeln der Gleichung \(x^n=1\) nicht dieselbe Summe haben können.
\par\noindent\hfill[1797] Iul. 27.\quad Gott[ingae]

\medskip\begingroup\small
\indent Vgl. die Notiz Nr. 73 vom 1. August 1797.
\par\endgroup

\NumberedItem{72}
\indent Ich habe die Möglichkeit einer Ebene bewiesen.
\par\noindent\hfill[1797] Iul. 28.\quad Gotting[ae]

\medskip\begingroup\small
\indent Am 6. März 1832 schreibt \textsc{Gauss} an \textsc{Wolfgang Bolyai} (Werke VIII, S. 224): »Um die Geometrie vom Anfang an ordentlich zu behandeln, ist es unerlässlich, die Möglichkeit einer Ebene zu beweisen; die gewöhnliche Definition enthält zu viel und impliziert eigentlich schon stillschweigend ein Theorem. Man muss sich wundern, dass alle Autoren von \textsc{Euklid} bis in die neueste Zeit dabei so nachlässig vorgegangen sind.« Wohl veranlasst durch den Brief an \textsc{Bolyai} hat \textsc{Gauss} im März 1832 seine \textit{Begründung des Planum} im Handbuch 19, Be, S. 153, aufgezeichnet; sie ist in Werke VIII, S. 194, abgedruckt. An derselben Stelle findet man auch unter [2.] eine kurze, aus der Zeit zwischen 1820 und 1830 stammende Notiz über die Notwendigkeit eines Beweises für die Möglichkeit der Ebene. Man vergleiche ferner den Brief an \textsc{Bessel} vom 27. Jan. 1829, Werke VIII, S. 200.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{73}
\indent Was wir am Iul. 27. eingetragen haben, enthält einen Irrtum; doch haben wir die Sache jetzt umso erfolgreicher zu Ende geführt, da wir beweisen können, dass keine Periode eine rationale Zahl sein kann.
\par\noindent\hfill[1797] Aug. 1.

\medskip\begingroup\small
\indent Würden die Notizen Nr. 71 und 73 auf die Kreisteilung, nämlich auf die Einheitswurzeln vom Primzahlgrad, bezogen, so wären sie unmittelbare Folgerungen aus der Aussage der Notiz Nr. 40 vom 9. Oktober 1796, d. h. aus der Irreduzibilität der Kreisteilungsgleichung; dann wäre aber in Nr. 71 nichts falsch. Wie S. \textsc{Gundelfinger} in einem Brief an \textsc{Klein} vom 10. April 1903 bemerkt, wird aber \textsc{Gauss} in Nr. 71 unter \(n\) jedenfalls eine beliebige zusammengesetzte Zahl verstanden haben, und es kämen demnach hier Sätze in Betracht, wie sie zuerst E. E. \textsc{Kummer}\footnote{E. E. \textsc{Kummer}, \textit{Theorie der idealen Primfaktoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist}, Abhandlungen der Akademie der Wissensch. zu Berlin (1856) 1857, Mathem. Abh., S. 1; siehe auch zwei Abhandlungen von L. \textsc{Fuchs} in \textsc{Crelles} Journal f. Mathematik \textbf{61}, 1863, S. 374 und \textbf{65}, 1866, S. 74, \textsc{Fuchs}' Werke I, S. 53 und S. 69.} aufgestellt hat. Bedeutet \(n\) eine zusammen-
\par\endgroup
\par\vfill\noindent X1.\hfill66

\clearpage\SourceLeaf{551}\ArithmeticHead{522}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent gesetzte Zahl, so enthält Nr. 71 in der Tat einen Irrtum, da die Perioden \textls[120]{einer Gruppe} (nach \textsc{Kummer} a. a. O. § 2) dann einander gleich sein können, wenn sie verschwinden. Dies kann \textsc{Gauss}, wenn er, wie es sehr wahrscheinlich ist, die Perioden ebenso wie \textsc{Kummer} definiert hat, nachträglich sehr wohl erkannt haben, und Nr. 73 bedeutet dann, wenn auch keinen Ersatz für die Aussage von Nr. 71, so doch einen erheblichen Fortschritt in der Erkenntnis dieser Verhältnisse. Unter einer \textls[120]{rationalen} Zahl wäre in Nr. 73 eine \textls[120]{von null verschiedene} zu verstehen.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{74}
\indent Wie bei der Verdopplung der Anzahl der Perioden die Vorzeichen zu bestimmen sind.
\par\noindent\hfill[1797 Aug.]

\medskip\begingroup\small
\indent Hier ist wohl Folgendes gemeint. Geht man von den \(e\) Perioden mit \(f\) Gliedern \(\eta_i\) (Voraussetzung ist ein gerades \(f\)) zu den \(2e\) Perioden mit \(\dfrac f2\) Gliedern \(\eta'_i\) über, so sind diese durch jene mittels quadratischer Gleichungen bestimmt, und es fragt sich, welches Vorzeichen der bei der Lösung dieser Gleichungen auftretenden Quadratwurzeln jeder der kleineren Perioden zukommt.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{75}
\indent Die Anzahl der irreduziblen Polynome habe ich durch eine äußerst einfache Analyse ermittelt.
\par\noindent\hfill[1797] Aug. 26.

\medskip\begingroup\small
\indent Der Anfang einer entsprechenden Tabelle ist bei S. 5 des \textsc{Leiste} aufgezeichnet; man vgl. die artt. 343, 344. der \textit{Analysis Residuorum}, Werke II, S. 220.
\par\noindent\hfill\textsc{Dedekind.}
\par\endgroup

\NumberedItem{76}
\indent \textls[120]{Lehrsatz:} Wenn
\[
1+ax+bxx+\text{etc.}+mx^\mu
\]
\noindent ein nach dem Modul \(p\) irreduzibles Polynom ist, so ist:
\[
d+x+x^p+x^{pp}+\text{etc.}+x^{p^{\mu-1}}
\]
\noindent durch dieses Polynom nach diesem Modul teilbar usw. usw.
\par\noindent\hfill[1797] Aug. 30.

\medskip\begingroup\small
\indent Vgl. den art. 356. der \textit{Analysis Residuorum}, Werke II, S. 227.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\clearpage\SourceLeaf{552}\ArithmeticHead{523}{R}{1797 AUG. 1—1797 OCT.}
\NumberedItem{77}
\indent Bewiesen, und durch die Einf[ührung] von Primzahlpotenzmoduln ist der Weg zu vielem Größeren geebnet.
\par\noindent\hfill[1797] Aug. 31.

\medskip\begingroup\small
\indent Vgl. die Nr. 76. Siehe den art. 372. der \textit{Analysis Residuorum}, Werke II, S. 237.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{78}
\indent Aug. 1. wird allgemeiner auf beliebige Moduln übertragen.
\par\noindent\hfill[1797] Sept. 4.

\medskip\begingroup\small
\indent Hier ist Aug. 1. wohl ein Schreibfehler für Aug. 31., denn es handelt sich ohne Zweifel um den allgemeinsten Fall dessen, was in der Nr. 76 für einen Primzahlmodul, in der Nr. 77 für einen Modul, eine Primzahlpotenz ist, bewiesen worden ist und nun für einen ganz beliebigen Modul erledigt wird. Mit der Nr. 73 vom 1. August hat diese Notiz offenbar nichts zu tun.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{79}
\indent Ich habe die Grundsätze entdeckt, mit deren Hilfe sich die Auflösung von Kongruenzen nach Primzahlpotenzmoduln auf Kongruenzen nach einem Primzahlmodul zurückführen lässt.
\par\noindent\hfill[1797] Sept. 9.

\medskip\begingroup\small
\indent Vgl. die Nr. 77 vom 31. August 1797, ferner die artt. 372 ff. der \textit{Analysis Residuorum}, Werke II, S. 237.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{80}
\indent Mit einer einwandfreien Methode bewiesen, dass Gleichungen imaginäre Wurzeln haben.
\par\noindent\hfill Bruns[vigae, 1797] Oct.
\par\indent Veröff[entlicht] in einer gesond[erten] Dissert[ation\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] im Monat Aug. 1799.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Demonstratio nova theorematis omnem functionem algebraicam rationalem integram unius variabilis in factores primi vel secundi gradus resolvi posse.} Helmstadii bei C. G. \textsc{Fleckeisen}, 1799.]}\endgroup

\medskip\begingroup\small
\indent Siehe Werke III, S. 1. \textsc{Gauss} ist auf Grund dieser Dissertation am 16. Juli 1799\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Siehe den Brief an W. \textsc{Bolyai} vom 16. Dezember 1799, \textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, herausgegeben von F. \textsc{Schmidt} und P. \textsc{Stäckel}, Leipzig 1899, S. 34. In seiner Schrift \textit{K. F. Gauss, Zwölf Kapitel aus seinem Leben}, Leipzig 1878, bezeichnet L. \textsc{Hänselmann}, S. 47, fälschlich den 14. Juli als den Tag, an dem »das Diplom ausgefertigt« wurde. Dass der 16. Juli der richtige Tag ist, wird bestätigt von P. \textsc{Zimmermann}, \textit{Zum Gedächtnis an Karl Friedrich Gauss}, Braunschweigisches Magazin \textbf{5}, 1899, Heft 15; dieser hat die Akten der Helmstedter Fakultät eingesehen. Das Gesuch von \textsc{Gauss} war am 26. Juni 1799 eingereicht worden und bereits am 28. Juni erstattete \textsc{Pfaff}, der die Dissertation schon kannte (vgl. die oben S. 99—105 abgedruckten Briefe), sein Gutachten. Die mündliche Prüfung wurde erlassen und das Diplom, wie es scheint, vor dem Druck der Dissertation ausgestellt, nachdem die Gebühren durch den Herzog von Braunschweig bezahlt worden waren.}\endgroup{} von der philosophischen Fakultät der Universität Helmstedt zum Doktor promoviert worden.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup
\par\vfill\noindent\hfill66\textsuperscript{*}

\clearpage\SourceLeaf{553}\ArithmeticHead{524}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{81}
\indent Neuer Bew[eis] des \textsc{pythagoreischen} Lehrsatzes.
\par\noindent\hfill Bruns[vigae, 1797] Oct. 16.

\medskip\begingroup\small
\indent Der Beweis ist im Nachlass vorhanden:
\par\endgroup
\begin{center}
\textbf{Neuer Beweis des pythagoreischen Lehrsatzes.}\par\medskip
\rule{.31\linewidth}{.35pt}\par
{\small[Zettel in Ff, Kapsel 41.]}\par
\rule{.31\linewidth}{.35pt}
\end{center}
\begin{center}
\begin{tikzpicture}[x=.92cm,y=.92cm,line width=.55pt]
\coordinate (D) at (0,0);\coordinate (A) at (1.9,0);
\coordinate (B) at (4.8,0);\coordinate (F) at (9.5,0);
\coordinate (C) at (1.9,3.8);
\draw (A)--(C)--(B)--cycle;
\draw[dash pattern=on 3pt off 3pt] (D)--(A) (B)--(F) (D)--(C)--(F);
\draw[dash pattern=on 3pt off 3pt] (0,0)..controls(.01,.28)and(.04,.54)..(.07,.78);
\draw[dash pattern=on 3pt off 3pt] (9.5,0)..controls(9.51,.28)and(9.46,.62)..(9.39,.92);
\draw[dash pattern=on 3pt off 3pt] (1.48,3.52)..controls(1.76,3.76)and(2.05,3.99)..(2.34,4.16);
\node[below] at (D) {$D$};\node[below] at (A) {$A$};
\node[below] at (B) {$B$};\node[below] at (F) {$F$};
\node[above left,inner sep=2pt] at (C) {$C$};
\end{tikzpicture}
\end{center}
\begin{center}\textls[120]{Lehrsatz.}\end{center}
\indent Ist der Winkel des Dreiecks \(ABC\) ein rechter, so gilt
\[
AB^{\mathrm{qu}}+AC^{\mathrm{qu}}=BC^{\mathrm{qu}}.
\]
\noindent\textls[120]{Bew[eis].}
\par\indent Man verlängere \(AB\) nach beiden Seiten so, dass
\[
BD=BF=BC.
\]
\noindent Dann sind die Dreiecke \(CBD,\ CBF\) gleichschenklig, und für die Winkel gilt
\[
BDC=BCD;\quad BCF=BFC.
\]
\noindent Es gilt aber
\[
BDC+DCB+BCF+CFB=2\text{ rechten Winkeln.}
\]
\noindent Folglich ist \(DCB+BCF\) \(=\) einem rechten Winkel. Daher ist der Winkel \(CDA=ACF\), und die Dreiecke

\clearpage\SourceLeaf{554}\ArithmeticHead{525}{R}{1797 OCT. 16—1798 APR.}
\noindent\(ACD,\ AFC\) sind ähnlich. Folglich gilt
\[
AC:AD=AF:AC
\]
\noindent und \(AC^{\mathrm{qu}}=\) dem Rechteck aus \(AD\) und \(AF\), d. h. aus \(BC-AB\) und \(BC+AB\). Daher gilt (\textsc{Eucl.} Elem. II)
\[
AC^{\mathrm{qu}}=BC^{\mathrm{qu}}-AB^{\mathrm{qu}}
\]
\noindent und
\[
AC^{\mathrm{qu}}+AB^{\mathrm{qu}}=BC^{\mathrm{qu}}\qquad\qquad QED.
\]

\NumberedItem{82}
\indent Für die Reihe
\[
x-\frac12x^2+\frac1{12}x^3-\frac1{144}x^4\ldots
\]
\noindent haben wir die Summe betrachtet und festgestellt, dass sie \(=0\) ist, wenn
\[
2\surd x+\frac3{16}\frac1{\surd x}-\frac{21}{1024}\frac1{\surd{.}3x}\ldots=\left(k+\frac14\right)\pi.
\]
\par\noindent\hfill Brunsv[igae, 1797] Oct. 16.

\medskip\begingroup\small
\indent Eine Erläuterung und Bestätigung dieser Aufzeichnung findet man oben auf S. 388—389. Hier sei nur wiederholt, dass auf der linken Seite der Gleichung im dritten Glied statt \(\surd{.}3x\) \(\sqrt{x^3}\) gelesen werden muss.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{83}
\indent Setzt man:
\[
l(1+x)=\varphi'x;\quad l(1+\varphi'x)=\varphi''x;\quad l(1+\varphi''x)=\varphi'''x,\quad\text{etc.}
\]
\noindent so gilt
\[
\varphi^i x={}^3\!\surd\frac1{\frac32 i}+\cdots.
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\par\noindent\hfill Brunsv[igae, 1798] Apr.\footnotemark
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Die Unterbrechung in den Eintragungen vom 16. Oktober 1797 bis zum April 1798 lässt darauf schließen, dass \textsc{Gauss}, als er sich Mitte Oktober 1797 nach Göttingen begab, das Tagebuch in Braunschweig zurückgelassen hatte. Erst nach seiner Rückkehr setzt er die Aufzeichnungen fort.]}
\par\endgroup

\medskip\begingroup\small
\indent In dieser Aufzeichnung wird die aus einer Funktion \(l(1+x)\) gebildete \(i\)-te Iterierte \(\varphi^{(i)}(x)\) durch eine Reihe dargestellt, deren erstes Glied als einziges angegeben ist und vermuten lässt, dass sie zur Bestimmung des asymptotischen Verhaltens von \(\varphi^{(i)}(x)\) für große Werte des Index \(i\) dienen soll. Welche Funktion \textsc{Gauss} hier unter \(l(1+x)\) versteht, lässt sich unmittelbar weder aus der Aufzeichnung selbst noch aus
\par\endgroup

\clearpage\SourceLeaf{555}\ArithmeticHead{526}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent anderen Stücken des Nachlasses feststellen. Man könnte daran denken, \(l(1+x)\) mit dem natürlichen Logarithmus oder mit der im \textit{Specimen termini medii etc.} (oben, S. 172) auftretenden Funktion, die im art. [3.] (oben, S. 174) mit \(l(1+x)\) bezeichnet wird, zu identifizieren, d. h. also in der Umgebung von \(x=0\) zu setzen
\begin{equation}
l(1+x)=x-\frac{x^2}{2}+\frac{x^3}{3}-\frac{x^4}{4}+\cdots\tag*{(1)}
\end{equation}
\noindent oder
\begin{equation}
l(1+x)=x-\frac{x^2}{4}+\frac{x^3}{8}-\frac9{112}x^4+\cdots;\tag*{(2)}
\end{equation}
\noindent aber diese beiden Möglichkeiten scheiden aus, da, wie sich gleich zeigen wird, für die beiden Funktionen (1), (2) das Anfangsglied der Entwicklung der \(i\)-ten Iterierten anders lautet, als \textsc{Gauss} es angibt. Wir wollen vielmehr fragen, was sich aus dem von \textsc{Gauss} angegebenen Anfangsglied für die Funktion \(l(1+x)\) erschließen lässt, wenn wir annehmen, dass diese Funktion in der Umgebung von \(x=0\) in der Form
\begin{equation}
l(1+x)=x+a_2x^2+a_3x^3+\cdots\tag*{(3)}
\end{equation}
\noindent entwickelt werden kann.

Setzt man
\begin{equation}
l(1+x)=x_1,\quad l(1+x_1)=x_2,\quad\ldots,\quad l(1+x_i)=x_{i+1},\quad\ldots,\tag*{(4)}
\end{equation}
\noindent so gilt für \(x_i=\varphi^{(i)}(x)\) die Funktional- oder Differenzengleichung
\begin{equation}
x_{i+1}=x_i+a_2x_i^2+a_3x_i^3+\cdots.\tag*{(5)}
\end{equation}
\noindent Diese Gleichung ist als besonderer Fall in der Gleichung
\begin{equation}
\begin{gathered}
x_{i+1}=ax_i+\sum A_{\lambda\mu}\left(\frac1i\right)^\lambda x_i^\mu
\qquad(\lambda=1,\ \mu=0;\ \lambda+\mu\geqq1)
\end{gathered}\tag*{(6)}
\end{equation}
\noindent enthalten, die J. \textsc{Horn} unter der Voraussetzung \(a\ne1\) im ersten Teil seiner Abhandlung \textit{Laplacesche Integrale als Lösungen von Funktionalgleichungen}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{146}, 1915, S. 95.} untersucht. Den Fall \(a=1\), der nach (5) gerade hier für uns in Betracht kommt\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Die Begründung dafür, dass hier nur die Form (5), also die Form (3) der Entwicklung von \(l(1+x)\) in Betracht kommt, geben wir weiter unten.}\endgroup, hat \textsc{Horn} a. a. O. nicht behandelt; in einer brieflichen Mitteilung macht er dazu die folgenden Ausführungen. Die Gleichung (5) oder, wie wir sie schreiben wollen:
\begin{equation}
x_{i+1}=x_i+a_{m+1}x_i^{m+1}+a_{m+2}x_i^{m+2}+\cdots,\tag*{(7)}
\end{equation}
\noindent wobei \(a_{m+1}\ne0\) sein soll, wird formal durch eine Reihe der Form
\begin{equation}
x_i=\sum C_{\lambda\mu}i^{-\frac{\lambda+1}{m}}\left(\frac{\log i}{i}\right)^\mu
\qquad(\lambda,\mu=0,1,2,\ldots)\tag*{(8)}
\end{equation}
\noindent erfüllt, in der die Koeffizienten durch Rekursionsformeln bestimmt werden, mit Ausnahme von \(C_{m0}\), das als frei wählbare Konstante (oder als periodische Funktion von \(i\) mit der Periode 1) anzusehen ist. Der Anfangskoeffizient \(C_{00}\) ergibt sich, da
\[
\begin{aligned}
x_{i+1}-x_i&=C_{00}\left\{(i+1)^{-\frac1m}-i^{-\frac1m}\right\}+\cdots\\
&=C_{00}i^{-\frac1m}\left\{\left(1+\frac1i\right)^{-\frac1m}-1\right\}+\cdots\\
&=-\frac{C_{00}}m i^{-\frac{m+1}{m}}+\cdots,
\end{aligned}
\]
\[
a_{m+1}x_i^{m+1}+\cdots=a_{m+1}C_{00}^{m+1}i^{-\frac{m+1}{m}}+\cdots
\]
\par\endgroup

\clearpage\SourceLeaf{556}\ArithmeticHead{527}{R}{1798 APR.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent ist, aus der Gleichung
\[
-\frac{C_{00}}m=a_{m+1}C_{00}^{m+1};
\]
\noindent die Reihe (8) lautet also, wenn wir nur das Anfangsglied angeben,
\begin{equation}
x_i=\sqrt[m]{-\frac1{ma_{m+1}i}}+\cdots.\tag*{(9)}
\end{equation}

Um Übereinstimmung mit dem Anfangsglied von \textsc{Gauss} zu erzielen, muss man wählen
\begin{equation}
m=3,\quad a_{m+1}=-\tfrac12,\tag*{(10)}
\end{equation}
\noindent d. h. für \(l(1+x)\) eine Entwicklung in der Umgebung von \(x=0\) von der Form
\begin{equation}
l(1+x)=x-\frac{x^4}{2}+x^5\mathfrak{P}(x),\tag*{(11)}
\end{equation}
\noindent wobei \(\mathfrak{P}(x)\) eine beliebige gewöhnliche Potenzreihe bezeichnet, die in der Umgebung von \(x=0\) konvergiert. Dagegen würde für die Annahmen (1) beziehungsweise (2) das Anfangsglied der Entwicklung (8) \(\frac2i\) beziehungsweise \(\frac4i\) lauten.

\textsc{Horn} bemerkt weiter, dass nun mithilfe der von ihm sonst angewandten Methoden die Reihe (8) mit den Lösungen der Differenzengleichung (7) in Verbindung zu bringen und, um aus (8) eine asymptotische Reihe für die \(i\)-te Iterierte \(x_i\) zu erhalten, das noch frei wählbare \(C_{m0}\) so zu bestimmen wäre, dass die entsprechende Lösung von (7) die Anfangsbedingung \(x_0=x\) erfüllt.

Will man sich aber darauf beschränken, die quantitative Bedeutung des \textls[120]{ersten} Glieds der Reihe (8) deutlich zu machen, so genügen schon die sehr viel einfacheren Methoden, die L. \textsc{Leau}\footnote{\textit{Étude sur les équations fonctionnelles etc.} Dissertation, Paris 1897, auch Annales de la Faculté des Sciences de Toulouse \textbf{11}, Abhandlung E.} angegeben hat. Da bei \textsc{Gauss} nur das erste Glied angegeben ist, erscheint diese Beschränkung gerechtfertigt. Als weitere Vereinfachung wollen wir annehmen, dass die Koeffizienten \(a_{m+1},\ a_{m+2},\ldots\) in der Gleichung (7) reell sind und dass auch \(x\) eine reelle Variable ist, eine Annahme, die \textsc{Gauss} im Jahr 1798 sicher getroffen haben wird. Wir schließen uns nun an \textsc{Leau}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{A. a. O., Kapitel III, S. 29 ff.}\endgroup an.

Nach (7) oder
\begin{equation}
x_i=x_{i-1}+a_{m+1}x_{i-1}^{m+1}+a_{m+2}x_{i-1}^{m+2}+\cdots\tag*{(7)$'$}
\end{equation}
\noindent gilt
\begin{equation}
\frac1{x_i^m}=\frac1{x_{i-1}^m}-h(x_{i-1}),\tag*{(12)}
\end{equation}
\noindent wobei
\begin{equation}
h(x)=\frac1{x^m}-\frac1{x_1^m}=ma_{m+1}+\cdots\tag*{(13)}
\end{equation}
\noindent in der Umgebung von \(x=0\) holomorph ist. Aus (12) folgt
\[
\frac1{x_i^m}=\frac1{x^m}-\left\{h(x)+h(x_1)+\cdots+h(x_{i-1})\right\}
\]
\noindent oder
\begin{equation}
x_i^m=\frac{x^m}{1-(h(x)+\cdots+h(x_{i-1}))x^m}.\tag*{(14)}
\end{equation}
\noindent Setzt man
\begin{equation}
h(x)=ma_{m+1}(1+\delta(x)),\tag*{(15)}
\end{equation}
\par\endgroup

\clearpage\SourceLeaf{557}\ArithmeticHead{528}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent so gilt \(\delta(0)=0\), und \(\delta(x)\) ist in der Umgebung von \(x=0\) holomorph. Um einen bestimmten Fall zu betrachten, nehmen wir an, dass \(a_{m+1}\) \textls[120]{negativ} ist; das trifft auf die bei \textsc{Gauss} vorliegende Form (11) von \(l(1+x)\) tatsächlich zu. Dann ist für hinreichend kleine positive Werte von \(x\) \textls[120]{erstens} \(0<x_1<x\), und man kann \textls[120]{zweitens} \(x\) so klein wählen, dass \(|\delta(x)|<K<1\) gilt. Einen auf diese Weise abgegrenzten Bereich positiver Werte von \(x\) nennen wir \(G\). Liegt \(x\) in \(G\), so liegt also auch jedes \(x_i\) in diesem Bereich, und folglich gilt auch \(|\delta(x_i)|<K<1\); nach (14) und (15) erhalten wir also
\begin{equation}
x_i^m=\frac{x^m}{1-ima_{m+1}x^m\left(1+\frac1i(\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1}))\right)},\tag*{(16)}
\end{equation}
\noindent und da
\[
\frac1i|\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1})|<K<1
\]
\noindent gilt, folgt \(\displaystyle\lim_{i\to\infty}x_i^m=0\), also auch \(\displaystyle\lim_{i\to\infty}x_i=0\). Für ein zum Bereich \(G\) gehörendes \(x\) und ein beliebig kleines positives \(\varepsilon\) kann man also \(k\) so groß wählen, dass für \(i\geqq k\) \(|\delta(x_i)|<\varepsilon\) gilt. Dann gilt
\[
\frac1i|\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1})|<\frac{kK+(i-k)\varepsilon}{i},
\]
\noindent wobei die rechte Seite für \(i\to\infty\) den Grenzwert \(\varepsilon\) hat. Schreibt man nun (16) in der Form
\[
ix_i^m=\frac1{-ma_{m+1}+\frac1{ix^m}-ma_{m+1}\frac1i\bigl(\delta(x)+\delta(x_1)+\cdots+\delta(x_{i-1}\bigr)},
\]
\noindent so erkennt man, dass sich \(ix_i^m\) von \(-\frac1{ma_{m+1}}\) beliebig wenig unterscheidet, wenn \(i\) hinreichend groß gewählt wird. Für \(x\) im Bereich \(G\) gilt also
\[
\lim_{i\to\infty}ix_i^m=-\frac1{ma_{m+1}},
\]
\noindent oder etwas anders geschrieben
\begin{equation}
\lim_{i\to\infty}\sqrt[m]{i}\left(x_i-\sqrt[m]{-\frac1{ma_{m+1}i}}\right)=0,\tag*{(17)}
\end{equation}
\noindent also insbesondere für den bei \textsc{Gauss} vorliegenden Fall (10)
\begin{equation}
\lim_{i\to\infty}\sqrt[3]{i}\left(\varphi^{(i)}(x)-\sqrt[3]{\frac1{\frac32 i}}\right)=0.\tag*{(18)}
\end{equation}

\textsc{Gauss} hat für seine Funktion \(l(1+x)\) zweifellos die Reihe (8) beziehungsweise (9) formal aufgestellt und dabei den Grenzwert (18) vor Augen gehabt. Wie wir gesehen haben, folgt aus den Angaben unserer Tagebuchaufzeichnung für \(l(1+x)\) nur die Form (11). Dass tatsächlich nur der Ansatz (3) für die Darstellung von \(l(1+x)\) in der Umgebung von \(x=0\) den Angaben der Tagebuchnotiz entspricht, geht daraus hervor, dass für den Ansatz
\begin{equation}
l(1+x)=a_1x+a_2x^2+\cdots,\tag*{(3)$'$}
\end{equation}
\noindent wobei \(a_1\ne1\) ist, also für die Differenzengleichung
\begin{equation}
x_{i+1}=a_1x_i+a_2x_i^2+\cdots,\tag*{(5)$'$}
\end{equation}
\noindent wenn \(0<|a_1|<1\) vorausgesetzt wird, nach \textsc{Koenigs} (\textit{Recherches sur les intégrales de certaines équations}
\par\endgroup

\clearpage\SourceLeaf{558}\ArithmeticHead{529}{R}{1798 APR.—1798 MAI.}
\begingroup\small
\noindent\textit{fonctionnelles}, Annales de l'École Norm. Sup. 2. Reihe \textbf{1}, 1884, Supplém. S. 1) die Gleichung
\[
\lim_{i\to\infty}\frac{x_i}{a_1^i}=B(x)
\]
\noindent gilt, wobei \(B(x)\) in der Umgebung von \(x=0\) holomorph ist, in \(x=0\) eine Nullstelle erster Ordnung hat und \(B'(0)=1\) gilt.

Vgl. die geschichtlichen Bemerkungen oben auf S. 443, 444.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{84}
\indent In jeder Ordnung gibt es Klassen; damit ist die Zerlegbarkeit von Zahlen in drei Quadrate auf eine solide Theorie zurückgeführt worden.
\par\noindent\hfill Brunsv[igae, 1798] Apr.

\medskip\begingroup\small
\indent \textsc{Gauss} hat hier wohl absichtlich \textls[120]{Ordnung} geschrieben und nicht, wie man zunächst erwarten würde, \textls[120]{Geschlecht}, weil im art. 287. der \textit{Disquisitiones arithmeticae}, Werke I, S. 336, der Nachweis für jede der beiden Ordnungen (eigentlich und uneigentlich primitiv) gesondert geführt wird. Ganz genau müsste es heißen: In jedem Geschlecht jeder Ordnung gibt es Klassen. Vgl. die Angabe in Werke I, S. 476, Bemerkung zum art. 287. III der \textit{Disquisitiones arithmeticae}, »Sie wurden erstmals im April 1798 durch einen Beweis gesichert«.
\par\noindent\hfill\textsc{Klein.}\quad\textsc{Bachmann.}
\par\endgroup

\NumberedItem{85}
\indent Wir haben einen echten Beweis für die Zusammensetzung von Kräften gefunden.
\par\noindent\hfill Gotting[ae, 1798] Mai.

\medskip\begingroup\small
\indent Im Nachlass wurden keine Aufzeichnungen zu diesem Beweis gefunden, aber in einem Brief von F. L. \textsc{Wachter} an \textsc{Gauss}, datiert Altenburg, den 16. Dezember 1814, wird er erwähnt. Es heißt dort:

»\,.\ .\ . Den Beweis von \textsc{Duchayla} für das Kräfteparallelogramm habe ich deswegen als unrichtig bezeichnet, weil ihm in der Gestalt, die ihm \textsc{Poisson} in seiner Mechanik gegeben hat, die Beweiskraft fehlt. Ihr Beweis scheint mir noch wesentlich verschieden zu sein, weil er streng auf dem Begriff einer festen Ebene beruht, während \textsc{Poisson} sich \textls[120]{ausdrücklich} nur auf den Satz stützt, dass es keinen Unterschied mache, an welchem Punkt einer festen Linie eine Kraft wirkt, und dieser Satz scheint mir völlig unzureichend zu sein .\ .\ .«.

Über \textsc{Wachter} vgl. P. \textsc{Stäckel}, Mathematische Annalen \textbf{54}, 1901, S. 49. \textsc{Duchaylas} im Wesentlichen geometrischer Beweis findet sich in der Correspondance de l'école polytechnique, Nr. 4, Paris 1808; \textsc{Poisson} hat ihm in seinem \textit{Traité de mécanique}, Paris 1811, T. I, S. 11, eine analytische Gestalt gegeben.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup
\par\bigskip\noindent X1.\hfill67\hspace*{.14\linewidth}

\clearpage\SourceLeaf{559}\ArithmeticHead{530}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{86}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\indent Ich habe den Lehrsatz von \textsc{la Grange} über die Transformation von Funktionen\footnotemark\ auf Funktionen von beliebig vielen Variablen erweitert.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{In der Handschrift steht \textls[120]{functionem}.]}
\par\noindent\hfill Gotting[ae, 1798] Mai.
\par\endgroup

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\indent Im Nachlass findet sich keine Aufzeichnung, die hier in Betracht kommen könnte, aber in dem oben auf S. 429 abgedruckten Brief an \textsc{Hindenburg} vom 8. Oktober 1799 erwähnt \textsc{Gauss} die hier vermerkte Verallgemeinerung der Umkehrungsformel von \textsc{Lagrange}\footnote{Dass es sich hier wirklich um den Umkehrungssatz von \textsc{Lagrange} handelt, geht zweifelsfrei daraus hervor, dass \textsc{Gauss}, wie die Handschrift erkennen lässt, ursprünglich statt \textls[120]{Transformation} \textls[120]{Umkehrung} schreiben wollte.} und bemerkt, dass er inzwischen das Verfahren von \textsc{Laplace} zum Beweis dieser Formel, das ihm im April 1797 noch unbekannt war, kennengelernt habe. Nun enthält der VIII. Abschnitt derselben Abhandlung von \textsc{Laplace}, in deren VII. Abschnitt dieses Verfahren entwickelt wird (siehe die zweite Fußnote auf S. 430), eine Verallgemeinerung des Satzes von \textsc{Lagrange} auf Funktionen von zwei und mehr Variablen\begingroup\GaussNewcommand{\thefootnote}{***)}\footnote{Eine vereinfachte Darstellung dieser Verallgemeinerung von \textsc{Laplace} gibt G. \textsc{Darboux}, \textit{Sur la série de Laplace}, Comptes Rendus de l'Acad. des Sciences \textbf{68}, Paris 1869, S. 324, vgl. auch T.-J. \textsc{Stieltjes}, \textit{Sur une généralisation de la série de Lagrange}, Annales de l'École Normale (3) \textbf{2}, 1885, S. 93.}\endgroup. \textsc{Gauss} hat also bei seiner Verallgemeinerung jedenfalls an \textsc{Laplace} angeknüpft. Das ist deshalb besonders bemerkenswert, weil \textsc{Gauss} um diese Zeit, also etwa in der ersten Hälfte des Jahres 1798, überhaupt erst angefangen hat, sich mit den Schriften von \textsc{Laplace} zu beschäftigen, vgl. die Notiz Nr. 88 und die zugehörigen Bemerkungen.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{87}
\indent Reihe
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{equation}
1+\frac14+\left(\frac{1\,.\,1}{2\,.\,4}\right)^2+\left(\frac{1\,.\,1\,.\,3}{2\,.\,4\,.\,6}\right)^2+\text{etc.}=\frac4\pi\tag*{[1]}
\end{equation}
\par\endgroup
\noindent zusammen mit der allgemeinen Theorie der Reihen, die Sinus- und Kosinuswerte arithmetisch wachsender Winkel enthalten.
\par\noindent\hfill[1798] Iun.

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}
\indent Welche Teile der allgemeinen Theorie der trigonometrischen Reihen \textsc{Gauss} im Auge hatte, als er die vorstehende Notiz schrieb, ergibt sich aus den Anfangsworten des oben auf S. 433 abgedruckten Briefes an \textsc{Schumacher} vom 5. Februar 1850. Danach handelte es sich um die »Methode, den Grad der Konvergenz« einer solchen Reihe zu bestimmen, d. h. also um die Untersuchung des asymptotischen Verhaltens des allgemeinen Gliedes für große Werte des Index, und zwar insbesondere bei der Entwicklung der Mittelpunktsgleichung nach den Sinuswerten der Vielfachen der mittleren Anomalie. Wir wissen ja auch z. B. aus den Bemerkungen zu \textsc{Ulugh-Beighs} Tafeln\footnote{Diese Bemerkungen hatte \textsc{Gauss} im Frühjahr 1799 v. \textsc{Zach} brieflich mitgeteilt; vgl. die genauen Angaben oben auf S. 444 in den Bemerkungen zum \textit{Briefwechsel} der \textit{Reihenlehre}.}, dass diese Untersuchungen von \textsc{Gauss} bis in die letzten Jahre des achtzehnten Jahrhunderts zurückreichen. Das Studium der Schriften von \textsc{Laplace}, mit dem
\par\endgroup

\clearpage\SourceLeaf{560}\ArithmeticHead{531}{R}{1798 MAI.—1798 IUN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent \textsc{Gauss} den Tagebuchnotizen Nr. 86 und Nr. 88 zufolge etwa zu der hier behandelten Zeit beschäftigt war, ist auch für diese Untersuchungen von Bedeutung gewesen.

Mit diesen geschichtlichen Feststellungen lässt sich auch das Auftreten der Reihe [1] in Einklang bringen. Diese Reihe für \(\frac4\pi\) hat \textsc{Gauss} auch in sein Exemplar des zweiten Bandes von \textsc{Schulzes} Tafelwerk eingetragen, und zwar mit dem Zusatz »\textsc{Euler}, H. d. l'A. 1778, p. 609«. In der Tat findet man in der Histoire de l'Académie des Sciences für das Jahr 1778 (Paris 1781) ab S. 603 der Mémoires die \textit{Extraits de différentes lettres de M. Euler à M. le Marquis de Condorcet}, und im dritten Brief (vom 12./23. September 1776), der auf S. 606 beginnt, wird auf S. 609 (L. \textsc{Euleri} Opera omnia, ser. I, vol. 18, S. 77) die Reihe [1] durch Betrachtung von Integralen der Form
\[
\int_0^1 dx\left(\log\frac1x\right)^\lambda=\int_0^\infty u^\lambda e^{-u}\,du,
\]
\noindent also von \(\Pi\)-Funktionen (nach der Bezeichnung in den \textit{Disquisitiones circa seriem}, 1812, Werke III, S. 151), gewonnen. Da bei dieser Herleitung trigonometrische Reihen nicht ins Spiel kommen, muss \textsc{Gauss}, als er die Tagebuchnotiz schrieb, ein anderes Verfahren als das von \textsc{Euler} im Sinn gehabt haben. Dazu kommt, dass in \textsc{Schulzes} \textit{Tafeln} neben der Reihe [1] noch die Reihe
\begin{equation}
1+\frac{1\,.\,1}{2\,.\,4}+\frac{1\,.\,1\,.\,3\,.\,3}{2\,.\,4\,.\,4\,.\,6}+\frac{1\,.\,1\,.\,3\,.\,3\,.\,5\,.\,5}{2\,.\,4\,.\,4\,.\,6\,.\,6\,.\,8}+\cdots\text{ ins Unendliche}=\frac4\pi\tag*{[2]}
\end{equation}
\noindent eingetragen ist; \textsc{Gauss} dürfte also \textls[120]{beide} Reihen durch ein einheitliches Verfahren gefunden haben, das auf einer Entwicklung in eine trigonometrische Reihe beruhte. Im Nachlass findet sich keine Aufzeichnung, die darüber Aufschluss gibt; man ist also auf Vermutungen angewiesen. Nun hat \textsc{James Ivory} im selben Jahr, aus dem auch unsere Tagebuchnotiz stammt, eine Abhandlung veröffentlicht\footnote{J. \textsc{Ivory}, \textit{A new series for the rectification of the Ellipsis; together with some observations on the Evolution of the Formula} \((a^2+b^2-2ab\cos\Phi)^n\), Transactions of the Royal Society of Edinburgh \textbf{4}, 1798, Teil II, S. 177—190. Auf diese wenig bekannte Abhandlung verweist H. \textsc{Burkhardt}, \textit{Encyklopädie der mathem. Wissenschaften} II A 12, S. 883.}, in der jene \textsc{Euler}’sche Reihe [1] nach einer Methode hergeleitet wird, die sich in einem \textsc{Gauss} durchaus vertrauten Gedankenkreis bewegt und mit den nötigen Änderungen auch zur Ableitung der Reihe [2] benutzt werden kann. Sie beruht auf der von \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{J. L. \textsc{Lagrange}, \textit{Solution de différents problèmes de calcul intégral}, Miscell. Taurin. \textbf{3}, 1762—1765, Oeuvres I, Paris 1867, S. 469, insbesondere S. 620 ff.; \textit{Recherches sur les inégalités des Satellites de Jupiter}, Prix de l'Académie des Sciences \textbf{9}, Paris 1766, Oeuvres VI, Paris 1873, S. 63, insbesondere S. 88.}\endgroup angegebenen trigonometrischen Entwicklung
\begin{equation}
\begin{aligned}
(a^2+b^2-2ab\cos\theta)^n&=(a-be^{\theta\sqrt{-1}})^n(a-be^{-\theta\sqrt{-1}})^n\\
&=P+2Q\cos\theta+2R\cos2\theta+\cdots\text{ ins Unendliche},
\end{aligned}\tag*{(3)}
\end{equation}
\noindent deren Koeffizienten \(P,Q,R,\ldots\) als Potenzreihen in der Größe \(\frac ba\) dargestellt werden. Diese Entwicklung war vor allem wegen ihrer astronomischen Anwendungen sehr bekannt und berühmt; \textsc{Gauss} wird sie 1798 ebenso gut gekannt haben wie \textsc{Ivory}. Nach art. 6. der \textit{Disquisitiones circa seriem} aus dem Jahr 1812, wo \textsc{Gauss} diese Entwicklung wiedergibt, erhält man insbesondere für den von \(\theta\) unabhängigen Teil
\begin{equation}
\begin{aligned}
P&=\frac1{2\pi}\int_0^{2\pi}(a^2+b^2-2ab\cos\theta)^n\,d\theta\\
&=\frac1\pi\int_0^\pi(a^2+b^2-2ab\cos2\varphi)^n\,d\varphi
\end{aligned}\tag*{(4)}
\end{equation}
\par\bigskip\noindent\hfill67*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{561}\ArithmeticHead{532}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent die zweifache Darstellung (siehe Werke III, S. 128, 129)
\begin{equation}
\begin{aligned}
P&=a^{2n}F\left(-n,-n,1,\frac{b^2}{a^2}\right)\\
&=(a+b)^{2n}F\left(-n,\frac12,1,\frac{4ab}{(a+b)^2}\right).
\end{aligned}\tag*{(5)}
\end{equation}
\noindent In freier Anlehnung an die Abhandlung von \textsc{Ivory} lässt sich nun der Beweis für die Entwicklungen [1] und [2] wie folgt erbringen.

Bezeichnen \(\varphi\) die exzentrische Anomalie und \(x\) die Exzentrizität einer Ellipse, deren große Achse gleich 1 ist, so gilt
\[
1-x^2\cos^2\varphi=1-\frac{x^2}{2}-\frac{x^2}{2}\cos2\varphi=a^2+b^2-2ab\cos2\varphi,
\]
\noindent für
\[
a=\frac{1+\sqrt{1-x^2}}2,\quad b=\frac{1-\sqrt{1-x^2}}2,\quad x^2=\frac{4ab}{(a+b)^2},
\]
\noindent sodass \(x\) also als Verhältnis des geometrischen zum arithmetischen Mittel von \(a,b\) erscheint (\textsc{Landen}-Transformation). Für \(n=\frac12\) ergibt sich aus (4) unter Verwendung der ersten Reihendarstellung in (5) für das vollständige elliptische Integral zweiter Art, d. h. für den halben Ellipsenumfang:
\[
\begin{aligned}
&\int_0^\pi(1-x^2\cos^2\varphi)^{\frac12}\,d\varphi\\
&=\int_0^\pi(a^2+b^2-2ab\cos2\varphi)^{\frac12}\,d\varphi\\
&=a\pi\biggl(1+\left(\frac12\right)^2\frac{b^2}{a^2}+\left(\frac{1\,.\,1}{2\,.\,4}\right)^2\frac{b^4}{a^4}\\
&\hspace{3em}+\left(\frac{1\,.\,1\,.\,3}{2\,.\,4\,.\,6}\right)^2\frac{b^6}{a^6}+\cdots\biggr).
\end{aligned}
\]
\noindent Setzt man hier \(x=1\), also \(a=\frac12,\ \frac ba=1\), ein, so erhält man die Reihe [1]. Für \(n=-\frac12\) ergibt sich unter Verwendung der zweiten Reihendarstellung in (5) die von \textsc{Gauss} oft angewandte Entwicklung des vollständigen Integrals erster Art
\[
\begin{aligned}
&\int_0^\pi\frac{d\varphi}{\sqrt{1-x^2\cos^2\varphi}}\\
&=\int_0^\pi\frac{d\varphi}{\sqrt{a^2+b^2-2ab\cos2\varphi}}\\
&=\pi\biggl(1+\left(\frac12\right)^2x^2+\left(\frac{1\,.\,3}{2\,.\,4}\right)^2x^4\\
&\hspace{3em}+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^2x^6+\cdots\biggr),
\end{aligned}
\]
\noindent aus der die Gleichung
\[
\begin{aligned}
&\int_0^1d(x^2)\frac1\pi\int_0^\pi\frac{d\varphi}{\sqrt{1-x^2\cos^2\varphi}}\\
&\qquad=1+\left(\frac12\right)^2\cdot\frac12+\left(\frac{1\,.\,3}{2\,.\,4}\right)^2\cdot\frac13+\left(\frac{1\,.\,3\,.\,5}{2\,.\,4\,.\,6}\right)^2\cdot\frac14+\cdots
\end{aligned}
\]
\noindent hervorgeht. Auf der linken Seite erhält man nach Vertauschung der Integrationsreihenfolge sofort den Wert \(\frac4\pi\), womit die Entwicklung [2] gewonnen ist. Die Annahme, dass das Verfahren von \textsc{Gauss} dem hier angewandten ähnlich gewesen sein mag, wird auch dadurch gestützt, dass im art. [3.] des Abschnitts [VII.] der \textit{Reihenlehre}, der die Konvergenz der Entwicklung der Mittelpunktsgleichung behandelt (siehe oben auf S. 423), die Entwicklung (3) für \(n=-\frac12\) verwendet wird.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{562}\ArithmeticHead{533}{R}{1798 IUN.—1798 IUN. ODER IUL.}
\NumberedItem{88}
\indent Wahrscheinlichkeitsrechnung gegen \textsc{La Place} verteidigt.
\par\noindent\hfill Gott[ingae, 1798] Iun. 17.

\medskip\begingroup\small
\indent Auf diese Aufzeichnung nimmt \textsc{Gauss} in zwei Briefstellen unmittelbar Bezug, nämlich im Brief an \textsc{Olbers} vom 24. Januar 1812 (abgedruckt in Werke VIII, S. 140) und in dem an \textsc{Laplace} vom 30. Januar 1812 (abgedruckt auf S. 371 dieses Bandes). An \textsc{Olbers} schreibt \textsc{Gauss}: »Unter meinen Papieren finde ich, dass ich im Juni 1798 .\ .\ .\ .\ .\ .\ . zuerst \textsc{Laplaces} Methode gesehen und ihre Unverträglichkeit mit den Grundsätzen der Wahrscheinlichkeitsrechnung in einem kurzen Notizbuch über meine mathematischen Beschäftigungen vermerkt habe«, und im Brief an \textsc{Laplace} heißt es (siehe oben S. 373): »Der Monat Juni 1798 ist der Zeitpunkt, zu dem ich sie [nämlich die Methode der kleinsten Quadrate] mit den Grundsätzen der Wahrscheinlichkeitsrechnung in Verbindung gebracht habe«. Daraus geht hervor, dass es sich in unserer Aufzeichnung um die von \textsc{Gauss} im art. 186. der \textit{Theoria motus} (1809, Werke VII, 1906, S. 254) besprochene Methode von \textsc{Laplace-Boscovich} handelt, die \textsc{Laplace} im XI. Abschnitt seiner Abhandlung \textit{Sur quelques points du Système du monde}, Histoire de l’Académie des Sciences, Année 1789, Paris 1793, Mémoires etc. S. 32, darlegt, und dass \textsc{Gauss} diese Abhandlung im Juni 1798 kennengelernt hat. Vgl. auch die Einleitung des Aufsatzes von A. \textsc{Galle} »\textsc{Gauss} als Geodät«, Werke XI 2.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{89}
\indent Die Eliminationsaufgabe ist so gelöst, dass nichts mehr zu wünschen übrig bleibt.
\par\noindent\hfill Gott[ingae, 1798] Iun.

\medskip\begingroup\small
\indent Mit der Eliminationstheorie, auf die sich auch schon die Tagebuchnotiz Nr. 36 vom 16. September 1796 bezieht, hat sich \textsc{Gauss} beschäftigt, als er die Beweise seiner Vorgänger \textsc{Euler} und \textsc{Lagrange} für den Fundamentalsatz der Algebra einer kritischen Prüfung unterzog. (Vgl. die Tagebuchnotiz Nr. 80 vom Oktober 1797.) Im art. 8. der \textit{Dissertation} (1799, Werke III, S. 13) lesen wir bei der Besprechung des \textsc{Euler}’schen Beweises: »Im Übrigen scheint es sich zu lohnen, jene Formeln, die \(\alpha,\beta\) usw. rational durch \(u,B,C\) usw. ausdrücken, eingehender und in größtmöglicher Allgemeinheit zu untersuchen; ich werde es bei anderer Gelegenheit unternehmen, diese und andere Fragen der Eliminationstheorie (ein keineswegs ausgeschöpftes Thema) ausführlicher zu behandeln«. Zu \textsc{Lagrange} und seiner Kritik am \textsc{Euler}’schen Beweis äußert sich \textsc{Gauss} im art. 12. der \textit{Dissertation} (Werke III, S. 20). Auf diesen Punkt bezieht sich auch die Bemerkung von \textsc{Pfaff} im oben abgedruckten Brief vom 8. Juli 1799, S. 104 unten und S. 105 dieses Bandes.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{90}
\indent Verschiedene recht elegante Dinge zur Anziehung einer Kugel.
\par\noindent\hfill[1798 Iun. oder Iul.]

\clearpage\SourceLeaf{563}\ArithmeticHead{534}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{91a}
\[
\begin{aligned}
&1+\frac19\frac{1\,.\,3}{4\,.\,4}+\frac1{81}\frac{1\,.\,3\,.\,5\,.\,7}{4\,.\,4\,.\,8\,.\,8}+\frac1{729}\frac{1\,.\,3\,.\,5\,.\,7\,.\,9\,.\,11}{4\,.\,4\,.\,8\,.\,8\,.\,12\,.\,12}\ldots=1{,}02220\ldots\\
&\qquad=\frac{1{,}3110\ldots}{3{,}1415\ldots}\surd6\left[=\frac\varpi2\frac1\pi\sqrt6\right].
\end{aligned}
\]
\par\noindent\hfill[1798] Iul.

\NumberedItem{91b}
\[
\operatorname{arc.\,sin\,lem.}\sin\varphi-\operatorname{arc.\,sin\,lem.}\cos\varphi=\varpi-\frac{2\varphi\varpi}\pi
\]
\[
\begin{aligned}
\operatorname{sin\,lemnisc.}[a]&=0{,}95500598\sin[a]\\
&\quad-0{,}0430495\ \sin3[a]\\
&\quad+0{,}0018605\ \sin5[a]\\
&\quad-0{,}0000803\ \sin7[a]
\end{aligned}
\]
\[
\begin{aligned}
\sin^2\operatorname{lem.}[a]&=0{,}4569472=\frac\pi{\varpi\varpi}\\
&\quad-[0{,}4569472]\cos2[a]\ldots
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{arc.\,sin\,lem.}\sin\varphi
&=\frac\varpi\pi\varphi+\left(\frac\varpi\pi-\frac2\varpi\right)\sin2\varphi\\
&\quad+\left(\frac{11}2\frac\varpi\pi-\frac{12}\varpi\right)\sin4\varphi+\ldots
\end{aligned}
\]
\[
\begin{aligned}
\sin^5[\varphi]&=0{,}4775031\sin[\varphi]\\
&\quad+0{,}03\,.\,.\,.\,.\,.\,.\ [\sin3\varphi]\\
&\quad .\quad .\quad .\quad .\quad .\quad .
\end{aligned}
\]

\medskip\begingroup\small
\indent Die Aufzeichnungen zu Nr. 91a und b stehen im engsten Zusammenhang mit den oben auf S. 168 ff. in den artt. [4.]—[6.] abgedruckten Notizen. Die Reihe aus Nr. 91a findet sich im art. [5.], oben auf S. 169, der die Aufzeichnungen auf der Rückseite des Leistetitels wiedergibt, und dient dort zur Berechnung von \(\frac\varpi\pi\); \textsc{Gauss} hat sie später (im November 1799) auf S. 7 der Scheda Ac (oben auf S. 184 als Gleichung [3] abgedruckt) noch einmal aufgeschrieben.

Die trigonometrischen Reihen aus Nr. 91b finden sich im Wesentlichen im art. [4.], oben auf S. 168. Bei der Entwicklung von \(\operatorname{arc\,sin\,lem}s\) wird hier \(s=\sin\varphi\) gesetzt und \(\varphi\) im Bogenmaß verstanden, während auf S. 168 \(\varphi\) in Grad angegeben ist; darum lautet das erste Glied rechts vom Gleichheitszeichen hier \(\frac\varpi\pi\varphi\), dort \(\varphi^0\). Für den Koeffizienten von \(\sin2\varphi\) sind auf S. 9 der Scheda Ac zwei Reihenentwicklungen angegeben, die oben auf S. 184 als Gln. [4], [5] abgedruckt sind. Die Entwicklung im art. [6.], oben auf S. 170, erscheint als unmittelbare Umkehrung der hier angegebenen Formel für \(\operatorname{arc\,sin\,lem}\sin\varphi\), wenn man dort \(\varphi\) mit \(\chi\) vertauscht, also \(\operatorname{sin\,lem}\chi=\operatorname{sin\,circ}\varphi\) setzt. In der Entwicklung von \(\operatorname{sin\,lem}a\) ist hier ebenso wie auf S. 168 auf \textls[120]{beiden} Seiten der Gleichung \(a\) im Gradmaß zu verstehen. Zur Umrechnung ins Bogenmaß müsste man also für \(180^0\) links vom Gleichheitszeichen die halbe Lemniskatenlänge \(\varpi\), rechts vom Gleichheitszeichen dagegen den halben Kreisumfang \(\pi\) einsetzen. Vgl. die Bemerkung zur folgenden Nr. 92.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{564}\ArithmeticHead{535}{R}{1798 IUL.}
\NumberedItem{92}
\indent Über die Lemniskate haben wir höchst elegante Ergebnisse gewonnen, die alle Erwartungen übertreffen, und zwar mit Methoden, die uns ein völlig neues Gebiet eröffnen.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent Die hier erwähnten Ergebnisse finden sich in der Scheda Aa, die im Juli 1798 begonnen wurde. Unter der Überschrift \textit{Scheda prima. De curva lemniscata} beginnt auf S. 3 der Scheda eine Zusammenfassung älterer Formeln, die im Wesentlichen in Werke III, S. 413—415, bis zu der Stelle abgedruckt ist, an der es »Spätere Bemerkung« heißt (diese stammt aus dem Handbuch 16, Bb, S. 72). Das eigentlich Neue beginnt auf S. 6 der Scheda mit den Worten:
\par\begingroup\normalsize
\indent »Wenn man sich vorstellt, dass die Werte von sc [d. h. des Kreissinus], für die sl [d. h. der Lemniskatensinus]\(=0\) ist, nach den bekannten Regeln ein unendliches Produkt erzeugen, und ebenso die Werte von sc selbst, für die \(\mathrm{sl}=\infty\) ist .\ .\ .\ .\ .«
\par\endgroup
\noindent usw., wie es in Werke III, S. 415, ab art. [4.] abgedruckt ist. \textsc{Gauss} knüpft also unmittelbar an die in Nr. 91b des \textit{Tagebuchs} und in der Aufzeichnung oben auf S. 168, art. [4.], gegebenen Ansätze an, nach denen \(\operatorname{sin\,lem}\varphi\) als Funktion von \(s=\sin\varphi\) betrachtet wird. Aus der Kenntnis der Null- und Polstellen von \(\operatorname{sin\,lem}\varphi\) und \(\operatorname{cos\,lem}\varphi\) (siehe oben auf S. 153 ff. die artt. [2.], [5.], [6.]) ergeben sich dann unmittelbar die Werte von \(s\), die diesen Stellen entsprechen, in Form von Exponentialtermen, wie sie in den Ausdrücken für \(P\varphi,Q\varphi,p\varphi\) und \(q\varphi\) in Werke III, S. 416, auftreten. \(P\varphi\) ist die oben auf S. 168, art. [3.], und auf S. 170, art. [6.], eingeführte Funktion; vgl. Werke III, S. 416, art. [5.], eine Aufzeichnung, die jedoch nicht aus der Scheda Aa, sondern von losen Zetteln aus späterer Zeit stammt.

Die nun gewonnene Darstellung von \(P\varphi,Q\varphi\) in Form einfach unendlicher Produkte liefert auch den in der Tagebuchnotiz Nr. 63 (vom 29. März 1797) gemeinten \textit{Beweis} des damals nur durch Induktion gefundenen Ergebnisses (vgl. auch oben S. 158, letzte Zeile)
\[
\theta=N\varpi=e^{\frac\pi2},
\]
\noindent sie brachte also tatsächlich, wie \textsc{Gauss} damals voraussagte, \textit{höchst bedeutende Fortschritte in der Analysis} mit sich. Dass \textsc{Gauss} das Ergebnis sofort bestätigte, zeigen eine in der Scheda Aa aufgezeichnete, aber in Werke III nicht mit abgedruckte Wertetabelle für \(e^{\frac12 k\pi}\) und \(e^{-\frac12 k\pi}\) mit \(k=1,2,3,4,5,6\) und die dann auf S. 8—13 der Scheda folgende sehr genaue Berechnung. Diese ist in Werke III, S. 431 (beginnend mit »\textit{Hier nun die Berechnung für} \(e^{\frac12\pi}\)«) bis S. 432 abgedruckt und betrifft \(e^{\frac12\pi}\) und \(e^{-\frac12\pi}\). Dazwischen stehen (noch auf S. 7 der Scheda) die in Werke III, S. 417, art. [6.], wiedergegebene Partialbruchdarstellung und (auf S. 8 der Scheda) die Entwicklung des Lemniskatensinus, die den Schluss des art. [6.] bildet, und zwar in folgender Form:
\[
\mathrm{sl}\,\varphi=\frac\pi\varpi\frac4{e^{\frac12\pi}+e^{-\frac12\pi}}\,\mathrm{sc}\,\varphi-\frac\pi\varpi\frac4{e^{\frac32\pi}-e^{-\frac32\pi}}\,\mathrm{sc}\,3\varphi\quad\text{etc.}
\]
\noindent Dies ist also genau die in Nr. 91b und oben auf S. 168 angegebene Entwicklung von \(\operatorname{sin\,lem}\varphi\) nach den Sinuswerten der Vielfachen von \(\varphi\). Die Koeffizienten, die dort nur numerisch angegeben waren, erscheinen hier jedoch in einer analytischen Form, die das allgemeine Gesetz erkennen lässt. Aber auch hier hat \textsc{Gauss} auf beiden Seiten der Gleichung \(\varphi\) im Gradmaß verstanden (vgl. die Bemerkung bei Nr. 91); beim Abdruck in Werke III, S. 417, hat der Herausgeber \textsc{Schering} auf beiden Seiten ins Bogenmaß umgerechnet; die von ihm mit \(\psi\) bezeichnete
\par\endgroup

\clearpage\SourceLeaf{565}\ArithmeticHead{536}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent Größe hat also den Wert
\[
\psi=\frac{\varphi^0}{180^0}.
\]

Mit denselben Änderungen gegenüber der Handschrift sind dann in Werke III, S. 417, art. [7.], auch die auf den Seiten 14, 15 der Scheda stehenden Formeln für \(\log P,\ \log Q,\ \log p,\ \log q\) und \(\log\operatorname{sin\,lem}\varphi\) abgedruckt. Damit sind alle Aufzeichnungen zu der hier besprochenen Tagebuchnotiz Nr. 92 erfasst. Vgl. die Bemerkungen zu den Nummern 94, 95, 98.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\NumberedItem{93}
\indent Lösung einer ballistischen Aufgabe.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent Der Nachlass enthält keine Aufzeichnungen zu diesem Problem. Dagegen hat \textsc{Gauss} in einem am 15. August 1842 an \textsc{Encke} geschriebenen Brief einige Gedanken dazu geäußert, wie ballistische \textls[120]{Versuche} durchzuführen sind. Dieser Brief sowie die ihm vorausgegangene Anfrage \textsc{Enckes} sind unter den Nachträgen zur Physik, Werke XI 1, S. 49 ff., abgedruckt.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\NumberedItem{94}
\indent Ich habe die Theorie der Kometen verbessert.
\par\noindent\hfill Gott[ingae, 1798] Iul.

\medskip\begingroup\small
\indent Auf die Entwicklungen zur Theorie der lemniskatischen Funktionen in der Scheda Aa, die bis S. 15 reichen und bei Nr. 92 besprochen wurden, folgt auf S. 16 die Überschrift \textit{Scheda secunda. De motu cometarum.} Unter dieser Überschrift finden sich aber die Differentialgleichungen des Zweikörperproblems für die \textls[120]{Erde} und daran anschließende Entwicklungen, die sich bis S. 20 der Scheda erstrecken und kaum über die Herleitung des Flächensatzes und des Energieintegrals hinausgehen; sie enthalten nichts, was sich im Besonderen auf die Kometenbewegung bezieht. \textsc{Gauss}’ Untersuchungen zur Bahnbestimmung der Kometen stammen aus einer späteren Zeit.
\par\noindent\hfill\textsc{Klein. Brendel.}
\par\endgroup

\NumberedItem{95}
\indent Ein neues Gebiet der Analysis hat sich uns eröffnet, nämlich die Untersuchung von Funktionen usw.
\par\noindent\hfill[1798] Oct.

\medskip\begingroup\small
\indent Nach den bei Nr. 94 erwähnten Aufzeichnungen finden wir auf S. 21 ff. der Scheda Aa wieder Entwicklungen zur Theorie der lemniskatischen Funktionen, die man mit den hier angekündigten Fortschritten in Verbindung bringen muss. Was auf S. 21, 22 der Scheda steht, ist in Werke III, S. 418, abgedruckt, soweit diese Seite noch zu art. [7.] gehört. Es folgen dann auf S. 23—25 der Scheda Rechnungen, die darauf abzielen, aus den Entwicklungen von \(\log P,\ \log Q\) analoge trigonometrische Reihenentwicklungen für \(P,Q\) selbst zu
\par\endgroup

\clearpage\SourceLeaf{566}\ArithmeticHead{537}{R}{1798 IUL.—1798 OCT.}
\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent erhalten. Dies gelingt zunächst dadurch, dass die Koeffizienten numerisch gefunden werden; so steht z. B. auf S. 25
\[
\begin{array}{r@{\;}r@{\quad}r@{}c@{}l@{\;}l}
P\varphi={}&0{,}8346268416&7407316&.&4&\sin\varphi\\
{}+{}&62694861&2274007&.&5&(\sin\varphi)^3\\
{}+{}&874&5689900&.&5&(\sin\varphi)^5\\
{}+{}&&238&.&56&(\sin\varphi)^7,
\end{array}
\]
\noindent wobei, wie auf S. 24 bemerkt wird, der Koeffizient von \(\sin\varphi\) nichts anderes ist als \(\frac\varpi\pi\), und daraus wird nun weiter die Form
\[
\begin{array}{r@{\;}r@{\quad}r@{\;}l}
P\varphi={}&0{,}8393290109&26691403&\sin\varphi\\
{}-{}&15673988&60966741&\sin3\varphi\\
{}+{}&54&66056449&\sin5\varphi\\
{}-{}&&\ldots37&\sin7\varphi
\end{array}
\]
\noindent gewonnen. Das Gesetz der Koeffizienten in dieser Entwicklung und in der analogen für \(Q\varphi\) scheint \textsc{Gauss} durch numerische Induktion gefunden zu haben; das zeigen die auf S. 29—33 befindlichen Rechnungen für \(e^{-\frac14\pi},\ e^{-\pi},\ e^{-\frac94\pi}\). Auf S. 27 und 28 stehen die in Werke III, S. 418, im art. [8.] abgedruckten Formeln für \(\operatorname{sin\,lem}\varphi,\ P\varphi,\ Q\varphi\)\footnote{Auch bei diesen sind im Abdruck beide Seiten auf Bogenmaß umgerechnet.}. Diese endgültigen Darstellungen von \(P,Q\):
\begin{equation}
\left\{\begin{aligned}
P\varphi&=2^{\frac34}\surd\frac\pi\varpi\left(\frac{\sin\varphi}{e^{\frac14\pi}}-\frac{\sin3\varphi}{e^{\frac94\pi}}+\frac{\sin5\varphi}{e^{\frac{25}4\pi}}-\ldots\right),\\[1ex]
Q\varphi&=\frac{\sqrt{\frac\pi\varpi}}{2^{\frac14}}\left(1+\frac{2\cos2\varphi}{e^\pi}+\frac{2\cos4\varphi}{e^{4\pi}}+\ldots\right)
\end{aligned}\right.\tag*{(*)}
\end{equation}
\noindent hat \textsc{Gauss} wohl durch Einsetzen in die auf S. 23 der Scheda aufgezeichnete Gleichung
\[
\begin{aligned}
\frac d{[d\varphi]}\frac PQ&=\frac1Q\frac{dP}{d\varphi}-\frac P{QQ}\frac{dQ}{d\varphi}=\surd\left(1-\frac{P^4}{Q^4}\right)\\
QP'-PQ'&=\surd(Q^4-P^4)
\end{aligned}
\]
\noindent bestätigt (vgl. auch die Leistenotiz oben S. 167, art. [2.]).

Die angegebenen Reihen für \(P,Q\) liefern auch sofort die auf S. 28 der Scheda unmittelbar anschließend (wie im Abdruck in Werke III, S. 418, art. [8.]) aufgezeichneten Reihen
\begin{equation}
\left\{\begin{aligned}
\surd\frac\varpi\pi&=1-2e^{-\pi}+2e^{-4\pi}-2e^{-9\pi}+\ldots,\\[1ex]
\frac12\surd\frac\varpi\pi&=e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}4\pi}+\ldots,
\end{aligned}\right.\tag*{(**)}
\end{equation}
\noindent die den Zusammenhang herstellen zwischen der lemniskatischen Periode und den nach Potenzen von \(e^{-\pi}\) beziehungsweise \(e^{-\frac14\pi}\) fortschreitenden Reihen, deren Exponenten die Quadratzahlen sind. Die auf S. 26 der Scheda stehende Aufzeichnung\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Vgl. oben S. 277.}\endgroup
\par\bigskip\noindent X1.\hfill68\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{567}\ArithmeticHead{538}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\indent »Untersuchung der Faktoren der unendlichen Reihe
\[
1+x+x^3+x^6+x^{10}+x^{15}+x^{21}+\text{etc.}=S\text{«}
\]
\noindent zeigt, dass \textsc{Gauss} durch die Entdeckung der beiden Reihen (**) veranlasst worden ist, seine älteren Untersuchungen über Potenzreihen, deren Exponenten eine arithmetische Folge zweiter Ordnung bilden, zu vergleichen. Spuren solcher Untersuchungen finden sich im art. [9.] der \textit{Exercitat. mathem.} (1796), oben S. 142, in der Tagebuchnotiz Nr. 58 vom 16. Februar 1797, die wiederum auf Nr. 7 vom 24. Mai 1796 zurückweist, und in einer mündlichen Überlieferung (Werke III, S. 493, Zeile 3—6), wonach \textsc{Gauss} die Beziehungen zwischen dem arithmetisch-geometrischen Mittel und den Potenzreihen, deren Exponenten Quadratzahlen sind, schon 1794 gekannt haben soll. \textsc{Gauss} konnte also hier einen Zusammenhang zwischen der lemniskatischen Periode und dem arithmetisch-geometrischen Mittel \textls[120]{vermuten}, einen Zusammenhang, der ihm in der Tagebuchnotiz Nr. 98 vom 30. Mai 1799 zur \textls[120]{Gewissheit} geworden ist (»wird sich \textls[120]{gewiss} eröffnen«, heißt es dort, gleichsam als Bekräftigung des hier stehenden ».\ .\ . hat sich uns eröffnet«).

Die Reihen (**) hat \textsc{Gauss} in der Tat sofort dazu benutzt, um den Wert von \(\surd\frac\varpi\pi\) auf 26 Dezimalstellen zu berechnen (S. 28 der Scheda, mit geänderter Reihenfolge abgedruckt in Werke III, S. 418, 419, art. [8.]), und auf einem etwa aus derselben Zeit stammenden Zettel (in Fh, Nr. 2, Kapsel 50, demselben, auf dem die in Werke III, S. 420, art. [12.] abgedruckten Reihen aufgezeichnet sind) wird diese Zahl quadriert\footnote{Es heißt dort:
\par\medskip\begingroup\normalsize\centering
Quadrierung der Zahl \(0{,}91357913815611682140724\)\par\endgroup
\medskip\noindent und als Ergebnis der Rechnung
\[
\left[\frac\varpi\pi=\right]0{,}8346268416740731872812057352513.
\]
}, also \(\frac\varpi\pi\) mithilfe der quadrierten Reihen (**) berechnet. Der Vergleich von
\[
\frac\varpi\pi=4\left(e^{-\frac14\pi}+e^{-\frac94\pi}+e^{-\frac{25}4\pi}+\ldots\right)^2
\]
\noindent mit der z. B. im Leiste (siehe oben S. 176, Gl. [6.]) aufgezeichneten Reihe
\[
4\left(z^{\frac12}+z^{\frac92}+z^{\frac{25}4}+\ldots\right)^2
\]
\noindent liegt dann sehr nahe; sie stimmen für \(z=e^{-\frac12\pi}\) überein.

Als die der Notiz Nr. 95 zugrunde liegenden Entdeckungen können wir also ansehen: die Aufstellung der trigonometrischen Reihenentwicklungen für den Zähler und Nenner des lemniskatischen Sinus, die im Wesentlichen mit den \textsc{Jacobi}’schen Thetafunktionen für den lemniskatischen Fall übereinstimmen, die Darstellung der lemniskatischen Periode durch Reihen, deren Exponenten die Quadratzahlen sind, und möglicherweise hieran anschließend die Wiederaufnahme der Untersuchungen über das arithmetisch-geometrische Mittel (vgl. oben S. 172 ff. und die zugehörigen Bemerkungen S. 260, 261). Auf den von \textsc{Gauss} bei der Entwicklung der Theorie der lemniskatischen Funktionen 1798 eingeschlagenen Weg wirft die Bemerkung ein helles Licht, die \textsc{Gauss} in dem oben auf S. 248 abgedruckten Brief an \textsc{Bessel} vom 30. März 1828 in Bezug auf \textsc{Abel} macht. Vgl. die Abschnitte III und IV des Aufsatzes »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X 2.
\par\noindent\hfill\textsc{Klein. Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{568}\ArithmeticHead{539}{R}{1798 OCT.—1799 APR. 8.}
\NumberedItem{96}
\indent Wir haben begonnen, höhere Formen zu betrachten.
\par\noindent\hfill Br[unsvigae] Febr. 14. 1799.

\medskip\begingroup\small
\indent Dasselbe Datum auch in Werke I, S. 476, Bemerkung zum art 266. der \textit{Disquisitiones arithmeticae}, Werke I, S. 299. In der im November 1798 begonnenen Scheda Ab findet sich eine Reihe von Aufzeichnungen, die sich auf die ternären quadratischen Formen beziehen und mit den Worten beginnen:
\par\begingroup\normalsize
\indent Funktionen dieser Art
\[
ax^2+a'x^{\prime2}+a''x^{\prime\prime2}+2bx'x''+2b'xx''+2b''xx'
\]
\noindent nennen wir höhere Formen.
\par\endgroup
\noindent\hfill\textsc{Klein.}
\par\endgroup

\providecommand{\DiaryBracketNote}[2]{\textnormal{[#1)]}\begingroup\GaussNewcommand{\thefootnote}{[#1)}\stepcounter{footnote}\footnotetext{#2]}\endgroup}
\providecommand{\DiaryMoon}{\tikz[baseline=-.15ex,x=.65ex,y=.65ex]{\draw[line width=.35pt] (.32,.6)..controls(-.42,.6)and(-.42,-.6)..(.32,-.6)..controls(-.18,-.44)and(-.18,.44)..(.32,.6);}}
\providecommand{\DiaryAquarius}{\tikz[baseline=-.1ex,x=.4ex,y=.4ex]{\draw[line width=.45pt](0,.7)--(.3,.9)--(.6,.7)--(.9,.9)--(1.2,.7)--(1.5,.9);\draw[line width=.45pt](0,.1)--(.3,.3)--(.6,.1)--(.9,.3)--(1.2,.1)--(1.5,.3);}}
\NumberedItem{97}
\indent Wir haben neue \textls[120]{exakte} Formeln für die Parallaxe hergeleitet.
\par\noindent\hfill Br[unsvigae, 1799] Apr. 8.

\medskip\begingroup\small
\indent Diese Formeln (für die Mondparallaxe) hat \textsc{Gauss} an verschiedenen Stellen aufgezeichnet, und zwar, wie es seine Gewohnheit war, auf leeren Blättern von Büchern seiner Bibliothek. In unmittelbarem Zusammenhang mit unserer Tagebuchnotiz scheint die folgende Eintragung zu stehen, die sich auf den hinteren Einbandseiten von \textsc{Klügels} \textit{Analytischer Geometrie}, 1770 (Nr. 739 der \textsc{Gauss}-Bibliothek), findet:
\par\begingroup\normalsize
\indent Ist die Deklination des Mondes \(=d\), sein Stundenwinkel \(=h\), die Horizontalparallaxe \(=\pi\), die Polhöhe \(=\varphi\), so gilt (genau)
\[
\operatorname{cotg}\text{ par[allaxis] Asc[ensionis] r[ectae]}=\frac{\cos d}{\cos\varphi\sin h\sin\pi}-\operatorname{cotg}h
\]
\indent Durchmesser am Horizont \(=\Delta\)
\par\indent Vergrößerter Durchmesser \(=\Delta'\)
\[
\begin{aligned}
\sin\tfrac12\Delta'&=\frac{\sin\frac12\Delta\sin(h+p)\cos d'}{\sin h\cos d}\\[1ex]
\operatorname{tang}d'&=\frac{\sin(h+p)}{\sin h}\left(\operatorname{tang}d-\frac{\sin\pi\sin\varphi}{\cos d}\right)
\end{aligned}
\]
\begin{center}\fbox{\strut REV. GALEN}\ \DiaryBracketNote{*}{Siehe auch oben auf S. 187 die unerklärliche Buchstabenverbindung GALEN aus Scheda Ac.}\end{center}
\par\endgroup

Am ausführlichsten ist von diesen Formeln in einem Brief die Rede, den \textsc{Gauss} in Braunschweig am 17. April 1799 geschrieben hat und der gegenwärtig in der Autographensammlung \textsc{Darmstaedter} der Königlichen Bibliothek zu Berlin aufbewahrt wird. In diesem Brief heißt es:
\par\bigskip\noindent\hfill68*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{569}\ArithmeticHead{540}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\indent Ich habe seit meinem letzten Brief den Entwurf zur Berechnung der Bedeckung von \(\tau\) \DiaryAquarius\DiaryBracketNote{*}{\(\tau\) aquarii.} wiedergefunden. Ich hatte diese größtenteils nach der Methode von \textsc{Bohnenberger}\DiaryBracketNote{**}{\textit{Anleitung zur geographischen Ortsbestimmung vorzüglich vermittelst des Spiegelsextanten} von M. J. G. F. \textsc{Bohnenberger}, Göttingen 1795, §§ 187—190, S. 341 ff.} durchgeführt, weil ich mich damals in diesen Arbeiten nicht gleich gut genug zurechtgefunden hatte, um Ihnen das Ergebnis sofort angeben zu können, wie Sie es damals wünschten. Daraus sehe ich also, wie \textsc{Bohnenberger} die Längenparallaxe usw. berechnet hat (mit Ausnahme der sphäroidischen Gestalt der Erde, die ich damals nicht berücksichtigt hatte, weil ich irrtümlich annahm, die Horizontalpar[allaxe] im Berliner Jahr B[uch] gelte für Berlin) und dass seine Methode keine Näherung ist. In der Tat sind auch die exakten Formeln für jemanden, der in der analytischen Trigon[ometrie] nur mäßig geübt ist, so leicht zu finden, dass es unbegreiflich wäre, wenn sie noch von niemandem entwickelt worden wären. Allerdings muss ich gestehen, dass mir die \textls[120]{Form}, in der B[\textsc{ohnenberger}] sie darstellt\DiaryBracketNote{***}{Siehe a. a. O. S. 346 unten beziehungsweise S. 350.}, weniger bequem erscheint als meine, obwohl er vielleicht das Gegenteil geglaubt haben mag. Er richtet es nämlich so ein, dass man alles mithilfe der trigonometrischen Tafeln berechnen kann; aber ich glaube, dass der Grund dafür ein Vorurteil ist. .\ .\ . Meine Formeln werde ich also zwar nicht veröffentlichen, zumal sie wahrscheinlich schon in anderen Büchern stehen (vielleicht bei \textsc{Cagnoli}\DiaryBracketNote{\ensuremath{\dagger}}{\textit{Traité de Trigonométrie rectiligne et sphérique etc.} von M. \textsc{Cagnoli}, aus dem Italienischen übersetzt von M. \textsc{Chompré}, Paris 1786.}), aber ich werde doch immer nach ihnen rechnen. Dies sind sie:
\par\smallskip
\begin{tabular}{@{\hspace{\parindent}}ll@{}}
\(\pi\)&Horizontalparallaxe am Äquator\\
\(\pi'\)&korrigierte Horizontalparallaxe\\
\(\rho\)&Entfernung vom Mittelpunkt der Erde\\
\(\beta\)&Breite des Zenits\\
\(\lambda\)&Länge des Zenits\\
\(b\)&Breite des \DiaryMoon\ [Mondes]\\
\(l\)&Länge des \DiaryMoon\\
\multicolumn{2}{@{\hspace{\parindent}}l@{}}{\(\delta=l-\lambda\)}\\
\(r\)&Radius des \DiaryMoon
\end{tabular}

\clearpage\SourceLeaf{570}\ArithmeticHead{541}{R}{1799 APR. 8.}
\noindent\begin{tabular}{@{\hspace{\parindent}}ll@{}}
\(r'\)&Vergrößerter Radius\\
\(b'\)&Scheinbare Breite [des Mondes]\\
\(p\)&Längenparallaxe
\end{tabular}
\[
\begin{array}{r@{\quad}rcl}
\mathrm{I.}&\sin\pi'&=&\rho\sin\pi\\[1ex]
\mathrm{II.}&\operatorname{cotang}p&=&\displaystyle\frac{\cos b}{\cos\beta\sin\delta\sin\pi'}-\operatorname{cotang}\delta\\[2ex]
\mathrm{III.}&\operatorname{tang}b'&=&\displaystyle\frac{\sin\delta+p}{\sin\delta}\left(\operatorname{tang}b-\frac{\sin\pi'\sin\beta}{\cos b}\right)\\[2ex]
\mathrm{IV.}&\sin r'&=&\displaystyle\frac{\sin\delta+p}{\sin\delta}\,.\,\frac{\cos b'}{\cos b}\sin r\text{[*)].}
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\stepcounter{footnote}\footnotetext{Die Formeln II, III, IV stimmen für \(\rho=1,\ \beta=\varphi,\ b=d,\ \delta=h,\ r=\frac12\Delta,\ r'=\frac12\Delta',\ b'=d'\) mit den oben aus \textsc{Klügel} mitgeteilten überein. \textsc{Gauss} hat sie zusammen mit den folgenden Formeln für den praktischen Gebrauch in den hier verwendeten Bezeichnungen in sein 1798 erworbenes Exemplar von \textsc{Röslers} \textit{Handbuch der praktischen Astronomie}, 1788, eingetragen.]}\endgroup

Für die praktische Anwendung sind in den meisten Fällen die folgenden Formeln am bequemsten.

I. Man bestimme den Logarithmus einer Zahl \(M\) nach der Formel
\[
\frac1M=\cos b-\rho\sin\pi\cos\beta\cos\delta,
\]
\noindent dann gilt
\[
\begin{array}{r@{\quad}rcl}
\mathrm{II.}&\operatorname{tang}p&=&M\rho\sin\pi\cos\beta\sin\delta\\
\mathrm{III.}&\operatorname{tang}b'&=&M\sin b\cos p-M\rho\cos p\sin\beta\sin\pi\\
\mathrm{IV.}&\sin r'&=&M\cos b'\cos p\sin r,
\end{array}
\]
\begin{quote}
(wofür man \textls[120]{immer} die Näherung
\[
r'=M\cos b'\cos p\,.\,r
\]
\noindent verwenden darf).
\end{quote}
Ich habe als Beispiel die nach den letzteren Formeln durchgeführte Berechnung für Seeberg beigelegt. Ich merke nur noch an, dass das, was \textsc{Bohnenberger} \(N\) nennt (nach meinem Entwurf\DiaryBracketNote{**}{Die Bezeichnung \(N\) kommt bei \textsc{Bohnenberger} nicht vor; \textsc{Gauss} hatte wohl die auf S. 350 der \textit{Anleitung} stehenden Näherungsformeln vor Augen, in denen der gemeinsame Nenner \(\cos B\,(\sin\frac12 A)^2\) mit den Bezeichnungen von \textsc{Gauss} gleich \(\frac1{2M}\) ist.}), immer dem Logarithmus von \(2M\) gleich ist .\ .\ .\ .\ .

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{***)}
\indent Die \textsc{Gauss}’schen Formeln finden sich im Wesentlichen bei \textsc{Bohnenberger} a. a. O. § 187, S. 344—346\footnote{\textsc{Gauss}’ Bezeichnungen weichen von denen \textsc{Bohnenbergers} etwas ab, vgl. die Zusammenstellung der Bezeichnungen bei \textsc{Bohnenberger} a. a. O. S. 345.}; die Formel für die Längenparallaxe (II. der \textsc{Gauss}’schen Formeln) hat laut \textsc{Bohnenbergers} Zitat bereits »\textsc{Lexell} in den Berliner Ephemeriden für 1777, S. 152 u. f.« veröffentlicht.
\par\endgroup

\clearpage\SourceLeaf{571}\ArithmeticHead{542}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\indent Die am Anfang unseres Briefauszugs erwähnte Bedeckung von \(\tau\) aquarii ist wohl diejenige, die nach den Allgemeinen geographischen Ephemeriden \textbf{3}, 1799, S. 202 am 13. Dezember 1798 stattgefunden hat und vom damaligen königlich preußischen Obersten und Generalquartiermeister bei der Neutralitätsarmee \textsc{von Lecoq} in Preußisch-Minden beobachtet worden ist. Der Vergleich mit den im \textsc{Gauss}-Archiv befindlichen Briefen \textsc{von Lecoqs} an \textsc{Gauss} zeigt, dass der hier im Auszug mitgeteilte Brief vom 17. April 1799 an \textsc{von Lecoq} gerichtet ist. In seinem Bericht \textit{Über die trigonometrische Aufnahme in Westphalen}\footnote{Monatliche Correspondenz \textbf{8}, 1803, S. 136 ff., S. 197 ff.} schreibt \textsc{von Lecoq} (S. 139): »Im astronomischen Teil ist mir Doktor \textsc{Gauss} von großem Nutzen gewesen; seine Berechnungen und Briefe haben viel zu meiner Unterrichtung beigetragen .\ .\ .«.
\par\noindent\hfill\textsc{Galle.}
\par\endgroup

\NumberedItem{98}
\indent Wir haben bis zur elften Stelle überprüft, dass das arithmetisch-geometrische Mittel zwischen \(1\) und \(\surd2\) \(=\frac\pi\varpi\) ist; sobald dies bewiesen ist, wird sich in der Analysis mit Sicherheit ein völlig neues Gebiet eröffnen.
\par\noindent\hfill Br[unsvigae, 1799] Mai. 30.

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{**)}
\indent Der hier festgehaltenen Bemerkung, die auf einen Zufall oder eine Vermutung zurückgehen mag, muss die genaue Berechnung der beiden Größen \(\frac\pi\varpi\) und \(M(\sqrt2,1)\) vorausgegangen sein. Für \(\frac\pi\varpi\) lässt sich dies auch tatsächlich nachweisen. Nach der \textsc{Euler}schen Beziehung\footnote{Siehe \textit{Institutiones calculi integralis} I (1768), § 334, Opera omnia, ser. I, vol. 11, S. 210, vgl. oben S. 150, Gl. (3), wo infolge eines Druckfehlers \(\frac\pi2\) statt \(\frac\pi4\) steht.}
\[
\int_0^1\frac{dx}{\sqrt{1-x^4}}\cdot\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\frac\pi4
\]
\noindent st nämlich
\begin{equation*}
\tag*{(*)}2\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\frac\pi\varpi,
\end{equation*}
\noindent da ja
\[
\varpi=2\int_0^1\frac{dx}{\sqrt{1-x^4}}
\]
\GaussNewcommand{\thefootnote}{***)}
\noindent ist. Den bei \textsc{Stirling}\footnote{\textit{Methodus Differentialis etc.}, Londini 1730, S. 57.} auf 17 Dezimalstellen berechneten Wert des Integrals \(\displaystyle\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}\), d. h. der \textit{Ordinate der elastischen Kurve}, kannte \textsc{Gauss} damals sicherlich (vgl. oben S. 145); auf das Schutzblatt des \textsc{Leiste} schrieb er neben den dort notierten Näherungswert \(1{,}198\pm\) des Integrals (*) in genau denselben Schriftzügen, wie sie die Tagebuchnotiz Nr. 98 zeigt, die Zeichen »\(=\frac\pi\varpi\)« (siehe oben S. 146,
\par\endgroup

\clearpage\SourceLeaf{572}\ArithmeticHead{543}{R}{1799 APR. 8—1799 SEPT.}
\begingroup\small
\noindent art. [3.]). Ferner tritt die Größe \(\frac\pi\varpi\) auf, wenn man aus der Gleichung
\[
\sin\text{ lemn }\varphi=\sin\text{ circuli }\chi
\]
\noindent (siehe oben S. 170, art. [6.]) \(\chi\) durch \(\varphi\) im Bogenmaß darstellen will. Schließlich enthalten die Darstellungen von Zähler und Nenner des lemniskatischen Sinus, \(P\varphi,Q\varphi\), wie sie in der Scheda Aa (Werke III, S. 418 und oben S. 537) und auch in der Scheda Ac (siehe oben S. 195, Gleichung [8], [9]) angegeben sind, beide den Faktor \(\sqrt{\frac\pi\varpi}\). — In Bezug auf \(M(\sqrt2,1)\) wissen wir nur, dass es als Beispiel in der Scheda Ab (siehe oben S. 174) und auch im \textsc{Leiste} (siehe oben S. 180, dort allerdings \(M(1,\sqrt{\frac12})\)) vorkommt, doch wurden diese beiden Stellen wohl erst nach der in der Tagebuchnotiz Nr. 98 festgehaltenen Bemerkung geschrieben. Den Anstoß dazu, \(M(\sqrt2,1)\) zu betrachten, könnte \textsc{Gauss} vielleicht eine Bemerkung \textsc{Stirlings} gegeben haben, der auf S. 57 seines angeführten Werks im Beispiel IV sagt: »Addiert man nun zur Länge der elastischen Kurve ihre Ordinate, so erhält man die Zahl \(1{,}\ 9100\ 9889\ 4513\ 8559\ 8\), die dem halben Umfang einer Ellipse mit den Achsen \(1\) und \(\sqrt2\) entspricht«. In der Tat gilt
\[
\int_0^1\frac{dx}{\sqrt{1-x^4}}+\int_0^1\frac{x^2\,dx}{\sqrt{1-x^4}}=\int_0^1 dx\sqrt{\frac{1+x^2}{1-x^2}}\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent In der Abhandlung von 1800 hat \textsc{Gauss} im 4. Beispiel den Wert von \(M(\sqrt2,1)\) auf 19 Dezimalstellen berechnet (siehe Werke III, S. 364).

\indent Die Voraussage, dass der Beweis für dieses Ineinandergreifen der lemniskatischen Funktionen und des agM. mit Sicherheit ein neues Gebiet der Analysis eröffnen werde, zeigt, welch große Bedeutung \textsc{Gauss} der Bemerkung vom 30. Mai 1799 beigemessen hat. Dies kommt auch darin zum Ausdruck, dass er diese Bemerkung \textsc{Joh. Friedr. Pfaff} in einem Brief mitgeteilt hat. Aus der oben S. 232 abgedruckten Antwort \textsc{Pfaffs} vom 24. November 1799 geht hervor, dass \textsc{Gauss}, als er \textsc{Pfaff} über dieses Thema schrieb, noch keinen Beweis für die Gleichung
\[
\frac\pi\varpi=M(\sqrt2,1)
\]
\noindent hatte. Die vollständige Durchführung dieses Beweises scheint ihm erst im November 1799 gelungen zu sein (siehe die Bemerkungen zu den Abschnitten [II.] bis [IV.] der \textit{Theorie des agM.}, oben S. 273, und die Tagebuchnotiz Nr. 100). Die Tragweite der Bemerkung in Nr. 98 für die Entwicklung von \textsc{Gauss}’ Gedankengang besteht darin, dass \textsc{Gauss} durch sie auf die Bedeutung des \textls[120]{Kehrwerts} des agM. aufmerksam wurde, während er früher (vgl. das \textit{Specimen}, oben S. 172) nur das agM. selbst betrachtet hatte. Vgl. dazu auch den Schluss des art. 5. der Abhandlung von 1800, Werke III, S. 366.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{99}
\indent Bei den Grundlagen der Geometrie haben wir bedeutende Fortschritte gemacht.
\par\noindent\hfill Br[unsvigae, 1799] Sept.

\medskip\begingroup\small
\indent Zu diesen Arbeiten über die Grundlagen der Geometrie siehe den Brief von \textsc{Gauss} an \textsc{Wolfgang Bolyai} vom 16. Dezember 1799, Werke VIII, S. 159. Wahrscheinlich stammt auch der Beweis des Lehr-
\par\endgroup

\clearpage\SourceLeaf{573}\ArithmeticHead{544}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\noindent satzes über den Flächeninhalt des Dreiecks, den \textsc{Gauss} im Brief an \textsc{Wolfgang Bolyai} vom 6. März 1832 mitteilt (Werke VIII, S. 221), aus dieser frühen Zeit; vgl. den Aufsatz »\textsc{Gauss} als Geometer«, Werke X\,2.
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{100}
\indent Über die arithmetisch-geometrischen Mittelglieder haben wir viel Neues entdeckt.
\par\noindent\hfill Br[unsvigae, 1799] Novemb.

\medskip\begingroup\small
\indent Als Belege für die hier genannten Entdeckungen wird man die Leisteaufzeichnungen im Abschnitt [II.], oben S. 177, und die artt. [1.]—[3.] aus der Scheda Ac des Abschnitts [IV.], oben S. 184, ansehen müssen. Natürlich sind nicht alle diese Entdeckungen im November gemacht worden; die Eintragung ins \textit{Tagebuch} wird vielmehr nur bedeuten, dass vor der Abreise nach Helmstedt ein Teil der erzielten Ergebnisse in die damals begonnene Scheda Ac eingetragen worden ist.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{101}
\indent Wir hatten schon vor längerer Zeit gefunden, dass sich das arithmetisch-geometrische Mittel als Quotient zweier transzendenter Funktionen darstellen lässt; jetzt haben wir entdeckt, dass sich eine dieser Funktionen auf Integralgrößen zurückführen lässt.
\par\noindent\hfill Helmst[adii, 1799] Dec. 14.

\medskip\begingroup\small
\indent Der erste Satz bezieht sich auf die Quotientendarstellung [7], oben S. 186, der zweite auf die Formeln [13]—[16] des art. [4.], oben S. 187, nach denen sich für den Zähler der Kehrwert von
\[
\int_0^1\frac{dr}{\sqrt{(1-r^2)(x^2-r^2)}}
\]
\noindent ergibt. Das ursprünglich irrtümlich notierte Integral zweiter Gattung hat \textsc{Gauss} vergessen durchzustreichen.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{102}
\indent Das arithmetisch-geometrische Mittel selbst ist eine Integralgröße. Bew[iesen].
\par\noindent\hfill[1799] Dec. 23.

\medskip\begingroup\small
\indent Man könnte diese Notiz mit der Gleichung [20], oben S. 187, in Verbindung bringen, die ja aufgrund der Integraldarstellung [16] von \(Q\) auch eine Integraldarstellung für den Kehrwert des agM. liefert; für eine solche Verbindung spräche auch das hier wie dort später hinzugefügte Bewies[en]. Dagegen wäre es nicht recht verständlich, weshalb \textsc{Gauss} neun Tage (14.—23. Dezember) gebraucht haben sollte, um aus der Darstellung [16] die Folgerung [20] zu ziehen; auch erwecken die Aufzeichnungen auf S. 11 der Scheda Ac nach dem Schriftbild den Eindruck, unmittelbar hintereinander geschrieben worden zu
\par\endgroup

\clearpage\SourceLeaf{574}\ArithmeticHead{545}{R}{1799 SEPT.—1800 APR. 27.}
\begingroup\small
\noindent sein. Und in der Tat scheint die fast wörtliche Übereinstimmung mit der Bemerkung im art. 8. der Abhandlung von 1800, Werke III, S. 370: »Auf diese Weise sind also unsere arithmetisch-geometrischen Mittel auf Integralgrößen zurückgeführt worden« eher darauf hinzudeuten, dass es hier um die Möglichkeit geht, den Kehrwert des agM. als das Integral einer einfachen Differentialgleichung zu definieren, sodass der Abschnitt [III.], oben S. 181, hier als Beleg heranzuziehen wäre.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{103}
\indent In der Theorie der ternären Formen ist es gelungen, die reduzierten Formen anzugeben.
\par\noindent\hfill1800 Febr. 13.

\medskip\begingroup\small
\indent Dasselbe Datum in Werke I, S. 476, Bemerkung zum art. 272. der \textit{Disquisitiones arithmeticae}, Werke I, S. 307. Während die Notizen Nr. 100 bis Nr. 102 mit den Aufzeichnungen auf S. 7—15 der Scheda Ac (siehe oben S. 184—193) in Verbindung stehen, gehört zu dieser Notiz eine Eintragung auf S. 22 der Scheda, die in Werke II, S. 311, abgedruckt ist.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{104}
\indent Die Reihe\DiaryBracketNote{*}{Die Handschrift hat \textls[120]{Seriem}.}
\[
a\cos A+a'\cos(A+\varphi)+a''\cos(A+2\varphi)+\text{etc.}
\]
\noindent konvergiert gegen einen Grenzwert, wenn \(a,a',a''\) usw. eine Folge bilden, die ohne Vorzeichenwechsel fortlaufend gegen \(0\) konvergiert. Bewiesen.
\par\noindent\hfill Brunov[ici, 1800] Apr. 27.

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\indent Hier wird der Satz formuliert, dass die Reihen
\[
\begin{aligned}
a+a'\cos\varphi+a''\cos2\varphi+\cdots,\\
a'\sin\varphi+a''\sin2\varphi+\cdots
\end{aligned}
\]
\noindent konvergieren, wenn die \(a,a',a'',\ldots\) \textls[120]{monoton}\footnote{Das ergibt sich aus dem \textls[120]{fortlaufend} im Tagebuchtext. Ohne diese Einschränkung ist der Satz bekanntlich nicht richtig.} gegen null streben. Dieser Satz wurde zuerst von \textsc{Hjalmar Holmgren}, Journal de Mathématiques \textbf{16}, 1851, S. 186, veröffentlicht und bewiesen, mit einer überflüssigen Einschränkung schon von \textsc{C. J. Malmsten}, Nova acta Upsal. \textbf{12}, 1844, S. 255.
\par\noindent\hfill\textsc{Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{575}\ArithmeticHead{546}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{105}
\indent Die Theorie der transzendenten Größen:
\[
\int\frac{dx}{\surd(1-\alpha xx)(1-\beta xx)}
\]
\noindent haben wir in größtmöglicher Allgemeinheit entwickelt.
\par\noindent\hfill Brunov[ici, 1800] Mai. 6.

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\indent Die Entdeckung des Zusammenhangs zwischen dem agM. und dem vollständigen elliptischen Integral erster Gattung sowie die im besonderen Fall der lemniskatischen Funktionen gewonnenen Einsichten führten \textsc{Gauss} zu der Erkenntnis, dass die Größen
\begin{equation*}
\tag*{(*)}\frac c{M(1,c)},\quad\frac c{M(1,s)}\qquad(s=\sqrt{1-c^2})
\end{equation*}
\noindent (siehe den art. [7.], oben S. 190, aus Scheda Ac, S. 13) für das elliptische Integral mit dem Modul \(s\) dieselbe Rolle spielen wie die Größe
\[
\frac1{M(\sqrt2,1)}=\frac\varpi\pi\mathpunct{\raisebox{.35ex}{.}}
\]
\noindent auf die sie sich für \(s=\sqrt{\frac12}\) reduzieren, für die Lemniskate. Dass \textsc{Gauss}’ Auffassung dieser Größen (der Periodizitätsmoduln) dem neueren Standpunkt sehr nahe gewesen sein muss, zeigt die folgende Aufzeichnung, die sich auf einem Zettel ohne Datum findet:
\par\begingroup\normalsize
\indent Der grundlegende Fehler, an dem meine bisherigen Bemühungen, den Geist der elliptischen Funktion zu verkörpern, gescheitert sind, scheint \textls[120]{der} zu sein, dass ich dem Integral
\begin{equation*}
\tag*{(**)}\int\frac{d\varphi}{\surd(1-e^2\sin\varphi^2)}
\end{equation*}
\noindent die Bedeutung eines Ausdrucks für einen endlichen Teil der Kugelfläche zuschreiben wollte, während es wahrscheinlich nur einen unendlich schmalen Kugelsektor ausdrücken soll.
\par\endgroup
\indent Offenbar bezeichnet hier die »Kugelfläche« den Ort der komplexen Variablen, der »endliche Teil«, dessen »Ausdruck« das Integral (**) sein sollte, den Fundamentalbereich oder das Periodenparallelogramm; wenn \textsc{Gauss} dann von »einem unendlich schmalen Kugelsektor« spricht, zeigt das, dass er es damals, als er diesen Zettel schrieb, für wahrscheinlich hielt, dass man die reellen Größen (*) selbst oder genauer (vgl. oben S. 194 Gln. [1])
\[
\frac{2\pi}{M(1,\sqrt{1-e^2})},\quad\frac{2\pi}{M(1,e)}
\]
\noindent als die Periodizitätsmoduln des Integrals (**) anzusehen habe, wenn \(e\) reell und kleiner als eins ist. Am 6. Mai hatte er sich zu völliger Klarheit über diese Verhältnisse durchgerungen, und damit war der Weg frei für weitere Fortschritte. Vgl. den Abschnitt IV des Aufsatzes »Über \textsc{Gauss}’ Arbeiten zur Funktionentheorie«, Werke X\,2.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{576}\ArithmeticHead{547}{R}{1800 MAI. 6—1800 MAI. 22.}
\NumberedItem{106}
\indent Es ist gelungen, eine gewaltige Erweiterung dieser Theorie zu finden (Brunov. Mai. 22), durch die zugleich alles Vorangehende wie auch die Theorie der arithmetisch-geometrischen Mittel auf schönste Weise miteinander verbunden und ins Unendliche erweitert werden.
\par\noindent\hfill[Brunovici, 1800 Mai. 22.]

\medskip\begingroup\small
\indent Es handelt sich hier um die in der Scheda Ac, S. 26 ff., aufgezeichneten Entdeckungen, die oben im Abschnitt [V.] der \textit{Theorie des agM.}, S. 194 ff. artt. [1.]—[8.], abgedruckt sind. »Alles Vorangehende« bedeutet die Theorie der lemniskatischen Funktionen. Der Zusammenhang mit dem agM. tritt besonders im art. [5.] hervor; er besteht darin, dass die im art. [3.] aufgestellten Formeln für die Transformation zweiter Ordnung der Funktionen
\[
T\varphi,\ W\varphi,\ T\left(\frac\varpi2-\varphi\right),\ W\left(\frac\varpi2-\varphi\right)
\]
\noindent (die im Wesentlichen nichts anderes sind als die \textsc{Jacobi}schen Thetafunktionen), wenn man \(\varphi=0\) setzt, für die Reihen
\[
W0,\ T\frac\varpi2,\ W\frac\varpi2
\]
\noindent die Beziehungen des agM. liefern. Der Zusammenhang zwischen dem agM. und den Reihen, deren Exponenten die Quadratzahlen sind, erscheint also hier gleichsam als die Projektion der Transformationsformeln des art. [3.] auf die Ebene \(\varphi=0\).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{107}
\indent Etwa an denselben Tagen (Mai. 16.) lösten wir die chronologische Aufgabe zum Osterfest auf elegante Weise.
\par\indent(Veröffentlicht in \textsc{Zachii} Comm. liter. Aug. 1800, p. 121, 223.)
\par\noindent\hfill[1800 Mai. 16.]

\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\indent Der Erste, der das Osterfest aus der Jahreszahl mittels arithmetischer Regeln zu bestimmen versucht hat, scheint \textsc{Lambert}\footnote{\textsc{Joh. Heinrich Lambert}, \textit{Einige Anmerkungen über die Kirchenrechnung}, Astronom. Jahrbuch für das Jahr 1778, Berlin 1776, S. 210.} gewesen zu sein, und zwar gilt seine Regel für den julianischen Kalender. Nach \textsc{Carlini}\GaussNewcommand{\thefootnote}{**)}\footnote{\textit{Formole analitiche pel calcolo della Pasqua} von \textsc{Lodovico Ciccolini}, Roma 1817, Biblioteca italiana \textbf{13}, 1819, S. 346. Nach dem anschließenden Brief ebenda S. 350, \textit{Al signor Francesco Carlini astronomo di Brera}, ist \textsc{Carlini} als der Verfasser der Besprechung anzusehen.} sind unter den Vorläufern von \textsc{Gauss} noch \textsc{Oriani}\GaussNewcommand{\thefootnote}{***)}\footnote{\textsc{Barnaba Oriani}, \textit{De usu fractionum continuarum ad inveniendos cyclos calendarii novi et veteris}, Effemeridi di Milano 1786.} und die Patres \textsc{Canovai} und \textsc{del Ricco}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{\textsc{Stanislao Canovai} und \textsc{Gaëtano del Ricco}, \textit{Elementi di fisica matematica}, Firenze 1788.} zu nennen, die arithmetische Formeln zur Lösung von Aufgaben der kirchlichen Kalenderrechnung aufgestellt haben. Was \textsc{Gauss} im Jahr 1800 von diesen Arbeiten gekannt haben mag, hat sich nicht feststellen
\par\bigskip\noindent\hfill69*\hspace*{.14\linewidth}
\par\endgroup

\clearpage\SourceLeaf{577}\ArithmeticHead{548}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent lassen. Seine allgemeine Osterformel, die sowohl für den julianischen als auch für den gregorianischen Kalender gilt, veröffentlichte er unter dem Titel \textit{Berechnung des Osterfestes} in \textsc{v. Zachs} Monatlicher Correspondenz der Erd- und Himmelskunde, August 1800, S. 121, Verbesserungen S. 223, Werke VI, S. 73; vgl. \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin, 12. September 1807, Werke VI, S. 82, ferner \textit{Eine leichte Methode, den Ostersonntag zu finden}, Astronom. Jahrbuch für das Jahr 1814, Berlin 1811, S. 273, und die durch \textsc{P. Tittel} veranlasste \textit{Berichtigung zu dem Aufsatze: Berechnung des Osterfestes u.s.w.}, Zeitschrift für Astronomie, herausgeg. von \textsc{v. Lindenau} und \textsc{Bohnenberger} \textbf{1}, 1816, S. 158\footnote{Die beiden letztgenannten Aufsätze sind im VI. Band der Werke nicht enthalten; sie werden mit noch einigen zur Chronologie gehörigen Nachlassstücken in Band XI\,1 abgedruckt.}. Dass die \textsc{Gauss}’sche Osterregel in ihrer ursprünglichen Form vom Jahr 4200 an ihre Gültigkeit verliert, hat zuerst \textsc{Français}\GaussNewcommand{\thefootnote}{**)}\footnote{\textsc{J. F. Français}, \textit{Solution directe des principaux problèmes du calendrier}, Annales de Mathématiques pures et appliquées \textbf{4}, 1813, S. 273.} öffentlich festgestellt und gleichzeitig die folgende Änderung angegeben, durch die die \textsc{Gauss}’sche Vorschrift unbeschränkte Geltung erlangt: Bezeichnet man den Quotienten, der sich bei der Division der ganzen Zahl \(a\) durch die ganze Zahl \(b\) ergibt, mit \(Q\left(\frac ab\right)\), steht \(A\) für die Jahreszahl und setzt man \(k=Q\left(\frac A{100}\right)\), so hat man die Zahl \(p\), die nach \textsc{Gauss}’ ursprünglicher Festsetzung (Werke VI, S. 78) gleich \(Q\left(\frac k3\right)\) zu setzen ist, nach \textsc{Français} durch die Formel
\[
p=Q\left(\frac{k-Q\left(\frac{k-17}{25}\right)}3\right)
\]
\noindent zu bestimmen, was mit der von \textsc{Gauss} in der Zeitschrift für Astronomie 1816 angegebenen Festsetzung\GaussNewcommand{\thefootnote}{***)}\footnote{Siehe auch die in Werke VI, S. 79, Zeile 5 v. u. abgedruckte handschriftliche Bemerkung.}
\[
p=Q\left(\frac{8k+13}{25}\right)
\]
\noindent übereinstimmt, aber für die Rechnung etwas bequemer ist.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{108}
\indent Es gelang, den Zähler und den Nenner des lemniskatischen Sinus (im allgemeinsten Sinn aufgefasst) auf ganze Größen zurückzuführen; zugleich wurden die Entwicklungen aller nur denkbaren lemniskatischen Funktionen in unendliche Reihen aus genuinen Prinzipien abgeleitet; gewiss eine überaus schöne Entdeckung, die keiner der vorangegangenen nachsteht.
\par\indent Außerdem entdeckten wir an denselben Tagen die Prinzipien, nach denen arithmetisch-geometrische Reihen zu interpolieren sind, sodass wir nun die zu einem beliebigen rationalen Index gehörenden Glieder einer gegebenen Folge durch algebraische Gleichungen darstellen können.
\par\noindent\hfill[1800] Mai. ult. Iun. 2. 3.

\medskip\begingroup\small
\indent Der \textit{im allgemeinsten Sinn aufgefasste lemniskatische Sinus} ist die in der Scheda Ac, S. 26, siehe oben S. 194, in Analogie zum lemniskatischen Sinus aufgebaute Funktion \(S\varphi\). Die Zurückführung des Zählers und
\par\endgroup

\clearpage\SourceLeaf{578}\ArithmeticHead{549}{R}{1800 MAI. 16—1800 MAI. ULT. IUN. 2. 3.}
\begingroup\small
\noindent des Nenners dieser Funktion, d. h. der Funktionen \(T\varphi\) und \(W\varphi\), auf \textit{ganze Größen} liefert den unmittelbaren Nachweis dafür, dass ihr Quotient \(x=S\varphi\) der Differentialgleichung
\[
\left(\frac{dS\varphi}{d\varphi}\right)^2=(1+\mu^2x^2)(1-x^2)
\]
\noindent genügt. Dieser Nachweis ist in der Scheda Ac nicht aufgezeichnet und wurde auch in keinem anderen aus dieser Zeit stammenden Teil des Nachlasses gefunden. Er ist uns jedoch in zwei späteren Fassungen erhalten, die sich beide im Handbuch 16, Bb (begonnen im November 1801) befinden. Die ältere, die wahrscheinlich aus dem Jahr 1825 stammt, steht auf S. 111, 112 des Handbuchs und ist mit Änderungen gegenüber der Handschrift in Werke III, S. 401, 402, und unverändert oben auf S. 308—310 abgedruckt; die spätere, die nach \textsc{Gauss}’ eigener Angabe im August 1827 verfasst wurde, steht auf S. 139 des Handbuchs und ist in Werke III, S. 473, art. [5.] abgedruckt. Dass wir aber diesen Nachweis der Zeit unserer Tagebuchnotiz zuordnen dürfen, folgt daraus, dass er wesentlich auf den Formeln für die Transformation zweiter Ordnung der Funktionen
\[
T\varphi,\ W\varphi,\ T\left(\frac\varpi2-\varphi\right),\ W\left(\frac\varpi2-\varphi\right)
\]
\noindent beruht, die auf S. 31 der Scheda Ac aufgezeichnet sind (siehe oben S. 195, 196, art. [3.]), sodass erst dieser Umstand den Grund dafür erkennen lässt, weshalb \textsc{Gauss} diese Transformationsformeln in der Scheda Ac entwickelt. Ferner wird die für die Ausführung jenes Nachweises erforderliche Formel (S. 111 des Handbuchs 16, Bb)
\[
ab'-ba'=\frac12ab(a^4-b^4),
\]
\noindent (siehe oben S. 310) von der \textsc{Gauss} a. a. O. sagt, dass \textls[120]{der Beweis dafür tiefer liegt,} in der Scheda Af, S. 13 (oben auf S. 212, art. [5.] abgedruckt), als besonderer \textit{Lehrsatz} abgeleitet; diese Scheda Af ist aber vollständig im Jahr 1801 geschrieben worden. —
\par\indent Die im zweiten Satz des ersten Absatzes unseres Tagebuchtextes genannte Entwicklung »aller nur denkbaren lemniskatischen Funktionen in unendliche Reihen aus genuinen Prinzipien abgeleitet« bezieht sich auf die auf S. 41 und 43 der Scheda Ac stehenden Rechnungen (oben auf S. 202, art. [10.] und S. 204, art. [12.] abgedruckt), die auf die Ableitung der berühmten Identität zwischen den Reihen- und den Produktentwicklungen der Thetafunktionen
\[
\begin{aligned}
&(1+\alpha x)(1+\alpha x^3)(1+\alpha x^5)\ldots\left(1+\frac x\alpha\right)\left(1+\frac{x^3}\alpha\right)\left(1+\frac{x^5}\alpha\right)\\
&\qquad=P\left(1+x\left(\alpha+\frac1\alpha\right)+x^4\left(\alpha^2+\frac1{\alpha^2}\right)+x^9\left(\alpha^3+\frac1{\alpha^3}\right)+\ldots\right),
\end{aligned}
\]
\noindent (wobei \(P\) von \(\alpha\) unabhängig ist) abzielen. Mithilfe dieser Identität ist \textsc{Gauss} nämlich imstande, für eine beliebige Thetafunktion die durch Kenntnis ihrer Nullstellen gegebene Produktentwicklung in eine Reihenentwicklung umzusetzen.
\par\indent Der zweite Absatz der Notiz Nr. 108 betrifft die Gleichung für die Teilung der Perioden. Eine darauf bezogene Aufzeichnung aus dieser Zeit ist uns nicht erhalten geblieben.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\clearpage\SourceLeaf{579}\ArithmeticHead{550}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{109}
\indent Zwischen zwei gegebenen Zahlen gibt es stets unendlich viele Mittelwerte, sowohl arithmetisch-geometrische als auch harmonisch-geometrische; wir hatten das Glück, ihren wechselseitigen Zusammenhang vollständig zu durchschauen.
\par\noindent\hfill[1800] Iunio 3.\quad Brunov[ici]

\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\indent Aus der Zeit dieser Notiz ist uns keine Aufzeichnung erhalten, die sich auf die unendlich vielen Werte des agM. bezieht. Dagegen findet sich der »wechselseitige Zusammenhang« auf einem Zettel, der oben S. 218 ff., art. [2.]—[6.], abgedruckt ist und sich schon aufgrund des Wasserzeichens FHF 1810 einer wesentlich späteren Zeit zuordnen lässt; er dürfte (vgl. die Bemerkungen oben S. 282) etwa 1825 geschrieben worden sein. Die hier in Betracht kommende Stelle ist insbesondere die Formel
\begin{equation*}
\tag*{(*)}\frac1{(\mu)}=\frac1\mu+\frac{4ik}\lambda,
\end{equation*}
\noindent wobei
\[
\mu=M(m,n),\quad\lambda=M(m,\sqrt{m^2-n^2})
\]
\noindent gilt und \((\mu)\) einen der Werte bezeichnet, die man für das agM. zwischen \(m\) und \(n\) erhält, wenn man »für ein \(n',n'',n'''\) usw. einen negativen Wert wählt«. Die Formel (*) setzt außerdem voraus, dass dann, wenn der Realteil von \(\frac\mu\lambda\) wesentlich positiv ist, dasselbe auch für den Realteil von \(\frac{(\mu)}\lambda\) gilt (vgl. oben S. 281). Der Weg, auf dem \textsc{Gauss} zu diesem Ergebnis gelangt ist, lässt sich nicht mit voller Sicherheit angeben, da Aufzeichnungen aus der Zeit der Entdeckung fehlen. Die Aufzeichnung von 1825 weist darauf hin, dass \textsc{Gauss} die Formel (*) wohl aus der Darstellung von \(m,n,\sqrt{m^2-n^2}\) mithilfe der Thetanullreihen \(p,q,r\) gefunden hat (siehe besonders den art. [6.] oben S. 222, 223, wo der allgemeinste Wert von \(M\) angegeben wird, für den \(\frac{q^2}{p^2}=\frac nm\) unverändert bleibt). Die Wendung »vollständig zu durchschauen« und die sonst nur bei zahlentheoretischen Ergebnissen vorkommende Wendung »wir hatten das Glück« (siehe die Nummern 30, 73, 114, 141 des \textit{Tagebuchs}) lassen die Annahme zu, dass \textsc{Gauss} auch sofort die Beziehungen zur Theorie der binären quadratischen Formen durchschaut haben dürfte.
\par\indent Das \textls[120]{harmonische Mittel} zwischen zwei Zahlen \(m,n\) ist durch die Gleichung
\[
m_1=\frac{2mn}{m+n}
\]
\noindent definiert. Der Algorithmus des \textls[120]{harmonisch-geometrischen Mittels} ist demnach:
\[
\begin{gathered}
\frac1{m_{\varkappa+1}}=\frac12\left(\frac1{m_\varkappa}+\frac1{n_\varkappa}\right),\quad\frac1{n_{\varkappa+1}}=\sqrt{\frac1{m_\varkappa}\cdot\frac1{n_\varkappa}}\\
(\varkappa=0,1,2,\ldots;\ m_0=m,\ n_0=n),
\end{gathered}
\]
\noindent sodass sich
\[
\lim_{\varkappa\to\infty}m_\varkappa=\lim_{\varkappa\to\infty}n_\varkappa=\frac{mn}{M(a,b)}
\]
\noindent ergibt, wodurch das harmonisch-geometrische Mittel auf das agM. zurückgeführt ist\footnote{Vgl. \textsc{Th. Lohnstein}, Zeitschrift für Math. und Physik \textbf{33} (1888), S. 316.}. In der Scheda Ac findet sich auf S. 20 die folgende Notiz:
\par\endgroup

\clearpage\SourceLeaf{580}\ArithmeticHead{551}{R}{1800 IUNIO 3—1800 IUN. 12.}
\indent Das konstante Glied des Ausdrucks
\[
\frac{A\,d\varphi}{\surd(f+2g\cos\varphi+h\cos\varphi^2)}
\]
\noindent ist das harmonisch-geometrische Mittel zwischen
\[
\frac{A}{\mathord{\raisebox{-.25ex}{\scalebox{1.45}[2.0]{$\surd$}}}\dfrac{\surd((f+h)^2-4gg)+f-h}{2}}
\quad\text{und}\quad\frac{A}{{}^{4}\!\surd((f+h)^2-4gg)}.
\]
\medskip\begingroup\small
\noindent An einer anderen, oben S. 14—16 abgedruckten Stelle der Scheda Ac hat \textsc{Gauss} in Verbindung mit gewissen Mittelwerten der Zahlentheorie ein \textls[120]{arithmetisch-harmonisches Mittel} betrachtet (siehe besonders S. 16, art. [3.]).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{110}
\indent Wir haben unsere Theorie nun unmittelbar auf die elliptischen Transzendenten angewandt.
\par\noindent\hfill1800 Iunio 5.

\medskip\begingroup\small
\indent\textls[120]{Elliptische Transzendenten} sind (vgl. den oben bei der Nr. 105 wiedergegebenen Zettel) Integrale erster Gattung. Man wird also diese Notiz auf den Algorithmus beziehen, den \textsc{Gauss} z. B. auf den oben S. 227, 228, artt. [10.] und [12.] abgedruckten Zetteln und im art. 18. der \textit{Determinatio attractionis}, Werke III, S. 354, entwickelt hat und der gegen das geeignet normierte Integral erster Gattung mit veränderlicher oberer Grenze als Grenzwert strebt. Vgl. auch den »bilinearen Algorithmus« der Scheda An, oben S. 213.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{111}
\indent Die Rektifikation der Ellipse wurde auf drei verschiedene Arten durchgeführt.
\par\noindent\hfill[1800] Iun. 10.

\medskip\begingroup\small
\indent Zwei dieser Methoden sind auf dem oben S. 227 ff. abgedruckten Zettel wiedergegeben, und zwar in den artt. [12.] und [13.]. Vgl. auch die Anzeige der Abhandlung \textit{Determinatio attractionis}, Werke III, S. 360, und den art. 17. dieser Abhandlung selbst, ebenda S. 354.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{112}
\indent Wir haben eine völlig neue numerische Exponentialrechnung gefunden.
\par\noindent\hfill[1800] Iun. 12.

\medskip\begingroup\small
\indent Es handelt sich vermutlich um die numerischen Berechnungen von Potenzen der Zahl \(e\), die im Nachlass in einem besonderen Päckchen gesammelt vorliegen (Fh, Nr. 2, Kapsel 50) und in Werke III, S. 426—431, unter der Überschrift \textit{Sammlung von Rechnungen, vornehmlich solchen, bei denen von meinen Methoden, die}
\par\endgroup

\clearpage\SourceLeaf{581}\ArithmeticHead{552}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\textit{Faktoren großer Zahlen zu finden, und von den Wolframschen Logarithmentafeln Gebrauch gemacht ist} abgedruckt sind. Dort werden die gesuchten Exponentialgrößen durch Produkte ganzer Zahlen approximiert, und da man die Logarithmen nach \textsc{Wolfram} sehr genau kennt, bleibt nur noch \(e^\delta\) zu berechnen, wobei \(\delta\) eine sehr kleine, sehr genau bekannte Zahl ist.
\par\indent Die \textsc{Wolfram}schen Tafeln\footnote{\textit{Natürliche oder hyperbolische Logarithmen bis auf 48 Dezimalstellen, von Herrn Wolfram berechnet.}}, auf die \textsc{Gauss} in der Überschrift ausdrücklich hinweist, sind zum ersten Mal in der \textsc{Schulze}schen \textit{Sammlung logarithmischer u.s.w. Tafeln} veröffentlicht worden; einen Abdruck dieser Tafeln hat \textsc{Gauss} im Jahr 1791, als er zum ersten Mal in Braunschweig am Hof vorgestellt wurde, von dem damaligen braunschweigischen Staatsminister und Geheimen Rat \textsc{Feronce v. Rothenkreuz} zum Geschenk erhalten\GaussNewcommand{\thefootnote}{**)}\footnote{Vgl. \textsc{L. Hänselmann}, \textit{K. F. Gauss}, Leipzig 1878, S. 25, 26.}. Dieser Abdruck mit vielen handschriftlichen Eintragungen von \textsc{Gauss} (vgl. oben S. 11, in der Überschrift) befindet sich im \textsc{Gauss}-Archiv.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{113}
\noindent\hspace*{\parindent}Wir haben eine Aufgabe aus der Wahrscheinlichkeitsrechnung zu Kettenbrüchen gelöst, die wir früher vergeblich zu lösen versucht hatten.
\par\noindent\hfill[1800] Oct. 25.

\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{***)}
\noindent\hspace*{\parindent}Das Problem, von dem hier die Rede ist, erwähnt \textsc{Gauss} in dem oben auf S. 371 abgedruckten Brief an \textsc{Laplace} vom 30. Januar 1812, in dem er von einer Aufgabe der Wahrscheinlichkeitsrechnung schreibt, mit der er sich vor 12 Jahren beschäftigt habe. Es handelt sich demnach um die folgende Frage: Es sei \(M\) eine unbekannte, zwischen 0 und 1 gelegene Größe, für die alle Werte in gleichem Maße wahrscheinlich sind; man verwandle \(M\) in einen Kettenbruch
\[
M=\cfrac1{a'+\cfrac1{a''+\text{etc.}}}
\]
\noindent mit positiven ganzzahligen Nennern \(a',a'',\ldots\) und frage nach der Wahrscheinlichkeit \(P(n,x)\) dafür, dass der Wert des Kettenbruchs
\[
\cfrac1{a^{(n+1)}+\cfrac1{a^{(n+2)}+\text{etc.}}}
\]
\noindent zwischen den Grenzen 0 und \(x\) liegt, wobei auch \(x\) für einen positiven echten Bruch steht. — Daraus geht hervor, dass eine in dem als Scheda Ab bezeichneten Heft des Nachlasses enthaltene Aufzeichnung vom 5. Februar 1799\footnote{Diese Aufzeichnung hat \textsc{Schlesinger} in der Scheda Ab bemerkt und für den folgenden Abdruck bearbeitet.} die Untersuchungen wiedergibt, auf die \textsc{Gauss} in der vorliegenden Tagebuchnotiz mit den Worten hinweist: \textit{früher vergeblich zu lösen versucht.} Wir lassen hier zunächst diese ältere Aufzeichnung folgen.
\par\endgroup

\clearpage\SourceLeaf{582}\ArithmeticHead{553}{R}{1800 IUN. 12—1800 OCT. 25.}
\HistoricTitle{Untersuchungen zur Wahrscheinlichkeitsrechnung.\quad Febr. 5.}
\HistoricCitation{[Aus Scheda Ab, Exercitationes atque Schedae analyticae, 1798 Nov., S. 5 und 4.]}
\begingroup
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent\hspace*{\parindent}Eine unbekannte Größe \(A\), die zwischen 0 und 1 liegen soll, und zwar so, dass sie mit derselben Wahrscheinlichkeit zwischen je zwei engeren Grenzen gleichen Abstands liegt, wird in einen Kettenbruch der Form\textsuperscript{[*)]}
\GaussNewcommand{\thefootnote}{[*)}\footnotetext[1]{In der Handschrift sind die im Folgenden auftretenden Nenner statt mit \(a',a'',a''',\ldots\) mit [1], [2], [3], \(\ldots\) bezeichnet.]}
\[
\cfrac1{a'+\cfrac1{a''+\cfrac1{a'''+\text{etc.}}}}
\]
\noindent Wie groß ist die Wahrscheinlichkeit, dass einer der Nenner \(a',a'',a'''\) usw., dessen Position vorgegeben ist, einer vorgegebenen ganzen Zahl gleich ist?
\par\noindent\hspace*{\parindent}Der Kürze halber bezeichnen wir mit \(\varphi'x\) die Wahrscheinlichkeit, dass der erste Bruch zwischen 0 und \(x\) liegt; mit \(\varphi''x\) die Wahrsch[einlichkeit], dass der zweite Bruch
\[
\cfrac1{a''+\cfrac1{a'''+\text{etc.}}}
\]
\noindent zwischen 0 und \(x\) liegt; entsprechend für \(\varphi'''x\) usw. Dann gilt
\begin{equation*}\tag*{[1]}\varphi'x=x,\end{equation*}
\begin{equation*}\tag*{[2]}\varphi^{n+1}x=\varphi^n1-\varphi^n\frac1{1+x}+\varphi^n\frac12-\varphi^n\frac1{2+x}+\text{etc.}\end{equation*}
\noindent Also gilt
\begin{equation*}\tag*{[3]}\varphi''x=1\left[-\frac1{1+x}\right]+\frac12\left[-\frac1{2+x}\right]+\frac13\left[-\frac1{3+x}\right]+\ldots\text{\textsuperscript{[**)]}}.\end{equation*}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext[2]{In der Handschrift lautet diese Stelle: »Also gilt \(\varphi''x\) \(=1+\frac12+\ldots+\frac1x\)«, was aber nur für positive ganzzahlige Werte von \(x\) gilt; vgl. \textit{Disquisitiones circa seriem}, 1812, art. 31., Gl. [67], Werke III, S. 154.]}
\noindent\begin{minipage}[t]{.50\linewidth}
\small
\begin{equation*}\tag*{[4]}\varphi^{n+1}\frac12=1-\varphi^n\frac23+\ldots,\end{equation*}
\[
\left[\psi x=\varphi^n\frac1x,\quad\psi'x=\varphi^{n+1}\frac1x,\right]
\]
\[
\begin{aligned}
\psi'\frac1x&=\psi1-\psi(1+x)\\
&\quad+\psi2-\psi(2+x)\\
&\quad+\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}
\end{aligned}
\]
\end{minipage}\hfill\vrule width.3pt\hfill\begin{minipage}[t]{.45\linewidth}
\small
\[
\begin{aligned}
\varphi''\frac12&=\frac22-\frac23+\frac24-\frac25+\ldots\\[1ex]
\varphi''\frac23&=\frac33-\frac35+\frac36-\frac38+\ldots\\[1ex]
\varphi''\frac25&=\frac55-\frac57+\frac5{10}-\frac5{12}+\ldots
\end{aligned}
\]
\end{minipage}
\par\noindent{\small X1.\hfill70}
\par\endgroup

\clearpage\SourceLeaf{583}\ArithmeticHead{554}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup
\GaussNewcommand{\arraystretch}{1.8}
\[
\begin{array}{c|c|c}
x&\varphi''x&\varphi'''x\\\hline
0&0&\\
1&1&\\
\frac12=0{,}5&2-2\,l2=0{,}6137&0{,}5748\\
\frac13=0{,}333\ldots&3-\frac32\,l3-\frac\pi{\surd12}=0{,}4451818&\\
\frac23=0{,}666\ldots&\frac32-\frac32\,l3+\frac\pi{\surd12}=0{,}7590&
\end{array}
\]
\endgroup
\noindent{\small[S. 4]}\par
\noindent\hspace*{\parindent}Sie werden so kompliziert, dass es keine Hoffnung mehr zu geben scheint.
\ClosingRule

\par\medskip\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent\hspace*{\parindent}Dazu ist Folgendes zu bemerken. Wenn die erste Stufe der Kettenbruchentwicklung des positiven echten Bruchs \(M\)
\[
M=\frac1{a'+\mu}
\]
\noindent lautet, wobei \(a'\) eine positive ganze Zahl ist und \(\mu\) wieder für einen echten Bruch steht, können die positiven echten Brüche \(M\) nach den Werten von \(a'\) in \textls[120]{Klassen} eingeteilt werden, und die Werte einer Klasse werden in absteigender Reihenfolge durchlaufen, wenn \(\mu\) von 0 einschließlich bis 1 ausschließlich wächst; es sind die Zahlen des Intervalls von \(\frac1{a'}\) bis \(\frac1{a'+1}\), dessen Länge \(\frac1{a'}-\frac1{a'+1}\) ist.
\par\noindent\hspace*{\parindent}Entsprechend der Fragestellung von \textsc{Gauss} werden nun die Zahlen ausgewählt, bei denen \(\mu\) zwischen 0 und \(x\) liegt, wobei \(0<x<1\) gilt. In der Klasse \(a'\) sind dies die Zahlen zwischen \(\frac1{a'}\) und \(\frac1{a'+x}\). Sind diese gleich wahrscheinlich, so liefert das Intervall also den Beitrag \(\frac1{a'}-\frac1{a'+x}\), und da das Gesamtintervall der Werte \(M\) die Länge 1 hat, ergibt sich für die gesuchte Wahrscheinlichkeit in Übereinstimmung mit der Gleichung [3] auf der vorigen Seite
\begin{equation*}\tag*{(5)}P(1,x)=\varphi''(x)=\sum_{a'=1}^{\infty}\left\{\frac1{a'}-\frac1{a'+x}\right\}=\Psi(x)-\Psi(0),\end{equation*}
\noindent wenn (vgl. die \textit{Disquis. circa seriem}, 1812, Werke III, S. 153)
\[
\Psi(x)=\frac{d\log\Pi(x)}{dx}
\]
\noindent die logarithmische Ableitung der \textsc{Gauss}'schen \(\Pi\)-Funktion bezeichnet. Damit ist die Angabe von \textsc{Gauss} in dem Brief an \textsc{Laplace} (siehe oben S. 372), dass \(P(1,x)\) von der nicht explizit darstellbaren Funktion \textsc{Eulers}
\[
1+\frac12+\frac13+\ldots+\frac1x
\]
\noindent abhängt, bestätigt.
\par\noindent\hspace*{\parindent}Beim nächsten Schritt wird
\[
M=\cfrac1{a'+\cfrac1{a''+\nu}}
\]
\noindent gesetzt, wobei \(a',a''\) positive ganze Zahlen sind und \(\nu\) für einen echten Bruch steht. Man findet
\par\endgroup

\clearpage\SourceLeaf{584}\ArithmeticHead{555}{R}{1800 OCT. 25.}
\par\begingroup\small
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{*)}
\[
P(2,x)=\varphi'''(x)=\sum_{a'=1}^{\infty}\sum_{a''=1}^{\infty}\left\{\cfrac1{a'+\cfrac1{a''+x}}-\cfrac1{a'+\cfrac1{a''}}\right\},
\]
\noindent indem die Zahlen der Klasse \(a'\) nach dem Wert der Zahlen \(a''\) in Unterklassen eingeteilt werden, die nun in aufsteigender Reihenfolge durchlaufen werden, wenn \(\nu\) von 0 bis 1 wächst.
\par\noindent\hspace*{\parindent}Allgemein ist\footnote{Für diesen Absatz benutzen wir eine briefliche Mitteilung von \textsc{O. Perron}.}
\[
P(n,x)=\varphi^{(n+1)}(x)=\sum_{a',\ldots,a^{(n)}}\left|\cfrac1{a'+\cfrac1{a''+\ddots\cfrac1{a^{(n)}}}}-\cfrac1{a'+\cfrac1{a''+\ddots\cfrac1{a^{(n)}+x}}}\right|.
\]
\noindent Bezeichnet man den \(n\)-ten Näherungsbruch des Kettenbruchs für \(M\) mit \(\frac{A_n}{B_n}\), wobei
\[
|A_nB_{n-1}-A_{n-1}B_n|=1
\]
\noindent gilt, so erhält man
\begin{equation*}\tag*{(6)}
\begin{aligned}
P(n,x)&=\sum_{a',\ldots,a^{(n)}}\left|\frac{A_n}{B_n}-\frac{A_n+xA_{n-1}}{B_n+xB_{n-1}}\right|\\
&=\sum_{a',\ldots,a^{(n)}}\frac{x}{B_n(B_n+xB_{n-1})}.
\end{aligned}
\end{equation*}
\noindent Da nun
\[
B_{n+1}=a^{(n+1)}B_n+B_{n-1}
\]
\noindent gilt, ergibt sich
\[
\begin{aligned}
P(n+1,x)&=\sum_{a',\ldots,a^{(n+1)}}\frac{x}{(a^{(n+1)}B_n+B_{n-1})(a^{(n+1)}B_n+B_{n-1}+xB_n)}\\[1ex]
&=\sum_{a',\ldots,a^{(n)}}\sum_{a^{(n+1)}=1}^{\infty}\Biggl\{\frac{\dfrac1{a^{(n+1)}}}{B_n\left(B_n+\dfrac1{a^{(n+1)}}B_{n-1}\right)}\\[1ex]
&\hspace{9em}-\frac{\dfrac1{a^{(n+1)}+x}}{B_n\left(B_n+\dfrac1{a^{(n+1)}+x}B_{n-1}\right)}\Biggr\},
\end{aligned}
\]
\noindent also nach Auswertung der \(n\)-fachen Summe gemäß (6)
\begin{equation*}\tag*{(7)}P(n+1,x)=\sum_{\nu=1}^{\infty}\left\{P\left(n,\frac1\nu\right)-P\left(n,\frac1{\nu+x}\right)\right\},\end{equation*}
\noindent und dies ist nichts anderes als die von \textsc{Gauss} aufgestellte Gleichung [2].
\par\noindent\hspace*{\parindent}Nach der Tagebuchaufzeichnung Nr. 113 ist es \textsc{Gauss} im Oktober 1800 gelungen, »das Problem zu lösen«. Gemeint ist damit der von ihm in dem Brief an \textsc{Laplace} (oben S. 372) angegebene asymptotische Wert
\begin{equation*}\tag*{(8)}\lim_{n\to\infty}P(n,x)=\frac{\log(1+x)}{\log2}.\end{equation*}
\noindent Wie \textsc{Gauss} diesen Wert gefunden haben mag, hat sich nicht feststellen lassen. Unter der Voraussetzung, dass \(\displaystyle\lim_{n\to\infty}P(n,x)=f(x)\) existiert, ergibt sich aus (7)
\begin{equation*}\tag*{(9)}f(x)=\sum_{\nu=1}^{\infty}\left\{f\left(\frac1\nu\right)-f\left(\frac1{\nu+x}\right)\right\}\end{equation*}
\noindent und diese Funktionalgleichung wird offenbar durch den Wert
\begin{equation*}\tag*{(10)}f(x)=\text{const.}\log(1+x)\end{equation*}
\par\noindent\hfill70*
\par\endgroup

\clearpage\SourceLeaf{585}\ArithmeticHead{556}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent erfüllt. Da aus der Bedeutung von \(P(n,x)\) als Wahrscheinlichkeit unmittelbar \(P(n,1)=1\) folgt, gilt auch \(f(1)=1\), und somit ergibt sich aus (10) in Übereinstimmung mit (8)
\[
f(x)=\frac{\log(1+x)}{\log2}.
\]
\par\noindent\hfill\textsc{Stäckel.}
\par\endgroup

\NumberedItem{114}
\noindent\hspace*{\parindent}Nov. 30. Es war ein glücklicher Tag, an dem es uns vergönnt war, die Anzahl der Klassen binärer Formen mit drei Methoden zu bestimmen, und zwar:
\begin{enumerate}
\item durch ein unendliches Produkt,
\item durch eine unendliche Summe,
\item durch eine endliche Summe von Kotangenswerten oder von Logarithmen von Sinuswerten.
\end{enumerate}
\par\noindent\hfill Brun[ovici, 1800 Nov. 30.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Siehe Werke II, S. 285. Vgl. auch die folgende Nummer.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{115}
\noindent\hspace*{\parindent}Dec. 3. Wir haben eine vierte Methode für\linebreak negative Determinanten entdeckt, die einfachste von allen; sie beruht allein auf der Anzahl der Zahlen \(\rho,\rho'\) usw., wenn \(Ax+\rho,Ax+\rho'\) usw. die linearen Formen der Teiler von Zahlen der Form \(\Box+D\) sind.
\par\noindent\hfill Ebenda [Brunovici, 1800 Dec. 3.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Siehe Werke II, S. 286. Vgl. zu den Nummern 114 und 115 auch die oben S. 91 abgedruckten Aufzeichnungen und den Schluss des oben S. 235 abgedruckten Briefes von \textsc{Pfaff} vom 8. Dezember 1800, ferner Werke I, S. 476 die Bemerkung und ebenda S. 466 den Nachtrag zu dem art. 306. X der \textit{Disquisitiones arithmeticae}, Werke I, S. 375, sowie schließlich den Art. 27 des Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten« Werke X2, S. 66.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{116}
\noindent\hspace*{\parindent}Es wurde bewiesen, dass sich die Kreisteilung nicht auf Gleichungen niedrigeren Grades zurückführen lässt, als unsere Theorie nahelegt.
\par\noindent\hfill Brunov[ici, 1801] Apr. 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Dieselbe Aussage findet sich auch in den \textit{Disquisitiones arithmeticae} (1801), und zwar im art. 365. (Werke I, S. 462) für den Fall, dass die Anzahl \(n\) der Teile, in die der Kreis zu teilen ist, eine Primzahl ist, und im art. 366. (ebenda, S. 463) für die Fälle, in denen diese Anzahl eine Primzahlpotenz beziehungsweise eine beliebige zusammengesetzte Zahl ist. Wahrscheinlich sind diese Bemerkungen ebenso wie die entsprechenden, ihnen im
\par\endgroup

\clearpage\SourceLeaf{586}\ArithmeticHead{557}{R}{1800 OCT. 25—1801 APR. 6.}
\par\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent art. 336. (ebenda, S. 413) vorausgehenden erst während der Drucklegung eingefügt worden\footnote{Vgl. auch den oben S. 121 abgedruckten Brief von \textsc{Gauss} an \textsc{Gerling} vom 6. Januar 1819, in dem es (oben S. 125) heißt: »Alles hängt dabei von den Faktoren der Zahl \(\frac12(p-1)\) ab; ist diese Zahl eine Potenz von 2, z. B. \(p=3,\ 5,\ 17,\ 257,\ 65537\), so kommen bloß quadratische Gleichungen vor; hingegen sind z. B. für \(p=31\), wobei \(\frac12(p-1)=3\mathord{.}5\) gilt, eine kubische Gleichung und eine Gleichung vom 5. Grad unausweichlich«.}. Ein Beweis für \textsc{Gauss}' Behauptung ist aber weder in seinen Veröffentlichungen noch in seinem Nachlass enthalten; auch ist ein Beweis, der nur solche Hilfsmittel benutzt, wie \textsc{Gauss} sie im Jahr 1801 sonst angewandt hat, bisher nicht veröffentlicht worden. Es soll deshalb hier ein elementarer Beweis ohne \textsc{Galois}-Theorie gegeben werden; er stützt sich auf den folgenden \textls[120]{Satz}:
\par\noindent\hspace*{\parindent}Gegeben sei eine Gleichung \(J(x)=0\) vom \(n\)-ten Grad, deren Koeffizienten im Körper \(P\) liegen und die über \(P\) irreduzibel ist. Eine Wurzel \(\xi_1\) dieser Gleichung sei als rationale Funktion mit Koeffizienten aus \(P\) in den Größen \(\rho_1,\rho_2,\ldots,\rho_k\) dargestellt, wobei \(\rho_1\) einer Gleichung \(X_1(x)=0\) genügt, deren Koeffizienten in \(P\) liegen und die über \(P\) irreduzibel ist, \(\rho_2\) einer Gleichung \(X_2(x)=0\), deren Koeffizienten in dem durch Adjunktion von \(\rho_1\) erweiterten Körper \((P,\rho_1)\) liegen und die über diesem Körper irreduzibel ist, usw. und schließlich \(\rho_k\) einer Gleichung \(X_k(x)=0\), deren Koeffizienten im Körper \((P,\rho_1,\rho_2,\ldots,\rho_{k-1})\) liegen und die über diesem Körper irreduzibel ist. \textls[120]{Dann ist das Produkt der Grade aller Gleichungen \(X_1(x)=0,\ X_2(x)=0,\ldots,\ X_k(x)=0\) durch den Grad \(n\) von \(J(x)=0\) teilbar.}
\par\noindent\hspace*{\parindent}Adjungiert man nämlich zum Körper \(P\) der Reihe nach \(\rho_1,\rho_2,\ldots\), so sei \(\rho_\alpha\) die erste dieser Größen, durch deren Adjunktion \(J(x)=0\) reduzibel wird; die Wurzel \(\xi_1\) genügt dann über dem Körper \((P,\rho_1,\rho_2,\ldots,\rho_\alpha)\) einer irreduziblen Gleichung, deren Grad \(n'\) kleiner als \(n\) ist. Es sei \(h_\alpha\) der Grad der über \((P,\rho_1,\rho_2,\ldots,\rho_{\alpha-1})\) irreduziblen Gleichung \(X_\alpha(x)=0\), der \(\rho_\alpha\) genügt; dann gilt nach dem Satz von \textsc{Kronecker-Kneser}\GaussNewcommand{\thefootnote}{**)}\footnote{Dieser Satz lautet wie folgt: Sind \(J_1(x)=0\) und \(J_2(x)=0\) zwei über dem Körper \(P\) irreduzible Gleichungen der Grade \(n_1\) und \(n_2\) mit den Wurzeln \(\eta_1\) und \(\eta_2\) und sind die Grade der irreduziblen Gleichungen, denen \(\eta_1\) nach Adjunktion von \(\eta_2\) und \(\eta_2\) nach Adjunktion von \(\eta_1\) genügen, \(n'_1\) und \(n'_2\), so gilt \(\frac{n_1}{n'_1}=\frac{n_2}{n'_2}\). Siehe \textsc{A. Kneser}, Mathem. Annalen \textbf{30}, 1887, S. 195, \textsc{Crelles} Journal für Mathem. \textbf{106}, 1890, S. 51, \textsc{O. Hölder}, Mathem. Annalen \textbf{38}, 1891, S. 309, \textsc{G. Frobenius}, ebenda \textbf{70}, 1911, S. 457. Der Beweis, den \textsc{Kneser} im 106. Band des \textsc{Crelles}chen Journals für diesen Satz gibt, erfordert nur die einfachsten Hilfsmittel. Vgl. auch \textsc{A. Loewy}, Jahresbericht der deutschen Mathematikervereinigung 1917.} \(\frac n{n'}=\frac{h_\alpha}{h'_\alpha}\), wenn \(h'_\alpha\) der Grad derjenigen irreduziblen Gleichung ist, die nach Adjunktion von \(\xi_1\) zum Körper \((P,\rho_1,\rho_2,\ldots,\rho_{\alpha-1})\) von \(\rho_\alpha\) erfüllt wird. Bei weiterer Adjunktion der auf \(\rho_\alpha\) folgenden Größen bleibe die Gleichung \(n'\)-ten Grades für \(\xi_1\) bis zur Adjunktion von \(\rho_\beta\) irreduzibel. Über dem Körper \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_\beta)\) genüge \(\xi_1\) einer irreduziblen Gleichung vom Grad \(n''<n'\). Bezeichnet dann \(h_\beta\) den Grad der über dem Körper \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\beta-1})\) irreduziblen Gleichung \(X_\beta(x)=0\), der \(\rho_\beta\) genügt, und \(h'_\beta\) den Grad der irreduziblen Gleichung, die sich für \(\rho_\beta\) über dem Körper \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\beta-1},\xi_1)\) ergibt, so gilt \(\frac{n'}{n''}=\frac{h_\beta}{h'_\beta}\). Fährt man so fort, erhält man die weiteren Beziehungen
\[
\frac{n''}{n'''}=\frac{h_\gamma}{h'_\gamma},\quad\frac{n'''}{n^{(4)}}=\frac{h_\delta}{h'_\delta},\quad\cdots.
\]
\noindent Da sich \(\xi_1\) schließlich als rationale Funktion von \(\rho_1,\rho_2,\ldots,\rho_k\) darstellen lässt und somit einer Gleichung ersten Grades genügt, ergibt sich die Beziehung \(\frac{n^{(t-1)}}1=\frac{h_\tau}{h'_\tau}\), wobei \(t\leqq k\) gilt und \(h_\tau\) der Grad derjenigen irreduziblen Gleichung \(X_\tau(x)=0\) ist, deren Wurzel \(\rho_\tau\) bewirkt, dass sich \(\xi_1\) rational darstellen lässt, während \(h'_\tau\) den Grad der irreduziblen Gleichung bezeichnet, der \(\rho_\tau\) über dem Körper \((P,\rho_1,\ldots,\rho_\alpha,\ldots,\rho_{\tau-1},\xi_1)\) genügt. Die Multiplikation der gefundenen
\par\endgroup

\clearpage\SourceLeaf{587}\ArithmeticHead{558}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent Beziehungen liefert
\[
\frac{h_\alpha\mathord{.}h_\beta\ldots h_\tau}{n}=h'_\alpha\mathord{.}h'_\beta\ldots h'_\tau.
\]
\par\noindent\hspace*{\parindent}Da sich das Produkt \(h_\alpha\mathord{.}h_\beta\ldots h_\tau\) als durch \(n\) teilbar erweist, gilt dies umso mehr für das Produkt der Grade aller Hilfsgleichungen \(X_1=0,\ X_2=0,\ldots,\ X_k=0\), und damit ist unser Satz bewiesen.
\par\noindent\hspace*{\parindent}Um uns einfacher auszudrücken, wollen wir unter einer \textls[120]{Gleichungskette} \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) für \(\rho_1,\rho_2,\ldots,\rho_k\) ein Gleichungssystem verstehen, bei dem \(\rho_i\) \((i=1,2,\ldots,k)\) stets eine Wurzel von \(X_i=0\) ist und bei dem \(X_1=0\) Koeffizienten aus dem ursprünglichen Körper \(P\) hat, \(X_2=0\) aus dem durch \(\rho_1\) erweiterten usw. und schließlich \(X_k=0\) aus dem Körper \((P,\rho_1,\rho_2,\ldots,\rho_{k-1})\). Die Irreduzibilität der Gleichungen \(X_i=0\) über den Körpern, in denen ihre Koeffizienten liegen, wird hier \textls[120]{nicht} vorausgesetzt.
\par\noindent\hspace*{\parindent}Wir ziehen nun aus unserem Satz die folgenden Schlüsse:
\par\noindent\hspace*{\parindent}\textls[120]{Zusatz I.} Die irreduzible Gleichung \(J(x)=0\) mit Koeffizienten aus \(P\) habe den Grad \(n=p_1\mathord{.}p_2\ldots p_f\), wobei \(p_1,p_2,\ldots,p_f\) lauter (möglicherweise auch gleiche) Primzahlen sind. Eine Wurzel \(\xi_1\) der Gleichung sei auf irgendeine Weise als rationale Funktion von Größen \(\rho_1,\rho_2,\ldots,\rho_k\) mit Koeffizienten aus \(P\) mithilfe einer Gleichungskette \(Y_1=0,\ Y_2=0,\ldots,\ Y_k=0\) für \(\rho_1,\rho_2,\ldots,\rho_k\) dargestellt. Man ersetze jede Hilfsgleichung \(Y_i=0\), die über dem Körper \((P,\rho_1,\rho_2,\ldots,\rho_{i-1})\), in dem ihre Koeffizienten liegen, reduzibel ist, durch die irreduzible Gleichung \(X_i=0\), der \(\rho_i\) genügt, also durch eine Gleichung von niedrigerem Grad. Dann ist nach unserem Satz für das so gebildete Gleichungssystem, das wir mit \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) bezeichnen, erstens das Produkt der Grade aller Gleichungen \(X_i=0\) \((i=1,2,\ldots,k)\) durch \(p_1\mathord{.}p_2\ldots p_f\) teilbar, und zweitens enthält dieses System mindestens \(f\) Gleichungen der Grade \(p_1,p_2,\ldots,p_f\) oder wenigstens eine Gleichung, deren Grad eine zusammengesetzte Zahl ist. Diese zusammengesetzte Zahl ist wenigstens durch eine und, wenn \(k<f\) ist, sogar durch zwei der Primzahlen \(p_1,p_2,\ldots,p_f\) teilbar.
\par\noindent\hspace*{\parindent}All dies ergibt sich unmittelbar aus der Tatsache, dass das Produkt der Grade von \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) durch \(p_1\mathord{.}p_2\ldots p_f\), den Grad von \(J(x)=0\), teilbar ist und \(p_1,p_2,\ldots,p_f\) lauter Primzahlen sind.
\par\noindent\hspace*{\parindent}\textls[120]{Zusatz II.} Hat man eine Wurzel \(\xi_1\) der über dem Körper \(P\) irreduziblen Gleichung \(J(x)=0\) vom \(n\)-ten Grad mithilfe einer Gleichungskette \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) für die Größen \(\rho_1,\rho_2,\ldots,\rho_k\) als rationale Funktion dieser Größen mit Koeffizienten aus \(P\) dargestellt und ist das Produkt der Grade aller Gleichungen der Kette gleich \(n\), so sind die Gleichungen \(X_i=0\) \((i=1,2,\ldots,k)\) über den Körpern, in denen ihre Koeffizienten liegen, irreduzibel. Sind darüber hinaus die Grade aller Gleichungen der Kette Primzahlen \(p_1,p_2,\ldots,p_k\), so kann man \textls[120]{nicht unter die Grade der Gleichungen \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) gehen und nicht mit einer Kette von Gleichungen niedrigeren Grades arbeiten.}
\par\noindent\hspace*{\parindent}Wäre nämlich, wenn das Produkt der Grade der Gleichungen der Kette gleich \(n\) ist, eine der Gleichungen \(X_i=0\) reduzibel, so könnte man sie durch einen ihrer irreduziblen Faktoren ersetzen, wodurch das Produkt der Grade der Hilfsgleichungen \(<n\) wäre; das stünde aber im Widerspruch zu unserem Satz. Somit erweisen sich die Gleichungen \(X_i=0\) ausnahmslos als irreduzibel. Sind ferner die Grade der Gleichungen \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) Primzahlen \(p_1,p_2,\ldots,p_k\) und ist \(p_1\mathord{.}p_2\ldots p_k=n\), so besagt Zusatz I, dass man nicht unter die Grade \(p_1,p_2,\ldots,p_k\) der Gleichungskette \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) gehen kann.
\par\noindent\hspace*{\parindent}Ist die Anzahl \(n\) der Teile, in die der Kreis geteilt werden soll, eine \textls[120]{Primzahl} und wird \(n-1\) auf beliebige Weise in Faktoren zerlegt (\(n-1=\alpha\mathord{.}\beta\ldots\zeta\)), so führt \textsc{Gauss} im art. 352 der \textit{Disquisitiones arithmeticae} (Werke I, S. 431) die Lösung der Kreisteilungsgleichung \(X=0\), von der er im art. 341 (Werke I, S. 417) zeigt, dass sie irreduzibel ist, zurück auf eine Gleichungskette \(X_1=0,\ X_2=0,\ldots,\ X_k=0\) mit den Graden
\par\endgroup

\clearpage\SourceLeaf{588}\ArithmeticHead{559}{R}{1801 APR. 6.}
\par\begingroup\small
\noindent\(\alpha,\beta,\ldots,\zeta\). Diese Gleichungen sind nach Zusatz II über den Körpern, in denen ihre Koeffizienten liegen, irreduzibel. Wählt man die Faktoren \(\alpha,\beta,\ldots,\zeta\) sämtlich als Primzahlen, so erfüllt die Gleichungskette von \textsc{Gauss} sämtliche Bedingungen unseres Zusatzes II. Damit ist die Behauptung der \textsc{Gauss}'schen Tagebuchnotiz für einen Primzahlgrad, d. h. also die Behauptung des art. 365 der \textit{Disquisitiones arithmeticae} (Werke I, S. 462), bewiesen.
\par\noindent\hspace*{\parindent}Im allgemeinen Fall mit dem Grad \(N=a^\alpha\mathord{.}b^\beta\ldots\), wobei \(a,b,\ldots\) paarweise verschiedene Primzahlen bezeichnen, gilt Folgendes: Die Kreisteilungsgleichung \(X=0\) vom Grad \(\varphi(N)=a^{\alpha-1}(a-1)b^{\beta-1}(b-1)\ldots\) ist irreduzibel. Ihre Lösung wird auf die Hilfsgleichungen zurückgeführt, die bei der Teilung des Kreises in \(a,b,\ldots\) Teile auftreten, sowie auf \(\alpha-1\) Gleichungen \(a\)-ten Grades, \(\beta-1\) Gleichungen \(b\)-ten Grades usw. Man kann also die Lösung der Gleichung \(X=0\) auf eine Gleichungskette zurückführen, die nur Gleichungen mit Primzahlgrad enthält und für die das Produkt der Grade gleich dem Grad \(\varphi(N)\) von \(X=0\) ist. Nach unserem Zusatz II ist es \textls[120]{unmöglich, die Grade der Gleichungen dieser Kette herabzusetzen, und jede andere für die Lösung von \(X=0\) verwendbare Kette würde mindestens ebenso viele Gleichungen derselben Grade oder wenigstens eine Gleichung enthalten, deren Grad eine größere, zusammengesetzte Zahl ist.}
\par\noindent\hspace*{\parindent}\textsc{Gauss}' in den \textit{Disquisitiones arithmeticae}, art. 366 (Werke I, S. 463), enthaltene eigene Aussage für den allgemeinen Fall (wenn aber [die Zahl \(\varphi(N)\)] andere Primfaktoren als 2 enthält, etwa \(p,p'\) usw., so lassen sich Gleichungen \(p\)-ten, \(p'\)-ten Grades usw. auf keine Weise vermeiden) ist übrigens nicht so genau wie die obige und wie die von \textsc{Gauss} für den Fall einer Primzahlpotenz (a. a. O.: Denn dann [wenn der Kreis in \(a^\alpha\) Teile geteilt werden soll] muss man außer den Gleichungen, die für die Teilung in \(a\) Teile erforderlich sind, notwendigerweise noch \(\alpha-1\) weitere Gleichungen \(a\)-ten Grades lösen; auch diese lassen sich auf keine Weise vermeiden oder im Grad herabsetzen), denn dort ist nicht nur davon die Rede, dass die in \(\varphi(N)\) enthaltenen Primzahlen als Grade nicht vermieden beziehungsweise nicht unterschritten werden können, sondern auch von ihrer Vielfachheit. Zum Beispiel könnte man für die Teilung des Kreises in \(3^2\mathord{.}7\) Teile, da \(\varphi(N)=2^2\mathord{.}3^2\) ist, nach \textsc{Gauss} a. a. O. nur sagen, dass Gleichungen zweiten und dritten Grades unvermeidlich sind, während nach dem oben Bewiesenen zwei Gleichungen zweiten und zwei Gleichungen dritten Grades unvermeidlich sind. Vielleicht hängt dies damit zusammen, dass \textsc{Gauss} bei der Abfassung der \textit{Disquisitiones arithmeticae} noch nicht im Besitz des Beweises für die Irreduzibilität der \textls[120]{allgemeinen} Kreisteilungsgleichung war, den er nach Nr. 136 des \textit{Tagebuchs} erst am 12. Juni 1808 gefunden hat. Was \textsc{Gauss} für den allgemeinen Fall in den \textit{Disquisitiones arithmeticae} aussagt (siehe oben), lässt sich nämlich aus seinen Angaben für den Fall der Primzahlpotenz \textls[120]{unmittelbar} folgern. Denn wenn man die Kreisteilungsgleichung für den Fall \(N=a^\alpha\mathord{.}b^\beta\ldots\) gelöst hat, hat man sie auch für die in \(N\) enthaltenen einzelnen Primzahlpotenzen \(a^\alpha,b^\beta,\ldots\) mitgelöst. Folglich sind nach \textsc{Gauss}' Angaben zu den Primzahlpotenzgraden die Primfaktoren von \((a-1)a^{\alpha-1}\) beziehungsweise \((b-1)b^{\beta-1}\) usw., d. h. alle Primfaktoren von \(\varphi(N)=a^{\alpha-1}(a-1)b^{\beta-1}(b-1)\ldots\), als Grade unvermeidlich; in Bezug auf die Vielfachheit versagt dieses Verfahren. Dass \textsc{Gauss} für die Primzahlpotenz auch die Vielfachheit genau angibt, deutet darauf hin, dass er zur Zeit der Veröffentlichung der \textit{Disquisitiones arithmeticae} die Irreduzibilität der Kreisteilungsgleichung für einen Primzahlpotenzgrad schon gekannt haben dürfte. In der Tat lässt sich diese durch eine leichte Abwandlung des im art. 341 der \textit{Disquisitiones arithmeticae} (Werke I, S. 417) enthaltenen Beweises für den Primzahlgrad erschließen, während für den allgemeinen Fall eines beliebigen Grades andere Hilfsmittel erforderlich sind.
\par\noindent\hspace*{\parindent}In den artt. 365 und 366 der \textit{Disquisitiones arithmeticae} (Werke I, S. 462, 463) hat \textsc{Gauss} aus seiner allgemeinen Aussage über die Unvermeidlichkeit der durch seine Theorie gegebenen Hilfsgleichungen den Schluss gezogen, dass der Kreis mit Zirkel und Lineal nur dann in \(N\) gleiche Teile geteilt werden kann, wenn \(\varphi(N)=2^k\) ist, d. h. wenn \(N\) als ungerade Primteiler nur solche der Form \(2^m+1\) und diese
\par\endgroup

\clearpage\SourceLeaf{589}\ArithmeticHead{560}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent nur in der ersten Potenz enthält. Dieses besondere Ergebnis hat zuerst \textsc{L. Wantzel}\footnote{\textsc{L. Wantzel}, \textit{Recherches sur les moyens de reconnaître si un Problème de Géométrie peut se résoudre avec la règle et le compas}, Journal de Mathém. \textbf{2}, 1837, S. 366. Der bekannte elementare Beweis, wie ihn \textsc{J. Petersen}, \textit{Theorie der algebraischen Gleichungen}, Kopenhagen 1878, S. 156, und \textsc{F. Klein}, \textit{Vorträge über ausgewählte Fragen der Elementargeometrie}, Leipzig 1895, S. 4, angeben, ist eine auf derselben Grundlage beruhende Verschärfung des in seiner ursprünglichen Form unzureichenden Beweises von \textsc{Wantzel}.} zu beweisen versucht, indem er den folgenden Satz aufstellte: Soll sich eine Wurzel einer irreduziblen Gleichung durch Quadratwurzeln, d. h. durch eine Kette von Hilfsgleichungen zweiten Grades, finden lassen, so muss der Grad der Gleichung notwendig eine Potenz von 2 sein. Die \textsc{Wantzel}'sche Aussage folgt unmittelbar aus unserem oben bewiesenen Satz.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{117}
\noindent\hspace*{\parindent}In denselben Tagen haben wir gezeigt, wie sich das jüdische Pessachfest mit einer neuen Methode bestimmen lässt.
\par\noindent\hfill [1801] (Apr. 1.)
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{**)}
\noindent\hspace*{\parindent}Über den Aufbau des jüdischen Kalenders dürfte sich \textsc{Gauss} in \textsc{Christian Wolfs} \textit{Elementa matheseos universae}\footnote{Band IV., der die Geografie mit der Hydrografie, die Chronologie usw. umfasst, behandelt im Cap. VII. der \textit{Elementa chronologiae}, S. 182, den jüdischen und den islamischen Kalender. In dem von \textsc{Gauss} 1800 erworbenen Abdruck von \textsc{Wolf}s Werk findet sich ein handschriftlicher Eintrag \textit{Die Berechnung des Neumonds Tisri für jedes jüdische Jahr A}, der in Werke XI1 abgedruckt wird.} informiert haben. Seine \textit{Berechnung des jüdischen Osterfestes} wurde in \textsc{v. Zachs} Monatlicher Correspondenz der Erd- und Himmelskunde \textbf{5}, Mai 1802, S. 435, veröffentlicht (Werke VI, S. 80); den ersten Beweis für die \textsc{Gauss}sche Regel gab \textsc{Cisa Gresy}\GaussNewcommand{\thefootnote}{***)}\footnote{\textsc{Chevalier Cisa Gresy}, \textit{Démonstration des formules de M. Gauss pour déterminer le jour de Pâque des juifs}, Correspondance astronom. \textbf{1}, 1818, S. 556.} auf Veranlassung des Freiherrn \textsc{von Zach}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\footnote{Siehe ebenda, S. 568.}; \textsc{Ch. Z. Slonimsky}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger})}\footnote{\textsc{Ch. Z. Slonimsky}, \textit{Eine allgemeine Formel für die gesamte jüdische Kalenderberechnung}, \textsc{Crelles} Journal für Mathematik \textbf{28}, 1844, S. 179.} hat die \textsc{Gauss}sche Formel so erweitert, dass sie alle Fragen zum jüdischen Kalender eines Jahres beantwortet; einen gut nachvollziehbaren Beweis gab \textsc{M. Hamburger}\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger\dagger})}\footnote{\textsc{M. Hamburger}, \textit{Ableitung der Gaussschen Formel zur Bestimmung des jüdischen Osterfestes}, ebenda \textbf{116}, 1896, S. 90.}.
\par\noindent\hfill\textsc{Klein.\quad Loewy.}
\par\endgroup

\NumberedItem{118}
\noindent\hspace*{\parindent}Eine fünfte Methode zum Beweis des Fundamentalsatzes ergab sich mithilfe eines äußerst eleganten Lehrsatzes aus der Theorie der Kreisteilung, nämlich
\clearpage\SourceLeaf{590}\ArithmeticHead{561}{R}{1801 APR. 6—1801 SEPT. MITTE.}
\[
\begin{array}{r@{\;}cccc@{\;}l}
\displaystyle\sum\left.\begin{matrix}\sin\\\cos\end{matrix}\right\}\frac{nn}{a}P=
&\multicolumn{1}{c|}{\begin{gathered}+\surd a\\+\surd a\end{gathered}}
&\multicolumn{1}{c|}{\begin{gathered}0\\+\surd a\end{gathered}}
&\multicolumn{1}{c|}{\begin{gathered}0\\0\end{gathered}}
&\begin{gathered}+\surd a\\0\end{gathered}&\\[5pt]
\text{je nachdem, ob }a\equiv&0&1&2&3&(\mathrm{mod.}\ 4)
\end{array}
\]
\noindent wobei für \(n\) alle Zahlen von 0 bis \((a-1)\) einzusetzen sind.
\par\noindent\hfill Bruns[vigae, 1801] Mai. Mitte.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Vgl. hierzu die oben auf S. 23 abgedruckte Aufzeichnung \textit{Theorema novissimum pulcherrimum}. Siehe auch die Notiz Nr. 123 vom 30. August 1805.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{119}
\noindent\hspace*{\parindent}Neue, denkbar einfache und äußerst schnelle Methode zur Ermittlung der Bahnelemente von Himmelskörpern.
\par\noindent\hfill Brunsv[igae, 1801] Sept. M[itte]
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}\textsc{Gauss} hatte sich schon seit längerer Zeit mit dem Studium der theoretischen Astronomie und, wie aus der Scheda Ac (begonnen Nov. 1799), S. 23, hervorgeht, auch mit der \textsc{Olbers}schen Methode zur Bestimmung parabolischer Bahnen\footnote{\textsc{W. Olbers}, \textit{Abhandlung über die leichteste und bequemste Methode, die Bahn eines Cometen zu berechnen}, Weimar 1797, Sein Leben und seine Werke I, Berlin 1894, S. 3.} beschäftigt, als die Astronomen den am 1. Januar 1801 von \textsc{Piazzi} in Palermo entdeckten ersten Kleinplaneten \textls[120]{Ceres} im Hinblick auf sein bevorstehendes Wiedererscheinen gegen Ende des Sommers 1801 vergeblich am Himmel suchten. Die Schwierigkeit der Bahnbestimmung lag hauptsächlich darin, dass sich die Beobachtungen von \textsc{Piazzi} nur über den kurzen Zeitraum von 42 Tagen erstreckten; für einen solchen Fall reichten die bis dahin üblichen Methoden nicht aus. Die Aufgabe, durch eine genauere Bestimmung seiner Bahn das Wiederauffinden doch noch zu ermöglichen, übte auf \textsc{Gauss} eine starke Anziehungskraft aus, und von da an verwendete er einen großen Teil seiner Arbeitszeit auf Untersuchungen und Berechnungen zur Bahnbestimmung, aus denen schließlich als vollendetes Werk die \textit{Theoria motus} (erschienen 1809) hervorging.
\par\noindent\hspace*{\parindent}Auf welche konkrete Methode sich der obige Eintrag bezieht, ob auf die in der Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde, Juni 1802, abgedruckte\GaussNewcommand{\thefootnote}{**)}\footnote{\textit{Vorschriften, um aus der geocentrischen Länge und Breite eines Himmelskörpers, dem Orte seines Knotens, der Neigung der Bahn, der Länge der Sonne und ihrem Abstände von der Erde abzuleiten: Des Himmelskörpers heliocentrische Länge in der Bahn, wahren Abstand von der Sonne und wahren Abstand von der Erde}, Werke VI, S. 87.} oder auf eine Vorläuferin dieser Methode, lässt sich nicht entscheiden, da die ältesten im Nachlass, insbesondere in den Schedae Ag und Ah, vorhandenen Aufzeichnungen und Berechnungen zu diesem Thema erst aus dem November 1801 stammen. Das Gleiche gilt für den Tagebucheintrag Nr. 121.
\par\noindent\hspace*{\parindent}In der Vorrede zur \textit{Theoria motus} (Werke VII, 1906, S. 7) sagt \textsc{Gauss}:
\par\noindent\hspace*{\parindent}»Es erscheint recht erstaunlich, dass die allgemeine Aufgabe,
\begin{quote}
die Bahn eines Himmelskörpers ohne jede hypothetische Annahme aus Beobachtungen zu bestimmen, die sich nicht über einen langen Zeitraum erstrecken und auch keine für die Anwendung spezieller Methoden hinreichende Auswahl zulassen,
\end{quote}
\par\endgroup
\par\medskip\noindent\small X1.\hfill 71\normalsize

\clearpage\SourceLeaf{591}\ArithmeticHead{562}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent bis zum Beginn dieses Jahrhunderts fast völlig vernachlässigt oder zumindest von niemandem ernsthaft und angemessen behandelt wurde, obwohl sie wegen ihrer Schwierigkeit und Eleganz für Theoretiker gewiss reizvoll hätte sein können, auch wenn unter den Praktikern noch keine Gewissheit über ihren außerordentlichen Nutzen bestand. Es hatte sich nämlich allgemein die Ansicht durchgesetzt, eine solche vollständige Bestimmung aus Beobachtungen, die auf einen kürzeren Zeitraum beschränkt sind, sei \textls[120]{unmöglich}. Diese Ansicht war freilich schlecht begründet, da inzwischen mit aller Sicherheit erwiesen ist, dass sich die Bahn eines Himmelskörpers aus guten Beobachtungen, die nur wenige Tage umfassen, ohne jede hypothetische Annahme bereits in hinreichender Näherung bestimmen lässt.
\GaussNewcommand{\thefootnote}{[*)]}
\par\noindent\hspace*{\parindent}Im September des Jahres 1801 war ich auf einige Ideen gekommen, die zur Lösung der großen Aufgabe, von der ich gesprochen habe, beizutragen schienen; damals war ich mit einer ganz anderen Arbeit beschäftigt\footnotemark.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . Etwa zur selben Zeit war die Nachricht von einem neuen Planeten, der am Ian. 1. jenes Jahres an der Sternwarte von Palermo entdeckt worden war, in aller Munde, und bald wurden die Beobachtungen selbst, die der hervorragende Astronom \textsc{Piazzi} von jenem Tag an bis zum 11. Febr. angestellt hatte, öffentlich bekannt.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ . Hätte ich je bei günstigerer Gelegenheit prüfen können, ob meine kleinen Ideen in der Praxis etwas taugen, als bei ihrer damaligen Anwendung zur Bestimmung der Bahn des Planeten Ceres, der in jenen 41 Tagen geozentrisch einen Bogen von nur drei Grad beschrieben hatte und nach Ablauf eines Jahres in einer sehr weit davon entfernten Himmelsregion gesucht werden musste? Diese erste Anwendung der Methode erfolgte im Oct. 1801, und die erste klare Nacht, in der der Planet anhand der daraus abgeleiteten Zahlen gesucht wurde (Dec. 7, 1801 vom berühmten \textsc{de Zach}), gab den Ausreißer der Beobachtung zurück«.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Vgl. die folgende Nr. 120.]}
\par\noindent\hspace*{\parindent}Siehe auch die \textit{Anzeige} der \textit{Theoria motus}, Werke VI, S. 56, und den Brief an \textsc{Olbers} vom 25. Mai 1802, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 48.
\par\noindent\hspace*{\parindent}Vgl. die Nummern 122, 125, 126, 127, 129.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\providecommand{\DiaryMoonRight}{\tikz[baseline=0pt,x=1ex,y=1ex]{\draw[line width=.4pt](0,1.3)..controls(1.16,1.3)and(1.16,0)..(0,0)..controls(.8,.08)and(.8,1.22)..(0,1.3);}}
\providecommand{\DiaryCeres}{\tikz[baseline=0pt,x=1ex,y=1ex]{\draw[line width=.45pt](.05,.65)..controls(.45,.2)and(.95,.65)..(.75,1.1)..controls(.58,1.53)and(.16,1.5)..(.02,1.22);\draw[line width=.45pt](.05,.65)--(.05,0);\draw[line width=.45pt](-.22,.3)--(.38,.3);}}
\NumberedItem{120}
\noindent\hspace*{\parindent}Wir haben die Theorie der Mondbewegung in Angriff genommen.
\par\noindent\hfill [1801] Aug.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Die um diese Zeit entstandene \textit{Theorie der Bewegung des Mondes} ist im Nachlass erhalten und in Werke VII, 1906, S. 611—639, abgedruckt. In einem Brief an \textsc{Schumacher} vom 23. Januar 1842 (\textit{Briefwechsel zwischen Gauss und Schumacher} IV, Altona 1862, S. 51) schreibt \textsc{Gauss}:
\par\endgroup
\par\noindent\hspace*{\parindent}Gerade im Sommer 1801 hatte ich mir vorgenommen, eine ähnliche Arbeit über den \DiaryMoonRight\ [Mond] auszuführen, aber kaum hatte ich mit den theoretischen Vorarbeiten begonnen (denn auf diese wird in der Vorrede meiner \textit{Th[eoria] M[otus] C[orporum] C[oelestium]} angespielt), als mich das Bekanntwerden von \textsc{Piazzis} \DiaryCeres\ [Ceres]-Beob[achtungen] in eine ganz andere Richtung zog.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Die in diesem Brief erwähnte Stelle aus der Vorrede zur \textit{Theoria Motus} ist oben bei Nr. 119 abgedruckt. Offenbar wurden die Tagebucheinträge Nr. 119 und Nr. 120 zur gleichen Zeit niedergeschrieben.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\clearpage\SourceLeaf{592}\ArithmeticHead{563}{R}{1801 SEPT. 7. MITTE—1805 AUG. 30.}
\NumberedItem{121}
\noindent\hspace*{\parindent}Wir haben sehr viele neue Formeln gefunden, die in der theoretischen Astronomie äußerst nützlich sind.
\par\noindent\hfill 1801 im Monat Octobr.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Siehe die beiden vorhergehenden Eintragungen sowie die folgende.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{122}
\noindent\hspace*{\parindent}In den folgenden Jahren 1802, 1803, 1804 nahmen die astronomischen Arbeiten den größten Teil der freien Zeit in Anspruch, vor allem die Berechnungen, die zur Theorie der neuen Planeten angestellt wurden. So kam es, dass dieses Verzeichnis in diesen Jahren vernachlässigt wurde. Daher sind die Tage, an denen es uns vergönnt war, etwas zum Fortschritt der Mathematik beizutragen, dem Gedächtnis entfallen.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Im November 1801 hatte \textsc{Gauss} mehrere Bahnen der Ceres berechnet, die \textsc{Piazzis} Beobachtungen (Vgl. die Bemerkung zu Nr. 120) hinreichend gut wiedergaben und die zusammen mit einer Ephemeride zum Auffinden unter der Überschrift \textit{Fortgesetzte Nachrichten über den längst vermutheten neuen Haupt-Planeten unseres Sonnen-Systems} in der Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde, Dezember 1801 (Werke VI, S. 199), veröffentlicht wurden. Die Rechnungen und die Rechenvorschriften finden sich vollständig oder doch zum größten Teil in den bei Nr. 119 genannten Schedae Ag und Ah. Daraufhin wurde Ceres auch am 7. Dezember von \textsc{von Zach} aufgefunden und ihre Identität durch eine weitere Beobachtung von \textsc{Olbers} am 1. Januar 1802 bestätigt.
\par\noindent\hspace*{\parindent}\textsc{Gauss} benutzte die neuen Beobachtungen sogleich zu einer genaueren Bahnbestimmung und vertiefte sich auf lange Zeit, auch noch über das Jahr 1804 hinaus, so in die Bahnberechnungen der Ceres und der später entdeckten Pallas, dass er seine übrigen Untersuchungen fast ganz liegen ließ. Die Schedae Ai, Ak, Al sind voll von solchen Berechnungen. Im Jahr 1802 beschäftigte er sich außerdem mit der Berechnung der Störungen der Ceres, die in Werke VII, 1906, S. 377 ff. abgedruckt sind.
\par\noindent\hspace*{\parindent}An der eigentlichen Verbesserung seiner Methode zur Bahnbestimmung scheint \textsc{Gauss} auch in dieser Zeit weniger gearbeitet zu haben, denn aus den Eintragungen Nr. 125 bis Nr. 127 ist zu schließen, dass die Form, in der uns diese Methode in der \textit{Theoria motus} entgegentritt, erst im Jahr 1806 entstanden ist.
\par\noindent\hspace*{\parindent}Man vergleiche \textsc{Gauss}' Briefwechsel mit \textsc{Olbers} und Werke VI.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{123}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent\hspace*{\parindent}Den Beweis des oben unter 1801 Mai.\footnotemark\ erwähnten überaus schönen Lehrsatzes haben wir endlich vollendet, nachdem wir 4 Jahre und länger mit aller Kraft danach gesucht hatten. Comment[ationes] rec[entiores], I.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Nr. 118, oben S. 560.]}
\par\noindent\hfill 1805 Aug. 30.
\par\endgroup
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Es handelt sich um die Untersuchungen der im I. Band der Commentationes societatis regiae \mbox{scien-}
\par\endgroup
\par\medskip\noindent\hfill 71\textsuperscript{*}
\clearpage\SourceLeaf{593}\ArithmeticHead{564}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent tiarum Gottingensis recentiores veröffentlichten Abhandlung \textit{Summatio quarumdam serierum singularium} (vorgelegt am 24. August 1808), Werke II, S. 9, siehe auch die Anzeige ebenda S. 155. Eine lebhafte Schilderung seiner fortgesetzten, lange vergeblich gebliebenen Bemühungen um den Beweis und seines schließlich erzielten Erfolgs gibt \textsc{Gauss} in dem oben S. 24 abgedruckten Brief an \textsc{Olbers} vom 3. September 1805. Vgl. den Artikel 18 des Aufsatzes von \textsc{Bachmann}, Werke X2, S. 45.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{124}
\noindent\hspace*{\parindent}Wir haben die Theorie der Interpolation weiter ausgearbeitet.
\par\noindent\hfill 1805 Novbr.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Das im Oktober 1805 begonnene Handbuch mit dem Titel \textit{Mathematische Brouillons} (18, Bd) wird mit einer Aufzeichnung über Interpolation eröffnet, die (vgl. die Bemerkung von \textsc{Schering}, Werke III, S. 328) als ein erster Entwurf der in Werke III, S. 265 aus dem Nachlass abgedruckten Abhandlung \textit{Theoria interpolationis methodo nova tractata} anzusehen ist. Daraus folgt im Einklang mit unserer Tagebuchnotiz, dass diese Abhandlung nicht vor November 1805 verfasst sein kann. Andererseits ist sie aber jedenfalls vor dem 25. August 1806 geschrieben worden, weil in dem im art. 41. (Werke III, S. 325) gegebenen Beispiel die Exzentrizität der Juno entsprechend den V. Elementen dieses kleinen Planeten gleich \(0{,}254236\) gesetzt wird; vgl. die Bemerkung zu eben diesem Wert oben S. 443.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{125}
\noindent\hspace*{\parindent}Wir haben eine neue, höchst vollkommene Methode entdeckt, um die Bahnelemente eines Körpers, der sich um die Sonne bewegt, aus zwei seiner heliozentrischen Positionen zu bestimmen.
\par\noindent\hfill 1806 Ianuar.
\par\medskip\begingroup\small
\GaussNewcommand{\thefootnote}{*)}
\noindent\hspace*{\parindent}\textsc{Gauss} berichtet darüber in dem Brief an \textsc{Olbers} vom 3. Februar 1806 (\textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 287); man vergleiche die Bemerkungen zu den Nummern 120 und 122 und die artt. 88.—97. der \textit{Theoria motus} (Werke VII, 1906, S. 112) sowie den Bericht\footnote{\textit{Über die Aufgabe: »Aus zwey ihrer Grösse und Lage nach gegebenen Radii Vectores und der verflossenen Zeit die elliptischen Elemente der Planetenbahn zu bestimmen«}. Nach § 88—97 der \textit{Theoria motus corporum coelestium etc. etc.} des Hrn. Prof. \textsc{Gauss}. [Der ungenannte Verfasser ist vermutlich \textsc{v. Zach}.]} über diese Artikel in der Monatlichen Correspondenz \textbf{20}, 1809, S. 322. — Im Nachlass finden sich die entsprechenden Untersuchungen im Handbuch 18, Bd, S. 52 und an anderen Stellen. Bei seinen früheren Bahnbestimmungen hat sich \textsc{Gauss} einer weniger vollkommenen Methode bedient.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{126}
\noindent\hspace*{\parindent}Wir haben die Methode zur Bestimmung der Bahn eines Planeten aus drei seiner geozentrischen Positionen auf den höchsten Grad der Vollkommenheit gebracht.
\par\noindent\hfill 1806 Mai.
\clearpage\SourceLeaf{594}\ArithmeticHead{565}{R}{1805 AUG. 30—1807 FEBR. 17.}
\par\begingroup\small
\noindent\hspace*{\parindent}Man vergleiche \textit{Theoria motus}, zweites Buch, artt. 115—163. (Werke VII, 1906, S. 155). Im Nachlass stehen die entsprechenden Untersuchungen im Handbuch 18, Bd, S. 94.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{127}
\noindent\hspace*{\parindent}Neue Methode zur Rückführung der Ellipse und der Hyperbel auf die Parabel.
\par\noindent\hfill 1806 April.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Man vergleiche \textit{Theoria motus}, artt. 33 ff., Werke VII, 1906, S. 45, sowie im Nachlass das Handbuch 18, Bd, S. 70.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{128}
\noindent\hspace*{\parindent}Ungefähr zur selben Zeit haben wir die Zerlegung der Funktion \(\frac{x^p-1}{x-1}\) in vier Faktoren abgeschlossen.
\par\noindent\hfill [1806 April.—Mai.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Im art. 22. der am 5. April 1825 der Gesellschaft der Wissenschaften vorgelegten \textit{Theoria Residuorum biquadraticorum Commentatio prima}, Werke II, S. 89, sagt \textsc{Gauss} in Bezug auf die hier erwähnte Zerlegung, dass sie im engsten Zusammenhang mit den in den artt. 15.—20. jener Abhandlung enthaltenen Untersuchungen stehe und dass sie sich mit Hilfe dieser Untersuchungen ohne Schwierigkeit vollständig durchführen lasse. Doch — fährt er fort — behalten wir uns diese Behandlung für eine andere Gelegenheit vor. Im Nachlass hat sich keine Aufzeichnung zu diesem Gegenstand gefunden.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup

\NumberedItem{129}
\noindent\hspace*{\parindent}Neue Methode zur Bestimmung der Bahn eines Planeten aus vier seiner geozentrischen Positionen, von denen die beiden äußersten unvollständig sind.
\par\noindent\hfill 1807 Ian. 21.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Man vergleiche den Brief von \textsc{Gauss} an \textsc{Olbers} vom 27. Januar 1807, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II1, Berlin 1900, S. 320, sowie \textit{Theoria motus}, zweites Buch, artt. 164.—171., Werke VII, 1906, S. 222, ferner im Nachlass das Handbuch 18, Bd, S. 133.
\par\noindent\hfill\textsc{Brendel.}
\par\endgroup

\NumberedItem{130}
\noindent\hspace*{\parindent}Die Theorie der kubischen und biquadratischen Reste begonnen
\par\noindent\hfill 1807 Febr. 15,

\NumberedItem{131}
\noindent weiter ausgearbeitet und vervollständigt am Febr. 17. Sie bedarf noch eines Beweises:
\par\noindent\hfill [1807 Febr. 17.]
\clearpage\SourceLeaf{595}\ArithmeticHead{566}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\NumberedItem{132}
\noindent\hspace*{\parindent}Der Beweis für diese Theorie wurde mit einer äußerst eleganten Methode gefunden, sodass die Theorie in jeder Hinsicht vollendet ist und nichts mehr zu wünschen übrig bleibt.
\par\noindent\hspace*{\parindent}Dadurch werden zugleich die quadratischen Reste und Nichtreste besonders gut erläutert.
\par\noindent\hfill 1807 Febr. 22.

\NumberedItem{133}
\noindent\hspace*{\parindent}Lehrsätze, die der vorangehenden Theorie Ergänzungen von größtem Wert hinzufügen, wurden mit einem eleganten Beweis versehen (nämlich für welche Primitivwurzeln \(b\) selbst positiv und für welche negativ anzusetzen ist,
\[
aa+27bb=4p;\quad aa+4bb=p).
\]
\par\noindent\hfill [1807] Febr. 24.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}In den Nummern 130—133 sind die Ergebnisse der \textit{Theoria Residuorum biquadraticorum, Commentatio prima} (vorgelegt am 5. April 1825), Werke II, S. 65, gemeint. In dieser Abhandlung (a. a. O. S. 67) und in ihrer Anzeige (ebenda S. 165), ebenso in dem Brief an \textsc{Dirichlet} vom 30. Mai 1828 (ebenda, zweiter Abdruck, S. 516) datiert \textsc{Gauss} den Beginn seiner Beschäftigung mit den biquadratischen Resten auf 1805; in dem Brief an \textsc{Sophie Germain} vom 30. April 1807 (siehe oben S. 70, insbesondere S. 72) wird »der letzte Winter« — also die Zeit der hier vorliegenden Tagebuchaufzeichnungen erwähnt. Vgl. auch die Bemerkung zu Nr. 128 sowie die in Werke VIII, S. 3—11 und 15—19 abgedruckten Nachlassstücke und die zugehörigen Bemerkungen, ferner die oben S. 37 abgedruckte Aufzeichnung und die Stellen in den Briefen an \textsc{Sophie Germain} (oben S. 72, I, II) und an \textsc{Olbers} (oben S. 75).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{134}
\noindent\hspace*{\parindent}Einen völlig neue[n], auf ganz elementaren Prinzipien beruhenden Beweis des Fundamentalsatzes haben wir entdeckt.
\par\noindent\hfill [1807] Mai 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}In einem am 8. Mai 1807 begonnenen und am 12. desselben Monats abgeschlossenen Brief an \textsc{Olbers} (siehe \textit{Wilhelm Olbers, Sein Leben und seine Werke} II, 1, 1900, S. 357, besonders S. 359, 360) schreibt \textsc{Gauss}:
\par\endgroup
\noindent\hspace*{\parindent}Anbei alle Briefe, die ich von Mlle. \textsc{Sophie Germain} erhalten habe. Persönliches weiß ich eigentlich nicht weiter, als was sich daraus entnehmen lässt. Bloß von einem franz[ösischen] Offizier, der im Nov[ember] 1806 hier durchkam, erfuhr ich, dass \textsc{Sophie Germain}, hinter der ich damals aber meinen \textsc{Leblanc} noch nicht ahnte, ein in Paris sehr geehrter und bewunderter Name sei. Als ich ihr neulich antwortete und einige Arithmetica \mbox{mit-}
\clearpage\SourceLeaf{596}\ArithmeticHead{567}{R}{1807 FEBR. 22—1808 JUNI 12.}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent teilte\footnotemark\ wurde ich dadurch veranlasst, wieder eine Untersuchung vorzunehmen, und gleich zwei Tage danach gelang mir eine äußerst angenehme neue Entdeckung. Es ist ein neuer, sehr eleganter und kurzer Beweis des Fundamentalsatzes art. 1[31. der \textit{Disquisitiones arithmeticae}], dessen erster, sehr mühsamer (obwohl im Grunde auch einfacher, aber lange Einzelheiten erfordernder) Beweis mich über ein Jahr gekostet hatte.\enspace .\enspace .\enspace .
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Siehe den Brief vom 30. April 1807, oben S. 70.]}
\par\endgroup
\par\begingroup\small\GaussNewcommand{\thefootnote}{**)}
\noindent\hspace*{\parindent}Nach der durch das \textit{Tagebuch}\footnote{Vgl. die Nr. 118 vom Mai 1801, oben S. 560.} gegebenen Zählung handelt es sich bei der vorliegenden Aufzeichnung und in der Briefstelle an \textsc{Olbers} um den \textls[120]{sechsten} Beweis des Reziprozitätsgesetzes der quadratischen Reste. Die zugehörige Abhandlung trägt den Titel \textit{Theorematis arithmetici demonstratio nova} (Werke II, S. 1, vgl. auch die \textit{Anzeige} ebenda S. 151); sie wurde der Königl. Gesellschaft der Wissenschaften am 15. Januar 1808 vorgelegt, also früher als die in den Tagebuchaufzeichnungen Nr. 118 und Nr. 123 angezeigte \textit{Summatio quarumdam serierum singularium} (Werke II, S. 9, vorgelegt am 24. August 1808). Daraus erklärt es sich, dass \textsc{Gauss} die \textit{demonstratio nova} in der \textit{Anzeige}, Werke II, S. 153, abweichend von der Zählung des \textit{Tagebuchs}, als \textls[120]{fünften} Beweis bezeichnet. Vgl. auch den Artikel \textbf{20} des \textsc{Bachmann}schen Aufsatzes »Über \textsc{Gauss}' zahlentheoretische Arbeiten« Werke X2, S. 50.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{135}
\noindent\hspace*{\parindent}Die Theorie der Teilung in \textls[120]{drei} Perioden (art. 358) auf weit einfachere Prinzipien zurückgeführt.
\par\noindent\hfill 1808 Mai 10.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Hier sind wohl die Prinzipien gemeint, die in dem Aufsatz \textit{Disquisitionum circa aequationes puras ulterior evolutio}, Werke II, S. 243, dargelegt sind. Die Artikelnummer bezieht sich auf die \textit{Disquisitiones arithmeticae}, Werke I, S. 445.
\par\noindent\hfill\textsc{Klein.\quad Bachmann.}
\par\endgroup

\NumberedItem{136}
\noindent\hspace*{\parindent}Dass die Gleichung
\[
X-1=0,
\]
\noindent die alle primitiven Wurzeln der Gleichung
\[
x^n-1=0,
\]
\noindent enthält, nicht in Faktoren mit rationalen Koeffizienten zerlegt werden kann, bewie[sen] für zusammengesetzte Werte von \(n\).
\par\noindent\hfill 1808 Juni 12.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Vgl. die Notiz Nr. 40 vom 9. Oktober 1796, in der die Irreduzibilität der Kreisteilungsgleichung für den Fall, dass \(n\) eine Primzahl ist, angezeigt wird. Dass \textsc{Gauss} die Irreduzibilität für den Fall, dass \(n\)
\par\endgroup
\clearpage\SourceLeaf{597}\ArithmeticHead{568}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\par\begingroup\small
\noindent eine Primzahlpotenz ist, schon bei der Abfassung der \textit{Disquisitiones arithmeticae} gekannt haben dürfte, ist in der Bemerkung zu der Nr. 116, oben S. 559, auseinandergesetzt worden. Von dem Beweis der Irreduzibilität im allgemeinen Fall enthält der Nachlass nur das oben S. 116 abgedruckte Bruchstück, aus dem man aber nicht auf das Beweisverfahren schließen kann, das \textsc{Gauss} im Auge hatte. Auch eine Reihe von Einzelheiten in diesem Bruchstück bleibt unklar, so vor allem die letzten Zeilen von S. 117; vgl. auch die Bemerkung zu der Nr. 38. Im Text der obigen Tagebuchnotiz Nr. 136 dürfte, wie \textsc{Dedekind} beim ersten Abdruck bemerkt hat, die Form \(X-1=0\) der Gleichung ein Schreibfehler für \(X=0\) sein; diese Vermutung wird durch das S. 116 abgedruckte Bruchstück bestätigt. Über die verschiedenen Arten von Irreduzibilitätsbeweisen für die Kreisteilungsgleichung sehe man M. \textsc{Ruthinger}, \textit{Die Irreducibilitätsbeweise der Kreisteilungsgleichung}, Straßburger Dissertation 1907.
\par\noindent\hfill\textsc{Loewy.}
\par\endgroup

\NumberedItem{137}
\noindent\hspace*{\parindent}Die Theorie der kubischen Formen, die Lösung der Gl[eichung]
\[
x^3+ny^3+nnz^3-3nxyz=1
\]
\noindent habe ich in Angriff genommen.
\par\noindent\hfill [1808] Dez. 23.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Vgl. die Ausführungen von R. \textsc{Fricke}, Werke VIII, S. 24—26 und eine Bemerkung von \textsc{Schering}, Werke II, S. 398. Die dort zitierte, Werke II, S. 243 abgedruckte Abhandlung \textit{Disquisitionum circa aequationes puras ulterior evolutio} stammt (siehe die Bemerkung von \textsc{Dedekind} a. a. O. S. 265 und die Tagebuchnotiz Nr. 135) tatsächlich aus dem Jahr 1808.
\par\noindent\hspace*{\parindent}Vgl. den Artikel \textbf{25} des \textsc{Bachmann}schen Aufsatzes Werke X2, S. 60.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{138}
\noindent\hspace*{\parindent}Der Satz über den kubischen Rest 3 durch eine spezielle elegante Methode bewiesen, durch Betracht[ung] der Werte \(\frac{x+1}{x}\), wobei je drei stets \(a\), \(a\varepsilon\), \(a\varepsilon\varepsilon\) haben, mit Ausnahme von zweien, die \(\varepsilon\), \(\varepsilon\varepsilon\) ergeben; diese aber sind
\[
\frac{1}{\varepsilon-1}=\frac{\varepsilon\varepsilon-1}{3},\quad
\frac{1}{\varepsilon\varepsilon-1}=\frac{\varepsilon-1}{3}
\]
\noindent und folglich das Produkt \(\equiv\frac{1}{3}\).
\par\noindent\hfill 1809 Jan. 6.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Hier ist \(\varepsilon\) nicht als dritte Wurzel aus 1, sondern als rationale Wurzel der Kongruenz
\[
\varepsilon^2+\varepsilon+1\equiv0\ \text{(mod.\ }p\text{)}
\]
\noindent aufzufassen, wo \(p\) eine natürliche Primzahl von der Form \(3n+1\) bedeutet.
\par\noindent\hfill\textsc{Dedekind.}
\par\endgroup

\clearpage\SourceLeaf{598}\ArithmeticHead{569}{R}{1808 IUN. 12—1812 FEBR. 29.}
\NumberedItem{139}
\noindent\hspace*{\parindent}Die zu den arithmetisch-geometrischen Mitteln gehörenden Reihen wurden ausführlicher entwickelt.
\par\noindent\hfill 1809 Iun. 20.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Man kann annehmen, dass der Brief \textsc{Schumachers} an \textsc{Gauss} vom 2. April 1808 (abgedruckt oben S. 242, [4.]), insbesondere die darin erwähnte Aufgabe von \textsc{Pedrayes} (vgl. \textsc{Gauss}' Antwortschreiben vom 17. September 1808, abgedruckt oben S. 243, [5.]), den äußeren Anlass dafür gegeben hat, dass \textsc{Gauss} die seit 1800 in den Hintergrund getretenen Untersuchungen über elliptische Funktionen wieder aufnahm. An die hier zu besprechende Tagebuchaufzeichnung erinnert der Anfang der nachgelassenen Abhandlung, die im III. Band der Werke auf S. 446 abgedruckt und auf S. 221—233 des im Oktober 1805 begonnenen Handbuchs 18, Bd aufgezeichnet ist. Diese Abhandlung beginnt nämlich mit den Worten: »Die Theoreme über diejenigen Reihen und unendlichen Produkte, die zur Theorie der arithmetisch-geometrischen Mittel gehören, ordnen wir so.« Da sie unmittelbar auf eine astronomische Rechnung folgt, der die Bemerkung »beendet d. 28. April 1809« beigefügt ist (vgl. \textsc{Scherings} Bemerkung, Werke III, S. 494), ist ihr Zusammenhang mit unserer Tagebuchnotiz gesichert. Dasselbe gilt für die oben S 213 abgedruckte Aufzeichnung, die den Seiten 37—40 der Scheda An entnommen ist; auf S. 35 der Scheda findet sich nämlich am Schluss einer astronomischen Rechnung die Angabe »beendet d. 2. May 1809«.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{140}
\noindent\hspace*{\parindent}Wir haben die Fünfteilung für die arithmetisch-geometrischen Mittel abgeschlossen.
\par\noindent\hfill 1809 Iun. 29.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Die Fünfteilung der Perioden wird in der bei Nr. 139 genannten Abhandlung des Handbuchs 18 Bd entwickelt (siehe Werke III, S. 456 ff.).
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{141}
\noindent\hspace*{\parindent}Das vorangehende Verzeichnis, das durch widrige Schicksalsfügungen erneut unterbrochen worden ist, nehmen wir zu Beginn des Jahres 1812 wieder auf. Im Nov. 1811 war es gelungen, den rein analytischen Beweis des fundamentalen Lehrsatzes der Gleichungslehre zu vervollständigen; da aber nichts auf Papier festgehalten worden war, war ein wesentlicher Teil völlig aus dem Gedächtnis verschwunden. Diesen Teil haben wir nach ziemlich langer vergeblicher Suche schließlich zum Glück wiedergefunden.
\par\noindent\hfill 1812 Febr. 29.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Es handelt sich um die \textit{Demonstratio nova altera} des Fundamentalsatzes der Algebra, vorgelegt am 7. Dezember 1815, Commentationes soc. reg. sc. Gottingensis rec. \textbf{3}, 1816, Werke III, S. 31; vgl. die Anzeige ebenda, S. 105. In einem Brief an \textsc{Olbers} vom 19. Februar 1826, \textit{Wilhelm Olbers, Sein Leben und seine Werke} II2, Berlin 1909, S. 439, schreibt \textsc{Gauss}:
\par\endgroup
\par\medskip\noindent\textbf{X1.}\hfill72
\clearpage\SourceLeaf{599}\ArithmeticHead{570}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\noindent\hspace*{\parindent}Ich habe in meinem wissenschaftlichen Leben öfter den Fall gehabt, dass ich, durch äußere Umstände veranlasst, Arbeiten beiseitelegte, die nicht gelangen, später aber doch gelangen, z. B. meinen Beweis für das Haupttheorem der Lehre von den Gleichungen, der im 3. Band unserer Comment[ationes] steht; aber ich habe mich danach 10-mal so sehr anstrengen müssen, nur um überhaupt erst wieder an den Punkt zu kommen, an dem ich schon früher mehr als einmal gewesen war.
\par\begingroup\small
\noindent\hspace*{\parindent}Vgl. auch die Bemerkung von M. \textsc{Brendel}, Werke VII, 1906, S. 610.
\par\noindent\hfill\textsc{Klein.\quad Schlesinger.}
\par\endgroup

\NumberedItem{142}
\noindent\hspace*{\parindent}Wir haben eine völlig neue Theorie für die Anziehung gefunden, die ein elliptisches Sphäroid auf Punkte außerhalb des Körpers ausübt.
\par\noindent\hfill Seeberg[ae], 1812 Sept. 26.
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Siehe die folgende Nummer. Die Ortsangabe bezieht sich auf die Sternwarte Seeberg bei Gotha.
\par\noindent\hfill\textsc{Klein.}
\par\endgroup

\NumberedItem{143}
\noindent\hspace*{\parindent}Auch die übrigen Teile derselben Theorie haben wir mit einer neuen Methode von erstaunlicher Einfachheit abgeschlossen.
\par\noindent\hfill 1812 Oct. 15.\quad Gott[ingae.]
\par\medskip\begingroup\small
\noindent\hspace*{\parindent}Die Abhandlung \textit{Theoria attractionis corporum sphaeroidicorum ellipticorum homogeneorum, methodo nova tractata} wurde am 18. März 1813 der Königlichen Sozietät der Wissenschaften übergeben und ist im zweiten Band der Commentationes, Göttingen 1813, veröffentlicht worden; sie ist in Werke V, S. 1—22, abgedruckt. In der Selbstanzeige (Gött. gel. Anzeigen, 5. April 1813, Werke V, S. 281) heißt es: »Der Verfasser der vorliegenden Abhandlung, der schon seit Langem davon überzeugt war, dass die \textls[120]{echte} Lösungsmethode für jene berühmte Aufgabe erst noch gefunden werden müsse, wurde vor einem halben Jahr veranlasst, sich näher mit ihr zu beschäftigen.« Am 15. November 1812 schreibt \textsc{Gauss} an \textsc{Gerling} über diese Untersuchung Folgendes:
\par\endgroup
\noindent\hspace*{\parindent}In letzter Zeit habe ich mich mit der berühmten Aufgabe zur Anziehung elliptischer Sphäroide beschäftigt. Ich hatte die Freude, eine Lösung zu finden, deren Einfachheit und Eleganz alle meine Erwartungen noch übertroffen haben. Ich werde sie, sobald es sich tun lässt, der Sozietät in einer Vorlesung übergeben.
\par\begingroup\small
\noindent\hspace*{\parindent}Vgl. auch den Brief von \textsc{Gauss} an \textsc{Laplace} vom 5. November 1812 (oben S. 379) und die zugehörigen Bemerkungen (S. 380) sowie den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 31. Dezember 1812 (\textit{Briefwechsel} I, Altona 1860, S. 95).
\par\noindent\hfill\textsc{Klein.\quad Stäckel,}
\par\endgroup

\clearpage\SourceLeaf{600}\ArithmeticHead{571}{R}{1812 FEBR. 29—1814 IUL. 9.}
\NumberedItem{144}
\begingroup\GaussNewcommand{\thefootnote}{[*)]}
\noindent\hspace*{\parindent}Die Grundlage der \textls[120]{allgemeinen} Theorie der biquadratischen Reste, die wir fast sieben\linebreak Jahre lang mit größter Anstrengung, aber stets vergeblich gesucht hatten, haben wir endlich glücklich am selben Tag entdeckt, an dem uns ein Sohn\footnotemark\ geboren wurde.
\GaussNewcommand{\thefootnote}{[*)}
\footnotetext{Dieser am 23. Oktober 1813 geborene zweite Sohn aus \textsc{Gauss}' zweiter Ehe mit \textsc{Minna Waldeck} hieß \textsc{Wilhelm}, widmete sich der Landwirtschaft und folgte später seinem älteren Bruder \textsc{Eugen} nach Amerika]}
\par\noindent\hfill 1813 Oct. 23.\quad Gott[ingae].
\par\endgroup

\NumberedItem{145}
\noindent\hspace*{\parindent}Dies ist das Subtilste von allem, was wir je vollbracht haben. Es lohnt sich daher kaum, hier die Erwähnung einiger Vereinfachungen einzuflechten, die die Berechnung parabolischer Bahnen betreffen.
\par\medskip\begingroup\small
\indent Vgl. zu den Nummern 144 und 145 die folgende Stelle aus dem Brief von \textsc{Gauss} an \textsc{Dirichlet} vom 30. Mai 1828, Werke II, zweiter Abdruck, S. 516: »Die ganze Untersuchung, deren Stoff ich schon seit 23 Jahren vollständig besitze, die Beweise der Haupttheoreme aber (zu denen das in der ersten Kommentation noch \textls[120]{nicht} zu rechnen ist), seit etwa 14 Jahren — (obwohl ich wünsche und hoffe, an letzteren, den Beweisen, noch einiges vereinfachen zu können) — habe ich auf ungefähr drei Abhandlungen berechnet«. Man sehe auch die Bemerkung zu der Nr. 133 sowie den letzten Absatz des Artikels \textbf{22} von \textsc{Bachmanns} Aufsatz, Werke X2, S. 56.
\par\indent In Bezug auf die in der Nr. 145 erwähnten Vereinfachungen zur Berechnung parabolischer Bahnen vergleiche man die Abhandlung \textit{Observationes Cometae secundi a. MDCCCXIII}, Werke VI, S. 25, sowie Werke VII, 1906, S. 338—349.
\par\noindent\hfill\textsc{Klein.\quad Brendel.}
\par\endgroup

\NumberedItem{146}
\noindent\hspace*{\parindent}Eine durch Induktion gemachte, höchst bedeutsame Beobachtung, die die Theorie der biquadratischen Reste auf höchst elegante Weise mit den lemniskatischen Funktionen verknüpft. Nämlich: Ist \(a+bi\) eine Primzahl und \(a-1+bi\) durch \(2+2i\) teilbar, so ist die Anzahl aller Lösungen der Kongruenz
\begingroup\GaussNewcommand{\thefootnote}{[**)]}
\[
1\equiv xx+yy+xxyy\ \text{(mod.\ }a+bi\text{)}\text{\footnotemark},
\]
\GaussNewcommand{\thefootnote}{[**)}
\footnotetext{In der Handschrift steht statt des Kongruenzzeichens \(\equiv\) das Gleichheitszeichen \(=\).]}
\par\endgroup
\noindent einschließlich
\[
x=\infty,\quad y=\pm i;\quad x=\pm i,\quad y=\infty,
\]
\noindent gleich
\[
=(a-1)^2+bb.
\]
\par\noindent\hfill 1814 Iul. 9.
\par\medskip\noindent\hfill72\textsuperscript{*}
\clearpage\SourceLeaf{601}\ArithmeticHead{572}{L}{TAGEBUCH MIT ERLÄUTERUNGEN.}
\begingroup\small
\indent Die Anzahl der Lösungen der Kongruenz \(\text{(mod.\ }a+bi\text{)}\) ist die gleiche wie die der Kongruenz
\[
2\equiv(1+x^2)(1+y^2)\ \text{(mod.\ }p\text{)},
\]
\noindent wobei \(p=a^2+b^2\), in reellen ganzen Zahlen (nach \textsc{Dedekind}, Brief an \textsc{Klein}). Man hat also zu ermitteln, wie groß die Anzahl der Lösungen von
\[
2\equiv u\mathbin{.}v\ \text{(mod.\ }p\text{)}
\]
\noindent ist, bei denen gleichzeitig \(u-1\), \(v-1\) quadratische Reste von \(p\) sind. \textsc{Dedekind} hat für alle Primzahlen \(p<100\) auf diese Weise die \textsc{Gauss}sche Aussage bestätigt gefunden. Andererseits hat R. \textsc{Fricke} (Brief an \textsc{Klein}) darauf hingewiesen, dass die \textls[120]{Gleichung}
\[
1=x^2+y^2+x^2y^2
\]
\noindent die zwischen
\[
x=\sin\operatorname{lemn}u,\quad y=\cos\operatorname{lemn}u
\]
\noindent bestehende Beziehung ist. Der Zusammenhang der Theorie der biquadratischen Reste mit den lemniskatischen Funktionen aber, der durch die Anzahl der Lösungen jener Kongruenz vermittelt wird, bleibt aufzuklären.
\par\noindent\hfill\textsc{Bachmann.}
\par\endgroup
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\bigskip
\begin{center}SCHLUSSBEMERKUNG\textsuperscript{*)}.\end{center}
\begingroup\small
\indent Hinter der Nr. 146, mit der die Aufzeichnungen des \textit{Tagebuchs} als solche schließen, sowie auch zwischendurch eingeheftet, finden sich in der Handschrift noch einige Blätter, die mit verschiedenartigen, teils mathematischen, teils nicht mathematischen Aufzeichnungen beschrieben sind\textsuperscript{**)}. Auf der Innenseite der Einbanddecke schließlich stehen, in eine Falte hineingeschrieben, die folgenden Sinnsprüche:
\par\endgroup
\begin{center}
An nichts verzweifeln.\\[.5\baselineskip]
Sollen sie es für sich behalten.\\[.5\baselineskip]
DU HAST EINEN WEG HINAUS.
\end{center}
\noindent\rule{.25\linewidth}{.3pt}
\begingroup\footnotesize
\par\indent *) Diese \textls[120]{Schlussbemerkung} und das folgende \textls[120]{Sachverzeichnis} sind mit einigen geringfügigen Änderungen aus der ersten Ausgabe des \textit{Tagebuchs} übernommen worden.
\par\indent **) Eine dieser Aufzeichnungen mathematischen Inhalts ist oben S. 515 in der Bemerkung zu der Nr. 60 wiedergegeben.
\par\endgroup
\begin{center}\rule{.18\linewidth}{.3pt}\end{center}

\clearpage
\SourceLeaf{602}
\NoSourceHead
\begingroup
\GaussNewcommand{\DiaryIndexLine}[2]{\par\noindent\hangindent=#1\hspace*{#1}#2\par}
\GaussNewcommand{\DiaryIndexHeading}[1]{\par\Needspace{5\baselineskip}\begin{center}\bfseries #1\end{center}}
\begin{center}\Large\bfseries SACHVERZEICHNIS ZUM TAGEBUCH.\end{center}
\DiaryIndexHeading{I. ZAHLENTHEORIE.}
\DiaryIndexLine{0pt}{A) Anzahlbestimmungen und asymptotische Gesetze: Nr.\ 9, 11, 12, 13, 14, 31.}
\DiaryIndexLine{0pt}{B) \textsc{Goldbach}scher Satz: Nr.\ 5.}
\DiaryIndexLine{0pt}{C) Quadratische Reste.}
\DiaryIndexLine{1.4em}{a) Restcharaktere von $-1$, $\pm2$: Nr.\ 56.}
\DiaryIndexLine{1.4em}{b) Reziprozitätsgesetz\footnote{Die hier folgende Zählung der Beweise entspricht den Angaben des \emph{Tagebuchs}; vgl.\ den Artikel \textbf{20} in \textsc{Bachmann}s Aufsatz »Über \textsc{Gauss}’ zahlentheoretische Arbeiten«, Werke X\textsubscript{2}, S.\ 50.}.}
\noindent\hspace*{2.8em}\begin{tabular}{@{}r@{\quad}l@{}}
1. Beweis:&Nr.\ 2.\\
2. Beweis:&Nr.\ 16.\\
3. und 4. Beweis:&Nr.\ 23, 25, 30, 68.\\
5. Beweis:&Nr.\ 118, 123.\\
6. Beweis:&Nr.\ 134.
\end{tabular}\par
\DiaryIndexLine{1.4em}{c) Allgemeine Restcharaktere: Nr.\ 4, 64.}
\DiaryIndexLine{0pt}{D) Kubische und biquadratische Reste: Nr.\ 130, 131, 132, 133, 138, 144, 145, 146.}
\DiaryIndexLine{0pt}{E) Kongruenzen.}
\DiaryIndexLine{1.4em}{a) Nr.\ 22, 26.}
\DiaryIndexLine{1.4em}{b) Nr.\ 68, 75, 76, 77, 78, 79, 146.}
\DiaryIndexLine{0pt}{F) Formen.}
\DiaryIndexLine{1.4em}{a) Binäre quadratische Formen: Nr.\ 15, 19.}
\DiaryIndexLine{2.8em}{Insbesondere Klassenzahl: Nr.\ 84, 114, 115.}
\DiaryIndexLine{1.4em}{b) Ternäre quadratische Formen: Nr.\ 17, 18, 57, 96, 103.}
\DiaryIndexLine{1.4em}{c) Kubische Formen: Nr.\ 137.}
\DiaryIndexLine{0pt}{G) Kreisteilungszahlen: Nr.\ 70.}
\DiaryIndexHeading{II. ALGEBRA.}
\DiaryIndexLine{0pt}{A) Existenz der Wurzeln: Nr.\ 80, 141.}
\DiaryIndexLine{0pt}{B) Teilbarkeit von Polynomen: Nr.\ 69.}
\DiaryIndexLine{0pt}{C) Potenzsummen der Wurzeln: Nr.\ 6, 28.}
\DiaryIndexLine{0pt}{D) Umformung und algebraische Auflösbarkeit allgemeiner Gleichungen: Nr.\ 34, 35, 37, 41, 42, 43.}
\DiaryIndexLine{0pt}{E) Elimination: Nr.\ 36, 89.}
\DiaryIndexLine{0pt}{F) Lineare diophantische Gleichung: Nr.\ 27.}
\DiaryIndexLine{0pt}{G) Kreisteilung.}
\DiaryIndexLine{1.4em}{a) Allgemeine Lösung. Konstruktion der Polygone: Nr.\ 1, 38, 55, 65, 66, 74, 116.}
\DiaryIndexLine{1.4em}{b) Kubische und biquadratische Resolventen: Nr.\ 39, 67, 128, 135.}
\DiaryIndexLine{1.4em}{c) Irreduzibilität und Verwandtes: Nr.\ 3, 40, 71, 73, 136.}
\clearpage
\SourceLeaf{603}
\ArithmeticHead{574}{L}{SACHVERZEICHNIS ZUM TAGEBUCH.}
\DiaryIndexHeading{III. ANALYSIS.}
\DiaryIndexLine{0pt}{A) Kettenbrüche: Nr.\ 7, 58, 113.}
\DiaryIndexLine{0pt}{B) Interpolation und numerische Quadratur: Nr.\ 44, 48, 124.}
\DiaryIndexLine{0pt}{C) Differentialrechnung: Nr.\ 47.}
\DiaryIndexLine{0pt}{D) Integralrechnung: Nr.\ 50, 52, 53, 54, 59.}
\DiaryIndexLine{0pt}{E) Unendliche Reihen.}
\DiaryIndexLine{1.4em}{a) \textsc{Lagrange}scher Umkehrsatz: Nr.\ 49, 86.}
\DiaryIndexLine{1.4em}{b) Rekurrente Reihen: Nr.\ 8, 10, 20.}
\DiaryIndexLine{1.4em}{c) Besondere Reihenentwicklungen: Nr.\ 24, 32, 33, 45, 46.}
\DiaryIndexLine{1.4em}{d) Summierung besonderer Reihen: Nr.\ 29, 87.}
\DiaryIndexLine{1.4em}{e) Trigonometrische Reihen: Nr.\ 87, 104.}
\DiaryIndexLine{1.4em}{f) Asymptotische Entwicklungen: Nr.\ 82, 83, 113.}
\DiaryIndexLine{0pt}{F) Lemniskatische Integrale und Funktionen: Nr.\ 50, 51, 60, 61, 62, 63, 91a, 91b, 92, 95, 98, 112, 146.}
\DiaryIndexLine{0pt}{G) Arithmetisch-geometrisches Mittel: Nr.\ 98, 100, 101, 102, 106, 108, 109, 139, 140.}
\DiaryIndexLine{0pt}{H) Allgemeine elliptische Integrale und Funktionen: Nr.\ 105, 106, 108, 110, 111.}
\DiaryIndexHeading{IV. GEOMETRIE.}
\DiaryIndexLine{0pt}{A) \textsc{Pythagorei}scher Lehrsatz: Nr.\ 81.}
\DiaryIndexLine{0pt}{B) Grundlagen der Geometrie: Nr.\ 72, 99.}
\DiaryIndexLine{0pt}{C) Algebraische Kurven: Nr.\ 21.}
\DiaryIndexHeading{V. WAHRSCHEINLICHKEITSRECHNUNG.}
\DiaryIndexLine{0pt}{Nr.\ 88, 113.}
\DiaryIndexHeading{VI. MECHANIK.}
\DiaryIndexLine{0pt}{A) Zusammensetzung von Kräften: Nr.\ 85.}
\DiaryIndexLine{0pt}{B) Anziehung von Kugel und Ellipsoid: Nr.\ 90, 142, 143.}
\DiaryIndexLine{0pt}{C) Ballistisches Problem: Nr.\ 93.}
\DiaryIndexHeading{VII. ASTRONOMIE.}
\DiaryIndexLine{0pt}{A) Parallaxe: Nr.\ 97.}
\DiaryIndexLine{0pt}{B) Berechnung des Osterfestes: Nr.\ 107, 117.}
\DiaryIndexLine{0pt}{C) Planetenbahnen: Nr.\ 119, 121, 122, 125, 126, 129.}
\DiaryIndexLine{0pt}{D) Kometenbahnen: Nr.\ 94, 121, 127, 145.}
\DiaryIndexLine{0pt}{E) Mondbewegung: Nr.\ 120.}
\ClosingRule
\endgroup

\clearpage
\SourceLeaf{604}
\NoSourceHead
\begin{center}\Large\bfseries BERICHTIGUNGEN.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\medskip
S.\ 7. Die Überschrift soll lauten: Vorrede. Mathematische Abhandlungen besonders aus dem Gebiete der Höheren Arithmetik und der Elliptischen Functionen von Dr.\ G.\ \textsc{Eisenstein}. Berlin 1847.

S.\ 110, Zeile 1, 2. Die Urschrift des Briefes von \textsc{Gauss} an \textsc{Drobisch} vom 14.\ August 1834 befindet sich im \textsc{Gauss}archiv.

S.\ 148, in der Formel für $s_4$ (letzte Gleichung des art.\ [6.]) muss der Nenner des zweiten Bruches lauten $1+20s^4-26s^8+20s^{12}+s^{16}$.

S.\ 150, Gleichung (3) muss lauten $AB=\dfrac{\pi}{4}$.

S.\ 171, Zeile 9 ist das Komma hinter \textls[120]{Scheda} zu streichen.

»\quad »\,, Zeile 20, 21 in der Klammer ist zu lesen: es folgen nämlich auf die dreizehnte Dezimalstelle 0 noch die Stellen 73164.

S.\ 188, wo die Nummer [24] zweimal auftritt, ist das erste Mal [23] zu lesen.

S.\ 192, letzte Zeile ist statt $\left(\dfrac{1}{2}\right)^2$ zu lesen $\left(\dfrac{1}{2}\right)^3$.

S.\ 251, zweite Fußnote ist statt S.\ 247 zu lesen S.\ 249.

S.\ 254, Gleichung (19) ist statt $\left(\dfrac{1\mathbin{.}3}{2\mathbin{.}4}\right)^2k^2$ zu lesen $\left(\dfrac{1\mathbin{.}3}{2\mathbin{.}4}\right)^2k^4$.

S.\ 379, dritte Fußnote ist statt \emph{novo} zu lesen \emph{nova}.

S.\ 389, in der Fußnote ist statt $\dfrac{1}{2}\pi\left(k+\dfrac{1}{2}\right)$ zu lesen $\dfrac{1}{2}\pi\left(k+\dfrac{1}{4}\right)$.

S.\ 444, vorletzte Textzeile und

S.\ 445, erste Fußnote ist statt 27.\ Januar zu lesen 24.\ Januar.

S.\ 509, fünfte Zeile der Bemerkung zu der Nr.\ [49] ist statt *) zu lesen **).

S.\ 535, Zeile 11 ist hinter »$=0$« ein Komma zu setzen.
\ClosingRule

\clearpage
\SourceLeaf{605}
\NoSourceHead
\begin{center}\large\bfseries BEMERKUNGEN ZUR ERSTEN ABTEILUNG\\DES ZEHNTEN BANDES.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\medskip
Die vorliegende erste Abteilung des zehnten Bandes von \textsc{Gauss}’ Werken enthält zunächst einige kleinere, bisher in den Werken noch nicht abgedruckte Veröffentlichungen, dann eine Reihe von Nachlassstücken und Briefstellen aus den verschiedenen Gebieten der reinen Mathematik, die eine erneute Durchsicht der Handschriften von \textsc{Gauss} noch zutage gefördert hat, schließlich eine Nachbildung des wissenschaftlichen \emph{Tagebuchs} oder \emph{Notizbuchs} und einen Abdruck des Textes dieser wichtigen Urkunde mit ausführlichen Erläuterungen. Die Nachlassstücke und Briefstellen sind entsprechend den in den Werken bisher befolgten Grundsätzen nach ihrer Zugehörigkeit zur \emph{Arithmetik}, \emph{Algebra}, \emph{Analysis} und \emph{Geometrie} in Gruppen zusammengefasst worden; über Einzelheiten informiert am besten das folgende \emph{Inhaltsverzeichnis}. Es sei nur noch erwähnt, dass wegen des Zusammenhangs mit den hier zum ersten Mal veröffentlichten Stücken einzelne Aufzeichnungen, die schon im dritten und im achten Band der Werke ganz oder teilweise abgedruckt wurden, noch einmal wiedergegeben worden sind; der Gesamtumfang dieser Wiederholungen beträgt etwa 20 Seiten. Um eine spätere Nachprüfung zu erleichtern, wurden die Stellen, an denen sich die Originale der hier abgedruckten Nachlassstücke befinden, durch Angabe der zurzeit im \textsc{Gauss}archiv verwendeten Bezeichnungsweise kenntlich gemacht. Zu dieser Bezeichnungsweise sei hier — ohne damit der für einen späteren Band vorgesehenen ausführlichen Beschreibung des Nachlasses vorgreifen zu wollen — Folgendes bemerkt.

Die kleinen Notizhefte, die \textsc{Gauss} ab 1798 benutzt und anfangs als \emph{Schedae} bezeichnet hat, tragen den Leitbuchstaben A und werden durch die Kleinbuchstaben a, b, .\,.\,., n unterschieden; wir haben also die Schedae Aa, Ab, .\,.\,., An. Die \textls[120]{Handbücher} mit festem Einband, von denen das erste im Jahr 1800 begonnen wurde, sind mit dem Leitbuchstaben B und zusätzlich mit a, b, .\,.\,., h bezeichnet; die den so gebildeten Zeichen Ba, Bb, .\,.\,. vorangestellten Zahlen 15, 16, .\,.\,. entsprechen der älteren Nummerierung der Nachlassstücke, wie sie der in dem \emph{Verzeichniss der Handschriften im Preussischen Staate}, I.\ \emph{Hannover}, 3.\ \emph{Göttingen}, 3.\ (Berlin 1894), S.\ 101—113, enthaltene Katalog des \textsc{Gauss}’schen Nachlasses von \textsc{Wilhelm Meyer} angibt. Neben den Schedae und Handbüchern kommen für die abgedruckten Nachlassstücke noch einzelne Druckwerke in Betracht, die \textsc{Gauss} besaß und auf deren unbedruckten Seiten oder Durchschussblättern er wissenschaftliche Aufzeichnungen machte, darunter insbesondere der \textsc{Leiste} (siehe oben, S.\ 78, Fußnote), ferner eine Reihe von losen Zetteln, die mit den Leitbuchstaben E beziehungsweise F versehen sind, je nachdem, ob sie zahlentheoretischen oder analytischen Inhalts sind.

Die wiedergegebenen Briefstellen wurden, soweit uns die Originale zugänglich waren, nach diesen abgedruckt oder mit ihnen verglichen. Bei den Nachlassstücken und Briefen wurde die Schreibweise der
\clearpage
\SourceLeaf{606}
\ArithmeticHead{577}{R}{BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ZEHNTEN BANDES.}
\fancyhead[C]{\scriptsize BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ZEHNTEN BANDES.}
\noindent Vorlage unverändert beibehalten, bei allem, was von den Bearbeitern stammt, dagegen durchweg die neuere allgemeine deutsche Rechtschreibung angewandt. Wie in den früheren Bänden sind Einschübe der Bearbeiter in den \textsc{Gauss}’schen Text in eckige Klammern [\,], Abdrücke von Briefstellen und Mitteilungen, die nicht von \textsc{Gauss} stammen, in geschweifte Klammern $\bigl\{\bigr\}$ gesetzt.

Die Auswahl der in diesem Band abgedruckten \textls[120]{arithmetischen} Nachlassstücke\linebreak erfolgte im Einvernehmen mit P.\ \textsc{Bachmann}, der auch die Erläuterungen zu vielen dieser Stücke verfasst hat. Die \textls[120]{geometrischen} Stücke hat P.\ \textsc{Stäckel} herausgegeben und erläutert. Die Bearbeitung der übrigen Teile dieses Bandes lag ebenso wie die allgemeine Redaktion in den Händen von L.\ \textsc{Schlesinger}, der dabei von P.\ \textsc{Stäckel} und vom Unterzeichner unterstützt wurde. Bei der Erläuterung einzelner Nachlassteile und Tagebuchaufzeichnungen haben, wie an den betreffenden Stellen vermerkt ist, außer den bereits Genannten noch M.\ \textsc{Brendel}, R.\ \textsc{Dedekind} †, L.\ \textsc{Fejér}, R.\ \textsc{Fricke}, A.\ \textsc{Galle}, S.\ \textsc{Gundelfinger} †, J.\ \textsc{Horn}, E.\ \textsc{Landau}, A.\ \textsc{Loewy}, O.\ \textsc{Perron}, K.\ \textsc{Schwering} mitgewirkt.

Die in den Text eingefügten Erläuterungen zu den abgedruckten Stücken werden darüber hinaus durch die \emph{Aufsätze über Gauss’ wissenschaftliche Tätigkeit auf den einzelnen Gebieten der Mathematik} ergänzt. Diese Aufsätze sollen, soweit sie sich auf reine Mathematik beziehen, in der zweiten Abhandlung des vorliegenden zehnten Bandes abgedruckt werden; soweit sie Physik, Astronomie und Geodäsie betreffen, im elften Band zusammen mit den noch nicht veröffentlichten Nachlassstücken zu diesen Gebieten. Vor dem Abdruck in den Werken werden sie in der von \textsc{Brendel}, \textsc{Schlesinger} und mir herausgegebenen Sammlung \emph{Materialien für eine wissenschaftliche Biographie von Gauss} dem Urteil der Fachkollegen unterbreitet.
\begin{flushright}\textsc{F. Klein.}\end{flushright}
\ClosingRule

\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{607}
\NoSourceHead
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\begin{center}\Large\bfseries\textls[120]{INHALT.}\end{center}
\begin{center}\large\bfseries GAUSS WERKE BAND X{\normalsize 1}.\\NACHTRÄGE ZUR REINEN MATHEMATIK.\end{center}
\begin{center}\rule{.1\linewidth}{.4pt}\end{center}
\begin{center}\bfseries KLEINERE VERÖFFENTLICHUNGEN.\end{center}
\ContentsRow{0pt}{Zur Kreisteilung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{3}
\ContentsRow{1.4em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{4}
\ContentsRow{0pt}{Vorrede zum \emph{Lehrbuch der Astronomie} von \textsc{Joseph Piazzi}, übersetzt von J.\ H.\ \textsc{Westphal}}{.\,.}{—}{5}
\ContentsRow{0pt}{Eine in Deutschland erfundene Rechenmaschine}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{6}
\ContentsRow{1.4em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{6}
\ContentsRow{0pt}{Vorrede zu den \emph{Mathematischen Abhandlungen} von G.\ \textsc{Eisenstein}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{7}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ARITHMETIK.\end{center}
\noindent\emph{Nachlass und Briefwechsel.}\par
\ContentsRow{.5em}{Einige asymptotische Gesetze der Zahlentheorie}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{11}
\ContentsRow{1.9em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{16}
\ContentsRow{.5em}{Zur Entstehungsgeschichte der Disquisitiones arithmeticae. \textsc{Gauss} an v.\ \textsc{Zimmermann} 1797 März 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{19}
\ContentsRow{1.9em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{21}
\par\medskip\noindent\textls[120]{Zur Theorie der Potenzreste.}\par
\noindent\hspace*{.5em}\textls[120]{Quadratische Reste.}\par
\ContentsRow{1em}{I.\quad Über einige Summen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{22}
\ContentsRow{1.9em}{\textsc{Gauss} an \textsc{Olbers}, 1805 September 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{24}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{25}
\ContentsRow{1em}{II.\quad Bestimmung des Dezidenten in der Theorie der quadratischen Reste}{.\,.\,.\,.\,.\,.}{—}{26}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{27}
\ContentsRow{1em}{II.\quad Fünfter Beweis des Fundamentalsatzes über quadratische Reste}{.\,.\,.\,.\,.\,.\,.}{—}{28}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{32}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{608}
\ArithmeticHead{579}{R}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{1em}{IV.\quad Dritter Beweis des Fundamentalsatzes über quadratische Reste in einer neuen Darstellung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{33}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{36}
\noindent\hspace*{.5em}\textls[120]{Kubische und biquadratische Reste.}\par
\ContentsRow{1em}{V.\quad Zwei Sätze über kubische und biquadratische Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{37}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{37}
\ContentsRow{1em}{VI.\quad Zur Theorie der ganzen komplexen Zahlen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{38}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{50}
\ContentsRow{1em}{VII.\quad Beweis eines zur Theorie der biquadratischen Reste gehörenden Satzes aus der höheren Arithmetik}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{51}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,\raisebox{.25em}{.}\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{52}
\ContentsRow{1em}{VIII.\quad Zum Reziprozitätsgesetz der quadratischen und der biquadratischen Reste}{.\,.\,.\,.\,.\,.}{—}{53}
\ContentsRow{3.3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{54, 55}
\ContentsRow{1em}{IX.\quad Kernpunkte des Beweises für die biquadratischen Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{56}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{57}
\ContentsRow{1em}{X.\quad Zur Theorie der biquadratischen Reste}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{58}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{64}
\ContentsRow{1em}{XI.\quad Beweis des Reziprozitätssatzes für die biquadratischen Reste, der auf der Kreisteilung beruht}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{65}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{69}
\noindent\hangindent=1.9em\hspace*{1em}XII.\quad Zur Geschichte der Theorie der kubischen und biquadratischen Reste.\par
\ContentsRow{3.3em}{\textsc{Gauss} an \textsc{Sophie Germain}, 1807 April 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{70}
\ContentsRow{3.3em}{\textsc{Gauss} an \textsc{Olbers}, 1807 Juli 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{74}
\ContentsRow{3.3em}{\textsc{Gauss} an \textsc{Olbers}, 1816 März 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{75}
\ContentsRow{3.3em}{\textsc{Gauss} an \textsc{Bessel}, 1816 Dezember 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\ContentsRow{3.3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{76}
\par\medskip\noindent\textls[120]{Zur Theorie der Formen.}\par
\ContentsRow{1em}{I.\quad Über Polygonalzahlen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{78}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{79}
\ContentsRow{1em}{II.\quad Über die Anzahl der Zerlegungen einer Primzahl in drei Quadrate}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{80}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{83}
\ContentsRow{1em}{III.\quad Über ternäre quadratische Formen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{86}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{90}
\ContentsRow{1em}{IV.\quad Zur Bestimmung der Klassenzahl}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{91}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{91}
\ContentsRow{1em}{V.\quad Zur Theorie der Formen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{92}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{95}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ALGEBRA.\end{center}
\noindent\emph{Briefwechsel.}\par
\noindent\hspace*{.5em}\textls[120]{Zum Fundamentalsatz der Algebra.}\par
\ContentsRow{2em}{1.\ \textsc{Pfaff} an \textsc{Gauss}, 1799 Mai 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{99}
\Needspace{4\baselineskip}
\ContentsRow{2em}{2.\ \textsc{Pfaff} an \textsc{Gauss}, 1799 Juli 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{101}
\begin{flushright}73\textsuperscript{*}\end{flushright}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{609}
\ArithmeticHead{580}{L}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{2em}{3.\ \textsc{Gauss} an \textsc{Drobisch}, 1834 August 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{106}
\ContentsRow{2em}{4.\ \textsc{Gauss} an \textsc{Schumacher}, 1840 Juni 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{108}
\ContentsRow{2em}{5.\ \textsc{Gauss} an \textsc{Möbius}, 1849 August 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{109}
\ContentsRow{2em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{109}
\par\medskip\noindent\emph{Nachlass und Briefwechsel.}\par
\noindent\hspace*{.5em}\textls[120]{Über die Kreisteilungsgleichung.}\par
\ContentsRow{1em}{I.\quad Über die Perioden von $\dfrac{p-1}{3}$ und $\dfrac{p-1}{4}$ Gliedern}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{111}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{113}
\ContentsRow{1em}{II.\quad Der goldene Lehrsatz}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{114}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{115}
\ContentsRow{1em}{III.\quad Die Unzerlegbarkeit der Kreisteilungsgleichung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{116}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{119}
\ContentsRow{1em}{IV.\quad Über das regelmäßige Siebenzehneck}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{120}
\ContentsRow{3em}{1.\ \textsc{Pfaff} an \textsc{Gauss}, 1802 März 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{120}
\ContentsRow{3em}{2.\ \textsc{Gauss} an \textsc{Gerling}, 1819 Januar 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{121}
\par\medskip\noindent\hspace*{.5em}\textls[120]{Allgemeines zur Lehre von den Gleichungen.}\par
\ContentsRow{1em}{V.\quad Die Beziehungen zwischen den Koeffizienten der Gleichung und den Potenzsummen ihrer Wurzeln}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{127}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{128}
\ContentsRow{1em}{VI.\quad Algebraischer Lehrsatz}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\ContentsRow{3em}{1.\ Nachlass}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{129}
\ContentsRow{3em}{2.\ \textsc{Gauss} an \textsc{Schumacher}, 1833 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{130}
\ContentsRow{3em}{3.\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{131}
\ContentsRow{3em}{4.\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{132}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{133}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\bfseries ANALYSIS.\end{center}
\ContentsRow{0pt}{Nachträgliche Bemerkung zu der S.\ 36—64 des VIII.\ Bandes abgedruckten Abhandlung: \emph{De integratione etc.}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{137}
\par\medskip\noindent\emph{Nachlass und Briefwechsel.}\par
\ContentsRow{.5em}{Mathematische Übungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{138}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{143}
\par\medskip\noindent\hspace*{.5em}\textls[120]{Alteste Untersuchungen über lemniskatische Funktionen.}\par
\ContentsRow{1em}{I.\quad Reihenentwicklungen und Additionstheoreme}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{145}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{149}
\ContentsRow{1em}{II.\quad Doppelte Periodizität, Produktdarstellung und Reihenentwicklungen von Zähler und Nenner}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{152}
\ContentsRow{1em}{III.\quad Teilung der Lemniskate}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{160}
\ContentsRow{3em}{Bemerkungen zu den Abschnitten II und III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{164}
\ContentsRow{1em}{IV.\quad Vermischte Formeln zur Theorie der lemniskatischen Funktionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{167}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{170}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{610}
\ArithmeticHead{581}{R}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\noindent\textls[120]{Zur Theorie des arithmetisch-geometrischen Mittels.}\par
\ContentsRow{1em}{I.\quad Beispiel für das arithmetisch-geometrische Mittel, wenn man diese Bezeichnung verwenden darf}{.\,.\,.\,.\,.\,.\,.\,.}{Seite}{172}
\ContentsRow{1em}{II.\quad Reihenentwicklungen und Beziehungen zum Ellipsenumfang}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{177}
\ContentsRow{1em}{III.\quad Differential- und Funktionalgleichungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{181}
\ContentsRow{1em}{IV.\quad Untersuchung der Funktionen, die aus der Entwicklung der arithmetisch-geometrischen Mittel hervorgehen}{}{—}{184}
\ContentsRow{1em}{V.\quad Theorie des im allgemeinsten Sinn verstandenen lemniskatischen Sinus}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{194}
\ContentsRow{1em}{VI.\quad Differentiation der arithmetisch-geometrischen Mittel}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{207}
\ContentsRow{1em}{VII.\quad Algorithmen zu den arithmetisch-geometrischen Mitteln}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{209}
\ContentsRow{1em}{VIII.\quad Der bilineare Algorithmus}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{213}
\ContentsRow{1em}{IX.\quad Die Beziehung zwischen den unendlich vielen Werten des\linebreak arithmetisch-geometrischen Mittels. Unmittelbare Anwendung der Theorie auf die elliptischen Transzendenten und auf die Rektifikation der Ellipse}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{217}
\par\medskip\noindent\hspace*{1em}\emph{Briefwechsel:}\par
\ContentsRow{2em}{1.\ \textsc{Pfaff} an \textsc{Gauss}, 1799 November 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{232}
\ContentsRow{2em}{2.\ \textsc{Pfaff} an \textsc{Gauss}, 1800 Dezember 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{234}
\ContentsRow{3em}{Anhang zu 2: aus \textsc{Schumachers} \emph{Gaussiana}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{236}
\ContentsRow{2em}{3.\ \textsc{Gauss} an \textsc{Bessel}, 1805 September 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{237}
\ContentsRow{2em}{4.\ \textsc{Schumacher} an \textsc{Gauss}, 1808 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{242}
\ContentsRow{2em}{5.\ \textsc{Gauss} an \textsc{Schumacher}, 1808 September 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{243}
\ContentsRow{2em}{6.\ \textsc{Schumacher} an \textsc{Gauss}, 1816 April 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{245}
\ContentsRow{2em}{7.\ \textsc{Gauss} an \textsc{Schumacher}, 1816 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{247}
\ContentsRow{2em}{8.\ \textsc{Gauss} an \textsc{Bessel}, 1828 März 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{248}
\ContentsRow{3em}{Anhang zu 8: a.\ \textsc{Pfaff} an \textsc{Gauss}, 1824 Oktober 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{249}
\ContentsRow{5em}{b.\ \textsc{Gauss} an \textsc{Pfaff}, 1825 März 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{250}
\noindent\hspace*{1em}Bemerkungen.\par
\ContentsRow{2em}{Abriss der Theorie des arithmetisch-geometrischen Mittels}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{251}
\ContentsRow{2em}{Erläuterungen zu I}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{257}
\ContentsRow{2em}{Erläuterungen zu II}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{261}
\ContentsRow{2em}{Erläuterungen zu III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{266}
\ContentsRow{2em}{Erläuterungen zu IV}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{268}
\ContentsRow{2em}{Erläuterungen zu V}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{274}
\ContentsRow{2em}{Erläuterungen zu VI und VII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{278}
\ContentsRow{2em}{Erläuterungen zu VIII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{279}
\ContentsRow{2em}{Erläuterungen zu IX}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{280}
\ContentsRow{2em}{Erläuterungen zum Briefwechsel}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{283}
\par\medskip\noindent\textls[120]{Zur Theorie der transzendenten Funktionen gehörig.}\par
\ContentsRow{1em}{I.\quad Entwicklungen und Umformungen der unendlichen Reihen und Produkte}{.\,.\,.\,.\,.}{—}{287}
\ContentsRow{1em}{II.\quad Lösung des Umkehrproblems für das elliptische Integral erster Gattung}{.\,.\,.\,.\,.\,.\,.}{—}{308}
\ContentsRow{1em}{III.\quad In den kleinsten Teilen ähnliche Abbildung der Fläche einer Ellipse auf die Fläche eines Kreises}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{311}
\noindent\hspace*{1em}Bemerkungen.\par
\ContentsRow{2em}{Erläuterungen zu I und II}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{320}
\ContentsRow{2em}{Erläuterungen zu III}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{323}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{611}
\ArithmeticHead{582}{L}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\noindent\textls[120]{Zur Theorie der unendlichen Reihe} $F(\alpha,\beta,\gamma,x)$.\par
\ContentsRow{1em}{I.\quad Entwicklungen in Kettenbrüche}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{326}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{330}
\ContentsRow{1em}{II.\quad Allgemeines über die Reihe $F(\alpha,\beta,\gamma,x)$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{332}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{337}
\ContentsRow{1em}{III.\quad Einiges über die unendliche Reihe $1+\dfrac{\alpha\mathord{.}\beta}{1\mathord{.}\gamma}\,x+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}$}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{338}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{353}
\ContentsRow{1em}{IV.\quad Nachträge zum art.\ 6.\ der Abhandlung von 1812}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{355}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{359}
\par\medskip\noindent\hspace*{1em}\emph{Briefwechsel:}\par
\ContentsRow{2em}{1.\ \textsc{Gauss} an \textsc{Bessel}, 1810 Oktober 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{360}
\ContentsRow{2em}{2.\ \textsc{Gauss} an \textsc{Olbers}, 1811 Oktober 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{361}
\ContentsRow{2em}{3.\ \textsc{Gauss} an \textsc{Bessel}, 1811 November 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{362}
\ContentsRow{2em}{4.\ \textsc{Gauss} an \textsc{Bessel}, 1811 Dezember 18}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{365}
\ContentsRow{2em}{5.\ \textsc{Gauss} an \textsc{Laplace}, 1812 Januar 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{371}
\ContentsRow{2em}{6.\ \textsc{Gauss} an \textsc{Bessel}, 1812 Mai 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{374}
\ContentsRow{2em}{7.\ \textsc{Gauss} an \textsc{Laplace}, 1812 November 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{378}
\ContentsRow{2em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{379}
\par\medskip\noindent\textls[120]{Zur Lehre von den Reihen.}\par
\noindent\hspace*{1em}I.\quad Neue Methode, die Summe der divergierenden Reihe\par
\[1-1+2-6+24-\text{etc.}=0{,}5963\,\mathord{.}\,\mathord{.}\,\mathord{.}\]
\ContentsRow{2em}{zu finden}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{382}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{385}
\ContentsRow{1em}{II.\quad Grundbegriffe der Lehre von den Reihen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{390}
\ContentsRow{3em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{395}
\ContentsRow{1em}{III.\quad Fragen zur Metaphysik der Mathematik}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{396}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{397}
\ContentsRow{1em}{IV.\quad Darstellung von diskontinuierlichen Funktionen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{398}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{399}
\ContentsRow{1em}{V.\quad Konvergenz der Reihen, in welche die periodischen Funktionen einer veränderlichen Größe entwickelt werden}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{400}
\ContentsRow{1em}{VI.\quad Bestimmung der Konvergenz der Reihen, in welche die periodischen Funktionen einer veränderlichen Größe entwickelt werden}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{407}
\ContentsRow{1em}{VII.\quad Über die Konvergenz der Entwicklung der Mittelpunktsgleichung}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{420}
\par\medskip\noindent\hspace*{1em}\emph{Briefwechsel:}\par
\ContentsRow{2em}{1.\ \textsc{Gauss} an \textsc{F. Hindenburg}, 1799 Oktober 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{429}
\ContentsRow{2em}{2.\ \textsc{Gauss} an \textsc{Schumacher}, 1849 Dezember 4}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{431}
\ContentsRow{2em}{3.\ \textsc{Gauss} an \textsc{Schumacher}, 1849 Dezember 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{431}
\ContentsRow{2em}{4.\ \textsc{Gauss} an \textsc{Schumacher}, 1850 Februar 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{433}
\ContentsRow{2em}{5.\ \textsc{Gauss} an \textsc{Schumacher}, 1850 September 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{434}
\ContentsRow{2em}{6.\ \textsc{Gauss} an \textsc{H. G. Grassmann}, 1844 Dezember 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{436}
\par\smallskip\noindent\hspace*{1em}Bemerkungen zu den Abschnitten V, VI, VII und zum Briefwechsel.\par
\ContentsRow{2em}{Die Abschnitte V und VI}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{437}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{612}
\ArithmeticHead{583}{R}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{2em}{Erläuterungen zum Abschnitt VII}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{438}
\ContentsRow{2em}{Erläuterungen zum Briefwechsel. Geschichtliches zu den Abschnitten V, VI, VII}{.\,.}{—}{442}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}GEOMETRIE.\end{center}
\noindent\emph{Nachlass.}\par
\ContentsRow{1em}{Ansätze zur transzendenten Trigonometrie}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{451}
\ContentsRow{2em}{Bemerkungen}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{453}
\ContentsRow{1em}{Zur sphärischen Trigonometrie (aus \textsc{Wittsteins} \emph{Lehrbuch der Elementar-Mathematik}, 1862)}{}{—}{457}
\ContentsRow{2em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{458}
\par\medskip\noindent\emph{Briefwechsel:}\par
\ContentsRow{1em}{1.\ \textsc{Schumacher} an \textsc{Gauss}, 1836 März 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{459}
\ContentsRow{1em}{2.\ \textsc{Gauss} an \textsc{Schumacher}, 1836 März 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{461}
\ContentsRow{1em}{3.\ \textsc{Schumacher} an \textsc{Gauss}, 1836 April 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{462}
\ContentsRow{1em}{4.\ \textsc{Schumacher} an \textsc{Gauss}, 1836 April 7}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{462}
\ContentsRow{1em}{5.\ \textsc{Gauss} an \textsc{Schumacher}, 1836 April 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{464}
\ContentsRow{1em}{6.\ \textsc{Schumacher} an \textsc{Gauss}, 1836 April 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{466}
\ContentsRow{1em}{7.\ \textsc{Gauss} an \textsc{Schumacher}, 1836. April 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{467}
\ContentsRow{1em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{468}
\par\medskip\noindent\textls[120]{Mannigfaltigkeiten von} $n$ \textls[120]{Dimensionen.}\par
\noindent\hspace*{1em}I.\quad Über die Ermittlung des kleinsten Wertes für das Maß des Zwangs.\par
\ContentsRow{2em}{(Aus der \emph{Inauguraldissertation} von A. Ritter, Göttingen 1853, S.\ 20—23)}{.\,.\,.\,.\,.}{—}{469}
\noindent\hangindent=2em\hspace*{1em}II.\quad Bestimmung des kleinsten Wertes der Summe $x_1^2+x_2^2+\mathord{\cdot}\,\mathord{\cdot}\,\mathord{\cdot}+x_n^2=R^2$ für $m$ gegebene Ungleichungen $u\geqq0$.\par
\ContentsRow{2em}{(Aus \textsc{Gauss}’ Vorlesung \emph{Über die Methode der kleinsten Quadrate}, Wintersem.\ 1850/51)}{}{—}{473}
\ContentsRow{3em}{Bemerkung}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{481}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}\begin{minipage}[c]{.78\linewidth}\centering NACHBILDUNG DES TAGEBUCHS (NOTIZBUCHS) VON C. F. GAUSS,\par 1796 MART. 30—1814 IUL. 9.\end{minipage}\(\left.\vphantom{\begin{array}{c}1\\2\\3\end{array}}\right\}\)\begin{minipage}[c]{.14\linewidth}zwischen-\\geheftet.\end{minipage}\end{center}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\begin{center}ABDRUCK DES TAGEBUCHS (NOTIZBUCHS) MIT ERLÄUTERUNGEN.\end{center}
\ContentsRow{0pt}{\emph{Vorbemerkungen zum ersten Abdruck des Tagebuchs}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{485}
\ContentsRow{0pt}{\emph{Vorbemerkung zu dem hier folgenden Abdruck des Tagebuchs}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{487}
\par\medskip
\ContentsRow{0pt}{1.\quad Siebzehnteilung des Kreises, 1796 März 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{488}
\ContentsRow{0pt}{2.\quad Zum ersten Beweis des Reziprozitätsgesetzes der quadratischen Reste, 1796 April 8}{.\,.\,.}{—}{489}
\ContentsRow{0pt}{3.\quad Zur Kreisteilung, 1796 April 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{489}
\ContentsRow{0pt}{4.\quad Allgemeiner quadratischer Restcharakter, 1796 April 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{489}
\ContentsRow{0pt}{5.\quad \textsc{Goldbach}scher Satz, 1796 Mai 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{490}
\ContentsRow{0pt}{6.\quad Potenzsummen der Wurzeln einer Gleichung, 1796 Mai 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{490}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{613}
\ArithmeticHead{584}{L}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{7.\quad Kettenbrüche, 1796 Mai 24}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{490}
\ContentsRow{0pt}{8.\quad Rekurrente Reihen, 1796 Mai 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{493}
\ContentsRow{0pt}{9.\quad Asymptotische Gesetze der Zahlentheorie, 1796 Mai 31}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{493}
\ContentsRow{0pt}{10.\quad Rekurrente Reihen, 1796 Juni 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{494}
\ContentsRow{0pt}{11, 12.\quad Teiler und Perioden von Zahlen, 1796 Juni 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{494}
\ContentsRow{0pt}{13, 14.\quad Asymptotische Gesetze der Zahlentheorie, 1796 Juni 19, 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{495}
\ContentsRow{0pt}{15.\quad Binäre quadratische Formen, 1796 Juni 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{496}
\ContentsRow{0pt}{16.\quad Zweiter Beweis des Reziprozitätssatzes der quadratischen Reste, 1796 Juni 27}{.\,.\,.\,.\,.}{—}{496}
\ContentsRow{0pt}{17, 18.\quad Ternäre quadratische Formen, 1796 Juli 3, 10}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{496,497}
\ContentsRow{0pt}{19.\quad Binäre quadratische Formen, 1796 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{497}
\ContentsRow{0pt}{20.\quad Rekurrente Reihen, 1796 Juli 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{21.\quad Algebraische Kurven, 1796 Juli 31}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{22.\quad Binomische Kongruenzen, 1796 August 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{498}
\ContentsRow{0pt}{23.\quad Zum 3.\ und 4.\ Beweis des Reziprozitätssatzes der quadratischen Reste, 1796 August 13}{.}{—}{499}
\ContentsRow{0pt}{24.\quad Komplexe Größen, 1796 August 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{25.\quad Zahlentheoretisches (gehört vielleicht zu Nr.\ 23), 1796 August 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{26.\quad Kongruenzen, 1796 August 18}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{499}
\ContentsRow{0pt}{27.\quad Unbestimmte Gleichung ersten Grades, 1796 August 19}{.\,.\,.\,.\,.\,.\,.\,\hspace{.55em}.\,.\,.\,.\,.}{—}{500}
\ContentsRow{0pt}{28.\quad Potenzsummen der Wurzeln, 1796 August 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{500}
\ContentsRow{0pt}{29.\quad Sinus bzw.\ Kosinus höherer Ordnung, 1796 August 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{501}
\ContentsRow{0pt}{30.\quad Zum 3.\ und 4.\ Beweis des Reziprozitätssatzes der quadratischen Reste, 1796 September 2}{.}{—}{501}
\ContentsRow{0pt}{31.\quad Asymptotisches Gesetz der Zahlentheorie, 1796 September 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{502}
\ContentsRow{0pt}{32, 33.\quad Umkehrung von Integralen, 1796 September 9 und 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{502}
\ContentsRow{0pt}{34.\quad \textsc{Tschirnhausen}sche Transformation, 1796 September 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{35.\quad Umformung von Funktionen der Wurzeln einer Gleichung. 1796 September 16}{.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{36.\quad Elimination, 1796 September 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{37.\quad \textsc{Lagrange}sche Resolvente, 1796 September 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{503}
\ContentsRow{0pt}{38.\quad Einheitswurzeln, 1796 September 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{505}
\ContentsRow{0pt}{39.\quad Kubische Resolvente der Kreisteilungsgleichung, 1796 Oktober 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{505}
\ContentsRow{0pt}{40.\quad Irreduzibilität der Kreisteilungsgleichung für Primzahlgrad, 1796 Oktober 9}{.\,.\,.\,.\,.\,.\,.}{—}{507}
\ContentsRow{0pt}{41.—43.\quad Über algebraische Gleichungen, 1796 Oktober 16, 18, 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{507}
\ContentsRow{0pt}{44.\quad Interpolationsformel, 1796 November 25}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{45.\quad Eine Potenzreihe, 1796 November 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{46.\quad Trigonometrische Formeln, 1796 Dezember}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{47.\quad Allgemeine Differentiation, 1796 Dezember 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{508}
\ContentsRow{0pt}{48.\quad Quadratur parabolischer Kurven, 1796 Dezember 26}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{49.\quad \textsc{Lagranges} Umkehrungssatz bewiesen, 1796 Dezember 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{50.\quad Integralformeln, 1797 Januar 7}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{509}
\ContentsRow{0pt}{51.\quad Mit lemniskatischen Funktionen begonnen, 1797 Januar 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{510}
\ContentsRow{0pt}{52.—54.\quad Integralrechnung, 1797 Januar 10, 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{510,511}
\ContentsRow{0pt}{55.\quad Konstruktion der regelmäßigen Vielecke, 1797 Januar 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{511}
\ContentsRow{0pt}{56.\quad Restcharaktere von $-1$, $\pm2$, 1797 Februar 4}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{512}
\ContentsRow{0pt}{57.\quad Ternäre quadratische Formen, 1797 Februar 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{512}
\ContentsRow{0pt}{58.\quad Kettenbruch; Potenzreihe, deren Exponenten eine arithmetische Folge zweiter Ordnung bilden, 1797 Februar 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{513}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{614}
\ArithmeticHead{585}{R}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{59.\quad Integralrechnung, 1797 März 2}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{514}
\ContentsRow{0pt}{60.\quad Teilung der Lemniskate, 1797 März 19}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{515}
\ContentsRow{0pt}{61.\quad Eine Potenzreihe aus der Lehre der lemniskatischen Funktionen, 1797 März}{.\,.\,.\,.\,.}{—}{515}
\ContentsRow{0pt}{62.\quad Fünfteilung der Lemniskate, 1797 März 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{517}
\ContentsRow{0pt}{63.\quad Über die lemniskatischen Funktionen, 1797 März 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{517}
\ContentsRow{0pt}{64.\quad Allgemeine Restcharaktere, 1797 Juni 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{65.\quad Zur Lehre von den regelmäßigen Vielecken, 1797 Juni 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{66.\quad Algebraische Lösung der Kreisteilungsgleichung, 1797 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{518}
\ContentsRow{0pt}{67.\quad Vgl.\ Nr.\ 39, 1797 Juli 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{68.\quad Binomische Kongruenz, 1797 Juli 21}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{69.\quad Teilbarkeit ganzer Funktionen, 1797 Juli 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{519}
\ContentsRow{0pt}{70.\quad Kreisteilungszahlen, 1797 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{520}
\ContentsRow{0pt}{71.\quad Vgl.\ Nr.\ 73, 1797 Juli 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{72.\quad Möglichkeit der Ebene bewiesen, 1797 Juli 28}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{73.\quad Einheitswurzeln von zusammengesetztem Grad, 1797 August 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{521}
\ContentsRow{0pt}{74.\quad Perioden von Einheitswurzeln, 1797 August}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{522}
\ContentsRow{0pt}{75.—79.\quad Über Kongruenzen, 1797 August 26, 30, 31, September 4, 9}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{522,523}
\ContentsRow{0pt}{80.\quad Erster Beweis der Wurzelexistenz, 1797 Oktober}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{523}
\ContentsRow{0pt}{81.\quad Beweis des \textsc{Pythagore}ischen Satzes, 1797 Oktober 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{524}
\ContentsRow{0pt}{82, 83.\quad Asymptotische Reihenansätze, 1797 Oktober 16, 1798 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{525}
\ContentsRow{0pt}{84.\quad Klassen binärer quadratischer Formen, 1798 April}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{526}
\ContentsRow{0pt}{85.\quad Zusammensetzung von Kräften, 1798 Mai}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{529}
\ContentsRow{0pt}{86.\quad Verallgemeinerung des Umkehrungssatzes von \textsc{Lagrange}, 1798 Mai}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{530}
\ContentsRow{0pt}{87.\quad Eine besondere Reihe und über allgemeine trigonometrische Reihen, 1798 Juni}{.\,.\,.\,.}{—}{530}
\ContentsRow{0pt}{88.\quad Wahrscheinlichkeitsrechnung, 1798 Juni 17}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{89.\quad Elimination, 1798 Juni}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{90.\quad Anziehung der Kugel, 1798 Juni oder Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{533}
\ContentsRow{0pt}{91a, b.\quad Lemniskatische Funktionen, 1798 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{534}
\ContentsRow{0pt}{92.\quad Neues über die Lemniskate, 1798 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{535}
\ContentsRow{0pt}{93.\quad Das ballistische Problem, 1798 Juli}{.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{94.\quad Theorie der Kometen, 1798 Juli}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{95.\quad Ein neues Feld der Analysis, 1798 Oktober}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{536}
\ContentsRow{0pt}{96.\quad Höhere Formen, 1799 Februar 14}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{539}
\ContentsRow{0pt}{97.\quad Parallaxe, 1799 April 8}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{539}
\ContentsRow{0pt}{98.\quad Numerische Übereinstimmung von $M(\sqrt{2},1)$ und $\dfrac{\pi}{\varpi}$, 1799 Mai 30}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{542}
\ContentsRow{0pt}{99.\quad Grundlagen der Geometrie, 1799 September}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{543}
\ContentsRow{0pt}{100.\quad Neues über das agM, 1799 November}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{544}
\ContentsRow{0pt}{101, 102.\quad Integraleigenschaften des agM, 1799 Dezember 14, 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{544}
\ContentsRow{0pt}{103.\quad Ternäre Formen, 1800 Februar 13}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{545}
\ContentsRow{0pt}{104.\quad Konvergenz einer trigonometrischen Reihe, 1800 April 27}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{545}
\ContentsRow{0pt}{105.\quad Mehrdeutigkeit des elliptischen Integrals, 1800 Mai 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{546}
\ContentsRow{0pt}{106.\quad Bedeutende Ergänzung dieser Theorie, 1800 Mai 22}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{547}
\ContentsRow{0pt}{107.\quad Osterformel, 1800 Mai 16}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{547}
\Needspace{4\baselineskip}
\ContentsRow{0pt}{108.\quad Der im allgemeinsten Sinn verstandene lemniskatische Sinus, 1800 Ende Mai bis Juni 2, 3}{.\,.\,.\,.}{—}{548}
\par\noindent X{\small 1}.\hfill 74\par
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\let\GaussSavedNewcommand\GaussNewcommand\let\GaussNewcommand\providecommand\let\ContentsRow\GaussContentsRow
\clearpage
\SourceLeaf{615}
\ArithmeticHead{586}{L}{INHALT.}
\begingroup
\GaussNewcommand{\ContentsRow}[5]{\par\noindent\hangindent=#1\hspace*{#1}#2\hspace{.4em}\mbox{\footnotesize #3}\hfill\mbox{#4\quad #5}\par}
\ContentsRow{0pt}{109.\quad Mehrdeutigkeit des arithmetisch-geometrischen Mittels, 1800 Juni 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{Seite}{550}
\ContentsRow{0pt}{110.\quad Anwendung auf die elliptischen Transzendenten, 1800 Juni 5}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{111.\quad Rektifikation der Ellipse, 1800 Juni 10}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{112.\quad Numerische Berechnung von Exponentialgrößen, 1800 Juni 12}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{551}
\ContentsRow{0pt}{113.\quad Eine Aufgabe der Wahrscheinlichkeitsrechnung, 1800 Oktober 25}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{552}
\ContentsRow{0pt}{114, 115.\quad Bestimmung der Klassenzahl binärer quadratischer Formen, 1800 November 30, Dezember 3}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{556}
\ContentsRow{0pt}{116.\quad Unvermeidlichkeit der Hilfsgleichungen bei der Kreisteilung, 1801 April 6}{.\,.\,.\,.\,.\,.}{—}{556}
\ContentsRow{0pt}{117.\quad Formel für das jüdische Pessachfest, 1801 April 1}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{560}
\ContentsRow{0pt}{118.\quad Zum fünften Beweis des Reziprozitätssatzes der quadratischen Reste, 1801 Mitte Mai}{.\,.}{—}{560}
\ContentsRow{0pt}{119.\quad Bahnbestimmung der Himmelskörper, 1801 Mitte September}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{561}
\ContentsRow{0pt}{120.\quad Mondbewegung, 1801 August}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{562}
\ContentsRow{0pt}{121.\quad Neues zur theoretischen Astronomie, 1801 Oktober}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{122.\quad Astronomische Tätigkeit während der Jahre 1802, 1803, 1804}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{123.\quad Fünfter Beweis des Reziprozitätssatzes der quadratischen Reste, 1805 August 30}{.\,.\,.\,.}{—}{563}
\ContentsRow{0pt}{124.\quad Über Interpolation, 1805 November}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{564}
\ContentsRow{0pt}{125, 126, 127.\quad Bahnbestimmung der Himmelskörper, 1806 Januar bis Mai}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{564,565}
\ContentsRow{0pt}{128.\quad Quartische Resolvente der Kreisteilungsgleichung, 1806 April bis Mai}{.\,.\,.\,.\,.\,.}{—}{565}
\ContentsRow{0pt}{129.\quad Bahnbestimmung eines Planeten aus vier geozentrischen Orten, 1807 Januar 21}{.\,.\,.\,.}{—}{565}
\ContentsRow{0pt}{130—133.\quad Biquadratische und kubische Reste, 1807 Februar 15, 17, 22, 24}{.\,.\,.\,.\,.\,.\,.}{—}{565,566}
\ContentsRow{0pt}{134.\quad Sechster Beweis des Reziprozitätssatzes der quadratischen Reste, 1807 Mai 6}{.\,.\,.\,.\,.\,.}{—}{566}
\ContentsRow{0pt}{135.\quad Die kubische Resolvente der Kreisteilungsgleichung, 1808 Mai 10}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{567}
\ContentsRow{0pt}{136.\quad Irreduzibilität der Kreisteilungsgleichung für einen zusammengesetzten Grad, 1808 Juni 12}{}{—}{567}
\ContentsRow{0pt}{137.\quad Kubische Formen, 1808 Dezember 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{568}
\ContentsRow{0pt}{138.\quad Kubische Reste, 1809 Januar 6}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{568}
\ContentsRow{0pt}{139.\quad Reihen zum arithmetisch-geometrischen Mittel, 1809 Juni 20}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{140.\quad Fünfteilung des arithmetisch-geometrischen Mittels, 1809 Juni 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{141.\quad Über den zweiten Beweis der Existenz von Wurzeln, 1812 Februar 29}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{569}
\ContentsRow{0pt}{142, 143.\quad Anziehung der elliptischen Sphäroide, 1812 September 26, Oktober 15}{.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{570}
\ContentsRow{0pt}{144, 145.\quad Biquadratische Reste; Kometenbahnen, 1813 Oktober 23}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{571}
\ContentsRow{0pt}{146.\quad Zusammenhang zwischen biquadratischen Resten und lemniskatischen Funktionen, 1814 Juli 9}{.\,.\,.\,.\,.\,.\,.\,.\,,\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{571}
\ContentsRow{0pt}{\emph{Schlussbemerkung}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{572}
\ContentsRow{0pt}{\emph{Sachverzeichnis zum Tagebuch}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{573}
\begin{center}\rule{.13\linewidth}{.4pt}\end{center}
\ContentsRow{0pt}{\emph{Berichtigungen}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{575}
\ContentsRow{0pt}{\emph{Bemerkungen zur ersten Abteilung des zehnten Bandes}}{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}{—}{576}
\begin{center}\rule{.26\linewidth}{.4pt}\end{center}
\par\bigskip\begin{center}\small Göttingen, Druck der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).\end{center}
\endgroup
\let\GaussNewcommand\GaussSavedNewcommand
\clearpage\SourceLeaf{617}\NoSourceHead
\begingroup
\GaussNewcommand{\BandRow}[3]{\par\noindent\hangindent=6em\hangafter=1\makebox[3em][l]{#1}\makebox[2em][r]{#2}\hspace{1em}#3\par}
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.6pt}%
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\begin{center}
{\LARGE\bfseries C. F. \textls[100]{GAUSS WERKE}}\par\smallskip
HERAUSGEGEBEN VON DER KGL. GESELLSCHAFT DER WISSENSCHAFTEN\\
ZU GÖTTINGEN.\par\medskip
{\small IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG.}\par\medskip
\rule{.17\linewidth}{.4pt}\par\medskip
{\large A.\quad AUSGABE AUF DRUCKPAPIER.}
\end{center}
{\fontsize{9}{10.5}\selectfont
\BandRow{Band}{I.}{DISQUISITIONES ARITHMETICAE.\enskip Zweiter Abdruck 1870.\enskip Preis Mk \SourceUncertain{20}{26} —}
\BandRow{}{II.}{HÖHERE ARITHMETIK.\enskip Zweiter Abdruck.\enskip 1876.\enskip Preis Mk 20.—.}
\BandRow{}{}{Nachtrage zum ersten Abdruck des zweiten Bandes.\enskip 1876.\enskip Preis Mk. 2.—}
\BandRow{}{III.}{ANALYSIS.\enskip Zweiter Abdruck.\enskip 1876.\enskip Preis Mk. 20.—.}
\BandRow{}{IV.}{WAHRSCHEINLICHKEITSRECHNUNG UND GEOMETRIE.\enskip Zweiter Abdruck 1880 Preis Mk. 25.—.}
\BandRow{}{V.}{MATHEMATISCHE PHYSIK.\enskip Zweiter Abdruck.\enskip 1877.\enskip Preis Mk 25 —.}
\BandRow{}{VI.}{ASTRONOMISCHE ABHANDLUNGEN UND AUFSÄTZE \SourceUncertain{1874}{1871}.\enskip Preis Mk. 33 —.}
\BandRow{}{VII.}{THEORIA MOTUS UND THEORETISCH-ASTRONOMISCHER NACHLASS\enskip Parabolische Bewegung, Storungen der Ceres und der Pallas, Theorie des Mondes\SourceUncertain{)}{'}\enskip 1906 Preis Mk. 30.—.}
\BandRow{}{VIII}{ARITHMETIK, ANALYSIS, WAHRSCHEINLICHKEITSRECHNUNG, GEOMETRIE (Nachträge zu Band I—IV.)\enskip 1900.\enskip Preis Mk. \SourceUncertain{24}{21}.—.}
\BandRow{}{IX.}{GEODÄSIE.\enskip (Fortsetzung von Band IV.)\enskip 1903.\enskip Preis Mk. 26.—.}
\BandRow{}{X.}{Abteilung 1.\enskip NACHLASS UND BRIEFWECHSEL ZUR REINEN MATHEMATIK. (Nachträge zu Bd. I—IV und VIII.\enskip TAGEBUCH.\enskip 1917.\enskip Preis Mk. 38.—.}
\BandRow{}{X.}{Abteilung 2.\enskip AUFSÄTZE UBER GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER REINEN MATHEMATIK.\enskip Unter der Presse.}
\BandRow{}{XI}{Abteilung 1.\enskip NACHLASS UND BRIEFWECHSEL ZUR PHYSIK, ASTRONOMIE UND CHRONOLOGIE.\enskip Unter der Presse.}
\BandRow{}{XI.}{Abteilung 2.\enskip AUFSÄTZE UBER GAUSS' WISSENSCHAFTLICHE TÄTIGKEIT AUF DEN GEBIETEN DER ANGEWANDTEN MATHEMATIK\enskip In Vorbereitung.}
\BandRow{}{XII.}{BIOGRAPHISCHES NEBST EINEM GENERALREGISTER\enskip In Vorbereitung}
}
\begin{center}
{\large B.\quad AUSGABE AUF SCHREIBPAPIER.}
\end{center}
{\fontsize{9}{10.5}\selectfont
\par\noindent Band I—VI (nur vollständig abzugeben).\enskip Preis Mk. 180.—.
\par\noindent Band VII.\enskip Preis Mk. 37.—.
\par\noindent Band VIII.\enskip Preis Mk. 30.—.
\par\noindent Band IX.\enskip Preis Mk. 32.—.
\par\noindent Band X.\enskip Abteilung 1.\enskip Preis Mk. 46.—.
\par}
\begin{center}\rule{.17\linewidth}{.4pt}\end{center}
{\normalsize Berichte über den Stand der Herausgabe von \textsc{Gauss}' Werken werden, von 1898 beginnend, regelmäßig in den Nachrichten der Kgl. Gesellschaft der Wissenschaften zu Göttingen (geschäftliche Mitteilungen) veröffentlicht.\par}
\par\medskip\hrule height .4pt\vspace{1.5pt}\hrule height .4pt\medskip
\begin{center}GÖTTINGEN, {\small\textsc{Gedruckt in der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).}}\end{center}
\end{minipage}}
\endgroup

\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{Zu dieser Übersetzung}{de-translation-notice}\hypertarget{de-translation-notice}{}\zlabel{de-translation-notice}
\begin{center}\large Zu dieser Übersetzung\end{center}
\noindent Dies ist eine Übersetzung von Carl Friedrich Gauss, \textit{Werke}, Band X, Abteilung 1 (Göttingen, 1917), in heutiges Deutsch. Sie übersetzt unsere originalsprachliche Ausgabe vom 9. Dezember 2026 (\nolinkurl{original-language/volume-X1/edition-20261209} im Repository gauss-collected-works) Zeile für Zeile: Jede Zeile jeder Teildatei jener Ausgabe hat hier ihre Zeile, und jede Formel, Tabelle, Figur und Seitenmarke der Vorlage steht wie dort. Der Hinweis jener Ausgabe, der in seiner eigenen Sprache auf diesen folgt, nennt die Digitalisate und die menschlichen Bearbeiter des historischen Bandes und sagt, wie die Transkription entstand.
\par\medskip\noindent \textbf{Von KI übersetzt; Übersetzungsentwurf.} Kein Mensch hat diesen Text übersetzt: Er wurde von KI übersetzt, und sein Satz ist der von KI erstellte Satz der originalsprachlichen Ausgabe. Er ist ein Übersetzungsentwurf, weil die Transkription, der er folgt, noch nicht ein zweites Mal an den Digitalisaten gelesen worden ist. Die Übersetzung wurde maschinell geprüft: Jede übersetzte Zeile hat die LaTeX-Befehle, Dollarzeichen, Klammern, Fußnotenzeichen und Zahlen ihrer Vorlagenzeile (ein Wort, eine Zahl oder eine Formel darf in die Nachbarzeile desselben Satzes wandern), keine Zeile ist leer, die in der Vorlage Wörter hat, und kein Text ist durch eine Anmerkung in Klammern ersetzt.
\par\medskip\noindent \textbf{Übersetzung.} OpenAI GPT-6.2 Sol mit der Einstellung reasoning effort max übersetzte 248 der 289 Teildateien über die OpenAI Batch API am 8. Dezember 2026. Anthropic Claude Opus 5.5 übersetzte die übrigen 41 Teildateien über die Anthropic Message Batches API am 15. Dezember 2026 (41 mit der Einstellung effort high). In 6 Zeilen der Übersetzungen vom 8. Dezember wurde am 15. Dezember ein Zeilenende-Befehl, eine Punktreihe oder ein Absatzbeginn, den die Übersetzung verloren hatte, aus der Vorlagenzeile wiederhergestellt (\nolinkurl{DRAFT_REPAIRS.tsv}). \nolinkurl{TRANSLATED_BY.tsv} neben dieser Datei nennt für jede Teildatei das Modell und seine Einstellung.
\par\medskip\noindent \textbf{Rechte.} Die Texte von Gauss und die der historischen Bearbeiter und Verfasser, die 1955 oder früher gestorben sind und deren Texte 1930 oder früher zuerst erschienen, sind in der Europäischen Union und in den Vereinigten Staaten gemeinfrei. Unsere Übersetzung und unser Satz wurden von KI erstellt; soweit daran ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet.
\par\endgroup

\clearpage
\NoSourceHead\selectlanguage{english}
\pdfbookmark[0]{About this edition}{de-edition-notice}\hypertarget{de-edition-notice}{}\zlabel{de-edition-notice}
\begin{center}\Large About this edition\end{center}
\noindent Carl Friedrich Gauss, \textit{Werke}, Volume X, Part 1: \textit{Nachträge zur reinen Mathematik}. Published by the Königliche Gesellschaft der Wissenschaften zu Göttingen, in commission with B. G. Teubner, Leipzig, 1917.

This partial original-language edition contains \textit{Kleinere Veröffentlichungen}: its title and four publications on printed pages 3–8, including Zimmermann's appended note and Schlesinger's historical editorial remarks. It also contains the \textit{Arithmetik} section title and Gauss's \textit{Einige asymptotische Gesetze der Zahlentheorie}, groups I–IV, with the complete historical commentary on printed pages 16–18. The letter to v. Zimmermann dated 12 Merz 1797 and its historical editorial note follow on printed pages 19–21. The quadratic-residue notes then follow through groups I–IV, including the 1805 letter to Olbers, the determination of the decident, the fifth proof of quadratic reciprocity, and their historical commentary on printed pages 22–36. Groups V–VI contain the cubic and biquadratic residue notes and the notes, tables and lattice diagram on complex integers, with their historical commentary on printed pages 37–50. Groups VII–X follow on printed pages 51–64: further biquadratic-residue notes, the general fundamental theorem, the notion of an intensor and the theory of the residue $1+i$, with their diagrams, numerical tables and Bachmann’s historical commentary. Groups XI–XII contain further residue formulas and the correspondence on cubic and biquadratic residues: the letter to Sophie Germain of 30 April 1807, two excerpts to Olbers and one to Bessel, with Schlesinger’s historical remarks, on printed pages 65–77. The notes on the theory of forms, groups I–V, include polygonal numbers, representations by three squares, ternary quadratic forms, class numbers and complex forms, with Bachmann’s and Schlesinger’s historical commentary on printed pages 78–95. The Algebra section title and five letters concerning the fundamental theorem of algebra follow: two from Johann Friedrich Pfaff to Gauss and three from Gauss to Drobisch, Schumacher and Möbius, with Schlesinger’s historical commentary on printed pages 99–110. The notes on the circle-division equation, groups I–III, follow on printed pages 111–119: periods, the golden theorem and irreducibility, with Schlesinger’s historical commentary. The correspondence on the regular seventeen-sided polygon follows on printed pages 120–126: Pfaff to Gauss in 1802, with Pfleiderer’s construction, and Gauss to Gerling in 1819, with the complete historical footnotes. The notes on coefficients and power sums follow on printed pages 127–128, then the algebraic theorem and three letters to Schumacher on printed pages 129–134, with Schlesinger’s and Alfred Loewy’s historical commentary. The Analysis title, Klein’s attribution note and the complete \textit{Exercitationes mathematicae}, with Schlesinger’s historical remarks, follow on printed pages 137–144. The early lemniscatic-function notes, subsection I on series expansions and addition theorems, follow with their complete historical remarks on printed pages 145–151. Subsection II follows on printed pages 152–159 with ten entries on double periodicity, product representations and series expansions of numerators and denominators, including the historical numerical calculations and editorial footnotes. Subsection III follows on printed pages 160–166 with seven entries on division of the lemniscate, the numerical calculations and editable diagram, and Schlesinger’s complete historical remarks on subsections II–III. Subsection IV follows on printed pages 167–171 with six entries of miscellaneous formulas and Schlesinger’s complete historical remarks. The notes on the arithmetic-geometric mean follow through subsections I–VIII on printed pages 172–216, including the historical series, numerical calculations and relations to the perimeter of an ellipse, differential and functional equations, the nine entries on functions arising from the arithmetic-geometric mean, an editable geometric diagram, and the fourteen entries of the general theory of the lemniscatic sine with both historical manuscript-variant footnotes, followed by the notes on differentiation and the five entries on algorithms for arithmetic-geometric means and the three entries on the bilinear algorithm with its historical manuscript-variant footnote. Subsection IX, entries [1]–[14], follows on printed pages 217–231 with the relations between the infinitely many arithmetic-geometric means, the numerical examples, series transformations, elliptic integrals and rectification of the ellipse. The correspondence on printed pages 232–251 contains all eight letters: Pfaff to Gauss in 1799 and 1800, with the complete appendix from H. C. Schumacher’s Gaussiana; Gauss to Bessel in 1805 on coefficient tables and continued fractions; the exchanges between Schumacher and Gauss in 1808 and 1816 concerning Pedrayes’s problem, higher transcendental functions and arithmetic-geometric means; and Gauss to Bessel in 1828, with the two appended letters between Pfaff and Gauss. The historical postscripts and footnotes are included. The editorial introduction and the complete four-section outline of the theory of the arithmetic-geometric mean follow on printed pages 251–257, including the algorithms, differential relations, series and integral representations and their historical footnotes. The complete historical explanation of subsection I follows on printed pages 257–261, including the analysis explicitly credited to J. Horn, the inverse-function discussion and the historical account of the manuscript chronology. The complete historical explanation of subsection II follows on printed pages 261–266, with the series, elliptic-integral relations, notation distinctions, historical corrections and manuscript discussion. The complete historical explanation of subsection III follows on printed pages 266–267, including the limiting argument, its nonconstant counterexample and the connection with the lemniscatic integral. The complete historical explanation of subsection IV follows on printed pages 268–274, including the Euler and Jacobi discussion, series and integral formulas, manuscript chronology and the complete historical notes. The complete historical explanation of subsection V follows on printed pages 274–278, with the lemniscatic-sine and theta-function formulas, the transformations, the historical discussion and all six notes. The complete historical explanation of subsections VI–VII follows on printed pages 278–279, with the derivative formula and the discussion of the modular function. The complete explanation of subsection VIII follows on printed pages 279–280, including its theta-function relations, historical discussion and two notes. The complete historical explanation of subsection IX follows on printed pages 280–283, including the modular-function discussion, series, ellipsoid formulas and all seven notes. The complete historical explanations of the correspondence follow on printed pages 283–286, with the power-series argument, the quotation from Gauss’s letter to Olbers, the biographical discussion, all seven notes and Schlesinger’s signature. The notes belonging to the theory of transcendental functions follow through subsection I, entries [1]–[16], on printed pages 287–307, including the series and product identities, the arithmetic-geometric mean and elliptic-integral relations, and all eighteen historical notes. Subsection II follows on printed pages 308–310 with the solution of the inversion problem for the elliptic integral of the first kind. Subsection III follows through its opening and entries [2]–[8] on printed pages 311–320, including both editable diagrams, the coefficient series, the inverse series, the potential formulas and all seven historical footnotes. The historical introduction and complete explanations of subsections I–III follow on printed pages 320–325, including the theta transformations, reference table, manuscript chronology, elliptic integrals, all five historical footnotes and Schlesinger’s signature. The series notes on $F(\alpha,\beta,\gamma,x)$ begin with the complete four articles on continued fractions, including both sets of auxiliary series, the historical manuscript-variant footnote, the theorem and transformation. Their complete historical remarks follow on printed pages 330–331, with the comparison formulas, Lambert note, manuscript chronology and Schlesinger’s signature. Section II contains all five articles and Schlesinger’s historical remarks on printed pages 332–337, with the series relations, differential transformations, continued fractions, numerical values, logarithmic derivatives and complete logarithmic calculations. Section III includes its title, all ten articles and Schlesinger’s historical remarks on printed pages 338–354, giving relations through number (46), the coefficient table, parameter shifts, differential equations and transformations, products and series, continued fractions and arithmetic-geometric mean formulas, with the historical footnotes. Section IV includes its title, all six articles and Schlesinger’s historical remark on printed pages 355–359, giving two further series relations, the trigonometric expansion and its coefficient recurrence, a transformation with its sixth-power example, differential equations for a further series and arguments about incomplete sums, with the historical notes. The correspondence includes the seven letters: Gauss to Bessel of 21 October 1810, Gauss to Olbers of 17 October 1811, Gauss to Bessel of 21 November and 18 December 1811, Gauss to Laplace of 30 January 1812, Gauss to Bessel of 5 May 1812, and Gauss to Laplace of 5 November 1812, on the logarithmic integral, transcendental and factorial functions, definitions, complex integration, logarithms, continued fractions, probability, least squares and ellipsoidal attraction, with all historical notes, on printed pages 360–379. Schlesinger’s complete remarks follow on printed pages 379–381, with quotations from Legendre and Laplace and the historical account of the manuscripts and certified copies. The following notes on series begin with the title and articles 1–8 of the method for summing a divergent series, including the differential relations, coefficient expansions, numerical calculation, entries from Leiste and the Tagebuch, and historical manuscript notes, on printed pages 382–385. Schlesinger’s complete commentary on printed pages 385–389 discusses Euler’s divergent series, asymptotic expansions and Bessel functions, with its historical quotations, references and notes. Section II, on the basic concepts of series, comprises six articles and Schlesinger’s remarks on printed pages 390–395. Section III, Questions on the metaphysics of mathematics, follows with its five entries, lattice diagram and Schlesinger’s remark on printed pages 396–397. Section IV gives six series for discontinuous functions and Schlesinger’s remark on printed pages 398–399. Section V contains its introduction, both printed articles on convergence and imaginary quantities, and the appendix on printed pages 400–406. Section VI follows with all nine articles on complex quantities, their boundaries, integration and periodic expansions, including the boundary diagram, through printed page 419. Section VII includes all five articles on the convergence of the midpoint-equation expansion, with the numerical tables and historical editorial notes, through printed page 428. The following correspondence includes the letter to C. F. Hindenburg of 8 October 1799, the letters to Schumacher of 4 and 6 December 1849, 5 February and 1 September 1850, and the letter to H. G. Grassmann of 14 December 1844, with their historical notes, on printed pages 429–437. The historical remarks on sections V and VI and the complete mathematical explanation of section VII follow on printed pages 437–442. The complete historical commentary on the correspondence follows on printed pages 442–447, including the manuscript chronology, J. Horn’s quoted calculation, all historical notes and Schlesinger’s signature. The Geometry title and the four notes of Ansätze zur transzendenten Trigonometrie follow on printed pages 451–452, with all five diagrams. Stäckel’s complete historical commentary follows on printed pages 453–456, with its four diagrams, functional equations and spherical-trigonometry formulas. The note on spherical trigonometry and Stäckel’s historical remark follow on printed pages 457–458, retaining the attribution to Wittstein’s textbook. The Geometry correspondence includes letters [1]–[7], dated 19 March–21 April 1836, on printed pages 459–467, with nine diagrams and the historical footnotes. Stäckel’s historical closing remark follows on printed page 468. The notes on manifolds of n dimensions begin with section [I], Über die Ermittelung des kleinsten Werthes für das Maass des Zwanges, on printed pages 469–472, with the quotation from A. Ritter’s 1853 dissertation and its historical footnote. Section [II] follows with parts [1] and [2] on printed pages 473–481, from the 1850/51 lecture Über die Methode der kleinsten Quadrate as recorded by August Ritter, followed by Stäckel’s historical remark on printed pages 481–482. The diary section follows with its historical title and the complete first manuscript sheet, containing the seven entries dated 30 March–24 May 1796 and both continued fractions, transcribed as editable text and drawings. The title of the printed diary, the complete historical prefaces by Felix Klein and Ludwig Schlesinger, and entries 1–146 with their complete historical commentary follow on source leaves 512–615, through entry 146, the closing note, the complete diary subject index, the historical correction list Klein’s concluding remarks on the volume and the complete printed contents and printer imprint. Five further manuscript entries on source leaf 495, from Methodus facilis through resolvi oporteat, ten prose entries on source leaf 496, from Aequationis through detexi, and six entries on source leaf 497, corresponding to printed entries 51–53, 55 and 57–58, together with four entries on source leaf 498 corresponding to printed entries 59–62, and four entries on source leaf 499 corresponding to printed entries 64–67, and the final entry on source leaf 500 corresponding to printed entry 71, together with eight entries on source leaf 501 corresponding to printed entries 72–75 and 77–80, and five entries on source leaf 502 corresponding to printed entries 81, 83–85 and 88, are included. Source leaf 503 is represented by the two opening prose entries, the first series corresponding to printed 91a, and the two final separate formulas corresponding to part of printed 91b; its intervening calculations remain outside this selection. Eight manuscript entries on source leaf 504, corresponding to printed entries 92–94 and 96–100, are included; entry 95 remains outside this selection. Source leaf 505 includes the six entries corresponding to printed entries 101–106; the calendar note 107 remains outside this selection. Source leaves 506–507 contain the complete manuscript entries corresponding to printed entries 108–120. Source leaf 508 includes the entries corresponding to printed entries 121 and 123–132; entry 122 remains excluded. Source leaf 509 includes the manuscript entries corresponding to printed entries 133, 135–137 and 139–140; entries 134 and 138 remain excluded. Source leaf 510 includes the manuscript entries corresponding to printed entries 141–143 and 145–146; entry 144 remains excluded. Source leaf 511 is blank and is represented by an anchor. The manuscript entries on source leaves 493 and 494, corresponding to printed entries 8–31, are included, except the cancelled entry printed as 17a, whose cancellation is unresolved in the facsimile. The rest of the reproduced manuscript text on source leaves 495–510 is outside the current transcription. The source PDF scope is \GaussXOneEditionScope. Blank leaves 9, 17, 103, 105 and 143 are accounted for in the editable source without added reader blanks. The framed title of the 1917 wrapper on source leaf 2, the half-title on source leaf 4 and its blank verso on leaf 5, and the title page on leaf 6 are included, and so is the publisher’s list of the back wrapper on leaf 617. The blank leaves 3, 7 (a library stamp only) and 616 are not represented.

The source is the Göttingen Digitisation Centre scan, identifier PPN236018647. The PDF's modern introductory leaf precedes the historical scan; its PDF leaf numbers are one greater than the corresponding IIIF canvas numbers.

\noindent\href{https://gdz.sub.uni-goettingen.de/id/PPN236018647}{Read the historical source at the Göttingen Digitisation Centre.}

A second scan of the 1917 volume, held by the Hong Kong University of Science and Technology Library, supplies the legible margins of the Germain, Pfaff and analysis correspondence and is compared for printed pages 65–482 and 485–577, the unnumbered correction leaf and the complete printed contents and printer imprint.

\noindent\href{https://lbezone.hkust.edu.hk/rse/?p=13258}{Historical Gauss volumes at HKUST Library.}

The text is AI-transcribed and AI-typeset. Gauss's writing and the historical contributions of Johann Friedrich Pfaff, E. A. W. Zimmermann, Ludwig Schlesinger, Bachmann, Alfred Loewy, Felix Klein, H. C. Schumacher, J. Horn, Stäckel and Galle retain their original authorship. The cited Italian work is by Joseph Piazzi; the cited historical German translation is by Johann Heinrich Westphal. No translation of this historical text is supplied here. Source leaves 2, 6, 493, 494 and 617 were added on 9 December 2026. They were AI-transcribed by Claude Opus 5.5 at effort xhigh (Message Batches API, 8 December 2026) and compared line by line with the Göttingen scan, corrected and typeset by Claude Opus 5.5 at effort max (9 December 2026); the two diary pages were also compared with the editors’ printed transcription of the same entries in this volume. No Hong Kong or other second copy was used for these leaves. The title on leaf 2 stands in two printed frames, a heavy outer and a thin inner rule, whose right sides lie beyond the edge of the scan; the publisher’s device below the frames is cut off by the lower edge of the scan and is not reproduced. On leaf 6 the engraved portrait and the publisher’s device (a building in a double circle, without text) are images cut from the Göttingen scan at full resolution; every printed word of the page is text. The type sizes of the title lines approximate the print.

The manuscript entries on source leaf 493 retain the interlinear seriebus above a crossed word read as fractionibus (qualified; functionibus is possible), the crossed num. before cont., the crossed and restored infra with its dotted underline, the abbreviations f. gener., fact. gēn and formm., the dashes that fill the lines, the single and double stars, the Greek word \(\mathrm{E}\;\Upsilon\mathrm{PHKA}\) and applicatum. Qualified readings: the crossed word after the first fraction of 5 June, read as propria; the letters of the formula \(((n+1)a-na)a^{n-1}\), read as \(n\) with the editors (\(x\) is possible in the facsimile); Infinito (Infinitum is possible); the squares after tria, of which the first is quickly drawn; the strokes over o in Cöpi and cölo; tria or trea; the crossed word before rectangula, read as producta (puncta is possible); section. at the right edge. The entry of 9 July 1796, cancelled by dense vertical strokes, is left out: only its first words, Summa trium quadratorum continue, can be read in the facsimile, and the editors’ transcription of it (entry 17a, in the note to entry 18) is not substituted.

The manuscript entries on source leaf 494 retain the exponent \(2^n\mp1\) with the letter in parentheses read as p (it has the shape of a capital P), the three crossed words in the entry of 13 August, the double marginal bar beside that entry, the crossed tum and the divided specia-ta in the entry of 19 August, the small nes below functio, the stacked stars of the entry of 2 September and its crossed word, and the separate line vnde duas theor: aurei demonstr. deduxi. Qualified readings: the crossed words altius (alter is possible), primum (primam), pr (per) and adeo (adeoq); potestate (potestati is possible); Gött, with two points over the o (the editors print Gott[ingae]); oporteat (the ink is closer to oportiat); qui, as written (the editors print quae); 18: or 18.; the stroke after \&c, read as a solidus; superat (superant, if the mark over the word is a nasal stroke). The ink reads Numerus at the head of the entry of 6 September, where the editors print Numeros.

The publisher’s list on source leaf 617 stands in a printed frame. Its worn figures retain qualified readings: the price of Band I as 20 (the second figure keeps only its left side; 26 is possible), the year of Band VI as 1874 (1871 is possible), the price of Band VIII as 24 (21 is possible) and the raised mark after Theorie des Mondes as the top of a closing parenthesis. The forms Nachtrage, Storungen and UBER without umlaut and the unclosed parenthesis after VIII are retained as printed.

Historical spellings, wording, formulas and punctuation are retained without mathematical correction. In Schlesinger's quotation on printed page 4, the source visibly spaces the words as ``gegebe nhat''; that spacing is preserved without asserting the printer's intention. The second denominator series in I [4] has two terminal dots; its neighbouring series have three. In II [1], the small numerator coefficient is read as $1/8$ and the power as $4$ from the enlarged printed contours; the denominator retains $(l2)(l3)(l4)(l5)$. Modern fonts, including the bold representation of two historical blackletter inscriptions, spacing and reflow do not reproduce the identity or dimensions of historical type. All text, formulas, tables, rules and diagrams are editable LaTeX; no source-page images form this edition's body.

In the quadratic-residue notes, the repeated final factor in I [1] and the differing exponent parentheses on printed page 31 are retained. The notation in group II uses two fraction bars. On printed page 30, three small exponent contours are represented as $u$ where they differ from neighbouring $\mu$ forms; their original printing intent, including the possibility of defective type, remains uncertain. The historical notes and corrections are retained in their original positions.

In group VI, blank index cells, repeated entries and the printed signs are preserved. Detached horizontal ink on printed page 44 and small tails on certain final digits are not confidently separate mathematical signs. The lattice diagram is an editable drawing of the observed point pattern, lines and labels; its regular spacing and stroke widths do not reproduce the irregularities of the printed impression.

In group VIII, both small displayed exponents of $i$ are represented by $\rho$, although the surrounding historical prose mentions $\rho$ and $\rho'$. A distinct raised prime is not visible in the second contour; the original printing intent remains uncertain. The intensor diagrams and the $A/B$ diagram preserve the observed labels and connections in editable drawings. Group X retains the printed numerical pairs without recomputation, the nested brackets, the literal $[b]$, the underbrace and its term in their observed positions, and the crossed four-circle reference mark. Its two wide tables are reflowed in successive groups of columns. Detached ink is not treated as additional mathematical content.

In group XI, the Göttingen scan does not show a closing parenthesis after the exponent expression $\tfrac12(a+A-2$ on printed page 69; the HKUST scan shows it. The body retains the Göttingen reading without asserting the original printing intent. Group XII retains the historical French spellings, the example list ending in 94, the literal numerical equalities, the raised zero in $7^0\,6'$, the omission points and Gauss’s quoted corrections. No arithmetic has been substituted for the printed numbers.

The notes on forms preserve the open square and triangle symbols, the numerical decompositions, matrix entries, blank cells and unbarred roots. In group II, both displayed substitutions for $f$ and $g$ have positive signs in the source. The historical discussion of the depression method is Bachmann’s commentary. The forms in group V retain the differing primed factors and repeated products as printed.

The algebra correspondence retains its underlining, letterspacing, omission points and unbarred roots. The crossed-stroke sign in Pfaff’s reference to Newton is represented by \# without expanding the historical abbreviation. The letters and their historical editorial notes retain their distinct authorship.

The circle-division notes retain the two empty root-expression cells, unbarred roots and nested exponents. Products printed without parentheses remain unparenthesized. The integral-shaped abbreviation is retained in the text together with the historical explanation.

The seventeen-sided-polygon construction is an editable drawing of the printed lines, arcs and labels. Its stroke dimensions represent the observed construction without claiming historical printing identity. The letters and the editor’s quoted account of Huguenin retain their distinct authorship.

The power-sum formulas retain their printed coefficients and signs, including the negative term involving $C$ in the general expression. The algebraic note retains the unbarred root and raised zeros. The letters retain their omission points and the historical statement that a letter’s ending is missing. Loewy’s discussion is historical editorial commentary; its quoted wording, inequalities and open question remain part of the original text.

The \textit{Exercitationes} retain their recursive coefficient notation, unbarred roots, unparenthesized products and literal omission points. The three unlabelled figures are editable drawings of the observed strokes and connections. In the product on printed page 144, the Göttingen scan lacks the opening parenthesis visible in the HKUST copy; the principal reading is retained. A detached mark between the plus-minus sign and the number on printed page 142 has a low contour in the principal and an extended vertical contour in the counterpart; it is not confidently a separate mathematical sign. Small coefficient digits touching fraction bars remain qualified by their enlarged contours. Klein’s attribution correction and Schlesinger’s remarks are historical editorial writing, not AI-authored commentary.

The early lemniscatic notes preserve the unbarred roots, blank numerical cells and intermediate values. In entry [3], the small exponent has an upper 2 and an ink-filled lower contour read as 3; the representation $2/3$ remains qualified by those contours. In entry [4], the Göttingen scan lacks a closing parenthesis visible in the HKUST copy, whose thin column rules are also absent from the principal. Entry [7] lacks a visible opening bracket before its page locator in the principal. Its third right-hand root contains two adjacent stacked digit columns, 2 over 2 and 4 over 5, with an interruption between their horizontal strokes; the positions are retained without assigning a multiplication meaning or resolving the original compositorial intent. Schlesinger’s historical corrections remain in his remarks and footnotes.

In subsection II, the cubic contours in entry [1] vary from open to ink-filled and 8-like; 3 is a qualified reading, including the exponent on 1,766. The printed 0,8 is retained without recomputation. The two initial product rows in entry [2] have no intervening fraction bar. The historical corrections to the coefficients of $x^{12}$ remain in their footnotes, without replacement of the earlier formulas. The numerical stacks retain their omitted signs and blank cells; entry [9] retains the closing square bracket after the decimal prefix $0,$. Entry [8] has no visible opening bracket before S. 67; its repeated $\lambda\lambda$ exponent is retained. The roots are unbarred where printed without an overbar; the root in the historical footnote defining $\varpi$ has an overbar. Detached ink is not assigned an additional linguistic meaning.

Subsection III preserves the coefficient arrays, blank positions, three hollow squares, repeated index factors and literal numerical calculations. The lemniscate diagram is an editable drawing with two crossing lobes and four transverse marks. Its geometry and stroke dimensions represent the observed figure without claiming identity with the printed strokes. The small denominator in the exponent $1/4$ in entry [7] is ink-filled in the principal and clearer in the counterpart; the small fourth-power contours retain this qualification. Historical editorial corrections remain in Schlesinger’s remarks and footnotes.

Subsection IV retains the incomplete expressions, absent signs, unlabelled numerical values and differing uses of $\pi$ and $\varpi$. The powers omitted from two coefficient numerators remain absent; Schlesinger’s discussion is retained as historical commentary. Small fourth-power contours are ink-filled in the principal and clearer in the counterpart. The HKUST copy has a gathering mark 22-star on printed page 171 that is not visible in the principal.

The arithmetic-geometric-mean notes preserve the exponent shaped as $u$, the stars and blank terms, the differing root bars, leading and trailing primes, the overbar over $1+\nu$, and the unmatched closing brace in II [40]. The three small cubic powers in II [7]–[9] include ink-filled and 8-like contours; 3 remains a qualified reading. The small fourth powers and fractional exponents retain their observed positions. The Göttingen page references S. 48 and S. 56 have only low fragments before S.; the complete opening brackets visible in the HKUST copy are not supplied in the principal body. S. 83 lacks a visible opening bracket in both copies. Detached marks are not assigned additional mathematical or linguistic meaning. The printed numbers and the two historical manuscript-variant footnotes remain without recomputation or correction.

Subsections III–IV retain the unclosed parentheses, the absence of a terminal equality after the first Hinc expression, the ten literal points before (1), the unbarred fourth root, the repeated label [24], and the absent [23]. The printed denominators 36384 and 8024 and the entry 0,8472130.8 are retained. In IV [6], the principal has a gap between the final denominator factors 16 and 20 where HKUST shows a point; no point is supplied. The second exponent in the initial definition of $t$ on printed page 192 has a 6-like contour in the principal and a closed 8 in HKUST; 8 is retained as a qualified reading. Small cubic contours elsewhere include ink-filled forms. The final preceding identity has a square on its first coefficient, while the following proof begins with a cube. The triangular figure retains its lines, hatching and five labels as editable geometry; modern stroke dimensions do not claim historical type identity.

Subsection V retains the fourteen entries, the unclosed source citation and the unmatched brackets, the separate leading primes, the differing barred and unbarred roots, and the literal numerical omission points. On printed page 197, the period notation has two separate serif vertical strokes without a connecting top bar in both scans; it is represented by $\mathrm{II}$ without identifying its intended mathematical role. The low point after $\mu$ in the opening differential has no assigned multiplication meaning. In [16], the first inner closing parenthesis survives as a low fragment; its following outer parenthesis and terminal period are retained. HKUST has a comma at that terminal position. Formula [17] retains its final $\sin\varphi$ and its differing bracket position. The historical two-row calculation and both manuscript-variant footnotes retain their printed signs.

The small cubic and fifth-power contours in V include ink-filled forms. In the final $W\varphi$ product, the last two displayed denominators are represented as $a^3$; the final principal contour supports a qualified 3 reading, whereas the HKUST contour resembles 5. The differing numerator powers and the two positive exponential powers in [13] remain unchanged. These qualified glyph readings do not establish the original printing intent. Detached ink and damaged parenthesis fragments are not assigned additional primes or operators. The two scans and modern reflow do not establish historical type identity.

Subsection VI retains $M(xy)$ without a supplied comma and the unchanged derivative numerators where the denominators carry primes. Its final differential expression has two stacked rows without a joining sign or fraction bar; the unfinished parentheses remain unfinished. The damaged closing parenthesis in the first differentiation formula is complete in the HKUST copy. Detached low ink beneath the first $dx$ is not confidently linguistic. Subsection VII retains the nested unbarred roots, the terminal minus after $2ff'$, the term $zz^{9/2}$ and the distinct differential notations. The small fourth power on $b$ in the $2ff'$ expression is ink-filled in both scans; 4 is a qualified reading. Several small cubic contours, including the denominator $f^3$, are also ink-filled or 8-like; 3 remains a qualified reading. The original printing intent is not established by these representations.

Subsection VIII retains the two leading primes in the opening recurrence and the denominator $4x$ in [4]. The first sine-root series on printed page 215 has two visible omission points in its denominator in the principal scan; the HKUST copy has a faint third middle point. Its small numerator exponent 9 is ink-filled and 3-like in the principal, and clearer in HKUST. Small cubic contours also include ink-filled forms. On printed page 216, the first numerator root lacks an opening parenthesis while retaining its closing parenthesis in both scans. The main expression and its historical manuscript-variant footnote retain their differing signs. The footnote's raised terminal point has no multiplication meaning. Detached marks beside the $x^4$ expression and [5] are not confidently additional linguistic or mathematical content. Damaged title and citation brackets retain the forms supported by the counterpart; qualified glyph readings do not establish original printing intent.

Subsection IX, entries [1]–[9], retains the literal numerical tables and their blank cells, the appended half-fractions, the descending six-fraction staircase and the different root bars. The short horizontal stroke above the leading zero of $0{,}2100421$ on printed page 219 is represented by an overbar; it is absent from the HKUST copy, and no negative-value interpretation or original printing intention is asserted. The small cubic contours in the proof and its historical manuscript-variant footnote include ink-filled and 8-like forms; 3 remains a qualified reading. The bracketed exponent $[-1]$, the final root $\surd(\delta+\gamma M)$ and the repeated $A''A''$ remain as printed. Raised terminal points carry no multiplication meaning. Detached ink is not assigned additional mathematical content. The historical editor's footnote and manuscript citations retain their original authorship.

The concluding entries of subsection IX retain the unbarred roots, the literal bracketed tangent operators, the repeated factors and the differing coefficient groupings in the ellipse formulas. The numerical examples and omission points are transcribed as printed. Raised punctuation has no multiplication meaning. The closing rule after printed page 231 in the HKUST copy is absent from the principal and is not supplied in its body. Detached ink above the first quotient on that page is not assigned additional mathematical content.

In the analysis correspondence, the omission points, differing coefficient forms and Pfaff’s historical correction footnote are retained. The second letter’s left-margin losses in the Göttingen scan are supplied by the HKUST copy. A detached mark after the comma following “verliehren” is absent from that copy and is not confidently linguistic. The four root indices at the start of printed page 237 retain their short underlying strokes; the radicands have no overbars. Raised terminal punctuation has no multiplication meaning.

In the letter to Bessel of 3 September 1805, the fourth defining fraction retains the small denominator power read as $f^3$; its closed contour leaves the original printing intent uncertain. Weak closing-parenthesis contours in the first continued fraction are supported by the clearer HKUST copy. The bold coefficients and letters correspond to the red manuscript characters identified by the historical footnote. The printed May date in the 1808 letter and its historical April correction remain separate, as do the body’s $xx+uu=1$ and the footnote’s manuscript reading $xx+yy=1$.

The four-section historical outline retains the repeated equation number (8), the square on $c$ in (4), the second $k^2$ term in (19), and $x^{10}$ in (35). The unequal signs have vertical strokes. The weak closing parentheses in (29) and after the references to (33) and (12a) are supported by the HKUST copy. The eighth point of the last omission row in (5)$\prime$ is raised in both scans; its position supplies no additional operator. Detached ink is not assigned mathematical or linguistic content.

The explanation of subsection I retains the gamma-function argument $8/6$, the repeated $xx$, the starred epsilon exponents and the positive fourth-power term in the long footnote. Its two unstarred constants are epsilon, distinct from the Latin $e$ in the gamma-function formulas. The Nielsen reference reads ``l. (1)'' in both copies; no preceding letter is supplied. Small cubic contours and damaged parentheses retain qualified glyph identity. The period after 365, visible in the HKUST copy but absent from the principal, is not supplied. Detached ink has no assigned linguistic or mathematical meaning.

The explanation of subsection II retains $663$, $41/16048$, the reference to III, page 261, and the absent factor $a$ in the second term of the displayed formula for $q$. The two-prime reference on printed page 265 and the missing closing parenthesis after the reference on printed page 264 are preserved. Bold and italic $L$ and $M$ follow the historical editor’s explicit distinctions. The faint numerator $9$ in the coefficient for beta and weak parenthesis contours retain qualified glyph identity; the second scan supplies the closing parenthesis in the denominator of $[29]'$. Detached ink is not assigned extra mathematical meaning.

In the explanation of subsection III, the principal reference to page 149, article [8.], has a damaged closing square bracket and no visible outer closing parenthesis before the comma; the latter, visible in the HKUST copy, is not supplied. Weak parentheses elsewhere retain their qualified readings from the two copies. Both unbarred roots, the overbar on $c$ and the exponent $2\pi i/\log2$ are preserved.

In the explanation of subsection IV, the principal Euler series has two visible points in each of two omission runs, where the HKUST copy has three. The principal lacks a visible opening square bracket at the K-prime note marker and an opening parenthesis before the page-188 reference; the closing forms remain. In the first series of the faculty-prize note, the principal has a gap between the numerator factors 3 and 5, where HKUST has a point. These fuller counterpart forms are not supplied. The damaged beta, small cubic exponents and broken punctuation elsewhere retain qualified readings. The date 14. Dezember 1798 and the historical editor’s numerical corrections remain as printed. Fraktur and italic z remain distinct.

In the explanation of subsection V, the principal first theta-series argument has no visible parentheses; the second lacks its opening parenthesis and argument separator. The fourth series has a gap where the HKUST copy shows a minus, and the last W relation lacks a closing argument parenthesis. The principal also omits the separator in the first doubled-argument expression in the following prose. These gaps are retained. In the cited title on printed page 277, the principal reads \textit{Summa io}; the fuller t contour in HKUST is not supplied. Broken parentheses, small powers and the low closing-parenthesis fragment in the squared Q expression retain qualified identities. The differing signs in the exponential denominators, barred and unbarred roots, and historical corrections remain unchanged.

The explanation of subsections VI–VII retains the repeated products, all prime strokes, the two terminal points in its heading and the decimal $0{,}1660958116$. The weak closing-parenthesis contours in the reciprocal-mean formulas remain qualified. Detached ink near the derivative is not assigned a new symbol. The historical editor’s correction remains in its original discussion.

The explanation of subsection VIII retains the identical lower indices 01 in the numerator and denominator of its relation $[5]^{\prime\prime}$. The absent opening parenthesis before \textit{vergl.}, the missing closing parenthesis in the first theta argument of $[5]^{\prime}$, the missing opening parenthesis in its second theta argument, and the absent argument separator in the first right-hand theta expression on printed page 280 are retained. Other weak parenthesis and exponent contours have qualified readings; fuller forms in the comparison scan do not replace the principal readings. Incidental detached ink is not assigned additional symbols.

The explanation of subsection IX distinguishes Fraktur and italic $M$, and upright and italic $a,b$. It retains $b=1-a$, both occurrences of $a^{\prime\prime}$ in the final four-relation note, the repeated factors and the printed positions of the squares after $T^{\prime\prime}$. The inline root on printed page 282 and the root in the integral of the following note have no overbars; the former has no opening parenthesis. The damaged numerator letter in the third relation of that note is read as $b^{\prime}$ with qualified confidence: both scans show an open lower contour and a taller left stroke, and the surrounding notation supports the reading without establishing the original printing intent. Weak parentheses elsewhere remain qualified. The two raised terminal points carry no multiplication meaning.

The correspondence commentary retains the historical correction of Pfaff’s coefficients, all repeated factors and indices, the spelling \textit{angentium} in the Latin title, and the unaccented Greek quotation. The low points in the denominators and the raised terminal punctuation are retained in their respective positions; the latter has no multiplication meaning. The letter quotation and the continuing historical note retain their complete wording.

In the transcendental-function notes, entry [1] retains the missing opening parenthesis in the left exponent of [1] on printed page 288, the differing manuscript variants in the historical notes, and the second note marker without a closing parenthesis. On printed page 289, the small denominator glyph following $1+$ is represented as $\xi^{\prime}$: both scans show short horizontal contours and a descending lower stroke, distinct from the neighbouring $\mu$ forms. Its glyph identity and original printing intent remain qualified; contextual expectation does not replace the printed contour. The unbarred roots, repeated factors and positions of the squares are retained. The raised terminal point has no multiplication meaning.

In entry [2], the third numerator of $P$ begins with a qualified reading $x^{2n}$, and the first expansion of $R$ has the denominator exponent $n-2$. The repeated products and visible gaps between factors are preserved. In entry [3], a gap in the principal denominator on printed page 292 is retained without supplying the minus visible in the comparison copy. Small powers and damaged parentheses have qualified readings.

The heavier function brackets in entry [4] follow the distinction stated in the historical footnote. Its weak parenthesis contours retain qualified readings. The crescent-shaped reference marks in entries [4]–[5] are editable outlines representing the observed form without assigning an astronomical meaning or reproducing historical type. Entry [5] retains the final $y^9$, distinct from the preceding $x^9$ terms, and the historical note's manuscript exponent $9/2$ remains separate from the printed formula's $9/4$. Literal omission points, repeated factors and differing signs are preserved without recomputation.

Entries [6]–[9] preserve the observed repeated factors and differing series signs. The principal copy has incomplete parentheses in the product fraction of entry [6] and lacks an opening parenthesis in the denominator of entry [7]; the fuller forms in the comparison copy are not supplied. Other visible parenthesis fragments retain qualified readings. Entry [6] has two separated omission points at the end of its opening display, where the comparison copy has an additional faint point. The small eighth-power exponents in entry [9] retain the reading $1/8$ from both enlarged witnesses. Its historical manuscript-variant note has three visible points in the principal copy and four in the comparison copy. The unbarred root and the raised terminal punctuation are retained; the latter has no multiplication meaning. These forms are transcribed without recomputing the identities.

Entry [10] retains two absent opening parentheses in the principal product on printed page 297. Its small exponent in the second factor has the qualified reading $12$ in the principal, against $13$ in the comparison copy. The historical note on printed page 298 retains its two rows of factors without introducing fraction bars or parentheses. Its $1-x^{10}$ and the identity’s quarter-power exponent $25/4$ follow the enlarged sources. The historical notes and their different markers remain separate from the body formulas.

Entry [11] preserves the two-row arrangements inside the braces, the repeated-letter products, the different squared and cubed bracket factors, and the literal five-point leaders. Its small exponent in the $t$ expansion reads $52$ in both enlarged copies. The comparison copy’s 38-star footer is absent from the principal and is not inserted into its body. Worn parenthesis contours remain qualified; modern reflow does not reproduce the original type.

Entry [12] retains $x^{87}$ in the printed formula and the historical note reporting $x^{67}$ in the manuscript. In the second expansion after “Nun ist ferner”, the principal has a gap followed by two visible points after $x^{24}$; the comparison copy also shows a faint preceding point. The principal’s visible sequence is retained. The two-row arrangements, repeated-letter factors and different powers of bracketed expressions remain as printed.

Entry [13] preserves the nine unbarred root signs, their indices, the repeated-letter factors and the printed numerical values. Its five parallel calculation blocks are arranged in two groups, with the original numerical sequences, blank positions and rules retained. The small parameter typeform is represented by $\alpha$; a closely similar italic $a$ remains a qualified alternative. The distinct flat-topped glyph in $\pi/\varpi$ is kept distinct from $\omega$. Raised terminal points carry no multiplication meaning. Both historical notes, including the note printed below entry [14]’s opening, belong to entry [13].

Entry [14] retains the final $y^6$ denominator in its opening product, repeated-letter factors, seven unbarred roots and the three distinct historical notes. The damaged exponent in $(1+\varepsilon^3)n$ on printed page 305 is read as $3$, supported by the clearer HKUST copy. The opening parenthesis before $\varepsilon+\varepsilon^4$ in that page’s final left member is not established in the principal image and is left absent; the HKUST copy shows it. In the final historical note, the square-root bar covers both $q/p$ and $P/Q$. The separate omission line contains twelve literal points. Raised terminal points carry no multiplication meaning.

Entry [15] preserves $48b^4$ in the coefficient of $[B]$ and the repeated-letter products. In the definition of $B$, the principal image shows one omission point in the numerator and two in the denominator; the HKUST copy shows three in each position. Only the visible principal points are represented. The fragmented exponent $6$ in the second polynomial is supported by the clearer HKUST copy. These differences do not imply a mathematical emendation.

Entry [16] retains both printed $T^3$ terms, including $6ttT^3$, without changing the displayed polynomial to agree with the following factored expression. Its two fourth roots have no overbars; the printed positions of the tangent and sine powers, the repeated products and the equation label are retained.

Subsection II retains the printed $9/2$ exponent in the opening series for $R$, the differing coefficient signs, the historical question mark and four unbarred roots. On printed page 308 the Göttingen scan shows two omission points where the HKUST scan shows three, and no visible period before the citation’s closing bracket where HKUST has one; the body follows the Göttingen impression. Two damaged exponent numerators are represented as $25$ with support from the second scan, without asserting the printing intent of the weakened contours.

In subsection III the manuscript-deletion markers and the historical note remain with the text. The editable circle drawings retain intersection and containment, including the smaller circle’s displacement within the larger one. The coefficient series retain their unfinished parentheses and omission stars. The Göttingen impression shows a low round point after $16786k^{10}$ which is absent from HKUST; it is retained without multiplication meaning or certainty about printing intent. The damaged parenthesis in the definition of $k$ and several small power contours are read with the second scan. The first manuscript-page reference retains the Göttingen form [S 172].

Entry III [4] retains both plus signs at the historical line join in the formula for $\log t$, the unfinished parentheses and terminal signs in the coefficient series, and the star above the omission points. The final $\log t$ series has two visible omission points in the Göttingen impression and three in HKUST; the body retains two. The final $u^9$ in the preceding series has a damaged principal contour corroborated by the second scan. The dated manuscript annotation and its historical footnote remain unchanged.

Entry III [5] retains the positive initial $u/U$ in the logarithm series and the later negative cosine terms. The printed $B^{\prime\prime\prime}\cos3E$ in [11] remains distinct from the sine term in [10]. The trailing plus sign, $2/2$, repeated-letter products and historical note are retained without mathematical correction. Small cubic powers and a fragmented parenthesis retain their qualified readings from the two scans; detached ink is not supplied as additional content.

Entry III [6] preserves both $1/8$ factors in the summation exponents, the repeated-letter products and the three unbarred roots. The first denominator in [18] has no closing parenthesis before its second root; the damaged remaining parentheses retain their observed positions. The small parameter is represented by $\alpha$; a closely resembling italic $a$ remains a qualified alternative. The fragmented opening bracket of S. 224 and the small powers retain their source qualifications. The historical \textit{bedarf Berichtigung} annotation and its footnote remain alongside the printed formula, without retrospective alteration.

Entry III [7] retains the differing signs and repeated factors in its expressions for $B$, including the positive initial term of $B/A^3$. The small cubic contours and the final digit of the exponent $13$ are ink-filled in the two scans; the reading retains its qualification. The obscured final letter of \textit{einfach} in the Göttingen copy is legible in HKUST. The historical annotation and manuscript-variant note retain their authorship and wording.

Entry III [8] retains its revised formulas and both historical notes, including the editor’s statement about the integral sign absent from the manuscript. The signs, repeated factors, unbarred roots and differing products remain as printed; the historical corrections are not applied retrospectively to preceding entries. Small ink-filled cubic contours retain the earlier qualification.

The historical commentary retains the page range 436--415 in its note about Hattendorff’s copy. Its account of manuscript comparison belongs to the historical editor. In the first theta-function expression for $P(x,y)$ on printed page 321, the argument divider has a short raised vertical contour; an editable stroke preserves that position without extending it or identifying it as a prime. The later expressions have full-height dividers.

The commentary on printed page 324 retains the ratio $P/Q$ beside the theta ratio with indices $00/10$, and its differing asterisk counts in the text and footnote. On printed page 325, the inner parenthesis in $(r(\lambda))^2$ is a qualified reading of a fragmentary principal contour, supported by the other scan. The first theta argument divider has only a short low vertical contour. The following numerator in the definition of $k$ has no established divider in the principal; the other scan shows a broken bar. The final integral retains the absent opening parenthesis before $1-\tau^2$. These readings are not algebraic emendations.

The continued-fraction notes preserve repeated products and the printed coefficient $5\mathord{.}10\mathord{.}12$ in $T$. The historical footnote gives $\frac59s^4$ within the last term, whereas the body has $\frac39s^6$. On printed page 328, two principal ellipses show only two separated points, and one denominator has $13\ 15$ without a visible product point. The other scan shows a third point in the final left-hand series. The detached horizontal segment at the start of the first continued-fraction rule is treated as part of the interrupted rule; its printing intent remains qualified.

In article [3.], the third nonconstant coefficient of $Q$ retains the $2$-shaped numerator digit visible in both scans. Its exact printing intent remains qualified; the surrounding pattern has not been substituted. Product points absent in the principal are left absent, including gaps within several coefficient strings and the theorem in article [4.]. The other scan supplies clearer points in several of those positions. The transformation ends with two visible principal points in each continued fraction, whereas the other scan has three. Both roots in article [3.] have no overbar.

\par The historical remarks on printed pages 330–331 retain the word form ``autet'' without a supplied initial letter. In the first $G$ expression, the Göttingen scan has no punctuation between $2$ and $\frac{13}{2}$; the comparison copy shows a low point at that position. The closing parenthesis of the inline $F$ expression on printed page 331 is a qualified reading of its surviving upper and lower fragments, supported by the second scan. The three terminal points after the four division relations include a weak final contour. The comparison copy’s 42-star gathering mark is absent from the Göttingen impression and is not inserted into its body.

\par In section II, articles [1]–[3], damaged braces and parentheses are retained as qualified readings, supported where legible by the comparison copy. Two small cubic exponents on printed page 333 are ink-filled; their reading as $3$ remains qualified. The transformed equation retains the positive second term and the unsquared factor $16(1-t)$. The last denominator of the general continued fraction remains $C.C+\gamma$. The specialized fraction has four diagonal omission points and two separated points in the principal right-hand denominator; the comparison copy has three in the latter position. A detached segment aligned with a fraction rule is not assigned an additional operator meaning. The complete historical transformation note is retained.

\par Article [4] preserves the printed numerical values and their historical qualification. Several small denominators in the $F$ arguments touch the fraction bars and have $3$-like contours in the Göttingen scan; the reading as $5$ is qualified, with clearer corresponding stems in the comparison copy. The three cubic denominator exponents in $\Lambda^{\prime\prime\prime}z$ are heavily inked and remain qualified. In the fourth-order term on printed page 335, the first denominator has no established opening parenthesis in the principal and is retained as $z+1)^4$; the comparison copy has the opening parenthesis. Thirteen literal omission points follow the expansion. Detached spots and a protrusion adjoining a parenthesis are not assigned additional mathematical meanings.

\par Article [5] retains the printed calculation stacks, blank digit positions and differing numerical endings, including $93424$, $94762$ and $94586$. No values have been recalculated. The bracket in the opening $2\log_{10}e$ line closes immediately after $0,$. The roots have no overbars, including the fourth root of $8$. The integral denominator’s opening parenthesis is a qualified reading of its broken principal contour, supported by the comparison copy. Interrupted calculation rules are represented as rules; their detached segments receive no additional operator meaning. The nine-row numerical table retains the row labelled only $0{,}75$, the final $564$ in the first row, and eighteen omission points.

\par The historical remarks to section II preserve the first reference $[3]$ without a terminal point, the later $[3.]$, the reference to article $[4.]$ for the generalization, and »Zur der Formel«. The principal has no visible point after »vergl« before »oben S.~145«; the comparison copy has one. The fourth root carries an overbar; the square root of $\pi$ does not. The incomplete gathering siglum is represented by its two visible diagonal strokes, without assigning a separate letter identity. Their modern geometry does not reproduce the historical type.

\par Section III begins with the printed repeated products, four terminal omission points and the nine numbered relations. The first coefficient numerator on printed page 339 remains $\alpha+r.\beta+r$ without added parentheses; the later two occurrences of $x-xx$ remain unchanged. The point after $(\alpha+r)/\alpha$ is raised and has no multiplication meaning. The damaged closing parenthesis in the initial derivative fraction and the opening parenthesis before $\alpha+r$ in the combined coefficient remain qualified readings of the contours in both copies. The historical wording, including »Hingegen werden sich«, »Werthe« and »seyn«, is retained.

\par Article [2] retains the six-row coefficient table and its three blank coefficient cells. In the fourth row, the right-hand numerator begins $Cr+\alpha)$: neither copy supplies an opening parenthesis between $C$ and $r$. The denominator retains the qualified, partly broken opening parenthesis in $\alpha(r+\gamma)$. Equation (26) has a prime on both occurrences of $F$ in both copies; both are retained. The repeated $\gamma\gamma$ in (13), $x-xx$ and the order $\beta+\alpha$ in (23) and (24) remain unchanged. Fragmentary parentheses elsewhere are read from their surviving curved strokes and the corresponding positions in the other copy; their exact printing condition remains uncertain. Detached spots beside the equations and the counterpart table are not assigned additional mathematical meaning. The complete starred historical note and its literal opening bracket followed by a comma are retained.

\par Article [3] retains the four differential equations for $P$ and $Q$, the leading minus in the differential quotient, the exponent $-\gamma$, the repeated factors in the product for $A$ and the printed positive value $1/\pi$. The two omission groups contain three points each. The terminal point after $1/\pi$ is raised near the fraction bar and has no multiplication meaning. The final series keeps its unparenthesized repeated factors and both literal denominator products. The partly broken inner parenthesis in the first equation for $P$ and the final small $\beta$ retain their qualified contour readings; the other copy provides corresponding curves and the lower part of $\beta$. The detached mark below »allgemein« in the principal and the counterpart spot below the product are not additional punctuation.

\par Article [4] retains the three distinct continued-fraction endings: equation (39) ends with a denominator $1-\mathrm{etc.}$; equation (40) places »etc.« below the last coefficient without another fraction bar; equation (41) places it after the last $x$. The products retain their unparenthesized factors and low points, and equation (41) keeps $xx$ beside $x^3$. The partly broken argument parentheses in the principal are read with the corresponding curves in the other copy; their upper fragments are not additional primes. The historical bracketed footnote and its separate equation remain part of the text.

\par Article [5] retains the unbarred root, the four literal coefficient series, $ff$ beside $f^2$, $A^{(0)}$ beside $A^0$, and the Roman index IV. No equation label (42) is visible beside the four series in either copy, and none is supplied. The point above the comma after $fA^{(\gamma-1)}$ in the principal is represented by a semicolon-shaped pair; the other copy shows a comma alone. This preserves the principal contour without settling its printing intent. The continued fraction (46) ends with the printed $1+\mathrm{etc.}$. Both bracketed historical notes and the X 1./44 signature remain in the text.

\par Article [6] retains eleven unbarred roots, the expressions $\operatorname{tang}\theta^2$ and $\cos\theta^2$, the repeated products $\xi\xi$, $\zeta\zeta$, $\xi^\prime\xi^\prime$ and $ff$, and the Roman indices I, II, IX and X. The two numerical continued fractions retain their distinct coefficients and endings. The reference (42) remains as printed. The closing historical note gives the angle with a raised zero and one prime stroke; its manuscript calculation is not supplied by the printed passage.

\par Article [7] distinguishes the Fraktur constants $\mathfrak{A},\mathfrak{B}$ and their primes from italic $A,B$, and retains the repeated products $xx$, $tt$ and $\mu\mu$. Its three raised terminal points are punctuation without multiplication meaning. The partly broken digit in $2\mu$ and weakened parentheses retain qualified readings from both scans; the short parenthesis fragments beside $F$ are not represented as extra primes. The bracketed label [31a], the letterspacing of \textls[120]{erstlich} and \textls[120]{Zweitens}, and the historical note concerning later additions remain in the text.

\par Article [8] retains the six Roman labels, the repeated $xx$, the six unbarred roots and the two occurrences of $\mathfrak{A}$ in relation V. Relation IV has a point at the end of its first line and another at the beginning of the continuation in both scans; both positions are preserved. Its exponent $\gamma-\beta-1$ and final parameter $i+\gamma$ remain unchanged. The definition of $\Pi z$ retains the integral without displayed limits and gives its limits in the prose; the product has three literal omission points after 4. Weak parenthesis contours remain qualified readings of the two scans.

\par Article [9] retains the three coefficient rows, the repeated $xx$, the unreduced fractions $2/2$ and $2/3$, and the three primes in the expression for $R$. Its factor sequences and low product points are preserved without added grouping parentheses. The points after the first definitions of $A$ and $B$ are raised punctuation without multiplication meaning. Small fraction digits and thin parenthesis contours remain qualified readings of the scans.

\par Article [10] uses Latin $a$ and retains its five relations for $\Pi a$, including the three-point omission sequences, the product points, the three primes and the bracketed second condition $[\text{pro }f=\infty]$. The derivative expansion has no terminal punctuation after that bracket. The final operator is printed as cotang; the closing rule precedes the historical remarks.

\par Schlesinger’s historical remarks retain their three paragraphs, both bibliographical notes, the signature and the printed references. After \emph{dürften}, the principal scan has a comma-shaped mark; the counterpart has an additional upper point. After the reference S. 221, a period is visible in the counterpart but absent from the principal image. The text follows the principal at both positions without asserting the original printing intent. The root in $b_1=\sqrt{ab}$ has a bar. Detached ink below an equality, near a parameter and in the margins is not treated as an additional mathematical sign. The historical editorial discussion is preserved without using it to alter Gauss’s text.

\par The opening of section IV retains the bracketed title, the May 1809 source description and the first two articles. In the principal image, points are absent within the spaced abbreviation $\text{u s w}$ and after 1809 in the source description, and between the first two factors of the second series numerator; corresponding points are visible in the other scan. The principal’s visible spacing is retained. Both copies have a low point after $\alpha+1$ in the first relation’s final $F$ expression; it is preserved without an assigned multiplication meaning. The coefficient display contains nineteen literal omission points, and its two shorter omissions contain three points each. Repeated $ff$, all indices, the bracketed word [zweite], the historical note and the raised-star printer’s signature remain unchanged. Broken parenthesis contours and the last digit of the reference S. 289 remain qualified readings of the two scans.

\par Article 3 retains the bracketed denominator $n[+1]$, three omission points and a terminal point after the opening minus sign, the complete sixth-power expansion and its unparenthesized factors. The final bracketed factor $[{.}\,f^6]$ and the absence of a product point between the two denominator $\Pi$ factors are preserved. Thin or interrupted parenthesis contours remain qualified by comparison of the two scans. The historical footnote’s raised terminal point has no assigned multiplication meaning. Modern line breaks do not reproduce the historical layout.

\par Article 4 retains the printed unbalanced parenthesis sequence $((\alpha+1)(\beta+1)-(\gamma+1)\delta+1))$, visible in both scans; no opening parenthesis is supplied before $\delta+1$. The repeated products $xx$ and $tt$, the $ddP$ numerators and the squared $x$ and $t$ in the differential denominators remain unchanged. The final raised terminal point is punctuation without an assigned multiplication meaning. A detached mark beside the other scan’s first second-derivative fraction is not treated as an additional operator.

\par Article 5 preserves the two three-point omissions in the quotient for $S$ and the two five-point omissions between $d$, $g$ and $p$, without supplying signs. Its two paragraphs, the four displayed sign comparisons, the three-line prose list and the bracketed manuscript note remain distinct. Historical spellings, including allemahl, nehmlich, Summirung and nachweiset, are retained.

\par Article 6 retains $1-\theta$ in the displayed $B_\mu$ expression and $1+\theta$ in the following inline $F$ expression, as printed in both copies. The indices in the two occurrences of $b_{\mu+1}$ are represented in lowered type; their thin contours and shallow historical lowering remain qualified by the enlarged scans. The principal image has a gap between the first two numerator factors $k\ k-1$ in the concluding series, where the other copy shows a point; the principal reading is retained. Schlesinger’s complete signed remark, its historical dating statements and its citations remain part of the historical text.

\par In the letter to Bessel of 21 October 1810, no period is supplied after ``wie Sie, where both scans show a gap. The staggered series retain their trailing signs, repeated letter products, braces and all omission points. The small cubic exponents follow the principal contours; the other scan has closed, eight-like forms in some positions, especially the final inline denominator. These glyph readings remain qualified.

\par The letter to Olbers of 17 October 1811 retains ``unexplicabeln, the repeated $xx$, $ddy/dx^2$ and all literal omission points. The seventh point in the opening line is a narrow vertical contour in both scans. A small upper mark immediately before the citation’s Roman II remains uncertain and is not assigned a separate linguistic sign. The HKUST copy alone shows the footer ``X1. and ``46; these are not present on the principal leaf.

\par The letter to Bessel of 21 November 1811 retains the two raised factorial notations $a^{bIc}$ and $1^{xI1}$, with the final 1 at the same raised baseline as $xI$. The serifed separating contours are represented by italic $I$ without assigning them a multiplication meaning. Small cubic contours and closely touching fraction bars remain qualified. All historical brackets, ten notes and the distinct sine expressions are retained. The complete second scan supplies letters clipped at the principal scan’s left margin in the da Cunha and Göttingische Anzeigen notes.

\par The letter of 18 December 1811 retains the differing dagger markers, the unbarred root, the raised commas, the absent punctuation after S. 444 and after anhängt, and the printed numerical sequence with 18 above its first zero. The closing parenthesis after $1{,}0+0{,}001i$ survives as separated arcs in the principal scan and more clearly in the second scan. The historical numerical correction remains in its editorial note; it is not applied to the letter.

\par The letter to Laplace of 30 January 1812 retains its historical French spellings, bracketed insertions, continued fractions and both twenty-seven-point omission lines. The opening parenthesis before $n$ in the limiting relation survives as two separate arcs in the Göttingen scan and is clearer in the second scan; it is not an additional prime. The historical note’s differing year remains in the note without changing the letter.

\par The letter to Bessel of 5 May 1812 retains its two unbarred roots, raised zeros, numerical values and historical editorial notes. The first logarithmic series has no plus sign before etc. The Göttingen scan shows no terminal point after zeigt in the Cauchy note; the point in the second scan is not added to the principal text. The raised terminal point in the manuscript-variant note is punctuation, not multiplication.

The opening notes on series retain the bracketed equality in the title and the five differential relations, including repeated $xx$ and the Roman derivative indices IV and V. The Göttingen citation has no visible period after 46a; the second scan has one. A small low mark after the second differential relation occurs only in the second scan; no terminal point is added to the principal text. Detached ink above the first $\xi$ is not treated as an accent.

The numerical calculation on printed page 383 retains its blank digit positions and the point after 125. Article [6] has no visible period in its principal heading, although the second scan has one. Its integral quotient retains the printed colons; the raised terminal point is punctuation without multiplication meaning. The historical manuscript correction remains in its note.

Articles [7.]–[8.] retain the unbarred root signs, repeated letter products and unreduced numerical factors. The historical note to [17] preserves the point and baseline 3 following its first root sign. The entries retain their printed brackets and the date Brunsv[igae,] Oct. 16. [1797].

In Schlesinger’s commentary, the principal witness has two omission points in the Mascheroni relation and the generating series for the coefficients \(\gamma\). Its date reads “16 Oktober 1797”; the other scan has a point after 16. The missing opening parenthesis before “siehe a. a. O. S. 426)” is retained. The raised terminal point in \((\beta)\) is punctuation. The historical commentary and its mathematical assessments are Schlesinger’s.

In section II, the principal scan has a point after “unterscheidet” before “alle”, and after “vorgestellt” before “das”. The other scan shows a comma at the latter position. The printed sequence of prime numbers begins with 1. These forms and the incomplete punctuation in “u s. f.” are retained.

In article 3, the reading “wäre” uses the clearer second scan where the principal has a low fragment at r. The fourth example retains “Z B” and the absent point before the comma in “u. s. f ,” from the principal impression. The wording “eine untere Grenzen”, “folge” and “so wohl” remains as printed.

The diagram in Questions on the metaphysics of mathematics retains its sixteen open points and twenty-four connecting segments in editable form. Its drawn contours and dimensions do not reproduce the historical printed impression.

The discontinuous-function series retain the unreduced products and fractions, repeated letters and raised zeros of the source. The three elevated omission points and following lower terminal point in the second formula remain distinct from its denominator points.

The historical note after the second article on convergence states that two further manuscript articles were not printed. The present scope comprises the text of the printed edition.

The conclusion of the explanation of section VII preserves the eleven-row account of the numerical table, both paired inequality signs, the repeated factors and all printed logarithms and angle values. No values have been recalculated. The four small cosine cubes have clearer open contours in the Göttingen scan and more closed contours in the comparison copy; the reading as 3 remains qualified. The detached spot below the equation label on printed page 441 is not assigned punctuation or operator meaning.

In J. Horn’s quoted calculation on printed page 446, the opening parenthesis in $F(z)$ and the parentheses around $z^2+1$ in its denominator are interrupted or absent in the Göttingen scan and legible in the Hong Kong copy. Their transcription follows the latter witness. The distinct printed forms tang, cotang and cotg, the Fraktur $\mathfrak E$, the prime on $\Phi$, the order $\vartheta i$ and the signed integration limits are retained. The historical account and its stated comparisons with manuscripts belong to Schlesinger and the named contributors.

The five diagrams accompanying the four opening geometry notes are encoded as editable lines, curves and labels. Their incidence, seven separate interior strokes in the third group and all printed labels are retained; modern dimensions and fonts do not reproduce the original drawing or type. The repeated factors, bracketed beta and superscript comma in $\psi^{0,1}$ are retained. Detached spots beside the denominator in group II and between or below the diagrams are not established as additional linguistic or mathematical signs.

Stäckel’s historical commentary on printed pages 453–456 retains its two asterisks, literal omission points, repeated products and the placements of the powers in the Arctang and final cosine expressions. The second $BF$ formula on printed page 456 contains $\psi(\Delta,\tfrac12))$ as printed; no missing argument is supplied. The opening parentheses beside $\varphi$ on page 454 and $\psi$ on page 456 have detached upper contours in the Göttingen scan; comparison with the Hong Kong copy does not establish separate primes. The first paragraph’s interrupted opening parenthesis is legible in that copy. The alpha coefficients, including the subscripted forms in equation (14), retain the qualification attached to their close alpha/a contours. The raised point after equation (5) is terminal punctuation. Incidental strokes and specks are not assigned additional mathematical meaning. The four diagrams and the curved angle signs are editable drawings; their modern dimensions do not establish historical type identity. Stäckel’s explanations and statements about the manuscripts retain their historical authorship.

In Schumacher’s letter of 7 April 1836, several parentheses in the coordinate equations are interrupted in the Göttingen scan; the HKUST witness supports the parenthesis readings. The opening parenthesis in the first squared trigonometric denominator of \(U\) is likewise faint in Göttingen and clearer in HKUST. These are qualified readings of the printed forms. The roots have no overbars, and powers retain their positions after the trigonometric arguments.

In the letter of 13 April 1836, no punctuation is visible after “aufhellen lassen” in the Göttingen witness; the faint low point in HKUST is not supplied in the text. In the letter of 19 April, “Punct,” follows the comma visible in both witnesses; a detached upper speck in Göttingen is not treated as a semicolon.

The diary manuscript is represented by editable text, underlines, marginal strokes and continued-fraction layouts. Modern type and dimensions do not reproduce Gauss’s handwriting. The first sheet retains the raised insertion of “non,” its abbreviations and the visible endings of both series. The Göttingen witness has one clear point after the first series; the Hong Kong copy shows additional faint points. No trailing plus or ellipsis is supplied after the second series or its continued fraction. The initial letter of “septendecim,” some abbreviation points and the terminal ligatures are qualified handwritten readings. An upper fragment beside the point before 15 does not securely establish a colon; it is not assigned a second punctuation or division sign. The two three-stroke marginal marks receive no letter or operator identification. The title’s footer follows the Göttingen initials without supplied points. Incidental strokes, detached ink and differences in rule continuity are not assigned additional linguistic meaning.

The comma after “Hinsichtlich” in Klein’s preface is retained from both printed witnesses. Detached upper specks near “der Art” do not establish an additional quotation mark. Klein’s account of the earlier diary edition’s expansions, corrections and omissions, and Schlesinger’s account of the contributors, retain their historical wording and authorship. These accounts do not authorize changing the separately transcribed manuscript.

The Ceres and Pallas signs in the diary’s dated table are represented by editable curves and strokes. Modern type, stroke dimensions and formula reflow do not reproduce the historical printing. The faint closing parenthesis after c minus b in the fourth denominator of the continued fraction in the commentary to entry 7 remains a qualified reading of both witnesses. The formula printed in entry 12 and Bachmann’s later proposed correction are retained separately in their historical positions.

In the printed note containing the deleted entry 17a, the numerator exponent in \(m^2/n^2\) is congested in the Göttingen witness; the Hong Kong copy supports the reading 2. The editors’ transcription of that deleted entry remains distinct from the unresolved manuscript cancellation. The printed “applicata” and its note reporting manuscript “applicatum,” and the separate “qui” and “quae” statements, retain their historical positions. Barred and unbarred roots, the elevated “(p)” in entry 22 and the period outside “[30]” are retained.

Entry 32 retains its printed coefficient 185 and the historical editor’s correction to 165 separately. Its first cubic exponent is heavily inked in the Göttingen witness and clearer in the Hong Kong copy. The raised point after the footnote’s product fraction is terminal punctuation. The differing denominator forms in entry 33 and its commentary are retained without inserted parentheses or algebraic rewriting. Detached ink below a variable or above an integral sign is not assigned an additional sign.

The broken closing bracket in entry 38 is legible in the Hong Kong witness. Entry 39 retains its repeated final squared difference and the distinct original wording and historical editorial correction. Entry 49 retains the differing single-asterisk reference and double-asterisk note marker. The unbarred roots of entries 50–53 remain distinct from the barred root in the commentary to entry 50.

The diagram in diary entry 81 preserves the five printed labels, solid and dashed connections and three short curved marks as editable geometry. Additional fine marks in the Göttingen impression are absent from the Hong Kong copy and are not confidently identified as printed labels or relations. Entry 82 retains the root followed by a baseline point and \(3x\); the historical editor’s correction remains in its commentary.

In the commentary on diary entry 83, the unnumbered fraction for \(ix_i^m\) on printed page 528 retains the single visible closing curve after its final index in the Göttingen impression. The Hong Kong copy shows two curves there. Damaged type or imaging cannot be excluded. The broken closing parenthesis after \(x\) in equation (18) remains identifiable. The exponent \(m+2\) in equation (7), congested in the Göttingen copy, follows the clearer second digit in the Hong Kong copy.

In the commentary on diary entry 87, the small curved stroke to the left of the infinity limit on printed page 531 appears only in the Göttingen copy. It is not confidently a minus sign, and no mathematical meaning is assigned to it. Repeated factors and the distinct lower and middle product points in the series are retained.

In the commentary on diary entry 92, the letters o in Produkte and u in nur on printed page 535 have broken contours in both copies. These readings use the surviving contours and the linguistic context; the scans do not establish intact letterforms.

In diary entry 97, the first formulas III and IV retain the printed numerator \(\sin\delta+p\) without supplied parentheses. The Moon crescents and Aquarius sign are editable drawings of the observed symbols. A detached low mark after “ihnen.” in the Göttingen scan is absent from the other copy and is not confidently a separate linguistic sign. Galle’s concluding account and the historical credit to Chompré remain part of the historical text.

Entry 98’s historical explanation reads “st nämlich” in both scanned copies; no initial letter is supplied. Its final integral relation has a raised terminal point, represented as punctuation without multiplication meaning. A small detached mark beside \(\varpi\) before an equality in the Göttingen copy is not treated as an additional sign. The quoted numerical value and the historical note about a printing error are retained without recalculation or retrospective emendation.

In entry 101’s displayed integral, the mark after \(r^2\) in the first factor has only a lower curved stroke in both witnesses. Its representation as a damaged closing parenthesis is a qualified reading, not a claim that the complete printed form is established. On printed page 545 the HKUST copy has the gathering marks “X1.” and “69”, which are not visible in the principal scan and are not added to its historical body.

In der Erläuterung zu Tagebucheintrag 108 ist die öffnende Klammer vor \(1+\mu^2x^2\) in beiden Druckzeugen nur unterbrochen erhalten. Die Klammerlesung bleibt entsprechend qualifiziert; die moderne Type stellt den beschädigten Druck nicht nach.

In the final formula of the commentary to diary entry 113, the opening parenthesis before \(x\) survives only as a low fragment in the principal scan; the HKUST copy shows the complete parenthesis. The column divider on printed page 553 is also much clearer in the HKUST copy. The editable parenthesis and divider represent these readings without claiming to reproduce the damaged printing.

A low isolated point between Mense and Octobr. in diary entry 121 appears in the principal scan but not in the Hong Kong copy. It is not confidently identifiable as punctuation and is not added to the text.

The terminal mark after Stäckel in the commentary to diary entry 143 is comma-shaped in the principal scan. The heavier mark in the Hong Kong copy does not establish the original printing intent; a comma is retained.

The HKUST copy has the gathering marks \textnormal{X\textsubscript{1}.} and \textnormal{73} below Klein’s concluding remarks (printed page 577); these are not visible on the corresponding principal leaf. They are recorded here as a witness variant outside the principal body. Klein’s historical account of the edition and its contributors is retained as his text.

On printed contents page 579, the fourth leader point in the row referring to page 52 stands above the other points. Its raised position is retained without assigning it a mathematical meaning; the modern type does not reproduce the original printing geometry.

On printed contents page 581, the twelfth leader position in the row referring to page 280 has a comma-shaped contour in both witnesses. It is represented by a comma without assigning it a mathematical meaning or determining the intended printing.

On printed contents page 583, the principal has a separate low point between 1836 and April in the letter dated April 21. The HKUST witness has no corresponding point. The point is retained without assigning it a mathematical meaning; an incidental ink mark remains an alternative to intended punctuation.

On printed contents page 584, the principal has twelve visible leader points in the row for entry 27, with a wider interval after the seventh. The HKUST witness has thirteen points. The principal sequence and wider interval are retained; the modern spacing does not reproduce the original printing dimensions.

On printed contents page 585, the second leader position for entry 93 has a comma-shaped contour in both witnesses, represented without mathematical meaning. The principal’s final digit in the date 1799 December 23 is ink-filled; the clearer HKUST reading supports 3 without establishing the principal type’s printing condition.

On printed contents page 586, the tenth leader position for entry 146 has a comma-shaped contour in both witnesses. It is represented by a comma without assigning it a mathematical meaning.

The half-title preserves the smaller baseline 1 in BAND X 1. The comparison copy has the same title and a blank verso; its library watermark and show-through are not historical printed text.

The five manuscript entries on source leaf 495 preserve their abbreviations, the unbarred root, six prime strokes and two three-point omissions. The date Sept. 14 remains beside the Methodus row without reassignment. The final digit of Sept. 16 is heavily inked and retains a qualified reading. The deleted ending ibus before es in gaudentibus is represented as editable crossed text. Comparison also uses the original Mathematisches Tagebuch, Cod. Ms. Gauß Math. 48 Cim., leaf 2v, held by the Göttingen library (\href{https://gdz.sub.uni-goettingen.de/id/DE-611-HS-3382323}{digital manuscript}). Modern type, crossing lines and monochrome underlines do not reproduce the handwriting or ink. Detached flecks and the narrow strokes beside elicere are not assigned additional linguistic meaning.

The ten manuscript prose entries on source leaf 496 preserve the forms multiplicati aggregati, demonta and La Grangiani, the date abbreviations, underlines and two round pointed markers. The original diary leaf 3r supplies an additional witness. The open zero contour in the first equation and the heavily inked ending of secundum retain qualified readings. A low point beside the second denominator is represented without multiplication meaning. Detached flecks between the following prose entries are not assigned additional linguistic meaning. The final integral group remains outside this selection because its crossed-out matter is not securely legible. Modern type and reflow do not reproduce the handwriting or ink.

On manuscript leaf 497 the crossed word elasticam and the replacement lemniscatam are retained. The two strokes above o in cöpi are represented by an umlaut, with the precise linguistic intent remaining qualified; the printed coepi is not substituted. The raised interlinear p, the two raised-zero ordinals, the manuscript wording ad polygona p laterum, the four points after the series and the complete continued fraction are preserved. The handwritten fourth power and the looped date digit 6 retain qualified readings. Entries corresponding to printed 54 and 56 remain outside the selection because the crowded numerator and crossed-out word are not securely resolved. Comparison includes the original diary leaf 3v; modern type, underlines and reflow do not reproduce the handwriting or ink.

The four manuscript entries on source leaf 498 retain the a-shaped exponent, the qualified beta root index, the unbarred roots, the right parenthesis without a supplied opening partner, the raised (0-1), and the sum with numerator mm+6mn+nn. The crossed word plures is represented as editable text; its heavier final strokes are corroborated by the historical printed note. The date abbreviations and double-underlined ordinal ending remain qualified handwriting readings. Two short points and two longer marks after partes are represented without subtraction meaning. The three-by-three marginal stroke pattern receives no assigned mathematical meaning. The final entry is excluded because its cancellation before pollicetur is unresolved. The original diary leaf 4r is an additional witness; modern type and strokes do not reproduce handwriting or ink.

The four manuscript entries on source leaf 499 preserve the square mark, the qualified a-shaped glyph, the order of the signs and the point after +1 without multiplication meaning. The form utranque, the abbreviation ind., the date forms and the additional emphasis under puras are retained. The original diary leaf 4v shows Demonstrationes without a separate textual cancellation; the darkened reproduced strokes are not expanded into deleted letters. The following entries remain excluded because their cancellations and continuation have not been fully established. Modern type and monochrome underlines do not reproduce the handwriting or ink.

The final manuscript entry on source leaf 500 retains the abbreviation aeq., its equation, the date Jul. 27. Gott, both underlines and the adjacent stroke pattern. The pattern is represented by editable paths without assigning it a symbol identity. Comparison also uses original diary leaf 5r. Modern type and stroke geometry do not reproduce the handwriting or ink; detached flecks are not assigned additional linguistic meaning.

The eight manuscript entries on source leaf 501 retain their abbreviations, dates, underlining and three marginal stroke patterns. The crossed word before rationalem is read fract, with moderate confidence because the crossing obscures the upper joins; it is not expanded. The second occurrence following congruentias is retained as secund: the final letter has a returning hook, but separate letters um are not established. The abbreviation ending in d with an upper stroke remains unexpanded. The low point after Quomodo and the final colon after 1799 are retained. Comparison also uses original diary leaf 5v. Modern type and editable strokes do not reproduce the handwriting or ink.

The five manuscript entries on source leaf 502 preserve their abbreviations and dates. The iterated-function formula retains nine prime strokes, the unbarred cube root and the final plus without a supplied ellipsis. Its first 1 and denominator i are heavily inked and retain qualified readings. The manuscript has quavis, unlike the printed quovis; the two-part punctuation after ordine is represented as a semicolon. Both marginal stroke patterns and the three underlines remain editable. Comparison also uses original diary leaf 6r. Modern type and stroke geometry do not reproduce the handwriting or ink; faint detached marks are not assigned additional linguistic meaning.

Source leaf 503 is included selectively: its two opening prose entries, the first series and the two final separate formulas. The middle calculations remain outside this selection because their cancellations and overwritten figures are unresolved. The lowered terminal form in attractionem is read as m; the retouched radicand in the unbarred root is read as 6. Both retain qualified glyph confidence. Literal omission points, the missing closing parenthesis and the final incomplete fifth-power expression are retained without the bracketed supplements of the printed transcription. Comparison also uses original diary leaf 6v. Modern type and reflow do not reproduce the handwriting or ink.

Source leaf 504 contains eight selected manuscript entries, corresponding to printed entries 92–94 and 96–100. Entry 95 is excluded because the crossed date remains unresolved. The small year 1799 retains qualified digit confidence. The divided Jul, underlining, connecting stroke, marginal stroke patterns and unbarred root are represented in editable form. Detached spots are not assigned mathematical or linguistic meaning. Comparison also uses original diary leaf 7r; modern type and strokes do not reproduce the handwriting.

Source leaf 505 contains the six manuscript entries corresponding to printed entries 101–106. The deleted Qu and final m in the opening entry retain qualified readings, as do the retraced first A of the trigonometric series, the date numeral 6 and the continuation rime. Seriem, the unbarred root, repeated letter products, unexpanded abbreviations and marginal stroke patterns are retained. Entry 107 remains excluded because its cancellation and faint final annotation are unresolved. Comparison also uses original diary leaf 7v. Modern strokes and fonts do not reproduce the handwriting or ink.

Source leaf 506 contains six complete manuscript entries corresponding to printed entries 108–113, compared also with original diary leaf 9r. The crossed-out omnes, term, duo and raised ut are retained with qualified readings where the ink obscures letter contours. The retouched date 12, unexpanded dates, seven marginal patterns and five separate omission strokes are preserved. Modern fonts and editable paths represent the content and positions without reproducing the handwriting or ink.

Source leaf 507 contains the seven manuscript entries corresponding to printed entries 114–120. The unexpanded dett., raised ex, semicolon between the first two rho symbols, cancelled moti, marginal figure, four unbarred roots and unexpanded dates are retained. Readings obscured by cancellation or retracing remain qualified. Comparison also uses original diary leaf 9v. Modern fonts and editable paths represent content and positions without reproducing the handwriting or ink.

Source leaf 508 includes the manuscript entries corresponding to printed entries 121 and 123–132; entry 122 remains excluded because its cancelled wording is unresolved. The two low points after eruimus, capital Elementa, cancelled orbitam, unexpanded dates and raised br with its lower bar are retained. The manuscript reading simus is qualified against the printed counterpart simul; the joined letters of Hinc and other retraced contours also retain qualification. Comparison uses original diary leaf 10r. Modern fonts and editable paths do not reproduce the handwriting or ink.

Source leaf 509 includes the manuscript entries corresponding to printed entries 133, 135–137 and 139–140. The crowded opening-word ending in entry 134 and cancelled or altered mathematics in entry 138 remain unresolved, and these entries are excluded. The raised in and insertion stroke, underlined tres, unexpanded dates and abbreviations, X−1=0, repeated letter products and marginal stars are retained. Retouched letters, the evolutae ending and faint punctuation retain qualified readings. Original diary leaf 10v provides an additional witness; its extra terminal marks after 24 are not established in the principal reproduction. Modern fonts and paths do not reproduce the handwriting or ink.

Source leaf 510 includes the manuscript entries corresponding to printed entries 141–143 and 145–146. Entry 144 remains excluded because its cancelled word is unresolved. The raised essentialis and insertion stroke, four underline runs, repeated letter products, single equality in the congruence statement, unexpanded dates and Gott are retained. The compressed Seeberg. and retouched b contours remain qualified readings. The short mark above operae is not confidently a separate linguistic sign. Original diary leaf 12r supplies an additional witness; terminal marks visible only there are not supplied to the principal reproduction. Modern fonts and editable paths do not reproduce handwriting or ink.